%% file: TOME.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\input{TOME_PREAMBLE}
\input{MACROS_VI4}

\input{MACROS_S5}
\makeatletter\renewcommand{\@pnumwidth}{2.4em}\renewcommand{\@tocrmarg}{3.2em}
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{2.9em}}\makeatother
\begin{document}
\frontmatter
\hypersetup{pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book VI, Tome A: The Pursuit of Stacks. \textinfty-groupoids, test categories, and homotopy types over a ring, after Grothendieck's Pursuing Stacks},pdfauthor={Claude Opus 5.6 (Anthropic), effort max; Gemini 4 Neon (Google), extra high effort; Claude Fable 5.2 (Anthropic), effort max; Codex (OpenAI GPT-6.3 Astra), Ultra; Chapter 19 after results of GPT-6 Astra (OpenAI), ChatGPT Pro mode, and Claude Opus 5.5 (Anthropic), effort max. Claude Fable 5.2 (Anthropic), effort max, rewrote the abstract, opening and closing remarks of their paper on 5 December 2026},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; work in progress, restricted edition of 1 January 2027}}%
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~VI\quad Tome~A\par}
\vspace{8mm}
{\Huge\bfseries The Pursuit\par of Stacks\par}
\vspace{9mm}
{\large \(\infty\)-groupoids, test categories,\par and homotopy types over a ring,\par after Grothendieck's \emph{Pursuing Stacks}\par}
\vfill
{\large AI-created by Claude Opus 5.6 (Anthropic), effort max,\par Gemini 4 Neon (Google), extra high effort,\par and Claude Fable 5.2 (Anthropic), effort max\par
AI-produced revisions by Codex (OpenAI GPT-6.3 Astra), Ultra\par
Chapter~\ref{ch:vi4-linearization} after results of GPT-6 Astra (OpenAI), ChatGPT Pro mode,\par and Claude Opus 5.5 (Anthropic), effort max\par}
\vspace{2mm}
{\normalsize Generated under the coordination of Floris Alderliefste\par}
{\small We have no record of a human reader checking and understanding all the new arguments beyond the standard literature.\par}
\vspace{7mm}
{\large Work in progress, 1 January 2027\par}
\vspace{2mm}
{\normalsize Floris Alderliefste takes responsibility for the deposit.\par}
\vspace{8mm}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{titlepage}
\hypersetup{pageanchor=true}

\input{00_front}
\input{00_plan}
\input{00_new_findings}
\tableofcontents
\mainmatter
\input{TOME_CONTENTS}

\backmatter
\def\bibpreamble{\noindent Where an entry gives an arXiv number, the numbers of theorems and sections in our citations are those of the arXiv version, unless the entry says otherwise. In the printed version they can be different.\par\medskip}
\raggedbottom\def\bibfont{\interlinepenalty=10000\relax}\bibliographystyle{plainnat}
\bibliography{TOME_merged}
\end{document}

%% file: TOME_PREAMBLE.tex
\usepackage{tikz-cd}
\usepackage{graphicx}
\usepackage{needspace}
\setlist{itemsep=0.25em,topsep=0.5em,leftmargin=*}

\theoremstyle{definition}

\theoremstyle{plain}

\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\Set}{\mathrm{Set}}
\newcommand{\Top}{\mathrm{Top}}
\newcommand{\Ab}{\mathrm{Ab}}

\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Glob}{\mathrm{Glob}}
\newcommand{\Ho}{\operatorname{Ho}}
\newcommand{\Hot}{\mathrm{Hot}}
\newcommand{\sSet}{\mathrm{sSet}}
\newcommand{\AlgKan}{\mathrm{AlgKan}}
\newcommand{\Ch}{\operatorname{Ch}}

\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Pro}{\operatorname{Pro}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Fl}{\operatorname{Fl}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Coker}{\operatorname{Coker}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\PSh}{\operatorname{PSh}}
\newcommand{\Pt}{\operatorname{Pt}}

\newcommand{\Op}{\operatorname{Op}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Map}{\operatorname{Map}}

\newcommand{\uHom}{\underline{\operatorname{Hom}}}
\newcommand{\uEnd}{\underline{\operatorname{End}}}
\newcommand{\uGamma}{\underline{\Gamma}}
\newcommand{\uLim}{\underline{\operatorname{Lim}}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\cart}{\mathrm{cart}}

\newcommand{\cW}{\mathcal{W}}
\newcommand{\ThetaZero}{\Theta_{0}}
\newcommand{\ThetaTilde}{\widetilde{\Theta}}
\newcommand{\bd}{\partial}

\newcommand{\src}{\mathsf{s}}
\newcommand{\tgt}{\mathsf{t}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus.2ex}{\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000 }}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.25ex\@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\large\bfseries\raggedright\hyphenpenalty=10000 }}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-3.25ex\@plus -1ex \@minus -.2ex}{1.5ex \@plus .2ex}{\normalfont\normalsize\bfseries\raggedright\hyphenpenalty=10000 }}
\makeatother

%% file: MACROS_VI4.tex
\newcommand{\GG}{\mathbb{G}}
\newcommand{\gl}[1]{\mathsf{d}_{#1}}
\newcommand{\Ar}{\mathbb{A}}
\newcommand{\ThetaSt}{\Theta_{\mathrm{st}}}
\newcommand{\sk}{\operatorname{sk}}
\newcommand{\Codisc}{\operatorname{Cod}}
\newcommand{\Wh}{\operatorname{Wh}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\Gpd}{\mathrm{Gpd}}
\newcommand{\thI}{\mathsf{I}}
\newcommand{\thCh}{\mathsf{Ch}}
\newcommand{\Cyl}{\operatorname{Cyl}}
\newcommand{\vpi}{\varpi}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\st}{\mathrm{st}}
\providecommand{\uExt}{\underline{\operatorname{Ext}}}

%% file: MACROS_S5.tex
\newcommand{\Gl}{\mathrm{Gl}}
\newcommand{\Inv}{\mathrm{Inv}}

\providecommand{\uExt}{\underline{\operatorname{Ext}}}

%% file: 00_front.tex
\chapter*{The subject and this text}
\markboth{The subject and this text}{The subject and this text}
\addcontentsline{toc}{chapter}{The subject and this text}
\noindent\textbf{Work in progress.}\quad For Grothendieck's polynomial model of \(K(\mathbb Z,n)\), \(n\ge1\), the map from integral chains on points to the linearization fails to be surjective on \(H_n\). Over a field \(k\) of characteristic zero, start at a point and at step \(i\ge1\) pull back the path fibration of \(K(V_i,i+1)\) along a polynomial map from the preceding stage, with \(V_i\) a finite dimensional \(k\)-vector space. For the limit, inclusion of the direct sum of divided powers into their product is a quasi-isomorphism. The map from chains on \(k\)-points to the product is a quasi-isomorphism exactly when \(k=\mathbb Q\) or all \(V_i=0\). These comparisons are part of a study of Grothendieck's questions about algebraic models of homotopy types, from the early notes on topoi through the letter to Quillen, test categories and the first axioms for derivators. We use OpenAI's preprint on elementary expansions for bounded coherators to pass to arbitrary coherators. From this we deduce the homotopy hypothesis, independence of the coherator, a model structure and the comparison with simplicial sheaves. The same input gives the homological interpretation of the cellular complex and the strict test category property. For the duality of abelian topoi with arbitrary coefficients we use Kanda's preprint on dualizable Grothendieck categories. The finite presentation of the strict test monoid is due to de Witt and Elliott. The rank-three example separating splitting of monic polynomials from fppf locality comes from the preprint directed by Zhen Lin Low.

\noindent See Theorem~\ref{thm:vi4-sch-linearization} and Proposition~\ref{prop:vi4-sch-char-zero}. The rational comparison under a finiteness assumption on the homotopy groups alone remains open here.

\medskip
This tome is about the ways in which homotopy types can be described by algebra. On 19~February 1983 Grothendieck began a letter to Daniel Quillen, and it grew into the manuscript \emph{Pursuing Stacks}, which he kept as a diary until November of that year. The letter starts from the idea that a space, seen up to homotopy, is the same thing as an \(\infty\)-groupoid. Such an object has points, paths between the points, homotopies between the paths, and so on. They can be composed, and every law of composition holds up to a homotopy of the next level. The letter gives a definition of these objects and states what one would like to prove about them.

Most of the manuscript is about a second description. Homotopy types are usually described by simplicial sets, that is, by presheaves on the category \(\Delta\). For which small categories \(A\) can one take the presheaves on \(A\) instead? Grothendieck calls them test categories. He finds a simple characterization, and then asks what is behind it: which categories \(M\) contain models for all homotopy types, whether the notion of weak equivalence is determined by \(M\), and which axioms a class of weak equivalences has to satisfy. The last chapters turn to algebra. What remains of a homotopy type if one replaces sets by modules over a ring? And what is a homotopy type over a ring, such that the integers and the rational numbers give back the usual homotopy types and those of Sullivan?

Many of these questions were open when he left them. The theory of test categories was worked out by Maltsiniotis and Cisinski. The affine stacks of Toën and the binomial rings of Horel answer a part of what he hoped for from homotopy types over the integers. In September 2026 a preprint of OpenAI proved the main lemma on \(\infty\)-groupoids for one class of definitions. We go through the manuscript in its order.

This work in progress covers Chapters~1--23 and Appendix~A. The survey of the manuscripts and comparison with later literature are incomplete. Each answer table gives the location of the question and the conclusion reached here. Under most theorems and propositions the line \emph{Source and scope} identifies the earlier results and the arguments we supply. A proof given here may establish a known result.
\par For example, why can the product of two spaces fail to describe the product of their topoi? Johnstone \cite[p.~44]{Johnstone1983} records the non-spatiality of the localic product of the rationals with themselves. In Counterexample~\ref{ce:vi1-nonspatial-product} we give another proof. Translate one copy of the rationals by \(\sqrt2\). The two copies are disjoint, but each is dense in the same line. We use Isbell's covering \cite[Theorem~2]{Isbell1981} and test it by regular open sets.
\par On a finite ordered set there are two questions about duality. Does any complex give biduality? Does the one representing the dual of global sections do so? Already for a single arrow the answers are yes and no, respectively. Over the integers we compare the criteria of Sancho de Salas and Alejandro Torres Sancho \cite[Corollaries~4.6 and~4.17]{SanchoTorres2025} and Sancho de Salas \cite[Theorem~3.3 and Corollary~3.14]{SanchoDeSalas2026}. For diagrams with perfect values over any nonzero commutative ring we compute the biduality map on diagrams supported at one point. This gives a test by deleting a principal lower set (Theorem~\ref{thm:vi4-ab-poset-duality} and Proposition~\ref{prop:vi4-ab-dualizing-criterion}). The questions about locally finite ordered sets and intersection complexes remain open here.
\par Here are further examples of the questions taken up in the book.
\begin{itemize}
\item A formal category whose module of differentials is flat is determined by its de~Rham complex, if its ideal has divided powers. The notes of 1968 attribute this theorem to Quillen, and we give a complete proof. For every formal category the de~Rham differential has square zero; whether this is always true was a question of Illusie (Chapter~\ref{ch:quillen-carpet}).
\item The \(\infty\)-groupoids of the letter, for every choice that the definition leaves open, are the same thing as homotopy types, and the theories that one obtains from different choices are canonically equivalent (Chapter~\ref{ch:vi4-letter-to-quillen}). Both assertions use the transfer of \hyperlink{viaboundedinput}{bounded expansion} from OpenAI \cite[Theorem~1.1]{OpenAI2026HH}.
\item Every equivalence of the homotopy category with itself is isomorphic to the identity. Grothendieck called this his ``inspiring assumption''. The same is true of every functor from this category to itself that transforms each object into an isomorphic one, as he presumed (Chapter~\ref{ch:vi4-test-categories}).
\item For every weak test category the presheaves of modules describe the complexes of modules in non-negative degrees up to quasi-isomorphism, as he conjectured (Chapter~\ref{ch:vi4-linearization}).
\item For the polynomial models of \(K(\Z,n)\), \(n\ge1\), the map from integral chains on points misses classes in degree \(n\). The proposed comparison between the homotopy groups of the points and those of the tangent complex can also fail over \(\Z\). For the classifying complex of a simplicial unipotent algebraic group over a field of characteristic zero, the exponential map gives the tangent comparison in degrees at least two (Chapter~\ref{ch:vi4-schematization}, Theorem~\ref{thm:vi4-sch-lie}).
\end{itemize}

The tome has three parts. Part One is about earlier manuscripts on which \emph{Pursuing Stacks} rests: notes on adjoint functors, gluing, fibered categories, universal algebra and topoi, the notes of September 1968 on conversations with Quillen, and the letters and notes of 1974 and 1975 about the thesis of Hoàng Xuân Sính. Part Two follows \emph{Pursuing Stacks} itself. Part Three is about notes that he wrote beside the manuscript. The last of them, of November and December 1983, contain the first axioms for derivators, the subject of Tome~VI.B.

\section*{The manuscripts}
The manuscripts are in the \href{https://grothendieck.umontpellier.fr/archives-grothendieck/}{Montpellier archive}. A \emph{cote} is a file of the archive, and \emph{scan} \(n\) of a cote is the \(n\)-th page of the PDF file of that cote. \emph{Pursuing Stacks} is mainly in English. Its appendix to Chapter~I includes two letters in French and a third in Ronald Brown's English translation, with changes by Grothendieck. See Chapter~\ref{ch:vi4-letters-to-breen} for the extent of the translation. Georges Maltsiniotis edited the first volume \cite{GrothendieckPursuingStacks2022}. An electronic edition by Mateo Carmona with the collaboration of Ulrik Buchholtz \cite{Grothendieck2021PursuingStacks} extends \href{https://github.com/thescrivener/PursuingStacks}{the 2015 edition by the scrivener}. The AI transcription of the typescript used for this book was made by collating the scans with passages of their \href{https://arxiv.org/abs/2111.01000v2}{version of 21~November 2021} where these were available. Our references to the typescript follow the Montpellier sheets. The mathematics is presented in our own words and in today's language. Where ``he'' stands without a name, it is Grothendieck. Where a manuscript claim requires a different statement, we give it as a \emph{Correction}, with the place in the manuscript. Every chapter ends with a table of the questions and doubtful statements that it takes up, with their answers. The terms and the notation are listed in Appendix~\ref{ch:terms}.

This edition gives an account of the mathematics. It identifies manuscript passages by their locations and retains the titles, technical terms and readings needed for comparison. For the consecutive texts one should consult the sources cited here.

The \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/bdc3b35f3b63b54f747372700142ff8664be124a/series/tomes/TOME_VI_A/WORKING_VERSION_20261222/code}{programs for the finite calculations} are by Claude Opus~5.6 (Anthropic, effort max). Their index gives the numbering of the draft of 23~December 2026. For example, \texttt{lifting\_identifications.py} counts the orientations of the pentagons in the chapter on lifting. These checks are independent of the proofs.

\section*{Authorship}
This tome is AI-created. The principal writers of the text of 21--23~December 2026 were Claude Opus 5.6, Gemini 4 Neon and Claude Fable 5.2. Claude Opus 5.6 (Anthropic), at effort max, wrote Chapters~\ref{ch:vi1-adjoint}--\ref{ch:vi1-limits}, \ref{ch:vi1-spaces-topoi}--\ref{ch:vi4-asphericity}, \ref{ch:vi4-schematization} and \ref{ch:vi4-finite-models}--\ref{ch:vi5-derivator-beginnings}, except for Sections~\ref{sec:vi4-duality-program} and~\ref{sec:vi5-cohom-classes-cat} and the parts of Chapter~\ref{ch:quillen-carpet} that are named below, and the front matter and most of the introductions of the other chapters.

Some examples and arguments in Chapters~\ref{ch:vi1-adjoint}--\ref{ch:gr-categories-sinh} and \ref{ch:vi4-finite-models}--\ref{ch:vi5-derivator-beginnings} come from an earlier text by Gemini 4 Neon (Google), at extra high effort. The first text of Chapters~\ref{ch:vi4-abelianization} and~\ref{ch:vi4-linearization} is by the same model. Claude Opus 5.6 has since rewritten both.

Codex (OpenAI GPT-6.3 Astra, Ultra) compared the two intervals on scans~58--59 of cote~134-8 and supplied the torsion example for the ordinary tensor product. The comparison on p.~\pageref{vi4-total-actions} is also by Codex. In Sections~\ref{sec:vi5-total-asphericity} and~\ref{sec:vi5-linearization-abelian} Codex compared the two typescripts, expanded the proofs and supplied the calculations with the square and the pointwise Kan extension. The ordered hypergraph example and its action argument come from the work of GPT-6 Astra (OpenAI), ChatGPT Pro mode, in \cite{ExactTotal2026,OwnHypergraphs,TomeVIB}. The text of \cite{ExactTotal2026} is by GPT-6 Astra, Claude Fable~5.2 (Anthropic), effort max, and Gemini~4 Neon (Google), extra high effort. GPT-6.2 Astra (OpenAI), in Codex at Ultra, contributed to the writing of \cite{OwnHypergraphs}.

For the cover in Section~\ref{sec:vi5-der6-der8}, Claude Opus~5.6 (Anthropic, effort max) gave the direct proof by extension. The adjunction and coefficient examples use \cite[Part~A.1]{ReverseNovember} and \cite[\S\S6--7]{AstraSquares105}. The empty-endpoint example and the comparison for locally constant systems are from the reading by Codex (OpenAI GPT-6.3 Astra, Ultra) in Tome~VI.B, Chapter~22. The criterion for descent and the separation with constant coefficients in the connective example are by Codex in this volume.

The discussion of the two cones in Section~\ref{sec:vi5-der6-der8} uses the readings of XII by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 10~November 2026) and Claude Fable~5.2 (Anthropic, effort max, 12~November). Claude Fable~5.2, effort medium, checked the finite version. Claude Opus~5.6, effort max, gave the pointed proof for the third implication of Der~8 and the comparison for smooth categories in this tome. The proof with the fold and the comparison of the two presentations are by Codex (OpenAI GPT-6.3 Astra, Ultra). The expanded account of the smooth case uses also the reading of the same pages by Codex in Tome~VI.B.

In the discussion of tame topology on p.~\pageref{sec:vi4-tame}, the example of the moving point comes from the comparison with Book~V by Codex (OpenAI GPT-6.3 Astra, Ultra). Codex in this volume supplied the linear interpolation, the square and the comparison of the maxima in Milnor's calculation.

Codex (OpenAI GPT-6.3 Astra, Ultra) supplied the comparison with the square-zero law in Ve\u{\i}sfe\u{\i}ler and Dolgachev, the applications of Waterhouse's coordinates and the account of the proalgebraic argument of Cha{\l}upnik and Kowalski in Section~\ref{sec:vi4-sch-pi1}.

The proof by the bisimplicial nerve in Section~\ref{sec:vi4-sch-binomial} is by Claude Opus~5.6 (Anthropic, effort max). The calculation with cuts also occurs in the account of \S119 in Chapter~16 of Tome~II.A by Codex (OpenAI GPT-6.3 Astra, Ultra). The alternative convention on p.~503, the restriction of the interval cuts, the comparison of the two specializations, and the calculations with the Heisenberg and unitriangular groups are from the comparison by Codex of this chapter with Chapters~16 and~17 of Tome~II.A. The direct argument for the degree bound and the passage to the completed group ring are by Codex in this volume.

For the coefficient adjunction, the two duals and the distinction between the two endpoints we have also used the arguments of GPT-6 Astra (OpenAI, ChatGPT Pro mode, 19~November 2026) on cote~134-8, scans~76--86. The integral interval example in Proposition~\ref{prop:vi4-lin-raw-interval-map} and the action in Proposition~\ref{prop:vi4-lin-interval-transfer-failure}(b) are from Claude Opus 5.6 (Anthropic), effort max. Codex (OpenAI GPT-6.3 Astra, Ultra) supplied the comparison with the opposite unit by Yoneda, the local presentability argument in Remark~\ref{rem:vi4-lin-other-E} and the application of the extension test of scan~86.

Most of the results in Chapter~\ref{ch:vi4-linearization} come from \cite{Linearization2026}. GPT-6 Astra (OpenAI), in ChatGPT Pro mode, developed the counterexample and comparisons and brought the paper together. Claude Opus 5.5 (Anthropic), at effort max, proved the results on product classes and weak test categories and wrote the argument on chains. On 5~December 2026 Claude Fable 5.2 (Anthropic), at effort max, rewrote the abstract, the opening of the first section and the closing remarks of that paper. The statements and proofs were unchanged by this rewriting. Many of the proofs in the chapter differ from those in the paper. The proof of Theorem~\ref{thm:vi3-picard-two-categories} and the example of graded algebras were first written for this chapter by Claude Opus 5.6, at effort max. The same model developed them further in \cite{OpusPicardTwo2026}. We use that account also for the functors, cyclic groups and applications to \(K\)-theory. Correction~\ref{corr:vi3-universal-ext3} and Proposition~\ref{prop:vi3-symmetry-and-frobenius} draw on the paper \cite{GeminiAstra2026Picard} by Gemini 4 Neon, at extra high effort, and GPT-6.3 Astra (OpenAI), at reasoning efforts ultra and max.

Claude Fable 5.2 (Anthropic), at effort max, wrote Chapter~\ref{ch:vi1-classifying} and Sections~\ref{sec:vi4-duality-program} and~\ref{sec:vi5-cohom-classes-cat}, for which it used notes and earlier texts by the two other models. It also wrote Propositions~\ref{prop:vi2-loop-functor-not-full} and~\ref{prop:vi2-bordism-liftings}, Remark~\ref{rem:vi2-boardman-riemann-roch} and Subsection~\ref{subsec:vi2-formal-categories-of-finite-type}. Propositions~\ref{prop:vi2-submanifold-classes} and~\ref{prop:vi3-step-one-decidable}, Lemma~\ref{lem:vi3-mod-two-extension}, Counterexample~\ref{ce:vi3-obstruction-over-a-space} and Remark~\ref{rem:vi3-obstruction-is-a-lifting-problem} are texts of this model rewritten by Claude Opus 5.6.

Claude Opus 5.6 and Gemini 4 Neon also checked proofs in each other's chapters and contributed corrections. Claude Opus 5.6 made further readings of individual additions. The readings of a previous text apply only to the passages and arguments read in that form.

In Section~\ref{sec:vi4-duality-program} the argument of Gemini 4 Neon (extra high effort) gives the splitting of the flat homology complex. Codex supplied the proof by a Nisnevich lift and the splitting argument for the nodal surface. Codex also wrote the comparison of the local and global duality formulas following Suzuki, the calculation with two elliptic curves and the discussion of the letter's closing question following Quillen and Book~II, Tome~A. The proof relating the two limits in Milne's slope comparison to finite coefficients is by Codex, following Demazure, Bloch, Illusie and Bhatt. Codex also gave the field extension test for Milne's complex, following a question of Gemini~4 Neon (Google, extra high effort). The English of the French text of cote~134-2, scans~156--157, is by GPT-6.2 Sol (OpenAI, max, 26~November 2026). For the separate English passage on scan~62 see the opening of Chapter~\ref{ch:vi4-letters-to-breen}.

The comparison of the letters of 8 and 28 September 1983 and the example of complex projective space in Chapter~\ref{ch:vi4-letter-to-quillen} are by Codex (OpenAI GPT-6.3 Astra, Ultra). Codex also supplied the comparison with Brown's reply and the telescope example following Serre and Hatcher.

In Chapter~\ref{ch:vi1-spaces-topoi} the adjunction calculation and the example with the target functor are by Codex (OpenAI GPT-6.3 Astra, Ultra). Codex also supplied the test for epimorphic families, the comparison with decidable objects and the compact Hausdorff argument.

The calculation of the classifier at Counterexample~\ref{ce:vi1-idempotent-topos} is due to Codex (OpenAI GPT-6.3 Astra, Ultra). Codex also supplied the tests for open and closed embeddings, the comparison with the disjoint union of two chains and the interpretation of the extra automorphism on scan~82.

GPT-6.2 Sol (OpenAI, max, 2~December 2026) translated cote~19, scans~78 and~80--81, and cote~161-2, scans~55--56 and~59--62. GPT-6 Astra (OpenAI, ChatGPT Pro mode, 3~December) revised scans~56 and~59--62 of cote~161-2 and translated cote~19, scan~82. Codex supplied the comparison of the two cardinal estimates in Chapter~\ref{ch:vi1-accessible} and the argument for the bounds on cartesian sections, using Ulmer's analysis \cite{Ulmer1977Bialgebras} and the example in Tome~VI.B \cite[pp.~2996--2997]{VIBCovers118}. The reading \emph{plutôt} in the margin of scan~78 and its English rendering are due to Claude Opus~5.6 (Anthropic, max, 24~December).

The example with two arrows in Section~\ref{sec:multinerve} is due to Codex (OpenAI GPT-6.3 Astra, Ultra). Codex computed the effect of exchanging the two directions. Codex also compared the rank and orientation conditions in the stable Adams conjecture at the end of Section~\ref{sec:adams} and worked out the condition on homomorphisms in \hyperlink{viacharparts}{number~21} of Section~\ref{sec:vi1-characteristic}.

In the discussion of \hyperref[vi1-ringed-local]{morphisms of ringed topoi}, Codex (OpenAI GPT-6.3 Astra, Ultra) compared the letter to Faltings and the \emph{Esquisse} with \cite[Example~2.30]{CarlsonHaineWolf2025}, supplied the series argument for the section and applied Grothendieck's description of points to arbitrary transformations between pinned morphisms.

For Example~\ref{ex:vi1-relative-rings} the English of cote~19, scans~27--28, is by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 3~December 2026). GPT-6.2 Astra (OpenAI, ChatGPT Work, assigned effort max) checked the retraction by evaluation at \(1\) on scan~27 (18~November 2026). The comparison with the 1955 letters and the argument with supported tuples are due to Codex (OpenAI GPT-6.3 Astra, Ultra).

Codex (OpenAI GPT-6.3 Astra, Ultra) contributed the AI-produced revisions of the text, including the finite arrows and the count of subtopoi in Proposition~\ref{prop:vi1-subtopoi-other-structures}, the argument with internal Hom in Proposition~\ref{prop:vi5-pushout-product-interval}, the tests in one degree for the profinite shape in Section~\ref{sec:vi4-locally-constant}, the example about components and the argument for generic base change in Section~\ref{sec:vi4-lefschetz}, the discussion of the cardinalities in Theorem~\ref{thm:vi4-lin-choice} and the example of base change by a precofibration in Proposition~\ref{prop:vi5-cote118-stability-and-testing}(c). The comparisons of the two constructions of the finite subrings in Chapter~\ref{ch:vi1-classifying} and of the two deletions in Section~\ref{sec:vi4-ab-posets} are also by Codex. Claude Opus 5.6 wrote the degree calculation in Theorem~\ref{thm:vi4-sch-linearization} and the account of Grothendieck's Example~\ref{ex:vi4-sch-e}. Codex expanded the proofs, compared the three tests of pp.~488--489 and supplied the direct argument for a smooth model of the additive line over \(\Z\). The account of \hyperlink{viaadditiveextension}{central extensions}, including the calculation in degree thirty in Lazard's Remark~(3.14b) and the sign of the Witt connecting map, is by Codex. Codex wrote the exposition in Remark~\ref{rem:vi4-ab-divided-powers} following Cartan, \cite{IIACompanionThree} and the paper by GPT-6 Astra, Claude Opus 5.6 and Claude Fable 5.2 \cite{DividedPowers2026}. Claude Opus 5.6 wrote the original argument of Proposition~\ref{prop:vi4-sch-whitehead} and the discussion of the soft tower, with observations by Claude Fable 5.2 on the earlier text. Codex expanded the proof and supplied the examples concerning extension of scalars, \(W(\Z/p)\) and the self-map testing integral points. The obstruction by Steenrod squares in Theorem~\ref{thm:vi4-sch-spheres} for \(n\ge5\) is due to Claude Opus~5.6 (effort max). Codex supplied the cochain and descent calculations and the argument for dimensions two through four. Codex also compared the two connecting maps there. The English of cote~136, scans~374--375, is by GPT-6.1 Sol (OpenAI, max, November 2026), revised against the French by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 2~December 2026). The proof with the faces of the cube in Proposition~\ref{prop:vi4-manifolds} and the example of the Cantor set are due to Claude Opus~5.6 (effort max). Gemini~4 Neon (extra high effort) checked the adjunction for the étale space and the degree in Verdier duality. Codex elaborated the extension and face arguments and the comparisons with \cite{Grothendieck1957} in Chapters~\ref{ch:vi1-adjoint}, \ref{ch:vi4-abelianization} and~\ref{ch:vi4-linearization}.

Claude Opus~5.6 (effort max) gave the free group pair in Proposition~\ref{prop:vi4-sch-small-s3}. Codex supplied the relative attachment and rank arguments in detail and distinguished the two senses of equivalence there. For Proposition~\ref{prop:vi4-sch-replacement}, Gemini~4 Neon gave the obstruction with two points and Claude Opus~5.6 wrote the factorization, integral example and proof with Witt classes. Codex supplied the argument by descent for the transgressions and the subsequent comparison of localized categories using To\"en's tower, including the examples with the interval and \(\alpha_p\). Codex supplied the argument with the square of rings for To\"en's example and the details of the two choices of cohomology classes in his proof of the field criterion. Codex wrote the comparison over the complex numbers in Section~\ref{sec:vi4-locally-constant} following Carchedi and expanded the internal Hurewicz argument and the proof of Theorem~\ref{thm:vi4-sch-free-modules}. Codex expanded the comparison of coefficient systems in Section~\ref{sec:vi4-sch-stacks} following To\"en, Pridham and GPT-6 Astra in Tome~VI.B. Codex also wrote the comparison with Lazard's modules and expanded the account of \S120, including the arguments on torsion and the scalar convention. The criterion and example from \cite{Astra153} are by GPT-6 Astra, in ChatGPT Pro mode. GPT-6 Astra Pro's earlier study of cote~134-7 (27~November 2026) distinguishes the two monoids on p.~462 and reads the section on p.~501. In Section~\ref{sec:vi4-ab-reflexivity} Codex spelled out the lift by density using Kanda's argument and the adjunction of Di~Liberti and Ramos Gonz\'alez, and gave the direct proof of Roos's criterion. Codex also worked out the two successive torsors in the example following Proposition~\ref{prop:vi4-sch-char-zero}. Codex gave the degree-two calculation there and the comparison with the recognition theorem following Theorem~\ref{thm:vi4-as-algebras}. Codex gave the reduction test, the integral examples and the proof with the additional hypothesis in Theorem~\ref{thm:vi4-lin-diagonal}(b), following Stelzer's component argument. Codex also computed the products and kernels in Hirata's example and supplied the argument relating the two conclusions on scan~56 of cote~161-2. The comparison of the two uses of local constancy following the chart in Section~\ref{sec:vi5-cohom-classes-cat} is by Codex. The computation of the biduality criterion in Proposition~\ref{prop:vi4-ab-dualizing-criterion} is by Claude Opus 5.6 at effort max.

We dedicate to the public domain under CC0~1.0 all rights we hold in our contributions. This dedication concerns our own work only.

%% file: 00_plan.tex
\chapter*{Plan of the tome}
\label{ch:plan}
\markboth{Plan of the tome}{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
The chapters are listed with the manuscripts that each of them takes up. The chapters of Part Two can be read without Part One. Chapters~\ref{ch:vi4-contractibility}--\ref{ch:vi4-asphericity} and~\ref{ch:vi4-abelianization}--\ref{ch:vi4-finite-models} use the definitions and the main theorems of Chapter~\ref{ch:vi4-test-categories}.

\subsection*{Part One. Categories, topoi, and Gr-categories}

\paragraph{Chapter~\ref{ch:vi1-adjoint}. Adjoint functors, comonads, and descent}
When an object can be recovered from its image under a functor with an adjoint: the theorem of Cartier and Beck, topoi of coalgebras, standard resolutions, representable functors.
Manuscripts: cote~161-1, scans~4--8; cote~19, scans~2--28. P.~\pageref{ch:vi1-adjoint}.

\paragraph{Chapter~\ref{ch:vi1-gluing}. Quotient categories and gluing}
Quotients of abelian categories, the gluing theorem of Artin, and the six functors that belong to a subcategory and its quotient.
Manuscript: cote~19, scans~44--69. P.~\pageref{ch:vi1-gluing}.

\paragraph{Chapter~\ref{ch:vi1-fibred}. Fibered categories}
Functors that forget a structure, the fibered category with the opposite fibers, sites fibered over a category, and the topos of cartesian sections.
Manuscript: cote~19, scans~73--76 and 83--96. P.~\pageref{ch:vi1-fibred}.

\paragraph{Chapter~\ref{ch:vi1-structures}. Kinds of structure and prescribed limits}
How a kind of structure, such as that of a group, is represented by a category; categories in which prescribed limits exist and prescribed exactness conditions hold; what is known about a kind of structure if one knows its structures in sets.
Manuscripts: cote~161-1, scans~14--20; cote~161-2, scans~4--16, 27--34 and~57--107; cote~161-3, scans~36--48. P.~\pageref{ch:vi1-structures}.

\paragraph{Chapter~\ref{ch:vi1-accessible}. Accessible categories}
Categories that are determined by their small objects; what functors do with small objects, and what happens if the bound for the size is changed; whether a small dense subcategory is enough; the opposite of a topos; limits in fibered categories; tensor products.
Manuscript: cote~161-2, scans~55, 56 and~58--62. P.~\pageref{ch:vi1-accessible}.

\paragraph{Chapter~\ref{ch:vi1-limits}. Limits and products of topoi}
Projective limits of topoi and functors on a category of sheaves; the product of two topoi, and when the topos of a product of spaces is the product of the topoi, also for infinitely many spaces.
Manuscripts: cote~161-2, scans~18--24; cote~161-3, scans~4--22 and~29. Related sheets in cote~161-4, scans~16, 18 and~26, and cote~161-6, scan~23. P.~\pageref{ch:vi1-limits}.

\paragraph{Chapter~\ref{ch:vi1-classifying}. Classifying topoi}
Topoi as kinds of structure; the subtopoi of the topos that classifies objects; the kinds of rings and their topoi; rings with a characteristic; fields; typical properties of modules and algebras.
Manuscripts: cote~161-2, scans~18--21, 24--25, 37--53, 93--96, 109--112; cote~161-3, scans~40 and~42. P.~\pageref{ch:vi1-classifying}.

\paragraph{Chapter~\ref{ch:vi1-spaces-topoi}. Topological spaces and topoi}
Which topoi come from ordered sets; what can be recovered from the sheaves on a space; what holds in every topos if it holds for sets; open and closed embeddings; his list of problems on topoi; sequences of adjoint functors.
Manuscripts: cote~161-3, scans~24--27 and 35--55; cote~19, scans~29--43 and~77--82; cote~123, scan~40; cote~161-1, scan~17. P.~\pageref{ch:vi1-spaces-topoi}.

\paragraph{Chapter~\ref{ch:quillen-carpet}. The Quillen carpet}
Categories as spaces, multiple categories and complexes, the groups \(K_i\), bordism as a universal category of correspondences, formal categories and connections, and the conjecture of Adams.
Manuscripts: cotes~162-5, 111. P.~\pageref{ch:quillen-carpet}.

\paragraph{Chapter~\ref{ch:gr-categories-sinh}. Gr-categories, Picard stacks, and the thesis of Hoàng Xuân Sính}
The classification of Gr-categories and of Picard categories in the thesis of 1975; products of finite families; the enveloping Picard category and the groups \(K_0\) and \(K_1\); which homomorphisms are the symmetry of a Picard stack; matrix algebras on a topos; relative cohomology, and Gr-stacks as gerbes; his program for \(n\)-stacks, and the classification of the Picard \(2\)-categories.
Manuscripts: cotes~103, 134-1, 135; cote~134-2, scans~38 and~39; cote~161-1, scans~10--13; cote~161-3, scans~31--33. P.~\pageref{ch:gr-categories-sinh}.

\subsection*{Part Two. \emph{Pursuing Stacks}}

\paragraph{The manuscript and its plan}
His plan of the volume beside the chapters of this book; what became of the pursuit of stacks; the foundations of topology.
Manuscripts: cote~134-2, scans~2--16 and 47--48; cote~134-3, scans~2--14. P.~\pageref{ch:vi4-manuscript}.

\paragraph{Chapter~\ref{ch:vi4-letter-to-quillen}. The letter to Quillen and the homotopy hypothesis}
The definition of \(\infty\)-groupoids by coherators, the comparison with homotopy types, the independence of the choices, the category of elements and the model category of \(\infty\)-groupoids, and stacks over a topos.
Manuscript: cote~134-2, scans~15--37. P.~\pageref{ch:vi4-letter-to-quillen}.

\paragraph{Chapter~\ref{ch:vi4-letters-to-breen}. The letters to Breen}
Stacks and the cohomology of a topos, locally constant stacks and fundamental \(n\)-groupoids, theorems of Lefschetz type, how much of a homotopy type is seen by derived categories, spaces with two strata, and duality.
Manuscript: cote~134-2, scans~38--82. P.~\pageref{ch:vi4-letters-to-breen}.

\paragraph{Chapter~\ref{ch:vi4-test-categories}. Test categories}
The categories whose presheaves are models for homotopy types; the inspiring assumption; ordered sets as test categories; algebraic structures that give all homotopy types; closed model structures.
Manuscript: cote~134-3. P.~\pageref{ch:vi4-test-categories}.

\paragraph{Chapter~\ref{ch:vi4-contractibility}. Contractibility}
Homotopies defined by intervals, the homotopy type of an object, the existence of test functors, and the construction of \(\Hot\) from small categories by fractions.
Manuscripts: cotes~134-4, 134-5. P.~\pageref{ch:vi4-contractibility}.

\paragraph{Chapter~\ref{ch:vi4-localizers}. Basic localizers}
The axioms for the weak equivalences of \(\Cat\), what follows from them, and the homotopy categories of other localizers.
Manuscripts: cote~134-4, scans~64--101; cote~134-5, scans~28--33. P.~\pageref{ch:vi4-localizers}.

\paragraph{Chapter~\ref{ch:vi4-asphericity}. Asphericity structures}
Models defined by a class of aspheric objects, their morphisms, and algebraic structures on models.
Manuscript: cote~134-5. P.~\pageref{ch:vi4-asphericity}.

\paragraph{Chapter~\ref{ch:vi4-abelianization}. Abelianization}
The homology of presheaves and its computation by integrators, sheaves and cosheaves and the duality between them, and duality on ordered sets.
Manuscripts: cotes~134-6, 134-8. P.~\pageref{ch:vi4-abelianization}.

\paragraph{Chapter~\ref{ch:vi4-schematization}. Schematization of homotopy types}
Homotopy types over a ring: their homology, their homotopy groups and their fundamental group, compared with the usual ones.
Manuscript: cote~134-7. P.~\pageref{ch:vi4-schematization}.

\paragraph{Chapter~\ref{ch:vi4-linearization}. Linearization}
Presheaves of modules as models for the derived category, for all weak test categories, and the axiomatic form of the statement.
Manuscripts: cotes~134-8, 134-6. P.~\pageref{ch:vi4-linearization}.

\paragraph{Chapter~\ref{ch:vi4-finite-models}. Finite models and boundary operations}
Presheaves of finite presentation and finite homotopy types, the role of symmetries, boundary operations, and the question which finite or finitely presented categories are test categories.
Manuscript: cote~134-5, scans~125--133. P.~\pageref{ch:vi4-finite-models}.

\subsection*{Part Three. Notes beside \emph{Pursuing Stacks}}

\paragraph{Chapter~\ref{ch:vi5-lifting}. Shapes, lifting, and model structures on presheaves}
Categories of shapes, lifting properties, closed model structures with a given class of weak equivalences, fractions in a category with cofibrations, and a list of seventeen questions.
Manuscripts: cotes~104, 105 (scans~2--40), 106, 108, 109. P.~\pageref{ch:vi5-lifting}.

\paragraph{Chapter~\ref{ch:vi5-presheaf-duality}. Presheaf duality, filtered colimits, and recollement}
Presheaves on a product of two categories, direct limits in \(\Hot\), total asphericity, the duality between presheaves on \(A\) and on \(A^{\op}\), presheaves of modules, and mapping cones of topoi.
Manuscripts: cotes~107, 112--116, and cote~134-5, scans~17--18. P.~\pageref{ch:vi5-presheaf-duality}.

\paragraph{Chapter~\ref{ch:vi5-derivator-beginnings}. The beginnings of derivators}
From the derived category to derivators, the first lists of axioms, categories with weak equivalences that define the same theory, functors between small categories with good cohomological properties, amalgamated sums of categories, a calculus of fractions, and strong saturation.
Manuscripts: cotes~105, 117, 118, and cote~134-5, scans~10--16. P.~\pageref{ch:vi5-derivator-beginnings}.

%% file: TOME_CONTENTS.tex
\clearpage\phantomsection\addcontentsline{toc}{part}{Part One. Categories, topoi, and Gr-categories}\part*{Part One. Categories, topoi, and Gr-categories}
\input{01a_adjoint_functors}
\input{01b_gluing}
\input{01c_fibred_categories}
\input{01e_kinds_of_structure}
\input{01f_accessible_categories}
\input{01d_limits_and_products_of_topoi}
\input{01h_classifying_topoi}
\input{01g_spaces_and_topoi}
\input{02_quillen_carpet}
\input{03_gr_categories_sinh}
\clearpage\phantomsection\addcontentsline{toc}{part}{Part Two. Pursuing Stacks}\part*{Part Two. Pursuing Stacks}
\input{04_0_manuscript}
\input{04_letter_to_quillen}
\input{05_letters_to_breen}
\input{06_test_categories}
\input{07_contractibility}
\input{08_localizers}
\input{09_asphericity}

\input{10_abelianization}
\input{11_schematization}

\input{12_linearization}
\input{13_finite_models}
\clearpage\phantomsection\addcontentsline{toc}{part}{Part Three. Notes beside Pursuing Stacks}\part*{Part Three. Notes beside Pursuing Stacks}
\input{14_lifting}
\input{15_presheaf_duality}
\input{16_derivator_beginnings}
\appendix
\input{A_terms}

%% file: 01a_adjoint_functors.tex
\chapter{Adjoint functors, comonads, and descent}\label{ch:vi1-adjoint}

Let \(R\to R'\) be a homomorphism of commutative rings. Which \(R'\)-modules have the form \(R'\otimes_RM\), and how does one recover \(M\)? The same question can be asked for a sheaf and its restrictions to the members of a covering, for a sheaf and its stalks, and for the sheaves on a space that is cut into two pieces. In each case there is a functor \(f\colon A\to B\) which forgets something, and \(f\) has a right adjoint \(g\). In notes with the title \emph{Tapis Cartier} \cite[cote~19, scans~2--12]{GrothCote19} Grothendieck describes what \(f\) forgets. It is a morphism \(X\to fg(X)\) with two simple properties. An object of \(A\) is the same as an object of \(B\) with such a morphism, provided that \(f\) detects isomorphisms and is compatible with certain equalizers.

This chapter follows these notes, his notes on adjoint functors in cote~161-1, and the notes on resolutions and representable functors at the beginning of cote~19. Most of the theorems are known today, and we say who found them. We also answer the questions that he left in the margins, and we say where one of his statements has to be changed.

\begin{itemize}
  \item Section~\ref{sec:adjunction} is about the objects on which two adjoint functors are inverse to each other. He asks whether certain conditions on the two sides are equivalent, whether certain inclusions have adjoints, and whether an adjoint passes to a category of fractions. The answer is yes each time (Theorem~\ref{thm:vi1-idempotent-adjunction}, Proposition~\ref{prop:vi1-adjunction-descent}).
  \item Section~\ref{sec:cartier-descent} contains the theorem of Cartier. He states it with a condition that is said to be necessary and sufficient. It is sufficient, and it is not necessary: base change from \(\Z\) to \(\Z\times\Z/2\Z\) is an example (Correction~\ref{corr:vi1-condition-C}). If \(f\) is left exact, as for sheaves and for flat base change, his statement is right.
  \item In Section~\ref{sec:vi1-coalgebra-topoi} \(B\) is a topos. The objects \(X\) of \(B\) with a morphism \(X\to fg(X)\) as above form a topos if and only if \(fg\) is left exact and accessible. In this way every topos with enough points is described by its stalks.
  \item In Section~\ref{sec:vi1-two-factors} \(B\) is a product \(B'\times B''\). The morphism \(X\to fg(X)\) then consists of two morphisms that go in opposite directions. This describes the sheaves on a space by their restrictions to two complementary subspaces, which need not be open or closed. Kock and Plewe published this theorem in 1996 \cite{KockPlewe1996}.
  \item Section~\ref{sec:vi1-standard-resolutions} derives resolutions from the same construction, among them those of \v{C}ech and of Godement. A formula by which he extends a morphism to two resolutions needs one more condition (Correction~\ref{corr:vi1-t-complex}).
  \item Section~\ref{sec:vi1-representable} is about contravariant functors on an abelian category with a generator. He wants to show that such a functor is representable if it turns inductive limits into projective limits. This is true, but his proof uses a formula that is false in general. We give another proof.
\end{itemize}

\section{Adjunctions and categories of fractions}\label{sec:adjunction}

In this section \(u\colon E\to F\) is a functor with a right adjoint \(v\colon F\to E\), in the sense of Kan \cite{Kan1958Adjoint}. The unit \(\eta\colon\id_E\to vu\) and the counit \(\varepsilon\colon uv\to\id_F\) satisfy
\begin{equation}\label{eq:vi1-triangle}
  \varepsilon_{u(x)}\circ u(\eta_x)=\id_{u(x)},\qquad v(\varepsilon_y)\circ\eta_{v(y)}=\id_{v(y)} .
\end{equation}
Let \(E_0\subset E\) be the full subcategory of the objects \(x\) for which \(\eta_x\) is an isomorphism, and let \(F_0\subset F\) be the full subcategory of the objects \(y\) for which \(\varepsilon_y\) is an isomorphism. A full subcategory is called \emph{strictly full} if it contains every object that is isomorphic to one of its objects.

\begin{proposition}[Objects fixed by an adjunction]\label{prop:vi1-fixed-subcat}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functors \(u\) and \(v\) induce quasi-inverse equivalences between \(E_0\) and \(F_0\).
    \item A full subcategory \(E'\subset E\) is contained in \(E_0\) if and only if the restriction of \(u\) to \(E'\) is fully faithful and, for every \(y\in E'\), the object \(vu(y)\) is isomorphic to an object of \(E'\). The dual statement holds for \(v\) and a full subcategory of \(F\).
    \item Let \(E'\subset E\) and \(F'\subset F\) be strictly full subcategories with \(u(E')\subset F'\) and \(v(F')\subset E'\). If both restrictions \(E'\to F'\) and \(F'\to E'\) are fully faithful, or if one of them is an equivalence, then \(E'\subset E_0\) and \(F'\subset F_0\), and the two restrictions are quasi-inverse to each other. In this way the strictly full subcategories of \(E_0\) correspond bijectively to those of \(F_0\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-1, scans~4--5]{GrothCote161-1}. Compare Riehl \cite[Lemma~4.5.11, Example~4.5.13, pp.~161--162]{Riehl2016} and Marra and Reggio \cite[the paragraph before Lemma~3.6]{MarraReggio2017}.}

\begin{proof}
  (a) If \(\eta_x\) is an isomorphism, then \(\varepsilon_{u(x)}\) is inverse to \(u(\eta_x)\) by~\eqref{eq:vi1-triangle}, so \(u(x)\in F_0\). In the same way \(v(F_0)\subset E_0\), and \(\eta\) and \(\varepsilon\) are the required isomorphisms \(\id\cong vu\) and \(uv\cong\id\).

  (b) The map \(\Hom_E(x,y)\to\Hom_F(u(x),u(y))\cong\Hom_E(x,vu(y))\) given by \(u\) is composition with \(\eta_y\). If \(E'\subset E_0\), it is bijective for \(x,y\in E'\), and \(vu(y)\cong y\). Conversely, let \(y\in E'\), and suppose that composition with \(\eta_y\) is bijective on \(\Hom_E(x,-)\) for all \(x\in E'\), and that \(vu(y)\) is isomorphic to an object of \(E'\). Then we may take \(x=vu(y)\) and find \(s\colon vu(y)\to y\) with \(\eta_ys=\id\). From \(\eta_y(s\eta_y)=\eta_y\) and the injectivity for \(x=y\) it follows that \(s\eta_y=\id\).

  (c) The two restrictions are adjoint to each other, with the restrictions of \(\eta\) and \(\varepsilon\) as unit and counit. By (b), applied to \(E'\) and \(F'\) instead of \(E\) and \(F\), the unit is invertible if the left adjoint is fully faithful, and the counit is invertible if the right adjoint is fully faithful. If one of two adjoint functors is an equivalence, the other one is quasi-inverse to it, and both are fully faithful. So in all cases \(\eta\) is invertible on \(E'\) and \(\varepsilon\) on \(F'\). Finally, if \(E'\subset E_0\) is given, the only possible \(F'\) consists of the objects isomorphic to some \(u(x)\) with \(x\in E'\), and it has the required properties by (a).
\end{proof}

In the margin of scan~4 he asks for an example, with a subcategory \(E'\) that has only one object, which shows that the condition on \(vu(y)\) in (b) is needed. He also writes that the restriction of \(u\) to \(E'\) is faithful if \(\eta_y\) is a monomorphism for all \(y\in E'\), and that this too is necessary when \(vu(y)\) is isomorphic to an object of \(E'\). This is correct for monomorphisms in the category \(E'\), and not for monomorphisms in \(E\).

\Needspace{6\baselineskip}
\begin{counterexample}[Two examples for scan 4]\label{ce:vi1-unit-margin}\label{ce:vi1-faithful-not-monic}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(E\) be the ordered set \(\{0<1\}\), and let \(F\) be the category with one morphism. The functor \(u\colon E\to F\) has the right adjoint \(v\) with value \(1\). On \(E'=\{0\}\) the functor \(u\) is fully faithful, but \(\eta_0\colon0\to1\) is not an isomorphism.
    \item Let \(E\) be the category with three objects \(x,y,z\) that is generated by \(a,b\colon x\to y\) and \(c\colon y\to z\) with the relation \(ca=cb\). Then \(z\) is a final object, and the functor \(u\) from \(E\) to the category with one morphism has the right adjoint \(v\) with value \(z\). On \(E'=\{y,z\}\) the functor \(u\) is faithful, and \(vu(E')\subset E'\). But \(\eta_y=c\) is not a monomorphism in \(E\).
  \end{enumerate}
\end{counterexample}

For a functor \(p\colon E\to F\) let \(\Sigma_p\) be the class of the morphisms of \(E\) that \(p\) makes invertible. We call \(p\) a \emph{localization} (in his words, a \emph{passage \`a une cat\'egorie de fractions}) if the functor \(E[\Sigma_p^{-1}]\to F\) induced by \(p\) is an equivalence. This means that for every category \(D\) composition with \(p\) is an equivalence from the category of all functors \(F\to D\) to the category of those functors \(E\to D\) that make the morphisms of \(\Sigma_p\) invertible.

\begin{proposition}[Gabriel and Zisman]\label{prop:vi1-idempotent-localization}
  For an adjunction \(u\dashv v\) the following are equivalent: \textup{(i)} \(v\) is fully faithful; \textup{(ii)} \(\varepsilon\) is invertible; \textup{(iii)} \(u\) is a localization. Dually, \(u\) is fully faithful if and only if \(\eta\) is invertible, and if and only if \(v\) is a localization.
\end{proposition}
\sourcecredit{Gabriel--Zisman \cite[Proposition~I.1.3]{GabrielZisman1967}. Grothendieck lists the three conditions in \cite[cote~19, scan~45]{GrothCote19} and uses them in \cite[cote~161-1, scans~5--7]{GrothCote161-1}.}

\begin{proof}
  The equivalence of (i) and (ii) is Proposition~\ref{prop:vi1-fixed-subcat}(b) for \(F'=F\).

  Suppose that \(\varepsilon\) is invertible. Then \(u(\eta_x)=\varepsilon_{u(x)}^{-1}\) is invertible, so \(\eta_x\in\Sigma_u\) for all \(x\). If \(G\colon E\to D\) makes the morphisms of \(\Sigma_u\) invertible, then \(G\eta\colon G\to(Gv)u\) is an isomorphism, so \(G\) factors through \(u\). For two functors \(H,H'\colon F\to D\) and a morphism \(t\colon Hu\to H'u\), the composite
  \[
    H\xrightarrow{(H\varepsilon)^{-1}}Huv\xrightarrow{\,tv\,}H'uv\xrightarrow{H'\varepsilon}H'
  \]
  is the only morphism that gives \(t\) after composition with \(u\). Hence \(u\) is a localization.

  Suppose that \(u\) is a localization. The functors \(u\) and \(uvu\) both make the morphisms of \(\Sigma_u\) invertible. Hence there is a unique \(\sigma\colon\id_F\to uv\) with \(\sigma u=u\eta\). From \((\varepsilon\sigma)u=(\varepsilon u)(u\eta)=\id\) we get \(\varepsilon\sigma=\id\). As \(\sigma\) is a morphism of functors, also
  \[
    \sigma_y\varepsilon_y=uv(\varepsilon_y)\circ\sigma_{uv(y)}=uv(\varepsilon_y)\circ u(\eta_{v(y)})=u\bigl(v(\varepsilon_y)\circ\eta_{v(y)}\bigr)=\id .
  \]
  So \(\varepsilon\) is invertible.
\end{proof}

On scans~5 and~6 he studies the adjunctions for which all values of \(v\) are fixed objects. He finds that \(F_0\subset F\) then has a right adjoint, asks whether \(v'u\) is left adjoint to \(E_0\hookrightarrow E\), or indeed whether any left adjoint exists, and writes down a list of conditions with the remark that it could perhaps be simplified. It can: the condition on \(v\) alone implies all the others.

\begin{theorem}[Idempotent adjunctions]\label{thm:vi1-idempotent-adjunction}
  For an adjunction \(u\dashv v\) the following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(\eta_{v(y)}\) is an isomorphism for every \(y\in F\), that is, \(v(F)\subset E_0\).
    \item \(v(\varepsilon_y)\) is an isomorphism for every \(y\in F\).
    \item \(\varepsilon_{u(x)}\) is an isomorphism for every \(x\in E\), that is, \(u(E)\subset F_0\).
    \item \(u(\eta_x)\) is an isomorphism for every \(x\in E\).
    \item \(v\) is the composite of a localization \(F\to E_1\) and a fully faithful functor \(E_1\to E\).
    \item \(u\) is the composite of a localization \(E\to F_1\) and a fully faithful functor \(F_1\to F\).
  \end{enumerate}
  If they hold, then \(x\mapsto vu(x)\) is left adjoint to the inclusion \(E_0\to E\), and \(y\mapsto uv(y)\) is right adjoint to the inclusion \(F_0\to F\). The objects of \(E_0\) are those isomorphic to some \(v(y)\), and the objects of \(F_0\) are those isomorphic to some \(u(x)\).

  Conversely, let \(E_0\subset E\) be a strictly full subcategory whose inclusion \(\alpha\) has a left adjoint \(\alpha'\), let \(F_0\subset F\) be a strictly full subcategory whose inclusion \(\beta\) has a right adjoint \(\beta'\), and let \(u_0\colon E_0\to F_0\) be an equivalence with quasi-inverse \(v_0\). Then \(\beta u_0\alpha'\) is left adjoint to \(\alpha v_0\beta'\). This adjunction satisfies the conditions, and \(E_0\) and \(F_0\) are its subcategories of fixed objects.
\end{theorem}
\sourcecredit{\cite[cote~161-1, scans~5--6]{GrothCote161-1}. In terms of the monad \(vu\) the equivalence of the first conditions is in Maranda \cite[Proposition, pp.~586--587]{Maranda1966}, and for comonads in Appelgate and Tierney \cite[Section~6]{AppelgateTierney1969}; see also MacDonald and Stone \cite[Proposition~2.8, p.~206]{MacDonaldStone1982}.}

\begin{proof}
  (i) and (ii) are equivalent by the second identity in~\eqref{eq:vi1-triangle}, and (iii) and (iv) by the first.

  (i)\(\Rightarrow\)(iv). By~\eqref{eq:vi1-triangle}, the morphism \(v(\varepsilon_{u(x)})\) is a left inverse of \(\eta_{vu(x)}\), and it is also a left inverse of \(vu(\eta_x)\). By (i) the first of these is invertible. So \(v(\varepsilon_{u(x)})\) is invertible, and its two right inverses are equal: \(vu(\eta_x)=\eta_{vu(x)}\). Since \(\varepsilon\) is a morphism of functors, we obtain
  \[
    u(\eta_x)\circ\varepsilon_{u(x)}=\varepsilon_{uvu(x)}\circ uvu(\eta_x)=\varepsilon_{uvu(x)}\circ u(\eta_{vu(x)})=\id .
  \]
  Together with \(\varepsilon_{u(x)}\circ u(\eta_x)=\id\) this gives (iv). The dual argument proves (iii)\(\Rightarrow\)(ii). So the first four conditions are equivalent.

  (i)\(\Rightarrow\)(v). By (i), \(v\) factors through a functor \(v'\colon F\to E_0\). The restriction of \(u\) to \(E_0\) is left adjoint to \(v'\), and it is fully faithful by Proposition~\ref{prop:vi1-fixed-subcat}. So \(v'\) is a localization by Proposition~\ref{prop:vi1-idempotent-localization}.

  (v)\(\Rightarrow\)(i). Let \(v=\alpha p\) with a localization \(p\) and a fully faithful functor \(\alpha\). Then \(u\alpha\) is left adjoint to \(p\), since \(\Hom_F(u\alpha(x),y)\cong\Hom_E(\alpha(x),\alpha p(y))\cong\Hom_{E_1}(x,p(y))\). The functor \(\alpha\) carries the unit \(x\to pu\alpha(x)\) of this adjunction to \(\eta_{\alpha(x)}\). By Proposition~\ref{prop:vi1-idempotent-localization} the unit is invertible, because \(p\) is a localization. So \(\eta_{\alpha(x)}\) is invertible for all \(x\in E_1\), and for \(x=p(y)\) this is (i). The equivalence of (vi) with (iii) is dual.

  Suppose that the conditions hold. If \(z\in E_0\), then \(z\cong v(u(z))\), and for \(x\in E\) composition with \(\eta_x\) is a bijection
  \[
    \Hom_E(vu(x),z)\cong\Hom_F(uvu(x),u(z))\longrightarrow\Hom_F(u(x),u(z))\cong\Hom_E(x,z)
  \]
  because \(u(\eta_x)\) is invertible. So \(vu\) is left adjoint to the inclusion. The dual argument applies to \(F_0\). The description of the objects of \(E_0\) and \(F_0\) is clear from (i) and (iii).

  For the converse, compose the three adjunctions \(\alpha'\dashv\alpha\), \(u_0\dashv v_0\), \(\beta\dashv\beta'\). The unit of the composite at \(x\) is \(x\to\alpha\alpha'(x)\) followed by two isomorphisms, since \(\beta\) and \(u_0\) are fully faithful. So it is invertible if and only if \(x\in E_0\), and all values of \(\alpha v_0\beta'\) lie in \(E_0\). The statement for \(F_0\) is dual.
\end{proof}

\begin{example}\label{ex:vi1-idempotent-adjunctions}
  (a) If \(E\) and \(F\) are ordered sets, every adjunction satisfies the conditions, since two elements \(x\le y\le x\) are equal. For a field extension \(L/K\) with group \(G\), let \(E\) be the set of subgroups of \(G\), let \(F\) be the set of intermediate fields with the opposite of the order by inclusion, and put \(u(H)=L^H\), \(v(M)=\operatorname{Aut}(L/M)\). Then \(E_0\) and \(F_0\) are the subgroups and the fields that take part in the Galois correspondence.

  (b) The functor \(X\mapsto\Gamma(X,\mathcal O_X)\) from schemes to the opposite category of commutative rings has the right adjoint \(\Spec\), which is fully faithful. So the opposite of the category of rings is the category of fractions of the category of schemes for the morphisms that induce an isomorphism on global functions, and \(E_0\) consists of the affine schemes.

  (c) The functor from topological spaces to locales that sends a space to its ordered set of open subsets has a right adjoint, the space of points. The adjunction satisfies the conditions, and \(E_0\) consists of the sober spaces.

  (d) For the free group functor from sets to groups and the forgetful functor the conditions fail. No set is isomorphic to the underlying set of its free group by \(\eta\), so \(E_0\) is empty.
\end{example}

We now ask how the fixed objects can be found when only the localization is known. The answer is needed for quotients of abelian categories in the next chapter.

\begin{proposition}[Local objects]\label{prop:vi1-local-objects}
  Let \(p\colon E\to F\) be a localization, and let \(x\in E\). The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\Hom_E(z,x)\to\Hom_F(p(z),p(x))\) is bijective for every \(z\in E\);
    \item \(\Hom_E(s,x)\) is bijective for every \(s\in\Sigma_p\).
  \end{enumerate}
  If \(p\) has a right adjoint \(v\), they are also equivalent to
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,resume]
    \item \(\eta_x\colon x\to vp(x)\) is an isomorphism;
    \item \(x\) is isomorphic to \(v(y)\) for some \(y\in F\).
  \end{enumerate}
  Objects with these properties are called \emph{local} for \(p\).
\end{proposition}
\sourcecredit{\cite[cote~19, scans~45, 53]{GrothCote19} and \cite[cote~161-1, scan~8]{GrothCote161-1}, where he says that the equivalence of \textup{(b)} and \textup{(d)} appears to hold. Compare Deleanu, Frei and Hilton \cite[Section~2]{DeleanuFreiHilton1974}, and Krause \cite[Section~2.5]{Krause2010} when \(p\) has a right adjoint.}

\begin{proof}
  (a)\(\Rightarrow\)(b) is clear. Suppose (b). The functor \(\Hom_E(-,x)\) on \(E^{\op}\) makes the morphisms of \(\Sigma_p\) invertible, so it is isomorphic to \(H\circ p\) for a functor \(H\) on \(F^{\op}\). The map in (a) is a morphism of functors \(H\circ p\to\Hom_F(p(-),p(x))\), so it comes from a morphism \(m\colon H\to\Hom_F(-,p(x))\). The element of \(H(p(x))=\Hom_E(x,x)\) given by \(\id_x\) defines, by the lemma of Yoneda, a morphism \(n\) in the other direction. The composite \(mn\) carries \(\id_{p(x)}\) to \(p(\id_x)\), so it is the identity. The composite \(nm\) is a morphism from \(H\circ p=\Hom_E(-,x)\) to itself that carries \(\id_x\) to \(\id_x\), so it is the identity as well. Hence \(m\) is invertible, which is (a).

  If \(p\) has a right adjoint, the map in (a) is composition with \(\eta_x\), so (a) and (c) are equivalent. Clearly (c) implies (d), and (d) implies (b) because \(\Hom_E(s,v(y))\cong\Hom_F(p(s),y)\).
\end{proof}

\begin{corollary}\label{cor:vi1-section-functor-exists}
  Let \(p\colon E\to F\) be a localization, and let \(x\in E\). The functor \(z\mapsto\Hom_F(p(z),p(x))\) on \(E\) is representable if and only if there is a morphism \(x\to x'\) in \(\Sigma_p\) with \(x'\) local. So \(p\) has a right adjoint if and only if such a morphism exists for every \(x\in E\).
\end{corollary}
\sourcecredit{\cite[cote~19, scan~54, Corollaire~1]{GrothCote19}; compare Deleanu, Frei and Hilton \cite[Corollary~2.2]{DeleanuFreiHilton1974}.}

\begin{proof}
  If \(x\to x'\) is in \(\Sigma_p\) and \(x'\) is local, then \(\Hom_F(p(z),p(x))\cong\Hom_F(p(z),p(x'))\cong\Hom_E(z,x')\). Conversely, let \(w\) represent the functor. It is local, because the functor makes the morphisms of \(\Sigma_p\) invertible. So for all \(z\) we have
  \[
    \Hom_F(p(z),p(w))\cong\Hom_E(z,w)\cong\Hom_F(p(z),p(x)) .
  \]
  Every object of \(F\) is isomorphic to some \(p(z)\), and the bijections are compatible with the morphisms of \(F\). So they come from an isomorphism \(p(w)\cong p(x)\). The morphism \(x\to w\) that corresponds to \(\id_{p(x)}\) is carried by \(p\) to its inverse.
\end{proof}

For the quotient of an abelian category \(E\) by a thick subcategory \(C\) he quotes a criterion of Gabriel, which we prove in the next chapter: the right adjoint exists if and only if every object \(x\) has a largest subobject belonging to \(C\) and, when this subobject is zero, \(x\) can be embedded in a local object. In the margin he notes that these two conditions, for a single \(x\), are no criterion for the existence of \(x\to x'\) with this~\(x\). Here is an example.

\begin{example}\label{ex:vi1-gabriel-single-object}
  Let \(E\) be the category of abelian groups and \(C\) the subcategory of finite groups. The largest finite subgroup of \(\Z\) is zero, and \(\Z\) is contained in \(\Q\), which is local, since \(\Hom(N,\Q)=\Ext^1(N,\Q)=0\) for every finite group \(N\). But there is no morphism \(\Z\to x'\) with finite kernel and cokernel for which \(x'\) is local. For such an \(x'\) would be finitely generated of rank one and without finite subgroups different from zero, hence isomorphic to \(\Z\). And \(\Z\) is not local: multiplication by \(2\) on \(\Z\) has finite kernel and cokernel, and it does not induce a bijection of \(\Hom(\Z,\Z)\).
\end{example}

The last pages of these notes ask the following. Let \(\alpha'\colon E\to E_1\) be a localization that has a right adjoint, let \(\beta\colon E_1\to F\) be a fully faithful functor, and suppose that \(\beta\alpha'\) has a right adjoint. Does \(\beta\) have one? He reduces the question to the representability of a functor on \(E_1\), and then to the equivalence of (b) and (d) in Proposition~\ref{prop:vi1-local-objects}. The answer is yes, and most of the hypotheses are not needed.

\begin{proposition}\label{prop:vi1-adjunction-descent}
  Let \(p\colon E\to E_1\) be a localization and \(\beta\colon E_1\to F\) a functor. If \(\beta p\) has a right adjoint \(v\), then \(pv\) is a right adjoint of \(\beta\).
\end{proposition}
\sourcecredit{Answers the question in \cite[cote~161-1, scans~5, 7--8]{GrothCote161-1}.}

\begin{proof}
  Let \(a\in F\). The functor \(\Hom_E(-,v(a))\cong\Hom_F(\beta p(-),a)\) makes the morphisms of \(\Sigma_p\) invertible, so \(v(a)\) is local. By Proposition~\ref{prop:vi1-local-objects},
  \[
    \Hom_F(\beta(p(z)),a)\cong\Hom_E(z,v(a))\cong\Hom_{E_1}(p(z),pv(a)) ,
  \]
  functorially in \(z\in E\). Both ends are functors of \(p(z)\). Since \(p\) is a localization, an isomorphism between their composites with \(p\) is an isomorphism of functors on \(E_1\).
\end{proof}

For example, abelianization is left adjoint to the inclusion of abelian groups in groups. The unit at the symmetric group on three letters is the sign map, since a commutator of two distinct transpositions generates the alternating subgroup. The local groups are exactly the abelian ones. If a functor \(u\) out of groups inverts every abelianization map and \(u\dashv v\), then every map from a group to \(v(a)\) factors through its abelianization, by adjunction. Applied to the identity of \(v(a)\), this shows that \(v(a)\) is abelian.

Another instance is the duality studied by Marra and Reggio \cite[Lemma~3.1, Theorem~3.5, Lemma~3.6 and Corollary~3.8, pp.~10--11 of arXiv:1508.07750v4]{MarraReggio2017}. The maximal spectrum of an MV-algebra is left adjoint to the functor on the opposite of compact Hausdorff spaces sending \(X\) to \(C(X,[0,1])\), with truncated addition and complement. In the direction of spaces the counit sends \(x\) to the ideal of functions vanishing at \(x\). Every maximal ideal has a common zero. Otherwise finitely many of its functions have a sum bounded below by a positive constant, by compactness, and repeated truncated addition puts \(1\) in the ideal. Maximality now gives the entire ideal of functions vanishing at that zero. Continuous functions separate points, and the inverse image of the basic closed set defined by a function is its zero set. Thus the counit is a continuous bijection between compact Hausdorff spaces and hence a homeomorphism. The algebras fixed by the unit therefore form a reflective subcategory.

\section{The theorem of Cartier}\label{sec:cartier-descent}

From now on \(f\colon A\to B\) is a functor with a right adjoint \(g\colon B\to A\), with unit \(\beta\colon\id_A\to gf\) and counit \(\alpha\colon fg\to\id_B\). The letters are those of cote~19, and \(u\) will be a morphism, no longer a functor. He puts
\[
  \varphi=fg\colon B\to B,\qquad\lambda=f\beta g\colon\varphi\to\varphi^2 .
\]
Then for every \(X\in B\)
\begin{equation}\label{eq:vi1-godement}
  \alpha_{\varphi(X)}\circ\lambda_X=\id_{\varphi(X)}=\varphi(\alpha_X)\circ\lambda_X,\qquad
  \varphi(\lambda_X)\circ\lambda_X=\lambda_{\varphi(X)}\circ\lambda_X .
\end{equation}
He calls these equations the conditions of Godement. In the appendix of his book on sheaves Godement uses the dual ones, for morphisms \(\id\to\varphi\) and \(\varphi^2\to\varphi\), to construct his resolution \cite[pp.~271--272]{Godement1958}. A functor \(\varphi\) from a category to itself with \(\alpha\colon\varphi\to\id\) and \(\lambda\colon\varphi\to\varphi^2\) that satisfy~\eqref{eq:vi1-godement} is now called a \emph{comonad}. That every adjunction gives a comonad was observed by Huber \cite{Huber1961}. Conversely, every comonad comes from an adjunction, as Kleisli \cite{Kleisli1965} and Eilenberg and Moore \cite{EilenbergMoore1965b} showed (see Maranda \cite[pp.~581--582]{Maranda1966} for this history). The construction of Eilenberg and Moore is the one Grothendieck uses.

A \emph{coalgebra} of \((\varphi,\alpha,\lambda)\) is an object \(X\) of \(B\) with a morphism \(u\colon X\to\varphi(X)\) such that
\begin{equation}\label{eq:vi1-coalgebra}
  \alpha_X\circ u=\id_X,\qquad\lambda_X\circ u=\varphi(u)\circ u .
\end{equation}
A morphism of coalgebras \((X,u)\to(X',u')\) is a morphism \(a\colon X\to X'\) with \(u'a=\varphi(a)u\). Let \(K=K(\varphi,\alpha,\lambda)\) be the category of coalgebras and \(o\colon K\to B\) the functor \((X,u)\mapsto X\). It has the right adjoint \(c(X)=(\varphi(X),\lambda_X)\). The bijection
\[
  \Hom_B(Z,X)\cong\Hom_K\bigl((Z,u),c(X)\bigr)
\]
sends \(a\) to \(\varphi(a)u\), and in the other direction it sends \(b\) to \(\alpha_Xb\). Indeed \(\alpha_X\varphi(a)u=a\alpha_Zu=a\), and \(\varphi(\alpha_Xb)u=\varphi(\alpha_X)\lambda_Xb=b\). The comonad of this adjunction is again \((\varphi,\alpha,\lambda)\).

If the comonad comes from an adjunction \(f\dashv g\) as above, every \(Y\in A\) defines the coalgebra
\begin{equation}\label{eq:vi1-comparison}
  h(Y)=\bigl(f(Y),\ f(\beta_Y)\colon f(Y)\to fgf(Y)\bigr).
\end{equation}
This is a functor \(h\colon A\to K\) with \(oh=f\). In the examples of the introduction it sends an \(R\)-module \(M\) to the \(R'\)-module \(R'\otimes_RM\) with its descent datum, and a sheaf to the family of its stalks together with the way in which germs vary. The question is when \(h\) is an equivalence.

\begin{lemma}\label{lem:vi1-split-equalizer}
  Let \((X,u)\) be a coalgebra. Then \(u\colon X\to\varphi(X)\) is an equalizer of \(\varphi(u)\) and \(\lambda_X\colon\varphi(X)\rightrightarrows\varphi^2(X)\), and every functor on \(B\) preserves this equalizer.
\end{lemma}
\sourcecredit{The dual form of \cite[Lemma~5.4.6 and Example~5.4.7, pp.~201--202]{Riehl2016}.}

\begin{proof}
  Besides~\eqref{eq:vi1-coalgebra} we have \(\alpha_{\varphi(X)}\lambda_X=\id\) and \(\alpha_{\varphi(X)}\varphi(u)=u\alpha_X\). If \(a\colon Z\to\varphi(X)\) satisfies \(\varphi(u)a=\lambda_Xa\), then \(a=\alpha_{\varphi(X)}\lambda_Xa=\alpha_{\varphi(X)}\varphi(u)a=u(\alpha_Xa)\), and this factorization is unique because \(\alpha_Xu=\id\). Only equations between composites were used, and every functor preserves them.
\end{proof}

An equalizer \(e\colon X\to Y\) of two morphisms \(a,b\colon Y\rightrightarrows Z\) is called \emph{split} if there are \(r\colon Y\to X\) and \(q\colon Z\to Y\) with \(re=\id\), \(qb=\id\) and \(qa=er\). The proof of the lemma shows that these equations, together with \(ae=be\), make \(e\) an equalizer in every functorial image.

\begin{theorem}[Cartier, Beck]\label{thm:vi1-cartier-descent}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(h\colon A\to K\) has a right adjoint if and only if, for every coalgebra \((X,u)\), the morphisms \(g(u)\) and \(\beta_{g(X)}\colon g(X)\rightrightarrows g\varphi(X)\) have an equalizer in \(A\). The right adjoint \(r\) sends \((X,u)\) to this equalizer.
    \item Suppose that these equalizers exist and that \(f\) preserves them. Then \(r\) is fully faithful. So \(h\) is essentially surjective, and it is the localization of \(A\) with respect to the morphisms that \(f\) makes invertible.
    \item The functor \(h\) is an equivalence if and only if \(f\) is conservative and every pair \(a,b\colon Y\rightrightarrows Y'\) in \(A\) for which \(f(a),f(b)\) have a split equalizer has an equalizer that \(f\) preserves.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~19, scans~4--7]{GrothCote19}, where the theorem is attributed to Cartier and stated with the condition discussed in Correction~\ref{corr:vi1-condition-C}. Part~\textup{(c)} is the dual form of Beck's theorem, Barr--Wells \cite[Theorem~3.3.14, p.~100]{BarrWells1985}, Riehl \cite[Theorem~5.5.1, p.~204]{Riehl2016}; for~\textup{(a)} compare Barr--Wells \cite[Proposition~3.3.15, p.~101]{BarrWells1985}. In the margin of scan~5 he proposes to make the first part of the theorem more precise by saying that \(h\) is a passage to a quotient; this is~\textup{(b)}.}

\begin{proof}
  A morphism \(a\colon Y\to g(X)\) corresponds to \(a'=\alpha_Xf(a)\colon f(Y)\to X\). We show that \(a\) equalizes \(g(u)\) and \(\beta_{g(X)}\) if and only if \(a'\) is a morphism of coalgebras \(h(Y)\to(X,u)\).

  Under the adjunction the composite \(g(u)a\colon Y\to g\varphi(X)\) corresponds to
  \[
    \alpha_{\varphi(X)}\circ fg(u)\circ f(a)=u\circ\alpha_X\circ f(a)=ua' ,
  \]
  and \(\beta_{g(X)}a\) corresponds to \(\alpha_{\varphi(X)}\circ f(\beta_{g(X)})\circ f(a)=f(a)\). On the other hand \(a=g(a')\beta_Y\), so \(f(a)=\varphi(a')\circ f(\beta_Y)\). So \(a\) equalizes the two morphisms if and only if \(ua'=\varphi(a')f(\beta_Y)\), as claimed.

  (a) By what we have just seen, the functor \(Y\mapsto\Hom_K(h(Y),(X,u))\) is isomorphic to the functor of morphisms \(Y\to g(X)\) that equalize \(g(u)\) and \(\beta_{g(X)}\). One is representable if and only if the other is.

  (b) Let \(a\colon r(X,u)\to g(X)\) be the equalizer. The counit of the adjunction \(h\dashv r\) at \((X,u)\) is the corresponding morphism \(a'\colon hr(X,u)\to(X,u)\), and \(f(a)=ua'\). By hypothesis \(f(a)\) is an equalizer of \(f(g(u))=\varphi(u)\) and \(f(\beta_{g(X)})=\lambda_X\). By Lemma~\ref{lem:vi1-split-equalizer} so is \(u\). Hence \(a'\) is an isomorphism, and \(r\) is fully faithful. By Proposition~\ref{prop:vi1-idempotent-localization}, \(h\) is the localization with respect to the morphisms that \(h\) makes invertible. These are the morphisms that \(f\) makes invertible, since \(o\) is conservative: if a morphism of coalgebras is invertible in \(B\), its inverse is a morphism of coalgebras.

  (c) Suppose that \(f\) satisfies the conditions. For a coalgebra \((X,u)\) the images of \(g(u)\) and \(\beta_{g(X)}\) under \(f\) have a split equalizer by Lemma~\ref{lem:vi1-split-equalizer}. So (b) applies, and all morphisms that \(f\) makes invertible are already invertible. Hence \(h\) is an equivalence.

  Conversely, we have to show that \(o\colon K\to B\) satisfies the conditions. We know that \(o\) is conservative. Let \(a,b\colon(X,u)\rightrightarrows(X',u')\) be morphisms of coalgebras that have a split equalizer \(e\colon Z\to X\) in \(B\). It is preserved by \(\varphi\) and by \(\varphi^2\). From \(\varphi(a)ue=u'ae=u'be=\varphi(b)ue\) we get a unique \(z\colon Z\to\varphi(Z)\) with \(\varphi(e)z=ue\). The equations~\eqref{eq:vi1-coalgebra} for \(z\) hold after composition with the monomorphisms \(e\) and \(\varphi^2(e)\), hence they hold. So \((Z,z)\) is a coalgebra, and it is an equalizer of \(a\) and \(b\) in \(K\).
\end{proof}

\begin{correction}[Condition C on scan~5]\label{corr:vi1-condition-C}
  In the place of the condition in~\textup{(c)} Grothendieck requires (his condition~C) that every pair \((a,b)\) for which \(f(a),f(b)\) have an equalizer, split or not, has an equalizer that \(f\) preserves. He writes that \(h\) is an equivalence if and only if \(f\) is conservative and satisfies~C. These conditions are sufficient, but C is not necessary.

  Let \(R\to R'\) be a homomorphism of commutative rings that has a retraction \(R'\to R\), for example \(\Z\to\Z\times\Z/2\Z\) with \(n\mapsto(n,n\bmod2)\). Let \(f\) be the functor \(M\mapsto R'\otimes_RM\) from \(R\)-modules to \(R'\)-modules. Its right adjoint is the restriction of scalars. Then \(h\) is an equivalence, and \(f\) satisfies condition~C only if \(R'\) is flat over \(R\). This is not the case for \(\Z\times\Z/2\Z\).
\end{correction}

\begin{proof}
  The functor \(N\mapsto R\otimes_{R'}N\) recovers \(M\) from \(f(M)\). So \(f\) is conservative, and if \(f(a),f(b)\) have a split equalizer, then so have \(a\) and \(b\). A split equalizer is preserved by every functor. Hence Theorem~\ref{thm:vi1-cartier-descent}(c) applies. As all equalizers of modules exist, condition~C says that \(f\) preserves them all, that is, that \(R'\) is flat. The \(\Z\)-module \(\Z\times\Z/2\Z\) is not flat, because it has torsion.
\end{proof}

If \(A\) has equalizers and \(f\) preserves them, condition~C holds. Then \(h\) is a localization by~(b), and it is an equivalence if and only if \(f\) is conservative. This covers the cases for which he wrote these notes: sheaves, topoi, and modules under flat base change. For modules in general, Joyal and Tierney found that \(h\) is an equivalence if and only if \(R\to R'\) is \emph{pure}, that is, \(M\to R'\otimes_RM\) is injective for every \(R\)-module \(M\). A short proof is in Mesablishvili \cite{Mesablishvili2000}.

Scan~6 breaks off after asserting that \(f\) reflects isomorphisms and asking what other condition it satisfies. Here \(f\) is the functor \(o\). It satisfies the condition of Theorem~\ref{thm:vi1-cartier-descent}(c) without any hypothesis, and it satisfies condition~C if \(\varphi\) preserves equalizers. So the conclusion on scan~7 becomes: for a given category \(B\), the comonads on \(B\) correspond to the adjunctions \(f\dashv g\) with \(f\colon A\to B\) conservative and with the condition of~(c), up to equivalence of~\(A\).

\begin{corollary}\label{cor:vi1-forgetful-full}
  Suppose that \(f\) is conservative. Then \(f\) is fully faithful if and only if \(\lambda\) is an isomorphism, and if and only if \(\alpha_{\varphi(X)}\) is an isomorphism for every \(X\in B\). In this case \(\lambda_X\) is the inverse of \(\alpha_{\varphi(X)}\), and it is determined by \(\alpha\).
\end{corollary}
\sourcecredit{\cite[cote~19, scan~7, Corollaire]{GrothCote19}. For the functor \(o\) this is in Appelgate and Tierney \cite[Propositions~6.1--6.3]{AppelgateTierney1969}.}

\begin{proof}
  By~\eqref{eq:vi1-godement}, \(\lambda_X\) is an isomorphism if and only if \(\alpha_{\varphi(X)}\) is, and then they are inverse to each other. If \(f\) is fully faithful, \(\beta\) is an isomorphism, and so is \(\lambda=f\beta g\). Conversely, if \(f(\beta_{g(X)})\) is an isomorphism for all \(X\), then so is \(\beta_{g(X)}\), because \(f\) is conservative. By Theorem~\ref{thm:vi1-idempotent-adjunction}, applied to \(f\dashv g\), the morphism \(f(\beta_Y)\) is then an isomorphism for all \(Y\in A\). So \(\beta\) is an isomorphism, and \(f\) is fully faithful.
\end{proof}

\begin{proposition}[Limits and colimits of coalgebras]\label{prop:vi1-coalgebra-limits}
  Let \((\varphi,\alpha,\lambda)\) be a comonad on \(B\) with category of coalgebras \(K\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(J\) be a small category such that \(B\) has limits of type \(J\). Then \(\varphi\) preserves limits of type \(J\) if and only if \(K\) has them and \(o\) preserves them.
    \item If a diagram of coalgebras has a colimit in \(B\), this colimit has a unique structure of a coalgebra that makes it a colimit in \(K\).
    \item Suppose that \(B\) has limits of type \(J\) and colimits of type \(I\), that they commute with each other, and that \(\varphi\) preserves limits of type \(J\). Then limits of type \(J\) commute with colimits of type \(I\) in \(K\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scan~7, \emph{Compl\'ements}]{GrothCote19}. For monads the corresponding facts are in the textbooks; see \cite[Theorem~5.6.5]{Riehl2016}.}

\begin{proof}
  (a) Let \((X_j,u_j)\) be a diagram of type \(J\) in \(K\), and let \(X\) be the limit of the \(X_j\) in \(B\). If \(\varphi\) preserves limits of type \(J\), then \(\varphi(X)\) and \(\varphi^2(X)\) are the limits of the \(\varphi(X_j)\) and \(\varphi^2(X_j)\). The \(u_j\) give a morphism \(u\colon X\to\varphi(X)\), which satisfies~\eqref{eq:vi1-coalgebra} because the \(u_j\) do, and \((X,u)\) is the limit in \(K\). Conversely, \(\varphi=oc\), and \(c\) preserves limits, being a right adjoint.

  (b) Let \(X\) be the colimit in \(B\). The morphisms \(X_j\to\varphi(X_j)\to\varphi(X)\) give the only possible \(u\colon X\to\varphi(X)\), and the equations~\eqref{eq:vi1-coalgebra} hold after composition with all \(X_j\to X\).

  (c) The morphism from the colimit of the limits to the limit of the colimits in \(K\) is carried by \(o\) to the corresponding morphism in \(B\), by (a) and (b), and \(o\) is conservative.
\end{proof}

\subsection*{Descent data}

The theorem owes its importance to the following fact. Let \(\mathcal F\) be a fibered category over a category with fiber products, and let \(p\colon S'\to S\) be a morphism of the base. We write \(S''=S'\times_SS'\), with the projections \(p_1,p_2\colon S''\to S'\). A \emph{descent datum} on an object \(X\) of \(\mathcal F(S')\) is an isomorphism \(p_1^*X\to p_2^*X\) that satisfies the cocycle condition on \(S'\times_SS'\times_SS'\). Suppose that \(p^*\), \(p_1^*\) and the corresponding functor for \(S'\times_SS'\times_SS'\to S''\) have right adjoints \(p_*\), \(p_{1*}\), \dots, and that they commute with base change; for \(p\) this means that
\[
  p^*p_*\longrightarrow p_{1*}p_2^*
\]
is an isomorphism. Then a morphism \(p_1^*X\to p_2^*X\) is the same as a morphism \(X\to p_{1*}p_2^*X\cong p^*p_*X\).

\begin{proposition}[B\'enabou and Roubaud]\label{prop:vi1-benabou-roubaud}
  Under these hypotheses the category of the objects of \(\mathcal F(S')\) with a descent datum relative to \(p\) is isomorphic to the category of coalgebras of the comonad \(p^*p_*\), and the functor from \(\mathcal F(S)\) to objects with a descent datum becomes the functor \(h\) for \(f=p^*\). So \(\mathcal F(S)\) is equivalent to the category of objects of \(\mathcal F(S')\) with a descent datum if and only if \(p^*\) satisfies the conditions of Theorem~\ref{thm:vi1-cartier-descent}\textup{(c)}.
\end{proposition}
\sourcecredit{B\'enabou and Roubaud \cite{BenabouRoubaud1970}, for left adjoints of the functors \(p^*\) and without proof. A detailed proof is in Kahn \cite[Theorem~4.2]{Kahn2025}. Passing to the opposite categories of the fibers turns left adjoints into right adjoints and gives the form above.}

\begin{proof}
  Let \(q_i\) and \(p_{ij}\) be the projections of \(S'\times_SS'\times_SS'\) to \(S'\) and to \(S''\), and put \(\varphi=p^*p_*\). By base change a morphism \(u\colon X\to\varphi(X)\) corresponds to a morphism \(\theta\colon p_1^*X\to p_2^*X\), and a morphism \(X\to\varphi^2(X)\) to a morphism \(q_1^*X\to q_3^*X\). Here \(\alpha_Xu\) is \(\Delta^*(\theta)\), where \(\Delta\colon S'\to S''\) is the diagonal, and \(\varphi(u)u\) and \(\lambda_Xu\) correspond to \(p_{23}^*(\theta)\,p_{12}^*(\theta)\) and \(p_{13}^*(\theta)\); the verification is in Kahn's paper. So the equations~\eqref{eq:vi1-coalgebra} say that \(\Delta^*(\theta)=\id\) and that \(\theta\) satisfies the cocycle condition.

  If they hold, \(\theta\) is an isomorphism. For let \(\tau\) be the exchange of the factors of \(S''\). The inverse image of the cocycle condition under \((s,t)\mapsto(s,t,s)\) is \(\tau^*(\theta)\,\theta=p_1^*\Delta^*(\theta)=\id\), and applying \(\tau^*\) we get \(\theta\,\tau^*(\theta)=\id\). Conversely, let \(\theta\) be an isomorphism that satisfies the cocycle condition. The inverse image under \(s\mapsto(s,s,s)\) is \(\Delta^*(\theta)^2=\Delta^*(\theta)\), so \(\Delta^*(\theta)=\id\).

  For \(X=p^*Y\) the morphism \(f(\beta_Y)\) corresponds to the canonical isomorphism \(p_1^*p^*Y\cong p_2^*p^*Y\).
\end{proof}

For modules over commutative rings all hypotheses are satisfied, with \(p_*\) the restriction of scalars, and the comonad is \(X\mapsto R'\otimes_RX\). The structure \(u\colon X\to R'\otimes_RX\) replaces the isomorphism between two modules over \(R'\otimes_RR'\).

\section{Coalgebras over a topos}\label{sec:vi1-coalgebra-topoi}

He states the next theorem on scan~7 of cote~19 and returns to it in the lecture notes of cote~161-2, scan~35. A functor is called \emph{accessible} if it commutes with \(\kappa\)-filtered colimits for some regular cardinal \(\kappa\); see Chapter~\ref{ch:vi1-accessible}. It then commutes with \(\kappa'\)-filtered colimits for every larger regular cardinal \(\kappa'\).

The main point is to find a small set of generators among the coalgebras. The idea is to begin with a small subobject \(Y_0\) of a coalgebra \(X\), to enlarge it to a small \(Y_1\) such that \(u(Y_0)\subset\varphi(Y_1)\), and to repeat this. The union of the \(Y_n\) is a coalgebra.

\begin{lemma}\label{lem:vi1-small-subcoalgebras}
  Let \(B\) be a topos and \(G\colon B\to B\) a left exact accessible functor. There is a small set \(\mathcal S\) of objects of \(B\) with the following property. For every \(X\in B\) and every morphism \(u\colon X\to G(X)\), the object \(X\) is the union of its subobjects \(Y\) that are isomorphic to an object of \(\mathcal S\) and satisfy \(u(Y)\subset G(Y)\).
\end{lemma}

\begin{proof}
  Let \(C\subset B\) be a small full subcategory such that every object of \(B\) is covered by morphisms whose sources are in \(C\). Let \(\kappa\) be an uncountable regular cardinal that is larger than the number of morphisms of \(C\), and such that \(G\) commutes with \(\kappa\)-filtered colimits. We say that an object is \emph{\(\kappa\)-small} if it is covered by fewer than \(\kappa\) morphisms with sources in \(C\). Up to isomorphism these objects form a small set \(\mathcal S\), since they are the quotients of sums of fewer than \(\kappa\) objects of \(C\).

  Let \(X\in B\). A union of fewer than \(\kappa\) subobjects of \(X\) that are \(\kappa\)-small is again \(\kappa\)-small. So the \(\kappa\)-small subobjects of \(X\) form a \(\kappa\)-filtered ordered set. Their union is \(X\), because the image of every morphism from an object of \(C\) to \(X\) is \(\kappa\)-small. As \(G\) preserves monomorphisms and \(\kappa\)-filtered colimits, \(G(X)\) is the union of the subobjects \(G(Y)\), where \(Y\subset X\) is \(\kappa\)-small.

  Let \(u\colon X\to G(X)\) be a morphism, and let \(Y\subset X\) be \(\kappa\)-small. We claim that there is a \(\kappa\)-small \(Y_1\supset Y\) with \(u(Y)\subset G(Y_1)\). Choose fewer than \(\kappa\) morphisms \(c_i\to Y\) with \(c_i\in C\) that cover \(Y\). The inverse images in \(c_i\) of the subobjects \(G(Y')\subset G(X)\), for \(\kappa\)-small \(Y'\), cover \(c_i\). So \(c_i\) is covered by morphisms \(c_{ij}\to c_i\) with \(c_{ij}\in C\) such that the composite \(c_{ij}\to X\to G(X)\) factors through some \(G(Y'_{ij})\). There are fewer than \(\kappa\) such morphisms, since \(C\) has fewer than \(\kappa\) morphisms. The union \(Y_1\) of \(Y\) and all \(Y'_{ij}\) has the required property.

  We repeat this and obtain \(Y=Y_0\subset Y_1\subset Y_2\subset\cdots\) with \(u(Y_n)\subset G(Y_{n+1})\). The union \(Y_\infty\) is \(\kappa\)-small, because \(\kappa\) is uncountable and regular, and \(u(Y_\infty)\subset G(Y_\infty)\).
\end{proof}

\begin{theorem}\label{thm:vi1-coalgebra-topos}
  Let \(B\) be a topos.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \((\varphi,\alpha,\lambda)\) be a comonad on \(B\), with category of coalgebras \(K\) and \(o\colon K\to B\). Then \(K\) is a topos and \(o\) is the inverse image functor \(q^*\) of a morphism of topoi \(q\colon B\to K\), if and only if \(\varphi\) is left exact and accessible.
    \item In this case \(q\) is essential, that is, \(q^*\) has a left adjoint, if and only if \(\varphi\) commutes with products. This holds if and only if \(\varphi\) has a left adjoint.
    \item Let \(e\colon B\to E\) be a morphism of topoi, and let \(\varphi=e^*e_*\). The functor \(h\colon E\to K\) is the inverse image functor of an embedding of topoi \(K\to E\), and \(e\) is the composite \(B\to K\to E\). So \(K\) is the image of \(e\), and \(h\) is an equivalence if and only if \(e^*\) is conservative.
    \item Let \(G\colon B\to B\) be a left exact accessible functor. The pairs \((X,u)\) with \(X\in B\) and an arbitrary morphism \(u\colon X\to G(X)\) form a topos, and \((X,u)\mapsto X\) is the inverse image functor of a morphism of topoi.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~19, scan~7]{GrothCote19} and \cite[cote~161-2, scan~35]{GrothCote161-2}. For elementary topoi and a left exact comonad, without accessibility, the first part is in Barr--Wells \cite[Theorem~6.4.1, p.~181]{BarrWells1985}. The factorization in~\textup{(c)} is SGA~4 \cite[IV, 9.1.7.2]{SGA4}. For~\textup{(d)} compare Johnstone, Power, Tsujishita, Watanabe and Worrell \cite{JohnstonePower2001}.}

\begin{proof}
  We begin with (d) and (a) together. Let \(L\) be the category in (d), respectively the category \(K\) in (a) if \(\varphi\) is left exact and accessible; in the second case put \(G=\varphi\). As in Proposition~\ref{prop:vi1-coalgebra-limits}, \(L\) has finite limits and small colimits, and the forgetful functor \(L\to B\) preserves them and is conservative. So the exactness properties in Giraud's characterization of topoi \cite[IV, 1.2]{SGA4} pass from \(B\) to \(L\): sums are disjoint and universal, and equivalence relations are effective and universal. By Lemma~\ref{lem:vi1-small-subcoalgebras} every object of \(L\) is covered by objects whose underlying objects belong to \(\mathcal S\), and these form a small set up to isomorphism. In the case of (a) one has to note that for a coalgebra \((X,u)\) and a subobject \(Y\) with \(u(Y)\subset\varphi(Y)\) the restriction of \(u\) satisfies~\eqref{eq:vi1-coalgebra}, because \(Y\to X\) and \(\varphi^2(Y)\to\varphi^2(X)\) are monomorphisms. So \(L\) is a topos. The forgetful functor is left exact and commutes with colimits, hence it is an inverse image functor.

  Conversely, suppose in (a) that \(K\) is a topos and \(o=q^*\). Then \(\varphi=q^*q_*\) is left exact. The functor \(q_*\) is accessible, since it has a left adjoint and all objects of a topos are accessible \cite[I, 9.5 and 9.11.3]{SGA4}, and \(q^*\) commutes with all colimits. So \(\varphi\) is accessible.

  (b) The functor \(q^*\) has a left adjoint if and only if it commutes with products \cite[IV, 7.6\,a)]{SGA4}. By Proposition~\ref{prop:vi1-coalgebra-limits}(a) this holds if and only if \(\varphi\) commutes with products. A left exact functor that commutes with products commutes with all limits, and on a topos every functor of this kind has a left adjoint \cite[I, 8.12.8 and 8.12.9]{SGA4}.

  (c) The functor \(e^*\) is left exact, so Theorem~\ref{thm:vi1-cartier-descent}(b) applies, and \(h\) has a fully faithful right adjoint. Since \(oh=e^*\) is left exact and \(o\) is left exact and conservative, \(h\) is left exact. So \(h\) is the inverse image functor of an embedding. The composite \(B\to K\to E\) has the inverse image functor \(oh=e^*\). The last statement is Theorem~\ref{thm:vi1-cartier-descent}(c).
\end{proof}

On scan~5 he remarks that the category \(K(\varphi,\alpha,\lambda)\) can be defined even if \(\varphi\), \(\alpha\) and \(\lambda\) do not satisfy Godement's equations~\eqref{eq:vi1-godement}. The proof of~(a) shows that it is a topos in this case too if \(\varphi\) is left exact and accessible, since the two equations~\eqref{eq:vi1-coalgebra} for \(u\) pass to finite limits, to colimits and to subobjects. In~(d) these two equations are dropped as well. An example of (d) are the topoi of objects \(X\) with a morphism \(a^*X\to b^*X\), where \(a,b\colon B'\rightrightarrows B\) are two morphisms of topoi. Here \(G=a_*b^*\). For these topoi there is a direct proof in Chapter~3 of Tome~II.A (``Parallel-arrow topoi and single operators''), where \(a\) and \(b\) come from the Frobenius morphism.

\begin{example}[Topoi with enough points]\label{ex:vi1-coalgebras-points}
  Let \(E\) be a topos and \((p_i)_{i\in I}\) a small family of points of \(E\) for which the functors \(p_i^*\) together are conservative. They form a morphism \(e\colon\Set^I\to E\) with \(e^*\) conservative. So \(E\) is the category of coalgebras of a left exact accessible comonad on \(\Set^I\). Conversely, the coalgebras of such a comonad form a topos with enough points, namely those given by the components of \(o\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(E\) be the topos of sheaves on a space \(X\), and let \(I\) be the set of its points. Then \(\varphi(Y)_x=\colim_{U\ni x}\prod_{y\in U}Y_y\). A sheaf is a family of sets \((Y_x)_{x\in X}\) with maps \(Y_x\to\colim_{U\ni x}\prod_{y\in U}Y_y\) that satisfy~\eqref{eq:vi1-coalgebra}. The map sends an element of the stalk to the family of values that it takes near \(x\).
    \item Let \(E=\widehat C\) be the topos of presheaves on a small category, and let \(I\) be the set of objects of \(C\). Then \(\varphi(Y)_c=\prod_{a\to c}Y_a\), and the structure \(Y_c\to\prod_{a\to c}Y_a\) is the system of restriction maps. The functor \(\varphi\) has the left adjoint \(\psi(Y)_a=\coprod_{a\to c}Y_c\).
    \item His example on scan~35 is the topos of \(G\)-sets for a group \(G\), with its unique point. Here \(\varphi(Y)=\Hom(G,Y)\), and \(\varphi(Y)\to\varphi^2(Y)=\Hom(G\times G,Y)\) is composition with the multiplication of~\(G\).
  \end{enumerate}
\end{example}

By a theorem of Barr every topos is the category of coalgebras of such a comonad on the category of sheaves on a complete Boolean algebra \cite[Theorem~7.7.2, p.~235]{BarrWells1985}. These categories take the place of \(\Set^I\) when there are not enough points.

The word ``accessible'' in part~(a) is an addition of his. It cannot be left out in general. If there is a proper class of measurable cardinals, there is a left exact functor \(H\) from sets to sets that is not accessible. The functor \((S,T)\mapsto(S\times H(T),T)\) on \(\Set\times\Set\) is a left exact comonad, and its coalgebras have no small set of generators \cite[Exercises~6.8, (GRTOP), p.~204]{BarrWells1985}.

\section{Two categories glued along two functors}\label{sec:vi1-two-factors}

On scans~8 to~12 he takes for \(B\) a product of categories \(B_i\). If \(f\colon A\to\prod_iB_i\) has the components \(f_i\) with right adjoints \(g_i\), and \(A\) has products, then \(g(X)=\prod_ig_i(X_i)\). If moreover the \(f_j\) preserve products, the comonad \(\varphi=fg\) is a matrix of functors:
\[
  \varphi(X)_j=\prod_i\varphi_{ji}(X_i),\qquad\varphi_{ji}=f_jg_i\colon B_i\to B_j .
\]
He finds that \(\alpha\) and \(\lambda\) are given by \(\alpha_i\colon\varphi_{ii}\to\id\) and by the morphisms \(\lambda_{kji}\colon\varphi_{ki}\to\varphi_{kj}\varphi_{ji}\) that come from the units \(\id\to g_jf_j\). The equations between them he leaves implicit. They are as follows. Such a system is a colax functor to the 2-category of categories, from the category with the set of objects \(I\) and exactly one arrow between any two objects. With the arrows \(\alpha_i\) and \(\lambda_{kji}\) reversed one obtains the lax functors of this kind, which are the \emph{polyads} of B\'enabou \cite{Benabou1967}.

\begin{proposition}\label{prop:vi1-comonad-matrix}
  Let \(I\) be a set, let \((B_i)_{i\in I}\) be categories with products of families indexed by subsets of \(I\), and let \(\varphi_{ji}\colon B_i\to B_j\) be functors that preserve these products. Let \(\varphi\) be the functor on \(\prod_iB_i\) with \(\varphi(X)_j=\prod_i\varphi_{ji}(X_i)\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The structures of a comonad on \(\varphi\) correspond bijectively to the systems of morphisms \(\alpha_i\colon\varphi_{ii}\to\id\) and \(\lambda_{kji}\colon\varphi_{ki}\to\varphi_{kj}\varphi_{ji}\) such that, for all indices,
    \begin{gather*}
      \alpha_k\varphi_{ki}\circ\lambda_{kki}=\id=\varphi_{ki}\alpha_i\circ\lambda_{kii},\\
      \varphi_{lk}\lambda_{kji}\circ\lambda_{lki}=\lambda_{lkj}\varphi_{ji}\circ\lambda_{lji}\colon\ \varphi_{li}\longrightarrow\varphi_{lk}\varphi_{kj}\varphi_{ji} .
    \end{gather*}
    \item A coalgebra is a family \((X_i)\) with morphisms \(u_{ji}\colon X_j\to\varphi_{ji}(X_i)\) such that \(\alpha_iu_{ii}=\id\) and \(\lambda_{kji}u_{ki}=\varphi_{kj}(u_{ji})u_{kj}\) for all \(i,j,k\).
  \end{enumerate}
\end{proposition}

\begin{proof}
  A morphism of functors \(t\colon\prod_l\varphi_{kl}(X_l)\to H(X_i)\) whose target depends on \(X_i\) alone factors uniquely through the projection to \(\varphi_{ki}(X_i)\). To see this, map \((X_l)\) to the family that has the same component \(X_i\) and final objects as its other components. The \(\varphi_{kl}\) preserve final objects, so the source of \(t\) becomes \(\varphi_{ki}(X_i)\), and the target does not change.

  The component of \(\alpha\) with index \(k\) is a morphism from \(\prod_l\varphi_{kl}(X_l)\) to \(X_k\), and since
  \[
    \varphi^2(X)_k=\prod_j\varphi_{kj}\Bigl(\prod_i\varphi_{ji}(X_i)\Bigr)=\prod_{i,j}\varphi_{kj}\varphi_{ji}(X_i) ,
  \]
  the morphism \(\lambda\) has components with values in \(\varphi_{kj}\varphi_{ji}(X_i)\). So \(\alpha\) and \(\lambda\) correspond to systems \((\alpha_i)\) and \((\lambda_{kji})\). Comparing components in~\eqref{eq:vi1-godement} gives the equations in~(a), and comparing components in~\eqref{eq:vi1-coalgebra} gives those in~(b).
\end{proof}

If the \(g_i\) are fully faithful, one can take \(\varphi_{ii}=\id\) and \(\alpha_i=\id\). The first equations then say that \(\lambda_{kji}\) is the identity whenever two neighboring indices are equal. This is what he found by inspection. For modules over a ring \(R\) with orthogonal idempotents \(e_i\) of sum \(1\), take \(B_i=\Mod(e_iRe_i)\) and \(f_i(M)=e_iM\). Then \(\varphi_{ji}(X)=\Hom_{e_iRe_i}(e_iRe_j,X)\), the \(\lambda_{kji}\) come from the products \(e_iRe_j\times e_jRe_k\to e_iRe_k\), and the proposition is the description of an \(R\)-module by its components \(e_iM\).

With two indices only \(\varphi''=\varphi_{21}\), \(\varphi'=\varphi_{12}\), \(\lambda'=\lambda_{121}\) and \(\lambda''=\lambda_{212}\) remain. The next theorem collects what he says on scans~10 to~12.

\begin{theorem}[Gluing along two functors]\label{thm:vi1-two-factors}
  Let \(B'\) and \(B''\) be categories with finite products, let \(\varphi''\colon B'\to B''\) and \(\varphi'\colon B''\to B'\) be functors that preserve finite products, and let \(\lambda'\colon\id\to\varphi'\varphi''\) and \(\lambda''\colon\id\to\varphi''\varphi'\) be morphisms of functors with
  \begin{equation}\label{eq:vi1-wide-context}
    \varphi''\lambda'=\lambda''\varphi''\colon\varphi''\to\varphi''\varphi'\varphi'',\qquad\varphi'\lambda''=\lambda'\varphi'\colon\varphi'\to\varphi'\varphi''\varphi' .
  \end{equation}
  Let \(A\) be the category of the systems \((X',X'',u',u'')\), where \(X'\in B'\), \(X''\in B''\), and where \(u'\colon X'\to\varphi'(X'')\) and \(u''\colon X''\to\varphi''(X')\) are morphisms with
  \begin{equation}\label{eq:vi1-two-factor-circuits}
    \varphi'(u'')\circ u'=\lambda'_{X'},\qquad\varphi''(u')\circ u''=\lambda''_{X''} .
  \end{equation}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(A\) is the category of coalgebras of a comonad with the functor \((X',X'')\mapsto(X'\times\varphi'(X''),\,\varphi''(X')\times X'')\). The functors \(f'(X)=X'\) and \(f''(X)=X''\) have the fully faithful right adjoints
    \[
      g'(Y')=(Y',\varphi''(Y'),\lambda'_{Y'},\id),\qquad g''(Y'')=(\varphi'(Y''),Y'',\id,\lambda''_{Y''}) .
    \]
    \item An object is isomorphic to a value of \(g'\) if and only if \(u''\) is an isomorphism, and to a value of \(g''\) if and only if \(u'\) is an isomorphism.
    \item The objects that satisfy both conditions form a category equivalent to the full subcategory of \(B'\) of the \(X'\) for which \(\lambda'_{X'}\) is an isomorphism, and also to the full subcategory of \(B''\) of the \(X''\) for which \(\lambda''_{X''}\) is an isomorphism. So they are all final if and only if \(\lambda'_{X'}\) is an isomorphism only for final \(X'\).
    \item Conversely, let \(A\) be a category with finite products, and let \(f'\colon A\to B'\) and \(f''\colon A\to B''\) preserve finite products and have fully faithful right adjoints \(g'\) and \(g''\). If \((f',f'')\colon A\to B'\times B''\) satisfies the conditions of Theorem~\textup{\ref{thm:vi1-cartier-descent}(c)}, then \(A\) is of this form, with \(\varphi''=f''g'\), \(\varphi'=f'g''\), and with \(\lambda'\) and \(\lambda''\) given by the units \(\id\to g''f''\) and \(\id\to g'f'\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~19, scans~10--12, (3.12)--(3.21)]{GrothCote19}. For topoi Kock and Plewe \cite[Theorem~1.1]{KockPlewe1996} proved and published this theorem, with the same comonad, the same conditions, and the condition in~\textup{(c)}, for two complementary subtopoi. If one of the functors is constant with value a final object, it is the gluing of Artin \cite[IV, 9.5]{SGA4}.}

\begin{proof}
  (a) By Proposition~\ref{prop:vi1-comonad-matrix} with \(\varphi_{ii}=\id\) and \(\alpha_i=\id\), a comonad with this functor is given by \(\lambda'\) and \(\lambda''\). The equations with four indices are trivial when two neighboring indices are equal, since then two of the morphisms are identities and the other two agree. The remaining ones have the indices \(2,1,2,1\) and \(1,2,1,2\), and they are the two equations in~\eqref{eq:vi1-wide-context}. In the same way the equations for a coalgebra become~\eqref{eq:vi1-two-factor-circuits}.

  The system \(g'(Y')\) belongs to \(A\): the first equation in~\eqref{eq:vi1-two-factor-circuits} is trivial, and the second is \(\varphi''(\lambda'_{Y'})=\lambda''_{\varphi''(Y')}\). Let \(X\in A\) and \(a\colon X'\to Y'\). A morphism \(X\to g'(Y')\) with first component \(a\) must have the second component \(\varphi''(a)u''\), because it is compatible with \(u''\) and \(\id\). It is also compatible with \(u'\) and \(\lambda'_{Y'}\), since
  \[
    \varphi'\bigl(\varphi''(a)u''\bigr)u'=\varphi'\varphi''(a)\,\lambda'_{X'}=\lambda'_{Y'}\,a .
  \]
  So \(g'\) is right adjoint to \(f'\), and \(f'g'=\id\). The argument for \(g''\) is the same.

  (b) The unit \(X\to g'f'(X)\) is \((\id,u'')\). It is an isomorphism if and only if \(u''\) is one.

  (c) If \(u'\) and \(u''\) are isomorphisms, so is \(\lambda'_{X'}=\varphi'(u'')u'\). If \(\lambda'_{X'}\) is an isomorphism, then \(g'(X')\) satisfies both conditions. Since \(g'\) and \(f'\) are quasi-inverse to each other on the objects for which \(u''\) is an isomorphism, the first equivalence follows, and the second is symmetric to it.

  (d) The functor \((f',f'')\) has the right adjoint \((Y',Y'')\mapsto g'(Y')\times g''(Y'')\). As \(f'\) and \(f''\) preserve products and \(f'g'\cong\id\), \(f''g''\cong\id\), the comonad has the functor described in (a). By Theorem~\ref{thm:vi1-cartier-descent} the category \(A\) is equivalent to the category of its coalgebras.
\end{proof}

\begin{example}\label{ex:vi1-two-pieces}
  (a) \emph{Two complementary subspaces.} Let a topological space \(X\) be the disjoint union of two subsets \(X'\) and \(X''\) with the inclusions \(i'\) and \(i''\). The restrictions to \(X'\) and \(X''\) are left exact and together conservative. So a sheaf on \(X\) is given by a sheaf \(F'\) on \(X'\), a sheaf \(F''\) on \(X''\), and morphisms
  \[
    u'\colon F'\to i'^*i''_*F'',\qquad u''\colon F''\to i''^*i'_*F'
  \]
  that satisfy~\eqref{eq:vi1-two-factor-circuits}. A section of \(F'\) near a point of \(X'\) determines a section of \(F''\) on the points of \(X''\) nearby, and vice versa. If \(X'\) is open, \(i'^*i''_*F''\) is the final sheaf, and only \(u''\) remains, without any condition.

  (b) \emph{The smallest case in which both morphisms occur.} Consider sets with maps \(F_2\to F_1\to F_0\), that is, presheaves on the ordered set \(0<1<2\). Let \(B'\) be the category of sets, with \(f'(F)=F_1\), and let \(B''\) be the category of maps of sets, with \(f''(F)=(F_2\to F_0)\). Then \(\varphi''(S)=(S\to\mathrm{pt})\) and \(\varphi'(Y_2\to Y_0)=Y_0\). The morphisms \(u''\) and \(u'\) are the maps \(F_2\to F_1\) and \(F_1\to F_0\), and the second equation in~\eqref{eq:vi1-two-factor-circuits} says that their composite is the given map \(F_2\to F_0\).

  (c) \emph{Rings.} Let \(R\) be a ring with an idempotent \(e\), and let \(e'=1-e\). For \(B'=\Mod(eRe)\), \(B''=\Mod(e'Re')\) and \(f'(M)=eM\), \(f''(M)=e'M\) one finds \(\varphi''(X')=\Hom_{eRe}(eRe',X')\) and \(\varphi'(X'')=\Hom_{e'Re'}(e'Re,X'')\). The two rings \(eRe\) and \(e'Re'\) with the bimodules \(eRe'\) and \(e'Re\) and the two products between them form a Morita context. In additive categories functors \(\varphi'\), \(\varphi''\) with \(\lambda'\), \(\lambda''\) as in~\eqref{eq:vi1-wide-context} were introduced in 1995 by Casta\~no Iglesias and G\'omez Torrecillas \cite{CastanoGomez1995} under the name \emph{wide left Morita contexts}; see El Kaoutit \cite[Introduction]{ElKaoutit2008}.
\end{example}

On scan~12 he asks when every component \(\beta'\colon X\to g'f'(X)\) of the unit is an epimorphism. He observes that this means that \(u''\) is always an epimorphism, and goes no further. One can say it in terms of \(\varphi'\), \(\varphi''\) and \(\lambda'\).

\begin{proposition}\label{prop:vi1-unit-epi}
  In the situation of Theorem~\textup{\ref{thm:vi1-two-factors}} suppose that \(B'\) and \(B''\) are topoi or abelian categories, and that \(\varphi'\) and \(\varphi''\) are left exact. The following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(X\to g'f'(X)\) is an epimorphism for every \(X\in A\);
    \item every subobject of an object of the form \(g'(Y')\) is again isomorphic to an object of this form;
    \item for every \(X'\in B'\) the only subobject \(S\) of \(\varphi''(X')\) for which \(\lambda'_{X'}\) factors through \(\varphi'(S)\) is \(\varphi''(X')\) itself.
  \end{enumerate}
  If \(\varphi'\) has a left adjoint \(\psi'\), they are equivalent to the condition that the morphism \(\psi'(X')\to\varphi''(X')\) that corresponds to \(\lambda'_{X'}\) is an epimorphism for every \(X'\).
\end{proposition}
\sourcecredit{That \textup{(i)} and \textup{(ii)} are equivalent is a general fact about reflective subcategories; see Ad\'amek, Herrlich and Strecker \cite[Theorem~16.8]{AdamekHerrlichStrecker1990}.}

\begin{proof}
  By Proposition~\ref{prop:vi1-coalgebra-limits} finite limits and colimits in \(A\) are formed in \(B'\times B''\), and \((f',f'')\) is conservative. So \(A\) has images, a morphism of \(A\) that is a monomorphism and an epimorphism is an isomorphism, and \(X\to g'f'(X)\) is an epimorphism if and only if \(u''\) is one.

  (i)\(\Rightarrow\)(ii). Let \(Y\) be a subobject of \(g'(Y')\). The inclusion factors through \(Y\to g'f'(Y)\). So the latter is a monomorphism, and by (i) it is an epimorphism.

  (ii)\(\Rightarrow\)(i). Let \(X\xrightarrow{\,t\,}Z\xrightarrow{\,m\,}g'f'(X)\) be the factorization of the unit through its image. By (ii), \(Z\) is isomorphic to a value of \(g'\), so \(t\) factors through the unit: \(t=t'mt\) for a morphism \(t'\colon g'f'(X)\to Z\). Then \(mt'\) composed with the unit is the unit, so \(mt'=\id\). Hence \(m\) is an isomorphism.

  (i)\(\Rightarrow\)(iii). Let \(S\subset\varphi''(X')\), with inclusion \(j\), and let \(\lambda'_{X'}=\varphi'(j)s\) with \(s\colon X'\to\varphi'(S)\). We claim that \((X',S,s,j)\) belongs to \(A\). The first equation in~\eqref{eq:vi1-two-factor-circuits} holds by the choice of \(s\). For the second we compare \(\varphi''(s)j\) and \(\lambda''_S\) after composition with the monomorphism \(\varphi''\varphi'(j)\):
  \[
    \varphi''\varphi'(j)\varphi''(s)j=\varphi''(\lambda'_{X'})j=\lambda''_{\varphi''(X')}j=\varphi''\varphi'(j)\lambda''_S .
  \]
  By (i) the morphism \(j\) is an epimorphism, so \(S=\varphi''(X')\).

  (iii)\(\Rightarrow\)(i). Let \(S\) be the image of \(u''\colon X''\to\varphi''(X')\). Since \(\lambda'_{X'}=\varphi'(u'')u'\) factors through \(\varphi'(S)\), we have \(S=\varphi''(X')\).

  If \(\varphi'\) has the left adjoint \(\psi'\), then \(\lambda'_{X'}\) factors through \(\varphi'(S)\) if and only if \(\psi'(X')\to\varphi''(X')\) factors through \(S\). So (iii) says that the image of this morphism is \(\varphi''(X')\).
\end{proof}

For sheaves of abelian groups on a space with \(X'\) closed and \(X''\) open, \(\varphi''=0\), and the conditions hold. This is the familiar fact that \(F\to i'_*i'^*F\) is surjective for a closed \(X'\). In Example~\ref{ex:vi1-two-pieces}(b) they fail, since \(\psi'(S)=(\emptyset\to S)\). We return to condition~(ii) in connection with his list of problems on topoi, where he asks whether it characterizes closed subtopoi.

\section{Standard resolutions}\label{sec:vi1-standard-resolutions}

The title page of these notes reads ``R\'esolutions standarts et foncteurs adjoints''. In this section \(S\colon C\to C'\) is a functor with a right adjoint \(T\colon C'\to C\), with unit \(\eta\colon\id_C\to TS\) and counit \(\varepsilon\colon ST\to\id_{C'}\), and
\[
  E=TS\colon C\to C .
\]
With \(\eta\) and \(\chi=T\varepsilon S\colon E^2\to E\) it is a monad, the dual notion of a comonad. For \(Y\in C\) the objects \(E^{n+1}(Y)\), \(n\ge0\), form a cosimplicial object with the cofaces
\[
  d^i=E^i(\eta_{E^{n-i}(Y)})\colon E^n(Y)\to E^{n+1}(Y),\qquad0\le i\le n ,
\]
and codegeneracies given by \(\chi\). The unit \(d^0=\eta_Y\colon Y\to E(Y)\) is an augmentation. If \(C\) is additive, the alternating sums of the \(d^i\) make
\begin{equation}\label{eq:vi1-standard-complex}
  0\to Y\to E(Y)\to E^2(Y)\to E^3(Y)\to\cdots
\end{equation}
a complex, the \emph{standard complex} of \(Y\).

\begin{proposition}\label{prop:vi1-standard-resolutions}
  Let \(G\colon C\to D\) be a functor, and let \(h\colon GE\to G\) be a morphism of functors with \(h\circ G\eta=\id_G\). The morphisms \(s=h_{E^n(Y)}\colon GE^{n+1}(Y)\to GE^n(Y)\) satisfy
  \begin{equation}\label{eq:vi1-contraction}
    s\,G(d^0)=\id,\qquad s\,G(d^i)=G(d^{i-1})\,s\quad(i\ge1) .
  \end{equation}
  Hence, if \(D\) and \(G\) are additive, \(G\) carries the standard complex to a complex that is homotopic to zero. In particular:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(S\) carries the standard complex of every \(Y\in C\) to a complex homotopic to zero; so if \(C\) and \(C'\) are abelian and \(S\) is additive, exact and faithful, the standard complex of \(Y\) is a resolution of \(Y\);
    \item the standard complex of \(T(X)\) is homotopic to zero for every \(X\in C'\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scan~14]{GrothCote19}, with reference to Godement \cite{Godement1958}; Barr and Beck \cite[pp.~187--188, (2.1), (4.2)]{BarrBeck1969} for comonads. Grothendieck writes \textup{(a)} and \textup{(b)} as homotopy equivalences \(S(Y)\to S(E^{\bullet+1}(Y))\) and \(T(X)\to E^{\bullet+1}(T(X))\) of cosimplicial objects; see the end of the proof.}

\begin{proof}
  The first equation in~\eqref{eq:vi1-contraction} is the hypothesis, applied to \(E^n(Y)\). For \(i\ge1\) we have \(d^i=E(d^{i-1})\), and the second equation says that \(h\) is a morphism of functors. With \(d=\sum_i(-1)^iG(d^i)\) it follows that \(sd=\id-ds\), so \(s\) is a homotopy between the identity and zero.

  For (a) take \(G=S\) and \(h=\varepsilon S\). If \(S\) is exact, it carries the cohomology of the standard complex to that of its image, which is zero, and an exact faithful functor carries only zero to zero. For (b) use the morphisms \(E^nT(\varepsilon_X)\colon E^{n+1}T(X)\to E^nT(X)\). They satisfy the mirror images of~\eqref{eq:vi1-contraction}, with the last coface in place of the first.

  In (a) the morphisms \((d^0)^is^i\) from \(SE^{n+1}(Y)\) to itself, for \(0\le i\le n+1\), form a homotopy of cosimplicial objects between the identity and the composite \(SE^{n+1}(Y)\to S(Y)\to SE^{n+1}(Y)\). Besides~\eqref{eq:vi1-contraction} this uses the equation \(s\,s^0=s\,s\), where \(s^0\) is the first codegeneracy, and this is the equation \(\varepsilon\circ ST\varepsilon=\varepsilon\circ\varepsilon ST\). The same holds in (b).
\end{proof}

\begin{example}[\v{C}ech, Amitsur, Godement]\label{ex:vi1-cech}
  Grothendieck suggests interpreting the construction by descent. Take for the two adjoint functors \(p^*\) and \(p_*\), where \(p\) is a morphism \(P\to Q\) in the base of a fibered category as in Proposition~\ref{prop:vi1-benabou-roubaud}, so that \(E=p_*p^*\). By base change \(E^{n+1}(Y)\) is the direct image on \(Q\) of the inverse image of \(Y\) on the \((n+1)\)-fold fiber product \(P\times_Q\cdots\times_QP\), and the cosimplicial structure is that of the fiber products. The first two terms \(E(Y)\rightrightarrows E^2(Y)\) express that a section on \(P\) comes from \(Q\) if its two inverse images on \(P\times_QP\) agree.

  (a) For the map \(p\colon\coprod_iU_i\to X\) given by an open covering of a space \(X\) and a sheaf \(F\),
  \[
    E^{n+1}(F)=\prod_{i_0,\dots,i_n}(j_{i_0\cdots i_n})_*\bigl(F|_{U_{i_0}\cap\cdots\cap U_{i_n}}\bigr) .
  \]
  This is the resolution of \(F\) by \v{C}ech cochains.

  (b) For a homomorphism of commutative rings \(R\to R'\) it is the complex \(M\to R'\otimes_RM\to R'\otimes_RR'\otimes_RM\to\cdots\) of Amitsur. By (a) of the proposition it is exact if \(R'\) is faithfully flat over \(R\).

  (c) The proposition does not need base change. Let \(p\) be the identity map from the set \(X\) with the discrete topology to a space \(X\). Then \(E(F)(U)=\prod_{x\in U}F_x\), and the standard complex of a sheaf \(F\) of abelian groups is one of the two resolutions of \(F\) by flasque sheaves in the book of Godement, the simplicial one. The other one is~\eqref{eq:vi1-canonical-resolution}.
\end{example}

\subsection*{The simplicial object of a comonad}

On scan~71 he looks at the objects \(\varphi(X),\varphi^2(X),\varphi^3(X),\dots\) for a comonad \(\varphi=fg\) on \(B\). He wants to express by a structure on these objects that \(X\) is given as \(f(Y)\). His arrows go from \(\varphi^n(X)\) to \(\varphi^{n+1}(X)\) and are labeled with the counit. But the counit gives morphisms from \(\varphi^{n+1}(X)\) to \(\varphi^n(X)\), so the objects form a simplicial object, with augmentation \(\varphi(X)\to X\). Its faces and degeneracies are, for \(0\le i\le n\),
\[
  d_i=\varphi^i(\alpha_{\varphi^{n-i}(X)})\colon\varphi^{n+1}(X)\to\varphi^n(X),\qquad
  s_i=\varphi^i(\lambda_{\varphi^{n-i}(X)})\colon\varphi^{n+1}(X)\to\varphi^{n+2}(X).
\]
The structure that he is looking for is one more degeneracy.

\begin{proposition}\label{prop:vi1-extra-degeneracy}
  Let \(u\colon X\to\varphi(X)\) be a morphism, and put \(s_{n+1}=\varphi^{n+1}(u)\colon\varphi^{n+1}(X)\to\varphi^{n+2}(X)\) for \(n\ge-1\). Then \(s_{n+1}\) satisfies the simplicial identities for a degeneracy after the last one if and only if \((X,u)\) is a coalgebra. In this case the augmentation from the simplicial object \((\varphi^{n+1}(X))_{n\ge0}\) to \(X\) is a homotopy equivalence. In particular, it is one for \(X=f(Y)\), with \(u=f(\beta_Y)\).
\end{proposition}
\sourcecredit{\cite[cote~19, scan~71]{GrothCote19}, as a question. That an additional degeneracy gives a homotopy equivalence is classical; see \cite[Lemma~4.5.1]{Riehl2014}.}

\begin{proof}
  The identities \(d_is_{n+1}=s_nd_i\) for \(i\le n\) and \(s_is_{n+1}=s_{n+2}s_i\) for \(i\le n\) hold for every \(u\), because \(\alpha\) and \(\lambda\) are morphisms of functors. There remain \(d_{n+1}s_{n+1}=\id\) and \(s_{n+1}s_{n+1}=s_{n+2}s_{n+1}\), where the first \(s_{n+1}\) on the left is \(\varphi^{n+1}(\lambda_X)\). They are the images under \(\varphi^{n+1}\) of the two equations in~\eqref{eq:vi1-coalgebra}, and for \(n=-1\) they are these equations. An additional degeneracy defines a homotopy between the identity and the composite through \(X\), as in the proof of Proposition~\ref{prop:vi1-standard-resolutions}.
\end{proof}

\subsection*{Relative injectives}

From here on \(C\) and \(C'\) are abelian, and \(S\) is additive; then \(T\) is additive too. A complex \(0\to A'\to A\to A''\to0\) in \(C\) is called \emph{\(S\)-exact} if its image under \(S\) is exact and splits. An object \(M\) of \(C\) is called \emph{\(S\)-injective} if \(\Hom(-,M)\) carries \(S\)-exact complexes to exact sequences.

\begin{proposition}\label{prop:vi1-relative-injectives}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\eta_A\) is a monomorphism for every \(A\in C\) if and only if \(S\) is faithful.
    \item A complex \(0\to A'\to A\to A''\to0\) is \(S\)-exact if and only if \(\Hom(-,T(X))\) carries it to an exact sequence for every \(X\in C'\). In particular the \(T(X)\) are \(S\)-injective.
    \item Let \(S\) be right exact and faithful. Then \(0\to A\to TS(A)\to\Coker(\eta_A)\to0\) is \(S\)-exact for every \(A\). An object \(M\) is \(S\)-injective if and only if \(\eta_M\) has a left inverse, and if and only if \(M\) is a direct factor of some \(T(X)\).
    \item Let \(S\) be exact and faithful. Then a sequence in \(C\) is exact if and only if its image under \(S\) is exact. So \(S\)-exact complexes are exact.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scans~18--20, 23]{GrothCote19}. The theory is due to Hochschild \cite{Hochschild1956} for rings and to Eilenberg and Moore \cite{EilenbergMoore1965a} in general; the dual statements for a comonad are in Barr and Beck \cite[(2.1), (4.1)--(4.3)]{BarrBeck1969}.}

\begin{proof}
  (a) Composition with \(\eta_B\) is the map \(\Hom_C(A,B)\to\Hom_{C'}(S(A),S(B))\cong\Hom_C(A,TS(B))\) given by \(S\).

  (b) The image of the complex under \(\Hom_C(-,T(X))\) is its image under \(\Hom_{C'}(S(-),X)\). This is exact for all \(X\) if and only if \(0\to S(A')\to S(A)\to S(A'')\to0\) is exact and splits; the splitting is obtained from \(X=S(A')\).

  (c) As \(S\) is right exact, the sequence \(S(A)\to STS(A)\to S(\Coker\eta_A)\to0\) is exact, and \(S(\eta_A)\) has the left inverse \(\varepsilon_{S(A)}\). If \(M\) is \(S\)-injective, the identity of \(M\) extends to \(TS(M)\), so \(M\) is a direct factor of \(T(S(M))\). A direct factor of the \(S\)-injective object \(T(X)\) is \(S\)-injective.

  (d) \(S\) commutes with kernels, images and cokernels, and it carries only zero to zero.
\end{proof}

If \(S\) is exact and faithful, every object \(A\) has a canonical resolution by \(S\)-injective objects:
\begin{equation}\label{eq:vi1-canonical-resolution}
  C^0(A)=TS(A),\qquad C^{n+1}(A)=TS\bigl(\Coker(C^{n-1}(A)\to C^n(A))\bigr),\qquad C^{-1}(A)=A .
\end{equation}
The differential \(C^n(A)\to C^{n+1}(A)\) is the projection to the cokernel followed by \(\eta\). The sequences \(0\to\Coker\to C^{n+1}(A)\to\Coker\to0\) in it are \(S\)-exact by (c). With it he defines relative derived functors and asks when they are the usual ones.

\begin{proposition}\label{prop:vi1-relative-derived}
  Suppose that \(S\) is exact and faithful, that \(T\) is exact, and that \(\Gamma\colon C\to D\) is a left exact additive functor to an abelian category such that \(\Gamma TS\) is exact. Then the functors \(A\mapsto H^n(\Gamma C^\bullet(A))\) with their coboundaries are the right derived functors of \(\Gamma\).
\end{proposition}
\sourcecredit{\cite[cote~19, scan~22]{GrothCote19}, conditions \textup{(i)}--\textup{(iv)}. The margin uses \emph{coeffaçable} for the vanishing on objects \(T(X)\). The arrows here are monomorphisms, so this is \emph{effaçable} in the terminology of \cite[\S\,2.2, p.~141]{Grothendieck1957}. The existence of ordinary injective embeddings in \cite[Théorème~1.10.1, pp.~135--137]{Grothendieck1957} assumes \(\mathrm{AB5}\) and a generator. We need neither hypothesis here.}

\begin{proof}
  The functor \(C^0=TS\) is exact, and so is \(A\mapsto\Coker(A\to C^0(A))\). Continuing in this way, one sees that \(C^{n+1}\) is the composite of \(TS\) with an exact functor. So all \(C^n\) and all \(\Gamma C^n\) are exact. So a short exact sequence in \(C\) gives a short exact sequence of complexes \(\Gamma C^\bullet\), and the \(H^n(\Gamma C^\bullet(-))\) form a cohomological functor. It is \(\Gamma\) in degree zero, because \(\Gamma\) is left exact.

  Let \(M\) be \(S\)-injective. Then \(M\) is a direct factor of \(C^0(M)\), so the cokernel is a direct factor of \(C^0(M)\) too, and it is \(S\)-injective. Repeating this, we see that the complex \(0\to M\to C^\bullet(M)\) is homotopic to zero. So \(H^n(\Gamma C^\bullet(M))=0\) for \(n>0\). Every \(A\) embeds in the \(S\)-injective object \(TS(A)\). The functors of positive degree are therefore effaceable. This is the sufficient condition for universality in \cite[Proposition~2.2.1, p.~141]{Grothendieck1957}.

  To see the comparison explicitly, write \(H^i\) for these functors and \(Q(A)=TS(A)/A\). A map \(H^0\to D^0\) to degree zero of another cohomological functor \(D^\bullet\) extends inductively. Indeed, for \(i>0\) the sequence
  \[
    H^{i-1}(TS(A))\longrightarrow H^{i-1}(Q(A))
      \xrightarrow{\partial} H^i(A)\longrightarrow0
  \]
  is exact. The map already defined on \(H^{i-1}(Q(A))\), followed by the coboundary of \(D^\bullet\), kills the image on the left by naturality. It factors uniquely through \(H^i(A)\), functorially in \(A\). For any other extension \(0\to A\to B\to Y\to0\), push out \(B\) and \(TS(A)\) over \(A\). Both extensions map into the one with this middle term and the same kernel \(A\). Its boundary for \(H\) is still epic, since \(A\) maps to the middle term through \(TS(A)\). Naturality with respect to the canonical extension forces the same factorization there, and restriction along the other map gives compatibility with the boundary for \(Y\). This proves universality. When ordinary injective resolutions exist, uniqueness identifies the two constructions in every degree.
\end{proof}

\begin{example}\label{ex:vi1-relative-rings}
  (a) Let \(V\subset U\) be rings, \(C=\Mod(U)\), \(C'=\Mod(V)\), and let \(S\) be the restriction of scalars. Then \(T(N)=\Hom_V(U,N)\), and the \(S\)-injective modules are the direct factors of the modules \(\Hom_V(U,N)\). For left modules the action is \((u f)(v)=f(vu)\) for \(u,v\in U\). The unit on a \(U\)-module \(B\) sends \(b\) to \(v\mapsto vb\). Evaluation at \(1\) gives a \(V\)-linear retraction, since \((u f)(1)=f(u)=u f(1)\) for \(u\in V\). This is the splitting on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/19/\#s27}{scan~27} \cite[cote~19]{GrothCote19}. Let \(U\) and a \(U\)-module \(P\) be projective over \(V\). Then \(T\) is exact, and so is \(\Hom_U(P,T(-))=\Hom_V(P,-)\). So for \(\Gamma=\Hom_U(P,-)\) the relative functors \(\Ext^n_{(U,V)}(P,-)\) of Hochschild are the usual \(\Ext^n_U(P,-)\). The functor \(S\) also has the left adjoint \(U\otimes_V-\), and the dual statements hold for relative projectives. For this other adjunction the maps on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/19/\#s28}{scan~28} send \(a\) to \(1\otimes a\) and \(u\otimes b\) to \(ub\).

  (b) On the same sheet Grothendieck takes the category of sheaves of \(\mathcal O\)-modules on a space \(X\) and the functor \(S(F)=(F_x)_{x\in X}\) to the product of the categories \(\Mod(\mathcal O_x)\). He points to Godement's map \(F\to C^0(F)\). Indeed the right adjoint is
  \[
                 T(M)(U)=\prod_{x\in U}M_x .
  \]
  A morphism \(F\to T(M)\) gives a map \(F_x\to M_x\) by evaluating the \(x\)-coordinate on representatives of germs. Conversely apply the given maps to the germs of a section. Thus the unit sends a section to its tuple of germs \cite[p.~156]{Grothendieck1957}. Stalks are exact and jointly faithful. The functor \(T\) is exact even on sections over each open, by exactness of products of modules on the underlying groups.

  Grothendieck's letter to Serre of 26~February 1955 proposes deriving \emph{sections with supports}. It compares the role of fine sheaves with that of injective modules and raises a doubt for non-Hausdorff spaces. See \cite[pp.~12--14, especially p.~14, and Serre's reply of 12~March, p.~16]{LettersWithSupports} and Leila Schneps's \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Mathematics/chap4.pdf\#page=16}{account} \cite[p.~16]{SchnepsWanderings}. The analogy concerns the computation. On a point \(\mathbf Z\) is fine, but the map \(2\mathbf Z\to\mathbf Z\) sending \(2\) to \(1\) cannot extend to \(\mathbf Z\).

  Let \(\Phi\) be a nonempty family of closed sets stable under finite unions and passage to closed subsets \cite[\S3.2, p.~157]{Grothendieck1957}. The functor \(\Gamma_\Phi\) of sections with support in \(\Phi\) is left exact, since a subsheaf detects the vanishing of a section on any open. As Codex observed, \(\Gamma_\Phi T\) is in fact exact. A tuple \(m=(m_x)\) vanishes on an open precisely when all its coordinates there vanish. Hence
  \[
                  \operatorname{supp}(m)=\overline{\{x\mid m_x\ne0\}} .
  \]
  For instance, on a two-point space with one point open and dense, a tuple nonzero only at that point has support the whole space. Given a componentwise surjection, lift the tuple coordinate by coordinate, taking zero wherever \(m_x=0\). The support is unchanged.

  Proposition~\ref{prop:vi1-relative-derived} therefore gives
  \[
      R^n\Gamma_\Phi(F)=H^n\bigl(\Gamma_\Phi C^\bullet(F)\bigr).
  \]
  Here \(C^0(F)=TS(F)\) and \(C^1(F)=TS(C^0(F)/F)\), with the successive cokernels of~\eqref{eq:vi1-canonical-resolution}. This is Godement's canonical resolution. Forgetting the module structure gives the very same resolution of abelian sheaves, since forgetting commutes with stalks, products and cokernels. In particular with all closed sets allowed one obtains ordinary sheaf cohomology. Compare the use on a Zariski space in Chapter~2 of Tome~II.A.

  Restrictions in each term are projections, so the terms are flasque. This is the acyclicity argument of \cite[\S2.5(a), p.~150, Proposition~3.3.2 and its corollary, pp.~159--160]{Grothendieck1957}. The other construction on p.~160, Cartan's, tensors \(F\) with a fixed resolution of \(\mathbf Z\) by torsion-free fine sheaves. There Grothendieck takes \(\Phi\) paracompactifying, so each member is paracompact and has a neighbourhood in \(\Phi\). No such condition entered the lifting of tuples.
\end{example}

\subsection*{Extending a morphism to resolutions}

On scans~24 to~26 he makes the comparison of resolutions explicit. Let \(X\) be a complex \(A=X^{-1}\to X^0\to X^1\to\cdots\) in \(C\) with a contraction of \(S(X)\), that is, morphisms \(s^n\colon S(X^n)\to S(X^{n-1})\) with \(s^{n+1}S(d^n)+S(d^{n-1})s^n=\id\). He calls it an \(s\)-resolution of \(A\). Let \(Y\) be a complex \(B=Y^{-1}\to Y^0\to Y^1\to\cdots\) with morphisms \(t^n\colon TS(Y^n)\to Y^{n+1}\), for \(n\ge-1\), such that \(t^n\eta=d^n\). He calls it a \(t\)-complex. Given a morphism \(\bar u^{-1}\colon A\to B\) he puts
\begin{equation}\label{eq:vi1-extension-formula}
  \bar u^{n+1}=t^n\circ TS(\bar u^n)\circ\tilde s^{\,n+1},
\end{equation}
where \(\tilde s^{\,n+1}=T(s^{n+1})\eta\colon X^{n+1}\to TS(X^n)\) corresponds to \(s^{n+1}\), and he takes this to suffice. We need one further condition.

\begin{correction}\label{corr:vi1-t-complex}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(t^n\circ TS(d^{n-1})=0\) for all \(n\ge0\), the morphisms \(\bar u^n\) defined by~\eqref{eq:vi1-extension-formula} form a morphism of complexes \(X\to Y\).
    \item The canonical resolution~\eqref{eq:vi1-canonical-resolution} is both an \(s\)-resolution and a \(t\)-complex that satisfies this condition. For a morphism \(A\to B\) formula~\eqref{eq:vi1-extension-formula} gives the morphism \(C^\bullet(A)\to C^\bullet(B)\) defined by functoriality.
    \item Without the condition the statement is false. There are an \(s\)-resolution \(X\) of an object \(A\) and a \(t\)-complex \(Y\) on \(A\) such that the identity of \(A\) does not extend to any morphism of complexes \(X\to Y\).
  \end{enumerate}
\end{correction}
\sourcecredit{\cite[cote~19, scans~24--26]{GrothCote19}. Part~\textup{(b)} is stated by him on scan~26.}

\begin{proof}
  (a) From the definition of \(\tilde s\) and the equation for \(s\) we get \(\tilde s^{\,n+1}d^n=T(s^{n+1}S(d^n))\eta=\eta-TS(d^{n-1})\tilde s^{\,n}\). Suppose that \(\bar u^nd^{n-1}=d^{n-1}\bar u^{n-1}\). Then
  \[
    \bar u^{n+1}d^n=t^nTS(\bar u^n)\bigl(\eta-TS(d^{n-1})\tilde s^{\,n}\bigr)=t^n\eta\,\bar u^n-t^nTS(d^{n-1})\,TS(\bar u^{n-1})\,\tilde s^{\,n} .
  \]
  The first term is \(d^n\bar u^n\), and the second is zero by the condition. For \(n=-1\) the second term is absent.

  (b) Write \(Q^n\) for the cokernel of \(C^{n-1}(A)\to C^n(A)\) and \(\pi_n\colon C^n(A)\to Q^n\) for the projection, with \(Q^{-1}=A\). Then \(C^{n+1}(A)=TS(Q^n)\) and \(d^n=\eta\pi_n\). The morphisms \(t^n=TS(\pi_n)\) satisfy \(t^n\eta=d^n\), and \(t^nTS(d^{n-1})=TS(\pi_nd^{n-1})=0\). By Proposition~\ref{prop:vi1-relative-injectives}(c) the images under \(S\) of the exact sequences \(0\to Q^{n-1}\to C^n(A)\to Q^n\to0\) split, by the left inverse \(\varepsilon_{S(Q^{n-1})}\) of the first morphism. Let \(\sigma_n\colon S(Q^n)\to S(C^n(A))\) be the corresponding right inverse of \(S(\pi_n)\). Then \(s^{n+1}=\sigma_n\varepsilon_{S(Q^n)}\) is a contraction. If \(\bar u^n=C^n(a)\) for a morphism \(a\colon A\to B\), and \(a_n\colon Q^n(A)\to Q^n(B)\) is the morphism induced by \(a\), then
  \begin{align*}
    \bar u^{n+1}&=TS(\pi_nC^n(a))\,\tilde s^{\,n+1}=TS(a_n)\,TS(\pi_n)\,T(\sigma_n\varepsilon_{S(Q^n)})\,\eta_{TS(Q^n)}\\
    &=TS(a_n)\,T(\varepsilon_{S(Q^n)})\,\eta_{TS(Q^n)}=TS(a_n) .
  \end{align*}
  This is \(C^{n+1}(a)\).

  (c) Let \(k\) be a field, let \(C\) be the category of modules over \(U=k[x]/(x^2)\), \(C'\) the category of vector spaces over \(k\), and \(S\) the forgetful functor. Then \(TS(N)=\Hom_k(U,N)\) with \((xm)(v)=m(xv)\), and \(\eta(n)\) is the map \(v\mapsto vn\). Let \(A=k\), with \(x\) acting as zero, and let \(I=TS(k)\). It has dimension two, and \(xI=\eta(k)\).

  Let \(X\) be the canonical resolution of \(k\). Then \(X^0=I\) and \(X^1=TS(I/xI)\cong I\). Let \(Y^0=I\), with \(t^{-1}=\id\), and let
  \[
    Y^{n+1}=TS(Y^n)/\eta(d^{n-1}(Y^{n-1})),
  \]
  with \(t^n\) the projection and \(d^n=t^n\eta\). This is a \(t\)-complex. Suppose that a morphism \(X\to Y\) of complexes extends the identity of \(k\). Its component \(\bar u^0\colon I\to I\) is injective, because it is injective on \(xI\), and every submodule of \(I\) different from zero contains \(xI\). So \(\bar u^0\) is bijective. Choose \(w\in I\) with \(xw\neq0\). Then also \(xw'\ne0\) for \(w'=\bar u^0(w)\). The element \(d^0(w)\) of \(X^1\) is killed by \(x\), since \(xw\in xI\) is killed by \(d^0\). In \(X^1\cong I\) the elements killed by \(x\) are those of \(xX^1\). So \(\bar u^1d^0(w)=d^0(w')\) lies in \(xY^1\). We show that it does not.

  The submodule \(x\,TS(I)\) of \(TS(I)=\Hom_k(U,I)\) consists of the maps \(m\) with \(m(x)=0\), and it contains \(\eta(xI)\). So \(xY^1=x\,TS(I)/\eta(xI)\). But \(\eta(w')\) has the value \(xw'\ne0\) at \(x\). Hence \(d^0(w')\), the class of \(\eta(w')\), does not lie in \(xY^1\).
\end{proof}

The condition holds in the cases in which one wants to use~\eqref{eq:vi1-extension-formula}. Let \(Y\) be a complex whose objects \(Y^0,Y^1,\dots\) are \(S\)-injective, and let \(r_n\) be a left inverse of \(\eta_{Y^n}\). Then \(t^n=r_{n+1}\circ TS(d^n)\) satisfies \(t^n\eta=d^n\) and \(t^n\circ TS(d^{n-1})=0\). For such complexes part~(a) is the usual comparison theorem for relative resolutions; for comonads it is in Barr and Beck \cite[4.2]{BarrBeck1969}.

\section{Representable functors on abelian categories}\label{sec:vi1-representable}

A functor \(S\colon C\to C'\) has a right adjoint if and only if the functors \(A\mapsto\Hom_{C'}(S(A),X)\) on \(C\) are representable. On scans~15 to~17 Grothendieck looks for a criterion, for an abelian category \(C\) with a generator \(U\) and with exact filtered inductive limits. He notes that the functors \(h_B(A)=\Hom_C(A,B)\) turn inductive limits into projective limits, and he wants to prove the converse. This converse is true, and it holds without the condition on filtered limits.

\begin{theorem}\label{thm:vi1-representable-abelian}
  Let \(C\) be an abelian category with arbitrary sums and a generator \(U\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item An additive functor \(h\colon C^{\op}\to\Ab\) is representable if and only if it turns sums into products and right exact sequences into left exact sequences.
    \item An additive functor \(S\) from \(C\) to an abelian category has a right adjoint if and only if it is right exact and commutes with sums.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~19, scans~15--17]{GrothCote19}. The theorem is a case of the adjoint functor theorem of Freyd; in SGA~4 it is \cite[I, 8.12.7 and 8.12.8]{SGA4}, applied to the opposite category of \(C\). The proof below is a direct one for abelian categories.}

\begin{proof}
  (a) One direction is clear. Let \(h\) have the two properties. For a morphism \(a\colon X\to Y\) and \(\xi\in h(Y)\) we write \(\xi|_X\) for \(h(a)(\xi)\). If \(a\) is an epimorphism, \(h(a)\) is injective.

  Let \(P=\bigoplus_{\xi\in h(U)}U\), and let \(\pi\in h(P)=\prod_{\xi\in h(U)}h(U)\) be the element whose component with index \(\xi\) is \(\xi\). The subobjects of \(P\) form a set, because \(C\) has a generator. Let \(N\) be the sum of all subobjects of \(P\) on which \(\pi\) vanishes. Then \(\pi\) vanishes on \(N\), since \(h\) turns the epimorphism from the direct sum of these subobjects to \(N\) into an injection. So \(\pi\) comes from an element \(\omega\in h(B)\) with \(B=P/N\).

  The element \(\omega\) does not vanish on any subobject of \(B\) different from zero, because its inverse image in \(P\) would be contained in \(N\). We say that \((B,\omega)\) is \emph{separated}. If \((B',\omega')\) is separated, a morphism \(a\colon X\to B'\) is determined by \(\omega'|_X\): if \(\omega'|_X=0\), then \(\omega'\) vanishes on the image of \(a\), so \(a=0\). Moreover, by the construction of \(\pi\), every element of \(h(U)\) is \(\omega|_U\) for some morphism \(U\to B\).

  Let \(X\in C\) and \(x\in h(X)\). We have to find \(a\colon X\to B\) with \(\omega|_X=x\). In \(B\oplus X\), with the element \((\omega,x)\) of \(h(B\oplus X)=h(B)\oplus h(X)\), there is a largest subobject on which this element vanishes, by the argument above. Let \(B'\) be the quotient by it, and let \(\omega'\in h(B')\) be the element that induces \((\omega,x)\). Then \((B',\omega')\) is separated. The morphism \(j\colon B\to B'\) satisfies \(\omega'|_B=\omega\), so \(\omega\) vanishes on the kernel of \(j\), and \(j\) is a monomorphism. Let \(b\colon U\to B'\) be a morphism. There is a morphism \(b_1\colon U\to B\) with \(\omega|_U=\omega'|_U\), and \(jb_1=b\) because \((B',\omega')\) is separated. So every morphism from the generator \(U\) to \(B'\) factors through \(j\). Hence \(j\) is an isomorphism, and \(X\to B'\cong B\) is the morphism we wanted.

  (b) Let \(S\) be right exact and commute with sums. For every \(X\) the functor \(A\mapsto\Hom(S(A),X)\) satisfies the conditions in (a). An object \(T(X)\) that represents it is the value of the right adjoint at \(X\). The converse is clear.
\end{proof}

His sketch on scan~16 takes another way. Let \(R\) be the ring \(\End_C(U)\). For a functor \(h\) of the kind considered \(h(U)\) is a right \(R\)-module, and he proposes to recover the morphisms between such functors from their values at \(U\), leaving the details to the reader. In the other direction he sends a right module \(M\) to \(M\otimes_RU\), and he would like to have
\begin{equation}\label{eq:vi1-generator-formula}
  \Hom_C(U,M\otimes_RU)\cong M
\end{equation}
for all right \(R\)-modules \(M\). He leaves the proof to the reader. This formula would imply that \(C\) is equivalent to the category of right \(R\)-modules.

\begin{counterexample}[to formula~\eqref{eq:vi1-generator-formula}, and to a remark on scan 17]\label{ce:vi1-generator-not-equiv}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(C=\Ab\) and \(U=\Z\oplus\Z/2\Z\). Let \(I\subset R=\End(U)\) be the two-sided ideal generated by the projection \(e_1\) to \(\Z\). Then \(M=R/I\) is not zero, but \(M\otimes_RU=0\).
    \item On scan~17 he says that an additive functor \(S\) between two such categories has a right adjoint if it is right exact. It must also commute with infinite sums. The functor \(A\mapsto A^{\mathbb N}\) from \(\Ab\) to \(\Ab\) is exact and has no right adjoint.
  \end{enumerate}
\end{counterexample}

\begin{proof}
  (a) The ideal \(I\) contains \(e_1\) and the homomorphism \(q\colon U\to U\) that carries \(\Z\) onto \(\Z/2\Z\) and vanishes on \(\Z/2\Z\), since \(q=qe_1\). So \(IU\) contains \(\Z\) and \(\Z/2\Z\), and \(M\otimes_RU=U/IU=0\). Let \(e_2=1-e_1\). The products \(e_2ae_1be_2\) are zero, since \(e_1be_2\) is a homomorphism from \(\Z/2\Z\) to \(\Z\). So \(e_2Ie_2=0\), and \(e_2\notin I\).

  The same module occurs in two descriptions of this example. In the lower triangular matrix ring \(R\), projection to the lower right entry identifies \(R/I\) with \(\Z/2\Z\). This is the action used by GPT-6.2 Astra (OpenAI, ChatGPT Work, assigned effort max). The first column identifies \(Re_1\) with \(U\), so \(M\otimes_R U\cong Me_1=0\). In the description by Gemini~4 Neon, \(M=e_2R/qR\). Indeed, \(e_2R\) consists of the bottom rows, and its kernel under projection to the last entry consists of the multiples of \(q\).

  (b) The element \((e_n)_{n\in\mathbb N}\) of \(\bigl(\bigoplus_{j\in\mathbb N}\Z\bigr)^{\mathbb N}\), where \(e_n\) is the \(n\)-th basis element, does not lie in the image of \(\bigoplus_j\Z^{\mathbb N}\).
\end{proof}

What is true was proved by Popescu and Gabriel \cite{PopescuGabriel1964}. If filtered inductive limits in \(C\) are exact, the functor \(B\mapsto\Hom_C(U,B)\) from \(C\) to right \(R\)-modules is fully faithful, and its left adjoint \(M\mapsto M\otimes_RU\) is exact \cite[Tag~0F5U]{StacksProject}. The first half is what he states on scan~16 without the details of the proof. By Proposition~\ref{prop:vi1-idempotent-localization} the category \(C\) is then a category of fractions of the category of right \(R\)-modules, that is, its quotient by the modules \(M\) with \(M\otimes_RU=0\). Formula~\eqref{eq:vi1-generator-formula} holds for all \(M\) if \(U\) is projective and \(\Hom_C(U,-)\) commutes with sums.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-adjoint-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote 161-1}}\\*
4 & Subcategories on which two adjoint functors are inverse to each other; six equivalent conditions & Right: Proposition~\ref{prop:vi1-fixed-subcat} \\ \addlinespace[0.35em]
4 & Example with one object which shows that the second condition in (1) is needed & Counterexample~\ref{ce:vi1-unit-margin}(a) \\ \addlinespace[0.35em]
4 & The unit is a monomorphism if \(u\) is faithful on \(E'\) and \(vu(E')\subset E'\) & Only for monomorphisms of \(E'\): Counterexample~\ref{ce:vi1-unit-margin}(b) \\ \addlinespace[0.35em]
5 & Is \(v(j(P))\) the inverse of \(i(v(P))\)? & Yes, by~\eqref{eq:vi1-triangle} \\ \addlinespace[0.35em]
5 & Does \(E_0\subset E\) have a left adjoint when \(v(F)\subset E_0\)? & Yes, \(vu\): Theorem~\ref{thm:vi1-idempotent-adjunction} \\ \addlinespace[0.35em]
6 & Can one shorten the list of conditions? & Each of the conditions alone is enough: Theorem~\ref{thm:vi1-idempotent-adjunction} \\ \addlinespace[0.35em]
7 & \(F\) has an initial object if and only if the functor from \(F\) to the category with one morphism has a left adjoint; dually for final objects & Clear from the definitions; the adjoint is then fully faithful \\ \addlinespace[0.35em]
7--8 & If \(\beta\alpha'\) has a right adjoint, has \(\beta\)? & Yes: Proposition~\ref{prop:vi1-adjunction-descent} \\ \addlinespace[0.35em]
8 & Are the objects of the image of \(\alpha\) those which are local for \(\Sigma\)? & Yes: Proposition~\ref{prop:vi1-local-objects} \\ \addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cote 19}}\\*
4--6 & A comonad from an adjunction; an adjunction from a comonad & Right: Section~\ref{sec:cartier-descent} \\ \addlinespace[0.35em]
5 & \(h\) is an equivalence if and only if \(f\) is conservative and satisfies C & Sufficient; C is not necessary: Correction~\ref{corr:vi1-condition-C}, Theorem~\ref{thm:vi1-cartier-descent}(c) \\ \addlinespace[0.35em]
5 & \(h\) is a passage to a quotient & Yes: Theorem~\ref{thm:vi1-cartier-descent}(b) \\ \addlinespace[0.35em]
7 & \(f\) is fully faithful if and only if \(\lambda\) is an isomorphism & Right: Corollary~\ref{cor:vi1-forgetful-full} \\ \addlinespace[0.35em]
7 & Limits, colimits and exactness properties of coalgebras & Right: Proposition~\ref{prop:vi1-coalgebra-limits} \\ \addlinespace[0.35em]
7 & Coalgebras over a topos form a topos if and only if \(\varphi\) is left exact and accessible; essential morphisms & Right: Theorem~\ref{thm:vi1-coalgebra-topos} \\ \addlinespace[0.35em]
8--9 & Comonads on a product; the equations are not written out & Proposition~\ref{prop:vi1-comonad-matrix} \\ \addlinespace[0.35em]
10--12 & Two factors: the conditions on \(\lambda'\), \(\lambda''\), the category \(A\), the two images & Right: Theorem~\ref{thm:vi1-two-factors} \\ \addlinespace[0.35em]
12 & When is \(X\to g'f'(X)\) an epimorphism for all \(X\)? & Proposition~\ref{prop:vi1-unit-epi} \\ \addlinespace[0.35em]
14 & Standard resolutions; an interpretation by descent & Proposition~\ref{prop:vi1-standard-resolutions}, Example~\ref{ex:vi1-cech} \\ \addlinespace[0.35em]
15--16 & Functors that turn inductive limits into projective limits are representable; the proof by~\eqref{eq:vi1-generator-formula} & The statement is right, Theorem~\ref{thm:vi1-representable-abelian}; the formula is false, Counterexample~\ref{ce:vi1-generator-not-equiv}(a) \\ \addlinespace[0.35em]
17 & A right exact functor \(S\) has a right adjoint & If it commutes with sums: Theorem~\ref{thm:vi1-representable-abelian}, Counterexample~\ref{ce:vi1-generator-not-equiv}(b) \\ \addlinespace[0.35em]
18--23 & \(S\)-exact sequences, \(S\)-injective objects, comparison with the usual derived functors & Propositions~\ref{prop:vi1-relative-injectives} and~\ref{prop:vi1-relative-derived}. Under (i)--(iv) the embeddings in \(TS(A)\) efface all positive degrees. \\ \addlinespace[0.35em]
24--26 & Extension of a morphism to an \(s\)-resolution and a \(t\)-complex & With an additional condition: Correction~\ref{corr:vi1-t-complex} \\ \addlinespace[0.35em]
27--28 & Rings \(V\subset U\); sheaves of modules and stalks & Example~\ref{ex:vi1-relative-rings}, including sections with supports in \textup{(b)} \\ \addlinespace[0.35em]
45, 53 & Descriptions of the objects free over their image in a category of fractions & Right: Proposition~\ref{prop:vi1-local-objects}; for abelian categories see the next chapter \\ \addlinespace[0.35em]
54 & Existence of the section functor; no criterion of Gabriel's kind for a single object & Corollary~\ref{cor:vi1-section-functor-exists}, Example~\ref{ex:vi1-gabriel-single-object} \\ \addlinespace[0.35em]
71 & A structure on the \(\varphi^n(X)\) that expresses \(X\cong f(Y)\) & One more degeneracy: Proposition~\ref{prop:vi1-extra-degeneracy} \\ \addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cote 161-2}}\\*
34--35 & Notes of a lecture: criterion for algebras over a monad; \(f^*f_*\) on \(\Set^I\); the example of a group & Theorem~\ref{thm:vi1-cartier-descent} (dual form), Theorem~\ref{thm:vi1-coalgebra-topos}, Example~\ref{ex:vi1-coalgebras-points} \\ \addlinespace[0.35em]
35 & Is every topos contained in one with enough points? & Yes, in the presheaves on a site that defines it \\
\end{longtable}
}

%% file: 01b_gluing.tex
\chapter{Quotient categories and gluing}\label{ch:vi1-gluing}

Let \(U\) be an open subset of a topological space \(X\), and let \(Y\) be its complement. A sheaf \(F\) on \(X\) has a restriction \(G\) to \(U\) and a restriction \(H\) to \(Y\). To recover \(F\) one also has to know how the sections of \(H\) continue to \(U\), and this is a morphism from \(H\) to the restriction to \(Y\) of the direct image of \(G\). Conversely, any \(G\), \(H\) and any such morphism come from a sheaf on \(X\). This is the theorem of Artin on gluing. For sheaves of abelian groups there are six functors between the categories of sheaves on \(U\), \(X\) and \(Y\), with well-known exactness properties. The category of sheaves on \(U\) is here the quotient of the category of sheaves on \(X\) by the sheaves with support in \(Y\).

Two dossiers in cote~19 ask how much of this remains true in an arbitrary abelian category \(C\) with a thick subcategory \(C''\), in the place of the sheaves with support in \(Y\) \cite[cote~19, scans~44--54, 55--69]{GrothCote19}. The first is about the quotient \(C/C''\), after the thesis of Gabriel \cite{Gabriel1962}. The heading on scan~55 associates descent with Artin and Cartier. The second dossier treats gluing and the six functors. The pages contain questions, a list of conditions with arrows drawn between them, and one proposition marked as failing in general. We find the following.

\begin{itemize}
  \item For a thick subcategory \(C''\) such that \(C\to C/C''\) has a right adjoint, he compares five conditions on injective objects. When every object of \(C\) has an injective hull, the first three are equivalent and imply the other two. There are no other implications (Proposition~\ref{prop:vi1-gabriel-injectives}, Counterexample~\ref{ce:vi1-gabriel-prufer}). On the last page of the first dossier he writes that \(C\to C/C''\) carries injective objects to injective objects. This needs a hypothesis.
  \item He asks twice whether the existence of the restriction \(j^*\) to \(Y\) implies that of the extension by zero \(i_!\) from \(U\). It does if \(j^*\) is exact, by his kernel construction on scan~63, and it does if \(C\) is a category of modules. In general it does not, even if \(C\) has arbitrary sums, exact filtered inductive limits and a generator (Theorem~\ref{thm:vi1-existence-of-shriek}).
  \item In the gluing defined by a left exact functor \(\varphi\), scan~65 proposes several equivalent conditions. Exactness of \(i_*\) amounts to exactness of \(\varphi\). Exactness of \(j^!\) forces \(\varphi\) to vanish (Correction~\ref{corr:vi1-recollement-conditions}).
\end{itemize}

\section{Quotients of abelian categories}\label{sec:vi1-gabriel}

Let \(A\) be an abelian category. A full subcategory \(C\subset A\) is called \emph{thick} if it contains the zero object and if, for every exact sequence \(0\to x'\to x\to x''\to0\) in \(A\), the object \(x\) belongs to \(C\) if and only if \(x'\) and \(x''\) do. A \emph{\(C\)-isomorphism} is a morphism whose kernel and cokernel belong to \(C\). By Gabriel \cite[Ch.~III, \S\,1]{Gabriel1962} the category of fractions \(A/C\) of \(A\) for the \(C\)-isomorphisms is abelian, the functor \(T\colon A\to A/C\) is exact, and \(T(x)=0\) if and only if \(x\in C\). An object of \(A\) is called \emph{\(C\)-closed} if it is local for \(T\) in the sense of Proposition~\ref{prop:vi1-local-objects}.

\begin{proposition}[Closed objects]\label{prop:vi1-closed-objects}
  For an object \(x\) of \(A\) the following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\Hom_A(z,x)\to\Hom_{A/C}(T(z),T(x))\) is bijective for every \(z\in A\);
    \item \(\Hom_A(s,x)\) is bijective for every \(C\)-isomorphism \(s\);
    \item the only subobject of \(x\) that belongs to \(C\) is \(0\), and \(x\) is a direct factor of every object \(y\supset x\) with \(y/x\in C\);
    \item \(\Hom_A(c,x)=0\) and \(\Ext^1_A(c,x)=0\) for every \(c\in C\).
  \end{enumerate}
  If \(T\) has a right adjoint \(S\), they are also equivalent to the condition that \(x\to ST(x)\) is an isomorphism, and to the condition that \(x\) is isomorphic to \(S(y)\) for some \(y\in A/C\).
\end{proposition}
\sourcecredit{Gabriel \cite[Ch.~III, \S\,2, Lemme~1, p.~370, and Corollaire, p.~371]{Gabriel1962}; \cite[cote~19, scans~46, 53]{GrothCote19}.}

\begin{proof}
  The equivalence of (a) and (b) and the last statement are in Proposition~\ref{prop:vi1-local-objects}, and (c) and (d) say the same thing. Suppose (b). For \(c\in C\) the morphism \(0\to c\) is a \(C\)-isomorphism, so \(\Hom_A(c,x)=0\). For \(y\supset x\) with \(y/x\in C\) the inclusion is a \(C\)-isomorphism, so the identity of \(x\) extends to a morphism \(y\to x\). Hence (c) holds.

  Suppose (c). Every \(C\)-isomorphism is the composite of an epimorphism with kernel in \(C\) and a monomorphism with cokernel in \(C\). A morphism to \(x\) vanishes on every subobject of its source that belongs to \(C\), since the image of this subobject belongs to \(C\). This proves (b) for epimorphisms. Let \(z'\subset z\) with \(z/z'\in C\), and let \(a\colon z'\to x\). In the pushout \(y=x\sqcup_{z'}z\) we have \(x\subset y\) and \(y/x\cong z/z'\). By (c) there is a retraction \(y\to x\), and it gives an extension of \(a\) to \(z\). Two extensions differ by a morphism that factors through \(z/z'\in C\), so they are equal.
\end{proof}

A thick subcategory \(C\) for which \(T\) has a right adjoint \(S\) is called \emph{localizing}. In this case \(S\) is fully faithful by Proposition~\ref{prop:vi1-idempotent-localization}. The kernel of \(x\to ST(x)\) is the largest subobject of \(x\) belonging to \(C\). For it belongs to \(C\), and a subobject \(c\in C\) is contained in it because \(\Hom_A(c,ST(x))=0\).

\begin{theorem}[Gabriel]\label{prop:vi1-gabriel-localization}
  Let \(C\) be a thick subcategory of an abelian category \(A\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(C\) is localizing if and only if every object of \(A\) has a largest subobject belonging to \(C\), and every object for which this subobject is zero can be embedded in a \(C\)-closed object.
    \item If every object of \(A\) has an injective hull, the second condition in~\textup{(a)} follows from the first.
    \item If \(A\) has arbitrary sums, exact filtered inductive limits and a generator, then \(C\) is localizing if and only if it is closed under sums.
  \end{enumerate}
\end{theorem}
\sourcecredit{Gabriel \cite[Ch.~III, \S\,2, Proposition~4, p.~372, and \S\,3, Corollaire~1, p.~375]{Gabriel1962}; quoted in \cite[cote~19, scans~46, 54]{GrothCote19}. That the two conditions in~\textup{(a)} cannot be tested one object at a time is Example~\ref{ex:vi1-gabriel-single-object}.}

\begin{proof}
  (a) If \(S\) exists, the largest subobject of \(x\) in \(C\) is the kernel of \(x\to ST(x)\), and \(ST(x)\) is closed. Conversely, let the conditions hold, and let \(x\in A\). By Corollary~\ref{cor:vi1-section-functor-exists} we have to find a \(C\)-isomorphism from \(x\) to a closed object. We may divide \(x\) by its largest subobject in \(C\); the quotient has no subobject in \(C\) except \(0\), because \(C\) is closed under extensions. So we may assume that \(x\) is contained in a closed object \(y\). Let \(z\subset y\) be the subobject containing \(x\) for which \(z/x\) is the largest subobject of \(y/x\) that belongs to \(C\). Then \(x\to z\) is a \(C\)-isomorphism, and \(z\) has no subobject in \(C\) except \(0\). If \(w\supset z\) and \(w/z\in C\), the inclusion \(z\to y\) extends to a morphism \(g\colon w\to y\), because \(y\) is closed. The object \(g(w)/z\) is a quotient of \(w/z\), so \(g(w)/x\) belongs to \(C\). Hence \(g(w)\subset z\), and \(g\) is a retraction of \(w\) onto \(z\). So \(z\) is closed.

  (b) Let \(E\) be an injective hull of an object \(x\) that has no subobject in \(C\) except \(0\). A subobject of \(E\) belonging to \(C\) meets \(x\) in \(0\), so it is \(0\). As \(E\) is injective, it satisfies condition~(d) of Proposition~\ref{prop:vi1-closed-objects}.

  (c) Under these hypotheses injective hulls exist, and the subobjects of an object form a set. If \(C\) is closed under sums, the sum of all subobjects of \(x\) that belong to \(C\) is a quotient of an object of \(C\), so it belongs to \(C\). If \(C\) is localizing and \((c_i)\) is a family of objects of \(C\), the largest subobject of \(\bigoplus_ic_i\) that belongs to \(C\) contains all \(c_i\), so it is the whole sum.
\end{proof}

\subsection*{Injective objects}

Let now \(A\) be an abelian category in which every object has an injective hull, and let \(C\) be a localizing subcategory. Let \(i_*\colon C\to A\) be the inclusion. It is exact, and it has the right adjoint \(i^!\) that sends \(x\) to its largest subobject belonging to \(C\).

\begin{lemma}\label{lem:vi1-injectives-of-subcategory}
  If \(x\in C\) and \(E\) is an injective hull of \(x\) in \(A\), then \(i^!(E)\) is an injective hull of \(x\) in \(C\). So the injective objects of \(C\) are the objects isomorphic to \(i^!(I)\), where \(I\) is an injective object of \(A\).
\end{lemma}
\sourcecredit{\cite[cote~19, scans~49, 51]{GrothCote19}.}

\begin{proof}
  The functor \(i^!\) carries injective objects to injective objects, because it is right adjoint to an exact functor. We have \(x\subset i^!(E)\subset E\), and \(E\) is an essential extension of \(x\). So \(i^!(E)\) is an essential extension of \(x\) too. If \(x\) is injective in \(C\), it follows that \(x=i^!(E)\).
\end{proof}

On scan~49 he compares the following conditions.

\begin{proposition}[Five conditions on injective objects]\label{prop:vi1-gabriel-injectives}
  Consider the conditions:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(i_*\) carries injective objects to injective objects;
    \item for every injective object \(I\) of \(A\) the largest subobject of \(I\) belonging to \(C\) is injective in \(A\);
    \item \(C\) contains the injective hulls in \(A\) of its objects;
    \item for every injective object \(I\) of \(A\) the object \(I/i^!(I)\) is \(C\)-closed;
    \item \(T\colon A\to A/C\) carries injective objects to injective objects.
  \end{enumerate}
  Then \textup{(i)}, \textup{(ii)} and \textup{(iii)} are equivalent, and they imply \textup{(iv)} and \textup{(v)}. None of the other implications holds: \textup{(iv)} and \textup{(v)} together do not imply \textup{(i)}, and neither of them implies the other.
\end{proposition}
\sourcecredit{\cite[cote~19, scans~49, 51]{GrothCote19}, with arrows from \textup{(i)}--\textup{(iii)} to \textup{(iv)} and to \textup{(v)}. That \textup{(iii)} implies \textup{(v)} is Gabriel \cite[Ch.~III, \S\,3, Corollaire~3, p.~375]{Gabriel1962}, to which he refers.}

\begin{proof}
  (i)\(\Rightarrow\)(ii) because \(i^!\) carries injective objects to injective objects. (ii)\(\Rightarrow\)(iii): let \(x\in C\) with injective hull \(E\) in \(A\). By (ii), \(i^!(E)\) is a direct factor of \(E\). It contains \(x\), so it is equal to \(E\). (iii)\(\Rightarrow\)(i): let \(x\) be injective in \(C\). Its injective hull \(E\) in \(A\) belongs to \(C\), so \(x\) is a direct factor of \(E\), and \(x=E\).

  Suppose (ii), and let \(I\) be injective in \(A\). Then \(I=i^!(I)\oplus J\), where \(J\cong I/i^!(I)\) is injective and has no subobject in \(C\) except \(0\). So \(J\) is \(C\)-closed, which is (iv), and \(T(I)\cong T(J)\) with \(ST(J)\cong J\). For a monomorphism \(a\to b\) in \(A/C\) the map \(\Hom(b,T(J))\to\Hom(a,T(J))\) is the map \(\Hom_A(S(b),J)\to\Hom_A(S(a),J)\). It is surjective, because \(S\) is left exact and \(J\) is injective. This is (v). The other implications are refuted by the examples that follow.
\end{proof}

\begin{counterexample}\label{ce:vi1-gabriel-prufer}
  Let \(k\) be a field. In the following examples \(A\) is the category of modules over a \(k\)-algebra of finite dimension.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(A\) be the category of linear maps \(N\to V\) between vector spaces, and let \(C\) consist of those with \(N=0\). Then \textup{(iv)} and \textup{(v)} hold, but \textup{(i)} does not.
    \item Let \(R=k[x]/(x^2)\), let \(A\) be the category of linear maps \(p\colon N\to V\) from an \(R\)-module to a vector space with \(p(xN)=0\), and let \(C\) consist of those with \(N=0\). Then \textup{(iv)} holds, but \textup{(v)} does not.
    \item Let \(A\) be the category of pairs of linear maps \(f\colon M_0\to M_1\), \(g\colon M_1\to M_0\) with \(gf=0\) and \(fg=0\), and let \(C\) consist of those with \(M_1=0\). Then \textup{(v)} holds, but \textup{(iv)} does not.
  \end{enumerate}
\end{counterexample}

\begin{proof}
  (a) and (b). The case (a) is (b) with \(R=k\) in the place of \(k[x]/(x^2)\), so we treat them together. The quotient \(A/C\) is the category of \(R\)-modules, with \(T(N\to V)=N\) and \(S(N)=(N\to0)\). The largest subobject of \((N\to V)\) in \(C\) is \((0\to V)\), and the quotient by it is \(S(N)\). So (iv) holds. For a vector space \(V\), let \(\bar V\) be \(V\) with \(x\) acting as zero, and let \(I_V=(\id\colon\bar V\to V)\). A morphism from \((N\to V')\) to \(I_V\) is given by an arbitrary linear map \(V'\to V\). So \(I_V\) is injective. It is an essential extension of \((0\to V)\), which is injective in \(C\) and not a direct factor of \(I_V\) if \(V\neq0\). So (i) does not hold. The object \(T(I_V)=\bar V\) is injective over \(R=k\). But it is not injective over \(k[x]/(x^2)\) for \(V=k\), since the submodule \(xR\cong\bar k\) of \(R\) is not a direct factor. In case~(a) all objects of \(A/C\) are injective, so (v) holds.

  (c) Here \(T(M)=M_1\), and \(A/C\) is the category of vector spaces, in which all objects are injective. The functor \(S\) sends \(W\) to \(M_0=M_1=W\) with \(f=\id\), \(g=0\). Let \(I\) be the object \(M_0=M_1=k\) with \(f=0\), \(g=\id\). A morphism \(M\to I\) is given by a linear map \(a_0\colon M_0\to k\), with \(a_1=a_0g\); the condition \(a_1f=0\) holds because \(gf=0\). So \(I\) is injective. Its largest subobject in \(C\) is \((M_0=k,\,M_1=0)\), and the quotient is \((M_0=0,\,M_1=k)\). This is not \(ST(I)=S(k)\), so it is not closed.
\end{proof}

On scan~54 the final inference concerns preservation of injectives. We read the hypotheses on the ambient abelian category \(A\) as in Gabriel's theorem above, with arbitrary sums, exact filtered inductive limits and a generator. Indeed the largest subobject in~(a) must exist for all \(x\in A\), as on scan~46. For \(x\in C\) it would just be \(x\). With \(C\) thick and closed under inductive limits the sheet makes a further assertion. His conclusion is that \(T\) preserves injectives. Gabriel proves this under hypothesis~(iii). Part~(b) above shows why one needs a further hypothesis.

For modules over a commutative ring the question includes localization at a multiplicative set. The functor to modules over the localized ring is exact with fully faithful right adjoint given by restriction of scalars. It preserves injectives over a noetherian ring by the argument below. Schenzel and Simon \cite[\S\,4 and Example~4.5(A), arXiv:2003.07266v2]{SchenzelSimon2020} credit Dade \cite{Dade1981} with the negative result in general. Here is a verification for their explicit example.

Put \(R=k[[x,y]]\), with maximal ideal \(\mathfrak m\) and residue field \(k\). Let \(E\) be the injective hull of \(k\). In the ring \(B=R\ltimes E\) the ideal \(E\) has square zero. Multiplication followed by projection to \(E\) gives the pairing
\[
  ((a,e),(b,f))\longmapsto af+be .
\]
It identifies \(B\) as a \(B\)-module with \(\Hom_R(B,E)\). Indeed, write \(D=\Hom_R(-,E)\). The socle of \(E\) is \(k\) by essentiality, so evaluation \(M\to DDM\) is an isomorphism for \(M=k\) and hence by exactness and induction for every module of finite length. Each element of \(E\) is killed by some power of \(\mathfrak m\) by Matlis's lemma used below. Thus \(E\) is the union of the \(D(R/\mathfrak m^n)\), and applying \(D\) gives
\[
  \operatorname{End}_R(E)=\varprojlim_n R/\mathfrak m^n=R
\]
by scalar multiplication, as required for the pairing. Since restriction to \(R\) is exact, the right adjoint \(\Hom_R(B,-)\) carries \(E\) to an injective \(B\)-module. But inverting \((x,0)\) kills \(E\) and gives \(R_x\). The map \(yR_x\to R_x\) sending \(y\) to \(1\) cannot extend to \(R_x\), since \(R_x/(y)=k((x))\ne0\). Thus the localization of the injective \(B\)-module \(B\) fails to be injective even over the localized ring.

The proposition qualified in the margin is about two localizing subcategories \(C''\subset C'\) of an abelian category \(C\) with arbitrary sums, exact filtered inductive limits and a generator. For \(x\in C\) let \(\Gamma'(x)\) and \(\Gamma''(x)\) be the largest subobjects of \(x\) that belong to \(C'\) and to \(C''\). For sheaves on a space and closed subsets \(Z''\subset Z'\) these are the subsheaves of sections with support in \(Z'\) and in \(Z''\). He looks for the right derived functors of \(\Gamma'/\Gamma''\). This pointwise quotient is not left exact in general, and already
\[
  R^0(\Gamma'/\Gamma'')(x)=\Ker\bigl(\Gamma'(I^0)/\Gamma''(I^0)\to\Gamma'(I^1)/\Gamma''(I^1)\bigr),
\]
where \(0\to x\to I^0\to I^1\) starts an injective resolution, can differ from \(\Gamma'(x)/\Gamma''(x)\). Let \(\Lambda\colon C'\to C'\) be the composite of \(C'\to C'/C''\) with its right adjoint.

The notation in the transcription of scan~47 changes between the diagram and the closedness condition below it. We take \(C'/C''\), since \(C''\) is the subcategory killed. In fact \(C'\) has injective hulls by Lemma~\ref{lem:vi1-injectives-of-subcategory}. Each of its objects has a largest subobject in \(C''\), so \(C''\) is localizing in \(C'\) by Theorem~\ref{prop:vi1-gabriel-localization}. For the closedness test on that sheet one uses \(\Hom\) in \(C'\) and tests the arrows inverted in \(C'/C''\), as in Proposition~\ref{prop:vi1-closed-objects}.

\begin{proposition}\label{prop:vi1-gamma-quotient}
  The functors \(\Gamma'\), \(\Gamma''\) and \(\Lambda\) are left exact, and \(\Gamma'/\Gamma''\) carries monomorphisms to monomorphisms. There are natural monomorphisms
  \[
    \Gamma'(x)/\Gamma''(x)\longrightarrow R^0(\Gamma'/\Gamma'')(x)\longrightarrow\Lambda(\Gamma'(x)) .
  \]
  The second one is an isomorphism for all \(x\) if and only if condition~\textup{(iv)} of Proposition~\textup{\ref{prop:vi1-gabriel-injectives}} holds for \(C''\subset C'\). In particular it is one if the injective objects of \(C''\) are injective in \(C\), and it is not one in general.
\end{proposition}
\sourcecredit{\cite[cote~19, scans~47--48]{GrothCote19}. The isomorphism bears a question mark. The margin sets aside the general claim and retains the case where injectives of \(C''\) remain injective in \(C\).}

\begin{proof}
  \(\Gamma'\) and \(\Gamma''\) are composites of an exact inclusion and its right adjoint, and \(\Lambda\) is the composite of an exact functor and its right adjoint. So they are left exact. If \(x\subset y\), then \(\Gamma''(x)=\Gamma'(x)\cap\Gamma''(y)\), so \(\Gamma'(x)/\Gamma''(x)\subset\Gamma'(y)/\Gamma''(y)\).

  For every \(y\) the object \(\Gamma'(y)/\Gamma''(y)\) has no subobject in \(C''\) except \(0\), so it is contained in \(\Lambda(\Gamma'(y))\). Applying this to \(I^0\) and \(I^1\) and using that \(\Lambda\Gamma'\) is left exact we get the two monomorphisms. If (iv) holds for \(C''\subset C'\), then \(\Gamma'(I)/\Gamma''(I)=\Lambda(\Gamma'(I))\) for every injective \(I\), because \(\Gamma'(I)\) is an injective object of \(C'\), and the second monomorphism is an isomorphism for every \(x\). Conversely, every injective object of \(C'\) has the form \(\Gamma'(I)\) by Lemma~\ref{lem:vi1-injectives-of-subcategory}, and \(R^0(\Gamma'/\Gamma'')(I)=\Gamma'(I)/\Gamma''(I)\). So if the second monomorphism is an isomorphism for \(x=I\), then \(\Gamma'(I)/\Gamma''(I)\) is closed for \(C''\) in \(C'\).

  Write \(F=\Gamma'/\Gamma''\). Both monomorphisms are always \(C''\)-isomorphisms. Indeed their composite is induced by the unit on \(\Gamma'(x)\), and its cokernel belongs to \(C''\). The two cokernels are a subobject and a quotient of this one. This proves part~(b) of the corollary on scan~48 without an extra hypothesis. For part~(a), \(R^0F(x)\) is \(C''\)-closed precisely when the second arrow is invertible, since its target is closed. Closedness gives the same test in \(C'\) and in \(C\). In the extension criterion every middle term lies in \(C'\) by thickness.

  If the injective objects of \(C''\) are injective in \(C\), they are injective in \(C'\), and (i) holds for \(C''\subset C'\). For \(C'=C\), Counterexample~\ref{ce:vi1-gabriel-prufer}(c) shows that the second monomorphism need not be an isomorphism.
\end{proof}

The first arrow too can be strict. Take \(C'=C\) in the notation of the proposition and \(C''\) the torsion groups in the category of abelian groups. In this example from Gemini~4 Neon (extra high effort), \(F(\Z)=\Z\). This group receives only the zero map from a torsion group, yet multiplication by \(p\) exhibits a nonsplit extension of \(\Z/p\Z\) by \(\Z\) for each prime \(p\). In the injective resolution
\[
  0\longrightarrow\Z\longrightarrow\mathbb{Q}\longrightarrow\mathbb{Q}/\Z\longrightarrow0
\]
both terms after \(\Z\) are divisible. Applying \(F\) gives \(R^0F(\Z)=\mathbb{Q}\), with comparison maps \(\Z\hookrightarrow\mathbb{Q}\xrightarrow{\sim}\mathbb{Q}\). Here localization is rationalization. Torsion groups are stable under injective hulls, since a nontorsion element would generate a subgroup disjoint from the given essential subobject. For instance the hull of \(\Z/p\Z\) is the Pr\"ufer group \(\mathbb{Q}_p/\Z_p\), divisible with its unique subgroup of order \(p\) essential.

One can see the two failures in the same category in Counterexample~\ref{ce:vi1-gabriel-prufer}(c), again with \(C'=C\) and now \(C''\) defined by \(M_1=0\). Write \(X=(0,k)\) and \(Y=S(k)\). The map \(Y\to I\) which is the identity in degree zero and zero in degree one gives
\[
  0\longrightarrow X\longrightarrow Y\longrightarrow I .
\]
This begins an injective resolution, since \(S\) is right adjoint to the exact functor \(T\). Indeed the largest subobject of \(Y\) supported in degree zero is zero. We have \(F(Y)=Y\), \(F(I)=X\) and the induced map is zero. At \(X\) the comparisons therefore read \(X\hookrightarrow Y\xrightarrow{\sim}Y\), while at \(I\) they read \(X\xrightarrow{\sim}X\hookrightarrow Y\).

The hypothesis in the margin holds in two familiar settings. For sheaves of abelian groups on a space and the subcategory of those with support in a closed subset \(Z\), the functor \(i_*\) has the exact left adjoint \(i^*\), so it carries injective sheaves to injective sheaves. For a localizing subcategory of modules over a commutative noetherian ring \(R\), take a module \(M\) in the subcategory. By Matlis \cite[Theorem~2.5, Proposition~3.1 and Lemma~3.2(1)]{Matlis1958} its injective hull is a direct sum of hulls \(E(R/\mathfrak p)\) for prime ideals \(\mathfrak p\). In each summand the copy of \(R/\mathfrak p\) meets \(M\) nontrivially. Each nonzero element of that intersection generates a copy of \(R/\mathfrak p\), so this module belongs to the subcategory. Every nonzero element of \(E(R/\mathfrak p)\) has \(\mathfrak p\)-primary annihilator. Its cyclic submodule is killed by a power of \(\mathfrak p\) and the filtration by powers of \(\mathfrak p\) has finitely generated \(R/\mathfrak p\)-modules as factors. Thus every such cyclic submodule belongs to the subcategory, and so does their sum. This proves~(iii). In particular the injective hull preserves the condition of having support in a given set closed under specialization.

\section{The theorem of Artin and Cartier}\label{sec:vi1-artin-gluing}

Let \(\varphi\colon C'\to C''\) be a functor. We write \(\Gl(\varphi)\) for the category of the triples \((G,H,u)\), where \(G\in C'\), \(H\in C''\), and \(u\colon H\to\varphi(G)\) is a morphism. A morphism \((G,H,u)\to(G_1,H_1,u_1)\) is a pair of morphisms \(a\colon G\to G_1\), \(b\colon H\to H_1\) with \(u_1b=\varphi(a)u\). We say that \(\Gl(\varphi)\) is obtained by \emph{gluing} \(C'\) and \(C''\) along \(\varphi\).

\begin{theorem}[Artin, Cartier]\label{thm:vi1-artin-gluing}
  Let \(C\) be a category with finite limits, and let \(i^*\colon C\to C'\) and \(j^*\colon C\to C''\) be left exact functors that have fully faithful right adjoints \(i_*\) and \(j_*\). Suppose that \(i^*j_*(H)\) is a final object for every \(H\in C''\), and put \(\varphi=j^*i_*\). The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item a morphism of \(C\) is an isomorphism if its images under \(i^*\) and \(j^*\) are isomorphisms;
    \item for every \(F\in C\) the square
    \begin{equation}\label{eq:vi1-gluing-square}
      \begin{tikzcd}[column sep=large, row sep=small]
        F \arrow[r]\arrow[d] & i_*i^*F \arrow[d]\\
        j_*j^*F \arrow[r] & j_*j^*i_*i^*F
      \end{tikzcd}
    \end{equation}
    is cartesian;
    \item the functor \(\theta\colon C\to\Gl(\varphi)\), \(F\mapsto(i^*F,\,j^*F,\,j^*F\to j^*i_*i^*F)\), is an equivalence.
  \end{enumerate}
  Conversely, if \(C'\) and \(C''\) have finite limits and \(\varphi\) is left exact, then \(C=\Gl(\varphi)\) is of this kind, with
  \[
    i_*(G)=(G,\varphi(G),\id),\qquad j_*(H)=(e,H,H\to e),
  \]
  where \(e\) denotes final objects.
\end{theorem}
\sourcecredit{\cite[cote~19, scans~55, 57--58]{GrothCote19}. The initial before Cartier on scan~57 is uncertain between R and P. Condition~\textup{(b)} is his condition~d\('\)). For topoi this is SGA~4 \cite[IV, 9.5.4]{SGA4}; see also Wraith \cite{Wraith1974}. It is the case of Theorem~\ref{thm:vi1-two-factors} in which one of the two functors is constant.}

\begin{proof}
  (a)\(\Rightarrow\)(c). The functor \((i^*,j^*)\colon C\to C'\times C''\) is left exact and conservative, so Theorem~\ref{thm:vi1-two-factors}(d) applies. The functor \(\varphi'=i^*j_*\) has final objects as its values. So the morphism \(u'\) and the two conditions~\eqref{eq:vi1-two-factor-circuits} contain no information, and what remains is a triple \((G,H,u)\).

  (c)\(\Rightarrow\)(b). In \(\Gl(\varphi)\) finite limits are formed in \(C'\) and \(C''\), since \(\varphi\) is left exact. The fiber product of \(i_*(G)=(G,\varphi(G),\id)\) and \(j_*(H)=(e,H)\) over \(j_*\varphi(G)=(e,\varphi(G))\) is \((G\times_ee,\,\varphi(G)\times_{\varphi(G)}H)=(G,H)\).

  (b)\(\Rightarrow\)(a). If \(i^*\) and \(j^*\) carry \(F\to F_1\) to isomorphisms, the arrows between the other three corners of the two squares are isomorphisms, so \(F\to F_1\) is an isomorphism.

  For the converse, the adjunctions are easy to verify: a morphism \((G_1,H_1,u_1)\to(G,\varphi(G),\id)\) is determined by its component \(a\colon G_1\to G\), the other one being \(\varphi(a)u_1\), and a morphism \((G_1,H_1,u_1)\to(e,H)\) is a morphism \(H_1\to H\). Clearly (a) holds.
\end{proof}

So \(F\) is recovered from the triple \((G,H,u)\) as the fiber product \(i_*(G)\times_{j_*\varphi(G)}j_*(H)\). In the example of the introduction \(C'\) and \(C''\) are the categories of sheaves on \(U\) and on \(Y\). The functor \(\varphi\) sends \(G\) to the sheaf on \(Y\) whose stalk at \(y\) is the inductive limit of the sets \(G(V\cap U)\), where \(V\) runs through the neighborhoods of \(y\) in \(X\).

On the two-point space with just one nonempty proper open \(U\), both \(G\) and \(H\) are sets. The only neighborhood of the closed point is \(X\) itself, so \(u\) is the restriction \(F(X)\to F(U)\). For two sets of two elements, a constant map and a bijection give nonisomorphic sheaves with the same two restrictions \(G,H\).

\begin{correction}[Scan~57]\label{corr:vi1-gluing-hypotheses}
  One can see exactly which limits are needed for the equivalence. Retain the adjunctions with fully faithful right adjoints and the condition on \(i^*j_*\). Suppose that for each \(u\colon H\to\varphi(G)\) the pullback
  \[
    P(u)=i_*G\times_{j_*\varphi(G)}j_*H
  \]
  exists and is preserved by both restrictions. The maps to the base are the unit at \(i_*G\) and \(j_*u\). Under \(i^*\) this is a pullback over a final object with one leg invertible, giving \(G\). Under \(j^*\) it is the pullback of \(\id_{\varphi(G)}\) along \(u\), giving \(H\) with first projection \(u\). Thus \(\theta P\) is naturally isomorphic to the identity. For every \(F\) the units give \(F\to P(\theta F)\), which becomes invertible under each restriction by the adjunction identities. So~\textup{(a)} of Theorem~\ref{thm:vi1-artin-gluing} gives~\textup{(b)} and the equivalence.

  On scan~57 Grothendieck assumes that equalizers exist and both restrictions preserve them. To construct \(P(u)\) in this way it suffices to add existence and preservation of the mixed products \(i_*G\times j_*H\). Equalize the two arrows from this product to \(j_*\varphi(G)\) obtained from its projections. Under \(i^*\) the arrows coincide. Under \(j^*\) their equalizer is the graph of \(u\) in \(\varphi(G)\times H\).

  The preservation of mixed products enters the calculation of \(f^*f_*\) on that sheet. With equalizers alone, even cartesianness of the squares for all \(F\) need not give all triples. Let \(C\) be the ordered set with the elements \(p<g<1\) and \(p<h<1\), where \(g\) and \(h\) are not comparable, and let \(C'=\{p,g,1\}\) and \(C''=\{h,1\}\). Let \(i^*\) carry an element \(x\) of \(C\) to the smallest \(y\in C'\) with \(x\le y\), and define \(j^*\) in the same way for \(C''\). The right adjoints are the inclusions, and the pairs of restrictions of \(p,g,h,1\) are respectively \((p,h),(g,1),(1,h),(1,1)\). Hence the restrictions are jointly conservative. Equalizers are identities. The squares~\eqref{eq:vi1-gluing-square} are cartesian since each element is the meet of its two restrictions. But \(\varphi(p)=h\) and \(\varphi(g)=\varphi(1)=1\), so \(\Gl(\varphi)\) has five elements, and \(C\) has four. The triple with \(G=g\) and \(H=h\) does not come from \(C\), since \(g\wedge h=p\) and \(i^*(p)=p\neq g\).
\end{correction}

\begin{corollary}\label{cor:vi1-gluing-limits}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(C'\) and \(C''\) have inductive limits of a certain type, so has \(\Gl(\varphi)\), and they are formed componentwise. If \(C'\) and \(C''\) have projective limits of a certain type and \(\varphi\) preserves them, the same holds for \(\Gl(\varphi)\).
    \item Let \(C'\) and \(C''\) be topoi. Then \(\Gl(\varphi)\) is a topos, and \(i^*\), \(j^*\) are inverse image functors of morphisms of topoi, if and only if \(\varphi\) is left exact and accessible. In this case \(C'\) is an open subtopos of \(\Gl(\varphi)\), and \(C''\) is the closed subtopos complementary to it.
  \end{enumerate}
\end{corollary}
\sourcecredit{\cite[cote~19, scan~69]{GrothCote19} for~\textup{(a)}. Part~\textup{(b)} is SGA~4 \cite[IV, 9.5.4]{SGA4}. His deleted question on scan~79, for which left exact functors gluing is possible, is answered by it.}

\begin{proof}
  (a) For a system \((G_i,H_i,u_i)\) the morphisms \(H_i\to\varphi(G_i)\to\varphi(\colim G_i)\) define a morphism \(\colim H_i\to\varphi(\colim G_i)\), and this gives the inductive limit. As on scan~69, it suffices that the two component colimits of this particular diagram exist. If \(\varphi\) preserves the projective limit, the morphisms \(\lim H_i\to H_i\to\varphi(G_i)\) define a morphism \(\lim H_i\to\varphi(\lim G_i)\).

(b) \(\Gl(\varphi)\) is the category of coalgebras of the comonad on \(C'\times C''\) with the functor \((G,H)\mapsto(G,\varphi(G)\times H)\). The counit projects to \((G,H)\), and comultiplication repeats the factor \(\varphi(G)\) by its diagonal. The counit law forces a structure map to have the form \((\id_G,(u,\id_H))\), and coassociativity then repeats \(u\) on both sides. This functor is left exact if and only if \(\varphi\) is, and accessible if and only if \(\varphi\) is. Indeed products commute with limits and finite products with filtered colimits in a topos. For the reverse implications take \(H=e\) and project to the second factor. So the first part of (b) is Theorem~\ref{thm:vi1-coalgebra-topos}(a). Let \(O=(e,\emptyset)\), a subobject of the final object \((e,e)\). The objects over \(O\) are the triples \((G,\emptyset)\), so \(\Gl(\varphi)_{/O}\cong C'\), and the inverse image functor \(F\mapsto F\times O\) becomes \(i^*\). The complementary closed subtopos consists of the \(F\) for which \(F\times O\to O\) is an isomorphism, that is, \(G=e\). These are the objects \(j_*(H)\).
\end{proof}

Chapter~\ref{ch:vi5-presheaf-duality} calls \(\Gl(f_*)\) the mapping cone of a morphism of topoi \(f\colon X_0\to X_1\), following Grothendieck. There and in SGA~4 the open immersion is denoted by \(j\) and the closed one by \(i\), reversing the letters here. The universal property is that of a cylinder. Indeed a morphism to a topos \(T\) gives two morphisms \(g_r\colon X_r\to T\) and a transformation \(g_1^*\to f_*g_0^*\), or equivalently \(f^*g_1^*\to g_0^*\). Conversely these data give an inverse image functor into the triples, since finite limits and all small colimits are formed componentwise \cite[IV, Exercise~9.5.11, pp.~471--472]{SGA4}.

\subsection*{When is the glued category a category of presheaves?}

Let \(D\) be small and \(\varphi\colon\widehat D\to\Set\) any functor. Then \(\Gl(\varphi)\) is a category of presheaves if and only if \(\varphi\) preserves small connected projective limits \cite{CarboniJohnstone1995,CarboniJohnstone2004}. We give the argument for this case. For the construction in one direction see Leinster \cite[Proposition~C.3.4, p.~319]{Leinster2004}, who treats presheaves on both sides and refers to Carboni and Johnstone, 4.4(v).

Suppose first that \(\varphi\) preserves these limits. For \(a\in\varphi(1)\) let \(\varphi_a(G)\) be the fiber at \(a\) of \(\varphi(G)\to\varphi(1)\). This functor preserves all small limits. Indeed adjoin a final vertex with value \(1\) to any diagram, even the empty one. The enlarged diagram is connected and has the same limit. After applying \(\varphi\), take the fiber at \(a\) of the projection to the value at the new vertex. Thus \(\varphi_a\) is represented by some \(A_a\) by \cite[I, 8.12.7 and 8.12.9]{SGA4}. The required small cogenerating family is obtained by applying the right adjoints of the evaluations at the objects of \(D\) to a two-element set.

Now \(u\colon H\to\varphi(G)\) amounts to a family of sets \(H_a\) with maps
\[
  H_a\longrightarrow\Hom_{\widehat D}(A_a,G).
\]
Enlarge \(D\) by one object \(d_a\) for each \(a\), with arrows \(d\to d_a\) indexed by \(A_a(d)\). Precomposition acts by restriction in \(A_a\), and only the identity leaves \(d_a\). A presheaf on the enlarged category is exactly such a triple. It takes the value \(H_a\) at \(d_a\), and its restrictions along the new arrows are the displayed maps evaluated on elements of \(A_a(d)\). Maps of presheaves give precisely the morphisms of triples.

Conversely, suppose \(\Gl(\varphi)\) is a category of presheaves. For each \(a\in\varphi(1)\) write \(E=(1,\{*\},a)\) as a colimit of representables in such a presentation. By~\textup{(a)} of Corollary~\ref{cor:vi1-gluing-limits}, some representable \(P=(A,S,v)\) mapping to \(E\) has \(S\ne\emptyset\). The functor \(\Hom(P,-)\) preserves all small colimits. Express \(P\) as the union of the triples \((A,\{s\},v(s))\) for \(s\in S\), glued along \((A,\emptyset)\). Its identity therefore factors through a single one of them. Hence \(S\) has one element, with image \(b\in\varphi_a(A)\).

For \(t\in\varphi_a(G)\) the pushout
\[
 (G,\{*\},t)\amalg_{(G,\emptyset)}(1,\emptyset)
\]
is \(E\). There is just one map from \(P\) to \(E\), and none to either triple with empty second component. Consequently there is just one map from \(P\) to \((G,\{*\},t)\). Thus \(f\mapsto\varphi(f)(b)\) identifies \(\Hom(A,G)\) with \(\varphi_a(G)\), naturally in \(G\). A sum of representable functors preserves connected limits, since every compatible family has a common summand index. This proves the assertion, including the case \(\varphi(1)=\emptyset\), when \(\varphi\) is constantly empty.

For example, the constant functor with value a two-element set gives a presheaf category. Its second projection \(j^*\) takes the final triple to a two-element set. This explains the condition on the two projections in Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)}.

\section{The six functors in the abelian case}\label{sec:vi1-abelian-gluing}

From now on \(C\) is an abelian category and \(C''\subset C\) a thick subcategory. We write \(j_*\colon C''\to C\) for the inclusion and \(i^*\colon C\to C'\) for the exact functor to the quotient \(C'=C/C''\). So \(i^*j_*=0\). Up to four further functors may exist:
\[
  i_!\dashv i^*\dashv i_*,\qquad j^*\dashv j_*\dashv j^! .
\]
For sheaves of abelian groups on \(X=U\cup Y\), \(i_!\) is the extension by zero and \(j^!\) gives the sections with support in \(Y\). In the next statement we do not suppose that all of them exist.

\begin{proposition}\label{prop:vi1-recollement-adjoints}
  \leavevmode
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(i^*\) has a left adjoint \(i_!\), then \(j_*\) has a left adjoint \(j^*\). The functor \(i_!\) is fully faithful, \(j^*\) is a localization in the categorical sense, \(j^*i_!=0\), and for every \(F\in C\) there is an exact sequence
    \[
      i_!i^*F\longrightarrow F\longrightarrow j_*j^*F\longrightarrow0 .
    \]
    \item If \(i^*\) has a right adjoint \(i_*\), then \(j_*\) has a right adjoint \(j^!\). The functor \(i_*\) is fully faithful, \(j^!i_*=0\), and for every \(F\in C\) there is an exact sequence
    \[
      0\longrightarrow j_*j^!F\longrightarrow F\longrightarrow i_*i^*F .
    \]
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scan~59, Prop.~1]{GrothCote19}. The adjunctions at the top fix the categories in the diagram below them. In particular \(j^!i_*\) takes values in \(C''\). Compare Franjou and Pirashvili \cite[Introduction and Propositions~4.1--4.2]{FranjouPirashvili2004}, who assume the whole recollement and write \(i\) for our \(j\) and \(j\) for our \(i\).}

\begin{proof}
  Part (b) is (a) for the opposite categories. In (a), \(i_!\) is fully faithful by Proposition~\ref{prop:vi1-idempotent-localization}, so \(i^*\) carries \(i_!i^*F\to F\) to an isomorphism, and its cokernel \(Q(F)\) belongs to \(C''\). For \(H\in C''\) every morphism \(F\to j_*H\) vanishes on the image of \(i_!i^*F\), because \(\Hom_C(i_!i^*F,j_*H)=\Hom_{C'}(i^*F,i^*j_*H)=0\). So it factors uniquely through \(Q(F)\), and \(F\mapsto Q(F)\) is left adjoint to \(j_*\). As \(j_*\) is fully faithful, \(j^*\) is a localization. Its exactness is a further condition. Finally \(\Hom_{C''}(j^*i_!G,H)=\Hom_{C'}(G,i^*j_*H)=0\).
\end{proof}

One cannot always write a zero on the left of the first sequence. The next theorem says when this is possible.

\begin{theorem}\label{thm:vi1-abelian-recollement}
  For a thick subcategory \(C''\) of an abelian category \(C\) the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(j_*\) has a left adjoint \(j^*\), and \(j^*\) is exact;
    \item \(i^*\) has a left adjoint \(i_!\), and every subobject of an object \(i_!(G)\) is isomorphic to an object of this form;
    \item \(i^*\) has a left adjoint \(i_!\), and \(i_!i^*F\to F\) is a monomorphism for every \(F\in C\).
  \end{enumerate}
  If they hold, there is for every \(F\in C\) a functorial exact sequence
  \[
    0\longrightarrow i_!i^*F\longrightarrow F\longrightarrow j_*j^*F\longrightarrow0 ,
  \]
  the functor \(i_!\) is exact, and it identifies \(C'\) with the thick subcategory \(\Ker(j^*)\) of \(C\). So \(C''\) is the quotient of \(C\) by \(C'\), as \(C'\) is the quotient of \(C\) by \(C''\).
\end{theorem}
\sourcecredit{\cite[cote~19, scans~60--64, Corollaries~1 and~2]{GrothCote19}. When \(i_!\) is given, compare Feng and Zhang \cite[Proposition~3.2(4), especially (i) and (iv), and the dual Proposition~3.1]{FengZhang2018}, again with \(i,j\) interchanged.}

The distinction between the two corollaries matters. Scans~60--61 assume that \(i_!\) exists. Thus the appeal to them at the foot of scan~62 still leaves its existence in~\textup{(i)} to prove. The cancelled list on scan~63 interchanges the letters a and b of scan~62. The English argument that follows it constructs the missing adjoint. We use its kernel \(\tau\) below.

\begin{proof}
  (ii)\(\Rightarrow\)(iii). Let \(N\) be the kernel of \(i_!i^*F\to F\). Then \(i^*N=0\), since \(i^*\) is exact and carries this morphism to an isomorphism. By (ii), \(N\cong i_!(G)\) for some \(G\), and \(G\cong i^*i_!(G)\cong i^*N=0\). So \(N=0\).

  (iii)\(\Rightarrow\)(i). The functor \(j^*\) exists and is right exact. We show that it preserves monomorphisms. Let \(K\) be the complex \(0\to F'\to F\to F''\to0\) given by a short exact sequence. By (iii) and Proposition~\ref{prop:vi1-recollement-adjoints} there is an exact sequence of complexes \(0\to i_!i^*K\to K\to j_*j^*K\to0\). As \(K\) has no cohomology, the kernel of \(j_*j^*F'\to j_*j^*F\) is isomorphic to the cohomology of \(i_!i^*F'\to i_!i^*F\to i_!i^*F''\) in the middle. This is zero, because \(i^*\) is exact and \(i_!\) is right exact. The functor \(j_*\) is exact and fully faithful, so \(j^*F'\to j^*F\) is a monomorphism.

  (i)\(\Rightarrow\)(iii). If \(i_!\) is given, scan~61 has a short argument. For \(N\) as above we have \(i^*N=0\) and \(j^*N\subset j^*i_!i^*F=0\). Thus \(N\cong j_*j^*N=0\).

  To obtain \(i_!\) from~\textup{(i)} alone, let \(\tau(F)\) be the kernel of \(F\to j_*j^*F\). This morphism is an epimorphism. For its image belongs to \(C''\), so the morphism from \(F\) to the image factors through \(j_*j^*F\), and this gives a right inverse of the inclusion of the image in \(j_*j^*F\). Applying the exact functor \(j^*\) to \(0\to\tau(F)\to F\to j_*j^*F\to0\) we get \(j^*\tau(F)=0\). So \(\Hom_C(\tau(F),j_*H)=0\) for \(H\in C''\). Also \(\Ext^1_C(\tau(F),j_*H)=0\). For if \(0\to j_*H\to E\to\tau(F)\to0\) is exact, then \(H\to j^*E\) is an isomorphism, and \(E\to j_*j^*E\cong j_*H\) splits the sequence. By Proposition~\ref{prop:vi1-closed-objects} for the opposite category,
  \[
    \Hom_C(\tau(F),F_1)\cong\Hom_{C'}(i^*\tau(F),i^*F_1)\cong\Hom_{C'}(i^*F,i^*F_1)
  \]
  for all \(F_1\in C\). Here the source in the last Hom is \(i^*F\), as in the first of the two Hom formulas on scan~63 with variables \(F',F\) in place of \(F,F_1\). Every object of \(C'\) is isomorphic to some \(i^*F\). By Yoneda the representing objects therefore define a functor \(i_!\) left adjoint to \(i^*\). The inclusion \(\tau(F)\to F\) corresponds to \(\id_{i^*F}\), since the second isomorphism uses the image of that inclusion under \(i^*\). Thus the inclusion is the counit.

  Now suppose that (i) and (iii) hold. The exact sequence of the theorem is that of Proposition~\ref{prop:vi1-recollement-adjoints}. It shows that \(j^*F=0\) if and only if \(F\cong i_!i^*F\), so \(i_!\) identifies \(C'\) with \(\Ker(j^*)\). This is a thick subcategory because \(j^*\) is exact. Hence (ii) holds. A functor from \(C'\) to \(C\) that identifies \(C'\) with a thick subcategory is exact. Finally \(j^*\) is an exact localization with kernel \(C'\). The two kernels are thus as in the table on scan~64. In the first line of the corresponding pair on scan~61 one must read the image of \(j_*\) for the kernel of \(i^*\).
\end{proof}

\begin{example}\label{ex:vi1-shriek-exact-not-enough}
  It is not enough to suppose that \(i_!\) is exact. He notes this for the situation dual to localization of modules \cite[scans~61, 66]{GrothCote19}. Let \(A\) be a commutative ring with a multiplicative subset \(S\), and let \(C''\) be the category of \(A\)-modules in which every element is killed by an element of \(S\). Then \(i^*\) is the functor \(F\mapsto S^{-1}F\), its right adjoint \(i_*\) is exact, and \(j^!(F)\) is the submodule of the elements killed by elements of \(S\). On scan~66 this last functor is written with a lower shriek. The local condition in its description is essential. For a discrete valuation ring \(A\) take the powers of a uniformizer \(\pi\) and write \(K=A[1/\pi]\). Applying \(j^!\) to
  \[
    0\longrightarrow A\longrightarrow K\longrightarrow K/A\longrightarrow0
  \]
  gives zero on the first two terms and \(K/A\) on the third. Each class is killed by some power of \(\pi\), but no single power kills them all. This proves both the failure of exactness and the failure of surjectivity of the unit at \(A\). In the opposite category of the category of \(A\)-modules one obtains an exact \(i_!\) and a functor \(j^*\) that is not exact. For \(A=\Z\) and \(S=\Z\smallsetminus\{0\}\) this is, by Pontryagin duality, the category of compact Hausdorff abelian groups. Here \(j^*\) sends \(B\) to \(B/B^0\), its group of connected components. Indeed every character of finite order kills \(B^0\). Conversely \(B/B^0\) is profinite, so each of its characters has finite image. Its kernel contains an open subgroup, by taking a neighborhood of \(1\) in the circle containing no nontrivial subgroup. Thus the dual of the quotient map is the inclusion of the torsion subgroup of \(\widehat B\). See Dikranjan \cite[Corollary~11.3.6 and Theorem~12.5.4]{Dikranjan2018Groups}.
\end{example}

If the conditions of the theorem hold and \(i_*\) exists too, one is in the situation of Section~\ref{sec:vi1-artin-gluing}. He calls it the ``standard'' situation defined by a left exact functor.

\begin{corollary}\label{cor:vi1-standard-situation}
  Let \(i^*\colon C\to C'\) be an additive functor between abelian categories that has a fully faithful right adjoint \(i_*\). The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(i^*\) has a left adjoint \(i_!\), and every subobject of an object \(i_!(G)\) is isomorphic to an object of this form;
    \item \(i^*\) is exact, and the inclusion \(j_*\) of the category \(C''=\Ker(i^*)\) in \(C\) has an exact left adjoint \(j^*\);
    \item there are an abelian category \(C''\), a left exact functor \(\varphi\colon C'\to C''\), and an equivalence of \(C\) with \(\Gl(\varphi)\) that carries \(i^*\) to the functor \((G,H,u)\mapsto G\).
  \end{enumerate}
\end{corollary}
\sourcecredit{\cite[cote~19, scans~65, 67]{GrothCote19}. For the line on scan~65 Claude Opus~5.6 (effort max) suggests a reference to Michael Artin. The name is uncertain. Theorem~\ref{thm:vi1-artin-gluing} supplies the equivalence in~\textup{(c)}.}

\begin{proof}
  (a)\(\Rightarrow\)(b). The functor \(i^*\) is exact, since it has adjoints on both sides, and it is a localization by Proposition~\ref{prop:vi1-idempotent-localization}. So \(C'=C/C''\), and Theorem~\ref{thm:vi1-abelian-recollement} applies.

  (b)\(\Rightarrow\)(c). We verify condition~(a) of Theorem~\ref{thm:vi1-artin-gluing}. The kernel and the cokernel \(F\) of a morphism that \(i^*\) and \(j^*\) make invertible satisfy \(i^*F=0\) and \(j^*F=0\). The first equation gives \(F\cong j_*H\), and then \(H\cong j^*j_*H\cong j^*F=0\).

  (c)\(\Rightarrow\)(a). In \(\Gl(\varphi)\) the functor \(i_!(G)=(G,0,0)\) is left adjoint to \(i^*\), and a subobject of \((G,0,0)\) has the form \((G_1,0,0)\).
\end{proof}

For a left exact \(\varphi\) between abelian categories the gluing is itself abelian. Indeed \(\varphi\) preserves zero and binary products and hence addition. The triples form an additive category. By Corollary~\ref{cor:vi1-gluing-limits}(a), kernels and cokernels are computed on the two components. Thus the comparison of coimage with image is invertible on both components and so is invertible in \(\Gl(\varphi)\).

In \(\Gl(\varphi)\) all functors can be written down. The cancelled working on scan~68 counts twelve of them.
\[
  \begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
    i^*(G,H,u)=G & i_!(G)=(G,0,0) & i_*(G)=(G,\varphi(G),\id)\\[2pt]
    j_*(H)=(0,H,0) & j^*(G,H,u)=H & j^!(G,H,u)=\Ker(u)\\[2pt]
    \multicolumn{3}{@{}l@{}}{i_!i^*,\quad i_*i^*,\quad j_*j^*,\quad j_*j^!\ \text{ from \(C\) to \(C\),}\qquad \varphi=j^*i_*,\qquad j_*\varphi .}
  \end{array}
\]
One reads off that \(i^*j_*=0\), \(j^*i_!=0\), \(j^!i_*=0\) and \(j^!i_!=0\), as he notes on scan~59. The last vanishing here uses the form of \(i_!\) in the glued category.

\begin{correction}[Scan~65]\label{corr:vi1-recollement-conditions}
  On scan~65 the diagram under the proposed equivalence starts with \(j^!\) exact, \(i_*\) exact and \(\varphi\) exact. At the bottom it asks for \(F\to i_*i^*F\) to be surjective. A condition between the two rows is hard to read. Following the dual corollary on scan~61, we test closure of the image of \(i_*\) under quotients. The reading as a thick image suggested by Claude Opus~5.6 gives the same answer.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item In \(\Gl(\varphi)\) each of the following is equivalent to \(\varphi=0\). One can require exactness of \(j^!\), closure of the essential image of \(i_*\) under quotients, closure under subobjects, thickness of that image, or surjectivity of the unit \(F\to i_*i^*F\) for every \(F\). In this case \(C\) is the product \(C'\times C''\).
    \item \(i_*\) is exact if and only if \(\varphi\) is exact.
    \item The conditions in~\textup{(a)} imply those in~\textup{(b)}, and the converse is false. For \(C'=C''\ne0\) and \(\varphi=\id\), \(C\) is the category of morphisms of \(C'\). Here \(i_*(G)=(\id\colon G\to G)\) is exact, and \(\varphi\neq0\).
  \end{enumerate}
\end{correction}
\sourcecredit{For the splitting of a recollement when \(j^*\) and \(j^!\) are both exact, see Feng and Zhang \cite[Theorem~1.1 and Lemma~3.4]{FengZhang2018}. The functor \(j^*\) is always exact in \(\Gl(\varphi)\).}

\begin{proof}
  (a) If \(\varphi=0\), then \(C=C'\times C''\), and all the conditions in~(a) hold. For \(G\in C'\) there is the exact sequence
  \[
    0\to(G,0,0)\to(G,\varphi(G),\id)\to(0,\varphi(G),0)\to0 .
  \]
  The functor \(j^!\) carries its terms to \(0\), \(0\) and \(\varphi(G)\). So if \(j^!\) is exact, then \(\varphi(G)=0\). The quotient \((0,\varphi(G),0)\) can belong to the image of \(i_*\) only if it is zero, by its first component. The subobject \((G,0,0)\) of \(i_*(G)\) is isomorphic to an object \(i_*(G_1)\) only if \(\varphi(G)=0\). For \(F=(G,0,0)\) the morphism \(F\to i_*i^*F\) is the first morphism of the sequence, and it is an epimorphism only if \(\varphi(G)=0\).

  (b) A sequence in \(\Gl(\varphi)\) is exact if and only if its components in \(C'\) and in \(C''\) are exact, and \(i_*(G)=(G,\varphi(G),\id)\). Part (c) follows by taking the identity functor as indicated.
\end{proof}

The ambiguity of the middle line on scan~65 has a mathematical consequence. If the requirement is that \(i_*\) carry every thick subcategory to a thick image, taking the whole source gives~(a), and conversely this property holds in the product. For \(j_*\) it holds throughout, since \(j_*\) is the inclusion of a thick subcategory. It would then give no reason for the last arrow of the diagram.

There is also a direct proof of splitting starting with the thick inclusion \(j_*\) alone and both its adjoints exact. The counit \(j_*j^!F\to F\) is monic, by the image argument dual to the one for the unit above. Its composite with the epic unit \(F\to j_*j^*F\) is an isomorphism. Indeed the corresponding map \(j^!F\to j^*F\) is monic by applying \(j^*\) to the counit and epic by applying \(j^!\) to the unit. The triangle identities identify the two maps. This splits \(F\) naturally into \(j_*j^!F\) and the kernel of the unit. These summands belong to \(j_*C''\) and \(\Ker j^*\simeq C'\), respectively, with no morphisms in either direction by adjunction and \(j^!\cong j^*\).

\subsection*{Does \texorpdfstring{\(j^*\)}{j*} determine \texorpdfstring{\(i_!\)}{i!}?}

Scan~59 asks whether \(i_!\) must exist whenever \(j^*\) does. In the English formulation on scan~63, \(j^*\) need not be exact. If \(j^*\) is exact, the answer is yes by Theorem~\ref{thm:vi1-abelian-recollement}. In a Grothendieck abelian category the question becomes one about products. Existence of \(j^*\) tests products of objects in \(C''\). Existence of \(i_!\) tests the images in the quotient of products of arbitrary objects of \(C\).

\begin{theorem}\label{thm:vi1-existence-of-shriek}
  Let \(C\) be an abelian category with arbitrary sums, exact filtered inductive limits and a generator, and let \(C''\) be a thick subcategory.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(j^*\) exists if and only if \(C''\) is closed under products in \(C\). In this case \(i_*\) and \(j^!\) exist too.
    \item \(i_!\) exists if and only if \(i^*\) carries every small product to a product in \(C'\).
    \item If products are exact in \(C\), for example if \(C\) is the category of modules over a ring, then \(i_!\) exists if and only if \(j^*\) exists.
    \item Let \(C\) be the category of the systems \((G,H,(f_n)_{n\in\mathbb N})\), where \(G\) and \(H\) are vector spaces over a field \(k\) and the \(f_n\colon G\to H\) are linear maps such that for every \(g\in G\) almost all \(f_n(g)\) are zero. Let \(C''\) be the subcategory given by \(G=0\). Then \(C\) satisfies the hypotheses of the theorem, \(j^*\) exists, and \(i_!\) does not exist.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~19, scans~59, 63]{GrothCote19}. For~(a) compare Rogalski \cite[\S\,2, following the definition of closed subcategories]{Rogalski2026}. A left recollement of a Grothendieck category extends to a recollement by Feng and Zhang \cite[Theorem~1.2]{FengZhang2018}. In particular \(i_*\) exists when \(i_!\) does. In the case of enough projectives and injectives, compare Psaroudakis and Vit\'oria \cite[Theorem~4.3 and Corollary~4.4]{PsaroudakisVitoria2014}. Here~(a) gives both adjoints to the inclusion. Their kernels give the outer classes of a torsion--torsionfree triple with middle class \(C''\), so their correspondence gives the recollement. The product argument and the parallel arrows in~(d) were worked out for this chapter by Claude Opus~5.6 (effort max). We compare the path coalgebra criterion below.}

\begin{proof}
  (a) Let \(j^*\) exist, and let \(P\) be the product in \(C\) of objects \(H_\alpha\in C''\). The projections \(P\to H_\alpha\) factor through \(P\to j_*j^*P\), so this morphism has a left inverse. Hence \(P\) is isomorphic to a subobject of \(j_*j^*P\), and it belongs to \(C''\). Conversely, let \(C''\) be closed under products. Take one representative of each quotient of \(F\) that belongs to \(C''\). They form a set, since a generator distinguishes subobjects by the maps into \(F\) which factor through them. The image of \(F\) in their product belongs to \(C''\) and maps onto every one of them. Now every map from \(F\) to an object of \(C''\) has image in \(C''\), so factors through this quotient of \(F\), necessarily uniquely. This constructs \(j^*F\). The finite partial sums embed in the product. Exactness of filtered inductive limits makes their union, the sum, a subobject as well. So \(C''\) is closed under sums, and \(i_*\) exists by Theorem~\ref{prop:vi1-gabriel-localization}(c), and \(j^!\) by Proposition~\ref{prop:vi1-recollement-adjoints}.

  (b) The Grothendieck category \(C\) has products and a cogenerator. For the latter, embed the sum of representatives of the quotients of a generator into an injective, using the existence of enough injectives in a Grothendieck category. Indeed every nonzero image contains such a nonzero quotient as a subobject, and a map from that subobject into the injective extends across the target. Products can be obtained by the representability criterion of Theorem~\ref{thm:vi1-representable-abelian}(a), applied to \(X\mapsto\prod_\alpha\Hom_C(X,F_\alpha)\). Apply part~(b) of that theorem to the opposite category and to \((i^*)^{\op}\), which is exact. This gives the assertion. Equivalently, preservation of products and kernels gives preservation of limits, as required in \cite[I, 8.12.7--8.12.8]{SGA4}.

  (c) By Proposition~\ref{prop:vi1-recollement-adjoints} we have to show that \(i_!\) exists if \(j^*\) does. Let \(C''\) be closed under products. By (a), \(i_*\) exists. The image of \(i_*\) consists of the \(C''\)-closed objects. A product of such objects is closed by the Hom test of Proposition~\ref{prop:vi1-closed-objects}(b). Thus for a family \((F_\alpha)\) in \(C\) the product \(P=\prod_\alpha i_*i^*F_\alpha\) belongs to this image. By full faithfulness, \(i^*P\) with the induced projections is a product of the \(i^*F_\alpha\) in \(C'\). The kernels and cokernels of the morphisms \(F_\alpha\to i_*i^*F_\alpha\) belong to \(C''\). As products are exact, the kernel and the cokernel of \(\prod_\alpha F_\alpha\to\prod_\alpha i_*i^*F_\alpha\) are products of these, and they belong to \(C''\). So \(i^*\) carries this morphism to an isomorphism, and it commutes with products.

  (d) In \(C\) kernels, cokernels and inductive limits are formed in the vector spaces \(G\) and \(H\), so \(C\) is abelian and has exact filtered inductive limits. A vector \(g\) generates the system on \(kg\) and the finite-dimensional span of the \(f_n(g)\). A vector in \(H\) needs only its own span. The sum of representatives of the finite-dimensional systems is therefore a generator. Projection to \(G\) is the exact quotient \(i^*\), since its kernel is \(C''\) and it has the fully faithful right adjoint \(G\mapsto(G,0)\). A map to \((0,H')\) is a map \(H\to H'\) killing every \(f_n(G)\), so \(j^*(G,H,(f_n))=H/\sum_n f_n(G)\). Suppose that \(i^*\), \((G,H,(f_n))\mapsto G\), has a left adjoint \(i_!\). It is fully faithful by Proposition~\ref{prop:vi1-idempotent-localization}, because \(i^*\) is a localization. So \(i_!(k)=(k,H_0,(p_n))\) for some \(H_0\) and \(p_n\), with \(1\in k\) as universal element. There is an \(m\) with \(p_m(1)=0\). Let \(F=(k,k,(f_n))\) with \(f_m=\id\) and \(f_n=0\) for \(n\neq m\). To the element \(1\in k=i^*F\) would correspond a morphism \(i_!(k)\to F\) with \(1\mapsto1\), and so \(0=p_m(1)\mapsto f_m(1)=1\), a contradiction.
\end{proof}

The failure of exactness of products in~(d) can be seen in the same objects. Write \(F_m\) for the system with \(f_m=\id\) used in the proof. In \(\prod_m F_m\) the second space is \(\prod_m k\), but the first is \(\bigoplus_m k\). Indeed \(f_n\) puts the \(n\)-th coordinate in the \(n\)-th place and zeros elsewhere. A tuple satisfies the required finiteness condition exactly when it has finite support. Any cone factors through this subspace on the first component, since each vector in its source has only finitely many nonzero images. Thus the product of the epimorphisms \(F_m\to(k,0)\) misses the tuple of ones in its first space.

For left modules over a ring \(R\), the thick subcategories closed under products are precisely the categories of modules annihilated by an idempotent two-sided ideal \(I\). This is the correspondence of Jans \cite[Theorem~2.1 and Corollary~2.2, pp.~1252--1253]{Jans1965}. Jans credits R.~S.~Pierce for the filter criterion of Theorem~2.1. To obtain \(I\), take the kernel of the largest quotient \(R\to j_*j^*R\) in \(C''\). Naturality under right multiplications makes \(I\) two-sided. For \(M\in C''\) all maps \(R\to M\) kill \(I\), so \(IM=0\). Conversely every such \(M\) is a quotient of a sum of copies of \(R/I\). In particular both ends of
\[
  0\longrightarrow I/I^2\longrightarrow R/I^2\longrightarrow R/I\longrightarrow0
\]
belong to \(C''\). Thus \(I\) kills \(R/I^2\), giving \(I=I^2\). Conversely the modules killed by \(I\) are closed under extensions if \(I=I^2\), since \(I^2\) kills any extension of two such modules. Closure under subquotients and products is immediate, and \(j^*M=M/IM\).

\emph{The arrows in the coalgebra criterion.}
For a path coalgebra and a set \(X\) of vertices, a tail starts at a vertex of \(X\) and has no subsequent vertex in \(X\). For the full path coalgebra the quotient retaining \(X\) has a left adjoint if and only if there are finitely many tails at each vertex of \(X\). We use Jara, Merino and Navarro \cite[Proposition~3.7 and Corollary~3.8, p.~348]{JaraMerinoNavarro2007}, who credit this criterion to their earlier paper with Ruiz \cite{JaraMerinoNavarroRuiz2006}. For an admissible subcoalgebra the test concerns the dimension of its intersection with the span of the tails from each vertex.

In their Example~3.9 there is one vertex \(x\) in \(X\) and an arrow \(a_n\) from \(x\) to each of a sequence of distinct vertices \(y_n\). In~(d) all the \(y_n\) are the same vertex \(y\). With the convention of their \S\,2 we have \(\Delta a_n=y\otimes a_n+a_n\otimes x\). Writing \(x,y\) also for the stationary paths, a right comodule on the two vertex spaces \(G,H\) has coaction
\[
  g\longmapsto g\otimes x+\sum_n f_n(g)\otimes a_n,\qquad
  h\longmapsto h\otimes y .
\]
Indeed comparison of the vertex coefficients in coassociativity gives the two projections, and comparison at each arrow places its coefficient in \(H\) and kills its restriction to \(H\). Conversely these formulas satisfy coassociativity by the formula for \(\Delta a_n\). The sum has to be finite for each \(g\). With distinct endpoints use \(\bigoplus_n H_n\) in place of \(H\), sending \(f_n\) into \(H_n\). Here too \(j^*\) exists, with components \(H_n/f_n(G)\).

This distinguishes two finiteness conditions in \cite[Remark~3.10, p.~349]{JaraMerinoNavarro2007}. For an acyclic quiver with finite complement of \(X\), lengths of tails are bounded by the size of that complement. With finitely many arrows between each ordered pair of vertices this gives the required finiteness at each starting point. With unrestricted parallel arrows it need not, even for one vertex in the complement, by~(d). The use of Proposition~3.7 in the proof of their Theorem~7.2, p.~357, is unaffected. There the subquiver is formed from finitely many paths and has only finitely many arrows.

The systems of finite dimension in example~(d) form an abelian category in which all objects have finite length. The proof shows that there, too, \(j^*\) exists and \(i_!\) does not. This gives two more answers when one passes to the opposite category.

\begin{example}\label{ex:vi1-missing-direct-image}
  Let \(C\) be the category of the systems \((G,H,(h_n)_{n\in\mathbb N})\) of finite-dimensional vector spaces with linear maps \(h_n\colon H\to G\), almost all of them zero, and let \(C''\) be given by \(G=0\). Then \(j^*(G,H,(h_n))=H\) and \(i_!(G)=(G,0)\) are exact, and \(j^!(G,H,(h_n))=\bigcap_n\Ker(h_n)\) exists. But \(i_*\) does not exist.
\end{example}

\begin{proof}
  The duality of vector spaces carries this category to the opposite of the category of finite-dimensional systems in Theorem~\ref{thm:vi1-existence-of-shriek}(d), and it exchanges \(j^*\) with \(j^!\) and \(i_!\) with \(i_*\).
\end{proof}

On scan~64, in a deleted passage, he asks whether the existence of \(i_*\) is equivalent to that of \(j^!\), if \(j^*\) is exact. The kernel formula \(j_*j^!F=\Ker(F\to i_*i^*F)\) identifies the intended right adjoint even where the shriek is written below, as on scan~66. At the top of scan~59 the notation \(j_!\) stands for the inclusion \(j_*\). He expects only the implication from \(i_*\) to \(j^!\). The example rules out the converse. On scan~67 he starts from a thick subcategory \(C''\) for which \(j^*\) exists and is exact, and asks with three question marks whether \(i^*\) then has a right adjoint \(i_*\). The example shows that this is not automatic. If \(C\) has arbitrary sums, exact filtered inductive limits and a generator, it is automatic, by Theorem~\ref{thm:vi1-existence-of-shriek}(a). In this case \(C\) is equivalent to \(\Gl(\varphi)\) as soon as \(j^*\) exists and is exact.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-gluing-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Cote~19, scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Cote~19, scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
46, 53 & Descriptions of the closed objects & Right: Proposition~\ref{prop:vi1-closed-objects} \\ \addlinespace[0.35em]
46, 54 & Criteria for the existence of the section functor & Right: Theorem~\ref{prop:vi1-gabriel-localization} \\ \addlinespace[0.35em]
47--48 & \(\Gamma'\), \(\Gamma''\), \(\Lambda\) are left exact; \(\Gamma'/\Gamma''\) preserves monomorphisms & Right: Proposition~\ref{prop:vi1-gamma-quotient} \\ \addlinespace[0.35em]
48 & Is \(R^0(\Gamma'/\Gamma'')\to\Lambda\Gamma'\) an isomorphism? & Not in general, as he notes in the margin: Proposition~\ref{prop:vi1-gamma-quotient}, Counterexample~\ref{ce:vi1-gabriel-prufer}(c) \\ \addlinespace[0.35em]
49, 51 & Five conditions on injective objects & All implications: Proposition~\ref{prop:vi1-gabriel-injectives}, Counterexample~\ref{ce:vi1-gabriel-prufer} \\ \addlinespace[0.35em]
54 & \(T\) carries injective objects to injective objects & Not in general; true if \(C\) contains injective hulls: Counterexample~\ref{ce:vi1-gabriel-prufer}(b) \\ \addlinespace[0.35em]
57--58 & The theorem of Artin and Cartier; conditions d) and d\('\)) are equivalent & It suffices to have the mixed products preserved as well. See Theorem~\ref{thm:vi1-artin-gluing}, Correction~\ref{corr:vi1-gluing-hypotheses} \\ \addlinespace[0.35em]
59 & The adjoints \(i_!\) and \(i_*\) give \(j^*\) and \(j^!\), with exact sequences & Right: Proposition~\ref{prop:vi1-recollement-adjoints} \\ \addlinespace[0.35em]
59, 63 & If \(j^*\) exists, does \(i_!\)? & Yes for exact \(j^*\), also for a Grothendieck category with exact products. No in general. See Theorems~\ref{thm:vi1-abelian-recollement} and~\ref{thm:vi1-existence-of-shriek} \\ \addlinespace[0.35em]
60--64 & Equivalent conditions for \(0\to i_!i^*F\to F\to j_*j^*F\to0\) & Right: Theorem~\ref{thm:vi1-abelian-recollement} \\ \addlinespace[0.35em]
61, 66 & Exactness of \(i_!\) is not sufficient & Right: Example~\ref{ex:vi1-shriek-exact-not-enough} \\ \addlinespace[0.35em]
64 & Does \(j^!\) give \(i_*\)? He doubts it. & Right: Example~\ref{ex:vi1-missing-direct-image} \\ \addlinespace[0.35em]
65 & Proposed equivalences in the glued category & Two classes under the reading explained in Correction~\ref{corr:vi1-recollement-conditions} \\ \addlinespace[0.35em]
67 & Three characterizations of the standard situation & Right: Corollary~\ref{cor:vi1-standard-situation} \\ \addlinespace[0.35em]
67 & Does \(i_*\) exist when \(j^*\) is exact? & Yes if \(C\) has arbitrary sums, exact filtered inductive limits and a generator, no in general: Theorem~\ref{thm:vi1-existence-of-shriek}(a), Example~\ref{ex:vi1-missing-direct-image} \\ \addlinespace[0.35em]
69 & Limits in the glued category & Right: Corollary~\ref{cor:vi1-gluing-limits} \\ \addlinespace[0.35em]
79 & Which functors permit gluing of topoi? (deleted) & The left exact and accessible ones: Corollary~\ref{cor:vi1-gluing-limits} \\
\end{longtable}
}

%% file: 01c_fibred_categories.tex
\chapter{Fibered categories}\label{ch:vi1-fibred}

Suppose that a category \(E_b\) is given for every object \(b\) of a category \(B\), and an inverse image functor \(f^*\colon E_c\to E_b\) for every arrow \(f\colon b\to c\), with specified isomorphisms \((gf)^*\cong f^*g^*\) and \(\id_b^*\cong\id_{E_b}\). For three composable arrows the two comparisons with the three successive inverse images must agree, and inserting an identity must give the unit comparison. Modules over variable rings and sheaves on variable spaces are of this kind. Such a system defines a fibered category \(E\) over \(B\). Conversely, choosing cartesian lifts in a fibered category gives such a system, and Grothendieck developed the language of fibered categories in SGA~1 for the theory of descent \cite[VI]{SGA1}. Two constructions lead from \(E\) back to a single category. A \emph{section} of \(E\) consists of an object \(X(b)\) of \(E_b\) for every \(b\) and of compatible morphisms \(X(b)\to f^*X(c)\). It is \emph{cartesian} if these morphisms are isomorphisms. For example, descent data for sheaves on an open covering are cartesian sections over its diagram of multiple intersections.

Three dossiers of cote~19 are about fibered categories \cite[cote~19, scans~73--76, 83--93, 95--96]{GrothCote19}. Compare the treatments of the same questions in SGA~4 \cite[I, 9.21--9.26, and VI, 7.4]{SGA4}. The first treats functors that forget a structure. The second determines the sheaves on a site that is fibered over \(B\), and compares cartesian sections with arbitrary ones. The third asks for the fibered category with the opposite fibers. We find the following.

\begin{itemize}
  \item Suppose that \(B\) is small, every \(E_b\) is a topos and the \(f^*\) are inverse image functors. Then the cartesian sections form a topos. He expects the existence of a small generating family to be easy but leaves the details unwritten. We give a proof (Theorem~\ref{thm:vi1-cartesian-sections-topos}). He singles out infinite projective limits in this topos as harder to understand. They are obtained in two steps, and in general only the first can be carried out in each fiber (Proposition~\ref{prop:vi1-limits-in-cartesian-sections}).
  \item He gives a formula for the left adjoint of the inclusion of the cartesian sections in all sections. If the relevant inductive limits exist and the inverse image functors preserve them, the formula holds for filtered \(B\) and for \(B\) admitting amalgamated sums (Theorem~\ref{thm:vi1-cartesian-reflection}). For other \(B\) the left adjoint need not exist, even if the \(E_b\) are topoi. On scan~90 he states that it does (Correction~\ref{corr:vi1-fibered-left-adjoint}).
  \item He asks for an intrinsic construction of the fibered category with the opposite fibers, without a choice of inverse images. Spans with one cartesian leg give such a construction (Proposition~\ref{prop:vi1-opposite-fibration}).
  \item He writes that a transportable functor is faithful as soon as its fibers are preordered. For fibrations the cartesian factorization gives this implication (Proposition~\ref{prop:vi1-transportable}). Transport alone does not suffice (Correction~\ref{corr:vi1-preordered-fibres}).
\end{itemize}

\section{Functors that forget a structure}\label{sec:vi1-transportable}

Let \(p\colon E\to B\) be a functor. In this section we take sets of structures and presheaves in a universe large enough for the isomorphism classes in the fibers. For \(b\in B\) the fiber \(E_b\) is the category of the objects \(\xi\) of \(E\) with \(p(\xi)=b\) and of the arrows \(v\) with \(p(v)=\id_b\). An arrow \(v\colon\xi\to\eta\) of \(E\) is \emph{cartesian} if, for every \(\zeta\in E\) and every \(g\colon p(\zeta)\to p(\xi)\), composition with \(v\) is a bijection from the arrows \(\zeta\to\xi\) over \(g\) to the arrows \(\zeta\to\eta\) over \(p(v)g\). The functor \(p\) is a \emph{fibration} if for every \(\eta\in E\) and every arrow \(f\colon b\to p(\eta)\) there is a cartesian arrow over \(f\) with target \(\eta\). Its source is then denoted by \(f^*\eta\). The functor \(p\) is an \emph{opfibration} (in his terms, \(p\) is ``cofibrant'') if \(p^\op\colon E^\op\to B^\op\) is a fibration. A functor \(E\to E'\) between categories over \(B\) is a \emph{\(B\)-equivalence} if it has a quasi-inverse over \(B\) such that the two isomorphisms with the identity functors lie over identities of \(B\).

\begin{definition}\label{def:vi1-transportable}
  The functor \(p\) is \emph{transportable} if for every isomorphism \(u\colon x\to y\) of \(B\) and every object \(\xi\) over \(x\) there is an isomorphism \(v\) of \(E\) with source \(\xi\) and \(p(v)=u\).
\end{definition}

Such functors are now called isofibrations. The definition is in SGA~1 \cite[VI, 4.4]{SGA1}, where it is proved that a functor over \(B\) with transportable source is a \(B\)-equivalence as soon as it is an equivalence of categories. Indeed, for each target object choose an isomorphism to it from an object in the image. Lift the base isomorphism in the source to arrange that the chosen isomorphism is vertical. Full faithfulness now gives a quasi-inverse over \(B\) and a vertical unit as well.

\begin{proposition}\label{prop:vi1-transportable}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(B\) is a groupoid, then \(p\) is a fibration if and only if it is an opfibration, and if and only if it is transportable. In this case the cartesian arrows are the isomorphisms of \(E\), and so are the cocartesian arrows.
    \item For every functor \(p\) there are an equivalence \(e\colon E\to E'\) and a transportable functor \(p'\colon E'\to B\) with \(p'e=p\). The category \(E'\) over \(B\) is unique up to \(B\)-equivalence.
    \item Let \(p\) be transportable. Then \(p\) is conservative if and only if its fibers are groupoids. If \(p\) is faithful, its fibers are preordered.
    \item If \(p\) is a fibration and its fibers are preordered, then \(p\) is faithful.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scans~73, 75]{GrothCote19}. For the case of groupoid fibers in \textup{(a)} compare SGA~1 \cite[VI, remarks after~6.1]{SGA1}. For faithful functors \textup{(b)} is in Ad\'amek, Herrlich and Strecker \cite[5.35, 5.36]{AdamekHerrlichStrecker1990}.}

\begin{proof}
  (a) Isomorphisms are cartesian and cocartesian for every functor. A cartesian arrow \(w\colon\zeta\to\xi\) over an isomorphism is an isomorphism, since \(\id_\xi\) factors through \(w\) by an arrow over \(p(w)^{-1}\), and the uniqueness of factorizations shows that this arrow is the inverse of \(w\). So if \(p\) is a fibration and \(u\colon x\to y\) an arrow of \(B\), the inverse of a cartesian arrow over \(u^{-1}\) lifts \(u\). A lift by an isomorphism is cartesian, and passage to opposites gives the assertion for opfibrations. Thus for arbitrary \(B\) the definition on scan~73 amounts to requiring a fibration after restriction to the groupoid of isomorphisms of \(B\).

  (b) Let the objects of \(E'\) be the triples \((\xi,b,\alpha)\) with \(\xi\in E\), \(b\in B\) and an isomorphism \(\alpha\colon p(\xi)\to b\). An arrow \((\xi,b,\alpha)\to(\eta,c,\beta)\) is an arrow \(v\colon\xi\to\eta\) of \(E\), and \(p'(v)=\beta\,p(v)\,\alpha^{-1}\). Then \(e(\xi)=(\xi,p(\xi),\id)\) is an equivalence, and the identity of \(\xi\) is an isomorphism \((\xi,b,\alpha)\to(\xi,c,u\alpha)\) over any isomorphism \(u\colon b\to c\). Let \(e_i\colon E\to E'_i\) \((i=1,2)\) be two solutions. There are an equivalence \(h\colon E'_1\to E'_2\) and an isomorphism of functors \(\theta\colon p'_2h\to p'_1\). Since \(p'_2\) is transportable, we can lift \(\theta_\xi\) to an isomorphism \(h(\xi)\to h'(\xi)\) for every \(\xi\in E'_1\). In this way \(h'\) becomes a functor over \(B\) that is isomorphic to \(h\). It is an equivalence, hence a \(B\)-equivalence.

  (c) If the fibers are groupoids and \(p(v)\) is an isomorphism for \(v\colon\xi\to\eta\), let \(w\colon\xi\to\eta'\) be an isomorphism with \(p(w)=p(v)\). Then \(vw^{-1}\) lies in a fiber, so it is an isomorphism, and so is \(v\). The other statements are clear.

  (d) Two arrows \(v,v'\colon\xi\to\eta\) over \(f\) factor through the cartesian arrow \(f^*\eta\to\eta\) by two arrows \(\xi\to f^*\eta\) of one fiber. These are equal.
\end{proof}

In (b) he writes that \(p\) is isomorphic to a transportable functor. One has to replace \(E\) by an equivalent category, as one sees from the inclusion of one object in a groupoid with two isomorphic objects. If \(p\) and \(p'\) are isomorphic transportable functors from \(E\) to \(B\), the proof gives a self-equivalence \(\Phi\) of \(E\), isomorphic to the identity, with \(p'\Phi=p\), as he says.

\begin{correction}[Scan 75]\label{corr:vi1-preordered-fibres}
  He states (d) for all transportable functors, and he concludes that a transportable functor is faithful and conservative if and only if its fibers are discrete. For a fibration the first criterion holds with preorders and the second with fibers \emph{equivalent} to discrete categories. Indeed, faithfulness gives at most one arrow with specified endpoints over an identity. It does not identify vertically isomorphic objects. Even with literally discrete fibers the converse implications need a hypothesis. Let \(B\) be the category with two objects \(0,1\) and one arrow \(0\to1\), and let \(E\) have two objects \(x_0\), \(x_1\) over \(0\) and \(1\) and two arrows \(x_0\rightrightarrows x_1\). The functor \(E\to B\) is transportable and conservative, and its fibers are points, but it is not faithful.
\end{correction}

\begin{proposition}\label{prop:vi1-discrete-fibres}
  For a transportable functor \(p\colon E\to B\) the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(p\) is a faithful and conservative fibration;
    \item \(p\) is a fibration and its fibers are equivalent to discrete categories;
    \item \(p\) is faithful, and \(E_{/\xi}\to B_{/p(\xi)}\) is an equivalence for every \(\xi\in E\);
    \item \(E\) is \(B\)-equivalent to \(B_{/F}\) for a presheaf \(F\) on \(B\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scan~75]{GrothCote19}; for (ii) and (iv) compare the categories fibered in setoids in the Stacks Project \cite[Tags 0045 and 04SC]{StacksProject}. He does not repeat that \(p\) is transportable; for \textup{(iii)} this is needed, by the example just given of an object in a groupoid.}

\begin{proof}
  (i)\(\Rightarrow\)(ii) by Proposition~\ref{prop:vi1-transportable}(c), since a preordered groupoid is equivalent to a discrete category. (ii)\(\Rightarrow\)(iv). Let \(F(b)\) be the set of isomorphism classes of objects of \(E_b\), with the maps induced by the functors \(f^*\). An arrow \(\xi\to\eta\) over \(f\) is the same as an arrow \(\xi\to f^*\eta\) in a fiber. There is exactly one if \(\xi\) and \(f^*\eta\) have the same class, and none otherwise. So the functor \(E\to B_{/F}\) that carries \(\xi\) to \(p(\xi)\) and the class of \(\xi\) is fully faithful and surjective on objects, hence a \(B\)-equivalence by transportability. (iv)\(\Rightarrow\)(iii). In \(B_{/F}\) an arrow of \(B\) with given target structure lifts uniquely with that target, by pulling the structure back. The slice projection is therefore an isomorphism. A \(B\)-equivalence preserves faithfulness of the projection and induces equivalences of the corresponding slices over the base slice.

  (iii)\(\Rightarrow\)(i). That \(E_{/\xi}\to B_{/p(\xi)}\) is fully faithful for every \(\xi\) means that all arrows of \(E\) are cartesian. Indeed, a morphism in the base slice between the images of two arrows to \(\xi\) prescribes the base map for a factorization of the first through the second. Full faithfulness gives existence and uniqueness with this prescription. Let \(f\colon b\to p(\xi)\) be an arrow of \(B\). There are an arrow \(v\colon\eta\to\xi\) and an isomorphism \(w\colon b\to p(\eta)\) with \(p(v)w=f\), and we can lift \(w^{-1}\) to an isomorphism \(\eta\to\eta'\). The composite \(\eta'\to\eta\to\xi\) lies over \(f\). So \(p\) is a fibration. An arrow of a fiber is cartesian, hence an isomorphism, and \(p\) is conservative.
\end{proof}

Without the word ``faithful'', condition (iii) describes the categories fibered in groupoids, as he remarks in the margin.

The qualification about equivalence matters even for the choice of cartesian arrows. Compare SGA~1 \cite[VI, 7--9, especially the last paragraph of~9, marginal p.~181]{SGA1}. A splitting chooses the identity over each identity and chooses the composite of the lifts over a composite. When the fibers are rigid (trivial automorphism groups) and reduced (isomorphic objects are equal), two cartesian lifts with given target over the same map differ by a unique vertical isomorphism, necessarily an identity. Hence the lifts are unique and give a splitting. Rigidity alone gives this conclusion on a \(B\)-equivalent category. Take the full subcategory on one representative of each isomorphism class in each fiber. A cartesian lift into a representative can be precomposed with a vertical isomorphism from a representative, so this is still a fibration.

The reduction to representatives need not give a splitting on the original category. Here is a test case from the comparison by Codex (OpenAI GPT-6.3 Astra, Ultra). Take the groupoid \(B\) on two objects with just one arrow between each ordered pair. Take the groupoid \(E\) of the same kind on three objects, two over the first object of \(B\) and one over the second. Every arrow is cartesian and every required lift exists. The projection is even a \(B\)-equivalence to the identity of \(B\), by choosing one object in each fiber. A splitting on \(E\) would make the inverse image functors for the two opposite isomorphisms inverse on objects. No two-element set is in bijection with a singleton. Here the fibers are equivalent to points. Even reduced rigid fibers need not be discrete in the literal sense, as the ordered set \(\{0<1\}\) over a point shows.

\subsection*{Structures}

He calls the faithful transportable functors the types of the functors ``oubli de structure''. If \(p\) is one, an object of \(E\) over \(b\), taken up to isomorphism in \(E_b\), is a \emph{structure} on \(b\). Let \(\Sigma(b)\) be the set of these structures. It is ordered: \(s\le t\) means that \(E_b\) contains an arrow from \(s\) to \(t\), and one says that \(s\) is finer than \(t\). We say that an arrow \(u\colon b\to c\) of \(B\) is a \emph{morphism} from \((b,s)\) to \((c,t)\) if it is the image of an arrow of \(E\) between objects in these classes.

\begin{proposition}\label{prop:vi1-structures}
  Let \(p\colon E\to B\) be faithful and transportable.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E\) is \(B\)-equivalent to the category of the pairs \((b,s)\), \(s\in\Sigma(b)\), with these morphisms. For an isomorphism \(u\colon b\to c\) and \(s\in\Sigma(b)\) there is exactly one \(t=\Sigma(u)(s)\) such that \(u\) is an isomorphism from \((b,s)\) to \((c,t)\). In this way \(\Sigma\) is a functor from the groupoid of the isomorphisms of \(B\) to ordered sets.
    \item \(p\) is a fibration if and only if for every \(u\colon b\to c\) and \(t\in\Sigma(c)\) there is a structure \(u^*t\) on \(b\) such that an arrow \(v\colon a\to b\) is a morphism from \((a,r)\) to \((b,u^*t)\) if and only if \(uv\) is a morphism from \((a,r)\) to \((c,t)\). Then \(\Sigma\) is a functor from \(B^\op\) to ordered sets, and \(u\) is a morphism from \((b,s)\) to \((c,t)\) if and only if \(s\le u^*t\).
  \end{enumerate}
  So a faithful fibration over \(B\), up to \(B\)-equivalence, is the same as a functor from \(B^\op\) to ordered sets, up to isomorphism.
\end{proposition}
\sourcecredit{\cite[cote~19, scans~75--76]{GrothCote19}. With the isomorphisms as the chosen transports, faithful functors for which isomorphisms lift uniquely give the ``cat\'egories d'homomorphismes'' of Ehresmann, more precisely those that he calls saturated. He also has the order on the structures and the functor \(\Sigma\) on isomorphisms \cite[condition (E), p.~352, D\'efinition~6, pp.~356--357, and Proposition~2, pp.~358--359]{Ehresmann1963}; for the base category of sets see also \cite[pp.~195--196]{BastianiEhresmann1972} and \cite[5.28--5.36]{AdamekHerrlichStrecker1990}.}

\begin{proof}
  (a) Whether \(u\) lifts to an arrow \(\xi\to\eta\) depends only on the classes of \(\xi\) and \(\eta\). So the functor from \(E\) to the category of pairs is well defined and full, and it is faithful because \(p\) is. As \(p\) is transportable, this equivalence is a \(B\)-equivalence. The structure \(t\) exists because \(p\) is transportable. If \(u\) is an isomorphism from \((b,s)\) to \((c,t)\) and to \((c,t')\), then \(t\le t'\le t\), and \(t=t'\). Conjugating a vertical arrow by transports of its two ends proves preservation of the order. The uniqueness just proved gives the composition law on classes. The isomorphism lifts themselves with prescribed source are unique precisely when each fiber is reduced. In fact two lifts differ by a vertical isomorphism, and every vertical isomorphism lifts an identity. In this case the functor to pairs is bijective on objects, hence an isomorphism over \(B\), as on scan~76.

  (b) The condition says that \(u\) is a cartesian arrow from \((b,u^*t)\) to \((c,t)\). The structures \((uv)^*t\) and \(v^*u^*t\) have the same characteristic property, so they are equal. With \(v=\id_b\) one obtains the last statement of (b). Conversely, a functor \(\Sigma\) from \(B^\op\) to ordered sets defines the category of the pairs \((b,s)\) in which the arrows from \((b,s)\) to \((c,t)\) are the \(u\colon b\to c\) with \(s\le u^*t\). Composition uses monotonicity and \((uv)^*=v^*u^*\). The arrow over \(u\) with source \((b,u^*t)\) and target \((c,t)\) is cartesian by the criterion in~(b). An equivalence over \(B\) induces order isomorphisms on the classes in the fibers and preserves this criterion, so it identifies the inverse image functors.
\end{proof}

For topological spaces over sets, \(u^*t\) is the inverse image of the topology \(t\) under \(u\). For groups over sets the order on \(\Sigma(b)\) is trivial, and inverse images do not exist: a constant map to an element \(\ne1\) of a group is not a homomorphism for any structure on its source. In such a case the functor \(\Sigma\) on isomorphisms determines the isomorphisms of \(E\), but the other morphisms have to be given separately.

\section{The opposite of a fibered category}\label{sec:vi1-opposite-fibred}

Let \(p\colon E\to B\) be a fibration. The functors \((f^*)^\op\colon(E_c)^\op\to(E_b)^\op\) satisfy the same transitivity as the \(f^*\), so there is another fibered category over \(B\) with the fibers \((E_b)^\op\). He defines it by the pseudo-functor \(b\mapsto(E_b)^\op\) and asks how to specify the result intrinsically up to isomorphism without using a pseudo-functor \cite[cote~19, scan~96]{GrothCote19}. The direction of \(f^*\) on scan~95 and the argument \(f^\op\) on scan~96 fix the variance. In the first display of scan~96 the source of the pseudo-functor for the relative opposite must be \(B^\op\). Taking opposites reverses the arrows in each fiber while keeping the direction of reindexing. There is an intrinsic description. Every arrow of \(E\) is composed of an arrow of a fiber and a cartesian arrow, and one has to reverse the first of the two.

\begin{proposition}\label{prop:vi1-opposite-fibration}
  Let \(E^\triangle\) have the same objects as \(E\). Let the arrows of \(E^\triangle\) from \(X\) to \(Y\) over \(f\colon p(X)\to p(Y)\) be the diagrams
  \[
    X\xleftarrow{\;a\;}Z\xrightarrow{\;c\;}Y,\qquad p(a)=\id,\quad c\text{ cartesian over }f,
  \]
  where two diagrams are identified if they differ by an isomorphism of \(Z\) over an identity.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E^\triangle\) is a fibered category over \(B\). Its fibers are the categories \((E_b)^\op\), and its inverse image functors are the functors \((f^*)^\op\). An arrow is cartesian if and only if \(a\) is an isomorphism.
    \item \((E^\triangle)^\triangle\) is canonically isomorphic to \(E\).
    \item \(E\to B\) is also an opfibration if and only if the functors \(f^*\) have left adjoints. \(E^\triangle\to B\) is also an opfibration if and only if they have right adjoints.
  \end{enumerate}
\end{proposition}
\sourcecredit{The fibered category and \textup{(c)}: \cite[cote~19, scans~95--96]{GrothCote19}. The description by diagrams is in Streicher's notes, which go back to lectures of B\'enabou \cite[v20, \S\,5]{Streicher2018}, and in Kock \cite[Propositions 3.2--3.4]{Kock2015}, who proves \textup{(b)}. In the notation of Barwick, Glasman and Nardin \cite[Propositions 1.1--1.3, pp.~69--70]{BarwickGlasmanNardin2018}, the corresponding construction for \(\infty\)-categories is \((p^\vee)^\op\) over \(B\). Their \(p^\vee\) itself is cocartesian over \(B^\op\) with the original fibers.}

\begin{proof}
  To compose \(X\leftarrow Z\to Y\) over \(f\) with \(Y\leftarrow Z'\to Y'\) over \(g\), choose a cartesian arrow \(Z''\to Z'\) over \(f\). The composite \(Z''\to Z'\to Y\) factors through the cartesian arrow \(Z\to Y\) by an arrow \(Z''\to Z\) over an identity. The composite is the diagram \(X\leftarrow Z\leftarrow Z''\to Z'\to Y'\). The square over \(Z\to Y\leftarrow Z'\) is a pullback. Indeed, a compatible pair of maps to \(Z\) and \(Z'\) factors uniquely to \(Z''\) over the base map of the first by cartesianness of \(Z''\to Z'\). The projection to \(Z\) is then forced by cartesianness of \(Z\to Y\). This gives a well-defined associative composition on classes, since iterated pullbacks are unique up to the unique isomorphism respecting all projections, here vertical. The two identity arrows give the identity span.

  Choose cartesian arrows \(c_{f,Y}\colon f^*Y\to Y\), using identities for identities. Each class has exactly one representative with right leg \(c_{f,Y}\), by the unique vertical isomorphism comparing cartesian lifts. Fixing only the middle object would leave its vertical automorphisms free to act on both legs. Thus an arrow over \(f\) is given by a map \(a\colon f^*Y\to X\) in the fiber. Its composite with \(a'\colon g^*Y'\to Y\) is
  \[
    (gf)^*Y'\ \xrightarrow{\sim}\ f^*g^*Y'
    \xrightarrow{f^*a'} f^*Y \xrightarrow{a} X.
  \]
  The first map compares the chosen lift with the composite lift. This is the construction for the pseudo-functor of opposite fibers \cite[VI, \S\,8]{SGA1}. In particular the span with legs \(\id,c_{f,Y}\) is cartesian. An arbitrary span factors as the vertical arrow given by \(a\) followed by this cartesian arrow. It is cartesian precisely when the vertical factor is invertible, by uniqueness of cartesian lifts. This proves~(a).

  For (b), write an arrow of \(E\) over \(f\) as \(X\xrightarrow{v} Z\xrightarrow{c}Y\) with \(v\) vertical and \(c\) cartesian. Send it to the span in \(E^\triangle\) whose left leg \(Z\to X\) is represented by \((v,\id)\) and whose right leg \(Z\to Y\) is represented by \((\id,c)\). Another factorization differs by a vertical isomorphism, which identifies the spans. Conversely, by~(a) both legs of a span in the double opposite have these forms, and composing \(v\) and \(c\) recovers the arrow independently of the representative. With the chosen lifts these inverse bijections identify an arrow on either side with \(v\colon X\to f^*Y\). Applying the composition formula twice sends successive \(v,v'\) to \(f^*(v')v\) followed by the comparison \(f^*g^*Y'\to(gf)^*Y'\), just as in \(E\). This proves functoriality and the isomorphism is independent of the lifts.

  For (c), an arrow over \(f\colon b\to c\) from \(X\) to \(Y\) corresponds to a map \(X\to f^*Y\) in \(E_b\). A left adjoint \(L_f\) represents these maps by arrows \(L_fX\to Y\). For any further \(g\colon c\to d\) the same bijection at \(g^*Z\) identifies the arrows over \(g\) out of \(L_fX\) with those over \(gf\) out of \(X\), so the arrow corresponding to \(\id_{L_fX}\) is cocartesian. Conversely cocartesian lifts give this adjunction by taking \(g=\id_c\). Dually an opfibration is a fibration precisely when all its direct image functors have right adjoints, as on scan~95 \cite[VI, \S\,10]{SGA1}. Apply the first test to \(E^\triangle\) to obtain the last assertion.
\end{proof}

\begin{example}\label{ex:vi1-ringed-spaces}
  Let \(B\) be the category of topological spaces, and let \(E_S\) be the category of sheaves of rings on \(S\). An arrow of \(E\) from \((S,F)\) to \((T,G)\) is a continuous map \(f\colon S\to T\) with a homomorphism \(F\to f^*G\). In \(E^\triangle\) the homomorphism goes from \(f^*G\) to \(F\). By adjunction the map is equivalently \(G\to f_*F\). So \(E^\triangle\) is the category of ringed spaces. In SGA~1 the category of sheaves on variable spaces is defined with the opposite fibers in the same way \cite[VI, \S\,11 b)]{SGA1}.
\end{example}

\section{Sheaves on a fibered site}\label{sec:vi1-fibred-sites}

Let \(E\to B\) be a fibration, where \(B\) and \(E\) are small categories. Suppose that every fiber \(E_b\) has a topology and that the functors \(f^*\colon E_c\to E_b\) are continuous, so that composition with \(f^*\) takes sheaves to sheaves. We write \(\widetilde E_b\) for the category of sheaves of sets on \(E_b\), and again \(f^*\colon\widetilde E_c\to\widetilde E_b\) for the left adjoint of the functor \(F\mapsto F\circ f^*\). Let \(\overline E\) be the fibered category with the fibers \(\widetilde E_b\) and these inverse image functors. If \(f^*\colon E_c\to E_b\) is a morphism of sites, then \(f^*\colon\widetilde E_c\to\widetilde E_b\) is the inverse image functor of a morphism of topoi.

A section of a fibered category \(E\to B\) is a functor \(X\colon B\to E\) with \(pX=\id_B\). It is given by the objects \(X(b)\in E_b\) and by the morphisms \(X(b)\to f^*X(c)\) that correspond to the arrows \(X(f)\). We write \(\uGamma(E/B)\) for the category of sections and \(\uLim(E/B)\) for the full subcategory of the cartesian sections, for which all morphisms \(X(b)\to f^*X(c)\) are isomorphisms \cite[VI, 5.5]{SGA1}. A section of \(E^\triangle\) is given by objects \(X(b)\) with morphisms \(f^*X(c)\to X(b)\) in the other direction. Inverting the structure maps of a cartesian section identifies \(\uLim(E/B)\) with a full subcategory of \(\uGamma(E^\triangle/B)^\op\). The opposite on the category of sections restores the original direction of the vertical maps. In all formulas for sections we use the canonical comparisons for iterated inverse images and normalize the identity lifts.

\begin{theorem}[Sheaves on the total site]\label{prop:vi1-fibered-sites}
  Give \(E\) the coarsest topology for which the inclusions \(E_b\to E\) are continuous.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item A presheaf \(F\) on \(E\) is a sheaf if and only if its restriction \(F_b\) to \(E_b\) is a sheaf for every \(b\).
    \item The category \(\widetilde E\) of sheaves on \(E\) is equivalent to \(\uGamma(\overline E^\triangle/B)^\op\). In other words, a sheaf on \(E\) consists of sheaves \(F_b\in\widetilde E_b\) and of morphisms \(\varphi_f\colon f^*F_c\to F_b\) for the arrows \(f\colon b\to c\) of \(B\), such that \(\varphi_{\id}=\id\) and \(\varphi_{fg}=\varphi_g\circ g^*(\varphi_f)\).
    \item Projective and inductive limits of sheaves on \(E\) are formed in the categories \(\widetilde E_b\). The sheaves for which all \(\varphi_f\) are isomorphisms form the full subcategory \(\uLim(\overline E/B)\).
  \end{enumerate}
\end{theorem}
\sourcecredit{Grothendieck \cite[cote~19, scans~84--85]{GrothCote19} starts with morphisms of sites, observing that continuity suffices for some purposes. SGA~4 \cite[IV, 4.9.1 and VI, 7.2.1, 7.4.2--7.4.4, 7.4.7]{SGA4} uses morphisms of sites and writes the maps as \(F_c\to f_*F_b\). Remark~7.4.3(1) there gives the description of covers under continuity alone. The following argument by fiberwise sheafification uses this weaker hypothesis throughout.}

\begin{proof}
  (a) First suppose that the \(E_b\) have fiber products and that the \(f^*\) commute with them. Let \((X_i\to X)\) be a covering family in \(E_b\), and let \(g\colon Y\to X\) be an arrow of \(E\) over \(h\colon a\to b\). It factors through an arrow \(Y\to h^*X\) of \(E_a\), and \(Y\times_{h^*X}h^*X_i\) is the fiber product of \(Y\) and \(X_i\) over \(X\) in \(E\). These objects form a covering family of \(Y\) in \(E_a\), because \(h^*\) is continuous. Thus the covering families of the fibers, together with all families isomorphic to them over their target, form a pretopology on \(E\). Indeed, we can transport a cover along an isomorphism by reindexing along its image in \(B\), so composites are again of this form. The fiber products \(X_i\times_XX_j\) are the same in \(E_b\) and in \(E\). So \(F\) is a sheaf for the topology \(J\) generated by this pretopology if and only if all \(F_b\) are sheaves \cite[II, 2.4]{SGA4}. In particular the inclusions \(E_b\to E\) are continuous for \(J\). A sheaf for any other topology with this property is a sheaf for \(J\), so \(J\) is the coarsest one.

  For arbitrary continuous changes of base, consider the sieves \(R\) on \(X\in E_b\) whose vertical part \(R_b\) covers \(X\) in \(E_b\). They define a topology. The maximal sieve and transitivity are tested on vertical arrows. For stability take \(g\colon Y\to X\) over \(h\colon a\to b\). The images under \(h^*\) of the arrows of \(R_b\) cover \(h^*X\) by continuity \cite[III, 1.6]{SGA4}. Pull back the sieve they generate along the vertical factor \(Y\to h^*X\). This gives a covering sieve of \(Y\) in \(E_a\) contained in the vertical part of \(g^*R\). Every topology making the inclusions continuous must contain this one by the same result.

  If all \(F_b\) are sheaves, glue a matching family on \(R\) first along \(R_b\). At any \(g\in R\) the resulting section agrees with the prescribed one after restriction to the vertical cover of \(Y\) just constructed. Separation in \(E_a\) proves equality. Uniqueness already holds on \(R_b\).

  Conversely, write \(A_b\) for the sheaf associated to \(F_b\). The natural maps
  \[
     F_b\longrightarrow F_a\circ h^*\longrightarrow A_a\circ h^*
  \]
  induced by the cartesian arrows and the unit factor uniquely through \(A_b\), since \(A_a\circ h^*\) is a sheaf. Uniqueness gives compatibility with composition and identities. By factoring each arrow as above, we get a presheaf \(A\) and a map \(F\to A\) on \(E\). We have just proved that \(A\) is a sheaf. The map is locally surjective in each fiber, and sections with the same image are locally equal there \cite[II, 3.4 and 5.3]{SGA4}. Vertical covers are covers in the topology just defined, so these assertions also hold on \(E\). If \(F\) is a sheaf on \(E\), the map is therefore an isomorphism. This proves that the inclusions are continuous and finishes~(a).

  (b) Let \(F\) be a presheaf on \(E\), and let \(f\colon b\to c\). The cartesian arrows \(f^*Y\to Y\) give maps \(F_c(Y)\to F_b(f^*Y)\), hence a morphism \(F_c\to F_b\circ f^*\), and if the \(F_b\) are sheaves a morphism \(\varphi_f\colon f^*F_c\to F_b\). Every arrow \(Z\to Y\) over \(f\) is composed of an arrow \(Z\to f^*Y\) of \(E_b\) and of \(f^*Y\to Y\). So \(F\) is determined by the \(F_b\) and the \(\varphi_f\), and a family \((F_b,\varphi_f)\) comes from a presheaf on \(E\) if and only if it satisfies the two conditions. Indeed, on \(Z\to Y\) the restriction is \(F_c(Y)\to F_b(f^*Y)\to F_b(Z)\). For two arrows, naturality moves the vertical factor past the change of base and the composition condition combines the two changes of base. The same test on vertical and cartesian arrows identifies morphisms. By (a) this presheaf is a sheaf.

  (c) Projective limits of presheaves are computed objectwise and those of sheaves remain sheaves in each fiber. For inductive limits use the commutation of the left adjoints \(f^*\) with these limits to obtain the maps \(\varphi_f\) on the fiberwise inductive limits. Their compatibility and the universal property follow by precomposing with the maps from the individual terms. Inverting the \(\varphi_f\) when possible gives exactly the cartesian sections.
\end{proof}

On scans~84--85 he first takes sections over \(E\), requiring them to be cartesian only over vertical arrows. To see the intermediate step, fix \(b\). A sheaf \(F_b\) restricts to a sheaf \(H_X\) on \((E_b)_{/X}\) for each \(X\in E_b\), with compatible identifications under further restriction. Conversely put \(F_b(X)=H_X(\id_X)\). For \(u\colon Y\to X\) in \(E_b\), restriction in the slice followed by the identification
\[
  H_X(u)\cong H_Y(\id_Y)
\]
gives the restriction map of \(F_b\). Compatibility gives functoriality and the sheaf test at \(\id_X\) in the slice gives the sheaf test at \(X\). The same identification recovers \(H_X\) on every object and arrow. Thus this step recovers precisely one sheaf in each fiber. For \(h\colon a\to b\), compare \(H_X\) with the sheaf obtained by precomposing \(H_{h^*X}\) with \(u\mapsto h^*u\). At \(\id_X\) we get a map \(F_b(X)\to F_a(h^*X)\). At \(u\colon Y\to X\) we get the same map for \(Y\), since \(H_{h^*X}(h^*u)\cong F_a(h^*Y)\) and the comparisons respect vertical restriction. If \(h^*\) is a morphism of sites, this comparison is adjoint to the map from the inverse image on the slice. These are exactly the maps in~(b) before adjunction. Passing to the opposite categories of the sheaves on the slices accounts for the opposite on the category of sections in his formula.

\begin{example}\label{ex:vi1-total-topos}
  (i) Let \(B\) be the category \(0\to1\). A fibered topos over \(B\) is a morphism of topoi \(f\colon X_0\to X_1\), and the sheaves on the total site are the triples \((F_0,F_1,f^*F_1\to F_0)\). By Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)} this is the topos that contains \(X_0\) as an open and \(X_1\) as the complementary closed subtopos and that is glued along \(f_*\).

  (ii) A simplicial space \(X_\bullet\) defines a fibered topos over the opposite of the simplex category. The sheaves on the total site are the families of sheaves \(F_n\) on the \(X_n\) with morphisms \(\alpha^*F_m\to F_n\) for the maps \(\alpha\colon X_n\to X_m\) of the simplicial structure. This is the topos in which cohomological descent takes place \cite[V bis, 1.2.12]{SGA4}. The cartesian sections are the sheaves on \(X_0\) with a descent datum.

  More explicitly, on \(X_1\) compare the two pullbacks from the vertices via their maps to \(F_1\). This gives an isomorphism \(\alpha\) from the pullback at vertex~0 to the pullback at vertex~1. On \(X_2\) it satisfies \(\alpha_{02}=\alpha_{12}\alpha_{01}\), where the subscripts denote restriction along an edge. Conversely take in degree \(n\) the pullback of \(F_0\) at the last vertex and for \(\theta\colon[m]\to[n]\) use \(\alpha_{\theta(m),n}\) on \(X_n\), as in the Stacks Project \cite[Tag 0D7I]{StacksProject}. Repeating a vertex makes the corresponding edge map an invertible idempotent and hence the identity. For \(\rho\colon[l]\to[m]\) the triangle on \(\theta\rho(l),\theta(m),n\) gives the composition law. The last-vertex maps identify the sheaf so reconstructed with the original cartesian sheaf. The two vertices recover \(\alpha\), and a morphism in degree zero extends uniquely just when it commutes with \(\alpha\). Kock and Moerdijk \cite[Section~3, (3.1)]{KockMoerdijk1992} use \(\mu\colon d_0^*F_0\to d_1^*F_0\). Since \(d_i\) omits vertex \(i\), their \(\mu\) is \(\alpha^{-1}\).
\end{example}

\section{Sections and cartesian sections}\label{sec:vi1-cartesian-sections}

In this section \(E\to B\) is a fibered category over a small category \(B\). We write \(\uGamma=\uGamma(E/B)\) and \(\uLim=\uLim(E/B)\).

\begin{lemma}\label{lem:vi1-limits-of-sections}
  Let \(I\) be a small category.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If the \(E_b\) have inductive limits of type \(I\), so has \(\uGamma\), and they are formed in each fiber. If the \(f^*\) commute with these limits, the same is true for \(\uLim\).
    \item If the \(E_b\) have projective limits of type \(I\) and the \(f^*\) commute with them, then \(\uGamma\) and \(\uLim\) have projective limits of type \(I\), and they are formed in each fiber.
  \end{enumerate}
\end{lemma}
\sourcecredit{\cite[cote~19, scan~92]{GrothCote19}; for~\textup{(a)} SGA~4 \cite[I, 9.21.10]{SGA4}.}

\begin{proof}
  For a system \((X_i)\) of sections there are morphisms \(\colim X_i(b)\to\colim f^*X_i(c)\to f^*\colim X_i(c)\), and if \(f^*\) commutes with the projective limit, \(\lim X_i(b)\to\lim f^*X_i(c)\cong f^*\lim X_i(c)\). In either case these are the section maps. The maps into the inductive limit, respectively the projections from the projective limit, test both the composition law and compatibility of the universal map with the section maps. For a diagram of cartesian sections the first arrow in the inductive case and the arrow into \(\lim f^*X_i(c)\) in the projective case are isomorphisms. This proves both assertions.
\end{proof}

Restriction along any \(B'\to B\) preserves the limits so constructed. When the fibers are preadditive and the \(f^*\) additive, sums of compatible morphisms remain compatible. For additive fibers the zero object and biproducts are formed in each fiber. For abelian fibers and exact \(f^*\), the kernels and cokernels are formed there too, and the canonical map from coimage to image is an isomorphism since it is one at each object of \(B\).

\subsection*{The topos of cartesian sections}

\begin{theorem}\label{thm:vi1-cartesian-sections-topos}
  Suppose that the \(E_b\) are topoi and that the functors \(f^*\) commute with finite projective limits and with small inductive limits. Then \(\uLim(E/B)\) is a topos. In the same way, if the \(E_b\) are abelian categories with a generator and exact filtered inductive limits, and the \(f^*\) are exact and commute with small inductive limits, then \(\uLim(E/B)\) is such an abelian category.
\end{theorem}
\sourcecredit{\cite[cote~19, scans~92--93]{GrothCote19}, without the proof of existence of a small generating family. SGA~4 \cite[I, 9.25]{SGA4} gives generators more generally. Kock and Moerdijk \cite[Section~3, pp.~162--163]{KockMoerdijk1992} apply the existence theorem for inductive limits of topoi to the descent category in~(3.1), referring to Moerdijk \cite[Section~2]{Moerdijk1988} and to Makkai and Par\'e \cite{MakkaiPare1989}. For the corresponding limits of inverse image functors between \(\infty\)-topoi see Lurie \cite[Proposition~6.3.2.3]{LurieHTT}.}

\begin{proof}
  For the essentially small base of scan~92 one may first restrict to a small skeleton. Transport along the chosen isomorphisms back to the representatives extends cartesian sections and their morphisms, uniquely up to the canonical comparisons. For a small base the arrows of sections form a subset of a small product of Hom sets. In the abelian case small sums exist as filtered inductive limits of finite sums, and coequalizers then give all small inductive limits.

  The limits in question are formed in each fiber. A morphism of \(\uLim\) is an isomorphism if it is one in each fiber. So the exactness conditions in Giraud's characterization of topoi \cite[IV, 1.1.2 a), b), c), and~1.2]{SGA4} hold in \(\uLim\) because they hold in the \(E_b\), and in the abelian case filtered inductive limits are exact in \(\uLim\). It remains to find a small generating family. We shall put every image of a generator in a fiber of \(X\in\uLim\) inside a cartesian subsection of bounded size. Recall that the maps from generators into an object are jointly epimorphic. They determine its subobjects by recording which maps factor through them, since the maps into a subobject together cover it. Thus the subobjects form a small set. Quotients also form a small set, since they are determined by their kernel pairs.

  For every \(b\) let \(G_b\) be a small generating set of objects of \(E_b\). For an infinite cardinal \(\kappa\) we say that an object of \(E_b\) has \emph{size at most \(\kappa\)} if it is a quotient of a sum of at most \(\kappa\) objects of \(G_b\). We choose \(\kappa\) so large that \(B\) has at most \(\kappa\) arrows, that every \(G_b\) has at most \(\kappa\) elements, that every object of \(G_b\) has at most \(\kappa\) subobjects, and that \(f^*G\) has size at most \(\kappa\) for every arrow \(f\colon b\to c\) and every \(G\in G_c\). Then:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item The union of at most \(\kappa\) subobjects of size at most \(\kappa\) has size at most \(\kappa\). Every object is the union of its subobjects of size at most \(\kappa\).
    \item The functors \(f^*\) carry objects of size at most \(\kappa\) to objects of size at most \(\kappa\).
    \item Let \(W\) be an object of size at most \(\kappa\), and let \((W_\lambda)\) be a family of subobjects with union \(W\), such that every subfamily of at most \(\kappa\) members, including the empty subfamily, has an upper bound in the family. Then \(W=W_\lambda\) for some \(\lambda\).
  \end{enumerate}
  For (i), combine the presentations to cover the union, and use the images of maps from generators for the second assertion. For (ii), \(f^*\) preserves sums and epimorphisms, the latter being coequalizers. Apply the bound on \(f^*G\) to each term of the presentation. For (iii), let \(W\) be a quotient of the sum of \(G_i\in G_b\), \(i\in I\), where \(I\) has at most \(\kappa\) elements. The inverse images \(G_{i,\lambda}\) of the \(W_\lambda\) in \(G_i\) have the union \(G_i\). Indeed, the family is directed, so its union is its filtered inductive limit and inverse images of subobjects commute with this limit by exactness. This argument also applies in the abelian case, where arbitrary sums of subobjects need not commute with inverse images. For each \(i\) at most \(\kappa\) subobjects of \(G_i\) occur among them. So there is a set of at most \(\kappa\) indices \(\lambda\) for which all these subobjects occur. If \(W_\mu\) contains the corresponding \(W_\lambda\), then \(G_{i,\mu}=G_i\) for all \(i\), and \(W_\mu=W\).

  Let \(X\in\uLim\). For \(f\colon b\to c\) we identify \(X(b)\) with \(f^*X(c)\). Suppose that a subobject \(Y_0(b)\subset X(b)\) of size at most \(\kappa\) is given for every \(b\). We claim that there is a cartesian section \(Y\subset X\) with \(Y_0(b)\subset Y(b)\) such that all \(Y(b)\) have size at most \(\kappa\). We construct an increasing sequence of subobjects \(Y_n(b)\subset X(b)\) of size at most \(\kappa\) such that
  \[
    f^*Y_n(c)\subset Y_{n+1}(b),\qquad Y_n(b)\subset f^*Y_{n+1}(c)\qquad\text{for all }f\colon b\to c .
  \]
  Let \(Y_n\) be constructed. As \(X(c)\) is the union of its subobjects \(Z\) of size at most \(\kappa\), and \(f^*\) commutes with unions, \(Y_n(b)\) is the union of the \(Y_n(b)\cap f^*Z\). By (i) the union of at most \(\kappa\) of the \(Z\) is another such \(Z\), so the intersections satisfy the upper bound condition in (iii). We obtain a \(Z_f\subset X(c)\) of size at most \(\kappa\) with \(Y_n(b)\subset f^*Z_f\). Let \(Y_{n+1}(b)\) be the union of \(Y_n(b)\), of the \(f^*Y_n(c)\) for the arrows \(f\) with source \(b\), and of the \(Z_f\) for the arrows \(f\) with target \(b\). It has size at most \(\kappa\) by (i) and (ii). The unions \(Y(b)=\bigcup_nY_n(b)\) satisfy \(f^*Y(c)=Y(b)\), as we wanted.

  Up to isomorphism, the \(Y\in\uLim\) for which all \(Y(b)\) have size at most \(\kappa\) form a small set. Indeed, the sums used to present their values range over a small set, as do the quotients of each sum and then the choices of the section maps. They generate \(\uLim\). Indeed, if \(s,t\colon X\to X'\) are different, there are a \(b\) and a morphism \(G\to X(b)\) with \(G\in G_b\) on which \(s\) and \(t\) differ. We take for \(Y_0(b)\) the image of \(G\) and for the other \(Y_0(c)\) the initial object. Then \(s\) and \(t\) differ on \(Y\).
\end{proof}

A functor from a topos \(T\) to \(\uLim(E/B)\) commutes with finite projective and small inductive limits if and only if its composites with the evaluations do. This characterizes inverse image functors \cite[IV, 3.1.2, footnote]{SGA4}. Thus a morphism of topoi \(\uLim(E/B)\to T\) amounts to a family of morphisms \(E_b\to T\) with coherent comparison isomorphisms, and transformations are compatible families of transformations. This exhibits \(\uLim(E/B)\) as the \(2\)-colimit of the topoi \(E_b\).

For cofiltered \(B\), the projective \(2\)-limit instead requires isomorphisms \(X(c)\cong f_*X(b)\) \cite[VI, 8.2.8--8.2.9]{SGA4}. Taking adjoints does not preserve the requirement of invertibility. For \(B=(0\to1)\) take the map from two discrete points to one. Its inverse image is the diagonal and its direct image is product. Pulling back a two-element set \(S\) gives a cartesian family, but the adjoint of the identity is the diagonal \(S\to S\times S\). Conversely, the identity on the product gives a family for the projective limit, but its adjoint has the two projections as components. Neither comparison obtained by adjunction is invertible.

\subsection*{The left adjoint of the inclusion}

For a section \(X\) and \(b\in B\) consider the category \(b\backslash B\) of the pairs \((c,f)\) with \(f\colon b\to c\), and the system of the objects \(f^*X(c)\) of \(E_b\). For an arrow \(g\) from \((c,f)\) to \((d,gf)\) the transition morphism is the image under \(f^*\) of \(X(c)\to g^*X(d)\). He proposes for the left adjoint of the inclusion \(i\colon\uLim\to\uGamma\)
\begin{equation}\label{eq:vi1-cartesian-reflection}
  (rX)(b)=\colim_{(c,f)\in b\backslash B}f^*X(c).
\end{equation}
An example is \(B=\{0\to1\to2\to\cdots\}\), where every fiber is the category of pointed simplicial sets and every \(f^*\) for \(n\to n+1\) is the loop functor \(\Omega\). A section is a sequence with morphisms \(X_n\to\Omega X_{n+1}\), a prespectrum, and \((rX)_n=\colim_k\Omega^kX_{n+k}\) is the usual formula for the spectrum that belongs to it.

\begin{theorem}\label{thm:vi1-cartesian-reflection}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Suppose that the \(E_b\) have inductive limits of type \(b'\backslash B\) for all \(b'\in B\), and that the \(f^*\) commute with them. Suppose also that \(B\) has the following property.
    \begin{equation}\label{eq:vi1-connected-squares}
      \begin{minipage}{0.8\linewidth}
        For any two arrows \(b\leftarrow a\to d\) with the same source, the category of the pairs of arrows \(b\to c\leftarrow d\) that complete them to a commutative square is non-empty and connected.
      \end{minipage}
    \end{equation}
    Then~\eqref{eq:vi1-cartesian-reflection} is a left adjoint of \(i\). Condition~\eqref{eq:vi1-connected-squares} holds if \(B\) is filtered, if \(B\) has amalgamated sums, and if \(B\) has a final object.
    \item Suppose that the \(E_b\) are topoi, or abelian categories as in Theorem~\ref{thm:vi1-cartesian-sections-topos}, and that the \(f^*\) commute with all small limits, inductive and projective. Then \(i\) has a left adjoint, for every small category \(B\).
  \end{enumerate}
\end{theorem}
\sourcecredit{For~\textup{(a)} \cite[cote~19, scan~88, Prop.]{GrothCote19}. In the setting of \(\infty\)-categories Lurie proves \textup{(b)} for all fibered categories with presentable fibers in which the \(f^*\) have left adjoints \cite[Proposition~5.5.3.17]{LurieHTT}.}

\begin{proof}
  (a) Let \(u\colon a\to b\) be an arrow of \(B\). The functor \(u^*\) carries the system of the \(f^*X(c)\), \((c,f)\in b\backslash B\), to the restriction of the system of the \(f'^*X(c)\), \((c,f')\in a\backslash B\), along the functor \(b\backslash B\to a\backslash B\), \((c,f)\mapsto(c,fu)\). Condition~\eqref{eq:vi1-connected-squares} says that this functor is cofinal. So \(u^*(rX)(b)\cong(rX)(a)\), and \(rX\) is a cartesian section. The morphisms \(X(b)\to(rX)(b)\) given by the object \((b,\id_b)\) form a morphism of sections \(X\to rX\). Let \(\alpha\colon X\to Y\) be a morphism to a cartesian section. The morphisms \(f^*X(c)\to f^*Y(c)\cong Y(b)\) define a morphism \(rX\to Y\) that extends \(\alpha\). It is the only one, because the canonical morphism \(f^*X(c)\to(rX)(b)\) is the composite of \(f^*X(c)\to f^*(rX)(c)\) and \(f^*(rX)(c)\cong(rX)(b)\).

  If \(B\) has amalgamated sums, the category in~\eqref{eq:vi1-connected-squares} has an initial object. If \(B\) has a final object \(e\), it has the final object \(b\to e\leftarrow d\). If \(B\) is filtered, there is a commutative square \(b\to c\leftarrow d\), and two such squares map to a third one. One can dispense with filteredness even in simple cases. In a groupoid every arrow \(u\) is invertible, so precomposition with \(u\) is an isomorphism of the two indexing categories. A nontrivial group viewed as a category is not filtered, since no arrow equalizes two distinct elements.

  (b) By Lemma~\ref{lem:vi1-limits-of-sections} the functor \(i\) commutes with small projective limits. By Theorem~\ref{thm:vi1-cartesian-sections-topos} the category \(\uLim\) is a topos or an abelian category with a generator and exact filtered inductive limits. So it has small projective limits and a small cogenerating family, and a functor on it that commutes with small projective limits has a left adjoint \cite[I, 8.12.8]{SGA4}.
\end{proof}

\begin{correction}[Scan 90]\label{corr:vi1-fibered-left-adjoint}
  On scan~88 he supposes that the limit~\eqref{eq:vi1-cartesian-reflection} exists and that its formation commutes with every change of base \(u^*\). The comparison here changes the indexing category from \(b\backslash B\) to \(a\backslash B\) as well as applying \(u^*\). On scan~90 the hypothesis is only that the \(E_b\) have small inductive limits and that the \(f^*\) commute with them. This does not suffice, even if the \(E_b\) are topoi and the \(f^*\) are inverse image functors of morphisms of topoi.

  Let \(B\) be the category \(b_0\xleftarrow{u}a\xrightarrow{v}b_1\). Let \(x\) be a point of a topological space \(S\) that has no smallest neighborhood. Let \(E_{b_0}\) be the category of sheaves on \(S\), let \(E_a\) and \(E_{b_1}\) be the category of sets, let \(u^*F=F_x\) be the stalk, and let \(v^*\) be the identity. Then \(\uLim\) is equivalent to the category of sheaves on \(S\), and \(i\colon\uLim\to\uGamma\) has no left adjoint.
\end{correction}

\begin{proof}
  A cartesian section is a sheaf \(F\) on \(S\) together with two sets that are identified with \(F_x\). Let \(X\) be the section with \(X(b_0)=\emptyset\), \(X(a)=\emptyset\), and \(X(b_1)\) a point. The morphisms from \(X\) to the cartesian section of \(F\) are the elements of \(F_x\). If \(i\) had a left adjoint, the functor \(F\mapsto F_x\) would be representable, so it would commute with products. We regard the open neighborhoods \(U\) of \(x\) as subsheaves of the final sheaf. The stalk of each \(U\) at \(x\) is a point. The product of all \(U\) is the interior of their intersection, and its stalk at \(x\) is empty, since \(x\) has no smallest neighborhood.
\end{proof}

Gemini~4 Neon gives a case where the formula~\eqref{eq:vi1-cartesian-reflection} fails although the left adjoint exists. Over the same category \(b_0\leftarrow a\to b_1\) take the category of sets for every fiber and the identity for every \(f^*\). By Theorem~\ref{thm:vi1-cartesian-reflection}(b) there is a left adjoint; it sends a section \(X\) to the constant section with the value \(X(b_0)\sqcup_{X(a)}X(b_1)\). If \(X(a)=\emptyset\) and \(X(b_0)\), \(X(b_1)\) are points, the formula gives a set with two elements at \(a\) and sets with one element at \(b_0\) and \(b_1\).

The consequences that he draws hold nevertheless. The cartesian sections form a topos by Theorem~\ref{thm:vi1-cartesian-sections-topos}. If \(E\) is a fibered topos that is also opfibered, the \(f^*\) commute with all small limits, so \(i\) has a left adjoint by Theorem~\ref{thm:vi1-cartesian-reflection}(b), and he describes generators of \(\uLim\) as follows. A family of objects \(G\) of a category is \emph{strictly generating} if a morphism \(w\) is an isomorphism as soon as all maps \(\Hom(G,w)\) are bijective.

\begin{corollary}\label{cor:vi1-generators-of-lim}
  Suppose that \(i\) has a left adjoint \(r\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \((X_\lambda)\) is a strictly generating family of \(\uGamma\), then \((rX_\lambda)\) is one of \(\uLim\).
    \item Suppose that the \(E_b\) have small sums and that the \(f^*\) have left adjoints \(f_!\). For \(Z\in E_b\) let \(b_!Z\) be the section \(c\mapsto\coprod_{f\colon b\to c}f_!Z\). Then \(Z\mapsto r(b_!Z)\) is left adjoint to the evaluation \(\uLim\to E_b\). If \(G_b\) is a strictly generating family of \(E_b\) for every \(b\), the objects \(r(b_!G)\) with \(b\in B\) and \(G\in G_b\) form a strictly generating family of \(\uLim\).
  \end{enumerate}
\end{corollary}
\sourcecredit{\cite[cote~19, scans~88--90]{GrothCote19}, where a corollary of Deligne is used for the generators of \(\uGamma\); compare SGA~4 \cite[V bis, 1.2.11, 1.2.12]{SGA4}.}

\begin{proof}
  (a) \(\Hom(rX_\lambda,Y)=\Hom(X_\lambda,iY)\), and \(i\) is fully faithful. (b) A morphism \(b_!Z\to X\) consists of compatible morphisms \(f_!Z\to X(c)\), that is \(Z\to f^*X(c)\), and it is determined by \(Z\to X(b)\). So \(\Hom(b_!Z,X)=\Hom(Z,X(b))\).
\end{proof}

\subsection*{Projective limits of cartesian sections}

If the \(f^*\) commute with projective limits, these are formed in \(\uLim\) as in the fibers. In a deleted line of scan~93 he asks for a counterexample in the other case. The example in Correction~\ref{corr:vi1-fibered-left-adjoint} is one: in \(\uLim\) the product of the neighborhoods \(U\) has the empty value at \(a\), and the product of their values at \(a\) is a point. The difficulty noted by Grothendieck is precisely that these limits are not computed pointwise \cite[cote~19, scan~93]{GrothCote19}. They become clear when one regards the cartesian sections as sheaves on the total site.

\begin{proposition}\label{prop:vi1-limits-in-cartesian-sections}
  Suppose that the \(E_b\) are topoi and that the \(f^*\) are inverse image functors of morphisms of topoi, with the right adjoints \(f_*\). Let \(\widetilde E=\uGamma(E^\triangle/B)^\op\) be the total topos \cite[VI, 7.4.7, 7.4.8]{SGA4}.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The inclusion of \(\uLim\) in \(\widetilde E\) is the inverse image functor \(q^*\) of a morphism of topoi \(q\colon\widetilde E\to\uLim\), and \(q_*q^*=\id\).
    \item The projective limit in \(\uLim\) of a system \((X_i)\) is \(q_*\) of the object \(b\mapsto\lim_iX_i(b)\) of \(\widetilde E\).
    \item The evaluation \(\uLim\to E_b\) has the right adjoint \(K\mapsto q_*(b_*K)\), where \(b_*K\) is the object \(c\mapsto\prod_{f\colon b\to c}f_*K\) of \(\widetilde E\). If \(K\) runs through a cogenerating family of \(E_b\) for every \(b\), the objects \(q_*(b_*K)\) form a cogenerating family of \(\uLim\).
    \item If \(B\) satisfies~\eqref{eq:vi1-connected-squares} and the \(f^*\) commute with projective limits of type \((b'\backslash B)^\op\), then \((q_*F)(b)=\lim_{(c,f)}f^*F(c)\), where \((c,f)\) runs through \((b\backslash B)^\op\).
  \end{enumerate}
\end{proposition}
\sourcecredit{For~\textup{(c)} and~\textup{(d)} see the margin of \cite[cote~19, scan~88]{GrothCote19} and scans~90--91.}

\begin{proof}
  (a) By Theorem~\ref{prop:vi1-fibered-sites}(c) and Lemma~\ref{lem:vi1-limits-of-sections} the inclusion commutes with finite projective limits and with small inductive limits. As both categories are topoi, it has a right adjoint \cite[IV, 3.1.2, footnote]{SGA4}. Full faithfulness identifies the unit \(\id\to q_*q^*\) as an isomorphism.

  (b) The functor \(q_*\) commutes with projective limits, so \(\lim X_i=\lim q_*q^*X_i=q_*(\lim q^*X_i)\), and projective limits in \(\widetilde E\) are formed in each fiber.

  (c) For \(v\colon c\to d\) the transition \((b_*K)(d)\to v_*((b_*K)(c))\) uses the projections indexed by \(vf\) for \(f\colon b\to c\), since \(v_*\) preserves products and \(v_*f_*\cong(vf)_*\). A map \(F(b)\to K\) gives components
  \[
    F(c)\longrightarrow f_*F(b)\longrightarrow f_*K.
  \]
  The composition law for \(F\) gives compatibility, and the projection at \(\id_b\) recovers the map we started from. Conversely, compatibility with \(f\) forces this formula on every projection. Hence \(\Hom(X,q_*b_*K)\cong\Hom(X(b),K)\) for \(X\in\uLim\). Two distinct maps differ in some fiber. Postcompose there with a map to a cogenerator that distinguishes them and transpose to obtain the assertion.

  (d) This is Theorem~\ref{thm:vi1-cartesian-reflection}(a) for the fibered category \(E^\triangle\), whose fibers are the \((E_b)^\op\). The colimit in those fibers becomes the limit on the opposite indexing category in~(d).
\end{proof}

The distinction between~(a) and~(d) matters for scans~90--91. Whenever the inclusion \(j\colon\uLim\to\uGamma(E^\triangle/B)^\op\) has a right adjoint, that adjoint carries any cogenerating family of the target to one of \(\uLim\), by adjunction and faithfulness. But preservation of all small projective limits by the \(f^*\) alone does not ensure the existence of this adjoint for general fibers. Take the fibered category of Correction~\ref{corr:vi1-fibered-left-adjoint} and replace its fibers by their opposites. The new fibers have all small projective limits and reindexing preserves them. By Proposition~\ref{prop:vi1-opposite-fibration} the new \(j\) identifies with the opposite of the old \(i\). A right adjoint would give precisely the left adjoint ruled out by the stalk example. In~(a) it is the topos hypotheses that give the right adjoint, even when reindexing fails to preserve products.

\subsection*{Change of base}

Let \(F\colon B'\to B\) be a functor between small categories, and let \(E'=E\times_BB'\). Composition with \(F\) defines functors \(F^*\colon\uGamma(E/B)\to\uGamma(E'/B')\) and \(F^*_{\cart}\colon\uLim(E/B)\to\uLim(E'/B')\).

\begin{proposition}\label{prop:vi1-sections-base-change}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If the \(E_b\) have small inductive limits and the \(f^*\) have left adjoints \(f_!\), then \(F^*\) has a left adjoint \(F_!\), with \((F_!X)(b)=\colim u_!X(b')\) over the pairs \((b',u\colon F(b')\to b)\).
    \item If the \(E_b\) have small projective limits and the \(f^*\) commute with them, then \(F^*\) has a right adjoint \(F_*\), with \((F_*X)(b)=\lim u^*X(b')\) over the pairs \((b',u\colon b\to F(b'))\).
    \item Let \(i\) and \(i'\) be the inclusions of the cartesian sections over \(B\) and \(B'\). If \(F^*\) and \(i\) have left adjoints \(F_!\) and \(r\), then \(rF_!i'\) is left adjoint to \(F^*_{\cart}\). If they have right adjoints \(F_*\) and \(s\), then \(sF_*i'\) is right adjoint to \(F^*_{\cart}\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~19, scans~87--88]{GrothCote19}. For categories that are fibered and opfibered see SGA~4 \cite[V bis, 1.2.9--1.2.11, especially Lemma~1.2.10]{SGA4}. The proof there gives the colimit formula with \(\alpha_*\) for our \(\alpha_!\) and obtains the other adjoint by duality. In~\textup{(b)} below we only need the stated preservation of limits.}

\begin{proof}
  (a) A morphism in the indexing category at \(b\) is an arrow \(k\colon x\to y\) of \(B'\) with \(u=vF(k)\). The corresponding map is
  \[
    u_!X(x)\cong v_!F(k)_!X(x)\longrightarrow v_!X(y),
  \]
  induced by the transpose of the section map of \(X\). Coherence of the adjunctions and the section law give functoriality. For \(w\colon b\to c\), applying \(w_!\) to the colimit and sending \(u\) to \(wu\) gives \(w_!(F_!X)(b)\to(F_!X)(c)\), since \(w_!\) is a left adjoint. The section laws follow on each term of the diagram. A morphism \(X\to F^*Y\) gives a cocone at \(b\) by
  \[
    u_!X(x)\longrightarrow u_!Y(F(x))\longrightarrow Y(b).
  \]
  The resulting maps form a morphism \(F_!X\to Y\). Conversely, use its components at \(F(x)\) on the terms indexed by \(\id_{F(x)}\). The cocone relations give compatibility with \(k\). Compatibility with the section maps along \(u\) recovers the entire cocone, so the two operations are inverse.

  (b) Here \(k\colon x\to y\) satisfies \(v=F(k)u\), and the diagram map is
  \[
    u^*X(x)\longrightarrow u^*F(k)^*X(y)\cong v^*X(y).
  \]
  For \(w\colon a\to b\), the limit at \(a\) maps to \(w^*(F_*X)(b)\) by its projections at the arrows \(uw\), since \(w^*\) preserves the limit at \(b\). The projections verify the section laws. From a morphism \(F^*Y\to X\) obtain the cone
  \[
    Y(b)\longrightarrow u^*Y(F(x))\longrightarrow u^*X(x).
  \]
  This gives \(Y\to F_*X\). Projecting at the identities gives the inverse, since each \(u\)-projection factors through the section map along \(u\) followed by \(u^*\) of the identity projection.

  (c) For cartesian sections \(X'\) over \(B'\) and \(Y\) over \(B\) one has \(\Hom(X',F^*_{\cart}Y)=\Hom(F_!i'X',iY)=\Hom(rF_!i'X',Y)\), and in the same way for right adjoints.
\end{proof}

On scans~87--88 Grothendieck writes \(F_*\) for the left adjoint and \(F_+\) for the right adjoint. His suggestion for the latter assumes only the existence of small projective limits in the fibers. Preservation in~(b) suffices and can matter, as the following example shows. It is not necessary for every individual restriction. For \(B=(0\xrightarrow{t}1)\), evaluation at \(1\) has right adjoint \(K\mapsto(t^*K,K,\id_{t^*K})\) for any \(t^*\), since the component at \(0\) of a map into this section is forced by the one at \(1\). In particular one can take both fibers to be sets and \(t^*\) the power set functor, which does not preserve the terminal object.

\begin{counterexample}\label{ce:vi1-no-final-section}
  Let \(B\) have one object and the arrows \(t^n\), \(n\ge0\). Let the fiber be the category of sets, and let \(t^*S\) be the set of all subsets of \(S\), with \(t^*(h)(A)=h(A)\) for \(h\colon S\to S'\) and \(A\subset S\). The category \(\uGamma(E/B)\) has no final object. So for \(B'=\emptyset\) the functor \(F^*\) has no right adjoint.
\end{counterexample}

\begin{proof}
  A section is a set \(S\) with a map \(s\colon S\to t^*S\), in other words a directed graph with an edge \(x\to y\) exactly when \(y\in s(x)\). A map \(h\) of sections satisfies \(s'(h(x))=h[s(x)]\), so it maps the successors of each vertex onto all the successors of its image. See Ad\'amek, Milius and Moss \cite[Section~2, arXiv Example~2.1(1)]{AdamekMiliusMoss2020}. The following argument is Lambek's \cite[Lemma~2.2, pp.~153--154]{Lambek1968}. Suppose that \((S,s)\) is a final object. The set \(t^*S\) with the map \(t^*(s)\) is another section, and \(s\) is a morphism from \((S,s)\) to it. Let \(h\) be the morphism from \((t^*S,t^*(s))\) to \((S,s)\). Then \(hs=\id_S\), because \((S,s)\) is final, and \(sh=t^*(h)t^*(s)=t^*(hs)=\id\). So \(s\) is a bijection between \(S\) and the set of its subsets. By Cantor's theorem there is none.
\end{proof}

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-fibred-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Cote~19, scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Cote~19, scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
73 & Fibrations over a groupoid & Right: Proposition~\ref{prop:vi1-transportable}(a) \\ \addlinespace[0.35em]
73 & Every functor is isomorphic to a transportable one, unique up to equivalence & Right if \(E\) may be replaced by an equivalent category: Proposition~\ref{prop:vi1-transportable}(b) \\ \addlinespace[0.35em]
75 & A transportable functor is faithful if and only if its fibers are preordered & Right for fibrations, not in general: Correction~\ref{corr:vi1-preordered-fibres} \\ \addlinespace[0.35em]
75 & Four conditions for a presheaf & Equivalent with transport and discreteness up to equivalence. See Proposition~\ref{prop:vi1-discrete-fibres} \\ \addlinespace[0.35em]
75--76 & Structures of a given kind; when \(E\) can be recovered from them & Right: Proposition~\ref{prop:vi1-structures} \\ \addlinespace[0.35em]
84--85 & The sheaves on a fibered site are given by sheaves on the fibers with morphisms between their inverse images & Yes, even for continuous changes of base. See Theorem~\ref{prop:vi1-fibered-sites} \\ \addlinespace[0.35em]
87--88 & Adjoints of the change of base & Preservation of projective limits suffices on the right. Fiberwise completeness alone gives no such guarantee. See Proposition~\ref{prop:vi1-sections-base-change}, Counterexample~\ref{ce:vi1-no-final-section} \\ \addlinespace[0.35em]
88 & Formula for the left adjoint of \(\uLim\to\uGamma\) & Under the base change hypothesis. Sufficient conditions on \(B\) in Theorem~\ref{thm:vi1-cartesian-reflection} \\ \addlinespace[0.35em]
88 & Dual formula and right adjoints of evaluations & For topoi see~(c), and for the formula use the additional hypotheses of~(d) in Proposition~\ref{prop:vi1-limits-in-cartesian-sections} \\ \addlinespace[0.35em]
89 & Left adjoints of the evaluations; generators & Right: Corollary~\ref{cor:vi1-generators-of-lim} \\ \addlinespace[0.35em]
90 & The left adjoint exists if the \(f^*\) commute with inductive limits & Not in general: Correction~\ref{corr:vi1-fibered-left-adjoint} \\ \addlinespace[0.35em]
90--91 & Cogenerators of \(\uLim\) & Transfer by the right adjoint when it exists. See Proposition~\ref{prop:vi1-limits-in-cartesian-sections}(c) \\ \addlinespace[0.35em]
92 & Which properties of the fibers \(\uLim\) inherits & Right: Lemma~\ref{lem:vi1-limits-of-sections}, Theorem~\ref{thm:vi1-cartesian-sections-topos} \\ \addlinespace[0.35em]
93 & \(\uLim\) is a topos; a small generating family exists & Right: Theorem~\ref{thm:vi1-cartesian-sections-topos} \\ \addlinespace[0.35em]
93 & How to calculate projective limits in \(\uLim\) & In two steps: Proposition~\ref{prop:vi1-limits-in-cartesian-sections}(b) \\ \addlinespace[0.35em]
95 & Fibered and opfibered categories & Right: Proposition~\ref{prop:vi1-opposite-fibration}(c) \\ \addlinespace[0.35em]
96 & Is there an intrinsic description of the opposite fibered category? & Yes: Proposition~\ref{prop:vi1-opposite-fibration} \\
\end{longtable}
}

%% file: 01e_kinds_of_structure.tex
\chapter{Kinds of structure and prescribed limits}\label{ch:vi1-structures}

A group in a category \(C\) with finite products is an object \(G\) of \(C\) with morphisms \(G\times G\to G\), \(e\to G\) and \(G\to G\), where \(e\) is the final object, such that certain diagrams commute. One can say the same with a single functor. Let \(\Gamma\) be the opposite of the category of the free groups with finitely many generators. In \(\Gamma\) the free group with one generator is a group, and every group in \(C\) is its image under a functor \(\Gamma\to C\) that commutes with finite products. Once the image of the universal group is identified with the given group, there is a unique isomorphism between any two such functors respecting that identification. Indeed the components on the other free groups are forced by the product projections, and they respect every word since the identification respects the group operations. So \(\Gamma\) contains a universal group. In the same way there are a universal ring, a universal Lie algebra, and so on.

How far does this go? One can admit several base objects, morphisms between objects that are constructed from them by projective and inductive limits, and axioms on these morphisms. One can consider such structures in categories in which other limits exist and other exactness conditions hold. Is every kind of structure represented by one category, which contains a universal structure of this kind? How is this category built from the base objects, the data and the axioms? And how much does one know about a kind of structure if one knows the structures of this kind in sets?

These are Grothendieck's questions in the dossier ``Topos et structures alg\'ebriques'' \cite[cote~161-2, scans~4--16, 27--34, 57--107]{GrothCote161-2} and on some pages of cotes~161-1 and~161-3. In the summer of 1973 he lectured about them in Buffalo, and there he corrected some of the statements in these notes \cite{Hua2026ProblemThree,Hua2026Buffalo}. We find the following.

\begin{itemize}
  \item \emph{Functors on a small subcategory.} A small full subcategory \(C\) of \(E\) generates \(E\) in the strict sense, or is dense, if every object of \(E\) is in a canonical way the inductive limit of objects of \(C\). Suppose that a functor on \(C\) is compatible with all inductive limits in \(E\) of diagrams in \(C\) whose limit is again in \(C\). Does it extend to \(E\) by a functor preserving all small inductive limits? This is not true in general (Counterexample~\ref{ce:vi1-dense-kan-star}), but it is true if \(E\) is a topos (Proposition~\ref{prop:vi1-star-sufficient}). Kelly's criterion says what is needed in general. Grothendieck also asks which properties of a category \(E\) with finite projective limits and small inductive limits make the canonical extension to \(\widehat C\) left exact for every small \(C\) with finite projective limits and every left exact functor \(C\to E\). By a theorem of Garner and Lack these are precisely Giraud's conditions without the generating family (Theorem~\ref{prop:vi1-topos-recognition}).
  \item \emph{Envelopes.} Every small category has a universal functor to a category in which prescribed limits exist and prescribed exactness conditions hold (Theorem~\ref{thm:vi1-exact-envelope}). He states this theorem and proves it up to one construction, which he announces and does not give. We supply it. The statement needs some care: one of his definitions has to be changed (Correction~\ref{corr:vi1-lambda-functors}), and the exactness conditions may only speak of limits that are prescribed, as he requires (Remark~\ref{rem:vi1-scan10-open}).
  \item \emph{A category inside its envelope.} If one adds projective and inductive limits to a category, it remains a full subcategory (Theorem~\ref{thm:vi1-full-in-envelope}). He proves this for projective limits, and expects it only for them. As a consequence one can add all small projective and inductive limits at once without leaving the universe (Corollary~\ref{cor:vi1-large-envelope}), where he expected trouble.
  \item \emph{Algebraic structures.} For small sets of limit types and exactness conditions satisfying \textup{(B)}, the structures obtained by adding data and axioms are precisely those represented by a category generated by the base objects (Theorem~\ref{thm:vi1-problem-three}). This was ``problem three'' of the lectures; for small sets of limit types without exactness conditions see \cite[Theorem~5.1]{Hua2026ProblemThree}. The converse can fail for a large class of types, even for finite projective limits together with all small inductive limits. It is not enough that morphisms of structures are determined by the base objects (Counterexample~\ref{ce:vi1-faithful-not-generating}). He also asks for a characterization by properties of the 2-functor that assigns to a category \(E\) the structures in \(E\). He finds one property. Together with two conditions of smallness it is sufficient (Theorem~\ref{thm:vi1-intrinsic-algebraic}).
  \item \emph{Projective limits.} If only projective limits are used, a kind of structure is known if one knows the structures of this kind in sets and their base objects (Proposition~\ref{prop:vi1-structures-in-sets}). He asks which 2-functors are obtained in this way, and Proposition~\ref{prop:vi1-reconstruction} is an answer. For all small projective limits the kinds of structure correspond to the categories that have small inductive limits and a small dense subcategory (Theorem~\ref{thm:vi1-complete-theories}). For finite projective limits he finds the duality of Gabriel and Ulmer (Proposition~\ref{prop:vi1-models-generators}). He compares kinds of structure, categories and topoi in a table, in which we have to change the entries for faithful and fully faithful morphisms (Theorem~\ref{thm:vi1-finite-limit-dictionary}). The second of these entries becomes right if one takes the countable projective limits instead of the finite ones (Proposition~\ref{prop:vi1-uncountable-limits}). For finite products several categories can give the same structures in sets. He asks for all of them, and Proposition~\ref{prop:vi1-finite-product-theories} describes them.
\end{itemize}

We fix a universe \(\mathcal U\). A set is small if it is isomorphic to an element of \(\mathcal U\), and a \(\mathcal U\)-category is a category in which the sets \(\Hom(x,y)\) are small. All categories are supposed to be \(\mathcal U\)-categories, except where we say otherwise, and the values of a presheaf are small sets.

\section{Functors on a dense subcategory}\label{sec:extensions}

Let \(C\) be a small category and \(\varphi\colon C\to E\) a functor. An object \(X\) of \(E\) defines the presheaf \({}^a\varphi(X)\colon c\mapsto\Hom(\varphi(c),X)\) on \(C\), and the category \(C/X\) of the pairs that consist of an object \(c\) of \(C\) and a morphism \(\varphi(c)\to X\). If \(E\) has small inductive limits, the functor \({}^a\varphi\colon E\to\widehat C\) has the left adjoint
\[
  \overline\varphi\colon\widehat C\to E,\qquad\overline\varphi(G)=\colim_{(c,x)\in C/G}\varphi(c).
\]
Up to isomorphism \(\overline\varphi\) is the only functor \(\widehat C\to E\) that extends \(\varphi\) and commutes with small inductive limits.

Grothendieck calls \(\varphi\) \emph{strictly generating} if every object \(X\) of \(E\) is the inductive limit of the \(\varphi(c)\) over \(C/X\). Today one says that \(\varphi\) is \emph{dense}. On scan~57 of cote~161-2 he collects equivalent conditions. These are the main ones.

\begin{proposition}\label{prop:vi1-dense-kan}
  Let \(C\) be a small category, \(E\) a category with small inductive limits and \(\varphi\colon C\to E\) a functor. The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\varphi\) is dense;
    \item \({}^a\varphi\colon E\to\widehat C\) is fully faithful;
    \item \(\overline\varphi\colon\widehat C\to E\) is a localization;
    \item for every category \(F\) with small inductive limits, \(v\mapsto v\varphi\) is a fully faithful functor from the category of the functors \(E\to F\) that commute with small inductive limits to the category of all functors \(C\to F\).
  \end{enumerate}
  The Yoneda embedding \(C\to\widehat C\) is dense, and for it the functor in \textup{(d)} is an equivalence.
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~57, and cote~161-1, scans~18, 20]{GrothCote161-2,GrothCote161-1}. For a full subcategory \(C\) of \(E\) the equivalence of \textup{(a)} and \textup{(b)} is in SGA~4 \cite[I, 7.2(i)]{SGA4}, where \(C\) is called generating by strict epimorphisms. See also Kelly \cite[Theorem~5.1]{Kelly1982}.}

\begin{proof}
  A morphism of presheaves \({}^a\varphi(X)\to{}^a\varphi(Y)\) assigns to every \(\varphi(c)\to X\) a morphism \(\varphi(c)\to Y\), compatibly with the arrows of \(C/X\). So (b) says that \(\Hom(X,Y)\) is the projective limit of the sets \(\Hom(\varphi(c),Y)\) over \(C/X\), for all \(X\) and \(Y\), and this is (a). By Proposition~\ref{prop:vi1-idempotent-localization}, (b) and (c) are equivalent. Suppose (a), and let \(v\) and \(v'\) commute with small inductive limits. Then \(v(X)=\colim_{C/X}v(\varphi(c))\), and the same for \(v'\), so every morphism \(v\varphi\to v'\varphi\) comes from exactly one morphism \(v\to v'\). This is (d). Suppose (d), and take \(F=\Set^\op\). For every \(Y\in E\) the functor \(\Hom(-,Y)\colon E\to\Set^\op\) commutes with inductive limits, and its composite with \(\varphi\) is \({}^a\varphi(Y)\). So (d) says that the maps \(\Hom(Y,Y')\to\Hom({}^a\varphi(Y),{}^a\varphi(Y'))\) are bijective. If \(\varphi\) is the Yoneda embedding, then \({}^a\varphi\) is the identity, and every \(u\colon C\to F\) extends to \(\overline u\).
\end{proof}

For the special cases on scan~57, first suppose that \({}^a\varphi\) takes its values in \(\Ind(C)\). The resulting functor \(E\to\Ind(C)\) has as left adjoint the restriction of \(\overline\varphi\). Density means that this right adjoint is fully faithful, or equivalently that its left adjoint is a localization. The same argument works if \(E\) has only small filtered inductive limits, by taking the inductive limit of the \(\varphi(c)\) over the elements of each ind-object.

The filteredness of \(C/X\) used here follows, for instance, if \(C\) has finite inductive limits and \(\varphi\) preserves them. For a finite diagram in \(C/X\), take the inductive limit of its sources in \(C\). Its image under \(\varphi\) then has the required map to \(X\). Left exactness alone, mentioned beside a doubtful limit sign on the sheet, would not suffice. The functor from the one-object category with just the identity to \(\Set\) picking a singleton is left exact and dense, yet \(C/X\) is the discrete category on \(X\).

If the values of \({}^a\varphi\) are representable, one obtains a right adjoint \(\psi\) to \(\varphi\) itself. Then density is equivalent to full faithfulness of \(\psi\), or to \(\varphi\) being a localization. If \(E\) is a topos, \(C\) has finite projective limits and \(\varphi\) is left exact, then \(\overline\varphi\) is the inverse image functor of a morphism of topoi \(E\to\widehat C\) \cite[IV, 4.9.4]{SGA4}, and \(\varphi\) is dense if and only if this makes \(E\) a subtopos of \(\widehat C\). Two further questions arise on scan~57. In his condition~b\('\)), which is (c) here, he asks whether it is enough that \(\overline\varphi\) be essentially surjective. It is not. Let \(C\) have two objects and no arrows except the identities, and let \(\varphi\colon C\to\Set\) send both to a one-point set. Then \(\overline\varphi(S,T)=S\amalg T\), so every set is a value of \(\overline\varphi\), but \({}^a\varphi(X)=(X,X)\) is not full. The other point is his condition~(g), and it leads to a question that he also asks in cote~161-1.

Let \(E\) have small inductive limits, let \(C\) be a small full subcategory of \(E\) that is dense in \(E\), and let \(u\colon C\to F\) be a functor to a category with small inductive limits. When does \(u\) extend to a functor \(E\to F\) that commutes with small inductive limits? On scan~18 of cote~161-1 he notes that the following condition is necessary.
\begin{itemize}
  \item[\((*)\)] If the inductive limit in \(E\) of a small inductive system \((X_i)\) in \(C\) is an object \(Y\) of \(C\), then \(\colim u(X_i)\to u(Y)\) is an isomorphism.
\end{itemize}
On scan~20 he asks whether this is sufficient. Write \(\alpha\) for extension by inductive limits over \(C/X\) and \(\beta\) for restriction, as on scan~18. Since \(C\) is full, \(C/c\) has a final object for \(c\in C\), so \(\beta\alpha u\cong u\). Density gives \(\alpha\beta v\cong v\) for every \(v\) commuting with small inductive limits. Thus the issue is whether \(\alpha u\) commutes with them. His lemma asks whether, for every small diagram \(i\mapsto c_i\) in \(C\) with inductive limit \(Y\) in \(E\), the canonical map
\[
  \colim_i u(c_i)\longrightarrow
      (\alpha u)(Y)=\colim_{(c\to Y)\in C/Y}u(c)
\]
is an isomorphism. The limit sign in \((*)\) on scan~18 points left. We read it as an inductive limit in view of the words there and the comparison on scan~20. At the end of the lemma the transcription has \(\beta\) where we use \(\alpha\), since \(Y\) need not belong to \(C\). This last distinction was also noted by Codex (OpenAI GPT-6) in reading the sheet.

To see the reduction, take any small diagram \(i\mapsto X_i\) in \(E\). Index a single diagram in \(C\) by the pairs \((i,a\colon c\to X_i)\), with arrows given by \(s\colon i\to j\) and \(h\colon c\to d\) satisfying \(X(s)a=bh\) for the target \((j,b)\). A cocone on its objects \(c\) is a family of cocones on the separate \(C/X_i\), compatible under postcomposition. Indeed every arrow factors using first \(s\) with identity on \(c\), then \(h\) over \(j\). By density these families are exactly the cocones on the \(X_i\). Applying the same description to the \(u(c)\) gives the inductive limit of the \((\alpha u)(X_i)\). The comparison of the lemma for this single diagram is therefore precisely the required comparison for \(\alpha u\).

He asks finally whether the system indexed by \(I\) is cofinal in \(C/Y\), and suggests that stability of \(C\) under finite inductive limits in \(E\) suffices. Cofinality would prove the lemma. The comparisons in the lemma, however, only involve diagrams on \(C/Y\) that come from functors on \(C\) satisfying \((*)\). We read condition~(g) on scan~57 of cote~161-2 in the light of scans~18 and~20 as proposing the sufficiency of \((*)\) under this stability hypothesis. The phrasing of~(g) is compressed. The functors there have source \(C\), though the ambient functor category is written with source \(E\). Here is a criterion for extension.

\begin{theorem}[Kelly]\label{thm:vi1-dense-extension}
  Let \(\varphi\colon C\to E\) be a dense functor from a small category to a category with small inductive limits, and let \(u\colon C\to F\) be a functor to another such category. The following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(u\cong v\varphi\) for a functor \(v\colon E\to F\) that commutes with small inductive limits;
    \item \(\overline u\colon\widehat C\to F\) makes every morphism invertible that \(\overline\varphi\) makes invertible;
    \item for every \(Y\in F\) the presheaf \(c\mapsto\Hom(u(c),Y)\) is isomorphic to \({}^a\varphi(X)\) for some \(X\in E\).
  \end{enumerate}
\end{theorem}
\sourcecredit{Kelly \cite[Theorem~5.56, p.~108]{Kelly1982}.}

\begin{proof}
  For a morphism \(s\) of \(\widehat C\) and \(Y\in F\), the map \(\Hom(\overline u(s),Y)\) is the map \(\Hom(s,P_Y)\), where \(P_Y=\Hom(u(-),Y)\). So \(\overline u(s)\) is invertible if and only if \(\Hom(s,P_Y)\) is bijective for all \(Y\). By Proposition~\ref{prop:vi1-local-objects}, applied to the localization \(\overline\varphi\) and its right adjoint \({}^a\varphi\), a presheaf \(P\) is isomorphic to some \({}^a\varphi(X)\) if and only if \(\Hom(s,P)\) is bijective for all \(s\) that \(\overline\varphi\) makes invertible. Hence (ii) and (iii) are equivalent.

  If (i) holds, then \(\overline u\cong v\overline\varphi\), because both functors commute with inductive limits and agree on \(C\). So (ii) holds. Suppose (ii). As \(\overline\varphi\) is a localization, \(\overline u\cong v\overline\varphi\) for a functor \(v\colon E\to F\), and then \(v\varphi\cong u\). Let \((X_i)\) be an inductive system in \(E\), and let \(G\) be the inductive limit of the \({}^a\varphi(X_i)\) in \(\widehat C\). Then \(\overline\varphi(G)\) is the inductive limit of the \(X_i\), and \(v(\overline\varphi(G))\cong\overline u(G)=\colim\overline u({}^a\varphi(X_i))\cong\colim v(X_i)\).
\end{proof}

For a full subcategory \(C\) of \(E\), condition \((*)\) says that \(\overline u\) inverts those morphisms \(s\colon G\to Y\) of \(\widehat C\) which \(\overline\varphi\) inverts and whose target \(Y\) is an object of \(C\). Indeed a system in \(C\) with limit \(Y\) in \(E\) defines such a morphism, and every one of them comes from the system \(C/G\). In general there are more morphisms to be tested.

One already sees the obstruction in the five-element lattice with bottom \(0\), top \(1\) and three incomparable atoms \(x,y,z\). Take the discrete full subcategory of the atoms. It is dense since each element is the join of the atoms below it, including the empty join. Send \(x,y\) to \(0\) and \(z\) to \(1\) in the two-element chain. A diagram of atoms whose join is an atom is nonempty and constant, so \((*)\) holds. Yet the image of the top must dominate the image of \(z\), while \(x\vee y=1\) would force it to be \(0\). The example below retains the finite inductive limits.

\begin{counterexample}\label{ce:vi1-dense-kan-star}
  Let \(E\) consist of the following subsets of \(\mathbb N\cup\{\infty\}\), ordered by inclusion: the finite sets \(a_n=\{0,\dots,n-1\}\) and \(b_n=a_n\cup\{\infty\}\) for \(n\ge0\), and the whole set. Let \(C\) consist of the finite ones. Every subset of \(E\) has a supremum in \(E\), and \(C\) is dense in \(E\) and stable under finite suprema. The increasing map \(u\colon C\to\{0<1\}\) with \(u(a_n)=0\) and \(u(b_n)=1\) satisfies \((*)\). But it does not extend to a map \(E\to\{0<1\}\) that commutes with suprema.
\end{counterexample}

\begin{proof}
  The supremum of a finite subset of \(C\) is its union, and \(u\) commutes with it. The supremum of an infinite subset of \(C\) is the whole set, which is not in \(C\). So \((*)\) holds. The whole set is the supremum of the \(a_n\) and also of the \(b_n\), so an extension that commutes with suprema would have both values \(0\) and \(1\) there.
\end{proof}

Even the filtered diagram of the \(a_n\) is not cofinal in \(C/Y\) for \(Y=\mathbb N\cup\{\infty\}\). The inclusion \(b_0\to Y\) does not factor through any \(a_n\). In particular \(b_0\) is not of finite presentation.

For a \emph{filtered} diagram in \(C\) with inductive limit \(Y\), finite presentation of every \(c\in C\) does ensure cofinality. Indeed
\[
  \colim_i\Hom(c,c_i)\longrightarrow\Hom(c,Y)
\]
is then bijective. Each \(c\to Y\) factors through a stage, and two factorizations agree at some common later stage. Thus the category of factorizations is nonempty and connected.

For an arbitrary diagram this conclusion can fail even in \(\Set\). Take a small skeleton \(C\) of the finite sets. It is dense, since the maps from a singleton recover the elements and determine every map from a finite set. Its objects are of finite presentation and it is stable under finite inductive limits up to isomorphism. Present \(\mathbb N\) as the sum of its singleton subsets, using the discrete index \(\mathbb N\) and identifying each summand with the chosen singleton. The inclusion of the first two points factors through no summand. Even for a sum of just two singletons the identity of their sum factors through neither. Yet \((*)\) suffices for extension here, by either part of the next proposition.

\sourcecredit{The diamond and the countable sum are the examples of Gemini 4 Neon (Google, extra high effort). The example with the two increasing sequences is from the treatment by Claude Opus 5.6 (Anthropic, effort max).}

\begin{proposition}\label{prop:vi1-star-sufficient}
  Let \(E\) and \(F\) be categories with small inductive limits, \(C\) a small full subcategory of \(E\) and \(u\colon C\to F\) a functor.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(E\) is a topos and \(C\) generates \(E\), then \(u\) extends to a functor \(E\to F\) that commutes with small inductive limits if and only if \(u\) satisfies \((*)\).
    \item Let \(\kappa\) be an infinite regular cardinal. Suppose that \(C\) is dense in \(E\) and stable under inductive limits of diagrams with fewer than \(\kappa\) arrows, and that the functors \(\Hom(c,-)\), for \(c\in C\), commute with \(\kappa\)-filtered inductive limits in \(E\). Then \(u\) extends to a functor commuting with small inductive limits if and only if it commutes with inductive limits of diagrams with fewer than \(\kappa\) arrows.
  \end{enumerate}
\end{proposition}

\begin{proof}
  (a) The category \(E\) is the category of the sheaves on \(C\) for the topology induced by \(E\) \cite[IV, 1.2.1]{SGA4}. If \(R\) is a covering sieve of an object \(Y\) of \(C\), the inclusion of \(R\) into the representable presheaf of \(Y\) becomes invertible on passing to associated sheaves. Since \(R\) is the inductive limit of the representables indexed by its elements, \(Y\) is the inductive limit in \(E\) of their sources. So \((*)\) implies condition~(iii) of Proposition~\ref{prop:vi1-sheaf-colimits}(b).

  (b) Let \(Y\in F\) and \(P=\Hom(u(-),Y)\). If \(u\) commutes with inductive limits of diagrams with fewer than \(\kappa\) arrows, then \(P\) transforms them into projective limits. The inductive limit in \(C\) of the sources in any such diagram in \(C/P\) therefore carries the element of \(P\) specified by the compatible elements at its vertices. This gives a cone in \(C/P\), including for the empty diagram. Thus \(C/P\) is \(\kappa\)-filtered. Let \(X\) be the inductive limit in \(E\) of the objects \(c\) over \(C/P\). For \(c'\in C\) the set \(\Hom(c',X)\) is the inductive limit of the \(\Hom(c',c)\) over \(C/P\), that is \(P(c')\). Hence \(P\cong{}^a\varphi(X)\), and Theorem~\ref{thm:vi1-dense-extension} applies.
\end{proof}

For \(\kappa=\aleph_0\) part~(b) proves the extension assertion under finite presentation and stability under finite inductive limits. As the example of finite sets shows, cofinality for arbitrary diagrams is a stronger requirement.

\section{Left exact extensions}\label{sec:vi1-left-exact-extensions}

Now let \(C\) be a small category with finite projective limits, and let \(\varphi\colon C\to E\) be left exact. If \(E\) is a topos, then \(\overline\varphi\colon\widehat C\to E\) is left exact as well \cite[IV, 4.9.4]{SGA4}. This is the reason why morphisms from \(E\) to \(\widehat C\) can be described by left exact functors \(C\to E\). On scan~16 of cote~161-1 Grothendieck asks which exactness conditions on \(E\) are enough for \(\overline\varphi\) to preserve finite limits. He begins with a category for which it is never true.

\begin{counterexample}[Grothendieck]\label{ce:vi1-colimit-obstruction}
  Let \(C\) be a small category with finite projective limits and \(\varphi\colon C\to\Set^\op\) a left exact functor. Then \(\overline\varphi\colon\widehat C\to\Set^\op\) is not left exact.
\end{counterexample}
\sourcecredit{\cite[cote~161-1, scan~16]{GrothCote161-1}, for the functor \(C^\op\to\Set\).}

\begin{proof}
  We regard \(\varphi\) as a presheaf on \(C\). Then \(\overline\varphi(G)=\Hom(G,\varphi)\). If \(\overline\varphi\) were left exact, it would transform monomorphisms of \(\widehat C\) into monomorphisms of \(\Set^\op\). So every morphism \(G\to\varphi\) would extend to every presheaf that contains \(G\). Let \(e\) be the presheaf whose values are one-point sets. The identity of \(\varphi\) would extend to \(\varphi\amalg e\), and there would be a morphism \(e\to\varphi\). Its value at the final object of \(C\) is an element of the value of \(\varphi\) there. But this value is the final object of \(\Set^\op\), the empty set.
\end{proof}

There is a second test on scan~16, where Grothendieck supposes the category abelian. The specification of \(\varphi\) breaks off after an equality sign. We can test the displayed power without completing that phrase. In the notation of the upper question let \(A\) be the small category, put \(D=\uHom(A,\Set)\), and fix any \(\varphi\in D\). With a set \(S\) in place of \(I_2\), the functor
\[
   D\longrightarrow\Set,\qquad P\longmapsto S^{\Hom_D(P,\varphi)}
\]
is left exact precisely when \(S\) is a singleton. Indeed, suppose \(S\) is not a singleton. If the final object is preserved, \(\Hom_D(1,\varphi)\) must be empty. So \(\Hom_D(1\amalg1,\varphi)\) is empty too. The two inclusions \(1\rightrightarrows1\amalg1\) then give two maps between singletons. The equalizer of the inclusions in \(D\) is \(0\), whose image is \(S\), since there is just one map \(0\to\varphi\). Thus the equalizer is not preserved. For a singleton \(S\) the functor is constant with final value. In particular a two-element base gives a negative answer. This argument of Codex (OpenAI GPT-6.3 Astra, Ultra) needs no additivity.

\begin{theorem}[Garner and Lack]\label{prop:vi1-topos-recognition}
  Let \(E\) be a category with finite projective limits and small inductive limits. The following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item for every small category \(C\) with finite projective limits and every left exact functor \(\varphi\colon C\to E\), the functor \(\overline\varphi\colon\widehat C\to E\) is left exact;
    \item \(E\) satisfies the conditions of Giraud's theorem, except perhaps the existence of a small generating family: small sums are disjoint and universal, and equivalence relations are universally effective.
  \end{enumerate}
  So \(E\) is a topos if and only if it satisfies \textup{(i)} and has a small generating family. If \(\overline\varphi\) is left exact for one functor \(\varphi\) that is dense, then \(E\) is a topos.
\end{theorem}
\sourcecredit{The question and the last sentence are Grothendieck's \cite[cote~161-1, scan~16]{GrothCote161-1}. For the equivalence see Garner and Lack \cite[Propositions~2.4--2.6]{GarnerLack2012}. For \textup{(ii)}\(\Rightarrow\)\textup{(i)} they refer to Kock \cite[Corollary~3.3]{Kock1989Postulated}, who uses the completeness theorem of geometric logic. The conditions of Giraud's theorem are in SGA~4 \cite[IV, 1.1.2, 1.2]{SGA4}.}

\begin{proof}
  (i)\(\Rightarrow\)(ii). Let \(C\) be a small full subcategory of \(E\) that is stable under finite projective limits, and let \(\varphi\) be the inclusion. We write \(h(X)\) for the presheaf defined by an object \(X\) of \(C\). We may include any given small family in such a \(C\) by adjoining the limits of finite diagrams in successive steps and taking the union over the natural numbers. Each step uses just a small set of diagrams since the subcategory is full and the morphisms between any two objects form a set. By (i) the functor \(\overline\varphi\) preserves the finite projective limits and small inductive limits in the following comparisons.

  Let \(X\) be the sum in \(E\) of a small family \((X_i)\), and let \(Y\to X\) be a morphism. We choose \(C\) so that it contains \(X\), \(Y\) and the \(X_i\). The functor \(\overline\varphi\) transforms the morphism \(\coprod h(X_i)\to h(X)\) into the identity of \(X\). Its base change by \(h(Y)\to h(X)\) is \(\coprod h(X_i\times_XY)\to h(Y)\), since sums in \(\widehat C\) are universal. As \(\overline\varphi\) commutes with fiber products, \(\coprod X_i\times_XY\to Y\) is an isomorphism. Similarly \(h(X_i)\to\coprod h(X_k)\) is a monomorphism, and for \(i\ne j\) the fiber product of \(h(X_i)\) and \(h(X_j)\) over \(\coprod h(X_k)\) is empty. So \(X_i\to X\) is a monomorphism and \(X_i\times_XX_j\) is the initial object of \(E\).

  Let \(R\rightrightarrows X\) be an equivalence relation in \(E\). We choose \(C\) so that it contains \(R\), \(X\), the quotient \(X/R\) and an object \(Y\) over \(X/R\). Let \(Q\) be the quotient of \(h(X)\) by \(h(R)\) in \(\widehat C\). Then \(\overline\varphi(Q)=X/R\), and \(h(R)=h(X)\times_Qh(X)\) gives \(R=X\times_{X/R}X\). So \(R\) is effective. The functor \(\overline\varphi\) makes \(Q\to h(X/R)\) invertible, hence also its base change by \(h(Y)\to h(X/R)\). The source of this base change is the quotient of \(h(X\times_{X/R}Y)\) by \(h(R\times_{X/R}Y)\). So \(Y\) is the quotient of \(X\times_{X/R}Y\) by \(R\times_{X/R}Y\), and the quotient \(X/R\) is universal.

  (ii)\(\Rightarrow\)(i). First we show that small inductive limits in \(E\) are universal. A morphism \(f\colon Y\to Z\) factors through the quotient \(Y'\) of \(Y\) by \(Y\times_ZY\), and \(Y'\to Z\) is a monomorphism, because \(Y\times_ZY\to Y'\times_ZY'\) is an epimorphism on which the two projections to \(Y'\) agree. Indeed the map between the two fiber products factors as two base changes of the quotient map. Such quotients are stable under base change, and the factorization through a monomorphism gives the image since a coequalizer factors through no proper subobject of its target. Thus these images too are stable under base change.

  Let \(R_0\rightrightarrows X\) be two morphisms. The equivalence relation \(R\) that they generate is the image in \(X\times X\) of the sum of the fiber products \(R_1\times_X\dots\times_XR_1\), where \(R_1\) is the sum of \(X\), of \(R_0\) and of \(R_0\) with the two morphisms exchanged. To check this description, the summand \(X\) supplies identities, reversal of paths supplies symmetry, and concatenation supplies transitivity. For transitivity pull back the two quotient maps from paths onto \(R\) successively over \(R\times_X R\). On this cover one can concatenate paths, since fiber products distribute over the sums of paths of each length. The endpoint map therefore factors through \(R\) on the cover. Its inverse image of the subobject \(R\) must be the whole domain, since each covering map is a coequalizer and hence factors through no proper subobject. Any equivalence relation containing the given pairs contains every finite path by transitivity. This construction works in each slice, using only sums, fiber products and images. Thus the formation of \(R\) commutes with base change, and so does the quotient \(X/R\), which is the cokernel of \(R_0\rightrightarrows X\). Every small inductive limit is such a cokernel between sums.

  Let \(\varphi\colon C\to E\) be left exact. The final object of \(\widehat C\) is in \(C\), and \(\overline\varphi\) preserves it. Let \(G\to H\leftarrow G'\) be morphisms of \(\widehat C\). We have to show that \(\overline\varphi\) transforms \(G\times_HG'\) into the corresponding fiber product. The presheaves \(G\) and \(G'\) are inductive limits of objects \(c_i\) and \(d_j\) of \(C\), and \(G\times_HG'\) is the inductive limit of the \(c_i\times_Hd_j\). As inductive limits are universal in \(\widehat C\) and in \(E\), it is enough to consider the case in which \(G=c\) and \(G'=d\) are in \(C\).

  If \(H\) is also in \(C\), then \(c\times_Hd\) is in \(C\), and the assertion holds because \(\varphi\) is left exact. By universality it then holds for all \(G\) and \(G'\) over an object \(H\) of \(C\). Since sums are disjoint and universal in \(\widehat C\) and in \(E\), it also holds for all \(G\) and \(G'\) if \(H\) is a sum \(S\) of objects of \(C\). Indeed, decompose both sources by pulling back the summands. Products between different summands over \(S\) are initial, and within each summand the comparison was just proved. The preserved sums of these decompositions give the corresponding decompositions in \(E\). It follows that \(\overline\varphi\) transforms a monomorphism \(M\to S\) into a monomorphism, because \(M\times_SM=M\).

  Finally let \(H\) be arbitrary. There is an epimorphism \(S\to H\), where \(S\) is a sum of objects of \(C\). Let \(R=S\times_HS\). Now \(S\times S\) is again a sum of objects of \(C\), and \(\overline\varphi(S\times S)=\overline\varphi(S)\times\overline\varphi(S)\). So \(\overline\varphi(R)\to\overline\varphi(S)\times\overline\varphi(S)\) is a monomorphism. Since \(\overline\varphi(R\times_SR)=\overline\varphi(R)\times_{\overline\varphi(S)}\overline\varphi(R)\), it is an equivalence relation on \(\overline\varphi(S)\), and its quotient is \(\overline\varphi(H)\). As it is effective,
  \[
    \overline\varphi(R)=\overline\varphi(S)\times_{\overline\varphi(H)}\overline\varphi(S).
  \]
  The morphisms \(c\to H\) and \(d\to H\) lift to \(S\), because \(S(c)\to H(c)\) and \(S(d)\to H(d)\) are surjective. So \(c\times_Hd=c\times_SR\times_Sd\), and
  \[
    \overline\varphi(c\times_Hd)=\varphi(c)\times_{\overline\varphi(S)}\overline\varphi(R)\times_{\overline\varphi(S)}\varphi(d)=\varphi(c)\times_{\overline\varphi(H)}\varphi(d).
  \]

  The statement about topoi with a small generating family is Giraud's theorem. If \(\varphi\) is dense, then \({}^a\varphi\) is fully faithful and has the left adjoint \(\overline\varphi\). If this is left exact, \(E\) is a topos \cite[IV, 1.2(iv)]{SGA4}.
\end{proof}

The condition for a single functor \(\varphi\) says little about \(E\). Let \(C\) have only one arrow, and let the value of \(\varphi\) be the final object of \(E\). Then \(\overline\varphi(S)\) is the sum of copies of the final object indexed by the set \(S\). If \(E\) is the category of topological spaces, this is the discrete space \(S\), and \(\overline\varphi\) is left exact. But \(E\) does not satisfy (ii). Let \(\mathbb R_{\mathrm d}\) be the additive group \(\mathbb R\) with the discrete topology. Then \(\mathbb R_{\mathrm d}\times\mathbb R\to\mathbb R\times\mathbb R\), \((g,x)\mapsto(x,x+g)\), is an equivalence relation on \(\mathbb R\) in \(E\). Its quotient is a point, and it is not effective, since \(\mathbb R_{\mathrm d}\times\mathbb R\) is not homeomorphic to \(\mathbb R\times\mathbb R\) by this map.

Garner and Lack ask the same question for a given class of inductive limits in place of all small ones. In this way they obtain regular categories, exact categories, categories with disjoint and universal finite sums and others, each with its own exactness conditions \cite[Section~5]{GarnerLack2012}. So the condition ``\(\overline\varphi\) is left exact'' is a common source of the usual exactness conditions.

\section{Envelopes}\label{sec:exact-envelopes}

One now wants to enlarge a category \(C\) in a universal way, so that certain limits exist, that given limits are kept, and that certain exactness conditions hold. We first say what can be prescribed.

\emph{Types of limits.} A \emph{type} is a functor \(\theta\colon I\to S\) between small categories. A category \(E\) has projective limits of type \(\theta\) if the diagram \(u\theta\) has a projective limit for every functor \(u\colon S\to E\), and similarly for inductive limits. If \(\theta\) is the identity of \(I\), these are the limits of all diagrams indexed by \(I\). Other types are needed for limits that are required only for special diagrams. For example, the fiber products \(X\times_YX\) are the projective limits of the type that folds the category \(\cdot\to\cdot\leftarrow\cdot\) onto the category \(\cdot\to\cdot\). Let \(\lambda=(\lambda',\lambda'')\) be a pair of sets of types. A \(\lambda\)-\emph{category} is a category that has the projective limits of the types in \(\lambda'\) and the inductive limits of the types in \(\lambda''\). A \(\lambda\)-\emph{functor} is a functor between \(\lambda\)-categories that commutes with these limits.

\emph{Exact functors.} Let \(C\) be a category with a set \(\delta\) of cones in \(C\), some projective and some inductive, indexed by small categories. A functor \(C\to E\) is \(\delta\)-\emph{exact} if it transforms the cones of \(\delta\) into limit cones of the same kind. These functors form a full subcategory \(\uHom_\delta(C,E)\) of \(\uHom(C,E)\).

\emph{Exactness conditions.} An \emph{exactness condition} is given by two small categories \(R\) and \(\overline R\) with small sets of cones \(\delta_R\) and \(\delta_{\overline R}\), and by a functor \(\varphi\colon R\to\overline R\) that maps the cones of \(\delta_R\) to cones of \(\delta_{\overline R}\). It requires of a category \(E\) that the functor
\begin{equation}\label{eq:vi1-exactness-condition}
  \varphi^*\colon\uHom_{\delta_{\overline R}}(\overline R,E)\to\uHom_{\delta_R}(R,E),\qquad u\mapsto u\varphi,
\end{equation}
be faithful, or that it be fully faithful, or that it be an equivalence. He notes on scan~64 that Schanuel suggested conditions of this general form. In most cases \(\overline R\) is the category \(R\) with more cones, and \(\varphi\) is the identity. Then the condition says that every \(\delta_R\)-exact functor \(R\to E\) is \(\delta_{\overline R}\)-exact. We call such a condition an \emph{implication}. For example, let \(R\) be the category generated by the commutative diagram
\[
\begin{tikzcd}[row sep=small,column sep=small]
  y_1\arrow[r]\arrow[d] & y\arrow[d] & y_2\arrow[l]\arrow[d]\\
  x_1\arrow[r] & x & x_2\arrow[l]
\end{tikzcd}
\]
and let \(\delta_R\) say that the two squares are cartesian and that \(x\) is the sum of \(x_1\) and \(x_2\). If \(\delta_{\overline R}\) says in addition that \(y\) is the sum of \(y_1\) and \(y_2\), then the condition is that sums of two objects are universal.

Let \(\rho\) be a set of exactness conditions. Grothendieck requires the following \cite[cote~161-2, scans~27--28]{GrothCote161-2}.
\begin{itemize}
  \item[(B)] The base of every cone in \(\delta_R\) and \(\delta_{\overline R}\), for the conditions in \(\rho\), is of the form \(u\theta\), where \(\theta\) is in \(\lambda'\) if the cone is projective and in \(\lambda''\) if it is inductive, and \(u\) is a functor from the target of \(\theta\) to \(R\) or \(\overline R\).
\end{itemize}
So the exactness conditions speak only of limits that exist in every \(\lambda\)-category, and every \(\lambda\)-functor commutes with them. We write \(\Delta\) for the 2-category of the \(\lambda\)-categories that satisfy the conditions in \(\rho\), with the \(\lambda\)-functors and with all morphisms between them. If \(\rho\) is empty, this is his 2-category \((\mathrm{Cat}_\lambda)\).

\begin{theorem}[Grothendieck]\label{thm:vi1-exact-envelope}
  Suppose that the sets \(\lambda\) and \(\rho\) are small and that \textup{(B)} holds. Let \(C\) be a small category with a small set \(\delta\) of cones. There are a small category \(\overline C\) in \(\Delta\) and a \(\delta\)-exact functor \(i\colon C\to\overline C\) such that for every \(E\) in \(\Delta\) the functor \(v\mapsto vi\) is an equivalence from the category of those \(\lambda\)-functors \(v\colon\overline C\to E\) for which \(vi\) is \(\delta\)-exact to the category \(\uHom_\delta(C,E)\). Moreover:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(D\) be a strictly full subcategory of \(\overline C\) that contains \(i(C)\), is stable under the limits prescribed by \(\lambda\), and belongs to \(\Delta\). Then \(D=\overline C\). If \(\rho\) consists of implications, the last condition on \(D\) follows from the others.
    \item If \(C\) and the sets \(\delta\), \(\lambda\), \(\rho\) are countable, and if all the other categories and sets of cones that occur in these data are finite, then \(\overline C\) can be chosen countable.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~4--9, 27--32]{GrothCote161-2}. For \(\rho=\emptyset\) the theorem is due to Bastiani and Ehresmann \cite[Proposition~15 and Corollary~3, pp.~151--154]{BastianiEhresmann1972}, who continue work of Ehresmann. It also follows from the theory of 2-monads \cite[Remark~2.2]{Hua2026ProblemThree}. For projective limits alone, or inductive limits alone, see also Kelly \cite[Theorem~5.35, Corollary~6.22 and Theorem~6.23]{Kelly1982}.}

The category \(\overline C\) is determined up to an equivalence that is unique up to a unique isomorphism. We call it the \(\Delta\)-\emph{envelope} of \((C,\delta)\), as he does.

He proves the theorem for \(\rho=\emptyset\) on scans~4 to~7, and in general on scans~7 to~9 and again on scans~27 to~31, by a transfinite induction. The category \(\overline C\) is the limit of a sequence, and one step from \(C_\alpha\) to \(C_{\alpha+1}\) consists of a construction \(K\). For \(\rho=\emptyset\) the construction is given. For the general case he lists the properties that \(K\) should have, but scan~10 leaves the construction of \(K(C,\delta)\) as the sole task. We give one construction for everything. The idea is this. A category \(E\) in \(\Delta\) already contains whatever may be missing in \(C\): the limits of certain diagrams, the morphisms into these limits, the extensions of certain functors and of certain morphisms of functors. So one can add all these things to \(C\) without changing the category of the \(\delta\)-exact functors to \(E\). One repeats this until nothing is missing.

For the proof we use the following language. A \emph{marked category} is a small category with a small set of cones, called its marked cones. A functor between marked categories is \emph{marked} if it maps marked cones to marked cones. For a marked category \(A\) and a category \(E\) we write \(\uHom_\delta(A,E)\) for the category of the functors that transform the marked cones into limit cones. A marked functor \(A\to B\) that is injective on objects is called an \emph{extension} if the restriction \(\uHom_\delta(B,E)\to\uHom_\delta(A,E)\) is an equivalence for every \(E\) in \(\Delta\).

\begin{lemma}\label{lem:vi1-extensions}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(A\to B\) be an extension and let \(E\) be in \(\Delta\). Every functor in \(\uHom_\delta(A,E)\) is the restriction of a functor in \(\uHom_\delta(B,E)\), and not only isomorphic to such a restriction.
    \item Let \((A_k\to B_k)\) be a small family of extensions, and let \(A_k\to C\) be marked functors. Let \(C'\) be the amalgamated sum of \(C\) and the \(B_k\) under the \(A_k\), marked by the images of the marked cones of \(C\) and of the \(B_k\). Then \(C\to C'\) is an extension.
    \item Let \((C_\alpha)_{\alpha\le\kappa}\) be a sequence of marked categories indexed by ordinals. Suppose that \(C_\alpha\to C_{\alpha+1}\) is an extension for every \(\alpha<\kappa\), and that \(C_\beta\) is the inductive limit of the \(C_\alpha\) with \(\alpha<\beta\) if \(\beta\) is a limit ordinal. Then \(C_0\to C_\kappa\) is an extension.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) Let \(u\) be in \(\uHom_\delta(A,E)\). There are \(v\) in \(\uHom_\delta(B,E)\) and an isomorphism \(s\colon v|A\cong u\). For an object \(b\) of \(B\) that comes from an object \(a\) of \(A\) let \(v'(b)=u(a)\), and for the others let \(v'(b)=v(b)\). There is a unique way to make \(v'\) a functor so that \(s\), completed by identities, is an isomorphism \(v\cong v'\). Then \(v'|A=u\).

  (b) The category \(\uHom_\delta(C',E)\) is the fiber product of \(\uHom_\delta(C,E)\) and \(\prod\uHom_\delta(B_k,E)\) over \(\prod\uHom_\delta(A_k,E)\). By (a) the functor from the second to the third is an equivalence and surjective on objects. These properties are preserved by base change. On objects \(C\to C'\) is an amalgamated sum of injective maps of sets, so it is injective.

  (c) An element of \(\uHom_\delta(C_\kappa,E)\) is a compatible family of functors on the \(C_\alpha\), and the same holds for morphisms. So the assertion follows from (a) by transfinite induction.
\end{proof}

\begin{lemma}\label{lem:vi1-small-functors}
  Let \(\kappa\) be a regular cardinal and \(C_\kappa\) the inductive limit of a system of marked categories \((C_\alpha)_{\alpha<\kappa}\). Let \(A\) be a marked category with fewer than \(\kappa\) arrows and fewer than \(\kappa\) marked cones, whose index categories have fewer than \(\kappa\) arrows. Then every marked functor \(A\to C_\kappa\) comes from a marked functor \(A\to C_\alpha\) for some \(\alpha<\kappa\).
\end{lemma}

\begin{proof}
  One has to lift fewer than \(\kappa\) arrows and fewer than \(\kappa\) marked cones to some \(C_\alpha\), so that fewer than \(\kappa\) equations hold: the relations between the arrows of \(A\), and the equations which say that the marked cones of \(A\) go to the chosen marked cones. Each arrow and each cone can be lifted to some \(C_\alpha\), and each equation holds in some \(C_\alpha\). Since \(\kappa\) is regular, one \(\alpha\) is enough for all of them.
\end{proof}

On scan~9 he notes that a lemma about inductive systems of categories should be isolated, which would serve in both of his proofs. These two lemmas do this.

\begin{proof}[Proof of Theorem~\ref{thm:vi1-exact-envelope}]
  \emph{Some extensions.} In the following cases \(A\to B\) is an extension. In (1) to (3) \(I\) is a small category.
  \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item \(A\) consists of \(I\) and the vertices \(x\) and \(z\) of two projective cones with base \(I\). The cone of \(x\) is marked. One obtains \(B\) by adding a morphism of cones \(z\to x\).
    \item \(A\) is the same with two morphisms of cones \(z\rightrightarrows x\). They are equal in \(B\).
    \item \(A=B\) consists of \(I\), of the vertices \(x\) and \(x'\) of two projective cones with base \(I\), and of an isomorphism between these cones. In \(A\) only the cone of \(x\) is marked, in \(B\) both cones are.
    \item Let \(\theta\colon I\to S\) be in \(\lambda'\). Then \(A=S\) has no marked cones, and \(B\) is \(S\) with the vertex of a projective cone with base \(\theta\), which is marked.
    \item The dual cases for inductive cones and for \(\lambda''\).
    \item Let \(\varphi\colon R\to\overline R\) be a condition in \(\rho\). Let \(B_0=\overline R\times\{0<1\}\), where the cones of \(\delta_{\overline R}\) are marked at \(0\) and at \(1\). A functor in \(\uHom_\delta(B_0,E)\) consists of two functors \(v_0\), \(v_1\) in \(\uHom_{\delta_{\overline R}}(\overline R,E)\) and a morphism \(b\colon v_0\to v_1\). There are marked categories \(A_0\) and \(A_1\) with the same objects and the same marked cones as \(B_0\), such that a functor from \(A_0\) to \(E\) consists of \(v_0\), \(v_1\) and two morphisms \(b,b'\colon v_0\to v_1\) with \(b\varphi=b'\varphi\), and a functor from \(A_1\) to \(E\) consists of \(v_0\), \(v_1\) and a morphism \(v_0\varphi\to v_1\varphi\). If \(\varphi^*\) is faithful for all \(E\) in \(\Delta\), then \(A_0\to B_0\) is an extension. If \(\varphi^*\) is fully faithful, then \(A_1\to B_0\) is also an extension. Finally let \(B_2\) be the marked category such that a functor in \(\uHom_\delta(B_2,E)\) consists of \(u\) in \(\uHom_{\delta_R}(R,E)\), of \(v\) in \(\uHom_{\delta_{\overline R}}(\overline R,E)\) and of an isomorphism \(u\cong v\varphi\). Its objects are those of \(R\) and those of \(\overline R\), and it is equivalent to \(\overline R\). If \(\varphi^*\) is an equivalence for all \(E\) in \(\Delta\), then \(R\to B_2\) is an extension.
  \end{enumerate}
  In (1), (2), (3) and for \(A_0\) and \(A_1\) the restriction is even an isomorphism of categories. In (4) it is an equivalence, because limits exist in \(E\) and are unique up to a unique isomorphism.

  Let \(\Gamma\) be the following set of extensions. In (1) to (3) and their duals \(I\) runs through the index categories of the cones of \(\delta\), of the cones in the conditions of \(\rho\), and of the types in \(\lambda\). In (4) and its dual \(\theta\) runs through \(\lambda\). In (6) we take for each condition in \(\rho\) the first, the first two or all three extensions, according to whether the condition requires \(\varphi^*\) to be faithful, fully faithful or an equivalence. Up to isomorphism \(\Gamma\) is a small set.

  \emph{The construction.} Let \(\kappa\) be a regular cardinal such that the source \(A\) of each extension in \(\Gamma\) satisfies the hypothesis of Lemma~\ref{lem:vi1-small-functors}. We put \(C_0=C\), marked by \(\delta\). Given \(C_\alpha\), we consider all pairs that consist of an extension \(A\to B\) in \(\Gamma\) and a marked functor \(A\to C_\alpha\). Let \(C_{\alpha+1}\) be the amalgamated sum of \(C_\alpha\) and all these \(B\) under the \(A\). For a limit ordinal \(\beta\) let \(C_\beta\) be the inductive limit of the \(C_\alpha\) with \(\alpha<\beta\). Let \(\overline C=C_\kappa\) and let \(i\colon C\to\overline C\) be the canonical functor. By Lemma~\ref{lem:vi1-extensions}, \(i\) is an extension. By Lemma~\ref{lem:vi1-small-functors} and the construction, every marked functor \(A\to\overline C\), for \(A\to B\) in \(\Gamma\), extends to a marked functor \(B\to\overline C\).

  \emph{\(\overline C\) belongs to \(\Delta\).} By (1), (2) and their duals the marked cones of \(\overline C\) are limit cones. In particular \(i\) is \(\delta\)-exact. By (4) and its dual \(\overline C\) is a \(\lambda\)-category, and each of the prescribed limits is given by a marked cone. By (3), every limit cone in \(\overline C\) whose base is of the form \(u\theta\) with \(\theta\) in \(\lambda\) is therefore marked. By (B) it follows that a functor from \(R\) or \(\overline R\) to \(\overline C\) is exact for \(\delta_R\) or \(\delta_{\overline R}\) if and only if it is marked. So the extension property for (6) says that \(\varphi^*\), for \(E=\overline C\), is faithful, full or essentially surjective, as the conditions in \(\rho\) require.

  \emph{The universal property.} Let \(E\) be in \(\Delta\). We show that a functor \(v\colon\overline C\to E\) transforms all marked cones into limit cones if and only if it is a \(\lambda\)-functor and \(vi\) is \(\delta\)-exact. Then the theorem follows, because \(i\) is an extension. One direction is clear from what we have just seen. For the other, let \(v\) be a \(\lambda\)-functor such that \(vi\) is \(\delta\)-exact. The marked cones of \(C_0\) go to limit cones. A marked cone that is added in the construction is, by (3), isomorphic to an earlier one, or it is a limit cone in \(\overline C\) whose base is of the form \(u\theta\) with \(\theta\) in \(\lambda\), by (4) and by (6) together with (B). In both cases \(v\) transforms it into a limit cone.

  (a) The functor \(C\to D\) defined by \(i\) is \(\delta\)-exact, so it extends to a \(\lambda\)-functor \(\overline C\to D\). Its composite with the inclusion \(D\to\overline C\) agrees with the identity on \(C\) up to isomorphism, so it is isomorphic to the identity. Hence every object of \(\overline C\) is isomorphic to an object of \(D\). Suppose that \(\rho\) consists of implications and that \(D\) is stable under the prescribed limits. By (B) a functor \(R\to D\) is exact for \(\delta_R\) or \(\delta_{\overline R}\) if and only if it is exact as a functor to \(\overline C\). So \(D\) satisfies the conditions in \(\rho\).

  (b) Here one can take \(\kappa=\aleph_0\), and \(\Gamma\) is countable. If \(C_\alpha\) is countable, there are countably many marked functors from finite categories to it, so \(C_{\alpha+1}\) is countable.
\end{proof}

The steps (3) and (4) correspond to a device that he describes on scan~32. To add the limits that are prescribed by a set of cones in a category \(S\), he doubles the vertex of each cone. A functor \(u\colon S\to E\) then has an extension that is exact for the new cones, and it is unique up to a unique isomorphism. The functor \(u\) itself is exact if and only if the arrows between the old and the new vertices become isomorphisms.

This kind of construction is now called the small object argument. The order in which things are added does not matter, since \(\overline C\) is determined by its universal property. He makes this remark on scan~7 for the six operations of which his construction \(K\) is composed. Part (b) answers his question on scan~103, whether the category that represents a structure is small if the prescribed diagrams are finite in kind and number. The theorem also contains the constructions that he states separately.

\begin{corollary}\label{cor:vi1-constructions-in-Delta}
  Let \(\lambda\) and \(\rho\) be small and satisfy \textup{(B)}.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item For every small category \(I\) there is a universal functor from \(I\) to a category in \(\Delta\).
    \item Let \(R\) be a small category in \(\Delta\), and let \(\Sigma\) be a set of arrows of \(R\), or of pairs of parallel arrows. There is a universal \(\lambda\)-functor from \(R\) to a category in \(\Delta\) that makes the arrows invertible, or makes the two arrows of each pair equal.
    \item Let \(R\) be a small category in \(\Delta\), and let \((x_h,y_h)\) be a small family of pairs of objects of \(R\). There is a universal \(\lambda\)-functor from \(R\) to a category \(R'\) in \(\Delta\) together with arrows from the image of \(x_h\) to the image of \(y_h\).
    \item Small inductive systems of small categories in \(\Delta\) have inductive 2-limits in \(\Delta\).
  \end{enumerate}
  In \textup{(b)}, \textup{(c)} and \textup{(d)} the images of the given categories generate the result in the sense of Theorem~\textup{\ref{thm:vi1-exact-envelope}(a)}.
\end{corollary}
\sourcecredit{\cite[cote~161-2, scans~4, 7, 83--84, 102]{GrothCote161-2}. The questions a\('\)) to d\('\)) of 5.4 on scan~102 are \textup{(a)} to \textup{(d)}.}

\begin{proof}
  (a) is the theorem for \(\delta=\emptyset\). For (b) one takes the envelope of \(R\), or of the quotient of \(R\) in which the pairs are identified, where \(\delta\) consists of the images of the limit cones prescribed by \(\lambda\), one for each diagram, and of the cones \(x\to y\) with \(y\) as base for the arrows \(x\to y\) in \(\Sigma\). Such a cone is a limit cone if and only if \(x\to y\) is an isomorphism. For (c) one adds the arrows freely to \(R\), and for (d) one takes the inductive 2-limit in the 2-category of small categories. In both cases \(\delta\) consists of the images of the limit cones prescribed by \(\lambda\). It is a small set, because \(\lambda\) and the given categories are small. (On scan~84 he sees a difficulty here if they are not.)
\end{proof}

We add two remarks on the hypotheses. The first concerns the functors that are admitted.

\begin{correction}[161-2, scans~13, 27]\label{corr:vi1-lambda-functors}
  On scan~27 the limits are prescribed by sets of cones \(\lambda_S\) in small categories \(S\), and a functor \(E\to E'\) is admitted if every functor \(S\to E\) that transforms all the cones of \(\lambda_S\) into limit cones keeps this property after composition with it. This is weaker than commuting with the prescribed limits if there are several cones on the same \(S\), and with this definition the theorem is false. The admitted functors have to commute with each of the prescribed limits, as on scan~4. (The definition of scan~27 is also on scan~13.)
\end{correction}

\begin{proof}
  Let \(S\) have one object \(x\) and one arrow, and let \(\lambda_S\) consist of the projective cone and of the inductive cone with empty base and vertex \(x\). Then the categories in \(\Delta\) are the empty category and the categories that have an initial and a final object. A functor is admitted if it transforms objects that are both initial and final into such objects. Suppose that the category with one arrow has an envelope \(\overline C\), and let \(E=\{0<1\}\). Then there are exactly two admitted functors \(\overline C\to E\) up to isomorphism, one for each object of \(E\). If \(\overline C\) has an object that is initial and final, there is no admitted functor at all, since \(E\) has no such object. Otherwise all functors are admitted. Besides the two constant functors there is the functor whose value is \(0\) on the objects that have a morphism to the initial object, and \(1\) on the others. The final object is among the others, since otherwise it would be isomorphic to the initial one. So there are three functors.
\end{proof}

In the proof on scans~28 to~31 the step \(3^\circ\)) uses that every cone added in the construction belongs to a functor \(S\to\overline C\) which is exact for all cones of \(\lambda_S\) together. The second remark concerns (B).

\begin{remark}\label{rem:vi1-scan10-open}
  The theorem is false without condition~(B). Let \(\lambda=\emptyset\), so that all functors are admitted. Let \(R=\overline R\) be the category \(a\leftarrow p\to b\). Let \(\delta_R\) say that \(p\) is the product of \(a\) and \(b\), and let \(\delta_{\overline R}\) say in addition that \(p\) is an initial object. So \(E\) satisfies the condition if every product of two objects that exists in \(E\) is an initial object. Suppose that \(C=\{0<1\}\), with \(\delta=\emptyset\), has an envelope \(\overline C\). Let \(G\) be a group with more than one element, regarded as a category with one object, and let \(D\) be any nonempty category. In \(D\times G\) no two objects \(a\), \(b\) have a product. Indeed, let \(p\) be a product with the projections \((f,g)\) and \((f',g')\). The pair of morphisms \((f,s)\colon p\to a\) and \((f',t)\colon p\to b\) can come from a morphism \(p\to p\) only if \(g^{-1}s=g'^{-1}t\), and not all pairs \((s,t)\) satisfy this. So \(D\times G\) satisfies the condition, and
  \[
    \uHom(\overline C,D)\times\uHom(\overline C,G)\to\uHom(C,D)\times\uHom(C,G)
  \]
  is an equivalence. Hence \(\uHom(\overline C,D)\to\uHom(C,D)\) is an equivalence for every nonempty \(D\), and \(C\to\overline C\) is an equivalence. But in \(C\) the product of \(1\) with itself is \(1\), and this is not an initial object.
\end{remark}

On scans~11 to~14 he asks which conditions of the form~\eqref{eq:vi1-exactness-condition} can be expressed by others. The extensions (6) in the proof answer this. For a category \(E\), ``\(\varphi^*\) is faithful'' and ``\(\varphi^*\) is surjective on morphisms'' mean that every marked functor \(A_0\to E\), and every marked functor \(A_1\to E\), extends to \(B_0\), if one marks in \(E\) all limit cones. Both conditions thus have the form sought on scan~12. They require that all \(\delta_R\)-exact functors on \(R\) be obtained by restriction from \(\overline R\). On scan~14 he starts from two 2-categories \(\Delta\subset\Delta'\) of the kind that he calls distinguished and from a morphism \(R\to\overline R\) in \(\Delta'\), and he puts one of three conditions on the functor \(\psi\colon\uHom_{\Delta'}(\overline R,E)\to\uHom_{\Delta'}(R,E)\), for \(E\) in \(\Delta\). In the same way each of these conditions defines again a 2-category of this kind. But envelopes need not exist if one only requires that \(\varphi^*\) be essentially surjective. For \(R=\emptyset\) and \(\overline R\) a point this condition says that \(E\) is not empty, and there is no nonempty category \(\overline C\) that has only one functor to every nonempty category, up to isomorphism.

\section{A category inside its envelope}\label{sec:vi1-full-in-envelope}

Is a category \(C\) a full subcategory of its envelope? One cannot expect this if \(\delta\) contains cones that are not limit cones in \(C\), or if exactness conditions are imposed. For projective limits Grothendieck proves it on scans~75 and~76 of cote~161-2. He comes back to it on scan~103, where he compares the structures that are defined by a set of types \(\lambda\) with those that are defined by a larger set, and there he expects it for projective limits only. It holds for limits of both kinds.

\begin{theorem}\label{thm:vi1-full-in-envelope}
  Let \(\lambda\) and \(\rho\) be small and satisfy \textup{(B)}, and suppose that \(\rho\) consists of implications. Let \(C\) be a small category and \(\delta\) a small set of cones, projective or inductive, that are limit cones in \(C\). Let \(V\) be the category of the presheaves on \(C\) that transform the inductive cones of \(\delta\) into projective limit cones. If \(V\) satisfies the conditions in \(\rho\), then the functor \(i\colon C\to\overline C\) from \(C\) to its \(\Delta\)-envelope is fully faithful. In particular, \(i\) is fully faithful if \(\rho=\emptyset\).
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~75--76]{GrothCote161-2} for projective limits and \(\rho=\emptyset\). For limits of one kind see also Kelly \cite[Theorem~6.23]{Kelly1982}. We did not find the statement for both kinds in the literature. The proof uses the gluing of two categories along a functor. Lafont used it to compare a category with finite products with the cartesian closed category that it generates; see the introduction of Saville \cite{Saville2020}.}

\begin{proof}
  The category \(V\) is stable under projective limits in \(\widehat C\), and its inclusion has a left adjoint \cite[Theorem~6.11]{Kelly1982}. So \(V\) has small projective and inductive limits, and it belongs to \(\Delta\). It contains \(C\), because the inductive cones of \(\delta\) are limit cones in \(C\). The inclusion \(C\to V\) is \(\delta\)-exact. For projective cones this is clear. If \((x_j\to x)\) is an inductive cone of \(\delta\), then for every \(F\) in \(V\) the set \(\Hom(x,F)=F(x)\) is the projective limit of the \(F(x_j)=\Hom(x_j,F)\).

  For an object \(X\) of \(\overline C\) let \(N(X)\) be the presheaf \(c\mapsto\Hom(i(c),X)\). It belongs to \(V\) because \(i\) is \(\delta\)-exact, and the functor \(N\colon\overline C\to V\) commutes with projective limits. Let \(K=\Gl(N)\) be the category obtained by gluing \(\overline C\) and \(V\) along \(N\) (Section~\ref{sec:vi1-artin-gluing}). Its objects are the triples \((X,F,p)\) with \(X\in\overline C\), \(F\in V\) and \(p\colon F\to N(X)\). Limits in \(K\) are formed in \(\overline C\) and in \(V\). For the projective limit of a diagram \((X_j,F_j,p_j)\) one takes the projective limits \(X\) and \(F\) of the \(X_j\) and the \(F_j\), and the morphism \(F\to\lim N(X_j)=N(X)\). For the inductive limit one takes the inductive limits \(X\) and \(F\), and the morphism \(F\to N(X)\) that is given by the \(F_j\to N(X_j)\to N(X)\). So a diagram in \(K\) has a limit if its images in \(\overline C\) and \(V\) have limits, and a cone in \(K\) is a limit cone if and only if its images in \(\overline C\) and \(V\) are, whenever these limits exist. Hence \(K\) is a \(\lambda\)-category and satisfies the implications in \(\rho\), because \(\overline C\) and \(V\) do.

  For \(c\in C\) let \(j(c)=(i(c),c,\theta_c)\), where \(\theta_c\colon c\to N(i(c))\) is given by the maps \(\Hom(c',c)\to\Hom(i(c'),i(c))\). The functor \(j\colon C\to K\) is \(\delta\)-exact, because \(i\) and \(C\to V\) are. So there are a \(\lambda\)-functor \(J\colon\overline C\to K\) and an isomorphism \(\alpha\colon Ji\cong j\). Let \(\pi\colon K\to\overline C\) be the projection. The isomorphism \(\pi\alpha\colon\pi Ji\cong\pi j=i\) comes from an isomorphism \(\beta\colon\pi J\cong\id\).

  Let \(a\colon i(c)\to i(c')\) be a morphism in \(\overline C\). Then \(J(a)\) and \(\alpha\) define a morphism \(j(c)\to j(c')\) in \(K\). Its component in \(\overline C\) is \(a\), since \(\beta\) is a morphism of functors. Its component in \(V\) is a morphism \(b\colon c\to c'\) of \(C\), and \(N(a)\theta_c=\theta_{c'}b\). At the identity of \(c\) this equation says that \(a=i(b)\). So \(i\) is full. If \(i(b)=i(b')\) for two morphisms \(b,b'\colon c\to c'\), then \(j(b)=j(b')\), again by means of \(J\) and \(\alpha\), and so \(b=b'\).
\end{proof}

The theorem makes it possible to prescribe a set of types that is not small, for instance all small projective limits and all small inductive limits. This is case~(6) of the list on scan~81. There he expects difficulties, namely that one may leave the universe at least in (6) and~(6\('\)).

\begin{corollary}\label{cor:vi1-large-envelope}
  Let \(\lambda\) be a set of types that need not be small, and let \(C\) be a small category with a small set \(\delta\) of cones. Then \((C,\delta)\) has an envelope \(\overline C\) in \((\mathrm{Cat}_\lambda)\), in the sense of Theorem~\textup{\ref{thm:vi1-exact-envelope}}, and \(\overline C\) is a \(\mathcal U\)-category. If the cones in \(\delta\) are limit cones in \(C\), then \(C\) is a full subcategory of \(\overline C\).
\end{corollary}
\sourcecredit{For \(\delta=\emptyset\) the existence of \(\overline C\) and the fact that it is a \(\mathcal U\)-category are stated by Joyal. A proof by an analysis of the morphisms is in \cite[Proposition~A.1]{Joint2026LimitsColimits}, where Joyal's lecture is quoted.}

\begin{proof}
  For a small subset \(\mu\) of \(\lambda\) let \(C_\mu\) be the envelope of \((C,\delta)\) in \((\mathrm{Cat}_\mu)\). If \(\mu\subset\nu\) are two such subsets, then \(C_\nu\) is also the envelope in \((\mathrm{Cat}_\nu)\) of the category \(C_\mu\), marked by the images of the cones of \(\delta\) and by the limit cones that \(\mu\) prescribes. This is clear from the universal properties. By the theorem, applied to \(C_\mu\), the functor \(C_\mu\to C_\nu\) is a fully faithful \(\mu\)-functor. Let \(\overline C\) be the inductive 2-limit of the \(C_\mu\). Each \(C_\mu\) is a full subcategory of it, and every small family of objects of \(\overline C\) lies in one \(C_\mu\), because the union of a small family of small subsets of \(\lambda\) is small. So \(\overline C\) is a \(\mathcal U\)-category. If \(\theta\colon I\to S\) is in \(\lambda\), then every functor \(S\to\overline C\) comes from a \(C_\mu\) with \(\theta\in\mu\). The limit of the corresponding diagram in \(C_\mu\) is also a limit in each \(C_\nu\) with \(\nu\supset\mu\), and hence in \(\overline C\). So \(\overline C\) is a \(\lambda\)-category, and to give a \(\lambda\)-functor from \(\overline C\) to a \(\lambda\)-category is the same as to give a compatible system of \(\mu\)-functors on the \(C_\mu\). The last statement is the theorem for the functors \(C\to C_\mu\).
\end{proof}

In this case \(\overline C\) is not small, and its size is real. If \(\lambda\) consists of finite projective limits and of all small inductive limits, then the envelope of a point has no small set of objects from which all others are obtained by iterating the prescribed operations through any fixed small ordinal \cite[Theorem~1.1(1), p.~2]{Joint2026LimitsColimits}. For ordered sets there is not even a free complete lattice with three generators, by a theorem of Hales; see \cite[Section~6]{Brandenburg2021}.

If a set of exactness conditions is not small, the functors \(C_\mu\to C_\nu\) need not be fully faithful. But the theorem can still apply. We treat case~(4\('\)) of his list.

\begin{proposition}\label{prop:vi1-exact-filtered-envelope}
  Let \(\Delta\) be the 2-category of the categories with finite projective limits and small inductive limits in which small sums are disjoint and universal and filtered inductive limits are exact, with the functors that commute with these limits. Every small category with a small set of cones has an envelope in \(\Delta\), and this envelope is a \(\mathcal U\)-category.
\end{proposition}

\begin{proof}
  Let \(\kappa\) be an uncountable regular cardinal, larger than the numbers of arrows of the index categories of the cones in \(\delta\). Let \(\Delta_\kappa\) be defined in the same way as \(\Delta\), with inductive limits of diagrams with fewer than \(\kappa\) arrows and with sums of fewer than \(\kappa\) objects. The exactness conditions are implications, and they satisfy (B). So \((C,\delta)\) has a small envelope \(C_\kappa\) in \(\Delta_\kappa\). For \(\kappa<\kappa'\) the category \(C_{\kappa'}\) is the envelope in \(\Delta_{\kappa'}\) of \(C_\kappa\) with its prescribed limit cones and the images of the cones of \(\delta\). We show that \(C_\kappa\to C_{\kappa'}\) is fully faithful. Then the inductive 2-limit of the \(C_\kappa\) is the envelope that we want, as in the preceding proof.

  Let \(A=C_\kappa\), and let \(V\) be the category of the presheaves on \(A\) that transform inductive limits of diagrams with fewer than \(\kappa\) arrows into projective limits. By Theorem~\ref{thm:vi1-full-in-envelope} it is enough to show that small sums in \(V\) are disjoint and universal and that filtered inductive limits in \(V\) are exact. First, \(\kappa\)-filtered inductive limits in \(V\) are formed in \(\widehat A\), and they are exact. Every \(F\) in \(V\) is the inductive limit of the objects of \(A\) over \(A/F\), and \(A/F\) is \(\kappa\)-filtered.

  More generally, let \(J\) be a category with fewer than \(\kappa\) arrows. Then every functor \(X\colon J\to V\) is a \(\kappa\)-filtered inductive limit of functors \(J\to A\). Indeed, let \(\mathcal A_X\) be the category of the functors \(a\colon J\to A\) with a morphism \(a\to X\). It is \(\kappa\)-filtered, since \(\uHom(J,A)\) has inductive limits of diagrams with fewer than \(\kappa\) arrows and the functor to \(\uHom(J,V)\) commutes with them. For \(j\in J\) the functor \(a\mapsto a(j)\) from \(\mathcal A_X\) to \(A/X(j)\) is cofinal: for every \(b\to X(j)\) the category of the \(a\) in \(\mathcal A_X\) with a morphism \(b\to a(j)\) over \(X(j)\) has an initial object, given by \(a(j')=\coprod_{\Hom(j,j')}b\). So \(X(j)\) is the inductive limit of the \(a(j)\) over \(\mathcal A_X\).

  Let \(J\) be filtered with fewer than \(\kappa\) arrows, and let \(X\to Z\leftarrow Y\) be morphisms of functors \(J\to V\). We apply this to the product of \(J\) and the category \(\cdot\to\cdot\leftarrow\cdot\). So \(X\to Z\leftarrow Y\) is a \(\kappa\)-filtered inductive limit of diagrams of functors \(J\to A\). For the latter the inductive limit over \(J\) commutes with the fiber product. As \(\kappa\)-filtered inductive limits in \(V\) are exact, it does so for \(X\to Z\leftarrow Y\). An arbitrary small filtered category is the union of a \(\kappa\)-filtered system of filtered subcategories with fewer than \(\kappa\) arrows, because \(\kappa\) is uncountable. So filtered inductive limits in \(V\) are exact.

  It is now enough to consider finite sums. Let \(Z\) be the sum in \(V\) of a finite family \((X_k)\), and let \(Y\to Z\) be a morphism. As \(\kappa\)-filtered inductive limits are exact, we may suppose that \(Y\) is an object \(b\) of \(A\). The family \((X_k)\) is a \(\kappa\)-filtered inductive limit of families \((x_k^\alpha)\) in \(A\). The morphism \(b\to Z\) factors through \(z^\alpha=\coprod_kx_k^\alpha\) for some \(\alpha\). Since sums in \(A\) are universal, \(b\) is the sum of the \(b\times_{z^\beta}x_k^\beta\) for all \(\beta\) after \(\alpha\), and in the limit \(b\) is the sum of the \(b\times_ZX_k\). In the same way one sees that the sum is disjoint.
\end{proof}

We can now go through the list on scan~81. For every 2-category \(\Delta\) in it he asks for the envelopes of small categories. Let \(C\) be a small category without marked cones, and let \(C_{\mathrm{lex}}\) be its envelope for finite projective limits. In (5) and (6\('\)) the functors are the inverse image functors.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.07\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
& The categories in \(\Delta\) and their functors & Envelope of \(C\) \\
\midrule
\endfirsthead
\toprule
& The categories in \(\Delta\) and their functors & Envelope of \(C\) \\
\midrule
\endhead
\bottomrule
\endfoot
(1), (1\('\)) & Projective limits of given types & Proposition~\ref{prop:vi1-projective-envelope} below \\ \addlinespace[0.35em]
(1\(''\)) & Preordered sets with finite infima & The finite sets of objects of \(C\); \(F\le F'\) if every object of \(F'\) receives a morphism from an object of \(F\) \\ \addlinespace[0.35em]
(2) & Finite projective and inductive limits & Theorem~\ref{thm:vi1-exact-envelope}. It is countable if \(C\) is \\ \addlinespace[0.35em]
(2\(^{\mathrm i}\)) & Pretopoi, exact functors & The coherent objects of the topos of presheaves on \(C_{\mathrm{lex}}\) \cite[VI, 3.11]{SGA4} \\ \addlinespace[0.35em]
(2\(^{\mathrm{ii}}\)), (2\(^{\mathrm{iii}}\)) & Semi-additive and additive categories, additive functors & Finite families of objects of \(C\), with matrices of elements of the free commutative monoids, or free abelian groups, on the sets \(\Hom(x,y)\) \\ \addlinespace[0.35em]
(2\(^{\mathrm{iv}}\)) & Abelian categories, exact functors & Theorem~\ref{thm:vi1-exact-envelope}. This is Freyd's free abelian category on the preadditive category \(\mathbb Z[C]\); see \cite[Section~1.2]{BarbieriVialePrest2018} \\ \addlinespace[0.35em]
& Abelian categories, additive functors & Does not exist in general \\ \addlinespace[0.35em]
(3) & \((\mathrm{Cat}_\lambda)\) with \(\lambda\) small & Theorem~\ref{thm:vi1-exact-envelope} \\ \addlinespace[0.35em]
(4) & Finite projective limits, exact filtered inductive limits & \(\Ind(C_{\mathrm{lex}})\) \\ \addlinespace[0.35em]
(4\('\)) & The same with small inductive limits and disjoint universal sums & Proposition~\ref{prop:vi1-exact-filtered-envelope} \\ \addlinespace[0.35em]
(4\(''\)) & Preordered sets with finite infima and arbitrary suprema, distributive & The lower subsets of the preordered set in~(1\(''\)) \\ \addlinespace[0.35em]
(5) & Topoi & The topos of presheaves on \(C_{\mathrm{lex}}\) \\ \addlinespace[0.35em]
(6) & All small projective and inductive limits & Corollary~\ref{cor:vi1-large-envelope}. It is not small \\ \addlinespace[0.35em]
(6\('\)) & Topoi of the form \(\widehat D\), essential morphisms & Does not exist in general \\
\end{longtable}
}

The entries (1\(''\)), (2\(^{\mathrm{ii}}\)), (2\(^{\mathrm{iii}}\)), (4\(''\)) are easily verified. If filtered inductive limits in \(E\) are exact, then the extension of a left exact functor \(C_{\mathrm{lex}}\to E\) to \(\Ind(C_{\mathrm{lex}})\) is left exact, and this gives~(4). The entry~(5) is the theorem of SGA~4 that was the starting point of Section~\ref{sec:vi1-left-exact-extensions}, and (2\(^{\mathrm i}\)) follows from it, since a small pretopos is the category of the coherent objects of a coherent topos.

In the abelian case he asks whether to take additive functors. An additive functor need not commute with kernels and cokernels, and we are in the situation of Correction~\ref{corr:vi1-lambda-functors}. Suppose that \(R\) is the envelope of a point \(X\). So \(v\mapsto v(X)\) is an equivalence from the category of the additive functors \(R\to E\) to \(E\), for every abelian category \(E\). For \(E=\Ab\) and an object \(Z\) of \(R\), the functor \(v\mapsto v(Z)\) becomes a functor \(\Ab\to\Ab\). It commutes with small projective and inductive limits, because these are formed argument by argument for additive functors \(R\to\Ab\). So it is of the form \(A\mapsto\Hom(M_Z,A)\), where \(M_Z\) is a free abelian group of finite rank. By the lemma of Yoneda \(\Hom(Z,Z')\cong\Hom(M_{Z'},M_Z)\). Hence \(R\) is equivalent to the category of the free abelian groups of finite rank. But this category is not abelian, since in it the multiplication by \(2\) on \(\mathbb Z\) is a monomorphism and an epimorphism, but not an isomorphism.

In case (6\('\)) let \(\widehat D\) be the envelope of a point. Then the category of the functors \(\widehat D\to\Set\) that commute with small projective and inductive limits would be equivalent to \(\Set\). But such a functor is of the form \(F\mapsto\Hom(Q,F)\), where \(Q\) is a direct factor of an object of \(D\) in \(\widehat D\), and these functors form an essentially small category. So here the difficulty that he expects is real.

\section{Kinds of structure}\label{sec:vi1-kinds-of-structure}

Let \(\Delta\) be the 2-category defined by \(\lambda\) and \(\rho\) with \textup{(B)}. A kind of structure assigns to \(E\) in \(\Delta\) the category \(T(E)\) of the structures of this kind in \(E\), and to every \(\lambda\)-functor \(F\colon E\to E'\) a functor \(T(F)\colon T(E)\to T(E')\). In Grothendieck's description of a \emph{theory} \(T\) over \(\Delta\), the 2-functors to categories may be pseudofunctors \cite[cote~161-2, scans~84, 98--100]{GrothCote161-2}. Thus the comparisons for composition and identities are coherent isomorphisms. We take pseudonatural transformations for morphisms of theories and modifications for arrows between these. In forming categories of functors or transformations here we work, when necessary, in a larger universe. The word small still refers to \(\mathcal U\).

For the simplest theory \(\tau(E)=E\) a structure is just an object. A theory with \emph{base objects} indexed by a set \(I\) has a morphism \(b\colon T\to\tau^I\), where \(\tau^I(E)=E^I\). A morphism \(u\colon T\to T'\) over these bases comes with an isomorphism \(b'u\simeq b\), as in (2.4) on scan~99. Arrows over the bases respect this isomorphism.

Grothendieck calls the morphisms \(u\colon T\to\tau\) \emph{constructions}. They form the category \(B_T=\uHom(T,\tau)\). A construction makes an object \(u_E(\xi)\) of \(E\) from a structure \(\xi\) in \(E\), compatibly with change of category by \(\lambda\)-functors. For groups, \(G\mapsto G\times G\) is such a construction when finite products are prescribed. With finite projective limits one may also take the equalizer of squaring and the constant map with value the unit on the underlying object. Squaring need not be a homomorphism.

Every \(R\) in \(\Delta\) defines the theory \(T_R(E)=\uHom_\lambda(R,E)\), where the right side is the category of \(\lambda\)-functors. The 2-categorical lemma of Yoneda gives
\begin{equation}\label{eq:vi1-theories-yoneda}
  \uHom(T_R,T)\simeq T(R)
\end{equation}
by evaluation at \(\id_R\). In the other direction \(x\in T(R)\) assigns \(T(f)x\) to \(f\colon R\to E\) and an arrow at \(x\) is transported by the same \(T(f)\). For \(u\colon T_R\to T\), the isomorphism \(T(f)u_R(\id_R)\simeq u_E(f)\) is precisely the comparison of \(u\) at \(f\), evaluated at \(\id_R\). Its compatibility with 2-cells gives naturality in \(f\), and compatibility with composition gives a modification. In particular \(B_{T_R}\simeq R\). One says that \(T_R\) is \emph{represented} by \(R\).

\begin{proposition}\label{prop:vi1-constructions-limits}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(T\) be a theory over \(\Delta\). The category \(B_T\) has all the properties that define \(\Delta\), except that it need not be a \(\mathcal U\)-category. The limits prescribed by \(\lambda\) are formed argument by argument: for every \(E\) in \(\Delta\) and every \(\xi\in T(E)\) the functor \(B_T\to E\), \(u\mapsto u(\xi)\), is a \(\lambda\)-functor.
    \item Let \(E\) be in \(\Delta\), and let \(J\) be a small category such that projective limits of type \(J\) exist in \(E\) and commute in \(E\) with the inductive limits prescribed by \(\lambda\). Then \(T_R(E)\) has projective limits of type \(J\), and they are formed argument by argument: the functors \(T_R(E)\to E\) given by the objects of \(R\) commute with them. So the functor \(T_R(E)\to T_{R'}(E)\) defined by a \(\lambda\)-functor \(R'\to R\) also commutes with them. If \(E'\) satisfies the same hypotheses as \(E\), a \(\lambda\)-functor \(F\colon E\to E'\) preserving these \(J\)-limits induces a functor \(T_R(F)\) preserving them. The dual statement holds for inductive limits that commute with the projective limits prescribed by \(\lambda\).
    \item For every small category \(J\) and every \(E\) in \(\Delta\) the category \(\uHom(J,E)\) is in \(\Delta\), and \(T_R(\uHom(J,E))\cong\uHom(J,T_R(E))\).
    \item If \(E\to E'\) is a faithful, or fully faithful, \(\lambda\)-functor, then \(T_R(E)\to T_R(E')\) is faithful, respectively fully faithful. For a \(\lambda\)-functor \(R'\to R\) the squares
      \[
      \begin{tikzcd}[row sep=small]
        T_R(E)\arrow[r]\arrow[d] & T_R(E')\arrow[d]\\
        T_{R'}(E)\arrow[r] & T_{R'}(E')
      \end{tikzcd}
      \]
      are 2-cartesian for all fully faithful \(\lambda\)-functors \(E\to E'\) in \(\Delta\) if and only if \(R\) is \emph{generated} by \(R'\): every strictly full subcategory of \(R\) that contains the image of \(R'\), is stable under the limits prescribed by \(\lambda\), and belongs to \(\Delta\), is equal to \(R\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-1, scan~14]{GrothCote161-1}, \cite[cote~161-2, scans~66--67, 85, 99--100, 104--105]{GrothCote161-2}, \cite[cote~161-3, scans~36, 38]{GrothCote161-3}. For the pointwise argument in \textup{(a)} for finite or arbitrary small projective limits we follow Gemini 4 Neon (Google, extra high effort). For the general case we develop the argument of Claude Opus 5.6 (Anthropic, effort max). For pointwise computation and interchange see Kelly \cite[\S~3.3, (3.16), (3.20)]{Kelly1982}.}

\begin{proof}
  (a) For a prescribed projective type \(\theta\colon I\to S\) and \(u\colon S\to B_T\), form \(L_E(\xi)=\lim_{i\in I}u(\theta i)_E(\xi)\). For \(F\colon E\to E'\) in \(\Delta\) we get
  \[
    F L_E(\xi)\simeq\lim_i F u(\theta i)_E(\xi)
       \simeq\lim_i u(\theta i)_{E'}(T(F)\xi)=L_{E'}(T(F)\xi).
  \]
  The first isomorphism uses the whole diagram on \(S\) to recognize the prescribed type. The second uses the comparisons of the constructions. Functoriality in \(\xi\), compatibility with 2-cells and coherence for composites all follow on composing with the projections. For the same reason the unique mediating arrows of any other cone form a modification. For inductive types use the injections instead. Thus evaluation at all \((E,\xi)\) both preserves and jointly detects the prescribed limit cones.

  For a condition \(\varphi\colon R_0\to\overline R_0\) in \(\rho\), \textup{(B)} applies this test to all the marked cones. Transposing the variables identifies \(\uHom_{\delta_{R_0}}(R_0,B_T)\) with the category of morphisms from \(T\) to the theory \(E\mapsto\uHom_{\delta_{R_0}}(R_0,E)\), and likewise for \(\overline R_0\). Restriction along \(\varphi\) is faithful here if it is faithful at each \(E\). If it is fully faithful at each \(E\), lift a modification componentwise. The lifts satisfy the compatibility equations by faithfulness. For equivalences choose lifts of the functors at each \(E\) up to isomorphism, then lift their transported comparisons by full faithfulness. Faithfulness again gives the coherence equations, so we obtain an equivalence.

  (b) Form the projective limit pointwise. It preserves the prescribed projective limits by interchange, and the prescribed inductive limits by hypothesis. This works also for a type \(d\colon J\to K\) as in~8.1.1 on scan~104, provided existence and commutation are assumed for this type. For example, to test preservation at \(u\theta\), evaluate the given family on \(u\) to obtain the diagram on \(K\times S\) whose restrictions along \(d\) and \(\theta\) enter the two iterated limits. Both have their required extensions. Precomposition just changes the objects at which we evaluate. By~\eqref{eq:vi1-theories-yoneda} this covers every morphism between represented theories, up to isomorphism. Postcomposition applies \(F\) to each limiting cone, so the extra preservation hypothesis in the margin of scan~104 matters. In the formulation on scan~66 take \(\lambda=\rho=\emptyset\), \(R=1\), \(E=E'=\Set\) and \(J=\emptyset\). The constant functor with value the empty set takes the final object to the empty set, also on \(T_R(E)\simeq E\).

  (c) Smallness of \(J\) gives small morphism sets in \(\uHom(J,E)\). Compute the prescribed limits pointwise. By \textup{(B)}, currying identifies the exact diagrams of shape \(R_0\) there with \(\uHom(J,\uHom_{\delta_{R_0}}(R_0,E))\), and similarly for \(\overline R_0\). Applying \(\uHom(J,-)\) preserves faithfulness, full faithfulness and equivalences. The same interchange of variables with \(R\) gives the asserted isomorphism.

  (d) Test faithfulness on the components of transformations. For a fully faithful \(i\colon E\to E'\), componentwise lifts are natural by faithfulness. Given \(v\colon R\to E'\), let \(D\) be the strictly full subcategory of \(R\) on the \(r\) for which \(v(r)\) lies in the essential image of \(i\). It is stable under the prescribed limits since \(v\) and \(i\) preserve them and diagrams in that image lift along \(i\).

  To see that \(D\) satisfies \(\rho\), use the equivalent category of triples \((r,e,v(r)\simeq i(e))\), with arrows the compatible pairs. Forgetting \(e\) and the isomorphism is fully faithful by full faithfulness of \(i\). Compute prescribed limits in \(R\) and \(E\), using preservation in \(E'\) for the comparison isomorphism. By \textup{(B)} an exact diagram in the triples is thus a pair of exact diagrams with a matching isomorphism in \(E'\). Restriction by \(\varphi\) is faithful on such pairs whenever required. In the fully faithful case lift both arrows. Compatibility holds because it holds after restriction and restriction in \(E'\) is faithful. In the equivalence case first extend both diagrams up to isomorphism, then lift the matching isomorphism by full faithfulness in \(E'\). This proves \(D\in\Delta\).

  If \(R'\) generates \(R\) and \(v|_{R'}\) lifts up to isomorphism, then \(D=R\). Lift \(v\) object by object, and its arrows by full faithfulness. The lift preserves the prescribed limits since \(i\) reflects limit cones. The given isomorphism on \(R'\) lifts uniquely, as do compatible arrows between such data. Conversely apply the square to the inclusion \(D\hookrightarrow R\) of any subcategory in the definition of ``generated'' and to \(\id_R\). Then \(\id_R\) factors through \(D\) up to isomorphism, so \(D=R\). The proof works unchanged for a family of objects indexed by a set \(I\), with evaluation in \(E^I\) in the bottom row.
\end{proof}

By (a) and~\eqref{eq:vi1-theories-yoneda} a theory that can be represented is represented by its category of constructions, and then this is a \(\mathcal U\)-category. In general it need not be one (Example~\ref{ex:vi1-simple-groups} below).

\phantomsection\emph{The universal comparison.}\label{par:vi1-universal-comparison}
In the margin of scan~99 Grothendieck asks whether the arrow in (3.8) is universal \cite[cote~161-2, scan~99]{GrothCote161-2}. This question, distinguished from the size question by Codex (OpenAI GPT-6), has the following answer. For any \(R\) in \(\Delta\),
\[
  \uHom(T,T_R)\simeq\uHom_\lambda(R,B_T).
\]
Indeed, a morphism \(w\) on the left gives the functor sending \(r\) to the construction \(\xi\mapsto w_E(\xi)(r)\). This functor preserves the prescribed limits by the joint test in~(a). Conversely, evaluate a \(\lambda\)-functor \(R\to B_T\) at each \((E,\xi)\). The comparisons of the constructions give pseudonaturality in \(E\). Transposing back recovers the original data, including the arrows. When \(B_T\) belongs to \(\Delta\) and its represented theory is admitted, the identity of \(B_T\) gives
\[
  T\longrightarrow T_{B_T},\qquad \xi\longmapsto (u\longmapsto u_E(\xi)).
\]
Precomposition with this arrow gives an equivalence from \(\uHom(T_{B_T},T_R)\) to \(\uHom(T,T_R)\), since by~\eqref{eq:vi1-theories-yoneda} it sends a functor \(R\to B_T\) to just the evaluation described above. The first equivalence still makes sense in the larger universe when the size condition fails.

What changes when more limits are prescribed? Two tentative squares on cote~161-1, scan~14 compare morphisms of theories with and without fixed bases. Several subscripts and the directions in the second square are difficult to read. The restriction on cote~161-2, scan~65 and the envelope in (6.1)--(6.2) on scan~103 give the two directions unambiguously in the following case. One restricts a theory to a smaller range of categories by demanding more limits, and enlarges its representing category by adjoining those limits. The full embedding comes from Theorem~\ref{thm:vi1-full-in-envelope} and, for a large set of types, Corollary~\ref{cor:vi1-large-envelope}.

\begin{corollary}\label{cor:vi1-change-of-lambda}
  Let \(\lambda\) be a small set of types, let \(\lambda'\supset\lambda\) be a set of types that need not be small, and let \(\rho=\emptyset\). Let \(R_1\) and \(R_2\) be small \(\lambda\)-categories. The restriction to \(\lambda'\)-categories is a fully faithful functor from the category of the morphisms \(T_{R_1}\to T_{R_2}\) over \((\mathrm{Cat}_\lambda)\) to the category of the morphisms between their restrictions to \((\mathrm{Cat}_{\lambda'})\). Suppose that both theories have base objects indexed by the same set \(I\), and that those of \(R_2\) generate \(R_2\). If one considers only the morphisms over \(\tau^I\), then the functor is an equivalence.
\end{corollary}
\sourcecredit{\cite[cote~161-1, scan~14]{GrothCote161-1} and \cite[cote~161-2, scans~65, 103, section~6]{GrothCote161-2}.}

\begin{proof}
  Mark on \(R_j\) one limiting cone for each prescribed diagram, a small family. Let \(i_j\colon R_j\to R'_j\) be the envelope for \(\lambda'\). Restriction along \(i_j\) identifies the theory represented by \(R'_j\) with the restriction of \(T_{R_j}\). In fact a \(\lambda'\)-functor out of the envelope preserves the marked cones automatically, since their types belong to \(\lambda'\). Thus the functor of the statement corresponds by~\eqref{eq:vi1-theories-yoneda} to
  \[
    \uHom_\lambda(R_2,R_1)\longrightarrow\uHom_\lambda(R_2,R'_1)
        \simeq\uHom_{\lambda'}(R'_2,R'_1),
    \qquad u\longmapsto i_1u
  \]
  with the last identification given by extension. The first arrow is fully faithful because \(i_1\) is. Over fixed bases, a functor \(v\colon R_2\to R'_1\) comes with isomorphisms from its values on the specified objects to the corresponding \(i_1\)-images. By generation and Proposition~\ref{prop:vi1-constructions-limits}(d), \(v\) lifts along \(i_1\) up to isomorphism. The specified identifications lift uniquely by full faithfulness, which also detects compatibility of arrows with them.
\end{proof}

Without fixed bases there are in general more morphisms after restriction. For \(\lambda=\emptyset\) the identity is the only morphism \(\tau\to\tau\) up to isomorphism, whereas finite products give also \(X\mapsto X^n\). Even a fixed base need not suffice without generation. Take \(R_1=1\) and \(R_2\) discrete on two objects, marking the first as the sole base. On categories with finite products, \(X\mapsto(X,X^2)\) respects the base, but the only possibility before restriction was \(X\mapsto(X,X)\) up to isomorphism. They differ already on a two-element set.

For the examples on scan~103 one gets \(R'=\Pro(R)\) on passing from finite to \emph{all} small projective limits, and \(R'=\Ind(R)\) for inductive limits, by Proposition~\ref{prop:vi1-projective-envelope}(c) and its dual. For an intermediate family of projective limits take just the closure specified in part~(b) there.

\subsection*{Algebraic structures}

Which theories should be called algebraic? Grothendieck looks at the way in which a structure is defined in practice (scans~63, 85--87, 100--102). One begins with a small set \(I\) of base objects, that is with the theory \(\tau^I\). Then one adds data, which are morphisms between given constructions, and axioms, which say that given morphisms between constructions are isomorphisms, or that two such morphisms are equal. One can put together a small family of structures on the same base objects. All this can be repeated, also along a small ordinal, taking compatible structures at a limit stage. The families of data and axioms at each step are small. The theories that one obtains in this way are the \emph{algebraic theories} over \(I\).

If \(\lambda\) and \(\rho\) are small, an algebraic theory over \(I\) is represented by a small category \(R\) in \(\Delta\), which is generated by the image of \(I\). This follows from Corollary~\ref{cor:vi1-constructions-in-Delta} by transfinite induction. The base objects give the envelope of the discrete category \(I\), and data, axioms and compositions correspond respectively to (c), (b) and (d) there. Generation passes through these steps. Indeed, the inverse image of a strictly full subcategory as in the definition of generation again has the required properties, by the proof of the criterion for generation above. Hence, if it contains the base objects, it contains the whole preceding stage. At an inductive 2-limit apply this to every stage. On scan~63 he asks for the converse. This is the ``problem three'' of his lecture of 2~July 1973 in Buffalo.

\begin{theorem}\label{thm:vi1-problem-three}
  Suppose that \(\lambda\) and \(\rho\) are small, with condition~\textup{(B)} as above. Let \(R\) be in \(\Delta\) and let \(I\) be a small set of objects of \(R\). The theory \(T_R\) with the base objects \(I\) is algebraic if and only if \(R\) is generated by \(I\).
\end{theorem}
\sourcecredit{For \(\rho=\emptyset\) we follow the second proof in \cite[Theorem~5.1, p.~7]{Hua2026ProblemThree}. The small discrete base stays fixed. There \(\rho\) is a regular bound on the sizes of shapes, denoted below by \(\kappa\). Hypothesis~(H) there and smallness of the constructions are supplied here by Corollary~\ref{cor:vi1-constructions-in-Delta}. The paper credits Claude Opus 5.5 (Anthropic), under the author’s direction, with finding the arguments, writing the Lean file and drafting the text \cite[pp.~11, 13]{Hua2026ProblemThree}. The formalized results listed in Remark~7.6 there concern the example of sets. The question is on \cite[cote~161-2, scan~63, and scans~101, 103, questions 5.3 and 5.6]{GrothCote161-2}.}

\begin{proof}
  Suppose that \(R\) is generated by \(I\). We need only the smallness of the individual Hom sets of \(R\) to start the construction. We construct a sequence of small categories \(R_\alpha\) in \(\Delta\) with \(\lambda\)-functors \(p_\alpha\colon R_\alpha\to R\). Let \(R_0\) be the envelope of the discrete category \(I\). Given \(R_\alpha\), we first add an arrow \(x\to y\) for every pair of objects \(x\), \(y\) of \(R_\alpha\) and every arrow \(p_\alpha(x)\to p_\alpha(y)\) of \(R\), and then we make equal all pairs of parallel arrows that have the same image in \(R\). The result is \(R_{\alpha+1}\). For limit ordinals we take the inductive 2-limit in \(\Delta\).

  Choose an infinite regular cardinal \(\kappa\) strictly larger than the sizes of all the shapes, categories and families of cones in \(\lambda\) and \(\rho\). In the inductive 2-limit in categories of the stages below \(\kappa\), any diagram of size less than \(\kappa\) comes from one stage. Indeed, choose representatives for the objects and arrows and then go far enough for the identities and compositions to hold. Regularity gives a common stage. The same applies to transformations and equalities between them. The prescribed limiting cones remain limiting, since any competing cone and the test for uniqueness of a factorization can be taken to one stage. Conversely, a marked cone that is limiting in the 2-limit is limiting at some stage. By~\textup{(B)} we can compare it there with a chosen limit and take the inverse of the comparison and its two identities to a later stage.

  Thus the tests in \(\rho\) hold in the 2-limit. Lift the marked diagrams and transformations to one stage and use there the required faithfulness, fullness or essential surjectivity of restriction. A compatible family of \(\lambda\)-functors out of the stages still preserves the prescribed limits. This proves that the 2-limit is \(R_\kappa\) also in \(\Delta\). The functor \(p_\kappa\) is fully faithful, since every arrow between images of objects has been added and since arrows with the same image have been made equal. Its essential image contains \(I\), is stable under the prescribed limits, and belongs to \(\Delta\). So it is \(R\). This also proves that \(R\) is essentially small, since \(R_\kappa\) is small.
\end{proof}

In particular every theory represented by a small category \(R\) in \(\Delta\) is algebraic, with the objects of \(R\) as base objects. He proves this on scan~87.

On scan~88 he describes two transfinite constructions that should lead from \(I\) to \(R\). In the first one, those arrows of \(R_\alpha\) are made invertible that become invertible in \(R\). This is not enough (Correction~\ref{corr:vi1-three-steps}). In the margin he proposes to replace \(R_\alpha\) at each step by the full subcategory of \(R\) whose objects come from \(R_\alpha\), so that arrows are added as well. He asks whether one obtains \(R\) at some stage, that is, whether \(R=\rho_\alpha\) for all sufficiently large \(\alpha\).

Here is a precise way of carrying out the marginal suggestion under the smallness hypotheses and condition~\textup{(B)} of the theorem, with \(R\) generated by \(I\). Take the full image of \(p_\alpha\) on the objects \(p_\alpha(x)\). Mark in it the images of one chosen limiting cone for each prescribed diagram in \(R_\alpha\). Take the envelope of this marked category by Theorem~\ref{thm:vi1-exact-envelope}. The markings make the transition a \(\lambda\)-functor and the inclusion into \(R\) extends, since \(p_\alpha\) preserves the cones. Every arrow between old images has now been supplied and every parallel pair with the same image has been identified. At limit ordinals take the inductive 2-limit in \(\Delta\). The argument at \(\kappa\) applies unchanged. Taking just the full image, without forming the envelope again, would give no reason for the prescribed limits of the new diagrams to exist.

If \(\lambda\) is not small, \(T_R\) need not be algebraic when \(R\) is generated by \(I\). Let \(\lambda\) consist of all small projective limits. Every set is the kernel of two maps between powers of the set \(\{0,1\}\), so \(\Set\) is generated by this one object. The structure that \(\Set\) represents is the structure of a complete atomic Boolean algebra \cite[Section~6]{Brandenburg2021}, and the structures of this kind in \(\Set\) are the sets \(\mathfrak P(A)\) of all subsets of a set \(A\). It is not algebraic \cite[Theorem~7.5]{Hua2026ProblemThree}. The reason is that its operations, the infima of families, have unbounded arity, while an algebraic structure is defined by a small set of data. If one prescribes finite projective limits and all small inductive limits, with no exactness conditions, then \(\Set^\op\) is generated by the two-element set but is not algebraic. Zixuan He announced this for these shapes \cite[abstract]{He2026SetOpposite}. The argument of Gemini 4 Neon and GPT-6.3 Astra applies whenever the shapes of the prescribed inductive limits have unbounded numbers of components \cite[Theorems~1.1(2), 3.1, pp.~2, 7]{Joint2026LimitsColimits}. It is the failure of algebraicity that holds in this generality. For generation by the two-element set their proof also uses a coequalizer. To see the obstruction, work dually with \(\Set\). By the small presentation in Correction~\ref{corr:vi1-sources-and-targets} one could mark a small family of diagrams on a small full subcategory containing \(1\) and \(2\). Choose an infinite regular cardinal \(\mu\) larger than the numbers of their vertices. In spaces where intersections of fewer than \(\mu\) opens are open, the discrete-space functor preserves all colimits and limits of diagrams with fewer than \(\mu\) vertices. It would therefore extend from this subcategory to a functor preserving all prescribed operations. In particular it would carry the limit of the constant diagram at \(2\) on a prescribed shape with at least \(\mu\) components to a power of discrete \(2\). Its basic neighborhoods fix fewer than \(\mu\) coordinates. The projections and the two maps from \(1\) to \(2\) force the extension to carry every point to the point with the same coordinates, and hence every function to \(2\) to itself. This is impossible for the characteristic function of a singleton, since no point is isolated. Another proof follows the presentation itself, using convergence of families instead of open sets \cite[Theorem~8.1, pp.~12--13]{HuaMixed2026}. For the 2-category of Grothendieck topoi it is again true that \(T_R\) is algebraic if \(R\) is generated by \(I\) \cite[Theorem~6.3]{Hua2026ProblemThree}.

Is it enough to look at the morphisms? If \(R\) is generated by \(I\), then \(T_R(E)\to E^I\) is faithful. Indeed, given two transformations \(\sigma,\tau\colon v\to v'\) of \(\lambda\)-functors \(R\to E\) agreeing on \(I\), take the strictly full subcategory \(D\) where they agree. It contains \(I\). It is stable under prescribed projective limits by naturality and joint monicity of the projections in the image by \(v'\), and under prescribed inductive limits by the injections in the image by \(v\). This is the argument in \cite[Remark~2.6, p.~4]{Hua2026ProblemThree}.

For the additional conditions \(\rho\), \textup{(B)} implies that a diagram in \(D\) is exact for the marked cones precisely when it is so in \(R\). Faithfulness and full faithfulness of the required restriction functors thus pass to \(D\), by fullness of \(D\) in \(R\). When an equivalence is required, extend the given diagram from \(R_0\) to \(\overline R_0\) in \(R\), up to isomorphism. On this extension \(\sigma\) and \(\tau\) induce two transformations that agree after restriction to \(R_0\). They agree on \(\overline R_0\) by faithfulness of the corresponding restriction in \(E\). So the extension takes values in \(D\). This proves \(D\in\Delta\), whence \(D=R\).

The question on scan~102, apparently numbered~5.5, is whether this property characterizes the \(R\) that are generated by \(I\), as he hopes. In the margin of scan~88 he asks whether one should suppose in addition that \(I\to R\) is fully faithful. The property is too weak in both cases.

\begin{counterexample}\label{ce:vi1-faithful-not-generating}
  Let \(\lambda\) consist of the finite projective limits, take \(\rho=\emptyset\), and let \(R\) be the free category with finite projective limits on a monomorphism \(Y\to X\). It represents the structures that consist of an object \(X\) with a subobject \(Y\). Take \(X\) as the only base object. A morphism between two structures \((Y\subset X)\) and \((Y'\subset X')\) is determined by the morphism \(X\to X'\), and the only morphism \(X\to X\) in \(R\) is the identity. But \(X\) does not generate \(R\).
\end{counterexample}

\begin{proof}
  To impose monicity in the envelope of an arrow mark its fiber square with itself, with both projections the identity of the source. A commutative square between two monomorphisms is determined by its map of targets. For any object \(Z\) of \(R\), evaluation of a structure \(M\colon R\to\Set\) at \(Z\) gives the construction \(M\mapsto M(Z)\). An endomorphism of \(X\) acts identically at the structure \(\emptyset\subset 1\). Every element of the underlying set of a structure is picked out by a morphism from this one. Naturality therefore gives the identity on every underlying set. Taking the structure \(\Hom_R(X,-)\) and the element \(\id_X\) proves the assertion in \(R\) itself.

  Now take all \(Z\) for which evaluation at \(Z\) inverts every morphism of structures in sets whose map on the base \(X\) is bijective. They form a strictly full subcategory stable under finite projective limits, since a limit of isomorphisms is an isomorphism. It contains \(X\) and misses \(Y\), as one sees on the morphism from \(\emptyset\subset 1\) to \(1\subset 1\) over the identity.
\end{proof}

This also locates the hypothesis in (8.2.3) on scan~105 \cite[cote~161-2, scans~103, 105]{GrothCote161-2}. The statement mentions faithfulness. The reason given is generation, as assumed in~5.6 on scan~103. If one assumes only faithfulness, even with \(I\to R\) fully faithful, take for \(E\to E'\) the inclusion of the full category of singletons into \(\Set\). It preserves finite projective limits. The base of \(\emptyset\subset 1\) lifts, yet the structure cannot lift since its subobject is empty. The square with evaluation at \(X\) is therefore not 2-cartesian.

According to the account of the lecture of 2~July 1973, Grothendieck also rejects this property there. The name attached to the counterexample sounds like Isbell in the recording, but the attribution is marked as uncertain \cite[Section~1]{Hua2026ProblemThree}.

On scans~63 and~64 he asks how many steps are necessary. Let \(J\) be the full subcategory of \(R\) that consists of the base objects and of the sources and targets of the arrows that have been added. He finds it plausible that \(T_R(E)\to\uHom(J,E)\) is fully faithful (NB~2). If this is so, \(R\) is obtained from the envelope of \(J\) by axioms alone, perhaps in many steps.

\begin{correction}[161-2, scan~63]\label{corr:vi1-sources-and-targets}
  The functor \(T_R(E)\to\uHom(J,E)\) need not be full. One has to include in \(J\) also the objects that occur when the sources and the targets are constructed. For arbitrary \(\lambda\) without exactness conditions, and also in the small case of Theorem~\ref{thm:vi1-problem-three}, there are a small full subcategory \(A\) of \(R\) that contains \(I\) and a small set \(\delta\) of limit cones of \(R\) that lie in \(A\), such that \(R\) is the envelope of \((A,\delta)\). So \(R\) is obtained from the envelope of \(A\) by inverting a small set of arrows, in one step.
\end{correction}
\sourcecredit{For \(\rho=\emptyset\) see \cite[Theorem~2.1, pp.~3--6]{Joint2026LimitsColimits}. In the small case one can take a small full subcategory equivalent to \(R\) and containing \(I\).}

\begin{proof}[Proof of the negative statement]
  Let finite products and finite sums be prescribed. We consider the structures that consist of five objects \(a\), \(b\), \(c\), \(d\), \(e\) and a morphism \(x\to e\), where \(x=(a\amalg b)\times(c\amalg d)\). Then \(J\) consists of \(a\), \(b\), \(c\), \(d\), \(e\) and \(x\). Let \(F\) be the structure in \(\Set\) for which \(a\), \(b\), \(c\), \(d\), \(e\) are one-point sets. The set \(F(x)\) has four elements. We show that every permutation of \(F(x)\), together with the identity on the five base objects, is an automorphism of the restriction of \(F\) to \(J\). There is no arrow in \(R\) from a base object to \(x\), because there are structures in \(\Set\) for which this base object is a point and \(x\) is empty. Each element of \(F(x)\) is the only element of \(x\) for a substructure of \(F\) in which one of the sets \(a\), \(b\) and one of the sets \(c\), \(d\) are empty. So it is fixed by every endomorphism of \(x\) in \(R\). The other arrows of \(J\) go to base objects, and \(F\) has a point there. This proves the claim. But an endomorphism of \(F\) in \(T_R(\Set)\) is determined by its components at the base objects.
\end{proof}

In the margins of scans~63, 85 and~100 he notes that one should perhaps also admit axioms which say that two arrows are equal, besides those which say that an arrow is an isomorphism. If kernels of pairs of arrows, or cokernels, are prescribed, this is not necessary, since \(f=g\) means that \(\Ker(f,g)\to x\) is an isomorphism. In general it is.

\begin{proposition}\label{prop:vi1-equalities-needed}
  Let \(\lambda=\rho=\emptyset\). The structure of an object with two commuting endomorphisms cannot be obtained from base objects by adding arrows, inverting arrows and putting structures together, even transfinitely.
\end{proposition}

\begin{proof}
  Let \(G\) be the dihedral group with eight elements and \(Q\) the quotient of \(G\) by its center. We regard groups as categories with one object. We claim that for every category \(R\) that is obtained in this way, every functor \(u\colon R\to Q\) comes from a functor \(R\to G\). This is clear for a discrete category. Suppose that it holds for \(R_0\), and that \(R\) is obtained from \(R_0\) by adding arrows. A functor on \(R\) is a functor on \(R_0\) together with arbitrary images of the added arrows, so one lifts \(u|R_0\) to \(G\) and chooses elements of \(G\) over the images of the added arrows. If \(R\) is obtained from \(R_0\) by inverting arrows, every functor \(R_0\to G\) extends to \(R\), since all arrows of \(G\) are invertible. If structures \(R_j\) on the same base objects are put together, a functor on \(R\) is a family of functors on the \(R_j\) that agree on the base objects, and they can be lifted one by one. For a transfinite sequence one lifts step by step. But for the category with one object and the monoid \(\mathbb N^2\) of endomorphisms the claim is false. The group \(Q\) is commutative and is generated by two elements, and two elements of \(G\) over them do not commute, since \(G\) is generated by them and by its center.
\end{proof}

\subsection*{An intrinsic characterization}

On scan~64 he asks for a characterization of the algebraic theories by properties of the 2-functor \(T\) alone. He finds one necessary condition: \(T\) commutes with projective 2-limits. He thinks that it is not sufficient, and this is right. The following example also answers the question on scans~85 and~99, whether \(B_T\) is always a \(\mathcal U\)-category.

\begin{example}\label{ex:vi1-simple-groups}
  Let \(\lambda=\rho=\emptyset\). We apply the family of simple groups used by H.~Bass \cite[I, 8.12.9, pp.~134--135]{SGA4} to automorphism groups. Take one representative of every isomorphism class of small simple groups. They have unbounded small cardinalities. Indeed, on any infinite small set the even permutations of finite support form a simple group of that cardinality. A normal subgroup containing a nonidentity permutation meets each finite alternating group on at least five letters containing its support nontrivially. By simplicity it contains all these groups, whose union is the whole group.

  Let \(T(E)\) consist of objects \(X\) of \(E\) with an action of each representative \(G\), with no relations between the actions of different groups. Arrows intertwine all the actions. A nontrivial homomorphism \(G\to\operatorname{Aut}(X)\) is injective, so for a given \(X\) only a small set of the groups can act nontrivially, by smallness of the set of subgroups of \(\operatorname{Aut}(X)\). Morphism sets are small since the forgetful functor is faithful. This theory preserves small projective 2-limits. In the description by compatible families, an action on a family is exactly an action on every component for which the comparison isomorphisms intertwine the actions. The group laws and equivariance of arrows are tested componentwise.

  Each element of each group acts as an endomorphism of the forgetful construction \(T\to\tau\), since the arrows are equivariant and change of category transports the actions. All the identity elements give the same endomorphism. Choose one \emph{nonidentity} element of each group. To distinguish its operation from all the others, take the regular action of that group on itself in \(\Set\), with all other actions trivial. Thus the forgetful construction has more than a small set of endomorphisms. The category \(B_T\) is not a \(\mathcal U\)-category, so \(T\) cannot be represented in \(\Delta\).
\end{example}

What is missing is a condition of finiteness, or rather of smallness.

\begin{theorem}\label{thm:vi1-intrinsic-algebraic}
  Let \(\lambda\) and \(\rho\) be small and satisfy \textup{(B)}. A theory \(T\) over \(\Delta\) is algebraic, for some small set of base objects, if and only if it has the following properties.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(T\) preserves small projective 2-limits, including weighted ones, up to equivalence.
    \item For some small infinite regular cardinal \(\kappa\), \(T\) preserves the \(\kappa\)-filtered inductive 2-limits in \(\Delta\) computed on the underlying categories in the larger universe. The indexing category need not be small. The comparison for \(T\) is also made in that larger universe.
    \item \(T(E)\) is essentially small if \(E\) is small.
  \end{enumerate}
\end{theorem}
\sourcecredit{Grothendieck's question is on \cite[cote~161-2, scan~64, second problem]{GrothCote161-2}. The weakly initial family and the cone used below follow Bourke, Lack and Vok{\v r}{\'\i}nek \cite[Definition~2.10, Example~5.7 and Theorem~6.1, pp.~8, 21--22, 26--27 of the second arXiv version]{BourkeLackVokrinek2023}. Their conclusion there is uniqueness up to homotopy. For categories this means up to isomorphism. We also need uniqueness of the 2-cell and give the equifier argument. The cardinal bound including all prescribed cones is due in this treatment to Claude Opus 5.6 (Anthropic, effort max). The distinction in \textup{(ii)} and the test for it below are due here to Codex (OpenAI GPT-6.3 Astra, Ultra).}

\begin{proof}
  We use 2-limits with coherent isomorphisms in the cones. A small projective 2-limit in \(\Delta\) can be formed on the underlying categories. Indeed, its objects are compatible families, or, for a weight, pseudonatural transformations from the weight to the diagram. Form prescribed limits by evaluation at each vertex and each object of the weight there. The comparisons and their coherence follow by the universal properties, as in Proposition~\ref{prop:vi1-constructions-limits}(a). This gives small morphism sets, since the weight and index are small. By \textup{(B)} exactness of marked diagrams is likewise tested componentwise. The restrictions required by \(\rho\) are therefore faithful, fully faithful or equivalences as prescribed, by the lifting argument of the same proposition. A functor into the result preserves prescribed limits if and only if its components do. This proves the 2-limit property in \(\Delta\).

  An algebraic theory is represented by a small \(R\) by the construction preceding Theorem~\ref{thm:vi1-problem-three}. Thus (i) follows from the universal property and (iii) from smallness. For (ii) take \(\kappa\) larger than the numbers of arrows of \(R\) and of the categories occurring in \(\lambda\) and \(\rho\), the numbers of types, conditions and marked cones, and the number of chosen limiting cones for the prescribed diagrams in \(R\).

  In a filtered inductive 2-limit of categories, objects are represented at stages and arrows between two such objects are represented after transport to a common stage, with equality tested farther on. Indeed these data form a category by composing at common stages. A compatible family of functors out of the stages acts on such arrows by conjugating by its comparison isomorphisms, giving the required universal property also on transformations. For a \(\kappa\)-filtered index we may thus lift fewer than \(\kappa\) objects, arrows and equations simultaneously, up to the transport isomorphisms. This is the argument of Lemma~\ref{lem:vi1-small-functors} with common stages in place of ordinal bounds.

  A prescribed limit at a stage remains a limit in the resulting category. Lift a competing cone to a common stage to obtain the mediating arrow, and compare any two candidates at a later stage. Conversely, if a cone on a prescribed diagram becomes limiting, compare it with a chosen limit at the stage. Its comparison becomes invertible, so is invertible at some later stage by lifting an inverse and its two equations. The same proof works for inductive cones. A \(\lambda\)-functor from \(R\) to the result now lifts to one stage as an ordinary functor. For each of its chosen cones the preceding test gives a stage of preservation. The bound on their number gives a single stage for them all. Arrows between such functors and equalities lift by the same argument. This proves the comparison in~(ii).

  Conversely, suppose (i)--(iii) hold.

  Let \(\mathcal E\) be the following 2-category. Its objects are the pairs \((E,x)\) with \(E\) in \(\Delta\) and \(x\in T(E)\). A morphism \((E,x)\to(E',x')\) is a \(\lambda\)-functor \(f\colon E\to E'\) with an isomorphism \(T(f)(x)\cong x'\), and a 2-morphism is a morphism of functors that is compatible with these isomorphisms. We call an object \(L\) of \(\mathcal E\) 2-initial if for every object \(B\) the category of the morphisms \(L\to B\) is equivalent to a point.

  Small projective 2-limits lift from \(\Delta\) to \(\mathcal E\). In fact, for a diagram of pairs the second coordinates with their structural isomorphisms form an object of the corresponding limit of the categories \(T(E)\). By (i) choose its preimage up to isomorphism at the underlying limit. For any cone from another pair, the required isomorphism of second coordinates lifts uniquely by full faithfulness of the comparison in (i). Compatibility of 2-cells is tested by the same comparison. This gives the asserted universal property, also for cones indexed by a small weight.

  \emph{A \textup2-initial object \((R,x)\) represents \(T\).} We have to show that \(f\mapsto T(f)(x)\) is an equivalence \(\uHom_\lambda(R,E)\to T(E)\). It is essentially surjective by definition. Let \(m\colon T(f)(x)\to T(f')(x)\) be a morphism. By (i), \(T(\uHom(\{0<1\},E))\) is equivalent, by evaluation at the two ends and the intervening arrow, to the category of the arrows of \(T(E)\). So \(m\) comes from a \(\lambda\)-functor \(R\to\uHom(\{0<1\},E)\), which is a morphism \(f_0\to f_1\) of \(\lambda\)-functors \(R\to E\). Since \((R,x)\) is 2-initial, there are unique isomorphisms \(f_0\cong f\) and \(f_1\cong f'\) that are compatible with the given structures. This gives a morphism \(f\to f'\) that induces \(m\), and it is unique. Indeed two lifts of \(m\) define two arrows of pairs with target the same pair over the arrow category. The unique compatible isomorphism between them has identity components at both ends by 2-initiality applied over \(E\). Thus the two lifts are equal. The comparisons of \(T\) give pseudonaturality in \(E\).

  \emph{Every object of \(\mathcal E\) receives a morphism from one object \(W\).} Enlarge \(\kappa\) to dominate the sizes in \(\lambda,\rho\) as above. This is allowed since the new filteredness requirement is stronger. Put \(\mu=2^\kappa\), still small, so that \(\mu^{<\kappa}=\mu\). For \(E\) in \(\Delta\) take the subcategories \(D\) with at most \(\mu\) arrows which belong to \(\Delta\), whose inclusions preserve the prescribed limits and which contain the inverses of all their arrows invertible in \(E\). They need not be full.

  Every family of at most \(\mu\) arrows lies in such a \(D\). Fix choices of the prescribed limits in \(E\). Close under identities, composition and inverses as above, and for every prescribed diagram include the chosen cone and the mediating arrows for competing cones. For each condition of \(\rho\) requiring fullness, include lifts of arrows between the restrictions of exact diagrams. For essential surjectivity include extensions of exact diagrams with their comparison isomorphisms. At each step perform these operations on the data already present. At limit stages take unions. Each operation uses fewer than \(\kappa\) entries, so after \(\kappa\) steps the result is closed and the number of arrows never exceeds \(\mu\). Indeed, there are at most \(\mu^{<\kappa}\) choices of input at any step.

  Each chosen cone is universal in \(D\) by the mediating arrows and uniqueness in \(E\). Hence the inclusion preserves the prescribed limits, and it reflects the corresponding limit cones by comparison with the chosen ones and closure under inverses. Thus by \textup{(B)} the marked exact diagrams in \(D\) are precisely those exact in \(E\) whose data lie in \(D\). The lifts just included and faithfulness in \(E\) give the conditions of \(\rho\). Furthermore, for \(D\subset D'\) in this family the inclusion is a \(\lambda\)-functor, since \(D'\to E\) reflects the required cones.

  These subcategories form a \(\kappa\)-filtered system by applying the construction to unions of fewer than \(\kappa\) families. Their union \(E\) is the inductive 2-limit both on underlying categories and in \(\Delta\), since each prescribed diagram and a limiting cone occur together at some stage. By (ii) every \(x\in T(E)\) comes from some \(T(D)\) up to isomorphism. The categories of size at most \(\mu\) have a small set of representatives up to isomorphism, by relabelling arrows. For each representative in \(\Delta\) choose a small family of representatives of \(T(D)\) by (iii). Take for \(W\) the product of the resulting pairs \((D,y)\). Projection to a suitable factor followed by a map to \((E,x)\) gives the promised morphism. The underlying category of \(W\) can be taken small.

  \emph{There is a \textup2-initial object.} Let \(M\) be the category of the endomorphisms of \(W\). It is small, since the underlying category of \(W\) is small and (iii) gives small sets of choices for the structural isomorphisms. Take the projective 2-limit of the inclusion of the full 2-subcategory on \(W\). Its underlying category can again be taken small, since all its cone data and equations range over small categories. Thus we have the universal object \(L\) with a morphism \(p\colon L\to W\) and with isomorphisms \(\theta_e\colon ep\cong p\) for \(e\in M\) that are functorial in \(e\) and satisfy \(\theta_{\id}=\id\) and \(\theta_{ee'}=\theta_e\circ e\theta_{e'}\). For every \(v\colon W\to L\) the isomorphism \(\theta_{pv}\colon pvp\cong p\) satisfies
  \[
    \theta_{pv}\circ(\theta_ev)p=\theta_{epv}=\theta_e\circ e\theta_{pv}\qquad(e\in M),
  \]
  the first equality because \(\theta\) is functorial for the 2-morphism \(\theta_ev\colon epv\to pv\). So \(\theta_{pv}\) is compatible with the isomorphisms \(\theta_e\), and by the universal property of \(L\) it comes from an isomorphism \(vp\cong\id_L\). Now let \(B\) be an object of \(\mathcal E\). There is a morphism \(L\to W\to B\). Let \(f\) and \(g\) be morphisms \(L\to B\), and let \(k\colon K\to L\) be universal with an isomorphism \(fk\cong gk\). There is a morphism \(w\colon W\to K\), and \(kwp\cong\id_L\) by what we have shown for \(v=kw\). Hence \(f\cong fkwp\cong gkwp\cong g\).

  Finally, given two 2-morphisms \(a,b\colon f\to g\), take their equifier \(k\colon K\to L\), universal with \(ak=bk\). Then \(a(kwp)=b(kwp)\) for \(w\colon W\to K\). Transport along \(kwp\simeq\id_L\) gives \(a=b\). This proves 2-initiality in the required sense. Its small underlying category represents \(T\), so Theorem~\ref{thm:vi1-problem-three} applies with all its objects as bases.
\end{proof}

\emph{Why specify the universe in \textup{(ii)}?}
Take \(\lambda=\rho=\emptyset\) and a set \(X\) larger than every small cardinal. For each small subset \(A\subset X\) take the group of even permutations of \(A\) of finite support, viewed as a one-object category. The inclusions give a system filtered for every small regular cardinal, since any small family has its union as an upper bound. In the larger universe the inductive 2-limit is the one-object category of the group of even permutations of \(X\) of finite support. This group is simple by the proof of Example~\ref{ex:vi1-simple-groups} and cannot embed in a small group. Hence every functor from its category to a \(\mathcal U\)-category sends all permutations to identities. For these targets even the transformations are just arbitrary arrows between the chosen objects. Thus \emph{within} the \(\mathcal U\)-categories the inductive 2-limit is the final category.

Let \(R\) be the one-object category of the group of order two. After applying \(T_R\), at every stage send a homomorphism to its status as trivial or nontrivial, in the discrete two-object category. This is functorial since transformations are conjugacies. The assignments are compatible with inclusion and take both values as soon as four letters are available, by a product of two disjoint transpositions. They cannot factor up to isomorphism through the final category. Thus even a theory represented by a small \(R\) need not preserve an inductive 2-limit that exists only in this relative sense.

\subsection*{The dictionary}

On scan~91 he draws up a dictionary for an arbitrary \(\lambda\). Two of its lines have to be read with care.

\begin{proposition}\label{prop:vi1-dictionary}
  Let \(\lambda\) and \(\rho\) be small, and let \(R\to R'\) be a \(\lambda\)-functor between small categories in \(\Delta\), with the corresponding morphism \(T_{R'}\to T_R\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(R'\) is generated by the image of \(R\), then \(T_{R'}(E)\to T_R(E)\) is faithful for every \(E\) in \(\Delta\). The converse is false in general.
    \item If \(R'\) is obtained from \(R\) by making arrows invertible, or equal, then \(T_{R'}(E)\to T_R(E)\) is fully faithful for every \(E\) in \(\Delta\). The converse is false in general, even for finite projective limits.
    \item Small projective 2-limits of theories correspond to inductive 2-limits in \(\Delta\) of the categories that represent them.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~91]{GrothCote161-2}, where \textup{(a)} and \textup{(b)} are stated as equivalences, the first marked for clarification. The first example for \textup{(b)} is that of Makkai and Pitts \cite[Example~2.5]{MakkaiPitts1987}, after Volger \cite{Volger1979}. We use the one of H\'ebert, Ad\'amek and Rosick\'y \cite[II.8, III.6]{HebertAdamekRosicky2001}.}

\begin{proof}
  (a) Apply the argument preceding Counterexample~\ref{ce:vi1-faithful-not-generating} with the objects in the image of \(R\to R'\) as generators, in the sense of ``generated'' in Proposition~\ref{prop:vi1-constructions-limits}(d). That counterexample also disproves the converse, by taking the source to be the free finite-limit category on the one object \(X\). Its image consists up to isomorphism of finite-limit constructions on \(X\), so lies in the same proper subcategory. The first part of (b) and (c) are clear from the definitions.

  For the converse in (b) let \(R\) represent the theory of a set with a map \(a\) to itself and an element \(\alpha\), for finite projective limits. Let \(S'\) be the category of those \((A,a,\alpha)\) for which there are \(\alpha=y_0,y_1,y_2,\dots\) with \(a(y_{n+1})=y_n\) and for which \(a^k(z)=\alpha\) with \(k>0\) implies \(a(z)=y_n\) for some \(n\). It is stable under projective limits and filtered inductive limits in the category \(S\) of all \((A,a,\alpha)\). So it is the category of the structures in \(\Set\) of a theory \(T_{R'}\), and \(S'\subset S\) comes from a left exact functor \(R\to R'\) \cite[Theorem~1.2, Corollary~2.4]{MakkaiPitts1987}, \cite[III.5]{HebertAdamekRosicky2001}. The functors \(T_{R'}(E)\to T_R(E)\) are then fully faithful for all \(E\), by Proposition~\ref{prop:vi1-structures-in-sets} below. But the authors show that \(S'\) is not defined in \(S\) by the condition that maps \(\Hom(u,-)\), for a set of morphisms \(u\) between objects of finite presentation, are bijective. So \(R'\) is not obtained from \(R\) by inverting arrows. (If \(\lambda\) consists of the countable projective limits, this cannot happen; see Proposition~\ref{prop:vi1-uncountable-limits}.)
\end{proof}

For passage to opposites on scans~103--104 one has \(T_R(E^\op)^\op\simeq T_{R^\op}(E)\). Exchange the two families of types, replacing \(\theta\colon I\to S\) by \(\theta^\op\colon I^\op\to S^\op\), and dualize the marked cones if present. In the variable \(E\) the two opposites reverse the direction of a 2-cell twice. For (7.3), (7.4) and (7.6) keep track also of the arrows \emph{between} morphisms. A transformation \(f\to g\) gives \(g^\op\to f^\op\), and a modification \(u\to v\) likewise gives \(v^\op\to u^\op\). Thus the comparison is a 2-equivalence with 2-cells reversed on one side. The same applies over \(I\) since the base comparisons are invertible.

\section{Structures defined by projective limits}\label{sec:vi1-projective-structures}

From now on \(\lambda\) consists of types of projective limits, and \(\rho=\emptyset\). Then the category of sets is a \(\lambda\)-category, and for every \(\lambda\)-category \(E\) the functor \(E\to\widehat E\) is a fully faithful \(\lambda\)-functor. Grothendieck uses this to show that a kind of structure is known if one knows the structures of this kind in sets. A large part of what follows is also in the book of Gabriel and Ulmer \cite{GabrielUlmer1971}, which he does not mention.

\subsection*{Structures in sets}

\begin{proposition}\label{prop:vi1-structures-in-sets}
  Let \(\lambda\) be small, let \(R\) be a small \(\lambda\)-category, \(T=T_R\), and let \(S=T(\Set)\) be the category of the \(\lambda\)-functors \(R\to\Set\). For \(r\in R\) let \(h_r=\Hom(r,-)\), and let \(\Sigma\) be the strictly full subcategory of \(S\) formed by the objects isomorphic to some \(h_r\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(R^\op\to S\), \(r\mapsto h_r\), is fully faithful, and \(\Hom(h_r,M)=M(r)\) for \(M\in S\). It transforms the projective limits prescribed by \(\lambda\) into inductive limits. The subcategory \(\Sigma\) is dense in \(S\).
    \item For every \(\lambda\)-category \(E\) the category \(T(E)\) is equivalent to the full subcategory of \(\uHom(E^\op,S)\) formed by the functors \(\varphi\) such that \(e\mapsto\Hom(\sigma,\varphi(e))\) is representable for every \(\sigma\in\Sigma\). If \(R\) is generated by a set \(I\) of objects, it is enough to require this for \(\sigma=h_i\) with \(i\in I\).
    \item Let \(\sigma\) be an object of \(S\) such that \(e\mapsto\Hom(\sigma,\varphi(e))\) is representable for every \(\lambda\)-category \(E\) and every \(\varphi\in T(E)\subset\uHom(E^\op,S)\). Then \(\sigma\) belongs to \(\Sigma\).
    \item Let \(R\to R'\) be a \(\lambda\)-functor to another small \(\lambda\)-category, and let \(T'\to T\) be the corresponding morphism of theories. The functors \(T'(E)\to T(E)\) are faithful, or fully faithful, for all \(\lambda\)-categories \(E\) if and only if \(T'(\Set)\to T(\Set)\) is.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~68--69, 104--107]{GrothCote161-2} and \cite[cote~161-3, scans~44, 46]{GrothCote161-3}. Part~\textup{(c)} is stated there without proof.}

In (b), suppose that the base objects \(i\in I\) generate \(R\). To give a structure on objects \(X_i\) of \(E\) is then equivalent to giving a structure in sets on the family \((\Hom(Z,X_i))_{i\in I}\) for each \(Z\), functorially in \(Z\) by precomposition. Here one keeps the specified identifications on the bases, as in the square (8.2.10) on scan~106. By (a) the category \(R\) can be recovered from \(S\) and its subcategory \(\Sigma\), as \(\Sigma^\op\), and (c) describes \(\Sigma\) in terms of the theory \(T\). For (c) we need a lemma.

\begin{lemma}\label{lem:vi1-not-representable}
  Let \(S\) be a category such that \(S^\op\) is a \(\lambda\)-category. Let \(D\) be a strictly full subcategory of \(S\) that is stable under the inductive limits dual to those in \(\lambda\), and let \(\sigma\) be an object of \(S\) that is not in \(D\). There are a \(\lambda\)-category \(E\) that contains \(D^\op\) as a full subcategory stable under the prescribed limits, and a functor \(\varphi\colon E^\op\to S\) that is the inclusion on \(D\), such that \(\Hom_E(e,d)=\Hom_S(d,\varphi(e))\) for \(d\in D\) and \(e\in E\), and such that the functor \(e\mapsto\Hom_S(\sigma,\varphi(e))\) is not representable.
\end{lemma}

\begin{proof}
  If the functor \(\Hom(\sigma,-)\) on \(D\) is not of the form \(\Hom(d_0,-)\) with \(d_0\in D\), we take \(E=D^\op\). Otherwise there is a morphism from \(\sigma\) to an object \(d_0\) of \(D\). Let \(S_1\) be the category of the triples \((A,Z,m)\), where \(A\) is an object of \(S\), \(Z\) is a set and \(m\) is a map \(Z\to\Hom(\sigma,A)\). It has inductive limits of the same types as \(S\), and they are formed in \(S\) and in \(\Set\). We identify an object \(A\) of \(S\) with \((A,\emptyset,\emptyset)\). Let \(s=(\sigma,\{1\},m)\) with \(m(1)=\id_\sigma\). Let \(E^\op\) be the smallest strictly full subcategory of \(S_1\) that contains \(D\) and \(s\) and is stable under the inductive limits dual to those in \(\lambda\). For \(e=(A,Z,m)\) we put \(\varphi(e)=A\). Then \(\Hom_S(d,\varphi(e))\) is the set of morphisms \(d\to e\) in \(S_1\).

  Suppose that \(e\mapsto\Hom_S(\sigma,\varphi(e))\) is representable. Then there are an object \(e_1=(A_1,Z_1,m_1)\) of \(E\) and a morphism \(u\colon\sigma\to A_1\) such that for every \(e=(A,Z,m)\) in \(E\) each morphism \(\sigma\to A\) can be written in exactly one way as \(vu\), where \(v\colon e_1\to e\) is a morphism of \(S_1\). As there is a morphism \(\sigma\to d_0\), there is a morphism \(e_1\to d_0\), and so \(Z_1=\emptyset\). Now the objects \((A,Z,m)\) of \(E^\op\) for which \(Z\ne\emptyset\) or \(A\in D\) form a subcategory that contains \(D\) and \(s\). It is stable under the inductive limits in question: if the limit has \(Z=\emptyset\), then the same holds for all objects of the diagram, and they are in \(D\). So it contains all objects of \(E^\op\), and \(A_1\in D\). The identity of \(\sigma\) can be written as \(vu\) with \(v\colon e_1\to s\). Then \((uv)u=u\), and \(uv=\id\). So \(\sigma\cong A_1\) is in \(D\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vi1-structures-in-sets}]
  (a) The functors \(h_r\) commute with projective limits, so they are in \(S\). The next two statements are the lemma of Yoneda. If \(r\) is the limit of a diagram \((r_j)\) prescribed by \(\lambda\), then \(\Hom(h_r,M)=M(r)=\lim M(r_j)=\lim\Hom(h_{r_j},M)\) for \(M\in S\). Every \(M\in S\) is the canonical inductive limit of the \(h_r\) mapped to it in \(\uHom(R,\Set)\), by the formula for a presheaf as a colimit of representables on \(R^\op\). Since \(S\) is full and contains both the diagram and \(M\), the same universal property holds in \(S\). Passing from \(R^\op\) to the equivalent \(\Sigma\) gives density.

  (b) As Grothendieck anticipates in the margin beside (8.2.5) on scan~105, there is a size issue. For \(E\) large we cannot assume that \(\widehat E\) has small morphism sets. Work in a larger universe, still requiring presheaves to take values in small sets. Transposition of the two arguments, as in the margin of scan~106, gives
  \[
    \uHom_\lambda(R,\widehat E)\simeq\uHom(E^\op,S),
    \qquad A(r)(e)=\varphi(e)(r)=\Hom(h_r,\varphi(e)).
  \]
  Indeed, preservation of the specified projective limits by \(A\) is tested at each \(e\), where it says that \(\varphi(e)\) belongs to \(S\). Yoneda \(E\to\widehat E\) is fully faithful and preserves and reflects the specified limits. Consequently a functor \(A\) on the left comes from \(T(E)\) up to isomorphism precisely when each \(A(r)\) is representable. Choose representatives and lift arrows and transformations uniquely by full faithfulness. Since the strictly full subcategory of \(R\) where \(A(r)\) is representable is stable under these limits, it suffices to test generators. This is the representability test for \(h_r\) in the display, hence also for objects isomorphic to \(h_r\).

  (c) The category \(S\) has small inductive limits \cite[Theorem~6.11]{Kelly1982}. Suppose that \(\sigma\) is not in \(\Sigma\), and apply the lemma with \(D=\Sigma\). By (b) the functor \(\varphi\) belongs to \(T(E)\), since \(\Hom_S(d,\varphi(e))=\Hom_E(e,d)\) for \(d\in\Sigma\). This contradicts the hypothesis on \(\sigma\).

  (d) By (b) the functor \(T'(E)\to T(E)\) is induced by \(\uHom(E^\op,T'(\Set))\to\uHom(E^\op,T(\Set))\). This gives one direction, and for the other one takes \(E=\Set\).
\end{proof}

In cote~161-3 he starts from an arbitrary theory \(T\) with base objects and asks when it is of the form \(T_R\). He supposes that the theory satisfies what we have just found: \(T(E)\) consists of the functors \(\varphi\colon E^\op\to S\) for which certain functors \(\beta_i\circ\varphi\) are representable. He finds two necessary conditions and asks for conditions ensuring an equivalence of categories. In the margin he asks how \(T(f)\), for a \(\lambda\)-functor \(f\), is determined by \(S\) and the \(\beta_i\). (If \(E\) is not small, \(\widehat E\) need not be a \(\mathcal U\)-category. As he notes, one then has to consider \(T\) also for such categories.)

\begin{proposition}\label{prop:vi1-reconstruction}
  Let \(\lambda\) be small, and let \(T\) be a theory over \((\mathrm{Cat}_\lambda)\) with a small set \(I\) of base objects. Let \(S=T(\Set)\), and let \(\beta_i\colon S\to\Set\) be the functors given by the base objects. Suppose:
  \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item for every fully faithful \(\lambda\)-functor \(E\to E'\) the functor \(T(E)\to T(E')\) is fully faithful, and an object of \(T(E')\) comes from \(T(E)\) if and only if its base objects come from \(E\);
    \item for every \(E\) the canonical functor \(T(\widehat E)\to\uHom(E^\op,S)\) is an equivalence.
  \end{enumerate}
  Let \(\Sigma\) be the full subcategory of \(S\) formed by the objects \(\sigma\) such that \(e\mapsto\Hom(\sigma,\varphi(e))\) is representable for all \(E\) and all \(\varphi\in T(E)\). Then \(T\) is represented by a small \(\lambda\)-category if and only if the following conditions hold:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item the functors \(\beta_i\) are representable;
    \item \(\Sigma\) is essentially small, and \(X\mapsto\Hom(-,X)\) is an equivalence from \(S\) to the category of the functors \(\Sigma^\op\to\Set\) that commute with the projective limits prescribed by \(\lambda\), as far as they exist in \(\Sigma^\op\).
  \end{enumerate}
  In this case \(\Sigma^\op\) represents \(T\). For a \(\lambda\)-functor \(f\colon E\to E'\) and \(\varphi\in T(E)\) one has
  \[
    T(f)(\varphi)(e')=\colim_{e'\to f(e)}\varphi(e),
  \]
  an inductive limit in \(S\) over the pairs that consist of an object \(e\) of \(E\) and a morphism \(e'\to f(e)\). The functors \(\beta_i\) commute with this limit.
\end{proposition}
\sourcecredit{The question is on \cite[cote~161-3, scan~46]{GrothCote161-3}. He considers all functors \(\psi\colon S\to\Set\) for which the \(\psi\circ\varphi\) are representable. His two necessary conditions are that these \(\psi\) are themselves representable, and that \(\Sigma\) is dense in \(S\). The first one is satisfied if \(T=T_R\): by Proposition~\textup{\ref{prop:vi1-structures-in-sets}(b)} the identity of \(S\) is an object of \(T(S^\op)\), and so \(\psi=\psi\circ\id_S\) is representable.}

\begin{proof}
  If \(T=T_R\) with \(R\) small, then \(R^\op\) is equivalent to \(\Sigma\) by Proposition~\ref{prop:vi1-structures-in-sets}, and (a) and (b) hold. Conversely, suppose (a) and (b). By (b) the category \(S\) has small inductive limits \cite[Theorem~6.11]{Kelly1982}. Let \(\sigma\in S\) be the inductive limit of a diagram \((\sigma_j)\) in \(\Sigma\) of a type dual to a type in \(\lambda\). For \(\varphi\in T(E)\) the functors \(\Hom(\sigma_j,\varphi(-))\) are represented by objects \(x_j\) of \(E\), and \(\Hom(\sigma,\varphi(-))\) is represented by \(\lim x_j\). So \(\sigma\in\Sigma\). Hence \(R=\Sigma^\op\) is a \(\lambda\)-category, and \(T_R(\Set)=S\) by~(b). By (1) and (2), \(T(E)\) consists of the functors \(\varphi\colon E^\op\to S\) for which all \(\beta_i\circ\varphi\) are representable. Let \(\beta_i=\Hom(\sigma_i,-)\). Then \(\sigma_i\in\Sigma\). By Proposition~\ref{prop:vi1-structures-in-sets}(b) and the definition of \(\Sigma\) the subcategories \(T_R(E)\) and \(T(E)\) of \(\uHom(E^\op,S)\) are equal.

  We show that \(R\) is generated by the \(\sigma_i\). Let \(D^\op\) be the strictly full subcategory of \(R\) that they generate. If an object \(\sigma\) of \(\Sigma\) is not in \(D\), the lemma gives a functor \(\varphi\colon E^\op\to S\) for which \(\Hom(\sigma_i,\varphi(-))\) is representable for all \(i\), and \(\Hom(\sigma,\varphi(-))\) is not. So \(\varphi\) belongs to \(T(E)\) and not to \(T_R(E)\), a contradiction.

  It remains to compare \(T(f)\) and \(T_R(f)\) for a \(\lambda\)-functor \(f\colon E\to E'\). Let \(\varphi\in T(E)\), and let \(x_\sigma\in E\) represent \(\Hom(\sigma,\varphi(-))\). The object \(\varphi(e)\) of \(S\) is the image of the given structure under \(T(\Hom(e,-))\), and \(T(f)(\varphi)(e')\) is its image under \(T(\Hom(e',f(-)))\). So the maps \(\Hom(e,-)\to\Hom(f(e),f(-))\) define morphisms \(\varphi(e)\to T(f)(\varphi)(f(e))\). For \(e=x_\sigma\) one obtains a morphism \(\sigma\to\varphi(x_\sigma)\to T(f)(\varphi)(f(x_\sigma))\), that is a morphism from \(f(x_\sigma)\) to the object that represents \(\Hom(\sigma,T(f)(\varphi)(-))\). Both sides are \(\lambda\)-functors in \(\sigma\in R\), and for \(\sigma=\sigma_i\) the morphism is an isomorphism, since \(T(f)\) is compatible with the base objects. As \(R\) is generated by the \(\sigma_i\), it is always an isomorphism. Hence \(T(f)=T_R(f)\). The same is true for a morphism \(f\to f'\), because the functor \(T_R(E')\to E'^I\) is faithful. This gives
  \[
    \Hom(\sigma,T(f)(\varphi)(e'))=\Hom(e',f(x_\sigma))=\colim_{e'\to f(e)}\Hom(e,x_\sigma)=\colim_{e'\to f(e)}\Hom(\sigma,\varphi(e)).
  \]
  As a functor of \(\sigma\) this belongs to \(S\), so it is the inductive limit of the \(\varphi(e)\) in \(S\).
\end{proof}

\subsection*{Envelopes}

\begin{proposition}\label{prop:vi1-projective-envelope}
  Let \(\lambda\) be a small set of types of projective limits.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(R\) be a small \(\lambda\)-category and \(S=T_R(\Set)\). The category \(S^\op\) has small projective limits, and \(R\to S^\op\), \(r\mapsto h_r\), is the universal \(\lambda\)-functor to a category with small projective limits.
    \item Let \(\lambda'\supset\lambda\) be a set of types of projective limits. The envelope of \(R\) in \((\mathrm{Cat}_{\lambda'})\), marked by the limits that \(\lambda\) prescribes, is the smallest strictly full subcategory of \(S^\op\) that contains \(R\) and is stable under the projective limits prescribed by \(\lambda'\). In particular, the envelope of a small category \(I\) in \((\mathrm{Cat}_{\lambda'})\) is the smallest such subcategory of \(\uHom(I,\Set)^\op\) that contains \(I\).
    \item If \(\lambda\) consists of all finite projective limits and \(\lambda'\) of all small ones, the envelope of \(R\) is \(\Pro(R)\).
    \item Let \(M\) be a set of arrows of \(R\). The universal \(\lambda\)-functor from \(R\) to a \(\lambda\)-category that makes the arrows of \(M\) invertible is \(R\to R_M\), where \(S_M\) is the category of those \(X\in S\) for which \(X(m)\) is invertible for all \(m\in M\), and \(R_M\) is the smallest strictly full subcategory of \(S_M^\op\) that contains the image of \(R\) and is stable under the prescribed limits. More precisely, if \(q\colon S\to S_M\) denotes the reflector, the image of \(r\) is \(q h_r\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~71, 75--76]{GrothCote161-2}. See also Kelly \cite[Theorem~5.35, Theorem~6.11, Corollary~6.22, Theorem~6.23]{Kelly1982} and, for finite limits, Gabriel and Ulmer \cite{GabrielUlmer1971}.}

\begin{proof}
  (a) The category \(S\) is reflective in \(\uHom(R,\Set)\) by Kelly's Theorem~6.11. We mark one limiting cone for each prescribed diagram in \(R\). Thus \(S\) has small inductive limits, and the nerve defined by the \(h_r\) is just the full inclusion, by evaluation. We apply Theorem~\ref{thm:vi1-dense-extension} to the dense functor \(R^\op\to S\). Let \(E\) have small projective limits. A functor \(u\colon R\to E\) extends to a functor \(S^\op\to E\) that commutes with small projective limits if and only if for every \(e\in E\) the functor \(r\mapsto\Hom(e,u(r))\) belongs to \(S\). This means that \(u\) is a \(\lambda\)-functor. By Proposition~\ref{prop:vi1-dense-kan}(d) the extension is unique up to a unique isomorphism, and morphisms extend.

  (b) Write \(\overline R\) for the indicated subcategory. Let \(u\colon R\to E\) be a \(\lambda\)-functor and \(E\) a \(\lambda'\)-category. For \(e\in E\) put \(H_e=\Hom_E(e,u(-))\in S\). Extend the composite of \(u\) with Yoneda by the formula
  \[
       \overline u(X)(e)=\Hom_S(X,H_e),\qquad X\in S^\op .
  \]
  We can take presheaves on \(E\) in a larger universe. This functor preserves small projective limits and gives the representable presheaf of \(u(r)\) at \(h_r\). Since Yoneda preserves the prescribed limits, the objects at which the value is representable form a strictly full subcategory stable under the limits of types in \(\lambda'\). It contains \(\overline R\), giving the desired extension into \(E\).

  To see uniqueness, let \(v\colon\overline R\to E\) preserve these limits, with restriction \(u\). Write \(y\) for Yoneda on \(E\). The arrows from \(X\) to the generators in \(\overline R\) give a comparison
  \[
     yv(X)\longrightarrow\lim_{(X\to h_r)} yu(r)
           \ \cong\ \overline u(X).
  \]
  Indeed, read in \(S\), the arrows in question exhibit \(X\) as the inductive limit of the \(h_r\) over its elements. Applying \(\Hom_S(-,H_e)\) gives the displayed identification at \(e\). At \(h_s\) the comparison is evaluation at the identity of \(s\). Both sides preserve the prescribed limits, so the comparison is invertible throughout \(\overline R\). It is natural also in \(v\). Every transformation on the generators extends by the formula for \(\overline u\), and the comparison shows that the extension is unique.

  (c) will be proved in Proposition~\ref{prop:vi1-models-generators}, since \(S=\Ind(R^\op)\) in this case.

  (d) For each \(m\colon r\to s\) mark also the cone with vertex \(r\) and sole leg \(m\) over the one-object diagram with value \(s\). The condition on this cone is precisely that \(m\) become invertible. Kelly's Theorem~6.11 gives reflectivity again. For \(H\in S_M\) we have
  \[
     \Hom_{S_M}(q h_r,H)\cong H(r).
  \]
  Thus \(r\mapsto q h_r\) in \(S_M^\op\) inverts \(M\) and preserves the prescribed limits. The \(h_r\) themselves need not belong to \(S_M\). For \(X\in S_M\), applying \(q\) to its presentation by elements gives the presentation by the \(q h_r\), since the displayed bijection identifies the indexing arrows. Now \(u\) inverts \(M\) precisely when all \(H_e\) belong to \(S_M\). Apply (b) with these objects, the reflected generators and \(\lambda'=\lambda\). The formula and the comparison still apply even if the functor on the generators is no longer fully faithful.
\end{proof}

For a small category \(I\) with no marked cones, scan~75 singles out two cases in which one step suffices in~(b). Finite products flatten to finite products. For finite projective limits pass to the opposite category. The functors in the envelope are the coequalizers of pairs of arrows between finite sums of covariant representables. Indeed, maps out of a representable lift through pointwise surjections. Thus for two parallel arrows between functors so presented we can lift their values on the finitely many generators of the source to the generators of the target. Impose equality of those pairs of lifts in addition to the relations of the target. This presents the coequalizer, and finite sums are obtained by taking sums of presentations. Finally, each arrow out of a representable into a sum lands in one summand. Hence a presentation is itself a single finite colimit of representables, with one object for each relation and two arrows from it to the indicated generators.

\emph{Which arrows must one invert?} On scans~76--77 the question is whether an ordinary category of fractions gives \(R_M\) in~(d). Even for finite products one must allow more denominators. For example, consider the four-element ordered set \(0<a,b<1\) with \(a,b\) incomparable. Inverting \(a\to1\) while preserving products inverts \(0\to b\), by taking the product with \(b\). Ordinary inversion alone does not. The monotone map to \([1]\) sending just \(0\) to \(0\) witnesses this. \sourcecredit{The four-object test is given here by Codex.}

For finite projective limits take the least class containing \(M\) and the isomorphisms and closed under base change and two out of three. Every left exact functor inverting \(M\) inverts this class. It admits a calculus of right fractions. Pullbacks give the common squares, and if \(sf=sg\) with \(s\) in the class, the equalizer of \(f,g\) is a pullback of the diagonal of \(s\). This diagonal is in the class since it is a section of a pullback of \(s\). By the dual of \cite[I, 3.1--3.2 and 3.4--3.5, pp.~16--18]{GabrielZisman1967}, the ordinary localization has finite limits and the projection preserves them. The factor of any left exact functor inverting \(M\) is still left exact. Indeed products come from \(R\), and a pair of fractions can be written with a common denominator at the source, so its equalizer comes from one in \(R\) up to isomorphism.

For finite products adjoin to \(M\) the arrows \(\id_x\times m\) for all objects \(x\) and all \(m\in M\). By symmetry and associativity, taking a product in either variable sends the enlarged class to isomorphisms after localization. Thus the product descends in both variables. The diagonal, the product and the unit and counit of their adjunction descend together, as naturality for an invertible arrow implies naturality for its inverse. The same holds for the adjunction giving the final object. The factor of a product-preserving functor inverting \(M\) therefore preserves finite products.

\emph{Countable products.} Let \(I\) have objects \(0,1,\dots\) and, besides identities, just the arrows from each odd \(k\) to \(k-1\) and \(k+1\). Take its envelope \(R\) for countable products and let \(M\) consist of those arrows. Write an object of \(R\) as a family \((x_s)_{s\in S}\). A map to \((y_t)_{t\in T}\) consists of a function \(u\colon T\to S\) and arrows
\[
  x_{u(t)}\longrightarrow y_t\quad(t\in T).
\]
Indeed, in the opposite category we have countable sums of representables, and Yoneda gives precisely this description.

Such a map becomes invertible in \(R_M\) exactly when \(u\) is bijective. Sufficiency follows by taking products and reindexing. For necessity extend the constant diagram on the two-element set to a functor preserving countable products. It inverts \(M\) and sends the map to \(2^S\to2^T\), precomposition with \(u\), which is bijective only if \(u\) is.

Even inverting all these maps in the ordinary sense cannot give \(R_M\). Start from the one-term family \((0)\). A forward arrow can repeat or omit entries, but increases each selected number by at most one. A backward denominator has bijective index map and also changes each number by at most one. Thus after \(n\) steps every entry is at most \(n\). There is no arrow to the family \((0,1,2,\ldots)\) in this ordinary localization. In \(R_M\) there is one, since the isomorphisms from \(0\) to the successive objects of \(I\) assemble into a map to their product.

He applies this to the construction of theories. Suppose that a theory is given by arrows between constructed objects and by axioms. Can one do with arrows between the base objects?

\begin{correction}[161-2, scan~77]\label{corr:vi1-three-steps}
  Let \(I'\) be the full subcategory of \(R\) whose objects are the base objects. He says that \(T_R\to T_{\widetilde{I'}}\) is fully faithful, where \(\widetilde{I'}\) is the envelope of \(I'\), and he concludes that \(R\) is a category of fractions of \(\widetilde{I'}\). So every theory would be obtained in three steps: base objects, arrows between them, and axioms. He says this for finite projective limits, and also for products. In both cases it is not true. Let \(T_R\) be the theory of groups, with its one base object \(G\). The endomorphisms of \(G\) in \(R\) are the maps \(x\mapsto x^n\). Every permutation of the seven elements of order \(2\) in \((\mathbb Z/2)^3\) commutes with these maps, but not every one is a homomorphism of groups. The same example shows that the first construction on scan~88, in which arrows are only made invertible, does not always lead to \(R\). The statement becomes true if \(I'\) is replaced by the subcategory \(A\) of Correction~\ref{corr:vi1-sources-and-targets}. According to the account of the lecture of 10~July 1973 he withdrew the claim that no transfinite construction is needed \cite[Section~1]{Hua2026ProblemThree}.

  The underlying-set functor on groups is represented by the free group on one generator, so its natural unary operations are precisely the powers. A transposition of two basis vectors of \((\mathbb Z/2)^3\) fixing every other vector commutes with the powers, but fails to preserve the sum of one of those vectors with the third basis vector. The resulting transformation on \(I'\) extends to the free envelope. It remains natural on inverting arrows, since every naturality square for an isomorphism gives the square for its inverse. In the construction of scan~88 this argument applies at every successor stage, and the compatible transformations pass to the inductive 2-limit at each limit stage. The transformation can therefore never become the restriction of a group homomorphism.
\end{correction}

One reason for the error is that density is not transitive. He notes this in the margin of scan~71, he says it in the same lecture, and at the end of the argument on scan~77 he puts a question mark behind a conclusion of this kind. A simple example is the ordered set \(\Sigma=\mathbb N\cup\{\infty\}\). It has finite suprema, and \(\mathbb N\) is dense in it, since \(\infty\) is the supremum of \(\mathbb N\). The category \(\Sigma\) is dense in \(\Ind(\Sigma)\). But \(\mathbb N\) is not dense in \(\Ind(\Sigma)\), where the supremum of \(\mathbb N\) is a new element, smaller than \(\infty\).

\subsection*{All small projective limits}

Now let \(\lambda\) consist of all small projective limits. Then the category \(R\) is not small in general, and he describes the size of \(R\) by a small subcategory \(I'\) such that every object \(X\) of \(R\) is the projective limit of the objects of \(I'\) that receive a morphism from \(X\). He says that \(I'\) is \emph{strictly cogenerating}. It means that \(I'^\op\) is dense in \(R^\op\).

\begin{theorem}[Grothendieck]\label{thm:vi1-complete-theories}
  Let \(R\) be a category with small projective limits and \(S=R^\op\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(I'\) be a small full subcategory of \(R\). The following are equivalent: \(I'\) is strictly cogenerating in \(R\); \(R\) is a category of fractions of \(\uHom(I',\Set)^\op\), by the functor that extends \(I'\to R\); the functors \(T_R(E)\to\uHom(I',E)\) are fully faithful for all \(E\).
    \item Suppose that \(R\) has such a subcategory. Every functor \(R\to\Set\) that commutes with small projective limits is representable, so \(T_R(\Set)=S\). More generally, a functor from \(R\) to a category with small projective limits commutes with these limits if and only if it has a left adjoint.
    \item So \(T\mapsto T(\Set)\) is an equivalence from the 2-category of the theories represented by such categories to the 2-category of the categories \(S\) that have small inductive limits and a small dense subcategory, with the functors that have a left adjoint as morphisms.
    \item \(T_R\) is algebraic if and only if \(S\) is locally presentable in the sense of Gabriel and Ulmer.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~71--74]{GrothCote161-2} for \textup{(a)}, \textup{(b)}, \textup{(c)}. For \textup{(b)} see also Kelly \cite[Theorem~5.33]{Kelly1982}. For \textup{(d)} see \cite[Proposition~7.4]{Hua2026ProblemThree} and Gabriel and Ulmer \cite[7.9]{GabrielUlmer1971}.}

\begin{proof}
  (a) is Proposition~\ref{prop:vi1-dense-kan} for the inclusion \(I'^\op\to S\).

  (b) Let \(D=I'^\op\subset S\), let \(N\colon S\to\widehat D\) be the fully faithful functor defined by \(D\), and \(L\) its left adjoint. Let \(F\) be a functor \(S^\op\to\Set\) that transforms small inductive limits of \(S\) into projective limits, and let \(G\in\widehat D\) be its restriction to \(D\). Since every presheaf is an inductive limit of objects of \(D\), \(F(L(P))=\Hom(P,G)\) for \(P\in\widehat D\). In particular \(F(X)=\Hom(N(X),G)\) for \(X\in S\), and \(\Hom(s,G)\) is bijective for every morphism \(s\) of \(\widehat D\) that \(L\) makes invertible. By Proposition~\ref{prop:vi1-local-objects} \(G\cong N(Y)\) for some \(Y\in S\), and \(F\cong\Hom(-,Y)\). If \(\varphi\colon R\to E\) commutes with small projective limits, this applies to the functors \(\Hom(e,\varphi(-))\), so \(\varphi\) has a left adjoint.

  (c) The morphisms \(T_R\to T_{R'}\) are the functors \(R'\to R\) that commute with small projective limits. By (b) they correspond to pairs of adjoint functors between \(S'\) and \(S\), and the right adjoint \(S\to S'\) is the functor \(T_R(\Set)\to T_{R'}(\Set)\).

  (d) For a regular cardinal \(\kappa\) let \(\lambda_\kappa\) consist of the projective limits of diagrams with fewer than \(\kappa\) arrows. Suppose that \(T_R\) is algebraic. Only small sets of data and axioms are used, and each object that occurs in them is obtained from earlier ones by small projective limits. So for some \(\kappa\) all these limits belong to \(\lambda_\kappa\). The same construction over \((\mathrm{Cat}_{\lambda_\kappa})\) gives a small \(\lambda_\kappa\)-category \(A\), and \(R\) is its envelope. By Proposition~\ref{prop:vi1-projective-envelope}(a) \(S\) is the category of the \(\lambda_\kappa\)-functors \(A\to\Set\), and it is locally presentable. Conversely, every locally presentable category \(S\) is of this form for some \(\kappa\) and some small \(\lambda_\kappa\)-category \(A\) \cite[7.9]{GabrielUlmer1971}. So \(R\) is obtained from \(\uHom(A,\Set)^\op\) by making a small set of arrows invertible.
\end{proof}

By (a) the category \(S\) is a reflective subcategory of \(\uHom(I',\Set)\). So \(R\) and \(S\) have small limits of both kinds. Part (c) also answers his question on scan~74 whether the arrows have to be reversed: they have to be if one takes the functors \(S'\to S\) that commute with inductive limits.

The theorem on scan~72 says that the theories in (c) are the algebraic ones, and that one obtains them from \(\uHom(I',\Set)^\op\) by a single set of axioms. By (a) this is true if one admits a large set of axioms. In his definition the sets of axioms are small, and then the condition is that of (d). In the lecture of 10~July 1973 he withdrew the theorem himself, with \(R=\Set\) as a counterexample \cite[Sections~1, 7]{Hua2026ProblemThree}. Whether \(\Set\) has a small strictly cogenerating subcategory depends on set theory. It has one if there is no proper class of measurable cardinals, but \(\Set^\op\) is not locally presentable \cite[7.13]{GabrielUlmer1971}. On the other hand, Vop\v enka's principle implies that every \(S\) as in (c) is locally presentable, and then the theorem is right. See Remark~\ref{rem:vi1-vopenka-accessible} for both statements.

In the margins of scan~71 he notes that a set of arrows does not remain small after saturation of \(\Sigma\), and that one has to verify that the result of a construction is a \(\mathcal U\)-category. Here is an example where it is not. Let \(R=\Set\), and let us add an arrow from \(\{0,1\}\) to itself. As \(\Hom(X,\{0,1\})\) is the set \(\mathfrak P(X)\) of the subsets of \(X\), the structures of this kind in \(\Set\) are the sets \(X\) with a map \(\alpha\colon\mathfrak P(X)\to\mathfrak P(X)\), and a morphism from \((X,\alpha)\) to \((Y,\beta)\) is a map \(f\colon Y\to X\) with \(f^{-1}\circ\alpha=\beta\circ f^{-1}\). Suppose that a \(\mathcal U\)-category \(R'\) with small projective limits represents them. The functor that is represented by the final object of \(R'\) is then an initial structure \((X_0,\alpha_0)\). To give \(\alpha\) is the same as to give a map \(X\to\mathfrak P(\mathfrak P(X))\), so that \(X\) becomes a coalgebra of the functor \(\mathfrak P\circ\mathfrak P\), and \((X_0,\alpha_0)\) is a final coalgebra. The map \(X_0\to\mathfrak P(\mathfrak P(X_0))\) is itself a morphism of coalgebras, and the unique morphism of coalgebras in the other direction is its inverse. So \(X_0\) and \(\mathfrak P(\mathfrak P(X_0))\) have the same cardinal, and this is impossible.

On scan~73 the condition that \(I'\) is strictly cogenerating is replaced by the condition that the functor \(S\to\uHom(I',\Set)\) is conservative. This is weaker. For \(R=\Set\) and the subcategory with the object \(\{0,1\}\) the functor is conservative, but it is not fully faithful: there are \(8\) maps \(\{0,1\}^3\to\{0,1\}\) that commute with all maps \(\{0,1\}\to\{0,1\}\), and only three of them are projections.

On scan~71 he shows that a strictly cogenerating subcategory \(I'\) of \(R\) remains one if arrows of \(R\) are made invertible, and he asks the same for filtered inductive limits. This is right in both cases: by (a) of the theorem \(I'\) is strictly cogenerating if and only if \(T_R(E)\to\uHom(I',E)\) is fully faithful for all \(E\), and this property passes to theories with more axioms and to projective 2-limits. But not everything he says there is right.

\begin{correction}[161-2, scans~71--72]\label{corr:vi1-complete-theories}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item On scan~71 he says that \(R\to R'\) is essentially surjective if \(R'\) is obtained from \(R\) by adding arrows, so that \(I'\) is also strictly cogenerating in \(R'\). The first statement is not true: if one adds an arrow \(x\to x\) to the envelope of a point \(x\), one obtains the opposite of the category of the sets with a map to themselves, and only the free ones come from \(R\). The second one is not true either. As axioms do no harm, it would imply that the object \(G\) is strictly cogenerating for the theory of groups, and by Correction~\ref{corr:vi1-three-steps} it is not. He withdrew it in the lecture of 10~July. The statement is right if \(I'\) contains the sources and the targets of the arrows that are added.
    \item On scan~72 he says that the categories of fractions of \(R\) with small projective limits correspond to the sets \(\Sigma\) of arrows that contain the isomorphisms and are stable under composition, base change and arbitrary products. One has to add the condition that \(\Sigma\) contains, with two of the arrows \(u\), \(v\), \(vu\), also the third. On scan~71 he has one half of it: if \(v\) and \(vu\) are in \(\Sigma\), then so is \(u\). In \(\Set\) the injective maps satisfy all these conditions with one half of the last one. But if they are made invertible, then all objects become isomorphic to \(\emptyset\), and all maps become invertible. The same condition is missing on scans~91 and~92, where he describes subtheories by sets of arrows that are stable under composition and under the prescribed limits. For finite projective limits it is again sufficient to add it, and the proof is the same.
    \item In the proof on scan~72 he says that the functor \(\uHom(I',\Set)^\op\to R\) is surjective on morphisms. This is not true in general, for example for the sheaves on a space. It is a localization, and he needs no more than this.
  \end{enumerate}
\end{correction}

\begin{proof}
  For (a) we have to prove the last sentence. Let \(A\) be a small full subcategory of \(R\) that is strictly cogenerating and contains the sources and the targets. Let \(A'\) be the category obtained from \(A\) by adding the arrows. For every \(E\) with small projective limits \(T_{R'}(E)\) is the 2-fiber product of \(T_R(E)\) and \(\uHom(A',E)\) over \(\uHom(A,E)\). So \(T_{R'}(E)\to\uHom(A',E)\) is fully faithful, as \(T_R(E)\to\uHom(A,E)\) is. By Proposition~\ref{prop:vi1-dense-kan} \(A'^\op\to R'^\op\) is dense, and then the full subcategory of \(R'\) with the objects of \(A\) is strictly cogenerating \cite[Theorem~5.13]{Kelly1982}.

  For (b), let \(\Sigma\) be the set of the arrows that are made invertible by a functor which commutes with small projective limits. Then all the conditions hold. Conversely, let \(\Sigma\) satisfy them. If \(sf=sg\) with \(s\in\Sigma\), then the kernel of \(f\) and \(g\) belongs to \(\Sigma\), because it is a base change of the diagonal morphism of \(s\), which is a section of a base change of \(s\). So \(\Sigma\) admits a calculus of fractions, and small projective limits in \(R\) remain limits in the category of fractions: for finite ones see \cite[I, 3.1]{GabrielZisman1967}, and for products one uses that a small family of arrows \(z_i\to z\) in \(\Sigma\) has a common refinement in \(\Sigma\), namely the fiber product of all \(z_i\) over \(z\), which is a base change of \(\prod z_i\to\prod z\). We show that \(\Sigma\) contains every arrow \(f\colon x\to y\) that becomes invertible. There are arrows \(g\colon x'\to x\) and \(h\colon x''\to x'\) with \(fg\in\Sigma\) and \(gh\in\Sigma\). Let \(P=x'\times_yx\) with the projections \(p\colon P\to x'\) and \(q\colon P\to x\). Then \(q\in\Sigma\), since it is a base change of \(fg\). Let \(s=(\id,g)\colon x'\to P\). From \(q(sh)=gh\) it follows that \(sh\in\Sigma\). The base change of \(sh\) by the monomorphism \(s\) is \(h\). So \(h\in\Sigma\), and then \(g\in\Sigma\) and \(f\in\Sigma\).
\end{proof}

By (c) of the theorem, a theory \(T'\) with a fully faithful morphism \(T'\to T\) corresponds to a strictly full subcategory \(S'\) of \(S\) whose inclusion has a left adjoint \(j\) (scans~73--74). He remarks that \(j\) does not come from a morphism of theories in general. Indeed it would have to commute with projective limits. For groups and abelian groups \(j\) is the functor \(G\mapsto G/[G,G]\), and it does not even transform the monomorphism \(A_3\to S_3\) into a monomorphism. He adds in a bracket that for topoi and finite projective limits the situation is better.

\begin{proposition}\label{prop:vi1-free-structures-in-topoi}
  Let \(\lambda\) consist of the finite projective limits, and let \(T'\to T\) be the morphism of theories given by a left exact functor between small categories. For every topos \(E\) the functor \(T'(E)\to T(E)\) has a left adjoint \(j_E\), and \(f^*j_E\cong j_{E'}f^*\) for every morphism of topoi \(f\colon E'\to E\).
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~74]{GrothCote161-2}, in a bracket. In SGA~4 \cite[IV, 3.1.2]{SGA4} it is said that inverse image functors commute with the construction of free groups, of free modules and with similar operations. A precise general statement is left there to the reader.}

\begin{proof}
  Let \(S'=T'(\Set)\) and \(S=T(\Set)\). The functor \(S'\to S\) has a left adjoint \(j\), by the universal property of \(S\) (Proposition~\ref{prop:vi1-projective-envelope}(a)). Let \(E\) be the topos of sheaves on a small site \(C\), with the left exact functor \(a\colon\widehat C\to E\). For \(\xi\in T(E)\subset T(\widehat C)=\uHom(C^\op,S)\) the composite \(j\circ\xi\) is an object of \(T'(\widehat C)\), and \(j_E(\xi)\) is its image under \(a\). For \(\eta\in T'(E)\) one has \(\Hom(a(j\circ\xi),\eta)=\Hom(j\circ\xi,\eta)=\Hom(\xi,\eta)\), the last one in \(\uHom(C^\op,S)\). The functors \(f_*\colon T(E')\to T(E)\) and \(f^*\colon T(E)\to T(E')\) are adjoint, because \(f_*\) and \(f^*\) are left exact, and similarly for \(T'\). As \(f_*\) commutes with the functors \(T'\to T\), the left adjoints commute as well.
\end{proof}

So one can speak of the abelian group generated by a sheaf of sets, of the sheaf of enveloping algebras of a sheaf of Lie algebras, and so on, and these constructions commute with inverse images.

\subsection*{Finite projective limits}

Let \(\lambda\) consist of the finite projective limits. The theories \(T_R\) with small \(R\) can then also be described by equations between operations that are defined only on the solutions of given equations. An example is the composition of arrows in the theory of categories. In this form one speaks of essentially algebraic theories; see \cite[p.~52]{HebertAdamekRosicky2001}. The theory \(T_R\) is determined by the category \(S=T_R(\Set)\) alone. An object \(X\) of a category \(S\) is \emph{of finite presentation} if \(\Hom(X,-)\) commutes with filtered inductive limits.

\begin{proposition}\label{prop:vi1-models-generators}
  Let \(R\) be a small category with finite projective limits, and let \(S\) be the category of the left exact functors \(R\to\Set\), with the subcategory \(\Sigma\cong R^\op\) of the functors \(h_r\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\Sigma\) consists of the objects of finite presentation of \(S\), and \(S=\Ind(\Sigma)\). So \(S^\op=\Pro(R)\). The category \(R\) is equivalent to the category of the functors \(S\to\Set\) that commute with small projective limits and with filtered inductive limits.
    \item A category with small inductive limits is of the form \(S\), for some \(R\), if and only if its objects of finite presentation form an essentially small dense subcategory.
    \item Let \(R'\) be another such category, and let \(S'\) be the category of the left exact functors \(R'\to\Set\). The morphisms \(T_R\to T_{R'}\) correspond to the functors \(S\to S'\) that commute with small projective limits and with filtered inductive limits. Such a functor has a left adjoint \(S'\to S\), and this transforms objects of finite presentation into objects of finite presentation.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~78--79]{GrothCote161-2} and \cite[cote~161-3, scan~44]{GrothCote161-3}. For the reconstruction in \textup{(a)} and \textup{(b)} see Gabriel and Ulmer \cite[Corollaries~7.9 and 7.11, p.~79]{GabrielUlmer1971}. Compare SGA~4 \cite[I, 8.7.5--8.7.8]{SGA4}. On scan~78 Grothendieck cites 8.7.3, 8.7.5, 8.7.8, 8.9.5 and~8.9.8 of this expos\'e.}

\begin{proof}
  (a) Let \(M\in S\). As \(R\) has finite projective limits and \(M\) commutes with them, the category \(\Sigma/M\) of the pairs \((r,x)\) with \(x\in M(r)\) is filtered. Indeed a finite diagram of these arrows gives, in the reverse direction, a diagram in \(R\). Its projective limit carries the element specified by the compatible \(x\)'s, and hence supplies the required cocone. By Yoneda \(M\) is the inductive limit of the \(h_r\) over it. Filtered inductive limits in \(S\) are formed argument by argument. So \(\Hom(h_r,M)=M(r)\) commutes with them, the objects of \(\Sigma\) are of finite presentation, and \(S=\Ind(\Sigma)\). If \(X\) is of finite presentation, the identity of \(X\) factors through an object \(h_r\), so \(X\) is the image of a projector of \(h_r\). It is in \(\Sigma\), because in \(R\) the image of a projector \(p\) is the equalizer of \(p\) and the identity. Now let \(F\colon S\to\Set\) commute with small projective limits and with filtered inductive limits. If \(M\in S\) is the filtered inductive limit of objects \(\sigma_j\) of \(\Sigma\), every element of \(F(M)\) comes from an element of some \(F(\sigma_j)\). So the pairs \((\sigma,y)\) with \(\sigma\in\Sigma\) and \(y\in F(\sigma)\) form an essentially small family that satisfies the condition of the adjoint functor theorem, and \(F\) is representable. The representing object is of finite presentation, since \(F\) commutes with filtered inductive limits. The functor \(r\mapsto [M\mapsto M(r)]\) is fully faithful by Yoneda applied first in \(S\), then in \(R\).

  The argument on scan~78 compares two universal properties. It also explains which inductive limits enter the proof. By Proposition~\ref{prop:vi1-projective-envelope}(a), on passing to opposites, \(S\) is universal for functors out of \(\Sigma\) preserving finite inductive limits, with target a category \(D\) having small inductive limits. The same holds for \(\Ind(\Sigma)\). In fact SGA~4 \cite[I, 8.9.5]{SGA4} gives its small inductive limits and the right exactness of the inclusion of \(\Sigma\). Every \(f\colon\Sigma\to D\) extends uniquely up to canonical isomorphism by filtered inductive limits \cite[I, 8.7.3]{SGA4}. If \(f\) is right exact this extension
  \[
     \Ind(\Sigma)\xrightarrow{\Ind(f)}\Ind(D)
            \xrightarrow{\ \varinjlim\ } D
  \]
  preserves all small inductive limits. For the first arrow this is \cite[I, 8.9.8]{SGA4}. For the second, maps from \(\varinjlim_i Y_i\) to \(Z\) are the compatible families of maps \(Y_i\to Z\), so this arrow is left adjoint to the embedding of \(D\). Conversely, restricting a cocontinuous functor gives a right exact one. This proves the equivalence again.

  (b) Let \(S_0\) be the subcategory of the objects of finite presentation of a category \(S_1\) with small inductive limits, and suppose that it is essentially small and dense. It is stable under finite inductive limits, since filtered inductive limits commute with finite projective limits in \(\Set\). So \(X\mapsto\Hom(-,X)\) is a fully faithful functor from \(S_1\) to the category of the left exact functors \(S_0^\op\to\Set\). It commutes with filtered inductive limits, and every left exact functor is a filtered inductive limit of representable ones. So it is an equivalence. The converse is (a).

  This gives the first corollary on scan~79. Among the theories for all small projective limits in Theorem~\ref{thm:vi1-complete-theories}(c), those coming from finite projective limits are exactly those for which the objects of finite presentation are dense in the category of structures in sets. Indeed, (a) and (b) recover the small category \(R\) up to equivalence, and that theorem identifies the restriction via its category of structures in sets.

  Why is essential smallness automatic here? Let \(D\) be a small dense subcategory. Present any object as the inductive limit of a small diagram in \(D\). This is the filtered inductive limit of the colimits on its finite subgraphs, including both endpoints of each chosen arrow. Each is a coequalizer of finite sums, and compatible cocones on the subgraphs give precisely a cocone on the whole diagram. If the object is of finite presentation it is therefore a retract of one such colimit. There is only a small set of finite diagrams of this kind in \(D\), and up to isomorphism a retract is determined by a projector.

  (c) A morphism \(T_R\to T_{R'}\) is given by a left exact functor \(u\colon R'\to R\), and then the functor \(S\to S'\) is \(M\mapsto M\circ u\). It commutes with the limits in question, because these are formed argument by argument. Conversely, let \(U\colon S\to S'\) commute with them. For \(\sigma\in\Sigma'\) the functor \(\Hom(\sigma,U(-))\) commutes with small projective limits and with filtered inductive limits. By (a) it is represented by an object \(L(\sigma)\) of \(\Sigma\). Yoneda makes this assignment functorial in \(\sigma\). To see the adjunction on all objects, put
  \[
     L(N)=\varinjlim_{(\sigma\to N)\in\Sigma'/N}L(\sigma).
  \]
  On \(\Sigma'\) this gives the same functor up to canonical isomorphism. The presentation of \(N\) by its elements gives
  \[
     \Hom_S(L(N),M)\cong
     \lim_{(\Sigma'/N)^\op}\Hom_{S'}(\sigma,U(M))
       \cong\Hom_{S'}(N,U(M)).
  \]
  Thus \(L\) preserves inductive limits. Its restriction to \(\Sigma'\) preserves finite inductive limits and hence gives, on passing to opposites, a left exact functor \(u\colon R'\to R\). Evaluating the adjunction at \(\sigma=h_{r'}\) gives \(U(M)(r')\cong M(u(r'))\), naturally in both variables. Transformations between the \(U\)'s correspond by the same evaluation and Yoneda to transformations between the \(u\)'s.
\end{proof}

\begin{correction}[161-2, scan~79]\label{corr:vi1-finite-presentation-morphisms}
  Grothendieck compares the morphisms \(T_R\to T_{R'}\) with the morphisms between the restrictions of these theories to categories with small projective limits. Restriction is fully faithful by Corollary~\ref{cor:vi1-change-of-lambda}. In the second corollary on scan~79 he tests the essential image by asking that the induced functor \(U\colon S\to S'\) preserve objects of finite presentation. This is the test for its \emph{left adjoint} \(L\colon S'\to S\).

  Indeed, by Theorem~\ref{thm:vi1-complete-theories}(c) a morphism between the restrictions gives a pair \(L\dashv U\). Precomposing \(\Hom_S(-,M)\) with \(L^\op\) gives \(\Hom_{S'}(-,U(M))\), which explains the direction on structures. By the proposition the morphism comes from the finite-limit theories precisely when \(U\) preserves filtered inductive limits. These are computed by evaluation, and
  \[
     U(M)(r')\cong\Hom_{S'}(h_{r'},U(M))
                   \cong\Hom_S(L(h_{r'}),M).
  \]
  Thus the test says exactly that each \(L(h_{r'})\) is of finite presentation.

  Preservation of finite presentation by \(U\) is unnecessary. The theory of groups has a morphism to the theory of sets, yet the free group \(\mathbb Z\) on one generator is of finite presentation and its underlying set is infinite.

  It is also insufficient. Take an infinite small set \(I\) and the product functor \(U\colon\Set^I\to\Set\), right adjoint to the diagonal. The objects of finite presentation in \(\Set^I\) are the families of finite sets with finite support. Indeed mapping out of such a family takes a finite product of finite powers. Conversely every family is a filtered union of these subfamilies, so for a family of finite presentation the identity factors through one of them. They are dense by these presentations, so (b) applies. Their products are all empty, hence finite. But the diagonal sends a singleton to the constant singleton family, whose support is infinite. Equivalently, on the finite-support subfamilies of that family the product is always empty, whereas on their union it is a singleton. \emph{The product example is due here to Codex.}
\end{correction}

If \(\lambda\) is an arbitrary set of types \(\theta\colon I\to J\) with finite \(I\) and \(J\), as on scan~90, one can replace \(R\) by its envelope \(R_{\mathrm{lex}}\) for finite projective limits. By Proposition~\ref{prop:vi1-projective-envelope}(b) this is \(\Sigma_1^\op\), where \(\Sigma_1\subset S\) is obtained from \(\Sigma\) by finite inductive limits, and \(T_R(\Set)=T_{R_{\mathrm{lex}}}(\Set)\). So the statements (a) to~(d) on scan~90 hold: \(S\) has small inductive limits, its objects of finite presentation are the objects of \(\Sigma_1\), they are dense in \(S\) (he asks whether \(S\to\uHom(\Sigma_1^\op,\Set)\) is conservative, faithful or fully faithful, and it is fully faithful), and \(S=\Ind(\Sigma_1)\).

Scan~44 of cote~161-3 is a list of points to be treated. Two of them are questions about inductive limits, and they have an answer for every small set \(\lambda\) of types of projective limits. When does \(T_R(E)\) have inductive limits? By Proposition~\ref{prop:vi1-constructions-limits}(b) it has those that commute in \(E\) with the prescribed projective limits. It has all small inductive limits if \(E\) is locally presentable. For then \(E\) is the category of the functors \(A\to\Set\), for a small category \(A\), that commute with projective limits of diagrams with fewer than \(\kappa\) arrows. So \(T_R(E)\) consists of the functors \(R\times A\to\Set\) that commute with given projective limits in each variable, and one can apply \cite[Theorem~6.11]{Kelly1982}. The second question is about the left adjoint of the functor \(S\to\Set^I\) given by base objects \(i\in I\). It assigns to a family of sets \((X_i)\) the sum of \(X_i\) copies of \(h_i\), for all \(i\), and this exists since \(S\) has small inductive limits.

On scans~91 and~92 he compares the different descriptions in a large table, which also contains the topos \(B=\widehat R\). For every topos \(E\) the category \(T_R(E)\) is the opposite of the category of the morphisms \(E\to B\) \cite[IV, 4.9.4]{SGA4}. So \(B\) classifies the structures of the kind \(T_R\). In particular \(S^\op\) is the category of points of \(B\), and \(R\) is the category of its essential points. A topos is of this form if and only if it has enough essential points and the category of its essential points has finite projective limits \cite[IV, 7.6]{SGA4}. In his table there are lines for faithful and for fully faithful morphisms of theories, and here the entries have to be corrected. The precise statement is as follows.

\begin{theorem}\label{thm:vi1-finite-limit-dictionary}
  Let \(u\colon R\to R'\) be a left exact functor between small categories with finite projective limits. Let \(T'\to T\) be the corresponding morphism of theories \(T_{R'}\to T_R\), let \(S'\to S\) be the functor \(T'(\Set)\to T(\Set)\), and let \(f\colon B'\to B\) be the morphism of topoi from \(\widehat{R'}\) to \(\widehat R\) whose inverse image functor \(f^*\) extends \(u\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The following are equivalent: \(T'(E)\to T(E)\) is faithful for every \(E\); \(S'\to S\) is faithful; every object of \(R'\) is a subobject of an object \(u(r)\); every object of \(B'\) is a quotient of a subobject of an object \(f^*(F)\).
    \item The following are equivalent: \(T'(E)\to T(E)\) is fully faithful for every \(E\); \(S'\to S\) is fully faithful; \(f_*\) is fully faithful, that is, \(f\) is an embedding of topoi; for every arrow \(b\colon r'\to u(r)\) of \(R'\), with \(r\in R\), there are an arrow \(t\colon r_1\to r\) of \(R\) and a morphism \(p\colon u(r_1)\to r'\) that has a section, such that \(u(t)=bp\).
    \item If \(R'\) is generated by \(u(R)\), the conditions in \textup{(a)} hold, but the converse is false. If \(R'\) is obtained from \(R\) by making arrows invertible, the conditions in \textup{(b)} hold, but the converse is false. It is obtained in this way if and only if the morphism \(p\) in \textup{(b)} can always be chosen as an isomorphism.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~91--92]{GrothCote161-2}, where the first two statements of \textup{(c)} are equivalences, the first one with a request for clarification. Part~\textup{(b)} is due to Makkai and Pitts \cite[Proposition~2.6]{MakkaiPitts1987}. For the last statement of \textup{(c)} see \cite[p.~486]{MakkaiPitts1987} and \cite[III.2]{HebertAdamekRosicky2001}, where it is attributed to Pitts. For the counterexample to the second converse see Proposition~\textup{\ref{prop:vi1-dictionary}(b)}.}

\begin{proof}
  In (a) and in (b) the first two conditions are equivalent by Proposition~\ref{prop:vi1-structures-in-sets}(d). Let \(U\) be the functor \(S'\to S\), \(U(M)=M\circ u\), and \(L\) its left adjoint. So \(L(h_r)=h_{u(r)}\).

  (a) Suppose that every object of \(R'\) is a subobject of some \(u(r)\). A left exact functor \(N\colon R'\to\Set\) maps \(N(r')\) injectively to \(N(u(r))\), so a morphism \(M\to N\) is determined by its restriction to \(R\), and \(U\) is faithful. Conversely, let \(U\) be faithful, and let \(r'\in R'\). Then the adjunction morphism \(LU(h_{r'})\to h_{r'}\) is an epimorphism. Here \(U(h_{r'})\) is the filtered inductive limit of the \(h_r\) over the arrows \(r'\to u(r)\) in \(R'\), and \(LU(h_{r'})\) is that of the \(h_{u(r)}\). The amalgamated sum of two copies of \(h_{r'}\) under \(h_{u(r)}\) is the object of \(\Sigma'\) given by \(r'\times_{u(r)}r'\). The filtered inductive limit of these objects is the amalgamated sum of two copies of \(h_{r'}\) under \(LU(h_{r'})\), that is \(h_{r'}\). So the two morphisms from \(h_{r'}\) to \(h_{r'\times_{u(r)}r'}\) become equal in the limit. As \(h_{r'}\) is of finite presentation, they are equal for some \(r'\to u(r)\). This means that the two projections \(r'\times_{u(r)}r'\to r'\) are equal, so \(r'\to u(r)\) is a monomorphism.

  Every object of \(B'\) is a quotient of a sum of objects \(r'\) of \(R'\). If each \(r'\) is a subobject of an object \(u(r)=f^*(r)\), a sum of such objects is a subobject of \(f^*\) of the sum of the \(r\). Conversely, let \(r'\in R'\) be a quotient of a subobject \(Z\) of \(f^*(F)\). Since \(r'\) is an object of \(R'\), the epimorphism \(Z\to r'\) has a section, and \(r'\) is a subobject of \(f^*(F)\). The presheaf \(f^*(F)\) is the inductive limit of the \(u(r)\) over the objects \(r\) over \(F\), so \(r'\to f^*(F)\) factors through some \(u(r)\), and \(r'\to u(r)\) is a monomorphism.

  (b) The functor \(f_*\) assigns to a presheaf \(F\) on \(R'\) the presheaf \(F\circ u\). For \(F=h(r'_2)=\Hom(-,r'_2)\) we have
  \[
    f^*f_*(F)(r'_1)=\colim_{r'_1\to u(r)}\Hom(u(r),r'_2)=LU(h_{r'_1})(r'_2),
  \]
  by the description of \(LU(h_{r'_1})\) in the proof of (a). If \(U\) is fully faithful, then \(LU(h_{r'_1})=h_{r'_1}\), and \(f^*f_*(F)(r'_1)=\Hom(r'_1,r'_2)=F(r'_1)\). As \(f^*\) and \(f_*\) commute with small inductive limits, \(f^*f_*(F)=F\) for all \(F\), and \(f_*\) is fully faithful. Conversely, if \(f_*\) is fully faithful, then \(f^*\) is a localization. So \(x\mapsto x\circ f^*\) is fully faithful on the category of the functors \(B'\to\Set\) that commute with small inductive limits and finite projective limits, and this category is \(S'\).

  It remains to consider the condition on \(R'\) in (b). The functor \(U\) is fully faithful if and only if \(LU(h_{r'})\to h_{r'}\) is an isomorphism for every \(r'\in R'\), because \(L\) and \(U\) commute with filtered inductive limits. This means that the maps
  \[
    \colim_{b\colon r'\to u(r)}\Hom(u(r),r'')\to\Hom(r',r''),\qquad c\mapsto cb,
  \]
  are bijective for all \(r'\) and \(r''\) in \(R'\). Suppose that they are. Then there are \(b_0\colon r'\to u(r_0)\) and \(p_0\colon u(r_0)\to r'\) with \(p_0b_0=\id\). Let \(b\colon r'\to u(r)\) be given. For \(r''=u(r)\) the identity of \(u(r)\), taken for \(b\), and the morphism \(bp_0\), taken for \(b_0\), have the same image \(b\). So there are \(b_1\colon r'\to u(r_1)\), \(t\colon r_1\to r\) and \(t_0\colon r_1\to r_0\) with \(u(t)b_1=b\), \(u(t_0)b_1=b_0\) and \(u(t)=bp_0u(t_0)\). We can take \(p=p_0u(t_0)\), and \(b_1\) is a section of it. Conversely, suppose that the condition on \(R'\) holds. If one applies it to the morphism from \(r'\) to the final object, one finds a morphism \(p\colon u(r_1)\to r'\) with a section \(b_1\). So every \(g\colon r'\to r''\) is the image of \(gp\), taken for \(b_1\). Now let \(c,c'\colon u(r)\to r''\) be two morphisms with \(cb=c'b\). We choose \(t\) and \(p\) for \(b\), and a section \(b_1\) of \(p\). Then \(u(t)b_1=b\) and \(c\,u(t)=cbp=c'bp=c'u(t)\). So \(c\) and \(c'\) define the same element of the inductive limit.

  (c) The objects of \(R'\) that are subobjects of an object \(u(r)\) form a strictly full subcategory that contains \(u(R)\) and is stable under finite projective limits. If \(R'\) is generated by \(u(R)\), this is \(R'\). The second statement is clear. For the last one, let \(M\) be the set of the arrows of \(R\) that \(u\) makes invertible. It admits a calculus of fractions, and \(u\) defines a left exact functor \(v\colon R[M^{-1}]\to R'\). It is faithful: if \(u(k)=u(l)\) for two arrows \(k,l\colon r_1\to r_2\), then \(\Ker(k,l)\to r_1\) is in \(M\). If \(R'\) is obtained from \(R\) by making arrows invertible, \(v\) is an equivalence. So every arrow \(b\colon u(r_2)\to u(r)\) is of the form \(u(t)u(s)^{-1}\) with \(s\in M\), and one can take \(p=u(s)\). Conversely, suppose that \(p\) can always be chosen as an isomorphism. If one takes for \(b\) the morphisms to the final object, one sees that \(v\) is essentially surjective. For \(g\colon u(r_1)\to u(r_2)\) one takes \(b=(\id,g)\colon u(r_1)\to u(r_1\times r_2)\). One finds an arrow \((t_1,t_2)\colon r_3\to r_1\times r_2\) such that \(u(t_1)=p\) is an isomorphism and \(u(t_2)=gp\). So \(g=u(t_2)u(t_1)^{-1}\), and \(v\) is full. The converses are refuted by Counterexample~\ref{ce:vi1-faithful-not-generating} and Proposition~\ref{prop:vi1-dictionary}(b).
\end{proof}

His second equivalence in~(c) becomes true if one takes the countable projective limits instead of the finite ones.

\begin{proposition}\label{prop:vi1-uncountable-limits}
  Let \(\kappa\) be a small uncountable regular cardinal, and let \(\lambda\) consist of the projective limits of diagrams with fewer than \(\kappa\) arrows. Let \(u\colon R\to R'\) be a \(\lambda\)-functor between small \(\lambda\)-categories. The functors \(T_{R'}(E)\to T_R(E)\) are fully faithful for all \(\lambda\)-categories \(E\) if and only if \(R'\) is obtained from \(R\) by making arrows invertible.
\end{proposition}
\sourcecredit{For these \(\lambda\) this is a statement on \cite[cote~161-2, scan~91]{GrothCote161-2}. It follows from a theorem of H\'ebert and Rosick\'y \cite{HebertRosicky2001}, which is quoted in \cite[p.~53]{HebertAdamekRosicky2001}.}

\begin{proof}
  Suppose that the functors are fully faithful. We call an object \(X\) of a category \(\kappa\)-presentable if \(\Hom(X,-)\) commutes with \(\kappa\)-filtered inductive limits. Let \(S\) and \(S'\) be the categories of the \(\lambda\)-functors from \(R\) and from \(R'\) to \(\Set\). As in the proof of Proposition~\ref{prop:vi1-models-generators}(a) one sees that the \(\kappa\)-presentable objects of \(S\) are the functors \(h_r\), and that every object of \(S\) is a \(\kappa\)-filtered inductive limit of them. The same holds for \(S'\) and~\(R'\).

  The functor \(S'\to S\), \(M\mapsto M\circ u\), is fully faithful, and it commutes with small projective limits and with \(\kappa\)-filtered inductive limits. So we can regard \(S'\) as a strictly full subcategory of \(S\) that is stable under these limits. By the theorem of H\'ebert and Rosick\'y there is a set \(M\) of morphisms between \(\kappa\)-presentable objects of \(S\) such that \(S'\) consists of the objects \(X\) of \(S\) for which \(\Hom(m,X)\) is bijective for all \(m\in M\). The elements of \(M\) are given by arrows of \(R\), and the condition says that the functor \(X\) makes them invertible. Let \(R\to R_M\) be the universal \(\lambda\)-functor that makes these arrows invertible (Proposition~\ref{prop:vi1-projective-envelope}(d)). The \(\lambda\)-functors \(R_M\to\Set\) are the objects of~\(S'\). So \(R_M\) and \(R'\) are both equivalent to the opposite of the category of the \(\kappa\)-presentable objects of \(S'\), and this is compatible with the functors from~\(R\). The converse is Proposition~\ref{prop:vi1-dictionary}(b).
\end{proof}

The main point is the theorem of H\'ebert and Rosick\'y. For \(\kappa=\aleph_0\) it is false, as the example in the proof of Proposition~\ref{prop:vi1-dictionary}(b) shows.

For him a faithful morphism \(T'\to T\) exhibits \(T'\) as carrying a richer structure. Condition (a) of Theorem~\ref{thm:vi1-finite-limit-dictionary} says in which sense this is true: every object that can be constructed from a structure of the kind \(T'\) is a part of an object that can be constructed from the underlying structure of the kind \(T\). So the richer structure is given by relations, without new objects. The morphisms of topoi with the last property in (a) are called \emph{localic}. For theories in geometric logic they correspond to the theories that are obtained by adding relations, operations and axioms, but no new base objects; see Caramello \cite[Theorems~7.3, 7.5]{Caramello2014}.

In his table the last condition in (a) is replaced by the condition that \(f^*\) is faithful. This is a different property, namely that \(f\) is surjective. It does not hold for the theories of groups and of sets. If \(x\) is the universal object of \(B\), then the image of \(x\) in the final object \(e\) of \(B\) is not \(e\), but its inverse image in \(B'\) is \(e\), since every group has an element. With these corrections his dictionary for finite projective limits takes the following form.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.265\textwidth}>{\raggedright\arraybackslash}p{0.265\textwidth}@{}}
\toprule
Theories & Categories \(R\) & Categories \(S\) & Topoi \(B\) \\
\midrule
\endfirsthead
\toprule
Theories & Categories \(R\) & Categories \(S\) & Topoi \(B\) \\
\midrule
\endhead
\bottomrule
\endfoot
\(T\) & small, with finite projective limits & with inductive limits; the objects of finite presentation are essentially a small set and dense & with enough essential points, whose category has finite projective limits \\ \addlinespace[0.35em]
Morphism \(T'\to T\) & left exact functor \(R\to R'\) & functor \(S'\to S\) that commutes with small projective limits and filtered inductive limits; it has a left adjoint & morphism \(f\colon B'\to B\) such that \(f^*\) maps \(R\) into \(R'\) \\ \addlinespace[0.35em]
\(T'\to T\) faithful & every object of \(R'\) is a subobject of an object that comes from \(R\) & \(S'\to S\) is faithful & every object of \(B'\) is a quotient of a subobject of an object \(f^*(F)\) \\ \addlinespace[0.35em]
\(T'\to T\) fully faithful & for every arrow \(b\colon r'\to u(r)\) there are \(t\) in \(R\) and a morphism \(p\) with a section such that \(u(t)=bp\) & \(S'\to S\) is fully faithful & \(f\) is an embedding \\ \addlinespace[0.35em]
\(T'\) is defined in \(T\) by axioms & \(R'\) is obtained from \(R\) by making arrows \(m\in M\) invertible & \(S'\) consists of the \(X\) in \(S\) for which the maps \(\Hom(m,X)\) are bijective & \(B'\) is the largest subtopos of \(B\) in which the arrows \(m\) of \(R\subset B\) become invertible \\ \addlinespace[0.35em]
Projective 2-limits & inductive 2-limits & projective 2-limits & projective limits \\
\end{longtable}
}

The last two lines are his, and they follow from Propositions~\ref{prop:vi1-projective-envelope}(d) and~\ref{prop:vi1-dictionary}(c). In the last line he has an inductive limit in the third column. This is the same, if one considers the left adjoint functors \(S\to S'\), and the 2-category of the categories with small inductive limits and of the functors that commute with them.

\subsection*{Finite products}

Now let \(\lambda\) consist of the finite products. A theory \(T_R\) is then an algebraic theory in the sense of Lawvere, with possibly several base objects. The category \(S=T_R(\Set)\) no longer determines \(R\). On scan~79 he asks whether the same \(S\) can come from different full subcategories \(\Sigma\), and how one can find all of them. He reduces this to a question about the category of the objects of finite presentation of \(S\): it has to be the envelope of \(\Sigma\) for finite inductive limits. An explicit answer uses the following notion. A small category \(D\) is \emph{sifted} if inductive limits of type \(D\) commute with finite products in \(\Set\). Filtered categories are sifted. So is every category with finite sums, because for such a category the diagonal functor \(D\to D\times D\) is cofinal \cite[1.2, 1.6]{AdamekRosicky2001}. This criterion goes back to Gabriel and Ulmer; see \cite[1.1]{AdamekRosickyVitale2010}.

\begin{proposition}\label{prop:vi1-finite-product-theories}
  Let \(R\) be a small category with finite products, \(S\) the category of the functors \(R\to\Set\) that commute with finite products, and \(\Sigma\cong R^\op\) the subcategory of the functors \(h_r\). Let \(P\) be the full subcategory of the objects \(X\) of \(S\) for which \(\Hom(X,-)\) commutes with sifted inductive limits.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(P\) consists of the direct factors of the objects of \(\Sigma\).
    \item Let \(\Sigma'\) be an essentially small full subcategory of \(S\) that is stable under finite sums. The functor \(X\mapsto\Hom(-,X)\) from \(S\) to the category of the functors \(\Sigma'^\op\to\Set\) that commute with finite products is an equivalence if and only if \(\Sigma'\subset P\) and every object of \(P\) is a direct factor of an object of \(\Sigma'\).
  \end{enumerate}
\end{proposition}
\sourcecredit{The question is on \cite[cote~161-2, scan~79]{GrothCote161-2}. For \textup{(a)} see Ad\'amek and Rosick\'y \cite[Lemma~3.8, Theorem~3.10]{AdamekRosicky2001}. The question when two theories have equivalent categories of structures in sets was treated by Dukarm \cite{Dukarm1988} for one base object and by Ad\'amek, Sobral and Sousa \cite{AdamekSobralSousa2006} for several. Ad\'amek and Borceux \cite{AdamekBorceux2000} answer it for arbitrary sketches, that is, for small categories with prescribed projective and inductive cones. For finite projective limits the analogue of \textup{(b)} is SGA~4 \cite[I, 8.7.7]{SGA4}.}

\begin{proof}
  (a) Since sifted inductive limits commute with finite products, they are formed argument by argument in \(S\). So \(\Hom(h_r,M)=M(r)\) commutes with them, and \(\Sigma\subset P\). It is clear that \(P\) is stable under finite sums and direct factors. For \(M\in S\) the category \(\Sigma/M\) has finite sums, so it is sifted, and \(M\) is the inductive limit of the \(h_r\) over it. If \(M\in P\), the identity of \(M\) factors through some \(h_r\).

  (b) If the functor is an equivalence, we can apply (a) with \(\Sigma'\) in place of \(\Sigma\), and \(P\) depends only on \(S\). Conversely, suppose that \(\Sigma'\) satisfies the two conditions. A functor \(P^\op\to\Set\) is determined by its restriction to \(\Sigma'\), which can be arbitrary, because every object of \(P\) is the image of a projector of an object of \(\Sigma'\). It commutes with finite products if its restriction does. So the categories of the functors that commute with finite products are the same for \(P\) and \(\Sigma'\), and by (a) also for \(P\) and \(\Sigma\).
\end{proof}

\begin{remark}\label{rem:vi1-finprod-open}
  For the category \(S\) of the modules over a ring \(A\), \(P\) consists of the projective modules of finite type. One can take for \(\Sigma'\) the modules \(A^n\) or only the modules \(A^{2n}\). The second choice describes the \(A\)-modules as the modules over the ring of matrices \(M_2(A)\). For \(S=\Set\) one can take the finite sets whose number of elements is divisible by a given number \(k\ge1\). The largest choice, \(\Sigma'=P\), is the only one for which in \(R=\Sigma'^\op\) all projectors have images. If one always makes this choice, one obtains a duality between theories and categories of structures, as for finite projective limits. It is due to Ad\'amek, Lawvere and Rosick\'y \cite[Theorem~4.1]{AdamekLawvereRosicky2003}. Centazzo and Vitale prove both dualities together \cite[Theorem~3.1, Example~3.8]{CentazzoVitale2002}.
\end{remark}

Ad\'amek, Borceux, Lack and Rosick\'y found what the two cases have in common. Let \(\mathbb D\) be a set of small categories, and let \(\lambda\) consist of the projective limits whose index category belongs to \(\mathbb D\). A small category \(D\) is called \(\mathbb D\)-filtered if inductive limits of type \(D\) commute in \(\Set\) with these projective limits. This implies that for every functor \(K^\op\to D\) with \(K\in\mathbb D\) the inductive cones under it form a connected category. If this condition is also sufficient, \(\mathbb D\) is called \emph{sound}. In this case the functors \(R\to\Set\) that commute with the limits in \(\lambda\) are the \(\mathbb D\)-filtered inductive limits of the functors \(h_r\), as for finite projective limits and for finite products \cite{AdamekBorceuxLackRosicky2002}; see \cite[4.4]{LackRosicky2011}.

Let \(\lambda\) again consist of the finite products. For a theory with one base object \(S\) can be characterized by properties of the object \(P_0=h_i\) that corresponds to it. On scan~34, among notes from a lecture in English about Lawvere theories, there is a list of such properties: the sums of copies of \(P_0\) exist; every equivalence relation is effective; a morphism \(X\to Y\) is an effective epimorphism if and only if \(\Hom(P_0,X)\to\Hom(P_0,Y)\) is surjective; fiber products exist; and every morphism from \(P_0\) to a sum of copies of \(P_0\) factors through a finite partial sum. These are, in substance, the conditions in Lawvere's characterization of the categories \(S\) \cite[Ch.~III, \S 2, Theorem~1]{Lawvere2004}.

At the foot of scan~90 Grothendieck asks how the \emph{analyseurs} fit into this account of structures. The name can be read as Lazard or Lazare. The relevant text is Michel Lazard's \emph{Lois de groupes et analyseurs} (1955). Start with his \emph{compositeur} \cite[no.~20, Definition~4.3, p.~327]{Lazard1955}. There are sets \(E^n\) of operations of \(n\) arguments for \(n\ge1\), with projections and simultaneous substitution. Take objects \(X,X^2,\ldots\) and put
\[
  \Hom(X^n,X^m)=(E^n)^m .
\]
Substitute the first tuple into each member of the second. Lazard's (C1) gives associativity and (C2) makes the tuple of projections the identity and gives the product property. Conversely, compose arrows to \(X\) with the arrows given by tuples. Thus we have the positive-arity analogue of a one-sorted Lawvere theory, with \(\lambda\) consisting of the finite nonempty products. We have specified no operations of arity zero.

Take now an \emph{analyseur incomplet} over \(\Omega\). The \(E^n\) are multigraded \(\Omega\)-modules. Substitution is linear in the outer operation. There are homogeneity conditions in the arguments, rules for the degrees under substitution and splitting an argument into a sum, and no part of total degree zero \cite[no.~5, Definition~2.1, pp.~304--306]{Lazard1955}. Lazard's modules for this analyseur are precisely the \emph{nonempty} models in sets of the resulting theory of positive arities \cite[no.~8, Definition~2.3, p.~309]{Lazard1955}.

Indeed the unary zero composed with either binary projection gives the same operation. On a nonempty model it therefore selects one element. The sum of the two projections gives addition and the scalar multiples of the identity give scalar multiplication. The module identities follow by substitution, since they hold for the projections in each \(E^n\). In the same way, substituting \(f,g\) into the sum gives \(f+g\), and substituting scalar multiples of the projections into a homogeneous \(f\) gives the prescribed scalar multiple of \(f\). These are the linearity and homogeneity required in Lazard's definition. Conversely, in Lazard's module the operation \(e_{n,i}\) is independent of every argument except the \(i\)-th, by homogeneity with scalar zero in each of the other places. On the diagonal it is the identity by substitution of \(n\) copies of the unary identity. Thus it is the \(i\)-th projection. Morphisms preserve the indicated module operations. The constant functor with value the empty set also preserves all the required nonempty powers, but it has no zero element.

In the classical example the operations are polynomials without constant term. The binary monomial \(X_1X_2\) gives a commutative associative bilinear multiplication. All polynomials in the theory are then interpreted by evaluation. A unit for multiplication is not required. For Grothendieck's later question about operations on \emph{unital} rings see \hyperref[vi4-sch-operations]{Operations on rings} in Section~\ref{sec:vi4-sch-binomial}.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-structures-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~161-1}}\\* \addlinespace[0.35em]
14 & The constructions of a theory form a category with the prescribed limits & Right: Proposition~\ref{prop:vi1-constructions-limits}(a) \\ \addlinespace[0.35em]
16 & Is the extension to \(\widehat C\) of a left exact functor \(C\to E\) left exact? Never if \(E\) is the opposite of the category of sets & See Counterexample~\ref{ce:vi1-colimit-obstruction} and the power test following it. For the general criterion see Theorem~\ref{prop:vi1-topos-recognition} \\ \addlinespace[0.35em]
16 & If it is so for a strictly generating functor, then \(E\) is a topos & Right: Theorem~\ref{prop:vi1-topos-recognition} \\ \addlinespace[0.35em]
18, 20 & Does \((*)\) suffice for an extension preserving small inductive limits from a full strictly generating subcategory? & Not in general: Counterexample~\ref{ce:vi1-dense-kan-star}. Yes if \(E\) is a topos: Proposition~\ref{prop:vi1-star-sufficient}. Criterion: Theorem~\ref{thm:vi1-dense-extension} \\ \addlinespace[0.35em]
20 & Is a system in \(C\) with inductive limit \(Y\) cofinal in \(C/Y\)? & No, even for finite sets in \(\Set\). For filtered systems when every object of \(C\) is finitely presented, see the discussion after Counterexample~\ref{ce:vi1-dense-kan-star} \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~161-2}}\\* \addlinespace[0.35em]
4--9, 27--31 & Envelopes for prescribed limits and exactness conditions & Right, with the construction that is missing on scan~10: Theorem~\ref{thm:vi1-exact-envelope} \\ \addlinespace[0.35em]
9, 30 & A lemma on inductive systems of categories should be isolated & Lemmas~\ref{lem:vi1-extensions} and~\ref{lem:vi1-small-functors} \\ \addlinespace[0.35em]
11--14 & Which types of exactness conditions can be reduced to others? & See the end of Section~\ref{sec:exact-envelopes} \\ \addlinespace[0.35em]
13, 27 & Definition of the admitted functors by sets of cones & To be changed: Correction~\ref{corr:vi1-lambda-functors} \\ \addlinespace[0.35em]
27--28 & Condition (B) & It is necessary: Remark~\ref{rem:vi1-scan10-open} \\ \addlinespace[0.35em]
34 & Conditions for the category of structures of a Lawvere theory & Lawvere's theorem; see the end of Section~\ref{sec:vi1-projective-structures} \\ \addlinespace[0.35em]
57 & Equivalent conditions for strict generation & See Proposition~\ref{prop:vi1-dense-kan} and the cases following it. Essential surjectivity in b\('\)) and left exactness for filteredness do not suffice. For g) see Proposition~\ref{prop:vi1-star-sufficient} \\ \addlinespace[0.35em]
63 & Which families of objects are base objects of an algebraic theory? Problem three & Those that generate, for small \(\lambda,\rho\) with \textup{(B)}. See Theorem~\ref{thm:vi1-problem-three} \\ \addlinespace[0.35em]
63, NB~1 & Is this property preserved by amalgamated sums? & Yes: Corollary~\ref{cor:vi1-constructions-in-Delta} \\ \addlinespace[0.35em]
63--64, NB~2 & Can all arrows be added first, and then all axioms be imposed? & For the hypotheses and the enlargement of the base, see Correction~\ref{corr:vi1-sources-and-targets} \\ \addlinespace[0.35em]
63, 85, 100 & Does one need axioms which say that arrows are equal? & Yes, if no kernels are prescribed: Proposition~\ref{prop:vi1-equalities-needed} \\ \addlinespace[0.35em]
64 & Characterize the algebraic theories by intrinsic properties & For the size convention and its necessity see Theorem~\ref{thm:vi1-intrinsic-algebraic} \\ \addlinespace[0.35em]
65, 103 & Change of \(\lambda\) & Fully faithful, and an equivalence for morphisms over fixed bases generating the representing category of the target. See Corollary~\ref{cor:vi1-change-of-lambda} \\ \addlinespace[0.35em]
66--67, 104--105 & Limits of structures, functor categories and 2-cartesian squares & Proposition~\ref{prop:vi1-constructions-limits}. For a change of target assume preservation of these limits. For (8.2.3) use generation, as explained after Counterexample~\ref{ce:vi1-faithful-not-generating}. \\ \addlinespace[0.35em]
68--69, 105--107 & Structures defined by projective limits are known from the structures in sets & Right: Proposition~\ref{prop:vi1-structures-in-sets} \\ \addlinespace[0.35em]
70 & No limits: categories, groupoids, preordered sets & Right. The envelopes of a category are the category itself, its fundamental groupoid and the preordered set of its objects \\ \addlinespace[0.35em]
71 & Fractions, inductive limits and added arrows if all small projective limits are prescribed & Right for the first two; for added arrows see Correction~\ref{corr:vi1-complete-theories}(a) \\ \addlinespace[0.35em]
72 & The algebraic theories are represented by the categories with a small strictly cogenerating subcategory & Right if large sets of axioms are admitted; he withdrew it in the lecture: Theorem~\ref{thm:vi1-complete-theories} \\ \addlinespace[0.35em]
72 & Categories of fractions correspond to certain sets of arrows & Right with one more condition: Correction~\ref{corr:vi1-complete-theories}(b) \\ \addlinespace[0.35em]
73--74 & Equivalence with the categories that have inductive limits and a small strictly generating subcategory. Have the arrows to be reversed? & Right: Theorem~\ref{thm:vi1-complete-theories}(c). They have to be reversed if the functors are to commute with inductive limits \\ \addlinespace[0.35em]
74 & Free structures in a topos & Right: Proposition~\ref{prop:vi1-free-structures-in-topoi} \\ \addlinespace[0.35em]
75--76 & Envelopes for projective limits of any types; a category is full in its envelope & For localization use the reflected generators. See Proposition~\ref{prop:vi1-projective-envelope}. For limits of both kinds: Theorem~\ref{thm:vi1-full-in-envelope} \\ \addlinespace[0.35em]
76 & Theorem: for projective limits of any types, the algebraic theories are those that are represented by a category with a small generating subcategory & Right if \(\lambda\) is small: Theorem~\ref{thm:vi1-problem-three}. Not true if all small projective limits are prescribed: see the example \(\Set\) after this theorem \\ \addlinespace[0.35em]
76--77 & Is an ordinary category of fractions enough? & After enlarging the denominators for finite limits or finite products. Not in general for countable products. See after Proposition~\ref{prop:vi1-projective-envelope} \\ \addlinespace[0.35em]
77 & Theories can be constructed in three steps & Not in general: Correction~\ref{corr:vi1-three-steps} \\ \addlinespace[0.35em]
77 & (Cancelled) If \(\lambda\) is small and \(R\) is generated by a small set of objects, is \(R\) small? & Yes, up to equivalence: end of the proof of Theorem~\ref{thm:vi1-problem-three} \\ \addlinespace[0.35em]
78--79 & Finite projective limits and objects of finite presentation & Test the left adjoint. See Proposition~\ref{prop:vi1-models-generators} and Correction~\ref{corr:vi1-finite-presentation-morphisms} \\ \addlinespace[0.35em]
79 & Finite products: which subcategories give the same structures in sets? & Proposition~\ref{prop:vi1-finite-product-theories} \\ \addlinespace[0.35em]
81 & Envelopes for the 2-categories of a list & See the table in Section~\ref{sec:vi1-full-in-envelope} \\ \addlinespace[0.35em]
82--84 & Envelopes, fractions and inductive 2-limits; a category as a theory & Right: Corollary~\ref{cor:vi1-constructions-in-Delta} and formula~\eqref{eq:vi1-theories-yoneda} \\ \addlinespace[0.35em]
85, 99 & Size of the category of constructions and universality of (3.8) & See the universal comparison on p.~\pageref{par:vi1-universal-comparison}. Local smallness can fail by Example~\ref{ex:vi1-simple-groups}. \\ \addlinespace[0.35em]
85--88 & Construction of algebraic theories; does a transfinite construction lead from the base objects to \(R\)? & The first one on scan~88 does not in general (Correction~\ref{corr:vi1-three-steps}); for the full image followed by a marked envelope, use generation and the hypotheses of Theorem~\ref{thm:vi1-problem-three} \\ \addlinespace[0.35em]
88, 102 & Is it enough that morphisms are determined by the base objects? Does it suffice in addition that \(I\to R\) is fully faithful? & No, in both cases: Counterexample~\ref{ce:vi1-faithful-not-generating} \\ \addlinespace[0.35em]
90 & Finite types of projective limits and the relation with analyseurs & Right, and with ``pleinement fid\`ele''. For Lazard see the distinction between positive arities and nonempty models at the end of Section~\ref{sec:vi1-projective-structures}. \\ \addlinespace[0.35em]
91--92 & Dictionaries for theories, categories and topoi & Proposition~\ref{prop:vi1-dictionary} and Theorem~\ref{thm:vi1-finite-limit-dictionary}, with changes; for countable limits see also Proposition~\ref{prop:vi1-uncountable-limits} \\ \addlinespace[0.35em]
101--103 & Questions 5.3, 5.4 and 5.6. Is it enough to speak of the objects that are generated, and not of the arrows? & Yes for small \(\lambda,\rho\) with \textup{(B)}. See Theorem~\ref{thm:vi1-problem-three}, Corollary~\ref{cor:vi1-constructions-in-Delta} \\ \addlinespace[0.35em]
103 & Is \(R\) small if the types are finite in kind and number? & Yes, and it is so for every small \(\lambda\). It is countable if the data are: Theorem~\ref{thm:vi1-exact-envelope}(b) \\ \addlinespace[0.35em]
103--104 & Passage to the opposite categories & Reverse 2-cells on one side. See the end of Section~\ref{sec:vi1-kinds-of-structure} \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~161-3}}\\* \addlinespace[0.35em]
36, 38 & Theories with base objects; the representing category is the category of constructions & Right: formula~\eqref{eq:vi1-theories-yoneda} and Proposition~\ref{prop:vi1-constructions-limits} \\ \addlinespace[0.35em]
44 & Limits in \(T(E)\); a left adjoint; \(R\) as a category of functors on \(S\) & Section~\ref{sec:vi1-projective-structures}, in particular Proposition~\ref{prop:vi1-models-generators}(a) \\ \addlinespace[0.35em]
46 & When is a theory with his two properties represented by a category? What is \(T(f)\)? & Proposition~\ref{prop:vi1-reconstruction} \\
\end{longtable}
}

%% file: 01f_accessible_categories.tex
\chapter{Accessible categories}\label{ch:vi1-accessible}

A group \(G\) is finitely presented if and only if the functor \(\Hom(G,-)\) commutes with filtered inductive limits, and every group is a filtered inductive limit of finitely presented groups. So the large category of all groups is determined by a small one, and a functor that commutes with filtered inductive limits is known if its values on the finitely presented groups are known. In other categories there are too few objects of this kind. In the category of the sheaves of sets on the real line, for example, only the empty sheaf has the property that we have just used for~\(G\): the set of the points at which the stalk of such a sheaf is not empty is open, and it would have to be compact. But one can replace ``finite'' by ``with at most \(\pi\) elements'', where \(\pi\) is an infinite cardinal that depends on the category. Then one finds again, in this example and in very many others, that all objects are obtained in the same way from a small set of objects. Such categories are called \emph{accessible}. The notion helps with questions of existence in which the size of the sets is the only obstacle: whether a functor is representable, whether it has an adjoint, whether a category has a small generating subcategory.

Grothendieck introduces the notion in SGA~4 \cite[I, Section~9]{SGA4}, after a suggestion of Deligne. Scans~55, 56 and 59--62 of cote~161-2 contain a revision of this section \cite[cote~161-2, scans~55, 56, 59--62]{GrothCote161-2}. One finds there a plan with references to its numbers, better definitions, drafts of proofs, and statements and questions that are not in SGA~4. Gabriel and Ulmer studied at the same time the accessible categories in which small inductive limits exist, and called them locally presentable \cite{GabrielUlmer1971}. In 1981 Lair defined accessible categories in general, by the same conditions as Grothendieck on scan~60, and he proved that they are the categories of models of sketches, that is, of the structures that can be defined by projective and inductive limits \cite{Lair1981}. The general theory was developed by Makkai and Par\'e \cite{MakkaiPare1989} and by Ad\'amek and Rosick\'y \cite{AdamekRosicky1994}. We find the following.

\begin{itemize}
  \item \emph{The definition.} On scan~56 he corrects the definition of SGA~4: outside the case in which small inductive limits exist, the right categories are those of the form \(\Ind_\pi(C)\), where \(C\) is a small category. We prove his characterization of these categories (Theorem~\ref{thm:vi1-accessible-equiv}). In one of the two versions of it a condition is missing (Counterexample~\ref{ce:vi1-generating-not-ind}).
  \item \emph{Change of the cardinal.} When \(\pi\) is replaced by a larger cardinal \(\pi'\), there are two ways to say that an object is small. He asks whether they can be different. They can, already in the category of sets, and Theorem~\ref{thm:vi1-change-of-cardinal} describes the pairs of cardinals for which this happens. For the same reason an accessible functor need not transform small objects into small objects for all large cardinals, as he writes, but it does so for arbitrarily large ones (Theorem~\ref{thm:vi1-functors-small-objects}, Counterexample~\ref{ce:vi1-accessible-diagonal}).
  \item \emph{A criterion.} Let \(E\) be a category with small inductive limits and a small dense subcategory. Then \(E\) is accessible if and only if the functor that assigns to a double arrow its kernel is accessible (Theorem~\ref{thm:vi1-kernel-criterion}). This is a corollary in his plan. The proof in SGA~4 requires more of \(E\), and we give another proof.
  \item \emph{His question.} Is every category with small inductive limits and a small dense subcategory accessible? By a theorem of Rosick\'y, Trnkov\'a and Ad\'amek the answer is yes if and only if a principle of set theory holds that cannot be proved, Vop\v enka's principle (Theorem~\ref{thm:vi1-vopenka}). In the margin he gives the opposite of the category of sets as a counterexample, and in his list of examples the opposite of any topos. For nondegenerate Grothendieck topoi the existence of such a small dense subcategory in the opposite category depends on the measurable cardinals. For sets the criterion goes back to Isbell. We prove it for nondegenerate Grothendieck topoi (Theorem~\ref{thm:vi1-codense-topos}).
  \item \emph{Fibered categories.} If the fibers and the inverse image functors of a fibered category over a small category are accessible, then the category of its sections is accessible, and so is that of its cartesian sections (Theorem~\ref{thm:vi1-sections-accessible}). He states the same for the inductive limit and adds that this has to be verified. It is not true: the homotopy category of pointed simplicial sets is such a limit (Counterexample~\ref{ce:vi1-colimit-not-accessible}). For filtered inductive systems of categories the answer depends on set theory (Theorem~\ref{thm:vi1-filtered-colimits}), and for the simplest example we say exactly on what it depends (Proposition~\ref{prop:vi1-eventually-constant}).
  \item \emph{Tensor products.} He notes as something to be proved that two accessible categories with small inductive limits have a tensor product of the same kind. This is Theorem~\ref{thm:vi1-tensor-product}.
\end{itemize}

The conventions are those of Chapter~\ref{ch:vi1-structures}. In particular all categories are \(\mathcal U\)-categories, and a strictly generating subcategory is what is called a dense subcategory today. Cardinals are small and infinite, and \(\pi^+\) denotes the successor of the cardinal~\(\pi\).

\section{Small objects}\label{sec:accessible-categories}

A category \(I\) is \emph{\(\pi\)-large} if every functor \(J\to I\), where \(J\) is a category with at most \(\pi\) arrows, has an inductive cone. This means that there are an object \(i\) of \(I\) and compatible arrows from the objects of the diagram to \(i\). Grothendieck says ``grand devant \(\pi\)'', and uses this for ordered sets. An ordered set is \(\pi\)-large if every subset with at most \(\pi\) elements has an upper bound. For existence and preservation of these inductive limits, with no bound on the size of the small index, it makes no difference whether one admits all categories or only ordered sets. Indeed, for every small \(\pi\)-large category \(I\) there are a small \(\pi\)-large ordered set \(I'\) and a cofinal functor \(I'\to I\). For filtered categories this is SGA~4 \cite[I, 8.1.6]{SGA4}, and the proof remains valid if one takes diagrams with at most \(\pi\) arrows instead of finite diagrams, and the ordinal \(\pi^+\) instead of the ordered set of the natural numbers. An inductive system is \(\pi\)-large if its index category is, and its limit is then called a \(\pi\)-large inductive limit.

A category \(E\) satisfies the condition \(L_\pi\) if small \(\pi\)-large inductive limits exist in \(E\), and it satisfies the condition \(L\) if it satisfies \(L_\pi\) for some~\(\pi\). A functor \(f\colon E\to F\) is \emph{\(\pi\)-accessible} if \(E\) satisfies \(L_\pi\) and \(f\) commutes with small \(\pi\)-large inductive limits. An object \(X\) of \(E\) is \emph{\(\pi\)-accessible} if the functor \(\Hom(X,-)\) is \(\pi\)-accessible, and \(E_\pi\) denotes the full subcategory of the \(\pi\)-accessible objects. A functor or an object is \emph{accessible} if it is \(\pi\)-accessible for some \(\pi\), and then it is \(\pi'\)-accessible for all \(\pi'\ge\pi\). These are the definitions of SGA~4 \cite[I, 9.1--9.3]{SGA4}. Today one says \(\pi^+\)-filtered instead of \(\pi\)-large, and \(\pi^+\)-presentable instead of \(\pi\)-accessible, for objects.

In the category of sets \(\pi\)-large inductive limits commute with projective limits of diagrams with at most \(\pi\) arrows \cite[I, 9.8]{SGA4}. This has a consequence that we shall use all the time \cite[I, 9.9]{SGA4}.

\begin{lemma}\label{lem:vi1-small-limits-accessible}
  Suppose that \(E\) satisfies \(L_\pi\). If \(X\) is the inductive limit of a diagram \((X_j)\) with at most \(\pi\) arrows of \(\pi\)-accessible objects of \(E\), then \(X\) is \(\pi\)-accessible.
\end{lemma}

\begin{proof}
  The functor \(\Hom(X,-)\) is the projective limit of the functors \(\Hom(X_j,-)\), and these commute with small \(\pi\)-large inductive limits.
\end{proof}

Let \(C\) be a small category. We consider \(C\) as a subcategory of \(\widehat C\). Let \(\Ind_\pi(C)\) be the full subcategory of \(\widehat C\) that consists of the small \(\pi\)-large inductive limits of objects of \(C\).

\begin{lemma}\label{lem:vi1-ind-pi}
  Let \(C\) be a small category.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item A presheaf \(X\) on \(C\) belongs to \(\Ind_\pi(C)\) if and only if the category \(C/X\) is \(\pi\)-large.
    \item \(\Ind_\pi(C)\) is stable in \(\widehat C\) under small \(\pi\)-large inductive limits. So it satisfies \(L_\pi\), and the objects of \(C\) are \(\pi\)-accessible in it.
    \item The \(\pi\)-accessible objects of \(\Ind_\pi(C)\) are the direct factors of the objects of \(C\).
  \end{enumerate}
\end{lemma}
\sourcecredit{\cite[cote~161-2, scan~60]{GrothCote161-2}, without proof.}

\begin{proof}
  (a) Every presheaf \(X\) is the inductive limit of the objects of \(C\) over \(C/X\). So the condition is sufficient. Conversely, let \(X=\colim_{i\in I}c_i\), where \(I\) is a \(\pi\)-large ordered set, and let \(j\mapsto(d_j,x_j)\) be a diagram with at most \(\pi\) arrows in \(C/X\). Each element \(x_j\) of \(X(d_j)=\colim_i\Hom(d_j,c_i)\) comes from an arrow \(d_j\to c_i\). Since there are at most \(\pi\) objects \(j\), one can take the same \(i\) for all of them. For every arrow \(j\to k\) of the diagram the arrows \(d_j\to c_i\) and \(d_j\to d_k\to c_i\) have the same image in \(X(d_j)\), and so they become equal if one replaces \(i\) by a larger index. Again one index is sufficient for all arrows of the diagram. Then \(c_i\to X\) is the vertex of an inductive cone.

  (b) Let \(X\) be the limit in \(\widehat C\) of a \(\pi\)-large inductive system \((X_i)\) in \(\Ind_\pi(C)\). By the same argument a diagram with at most \(\pi\) arrows in \(C/X\) comes from a diagram in \(C/X_i\) for some \(i\). There it has an inductive cone, and so it has one in \(C/X\). By (a) \(X\) belongs to \(\Ind_\pi(C)\). For \(c\in C\) the functor \(\Hom(c,-)\) is the evaluation at \(c\), and it commutes with all inductive limits of \(\widehat C\).

  (c) Let \(X\) be \(\pi\)-accessible in \(\Ind_\pi(C)\), and let \(X=\colim c_i\) be a \(\pi\)-large inductive limit of objects of \(C\). The identity of \(X\) factors through some \(c_i\), so \(X\) is a direct factor of \(c_i\). Conversely, a direct factor of a \(\pi\)-accessible object is \(\pi\)-accessible, and we have to see that a direct factor \(X\) in \(\widehat C\) of an object \(c\) of \(C\) belongs to \(\Ind_\pi(C)\). Let \(p\colon c\to c\) be the projector with image \(X\). Then \(X\) is the limit of the inductive system that is indexed by the ordinal \(\pi^+\), has the value \(c\) everywhere, and has \(p\) as transition morphism between any two different indices.
\end{proof}

\begin{theorem}[Grothendieck]\label{thm:vi1-accessible-equiv}
  Let \(E\) be a category that satisfies \(L_\pi\). The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E\) is equivalent to \(\Ind_\pi(C)\) for some small category \(C\);
    \item \(E_\pi\) is equivalent to a small category and strictly generating in \(E\), and for every object \(X\) of \(E\) the category \(E_\pi/X\) is \(\pi\)-large;
    \item there is a small full subcategory \(C\) of \(E\) that consists of \(\pi\)-accessible objects, such that every object of \(E\) is a \(\pi\)-large inductive limit of objects of \(C\).
  \end{enumerate}
  The \(\pi\)-accessible objects are then the direct factors of the objects of \(C\), for every \(C\) as in \textup{(a)} or \textup{(c)}. If small inductive limits exist in \(E\), these conditions are also equivalent to
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,resume]
    \item there is a small set of \(\pi\)-accessible objects of \(E\) that is generating: a morphism \(u\) of \(E\) is an isomorphism if \(\Hom(c,u)\) is bijective for every \(c\) in this set.
  \end{enumerate}
  In this case one can choose \(C\) in \textup{(c)} stable under inductive limits of diagrams with at most \(\pi\) arrows. Then \(E\) is equivalent to the category of the presheaves on \(C\) that transform these inductive limits into projective limits.
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~55, 56, 60--62]{GrothCote161-2}, where the generating subcategory in \textup{(d)} is strictly generating. SGA~4 \cite[I, 9.18]{SGA4} contains the step from \textup{(c)} to \textup{(a)}. For regular cardinals see also Gabriel and Ulmer \cite[Section~7]{GabrielUlmer1971} if small inductive limits exist, and Makkai and Par\'e \cite{MakkaiPare1989} in general. In \textup{(b)} one can replace \(E_\pi\) by a small full subcategory of \(E_\pi\), and in this form the condition is the definition of Lair \cite[Section~1]{Lair1981}.}

\begin{proof}
  (a) implies (b). Let \(E=\Ind_\pi(C)\). By Lemma~\ref{lem:vi1-ind-pi}(c) \(E_\pi\) consists of the direct factors of the objects of \(C\). So it is equivalent to a small category \(D\) that contains \(C\), and the restriction \(\widehat D\to\widehat C\) is an equivalence. It follows that \(E\to\widehat D\) is fully faithful, that is, \(D\) is strictly generating in \(E\) (Proposition~\ref{prop:vi1-dense-kan}), and that the image of every object \(X\) of \(E\) is a \(\pi\)-large inductive limit of objects of \(C\subset D\). By Lemma~\ref{lem:vi1-ind-pi}(a) \(D/X\) is \(\pi\)-large.

  (b) implies (c): one takes for \(C\) a small subcategory of \(E_\pi\) that is equivalent to \(E_\pi\).

  (c) implies (a). The functor \(E\to\widehat C\), \(X\mapsto\Hom(-,X)|_C\), commutes with small \(\pi\)-large inductive limits, because the objects of \(C\) are \(\pi\)-accessible. If \(X=\colim c_i\) is such a limit of objects of \(C\), then \(\Hom_E(X,Y)=\lim Y(c_i)=\Hom_{\widehat C}(X,Y)\) for every \(Y\). So the functor is fully faithful, and its image is \(\Ind_\pi(C)\).

  The description of the \(\pi\)-accessible objects is Lemma~\ref{lem:vi1-ind-pi}(c). It remains to consider (d), which is weaker than (b). Suppose that small inductive limits exist in \(E\), and let \(C_0\) be a set as in (d). We choose a small full subcategory \(C\supset C_0\) of \(E_\pi\) in which every diagram with at most \(\pi\) arrows has a limit that is also its limit in \(E\). It is obtained from \(C_0\) in \(\pi^+\) steps. In each step one adds limits of all diagrams with at most \(\pi\) arrows in the subcategory that has been constructed so far, and one uses Lemma~\ref{lem:vi1-small-limits-accessible}. Since \(\pi^+\) is regular, every such diagram in the union belongs already to one of the steps.

  Let \(X\) be an object of \(E\). The category \(C/X\) is \(\pi\)-large, because in it all diagrams with at most \(\pi\) arrows have an inductive limit. Let \(X'\) be the inductive limit of the objects of \(C\) over \(C/X\), and let \(u\colon X'\to X\) be the canonical morphism. We show that \(\Hom(c,X')\to\Hom(c,X)\) is bijective for \(c\in C\). It is surjective, since every \(x\colon c\to X\) is an object of \(C/X\). Suppose that two morphisms \(c\to X'\) have the same image in \(\Hom(c,X)\). As \(c\) is \(\pi\)-accessible, they come from two arrows \(p,q\colon c\to d\) for some object \((d,y)\) of \(C/X\), and \(yp=yq\). The cokernel \(d\to d'\) of \((p,q)\) belongs to \(C\), and \(y\) factors through it. So \(p\) and \(q\) become equal in \(X'\). Since \(C\) contains \(C_0\), \(u\) is an isomorphism, and we have proved (c).

  Finally let \(C\) be stable under inductive limits of diagrams with at most \(\pi\) arrows, and let \(G\) be a presheaf on \(C\) that transforms them into projective limits. Then such diagrams have limits also in \(C/G\). So \(C/G\) is \(\pi\)-large, and \(G\) belongs to \(\Ind_\pi(C)\), which is equivalent to \(E\). Conversely, the presheaves \(\Hom(-,X)|_C\) transform inductive limits into projective limits.
\end{proof}

\begin{definition}\label{def:vi1-accessible}
  A category is \emph{\(\pi\)-accessible} if it satisfies \(L_\pi\) and the equivalent conditions \textup{(a)}, \textup{(b)}, \textup{(c)}. It is \emph{accessible} if it is \(\pi\)-accessible for some \(\pi\).
\end{definition}

If small inductive limits exist in \(E\), then \(E\) is accessible if and only if it has a small generating set of accessible objects, and these categories are the locally presentable categories of Gabriel and Ulmer \cite[7.1]{GabrielUlmer1971}. On scan~61 Grothendieck proposes to reserve the name \emph{accessible} for these \(E\). SGA~4 requires only that \(E\) has a small generating subcategory of \(\pi\)-accessible objects \cite[I, 9.4]{SGA4}. On scan~56 he requires that this subcategory is strictly generating, and he adds in the margin that this is the right notion if small inductive limits exist in \(E\), and that otherwise the right categories are the categories \(\Ind_\pi(C)\). This is the definition that is used today.

The theorem is stated twice. On scan~60 the last condition in (b) is there, with the remark that it follows from the others if small inductive limits exist. On scan~55 it is missing, and he asks whether the theorem is true if \(E\) only satisfies \(L_\pi\). It is not.

\begin{counterexample}\label{ce:vi1-generating-not-ind}
  Let \(S\) be a set with \(\pi^+\) elements, and let \(E\) be the set of those subsets of \(S\) that have one element or \(\pi^+\) elements, ordered by inclusion. Then \(E\) satisfies \(L_\pi\), and \(E_\pi\) is small and strictly generating, but \(E\) is not \(\pi\)-accessible.
\end{counterexample}

\begin{proof}
  The union of a \(\pi\)-large family of elements of \(E\) belongs to \(E\), because the sets with one element in such a family are all equal if all its members have one element. So \(E\) satisfies \(L_\pi\), and the sets with one element are \(\pi\)-accessible. A subset \(A\) with \(\pi^+\) elements is the union of a family \((A_\xi)\), \(\xi<\pi^+\), of subsets with \(\pi^+\) elements that is strictly increasing. So \(A\) is not \(\pi\)-accessible. It is the least upper bound in \(E\) of its subsets with one element. Therefore \(E_\pi\) is strictly generating. But the category \(E_\pi/A\) is discrete with \(\pi^+\) objects, and it is not \(\pi\)-large.
\end{proof}

For small categories the notion is trivial. We shall need this in Section~\ref{sec:vi1-fibred-accessible}.

\begin{corollary}\label{cor:vi1-small-accessible}
  Let \(C\) be a small category, and let \(\pi\) be greater than the number of arrows of~\(C\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Every object of \(\Ind_\pi(C)\) is a direct factor of an object of \(C\).
    \item \(C\) is accessible if and only if every projector in \(C\) has an image. In this case \(C\) satisfies \(L_\pi\), and every functor from \(C\) to another category is \(\pi\)-accessible.
  \end{enumerate}
\end{corollary}
\sourcecredit{The criterion in \textup{(b)} is due to Makkai and Par\'e \cite{MakkaiPare1989}. For \(\infty\)-categories see \cite[Corollary~5.4.3.6]{LurieHTT}, with the statement on functors.}

\begin{proof}
  (a) Let \(X=\colim c_i\) be a \(\pi\)-large inductive limit of objects of \(C\). For \(c\in C\) the set \(X(c)\) has at most as many elements as \(C\) has arrows. Otherwise there would be a subset of \(X(c)\) with at most \(\pi\) elements that still has more elements than \(C\) has arrows, and this subset would be in the image of \(\Hom(c,c_i)\) for one~\(i\). So \(C/X\) has at most \(\pi\) arrows. As it is \(\pi\)-large, its identity functor has an inductive cone. This cone consists of an object \((d,y)\) of \(C/X\) and of compatible arrows \((c,x)\to(d,y)\) for all objects \((c,x)\). They define a morphism \(s\colon X\to d\) with \(ys=\id_X\).

  (b) In a category that satisfies \(L_\pi\) every projector has an image, by the argument in the proof of Lemma~\ref{lem:vi1-ind-pi}(c). Conversely, if every projector in \(C\) has an image, then \(\Ind_\pi(C)\) is equivalent to \(C\) by (a). Let \(X\) be the limit of a \(\pi\)-large inductive system \((X_i)\) in \(C\), with canonical morphisms \(q_i\colon X_i\to X\) and transition morphisms \(t_{ij}\). The identity of \(X\) factors as \(q_{i_0}s\) for some \(i_0\) and some \(s\colon X\to X_{i_0}\). For \(i\ge i_0\) let \(s_i=t_{i_0i}s\). For every \(i\) there is an index \(j\) with \(s_jq_i=t_{ij}\), because both morphisms have the same composite with \(q_j\). These equations are preserved by every functor \(f\), and they imply that \(f(X)\) is the inductive limit of the \(f(X_i)\).
\end{proof}

\section{Change of the cardinal}\label{sec:vi1-change-of-cardinal}

Let \(E\) be a \(\pi\)-accessible category and \(\pi'>\pi\). Is \(E\) also \(\pi'\)-accessible, and which objects of \(E\) are \(\pi'\)-accessible? There is an obvious candidate. Let \(C\) be a small full subcategory as in Theorem~\ref{thm:vi1-accessible-equiv}(c). Following scan~60 we denote by \(\mathrm{Fil}^{\pi'}(E)\) the full subcategory of the objects that are limits of inductive systems in \(C\) indexed by \(\pi\)-large ordered sets with at most \(\pi'\) elements. The answers depend on the following relation between the two cardinals.

We write \(\pi\trianglelefteq\pi'\) if \(\pi\le\pi'\) and if for a set \(S\) with \(\pi'\) elements there is a set of at most \(\pi'\) subsets of \(S\), each with at most \(\pi\) elements, such that every subset of \(S\) with at most \(\pi\) elements is contained in one of them.

\begin{lemma}\label{lem:vi1-sharply}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item One has \(\pi\trianglelefteq\pi\), and \(\pi\trianglelefteq\pi'\trianglelefteq\pi''\) implies \(\pi\trianglelefteq\pi''\).
    \item If \(\pi'^{\,\pi}=\pi'\), then \(\pi\trianglelefteq\pi'\). In particular \(\pi\trianglelefteq2^\rho\) for all \(\rho\ge\pi\). Moreover \(\pi\trianglelefteq\pi^+\).
    \item If \(\pi<\pi'\) and if \(\pi'\) is the sum of at most \(\pi\) cardinals that are smaller than \(\pi'\), then \(\pi\trianglelefteq\pi'\) does not hold. For example \(\aleph_0\trianglelefteq\aleph_\omega\) does not hold.
  \end{enumerate}
\end{lemma}
\sourcecredit{For the regular cardinals \(\pi^+\) and \(\pi'^+\) this is the relation of Makkai and Par\'e \cite[2.3]{MakkaiPare1989}; see Beke and Rosick\'y \cite[Section~2]{BekeRosicky2012}.}

\begin{proof}
  (a) Let \(S\) have \(\pi''\) elements. One takes at most \(\pi''\) subsets \(T\) with at most \(\pi'\) elements for the relation \(\pi'\trianglelefteq\pi''\), and in each \(T\) at most \(\pi'\) subsets for the relation \(\pi\trianglelefteq\pi'\).

  (b) There are \(\pi'^{\,\pi}\) subsets with at most \(\pi\) elements. In the ordinal \(\pi^+\) every subset with at most \(\pi\) elements is contained in one of the \(\pi^+\) segments \(\{\eta:\eta<\xi\}\), \(\xi<\pi^+\), and these have at most \(\pi\) elements.

  (c) Let \(\pi'=\sum_{k\in K}\pi_k\) with \(|K|\le\pi\) and \(\pi_k<\pi'\), and let \((A_\alpha)_{\alpha<\pi'}\) be a family of subsets of \(S\) with at most \(\pi\) elements. We write the set of the indices \(\alpha\) as a union of sets \(M_k\) with \(\pi_k\) elements. The union of the \(A_\alpha\) with \(\alpha\in M_k\) has fewer than \(\pi'\) elements, so there is an element \(s_k\) of \(S\) that is not in it. The set of the \(s_k\) has at most \(\pi\) elements, and it is not contained in any \(A_\alpha\).
\end{proof}

So for a small set of cardinals \(\pi_k\) there are arbitrarily large cardinals \(\pi'\) with \(\pi_k\trianglelefteq\pi'\) for all \(k\), and there are also arbitrarily large cardinals \(\pi'\) for which \(\pi\trianglelefteq\pi'\) does not hold. The next lemma is the reason why the relation appears.

\begin{lemma}\label{lem:vi1-closing-off}
  Let \(\pi<\pi'\) and \(\pi\trianglelefteq\pi'\). Let \(I\) be a \(\pi\)-large ordered set, and let at most \(\pi'\) maps \(I^n\to I\) be given, where \(n\) may be any natural number that depends on the map. The subsets \(J\) of \(I\) that have at most \(\pi'\) elements, are \(\pi\)-large and are stable under these maps form a \(\pi'\)-large ordered set for the inclusion, and \(I\) is their union.
\end{lemma}

\begin{proof}
  It is sufficient to prove that every subset \(A\) of \(I\) with at most \(\pi'\) elements is contained in such a \(J\). We define an increasing family \((A_\xi)\), \(\xi<\pi^+\), of subsets with at most \(\pi'\) elements, beginning with \(A_0=A\), and we take the union of the preceding sets if \(\xi\) is a limit ordinal. Given \(A_\xi\), we choose at most \(\pi'\) subsets of \(A_\xi\) with at most \(\pi\) elements such that every subset of \(A_\xi\) with at most \(\pi\) elements is contained in one of them. We choose an upper bound in \(I\) of each of them, and we obtain \(A_{\xi+1}\) if we add these upper bounds and the values of the given maps on \(A_\xi\). Let \(J\) be the union of all \(A_\xi\). A subset of \(J\) with at most \(\pi\) elements is contained in some \(A_\xi\), because \(\pi^+\) is regular, and so it has an upper bound in \(A_{\xi+1}\).
\end{proof}

\begin{theorem}\label{thm:vi1-change-of-cardinal}
  Let \(E\) be a \(\pi\)-accessible category, let \(C\) be as in Theorem~\textup{\ref{thm:vi1-accessible-equiv}(c)}, and let \(\pi'>\pi\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The objects of \(\mathrm{Fil}^{\pi'}(E)\) are \(\pi'\)-accessible. In particular every object of \(E\) is accessible.
    \item If \(\pi\trianglelefteq\pi'\), then \(E\) is \(\pi'\)-accessible and \(\mathrm{Fil}^{\pi'}(E)=E_{\pi'}\).
    \item Conversely, let \(E\) be the category of sets, and let \(C\) consist of the sets with at most \(\pi\) elements. If \(\mathrm{Fil}^{\pi'}(E)=E_{\pi'}\), then \(\pi\trianglelefteq\pi'\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scan~60]{GrothCote161-2} for \textup{(a)}, and for \textup{(b)} if \(\pi'=2^\rho\) with \(\rho\ge\pi\); compare SGA~4 \cite[I, 9.16, 9.17]{SGA4}. For regular cardinals \textup{(b)} is due to Makkai and Par\'e \cite[2.3.10, 2.3.11]{MakkaiPare1989}; see \cite[Section~2]{BekeRosicky2012}. For the passage between the regular ranks \(\pi^+\) and \((\pi')^+\), see Lack and Tendas \cite[Theorem~2.3 and Corollary~2.5]{LackTendas2023Virtual}. The countable-cofinality argument and the distinction between the two kinds of index set on scans~60--62 are also discussed by GPT-6 Astra \cite[entries 068--069]{CardinalNotes161} and in its comparison of 26~November 2026.}

\begin{proof}
  (a) follows from Lemma~\ref{lem:vi1-small-limits-accessible}, since a \(\pi\)-accessible object is \(\pi'\)-accessible.

  (b) Let \(X=\colim_{i\in I}c_i\) be an object of \(E\), where the \(c_i\) belong to \(C\) and \(I\) is a \(\pi\)-large ordered set, and let \(\mathcal J\) be the set of the \(\pi\)-large subsets \(J\) of \(I\) with at most \(\pi'\) elements. For \(J\in\mathcal J\) let \(X_J=\colim_{i\in J}c_i\). By Lemma~\ref{lem:vi1-closing-off} \(\mathcal J\) is \(\pi'\)-large with union \(I\), so \(X\) is the limit of the \(\pi'\)-large inductive system of the \(X_J\), which belong to \(\mathrm{Fil}^{\pi'}(E)\). By (a) and Theorem~\ref{thm:vi1-accessible-equiv} \(E\) is \(\pi'\)-accessible.

  Now let \(X\) be \(\pi'\)-accessible. Its identity factors through some \(X_{J_0}\). We enlarge \(J_0\) until \(X_J\) becomes isomorphic to \(X\). Let \(p_J\colon X_J\to X\) be the canonical morphism, let \(t_{JJ'}\) be the transition morphisms, and let \(s_0\colon X\to X_{J_0}\) be a morphism with \(p_{J_0}s_0=\id\). For \(J\supset J_0\) put \(s_J=t_{J_0J}s_0\). Then \(p_Js_J=\id\), and the endomorphisms \(s_Jp_J\) and \(\id\) of \(X_J\) have the same composite with \(p_J\). As \(X_J\) is \(\pi'\)-accessible, there is a \(J'\supset J\) in \(\mathcal J\) with \(t_{JJ'}s_Jp_J=t_{JJ'}\). In this way we construct an increasing family \((J_\xi)\), \(\xi<\pi^+\), in \(\mathcal J\), such that \(J_{\xi+1}\) is a \(J'\) for \(J=J_\xi\), and such that \(J_\xi\) contains all preceding sets if \(\xi\) is a limit ordinal. Let \(J\) be the union of the \(J_\xi\). It has at most \(\pi'\) elements and is \(\pi\)-large, because \(\pi^+\) is regular. So \(X_J\) belongs to \(\mathrm{Fil}^{\pi'}(E)\). On \(X_{J_\xi}\) the morphism \(s_Jp_J\) is the composite of \(t_{J_\xi J_{\xi+1}}s_{J_\xi}p_{J_\xi}=t_{J_\xi J_{\xi+1}}\) with \(X_{J_{\xi+1}}\to X_J\). So \(s_Jp_J=\id\), and \(X\) is isomorphic to~\(X_J\).

  (c) A set \(X\) with \(\pi'\) elements is \(\pi'\)-accessible. So it is the limit of a \(\pi\)-large system \((c_i)_{i\in I}\) of sets with at most \(\pi\) elements, where \(I\) has at most \(\pi'\) elements. Every subset of \(X\) with at most \(\pi\) elements is contained in the image of some \(c_i\). So the images of the \(c_i\) show that \(\pi\trianglelefteq\pi'\).
\end{proof}

\begin{correction}[161-2, scans~55, 60, 61]\label{corr:vi1-filtrations}
  On scan~60 the margin asks whether \(\mathrm{Fil}^{\pi'}(E)\) can differ from \(E_{\pi'}\). By (c) and Lemma~\ref{lem:vi1-sharply}(c) this is possible in the category of sets, for arbitrarily large cardinals \(\pi'\). A set with \(\aleph_\omega\) elements is not the limit of an \(\aleph_0\)-large inductive system of countable sets with at most \(\aleph_\omega\) members. So the statement on scan~55 that the two are equal for all large \(\pi'\), and the note in the margin of scan~60 according to which they are equal if small inductive limits exist in \(E\), have to be restricted to suitable cardinals, for example to those of the form \(2^\rho\). SGA~4 has this restriction \cite[I, 9.17]{SGA4}.

  He also states, on scans~60 and~61, that the \(\mathrm{Fil}^{\pi'}(E)\) form a cardinal filtration of \(E\) in the sense of SGA~4 \cite[I, 9.12]{SGA4} if small inductive limits exist in \(E\). This requires that every object \(X\) is a \(\pi'\)-large inductive limit of objects of \(\mathrm{Fil}^{\pi'}(E)\), for every \(\pi'\). In the example this is not so for a set \(X\) with \(\aleph_\omega\) elements and \(\pi'=\aleph_\omega\). It would be a direct factor of a set \(\colim c_i\) in \(\mathrm{Fil}^{\pi'}(E)\), and then the intersections of \(X\) with the images of the \(c_i\) would show that \(\aleph_0\trianglelefteq\aleph_\omega\). His proof works with subsets of the index set that are only filtered, and the limits over such subsets need not belong to \(\mathrm{Fil}^{\pi'}(E)\).
\end{correction}

The difficulty disappears if one admits filtered index sets, as he does on scan~62. This requires that filtered inductive limits exist in \(E\).

\begin{proposition}\label{prop:vi1-filtered-limits-all-cardinals}
  Let \(E\) be a category in which small filtered inductive limits exist, and let \(C\) be a small full subcategory of \(E\) that consists of \(\pi\)-accessible objects, such that every object of \(E\) is a filtered inductive limit of objects of \(C\). Then \(E\) is \(\pi'\)-accessible for every \(\pi'\ge\pi\), and \(E_{\pi'}\) consists of the limits of the inductive systems in \(C\) that are indexed by filtered ordered sets with at most \(\pi'\) elements.
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~60, 62]{GrothCote161-2}, if small inductive limits exist in \(E\). The first statement is due to Beke and Rosick\'y \cite[Proposition~4.1]{BekeRosicky2012} in the general case.}

\begin{proof}
  The limits that are described in the proposition are \(\pi'\)-accessible by Lemma~\ref{lem:vi1-small-limits-accessible}. Let \(X=\colim_{i\in I}c_i\), where \(I\) is a filtered ordered set and the \(c_i\) belong to \(C\). Every subset of \(I\) with at most \(\pi'\) elements is contained in a filtered subset with at most \(\pi'\) elements: one adds upper bounds of all pairs, and repeats this \(\aleph_0\) times. So the filtered subsets with at most \(\pi'\) elements form a \(\pi'\)-large ordered set, and we can continue as in the proof of Theorem~\ref{thm:vi1-change-of-cardinal}(b). It is now sufficient to construct an increasing sequence \((J_n)\) with \(n\in\mathbb N\), because the union of a sequence of filtered subsets is filtered.
\end{proof}

By Theorem~\ref{thm:vi1-accessible-equiv}(d) this applies to all accessible categories in which small inductive limits exist. So these categories are \(\pi'\)-accessible for all large \(\pi'\), as he says on scan~60. On scan~62 he deduces also that the category \(C/X\) has a cofinal subset with at most \(\pi'\) elements if \(X\) is \(\pi'\)-accessible. This does not follow. If \(C\) consists of the countable sets, and \(X\) is a set with \(\aleph_\omega\) elements, then \(X\) is a filtered inductive limit of \(\aleph_\omega\) finite sets, but \(C/X\) has no cofinal set of \(\aleph_\omega\) objects.

\begin{proposition}\label{prop:vi1-cardinal-filtration}
  Let \(E\) be a \(\pi\)-accessible category in which small inductive limits exist.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The subcategories \(E_{\pi'}\), \(\pi'\ge\pi\), form a cardinal filtration of \(E\) in the sense of SGA~4. In particular, if \(\pi''\ge\pi'\ge\pi\), then every object of \(E_{\pi''}\) is the limit of an inductive system in \(E_{\pi'}\) that is indexed by a \(\pi'\)-large ordered set with at most \(\pi''^{\,\pi'}\) elements.
    \item If \(E\) is the category of sets, one can replace \(\pi''^{\,\pi'}\) by \(\pi''\) if and only if \(\pi'\trianglelefteq\pi''\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~55, 56, 61]{GrothCote161-2}. The sharper estimate in \textup{(b)} is proposed in condition (c) on scan~56 and queried on scan~61. A proof of \textup{(a)} is announced there and deleted.}

\begin{proof}
  (a) By Proposition~\ref{prop:vi1-filtered-limits-all-cardinals} \(E\) is \(\pi'\)-accessible for every \(\pi'\ge\pi\). So \(E_{\pi'}\) is equivalent to a small category, and every object of \(E\) is a \(\pi'\)-large inductive limit of objects of \(E_{\pi'}\). By Lemma~\ref{lem:vi1-small-limits-accessible} \(E_{\pi'}\) is stable under limits that are indexed by ordered sets with at most \(\pi'\) elements. It remains to prove the statement on \(X\in E_{\pi''}\). Let \(\rho=\pi''^{\,\pi'}\). Then \(\rho^{\pi'}=\rho\), so \(\pi'\trianglelefteq\rho\), and \(\rho>\pi'\). As \(X\) belongs to \(E_\rho\), Theorem~\ref{thm:vi1-change-of-cardinal}(b), applied to the \(\pi'\)-accessible category \(E\) and to \(\rho\), gives the statement.

  (b) If \(\pi''=\pi'\), take the one-term system with value \(X\) and use Lemma~\ref{lem:vi1-sharply}(a). For \(\pi''>\pi'\) the two implications are Theorem~\ref{thm:vi1-change-of-cardinal}(b) and (c), with a skeleton of the sets of cardinal at most \(\pi'\) as \(C\).
\end{proof}

\hypertarget{viafiltrationlevels}{\emph{The two levels of a filtration.}}
In SGA~4, I, Definition~9.12(c), p.~150, the last sentence has \(X\in\mathrm{Filt}^{\pi'}\) in our notation, at the same level as the terms of its presentation \cite{SGA4}. At that level a constant diagram with one term suffices. The proof of 9.16 on p.~155 and the end of the proof of 9.24 on p.~177 use the estimate for \(X\in\mathrm{Filt}^{\pi''}\), where \(\pi''\geq\pi'\). It is this estimate, with bound \((\pi'')^{\pi'}\), that appears in the margin of scan~61. On scan~56 the proposed bound is already \(\pi''\).

One can see the force of the change in the category of sets. Take countable sets, including the finite sets, at level \(\aleph_0\), and all sets of cardinal at most \(2^\nu\) at each level \(\nu>\aleph_0\). Each level is essentially small and closed under filtered inductive limits with at most \(\nu\) terms, by counting the members of the disjoint union. Every set is the union of its subsets of cardinal at most \(\nu\), a \(\nu\)-large system. Thus the same-level conditions hold. But if \(\nu=2^{\aleph_0}\), a set of size \(2^\nu\) at that level cannot be obtained from countable sets in \(\nu^{\aleph_0}=\nu\) terms. The estimate between levels excludes precisely this difficulty in the upper inclusion of 9.16.1. Proposition~\ref{prop:vi1-cardinal-filtration} proves it for the filtration by accessible objects under the hypotheses there.

\emph{The first level.} For the other inclusion in (9.16.1) the size of the index matters in a different way. Write \(F^\nu\) for the levels of a filtration as in SGA~4, starting at \(\pi_0\). If \(X\in E_\nu\), its identity factors through a term of its \(\nu\)-large presentation in \(F^\nu\). To conclude that \(X\in F^\nu\) we need closure under direct factors. For \(\nu>\pi_0\) use the proof of Grothendieck and Verdier \cite[I, Lemma~9.16.2, pp.~155--156]{SGA4}. On the ordinal \(\pi_0^+\) put that term at every index and the corresponding projector on each strict transition. Every cocone map is fixed by the projector, by comparison with a later index. Hence all the maps agree and factor uniquely through \(X\). This ordered set is \(\pi_0\)-large and has at most \(\nu\) elements, so 9.12(b) applies.

At \(\nu=\pi_0\) any ordered set satisfying both bounds has a greatest element. The inductive limit is the last term. Grothendieck singles out this difficulty in the margin of manuscript p.~177 of \emph{Les D\'erivateurs} \cite[scan~261, Lemma~4.7.9.1, ed.~p.~60, n.~76]{GrothendieckDerivateursXVIII}. As GPT-6.2 Astra (OpenAI, ChatGPT Work, max) observes on scan~261, the lemma assumes \(\pi>\pi_0\). Take the filtration of sets by cardinality and omit the singletons at the first level only, as in the example by Codex in Tome~VI.B \cite[p.~2437]{VIBCovers118}. The levels are essentially small. Closure in 9.12(b) follows at the first level from the last term and above it by counting the disjoint union. For a set with at least two elements take its subsets of cardinal at most \(\nu\) that belong to the level. Their union is the set and they form a \(\nu\)-large order by union, enlarging a singleton when necessary. Use the empty set itself for the empty set. At the first level present a singleton by two points with a fixed constant map on strict transitions over \(\pi_0^+\). Even the estimate between levels holds. For an object at level \(\mu\geq\nu\) there are at most \(\mu^\nu\) subsets in the presentation, and in the exceptional case \(\pi_0^+\leq\mu\). Yet the missing singleton is a direct factor of the pair and is \(\pi_0\)-accessible.

Hence, when \(F^{\pi_0}\subset E_{\pi_0}\) as required to start (9.16.1) there, the lower inclusion at that level is equivalent to closure under direct factors. Indeed, \(E_{\pi_0}\) itself is closed under direct factors. This applies in particular to Proposition~\ref{prop:vi1-cardinal-filtration}, and the powers of two in 9.17 lie strictly above the first level. The choice of indices in XVIII, 4.7.1(b), is significant here \cite[scan~246, ed.~p.~53]{GrothendieckDerivateursXVIII}. With arbitrary \(\pi_0\)-large categories of at most \(\pi_0\) arrows in the closure condition one gets direct factors even at the first level. Indeed, take one object with endomorphisms \(1,e\), where \(e^2=e\). The components \(e\) give an inductive cone on every diagram in this category. Sending \(e\) to the projector gives its image as inductive limit \cite[on ms.~p.~167]{DirectedNotes157}.

We come to the functors. A functor \(f\colon E\to F\) between \(\pi\)-accessible categories that is \(\pi\)-accessible and satisfies \(f(E_\pi)\subset F_\pi\) is determined by the functor \(f_\pi\colon E_\pi\to F_\pi\) between categories that are equivalent to small ones, and every functor \(E_\pi\to F_\pi\) is obtained in this way. On scan~55 he states that for a given accessible functor this situation is reached for all large cardinals.

\begin{theorem}\label{thm:vi1-functors-small-objects}
  Let \(f\colon E\to F\) be an accessible functor between accessible categories.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item There is a cardinal \(\pi_0\) such that for all \(\pi\) with \(\pi_0\trianglelefteq\pi\) the categories \(E\) and \(F\) and the functor \(f\) are \(\pi\)-accessible and \(f(E_\pi)\subset F_\pi\).
    \item If small filtered inductive limits exist in \(E\) and in \(F\) and if \(f\) commutes with them, there is a \(\pi_0\) such that this holds for all \(\pi\ge\pi_0\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\textup{(a)} is the uniformization theorem of Makkai and Par\'e \cite[2.5.1]{MakkaiPare1989}; see Lack and Tendas \cite[Corollary~2.6]{LackTendas2023Virtual} and compare SGA~4 \cite[I, 9.14]{SGA4}. \textup{(b)} is due to Beke and Rosick\'y \cite[Proposition~4.3]{BekeRosicky2012}.}

\begin{proof}
  (a) By Theorem~\ref{thm:vi1-change-of-cardinal}(b) and Lemma~\ref{lem:vi1-sharply} there is a cardinal \(\sigma\) such that \(E\), \(F\) and \(f\) are \(\sigma\)-accessible. The category \(E_\sigma\) is equivalent to a small category, and every object of \(F\) is accessible. So there is a cardinal \(\pi_0\) with \(\sigma\trianglelefteq\pi_0\) and \(f(E_\sigma)\subset F_{\pi_0}\). Let \(\pi_0\trianglelefteq\pi\). Then \(\sigma\trianglelefteq\pi\), so \(E\), \(F\) and \(f\) are \(\pi\)-accessible. If \(\pi=\sigma\), then \(\pi_0=\sigma\), and there is nothing to prove. If \(\pi>\sigma\), then every object \(X\) of \(E_\pi\) is the limit of a \(\sigma\)-large inductive system \((X_i)\) in \(E_\sigma\) with at most \(\pi\) members. So \(f(X)\) is the limit of the \(f(X_i)\), which are \(\pi\)-accessible, and by Lemma~\ref{lem:vi1-small-limits-accessible} it is \(\pi\)-accessible.

  (b) Let \(E\) be \(\sigma\)-accessible, and let \(C\) be a small full subcategory of \(E_\sigma\) such that all objects of \(E\) are \(\sigma\)-large inductive limits of objects of \(C\). By Proposition~\ref{prop:vi1-filtered-limits-all-cardinals} there is a \(\pi_0\ge\sigma\) such that \(F\) is \(\pi\)-accessible for all \(\pi\ge\pi_0\), and we can suppose that \(f(C)\subset F_{\pi_0}\). For \(\pi\ge\pi_0\) an object \(X\) of \(E_\pi\) is a filtered inductive limit of at most \(\pi\) objects \(c_i\) of \(C\). So \(f(X)=\colim f(c_i)\) is \(\pi\)-accessible.
\end{proof}

\begin{counterexample}\label{ce:vi1-accessible-diagonal}
  Let \(\pi\) be the sum of a sequence of cardinals that are smaller than \(\pi\), for example \(\pi=\aleph_\omega\). There are arbitrarily large cardinals with this property.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(f(X)=X^{\mathbb N}\) from the category of sets to itself is \(\aleph_0\)-accessible, but it does not transform \(\pi\)-accessible objects into \(\pi\)-accessible objects.
    \item Let \(E\) be the category of the \(\aleph_0\)-large ordered sets, with the maps \(h\) for which \(x\le y\) is equivalent to \(h(x)\le h(y)\) as morphisms. It is \(\aleph_0\)-accessible. If \(\pi\ge2^{\aleph_0}\), it is not \(\pi\)-accessible.
  \end{enumerate}
\end{counterexample}
\sourcecredit{For \textup{(a)} see Beke and Rosick\'y \cite[Remark~3.2]{BekeRosicky2012} and \cite[entry 066 and the two cardinal counterexamples]{CardinalNotes161} on scan~55. The category in \textup{(b)} is that of Makkai and Par\'e \cite[2.3]{MakkaiPare1989}; see \cite[Section~2]{BekeRosicky2012}.}

\begin{proof}
  (a) A sequence of elements of an \(\aleph_0\)-large inductive limit comes from one stage. So \(f\) is \(\aleph_0\)-accessible. By Theorem~\ref{thm:vi1-accessible-equiv} the \(\pi\)-accessible sets are those with at most \(\pi\) elements. If \(X\) has \(\pi\) elements, then \(X^{\mathbb N}\) has more than \(\pi\) elements. Indeed, let \(\pi=\sum\pi_n\) with \(\pi_n<\pi\), and let a family of \(\pi\) sequences be given, which we write as a union of families \(M_n\) with \(\pi_n\) members. For every \(n\) there is an element \(x_n\) of \(X\) that is not the \(n\)-th member of any sequence in \(M_n\), and the sequence \((x_n)\) does not belong to the given family.

  (b) The union of an \(\aleph_0\)-large family of \(\aleph_0\)-large ordered sets is \(\aleph_0\)-large, so \(E\) satisfies \(L_{\aleph_0}\). A countable ordered set with a largest element is \(\aleph_0\)-accessible in \(E\), and the countable subsets with a largest element of an \(\aleph_0\)-large ordered set \(X\) form an \(\aleph_0\)-large family with union \(X\). So \(E\) is \(\aleph_0\)-accessible.

  Suppose that \(E\) is \(\pi\)-accessible. Let \(S\) be a set with \(\pi\) elements, and let \(X\) be the ordered set of the countable subsets of \(S\). Since \(X\) is a \(\pi\)-large inductive limit of \(\pi\)-accessible objects, there is a \(\pi\)-accessible suborder \(Y\) of \(X\) that contains all subsets with one element. As \(Y\) is \(\aleph_0\)-large, every countable subset of \(S\) is contained in an element of \(Y\). By Lemma~\ref{lem:vi1-sharply}(c) \(Y\) has more than \(\pi\) elements. For \(z\in Y\) the set \(h(z)=\{y\in Y:y\le z\}\) consists of subsets of a countable set, so it has at most \(2^{\aleph_0}\le\pi\) elements. The map \(h\) is a morphism from \(Y\) to the ordered set of the subsets of \(Y\) with at most \(\pi\) elements. This ordered set is the union of the \(\pi\)-large family of the ordered sets \(P(A)\) of all subsets of \(A\), where \(A\) is a subset of \(Y\) with at most \(\pi\) elements, and \(P(A)\) belongs to \(E\) because it has a largest element. As \(Y\) is \(\pi\)-accessible, there is an \(A\) with \(h(z)\subset A\) for all \(z\in Y\). Since \(z\in h(z)\), this implies \(Y=A\), which is a contradiction.
\end{proof}

So the corollary on scan~55, according to which \(f(E_\pi)\subset F_\pi\) for all \(\pi\ge\pi_0\), is not true in general, and neither is the statement in the same place that \(E\) is \(\pi\)-accessible for all \(\pi\ge\pi_0\). In SGA~4 he has \(f(\mathrm{Fil}^\pi(E))\subset\mathrm{Fil}^{\pi^{\pi_0}}(F)\) for all \(\pi\ge\pi_0\), and an inclusion as in the corollary only for \(\pi=2^\rho\) \cite[I, 9.14]{SGA4}. What he says there about the restriction of accessible functors to \(E_\pi\) is right.

\begin{corollary}\label{cor:vi1-accessible-functors}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(E\) be a \(\pi\)-accessible category and \(F\) any category. The restriction to \(E_\pi\) is a fully faithful functor from the category of the \(\pi\)-accessible functors \(E\to F\) to the category of all functors \(E_\pi\to F\). If \(F\) satisfies \(L_\pi\), it is an equivalence.
    \item Let \(f\colon E\to F\) be a functor between accessible categories. It is accessible if and only if there is a small full subcategory \(C\) of \(E\) such that \(f(X)=\colim_{(c,x)\in C/X}f(c)\) for all objects \(X\) of \(E\).
  \end{enumerate}
\end{corollary}
\sourcecredit{\cite[cote~161-2, scan~55]{GrothCote161-2}; compare SGA~4 \cite[I, 9.19, 9.20]{SGA4}.}

\begin{proof}
  Let \(C\) be a small full subcategory of \(E_\pi\), let \(h\colon C\to F\) be a functor, and suppose that the limits \(\overline h(X)=\colim_{(c,x)\in C/X}h(c)\) exist. For \(z\in F\) one has \(\Hom(\overline h(X),z)=\Hom_{\widehat C}(\Hom(-,X)|_C,\Hom(h(-),z))\). The functor \(X\mapsto\Hom(-,X)|_C\) commutes with \(\pi\)-large inductive limits, because \(C\subset E_\pi\). So \(\overline h\) is \(\pi\)-accessible. For (a) we apply this to a small category \(C\) that is equivalent to \(E_\pi\). Every object \(X\) of \(E\) is the limit of the \(\pi\)-large inductive system of the objects of \(C\) over \(C/X\). So a \(\pi\)-accessible functor \(f\) is \(\overline h\) for \(h=f|_C\), and the morphisms \(f\to g\) of such functors correspond to the morphisms of their restrictions. If \(F\) satisfies \(L_\pi\), then \(\overline h\) exists for all \(h\). In (b) the condition is necessary by (a) and Theorem~\ref{thm:vi1-functors-small-objects}(a), and it is sufficient because every small subcategory \(C\) of \(E\) is contained in \(E_\pi\) for some \(\pi\).
\end{proof}

\section{A criterion with kernels}\label{sec:vi1-kernel-criterion}

Let \(E\) be a category in which small inductive limits exist, and let \(C\) be a small strictly generating full subcategory of \(E\). By Proposition~\ref{prop:vi1-dense-kan} the functor \(E\to\widehat C\), \(X\mapsto\Hom(-,X)|_C\), is fully faithful and has a left adjoint~\(L\). We consider \(E\) as a full subcategory of \(\widehat C\). Small projective limits exist in \(E\), and they are the limits in \(\widehat C\). An inductive limit in \(E\) is obtained by applying \(L\) to the limit in \(\widehat C\). Conversely, let \(E\) be a full subcategory of a category \(\widehat C\) such that the inclusion has a left adjoint. Then small inductive limits exist in \(E\), and the images of the objects of \(C\) form a strictly generating subcategory. All this is on scan~59, and then he asks: is \(E\) accessible? He reformulates the question as follows.

\begin{lemma}\label{lem:vi1-accessible-stable}
  For \(E\) and \(C\) as above the following are equivalent: \(E\) is accessible; the objects of \(C\) are accessible in \(E\); there is a cardinal \(\pi\) such that \(E\) is stable in \(\widehat C\) under small \(\pi\)-large inductive limits.
\end{lemma}
\sourcecredit{\cite[cote~161-2, scan~59]{GrothCote161-2}.}

\begin{proof}
  If \(E\) is accessible, then all its objects are accessible (Theorem~\ref{thm:vi1-change-of-cardinal}(a)). If the objects of \(C\) are \(\pi\)-accessible in \(E\) and \(Y\) is the limit in \(E\) of a \(\pi\)-large inductive system \((Y_i)\), then \(\colim_iY_i(c)\to Y(c)\) is bijective for all \(c\in C\), so \(Y\) is also the limit in \(\widehat C\). If \(E\) is stable under \(\pi\)-large inductive limits, then the objects of \(C\) are \(\pi\)-accessible in \(E\), and \(E\) is accessible by Theorem~\ref{thm:vi1-accessible-equiv}(d).
\end{proof}

We shall see in Section~\ref{sec:vi1-vopenka} that the question cannot be decided. But there is a simple condition under which the answer is yes. In \(\widehat C\) kernels commute with filtered inductive limits. So if \(E\) is accessible, the functor \(\Ker\), which assigns to a double arrow of \(E\) its kernel, is accessible. On scan~56 Grothendieck states that this necessary condition is also sufficient.

\begin{theorem}\label{thm:vi1-kernel-criterion}
  Let \(E\) be a category in which small inductive limits exist, with a small strictly generating subcategory. Then \(E\) is accessible if and only if the functor \(\Ker\), from the category of the double arrows of \(E\) to \(E\), is accessible.
\end{theorem}
\sourcecredit{\cite[cote~161-2, scan~56]{GrothCote161-2}, as a corollary of SGA~4 \cite[I, 9.11]{SGA4}, where the hypotheses are stronger; see Remark~\textup{\ref{rem:vi1-kernel-criterion}}. We did not find the statement elsewhere.}

The idea of the proof is this. Let \((Y_i)\) be a \(\kappa\)-large inductive system in \(E\) for a large cardinal \(\kappa\), let \(P\) be its limit in \(\widehat C\), and let \(Y=L(P)\) be its limit in \(E\). We have to show that \(P=Y\). Let \(D\) be a presheaf with at most \(\kappa\) elements that is contained in \(P\). Then the inclusion of \(D\) factors through one of the \(Y_i\), and the morphism \(D\to Y_i\) extends to \(L(D)\). So if \(L(D)\to Y\) is injective, then \(L(D)\) is contained in \(P\). One has to see that the presheaves \(L(D)\) are subobjects of \(Y\), and that they cover \(Y\). This is where the hypothesis on kernels is used. It is applied to inductive systems of split monomorphisms, and these are obtained from subpresheaves \(D\) that are pure in the following sense.

Let \(A\) be a small category and \(F\) a presheaf on \(A\). By the number of elements of \(F\) we mean the cardinal of the disjoint union of the sets \(F(a)\). Let \(\lambda\) be a cardinal that is at least equal to the number of arrows of \(A\). A subpresheaf \(D\) of \(F\) is \emph{\(\lambda\)-pure} if for every subpresheaf \(B\) of \(F\) with at most \(\lambda\) elements there is a morphism \(D\cup B\to D\) that is the identity on~\(D\).

\begin{lemma}\label{lem:vi1-pure}
  Every set of at most \(2^\lambda\) elements of \(F\) is contained in a \(\lambda\)-pure subpresheaf of \(F\) with at most \(2^\lambda\) elements.
\end{lemma}
\sourcecredit{A case of the theorem of Ad\'amek and Rosick\'y on pure subobjects in accessible categories \cite[Theorem~2.33]{AdamekRosicky1994}, as it is quoted by Positselski and Rosick\'y \cite{PositselskiRosicky2017}.}

\begin{proof}
  Let \(\kappa=2^\lambda\). We construct an increasing family \((D_\xi)\), \(\xi<\lambda^+\), of subpresheaves with at most \(\kappa\) elements, beginning with the one that is generated by the given set, and we take unions at the limit ordinals. Given \(D_\xi\), we consider the subpresheaves \(A'\) of \(D_\xi\) with at most \(\lambda\) elements, and for each of them the inclusions \(A'\subset B\) in presheaves with at most \(\lambda\) elements, up to isomorphism. There are at most \(\kappa^\lambda=\kappa\) pairs \((A',B)\). If there is a morphism \(B\to F\) that is the identity on \(A'\), we choose one and add its image to \(D_\xi\). In this way we obtain \(D_{\xi+1}\). Let \(D\) be the union of all \(D_\xi\), and let \(B\subset F\) be a subpresheaf with at most \(\lambda\) elements. Then \(A'=B\cap D\) is contained in some \(D_\xi\), as \(\lambda^+\) is regular. So there is a morphism \(B\to D\) that is the identity on \(B\cap D\). Together with the identity of \(D\) it defines a morphism \(D\cup B\to D\).
\end{proof}

\begin{lemma}\label{lem:vi1-split-systems}
  Suppose that small inductive limits exist in \(E\) and that \(\Ker\) is \(\pi\)-accessible. Let \((X_i)\) be a small \(\pi\)-large inductive system in \(E\), and let \(u_i\colon X\to X_i\) be compatible morphisms, each of which has a retraction \(r_i\). Then \(X\to\colim X_i\) is the kernel of a double arrow. In particular it is a monomorphism.
\end{lemma}

\begin{proof}
  The morphism \(u_i\) is the kernel of the two canonical morphisms \(X_i\rightrightarrows X_i\amalg_XX_i\). Indeed, if they have the same composite with \(z\colon Z\to X_i\), then the morphism \((u_ir_i,\id)\colon X_i\amalg_XX_i\to X_i\) shows that \(u_ir_iz=z\), so \(z\) factors through \(u_i\). The limit of these double arrows is the double arrow \(\overline X\rightrightarrows\overline X\amalg_X\overline X\), where \(\overline X=\colim X_i\). Since \(\Ker\) commutes with this limit, its kernel is \(X\to\overline X\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi1-kernel-criterion}]
  We have already seen that the condition is necessary. Suppose that \(\Ker\) is \(\pi\)-accessible, let \(\lambda\ge\pi\) be at least equal to the number of arrows of \(C\), and let \(\kappa=2^\lambda\). We show that \(E\) is stable in \(\widehat C\) under small \(\kappa\)-large inductive limits. By Lemma~\ref{lem:vi1-accessible-stable} this is sufficient.

  Let \((Y_i)\) be such a system in \(E\), \(P\) its limit in \(\widehat C\), \(Y=L(P)\), and \(\eta\colon P\to Y\) the canonical morphism. A morphism of presheaves on \(C\) is the same as a presheaf on the product of \(C\) and the ordered set \(\{0<1\}\). So we can consider pure subpresheaves of \(\eta\). Such a subpresheaf \(D\) consists of \(D_0\subset P\) and \(D_1\subset Y\) with \(\eta(D_0)\subset D_1\). By Lemma~\ref{lem:vi1-pure} every set of at most \(\kappa\) elements of \(P\) and of \(Y\) is contained in a \(\lambda\)-pure \(D\) with at most \(\kappa\) elements. We fix a \(\lambda\)-pure \(D\) with at most \(\kappa\) elements, and we show that
  \[
    L(D_0)\to L(D_1)\ \text{is an isomorphism, and}\ L(D_1)\to Y\ \text{is a monomorphism.}
  \]

  Let \(\mathcal B\) be the set of the subpresheaves \(B=(B_0,B_1)\) of \(\eta\) with at most \(\lambda\) elements. For the inclusion it is \(\lambda\)-large, and so it is \(\pi\)-large. The unions of the \(D_0\cup B_0\) and of the \(D_1\cup B_1\) are \(P\) and \(Y\). For every \(B\) there is a morphism \(D\cup B\to D\) that is the identity on \(D\). It gives retractions of the morphisms
  \[
    L(D_0)\to L(D_0\cup B_0),\qquad L(D_1)\to L(D_1\cup B_1),\qquad T\to T_B,
  \]
  where \(T=L(D_1)\amalg_{L(D_0)}L(D_1)\) and \(T_B=L(D_1\cup B_1)\amalg_{L(D_0\cup B_0)}L(D_1\cup B_1)\), and the sums are formed in \(E\). As \(L\) commutes with inductive limits, the limits of the three inductive systems in \(E\) are \(L(P)=Y\), \(L(Y)=Y\) and \(Y\amalg_YY=Y\). By Lemma~\ref{lem:vi1-split-systems} the morphisms
  \[
    L(D_0)\to Y,\qquad L(D_1)\to Y,\qquad T\to Y
  \]
  are kernels of double arrows. The first one is the composite of \(v\colon L(D_0)\to L(D_1)\) with the second one, which is a monomorphism. So \(v\) is also the kernel of a double arrow. The two canonical morphisms \(L(D_1)\rightrightarrows T\) have the same composite with \(T\to Y\), and \(T\to Y\) is a monomorphism. Hence they are equal, and this means that \(v\) is an epimorphism. An epimorphism that is the kernel of a double arrow is an isomorphism.

  Since \(D_0\) has at most \(\kappa\) elements and the system \((Y_i)\) is \(\kappa\)-large, the inclusion \(D_0\to P\) factors through a morphism \(g\colon D_0\to Y_i\) for some \(i\). As \(Y_i\) belongs to \(E\), \(g\) extends to a morphism \(g'\colon L(D_0)\to Y_i\). The composite of \(g'\) with \(Y_i\to P\) and with \(\eta\) is the canonical morphism \(L(D_0)\to Y\), because both have the same restriction to~\(D_0\).

  Let \(y\in Y(c)\). We choose \(D\) such that \(y\in D_1(c)\). The image of \(y\) in \(L(D_1)(c)=L(D_0)(c)\) is an element \(y'\) whose image in \(Y(c)\) is \(y\). So \(y\) is the image under \(\eta\) of the element of \(P(c)\) that is defined by \(g'(y')\), and \(\eta\) is surjective. Let \(p,q\in P(c)\) with \(\eta(p)=\eta(q)\). We choose \(D\) such that \(p,q\in D_0(c)\). The images of \(p\) and \(q\) in \(L(D_0)(c)\) have the same image in \(Y(c)\), so they are equal, because \(L(D_0)\to Y\) is a monomorphism. The composite \(D_0\to L(D_0)\to Y_i\to P\), in which the second morphism is \(g'\), is the inclusion of \(D_0\). So \(p=q\), and \(\eta\) is injective. Therefore \(P=Y\) belongs to~\(E\).
\end{proof}

\begin{remark}\label{rem:vi1-kernel-criterion}
  On scan~56 the small subcategory \(C\) is supposed to generate \(E\) by universal strict epimorphisms: for every object \(X\) and every morphism \(X'\to X\) the family of the \(c\times_XX'\to X'\), for all arrows \(c\to X\) with \(c\in C\), is strictly epimorphic. This is no restriction. Every arrow \(d\to X'\) with \(d\in C\) factors through \(d\times_XX'\). So the sieve of the arrows that factor through one of the \(c\times_XX'\) contains all arrows \(d\to X'\) with \(d\in C\). A compatible family of morphisms from the objects of this sieve to an object \(Z\) defines a morphism \(X'\to Z\), since \(C\) is strictly generating, and this morphism gives back the whole family, since \(C\) is generating. So the sieve is strictly epimorphic.

  In SGA~4 \cite[I, 9.11]{SGA4} it is supposed that all small strictly epimorphic families of \(E\) are universally strictly epimorphic, or a similar condition, and it is only required that \(E\) satisfies \(L\). On scan~56 he replaces this condition by the condition on \(C\), and he keeps the condition \(L\). The resulting general assertion is equivalent to Vop\v enka's principle by Theorem~\ref{thm:vi1-vopenka}(d) and the argument after its proof.

  One cannot replace ``strictly generating'' by ``generating''. The distinction already occurs in Hirata's example \cite[Theorem~III.1.1 and §§III.2--3, pp.~17--19]{Hirata2026}. We check the kernel condition and show exactly which finite limit causes trouble in Proposition~\ref{prop:vi1-exact-limits-accessible} below.

  Give a set two distinct marked points \(b,c\) and a small ordinal as rank, or just \(b\) and rank \(\infty\), above all ordinals. Maps cannot lower rank. They preserve \(b\), and send \(c\), when present, to \(c\) at equal rank and to \(b\) at a higher rank. A map out of the three-point object of rank zero amounts to the choice of one element, the image of the unmarked point. This object generates in the sense of Theorem~\ref{thm:vi1-accessible-equiv}(d). Indeed, a bijective map cannot raise rank, since that would identify the marks. Monomorphisms are injections for the same test, so a filtered inductive system of monomorphisms has constant rank. Its inductive limit is computed on sets, with the inherited marks.

  For a nonempty sum take the supremum of the ranks, identify all the \(b\)'s and collapse to \(b\) the second marks from strictly lower ranks. Identify the second marks at the supremum, adjoining one if the supremum is not attained. The two-point object of rank zero is initial. For a cokernel of a double arrow take the quotient set of the target. If its marks coalesce, raise its rank by one and adjoin a new \(c\). In each case the rule for maps forces the image of any new mark, which proves the universal property. This gives all small inductive limits.

  In a filtered inductive limit the rank is the supremum of the ranks. If attained, restrict to the cofinal part of that rank. Otherwise the underlying set is the ordinary filtered inductive limit with one new second mark. All the previous second marks have already become basepoints. Again the image of the new mark is forced. Thus no small family can give all objects by filtered inductive limits. Its ordinal ranks have a small bound, and any diagram using rank \(\infty\) has limit of rank \(\infty\). This proves nonaccessibility directly.

  A kernel of a double arrow is the ordinary equalizer with the rank and marks of the source. It commutes with filtered inductive limits. Indeed equality of the images of an old element is witnessed at a stage, as it is in sets, and a new second mark occurs on both sides exactly when the source ranks have no maximum.

  Products have the ordinary product set and the smaller rank. The basepoint is the pair of basepoints. For an ordinal rank the second mark projects to the second mark at that rank and to the basepoint in any factor of greater rank. The one-point object of rank \(\infty\) is final. Write \(X_\alpha\) for the two-point object of rank \(\alpha\). For any \(\pi\) put \(\delta=\pi^+\). The ordered set of ordinals \(\alpha<\delta\) is \(\pi\)-large. The canonical map
  \[
    \colim_{\alpha<\delta}(X_\alpha\times X_\delta)
       \longrightarrow
    \Bigl(\colim_{\alpha<\delta}X_\alpha\Bigr)\times X_\delta
       =X_\delta\times X_\delta
  \]
  misses \((c,b)\). The old points have first coordinate \(b\), and the new point goes to \((c,c)\). Thus even a binary product can fail the required commutation.
\end{remark}

In the examples on scan~56 of cote~161-2 Grothendieck strikes out the restriction to abelian categories. Retaining the small inductive limits of the preceding corollary, we can indeed treat any category with finite projective limits, exact filtered inductive limits and a small generating family. This includes the abelian case and the case of topoi in SGA~4 \cite[I, 9.11.3]{SGA4}.

\begin{proposition}\label{prop:vi1-exact-limits-accessible}
  Let \(E\) be a category in which small inductive limits and finite projective limits exist, and suppose that \(E\) has a small generating subcategory. If there is a \(\pi\) such that finite projective limits commute with \(\pi\)-large inductive limits in \(E\), then \(E\) is accessible.
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~56]{GrothCote161-2} and SGA~4 \cite[I, 9.11.3]{SGA4} for the two examples. For abelian categories see Positselski and Rosick\'y \cite[Theorem~2.2]{PositselskiRosicky2017}. Compare also B\"orger and Tholen \cite[Corollary~4.4]{BoergerTholen1991}, where a condition is given under which every small generating subcategory is strictly generating.}

\begin{proof}
  Let \(C\) be a small full subcategory that is generating and stable under inductive limits of diagrams with at most \(\pi\) arrows. By Theorem~\ref{thm:vi1-kernel-criterion} we have to show that \(C\) is strictly generating. Let \(X\) be an object of \(E\). The category \(C/X\) is \(\pi\)-large. Let \(X'\) be the inductive limit of the objects \(c_i\) of \(C\) over \(C/X\), where \(i=(c_i,x_i)\), let \(q_i\colon c_i\to X'\) be the canonical morphisms, and \(u\colon X'\to X\) the morphism that is defined by the~\(x_i\).

  Let \(p,p'\) be the projections of \(K_i=c_i\times_Xc_i\) to \(c_i\). We claim that \(q_ip=q_ip'\). Let \(z\colon d\to K_i\) be a morphism with \(d\in C\). Then \(x_ipz=x_ip'z\), so \(x_i\) factors through the cokernel \(c_i\to c_j\) of \((pz,p'z)\). This cokernel is in \(C\), and it is an arrow of \(C/X\). Hence \(q_ipz=q_ip'z\). So \(\Hom(d,\Ker(q_ip,q_ip'))=\Hom(d,K_i)\) for all \(d\in C\), and since \(C\) is generating, the kernel is equal to \(K_i\).

  By hypothesis \(X'\times_XX'\) is the inductive limit of the \(K_i\). So its two projections to \(X'\) are equal, and \(u\) is a monomorphism. The map \(\Hom(d,X')\to\Hom(d,X)\) is surjective for \(d\in C\) by the definition of \(X'\). So it is bijective, and \(u\) is an isomorphism.
\end{proof}

It is not sufficient in the proposition that the functors \(\Hom(c,-)\), for \(c\) in a small subcategory, are jointly faithful. An example is the category of the sets \(X\) with a family of subsets \(R_\alpha(X)\), indexed by all small ordinals \(\alpha\). Small inductive and projective limits exist in it, and finite projective limits commute with filtered inductive limits. The set with one element for which all \(R_\alpha\) are empty represents the functor ``underlying set''. But the category has no small generating subcategory. A set \(X\) with one element and empty \(R_\alpha(X)\) can be mapped to the set \(X'\) with one element for which only \(R_\beta(X')\) is not empty. The map \(\Hom(c,X)\to\Hom(c,X')\) is bijective except if \(R_\alpha(c)\) is not empty exactly for \(\alpha=\beta\). So one needs at least one object \(c\) for every ordinal~\(\beta\).

Pure subpresheaves give also the following theorem, which contains the examples (b) and (c) of scan~59.

\begin{theorem}[Ad\'amek and Rosick\'y]\label{thm:vi1-reflective}
  Let \(C\) be a small category, and let \(E\) be a full subcategory of \(\widehat C\) that is stable under small projective limits and, for some \(\pi\), under small \(\pi\)-large inductive limits. Then the inclusion \(E\to\widehat C\) has a left adjoint, small inductive limits exist in \(E\), and \(E\) is accessible.
\end{theorem}
\sourcecredit{\cite[Theorem~2.48]{AdamekRosicky1994}, as quoted by Hirata \cite[Section~XIII.1]{Hirata2026}.}

\begin{proof}
  Let \(\lambda\ge\pi\) be at least equal to the number of arrows of \(C\). Let \(Y\) be an object of \(E\) and \(D\) a \(\lambda\)-pure subpresheaf of \(Y\). We show that \(D\) belongs to \(E\). Let \(\mathcal B\) be the ordered set of the subpresheaves of \(Y\) with at most \(\lambda\) elements, and for \(B\in\mathcal B\) let \(r_B\colon D\cup B\to D\) be a morphism that is the identity on \(D\). The presheaf
  \[
    W=\colim_{B_0\in\mathcal B}\ \prod_{B\supset B_0}Y,
  \]
  in which the transition morphisms are the projections, belongs to \(E\). We define a morphism \(Y\to W\) by assigning to an element \(y\) the class of the family \((r_B(y))\), where \(B\) contains~\(y\). The other morphism \(Y\to W\) that we consider assigns to \(y\) the class of the constant family~\((y)\). An element \(y\) has the same image under both if and only if \(r_B(y)=y\) for all large \(B\), and this means that \(y\) belongs to \(D\). So \(D\) is the kernel of a double arrow \(Y\rightrightarrows W\), and it belongs to~\(E\).

  Let \(F\) be a presheaf on \(C\). We may suppose that \(F\) has at most \(2^\lambda\) elements. By Lemma~\ref{lem:vi1-pure} every morphism from \(F\) to an object of \(E\) factors through an object of \(E\) with at most \(2^\lambda\) elements. Up to isomorphism there is only a small set of such objects. As \(E\) is stable under small projective limits, the inclusion has a left adjoint \(L\) by Freyd's criterion. So small inductive limits exist in \(E\). The objects \(L(c)\), \(c\in C\), are \(\pi\)-accessible, since \(\Hom(L(c),Y)=Y(c)\), and they are generating. By Theorem~\ref{thm:vi1-accessible-equiv}(d) \(E\) is accessible.
\end{proof}

\begin{corollary}\label{cor:vi1-limits-imply-colimits}
  In an accessible category in which small projective limits exist, small inductive limits exist as well.
\end{corollary}
\sourcecredit{Known; see \cite[Corollary~2.47]{AdamekRosicky1994}.}

\begin{proof}
  Such a category is equivalent to \(\Ind_\pi(C)\) for a small category \(C\). This is a full subcategory of \(\widehat C\) that is stable under \(\pi\)-large inductive limits, and under small projective limits, because it contains~\(C\).
\end{proof}

\section{Representable functors and adjoint functors}\label{sec:vi1-representable-accessible}

A functor \(F\) with values in the category of sets is pro-representable if it is a small filtered inductive limit of functors \(\Hom(X_i,-)\). A functor \(f\colon E\to E'\) has a left pro-adjoint if the functors \(X\mapsto\Hom(Y,f(X))\) are pro-representable for all objects \(Y\) of \(E'\). On scan~55 he gives criteria for categories \(E\) that are accessible and in which small inductive limits exist. We state them with one additional condition on~\(E'\).

\begin{theorem}\label{thm:vi1-representable-accessible}
  Let \(E\) be an accessible category in which small inductive limits exist, and let \(E'\) be a category.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Small projective limits exist in \(E\). A functor \(E^\op\to\Set\) is representable if and only if it transforms small inductive limits of \(E\) into projective limits. A functor \(E\to E'\) has a right adjoint if and only if it commutes with small inductive limits.
    \item A functor \(E\to\Set\) is pro-representable if and only if it is accessible and left exact. It is representable if and only if it is accessible and commutes with small projective limits.
    \item Let \(f\colon E\to E'\) be accessible and left exact, and suppose that every object of \(E'\) is accessible. Then \(f\) has a left pro-adjoint. If \(f\) commutes with small projective limits, it has a left adjoint.
    \item Suppose that \(E'\) is accessible. If \(f\colon E\to E'\) has a left pro-adjoint, then \(f\) is accessible and left exact. If \(f\) has a left adjoint, then \(f\) is accessible and commutes with small projective limits.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~55, 59]{GrothCote161-2}; compare SGA~4 \cite[I, 8.13.2--8.13.4, 9.5]{SGA4}. In \textup{(c)} and \textup{(d)} he makes no hypothesis on~\(E'\).}

\begin{proof}
  (a) \(E\) has a small strictly generating subcategory, and we have seen at the beginning of Section~\ref{sec:vi1-kernel-criterion} that small projective limits exist in \(E\). The second statement is Theorem~\ref{thm:vi1-complete-theories}(b), and it implies the third one.

  (b) A functor \(\Hom(X,-)\) is accessible for every object \(X\) of \(E\), by Theorem~\ref{thm:vi1-change-of-cardinal}(a), and it is left exact. Both properties are preserved by small filtered inductive limits of functors. So the conditions are necessary. Let \(F\colon E\to\Set\) be accessible and left exact. We choose \(\pi\) such that \(E\) and \(F\) are \(\pi\)-accessible. The category of the pairs \((X,x)\) with \(x\in F(X)\) is cofiltered. Let \(X\) be the limit of a \(\pi\)-large inductive system \((X_i)\) in \(E_\pi\). Then every \(x\in F(X)\) comes from some \(F(X_i)\). So the pairs \((X,x)\) with \(X\in E_\pi\), which form a small set up to isomorphism, are coinitial, and \(F\) is pro-representable \cite[I, 8.3.3]{SGA4}. If \(F\) commutes with small projective limits, it is even representable \cite[I, 8.12.8.1]{SGA4}.

  (c) For \(Y\in E'\) the functor \(X\mapsto\Hom(Y,f(X))\) is accessible and left exact, and it commutes with small projective limits if \(f\) does. So (c) follows from (b).

  (d) The functors \(X\mapsto\Hom(Y,f(X))\) are accessible and left exact by (b). So \(f\) is left exact, and it commutes with small projective limits if these functors are representable. Let \(M\) be a small generating set of accessible objects of \(E'\). We choose \(\pi\) such that \(E'\) satisfies \(L_\pi\), and the objects \(Y\) of \(M\) and the functors \(\Hom(Y,f(-))\), \(Y\in M\), are \(\pi\)-accessible. If \(X=\colim X_i\) is a \(\pi\)-large inductive limit in \(E\), then \(\Hom(Y,\colim f(X_i))\to\Hom(Y,f(X))\) is bijective for \(Y\in M\). So \(\colim f(X_i)\to f(X)\) is an isomorphism.
\end{proof}

Is the word ``accessible'' necessary in~(b)? For functors that commute with small projective limits this depends on \(E\). It is superfluous if \(E\) is a topos, because a topos has a small cogenerating set of objects, and one can apply Freyd's special adjoint functor theorem. For the category of groups it is necessary; see the example of Bass in the following correction. For left exact functors it depends on set theory, already if \(E\) is the category of sets. If there are arbitrarily large measurable cardinals, there is a left exact functor from \(\Set\) to \(\Set\) that is not accessible, by an example of Reiterman. On the other hand it is consistent with the usual axioms that for every small category \(C\) all left exact functors \(\widehat C\to\Set\) are pro-representable. This is a theorem of Ad\'amek, Koubek and Trnkov\'a, and for the category of sets it is due to Blass and Donder \cite[Section~1, Corollary~1.1]{AdamekKoubekTrnkova2001}. Every accessible functor between accessible categories satisfies the solution set condition of the adjoint functor theorem. By a theorem of Rosick\'y and Tholen the converse of this statement is equivalent to Vop\v enka's principle, which we shall meet in the next section \cite{RosickyTholen1995}.

\begin{correction}[161-2, scan~55]\label{corr:vi1-adjoint-target}
  His corollary says that a functor \(f\colon E\to E'\) has a left adjoint if and only if it is accessible and commutes with small projective limits, for an arbitrary category \(E'\), and similarly for pro-adjoints. Neither implication is true in this generality. On scan~59, where \(E'\) is a category of presheaves, the statement is right.

  (i) The inclusion of the category of sets in the category \(\Ind(\Set)\) of all small filtered inductive systems of sets has a left adjoint, which assigns to a system its limit. It is not accessible: a set \(X\) with more than \(\pi\) elements is the \(\pi\)-large inductive limit of its subsets with at most \(\pi\) elements, but this is not so in \(\Ind(\Set)\), since the identity of \(X\) does not factor through one of them.

  (ii) Let \(E\) be the category of groups. By an example of Bass, there is a functor \(F\colon E\to\Set\) that commutes with small projective limits and is not representable \cite[I, 8.12.9]{SGA4}: an element of \(F(X)\) is a family of homomorphisms \(G_j\to X\), where \(G_j\) runs through all small simple groups up to isomorphism. We add to \(E\) one object \(Y\), and we put \(\Hom(Y,X)=F(X)\) and \(\Hom(X,Y)=\emptyset\) for \(X\in E\), and \(\Hom(Y,Y)=\{\id\}\). Let \(E'\) be this category. The inclusion \(E\to E'\) commutes with small projective limits. It also commutes with small inductive limits over nonempty index categories, because there are no morphisms from an object of \(E\) to \(Y\). So it is accessible. But the functor \(\Hom(Y,-)=F\) is not pro-representable. By (b) it would be accessible, and then each functor \(\Hom(G_j,-)\) would be \(\pi\)-accessible for one \(\pi\) that does not depend on \(j\), since it is a direct factor of~\(F\). As \(G_j\) is the \(\pi\)-large inductive limit of its subgroups with at most \(\pi\) elements, it would have at most \(\pi\) elements. But there are simple groups of every infinite cardinality, for example the groups \(\mathrm{PSL}_2(k)\) for infinite fields~\(k\).
\end{correction}

We can now treat the examples of scan~59. Let \(T\) be a kind of structure that is given by projective limits. We suppose that it is given by a small category \(R\) and a small set \(\Sigma\) of projective cones in \(R\) with small index categories. For a category \(D\) let \(T(D)\) be the category of the functors \(R\to D\) that transform the cones of \(\Sigma\) into projective limits. By Theorem~\ref{thm:vi1-complete-theories}(d) all algebraic theories for small projective limits in the sense of Chapter~\ref{ch:vi1-structures} are of this form. A morphism \(T\to T'\) is given by a functor \(R'\to R\) that transforms the cones of \(\Sigma'\) into cones of~\(\Sigma\).

\begin{corollary}\label{cor:vi1-structures-accessible}
  Let \(D\) and \(D'\) be accessible categories in which small inductive limits exist.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Small inductive limits exist in \(T(D)\), and \(T(D)\) is accessible.
    \item If \(T\to T'\) is a morphism, then \(T(D)\to T'(D)\) has a left adjoint.
    \item If \(D\to D'\) is accessible and commutes with small projective limits, then \(T(D)\to T(D')\) has a left adjoint.
  \end{enumerate}
\end{corollary}
\sourcecredit{\cite[cote~161-2, scan~59]{GrothCote161-2}, with the consequences \textup{(b)} and \textup{(c)} in the margin.}

\begin{proof}
  By Lemma~\ref{lem:vi1-accessible-stable} \(D\) is a full subcategory of a category \(\widehat C\) that is stable under small projective limits and under \(\pi\)-large inductive limits. We can choose \(\pi\) so large that the index categories of the cones of \(\Sigma\) have at most \(\pi\) arrows. Then \(T(D)\) is a full subcategory of the category of all functors \(R\to\widehat C\), which are the presheaves on \(R^\op\times C\), and it is stable under small projective limits and under \(\pi\)-large inductive limits. So (a) follows from Theorem~\ref{thm:vi1-reflective}. These limits are calculated in \(D\) for every object of \(R\). Hence the functors in (b) and (c) are accessible and commute with small projective limits, and we can apply Theorem~\ref{thm:vi1-representable-accessible}(c).
\end{proof}

\section{Is every category with a small dense subcategory \mbox{accessible}?}\label{sec:vi1-vopenka}

We return to the question of scan~59. The answer depends on the following statement on the universe~\(\mathcal U\).
\begin{enumerate}[label=\textup{(V)},leftmargin=2.8em]
  \item For every small category \(A\) and every family \((M_\alpha)\) of presheaves on \(A\) that is indexed by the small ordinals there are \(\alpha<\beta\) and a morphism \(M_\alpha\to M_\beta\).
\end{enumerate}
If one admits all sets as small sets, this is Vop\v enka's principle. It cannot be proved from the usual axioms of set theory, and it is consistent with them if they are consistent with the existence of huge cardinals; see the introduction of \cite{ColimitDense2020}. If (V) is not true, there are families of presheaves with very few morphisms. We shall use such a family twice, and we first give it a convenient form.

\begin{lemma}\label{lem:vi1-rigid-family}
  Suppose that \textup{(V)} is not true. Then there are a small category \(A\) with an object \(o\), a family \((A_i)\) of presheaves on \(A\) indexed by the small ordinals, and regular cardinals \(\delta_i\), strictly increasing in \(i\), such that
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item the identities are the only morphisms between presheaves of the family;
    \item \(A_i(o)\) is the set of the ordinals smaller than \(\delta_i\), and there are an object \(e\) of \(A\) and two arrows \(o\rightrightarrows e\) such that \(A_i(e)\) is the set of the pairs \((\xi,\eta)\) with \(\xi<\eta<\delta_i\), with the two projections to \(A_i(o)\). No arrow of \(A\) except the identity starts at \(e\).
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let \((M_\alpha)\) be a family of presheaves on a small category \(A_0\) without a morphism \(M_\alpha\to M_\beta\) for \(\alpha<\beta\). For every cardinal \(\kappa\) there is up to isomorphism only a small set of presheaves with at most \(\kappa\) elements. So the number of elements of \(M_\alpha\) is unbounded, and if we pass to a subfamily \((M_i)\), it is infinite and strictly increasing. Let \(\delta_i\) be the successor of the number of elements of \(M_i\). We choose a surjective map \(\varepsilon_i\) from the set of the ordinals \(\xi<\delta_i\) to the set of the elements of~\(M_i\), and for every small limit ordinal \(\beta\) of cofinality \(\aleph_0\) a strictly increasing sequence \((\beta(n))\) with limit~\(\beta\). Let \(A_i\) consist of the presheaf \(M_i\), the set of the ordinals \(\xi<\delta_i\), the set of the pairs \(\xi<\eta\), for every \(n\in\mathbb N\) the set of the pairs \((\beta(n),\beta)\), and for every object \(a\) of \(A_0\) the set of the pairs \((\xi,m)\) with \(m\in M_i(a)\) and \(\varepsilon_i(\xi)=m\). Together with the projections these data form a presheaf on a small category \(A\) that is obtained from \(A_0\) by adding objects and arrows.

  Let \(h\colon A_i\to A_j\) be a morphism. It contains a morphism \(M_i\to M_j\), so \(i\ge j\). It also contains a strictly increasing map from the ordinals smaller than \(\delta_i\) to those smaller than \(\delta_j\), which we denote also by \(h\). Such a map satisfies \(h(\xi)\ge\xi\), so \(\delta_i\le\delta_j\) and \(i=j\). Suppose that \(h(\xi_0)\ne\xi_0\) for some \(\xi_0\). Then \(\xi_{n+1}=h(\xi_n)\) defines a strictly increasing sequence, and its limit \(\beta\) is smaller than \(\delta_i\), because \(\delta_i\) is regular and uncountable. For \(\xi<\beta\) one has \(h(\xi)<\beta\). For every \(n\) the pair \((h(\beta(n)),h(\beta))\) is again one of the pairs that belong to \(n\). So \(h(\beta)\) is a limit ordinal of cofinality \(\aleph_0\), and it is the limit of its sequence \((h(\beta))(n)=h(\beta(n))\). It follows that \(h(\beta)\le\beta\), so \(h(\beta)=\beta\), and \(h(\beta(n))=\beta(n)\) for all \(n\). Let \(n\) be such that \(\beta(n)\ge\xi_0\). Then \(\beta(n)=h^m(\beta(n))\ge h^m(\xi_0)=\xi_m\) for all \(m\), which contradicts \(\beta(n)<\beta\). So \(h(\xi)=\xi\) for all \(\xi\). Let \(m\in M_i(a)\), and let \(\varepsilon_i(\xi)=m\). Since \(h\) respects the pair \((\xi,m)\), one has \(h(m)=\varepsilon_i(\xi)=m\). So \(h\) is the identity.
\end{proof}

\begin{theorem}\label{thm:vi1-vopenka}
  The following are equivalent:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item the statement \textup{(V)} is true;
    \item if \(C\) is a small category and \(E\) a full subcategory of \(\widehat C\) that contains \(C\) and satisfies the condition \(L\), then the inclusion \(E\to\widehat C\) is accessible;
    \item every category in which small inductive limits exist and that has a small strictly generating subcategory is accessible;
    \item if a category \(E\) satisfies the condition \(L\), has kernels of double arrows and fiber products, an accessible functor \(\Ker\), and a small strictly generating subcategory, then every object of \(E\) is accessible;
    \item every full subcategory of an accessible category such that the inclusion has a left adjoint is accessible.
  \end{enumerate}
\end{theorem}
\sourcecredit{\textup{(c)} is the question on \cite[cote~161-2, scan~59]{GrothCote161-2}, and \textup{(d)} is a proposition on scan~56. The equivalence of \textup{(a)} and \textup{(c)} is due to Rosick\'y, Trnkov\'a and Ad\'amek \cite{RosickyTrnkovaAdamek1990}; see the introduction of \cite{ColimitDense2020}. For \textup{(e)} see \cite[Theorem~1]{Joint2026Presentability}.}

\begin{proof}
  (a) implies (b). Suppose that \(E\subset\widehat C\) satisfies \(L\) and contains \(C\), and that the inclusion is not accessible. Then for every large \(\pi\) there is a \(\pi\)-large inductive system \((Y_i)\) in \(E\) for which the canonical morphism \(\eta\colon P\to Y\) from its limit \(P\) in \(\widehat C\) to its limit \(Y\) in \(E\) is not an isomorphism. We choose such a system for every small ordinal \(\alpha\), by induction, and we denote its members by \(Y^\alpha_i\) and its limits by \(\eta_\alpha\colon P_\alpha\to Y_\alpha\). We choose it so that it is \(\kappa_\alpha\)-large, where \(\kappa_\alpha\) is at least equal to the number of arrows of \(C\) and to the number of elements of each \(P_\beta\) and \(Y_\beta\) with \(\beta<\alpha\). There is an object \(c\) of \(C\), and there is either an element \(y_\alpha\) of \(Y_\alpha(c)\) that is not in the image of \(\eta_\alpha\), or a pair of different elements \(p_\alpha,q_\alpha\) of \(P_\alpha(c)\) with the same image. By passing to a subfamily we can suppose that \(c\) does not depend on \(\alpha\), and that we are always in the first case or always in the second case. Let \(M_\alpha\) be the morphism \(P_\alpha\to Y_\alpha\) together with the element \(y_\alpha\), or with the pair \((p_\alpha,q_\alpha)\). Such data are presheaves on a small category. If (V) is true, there is a morphism \(M_\alpha\to M_\beta\) with \(\alpha<\beta\), which consists of \(f\colon P_\alpha\to P_\beta\) and \(g\colon Y_\alpha\to Y_\beta\).

  As \(P_\alpha\) has at most \(\kappa_\beta\) elements, \(f\) factors through a morphism \(P_\alpha\to Y^\beta_i\). Since \(Y^\beta_i\) belongs to \(E\) and \(Y_\alpha\) is the limit in \(E\) of a system that has the limit \(P_\alpha\) in \(\widehat C\), this morphism extends uniquely to a morphism \(f'\colon Y_\alpha\to Y^\beta_i\). So \(f\) factors through \(\eta_\alpha\). In the second case this gives \(p_\beta=f(p_\alpha)=f(q_\alpha)=q_\beta\), which is a contradiction. In the first case we compare \(g\) with the composite \(Y_\alpha\to Y^\beta_i\to P_\beta\to Y_\beta\). They have the same composite with \(\eta_\alpha\), and \(Y_\beta\) belongs to \(E\), so they are equal. Then \(y_\beta=g(y_\alpha)\) is in the image of \(\eta_\beta\), which is again a contradiction.

  (b) implies (c) by Lemma~\ref{lem:vi1-accessible-stable}. (b) also implies (d), since the objects of the small strictly generating subcategory \(C\) are accessible in \(E\) by~(b), and every object of \(E\) is an inductive limit of a small diagram in \(C\).

  (b) implies (e). Let \(E\) be a full subcategory of an accessible category \(K\), and let \(r\) be the left adjoint of the inclusion. Let \(K\) be \(\pi\)-accessible, and let \(C\subset K_\pi\) be as in Theorem~\ref{thm:vi1-accessible-equiv}(c). As \(r\) commutes with inductive limits, \(E\) satisfies \(L_\pi\), and every object of \(E\) is the limit in \(E\) of a \(\pi\)-large inductive system \((r(c_i))\) with \(c_i\in C\). Let \(C'\) be the full subcategory of \(E\) that consists of the objects \(r(c)\). Since \(\Hom(r(c),X)=\Hom(c,X)\) for \(X\in E\) and \(C\) is strictly generating in \(K\), \(C'\) is strictly generating in \(E\). By (b) there is a \(\pi'\ge\pi\) such that the objects of \(C'\) are \(\pi'\)-accessible in \(E\). Let \(\pi''=2^{\pi'}\). By Lemma~\ref{lem:vi1-closing-off} every object of \(E\) is a \(\pi''\)-large inductive limit of objects that are limits of \(\pi\)-large inductive systems in \(C'\) with at most \(\pi''\) members. These are \(\pi''\)-accessible, and so \(E\) is \(\pi''\)-accessible.

  (e) implies (c), because the categories in (c) are the full subcategories of the categories \(\widehat C\) for which the inclusion has a left adjoint.

  (c) implies (a). Suppose that (V) is not true, and let \((A_i)\) be a family as in Lemma~\ref{lem:vi1-rigid-family}. Let \(E\) be the full subcategory of \(\widehat A\) that consists of the final object \(1\) and of the presheaves \(F\) for which there is no morphism \(A_i\to F\) for any~\(i\). There is no morphism from \(1\) or from a presheaf outside \(E\) to an object \(F\ne1\) of \(E\), because it would give a morphism \(A_i\to F\). So the inclusion of \(E\) has a left adjoint, which is the identity on \(E\) and assigns \(1\) to all other presheaves. If (c) were true, \(E\) would be stable in \(\widehat A\) under \(\pi\)-large inductive limits for some \(\pi\), by Theorem~\ref{thm:vi1-representable-accessible}(d), and we could suppose that \(\pi\) is at least equal to the number of arrows of \(A\). Let \(\delta_i>\pi\). The subpresheaves \(B\) of \(A_i\) with at most \(\pi\) elements form a \(\pi\)-large ordered set with union \(A_i\). They belong to \(E\): a morphism \(A_j\to B\subset A_i\) would be the identity of \(A_i\), but \(B\ne A_i\). So \(A_i\) would belong to \(E\), which is not the case.

  (d) implies (a). Suppose again that (V) is not true. We add to \(A\) an object \(b\) and an arrow \(o\to b\), and we call the new category \(A'\). A presheaf on \(A'\) is a presheaf \(M\) on \(A\) together with a set \(M(b)\) and a map \(M(b)\to M(o)\). For a subset \(B\) of \(A_i(o)\) we denote by \((A_i,B)\) the presheaf \(A_i\) with \(M(b)=B\). Let \(\lambda\) be at least equal to the number of arrows of \(A'\). Let \(E\) be the full subcategory of \(\widehat{A'}\) that consists of
  \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.6em]
    \item the presheaves \(X\) with at most \(\lambda\) elements for which the two maps \(X(e)\rightrightarrows X(o)\) have different values at every element of \(X(e)\);
    \item for \(\delta_i>\lambda\), the presheaves \((A_i,B_\xi)\) with \(B_\xi=\{\eta:1\le\eta<\xi\}\) for \(1\le\xi<\delta_i\), and the presheaf \((A_i,A_i(o))\).
  \end{enumerate}
  The point of the definition is that \(0\) belongs to \(A_i(o)\), but not to the union of the sets \(B_\xi\).

  Between two presheaves of the type (2) there is a morphism if and only if they belong to the same \(i\) and the second subset contains the first, and then there is only one. There is no morphism from a presheaf of the type (2) to one of the type (1). It would give an injective map from \(A_i(o)\), which has \(\delta_i\) elements, to a set with at most \(\lambda\) elements. The representable presheaves are of the type (1). So \(E\) has a small strictly generating subcategory, which consists of presheaves of the type~(1). Kernels and fiber products exist in \(E\) and are those of \(\widehat{A'}\). To see this one uses that two arrows from a presheaf of the type (2) to the same object are equal, that the fiber product of \((A_i,B)\) and \((A_i,B')\) over \((A_i,B'')\) is \((A_i,B\cap B')\), and that all other kernels and fiber products are subpresheaves of a presheaf of the type (1) or of the product of two such presheaves.

  Let \((X_j)\) be a \(\pi\)-large inductive system in \(E\) with \(\pi>\lambda\). If all \(X_j\) are of the type (1), then their limit in \(\widehat{A'}\) is of this type. Indeed, it has at most \(\lambda\) elements, since \(\lambda^+\) elements would come from one of the \(X_j\). And if the two maps had the same value at an element of the limit, they would have the same value already in one of the \(X_j\). If one of the \(X_j\) is of the type (2), then all later ones are of the form \((A_i,B_j)\) with the same \(i\), and their limit in \(\widehat{A'}\) is \((A_i,\bigcup B_j)\). Either this presheaf belongs to \(E\), or \(\bigcup B_j\) is the set of all \(\eta\) with \(1\le\eta<\delta_i\). In the latter case the limit in \(E\) is \((A_i,A_i(o))\), because this is the only object of \(E\) to which there are morphisms from all \((A_i,B_j)\). So \(E\) satisfies \(L_\pi\), and the canonical morphism from the limit in \(\widehat{A'}\) to the limit in \(E\) is always injective. It follows that \(\Ker\) is \(\pi\)-accessible. For a system of double arrows \(X_j\rightrightarrows Z_j\) in which the \(X_j\) are of the type (1) the kernel can be calculated in \(\widehat{A'}\), and in the other case the two arrows are equal from some index on.

  So \(E\) satisfies the hypotheses of (d). Let \(h_b\) be the presheaf that is represented by \(b\). It belongs to \(E\), and \(\Hom(h_b,(A_i,B))=B\). For every cardinal \(\kappa\) there is an \(i\) with \(\delta_i>\kappa\). The inductive system of the \((A_i,B_\xi)\), \(1\le\xi<\delta_i\), is \(\kappa\)-large, because \(\delta_i\) is regular. The element \(0\) of its limit in \(E\) does not come from any \(B_\xi\). So \(h_b\) is not \(\kappa\)-accessible for any \(\kappa\), and (d) is not true.
\end{proof}

\begin{remark}\label{rem:vi1-vopenka-accessible}
\noindent\emph{The two conclusions on scan~56.}
Grothendieck mentions both accessibility of the category and accessibility of every object \cite[scan~56]{GrothCote161-2}. In Theorem~\ref{thm:vi1-vopenka}(d) we can also require the former. It implies the latter. Conversely, as a statement about all the categories in~(d), the latter implies~(V), so we may start from~(V). For the underlying result on full subcategories see Ad\'amek and Rosick\'y \cite[Theorem~6.17]{AdamekRosicky1994}, as recalled in \cite[arXiv v2, p.~20, before Corollary~4.12]{PositselskiRosicky2017}. Here is the argument in our setting.

By density, identify \(E\) with a full subcategory of \(\widehat C\) containing the representables. By~(b) we may choose \(\pi\) so that small \(\pi\)-large inductive limits in \(E\) exist and are computed in \(\widehat C\). For any presheaf \(P\) there is a small family of maps \(P\to D\), \(D\in E\), through which every map from \(P\) to an object of \(E\) factors. Otherwise, by recursion on the small ordinals, choose each map so that it does not factor through an earlier one. This contradicts~(V) applied to the targets with their elements marked by the elements of \(P\). Indeed one can add to \(C\) an object with singleton value and an arrow into it from \(c\) for each element of \(P(c)\), with composition given by restriction in \(P\). Maps of the resulting presheaves preserve precisely these marks. Compare \cite[Corollary~6.7]{AdamekRosicky1994} and \cite[Problem~VI, §VI.1]{Hirata2026}.

Start with the representables. For each diagram of at most \(\pi\) arrows in the full subcategory obtained so far, take its inductive limit \(P\) in \(\widehat C\) and adjoin the targets of such a family. Take diagrams up to isomorphism and repeat for \(\pi^+\) steps, taking unions at limit steps. The resulting full subcategory \(D\) is small. For \(X\in E\) the category \(D/X\) is \(\pi\)-large. Indeed a diagram of the indicated size occurs by some one step, and its map \(P\to X\) factors through an object adjoined at the next step. The inductive limit over \(D/X\) is \(X\), since \(D\) contains the representables. Indeed each element is represented by a map from a representable, and its occurrence in any other term is identified with it by that very map.

Finally choose \(\kappa\ge\pi\) so large that all objects of \(D\) are \(\kappa\)-accessible in \(E\), by~(d). Pass to cofinal ordered sets and apply Lemma~\ref{lem:vi1-closing-off} with \(\pi'=2^\kappa\) as in the implication from~(b) to~(e). Each \(X\) is a \(\pi'\)-large inductive limit of \(\pi'\)-accessible objects, namely limits of \(\pi\)-large inductive systems in \(D\) of size at most \(\pi'\). There is only a small set of these up to isomorphism. This gives accessibility by Theorem~\ref{thm:vi1-accessible-equiv}(c).

  Vop\v enka's principle implies in particular that every category with small inductive limits and a small dense subcategory is locally presentable. Grothendieck asked the question again in his lectures in Buffalo in 1973, in the form (e); it is Problem~9 in the list of \cite{Hua2026Buffalo}. If the principle is not true, there are counterexamples among the full subcategories of the category of abelian groups \cite[Theorem~1]{Joint2026Presentability}. In the same paper one finds an example that is easy to describe. The inclusion of the category of those abelian groups that can be embedded in a product of copies of \(\Z\) in the category of all abelian groups has a left adjoint. This category is accessible if and only if there is a cardinal \(\kappa\) such that every proper filter that is stable under intersections of at most \(\kappa\) members is contained in an ultrafilter that is stable under countable intersections \cite[Theorem~2, p.~3]{Joint2026Presentability}. On the other hand no counterexample is given by axioms. The category of the models of a small set of sentences of an infinitary first-order language on a small signature, with all homomorphisms, is locally presentable if small projective limits exist in it, and this can be proved without additional axioms of set theory \cite[Theorem~XIII.1.1]{Hirata2026}.

  Grothendieck's own example is the opposite of the category of sets. Small inductive limits exist in this category, and we shall see in Section~\ref{sec:vi1-codense} that it is not accessible, and that it has a small dense subcategory if and only if there is a cardinal \(\kappa\) such that no cardinal greater than \(\kappa\) is measurable. So (V) implies that there are arbitrarily large measurable cardinals.
\end{remark}

\section{The opposite of a topos}\label{sec:vi1-codense}

In the list of examples on scan~59 one finds first the topoi, and then the opposites of topoi. In the margin he explains that the opposite of the category of sets is not accessible. Only the singletons are accessible objects. This is true, and it is true for all topoi.

\begin{proposition}\label{prop:vi1-opposite-accessible-objects}
  Let \(E\) be a Grothendieck topos. An object of \(E\) is accessible as an object of \(E^\op\) if and only if it is a final object of \(E\). So \(E^\op\) is not accessible, unless all objects of \(E\) are final objects.
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~59]{GrothCote161-2} for the category of sets.}

\begin{proof}
  If \(X\) is a final object, then \(\Hom(-,X)\) is a constant functor. Conversely, let \(X\) be \(\pi\)-accessible in \(E^\op\). This means that \(\Hom(\lim D_i,X)=\colim\Hom(D_i,X)\) for all \(\pi\)-large projective systems \((D_i)\) in \(E\). Let \(U\) be an object of \(E\) and \(\theta>\pi\) a regular cardinal. For an ordinal \(\xi<\theta\) let \(D_\xi\) be the sum of copies of \(U\) that are indexed by the ordinals \(\eta\) with \(\xi\le\eta<\theta\). The \(D_\xi\) form a decreasing family of subobjects of \(D_0\), and their intersection is the empty object, because \(D_{\eta+1}\) does not meet the summand with the index \(\eta\). So the set \(\colim_\xi\Hom(U,X)^{\{\eta:\xi\le\eta<\theta\}}\) has exactly one element. It would be empty if \(\Hom(U,X)\) were empty, and the constant families show that \(\Hom(U,X)\) does not have two different elements. So \(\Hom(U,X)\) has exactly one element, for every \(U\). The second statement follows because in an accessible category all objects are accessible.
\end{proof}

The same proof shows that \(0\) is the only accessible object in the opposite of the category of abelian groups. The second statement of the proposition follows also from a theorem of Gabriel and Ulmer: if \(E\) and \(E^\op\) are accessible and if small inductive limits exist in \(E\), then \(E\) is equivalent to an ordered set \cite[7.13]{GabrielUlmer1971}. In Buffalo he asked whether \(E\) is equivalent to a point if \(E\) and \(E^\op\) are accessible (Problem~10 in \cite{Hua2026Buffalo}). The ordered sets in which all subsets have a least upper bound show that this is not so.

\begin{correction}[161-2, scan~56]\label{corr:vi1-cokernels-products}
  On scan~56 he gives a reason why \((\mathrm{Ens})^\circ\) and \((\mathrm{Ab})^\circ\) are not accessible: the functor ``cokernel of a double arrow'' does not commute with products. For abelian groups it does. But he adds a second reason, which is right in both cases: a \(\pi\)-large projective limit of epimorphisms need not be an epimorphism. An example is given by the morphisms \(D_\xi\to U\) of the preceding proof, where \(U\) is a set with one element or the group~\(\Z\).
\end{correction}

The opposite of a nondegenerate Grothendieck topos therefore gives a negative answer to the question of scan~59 if it has a small strictly generating subcategory. This means that the topos itself has a small strictly cogenerating subcategory \(D\): every object \(X\) is the projective limit of the objects \(d\) of \(D\) over the category of the morphisms \(X\to d\). For sets he believes that every set with at least two elements is strictly cogenerating. This is not so, and here the measurable cardinals appear.

An ultrafilter is \(\kappa\)-stable if it is stable under intersections of at most \(\kappa\) members. A cardinal \(\mu>\aleph_0\) is \emph{measurable} if on a set with \(\mu\) elements there is an ultrafilter that is not principal and is \(\kappa\)-stable for all \(\kappa<\mu\). We shall use a well-known fact.

\begin{lemma}\label{lem:vi1-measurable}
  Let \(\kappa\) be an infinite cardinal. There is a measurable cardinal greater than \(\kappa\) if and only if there is a \(\kappa\)-stable ultrafilter on some small set that is not principal.
\end{lemma}

\begin{proof}
  The condition is necessary by definition. Let \(\mathcal V\) be a \(\kappa\)-stable ultrafilter on \(X\) that is not principal. It is not \(|X|\)-stable, since the complements of the points of \(X\) belong to it. Let \(\mu\) be the smallest cardinal for which it is not \(\mu\)-stable. Then \(\mu>\kappa\), and \(X\) is the union of \(\mu\) subsets that do not belong to \(\mathcal V\). By removing from each of them the preceding ones we can suppose that they are disjoint. They are the fibers of a map from \(X\) to a set with \(\mu\) elements, and the image of \(\mathcal V\) is an ultrafilter on this set that is not principal and is \(\kappa'\)-stable for all \(\kappa'<\mu\).
\end{proof}

\begin{proposition}[Strict cogeneration of sets]\label{prop:vi1-isbell}
  Let \(K\) be a set. A set \(X\) is \emph{strictly cogenerated} by \(K\) if every map \(\varphi\colon\Hom(X,K)\to K\) with \(\varphi(gf)=g\varphi(f)\) for all \(g\colon K\to K\) is the evaluation at exactly one point of \(X\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(K\) has two elements, a set with three elements is not strictly cogenerated by~\(K\).
    \item If \(K\) is finite with at least three elements, then \(K\) cogenerates strictly the finite sets, and no other sets.
    \item If \(K\) has \(\kappa\) elements and \(\kappa\) is infinite, then \(K\) cogenerates strictly all small sets if and only if there is no measurable cardinal greater than \(\kappa\).
  \end{enumerate}
  So the category of sets has a small strictly cogenerating subcategory if and only if the measurable cardinals are bounded by an element of the universe.
\end{proposition}
\sourcecredit{Isbell \cite[2.5, pp.~549--550]{Isbell1960} proves the countably infinite case by choosing a part in each countable partition. For the general criterion see Adámek, Brooke-Taylor, Campion, Positselski and Rosick\'y \cite[Section~3, Corollaries~3.4--5]{ColimitDense2020}, who credit Isbell. Take their \(\lambda=\kappa^+\) in~\textup{(c)}. They allow fewer than \(\lambda\) parts. We allow at most \(\kappa\). Gabriel and Ulmer \cite[4.11, 4.13--4.14]{GabrielUlmer1971} use our convention and give the fiber argument below for \(|K|\ge3\). Their 4.15 applies to the smallest universe containing the infinite test set. For finite \(K\) of size at least three, the identification with ultrafilters is due to Lawvere, as reported by Leinster \cite[Remark~3.7, Corollary~3.9]{Leinster2013}.}

\begin{proof}
  (a) Let \(X\) have three elements, and let \(\varphi(f)\) be the value that \(f\colon X\to K\) takes at least twice. This map commutes with all maps \(K\to K\), and it is not an evaluation.

  (b), (c) For \(X=\varnothing\) there is no such \(\varphi\), since its value on the unique map would be fixed by all endomorphisms of \(K\). Thus the condition holds vacuously. Now take \(X\ne\varnothing\). Let \(\kappa\) be the number of elements of \(K\), and let \(0\) and \(1\) be two different elements of \(K\). For \(A\subset X\) let \(\chi_A\colon X\to K\) be the map with the value \(1\) on \(A\) and \(0\) elsewhere. Let \(\varphi\) be a map as in the proposition. By applying a map \(g\) with \(g(0)=0\), \(g(1)=1\) and values in \(\{0,1\}\) one sees that \(\varphi(\chi_A)\) is \(0\) or \(1\). Let \(\mathcal V\) be the set of the \(A\) with \(\varphi(\chi_A)=1\). If \(f\colon X\to K\) is a map and \(k\in K\), then \(\chi_{f^{-1}(k)}\) is the composite of \(f\) with a map \(K\to K\), and one obtains
  \[
    f^{-1}(k)\in\mathcal V\iff\varphi(f)=k.
  \]
  The empty set is not in \(\mathcal V\), because \(\varphi\) assigns to a constant map its value. So if \(X\) is divided into at most \(\kappa\) disjoint subsets, exactly one of them belongs to \(\mathcal V\). As \(\kappa\ge3\), this implies that \(\mathcal V\) is an ultrafilter. If \(A\in\mathcal V\) and \(A\subset B\), the division into \(A\), \(B\setminus A\), \(X\setminus B\) shows that \(X\setminus B\) is not in \(\mathcal V\), so \(B\) is in \(\mathcal V\). If \(A,B\in\mathcal V\), the division into \(A\cap B\), \(A\setminus B\), \(X\setminus A\) shows that \(A\cap B\in\mathcal V\), since the two other sets are contained in complements of members of \(\mathcal V\). If \(\kappa\) is infinite and \((A_j)\) is a family of at most \(\kappa\) members, we divide \(X\) into the intersection of the \(A_j\) and the sets of the points that belong to all \(A_{j'}\) with \(j'<j\) and not to \(A_j\), for a well-ordering of the indices. The latter are not in \(\mathcal V\), so the intersection is. Conversely take any ultrafilter, assumed \(\kappa\)-stable when \(\kappa\) is infinite. It contains exactly one fiber of each \(f\), since otherwise the intersection of the complements would be empty. That fiber lies in a fiber of \(gf\), which proves equivariance. The principal ultrafilters correspond to evaluations, and on an infinite set the filter of cofinite subsets extends to a nonprincipal ultrafilter. This proves (b), and with Lemma~\ref{lem:vi1-measurable} it proves (c).

  For the last statement let \(D\) be a small strictly cogenerating full subcategory of the category of sets, and let \(K\) be an infinite set with at least as many elements as each \(d\in D\). If we add \(K\) to \(D\), it remains strictly cogenerating. Every set \(d\ne\emptyset\) in \(D\) is a direct factor of \(K\). Indeed, given an equivariant choice \(\varphi\) on maps from \(X\) to \(K\), choose \(i_d\colon d\to K\) with retraction \(r_d\), and set \(\varphi_d(f)=r_d\varphi(i_df)\). For \(g\colon d\to d'\) apply equivariance to \(i_{d'}gr_d\). This gives naturality, also taking \(K\) itself with the identity maps. The empty target adds no condition when \(X\ne\varnothing\), and the empty source has already been treated. Thus the enlarged family gives a unique point, as required.
\end{proof}

\begin{correction}[161-2, scan~59]\label{corr:vi1-cogenerating-sets}
  In the margin he says that \((\mathrm{Ens})^\circ\) has a strict cogenerator, namely any set with at least two elements. An empty test set cannot distinguish the two points of a two-element set, and neither can a singleton. By the proposition no larger finite set has this property, and the infinite sets with \(\kappa\) elements have it exactly if no measurable cardinal is greater than \(\kappa\). So his counterexample is right if the measurable cardinals are bounded. If they are not, the opposite of the category of sets does not satisfy the hypotheses of his question.
\end{correction}

For sets with an action of a monoid, use the presentation by unary operations with equations in one variable. If the measurable cardinals are bounded, this category has a small strictly cogenerating subcategory by Isbell \cite{Isbell1968} as reported by Rosick\'y \cite[Introduction and Corollary~1.5]{Rosicky1975}. In Rosick\'y's argument the forgetful functor has a right adjoint, sending a set \(S\) to the functions on the monoid with values in \(S\), acted on by precomposition with translations. If they are not bounded, it has none \cite[Corollary~1.6]{Rosicky1975}. Rosick\'y's proof of the first statement applies to all topoi \(\widehat C\). The following argument uses the subobject classifier and works without a presentation as a category of presheaves.

\begin{theorem}\label{thm:vi1-codense-topos}
  Let \(E\) be a nondegenerate Grothendieck topos. Then \(E\) has a small strictly cogenerating subcategory if and only if there is a small cardinal \(\kappa\) such that no small cardinal greater than \(\kappa\) is measurable.
\end{theorem}

If there are arbitrarily large measurable cardinals, one finds as in the category of sets a compatible family of elements that does not come from an element. For the converse, let \(F\) be an object of \(E\) and let \(x\) be a compatible family of sections over an object \(c\), one section \(x_f\) of \(d\) for each morphism \(f\colon F\to d\) with \(d\in D\). We think of \(x\) as an ideal section of \(F\) over \(c\), and we assign to every subobject \(S\) of \(c\times F\) the largest part of \(c\) over which \(x\) ``lies in \(S\)''. If \(F\) is covered by small subobjects \(S_j\), then \(x\) is an actual section wherever it lies in one of the \(S_j\). If this were not so on all of \(c\), one would obtain a measure on the set of the indices \(j\) for which all points have measure zero, with values in a small Boolean algebra. By a well-known argument with a binary tree of subsets this gives a large measurable cardinal.

\begin{proof}
  \emph{First part.} Suppose that there are arbitrarily large measurable cardinals, and that \(D\) is a small strictly cogenerating full subcategory of \(E\). Let \(A\) be an object of \(E\) that is not empty. There is a measurable cardinal \(\mu\) that is greater than the number of elements of \(\Hom(A,d)\) for every \(d\in D\). Let \(\mathcal V\) be an ultrafilter on a set \(M\) with \(\mu\) elements that is not principal and is \(\kappa\)-stable for all \(\kappa<\mu\), and let \(X\) be the sum of copies of \(A\) indexed by \(M\). A morphism \(f\colon X\to d\) is a family \((f_\xi)\) of morphisms \(A\to d\), and there is exactly one \(\varphi(f)\in\Hom(A,d)\) such that \(f_\xi=\varphi(f)\) for all \(\xi\) in a member of \(\mathcal V\). One has \(\varphi(gf)=g\varphi(f)\) for all morphisms \(g\) of \(D\). As \(D\) is strictly cogenerating, there is a morphism \(s\colon A\to X\) with \(fs=\varphi(f)\) for all \(f\).

  Let \(A_\xi\subset A\) be the inverse image under \(s\) of the summand with the index \(\xi\), and let \(s_\xi\colon A_\xi\to A\) be the restriction of \(s\). If \(f\) and \(f'\) differ only at the index \(\xi\), then \(\varphi(f)=\varphi(f')\), and it follows that \(f_\xi s_\xi=f'_\xi s_\xi\). Here \(f_\xi\) and \(f'_\xi\) can be any two morphisms \(A\to d\). We apply this to the composites of the two canonical morphisms \(i_1,i_2\colon A\to A\amalg A\) with a morphism \(A\amalg A\to d\). As \(D\) is cogenerating, we obtain \(i_1s_\xi=i_2s_\xi\). The images of \(i_1\) and \(i_2\) are disjoint, so \(A_\xi\) is empty, for every \(\xi\). Hence \(A\) is empty, which is a contradiction.

  \emph{Second part.} Suppose that no small cardinal greater than \(\kappa_0\) is measurable. Let \(C\) be a small generating full subcategory of \(E\) that is stable under finite products and subobjects. By the number of elements of an object \(F\) of \(E\) we mean that of the disjoint union of the sets \(F(c)=\Hom(c,F)\), \(c\in C\). Choose an infinite cardinal \(\lambda\) at least as large as the number of arrows of \(C\). Then no object of \(C\) has more than \(\lambda\) subobjects. We choose \(\kappa\ge\kappa_0\) with \(\kappa\ge2^\lambda\), and we take for \(D\) the objects with at most \(2^\kappa\) elements. This category is equivalent to a small one. We show that \(D\) is strictly cogenerating. The following objects belong to \(D\): the object \(\Omega\) that represents the functor of subobjects, and its powers \(\Omega^J\) for sets \(J\) with at most \(\kappa\) elements, because \(\Omega^J(c)\) has at most \(\lambda^\kappa\) elements; with \(d\) and \(d'\) also \(d\times d'\) and all subobjects of \(d\); and with \(d\) also \(d^c\) for \(c\in C\), because \(d^c(c')=d(c'\times c)\).

  Let \(F\) be an object of \(E\), \(c\in C\), and let \(x=(x_f)\) be a compatible family: for every morphism \(f\colon F\to d\) with \(d\in D\) an element \(x_f\) of \(d(c)\), such that \(x_{gf}=g(x_f)\) for all morphisms \(g\) of \(D\). We have to show that there is exactly one \(s\in F(c)\) with \(x_f=f(s)\) for all~\(f\).

  \emph{Extension of \(x\).} Let \(f\colon c\times F\to d\) be a morphism with \(d\in D\). It corresponds to a morphism \(F\to d^c\), to which \(x\) assigns an element of \(d^c(c)=d(c\times c)\). We denote its restriction to the diagonal \(c\to c\times c\) by \(x(f)\in d(c)\). Then \(x(gf)=g(x(f))\) for all morphisms \(g\) of \(D\). If \(f\) is the composite of the projection \(c\times F\to F\) with \(f_0\colon F\to d\), then \(x(f)=x_{f_0}\), and if \(f\) is the composite of the projection \(c\times F\to c\) with \(t\colon c\to d\), then \(x(f)=t\). For the second statement one uses that the final object belongs to \(D\), so that \(x\) assigns to a constant morphism its value. A subobject \(S\) of \(c\times F\) has a characteristic morphism \(c\times F\to\Omega\), and we obtain a subobject \(x(S)\) of \(c\). As \(\Omega\) and the powers \(\Omega^J\) belong to \(D\), the map \(S\mapsto x(S)\) commutes with finite intersections, with the operation \(S\Rightarrow S'\), and with the unions of families of at most \(\kappa\) subobjects. For \(V\subset c\) one has \(x(V\times F)=V\).

  \emph{Uniqueness.} If \(x_f=f(s)\) for all \(f\), then \(x(f)=f(\id_c,s)\), and \(x(S)\) is the inverse image of \(S\) under \((\id_c,s)\colon c\to c\times F\). Suppose that the same is true for \(s'\), and let \(S\) be the graph of \(s\). Then \(x(S)=c\), and \(x(S)\) is also the part of \(c\) on which \(s'=s\). So \(s=s'\).

  The graph used here explains why we included \(\Omega\). Even for \(c=1\), a section can have a graph with no complement. In Counterexample~\ref{ce:vi1-idempotent-topos} take \(F=\{a,b\}\) with the constant idempotent of value \(a\). The section \(a\) has graph \(\{a\}\), but every morphism \(F\to 1+1\) takes the same value at \(a\) and \(b\). Thus replacing \(\Omega\) by \(1+1\) would lose this test.

  We shall also use partial morphisms. For any object \(Y\), a morphism to \(\widetilde Y\) from \(T\) is to specify a subobject \(U\subset T\) and a morphism \(U\to Y\). Its graph is a subobject \(R\subset T\times Y\) with \(R\to T\) monic. This condition cuts out \(\widetilde Y\) inside \(\Omega^Y\). Indeed, on \(T\times Y\times Y\) intersect the inverse images of \(R\) under the two projections to \(T\times Y\). Require that the intersection be unchanged on intersecting it again with \(T\times\Delta_Y\). These two constructions commute with pullback in \(T\), so their equalizer on \(\Omega^Y\), with target \(\Omega^{Y\times Y}\), represents the required functor. In particular \(\widetilde 1=\Omega\). We shall use the same object in Theorem~\ref{thm:vi4-weak-intrinsic}.

  \emph{Existence over a part of \(c\).} Let \((S_j)_{j\in J}\) be the family of the images of all morphisms \(c_j\to F\) with \(c_j\in C\), and let \(U_j=x(c\times S_j)\). A morphism \(c'\to S_j\) is determined by the subobject \(c'\times_{S_j}c_j\) of \(c'\times c_j\). So each set \(S_j(c')\) has at most \(\lambda\) elements, and \(S_j\) has at most \(\lambda\) elements. Let \(\widetilde S_j\) be the object that represents the partially defined morphisms to \(S_j\): an element of \(\widetilde S_j(c')\) is a subobject \(U\) of \(c'\) together with an element of \(S_j(U)\). It has at most \(\lambda\) elements. The identity of \(S_j\) is a partially defined morphism from \(F\) to \(S_j\), and it gives a morphism \(f_j\colon F\to\widetilde S_j\). The element \(x_{f_j}\) consists of a subobject of \(c\), which is \(U_j\) since the subobject \(S_j\) of \(F\) is the domain of \(f_j\), and of an element \(s_j\) of \(S_j(U_j)\subset F(U_j)\). We claim that \(x_f|_{U_j}=f(s_j)\) for every morphism \(f\colon F\to d\) with \(d\in D\). Let \(\Gamma\subset S_j\times d\) be the graph of \(f|_{S_j}\), and let \(W\) be the largest subobject of \(\widetilde S_j\times d\) with \(W\cap(S_j\times d)\subset\Gamma\). The morphism \((f_j,f)\colon F\to\widetilde S_j\times d\) factors through \(W\), and \(W\) belongs to \(D\). So the element \((x_{f_j},x_f)\) belongs to \(W(c)\), and over \(U_j\) it is in \(\Gamma\). This is the claim. By the uniqueness, applied to the objects of \(C\) over \(U_j\cap U_{j'}\), the \(s_j\) are the restrictions of an element \(s\) of \(F(V)\), where \(V=\bigcup_jU_j\), and \(x_f|_V=f(s)\) for all~\(f\).

  \emph{A measure.} It remains to show that \(V=c\). Suppose that this is not so. For the subobjects \(U\) of \(c\) that contain \(V\) let \(U^*=(U\Rightarrow V)\). The subobjects with \(U^{**}=U\) form a complete Boolean algebra \(\mathcal A\) with the smallest element \(V\) and the largest element \(c\ne V\). It has at most \(\lambda\) elements. We choose a well-ordering of \(J\) and put
  \[
    T_j=(c\times S_j)\cap\Bigl(\bigl(c\times\textstyle\bigcup_{i<j}S_i\bigr)\Rightarrow(V\times F)\Bigr),
  \]
  and for a subset \(M\) of \(J\) we put \(T_M=\bigcup_{j\in M}T_j\) and \(m(M)=\bigl(x(T_M)\cup V\bigr)^{**}\in\mathcal A\).
  By definition \(T_i\cap T_j\subset V\times F\) for \(i\ne j\). Moreover, if \(R\) is a subobject of \(c\times F\) with \(R\cap T_j\subset V\times F\) for all \(j\), then \(R\subset V\times F\). To see this, one shows by induction that \(R\cap(c\times S_j)\subset V\times F\). If this is true for all \(i<j\), then \(R\subset\bigl(c\times\bigcup_{i<j}S_i\bigr)\Rightarrow(V\times F)\), so \(R\cap(c\times S_j)\subset T_j\cap R\subset V\times F\). We apply this to \(R=(T_J\Rightarrow(V\times F))\) and find \(R=V\times F\). Since \(x\) commutes with the operation \(\Rightarrow\), this gives \((x(T_J)\Rightarrow V)=V\), and so \(m(J)=c\).

  The map \(m\) is a measure with values in \(\mathcal A\). If \(M\) and \(M'\) are disjoint, then \(T_M\cap T_{M'}\subset V\times F\), and so \(m(M)\cap m(M')=V\). If \(M\) is divided into at most \(\kappa\) disjoint subsets, then \(m(M)\) is the least upper bound of their measures, because \(x\) commutes with unions of at most \(\kappa\) subobjects. One has \(m(\{j\})=V\), because \(x(T_j)\subset U_j\subset V\), and we have seen that \(m(J)=c\). We call a subset \(M\) negligible if \(m(M)=V\). So the points of \(J\) are negligible, the union of at most \(\kappa\) negligible sets is negligible, \(J\) is not negligible, and a family of disjoint sets that are not negligible has at most \(\lambda\) members, because it gives a family of disjoint elements of \(\mathcal A\) that are different from~\(V\).

  \emph{Conclusion.} We claim that there is a set \(M\subset J\), not negligible, such that for each \(M'\subset M\) one of the sets \(M'\) and \(M\setminus M'\) is negligible. Suppose that there is none. Then every set that is not negligible can be divided into two sets that are not negligible. We define sets \(M_\tau\) for all sequences \(\tau\) of zeros and ones whose length is an ordinal smaller than \(\lambda^+\). For the empty sequence it is \(J\). If \(M_\tau\) is not negligible, we divide it into two sets that are not negligible, and these belong to the two continuations of \(\tau\) by one term. If \(M_\tau\) is negligible, we take \(M_\tau\) and \(\emptyset\). If the length of \(\tau\) is a limit ordinal, \(M_\tau\) is the intersection of the sets that belong to the beginnings of~\(\tau\). Every \(j\in J\) defines a sequence of length \(\lambda^+\) such that \(j\) belongs to the sets of all its beginnings. If none of these sets were negligible, then at each of the \(\lambda^+\) steps a set that is not negligible would be split off, and these sets would be disjoint. So \(j\) belongs to a negligible set \(M_\tau\). There are at most \(\lambda^+\cdot2^\lambda=2^\lambda\le\kappa\) sequences \(\tau\) of length strictly less than \(\lambda^+\), since each such length has cardinality at most \(\lambda\). This bound counts nodes of the tree. Therefore \(J\) is the union of at most \(\kappa\) negligible sets, and it is negligible, which is a contradiction.

  Let \(M\) be as in the claim. The subsets of \(M\) whose complement in \(M\) is negligible form an ultrafilter that is \(\kappa\)-stable and not principal. By Lemma~\ref{lem:vi1-measurable} there is a measurable cardinal greater than \(\kappa\ge\kappa_0\). This contradicts our hypothesis. So \(V=c\), and \(s\in F(c)\) is the element that we were looking for.
\end{proof}

\section{Fibered categories}\label{sec:vi1-fibred-accessible}

Let \(E\to B\) be a fibered category over a small category \(B\). We suppose that the fibers \(E_b\) are accessible and that the inverse image functors \(f^*\colon E_b\to E_{b'}\), for the arrows \(f\colon b'\to b\) of \(B\), are accessible. On scan~55 Grothendieck considers the category \(\uHom_B(B,E)\) of the sections, the projective limit of \(E\) over \(B\), which is the full subcategory of the cartesian sections, and the inductive limit of \(E\) over \(B^\op\). The last one is obtained from \(E\) by making all cartesian arrows invertible \cite[VI, 6.3]{SGA4}. The first two constructions can be reduced to the following ones.

\begin{lemma}\label{lem:vi1-inserters}
  Let \(P\) and \(Q\) be accessible categories and let \(F,G\colon P\to Q\) be accessible functors.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The category of the pairs \((x,t)\), where \(x\) is an object of \(P\) and \(t\) a morphism \(F(x)\to G(x)\), is accessible.
    \item If \(\varphi,\psi\colon F\to G\) are morphisms of functors, the full subcategory of \(P\) that consists of the objects \(x\) with \(\varphi_x=\psi_x\) is accessible.
    \item If \(\varphi\colon F\to G\) is a morphism of functors, the full subcategory of \(P\) that consists of the objects \(x\) for which \(\varphi_x\) is an isomorphism is accessible.
    \item The product of a small family of accessible categories is accessible.
  \end{enumerate}
  The functors from these categories to \(P\), and from the product to its factors, are accessible.
\end{lemma}
\sourcecredit{For the limit theorem of Makkai and Par\'e \cite[Theorem~5.1.6]{MakkaiPare1989} see the account in Positselski \cite[Introduction]{Positselski2024Limits}. For products, inserters and equifiers see also Lack and Tendas \cite[Theorem~5.5(b)--(d), with base the category of sets]{LackTendas2023Virtual}. The proof below follows the method of SGA~4 \cite[I, 9.21]{SGA4}.}

\begin{proof}
  (a) Let \(\mathcal M\) be the category of the pairs. By Theorem~\ref{thm:vi1-functors-small-objects}(a) we can choose \(\pi\) such that for \(\pi\) and for all \(\pi'\) with \(\pi\trianglelefteq\pi'\) the categories \(P\), \(Q\) and the functors \(F\), \(G\) are accessible with respect to this cardinal and transform accessible objects into accessible ones. Let \(\pi'=\pi^+\). Small \(\pi\)-large inductive limits exist in \(\mathcal M\) and are calculated in \(P\), because \(F\) and \(G\) commute with them.

  Let \((x,t)\) be an object of \(\mathcal M\) with \(x\in P_{\pi'}\). We show that it is \(\pi'\)-accessible. Let \((y,u)\) be the limit of a \(\pi'\)-large inductive system \((y_i,u_i)\). A morphism \(h\colon x\to y\) comes from a morphism \(h_i\colon x\to y_i\). If \(uF(h)=G(h)t\), then \(u_iF(h_i)\) and \(G(h_i)t\) have the same image in \(\Hom(F(x),G(y))\). As \(F(x)\) is \(\pi'\)-accessible, they become equal if we replace \(i\) by a larger index. So \(h\) comes from a morphism of pairs. If two morphisms \(x\to y_i\) have the same image, they become equal at a later index.

  Now let \((x,t)\) be any object of \(\mathcal M\), and let \(x=\colim_{i\in I}x_i\) with \(x_i\in P_\pi\), where \(I\) is a \(\pi\)-large ordered set. The composite \(F(x_i)\to F(x)\to G(x)=\colim_jG(x_j)\) comes from a morphism \(t_i\colon F(x_i)\to G(x_{\tau(i)})\) with \(\tau(i)\ge i\), because \(F(x_i)\) is \(\pi\)-accessible. For \(i\le j\) the composites of \(t_i\) and of \(F(x_i)\to F(x_j)\), \(t_j\) with the morphisms to \(G(x)\) are equal. So there is an index \(\sigma(i,j)\ge\tau(i),\tau(j)\) such that the two morphisms \(F(x_i)\to G(x_{\sigma(i,j)})\) are equal. Let \(J\) be a \(\pi\)-large subset of \(I\) with at most \(\pi'\) elements that is stable under the maps \(\tau\) and \(\sigma\), and let \(x_J=\colim_{i\in J}x_i\). Then the \(t_i\) with \(i\in J\) define a morphism \(t_J\colon F(x_J)\to G(x_J)\), and \((x_J,t_J)\to(x,t)\) is a morphism of \(\mathcal M\). By Lemma~\ref{lem:vi1-closing-off} the sets \(J\) form a \(\pi'\)-large ordered set with union~\(I\). So \((x,t)\) is the \(\pi'\)-large inductive limit of the \((x_J,t_J)\). The objects \(x_J\) belong to \(P_{\pi'}\), and up to isomorphism there is only a small set of such pairs. By Theorem~\ref{thm:vi1-accessible-equiv} \(\mathcal M\) is \(\pi'\)-accessible.

  (b) The subcategory is stable in \(P\) under \(\pi\)-large inductive limits. If \(\varphi_x=\psi_x\) and \(x=\colim x_i\) as in the proof of (a), then \(\varphi_{x_i}\) and \(\psi_{x_i}\) have the same composite with \(G(x_i)\to G(x)\), and so they have the same composite with \(G(x_i)\to G(x_{\tau(i)})\) for some \(\tau(i)\ge i\). For the sets \(J\) that are stable under \(\tau\) one has \(\varphi_{x_J}=\psi_{x_J}\). So \(x\) is a \(\pi'\)-large inductive limit of objects of the subcategory that belong to \(P_{\pi'}\).

  (c) To give an object \(x\) for which \(\varphi_x\) is an isomorphism is the same as to give a pair \((x,s)\) with \(s\colon G(x)\to F(x)\) and \(\varphi_xs=\id\), \(s\varphi_x=\id\). So one can apply (a) and then twice~(b).

  (d) Let \((P_k)_{k\in K}\) be the family. We choose \(\pi\ge|K|\) such that all \(P_k\) are \(\pi\)-accessible. A family \((y_k)\) with \(y_k\in P_{k,\pi}\) is a \(\pi\)-accessible object of the product, because in the category of sets products of at most \(\pi\) factors commute with \(\pi\)-large inductive limits. If \(x_k=\colim_{i\in I_k}x_{k,i}\) for all \(k\), then \((x_k)\) is the limit of the families \((x_{k,i_k})\) over the ordered set \(\prod I_k\), which is \(\pi\)-large if all \(I_k\) are.
\end{proof}

\begin{theorem}[Grothendieck]\label{thm:vi1-sections-accessible}
  Let \(B\) be a small category and \(E\to B\) a fibered category whose fibers and whose inverse image functors are accessible. Then the category of the sections of \(E\) over \(B\) and the category of the cartesian sections are accessible. In particular, if \(D\) is an accessible category and \(I\) a small category, then \(\uHom(I,D)\) is accessible, and so is the full subcategory of the functors that transform all arrows of \(I\) into isomorphisms.
\end{theorem}
\sourcecredit{Grothendieck \cite[cote~161-2, scan~55, lower theorem (a) and margin]{GrothCote161-2}, with the comparison of scans~55--56 by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 26~November 2026). For the role of flexible limits see also \cite[entry 073]{CardinalNotes161}. In SGA~4, Grothendieck and Verdier assume that the fibers admit cardinal filtrations and each object of each fiber is accessible. They obtain small families of generators by strict epimorphisms and accessibility of every object \cite[I, 9.22]{SGA4}. For the bound in 9.23 see the \hyperlink{viasectionbound}{discussion below}.}

\begin{proof}
  Let \(P=\prod_bE_b\) and \(Q=\prod_fE_{b'}\), where \(f\colon b'\to b\) runs through the arrows of \(B\). Let \(F\) and \(G\) be the functors that assign to a family \(s=(s(b))\) the families \((s(b'))_f\) and \((f^*s(b))_f\). A pair as in Lemma~\ref{lem:vi1-inserters}(a) is a family of objects \(s(b)\) with morphisms \(s(f)\colon s(b')\to f^*s(b)\). It is a section of \(E\) if for all composable arrows \(f\colon b'\to b\) and \(g\colon b''\to b'\) the morphism \(s(fg)\) is equal to the composite of \(s(g)\) and \(g^*(s(f))\), up to the canonical isomorphism \(g^*f^*\cong(fg)^*\), and if \(s(\id_b)\) is the canonical isomorphism for every \(b\). These are equalities between morphisms of accessible functors with values in a product of fibers. So the category of the sections is accessible by Lemma~\ref{lem:vi1-inserters}(b), and the category of the cartesian sections is accessible by Lemma~\ref{lem:vi1-inserters}(c). The last statement is the case \(B=I\), \(E=D\times I\). On scan~55 the base need only be equivalent to a small category. Indeed, restrict to a small full subcategory meeting each isomorphism class. To extend a section transport its values along chosen isomorphisms to those representatives and its arrows along the conjugate arrows. The cartesian lifts of isomorphisms are isomorphisms. They give the comparison with the original section, uniquely extend morphisms of sections, and preserve the cartesian condition.
\end{proof}

\hypertarget{viasectionbound}{\emph{How large must the sections be?}}
An inverse image can preserve all inductive limits and still take a small object outside the chosen bound. Ulmer locates the issue in the inverse map in SGA~4, I, 9.21.19, p.~173
\cite[3.2(I), 4.19 and 4.25--26, especially \S4, pp.~27--29]{Ulmer1977Bialgebras}.
There are two lemmas numbered 9.21.16 in print. Ulmer's reference to~(ii) is to the one on cartesian sections, p.~171, cited as 9.21.17 on pp.~176--177. The order lemma on p.~170 has parts (a) and (b).

Indeed, let \(f\colon b'\to b\) be the only nonidentity arrow, take sets in both fibers and let \(f^*Y=T\times Y\), as in the example by Codex in Tome~VI.B \cite[pp.~2996--2997]{VIBCovers118}. Use the filtration by cardinality of SGA~4, I, 9.12.2. The conditions of (9.22.1) on p.~175 hold with \(c_0=\aleph_0\). The base is finite, countable sets are \(\aleph_0\)-accessible, and \(T\times-\) is a left adjoint. Put \(c=2^{c_0}\) and take \(|T|>c\). In the cartesian section over \(Y=1\) the inverse \(T\times1\to T\) cannot factor through any subset of \(T\) of size at most \(c\). In fact a cartesian section with both values of size at most \(c\) has both values empty. These sections cannot generate, although evaluation at \(b\) identifies the category of cartesian sections up to equivalence with the category of sets. Thus the bounds in 9.23 and in the first level of 9.24 require care on the cartesian side. In this example a bound at least \(|T|\) works, by taking the small subsets of \(Y\) together with their products with \(T\).

\emph{A sufficient choice.}
Under the hypotheses of 9.22, take \(c_0\) as in (9.22.1) and \(c=2^{c_0}\). For cartesian sections require in addition that each \(f^*\) carry \(c\)-accessible objects to \(c\)-accessible objects. This is the preservation condition in Ulmer's 4.25 with presentability rank \(c^+\). We explain why the choice is possible and how to obtain the presentations of 9.23--24. Write \(\mathrm{Filt}_b^\nu\) for the given filtration in the fiber at \(b\), starting at \(\pi_b\le c_0\). This notation leaves open whether the levels coincide with the subcategories calculated from a single presentation on scan~60.

First present each \(X_b\) by a \(\pi_b\)-large system in \(\mathrm{Filt}_b^{\pi_b}\). Its terms are \(c_0\)-accessible by (9.22.1). Since \(\pi_b\trianglelefteq c\), Lemma~\ref{lem:vi1-closing-off} gives a \(c\)-large presentation by the limits of \(\pi_b\)-large subsystems with at most \(c\) terms. These limits are in \(\mathrm{Filt}_b^c\) by closure and are \(c\)-accessible by Lemma~\ref{lem:vi1-small-limits-accessible}. Thus the fibers are accessible, by Theorem~\ref{thm:vi1-accessible-equiv}(c). We can now increase \(c_0\) to dominate the bounds in Theorem~\ref{thm:vi1-functors-small-objects}(a) for all arrows at once. Each such bound is sharply below \(2^{c_0}\). Repeat the construction with this choice if necessary.

Use the product \(I\) of the last index sets, with terms \(X_{b,i}\). Each projection is cofinal, by fixing indices in the other factors and then taking upper bounds. For a section \(X\) choose for each \(i,f\) a factorization
\[
 X_{b',i}\longrightarrow f^*X_{b,j}\longrightarrow f^*X_b
 \qquad(j\ge i)
\]
of its structure map on this term. For a cartesian section factor the inverse on \(f^*X_{b,i}\) through \(X_{b',j}\) as well. This last source is where the extra condition enters. Each factorization exists since its source is \(c\)-accessible, \(I\) is \(c\)-large and the inverse images commute with these inductive limits.

As in Lemma~\ref{lem:vi1-inserters}, retain the functions taking \(i\) to the chosen \(j\), and for each comparable pair of indices choose a later index witnessing agreement of the two induced maps. Do this also for the identity and composition equations and, in the cartesian case, the two inverse equations. For instance, lift \(X_{b',i}\to f^*X_{b,j}\) and follow it by the chosen inverse at \(j\). The composite agrees with the transition from \(i\) after passage to \(X_{b'}\), hence at a later stage. For the other composite the test object is again \(f^*X_{b,i}\). In the composition law identify \(g^*f^*\) with \((fg)^*\) before testing. There are at most \(c\) functions of finite arity, extending partial choices arbitrarily.

\emph{Which pairs have to be compared?}
The choice for every \(i\le j\) matters in passing from
9.21.13(b) to 9.21.14 and 9.21.20
\cite[I, pp.~165, 168 and~173--174]{SGA4}. The square at \(i\)
compares its lift with that at \(\varphi(i)\), where \(\varphi(i)\)
is the chosen stage. For a chain with an internal limit see
\cite[part~c, manuscript p.~258, (B1)]{AstraSectionChain}.
In work on Tome~VI.B, Codex (OpenAI GPT-6.3 Astra, Ultra) added a last term
to that example to test the passage to a filtered subset in SGA~4.
Here is a finite instance, since equality is allowed in
\(i\le\varphi(i)\).

Take the constant fiber \(\Set\) over the category of one object with
an involution \(s\) as its only nonidentity arrow. Use countable sets
as the presenting objects, \(c=\Pi=\Pi_0=\aleph_0\) and
\(\Pi'_0=0\) in 9.21.2--5. In particular every set is the union of
its countable subsets, and every countable family of these has a
countable upper bound. Present the value of the singleton section in
this fiber by a system indexed by \(I=\{0<1<2\}\), with \(\varphi=\id_I\).
Below each term is the chosen lift of \(s\).
\[
 \underset{\id}{\{a,b\}}\ \xrightarrow{\ \id\ }\
 \underset{(a\,b)}{\{a,b\}}\ \longrightarrow\
 \underset{\id}{\{*\}}
\]
The index set is large over \(c\) since it has a last element. All
lifts agree after passage to the singleton. The squares at \(i\)
and \(\varphi(i)\) commute, and composition and both inverse equations
hold because each lift squares to the identity. But over the filtered
subset \(\{0,1\}\), stable under \(\varphi\), the two stages would
send \(a\) to different elements of the same two-element colimit.
Even the inverse image functor here is the identity.

The only stage witnessing agreement for \((0,1)\) is therefore~\(2\).
In general take the witnesses for comparable pairs as above, including
those for the inverse maps when needed. This is the same requirement
of comparison for all earlier indices that occurs in
\cite[proof of Lemma~4.5]{Positselski2024Limits}. Closing the subsets
under the additional choices leaves the bound unchanged.

Now \(c_0\trianglelefteq c\). The \(c_0\)-large subsets \(J\subset I\) of size at most \(c\) closed under those functions form a \(c\)-large family by Lemma~\ref{lem:vi1-closing-off}. The limits over \(J\) give sections with values in \(\mathrm{Filt}_b^c\). Indeed the chosen maps induce compatible maps on these limits and the equations hold on every term. The inverse images commute with the limits over \(J\) by (9.22.1). Inclusions give morphisms of sections. Every term and every transition of \(I\) occurs in some \(J\), so the inductive limit of these sections is \(X\). This gives 9.23 at the indicated bound. The bounded sections form an essentially small category, by choosing representatives in each fiber and then structure maps. In fact these sections are dense. A compatible family of maps to \(Y\) on the bounded sections over \(X\) gives a unique \(X\to Y\) on our colimit. To check it on any other bounded \(Z\to X\), present \(Z\) by the same construction. Each presenting term has \(c\)-accessible components, so its composite to \(X\) factors through a stage of the presentation of \(X\). Indeed, factor the components separately and then impose at most \(c\) commutativities at a common later stage, as in Lemma~\ref{lem:vi1-inserters}(a). Compatibility gives agreement on each term, hence on \(Z\).

For 9.24 keep its additional hypotheses. At level \(\nu\ge c\) keep the same \(I\) and functions but take filtered \(J\) of size at most \(\nu\). Adjoin a chosen upper bound of every pair as well as the function values and iterate countably often. The nonempty filtered subsets closed under all these choices form a \(\nu\)-large family. Here the fibers admit all small filtered inductive limits and their levels are closed under those of bounded size. Ordinary sections acquire structure maps by composing the maps from the terms into \(f^*\) of the limit. For cartesian sections the additional commutation with filtered inductive limits gives the inverses. This proves generation and also explains closure of the levels under the required inductive limits.

Finally suppose the fibers satisfy the estimate between levels used on p.~177. If all \(X_b\) belong to level \(\nu'\ge\nu\), the initial systems can be taken of size at most \((\nu')^{\pi_b}\). Their subsystems of size at most \(c\) give at most \((\nu')^c\) choices per fiber, hence also for the product \(I\). The family of \(J\)'s has size at most \(((\nu')^c)^\nu=(\nu')^\nu\), as required. Only this count used the extra estimate between levels.

\emph{When do the inverse maps agree?}
The distinction in 9.21.20 persists for the \(c_0\)-large subsets
used here. We give the argument with the two rows
used by Codex in studying the restriction
of a cartesian section for Tome~VI.B.
For \(f\colon b'\to b\) put \(A_i=X_{b',i}\),
\(Z_i=f^*X_{b,i}\). Assume that the forward maps give a morphism
of ind-objects on the filtered subset \(J\), stable under
\(\varphi\), and that the two triangles of 9.21.19 hold.
Suppose both inductive limits exist and \(f^*\) commutes with
the one at \(b\). Write
\[
 L\colon \colim_J A_i\longrightarrow\colim_J Z_i,\qquad
 v_i\colon Z_i\xrightarrow{\mu_i}A_{\varphi(i)}
           \longrightarrow\colim_J A_i .
\]
Then \(L\) is invertible as soon as it is monic. Indeed the
first triangle says that \(Lv_i\) is the canonical map.
For \(i\le j\), writing \(z_{ij}\) for the transition on
the second row, we have \(Lv_jz_{ij}=Lv_i\). Cancellation
gives \(v_jz_{ij}=v_i\). The induced map is a right inverse
and therefore an inverse.

What about the inverse of \emph{ind-objects} used in
\cite[I, 9.21.20, pp.~173--174]{SGA4}? For \(i\le j\)
agreement of the two maps from \(Z_i\) has to hold at some
common stage in \(J\), by~(8.2.5.1) there. If \(J\) is
\(c_0\)-large and the \(Z_i\) are \(c_0\)-accessible, the
agreement just proved in the limit implies this by applying
\(\Hom(Z_i,-)\). The two triangles now give inverse
ind-morphisms. Here it is the size of the \emph{sources}
\(Z_i\) that matters. In our construction they need only be
\(c\)-accessible, since the witnesses are chosen in the
\(c\)-large set \(I\) before forming \(J\).

To see both issues take \(c_0\) infinite, \(\rho=c_0^+\)
and \(c=2^{c_0}\). Use one nonidentity base arrow, sets in the
two fibers and the identity change of base. For (9.21.4) take
the sets of size at most \(c\), which present every set by
the \(c\)-large system of its subsets of that size or smaller.
Use the following presentations of two singletons, each indexed
by \(\rho+1\) with the singleton as last term. Thus
\[
 I=(\rho+1)^2,\quad J=\rho\times\rho,\qquad
 A_{m,n}=D=Z_{m,n}\quad ((m,n)\in J).
\]
Here \(I\) has a last element, and \(J\) is \(c_0\)-large
by regularity, of size \(\rho\le c\). The first row depends
on \(m\), the second on \(n\). First put \(D=\{0,1\}\).
In the first row use identities below \(\rho\), and in the
second send everything to zero at every strict increase below
\(\rho\). On \(J\) take \(\varphi=\id\), with both lifts the
identity. Elsewhere send every index to the last pair and use
the unique lifts. For base identities always use transitions.
Thus the consecutive equations and the triangles hold. For
\(i\le j=(p,q)\) in \(J\) the forward maps agree at \((p,q+1)\),
where both are zero. Yet \(L\) is \(D\to\{*\}\).

Now put \(D=\rho\) and for each strict increase to \(p<\rho\)
in the first row send all ordinals at most \(p\) to zero,
fixing the larger ones. These transitions compose as required,
and the same forward witnesses work. Both limits over \(J\)
are now singletons, so \(L\) is invertible. Compare the inverse
lifts at \((0,0)\) and \((0,1)\). Agreement would require
the transition out of the first term in the first row to be
constant at some stage below \(\rho\). At each such stage
\(p\) it still fixes \(p+1\). In fact \(Z_{0,0}\) here
is \(c\)-accessible but not \(c_0\)-accessible. Its identity
does not factor through any of its subsets of size at most
\(c_0\), which form a \(c_0\)-large presentation of it.
This explains why the proof
above closes under the witnesses for inverse maps as well.

For a strict diagram of categories Positselski \cite[Theorems~8.1 and~8.3]{Positselski2024Limits} describes the presentable objects of the oplax limit and the pseudolimit componentwise. In his notation one can take \(\kappa=c^+\) and \(\lambda=c_0^+\) above. The diagram has fewer than \(\kappa\) arrows. The fibers admit limits of inductive chains of length \(\lambda\), since that ordinal is \(c_0\)-large, and the transition functors preserve them and the \(\kappa\)-directed inductive limits. For the pseudolimit one also uses preservation of \(\kappa\)-presentable objects.

A different question is whether one can take the completion before or after forming a functor category. Let \(D=\Ind_\pi(C)\). For which \(I\) is \(\uHom(I,\Ind_\pi(C))=\Ind_\pi(\uHom(I,C))\) for every small category \(C\)? By a theorem of Henry this is so if and only if \(I\) is equivalent to a category with at most \(\pi\) arrows in which all endomorphisms are identities and in which there is no infinite sequence \(\cdots\to x_2\to x_1\to x_0\) of arrows that are not isomorphisms \cite[Theorem~1.3]{Henry2025FunctorCategories}. For finite \(I\) and ordinary filtered limits the condition is that all endomorphisms are identities, and one half of the theorem is Proposition~8.8.5 of SGA~4 \cite[I]{SGA4}. If inductive limits of diagrams with at most \(\pi\) arrows exist in \(C\), it is enough that \(I\) is equivalent to a category with at most \(\pi\) arrows \cite[Theorem~1.2]{Henry2025FunctorCategories}. For other limits of accessible categories see~\cite{Positselski2024Limits}.

In part (b) on scan~55 Grothendieck states that the inductive limit of \(E\) over \(B^\op\) is accessible as well, and he notes in the margin that this has to be verified. In 1973 he asked the same question in his lectures in Buffalo (Problem~8 in the list of \cite{Hua2026Buffalo}). The answer is no.

\begin{counterexample}\label{ce:vi1-colimit-not-accessible}
  Let \(B\) be the category with three objects and two arrows \(1\to0\leftarrow2\) besides the identities. A fibered category over \(B\) with the fibers \(E_0\), \(E_1\), \(E_2\) is given by two functors \(E_1\leftarrow E_0\to E_2\). In the following two cases these are accessible functors between accessible categories, but the inductive limit is not accessible.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E_0\) has two objects and two parallel arrows \(u,v\colon x\rightrightarrows y\), \(E_1\) is the monoid of the powers of an element \(t\), considered as a category with one object, and \(E_2\) is the ordered set \(\{0<1\}\). The functor \(E_0\to E_1\) assigns \(t\) to \(u\) and \(t^2\) to \(v\), and the functor \(E_0\to E_2\) assigns \(0\) to \(x\) and \(1\) to \(y\).
    \item \(E_1=K\) is the category of pointed simplicial sets, \(E_2=W\) is the category of the weak equivalences of \(K\), with commutative squares as morphisms, and \(E_0=W\times\{0<1\}\). The functor \(E_0\to E_2\) is the projection, and \(E_0\to E_1\) assigns to a weak equivalence \(w\colon X\to Y\) and to \(0<1\) the arrow \(w\).
  \end{enumerate}
\end{counterexample}
\sourcecredit{Compare the answer in \cite[Problem~8, p.~4]{Hua2026Buffalo}. There a free triangle maps to a chain and to a free monoid, with the three generating arrows sent to \(t\). Equating the direct arrow and the composite gives the same relation as our parallel pair in~\textup{(a)}. The paper credits Claude Opus 5.5 (Anthropic), under the author’s direction, with the first draft and the arguments marked (e), including this answer \cite[p.~7]{Hua2026Buffalo}. For \textup{(b)} compare Par\'e and Rosick\'y \cite[Example~1.1]{PareRosicky2013}, where the homotopy category of a combinatorial model category is considered as an inductive limit of another kind. The proof uses Freyd's theorem that homotopy is not concrete \cite{Freyd1970}.}

\begin{proof}
  (a) In the three categories every projector has an image, because the only projectors are the identities. By Corollary~\ref{cor:vi1-small-accessible}(b) the categories and the functors are accessible. In a pseudocone with vertex \(D\), transport the images of \(0,1\) along the comparison isomorphisms to the object \(d\) assigned to the object of \(E_1\). Naturality at \(u,v\) says that the transported arrow \(0\to1\) is both the endomorphism assigned to \(t\) and its square. Conversely an idempotent on \(d\) gives such a cone with identity comparisons, and morphisms between these cones are precisely arrows commuting with the idempotents. So the inductive limit is equivalent to the monoid \(\{1,t\}\) with \(t^2=t\), and the projector \(t\) cannot split there, since a product of two elements is \(1\) only if both are \(1\). Hence the category is not accessible.

  (b) \(K\) is accessible, since it is a category of structures as in Corollary~\ref{cor:vi1-structures-accessible}. For a pointed simplicial set \(X\) and \(n\ge1\) let \(\pi_n(X)\to X_0\) be the family of the homotopy groups of \(X\) in all points \(x\in X_0\). A morphism \(X\to Y\) is a weak equivalence if and only if the maps \(\pi_0(X)\to\pi_0(Y)\) and \(\pi_n(X)\to X_0\times_{Y_0}\pi_n(Y)\), for \(n\ge1\), are bijective. These sets are functors of \(X\) and \(Y\) that commute with filtered inductive limits. So \(W\) is accessible by Lemma~\ref{lem:vi1-inserters}(c), applied to the category of the arrows of \(K\) and to functors with values in a product of categories of sets. By Lemma~\ref{lem:vi1-inserters}(d) \(E_0\) is accessible, and the two functors are accessible.

  A functor from the inductive limit to a category \(Z\) consists of functors \(h\colon K\to Z\) and \(k\colon W\to Z\) and of isomorphisms \(h(X)\cong k(w)\cong h(Y)\) for all weak equivalences \(w\colon X\to Y\), which are natural in \(w\), such that their composite is \(h(w)\). This is the same as a functor \(h\) that transforms the weak equivalences into isomorphisms, because one can take \(k(w)=h(X)\). So the inductive limit is the category \(K[W^{-1}]\), which is equivalent to the category of the pointed CW-complexes with the homotopy classes of continuous pointed maps as morphisms. By Freyd's theorem there is no faithful functor from this category to the category of sets. But for an accessible category \(D\) there is one: if \(C\) is a small strictly generating subcategory of \(D\), then \(X\mapsto\coprod_{c\in C}\Hom(c,X)\) is faithful.
\end{proof}

What is true? If \(B^\op\) is filtered, we are concerned with the inductive limits of filtered inductive systems of categories. Par\'e and Rosick\'y prove that such a limit is accessible if the functors of the system are accessible and fully faithful \cite[Theorem~2.1]{PareRosicky2013}. In general the answer depends on set theory.

A regular cardinal \(\mu>\aleph_0\) is \emph{strongly compact} if every filter on a set that is stable under intersections of fewer than \(\mu\) members is contained in an ultrafilter with the same property. Such a cardinal is measurable, and it is well known that then \(2^\pi<\mu\) for all \(\pi<\mu\).

\begin{theorem}\label{thm:vi1-filtered-colimits}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Suppose that there are arbitrarily large strongly compact cardinals. Then the inductive limit of a small filtered inductive system of accessible categories and accessible functors is accessible, and the canonical functors to it are accessible.
    \item Let \(E\) be the inductive limit of the sequence \(\Set\to\Set^2\to\Set^3\to\cdots\), in which \((X_1,\dots,X_n)\) is mapped to \((X_1,\dots,X_n,X_n)\). If \(E\) is accessible, then all sufficiently large regular cardinals are weakly compact in the universe \(\mathbf L\) of the constructible sets. So \(E\) is not accessible if all sets are constructible.
  \end{enumerate}
\end{theorem}
\sourcecredit{For functors that are injective on objects and arrows \textup{(a)} is due to Par\'e and Rosick\'y \cite[Corollary~3.2]{PareRosicky2013}. For such functors they use a weaker hypothesis \cite[Theorem~3.1]{PareRosicky2013}. They write that nothing is known about general filtered systems, and that they do not know whether it depends on set theory that the limit in \textup{(b)} is accessible \cite[Section~1, Example~3.3]{PareRosicky2013}. We did not find an answer in the literature.}

An object of the limit comes from one of the categories \(E_i\) of the system, and so does a morphism. But in an inductive system of objects of the limit the index \(i\) can be different for each object and each morphism. In (a) an ultrafilter allows us to choose the same \(i\) for almost all of them, and then the inductive system has a limit in~\(E_i\). For the sequence in (b) such a choice is not always possible, and we shall see that this is the only obstacle.

\begin{proof}[Proof of \textup{(a)}]
  We can suppose that the system \((E_i)\) is indexed by an ordered set \(I\). Let \(F_{ij}\colon E_i\to E_j\) be its functors, \(E\) its limit and \(F_i\colon E_i\to E\) the canonical functors. Every object of \(E\) is isomorphic to some \(F_i(Y)\). For \(k\ge i,j\) a morphism \(F_{ik}(Y)\to F_{jk}(Y')\) of \(E_k\) \emph{represents} a morphism \(F_i(Y)\to F_j(Y')\). Every morphism of \(E\) is represented in some \(E_k\), and if two morphisms of \(E_k\) represent the same morphism of \(E\), they become equal in \(E_{k'}\) for some \(k'\ge k\).

  By Theorem~\ref{thm:vi1-functors-small-objects}(a) there is a cardinal \(\sigma\ge|I|\) such that all \(E_i\) and all \(F_{ij}\) are \(\sigma\)-accessible and \(F_{ij}(E_{i,\sigma})\subset E_{j,\sigma}\). Let \(\mu>\sigma\) be strongly compact. We say that a category is \emph{\({<}\mu\)-large} if it is \(\pi\)-large for all \(\pi<\mu\). Let \(E'_i\) be the union of the categories \(E_{i,\pi}\) with \(\sigma\le\pi<\mu\). For these \(\pi\) one has \(\sigma\trianglelefteq2^\pi<\mu\). So by Theorem~\ref{thm:vi1-change-of-cardinal}(b) the objects of \(E'_i\) are the limits of \(\sigma\)-large inductive systems in \(E_{i,\sigma}\) with fewer than \(\mu\) members. It follows that \(F_{ij}(E'_i)\subset E'_j\), and by Lemma~\ref{lem:vi1-closing-off} every object of \(E_i\) is a \({<}\mu\)-large inductive limit of objects of~\(E'_i\).

  \emph{First step.} Let \((X_m)\) be an inductive system in \(E\) that is indexed by a small \({<}\mu\)-large ordered set \(M\), with transition morphisms \(d_{mn}\). The subsets of \(M\) that contain one of the sets \(\{n:n\ge m\}\) form a filter that is stable under intersections of fewer than \(\mu\) members. So it is contained in an ultrafilter \(\mathcal V\) with the same property. We say that something is true for almost all \(m\) if it is true for all \(m\) in a member of \(\mathcal V\). Since \(I\) has fewer than \(\mu\) elements, a function on \(M\) with values in \(I\) has the same value for almost all~\(m\).

  We use this several times. First there are an \(i\) and objects \(Y_m\) of \(E_i\) with \(X_m\cong F_i(Y_m)\) for almost all \(m\). For these \(m\) and for \(n\ge m\) the morphism \(d_{mn}\) is represented in some \(E_{j(m,n)}\). If \(m\) is fixed, \(j(m,n)\) is the same for almost all \(n\), and this value is the same for almost all \(m\). Then we choose representing morphisms. The equation \(d_{np}d_{mn}=d_{mp}\) is satisfied by them in some \(E_{l(m,n,p)}\), and as before one can take the same index for almost all \(p\), then for almost all \(n\), then for almost all \(m\). So there are an \(l\in I\), a set \(U\in\mathcal V\) and objects \(Z_m\) of \(E_l\) with \(F_l(Z_m)\cong X_m\) for \(m\in U\), and for every \(m\in U\) there are a set \(W_m\in\mathcal V\), contained in \(\{n\in U:n\ge m\}\), and morphisms \(g_{mn}\colon Z_m\to Z_n\), \(n\in W_m\), that represent \(d_{mn}\), such that
  \[
    g_{np}g_{mn}=g_{mp}\qquad\text{for }m\in U,\ n\in W_m\text{ and almost all }p.
  \]

  \emph{Second step.} Let \(Q\) be the category whose objects are the elements of \(U\) and whose arrows \(m\to n\) are the morphisms \(Z_m\to Z_n\) that are composites of morphisms \(g_{m_0m_1},g_{m_1m_2},\dots,g_{m_{r-1}m_r}\), where \(m_0=m\), \(m_r=n\), \(m_{s+1}\in W_{m_s}\) and \(r\ge0\). They represent \(d_{mn}\). By induction on \(r\) one sees that \(g_{np}a=g_{mp}\) for every arrow \(a\colon m\to n\) of \(Q\) and almost all~\(p\). So \(Q\) is \({<}\mu\)-large: for a diagram in \(Q\) with fewer than \(\mu\) arrows there is a \(p\) that belongs to \(W_m\) for all objects \(m\) of the diagram and satisfies \(g_{np}a=g_{mp}\) for all its arrows \(a\colon m\to n\).

  Let \(U_1\subset U\) and \(W^1_m\subset W_m\cap U_1\), for \(m\in U_1\), be other members of \(\mathcal V\). They define in the same way a subcategory \(Q_1\) of \(Q\), and \(Q_1\) is cofinal in \(Q\). Indeed, for every object \(m\) of \(Q\) there is an arrow \(g_{mp}\) with \(p\in U_1\), and for two arrows \(a\colon m\to n\) and \(b\colon m\to n'\) of \(Q\) with \(n,n'\in U_1\) there is a \(p\in W^1_n\cap W^1_{n'}\) with \(g_{np}a=g_{mp}=g_{n'p}b\).

  \emph{Third step.} Since \(Q\) is \(\sigma\)-large, the \(Z_m\) have a limit \(Z\) over \(Q\) in \(E_l\). Let \(q_m\colon Z_m\to Z\) be the canonical morphisms. We show that \(F_l(Z)\) is the limit of the \(X_m\) in \(E\). For \(m\in U\) let \(x_m\colon X_m\to F_l(Z)\) be the morphism that is represented by \(q_m\). Then \(x_nd_{mn}=x_m\) for \(n\in W_m\). For \(m\in M\) and \(n\in U\) with \(n\ge m\) the morphism \(x_nd_{mn}\) does not depend on \(n\): for \(n\) and \(n'\) one can choose \(p\in W_n\cap W_{n'}\), and one has \(x_nd_{mn}=x_pd_{mp}=x_{n'}d_{mn'}\). So we have compatible morphisms \(x_m\colon X_m\to F_l(Z)\) for all \(m\in M\).

  Let \(t_m\colon X_m\to T\) be compatible morphisms to an object \(T\) of \(E\). As in the first step one finds a \(k\ge l\), an object \(T'\) of \(E_k\) with \(F_k(T')\cong T\), sets \(U_1\) and \(W^1_m\) as above, and morphisms \(s_m\colon F_{lk}(Z_m)\to T'\), \(m\in U_1\), that represent \(t_m\) and satisfy \(s_nF_{lk}(g_{mn})=s_m\) for \(n\in W^1_m\). Since \(F_{lk}\) commutes with \(\sigma\)-large inductive limits and \(Q_1\) is cofinal in \(Q\), \(F_{lk}(Z)\) is the limit of the \(F_{lk}(Z_m)\) over \(Q_1\). So the \(s_m\) define a morphism \(F_{lk}(Z)\to T'\), which represents a morphism \(t\colon F_l(Z)\to T\). One has \(tx_m=t_m\) for \(m\in U_1\), and so for all \(m\in M\). If \(t'\) has the same property, then \(t\) and \(t'\) are represented by two morphisms of some \(E_k\), and for a suitable \(k\) these agree on \(F_{lk}(Z_m)\) for almost all \(m\). So they are equal, again because the corresponding subcategory \(Q_1\) is cofinal.

  So in \(E\) all inductive systems that are indexed by small \({<}\mu\)-large ordered sets have a limit. If \(X_m=F_i(Y_m)\) for a system \((Y_m)\) in \(E_i\), we can take \(l=i\), \(U=M\) and \(W_m=\{n:n\ge m\}\). Then \(Q\) is the ordered set \(M\), and we see that \(F_i\) commutes with these limits.

  \emph{Fourth step.} Let \(Y\in E'_i\). We show that \(\Hom(F_i(Y),-)\) commutes with these limits. A morphism \(F_i(Y)\to F_l(Z)\) is represented by a morphism \(F_{ik}(Y)\to F_{lk}(Z)\) for some \(k\). As \(F_{ik}(Y)\) belongs to \(E'_k\) and \(F_{lk}(Z)\) is the limit of the \(F_{lk}(Z_m)\) over the \({<}\mu\)-large category \(Q\), it factors through some \(F_{lk}(Z_m)\), and so the given morphism factors through \(X_m\). Let \(a,b\colon F_i(Y)\to X_m\) be two morphisms with \(x_ma=x_mb\). We can suppose that \(m\in U\), and that \(a\) and \(b\) are represented by morphisms \(a',b'\colon F_{ik}(Y)\to F_{lk}(Z_m)\) with \(F_{lk}(q_m)a'=F_{lk}(q_m)b'\). Then there is an arrow \(c\colon m\to n\) of \(Q\) with \(F_{lk}(c)a'=F_{lk}(c)b'\), and so \(d_{mn}a=d_{mn}b\).

  \emph{Conclusion.} Let \(D\) be the full subcategory of \(E\) that consists of the objects \(F_i(Y)\) with \(i\in I\) and \(Y\in E'_i\). It is equivalent to a small category, and every object of \(E\) is the limit of an inductive system in \(D\) that is indexed by a \({<}\mu\)-large ordered set. Let \(\pi=2^\mu\). A set with \(\pi\) elements has \(\pi\) subsets with fewer than \(\mu\) elements. So, as in the proof of Lemma~\ref{lem:vi1-closing-off}, the \({<}\mu\)-large subsets with at most \(\pi\) elements of a \({<}\mu\)-large ordered set \(S\) form a \(\pi\)-large ordered set with union \(S\). Hence every object of \(E\) is a \(\pi\)-large inductive limit of objects that are limits of inductive systems in \(D\) with at most \(\pi\) members. These objects are \(\pi\)-accessible by Lemma~\ref{lem:vi1-small-limits-accessible}, and they form a category that is equivalent to a small one. By Theorem~\ref{thm:vi1-accessible-equiv}(c) \(E\) is \(\pi\)-accessible.
\end{proof}

We come to the category \(E\) in (b). Its objects are the sequences \(X=(X^k)_{k\in\mathbb N}\) of sets that are constant from some index on, and its morphisms are the sequences of maps that are constant from some index on. In an inductive system of such objects \(X_m\) one can ask for every pair \(m\le n\) from which index on the morphism \(X_m\to X_n\) is constant. This leads to the following notion. Let \(M\) be an ordered set. A function \(j\) that assigns a natural number to every pair \(m\le n\) of elements of \(M\) is \emph{subadditive} if
\begin{equation}\label{eq:vi1-subadditive}
  \begin{aligned}
    j(m,p)&\le\max\bigl(j(m,n),j(n,p)\bigr),\\
    j(m,n)&\le\max\bigl(j(m,p),j(n,p)\bigr)
  \end{aligned}
  \qquad\text{for }m\le n\le p.
\end{equation}
If \(M\) is the ordered set of the ordinals that are smaller than a given cardinal, such functions are studied in set theory \cite{Todorcevic2007,LambieHansonRinot2022}.

\begin{proposition}\label{prop:vi1-eventually-constant}
  Let \(E\) be the category in Theorem~\textup{\ref{thm:vi1-filtered-colimits}(b)}. For every cardinal \(\pi\) the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(E\) satisfies \(L_\pi\);
    \item \(E\) is \(\pi\)-accessible;
    \item for every small \(\pi\)-large ordered set \(M\) and every subadditive function \(j\) on \(M\) there is a cofinal subset of \(M\) on which \(j\) is bounded.
  \end{enumerate}
\end{proposition}
\sourcecredit{We did not find the statement in the literature.}

\begin{proof}
  We shall use several times that one of the sets \(M_i\) is cofinal in \(M\) if a \(\pi\)-large ordered set \(M\) is the union of a sequence \((M_i)\) of subsets. Otherwise there would be for every \(i\) an \(m_i\in M\) that is not smaller than or equal to an element of \(M_i\), and an upper bound of the \(m_i\) could not belong to any of the sets.

  (iii) implies (ii). Let \((X_m)\) be an inductive system in \(E\) that is indexed by a small \(\pi\)-large ordered set \(M\), with transition morphisms \(d_{mn}=(d_{mn}^k)_k\). Let \(\overline X{}^k\) be the limit of the sets \(X_m^k\), \(m\in M\), and let \(R_m^k\) be the equivalence relation on \(X_m^k\) that is defined by the canonical map to \(\overline X{}^k\). We claim that for fixed \(m\) the relation \(R_m^k\) is the same for all large \(k\). Otherwise there are infinitely many \(k\) for which there is a pair of elements of \(X_m^k=X_m^{k+1}\) that belongs to only one of the relations \(R_m^k\) and \(R_m^{k+1}\). For each of these \(k\) there is an \(n_k\ge m\) such that the two elements have the same image under \(d_{mn_k}^k\) or under \(d_{mn_k}^{k+1}\). Let \(p\) be an upper bound of the \(n_k\). For large \(k\) one has \(d_{mp}^k=d_{mp}^{k+1}\), so the pair belongs to both relations. This is a contradiction.

  It follows that the sets \(X_m^k/R_m^k\), \(k\in\mathbb N\), form an object of \(E\) for every \(m\). These objects form an inductive system with the same sets \(\overline X{}^k\), and compatible morphisms from the \(X_m\) to an object of \(E\) factor uniquely through them. So we can suppose that all maps \(d_{mn}^k\) are injective. For \(m\le n\) let \(j(m,n)\) be the first index from which on \(X_m\), \(X_n\) and \(d_{mn}\) are constant. The first inequality in \eqref{eq:vi1-subadditive} is clear. For the second let \(k\) be at least equal to \(j(m,p)\) and \(j(n,p)\). Then
  \[
    d_{np}^k\,d_{mn}^k=d_{mp}^k=d_{mp}^{k+1}=d_{np}^{k+1}d_{mn}^{k+1}=d_{np}^k\,d_{mn}^{k+1},
  \]
  and so \(d_{mn}^k=d_{mn}^{k+1}\), because \(d_{np}^k\) is injective. By (iii) there are a cofinal subset \(M'\) of \(M\) and a number \(N\) with \(j(m,n)\le N\) for all \(m\le n\) in \(M'\). So for \(k\ge N\) the inductive systems of the \(X_m^k\), \(m\in M'\), are all equal. Hence \(\overline X=(\overline X{}^k)\) is an object of \(E\), and the canonical maps form morphisms \(X_m\to\overline X\), first for \(m\in M'\) and then for all \(m\in M\).

  We show that \(\overline X\) is the limit of the \(X_m\) in \(E\). Let \(t_m\colon X_m\to T\) be compatible morphisms to an object \(T\) of \(E\). They define maps \(t^k\colon\overline X{}^k\to T^k\). The set \(M'\) is the union of the subsets \(\{m:t_m\text{ is constant from }i\text{ on}\}\), \(i\in\mathbb N\), so one of them is cofinal. Therefore \(t^k=t^{k+1}\) for all large \(k\), and the \(t^k\) form a morphism \(\overline X\to T\).

  So \(E\) satisfies \(L_\pi\), and \(\pi\)-large inductive limits in \(E\) can be calculated for each index \(k\). Let \(Y\) be an object of \(E\) such that no \(Y^k\) has more than \(\pi\) elements. A morphism \(Y\to\overline X\) is given by the images of at most \(\pi\) elements. So there is an \(m\in M\) such that all these images come from \(X_m\), and we obtain a morphism \(Y\to X_m\) if we choose the same preimages for all large \(k\). In the same way, two morphisms \(Y\to X_m\) with the same composite \(Y\to\overline X\) become equal in \(\Hom(Y,X_n)\) for some \(n\ge m\). So \(Y\) is \(\pi\)-accessible. Let \(X\) be any object of \(E\), and let it be constant from \(N\) on. The families of subsets \(Y^k\subset X^k\) with at most \(\pi\) elements that are constant from \(N\) on form a \(\pi\)-large inductive system with limit \(X\). By Theorem~\ref{thm:vi1-accessible-equiv}(c) \(E\) is \(\pi\)-accessible.

  (ii) implies (i) by definition.

  (i) implies (iii). Let \(j\) be a subadditive function on a small \(\pi\)-large ordered set \(M\). For \(m\in M\) let \(T_m\) be the set of the \(x\in M\) with \(x\le m\), and let \(\tau_m^k\) be the permutation of \(T_m\times\{0,1\}\) that exchanges \((x,0)\) and \((x,1)\) if \(j(x,m)\le k\), and does not move the other elements. For \(m\le n\) let
  \[
    d_{mn}^k=(\tau_n^k)^{-1}\tau_m^k\colon T_m\times\{0,1\}\longrightarrow T_n\times\{0,1\}.
  \]
  If \(k\ge j(m,n)\), then by \eqref{eq:vi1-subadditive} an element \(x\) of \(T_m\) satisfies \(j(x,m)\le k\) if and only if it satisfies \(j(x,n)\le k\), so \(d_{mn}^k\) is the inclusion. Therefore \(d_{mn}=(d_{mn}^k)_k\) is a morphism in \(E\) from the constant sequence \(X_m\) with the value \(T_m\times\{0,1\}\) to \(X_n\), and the \(X_m\) form an inductive system.

  By (i) it has a limit \(X\) in \(E\), with canonical morphisms \(u_m=(u_m^k)_k\). Let \(k\in\mathbb N\). By considering the morphisms to sequences for which all sets except the one with the index \(k\) have one element, one sees that \(X^k\) is the limit of the sets \(T_m\times\{0,1\}\) with the maps \(d_{mn}^k\). Since \(\tau_n^kd_{mn}^k=\tau_m^k\), the maps \(\tau_m^k\) identify this limit with \(M\times\{0,1\}\). So there are bijections \(\theta_k\colon M\times\{0,1\}\to X^k\) with \(\theta_k\tau_m^k=u_m^k\) for all \(m\). There is a number \(N\) such that \(X\) is constant from \(N\) on, and such that the elements \(m\) of \(M\) for which \(j(m,m)\le N\) and \(u_m\) is constant from \(N\) on form a cofinal subset \(U\). Let \(m\le n\) be elements of \(U\), and let \(k\) be greater than \(N\) and \(j(m,n)\). For \(z\in T_m\times\{0,1\}\) one has
  \[
    \theta_N\tau_n^N(z)=\theta_k\tau_n^k(z)=\theta_k\tau_m^k(z)=\theta_N\tau_m^N(z).
  \]
  So \(\tau_n^N\) and \(\tau_m^N\) are equal on \(T_m\times\{0,1\}\). Since \(j(m,m)\le N\), they move \((m,0)\), and this means that \(j(m,n)\le N\). Hence \(j\) is bounded on \(U\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:vi1-filtered-colimits}(b)}]
  Let \(\kappa>\aleph_0\) be a regular cardinal that is not weakly compact in \(\mathbf L\). The set of the ordinals smaller than \(\kappa\) is \(\pi\)-large for all \(\pi<\kappa\). We show that there is a subadditive function on it that is not bounded on any cofinal subset. So \(E\) does not satisfy \(L_\pi\) for \(\pi<\kappa\), and this proves the first statement. The second one follows, because the successor of a cardinal is not weakly compact.

  By a theorem of Lambie-Hanson and L\"ucke \cite[Corollary~1.2]{LambieHansonLucke2018} there is a tree \(T\) of height \(\kappa\) that has no branch of length \(\kappa\), with elements \(b_\alpha(k)\) of level \(\alpha\), for all \(\alpha<\kappa\) and \(k\in\mathbb N\), such that for \(\alpha<\beta\) one has \(b_\alpha(k)<b_\beta(k)\) for all large \(k\). Let \(j(\alpha,\beta)\) be the smallest number such that this is true for all \(k\ge j(\alpha,\beta)\), and let \(j(\alpha,\alpha)=0\). The first inequality in \eqref{eq:vi1-subadditive} is clear, and the second one is true because the elements of \(T\) that are smaller than a given element form a totally ordered set. If \(j\) were bounded by \(N\) on a cofinal set \(U\), then the elements of \(T\) that are smaller than \(b_\alpha(N)\) for some \(\alpha\in U\) would form a branch of length~\(\kappa\).
\end{proof}

The proposition gives also positive results. One of them uses a statement of Todor\v cevi\'c, the \emph{\(P\)-ideal dichotomy}. Let \(\mathcal I\) be a set of countable subsets of a set \(S\) that contains all finite subsets of \(S\), and with \(a\) and \(b\) all subsets of \(a\cup b\). Suppose that for every sequence \((a_i)\) in \(\mathcal I\) there is an \(a\in\mathcal I\) such that all sets \(a_i\setminus a\) are finite. The dichotomy says that then either there is an uncountable subset of \(S\) all of whose countable subsets belong to \(\mathcal I\), or \(S\) is the union of a sequence \((S_i)\) of subsets such that \(a\cap S_i\) is finite for all \(a\in\mathcal I\) and all \(i\). It follows from the proper forcing axiom, and it is compatible with the continuum hypothesis \cite{Todorcevic2000}. It is consistent with the usual axioms of set theory if the existence of a supercompact cardinal is; see \cite[Section~3]{BalcarJechPazak2005}.

\begin{corollary}\label{cor:vi1-eventually-constant}
  Let \(E\) be the category in Theorem~\textup{\ref{thm:vi1-filtered-colimits}(b)}.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E\) does not satisfy \(L_{\aleph_0}\).
    \item If the \(P\)-ideal dichotomy is true, then \(E\) is \(\aleph_1\)-accessible.
    \item Let \(\mu\) be a cardinal such that every filter on a set that is stable under intersections of fewer than \(\mu\) members is contained in an ultrafilter that is stable under countable intersections. Then \(E\) is \(\pi\)-accessible for all \(\pi\ge\mu\).
  \end{enumerate}
\end{corollary}
\sourcecredit{\textup{(c)} is due to Par\'e and Rosick\'y \cite[Example~3.3]{PareRosicky2013}. For the ordinals smaller than a regular cardinal \(\kappa\ge\aleph_2\) the statement on subadditive functions in the proof of \textup{(b)} is due to Todor\v cevi\'c and Viale; see Lambie-Hanson and Rinot \cite[Section~3]{LambieHansonRinot2022}, whose proof we follow.}

\begin{proof}
  (a) There is a subadditive function \(j\) on the set of the countable ordinals such that for all \(\beta\) and \(k\) there are only finitely many \(\alpha\) with \(j(\alpha,\beta)\le k\) \cite[Section~9.1]{Todorcevic2007}, \cite[Section~3]{LambieHansonRinot2022}. This ordered set is \(\aleph_0\)-large. If \(U\) is a cofinal subset, there is a \(\beta\in U\) such that infinitely many elements of \(U\) are smaller than \(\beta\). So \(j\) is not bounded on~\(U\).

  (b) Let \(j\) be a subadditive function on an \(\aleph_1\)-large ordered set \(M\). For \(p\in M\) let \(e_p\) be the function \(m\mapsto j(m,p)\) on the set of the \(m\le p\). By \eqref{eq:vi1-subadditive} one has \(\max(e_p(m),j(p,q))=\max(e_q(m),j(p,q))\) for \(m\le p\le q\). So if \(p\) and \(q\) are upper bounds of a subset \(a\) of \(M\), then \(e_p\) takes each value only finitely often on \(a\) if and only if \(e_q\) does: one compares both with an upper bound of \(p\) and \(q\). Let \(\mathcal I\) be the set of the countable subsets \(a\) of \(M\) with this property. It contains the finite sets, and with \(a\) and \(b\) all subsets of \(a\cup b\). Let \((a_i)\) be a sequence in \(\mathcal I\), let \(p\) be an upper bound of the union of the \(a_i\), and let \(a\) be the union of the sets \(\{m\in a_i:e_p(m)>i\}\). Then all \(a_i\setminus a\) are finite. An \(m\in a\) with \(e_p(m)\le k\) belongs to one of the sets \(a_i\) with \(i<k\). So \(a\) belongs to \(\mathcal I\), and we can apply the dichotomy to~\(\mathcal I\).

  Suppose that there is an uncountable subset of \(M\) all of whose countable subsets belong to \(\mathcal I\). We can suppose that it has \(\aleph_1\) elements. Then it has an upper bound \(p\), and \(e_p\) is constant on an infinite countable subset of it, which is a contradiction. So \(M\) is the union of a sequence \((S_i)\) as in the dichotomy. One of these sets is cofinal, and we call it \(S\). For \(p\in M\) the function \(e_p\) is bounded on the set of the \(m\in S\) with \(m\le p\). Otherwise this set would contain an infinite sequence on which \(e_p\) is strictly increasing, and this would be an infinite member of \(\mathcal I\) contained in \(S\). For \(c\in\mathbb N\) let \(S^c\) be the set of the \(p\in S\) such that \(j(m,p)\le c\) for all \(m\in S\) with \(m\le p\). The union of these sets is \(S\), so one of them is cofinal, and \(j\) is bounded on it. By Proposition~\ref{prop:vi1-eventually-constant} \(E\) is \(\aleph_1\)-accessible.

  (c) Let \(j\) be a subadditive function on a \(\pi\)-large ordered set \(M\) with \(\pi\ge\mu\). The subsets of \(M\) that contain one of the sets \(\{n:n\ge m\}\) form a filter that is stable under intersections of fewer than \(\mu\) members. Let \(\mathcal V\) be an ultrafilter that contains it and is stable under countable intersections. For every \(m\) the function \(n\mapsto j(m,n)\) has a constant value \(c(m)\) on a member of \(\mathcal V\), and \(c(m)\) has the same value \(c\) for all \(m\) in a member \(U\) of \(\mathcal V\). Let \(m\le m'\) be elements of \(U\). There is an \(n\ge m'\) with \(j(m,n)=c=j(m',n)\), and so \(j(m,m')\le c\) by \eqref{eq:vi1-subadditive}. Since \(U\) is cofinal, we can apply the proposition.
\end{proof}

\begin{remark}\label{rem:vi1-strength}
  How strong is the statement that \(E\) is accessible? If it is true, then Todor\v cevi\'c's principle \(\square(\kappa)\) is not true for any large regular cardinal \(\kappa\), because \(\square(\kappa)\) implies the existence of a tree as in the proof of Theorem~\ref{thm:vi1-filtered-colimits}(b) \cite[Theorem~1.1]{LambieHansonLucke2018}. By a theorem of Jensen, Schimmerling, Schindler and Steel there is then a transitive model of set theory that contains all ordinals and in which there are arbitrarily large Woodin cardinals \cite[Theorem~0.1]{JensenSchimmerlingSchindlerSteel2009}. So the statement cannot be proved, and one cannot prove that it is consistent with the usual axioms if these are consistent. On the other hand no large cardinal needs to exist. If one starts from a supercompact cardinal \(\kappa\) above which there is no inaccessible cardinal, and makes the proper forcing axiom true in the usual way, then \(\kappa\) becomes \(\aleph_2\). So there is no inaccessible cardinal any more, and \(E\) is \(\aleph_1\)-accessible. In particular the hypothesis in (a) is not necessary for the sequence in (b). We do not know what is necessary for the statement in (a).
\end{remark}

If small inductive limits exist in the fibers and are respected by the functors \(f^*\), then it is natural to look for the inductive limit among categories of the same kind. There it always exists.

\begin{proposition}\label{prop:vi1-colimit-cocontinuous}
  Suppose in addition that small inductive limits exist in the fibers \(E_b\) and that the functors \(f^*\) commute with them. Let \(f_*\) be the right adjoint of \(f^*\), and let \(\mathcal L\) be the category of the families of objects \(x_b\) of \(E_b\) with isomorphisms \(x_b\cong f_*x_{b'}\) for the arrows \(f\colon b'\to b\) of \(B\) that are compatible with the composition. Then \(\mathcal L\) is accessible, small inductive limits exist in \(\mathcal L\), and the projections \(\mathcal L\to E_b\) have left adjoints \(j_b\colon E_b\to\mathcal L\). If \(Z\) is a category in which small inductive limits exist, then \(h\mapsto(hj_b)\) is an equivalence from the category of the functors \(\mathcal L\to Z\) that commute with small inductive limits to the category of the families of functors \(h_b\colon E_b\to Z\) with the same property and with compatible isomorphisms \(h_b\cong h_{b'}f^*\).
\end{proposition}
\sourcecredit{Known. For the analogous statement on \(\infty\)-categories see Lurie \cite[5.5.3.4, 5.5.3.18]{LurieHTT}.}

\begin{proof}
  By Theorem~\ref{thm:vi1-representable-accessible}(a) and (d) the functors \(f_*\) exist and are accessible, and they commute with small projective limits. So \(\mathcal L\) is accessible by Theorem~\ref{thm:vi1-sections-accessible}, applied to the fibered category over \(B^\op\) that is defined by the \(f_*\). Small projective limits exist in \(\mathcal L\) and are calculated in the fibers. By Corollary~\ref{cor:vi1-limits-imply-colimits} small inductive limits exist in \(\mathcal L\), and by Theorem~\ref{thm:vi1-representable-accessible}(c) the projections have left adjoints \(j_b\). One has \(j_b\cong j_{b'}f^*\), because the right adjoints satisfy the corresponding equation. The objects \(j_b(y)\) are generating in \(\mathcal L\), since a morphism of \(\mathcal L\) is an isomorphism if its components are.

  Let a family \((h_b)\) be given, and let \(r_b\) be the right adjoint of \(h_b\). Then \(r_b\cong f_*r_{b'}\), so the \(r_b\) define a functor \(r\colon Z\to\mathcal L\). We show that it has a left adjoint \(h\). Then \(h\) commutes with small inductive limits, and \(hj_b\cong h_b\), because \(r_b\) is the composite of \(r\) with the projection. For \(x=j_b(y)\) one has \(\Hom(x,r(z))=\Hom(y,r_b(z))=\Hom(h_b(y),z)\), so the functor \(z\mapsto\Hom(x,r(z))\) is representable. The objects \(x\) with this property are stable under small inductive limits. By the proof of Theorem~\ref{thm:vi1-accessible-equiv} every object of \(\mathcal L\) is obtained from a small set of the objects \(j_b(y)\) by repeated small inductive limits. So \(h\) exists. Conversely, every functor \(h\colon\mathcal L\to Z\) that commutes with small inductive limits has a right adjoint. The morphisms between two such functors correspond to the morphisms between their right adjoints \(r\), so to the compatible families of morphisms between the \(r_b\), and to the morphisms between the families~\((h_b)\).
\end{proof}

\section{Tensor products}\label{sec:vi1-tensor}

At the end of scan~59 there is a program. Let \(C\) and \(C'\) be accessible categories in which small inductive limits exist. (He writes only ``accessible''.) For a category \(D\) with small projective limits let \(\uHom^*(C^\op\times C'^\op,D)\) be the category of the functors that commute with small projective limits in each of the two variables, and let \(\uHom'(C^\op,D)\) be the category of the functors \(C^\op\to D\) that commute with small projective limits. In the language of Chapter~\ref{ch:vi1-structures} the latter is the category \(T_{C^\op}(D)\) of the structures in \(D\) of the kind that \(C^\op\) represents. He wants to prove that \(\uHom^*(C^\op\times C'^\op,\Set)\) is accessible, and that it defines a category \(C*C'\) that is universal for pairings \(C\times C'\to C''\) that commute with inductive limits in each variable.

\begin{theorem}\label{thm:vi1-tensor-product}
  Let \(C\) and \(C'\) be accessible categories in which small inductive limits exist.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The category \(C*C'=\uHom^*(C^\op\times C'^\op,\Set)\) is accessible, and small inductive limits exist in it. It is equivalent to \(\uHom'(C^\op,C')\) and to \(\uHom'(C'^\op,C)\).
    \item There is a functor \(C\times C'\to C*C'\), \((x,x')\mapsto x*x'\), that commutes with small inductive limits in each variable, such that \(\Hom(x*x',H)=H(x,x')\) for all \(H\in C*C'\). If \(Z\) is a category in which small inductive limits exist, then by composition with it the functors \(C*C'\to Z\) that commute with small inductive limits correspond to the functors \(C\times C'\to Z\) that commute with small inductive limits in each variable.
    \item If small projective limits exist in \(D\), then \(\uHom^*(C^\op\times C'^\op,D)\) is equivalent to \(T_{C^\op}(T_{C'^\op}(D))\), to \(T_{C'^\op}(T_{C^\op}(D))\) and to \(T_{(C*C')^\op}(D)\).
    \item Let \(u\colon C_1\to C\) and \(u'\colon C'_1\to C'\) be functors between categories of the same kind that commute with small inductive limits. The functor \(H\mapsto H\circ(u\times u')\) from \(C*C'\) to \(C_1*C'_1\) is accessible. It is the right adjoint of the functor \(u*u'\colon C_1*C'_1\to C*C'\) that is defined by \(x*x'\mapsto u(x)*u'(x')\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scan~59]{GrothCote161-2}: (a) is marked for proof and he regards (c) as fairly clear. The tensor product of locally presentable categories is in Bird's thesis \cite[(5.1)]{Bird1984}. For categories of left exact functors see also Kelly \cite[10.3--10.5]{Kelly1982Finite}.}

\begin{proof}
  We choose \(\pi\) and small full subcategories \(A\subset C\) and \(A'\subset C'\) as in the last part of Theorem~\ref{thm:vi1-accessible-equiv}. So \(A\) is stable in \(C\) under inductive limits of diagrams with at most \(\pi\) arrows, and \(C\) is equivalent to the category of the presheaves on \(A\) that transform these inductive limits into projective limits. We say that a functor on \(A^\op\) is \(\pi\)-continuous if it transforms these inductive limits into projective limits.

  Let \(D\) be a category with small projective limits. The restriction to \(A^\op\) is an equivalence from \(\uHom'(C^\op,D)\) to the category of the \(\pi\)-continuous functors \(A^\op\to D\). This is Proposition~\ref{prop:vi1-projective-envelope}(a), applied to the category \(R=A^\op\), for which the \(\pi\)-continuous functors to \(\Set\) form the category~\(C\). We apply this to \(C\) and to \(C'\). Since projective limits in \(\uHom'(C'^\op,D)\) are calculated for each object of \(C'\), one has \(\uHom^*(C^\op\times C'^\op,D)=\uHom'(C^\op,\uHom'(C'^\op,D))\). It follows that this category is equivalent to the category of the functors \(A^\op\times A'^\op\to D\) that are \(\pi\)-continuous in each variable.

  (a) For \(D=\Set\) this is a full subcategory of the category of presheaves on \(A\times A'\). It is stable under small projective limits and under small \(\pi\)-large inductive limits, because in the category of sets the latter commute with projective limits of diagrams with at most \(\pi\) arrows. By Theorem~\ref{thm:vi1-reflective} it is accessible, small inductive limits exist in it, and the inclusion has a left adjoint \(L\). Let \(H\in C*C'\). By Theorem~\ref{thm:vi1-representable-accessible}(a) the functors \(H(x,-)\) are representable by objects of \(C'\), and this gives the equivalence with \(\uHom'(C^\op,C')\).

  (b) Let \(\mathcal P\) be the category of presheaves on \(A\times A'\), and let \(k\colon A\times A'\to Z\) be a functor that commutes with inductive limits of diagrams with at most \(\pi\) arrows in each variable. It extends to a functor \(\overline k\colon\mathcal P\to Z\) that commutes with small inductive limits, and \(\overline k\) has the right adjoint \(z\mapsto\Hom(k(-,-),z)\), which has its values in \(C*C'\). So \(\Hom(\overline k(G),z)=\Hom(\overline k(L(G)),z)\) for \(G\in\mathcal P\). As inductive limits in \(C*C'\) are obtained by applying \(L\) to those in \(\mathcal P\), the restriction of \(\overline k\) to \(C*C'\) commutes with small inductive limits. Conversely, a functor \(C*C'\to Z\) that commutes with small inductive limits is determined by its composite with \(A\times A'\to\mathcal P\to C*C'\), and the same is true for morphisms of functors. So the functors \(C*C'\to Z\) that commute with small inductive limits correspond to the functors \(k\) that we have considered. By the second paragraph of the proof, applied to \(D=Z^\op\), these correspond to the functors \(C\times C'\to Z\) that commute with small inductive limits in each variable. The functor \((x,x')\mapsto x*x'\) is the one that corresponds to the identity of \(C*C'\). For \(a\in A\) and \(a'\in A'\) one has \(a*a'=L(h_{(a,a')})\) and \(\Hom(a*a',H)=H(a,a')\). In both sides of this formula one can pass to inductive limits in each variable, and so it is true for all \(x\) and~\(x'\).

  (c) The first two equivalences are clear from what we have said in the second paragraph, and the third one is (b) for \(Z=D^\op\).

  (d) The functor \((x,x')\mapsto u(x)*u'(x')\) commutes with small inductive limits in each variable, so it defines a functor \(u*u'\) by~(b). For \(H\in C*C'\) one has \(\Hom(u(x)*u'(x'),H)=H(u(x),u'(x'))=\Hom(x*x',H\circ(u\times u'))\). As every object of \(C_1*C'_1\) is an inductive limit of objects \(x*x'\), it follows that \(H\mapsto H\circ(u\times u')\) is right adjoint to \(u*u'\), and it is accessible by Theorem~\ref{thm:vi1-representable-accessible}(d).
\end{proof}

If \(C\) and \(C'\) are topoi, \(C*C'\) is their product in the 2-category of topoi (Theorem~\ref{thm:vi1-topos-products}).

\section{The questions and their answers}\label{sec:vi1-accessible-answers}

The numbers are those of the scans of cote~161-2. Scan~58 contains only two formulas, which are deleted.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}@{}}
\toprule
Scan & Question or statement & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Question or statement & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
55 & Does the first theorem hold if \(E\) only satisfies \(L_\pi\)? & Yes, with one more condition: Theorem~\ref{thm:vi1-accessible-equiv}. Without it not: Counterexample~\ref{ce:vi1-generating-not-ind} \\ \addlinespace[0.35em]
55 & The two filtrations are equal for all large cardinals & Not true in general: Correction~\ref{corr:vi1-filtrations}. True for suitable cardinals: Theorem~\ref{thm:vi1-change-of-cardinal} \\ \addlinespace[0.35em]
55 & Descriptions of the accessible functors & Right: Corollary~\ref{cor:vi1-accessible-functors} \\ \addlinespace[0.35em]
55 & An accessible functor respects small objects for all large cardinals & Not true in general: Counterexample~\ref{ce:vi1-accessible-diagonal}. What is true: Theorem~\ref{thm:vi1-functors-small-objects} \\ \addlinespace[0.35em]
55 & Representable and pro-representable functors on \(E\) & Right: Theorem~\ref{thm:vi1-representable-accessible}(a), (b) \\ \addlinespace[0.35em]
55 & Criterion for left adjoints and left pro-adjoints & Needs a condition on the target category: Theorem~\ref{thm:vi1-representable-accessible}(c), (d), Correction~\ref{corr:vi1-adjoint-target} \\ \addlinespace[0.35em]
55 & Sections and cartesian sections of a fibered category & Yes, Theorem~\ref{thm:vi1-sections-accessible}. See also the \hyperlink{viasectionbound}{bound for cartesian sections} \\ \addlinespace[0.35em]
55 & The inductive limit of a fibered category is accessible (to be verified) & Not true: Counterexample~\ref{ce:vi1-colimit-not-accessible}. For filtered systems it depends on set theory: Theorem~\ref{thm:vi1-filtered-colimits}, Proposition~\ref{prop:vi1-eventually-constant}. A true variant: Proposition~\ref{prop:vi1-colimit-cocontinuous} \\ \addlinespace[0.35em]
56 & Is the definition of SGA~4 the right one? & Yes if small inductive limits exist in \(E\), as he says: Theorem~\ref{thm:vi1-accessible-equiv}(d) \\ \addlinespace[0.35em]
56 & With \(L\), fiber products and a small strictly generating subcategory, does accessibility of \(\Ker\) imply that of \(E\)? & Equivalent as a general assertion to Vop\v enka's principle. See Theorem~\ref{thm:vi1-vopenka}(d) and the argument following its proof. \\ \addlinespace[0.35em]
56 & Corollary for a small strictly generating subcategory when all small inductive limits exist & Right: Theorem~\ref{thm:vi1-kernel-criterion} \\ \addlinespace[0.35em]
56 & Topoi and, more generally, categories with exact filtered inductive limits and a small generating family & Yes, with small inductive limits and finite projective limits. See Proposition~\ref{prop:vi1-exact-limits-accessible}. \\ \addlinespace[0.35em]
56 & \((\mathrm{Ens})^\circ\) and \((\mathrm{Ab})^\circ\) are not accessible & Right: Proposition~\ref{prop:vi1-opposite-accessible-objects}. For one of his reasons see Correction~\ref{corr:vi1-cokernels-products} \\ \addlinespace[0.35em]
56, 61 & Can one take \(\pi''\) as the bound in the third axiom of a cardinal filtration? & For sets the criterion is in Proposition~\ref{prop:vi1-cardinal-filtration}(b). See the \hyperlink{viafiltrationlevels}{two levels} \\ \addlinespace[0.35em]
59 & Is a category with small inductive limits and a small strictly generating subcategory accessible? & Equivalent to Vop\v enka's principle: Theorem~\ref{thm:vi1-vopenka} \\ \addlinespace[0.35em]
59 & Counterexample \((\mathrm{Ens})^\circ\), example ``opposite of a topos'' & For nondegenerate Grothendieck topoi the hypotheses hold exactly when the measurable cardinals are bounded. See Proposition~\ref{prop:vi1-isbell}, Theorem~\ref{thm:vi1-codense-topos} \\ \addlinespace[0.35em]
59 & Every set with at least two elements is a strict cogenerator & Not true: Correction~\ref{corr:vi1-cogenerating-sets} \\ \addlinespace[0.35em]
59 & Categories of structures in accessible categories, and free structures & Right: Corollary~\ref{cor:vi1-structures-accessible} \\ \addlinespace[0.35em]
59 & To be proved: the category \(C*C'\) & Theorem~\ref{thm:vi1-tensor-product} \\ \addlinespace[0.35em]
60 & Lemma on \(\Ind_\pi(C)\), and its converse & Right: Lemma~\ref{lem:vi1-ind-pi}, Theorem~\ref{thm:vi1-accessible-equiv} \\ \addlinespace[0.35em]
60 & Can the two filtrations be different? & Yes, also in the category of sets: Correction~\ref{corr:vi1-filtrations} \\ \addlinespace[0.35em]
60, 61 & The first filtration is a cardinal filtration & Not true in general: Correction~\ref{corr:vi1-filtrations}. The second one is: Proposition~\ref{prop:vi1-cardinal-filtration} \\ \addlinespace[0.35em]
60 & \(E\) is \(\pi'\)-accessible for all \(\pi'\ge\pi\) if inductive limits exist & Right: Proposition~\ref{prop:vi1-filtered-limits-all-cardinals} \\ \addlinespace[0.35em]
61 & Which categories should be called accessible & Theorem~\ref{thm:vi1-accessible-equiv}(d) \\ \addlinespace[0.35em]
62 & Description of the \(\pi\)-accessible objects by limits of small systems & Right: Proposition~\ref{prop:vi1-filtered-limits-all-cardinals}. The addition on cofinal sets is not: see the text after it \\
\end{longtable}

%% file: 01d_limits_and_products_of_topoi.tex
\chapter{Limits and products of topoi}\label{ch:vi1-limits}

A topological space \(X\) gives the topos \(\Top(X)\) of the sheaves of sets on \(X\), and many notions of topology have a meaning for arbitrary topoi. This chapter is about the first constructions that one wants to transfer: products, fiber products and projective limits. The product of two topoi \(E\) and \(F\) is defined by its morphisms. It is a topos \(P\) such that a morphism from any topos to \(P\) is the same as a pair of morphisms to \(E\) and to \(F\). One has to prove that it exists. If \(E=\Top(X)\) and \(F=\Top(Y)\), one also has to ask whether it is \(\Top(X\times Y)\).

Grothendieck treats these questions with the idea that a topos \(R\) represents a kind of structure. A morphism of topoi \(X\to R\) is given by its inverse image functor \(R\to X\), which commutes with inductive limits and with finite projective limits. Such a functor is determined by its values on a small generating subcategory of \(R\), and there it has to satisfy conditions that can be written down. So one can describe \(R\) by generators and relations, and a limit of topoi is obtained by putting the generators and the relations of all of them together. Cote~161-2 contains this argument, in a dossier entitled ``Topos et structures alg\'ebriques'' \cite[cote~161-2, scans~18--24]{GrothCote161-2}. Cote~161-3 begins with the products of topoi, their comparison with the products of spaces, the filtered limits of topoi of presheaves, and the functors on a topos that commute with inductive limits \cite[cote~161-3, scans~4--22, 29]{GrothCote161-3}. We find the following.

\begin{itemize}
  \item Every small projective system of topoi has a limit (Theorem~\ref{thm:vi1-limits-of-topoi}). His proof is complete. SGA~4 proves this only for filtered systems. One of his remarks has to be corrected: the image of the first factor of a fiber product need not generate it (Correction~\ref{corr:vi1-image-not-generating}).
  \item The product of \(E\) and \(F\) is the category of the functors \(E^\op\times F^\op\to\Set\) that commute with projective limits in each variable (Theorem~\ref{thm:vi1-topos-products}). This is the tensor product of \(E\) and \(F\) as categories with inductive limits, in the form that is now standard. We add the formula for inverse images, where he leaves a question mark. In two other files he asks for the product of a presheaf topos with an arbitrary topos. We give the comparison and show why the two direct images alone do not characterize its image.
  \item He doubts that a filtered limit of topoi of presheaves is again one, with essential projections. The doubt is justified (Counterexample~\ref{ce:vi1-cantor-limit}). In the case that he calculates, the limit is a topos of presheaves. We give the formula for the inverse image functor of a projection, which he leaves blank, and determine when the projection is essential (Proposition~\ref{prop:vi1-filtered-presheaf-limits}).
  \item \(\Top(X\times Y)\) is a subtopos of \(\Top(X)\times\Top(Y)\), and it is everything if and only if the product topos has enough points. He proves that this is so for all \(Y\) if every nonempty locally closed part of \(X\) contains a point with a quasi-compact neighborhood (Proposition~\ref{prop:vi1-spatial-product}). Isbell found almost the same condition in 1981 and proved that it is necessary if \(X\) is completely regular (Theorem~\ref{thm:vi1-isbell-c-scattered}).
  \item For infinite products he announces counterexamples with discrete spaces, but the argument stops at a question mark. We prove that for nonempty discrete spaces \(X_i\) the topos \(\Top(\prod X_i)\) is the product of the topoi \(\Top(X_i)\) if and only if all but countably many \(X_i\) are finite (Theorem~\ref{thm:vi1-infinite-products}). So the counterexamples exist, but only for uncountable products.
\end{itemize}

For topoi \(X\) and \(E\) we write \(\uHom_{\mathrm{top}}(X,E)\) for the category of the morphisms \(X\to E\). An arrow \(f\to g\) is a morphism of functors \(g^*\to f^*\), as in SGA~4 \cite[IV, 3.2]{SGA4}. So \(f\mapsto f^*\) identifies \(\uHom_{\mathrm{top}}(X,E)^\op\) with the category of the functors \(E\to X\) that commute with small inductive limits and with finite projective limits. We often use the following description \cite[IV, 4.9.4]{SGA4}. Let \(C\) be a small site with finite projective limits, and let \(\widetilde C\) be the topos of sheaves on \(C\). Restriction to \(C\) is an equivalence from \(\uHom_{\mathrm{top}}(X,\widetilde C)^\op\) to the category of the left exact functors \(C\to X\) that transform covering families into epimorphic families.

\section{Functors on a category of sheaves}\label{sec:vi1-functors-on-sheaves}

Let \(C\) be a small site, \(a\colon\widehat C\to\widetilde C\) the functor ``associated sheaf'' and \(\varepsilon\colon C\to\widetilde C\) the canonical functor. Let \(A\) be a category with small inductive limits. Grothendieck asks for the functors \(\widetilde C\to A\) that commute with small inductive limits, in terms of their restrictions to \(C\) \cite[cote~161-3, scans~18--22]{GrothCote161-3}. For \(u\colon\widetilde C\to A\) and \(u_0\colon C\to A\) he puts
\[
  \alpha(u)=u\circ\varepsilon,\qquad \beta(u_0)(F)=\colim_{(x,s)\in C/F}u_0(x),
\]
where \(C/F\) is the category of the pairs \((x,s)\) with \(x\in C\) and \(s\in F(x)\). Since \(F\) is the inductive limit of the \(\varepsilon(x)\) over \(C/F\), there is a canonical morphism \(i_u\colon\beta\alpha(u)\to u\). An object \(x\) of \(C\) with its canonical section of \(\varepsilon(x)\) gives a canonical morphism \(j_{u_0}\colon u_0\to\alpha\beta(u_0)\).

\begin{proposition}\label{prop:vi1-sheaf-colimits}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\beta\) is left adjoint to \(\alpha\), with the adjunction morphisms \(i\) and \(j\). The functor \(\alpha\) is fully faithful on the category of the functors \(\widetilde C\to A\) that commute with small inductive limits.
    \item Let \(u_0\colon C\to A\) be a functor, and let \(\widehat u_0\colon\widehat C\to A\) be the functor that extends \(u_0\) and commutes with small inductive limits. The following are equivalent:
      \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
        \item \(u_0\cong\alpha(u)\) for a functor \(u\) that commutes with small inductive limits;
        \item \(\widehat u_0\) transforms every bicovering morphism, that is every \(s\) such that \(a(s)\) is an isomorphism, into an isomorphism;
        \item for every covering sieve \(R\) of an object \(x\) of \(C\) the canonical morphism from \(\colim_{(y\to x)\in R}u_0(y)\) to \(u_0(x)\) is an isomorphism;
        \item for every \(\xi\in A\) the presheaf \(x\mapsto\Hom(u_0(x),\xi)\) is a sheaf.
      \end{enumerate}
      In this case \(u=\beta(u_0)\).
    \item Suppose that \(C\) has fiber products, that \(A\) is a topos and that \(u_0\) commutes with fiber products. Then the conditions in \textup{(b)} hold if and only if \(u_0\) transforms covering families into epimorphic families.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~4, 18--21]{GrothCote161-3}; \textup{(iv)} is on scan~4. If \(A\) is the category of sheaves on a second site, \textup{(b)} and \textup{(c)} are in SGA~4 \cite[III, 1.2, 1.6]{SGA4}. For \textup{(b)} compare Pitts \cite[Proposition~1.5]{Pitts1985}.}

\begin{proof}
  (a) A section \(s\in F(x)\) is the same as a morphism \(\varepsilon(x)\to F\). A morphism \(\varphi\colon u_0\to u\varepsilon\) gives the morphisms \(u_0(x)\to u(\varepsilon(x))\to u(F)\) for \((x,s)\in C/F\), so it gives a morphism \(\beta(u_0)\to u\). One recovers \(\varphi\) by composing with \(j_{u_0}\). The identity of \(u\varepsilon\) corresponds to \(i_u\). If \(u\) commutes with small inductive limits, then \(i_u\) is an isomorphism, and \(\Hom(u,u')\cong\Hom(\beta\alpha(u),u')\cong\Hom(\alpha(u),\alpha(u'))\).

  (b) The functor \(\widehat u_0\) is left adjoint to \(\xi\mapsto\Hom(u_0(-),\xi)\). So \(\widehat u_0(s)\) is an isomorphism if and only if \(\Hom(s,\Hom(u_0(-),\xi))\) is bijective for every \(\xi\in A\). For the inclusion \(s\) of a sieve \(R\) of \(x\) in \(x\) one has \(\widehat u_0(R)=\colim_Ru_0\). This shows that (iii) and (iv) are equivalent. If \(G\) is a sheaf, then \(\Hom(s,G)\) is bijective for every bicovering \(s\), so (iv) implies (ii), and (ii) implies (iii). If (i) holds, then \(\widehat u_0\cong u\circ a\), because both functors commute with inductive limits and agree on \(C\), and (ii) follows. Suppose (ii), and let \(u\) be the restriction of \(\widehat u_0\) to \(\widetilde C\), that is \(u=\beta(u_0)\). For every presheaf \(F\) the morphism \(F\to a(F)\) is bicovering, so \(\widehat u_0(F)\cong u(a(F))\). With \(F=x\in C\) this gives \(u_0\cong\alpha(u)\). The inductive limit of a diagram \((F_\lambda)\) in \(\widetilde C\) is \(a(F)\), where \(F\) is its limit in \(\widehat C\). Hence \(u(a(F))\cong\widehat u_0(F)\cong\colim u(F_\lambda)\), and (i) holds.

  (c) It is enough to consider the sieve \(R\) generated by a covering family \((x_\lambda\to x)\). In \(\widehat C\) it is the cokernel of the two morphisms \(\coprod x_\lambda\times_xx_\mu\rightrightarrows\coprod x_\lambda\). So \(\widehat u_0(R)\) is the cokernel of \(\coprod u_0(x_\lambda)\times_{u_0(x)}u_0(x_\mu)\rightrightarrows\coprod u_0(x_\lambda)\). In a topos this is the image of \(\coprod u_0(x_\lambda)\) in \(u_0(x)\).
\end{proof}

On scan~19 he announces a proof of (a), which is not on the page. He notes there that \(j_{u_0}\) is an isomorphism for every \(u_0\) if the topology of \(C\) is coarser than the canonical one. In this case \(\varepsilon\) is fully faithful, and \(C/\varepsilon(x)\) has a final object.

He then asks whether (ii) can be replaced by the condition that covering families go to epimorphic families. He answers in the negative in the margin. He gives no example.

\begin{counterexample}\label{ce:vi1-epimorphic-not-enough}
  Let \(C\) be the ordered set of the open subsets of the discrete space \(\{p,q\}\), and let \(u_0\colon C\to\Set\) be the functor with \(u_0(\emptyset)=\emptyset\) and with \(u_0(U)\) a point for \(U\ne\emptyset\). Then \(u_0\) transforms covering families into surjective families, but it does not extend to a functor \(\widetilde C\to\Set\) that commutes with inductive limits. So \(\beta(u_0)\) does not commute with inductive limits.
\end{counterexample}

\begin{proof}
  The open sets \(\emptyset\), \(\{p\}\), \(\{q\}\) form a covering sieve \(R\) of \(\{p,q\}\), and \(\colim_Ru_0\) has two elements.
\end{proof}

SGA~4 has another example, a constant functor between two sites \cite[III, 1.9.3]{SGA4}. By (c) the functor in such an example cannot commute with fiber products. For the description of the morphisms into \(\widetilde C\) this is no restriction, since inverse image functors are left exact.

\section{Projective limits of topoi}\label{sec:vi1-limits-of-topoi}

Let \(B\) be a small category. A \emph{projective system} of topoi over \(B\) consists of topoi \(E_b\) for the objects \(b\) of \(B\), of morphisms of topoi \(f\colon E_b\to E_c\) for the arrows \(f\colon b\to c\), and of transitive isomorphisms between the composites. For a topos \(X\) let \(\uLim_b\uHom_{\mathrm{top}}(X,E_b)\) be the category of the families of morphisms \(h_b\colon X\to E_b\) with transitive isomorphisms \(f\circ h_b\cong h_c\) for the arrows \(f\colon b\to c\). A \emph{projective limit} of the system is a topos \(L\) with such a family \((p_b\colon L\to E_b)\) for which the functors
\begin{equation}\label{eq:vi1-limit-of-topoi}
  \uHom_{\mathrm{top}}(X,L)\longrightarrow\uLim_b\uHom_{\mathrm{top}}(X,E_b),\qquad h\longmapsto(p_b\circ h),
\end{equation}
are equivalences for all topoi \(X\) \cite[VI, 8.1.1]{SGA4}. The corresponding inductive limits are the topoi of cartesian sections in Theorem~\ref{thm:vi1-cartesian-sections-topos}. Projective limits are more difficult, since they are not calculated in the category of categories. One has to construct a site for \(L\). The following lemma provides topoi that represent a structure with additional conditions.

\begin{lemma}\label{lem:vi1-subtopos-of-arrows}
  Let \(P\) be a topos and \(\Sigma\) a small set of arrows of \(P\). There is a subtopos \(P_\Sigma\) of \(P\) such that a morphism of topoi \(f\colon X\to P\) factors through \(P_\Sigma\) if and only if \(f^*\) transforms the arrows in \(\Sigma\) into isomorphisms.
\end{lemma}
\sourcecredit{\cite[cote~161-2, scans~18--19]{GrothCote161-2}; an exercise in SGA~4 \cite[IV, 9.1.7]{SGA4}.}

\begin{proof}
  The functor \(f^*\) inverts \(s\colon F\to G\) if and only if it inverts the monomorphisms \(F\to F\times_GF\) and \(\operatorname{Im}(s)\to G\). So we may suppose that \(\Sigma\) consists of monomorphisms. Let \(C\) be a small generating full subcategory of \(P\) that is stable under finite projective limits, with the induced topology. A monomorphism \(F\to G\) is inverted by \(f^*\) if and only if the monomorphisms \(F\times_Gx\to x\) are, for all \(x\in C\) and all \(x\to G\). So we may suppose that \(\Sigma\) consists of monomorphisms \(R\to x\) with \(x\in C\). Take the coarsest topology on \(C\) that is finer than the given one and for which the arrows \(y\to x\) that factor through \(R\) are a covering family, for every \(R\to x\) in \(\Sigma\). The sheaves for this topology form a subtopos \(P_\Sigma\). By \cite[IV, 4.9.4]{SGA4} the morphism \(f\) factors through \(P_\Sigma\) if and only if \(f^*\) transforms these families into epimorphic families, and this means \(f^*(R)=f^*(x)\).
\end{proof}

\begin{lemma}\label{lem:vi1-functors-on-small-category}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item For every small category \(D\) there is a topos \(P(D)\) with a functor \(D\to P(D)\) such that \(h\mapsto h^*|_D\) is an equivalence from \(\uHom_{\mathrm{top}}(X,P(D))^\op\) to \(\uHom(D,X)\) for every topos \(X\). It is generated by the finite projective limits of objects of \(D\).
    \item Let \(C\) be a small generating full subcategory of a topos \(E\). The morphism \(E\to P(C)\) that corresponds to the inclusion \(C\to E\) is an embedding.
  \end{enumerate}
\end{lemma}
\sourcecredit{\textup{(a)}: \cite[cote~161-2, scan~18]{GrothCote161-2}.}

\begin{proof}
  (a) Let \(D^\flat\) be the opposite of the category of the finite inductive limits of representable functors \(D\to\Set\). It has finite projective limits, and \(d\mapsto\Hom(d,-)\) is a fully faithful functor \(D\to D^\flat\). If \(Y\) is a category with finite projective limits, a functor \(k\colon D\to Y\) extends to a left exact functor \(D^\flat\to Y\) which carries \(\colim\Hom(d_\lambda,-)\) to \(\lim k(d_\lambda)\). In this way \(\uHom(D,Y)\) is equivalent to the category of the left exact functors \(D^\flat\to Y\). Let \(P(D)\) be the topos of presheaves on \(D^\flat\). It is generated by the objects of \(D^\flat\). By \cite[IV, 4.9.4]{SGA4} we have
  \[
    \uHom_{\mathrm{top}}(X,P(D))^\op\simeq\uHom_\lex(D^\flat,X)\simeq\uHom(D,X).
  \]

  (b) Let \(j\colon E\to P(C)\) be this morphism. For \(F\in E\) the presheaf \(j_*(F)\) carries \(z\in C^\flat\) to \(\Hom(j^*(z),F)\). If \(x\in C\), then the arrows \(x\to z\) of \(C^\flat\) are the arrows \(x\to j^*(z)\) of \(E\), because \(j^*(z)\) is the projective limit in \(E\) of a diagram in \(C\) with the limit \(z\) in \(C^\flat\). As \(j^*(z)\) is covered by objects of \(C\), a morphism \(j_*(F)\to j_*(F')\) is determined by its restriction to \(C\). It comes from exactly one morphism \(F\to F'\), since \(E\) is equivalent to the topos of sheaves on \(C\) \cite[IV, 1.2.1]{SGA4}. So \(j_*\) is fully faithful.
\end{proof}

\begin{theorem}\label{thm:vi1-limits-of-topoi}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Every small projective system \((E_b)_{b\in B}\) of topoi has a projective limit \(L\).
    \item Let \(C_b\) be a small generating full subcategory of \(E_b\) for every \(b\in B\), and suppose that \(f^*(C_c)\subset C_b\), up to isomorphism, for all arrows \(f\colon b\to c\). Then \(L\) is generated by the finite projective limits of objects \(p_b^*(x)\) with \(b\in B\) and \(x\in C_b\).
    \item If \(B\) is cofiltered and \(J_b\) is a generating family of \(E_b\) for every \(b\), then the objects \(p_b^*(x)\) with \(b\in B\) and \(x\in J_b\) generate \(L\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~21--23]{GrothCote161-2}. For cofiltered \(B\) see SGA~4 \cite[VI, 8.2.3]{SGA4}. For the history see the text after the proof.}

\begin{proof}
  A family \((h_b\colon X\to E_b)\) is given by functors on small categories that are linked by isomorphisms. This is the same as one functor on a small category \(D\). The topos \(P(D)\) represents all functors on \(D\), and \(L\) is the subtopos that represents those which come from morphisms of topoi.

  Let \(C_b\) be as in (b). There are such categories: start with arbitrary small generating subcategories and add inverse images. The \(C_b\) form a fibered category \(C\) over \(B\) with the inverse image functors \(f^*\). Let \(D\) be the category that is obtained from \(C\) by inverting the cartesian arrows. For every category \(Y\) a functor \(k\colon D\to Y\) is the same as a family of functors \(k_b\colon C_b\to Y\) with transitive isomorphisms \(k_b\circ f^*\cong k_c\) for the arrows \(f\colon b\to c\).

  By Lemma~\ref{lem:vi1-functors-on-small-category}(b), \(E_b\) is a subtopos of \(P(C_b)\). So there is a small set \(\Sigma_b\) of arrows of \(P(C_b)\) such that a morphism \(X\to P(C_b)\) factors through \(E_b\) if and only if its inverse image functor inverts \(\Sigma_b\). One can take the inclusions \(R\to z\) of the covering sieves for the topology on \(C_b^\flat\) that defines \(E_b\). The functors \(C_b\to D\) define morphisms \(P(D)\to P(C_b)\). Let \(\Sigma\) be the set of the inverse images in \(P(D)\) of the arrows in the sets \(\Sigma_b\), and let \(L=P(D)_\Sigma\) as in Lemma~\ref{lem:vi1-subtopos-of-arrows}. For every topos \(X\) the category \(\uHom_{\mathrm{top}}(X,L)^\op\) is equivalent to the category of the families \((k_b)\) in which every \(k_b\colon C_b\to X\) comes from a morphism \(h_b\colon X\to E_b\). The isomorphisms \(k_b\circ f^*\cong k_c\) are then isomorphisms \(h_b^*f^*\cong h_c^*\) of inverse image functors, again since \(E_c\to P(C_c)\) is an embedding. This proves (a).

  (b) The topos \(P(D)\) is generated by the finite projective limits of objects of \(D\), so \(L\) is generated by their images. Every object of \(D\) is an object of some \(C_b\), and its image in \(L\) is \(p_b^*(x)\).

  (c) We can choose the \(C_b\) stable under finite projective limits. As \(B\) is cofiltered, \(D\) is the filtered inductive limit of the categories \(C_b\). It has finite projective limits, and the functors \(C_b\to D\) are left exact. A functor \(k\) on \(D\) is left exact if and only if all \(k_b\) are. So \(L\) is the topos of sheaves on \(D\) for the coarsest topology for which the functors \(C_b\to D\) are continuous, and the \(p_b^*(x)\) with \(x\in C_b\) generate \(L\). Every such object is covered by objects \(p_b^*(y)\) with \(y\in J_b\).
\end{proof}

If the \(C_b\) are stable under finite projective limits, the conditions on the functors \(k_b\) are simple: they have to be left exact and to transform covering families into epimorphic families \cite[IV, 4.9.4]{SGA4}. This is how he states them on scan~22. He adds that one obtains a subtopos of \(P(D)\) for other choices of the \(C_b\), too. For the choice of these categories one could use cardinal filtrations, but Grothendieck thinks the method disproportionate to the problem.

SGA~4 proves the existence of the limit for cofiltered \(B\) \cite[VI, 8.2.3]{SGA4}. Fiber products are announced there for a paragraph that did not appear \cite[IV, 5.13]{SGA4}, and in an exercise and in a list of open questions their existence is attributed to Deligne \cite[IV, 9.1.6~d), 9.1.14]{SGA4}. Grothendieck writes that the construction is already familiar in some form and that he gives another one. Giraud \cite[pp.~43 and~54--55, Proposition~3.4]{Giraud1972} also credits an earlier announcement by Hakim. His route to the fiber product is through stacks and subtopoi. See also Diaconescu \cite{Diaconescu1975} and Johnstone \cite[Proposition~4.47]{Johnstone1977}. For \(\infty\)-topoi Lurie proves the existence of fiber products and of all limits. The proof for fiber products there is the one of the dossier: an amalgamated sum of small categories with finite limits, the topos of presheaves on it, and a subtopos \cite[Lemma~6.3.4.4 to Corollary~6.3.4.7]{LurieHTT}.

\begin{correction}[161-2, scan~22]\label{corr:vi1-image-not-generating}
  Let \(U=R\times_TS\) be a fiber product that is constructed with small categories \(R_0\), \(S_0\), \(T_0\) in \(R\), \(S\), \(T\). He concludes that the inverse image functor \(R\to U\) has generating image if \(T_0\to S_0\) is surjective on objects. In the case that he needs, \(S=P(S_0)\) for a small category \(S_0\), and \(T=P(T_0)\) for the set \(T_0\) of its objects. Then \(U\) represents the structures of the kind \(R\) with additional arrows between given objects. The conclusion does not follow.

  Let \(R=T\) be the topos that represents the pairs of objects \((A,B)\), and let \(S\) represent the arrows \(A\to B\). Then \(U=S\). The topos \(S\) is the category of the functors from the category of the maps \(M\to N\) of finite sets to the category of sets, and \(A\), \(B\) are the functors \((M\to N)\mapsto M\) and \((M\to N)\mapsto N\). The objects \(A^m\times B^n\) generate \(T\). In \(S\) the object \(A^m\times B^n\) is represented by the inclusion of \(\{1,\dots,m\}\) in a set with \(m+n\) elements. As this map is injective, every morphism \(A^m\times B^n\to A\times_BA\) factors through the diagonal \(A\to A\times_BA\). The diagonal is not an isomorphism, so the image of \(T\) does not generate \(S\).

  The finite projective limits of objects of the image do generate \(U\). This is seen as in the proof of Theorem~\ref{thm:vi1-limits-of-topoi}(b), which uses only that \(S\to P(S_0)\) and \(T\to P(T_0)\) are embeddings. For filtered systems his statement on generators is right, by Theorem~\ref{thm:vi1-limits-of-topoi}(c).
\end{correction}

\begin{remark}\label{rem:vi1-oriented-products}
  In the proof one can invert only the cartesian arrows of \(C\) over some of the arrows \(f\colon b\to c\) of \(B\). One obtains a topos \(L'\) for which a morphism \(X\to L'\) is a family \((h_b)\) with transitive morphisms \(h_c\to f\circ h_b\) that are isomorphisms for the chosen \(f\). For example, let \(f\colon X\to S\) and \(g\colon Y\to S\) be morphisms of topoi, and choose \(g\). Then \(L'\) represents the triples \((h_1,h_2,t)\) with \(h_1\colon Z\to X\), \(h_2\colon Z\to Y\) and an arbitrary morphism \(t\colon g\circ h_2\to f\circ h_1\). This is the oriented product of \(X\) and \(Y\) over \(S\), which Deligne introduced for the theory of vanishing cycles. Illusie gives a site for it and proves this universal property \cite[Section~1]{IllusieOriented}.
\end{remark}

\section{Products of topoi}\label{sec:products-of-topoi}

For products there is a better description than the general one. Let \(E\) and \(F\) be topoi. Grothendieck considers the category \(\Pi(E,F)\) of the sheaves on \(E\) with values in \(F\). It is symmetric in \(E\) and \(F\), and it is their product.

\begin{theorem}\label{thm:vi1-topos-products}
  Let \(C\) and \(D\) be small sites with finite projective limits, \(E=\widetilde C\) and \(F=\widetilde D\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The following categories are equivalent:
      \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
        \item the functors \(\varphi\colon E^\op\to F\) that commute with small projective limits;
        \item the functors \(\psi\colon F^\op\to E\) that commute with small projective limits;
        \item the functors \(B\colon E^\op\times F^\op\to\Set\) that commute with small projective limits in each variable;
        \item the presheaves on \(C\times D\) that are sheaves in each variable (``bifaisceaux'').
      \end{enumerate}
      We write \(\Pi(E,F)\) for this category. The equivalences are given by \(B(X,Y)=\Hom_F(Y,\varphi(X))=\Hom_E(X,\psi(Y))\) and by restriction to \(C\times D\).
    \item \(\Pi(E,F)\) is a topos, and it is the product of \(E\) and \(F\). The direct image functors of the projections to \(E\) and \(F\) are \(B\mapsto B(-,e_F)\) and \(B\mapsto B(e_E,-)\), where \(e_E\) and \(e_F\) are the final objects.
    \item Let \(u\colon E\to E'\) and \(v\colon F\to F'\) be morphisms of topoi. The direct image functor of \(u\times v\) is given by
      \[
        (u\times v)_*(B)(X',Y')=B(u^*X',v^*Y').
      \]
      Let \(C'\subset E'\) and \(D'\subset F'\) be small generating full subcategories that are stable under finite projective limits, and suppose that \(C\) and \(D\) are such subcategories of \(E\) and \(F\) and contain \(u^*(C')\) and \(v^*(D')\). Then \((u\times v)^*(B')\) is the sheaf associated with the presheaf
      \[
        (x,y)\longmapsto\colim_{x\to u^*(x'),\ y\to v^*(y')}B'(x',y')
      \]
      on \(C\times D\), where the inductive limit is over the objects \(x'\) of \(C'\) and \(y'\) of \(D'\) with arrows \(x\to u^*(x')\) and \(y\to v^*(y')\). A transition from the term at \((x',y')\) to the term at \((x'',y'')\) comes from arrows \(x''\to x'\) and \(y''\to y'\) inducing the two given arrows at \((x',y')\) by composition.
    \item For \(X\in E\) and \(Y\in F\) let \(X\boxtimes Y\) be the product of the inverse images of \(X\) and \(Y\) in \(\Pi(E,F)\). For every category \(A\) with small inductive limits, composition with \((X,Y)\mapsto X\boxtimes Y\) is an equivalence from the category of the functors \(\Pi(E,F)\to A\) that commute with small inductive limits to the category of the functors \(E\times F\to A\) that commute with small inductive limits in each variable.
  \end{enumerate}
\end{theorem}
\sourcecredit{\textup{(a)}--\textup{(c)}: \cite[cote~161-3, scans~4--7]{GrothCote161-3}, except the formula for the inverse image functor. \textup{(d)}: Pitts \cite[Theorem~2.3]{Pitts1985}, for topoi over a base topos. For \(\infty\)-topoi: Lurie \cite[Theorem~7.3.3.9]{LurieHTT}, \cite[4.8.1.17, 4.8.1.19]{LurieHA}.}

\begin{proof}
  (a) A functor \(F^\op\to\Set\) that commutes with small projective limits is a sheaf for the canonical topology of \(F\), so it is representable \cite[IV, 1.2]{SGA4}. Hence \(B\) determines \(\varphi\), and (i) and (iii) are equivalent. By symmetry (ii) and (iii) are equivalent. The restriction of \(B\) to \(C\times D\) is a sheaf in each variable. Conversely, let \(B\) be as in (iv). The sheaves \(\varphi(x)=B(x,-)\) on \(D\) define a functor \(C^\op\to F\), and for \(Y\in F\) the presheaf \(x\mapsto\Hom_F(Y,\varphi(x))=\lim_{D/Y}B(x,y)\) is a sheaf on \(C\). By Proposition~\ref{prop:vi1-sheaf-colimits}(b), applied to \(\varphi^\op\colon C\to F^\op\), there is a unique extension of \(\varphi\) as in~(i).

  (b) The families \((x_\lambda,y)\to(x,y)\) and \((x,y_\mu)\to(x,y)\), with covering families \((x_\lambda\to x)\) in \(C\) and \((y_\mu\to y)\) in \(D\), are stable under base change. By \cite[II, 2.3]{SGA4} a presheaf on \(C\times D\) is a sheaf for the topology \(\pi\) generated by them if and only if it is a sheaf in each variable. So \(\Pi(E,F)\) is a topos. Let \(X\) be a topos and let \(w\colon C\times D\to X\) be a left exact functor. As \((x,y)\) is the product of \((x,e)\) and \((e,y)\), we have \(w(x,y)=w_1(x)\times w_2(y)\) with the left exact functors \(w_1(x)=w(x,e)\) and \(w_2(y)=w(e,y)\). Conversely, two left exact functors \(w_1\) and \(w_2\) define a left exact functor \(w\) by this formula. If \(w_1\) and \(w_2\) transform covering families into epimorphic families, then so does \(w\) for the families that generate \(\pi\), since epimorphic families are stable under base change. The converse is clear. By \cite[IV, 4.9.4]{SGA4} this gives an equivalence \(\uHom_{\mathrm{top}}(X,\Pi(E,F))\simeq\uHom_{\mathrm{top}}(X,E)\times\uHom_{\mathrm{top}}(X,F)\). The inverse image functor of the projection to \(E\) extends \(x\mapsto(x,e)\), so its direct image functor is \(B\mapsto B(-,e)\).

  (c) By (b) and its proof, \((u\times v)^*\) carries the sheaf associated with \((x',y')\) to \(u^*(x')\boxtimes v^*(y')\), and \(\Hom(X\boxtimes Y,B)=B(X,Y)\) for \(X\in E\), \(Y\in F\), as one sees first for \(X\in C\), \(Y\in D\). The formula for the direct image follows. The functor \((u^*,v^*)\colon C'\times D'\to C\times D\) is a morphism of sites that defines \(u\times v\), and the last formula is the general formula for its inverse image functor \cite[III, 1.3]{SGA4}.

  (d) By Proposition~\ref{prop:vi1-sheaf-colimits}(b), applied to the site \((C\times D,\pi)\), the functors on \(\Pi(E,F)\) correspond to the functors \(w\colon C\times D\to A\) for which \(\Hom(w(-,-),\xi)\) is a sheaf in each variable, for every \(\xi\in A\). By the same proposition \(w(-,y)\) extends to a functor \(w_1(-,y)\) on \(E\) that commutes with inductive limits, for every \(y\in D\). For \(X\in E\) the presheaf \(\Hom(w_1(X,-),\xi)=\lim_{C/X}\Hom(w(x,-),\xi)\) is a sheaf on \(D\), so \(w_1(X,-)\) extends to a functor on \(F\) that commutes with inductive limits. One obtains the functors on \(E\times F\) in~(d).
\end{proof}

There are two qualifications to the formulas in the notes. On scan~4 of cote~161-3 the test for an \(F\)-valued sheaf \(\varphi\) uses \(\Hom_F(\varphi(x),y)\), with an insertion about the direction of the arrows. The presheaf in \(x\) is \(\Hom_F(y,\varphi(x))\), as on scan~6. On scan~7 Grothendieck emphasizes that the left exactness in (b) is \emph{joint}. Requiring it separately would already force \(w(x,e)\) and \(w(e,y)\) to be final. Thus in the calculation on scan~8, for functors \(\varphi,\varphi'\) on the two factors, the second factor in the last two lines must still carry the prime.

On scan~5 he defines the direct image functor of \(u\times v\) by the formula in (c) and leaves the inverse image functor open. He proves that it exists by reducing to the case where one of the two morphisms is an identity and the other factor is a topos of presheaves \(\widehat C\). The functor is then \(\varphi\mapsto v_*\circ\varphi\) on \(\uHom(C^\op,F)\), and \(\varphi'\mapsto v^*\circ\varphi'\) is a left exact left adjoint. For two discrete spaces with \(m\) and \(n\) points an object of the product is a family of \(mn\) sets. A pair of sheaves on the two spaces consists of \(m+n\) sets. For example, take \(m=n=1\). The final object has two subobjects in the product topos and four in the product of categories.

By (d) the product of topoi is a tensor product. In Lurie's theory the tensor product of two presentable \(\infty\)-categories \(\mathscr A\) and \(\mathscr B\) is described by the same formula, as the \(\infty\)-category of the functors \(\mathscr A^\op\to\mathscr B\) that commute with projective limits \cite[4.8.1.17]{LurieHA}.

\smallskip
\noindent\leavevmode\phantomsection\label{vi1-product-kan}\emph{A presheaf topos as one factor.}
The last display of a cancelled page in cote~161-6 \cite[scan~23]{GrothCote161-6} recurs as formula~(2) on scan~18 of cote~161-4 \cite{GrothCote161-4}. The first page gives the more general question. For an arbitrary small category \(C\) and a Grothendieck topos \(E\), does one have
\[
  \gamma(C,E)\colon
  \pi(C,E)=\uHom(C^\op,E)\ \xrightarrow{\ \sim\ }\ 
                         \widehat C\times_{\mathrm{Top}} E \,?
\]
Here \(\pi\) is his notation on these sheets. For the argument by sites see Pitts \cite[proof of Theorem~2.3, pp.~50--52]{Pitts1985} and Lafforgue \cite[slide~47]{Lafforgue2024Products}. For the two manuscript questions we follow GPT-6 Astra (OpenAI, ChatGPT Pro mode) \cite[161-6, \S5 and 161-4, scan~18]{Astra161Products} and its further comparison of 26~November 2026.

The answer is yes, even when \(C\) has no final object. Indeed, apply Theorem~\ref{thm:vi1-topos-products}(a), (b) to \(\widehat C\) and \(E\), presenting them first by small generating sites closed under finite limits. Restriction along Yoneda identifies the functors \((\widehat C)^\op\to E\) commuting with small projective limits with \emph{all} functors \(C^\op\to E\), by Proposition~\ref{prop:vi1-sheaf-colimits} for the trivial topology on \(C\). Explicitly the value of the extension of \(U\) at \(A\) is the limit of \(U(c)\) over the opposite of the category of elements of \(A\). The two projections have inverse images
\[
  A\longmapsto\bigl(c\longmapsto\coprod_{A(c)}1_E\bigr),
  \qquad
  Y\longmapsto\bigl(c\longmapsto Y\bigr).
\]
Indeed, evaluated at \(c\), the object \(A\boxtimes Y\) is the coproduct of \(A(c)\) copies of \(Y\). To see this, write \(A\) as a colimit of representables. For a representable \(h_d\), the formula for \(h_d\boxtimes Y\) follows from
\(\Hom(h_d\boxtimes Y,U)=\Hom_E(Y,U(d))\) by Yoneda, and coproducts indexed by sets preserve colimits in the indexing set. This identifies the equivalence with the particular comparison on scan~23. The map \(C\to 1\) on that sheet is the unique functor to the one-object category with only its identity.

In particular \(E=\widehat D\) gives \(\widehat{C\times D}\). If \(C\) is a disjoint union one obtains a family of diagrams, one on each summand. For a connected nonempty groupoid choose an object with automorphism group \(G\). A diagram amounts to an object of \(E\) with a right \(G\)-action, equivalently an action of the constant group of \(E\). These are the cases considered on the cancelled page.

The marginal question on scan~23 asks for the direct image. Given \(f\colon C\to C'\) and a geometric morphism \(g\colon E\to E'\), the inverse image sends \(V\) to \(g^*Vf^\op\). Consequently
\[
 \bigl(\pi(f,g)_*U\bigr)(c')
    \simeq g_*\!\!\lim_{(f\downarrow c')^\op} U(c)
    \simeq \lim_{(f\downarrow c')^\op} g_*U(c),
\]
where the objects of \(f\downarrow c'\) are the arrows \(f(c)\to c'\) with their sources specified. In fact a map \(g^*Vf^\op\to U\) amounts by adjunction to a map \(Vf^\op\to g_*U\). At \(c'\) the latter supplies a cone by restriction along every such arrow. Conversely, evaluate the cones at \(1_{f(c)}\). These constructions are inverse by naturality. This is right Kan extension, and the two orders agree since \(g_*\) preserves limits.

\smallskip
\noindent\leavevmode\phantomsection\label{vi1-product-image}\emph{Which diagrams belong to the product subtopos?}
Take as on scan~18 a fully faithful \(i\colon C\hookrightarrow C'\) and an embedding \(j\colon E=\widetilde D\hookrightarrow\widehat D\). In the finite-limit argument on that sheet the target attached to a small category \(A\) is the presheaf topos \(\widehat A\). As GPT-6.2 Astra (OpenAI, ChatGPT Work, max) observed in reading scans~16 and~18, the diagram gives \(\pi(C,\widetilde D)\) as the domain in question in the last line of scan~18.

Now \(\alpha=\pi(i,j)\) is an embedding. Its direct image first applies \(j_*\) pointwise and then takes the right Kan extension. The first step is fully faithful by hypothesis. Restricting the extension back to \(C\) recovers the original diagram since \(i\) is fully faithful, so the second step is fully faithful too. For \(B\) in \(\widehat{C'\times D}\) the conditions for membership in the image are
\[
 \begin{array}{ll}
 B(c',-)\in j_*E & \text{for every }c'\in C',\\
 B(-,d)\in \widehat i_*\widehat C & \text{for every }d\in D ,
 \end{array}
\]
where membership means up to isomorphism. Indeed the Kan extension is computed by limits, hence preserves the sheaf condition in \(D\). Conversely, restrict \(B\) to \(C\times D\). The first condition makes this a diagram in sheaves and the second says that its extension recovers \(B\), since the comparison is an isomorphism at each \(d\). This proves the intersection formula begun on scan~16, marked as cancelled in the transcription. It agrees with the intersection of subtopoi since a morphism to the ambient product factors through the product of the two embeddings precisely when each component factors through the corresponding embedding.

The last test on scan~18 asks only for membership of \(p_*B\) and \(q_*B\) in the two factors, where \(p,q\) are the projections. The following square of GPT-6 Astra \cite[square of presheaves]{Astra161Products} shows the difference. Take \(C'=D=(0\to1)\), let \(i\) pick \(0\) and take for \(j\) the same point in the second factor. Its inverse image evaluates at \(0\). Its direct image gives the constant arrow, since there is just one arrow from \(0\) to either object. Equivalently, on \(D\) let \(0\to1\) cover \(1\). The product of these two point topoi has as image the constant squares up to isomorphism. Consider the presheaf
\[
 \begin{array}{ccc@{\qquad}ccc}
 B(1,1)&\longrightarrow&B(0,1)&
 \{0\}&\longrightarrow&\{0\}\\
 \downarrow&&\downarrow&\downarrow&&\downarrow\\
 B(1,0)&\longrightarrow&B(0,0)&
 \{0\}&\longrightarrow&\{0,1\}
 \end{array}
\]
with all arrows inclusions. The two projections take the limit over the omitted variable. Since \(1\) is initial in the opposite arrow category, these limits are \(B(-,1)\) and \(B(1,-)\), both constant singletons. Yet the maps into \(B(0,0)\) are not invertible. This leaves the product equivalence intact and explains why one needs the whole rows and columns.

\smallskip
\noindent
For an arbitrary family of topoi one has to replace \(C\times D\) by a restricted product.

\begin{proposition}\label{prop:vi1-topos-products-family}
  Let \((C_i)_{i\in I}\) be a small family of small sites with finite projective limits, and let \(E_i=\widetilde C_i\). Let \(\prod'C_i\) be the full subcategory of \(\prod C_i\) formed by the families \((x_i)\) for which \(x_i\) is a final object of \(C_i\) for all but finitely many \(i\). Then the product of the topoi \(E_i\) is the category of the presheaves on \(\prod'C_i\) that are sheaves in each variable. In particular the product of the topoi \(\widehat C_i\) is the topos of presheaves on \(\prod'C_i\).
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~8--9]{GrothCote161-3}. He states the result for the \(\widehat C_i\) without proof and deduces the general case from it, by intersecting the inverse images of the subtopoi \(\widetilde C_i\) of \(\widehat C_i\).}

\begin{proof}
  For \(z\in C_i\) let \(\iota_i(z)\) be the family with \(z\) at the place \(i\) and final objects at the other places. Finite projective limits in \(\prod'C_i\) are formed at each place, and an object \((x_i)\) is the product of the finitely many \(\iota_i(x_i)\) for which \(x_i\) is not final. So the left exact functors \(w\) from \(\prod'C_i\) to a topos \(X\) correspond to the families of left exact functors \(w_i=w\circ\iota_i\colon C_i\to X\), with \(w((x_i))=\prod w_i(x_i)\), where only finitely many factors matter. The rest of the proof of Theorem~\ref{thm:vi1-topos-products}(b) applies.
\end{proof}

\section{Filtered limits of topoi of presheaves}\label{sec:vi1-limits-presheaf-topoi}

A functor \(f\colon C'\to C\) between small categories defines a morphism of topoi \(\widehat C'\to\widehat C\) with the inverse image functor \(G\mapsto G\circ f\). This functor commutes with all projective limits. A morphism with this property is called \emph{essential}. Let \(I\) be a filtered ordered set, let \(C_i\) be a small category for \(i\in I\), and let \(f_{ij}\colon C_j\to C_i\) be functors for \(i\le j\), with transitive isomorphisms \(f_{ij}f_{jk}\cong f_{ik}\). Let \(\mathscr X\) be the limit of the topoi \(\widehat C_i\), with the projections \(p_i\colon\mathscr X\to\widehat C_i\). Grothendieck writes that it is doubtful whether \(\mathscr X\) is again a topos of presheaves and whether the \(p_i\) are essential \cite[cote~161-3, scan~16]{GrothCote161-3}.

\begin{counterexample}\label{ce:vi1-cantor-limit}
  Let \(C_n\) be the discrete category \(\{0,1\}^n\), for \(n\in\mathbb N\), and let the functors \(C_{n+1}\to C_n\) be the projections. The limit of the topoi \(\widehat C_n\) is the topos of sheaves on the Cantor space \(K=\{0,1\}^{\mathbb N}\). It is not equivalent to a topos of presheaves, and the projections to the \(\widehat C_n\) are not essential.
\end{counterexample}

\begin{proof}
  We have \(\widehat C_n=\Top(\{0,1\}^n)=\Top(\{0,1\})^n\), so the limit is the product of countably many copies of \(\Top(\{0,1\})\). By Proposition~\ref{prop:vi1-spatial-product}(b) this is \(\Top(K)\). A topos of presheaves on a nonempty category has essential points, namely those defined by the objects of the category. An essential point of \(\Top(K)\) would be a point of \(K\) with a smallest open neighborhood \cite[IV, 7.6~b)]{SGA4}. There is none. If one of the projections were essential, then so would be its composite with the essential morphism \(\Top(\{0,1\}^n)\to\Set\), and \(K\) would be locally connected \cite[IV, 7.6~i)]{SGA4}.
\end{proof}

A cancelled calculation in cote~161-4 \cite[scan~26]{GrothCote161-4} puts a slice topos beside an internal Hom. It mentions an infinite set \(E\), a two-element set and the topos of the compact space \(I^E\). If \(I\) denotes the discrete two-point space and \(E=\mathbb N\), this gives the space of Counterexample~\ref{ce:vi1-cantor-limit}. As GPT-6.2 Astra cautions, the surviving words determine neither that choice of \(I\) nor the comparison intended in the diagram.

By a theorem of Moerdijk the projections are connected and locally connected, and therefore essential, if all transition morphisms are connected and locally connected \cite[Theorem~5.1]{Moerdijk1986}. In the counterexample the transition morphisms are locally connected but not connected.

He then calculates \(\mathscr X\) in the case that the \(f_{ij}\) have right adjoints \(g_{ji}\colon C_i\to C_j\). Let \(C\) be the inductive limit of the categories \(C_i\) with the functors \(g_{ji}\), and let \(\alpha_i\colon C_i\to C\) be the canonical functors. For \(x\in C_j\), \(i\in I\) and \(l\ge k\ge i,j\) the adjunction morphism \(f_{kl}g_{lk}\to\id\) gives an arrow
\[
  f_{il}g_{lj}(x)\cong f_{ik}f_{kl}g_{lk}g_{kj}(x)\longrightarrow f_{ik}g_{kj}(x).
\]
So the objects \(f_{ik}g_{kj}(x)\) form a projective system in \(C_i\).

\begin{proposition}\label{prop:vi1-filtered-presheaf-limits}
  Suppose that the functors \(f_{ij}\) have right adjoints \(g_{ji}\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(\mathscr X\) is the topos of presheaves on \(C\), with \(p_{i*}(F)=F\circ\alpha_i\). The functor \(p_i^*\) extends \(\alpha_i\) and commutes with inductive limits. For \(G\in\widehat C_i\) and \(x\in C_j\),
      \begin{equation}\label{eq:vi1-presheaf-limit-inverse-image}
        p_i^*(G)(\alpha_j(x))=\colim_{k\ge i,j}G(f_{ik}g_{kj}(x)).
      \end{equation}
    \item Suppose that in \(C_i\) every projector has an image. Then \(p_i\) is essential if and only if \(\alpha_i\) has a left adjoint \(\varphi_i\colon C\to C_i\). In this case \(p_i^*(G)=G\circ\varphi_i\).
    \item If the functors \(g_{ji}\) are fully faithful, all \(p_i\) are essential, and \(\varphi_i(\alpha_j(x))=f_{ij}(x)\) for \(j\ge i\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\textup{(a)}: \cite[cote~161-3, scan~16]{GrothCote161-3}, where the right-hand side of~\eqref{eq:vi1-presheaf-limit-inverse-image} is left blank.}

\begin{proof}
  (a) By Proposition~\ref{prop:vi1-sheaf-colimits}, for the trivial topology, \(\uHom_{\mathrm{top}}(X,\widehat C)^\op\) is the category of the functors \(u\colon C\to X\) for which the extension \(\widehat u\colon\widehat C\to X\) is left exact. We call such functors flat. The functor \(G\mapsto G\circ f_{ij}\) carries \(\Hom(-,y)\) to \(\Hom(f_{ij}(-),y)=\Hom(-,g_{ji}(y))\), so it extends \(g_{ji}\). Hence a family of morphisms from \(X\) to the \(\widehat C_i\) with transitive isomorphisms is a family of flat functors \(u_i\colon C_i\to X\) with \(u_jg_{ji}\cong u_i\). This is a functor \(u\colon C\to X\) for which all \(u\alpha_i\) are flat. We show that this holds if and only if \(u\) is flat.

  Let \((\alpha_i)_!\colon\widehat C_i\to\widehat C\) be the functor that extends \(\alpha_i\) and commutes with inductive limits. We first prove~\eqref{eq:vi1-presheaf-limit-inverse-image} for this functor. Both sides commute with inductive limits in \(G\), and for \(G=\Hom(-,y)\) we have
  \[
    \Hom_C(\alpha_j(x),\alpha_i(y))=\colim_k\Hom_{C_k}(g_{kj}(x),g_{ki}(y))=\colim_k\Hom_{C_i}(f_{ik}g_{kj}(x),y).
  \]
  Since filtered inductive limits of sets commute with finite projective limits, \((\alpha_i)_!\) is left exact. So if \(\widehat u\) is left exact, then \((u\alpha_i)^\wedge=\widehat u\circ(\alpha_i)_!\) is left exact. Conversely, for \(F\in\widehat C\) the category \(C/F\) is the filtered inductive limit of the categories \(C_i/(F\circ\alpha_i)\), and therefore \(\widehat u(F)=\colim_i(u\alpha_i)^\wedge(F\circ\alpha_i)\). This is a filtered inductive limit of left exact functors of \(F\), hence left exact.

  So \(\widehat C\) is the limit, and \(p_i^*=(\alpha_i)_!\). Its right adjoint is \(F\mapsto F\circ\alpha_i\).

  (b) If \(\alpha_i\) has a left adjoint \(\varphi_i\), then \((\alpha_i)_!\) carries \(\Hom(-,y)\) to \(\Hom(-,\alpha_i(y))=\Hom(\varphi_i(-),y)\). So \(p_i^*(G)=G\circ\varphi_i\), and \(p_i\) is essential. Conversely, suppose that \(p_i^*\) commutes with projective limits. Then for \(c\in C\) the functor \(G\mapsto p_i^*(G)(c)\) commutes with all limits and is the inverse image functor of an essential point of \(\widehat C_i\). By the hypothesis on \(C_i\) it is \(G\mapsto G(z)\) for an object \(z\) of \(C_i\) \cite[IV, 7.6~e)]{SGA4}. With \(G=\Hom(-,y)\) this gives \(\Hom(z,y)\cong\Hom_C(c,\alpha_i(y))\), functorially in \(y\).

  (c) If the \(g_{lk}\) are fully faithful, then \(f_{kl}g_{lk}\cong\id\), so for \(k\ge j\ge i\) the object \(f_{ik}g_{kj}(x)\cong f_{ij}(x)\) does not depend on \(k\). Now use~\eqref{eq:vi1-presheaf-limit-inverse-image}.
\end{proof}

Even if the right adjoints exist, the projections need not be essential.

\begin{example}\label{ex:vi1-non-essential-projection}
  Let \(C_n\) be the ordered set \(\mathbb Z\) for all \(n\in\mathbb N\), and let \(f_{n,n+1}(x)=2x\). The right adjoint is \(y\mapsto[y/2]\), the integral part. If one applies it repeatedly, every integer becomes \(0\) or \(-1\). So \(C\) is the ordered set \(\{-1<0\}\), and \(\mathscr X\) is the topos of presheaves on it. Formula~\eqref{eq:vi1-presheaf-limit-inverse-image} gives \(p_0^*(G)(0)=G(0)\) and
  \[
    p_0^*(G)(-1)=\colim_kG(-2^k)=\colim_{y\to-\infty}G(y).
  \]
  The functor \(\alpha_0\) has no left adjoint, since \(-1\le\alpha_0(y)\) for all \(y\in\mathbb Z\), and there is no smallest integer. So \(p_0\) is not essential.
\end{example}

\section{Products of topological spaces}\label{sec:vi1-products-of-spaces}

Let \((X_i)_{i\in I}\) be a family of nonempty topological spaces and \(Z=\prod X_i\). We write \(\Op(X)\) for the ordered set of the open subsets of a space \(X\). The projections of \(Z\) define a morphism
\begin{equation}\label{eq:vi1-spatial-prod}
  c\colon\Top(Z)\longrightarrow\prod_{i\in I}\Top(X_i),
\end{equation}
and Grothendieck asks when it is an equivalence.

By Proposition~\ref{prop:vi1-topos-products-family} the topos \(P=\prod\Top(X_i)\) is the category of sheaves on the ordered set \(\prod'\Op(X_i)\) of the families \((U_i)\) of open sets with \(U_i=X_i\) for all but finitely many \(i\), for the topology \(\pi\) that is generated by the coverings in one variable. We call such a family a \emph{cylinder} and denote it by the open subset \(\prod U_i\) of \(Z\). (All families with an empty factor give the empty set. They also give the same subobject of the final object of \(P\), the empty one, since they are covered by the empty family.) The cylinders form a basis of the topology of \(Z\). A family of cylinders \(W_\lambda\subset W\) with \(W=\bigcup W_\lambda\) need not cover \(W\) for the topology \(\pi\). We write \(\sup W_\lambda\) for the supremum in the ordered set \(\Op(P)\) of the subobjects of the final object of \(P\). So the family covers \(W\) for \(\pi\) if and only if \(\sup W_\lambda=W\).

\begin{proposition}\label{prop:vi1-product-comparison}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(c\) is an embedding. Every point of \(P\) factors through \(\Top(Z)\), and \(\Top(Z)\) is the smallest subtopos of \(P\) with this property.
    \item The following are equivalent:
      \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
        \item \(c\) is an equivalence;
        \item \(P\) has enough points;
        \item if a cylinder \(W\) is the union of cylinders \(W_\lambda\), then \(\sup W_\lambda=W\);
        \item for every complete lattice \(\sigma\) in which finite infima distribute over arbitrary suprema, the maps \(\gamma\colon\Op(Z)\to\sigma\) that commute with arbitrary suprema and finite infima correspond bijectively to the families of such maps \(\gamma_i\colon\Op(X_i)\to\sigma\), by \(\gamma_i(U)=\gamma(\mathrm{pr}_i^{-1}(U))\).
      \end{enumerate}
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~10, 29]{GrothCote161-3}, for two factors. The margin of scan~10 extends the assertion about points to arbitrary families. The notation at the start of the comparison of the two topologies needs care. Sheaves separately in the two variables give the product of the topoi. Sheaves for all set-theoretic coverings of rectangles give the topos of the product space, as in the rest of the passage. On scan~29 the argument for injectivity in \textup{(iv)} is crossed out. He asks for bijectivity.}

\begin{proof}
  (a) Let \(F\) be a sheaf on \(Z\). Then \(c_*(F)\) is the restriction of \(F\) to the cylinders, and \(c^*c_*(F)\) is the sheaf associated with the presheaf \(V\mapsto\colim_{V\subset W}F(W)\), where \(W\) runs over the cylinders that contain \(V\). Its stalk at \(z\) is \(\colim_{z\in W}F(W)=F_z\), because the cylinders form a basis. So \(c^*c_*(F)=F\), and \(c\) is an embedding.

  The points of \(\Top(X)\) are the irreducible closed subsets of \(X\) \cite[IV, 7.1.6]{SGA4}. So a point of \(P\) is a family of irreducible closed subsets \(F_i\) of \(X_i\). The product \(\prod F_i\) is closed and irreducible, since two nonempty cylinders \(\prod(U_i\cap F_i)\) and \(\prod(V_i\cap F_i)\) of it have a common point. It defines a point of \(\Top(Z)\) with the image \((F_i)\). Hence all points of \(P\) factor through \(\Top(Z)\). Now let \(P'\) be a subtopos of \(P\) through which all points of \(P\) factor, and let \(s\) be an arrow of \(P\) that becomes an isomorphism in \(P'\). Then \(s\) becomes an isomorphism at every point of \(P\), in particular at the points of \(Z\), and \(c^*(s)\) is an isomorphism. So \(\Top(Z)\subset P'\) \cite[IV, 9.1.7]{SGA4}.

  (b) By (a), \(\Top(Z)\) is the category of the sheaves on \(\prod'\Op(X_i)\) for the topology \(\pi'\) of the coverings in the sense of sets, which is finer than \(\pi\). So \(c\) is an equivalence if and only if \(\pi=\pi'\), and this is (iii). Clearly (i) implies (ii). If \(P\) has enough points, then an arrow \(s\) of \(P\) for which \(c^*(s)\) is an isomorphism is an isomorphism by (a), and \(c\) is an equivalence.

  For \(\sigma\) as in (iv) let \(\Sh(\sigma)\) be the topos of sheaves on \(\sigma\) for the topology defined by the suprema. The subobjects of its final object are the elements of \(\sigma\). By \cite[IV, 4.9.4]{SGA4} the morphisms \(\Sh(\sigma)\to\Top(X)\) are the maps \(\Op(X)\to\sigma\) that commute with arbitrary suprema and finite infima. So (i) implies (iv). Suppose (iv), and take \(\sigma=\Op(P)\) with the maps \(\gamma_i\) that carry \(U\) to the cylinder \(\mathrm{pr}_i^{-1}(U)\). The corresponding map \(\gamma\colon\Op(Z)\to\Op(P)\) is the identity on the cylinders. Hence \(W=\bigcup W_\lambda\) implies \(W=\sup W_\lambda\).
\end{proof}

In particular \(\Top(X\times Y)\) depends only on the topoi \(\Top(X)\) and \(\Top(Y)\), as he remarks at the beginning. The topos \(P\) is generated by the subobjects of its final object. If it does not have enough points, it is not the topos of any space \cite[IV, 7.1.9]{SGA4}. The ordered set \(\Op(P)\) describes the product of the \(X_i\) in the category of locales, in which a space is replaced by the lattice of its open sets. Its existence is due to B\'enabou, as Isbell reports \cite[p.~116]{Isbell1981}. For this reason the following results are found in the literature under the name of products of locales. A locale is called spatial if it comes from a space.

\begin{proposition}\label{prop:vi1-spatial-product}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Suppose that every nonempty locally closed subset of \(X\) contains a point that has a quasi-compact neighborhood in this subset. This holds, for example, if every point of \(X\) has a fundamental system of quasi-compact neighborhoods. Then \(\Top(X\times Y)\to\Top(X)\times\Top(Y)\) is an equivalence for every space \(Y\).
    \item Suppose that all but at most one of the spaces \(X_i\) satisfy the condition in \textup{(a)} and that all but finitely many of them are quasi-compact. Then \(\Top(\prod X_i)\to\prod\Top(X_i)\) is an equivalence.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~10--13]{GrothCote161-3}. For the credit in the literature see the text after Theorem~\ref{thm:vi1-isbell-c-scattered}.}

\begin{proof}
  (a) Let \(U\times V=\bigcup_{\lambda\in\Lambda}U_\lambda\times V_\lambda\) be a covering of a cylinder by cylinders and \(S=\sup U_\lambda\times V_\lambda\). Suprema of open sets in one variable are unions, so there is a largest open subset \(U'\) of \(U\) with \(U'\times V\le S\). Suppose that \(L=U\smallsetminus U'\) is not empty. Let \(x\) be a point of \(L\) that has a quasi-compact neighborhood \(T\) in \(L\), and let \(U''\subset U\) be an open neighborhood of \(x\) with \(U''\cap L\subset T\). For \(y\in V\) the set \(T\times\{y\}\) is contained in the union of finitely many \(U_\lambda\times V_\lambda\) with \(y\in V_\lambda\). Let \(V_y\) be the intersection of these \(V_\lambda\). The union of the corresponding \(U_\lambda\) contains \(T\). Together with \(U'\) it contains \(U'\cup U''\). Hence \((U'\cup U'')\times V_y\le S\). This holds for all \(y\in V\), so \((U'\cup U'')\times V\le S\), and \(U'\) was not maximal. Therefore \(U'=U\) and \(S=U\times V\).

  (b) For finite \(I\) this follows from (a) by induction. In general let \(W=\bigcup W_\lambda\) be a covering of a cylinder by cylinders and \(S=\sup W_\lambda\). Choose a finite subset \(J\) of \(I\) such that \(X_i\) is quasi-compact for \(i\notin J\) and such that \(W=U\times Q\) with \(U\) open in \(\prod_{i\in J}X_i\) and \(Q=\prod_{i\notin J}X_i\). For \(z\in U\) the set \(\{z\}\times Q\) is quasi-compact. So it is contained in the union of finitely many \(W_\lambda\), and this union also contains \(U_z\times Q\) for a cylinder \(U_z\subset U\) around \(z\). These finitely many \(W_\lambda\) are inverse images of cylinders of a finite partial product. There the assertion is known, so \(U_z\times Q\le S\). As it is known for \(J\), too, we can take the supremum over all \(z\in U\) and obtain \(W\le S\).
\end{proof}

In the statement on scan~12 all factors but one are quasi-compact. A few lines below he notes that finitely many exceptions are allowed.

\begin{counterexample}[Isbell]\label{ce:vi1-nonspatial-product}
  Let \(T\) be a nonempty Hausdorff space, and let \(D\) and \(E\) be two dense subspaces of \(T\) without a common point. Then \(\Top(D\times E)\to\Top(D)\times\Top(E)\) is not an equivalence.
\end{counterexample}
\sourcecredit{Isbell \cite[Theorem~2]{Isbell1981} uses disjoint subspaces with nonempty intersection as sublocales. We use his covering. For dense subspaces Goubault-Larrecq \cite{GoubaultLarrecq2017Product} gives an explicit proof using regular open sets and a Galois connection, and Bannister \cite[Proposition~3.15]{Bannister2024} uses forcing with the nonempty open sets of \(T\). Here two maps to a single Boolean algebra test the formula of scan~29 directly.}

\begin{proof}
  Let \(\sigma\) be the ordered set of the regular open subsets of \(T\), that is of the open sets \(U\) that are the interior of their closure. It is a complete Boolean algebra. The infimum of two elements is their intersection, and the supremum of a family is the interior of the closure of the union. Let \(r(U)\) be the interior of the closure of an open set \(U\). The map \(r\colon\Op(T)\to\sigma\) commutes with arbitrary suprema and with finite infima. Indeed \(U\) and \(r(U)\) have the same closure, so the unions of any family of opens and of their regularizations have the same closure. In \(r(U)\cap r(V)\) the two opens \(U\) and \(V\) have dense open traces. Their intersection is therefore dense there, giving \(r(U)\cap r(V)\subset r(U\cap V)\). The reverse inclusion and \(r(T)=T\) are immediate. As \(D\) is dense, \(U\) and \(U\cap D\) have the same closure, so \(r(U)\) depends only on \(U\cap D\). Therefore \(U\cap D\mapsto r(U)\) is a map \(\Op(D)\to\sigma\) that commutes with arbitrary suprema and finite infima. The same holds for \(E\).

  Suppose that \(c\) is an equivalence. By Proposition~\ref{prop:vi1-product-comparison}(iv) there is a map \(\gamma\colon\Op(D\times E)\to\sigma\) that commutes with suprema and satisfies \(\gamma((U\cap D)\times(V\cap E))=r(U)\cap r(V)\). Two points \(x\in D\) and \(y\in E\) are different, so they have disjoint open neighborhoods in \(T\). Hence \(D\times E\) is the union of the sets \((U\cap D)\times(V\cap E)\) with \(U\cap V=\emptyset\). For these \(r(U)\cap r(V)=r(\emptyset)=\emptyset\). It follows that \(\gamma(D\times E)=\emptyset\). But \(\gamma(D\times E)=r(T)=T\).
\end{proof}

For example,\hypertarget{via-pair-rational-square}{} take the rational and the irrational numbers in \(T=\mathbb R\). Taking instead \(D=\mathbb Q\) and \(E=\mathbb Q+\sqrt2\), which is homeomorphic to \(\mathbb Q\) by translation, gives the example in Johnstone \cite[p.~44]{Johnstone1983}. The comparison \(\Top(\mathbb Q\times\mathbb Q)\to\Top(\mathbb Q)\times\Top(\mathbb Q)\) is not an equivalence.

The same example arises from two disjoint countable dense subsets of the Cantor set. For instance, take the sequences in \(\{0,1\}^{\mathbb N}\) eventually equal to zero and those eventually equal to one. Each meets every basic cylinder in infinitely many points. Embed the Cantor set in the line by ternary digits zero and two. Both subsets are countable without isolated points, so each is homeomorphic to \(\mathbb Q\) by Sierpi\'nski's theorem \cite[p.~11]{Sierpinski1920Dense}.

Here is the argument in this case. Put both countable sets to be compared in a bounded interval, using \(t\mapsto t/(1+|t|)\) for the rationals. Enumerate each set. Starting with the two sets as a pair, maintain paired finite partitions into nonempty clopen pieces. At step \(m\ge1\) match the first unmatched element on each side in turn to an unused element in the corresponding piece. Each piece is infinite. Cut each pair of pieces into clopen parts of diameter less than \(1/m\), separating all the points already matched, by cuts outside the sets. Further cuts give the same number of parts on the two sides. Pair the parts respecting the matches. The resulting bijection carries each piece onto its partner. The diameter bound proves continuity in both directions.

This also answers the question on scan~29 of cote~161-3. Given maps \(\alpha\colon\Op(X)\to\sigma\) and \(\beta\colon\Op(Y)\to\sigma\) preserving arbitrary suprema and finite infima, Grothendieck tries
\[
  \gamma(W)=\bigvee_{U\times V\subset W}\alpha(U)\wedge\beta(V).
\]
Here \(\sigma\) is as in Proposition~\ref{prop:vi1-product-comparison}(iv). We read the doubtful argument of \(\alpha\) as \(U\), as required by the values on rectangles. The formula is forced by the open rectangles. It gives the prescribed value on each rectangle, since the nonempty rectangles contained in it are smaller in both coordinates, and an empty factor contributes zero. It preserves the top element and binary infima. Indeed, distributing the meet of two joins amounts to intersecting the rectangles in pairs, and every rectangle in the intersection occurs as its own intersection with itself.

Arbitrary suprema are the difficulty. Take \(X=D\), \(Y=E\) and the two maps to the regular open sets in the proof. Then \(\gamma(D\times E)=T\), whereas \(\gamma\) vanishes on each member of Isbell's covering. Thus even a map preserving finite infima and having the prescribed values on the entire basis can miss a covering.

For completely regular spaces the counterexample shows that Grothendieck's condition is the right one. In a regular space a point with a compact neighborhood has a fundamental system of compact neighborhoods. Therefore the condition in Proposition~\ref{prop:vi1-spatial-product}(a) can be checked on closed subsets.

\begin{theorem}[Isbell]\label{thm:vi1-isbell-c-scattered}
  For a completely regular Hausdorff space \(X\) the following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(\Top(X\times Y)\to\Top(X)\times\Top(Y)\) is an equivalence for every space \(Y\);
    \item every nonempty closed subset \(H\) of \(X\) contains a point that has a compact neighborhood in \(H\).
  \end{enumerate}
\end{theorem}
\sourcecredit{Isbell \cite[Theorem~4]{Isbell1981}. That \textup{(ii)} implies \textup{(i)} is also proved in \cite[cote~161-3, scans~11--12]{GrothCote161-3}.}

\begin{proof}
  Suppose (ii), and let \(L\) be a nonempty locally closed subset of \(X\). It is open in its closure \(\overline L\). The set of the points of \(\overline L\) that have a compact neighborhood in \(\overline L\) is open. It is also dense in \(\overline L\). To see this, let \(V\) be a nonempty open subset of \(\overline L\), and apply (ii) to the closure of \(V\). A point of this closure has a compact neighborhood, whose interior meets \(V\). So some point of \(V\) has a compact neighborhood in the closure of \(V\), and by regularity it has one in \(V\). Hence some point of \(L\) has a compact neighborhood in \(\overline L\), and by regularity in \(L\). Now (i) follows from Proposition~\ref{prop:vi1-spatial-product}(a).

  Suppose that no point of the nonempty closed subset \(H\) has a compact neighborhood in \(H\). Let \(T\) be the closure of \(H\) in a compactification of \(X\), and let \(E=T\smallsetminus H\). Then \(H=T\cap X\) is dense in \(T\). The set \(E\) is dense, too. Otherwise \(H\) would contain a nonempty open subset of the compact space \(T\), and the points of this subset would have compact neighborhoods in \(H\). By Counterexample~\ref{ce:vi1-nonspatial-product} the morphism \(\Top(H\times E)\to\Top(H)\times\Top(E)\) is not an equivalence. The subtopos \(\Top(H)\times\Top(E)\) of \(\Top(X)\times\Top(E)\) is the closed subtopos that is complementary to the open set \((X\smallsetminus H)\times E\). If (i) held for \(Y=E\), it would be the closed subtopos \(\Top(H\times E)\) of \(\Top(X\times E)\), a contradiction.
\end{proof}

Completely regular spaces with property (ii) are called \(C\)-scattered. Telg\'arsky introduced them in a study of products of paracompact spaces \cite[p.~60]{Telgarsky1971}. All locally compact spaces and all scattered spaces have this property. The space of rational numbers and the space of irrational numbers do not have it.

Isbell wrote in 1972 that he did not know whether \(\Top(X\times Y)\) is always the product if \(X\) is compact \cite[p.~5]{Isbell1972}. The answer is a special case of Proposition~\ref{prop:vi1-spatial-product}(a). In print it is due to Dowker and Strauss for Hausdorff spaces \cite{DowkerStrauss1977}, as Isbell reports, and to Isbell for all locally quasi-compact spaces \cite[Theorem~1]{Isbell1981}. For arbitrary sober spaces Isbell requires that every nonempty closed subset \(H\) contain a point with a locally quasi-compact neighborhood in \(H\) \cite[Theorem~4]{Isbell1981}. This implies Grothendieck's condition, and for regular spaces the two are equivalent. Grothendieck's pages are not dated. For \(\infty\)-topoi the locally compact case is in Lurie \cite[Proposition~7.3.1.11]{LurieHTT}. If one asks for a given pair of spaces, and not for all \(Y\), the answer is more complicated. Plewe determines the pairs of metrizable spaces for which \(c\) is an equivalence. It fails to be one if and only if \(X\) and \(Y\) have closed subspaces that can be embedded as dense subspaces without a common point in the Cantor space. So Isbell's construction explains all counterexamples with metrizable spaces. Plewe also proves that a metrizable space \(X\) satisfies (i) if and only if it is completely metrizable and has no closed subspace homeomorphic to the space of irrational numbers \cite{Plewe1996}.

\section{Infinite products}\label{sec:vi1-infinite-products}

Proposition~\ref{prop:vi1-spatial-product}(b) requires that almost all factors are quasi-compact. Grothendieck continues with the title ``Contr'exemples pour des produits infinis'' and takes discrete spaces \(X_i\) \cite[cote~161-3, scans~13, 15]{GrothCote161-3}. We determine what happens for discrete spaces, and more generally for locally quasi-compact ones.

\begin{theorem}\label{thm:vi1-infinite-products}
  Let \((X_i)_{i\in I}\) be a family of nonempty topological spaces.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Suppose that in every \(X_i\) each point has a fundamental system of quasi-compact neighborhoods and that all but countably many \(X_i\) are quasi-compact. Then \(\Top(\prod X_i)\to\prod\Top(X_i)\) is an equivalence.
    \item Suppose that uncountably many \(X_i\) have a countable open covering that contains no finite covering. Then \(\Top(\prod X_i)\to\prod\Top(X_i)\) is not an equivalence.
  \end{enumerate}
  In particular, for discrete spaces \(X_i\) this morphism is an equivalence if and only if all but countably many \(X_i\) are finite. For locally compact metrizable spaces it is one if and only if all but countably many \(X_i\) are compact.
\end{theorem}
\sourcecredit{For completely metrizable spaces the countable case is due to Isbell \cite[Theorem~3.12 and p.~30]{Isbell1972}. For other results see the text after the proof.}

The last statement follows from (a) and (b). An infinite discrete space, and more generally a metrizable space that is not compact, has a countable open covering without a finite one.

\begin{proof}[Proof of \textup{(a)}]
  Let \(W=\bigcup W_\lambda\) be a covering of a cylinder by cylinders and \(S=\sup W_\lambda\). We can replace the factors \(X_i\) by open subsets for finitely many \(i\), and therefore suppose that \(W=\prod X_i\). Let \(A\) be a countable subset of \(I\) with the elements \(a_1,a_2,\dots\) such that \(X_i\) is quasi-compact for \(i\notin A\). For open sets \(V_k\subset X_{a_k}\) let \([V_1,\dots,V_n]\) be the cylinder of all \(z\) with \(z_{a_k}\in V_k\) for \(k\le n\).

  Suppose that \(S\ne W\). The space \(X_{a_n}\) is the union of the interiors of its quasi-compact subsets. So \([V_1,\dots,V_{n-1}]\) is the supremum of the cylinders \([V_1,\dots,V_{n-1},V]\), where \(V\) runs over these interiors. If it is not \(\le S\), then one of the \([V_1,\dots,V_{n-1},V]\) is not \(\le S\). In this way we choose successively open sets \(V_n\) and quasi-compact sets \(K_n\) with \(V_n\subset K_n\subset X_{a_n}\) such that \([V_1,\dots,V_n]\not\le S\) for all \(n\).

  The set \(K\) of all \(z\) with \(z_{a_n}\in K_n\) for all \(n\) is a product of quasi-compact spaces, so it is quasi-compact. Hence it is contained in the union of finitely many \(W_\lambda\). Let \(J\) be a finite subset of \(I\) such that these \(W_\lambda\) are inverse images of cylinders of \(\prod_{i\in J}X_i\) and such that \(J\cap A=\{a_1,\dots,a_n\}\) for some \(n\). The image of \(K\) in \(\prod_{i\in J}X_i\) is the product of \(K_1,\dots,K_n\) and of the \(X_i\) with \(i\in J\smallsetminus A\). It contains the image of \([V_1,\dots,V_n]\). For the finite product we can apply Proposition~\ref{prop:vi1-spatial-product}. So \([V_1,\dots,V_n]\) is \(\le\) the supremum of these finitely many \(W_\lambda\), and therefore \(\le S\). This is a contradiction.
\end{proof}

The idea of the proof of (b) is seen best if uncountably many of the \(X_i\) are the discrete space \(\mathbb N\). An element \(z\) of \(\prod X_i\) then contains a map from an uncountable set to \(\mathbb N\), and this map is not injective. So the product is covered by the cylinders \(\{z\mid z_i=z_j=n\}\) with \(i\ne j\). The product topos does not see this covering. Every finite set of the conditions that say that \(z\) is injective can be satisfied, and this is enough to construct a topos over the \(\Top(X_i)\) in which the ``coordinates'' are different from each other. This is the method of forcing in the language of topoi. In place of injective maps it uses maps to \(\mathbb N\) which take values \(\le n\) at most \(n\) times.

\begin{proof}[Proof of \textup{(b)}]
  Let \(I_0\) be the set of the indices \(i\) for which \(X_i\) has such a covering. For \(i\in I_0\) there is an increasing sequence of open subsets \(U_{i,0}\subset U_{i,1}\subset\cdots\) with the union \(X_i\) and \(U_{i,n}\ne X_i\) for all \(n\). For \(x\in X_i\) let \(h_i(x)\) be the least \(n\) with \(x\in U_{i,n}\). This function is not bounded on \(X_i\).

  For \(n\in\mathbb N\) and a subset \(M\) of \(I_0\) with \(n+1\) elements let \(W_M\) be the cylinder of all \(z\in\prod X_i\) with \(z_i\in U_{i,n}\) for \(i\in M\). These cylinders cover \(\prod X_i\). To see this, let \(z\) be an element of the product. The set \(I_0\) is the union of the sets \(\{i\in I_0\mid h_i(z_i)\le n\}\) for \(n\in\mathbb N\). As it is uncountable, one of these sets is infinite. It contains \(n+1\) elements, and \(z\in W_M\) for the set \(M\) of these elements. We show that \(\sup W_M\) is not \(\prod X_i\).

  Let \(Q\) be the set of the finite partial families \(p=(p_i)\), where \(i\) runs over a finite subset \(\operatorname{dom}(p)\) of \(I_0\) and \(p_i\in X_i\), such that for every \(n\in\mathbb N\) there are at most \(n\) indices \(i\) with \(h_i(p_i)\le n\). We call a subset of \(Q\) open if it contains with \(p\) all families that extend \(p\). Let \(\sigma\) be the complete Boolean algebra of the regular open subsets of the space \(Q\), and let \(r(G)\) be the interior of the closure of an open set \(G\), as in the proof of Counterexample~\ref{ce:vi1-nonspatial-product}. For \(i\in I_0\) every \(p\in Q\) can be extended to an element of \(Q\) that is defined at \(i\): if \(i\notin\operatorname{dom}(p)\) and \(\operatorname{dom}(p)\) has \(m-1\) elements, let \(p_i\) be a point of \(X_i\) with \(h_i(p_i)>m\). Then the condition is not changed for \(n\le m\), and it holds for \(n>m\) since there are only \(m\) indices. So the sets \(\{p\mid p_i=x\}\) for \(x\in X_i\) are open and disjoint, and their union is dense in \(Q\). Therefore
  \[
    \gamma_i(U)=r(\{p\in Q\mid i\in\operatorname{dom}(p),\ p_i\in U\})
  \]
  defines a map \(\gamma_i\colon\Op(X_i)\to\sigma\) that commutes with arbitrary suprema and finite infima. For \(i\notin I_0\) we choose a point \(x_i\) of \(X_i\) and put \(\gamma_i(U)=Q\) if \(x_i\in U\) and \(\gamma_i(U)=\emptyset\) otherwise.

  The maps \(\gamma_i\) define morphisms \(\Sh(\sigma)\to\Top(X_i)\), as in the proof of Proposition~\ref{prop:vi1-product-comparison}, hence a morphism from \(\Sh(\sigma)\) to \(\prod\Top(X_i)\). Its inverse image functor gives a map \(\gamma\) from the subobjects of the final object of \(\prod\Top(X_i)\) to \(\sigma\) that commutes with arbitrary suprema and finite infima. For a set \(M\) with \(n+1\) elements
  \[
    \gamma(W_M)=\bigcap_{i\in M}\gamma_i(U_{i,n})=r(\{p\in Q\mid M\subset\operatorname{dom}(p),\ h_i(p_i)\le n\text{ for }i\in M\})=\emptyset,
  \]
  because there is no such \(p\). So \(\gamma(\sup W_M)=\emptyset\). As \(\gamma(\prod X_i)=Q\) is not empty, \(\sup W_M\ne\prod X_i\).
\end{proof}

\begin{correction}[161-3, scans~13, 15]\label{corr:vi1-infinite-discrete-products}
  For discrete spaces \(X_i\) he wants to show that \(\pi\) is not the topology that comes from the product space when the index set \(I\) is infinite and infinitely many \(X_i\) are infinite. He chooses a finite subset \(J(z)\) of \(I\) for every \(z\in\prod X_i\) and considers the covering by the cylinders \(V_z\) of the elements that agree with \(z\) on \(J(z)\) (he writes \(J-J(z)\) for \(J(z)\)). The page ends with the question whether these cylinders always cover the product for \(\pi\), and there is a question mark in the margin. By Theorem~\ref{thm:vi1-infinite-products} they always do if only countably many \(X_i\) are infinite. In this case the two topologies agree, and his statement is false. If uncountably many \(X_i\) are infinite, his statement is right. The proof of (b) gives a choice of the sets \(J(z)\) for which the \(V_z\) do not cover the product: take for \(J(z)\) one of the sets \(M\) with \(z\in W_M\).
\end{correction}

The hypothesis on the factors in (a) cannot be weakened for one of them, although this is possible in Proposition~\ref{prop:vi1-spatial-product}(b). By (a) the product of countably many copies of \(\Top(\mathbb N)\) is \(\Top(\mathbb N^{\mathbb N})\), and \(\mathbb N^{\mathbb N}\) is homeomorphic to the space of irrational numbers. By Counterexample~\ref{ce:vi1-nonspatial-product} its product with \(\Top(\mathbb Q)\) is not the topos of the product space. So \(c\) is not an equivalence for the family that consists of \(\mathbb Q\) and of countably many copies of~\(\mathbb N\).

For products of completely metrizable spaces the subject begins with Isbell. He proves that the product of countably many such spaces as locales is the product space. If uncountably many separable ones are given, the product locale is paracompact \cite[3.10, 3.12, 3.13]{Isbell1972}. The product space of uncountably many infinite discrete spaces is not normal, by a theorem of A.~H.~Stone \cite{Stone1948}. So these two results together imply (b) for countable discrete spaces. Bannister proves (b) in another way for uncountably many copies of \(\mathbb N\), by the method of forcing, from an example of Zapletal \cite[Corollary~3.13]{Bannister2024}, \cite[Section~13]{Zapletal2015}. We have not found (b) for general spaces in the literature.

For the countable case there are more general theorems. By a theorem of Heckmann a locale is spatial if it is defined by countably many relations in the open sets of a locally compact sober space \cite{Heckmann2015}, and the product of countably many locally quasi-compact sober spaces is of this kind. It is a countable intersection of open subspaces in the product of the quasi-compact spaces that one obtains by adding to each \(X_i\) a point whose only neighborhood is the whole space. Hohti gives an account of further results on infinite products, in particular those of Plewe \cite[Section~4]{Hohti2005}. In the proof of Proposition~\ref{prop:vi1-spatial-product}(b) Grothendieck writes the product as a filtered limit of the finite products. For filtered limits in general nothing similar holds: He and Plewe have an example of a filtered system of quasi-compact spaces whose limit as topoi is not the topos of a space \cite{HePlewe2002}.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-limits-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~161-2}}\\* \addlinespace[0.35em]
18 & The functors on a small category are represented by a topos & Right: Lemma~\ref{lem:vi1-functors-on-small-category}(a) \\ \addlinespace[0.35em]
18--19 & The structures represented by \(R\) that invert given arrows are represented by a subtopos & Right: Lemma~\ref{lem:vi1-subtopos-of-arrows} \\ \addlinespace[0.35em]
22 & Fiber products of topoi exist & Right: Theorem~\ref{thm:vi1-limits-of-topoi}(a) \\ \addlinespace[0.35em]
22 & The image of the first factor generates the fiber product & Not in general: Correction~\ref{corr:vi1-image-not-generating} \\ \addlinespace[0.35em]
23 & Every small projective system of topoi has a limit & Right: Theorem~\ref{thm:vi1-limits-of-topoi}(a) \\ \addlinespace[0.35em]
23 & Generators of a filtered limit & Right: Theorem~\ref{thm:vi1-limits-of-topoi}(c) \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~161-3}}\\* \addlinespace[0.35em]
4 & \(\Pi(E,F)\), its descriptions and the topos assertion & Theorem~\ref{thm:vi1-topos-products}(a), (b), testing with \(\Hom_F(y,\varphi(x))\) \\ \addlinespace[0.35em]
5 & Direct image functor of \(u\times v\); the inverse image functor? & Right; formula in Theorem~\ref{thm:vi1-topos-products}(c) \\ \addlinespace[0.35em]
6--7 & \(\Pi(E,F)\) is the product of \(E\) and \(F\) & Right: Theorem~\ref{thm:vi1-topos-products}(b). On scan~6 ``\`a droite'' should read ``\`a gauche'' \\ \addlinespace[0.35em]
8--9 & Products of arbitrary families & Right: Proposition~\ref{prop:vi1-topos-products-family} \\ \addlinespace[0.35em]
9 & (Cancelled) General limits from products & Obtained in another way: Theorem~\ref{thm:vi1-limits-of-topoi} \\ \addlinespace[0.35em]
10 & \(\Top(X\times Y)\) is a subtopos of the product; equality if and only if there are enough points & Right: Proposition~\ref{prop:vi1-product-comparison} \\ \addlinespace[0.35em]
10--12 & Sufficient conditions for equality & Right: Proposition~\ref{prop:vi1-spatial-product}(a). For completely regular spaces the condition is necessary: Theorem~\ref{thm:vi1-isbell-c-scattered} \\ \addlinespace[0.35em]
12--13 & Infinite products & Right: Proposition~\ref{prop:vi1-spatial-product}(b) \\ \addlinespace[0.35em]
13, 15 & Infinite products of discrete spaces are counterexamples; do the \(V_z\) always cover? & Only if uncountably many of the spaces are infinite: Theorem~\ref{thm:vi1-infinite-products}, Correction~\ref{corr:vi1-infinite-discrete-products} \\ \addlinespace[0.35em]
16 & Is a filtered limit of topoi \(\widehat C_i\) again a topos \(\widehat C\), with essential projections? & Not in general: Counterexample~\ref{ce:vi1-cantor-limit}, Example~\ref{ex:vi1-non-essential-projection} \\ \addlinespace[0.35em]
16 & The limit if the \(f_{ij}\) have right adjoints; formula for \(p_i^*\) (blank) & Right; formula~\eqref{eq:vi1-presheaf-limit-inverse-image} \\ \addlinespace[0.35em]
18--19 & \(\alpha\) and \(\beta\) are adjoint; \(j\) is an isomorphism if the topology is coarser than the canonical one & Right: Proposition~\ref{prop:vi1-sheaf-colimits}(a) \\ \addlinespace[0.35em]
20 & Does \(\beta(u_0)\) commute with inductive limits? & Not in general: Counterexample~\ref{ce:vi1-epimorphic-not-enough} \\ \addlinespace[0.35em]
21 & Characterization of the functors that extend to sheaves & Right: Proposition~\ref{prop:vi1-sheaf-colimits}(b) \\ \addlinespace[0.35em]
21--22 & Is it enough that covering families go to epimorphic families? & No, as he notes: Counterexample~\ref{ce:vi1-epimorphic-not-enough}. Yes for functors to a topos that commute with fiber products: Proposition~\ref{prop:vi1-sheaf-colimits}(c) \\ \addlinespace[0.35em]
29 & Let \(\Op(X)\to\sigma\) and \(\Op(Y)\to\sigma\) commute with suprema and finite infima. Do they come from such a map \(\Op(X\times Y)\to\sigma\)? & For all \(\sigma\) exactly when \(\Top(X\times Y)\) is the product (Proposition~\ref{prop:vi1-product-comparison}). His formula preserves finite infima but can fail on a covering. See Counterexample~\ref{ce:vi1-nonspatial-product} and the discussion following it. \\
\addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cotes~161-4 and~161-6}}\\* \addlinespace[0.35em]
161-6, 23 & Direct image of \(\pi(f,g)\) and equivalence of \(\gamma\) (cancelled) & \hyperref[vi1-product-kan]{Right Kan extension} and the product formula for any small \(C\) \\ \addlinespace[0.35em]
161-4, 16, 18 & Intersection, the embedding \(\alpha\), and the test by the two projections & \hyperref[vi1-product-image]{Test every row and column}. The two direct images alone do not suffice. \\ \addlinespace[0.35em]
161-4, 26 & Slices and a compact power (cancelled) & Fragment. Compare the discussion after Counterexample~\ref{ce:vi1-cantor-limit}. \\
\end{longtable}
}

%% file: 01h_classifying_topoi.tex
\chapter{Classifying topoi}\label{ch:vi1-classifying}

A topos \(R\) can be read as a kind of structure. A structure of the kind \(R\) in a topos \(E\) is a functor \(R\to E\) that commutes with inductive limits and with finite projective limits, in other words the inverse image functor of a morphism of topoi \(E\to R\). In this sense the functors from finite sets to sets form the kind of structure ``an object'', a certain topos of presheaves \(X_{\mathrm{ann}}\) is the kind of structure ``a ring'', and the subtopoi of \(X_{\mathrm{ann}}\) are the kinds of rings that are defined by conditions of a certain form: local rings, reduced rings, fields. Today one says that \(R\) classifies these structures.

Under the heading ``Topos et structures alg\'ebriques'' Grothendieck first shows that the topoi are exactly the categories that represent structures given by base objects, data and axioms, in the sense of Chapter~\ref{ch:vi1-structures} \cite[cote~161-2, scans~18--21]{GrothCote161-2}. He then looks for subtopoi: on two pages for the topos that classifies objects (scans~24--25), and on seventeen pages for the topos that classifies rings (scans~37--53). Later pages are about fields (scans~93--96 and \cite[cote~161-3, scans~40, 42]{GrothCote161-3}) and about structures on given objects of a given topos (scans~109--112). Many of these pages are lists and trials, with question marks. We go through them in order, prove what he states, and answer his questions as far as we can. The main points are the following.

\begin{itemize}
  \item A category that satisfies Giraud's exactness conditions represents an algebraic kind of structure if and only if it is a topos (Theorem~\ref{thm:vi1-topoi-algebraic}). His second statement, on the base objects, is true in one direction only (Correction~\ref{corr:vi1-basic-not-products}). One sentence of his proof has to be given up: a morphism of topoi need not be an embedding if the morphism of kinds of structure that it defines is fully faithful (Correction~\ref{corr:vi1-fully-faithful-not-embedding}).
  \item For the topos that classifies objects he finds six subtopoi. There are infinitely many, and we give all of them: an object can be required to have at most \(n\) elements, and to cover the final object (Theorem~\ref{thm:vi1-subtopoi-object-classifier}). He asks the same question for other structures. For pointed objects the answer is a chain. For an arrow \(X\to Y\) the subtopoi correspond to the families of finite arrows closed under retracts. There are countably many. For an endomorphism or any of the four signatures with binary operations on scan~25 there are \(2^{2^{\aleph_0}}\) (Proposition~\ref{prop:vi1-subtopoi-other-structures}).
  \item He asks whether \(R\) is a topos of presheaves on a category with finite projective limits if the structures of the kind \(R\) in every topos have finite projective limits preserved by inverse images. This is not so (Counterexample~\ref{ce:vi1-chain-not-presheaf}).
  \item The nineteen kinds of rings bring out the distinction between local and uniform bounds (Proposition~\ref{prop:vi1-ring-classifiers}). In three cases the classifying topos has enough points and fails even local coherence (Remark~\ref{rem:vi1-noncoherent-points} and the argument following it). The ``ultralocal'' rings are the rings that are now called fppf-local. They detect covers for the fppf topology (Proposition~\ref{prop:vi1-ultralocal}). Of the two reductions in parentheses, the one to finite flat covers works for local rings. Adjoining roots of monic polynomials alone misses a \hyperref[vi1-monic-cover]{finite free cover of rank three} \cite[Theorem~1.1]{LowFppf}.
  \item For the ``rings with a characteristic'' he gives two descriptions, on scans~48 and~50. They define two different topoi. The first one is coherent, where he notes the contrary, and it classifies the rings in which every prime number is zero or invertible. The second one classifies the rings that locally have a characteristic, as he wants, but its morphism to \(X_{\mathrm{ann}}\) is not an embedding (Proposition~\ref{prop:vi1-rings-with-characteristic}, Correction~\ref{corr:vi1-characteristic}). For the further conditions in \hyperlink{viacharparts}{number~21}, the homomorphisms depend on which pieces admit the zero ring.
  \item The rings \(C\) for which every homomorphism \(\Z[t]\to C\) extends in a unique way to \(\Z[t,t^{-1}]\times\Z\) are the absolutely flat rings, which he calls pseudo-fields, and not only the fields. He writes the second on a canceled page and corrects it later (Correction~\ref{corr:vi1-field-connectedness}). His description of the fields in a category with finite projective limits and finite sums holds without the further hypotheses that he makes (Proposition~\ref{prop:vi1-fields-in-categories}).
  \item Of the properties of modules and algebras with a question mark, surjectivity on spectra is defined by axioms, and faithful flatness of a module is not (Proposition~\ref{prop:vi1-typical-properties}). The rings that are subrings of a field are the integral rings in which zero can be split off, as he expects, and they do not form a kind of structure (Proposition~\ref{prop:vi1-subrings-of-fields}).
\end{itemize}

\emph{Conventions.} At the head of scan~18 he fixes a 2-category \(\Delta\). Its objects, which he calls pseudo-topoi, are the categories that satisfy the conditions a), b), c) of Giraud's theorem \cite[IV, 1.1.2]{SGA4}: finite projective limits exist, small sums exist and are disjoint and universal, and equivalence relations are effective and universal. Such a category has all small inductive limits, and they are universal (see the proof of Theorem~\ref{prop:vi1-topos-recognition}). The morphisms of \(\Delta\) are the functors that commute with small inductive limits and with finite projective limits. A topos is an object of \(\Delta\) with a small generating family. In the language of Chapter~\ref{ch:vi1-structures}, \(\Delta\) is defined by the finite projective limits, by all small inductive limits and by Giraud's exactness conditions. The set of these types is not small, so the theorems of that chapter which suppose that \(\lambda\) is small cannot be used here. As there we write \(T_R(E)=\uHom_\Delta(R,E)\) for \(R\) and \(E\) in \(\Delta\), and we say that \(R\) \emph{represents} the theory \(T_R\) over \(\Delta\). If \(R\) and \(E\) are topoi, then \(T_R(E)=\uHom_{\mathrm{top}}(E,R)^\op\), with the conventions of Chapter~\ref{ch:vi1-limits}. A morphism of topoi \(j\) is an \emph{embedding} if \(j_*\) is fully faithful, and a subtopos is the essential image of such a \(j_*\) \cite[IV, 9.1.1]{SGA4}. For a small category \(C\) we write \(\widehat C\) for the topos of presheaves on \(C\) and identify \(C\) with a full subcategory of \(\widehat C\). The final object of a topos \(E\) is written \(e\) or \(e_E\), and for a subobject \(u\) of \(e\) we write \(E/u\) for the open subtopos that it defines.

\section{Topoi as kinds of structure}\label{sec:vi1-classifying-topoi}

He begins with the structures that are defined by finite projective limits \cite[cote~161-2, scan~18]{GrothCote161-2}. Let \(\Delta_0\) be the 2-category of the categories with finite projective limits and of the left exact functors. A small category \(C\) in \(\Delta_0\) represents the theory \(E\mapsto\uHom_\lex(C,E)\) over \(\Delta_0\).

\begin{proposition}\label{prop:vi1-classifying-topos}
  Let \(C\) be a small category with finite projective limits and let \(E\) be in \(\Delta\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Restriction to \(C\) is an equivalence from \(\uHom_\Delta(\widehat C,E)\) to \(\uHom_\lex(C,E)\). So the topos \(\widehat C\) represents over \(\Delta\) the structure that \(C\) represents over \(\Delta_0\): a structure defined by finite projective limits is classified by a topos of presheaves.
    \item Suppose that \(C\) carries a topology, and let \(a\colon\widehat C\to\widetilde C\) be the functor ``associated sheaf''. Then \(v\mapsto v\circ a\) is a fully faithful functor from \(\uHom_\Delta(\widetilde C,E)\) to \(\uHom_\Delta(\widehat C,E)\), and under \textup{(a)} its essential image consists of the left exact functors \(C\to E\) that transform covering families into epimorphic families.
    \item Let \(R\) be a topos and \(\Sigma\) a small set of arrows of \(R\). The functors in \(T_R(E)\) that transform the arrows in \(\Sigma\) into isomorphisms form a full subcategory, and this is \(T_{R'}(E)\) for the subtopos \(R'=R_\Sigma\) of Lemma~\ref{lem:vi1-subtopos-of-arrows}. Every subtopos of \(R\) is obtained in this way.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~18--19]{GrothCote161-2}. If \(E\) is a topos, \textup{(a)} and \textup{(b)} are in SGA~4 \cite[IV, 4.9.4]{SGA4}, and \textup{(c)} is an exercise there \cite[IV, 9.1.7]{SGA4}, which he quotes as ``SGA~4 I~9.1.7~c)''.}

\begin{proof}
  (a) The functors \(\widehat C\to E\) that commute with small inductive limits correspond to the functors \(C\to E\) (Proposition~\ref{prop:vi1-dense-kan}), and the extension of a left exact functor is left exact by Theorem~\ref{prop:vi1-topos-recognition}.

  (b) Let \(i\colon\widetilde C\to\widehat C\) be the inclusion. If \(u\in\uHom_\Delta(\widehat C,E)\) inverts the morphisms \(F\to ia(F)\), then \(u\cong(ui)\circ a\), and \(ui\) commutes with finite projective limits and with small inductive limits, because an inductive limit in \(\widetilde C\) is the sheaf associated with the inductive limit in \(\widehat C\). This gives the first statement. The functor \(u\) inverts all these morphisms if and only if its restriction to \(C\) transforms covering families into epimorphic families. This is Proposition~\ref{prop:vi1-sheaf-colimits}(b) and~(c). Part~(c) is stated there for a topos, but its proof uses only that the image of a morphism of \(E\) is the quotient by an equivalence relation.

  (c) The proof of Lemma~\ref{lem:vi1-subtopos-of-arrows} applies, with (a) and (b) in the place of \cite[IV, 4.9.4]{SGA4}. The last statement holds because a subtopos of \(R\) is the topos of sheaves for a topology on a small generating subcategory.
\end{proof}

He says that \(\widehat C\) is the envelope of \(C\) for the passage from \(\Delta_0\) to \(\Delta\). The next two points of scan~18 are called Pb.~1 and Pb.~2. The first is the envelope of an arbitrary small category \(D\): one first adds finite projective limits and then takes presheaves. This is the topos \(P(D)\) of Lemma~\ref{lem:vi1-functors-on-small-category}(a). The second is the theory of the structures of the kind \(R\) with axioms \(\Sigma\), which is (c). Inverse image functors transport the structures of every kind. Direct image functors respect the structures that are defined by finite projective limits, and in general not the axioms; see Example~\ref{ex:vi1-direct-image-structures}. He adds on scan~19 that the set \(\Sigma\) can always be chosen small: if \(C\) is a small generating subcategory of \(R\), a functor factors through \(R'\) if and only if it transforms the families in \(C\) that are covering for the topology of \(R'\) into epimorphic families.

\subsection*{Th\'eor\`eme 4}

Recall from Chapter~\ref{ch:vi1-structures} that an \emph{algebraic} theory over a small set \(I\) is obtained from the base objects \(I\) by adding small sets of data and of axioms, where the data are morphisms between constructions and the axioms say that given morphisms between constructions are isomorphisms or that two of them are equal, by putting structures on the same base objects together, and by repeating this, also transfinitely. He calls a map \(b\colon I\to\Ob R\) \emph{basic} if the theory \(T_R\) with the base objects \(b(i)\) is algebraic over \(I\). His Th\'eor\`eme~4 on scan~19 has two parts: a) an object \(R\) of \(\Delta\) represents an algebraic theory if and only if it is a topos; b) \(b\) is basic if and only if the full subcategory of the finite products of objects \(b(i)\) is strictly generating.

\begin{theorem}\label{thm:vi1-topoi-algebraic}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(R\) be a topos and \(C\) a small generating full subcategory of \(R\) that is stable under finite projective limits. Then \(T_R\) is the algebraic theory with the objects of \(C\) as base objects, the arrows of \(C\) as data, and the following axioms: the data are compatible with composition, they transform the finite projective limits of \(C\) into projective limits, and they transform the covering families of \(C\) into epimorphic families.
    \item Every algebraic theory over \(\Delta\) is represented by a topos. So an object \(R\) of \(\Delta\) represents an algebraic theory if and only if it is a topos.
    \item Let \(R\) be a topos and \(I\) a small set of objects of \(R\) such that the finite products of objects of \(I\) form a generating family. Then \(I\) is basic. More precisely, \(T_R\) is obtained from the base objects \(I\) in three steps: one adds the arrows of \(R\) between finite products of base objects, one requires that they are compatible with composition and with the projections, and one adds a small set of axioms that invert arrows.
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~19--21]{GrothCote161-2}. The constructions that are needed for \textup{(b)} are those of Chapter~\ref{ch:vi1-limits}.}

\begin{proof}
  (a) is Proposition~\ref{prop:vi1-classifying-topos}(a) and~(b). All axioms say that a morphism between constructions is an isomorphism or that two such morphisms are equal: for a finite diagram in \(C\) with projective limit \(x\) the morphism in question goes from the image of \(x\) to the projective limit of the images, and for a covering family \((x_\lambda\to x)\) it is the inclusion of the image of the sum of the images of the \(x_\lambda\) in the image of \(x\). This is the short proof that he gives under ``Re~NB'' on scan~21.

  (b) We have to follow the definition. The theory of \(I\) objects without data is represented by the topos \(P(I)\) of Lemma~\ref{lem:vi1-functors-on-small-category}(a). If \(T_R\) is represented by a topos \(R\), then the theory with additional axioms is represented by a subtopos of \(R\) (Proposition~\ref{prop:vi1-classifying-topos}(c)). To add a small set \(H\) of arrows between objects of a small set \(J\) of constructions, let \(D\) be the category that is freely generated by the objects \(J\) and the arrows \(H\). The new theory is the 2-fiber product of \(T_R\) and \(T_{P(D)}\) over \(T_{P(J)}\). It is represented by the amalgamated sum of \(R\) and \(P(D)\) under \(P(J)\) in \(\Delta\), that is by the fiber product of the topoi \(R\) and \(P(D)\) over \(P(J)\). A family of structures on the same base objects and a transfinite sequence lead to other projective limits of topoi. All these limits exist by Theorem~\ref{thm:vi1-limits-of-topoi}(a). The proofs in Chapter~\ref{ch:vi1-limits} are written for the morphisms from a topos \(X\), and they give the universal property for all \(E\) in \(\Delta\) if one uses Proposition~\ref{prop:vi1-classifying-topos} in the place of \cite[IV, 4.9.4]{SGA4}. So an algebraic theory is \(T_L\) for a topos \(L\). If it is also \(T_R\) for some \(R\) in \(\Delta\), then \(R\) is equivalent to \(L\) by~\eqref{eq:vi1-theories-yoneda}. The converse is (a).

  (c) Let \(J_1\) be the category whose objects are the finite families of elements of \(I\) and whose arrows are the arrows of \(R\) between the products of these families. It is equivalent to a small generating full subcategory of \(R\), so \(R\) is a subtopos of \(P(J_1)\) by Lemma~\ref{lem:vi1-functors-on-small-category}(b). The first two steps lead to the topos \(R_2\) that represents the functors \(k\) on \(J_1\) for which \(k(i_1,\dots,i_m)\) is the product of the \(k(i_\nu)\), with the given projections. It is a subtopos of \(P(J_1)\), and it contains \(R\), because \(J_1\to R\) is such a functor. So \(R\) is a subtopos of \(R_2\), and it is defined in \(R_2\) by axioms that invert a small set of arrows (Proposition~\ref{prop:vi1-classifying-topos}(c)).
\end{proof}

For (b) he follows the stages of the transfinite construction (scan~21): a) the structure without data, b) axioms, c) arrows, d) limits. This is the argument above. In a category that is generated by a small full subcategory in the sense of topoi, this subcategory is also generating in the strict sense \cite[IV, 1.2.1]{SGA4}, so the word ``strictement'' in his statement b) can be omitted. The three steps of (c) are those of his NB on scan~20. One specifies objects, then arrows between finite products and finally the conditions on those arrows.

\begin{correction}[161-2, scan~19]\label{corr:vi1-basic-not-products}
  In Th\'eor\`eme~4~b) the condition is sufficient (Theorem~\ref{thm:vi1-topoi-algebraic}(c)) and not necessary. Let \(I\) have one element \(x\). Start with the topos that classifies objects, add the axiom that \(x\) is a final object, and then add an arrow from \(x\) to the sum of two copies of \(x\). The result is the topos \(\Set\times\Set\), which classifies the decompositions of the final object into two parts, with the base object \((1,1)\). All finite products of this object are equal to it, and it does not generate \(\Set\times\Set\).

  The right condition is that \(R\) is the smallest strictly full subcategory that contains \(b(I)\) and is stable under finite projective limits and under small inductive limits.
\end{correction}
\sourcecredit{For the corresponding Buffalo question, see \cite[Proposition~6.1 and Theorem~6.3]{Hua2026ProblemThree}. The example there separates generation by finite products from closure under finite limits and arbitrary small colimits in Grothendieck topoi. In \(\Set\times\Set\) the two maps from the final object to its double coproduct that agree on the first component and disagree on the second have equalizer \((1,0)\). Interchanging the components gives \((0,1)\). Their sums give every pair of sets. The paper credits Claude Opus 5.5 with the arguments, the Lean file and the first draft under the author’s direction \cite[p.~13]{Hua2026ProblemThree}.}

His proof of the necessity goes through the steps a) to d), and at step c) it uses that the image of \(R\) generates the topos that is obtained by adding arrows (scan~22). This is the statement that has to be given up in Correction~\ref{corr:vi1-image-not-generating}. The example there, an arrow \(A\to B\) between two base objects, is another case in which the finite products of the base objects do not generate.

\subsection*{Fully faithful morphisms of theories}

Between Pb.~2 and Th\'eor\`eme~4 he notes a consequence and a remark (scan~19). The consequence is right: a full sub-theory of \(T_R\) that is defined by axioms is represented by a subtopos, and a small set of axioms is enough. The remark is about the converse. Let \(j\colon R'\to R\) be a morphism of topoi such that \(T_{R'}(E)\to T_R(E)\), \(v\mapsto v\circ j^*\), is fully faithful for all \(E\) in \(\Delta\). He takes this to characterize embeddings \(R'\to R\) of topoi.

\begin{correction}[161-2, scan~19]\label{corr:vi1-fully-faithful-not-embedding}
  If \(j\) is an embedding, then the functors \(T_{R'}(E)\to T_R(E)\) are fully faithful, because \(j^*\) makes \(R'\) a category of fractions of \(R\). The converse is false. Let \(X\) be a topological space in which all points are closed and at least one point is not isolated, let \(X_{\mathrm d}\) be the set \(X\) with the discrete topology, and let \(j\colon\Top(X_{\mathrm d})\to\Top(X)\) be the morphism defined by the identity map. Then \(T_{\Top(X_{\mathrm d})}(E)\to T_{\Top(X)}(E)\) is fully faithful for every \(E\) in \(\Delta\), and \(j\) is not an embedding.
\end{correction}

\begin{proof}
  The topos \(\Top(X_{\mathrm d})\) is the category of the families of sets \((S_x)_{x\in X}\). A functor \(v\) in \(\uHom_\Delta(\Top(X_{\mathrm d}),E)\) is determined by the subobjects \(u_x\) of \(e_E\) that are the images of the families with one point at \(x\) and nothing elsewhere: \(v(S)\) is the sum of the objects \(S_x\times u_x\). The \(u_x\) are pairwise disjoint and their sum is \(e_E\), and every such family \((u_x)\) comes from one \(v\). Let \(v'\) be given by \((u'_x)\). A morphism \(v\to v'\) exists only if \(u_x\subset u'_x\) for all \(x\). Then \(u'_x\) is the sum of the \(u'_x\cap u_y\), and \(u'_x\cap u_y\subset u'_x\cap u'_y\) is empty for \(y\ne x\). So \(u'_x=u_x\) for all \(x\), and the morphism is the identity.

  The functor \(v\circ j^*\) transforms the sheaf defined by an open set \(U\) of \(X\) into the sum of the \(u_x\) with \(x\in U\). Suppose that there is a morphism \(v\circ j^*\to v'\circ j^*\). For every \(x\) the set \(X\setminus\{x\}\) is open, so the sum of the \(u_y\) with \(y\ne x\) is contained in the sum of the \(u'_y\) with \(y\ne x\), and \(u'_x\cap u_y\) is empty for \(y\ne x\). Hence \(u'_x\subset u_x\) for all \(x\), and \(v=v'\) as before. The morphism is the identity on the images of the sheaves defined by open sets, because these images are subobjects of \(e_E\). Every sheaf on \(X\) is an inductive limit of such sheaves, so the morphism is the identity. This proves that the functor is fully faithful.

  Let \(x\) be a point that is not isolated, and let \(S\) be the family with one point at \(x\) and nothing elsewhere. Then \(j_*(S)\) has the sections \(\prod_{y\in U}S_y\) over \(U\). This set is empty for every nonempty open \(U\), because \(U\ne\{x\}\). So \(j^*j_*(S)\) is empty, and \(j_*\) is not fully faithful.
\end{proof}

The distinction already occurs in SGA~4. Grothendieck and Verdier prove full faithfulness for an embedding in \cite[IV, 9.1.4]{SGA4}. Exercise~9.1.6(c) asks for the converse, calling a morphism with this full faithfulness on all topoi a \emph{2-monomorphism}. The example above shows the limit of the proposed use of Exercise~5.14(c), attributed there to Deligne, with the case of sets due to Hakim. That exercise recovers an object from its slice over the given base. After composition with \(j\), a slice over \(\Top(X_{\mathrm d})\) need no longer be a slice over \(\Top(X)\). Indeed the slice by \(S\) maps to the single point \(x\). For a slice by a sheaf on \(X\) the points of \(X\) admitting a lift are those where the stalk is inhabited \cite[IV, 6.7.2]{SGA4}. They form an open set, whereas \(\{x\}\) is not open.

The assertion on change of base in Exercise~9.1.6(d) holds for embeddings. Present the subtopos by a small set of arrows to be inverted, using the covering sieves on a small site. Under change of base take their inverse images. Lemma~\ref{lem:vi1-subtopos-of-arrows} gives a subtopos of the new base. By the factorization criterion of \cite[IV, 9.1.7(a),(b)]{SGA4} a map to the new base factors through it precisely when the composite factors through the old subtopos. Full faithfulness for the two embeddings supplies the universal property also on arrows.

Bunge and Lack \cite[Sections~1 and~5, before Theorem~5.1]{BungeLack2003} call the weaker condition of faithfulness and fullness on isomorphisms \emph{pseudomonicity}. They remark that they knew no example for bounded topoi over a base in which this condition held without an embedding. For the base \(\Set\), Henry \cite{HenryDissolution} uses the dissolution of a locale, which makes the inverse images of all opens complemented. Hutzler \cite{HutzlerDissolution} distinguishes the two conditions by the following convergent sequence and by the two-point example in Section~\ref{sec:vi1-characteristic}. For the convergent sequence the dissolution is discrete. Indeed an inverse image of opens that makes every open complemented partitions the terminal object into the images of the finite singletons and the complement of their union. The latter is the part at infinity. Conversely this partition gives the required map, since a neighborhood of infinity misses only finitely many points.

For \(X=\mathbb N\cup\{\infty\}\), the convergent sequence with its limit, one can say what the two topoi classify. A structure of the kind \(\Top(X)\) is a sequence \((u_n)\) of pairwise disjoint subobjects of \(e\) each of which has a complement. A structure of the kind \(\Top(X_{\mathrm d})\) is such a sequence for which the union of all \(u_n\) has a complement as well. These form a full sub-theory, and it is not defined by axioms.

For the topoi of presheaves on categories with finite projective limits, and for a morphism that comes from a left exact functor between these categories, his statement is true. This is Theorem~\ref{thm:vi1-finite-limit-dictionary}(b), which is due to Makkai and Pitts, and it is the line of the dictionary of scan~92 that concerns embeddings. He uses the general statement twice. On scan~20 he concludes from it that \(R\) is a subtopos of the topos called \(R_2\) there. In the proof of Theorem~\ref{thm:vi1-topoi-algebraic}(c) this follows from Lemma~\ref{lem:vi1-functors-on-small-category}(b). On scan~48 he concludes that a topos which classifies a certain full sub-theory must be a subtopos, and there the conclusion fails in his own example (Correction~\ref{corr:vi1-characteristic}).

\subsection*{Limits of structures}

Scan~24 begins with three headings without text: the structure represented by the classifying topos \(B_G\) of a group, structures relative to a topos, and the product of topoi. For the last one see Chapter~\ref{ch:vi1-limits}, and for the second one Section~\ref{sec:vi1-structures-on-given-objects}. In the first, the objects of \(B_G\) are left \(G\)-sets. What it classifies is right \(G\)-torsors \cite[IV, 2.4 and Exercise~5.9(a),(b)]{SGA4}. The regular left \(G\)-set carries the universal right action by translation. The inverse image of a morphism to \(B_G\) takes it to a torsor \(P\), since it preserves the covering of the final object and the isomorphism \((x,g)\mapsto(x,xg)\) from \(G\times G\) to \(G\times G\), with trivial left action on the second factor of the source. Conversely the functor on left \(G\)-sets is \(A\mapsto P\times^G A\), the quotient identifying \((pg,a)\) with \((p,ga)\). Locally where \(P\) is trivial this is the constant object functor, so it preserves finite projective limits and small inductive limits. Its values and the morphisms between such functors are determined by the regular set and its translations, since all left \(G\)-sets are coequalizers of maps between sums of free ones.

There is another presentation of this same topos in a note on group cohomology \cite[cote~98, scan~16, p.~15]{GrothCote98}. Here \(G\) is an abstract group. Grothendieck takes the category \(C_G\) of left \(G\)-sets \(X\) for which \(X/G\) is finite. Thus the regular set \(G\) belongs to \(C_G\) even if \(G\) is infinite. On a small skeleton take a sieve on \(X\) to cover when the images of its arrows exhaust \(X\). Equivalently it contains every orbit map
\[
 u_x\colon G\longrightarrow X,\qquad h\longmapsto hx .
\]
Indeed a lift of \(x\) to a member of the sieve gives a factorization of \(u_x\). This criterion proves stability under pullback of sieves, and transitivity follows by composition. The choice of sieves matters. The diagonal action on \(G\times G\) has one orbit for each value of \(g^{-1}h\) at \((g,h)\). Thus \(C_G\) can lack even this product \cite[VI, Example~1.33]{SGA4}. A product representing it in \(C_G\) would give the same \(G\)-set by testing on \(G\) and its translations.

In the notation of the note the sheaf of a left \(G\)-set \(A\) is
\(\Phi_A(X)=\Hom_G(X,A)\). The second argument is written \(E\) on the page, where \(A\) denotes the set to be recovered. Maps into \(A\) glue uniquely because equality of two proposed values at \(x\) can be tested on \(u_x\). Conversely, given a sheaf \(\Phi\), put \(A=\Phi(G)\) and let \(g\) act by \(\Phi(r_g)\) for \(r_g(h)=hg\). This is a left action since \(r_b r_a=r_{ab}\). On \(G/H\), descent along \(G\to G/H\) gives \(\Phi(G/H)=A^H\). Indeed any two lifts of a map to \(G/H\) differ pointwise by right multiplication by elements of \(H\). Their pullbacks agree on testing on the regular sets \(G\to X\) covering the source \(X\), exactly when the section is \(H\)-fixed. Taking the cover by the finitely many orbits gives \(\Phi(X)=\Hom_G(X,A)\), naturally by restriction along the maps \(u_x\). Compare the site with fiber products in \cite[Tags~00VZ and~03NP]{StacksProject}.

The note speaks of epimorphisms as morphisms of descent. Here the epimorphisms are the surjections, since the image of any map has a characteristic function with values in the trivial two-element set. For the interpretation above one needs descent for orbit decompositions too. Indeed the sieves containing a single surjection already form a topology. To pull such a sieve back to \(X\), lift one point of each orbit and use one copy of \(G\) per orbit to cover \(X\). Transitivity follows by composing surjections. For this topology the presheaf with value a fixed two-element set on every nonempty object, identity restrictions between them, and a singleton on the empty object is a sheaf. A matching family is determined by its value on the surjection, since every map in the sieve locally factors through it. Either element works on a nonempty target. But the two inclusions in \(e\amalg e\), with \(e\) the one-point set, require two independently chosen values. On scan~18 the passage from finite sums to products is explicit for the cohomology presheaf. Its calculation is given in Section~\ref{sec:vi4-answers}.

\sourcecredit{Grothendieck, cote~98, scans~16 and~18. For the covering sieves, the regular action and the distinction between the two sites we follow GPT-6 Astra (OpenAI, ChatGPT Pro mode, 18--19~November 2026) \cite[scans~16--18]{Astra98Notes2026}.}

On scan~24 Grothendieck observes that the categories \(T_R(E)\) are stable under filtered inductive limits \cite[cote~161-2, scan~24]{GrothCote161-2}. Here the inductive limits are small and formed argument by argument. Indeed, filtered inductive limits in a topos \(E\) commute with finite projective limits. The same holds for a pseudo-topos, by the following argument of Codex (OpenAI GPT-6.3 Astra, Ultra). For a diagram indexed by a small filtered category times a finite category, choose a small full subcategory \(C\) containing its values and closed up to isomorphism under finite projective limits. This is possible by adjoining the limits of all finite diagrams at each of countably many steps. Embed the diagram by Yoneda in \(\widehat C\), where the two limits commute since they do in sets. Apply the extension of \(C\hookrightarrow E\) to \(\widehat C\). It preserves small inductive limits by construction and is left exact by Theorem~\ref{prop:vi1-topos-recognition}. Thus it carries this comparison to the required one in \(E\).

Proposition~\ref{prop:vi1-constructions-limits}(b) now applies in its dual form. Restriction along \(R'\to R\) preserves the filtered inductive limits in question by pointwise computation, and change of target along \(E\to E'\) does so because morphisms in \(\Delta\) preserve all small inductive limits. As he says, this excludes many conditions on structures: a class of structures that is not stable under filtered inductive limits is not classified by a topos. He cautions against expecting further limits in general. For example, the fields \(\mathbf F_2\) and \(\mathbf F_3\) have no product since no field maps to both.

In fact the small categories \(I\) for which inductive limits are always formed argument by argument in \(T_R(E)\) are exactly the filtered ones. For necessity take \(R=\uHom(I,\Set)\) and \(E=\Set\). Evaluation at the objects of \(I\) gives a diagram of structures indexed by \(I\). Its pointwise inductive limit is the functor \(\colim_I\) on \(R\). If it is a structure, it preserves finite projective limits. Preservation of the final object forces \(I\) to be nonempty. Each \(\Hom_I(i,-)\) has one-point inductive limit. Applying the assertion to a product of two such functors gives a common target, and applying it to the equalizer induced by two parallel arrows gives an arrow equalizing them by postcomposition. Compare Correction~\ref{corr:vi5-sheaf-derived-left-kan}(b). 

The category \(T_R(\Set)\), opposite to the category of points in the convention of SGA~4 \cite[IV, 3.2--3.2.1]{SGA4}, can be empty even for a nonempty topos, as he observes. Take Deligne's example \cite[IV, 7.4]{SGA4} with Lebesgue measure on the unit interval. The subobjects of the final object form the nonzero Boolean algebra of measurable sets modulo null sets. A point would select one half of each successive dyadic subdivision, compatibly with refinement. The selected sets would have null intersection, although a point preserves countable intersections here by complements and countable unions. More generally, as Barr observes \cite[p.~265]{Barr1974Points}, a point on a complete Boolean algebra must come from an atom. The meet of the elements sent to \(1\) is sent to \(1\), and no proper part of this meet can be sent to \(1\). Its complement relative to the meet must then be sent to \(1\), forcing that part to be zero.

If \(R=\widehat C\) with \(C\) in \(\Delta_0\), then \(T_R(E)\) has small inductive limits for every topos \(E\), it is accessible, and it has small projective limits. This is what he says on scan~24, and it holds because \(T_R(E)\) is the category of the left exact functors from \(C\) to a locally presentable category (see the remarks after Correction~\ref{corr:vi1-finite-presentation-morphisms}). These inductive limits need not be formed argument by argument. For groups, for instance, the sum is the free product. In the converse the words inserted between the lines about change of base are partly uncertain. We understand the question as follows.

\noindent\emph{Question.} Assume that for each topos \(E\) the category \(T_R(E)\) has finite limits and that the functors on structures arising from inverse images preserve those limits. Is the theory on \(\Delta\) then the restriction of an algebraic theory on \(\Delta_0\)? Equivalently, is \(R\) a presheaf topos \(\widehat C\) with \(C\) small and finitely complete?

\begin{counterexample}\label{ce:vi1-chain-not-presheaf}
  Let \(K\) be the interval \([0,1]\) with the topology whose open sets are \(K\) and the intervals \((a,1]\) with \(0\le a\le1\), and let \(R=\Top(K)\). For every topos \(E\) the category \(T_R(E)\) has finite projective limits, and the functors \(T_R(E)\to T_R(E')\) defined by morphisms of topoi \(E'\to E\) commute with them. But \(R\) is not equivalent to a topos of presheaves.
\end{counterexample}

\sourcecredit{The question is on scan~24. For the distinctions above between objects and torsors, between existence of sums and their pointwise calculation, and between the absence of points and degeneracy, we follow GPT-6 Astra (Pro). The interval argument comes from Claude Opus 5.6 (max) and the exposition from Claude Fable 5.2 (max). We use the description by continuous left exact functors \cite[IV, 4.9.4]{SGA4}.}
\begin{proof}
  The open sets of \(K\) form a complete chain \(L\). For a topos \(E\) let \(F\) be the ordered set of the subobjects of \(e_E\). A structure of the kind \(R\) in \(E\) is a map \(\varphi\colon L\to F\) that commutes with finite infima and with arbitrary suprema, and there is at most one morphism \(\varphi\to\psi\), which exists if \(\varphi(U)\subset\psi(U)\) for all \(U\). As \(L\) is a chain, these maps are the increasing maps that respect the smallest and the largest element and the suprema of nonempty chains. The map that takes the empty set to the empty subobject and all other open sets to \(e_E\) is such a map, and it is the largest one. If \(\varphi\) and \(\psi\) are such maps, then so is \(U\mapsto\varphi(U)\cap\psi(U)\), because in \(F\) intersection with a fixed element commutes with suprema. Indeed for any nonempty family \((U_i)\), each cross term \(\varphi(U_i)\cap\psi(U_j)\) lies in the term with both arguments equal to the larger of \(U_i\) and \(U_j\). So \(T_R(E)\) has a final object and infima of two elements, and an inverse image functor respects both.

  In a topos of presheaves on a category \(C\) the subobjects of the final object are the sieves of \(C\), that is the sets of objects that contain the source of an arrow if they contain its target. Every sieve is the union of the sieves generated by one object, and such a sieve is not the union of sieves that are strictly smaller. In \(L\) the only element that is not the supremum of the elements strictly below it is \(K\). Indeed \((a,1]\) is the union of the \((b,1]\) with \(a<b\le1\), including the empty union when \(a=1\). So \(L\) is not isomorphic to the ordered set of the sieves of a category.
\end{proof}

\section{The object classifier and its subtopoi}\label{sec:vi1-object-classifier}

Let \(\mathcal F\) be the category of the finite sets, and let \(R\) be the topos of the functors \(\mathcal F\to\Set\). It is the topos of presheaves on \(\mathcal F^\op\), and \(\mathcal F^\op\) has finite projective limits. A left exact functor \(\mathcal F^\op\to E\) is determined by the image \(X\) of a set with one element: it is \(A\mapsto X^A\). So \(R\) classifies the objects, and the universal object is the inclusion of \(\mathcal F\) in \(\Set\), which we also call \(X\). Grothendieck speaks of the topos generated by the single object \(X\) and of the kind of structure without data on one base object \cite[cote~161-2, scan~24]{GrothCote161-2}. Its points are the sets. The page also mentions ``ens.\ semi-simpliciaux''. The variance matters here. In the description by finite sets we use all maps and \emph{covariant} functors. For comparison, the symmetric simplicial sets of Hora, Kamio and Maehara \cite[Proposition~2.3.1 and Remark~2.3.2]{HoraKamioMaeharaLevels} are contravariant functors on the nonempty finite sets. One cannot interchange the two descriptions.

By Proposition~\ref{prop:vi1-classifying-topos}(c) a subtopos of \(R\) is a kind of object that is defined by axioms. He finds six: \(R\) itself, the empty topos, the open subtopos \(R^+\) of the objects \(X\) for which \(X\to e\) is an epimorphism, the closed subtopos that is complementary to it, which classifies the empty objects and is a point, the subtopos \(V\) of the subobjects of \(e\), which is neither open nor closed, and \(R^+\cap V\), the point that classifies the final objects. For the empty topos as classifier there is no model in a nondegenerate topos. In the degenerate topos all six categories of models are equivalent to the one-object category with only its identity, as in the diagram on scan~25. He counts six subtopoi and draws the diagram of their inclusions (scan~25). The diagonal condition below gives further examples.

For \(n\ge0\) we say that an object \(X\) of a topos \emph{has at most \(n\) elements} if \(X^{n+1}\) is the union of the diagonals \(x_i=x_j\) with \(i<j\). For \(n=0\) this means that \(X\) is empty, and for \(n=1\) that \(X\) is a subobject of \(e\). We let \(R_n\) be the subtopos of \(R\) that classifies the objects with at most \(n\) elements, and \(R_n^+=R_n\cap R^+\). We also put \(R_\infty=R\) and \(R_\infty^+=R^+\).

\begin{theorem}\label{thm:vi1-subtopoi-object-classifier}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The subtopoi of \(R\) are the \(R_n\) with \(0\le n\le\infty\), the \(R_n^+\) with \(1\le n\le\infty\), and the empty topos. They are pairwise different.
    \item \(R_n\) is equivalent to the topos of the functors to \(\Set\) from the category \(\mathcal F_n\) of the finite sets with at most \(n\) elements, and \(R_n^+\) to the topos of the functors from the category \(\mathcal F_n^+\) of the nonempty sets in \(\mathcal F_n\). So every subtopos of \(R\) has enough points, and it is determined by its points: these are the sets with at most \(n\) elements, respectively the nonempty ones.
    \item \(R_n\) is equivalent to a topos of presheaves on a category with finite projective limits if and only if \(n\) is \(0\), \(1\) or \(\infty\), and \(R_n^+\) if and only if \(n=1\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\cite[cote~161-2, scans~24--25]{GrothCote161-2}, where the subtopoi \(R_\infty\), \(R_\infty^+\), \(R_1=V\), \(R_1^+\), \(R_0\) and the empty topos are found. The calculation by cosieves is due here to Claude Opus 5.6 (max) and Claude Fable 5.2 (max). GPT-6 Astra (Pro) gives the extra case \(R_2\) by the three diagonals and the bound \(n\) by the analogous axiom in \(n+1\) variables. For the correspondence with geometric quotients see Caramello \cite[Theorem~3.6]{CaramelloLattices}. For \(R^+\), Kamio and Hora \cite[Proposition~3.23 and Theorem~3.27]{KamioHoraFirst} identify restriction to nonempty sets and give the right adjoint. For \(R\) the general criterion of Marqu\`es \cite[Theorem~1.3]{Marques2025Rigid} also applies, as we explain below.}

\begin{proof}
  A subtopos of \(R\) is given by a topology on \(\mathcal F^\op\). A sieve of an object \(A\) of \(\mathcal F^\op\) is a set \(S\) of maps \(A\to B\) of finite sets that contains \(t\circ s\) for every \(s\in S\) and every map \(t\). We call it a cosieve on \(A\). For a map \(h\colon A\to A'\) the inverse image of \(S\) is the cosieve \(h^*S\) on \(A'\) of the maps \(k\) with \(k\circ h\in S\). We fix a topology.

  \emph{Step 1.} Let \(A\) be nonempty. A map \(s\colon A\to B\) is the composite of a surjection \(p\) and an injection \(i\) with nonempty source. Such an injection has a retraction \(r\), and \(p=r\circ s\). So a cosieve on \(A\) contains \(s\) if and only if it contains \(p\): it is generated by its surjections. It contains all maps if and only if it contains a bijection.

  \emph{Step 2.} Let \(N\) be the set of the integers \(m\ge1\) such that a set with \(m\) elements has only one covering cosieve, that of all maps. If \(m\in N\) and \(1\le m'\le m\), then \(m'\in N\). Indeed, let \(S\) be a covering cosieve on a set \(A'\) with \(m'\) elements and \(h\colon A'\to A\) an injection into a set with \(m\) elements. Then \(h^*S\) is covering, so it contains the identity of \(A\), and \(h\in S\). As \(h\) has a retraction, \(S\) contains the identity of \(A'\). So \(N\) consists of the integers \(m\) with \(1\le m\le n\), for some \(n\) with \(0\le n\le\infty\).

  \emph{Step 3.} Suppose that \(n\) is finite, and let \(A\) be nonempty. Let \(K_n(A)\) be the cosieve of the maps \(A\to B\) whose image has at most \(n\) elements. It is generated by the surjections onto sets with at most \(n\) elements. We claim that a cosieve on \(A\) is covering if and only if it contains \(K_n(A)\). Let \(S\) be covering and \(p\colon A\to B\) a surjection onto a set with at most \(n\) elements. Then \(p^*S\) is a covering cosieve on \(B\), so it contains the identity of \(B\), and \(p\in S\). Hence \(S\) contains \(K_n(A)\). It remains to show that \(K_n(A)\) is covering. This is clear if \(A\) has at most \(n\) elements. If \(n=0\), the set with one element has a covering cosieve without the identity, and this is the empty cosieve. Its inverse image by a map from a set with one element to \(A\) is the empty cosieve on \(A\), which is therefore covering. Now let \(n\ge1\). If \(A\) has \(n+1\) elements, there is a covering cosieve on \(A\) without bijections. It is generated by surjections onto sets with at most \(n\) elements, so it is contained in \(K_n(A)\). For larger \(A\) we use induction. There is a covering cosieve on \(A\) without bijections, and it is contained in the cosieve \(S_0\) of the maps that are not injective. For \(s\colon A\to B\) in \(S_0\) the cosieve \(s^*K_n(A)\) consists of the maps \(k\) on \(B\) for which \(k(s(A))\) has at most \(n\) elements. This is the inverse image of \(K_n(s(A))\) by the inclusion of \(s(A)\) in \(B\). As \(s(A)\) has fewer elements than \(A\), it is covering. So \(K_n(A)\) is covering, by the local character of covering sieves.

  \emph{Step 4.} On the empty set there are three cosieves: that of all maps, the cosieve \(S^+\) of the maps to nonempty sets, and the empty one. The inverse image of the empty cosieve by the map from the empty set to \(B\) is the empty cosieve on \(B\). So if it is covering, then every cosieve is covering, and the subtopos is empty. If \(S^+\) is covering and \(n=0\), the empty cosieve on the empty set is covering by the local character, and the subtopos is again empty. So a topology other than the last one is determined by \(n\) and by the answer to the question whether \(S^+\) is covering, which is only possible for \(n\ge1\).

  \emph{Step 5.} All these cases occur. A point of \(R\) is a set \(M\), and for finite \(M\) its fiber functor is \(F\mapsto F(M)\). It is a point of the subtopos if and only if for every covering cosieve \(S\) on a set \(A\) every map \(A\to M\) factors through a map in \(S\) \cite[IV, 4.9.4]{SGA4}. If this holds for a nonempty finite \(M\), then a covering cosieve on \(M\) contains a map with a retraction, hence the identity, and the number of elements of \(M\) is in \(N\). If it holds for the empty set, then \(S^+\) is not covering. For finite \(n\), a map out of the set with \(n+1\) elements belongs to \(K_n\) just when it factors through one of the quotients identifying two elements. On a model \(X\) the corresponding covering condition is precisely that the diagonals cover \(X^{n+1}\). Likewise \(S^+\) requires \(X\to e\) to be an epimorphism. Thus for finite \(n\) the topology of \(R_n\) is generated by the cosieves \(K_n(A)\) on the sets \(A\) with \(n+1\) elements, and the sets with at most \(n\) elements are points of \(R_n\). The topology of \(R_n^+\) is generated by these and by \(S^+\), and the nonempty sets with at most \(n\) elements are points of it. So \(R_n\) is the subtopos with \(N=\{1,\dots,n\}\) in which \(S^+\) is not covering, and \(R_n^+\) is the one in which it is. For \(n=\infty\) one imposes no diagonal condition. This proves (a).

  (b) Every object of \(\mathcal F^\op\) is covered by objects of \(\mathcal F_n^\op\), and the topology that is induced on \(\mathcal F_n^\op\) is the one in which only the sieves of all arrows are covering. By the comparison lemma \cite[III, 4.1]{SGA4} the topos \(R_n\) is equivalent to the topos of presheaves on \(\mathcal F_n^\op\). The same holds for \(R_n^+\) and \(\mathcal F_n^+\), since \(S^+\) is generated by the map from the empty set to a set with one element. In either case evaluations are conservative. For arbitrary sets \(M\), the same test by maps \(A\to M\) follows by applying \cite[IV, 4.9.4]{SGA4} to \(A\mapsto M^A\). Thus the points are exactly the sets specified in~(b). For \(n=\infty\) this includes the infinite sets, filtered inductive limits of their finite subsets.

  (c) In \(\mathcal F_n\) and in \(\mathcal F_n^+\) every projector has an image. So these categories are the opposites of the categories of the essential points of \(R_n\) and \(R_n^+\), and the question is whether they have finite inductive limits \cite[IV, 7.6~e)]{SGA4}. Indeed a category with finite projective limits already splits idempotents, by equalizing a projector and the identity. The categories \(\mathcal F_0\), \(\mathcal F_1\), \(\mathcal F_\infty\) and \(\mathcal F_1^+\) have. For \(n\ge2\) the category \(\mathcal F_n^+\) has no initial object. For \(2\le n<\infty\) a sum \(Z\) in \(\mathcal F_n\) of a set with one element and a set with \(n\) elements would satisfy \(n^{|Z|}=n^{n+1}\), as one sees from the maps to a set with \(n\) elements. So it would have \(n+1\) elements.
\end{proof}

\begin{correction}[161-2, scan~25]\label{corr:vi1-six-subtopoi}
  The six subtopoi in the diagram belong to an infinite family. To complete the list include \(R_n\) and \(R_n^+\) for every \(2\le n<\infty\).
\end{correction}

He says that the subtopoi are determined by their points, and by (b) this is true. He writes \(\Delta_n\) for the point given by a set with \(n\) elements. Three remarks of the page follow from the theorem. First, \(V\) and \(R^+\cap V\) have no complementary subtopos, but they have the weak complements \(\emptyset\) and the closed point \(R_0\). A weak complement is the largest subtopos with empty intersection \cite[IV, 9.1.13]{SGA4}. The subtopoi that do not meet \(V=R_1\) are those without the point \(\Delta_0\) and without \(\Delta_1\), so there is only the empty one, and those that do not meet \(R_1^+\) are \(R_0\) and the empty one. Even the join of \(R_0\) with \(R_1^+\) is contained in the proper subtopos \(V\). The open subtopoi are obtained from subterminal functors on \(\mathcal F\). Their supports are closed under taking the target of an arrow, so only the empty support, the nonempty sets and all sets occur. The complementary closed subtopoi are \(R,R_0,\emptyset\), respectively \cite[IV, 9.2.1, 9.3.4--5]{SGA4}. In particular \(V\) is neither open nor closed. 

Second, \(V\) is the Sierpi\'nski topos, since \(\mathcal F_1\) is equivalent to the category with two objects and one arrow besides the identities. Indeed a sheaf on the doublet \(D\) of Proposition~\ref{prop:vi1-space-from-topos}(e) amounts to a map from the sections on \(D\) to those on its open point. This is the same classifier as on scans~43 and~45 of cote~161-3 \cite{GrothCote161-3}. It represents the functor that assigns to \(E\) the ordered set of the subobjects of \(e_E\). 

Third, the lines about constant, locally constant and constructible objects are less clear. Consider the question whether such objects, with \emph{all} maps between them, are given by a subtopos. Any subtopos containing even just the finite sets as points must equal \(R\). For constructibility with finite stalks this already excludes such a description, since over a point it would have to admit the infinite sets as well. Compare the finiteness in \cite[IX, Definition~2.3]{SGA4} for sheaves of sets on schemes. The page does not specify a convention for constructibility.

For the other two cases the examples of GPT-6 Astra (Pro) show how closure under filtered inductive limits fails. In Cantor space let \(p\) be the zero sequence, and let \(U_n\) be the clopen set of sequences with a nonzero entry among the first \(n\) places. The \(U_n\) give locally constant subterminal sheaves. Their union is the complement of \(p\), which is not closed, so its sheaf is not locally constant at \(p\). Even a sequence of constant two-element sheaves suffices. At step \(n\) identify both elements with the first on \(U_n\), and use the identity elsewhere. Stalks preserve the inductive limit. At \(p\) the stalk still has two elements, and everywhere else it has one.

A note in the margin, of which the reading is uncertain, is about the question which of these structures are defined by finite projective limits. By (c) the kinds \(R\), \(V\), \(R^+\cap V\) and the closed point are of this form, and \(R^+\) is not, although it is a topos of presheaves. The \(R_n\) with \(2\le n<\infty\) and the \(R_n^+\) with \(n\ge2\) are not.

For finite products one must specify whether the underlying object is part of the presentation. With the sort \(X\) retained, one needs no operations for \(R\), the identity \(x=y\) in two variables for \(V\), and in addition a constant for \(R_1^+\). The closed point \(R_0\) taken by itself classifies the unique structure with no sorts. To require the given sort \(X\) to be empty is different. Every equational theory admits the model in which each sort is a singleton.

The exception for \(R^+\) can also be seen from its models in sets. As GPT-6 Astra (Pro) observes, two different maps from a singleton to a two-element set have no equalizer among nonempty sets. There is no initial nonempty set either. An ordinary many-sorted equational theory would have the free model on the empty set of generators. The empty topos presents a separate exception, since a category with finite projective limits must have a final object and so cannot have the empty topos as its category of presheaves.

At the foot of scan~25 he asks for the classifying topos and its subtopoi for other structures: an arrow \(f\colon X\to Y\) between two objects, an arrow \(f\colon X\to X\), a section \(e\to X\), and then \(X\times Y\to Z\), \(X\times Y\to X\), \(X\times X\to X\) with one exclamation mark and two arrows \(X\times X\rightrightarrows X\) with two. All these structures are defined by finite products, so the classifying topos is the topos of the functors to \(\Set\) from the category of the structures of this kind in \(\Set\) that are of finite presentation (Proposition~\ref{prop:vi1-classifying-topos}(a) and Proposition~\ref{prop:vi1-models-generators}).

As GPT-6 Astra (Pro) observes, one must distinguish two topoi here. The notation beneath the endomorphism on the page is uncertain. A set with an endomorphism is an action of the free monoid on one generator. The objects of the presheaf topos of actions are such sets. Its points correspond to flat actions on the other side, filtered inductive limits of representables \cite[IV, 6.8.6]{SGA4}. A disjoint sum of two regular actions fails this test. Any two elements in a filtered inductive limit of regular actions must come from a single stage, whose image lies in one component. For the classifying topos of arbitrary endomorphisms we use all finitely presented actions as above.

\begin{proposition}\label{prop:vi1-subtopoi-other-structures}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The topos that classifies the objects with a section \(e\to X\) is the topos of the functors from finite pointed sets to sets. Its subtopoi form a chain
      \[
        \emptyset\subset P_1\subset P_2\subset\dots\subset P_\infty,
      \]
      where \(P_n\) classifies the pointed objects with at most \(n\) elements. \(P_1\) is a point.
    \item For a single endomorphism and for each of the four signatures with binary operations on scan~25, the number of subtopoi is \(2^{2^{\aleph_0}}\).
    \item For a single arrow \(X\to Y\) the ordered set of subtopoi is isomorphic to the ordered set of families of isomorphism classes of finite arrows closed under retracts, ordered by inclusion. The family belonging to a subtopos consists of its finite models in sets. Each subtopos is the topos of covariant functors on its full category of finite models, and there are countably infinitely many subtopoi.
  \end{enumerate}
\end{proposition}
\sourcecredit{Grothendieck \cite[cote~161-2, scan~25]{GrothCote161-2}. For (a) compare Menni \cite[Corollary~3.3]{MenniSuccessive}. In (b) Claude Fable 5.2 (max) uses sets of primes to distinguish quotients for the endomorphism and the operations with values in \(X\). Codex (GPT-6.3 Astra, Ultra) gives the argument with families of sets of primes, the case of values in \(Z\), and (c). The proof of (c) specializes the criterion and induction of Marqu\`es \cite[Theorem~1.3, Lemmas~2.1--2.2]{Marques2025Rigid}, followed by the finite subset argument of Nash-Williams \cite[Lemmas~1 and~2]{NashWilliamsTrees}.}

\begin{proof}
  (a) A finite pointed set is not empty, and an injective map of pointed sets has a retraction. So steps 1 to~3 of the proof of Theorem~\ref{thm:vi1-subtopoi-object-classifier} apply to cosieves on finite pointed sets. If \(n=0\), the empty cosieve on the pointed set with one element is covering, and then all cosieves are covering. The pointed sets with at most \(n\) elements are points of \(P_n\).

  The criterion of Menni applies directly to the opposite category here. Every map factors as a split epimorphism followed by a split monomorphism, and each object has only finitely many subobjects. In the case of unpointed sets the map from the empty set to a nonempty one explains the separate step in the preceding proof.

  (b) The category of finitely presented models has a countable skeleton with countably many arrows. Presentations use finitely many generators and relations and a morphism is specified by finitely many terms. There are at most \(2^{\aleph_0}\) sieves on the opposite category, hence at most \(2^{2^{\aleph_0}}\) topologies.

  To see how primes enter, let \(t\) be the endomorphism, or \(x\mapsto m(x,x)\) for a binary operation on \(X\), using the first operation if there are two. For a set of primes \(D\) the axiom
  \[
     \top\ \vdash_x\ \bigvee_{p\in D}\bigl(t^p(x)=x\bigr)
  \]
  defines a subtopos. On a single cycle of prime length \(q\) it holds precisely when \(q\in D\). For \(m\colon X\times Y\to X\) use the axiom in the variables \(x,y\) with \(t(x)=m(x,y)\) and take a singleton \(Y\) in the examples. Thus one already gets \(2^{\aleph_0}\) distinct subtopoi.

  To attain the upper bound we allow the existence of a cycle anywhere in the model. Let \(P\) be the set of primes and choose a family \(\mathcal S\) of \(2^{\aleph_0}\) infinite subsets of \(P\), no one of which contains another. For example, assign different primes to the finite binary strings and take the sets of primes along the infinite branches. For each \(T\in\mathcal S\) let \(X_T\) be the disjoint sum of one cycle of each length \(q\in T\), with successor \(t\). No element is fixed by \(t\). For \(p\in P\) let \(\theta_p\) be the assertion
  \[
       \exists x\quad t^p(x)=x .
  \]
  On \(X_T\) this holds just when \(p\in T\). For a binary operation use \(m(x,x')=t(x)\) in this model. For the signature with a second sort \(Y\) quantify \(y\) existentially as well, keeping the same \(y\) throughout the iterate, and use \(Y=1\).

  Now take any \(\mathcal U\subseteq\mathcal S\). Impose one axiom for each \(S\in\mathcal S\setminus\mathcal U\),
  \[
        \top\ \vdash\ \bigvee_{p\in P\setminus S}\theta_p .
  \]
  The axiom indexed by \(S\) excludes precisely \(X_S\) among our models, since \(T\setminus S\ne\emptyset\) for \(T\ne S\). Among the \(X_T\) the selected models are therefore exactly those indexed by \(\mathcal U\).

  It remains to realize this test for \(m\colon X\times Y\to Z\), where the values cannot be fed back into the operation. For \(a,b\) of sort \(Z\) use
  \[
    \theta_p(a,b)\quad\equiv\quad
    \exists (x_i,y_i)_{i\in\Z/p}\quad
    \bigwedge_{i\in\Z/p}
    \bigl(m(x_i,y_i)=a\ \wedge\ m(x_i,y_{i+1})=b\bigr).
  \]
  In the model indexed by \(T\), take \(X=Y=X_T\), \(Z=\{0,1,2\}\) and
  \[
    m(x,y)=\begin{cases}
       0 & y=x,\\
       1 & y=t(x),\\
       2 & \text{otherwise}.
    \end{cases}
  \]
  For \(a=0,b=1\) the equations force \(y_i=x_i\) and \(y_{i+1}=t(y_i)\). The reverse pair traces the same cycles backwards. Thus either test holds exactly for \(p\in T\). If one value is \(2\) and the other is \(0\) or \(1\), the test holds for every prime. Indeed, take the \(x_i\) in distinct components. Prescribe \(y_i\) or \(y_{i+1}\) to be \(x_i\) or \(t(x_i)\) as required by the value different from \(2\). The other equation then compares different components.
  The axioms in this case are
  \[
    \top\ \vdash_{a,b}\quad (a=b)\ \vee\
       \bigvee_{p\in P\setminus S}\theta_p(a,b)
       \qquad(S\in\mathcal S\setminus\mathcal U).
  \]
  They again select precisely \(\mathcal U\). These are geometric axioms, using only equations, finite conjunctions, small disjunctions and existential quantification. Thus the correspondence of Caramello \cite[Theorem~3.6]{CaramelloLattices} gives distinct subtopoi for distinct selections in every case. This gives the cardinality of the lattice. We do not determine the order on this lattice in these five cases.

  (c) A finite arrow is a map between finite sets. Every arrow is a filtered inductive limit of its finite subdiagrams, and maps out of a finite arrow commute with filtered inductive limits, by the finite equations for a commutative square. Thus these are precisely the finitely presented models. Indeed the identity of a finitely presented model factors through one of its finite subdiagrams. Write \(\mathcal A\) for their category, up to a choice of representatives.

  Fix a topology on \(\mathcal A^\op\). Call a finite arrow \(B\) irreducible for this topology if its only covering cosieve consists of all maps. These are exactly the finite models of the corresponding subtopos. Indeed, evaluation at \(B\) takes a cosieve on \(A\) to the subset of \(\Hom(A,B)\) consisting of the maps in it. If \(B\) is irreducible, pulling a cover back along \(A\to B\) shows that the map belongs to the cover. Conversely, testing on the identity of \(B\) gives irreducibility. In particular every retract of such a \(B\) has the same property.

  We show that a cosieve \(S\) on \(A\) is covering as soon as it contains every map from \(A\) to an irreducible object. We use the argument of Marqu\`es on the opposite category. For \(h\colon A\to B\) consider the principal cosieve generated by \(h\), consisting of the maps factoring through \(h\). Only finitely many distinct principal cosieves occur for fixed \(A\). To see this write the square as
  \[
  \begin{array}{ccc}
    A_0 &\longrightarrow&B_0\\
    \downarrow&&\downarrow\\
    A_1 &\longrightarrow&B_1 .
  \end{array}
  \]
  In each \(B_i\) keep the image of \(A_i\). If \(B_0\) is nonempty and nothing has been kept in it, keep one element and its image in \(B_1\). If \(B_1\) is nonempty and nothing has yet been kept in it, keep one element. Over each retained element of \(B_1\) with nonempty fiber keep one element of that fiber if none has yet been kept. This gives a subdiagram through which \(h\) factors. It is a retract of \(B\). Map each discarded element of a retained fiber to a retained element in that fiber. If \(B_0\) is nonempty, send every discarded element of \(B_1\) to a single retained value with a retained preimage, and its fiber to that preimage. If \(B_0\) is empty, send the discarded values to any retained value. The case \(B_1=\emptyset\) needs no choices. The two factorizations give the same cosieve, and the retained sets have respective sizes at most
  \[
     |A_0|+|A_1|+1,\qquad |A_1|+1 .
  \]
  This proves finiteness. For single sets, simply keep the image and, if necessary, one element. This gives the same finiteness assertion for the object classifier.

  Suppose now that \(S\) contains all maps to irreducible objects but is not covering. Choose \(h\colon A\to B\) with \(h^*S\) not covering and with principal cosieve minimal among these choices. The identity gives a first choice. Among generators of that principal cosieve take one with \(|B_0|+|B_1|\) least. The condition on \(h^*S\) is unchanged because two generators factor through one another.

  If \(r\colon B\to C\) and \(rh\) generates the same cosieve, there is a \(u\colon C\to B\) with \(urh=h\). Some positive power of \(ur\) is idempotent by finiteness. Its image is a retract containing the image of \(h\). Minimality of the size of \(B\) forces this idempotent to be the identity. Thus \(r\) has a retraction. Now \(B\) cannot be irreducible, since then \(h\in S\). Choose a proper covering cosieve on \(B\). None of its maps \(r\) has a retraction. Hence every \(rh\) generates a strictly smaller cosieve, and \(r^*h^*S\) is covering. Local character makes \(h^*S\) covering, a contradiction.

  Conversely, given a family \(\mathcal D\) closed under retracts, declare \(S\) on \(A\) covering when it contains every map \(A\to D\) with \(D\in\mathcal D\). This condition is stable under inverse image. For local character, if the pullbacks of \(S\) by all maps of a cover are covering, test the pullback along each \(A\to D\) on the identity of \(D\). Each \(D\) is irreducible, and if \(B\) is irreducible the covering cosieve generated by its maps to members of \(\mathcal D\) contains the identity, exhibiting \(B\) as a retract of a member. The comparison lemma \cite[III, 4.1]{SGA4} now gives the asserted description by functors. Enlarging \(\mathcal D\) leaves fewer covering cosieves, hence enlarges the subtopos.

  Finally we count the families. Record whether each of the two sets is empty and list the sizes of the fibers, including the zeros. Within one emptiness pattern an arrow is a retract of another precisely when its fibers can be matched injectively to fibers of the other, matching zeros to zeros and positive sizes to at least those sizes. Necessity follows by applying the retraction to the fibers over matched values. For sufficiency use the retraction of the square above, sending the unmatched fibers to a retained nonempty fiber if there is one.

  In any infinite sequence of arrows two terms in their given order admit such a matching. Pass first to one emptiness pattern occurring infinitely often. We can now work with arbitrary finite lists, without requiring the shorter lists in the argument to have this same pattern. The possible sizes form a well-quasi-ordered set, with \(0\) comparable only with itself and positive integers ordered as usual. To see this for lists, apply the argument of Nash-Williams for finite subsets, labeling equal entries separately and ignoring the labels when comparing sizes. If an infinite sequence with no such pair existed, choose its terms successively with as few fibers as possible subject to still admitting an infinite continuation with no pair. No term could have an empty list. Mark one fiber of each term and pass to an infinite subsequence on which the marked sizes are nondecreasing in the indicated order. Keep the original terms preceding the first selected index, then use just the selected lists with the marked fibers removed. There can be no matching from an earlier to a later term. For two shortened lists one could restore the marked pair, and a matching from the unchanged part would still work for the original target. This contradicts the minimal choice at the first selected index.

  It follows that every upward closed family has a finite basis. Otherwise one could keep choosing an arrow outside the upward closure of all preceding choices in the family. Apply this to the complement of \(\mathcal D\). There are only countably many finite lists of finite arrows up to isomorphism. Infinitely many choices occur, for instance by bounding the cardinality of \(Y\) successively by \(0,1,2,\ldots\).
\end{proof}

\section{Open subtopoi and their intersections}\label{sec:vi1-open-subtopoi}

Before listing the kinds of rings, consider how a condition on a structure selects an open subtopos. On \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s38}{scan~38} the topos is \(B=\widehat R\), with \(R\) the category of affine schemes of finite type over \(\Z\). Beside the calculation of the open there is writing in the other direction. It includes the words ``discrete rings'' and ``Artinian rings'' and a diagram with \(P_1,P_2\) and a question mark. Between the names of the rings the readings \(\longrightarrow\) and \(\rightleftarrows\) are both uncertain. The relation between these jottings and the calculation is unclear. Scans~45 and~46 ask how far the calculation extends to pro-objects in an arbitrary small category with finite projective limits.

\begin{proposition}\label{prop:vi1-open-subtopoi}
  Let \(C\) be a small category with finite projective limits, \(B=\widehat C\), and \(T=T_B\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The subobjects \(S\) of \(e_B\) correspond to the sieves \(C_S\) of \(C\): an object \(x\) is in \(C_S\) if \(S(x)\) is not empty. The open subtopos \(B/S\) is the topos of presheaves on \(C_S\). A morphism \(f\colon E\to B\) factors through it if and only if \(f^*(S)=e_E\), that is, if the objects \(f^*(x)\) with \(x\in C_S\) cover \(e_E\). The subobject \(S\) is the largest one over which the universal structure is of the kind \(T_{B/S}\).
    \item Let \(s\) be a subobject of the final object of \(C\). The open subtopos that it defines is \(\widehat{C/s}\). It classifies the left exact functors \(\varphi\colon C\to E\) for which \(\varphi(s)\) is the final object. The functor \(x\mapsto x\times s\) makes \(C/s\) the category of fractions of \(C\) for the arrows \(g\) such that \(g\times s\) is invertible. For the embedding \(i\colon\widehat{C/s}\to\widehat C\) the functor \(i_!\) extends the inclusion \(C/s\to C\), \(i^*\) extends \(x\mapsto x\times s\), and \(i_*(y)=\uHom(s,y)\) for \(y\in C/s\).
    \item Let \((s_\alpha)\) be a filtered decreasing family of subobjects of the final object of \(C\), and let \(C'\) be the inductive limit of the categories \(C/s_\alpha\) for the functors \(x\mapsto x\times s_\beta\). It has finite projective limits, and it is the category of fractions of \(C\) for the arrows \(g\) such that \(g\times s_\alpha\) is invertible for some \(\alpha\). The intersection of the open subtopoi \(\widehat{C/s_\alpha}\) of \(B\) is \(\widehat{C'}\). It classifies the left exact functors \(\varphi\colon C\to E\) for which all \(\varphi(s_\alpha)\) are final objects, and its points are the pro-objects of \(C\) that lie over all \(s_\alpha\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~38, 44--46]{GrothCote161-2}. GPT-6.2 Astra (OpenAI, ChatGPT Work, maximum effort) identified the questions on scans~38 and~44--46. Compare the arguments of GPT-6 Astra (Pro) \cite[proofs~49--52]{Astra161Rings}. For open subtopoi see SGA~4 \cite[IV, 9.2.1--9.2.6]{SGA4}. In \textup{(c)} he qualifies the claim as tentative.}

\begin{proof}
  (a) A presheaf over \(S\) has empty values outside \(C_S\), and every presheaf on \(C_S\) extends in this way. For the inclusion \(i\) of the open subtopos, \(i_!\) is just this extension. Thus \(S=i_! e_{B/S}\). The inverse image of a subterminal \(D\) under \(i\) is final exactly when \(S\subset D\). This gives the \emph{smallest} subobject in the first description on scan~38. For any object \(x\) of \(B\), the universal structure over \(B/x\) belongs to \(T_{B/S}\) if and only if \(x\times S\to x\) is invertible, that is, if and only if \(x\) maps to \(S\). Among subterminal \(x\) the \emph{largest} such object is \(S\). This proves the other description and identifies his sieve \(C_B\) with the essential image of \(i_!\).

  In general \(f\) factors through \(B/S\) exactly when \(f^*S=e_E\), by base change of the open immersion \cite[IV, 9.2.5]{SGA4}. The representables in \(C_S\) cover \(S\), so their inverse images must then cover \(e_E\), and conversely.

  (b) Write \(s\) also for the representable presheaf. The sieve is \(C/s\), since a morphism to \(s\), when it exists, is unique. Restriction sends the representable \(x\) to \(x\times s\) over \(s\). The right adjoint on any presheaf \(G\) on \(C/s\) is given by
  \[
                    (i_*G)(x)=G(x\times s).
  \]
  Indeed, evaluate the adjunction on \(x\). For \(G\) represented by \(y\) the right side is \(\Hom_C(x\times s,y)\). This also explains the warning in the margin of scan~46. It is the image of \(i_*\) that gives the subtopos inside \(B\) \cite[IV, 9.2.3]{SGA4}. For the assertion on fractions, the projections \(x\times s\to x\) become invertible on taking the product with \(s\), and are natural in \(x\). Every functor inverting them is therefore recovered, up to natural isomorphism, from its restriction to \(C/s\).

  (c) Use the objects of \(C\) to present \(C'\). The arrows from \(x\) to \(y\) are
  \[
                \colim_\alpha\Hom_C(x\times s_\alpha,y).
  \]
  Indeed at stage \(\alpha\) a map over \(s_\alpha\) from \(x\times s_\alpha\) to \(y\times s_\alpha\) is given by just such an arrow. Compose by restricting to a common stage. A finite diagram and its relations can all be represented at one stage, and its limit there remains a limit after every further restriction. This proves the assertion on limits, since every finite cone and every equality between arrows also descend to a common stage.

  The functor \(C\to C'\) inverts each \(s_\alpha\to e\). If a functor \(H\) inverts all projections \(x\times s_\alpha\to x\), extend it to \(C'\) by sending an arrow represented by \(u\colon x\times s_\alpha\to y\) to
  \[
                   H(u)\,H(\operatorname{pr}_1)^{-1}.
  \]
  This is independent of the stage, respects composition, and is forced by the factorization of the arrow. Natural transformations extend by the same calculation. An arrow of \(C\) becomes invertible exactly when it is invertible after restriction to one stage, by representing its inverse and both identities at a common stage. This proves the assertion on fractions. For left exact \(H\), the projection condition is equivalent to \(H(s_\alpha)=e_E\) for all \(\alpha\), and the extended functor is left exact by the limit calculation. A set-valued left exact functor corresponds to a pro-object \(\xi\), and \(H(s_\alpha)\) is then the set of maps \(\xi\to s_\alpha\), with at most one element.

  Finally restriction identifies presheaves on \(C'\) with precisely the presheaves inverting all those projections. These are the presheaves in the image of every \(i_{\alpha *}\), by the formula in (b). Explicitly the reflector sends \(F\) to the presheaf with values
  \[
                        x\longmapsto\colim_\alpha F(x\times s_\alpha).
  \]
  It inverts the projections by cofinality. A map from \(F\) to an object inverting them extends uniquely using the inverse restriction maps of the target. The reflector is left exact by filteredness. This proves the statement on the intersection \cite[IV, 9.1.7~g), 9.2.6]{SGA4}.
\end{proof}

\hypertarget{viahorasieve}{\emph{The nerve of an open.}}
What restriction do the finite projective limits on scan~45 impose on the sieve of scan~38? If \(C_S\) is nonempty, its nerve is contractible. Fix \(a\in C_S\). The projections
\[
           x\ \longleftarrow\ x\times a\ \longrightarrow\ a
\]
stay in the sieve. They give a homotopy from the identity to a constant map. Thus the open in (a) has zero cohomology in positive degrees with constant abelian coefficients, by Proposition~\ref{prop:vi2-nerve-simplex}(d),(e). Binary products suffice for the contraction. The description by a sieve itself uses no products.

Here is what can happen without them. In a single topos of presheaves Hora \cite[Theorem~A and Section~4]{Hora2026} realizes the homotopy type of every countable simplicial complex by an open subtopos. Consider the following part of his construction. Take small elementary topoi with chosen finite limits and power objects and functors preserving the choices strictly. Write \(D\) for a skeleton of the nondegenerate ones among the models of finite presentation. We consider the topos \([D,\Set]\), so the sieves of (a) become cosieves of \(D\).

The choices here matter. They give an essentially algebraic theory, as in Freyd \cite[Section~1.1, pp.~4--6]{FreydAspects}. Compare the different presentation of Dubuc and Kelly \cite[Section~6]{DubucKellyTopoi}. For example the domain of the operation classifying a subobject of \(Y\times X\) by an arrow \(Y\to P(X)\) can be specified by equations. For the arrow into \(Y\times X\) require equality of the two projections of its kernel pair. This is equivalent to being a monomorphism. Require the pullback of membership to give that monomorphism up to the unique isomorphism over the product, and require classification of a pullback along a given arrow to give back that arrow. The isomorphism and its inverse are operations with the corresponding equations. Thus a single equation between closed terms gives a finitely presented model, free subject to the equation. It has exactly one map to every model satisfying the equation and none to the others.

In an elementary topos let \(\alpha_k\) say internally that among any \(k+1\) members of \(\Omega\) two are equal. Write \(b_m\) for the truth value of \(\alpha_{m+1}\wedge\neg\alpha_m\), for \(m\ge1\). These are closed terms, since the logical operations are expressed by finite limits and power objects. For instance universal quantification over \(X\) tests equality with the full subobject in \(P(X)\). They are pairwise disjoint since \(\alpha_k\) implies \(\alpha_{k+1}\). Each can take the value true. Take a small copy of the category of finite sets with a right action of the chain of \(m\) elements under minimum. At the single object of the monoid category, \(\Omega\) consists of the \(m+1\) downsets. Equality and finite disjunction are tested there, so \(\alpha_{m+1}\) holds and the list of all downsets disproves \(\alpha_m\) there. As the terminal object has only two subobjects, \(\neg\alpha_m\) holds. The case \(m=2\) is the three-element classifier of Counterexample~\ref{ce:vi1-idempotent-topos}, restricted to finite sets.

For a nonempty finite set \(I\) of positive integers let \(U_I\) consist of the models in \(D\) satisfying \(\bigvee_{i\in I} b_i=\top\), with \(U_\varnothing\) empty. This is the cosieve generated by the model \(F_I\) free on the equation. Indeed \(F_I\) is nondegenerate since it maps to each of the examples indexed by \(I\). Now \(U_I\cap U_J=U_{I\cap J}\) by distributivity. In particular \(F_{\{1\}}\) and \(F_{\{2\}}\) have no common target in \(D\). This is precisely where the product argument in the opposite category would fail.

Let \(K\) be a simplicial complex on a subset of the positive integers. In the union of the \(U_I\) for its nonempty faces, each \(X\) has a least face \(S(X)\) under inclusion with \(X\in U_{S(X)}\). Indeed one can start with one finite face and intersect it with all the others containing \(X\) in their cosieves. A map \(X\to Y\) gives \(S(Y)\subset S(X)\). Order the nonempty faces by \emph{reverse} inclusion. Then \(I\mapsto F_I\) is left adjoint to \(S\), since a map \(F_I\to X\) exists precisely if \(S(X)\subset I\) and is then unique. Hence the nerve of the union has the homotopy type of the barycentric subdivision of \(K\). For the three edges of a triangle without its interior we obtain a quasi-compact open with \(H^1(-,\Z)\simeq\Z\). Indeed each edge gives a representable subterminal, and three suffice to cover the open.
\sourcecredit{Hora \cite[Lemma~4.2, Proposition~4.3, Remark~4.4 and p.~7]{Hora2026} chose the problem and directed the work. He credits GPT-6.2 Astra with the finite construction, GPT-6 Astra Pro with the countable extension and GPT-6 (Pro) with the chain examples and adjunction. Claude Opus 5.5 wrote the paper, another instance read the proofs and Gemini 4 Neon edited the English.}

\emph{The two uses of a pro-object.} Let \(S=(s_\alpha)\) be as in (c). Then \(S\to e\) is a monomorphism in \(\Pro C\). The formula for arrows in (c) is also
\[
  \Hom_{(\Pro C)_{/S}}(x\times S,y\times S)
   =\Hom_{\Pro C}(x\times S,y)
   =\colim_\alpha\Hom_C(x\times s_\alpha,y).
\]
Thus the full image of base change and the category of fractions agree in the situation of \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s46}{scan~46}. The other construction in the margin of \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s45}{scan~45} uses the presheaf
\[
            P_S(x)=\Hom_{\Pro C}(x,S)=\lim_\alpha\Hom_C(x,s_\alpha).
\]
The two Hom formulas differ both in variance and in the limit involved.

\begin{correction}[161-2, scan~45, margin]\label{corr:vi1-pro-object-open}
  The condition \(f^*P_S=e_E\) implies all the conditions \(f^*s_\alpha=e_E\). The converse holds for a single subterminal object of \(C\) but can fail for a decreasing family. In particular the intersection of open subtopoi need not be open.
\end{correction}

Take \(C=R\), \(s_n=\Spec\Z[1/n]\) for positive \(n\) ordered by divisibility and \(S=\Spec\Q\). A ring in a topos is a \(\Q\)-algebra exactly when every positive integer is invertible. This is the meaning of the characteristic-zero symbol on scan~45. For ordinary characteristic zero, \(\Z\) itself would be a counterexample to that description. The intersection in (c) thus classifies the \(\Q\)-algebras. Its small category is the opposite of the category of finitely presented \(\Q\)-algebras, since every finite presentation descends after clearing finitely many denominators.

But \(P_S\) is represented by the empty scheme. Every nonzero ring of finite type over \(\Z\) has a maximal ideal with finite residue field \cite[Tag~00GB]{StacksProject}, so it cannot contain \(\Q\). Thus the open given by \(P_S\) classifies just the zero ring and is equivalent to \(\Set\). It is the largest open in the intersection, since a subterminal presheaf contained in every \(s_n\) is contained in their limit. The \(\Q\)-valued point of the ring classifier belongs to the intersection and lies outside that open. Here \(f^*\) fails to commute with the infinite intersection of subobjects. Grothendieck himself observes on scan~48 that the rational locus is not open.

There is a related issue with the hook from \(\Pro C\) to \(\widehat C\) on scan~45. Even faithfulness on the whole category can fail. The two maps \(\Spec\Q\to\mathbb A^1\) given by \(0\) and \(1\) induce the same map out of \(P_S\). In the other direction, take \(C\) to be the category of finite sets and take the system of finite binary strings with the truncations. The resulting presheaf on finite sets sends \(x\) to all maps from \(x\) into the set of infinite binary strings. Testing whether a string consists entirely of zeros gives a natural transformation to the two-element representable which comes from no map of pro-objects, since such a map would depend on just a finite prefix. These two examples develop the comparison in \cite[proofs~50--52]{Astra161Rings}.

\emph{The base rings on scans~44--45.} The deleted passage at the foot of \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s44}{scan~44} asks whether the \(\Lambda\)-algebra structure is unique. The assumption there is that \(\Z\to\Lambda\) is an epimorphism of commutative rings. Equivalently, multiplication \(\Lambda\otimes_\Z\Lambda\to\Lambda\) is invertible. Indeed this says precisely that the two maps from \(\Lambda\) into the coproduct agree \cite[Tag~04VM]{StacksProject}. In a topos, a \(\Lambda\)-algebra structure on a ring \(A\) amounts to a homomorphism \(\Lambda\to\Gamma(A)\). There is therefore at most one.

All the base rings under this assumption fall under (c). The reason is the description of \emph{solid rings} by Bousfield and Kan. They announce the description in \cite[§§8.4--8.6]{BKSequence1972} and prove it in \cite[§2.4, Proposition~3.1 and §3.9]{BKCore1972}. Their proof writes a ring as the union of its finitely generated subrings and takes the \emph{core} of each subring \(B\), the equalizer of the two maps from \(B\) to \(B\otimes_{\Z}B\). Taking cores commutes with filtered colimits since tensor products do, and filtered colimits commute with finite limits. The core of a finitely generated ring has bounded torsion, since the torsion ideal of the ambient Noetherian ring is finitely generated. Their Lemmas~3.6--3.8 identify the resulting solid rings as cyclic rings, localizations of \(\Z\) and certain products of the two. We give a direct proof of the form needed here. Such a \(\Lambda\) is the directed union of finitely presented subrings which are themselves solid. This includes the case of the zero ring.

First, a nonzero solid algebra over a field \(k\), in the sense that the two maps into its tensor square over \(k\) agree, is \(k\). Apply a linear form taking \(1\) to \(1\) to the first factor of \(x\otimes1=1\otimes x\). Consequently \(\Lambda/p\Lambda\) is zero or \(\F_p\) for each prime \(p\). Hence \(\Lambda/p^r\Lambda\) is a quotient of \(\Z/p^r\), by lifting one digit at a time. In positive characteristic the Chinese remainder theorem now makes \(\Lambda\) a quotient of \(\Z\).

In characteristic zero the same field argument gives \(\Lambda\otimes\Q=\Q\). Write \(T\) for the additive torsion ideal. The image \(\Lambda/T\) in \(\Q\) is \(\Z[J^{-1}]\) for a set \(J\) of primes, since a reduced fraction generates the inverse of its denominator over \(\Z\). Each \(t\in T\) is killed by a product of primes of \(J\). Indeed, reduce the first factor in \(t\otimes1=1\otimes t\) modulo \(T\). The image of \(t\) in \(\Lambda[J^{-1}]\) is zero.

For a finite subset \(H\subset J\), let \(d\) be the product of its primes. Choose \(u\in\Lambda\) lifting \(1/d\). Then \(1-du\) is torsion. We can arrange that \(d^r(1-du)=0\) for some \(r\). To see this, decompose \(1-du\) into a part killed by a power of \(d\) and a part of order prime to \(d\). The second is a multiple of \(d\) in that same finite cyclic group and can be absorbed by changing \(u\). The comaximal ideals \((d^r)\) and \((1-du)\) have zero product. Thus
\[
           \Lambda\simeq \Lambda[1/d]\times\Lambda/d^r\Lambda .
\]
Indeed \(d\) is invertible on \(\Lambda/(1-du)\), and inverting \(d\) kills \(\Lambda/d^r\Lambda\). Inside the displayed product take
\[
             \Z[1/d]\times\Lambda/d^r\Lambda .
\]
This is a finitely presented solid subring. The second factor is cyclic of order dividing \(d^r\) and the two mixed tensor products vanish.

Every finite list of elements of \(\Lambda\) belongs to such a subring. Include in \(H\) the primes needed for their images in \(\Q\). For each element \(x\) with image \(a/b\) include also the primes needed to kill the torsion element \(bx-a\). In the localized factor each \(x\) is then the indicated fraction. Applying this argument to two finite sets of ring generators proves directedness.

The finite stages have another description. Benabent Guerrero \cite[Proposition~2.11 and Theorem~3.1]{Benabent2025Solid} passes from the colimit theorem of Bousfield and Kan to a coproduct formula for the core. In characteristic zero the basic subrings in his formula are
\(\Z[1/p]\times\Z/p^{a_p}\), with \(a_p=0\) allowed. At most one exponent occurs for each prime. Indeed reduction from a larger to a smaller exponent would give, after inclusion in \(\Lambda\), a noninjective map from the larger ring, contrary to uniqueness. Since \(\Lambda\) is solid, it is its own core.

Take the coproduct for a finite set \(H\) of the primes occurring. As in \cite[Lemma~2.10 and \S4.1]{Benabent2025Solid}, this is
\[
  \Z[1/d]\times\prod_{p\in H}\Z/p^{a_p},\qquad d=\prod_{p\in H}p .
\]
Indeed, in multiplying out the tensor product the terms with torsion at two distinct primes vanish, and all other primes in \(H\) act invertibly on the \(p\)-part. Adjoining one more prime \(q\) preserves the old torsion coordinates and sends the rational coordinate to its localization and its reduction modulo \(q^{a_q}\). Thus the transition maps are injective. The primes occurring are exactly \(J\), by the quotient by torsion. This gives the same subring as above for \(H\), since for large \(r\) the quotient by \(d^r\) retains precisely the indicated finite factors, and maps from the displayed ring into \(\Lambda\) are unique. Taking \emph{finite} \(H\) even among primes with exponent zero keeps every stage finitely presented over \(\Z\).

Passing to spectra gives the decreasing family of subterminals in (c). In fact the spectrum of a solid ring is subterminal even among all schemes \cite[Lemmas~2.1--2.2]{Benabent2025Schemes}. Two maps into it agree on every affine open of their source by solidity, so they agree. The site in the manuscript needs only the affine case. Here \(\Pro R\) is the category of affine schemes, since every ring is a filtered inductive limit of finitely presented rings and maps out of a finite presentation commute with these limits. The full image of \(X\mapsto X\times\Spec\Lambda\) consists, up to isomorphism, of all affine schemes of finite presentation over \(\Lambda\). Indeed the coefficients of a presentation lie in one of the finite stages and base change back to \(\Lambda\) recovers the presentation. Finite presentation is important here, since \(\Lambda\) need not be Noetherian.

For the resulting topology a family covers \(X\) precisely when one member has a section after base change to \(\Lambda\). To see this, apply the reflector in (c) to the image sieve. The identity of \(X\) must then come locally from a member of the family in the sense that the projection \(X\times s_\alpha\to X\) factors through that member at some stage. This is equivalent to the asserted section by the formula for arrows. For \(\Lambda=\Z/n\) and \(\Lambda=\Z[1/n]\) it gives exactly the two tests on scan~44. In particular \(n=1\) in the first gives the topos of the zero ring. The arrows inverted must become isomorphisms. Using bijectivity of the underlying point sets instead would already invert the reduction of the dual numbers over a prime field in the corresponding prime characteristic.

There is a different use of coefficient rings in Proposition~\ref{prop:vi4-bl-rings}. For instance, for a prime \(p\), \(\Z[1/p]\times\F_p\) is solid and its algebra structure is a genuine restriction on a ring. The ring \(\Z\) cannot admit one, since it has no nontrivial idempotent and admits no map from either factor. Yet homology with coefficients in this product detects exactly the same equivalences as integral homology. The product has characteristic zero and no prime is a unit.

\emph{The scope of the generalization on scan~45.} Does the full image of \(C\to(\Pro C)_{/S}\) still agree with the category of fractions if one only assumes \(S\to e\) monic in \(\Pro C\)? The following application of Lazard's example separates them. In particular the hypothesis about a family of subobjects in \(C\) on scan~46 does real work.

Take a proper inclusion \(A\subset D\) which is a ring epimorphism, with \(A,D\) local of dimension zero and common residue field \(k\). Here is the construction of Daniel Lazard \cite[Lemma~2.1 and Proposition~3.2]{LazardDeux1968} in the form of \cite[Tag~06RH]{StacksProject}. Over a field \(k\) take
\[
 D=k[x_i,y_i\mid i\ge1]/(x_i^{4^i},\ y_i-x_{i+1}y_{i+1}^2\mid i\ge1),
 \qquad A=k[x_i,x_i y_i\mid i\ge1]\subset D .
\]
All the variables are nilpotent, since \(y_i^{4^{i+1}}=0\) as well. The ideal they generate is nil, and the same is true of its intersection with \(A\). Both quotients are \(k\). Assign degrees \(-1\) to \(x_i\) and \(1\) to \(y_i\). All elements of \(A\) have only nonpositive degrees, whereas \(y_1\) is nonzero of degree one. Indeed with variables up to \(N\) and transition relations up to \(N-1\), eliminating \(y_1,\ldots,y_{N-1}\) gives
\[
               y_1=x_2 x_3^2\cdots x_N^{2^{N-2}}y_N^{2^{N-1}}
                 \qquad(N\ge2).
\]
No exponent of \(x_i\) reaches \(4^i\), and any proof of vanishing would use only finitely many relations. Finally in \(D\otimes_A D\), writing \(x=x_{i+1}, y=y_{i+1}\), we have
\[
 y_i\otimes1=y\otimes xy=xy\otimes y=1\otimes y_i .
\]
The middle equality uses \(x\in A\), and the outside equalities use \(xy\in A\). This proves the epimorphism assertion.

Let \(C\) now be the category of affine schemes of finite presentation over \(A\), up to a choice of skeleton. Its pro-category consists of all affine \(A\)-schemes. Thus \(S=\Spec D\) is subterminal. Let \(W\) be the arrows becoming isomorphisms over \(D\). Base change is left exact, so \(W\) admits a calculus of right fractions \cite[I, 3.1--3.4, dualized]{GabrielZisman1967}. Concretely, pullbacks preserve \(W\), and if postcomposition by an arrow of \(W\) equalizes two maps, their equalizer belongs to \(W\).

The functor \(X\mapsto X(A)\) also inverts every arrow in \(W\). Indeed, over any \(A\)-point of its target the fiber is \(\Spec B\), where \(B\) has finite presentation over \(A\) and \(B\otimes_A D=D\) by the structure map. Hence \(B/\mathfrak m_A B=k\). Subtract from each of finitely many algebra generators of \(B\) a lift in \(A\) of its residue. The differences belong to \(J B\) for one finitely generated ideal \(J\subset\mathfrak m_A\). Since \(J\) is nilpotent, iterating \(B=\operatorname{im}(A)+JB\) gives surjectivity of \(A\to B\). Its composite with \(B\to D\) is injective, so \(B=A\). The point lifts uniquely.

Now \(X(A)\to X(D)\) is a natural transformation between two functors inverting \(W\). It remains natural for the formal inverses. Thus every arrow in the category of fractions from the final object to \(\mathbb A^1_A\) gives a \(D\)-point coming from \(A\), by applying naturality to the unique point of the final object. The full image of base change also contains the point \(y_1\in D\). The comparison fails to be full. Moreover the left exact \(A\)-point functor passes to the category of fractions and remains left exact. Indeed products descend, and a pair of fractions can be written with a common denominator. Its equalizer is then computed on the two numerators, followed by that denominator, which the functor inverts. Yet there is no \(A\)-algebra map \(D\to A\). Such a map would retract a proper epimorphic inclusion. Hence inverting \(W\) alone does not impose the structure over \(S\). Neither obstruction occurs for the filtered family on scan~46.

\section{Kinds of rings}\label{sec:ring-classifiers}

All rings are commutative with unit. Let \(R\) be the category of the affine schemes of finite type over \(\Z\), the opposite of the category of the rings of finite presentation. A ring \(A\) of a topos \(E\) is the same as a left exact functor \(R\to E\), which we write \(X\mapsto A(X)\): for \(X=\Spec B\) the object \(A(X)\) is the object of the homomorphisms \(B\to A\), and \(A(\mathbb A^1)=A\). So the topos \(X_{\mathrm{ann}}=\widehat R\)\hypertarget{via-pair-rings}{} classifies the rings (Proposition~\ref{prop:vi1-classifying-topos}(a)), and the universal ring is the presheaf \(X\mapsto\Gamma(X,\mathcal O_X)\). A subtopos of \(X_{\mathrm{ann}}\) is given by a topology \(\tau\) on \(R\). It classifies the rings \(A\) for which \((A(X_i)\to A(X))\) is an epimorphic family for every covering family \((X_i\to X)\) of \(\tau\). For a ring \(A\) in \(\Set\) this means that every point of \(X\) with values in \(A\) comes from a point of some \(X_i\) with values in \(A\).

For the use of this classifier with a given ring \(A\), distinguish two questions. Does the map to \(X_{\mathrm{ann}}\) factor through the subtopos of local rings? And which elements of \(A\) shall we invert to obtain a local ring? If \(A\) is already local, pulling back the subtopos along the map classifying \(A\) gives the whole base, since an inclusion is fully faithful.

The \hyperref[vi1-absolute-atlas]{absolute spectrum} instead classifies the possible prime filters of \(A\). We follow the presentation by GPT-6.0 Astra (OpenAI, ChatGPT Pro mode, 24~October 2026), revised by ChatGPT Pro on 25~October. A prime filter contains \(1\), excludes \(0\), contains \(ab\) exactly when it contains both factors, and contains \(a+b\) only if it contains \(a\) or \(b\). In sets its complement is a prime ideal. Thus even over \(\Set\) and for \(A=\Z_{(2)}\) the second construction gives a space with two points. For a pullback description one can use the classifier of a ring \emph{with a prime filter} over the classifier of rings. Indeed a map to this pullback over a given \(z\) amounts to a choice of filter on \(z^{-1}A\). The choice of the ring has already been made.

Scan~37 is a sheet with diagrams of the implications between kinds of rings, and scans~39 to~47 contain a numbered list of nineteen kinds, each with axioms, with a topology on \(R\) and often with a second description of the topos \cite[cote~161-2, scans~37, 39--47]{GrothCote161-2}. The following table gives the list. In the second column \(f\) and \(g\) are sections of \(A\) over an arbitrary object, and the conditions are meant locally: ``\(f\) or \(g\) is zero'' says that the object is covered by a part on which \(f=0\) and a part on which \(g=0\). In the third column \((X_i\to X)\) is a family in \(R\), and a point \(y\) of a scheme over a point \(x\) is called \emph{rational} if \(k(y)=k(x)\), and \emph{radicial} if \(k(y)/k(x)\) is purely inseparable. He speaks of a compact spectrum in line~12 and of a \emph{pseudo-corps} in line~13. As GPT-6.2 Astra observes, both headings carry \(X_{\rm cpct}\) on scan~43. We distinguish the two by the requirement of reducedness. Dimension~\(0\) here means dimension at most zero, permitting the empty spectrum unless \(0\ne1\) is imposed.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.035\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
 & Rings \(A\) & Covering families & Topos \\
\midrule
\endfirsthead
\toprule
 & Rings \(A\) & Covering families & Topos \\
\midrule
\endhead
\bottomrule
\endfoot
1 & all rings & a member has a section & \(X_{\mathrm{ann}}=\widehat R\) \\ \addlinespace[0.35em]
2 & local: \(0\ne1\), and \(f\) or \(1-f\) is invertible & Zariski topology & coherent \\ \addlinespace[0.35em]
3 & henselian local & Nisnevich topology, tested by surjectivity on points with values in henselian local rings & coherent \\ \addlinespace[0.35em]
4 & strictly local & \'etale topology & coherent \\ \addlinespace[0.35em]
5 & ultralocal (Definition~\ref{def:vi1-ultralocal}) & fppf topology & coherent \\ \addlinespace[0.35em]
6 & reduced: \(f^n=0\) implies \(f=0\) & a member has a section over \(X_{\mathrm{red}}\) & presheaves on the reduced objects of \(R\) \\ \addlinespace[0.35em]
7 & integral: \(0\ne1\), and \(fg=0\) implies that \(f\) or \(g\) is zero & for every irreducible component of \(X\), with its reduced structure, a member has a section over it & presheaves on the integral objects; coherent \\ \addlinespace[0.35em]
8 & irreducible: \(0\ne1\), and if \(fg\) is nilpotent, then \(f\) or \(g\) is nilpotent & for every closed subscheme \(Z\) of \(X\) whose space is an irreducible component, a member has a section over \(Z\) & presheaves on the objects with prime nilradical; not locally coherent \\ \addlinespace[0.35em]
9 & connected: \(f^2=f\) implies that \(f\) is \(0\) or \(1\) & nonempty family, and on each connected component some member has a section & presheaves on the connected objects; coherent \\ \addlinespace[0.35em]
10 & local of dimension \(0\): local, and \(f\) is invertible or nilpotent & surjective on the points with values in artinian local rings & not locally coherent \\ \addlinespace[0.35em]
11 & field: local, and \(f\) is invertible or zero & every point of \(X\) has a rational point over it in some \(X_i\) & sheaves on \(R_{\mathrm{cons}}\) for the finite partitions; coherent \\ \addlinespace[0.35em]
12 & of dimension \(0\): locally on the domain of \(f\) there are \(n\ge1\) and \(e\) with \(e^2=e\), \(ef\) invertible in \(eA\), and \(((1-e)f)^n=0\) & surjective on the points with values in rings of dimension \(0\) & not locally coherent \\ \addlinespace[0.35em]
13 & absolutely flat: for every \(f\) there is \(g\) with \(f^2g=f\) & one \(X_i\) has rational points over all points of \(X\) & presheaves on \(R_{\mathrm{cons}}\) \\ \addlinespace[0.35em]
14 & separably closed field & every point \(x\) of \(X\) has over it, in some \(X_i\), a point that is finite and separable over \(x\) & sheaves on \(R_{\mathrm{cons}}\) for the \'etale topology; coherent \\ \addlinespace[0.35em]
15 & algebraically closed field & jointly surjective & sheaves on \(R_{\mathrm{cons}}\) for finite jointly surjective families, as explained below. Coherent \\ \addlinespace[0.35em]
16 & \(n\cdot1=0\); \(n\) invertible & a member has a section over \(X\otimes\Z/n\); over \(X\otimes\Z[1/n]\) & open; presheaves on the affine schemes of finite type over \(\Z/n\); over \(\Z[1/n]\) \\ \addlinespace[0.35em]
17 & perfect of characteristic \(p\): \(p\cdot1=0\) and \(x\mapsto x^p\) is bijective & a member has a section over the perfect closure of \(X\otimes\F_p\) & presheaves on the perfect closures of the affine schemes of finite type over \(\F_p\) \\ \addlinespace[0.35em]
18 & perfect of characteristic \(p\) and absolutely flat & one \(X_i\) has, over every point of \(X\otimes\F_p\), a point that is radicial over it & presheaves on the perfect closures of the objects of \(R_{\mathrm{cons}}\) over \(\F_p\) \\ \addlinespace[0.35em]
19 & perfect field of characteristic \(p\) & every point of \(X\otimes\F_p\) has over it, in some \(X_i\), a point that is radicial over it & Zariski sheaves on the category of line~18; coherent \\
\end{longtable}
}

Here \(R_{\mathrm{cons}}\) is the opposite of the category of the rings \(T(B)\), for \(B\) of finite type over \(\Z\), where \(T(B)\) is the universal absolutely flat ring over \(B\); see Section~\ref{sec:vi1-fields}. He describes it as the category of the compact reduced schemes obtained from finite type \(\Z\)-schemes, and the spectrum of \(T(B)\) is \(\Spec B\) with the constructible topology.

\begin{proposition}\label{prop:vi1-ring-classifiers}
  In every line of the table the rings of a topos with the property of the second column are the structures that the topology of the third column classifies, and the topos has the description of the last column, with the following precisions.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item In lines~3 and~4 the property is given by axioms as follows. Let \(F=T^n+a_1T^{n-1}+\dots+a_n\) be a monic polynomial of degree \(n\ge1\), and write \(F(S)-F(T)=(S-T)\,Q_F(S,T)\). A local ring \(A\) is henselian if for all such \(F\) and all \(a\) for which \(F'(a)\) is invertible, either \(F(a)\) is invertible or there is \(b\) such that \(F(b)=0\) and \(Q_F(a,b)\) is invertible. It is strictly local if every \(F\) for which a coefficient of the remainder of \((F')^n\) modulo \(F\) is invertible has a root \(b\) such that \(F'(b)\) is invertible. For rings in \(\Set\) these are the usual notions.
    \item In lines~3, 10 and~12 the topology is specified by tests on points. All topoi of the table have enough points. In line~12 the idempotent and the inverse glue uniquely. A uniform exponent for a given section over an arbitrary object need not exist.
    \item In lines~10 and~11 he writes the axioms without \(0\ne1\). The topologies that he gives contain it. In line~9 the zero ring is admitted, and the empty scheme counts as connected. The rings with \(0\ne1\) and connected spectrum are classified by the presheaves on the nonempty connected objects.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~39--47]{GrothCote161-2}. For lines~8, 10 and~12 the statements on coherence are \cite[Theorem~1]{Joint2026RingTopoi}. That the Zariski topos classifies local rings is due to Hakim, and for the \'etale topos the statement is attributed to Wraith; see \cite[Section~21]{BlechschmidtNotes}. For lines~11 and~13 see Proposition~\ref{prop:vi1-pseudo-fields}.}

\Needspace{8\baselineskip}For the proof we use two general facts.

\begin{lemma}\label{lem:vi1-two-principles}
  Let \(\tau\) be a topology on \(R\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(R_\tau\) be the full subcategory of the objects \(\Spec B\) such that \(B\) is a ring of the kind \(\tau\). If every object of \(R\) has a covering sieve that is generated by arrows from objects of \(R_\tau\), then \(\widetilde R_\tau\) is equivalent to the topos of presheaves on \(R_\tau\), and a sieve of \(X\) is covering if and only if it contains all arrows from objects of \(R_\tau\) to \(X\).
    \item Suppose that \(\tau\) is generated by finite families. Then \(\widetilde R_\tau\) is coherent, and a family in \(R\) is covering if and only if it is surjective on the points with values in \(A\) for every ring \(A\) of the kind \(\tau\) in \(\Set\).
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) The ring \(B\) is of the kind \(\tau\) if and only if every covering sieve of \(\Spec B\) contains the identity. So the topology induced on \(R_\tau\) is the one in which only the sieves of all arrows are covering, and the first statement is the comparison lemma \cite[III, 4.1]{SGA4}. A covering sieve of \(X\) contains every arrow \(Y\to X\) with \(Y\in R_\tau\), because its inverse image on \(Y\) contains the identity. A sieve that contains all these arrows is covering by hypothesis.

  (b) Every covering sieve contains a finite covering family, so the topos is coherent \cite[VI, 2.1, 2.4.1]{SGA4}. It has enough points by Deligne's theorem \cite[VI, 9.0]{SGA4}, and then the covering families are those that all fiber functors transform into surjective families \cite[IV, 6.5]{SGA4}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vi1-ring-classifiers}]
  In line~1 only the maximal sieve covers. A family generates it precisely when one member has a section. In each case the axioms say that certain families in \(R\) are transformed into epimorphic families, and one has to see that they generate the topology of the third column.

  \emph{Lines~2 to~5.} On \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s39}{scan~39} Grothendieck writes the first four items in the order \(1,2,4,3\). Item~4 asks for a local section of a surjective \'etale morphism. Item~3 tests families on henselian local rings and asks for the corresponding epimorphism of internal Hom objects. The distinction is between finding a simple root and lifting a \emph{given} simple root. In item~4 the writing at the leading coefficient is altered. We read \(F\) as monic, with the \(n\) coordinates listed on the sheet as the other coefficients.

  For line~2 use the empty covering of the empty scheme and the covering of the affine line by \(D(t)\) and \(D(1-t)\). These generate the Zariski topology. Indeed a finite principal cover on an affine has \(1=\sum_i g_if_i\), and successive binary covers first separate \(D(g_1f_1)\) from \(D(\sum_{i>1}g_if_i)\), then do the same on the latter open after division by this sum. The two axioms express exactly locality in sets.

  \emph{A prescribed root.} Let \(A\) be local with residue field \(k\). Suppose \(F'(a)\) is a unit. If \(F(a)\) is a nonunit and \(A\) is henselian, lift the simple residue root \(\bar a\) to \(b\). Then \(Q_F(a,b)\) reduces to \(F'(\bar a)\) and is a unit. Conversely, given a simple residue root, choose any representative \(a\). The axiom of line~3 supplies \(b\) and
  \[
     F(a)=(a-b)Q_F(a,b).
  \]
  Thus \(b\) reduces to the prescribed root. This is the usual test for henselianity.

  On the affine scheme of the pairs \((F,a)\) with \(F'(a)\) invertible, the corresponding cover has two members
  \[
      D(F(a)),\qquad
      F(b)=0,\quad Q_F(a,b)F'(b)\ \text{invertible}.
  \]
  The second denotes the open so specified in the scheme obtained by adjoining the root \(b\). Both maps are \'etale \cite[Tags~00UB and~00UC]{StacksProject}. Over each point outside the first open the second has the rational point \(b=a\). Inserting the factor \(F'(b)\) leaves the test on local rings unchanged. When the first alternative fails, the roots agree in the residue field. Away from this case it is important to localize. For \(F=T^2\), \(a=1\) in characteristic zero, the root \(b=0\) has \(Q_F(a,b)=1\) but \(F'(b)=0\).

  The Nisnevich topology is generated by finite families of \'etale maps having a rational point over each point of the target \cite[Definition~2.5 and Theorem~2.6]{GabberKelly2015}. The displayed families and the Zariski covers are of this kind. Conversely, pull a Nisnevich generating family back to the spectrum of a henselian local ring. A rational point over its closed point lifts to a section \cite[Tag~04GG, implication \textup{(1)} to \textup{(8)}]{StacksProject}. In a standard \'etale neighborhood one lifts the indicated simple root of a monic polynomial. The elements inverted in the neighborhood stay invertible because they are nonzero at that residue root. By Lemma~\ref{lem:vi1-two-principles}(b) the family therefore covers for the topology generated by the displayed tests and the Zariski covers. This proves equality of the topologies and the criterion of line~3 for \emph{arbitrary} families in \(R\). Such a family need only admit a Nisnevich refinement. The epimorphism requested on the sheet follows by applying the classifying functor to the covering family.

  \emph{An unspecified simple root.} On the coefficient space \(\mathbb A^n\) write
  \[
    (F')^n\bmod F=c_0+c_1 T+\cdots+c_{n-1}T^{n-1},
    \qquad U_n=\bigcup_{j=0}^{n-1}D(c_j).
  \]
  In a fiber over \(k\), multiplication by \(F'\) on \(k[T]/(F)\) is nilpotent precisely when its \(n\)-th power vanishes, by dimension. Over an algebraic closure, the summand for a root \(\alpha\) of multiplicity \(m\) is \(\bar k[T]/((T-\alpha)^m)\). The operator there is triangular with diagonal \(F'(\alpha)\). It follows that \(U_n\) is exactly the image of the \'etale map
  \[
    \Spec\bigl((\Z[a_1,\ldots,a_n,T]/(F))_{F'}\bigr)
       \longrightarrow \mathbb A^n .
  \]
  Thus the universal cover in item~4 has target \(U_n\), taken one principal open at a time in \(R\). For \(n\ge2\) it misses \(F=T^n\), but for \(n=3\) it covers \(T^2(T-1)\) despite the repeated root.

  The same triangular matrices identify the coefficients after the leading term of the characteristic polynomial, up to alternating signs, with the elementary symmetric functions of the values \(F'(\alpha)\), with roots counted with multiplicity. Their simultaneous vanishing says exactly that the operator is nilpotent. Hence they cut out the same closed set as the \(c_j\). This compares the criterion in (i) with the hyperdiscriminants described by Blechschmidt \cite[Section~21.1, Theorem~21.1 and the paragraph following it]{BlechschmidtNotes}, who refers to Wraith \cite[p.~751]{Wraith1979Local}.

  If \(A\) is strictly henselian, a simple root over \(\bar k\) belongs to \(k\), since its minimal polynomial is separable, and it lifts. Conversely the axiom of line~4 first gives a root in \(k\) for each monic separable polynomial of positive degree over \(k\), by lifting the coefficients. So \(k\) is separably closed. Given a prescribed simple residue root \(\alpha\), the axiom supplies a root \(b_1\) in \(A\). If its image differs from \(\alpha\), divide by \(T-b_1\). The root \(\alpha\) stays simple, and induction gives a lift. This proves henselianity.

  Finally every jointly surjective \'etale family over a strictly henselian local ring has a member admitting a section. A point above the closed point has finite separable residue extension, hence is rational, and one applies the same lifting argument. Conversely the covers over the \(D(c_j)\) are \'etale and give precisely the axiom. Lemma~\ref{lem:vi1-two-principles}(b) therefore identifies the topology with the \'etale topology. The fppf case of line~5 is treated in Proposition~\ref{prop:vi1-ultralocal}.

  \emph{Lines~6 to~9 and~16.} We apply Lemma~\ref{lem:vi1-two-principles}(a). In line~6 the axiom says that the reduced subscheme of \(\Spec\Z[t]/(t^n)\) covers it. Then \(X_{\mathrm{red}}\) covers \(X\) for every \(X\), since the nilradical is generated by finitely many nilpotent elements. In line~7 the axioms are that the closed subschemes \(x=0\) and \(y=0\) cover the subscheme \(xy=0\) of the plane, and that the empty family covers the empty scheme. With \(x=y\) one obtains the axiom of line~6. If \(X\) is nonempty and reduced but not integral, there are \(f\) and \(g\) with \(fg=0\) that vanish on different unions of irreducible components, and \(X\) is covered by the closed subschemes \(f=0\) and \(g=0\). By noetherian induction every \(X\) is covered by integral closed subschemes, and each of these lies in an irreducible component. In line~8 the subscheme \((xy)^N=0\) of the plane is covered by the subschemes \(x^n=0\) and \(y^n=0\), for all \(n\), and the empty scheme by the empty family. If the nilradical of \(X\) is not prime, one finds \(f\) and \(g\) as before with \(fg\) nilpotent, and the closed subschemes \(f^n=0\) and \(g^n=0\) have spaces smaller than \(X\). So every \(X\) is covered by closed subschemes with prime nilradical. If \(Z'\) is such a subscheme, defined by the ideal \(I'\), and \(\mathfrak p\) is the ideal of an irreducible component that contains the space of \(Z'\), then \(I'\mathfrak p\) defines a closed subscheme \(Z\supset Z'\) whose space is this component. This gives the description of the third column. In line~9 the axiom is that a sum of two schemes is covered by its two parts. In line~16 the topoi are open subtopoi by Proposition~\ref{prop:vi1-open-subtopoi}(b). In all these cases the rings of finite type of the kind in question are those named in the last column. The categories of lines~6 and~16 have finite projective limits, and in lines~7 and~9 the topology is generated by finite families.

  \Needspace{6\baselineskip}\emph{The two conventions on connectedness.} On
  \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s40}{scan~40}
  there are two qualifications to the description by components.

  In line~8 the diagram uses the nilradical in \emph{both} factors. Thus in the formula beneath it we take the unions of the \(V(f^n)\) and of the \(V(g^n)\). The subscript on the component in the next sentence is uncertain. We must test all the thickenings. It suffices to take the powers of the minimal prime defining each component, since a power lies in every ideal with this radical. Testing only the reduced components would impose line~7. For example, reduction of the dual numbers over a field would cover their spectrum, though its identity cannot factor through the reduction. Compare the readings of items~8 and~9 in \cite[proofs~43--45]{Astra161Rings}.

  In line~9 a cover of the empty scheme must be nonempty if the zero ring is allowed. Indeed every arrow to the empty scheme is an isomorphism and the zero ring tests this cover. The insertion about the index set is difficult to read. The gluing condition for the two summands of \(X\amalg Y\) is
  \[
       F(X\amalg Y)\ \xrightarrow{\ \sim\ }\
                 F(X)\times_{F(\varnothing)}F(Y).
  \]
  The two sections have to give the same section on their intersection, even here. These squares suffice, since each covering sieve contains the inclusions of the finitely many components, or the identity for the empty scheme. Such partitions are stable under pullback if empty parts are allowed. Thus \(F\) takes its values naturally in sets over \(F(\varnothing)\), and the products in the note hold in that category. In ordinary sets the constant presheaf with two elements satisfies the squares, but its map to the binary product is the diagonal. Indeed preservation of ordinary binary products of values on summands would already make \(F(\varnothing)\) subterminal, by taking both summands empty. This qualifies the nonempty-sum interpretation in \cite[scan~40, no.~11]{Astra161Rings}. If we exclude the zero ring, the empty family covers the empty scheme, \(F(\varnothing)\) is a singleton, and we get ordinary finite products as on the sheet. The same conclusion holds in line~8, where the empty family is again a cover and the two summands cover their sum.

  \emph{Lines~11 and~13.} By Proposition~\ref{prop:vi1-pseudo-fields}(b)--(d), adjoining punctual inverses gives line~13, and allowing partitions gives line~11. On scan~42 the summands in the epimorphism are \(A^*\) and \(A\). The arrow on the second summand is constant zero, with the same image as \(0\colon e\to A\), since \(A\to e\) has a section. Thus the epimorphism says that every element is locally zero or a unit. The empty partition also forces \(0\ne1\). On scan~43 the distinction is that one member must have a rational point in every fiber. Compare the distinction between a covering family and a single member in \cite[no.~16 on scans~39--44]{Astra161Rings}.

  For the field site compare Caramello and Johnstone \cite[Section~1, before Lemma~1.2]{CaramelloJohnstoneFields}. They use the empty covering of the zero ring and the two quotients by \(a\) and by \(aa^*-1\), where \(a^*\) is the punctual inverse. These are complementary parts because \(aa^*\) is idempotent. Taking \(a\) itself idempotent gives every binary partition, hence by iteration every finite partition.

  \emph{Lines~14 and~15.} A field is strictly local exactly when it is separably closed, and ultralocal exactly when it is algebraically closed \cite[Corollary~4.5]{Schroeer2017}. Thus on \(R\) add to the topology of fields the \'etale or the fppf covers, respectively. All these topologies are generated by finite families. Test a family at \(x\) on a separable closure of \(k(x)\) in line~14 and on an algebraic closure in line~15. A lift to such a field lands at a point with finite separable, respectively finite, residue extension by finite generation. Conversely the indicated finite extensions embed in any separably closed, respectively algebraically closed, field over \(k(x)\). In line~15 a nonempty fiber of finite type over a field always has a closed point of finite degree. This gives the two criteria by Lemma~\ref{lem:vi1-two-principles}(b). For the surjective topology see also Blechschmidt \cite[Section~21.5, Theorem~21.22 and Corollary~21.23]{BlechschmidtNotes}. He passes to flat covers on a finite stratification of the base.

  Here is the comparison with the sites on scans~43 and~44. Replace \(\Spec B\) by \(\Spec T(B)\) as in Olivier \cite[Propositions~3--5]{Olivier1968}. This preserves residue fields. In line~14, for \(B\to C\) \'etale we have
  \[
               T(C)\simeq T(B)\otimes_B C.
  \]
  Indeed the tensor product is \'etale over \(T(B)\). Its local rings are fields, as can be checked after localizing the base at each prime, by \cite[Tags~00U3 and~092F]{StacksProject}. It therefore has the required universal property. Consequently the image of an \'etale covering is an \'etale covering. In line~15 the image of a finite jointly surjective family is still jointly surjective.

  For the converse, a point of the field topos is a field \(K\). Its value on \(\Spec T(B)\) is \(\Hom(B,K)\). A separably closed \(K\) lifts across every \'etale cover of these spectra, by the residue-field criterion for \'etale maps \cite[Tag~00U4]{StacksProject}. An algebraically closed \(K\) lifts across every jointly surjective family in this category. To obtain a lift with \emph{finite} residue extension over \(x\), write the map \(T(B)\to T(C)\) on \(B\) at a finite stage \(C_F\) of the construction in Proposition~\ref{prop:vi1-pseudo-fields}(c). This is possible by finite presentation. The spectra of \(C_F\) and \(T(C)\) correspond bijectively with the same residue fields. Thus the nonempty fiber of \(\Spec C_F\to\Spec B\) has a point of finite degree and we can use that point. The same description shows that the image is constructible by Chevalley's theorem \cite[Tag~054K]{StacksProject}. Compactness of \(\Spec T(B)\) now gives a finite subcover of any jointly surjective family.

  The jointly surjective families remain so under base change in \(R_{\mathrm{cons}}\). Form the ordinary fiber product and then apply \(T\) to its ring, which leaves all its points in place. The same calculation with the tensor product shows that pullback of an \'etale cover stays \'etale.

  These comparisons identify the classifying topoi. Indeed the partition covers and the indicated additional covers on \(R_{\mathrm{cons}}\) generate coherent topologies, since this category has finite limits and one can use finite covering families. The argument of Lemma~\ref{lem:vi1-two-principles}(b) applies there too. The point tests just proved give precisely the same fields as the covers transported from \(R\), so they give the same covering sieves.

  \emph{The meaning of fppf on scan~44.} In line~15 we have used the sheet's description by families containing a finite jointly surjective family. There is a reason for specifying this. If we insist that each map between the schemes in \(R_{\mathrm{cons}}\) be locally of finite presentation in the ordinary sense, then every such map is already \'etale.

  In fact the points with finite residue field are dense in \(\Spec T(C)\). Each nonempty basic constructible subset of \(\Spec C\) comes from a nonzero ring \(C[1/f]/I\) of finite type over \(\Z\). A maximal ideal gives a finite field, since a field of finite type over \(\Z\) is finite \cite[Tag~0CY7]{StacksProject}, applied to the image of \(\Z\). Now for a map of finite presentation \(A\to D\) between the rings of these spectra, \(\Omega_{D/A}\) is a finitely presented \(D\)-module. Its vanishing locus is open and closed. A finite presentation matrix must have full row rank there, and the nonvanishing loci of its maximal row minors are open and closed in an absolutely flat spectrum. At a point with finite residue field the local rings on source and target are finite fields, since they are the residue fields and one embeds in the other. The extension is separable, so the differentials vanish there. They therefore vanish everywhere. Flatness follows from absolute flatness of \(A\). This proves the assertion \cite[Tag~02GU]{StacksProject}.

  For example, take the arrow
  \[
     \Spec T(\F_p[z])\longrightarrow\Spec T(\F_p[t]),\qquad t\longmapsto z^p .
  \]
  It is surjective, so it covers in line~15. No \'etale family refining it can cover the point with residue field \(\F_p(t)\). The order of \(t\) at zero is one, so \(t\) has no \(p\)-th root in \(\F_p(t)\). Adjoining one gives a nontrivial purely inseparable extension. The fppf cover before applying \(T\) is finite free of rank \(p\). It is the passage to the constructible schemes that changes finite presentation.

  \emph{Lines~17 to~19.} Write \(B_p=B/pB\), and for an \(\F_p\)-algebra \(D\) put
  \[
      D^{\mathrm{perf}}=\varinjlim
                 (D\xrightarrow{F}D\xrightarrow{F}D\longrightarrow\cdots),
       \qquad F(a)=a^p .
  \]
  Frobenius on the limit has inverse given by moving one stage to the right. Every map from \(D\) to a perfect ring extends uniquely, using inverse Frobenius at each stage. A perfect ring is reduced, since an iterate of Frobenius kills any nilpotent. For lines~17 and~18 the universal rings under \(B\) are respectively
  \[
            B_p^{\mathrm{perf}},\qquad T(B_p)^{\mathrm{perf}}.
  \]
  In the second case punctual inverses pass to the filtered limit. Compare the discussion of finite presentation in \cite[proof~53]{Astra161Rings}.

  These are the finitely presented models in their respective categories as \(B\) ranges over rings of finite type over \(\Z\). Indeed a map to a filtered colimit of models is determined on \(B\), and the underlying rings have the same filtered colimit. Conversely each model is a filtered colimit of those given by finite lists of generators and equations in the enlarged language. Take finite parts of a presentation by all its elements and their relations. A finitely presentable model is thus a retract of one given by finite lists. The retract is presented by adding the equations identifying each generator with its image under the corresponding idempotent. Such a finite presentation can be written with ordinary ring equations. Give each occurrence of an inverse Frobenius a new variable \(y\) with \(y^p=x\), and each punctual inverse one with \(x^2y=x,\ xy^2=y\). Both variables are unique in the respective models. Applying the displayed universal construction to the resulting finite ring presentation thus gives the original model. This is finite presentation \emph{among the models}. Already \(\F_p[t]^{\mathrm{perf}}\) cannot be generated by finitely many elements as an ordinary ring, since any finite list lies in a single stage.

  These two theories are algebraic. Inverse Frobenius is specified by the two inverse identities, and the punctual inverse by the two equations above. Thus their topologies on \(R\) can be given by finite covering families. In each case require the universal map for the indicated operation to be an isomorphism by making it and its diagonal covers, and impose \(p=0\). For Frobenius this map is \(y\mapsto y^p\), and for the punctual inverse it is the projection to \(x\) of the scheme of pairs just described.

  The two presheaf descriptions follow from Proposition~\ref{prop:vi1-models-generators}. A covering family of \(X=\Spec B\) must lift the universal map from the spectrum of the corresponding ring to \(X\) to some \(X_i\). Conversely every point valued in a model factors through that universal map, so this test suffices. For line~17, writing \(X_i=\Spec C_i\), the map \(C_i\to B_p^{\mathrm{perf}}\) over \(B\) factors at a finite stage because \(C_i\) is finitely presented over \(B\). Thus a lift is equivalent to a map \(C_i\to B_p\) restricting on \(B\) to reduction followed by some \(F^r\).

  In line~18 put \(D=T(B_p)\). At a point \(x\) of \(\Spec B_p\) the local ring of \(D\) is \(k(x)\), and after perfection it is \(k(x)^{\mathrm{perf}}\). Indeed Frobenius fixes prime ideals by inverse image, and localization commutes with the limit. A point above \(x\) with residue field embedded over \(k(x)\) in \(k(x)^{\mathrm{perf}}\) is precisely a point with purely inseparable residue extension. Here such an extension is finite by finite generation.

  Suppose the same \(X_i\) has such a point at every \(x\). The corresponding map \(C_i\to k(x)^{\mathrm{perf}}\) extends to a neighborhood in \(\Spec D^{\mathrm{perf}}\). To see this, lift the finitely many generators to fractions and shrink so that all denominators are invertible and the finitely many relations hold. These neighborhoods may be taken open and closed. By compactness, take a finite subcover and refine it to a disjoint partition. On the parts we have maps to the \emph{same} \(X_i\), and they glue to one map. This proves the converse to the point test in line~18. Moreover the resulting map \(C_i\to D^{\mathrm{perf}}\) factors at a single stage. The corresponding \(C_i\to D\) has composite \(B\to C_i\to D\) equal to \(B\to B_p\xrightarrow{F^r} B_p\to D\), with one exponent \(r\) for the entire base.

  Line~19 adds the field condition. The Zariski topology here is generated by finite partitions, since every principal open in an absolutely flat spectrum is also closed. As in line~11 these partitions, including the empty one, impose precisely the field condition. They belong to the indicated category, since passing to an idempotent summand imposes one further equation. Testing on \(k(x)^{\mathrm{perf}}\) gives necessity of the radicial point at each \(x\). Conversely the same neighborhood argument gives a finite partition, now with the index \(i\) allowed to vary. This distinction is forced by the two sites. The short qualification before ``par fibre'' on scan~47 is uncertain. For instance, the two components of \(\Spec(\F_p\times\F_p)\) cover it in line~19 and neither component alone suffices in line~18.

  \emph{Lines~10 and~12.} In the margin of scan~37 and again on
  \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s43}{scan~43}
  the idempotent separates the part on which \(f\) is invertible from that on which it is nilpotent. For \(n\ge1\) the equations defining \(D_n\) are
  \[
      e^2=e,\qquad f^n(1-e)=0,\qquad g(1-e)=0,\qquad fg=e.
  \]
  Existence of \(e,g\) is equivalent to stationarity of the powers of the ideal \((f)\) by the \(n\)-th step,
  \[
                f^n=f^{n+1}y\quad\text{for some }y .
  \]
  One can take \(y=g\). Conversely \(f^n(1-fy)=0\) gives \((fy)^n=(fy)^{n+1}\), so take \(e=(fy)^n\) and \(g=ey\). Even for two different exponents the idempotent is unique. If \(e',g'\) work with exponent \(m\), then \(e(1-e')=(fg)^m(1-e')=0\), and similarly \(e'(1-e)=0\). The inverse on \(eA\) is unique and \(g\) vanishes on the other factor.

  Thus the projection of \(D_n\) to \(f\) is a monomorphism. As an affine scheme \(D_n\) is the sum of \(\mathbb G_m\) and \(\Spec(\Z[t]/(t^n))\), by the decomposition into \(e=1\) and \(e=0\). He stresses that this sum is taken in \(R\). In the sum of the two representable presheaves one must choose a single summand even on a disconnected test scheme. The element \((1,0)\) of \(k\times k\), for a field \(k\), belongs to \(D_1\) and makes different choices on the two components \cite[proofs~46--48]{Astra161Rings}.

  In a ring in sets, \(f^nA=eA\) since \(f^n=f^ne\) and \(e=f^ng^n\). Inverting \(f\) retains the first factor and kills the second. This gives a reading of the uncertain second factor on
  \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s37}{scan~37},
  \[
                    A\simeq A_f\times A/f^n A .
  \]
  The \(g\) in the equations above is the one on scan~43. The earlier sketch has \(fg=0\), which would exclude the unit part if imposed on this same inverse. With \(n\) allowed to depend on \(f\), the condition of scan~43 says exactly that every prime is maximal. Indeed in a domain quotient each nonzero element becomes a unit. Conversely if no exponent works, the multiplicative set
  \(\{f^r(1-fy)\mid r\ge0,\ y\in A\}\)
  avoids zero. In the quotient by a prime disjoint from it, \(f\) is nonzero and has no inverse. This also explains ``compact'' in the note. Under the condition, every principal open \(D(f)=D(e)\) is closed, so distinct primes have disjoint neighborhoods. Conversely a Hausdorff spectrum has closed points only, and the spectrum is always quasi-compact.

  In a topos the family \(D_n\to\mathbb A^1\) must cover. For a section \(f\) over \(U\), uniqueness makes \(e,g\) glue over \(U\). The exponent is local. One may take a common exponent on a quasi-compact \(U\) by choosing a finite subcover. The insertion about the spectrum of \emph{every} \(A(U)\) needs this qualification. In the example of GPT-6 Astra (Pro) \cite[proof~47]{Astra161Rings}, take the topos of families of sets indexed by the positive integers and put
  \[
      A_j=k[t]/(t^{j+1}),\qquad f=(t\bmod t^{j+1})_{j\ge1}.
  \]
  Each component is local of dimension zero. No component makes \(f\) a unit, so \(e=0\) globally, yet no power of \(f\) vanishes in \(\prod_j A_j\). Already the single test with \(j=N\) rules out a subcover by \(D_1,\ldots,D_N\).

  By Remark~\ref{rem:vi1-noncoherent-points} the points detect covers \cite[IV, 6.5]{SGA4}. This gives line~12. In line~10 the invertible-or-nilpotent axiom, with \(0\ne1\), implies locality since \(1-f\) is invertible for nilpotent \(f\). To see why the local Artinian tests on scan~42 suffice, let \(B\to O\) be a map from a ring of finite type over \(\Z\) to a local ring of dimension zero. Write \(\mathfrak p\) for the inverse image of its maximal ideal. The finitely many generators of \(\mathfrak p\) have nilpotent images. A sufficiently high power of \(\mathfrak p\) therefore maps to zero. The map factors through the local Artinian ring
  \(B_{\mathfrak p}/\mathfrak p^j B_{\mathfrak p}\), since all elements outside \(\mathfrak p\) become units. A lift of the map to this quotient gives the required lift to \(O\) \cite[Section~2]{Joint2026RingTopoi}.
\end{proof}

In line~13 the second formula on scan~43 reads \(e(1-f)=0\). Here the assertion includes uniqueness. GPT-6.2 Astra drew attention to the order of the factors. For \(f=2\) in \(\F_3\) the idempotent of \(D_1\) is \(1\), and \(e(1-f)\ne0\). In fact the two choices for \(f=1\) already prevent uniqueness with that formula. Use \((1-e)f=0\), as in line~12. Then \(ef=f\), the map \(A\to A_f\times A/fA\) is the idempotent splitting and the exponent is uniformly \(1\). This time the statement about every ring of sections holds.

In line~7 he begins with the category of the integral objects and cancels it. Lemma~\ref{lem:vi1-two-principles}(a) gives the topos from this category, although it lacks some fiber products. In line~17 he asks in the margin whether one should say that perfect means reduced in characteristic \(0\). The canceled part (c) of line~16 on scan~44, on algebras over a ring \(\Lambda\) with \(\Z\to\Lambda\) an epimorphism, is taken up again on scan~45. See Proposition~\ref{prop:vi1-open-subtopoi} and Correction~\ref{corr:vi1-pro-object-open}.

On scan~37 he records a negative answer for Noetherian, regular, Cohen--Macaulay, Gorenstein and complete intersection rings. In their usual Noetherian senses all five conditions hold for polynomial rings in finitely many variables over a field and fail for their union in infinitely many variables. A geometric condition on rings must survive filtered inductive limits. Similarly the local Artinian rings \(k[x_1,\ldots,x_m]/(x_1,\ldots,x_m)^2\) have a union which is not Noetherian. For a fixed \(N\ge1\) we can, however, require of a local ring that every \(f\) be invertible or satisfy \(f^N=0\). This bounds the powers of individual elements. For instance in \(k[x_1,\ldots,x_m]/(x_1^p,\ldots,x_m^p)\) in characteristic \(p\) every nonunit has \(p\)-th power zero, although \(x_1\cdots x_m\ne0\) for every \(m\).

The margin of scan~53 adds rings of finite type over \(\Z\) or \(\mathbb Q\) and the counts of connected and irreducible components. Use the same polynomial rings over the indicated bases for finite type. For \emph{exactly} \(n\) components of either kind the obstruction works for \(n\ge2\) by the endomorphism of \(k^n\) below (Proposition~\ref{prop:vi1-rank-n}). For \(n=1\) the nonempty versions of lines~9 and~8 apply.

\begin{remark}\label{rem:vi1-noncoherent-points}
  Does this topology still give enough points in spite of its failure of coherence? The answer to the marginal question on scan~43 is yes. The canceled note on scan~42 also asks in effect whether one can test inclusions between intersections on rings in sets. One can do so for countable intersections of the topoi in the table.
\end{remark}

\emph{Enough points.} Use a skeleton of \(R\). Finite presentations and the images of their finite lists of generators give only countably many arrows. A topology generated by finite families on this site has a countable list of generators. The additional families in lines~8, 10 and~12 are countably many, each countable. For an intersection of subtopoi one combines their lists, so a countable intersection still meets the hypotheses of Makkai and Reyes \cite[Theorem~6.2.4, pp.~124--125]{MakkaiReyes1977}. GPT-6 Astra also considered the question on scan~43. See \cite[Section~2]{Joint2026RingTopoi}.

Here is the countable construction of points, following \cite[Theorem~5.1]{GeminiRingPoints} and the separation argument of \cite[VI, 9.1--9.2]{SGA4}. Start with two distinct sections of a sheaf on \(U_0\). Construct a chain
\[
           U_0\longleftarrow U_1\longleftarrow U_2\longleftarrow\cdots
\]
on which the sections remain distinct. For each \(U_i\) enumerate all pairs of an arrow \(U_i\to V\) and a generating family over \(V\), including the identity covers and repeating entries if necessary. Number from zero. Treat pair \(m\) at \(U_i\) in order of increasing \(i+m\), breaking ties by \(i\). By then \(U_i\) has been constructed. Pull the indicated cover back to the current end of the chain. On some member the two sections are still distinct by the sheaf condition. Use that member as the next term.

The functor \(P(V)=\colim_i\Hom(U_i,V)\) preserves finite limits. Every element over \(V\) lifts along every generating cover of \(V\) by the step dealing with its representative. The sieves with this lifting property form a topology by preservation of pullbacks and composition of lifts. Thus \(P\) defines a point. More explicitly, on presheaves \(F\mapsto\colim_i F(U_i)\) is left exact and left adjoint to \(S\mapsto(V\mapsto\Hom(P(V),S))\), by decomposition into representables. The latter is a sheaf since lifts exist and matching is tested on fiber products. The adjunction therefore restricts to sheaves. The point separates the two sections. All such chains form a set, and their inverse images are jointly faithful since maps of sheaves are tested on sections. They consequently reflect monomorphisms and epimorphisms, hence isomorphisms.

\emph{What fails for coherence.} Grothendieck writes on scan~40 that for every scheme having a connected component which is reducible \emph{there are} covers without a finite subcover. On scan~42 he notes another noncoherent topos inside the coherent \(X_{\mathrm{ann}}\). These observations led to Problem~8 in \cite[Part~II, p.~448]{HuaProblemTenV3}, \cite[Part~II, pp.~540--541]{Hua2026OpenProblems}. There are three distinct tests here.

First, the given topology may have covers without finite subcovers. Second, one can test axiomatizability in the language of rings by ultraproducts. For instance, as in \cite[proof~44]{Astra161Rings}, the rings
\(k[x,y]/(xy,x^m,y^m)\) have one prime. In a nonprincipal ultraproduct over \(m\ge1\) neither \(x\) nor \(y\) is nilpotent, though \(xy=0\). This excludes even a first-order axiomatization in that language, by the ultraproduct theorem. Third, a different presentation of the same topos might use different sorts. To answer the question about the topos itself, we must test its objects.

We give the argument of Gemini 4 Neon and GPT-6.3 Astra \cite[Theorem~1 and Sections~2--4]{Joint2026RingTopoi}. For all three lines the topos fails to be \emph{locally} coherent. Recall that an object is quasi-compact if each jointly epimorphic family over it has a finite subfamily still jointly epimorphic, and quasi-separated if the fiber product of any two quasi-compact objects over it is quasi-compact. A locally coherent topos has generators possessing both properties \cite[VI, 1.1--1.2, 1.13, 2.1--2.3]{SGA4}.

In the topos under consideration write \(H_B\) for the sheaf associated to the object represented by \(\Spec B\) and \(\mathcal O\) for the universal ring. The \(H_B\) generate. Their fibers at a model \(A\) in sets are the sets \(\Hom(B,A)\). Since sheafification is left exact, the fiber product of two such objects along maps from the site is given by the corresponding tensor product. If \(B\) itself is a model, any cover of \(H_B\) has a member admitting a section. Indeed, apply the point \(B\) and lift \(\id_B\). For any sheaf \(F\) its value at that point is \(F(\Spec B)\), since \(B\to B\) is final among the finite presentations mapping to \(B\). Thus the lift is a section by Yoneda.

\emph{Irreducible spectrum.} For line~8 one has
\[
 H_B\ \text{quasi-compact}\quad\Longleftrightarrow\quad
 \text{the irreducible components of }\Spec B\text{ are disjoint}.
\]
Indeed the \(H_{B/I}\) with \(\sqrt I\) prime cover \(H_B\), by taking the kernel of each map to a model. Each member is quasi-compact by the preceding observation. If finitely many suffice, fix a maximal ideal \(\mathfrak m\) and test all the maps
\[
       B\longrightarrow B_{\mathfrak m}/\mathfrak m^jB_{\mathfrak m},
             \qquad j\ge1.
\]
One of the finitely many ideals dies in these quotients for arbitrarily large \(j\), hence in \(B_{\mathfrak m}\) by Krull intersection \cite[Tag~00IP]{StacksProject}. So \(B_{\mathfrak m}\) is a nonzero localization of a ring with prime nilradical. Two distinct minimal primes cannot lie in \(\mathfrak m\). Conversely, disjoint components are open and closed, and the finitely many corresponding factors of \(B\) give the required cover since each model has nonempty connected spectrum. The empty spectrum gives the empty cover.

The presheaf presentation in the table also follows from Beke \cite[Theorem~1.1]{BekePresheaf2004}. There are enough points, and every model is the filtered union of its finitely generated subrings, all with prime nilradical. For the finite-diagram criterion compare his Theorem~2.1. A concrete obstruction is the square of \(H_{\Z[i]}\) over the final object \cite[Section~3]{GeminiRingPoints}. Its ring
\[
         \Z[X,Y]/(X^2+1,Y^2+1)
\]
has \((X-Y)(X+Y)=0\). Vanishing of powers of these two factors gives a cover. Modulo \(2^j\) the ring is local Artinian since there is just one prime modulo \(2\). For \(u=X-Y\) we have \(u^2=-2(1+XY)\) and \(u^3=-4u\). In the basis \(1,X,Y,XY\) the coefficients of \(u^r\) therefore have greatest common divisor \(2^{r-1}\) for \(r\ge1\). Changing the sign of \(Y\) gives the same result for \(X+Y\). Both nilpotence indices are \(j+1\), so no finite subfamily covers.

In fact \emph{every quasi-separated object is initial}. To test any noninitial \(K\), take a map \(H_A\to K\) from a finite type model by the presheaf presentation, and then \(H_k\to H_A\) from a closed point. Its residue field \(k\) is finite \cite[Section~10.35, Proposition~10.35.19]{StacksProject}. Choose a quadratic extension \(L/k\) with conjugation \(\sigma\), take \(a\in L\setminus k\), and put \(B=k+tL[t]=k[t,at]\). This is a domain, so \(H_B\) is quasi-compact. But the product over \(H_k\) has intersecting components. Indeed
\[
     B\otimes_k B\ \lhook\joinrel\longrightarrow\
       L[s]\otimes_k L[t]\ \simeq\ L[s,t]\times L[s,t],
\]
where the second coordinate conjugates the coefficients of the second factor before multiplication. The injection follows from flatness over \(k\). The element \((at)\otimes t-t\otimes(at)\) vanishes in the first coordinate alone. Replacing \(a\) in its first term by \(\sigma(a)\) interchanges the roles. Thus the two prime kernels are incomparable, and their intersection is zero, so they are exactly the minimal primes. Both lie in the same maximal ideal by evaluation at the origin.

The inclusion
\[
        H_B\times_{H_k}H_B\ \longrightarrow\ H_B\times_K H_B
\]
is the pullback of the diagonal of \(H_k\) along the map to \(H_k\times H_k\). This diagonal is complemented. Indeed \(k\otimes_{\Z} k\) splits as a product of copies of \(k\) by separability over the prime field. Multiplication is one projection, and these factors give a coproduct in the topos, as can be tested on its points. A complemented subobject of a quasi-compact object is quasi-compact, by adjoining the complement to any cover. The left side fails the criterion just proved, hence the right side cannot be quasi-compact. This proves the assertion about \(K\).

\emph{Dimension zero.} In lines~10 and~12, with either convention on the zero ring,
\[
               H_B\ \text{quasi-compact}
                 \quad\Longleftrightarrow\quad B\ \text{finite as a set}.
\]
For the forward implication take \(x\in B\) and pull back the cover by the \(D_n\) along the corresponding section over \(H_B\). A finite subcover gives a common \(N\) such that \(x^N=x^{N+1}y\) is soluble after every map to a model in sets. For each maximal ideal \(\mathfrak m\) containing \(x\) test the same local Artinian quotients as above. In each, \(1-xy\) is a unit. Thus \(x^N=0\) in all of them and in \(B_{\mathfrak m}\). All maximal localizations have dimension zero, so the Noetherian ring \(B\) is Artinian \cite[Tag~00KH]{StacksProject}. A composition series has finite residue fields as factors. Conversely a nonzero finite ring is a model in line~12. In line~10 its finitely many local factors are models and cover, since a map to a nonzero local ring factors through one of them. The object \(H_0\) is initial if zero is excluded, and represented by a model otherwise.

For an arbitrary quasi-compact \(K\) choose a finite cover by \(H_B\). These sources need not be quasi-compact. Nevertheless \emph{some positive integer vanishes in \(\mathcal O\) over \(K\)}. If a covering ring \(B\) had characteristic zero, localizing away from the nonzero integers would give a prime \(\mathfrak q\) over zero. Take a maximal \(\mathfrak m\supseteq\mathfrak q\) and write \(p\) for its residue characteristic. Apply the finite subcover argument \emph{on \(K\)} to the integer \(p\). The bound pulls back to \(H_B\). Testing the local Artinian quotients as before gives \(p^N=0\) in \(B_{\mathfrak m}\), contrary to its map to the fraction field of \(B/\mathfrak q\). Multiply the positive characteristics of the finitely many covering rings to obtain the assertion.

Consequently every quasi-compact object has empty fiber at \(\Q\), so these objects cannot generate. The union of their images in the final object is exactly \(\bigvee_{d\ge1}(d\cdot1=0)\), since \(H_{\Z/d\Z}\) realizes each term. Even for a fixed rational prime \(p\) the cover over the final object obtained by substituting \(p\) for \(f\) has no finite subcover, as the tests \(\Z/p^{N+1}\Z\) show.

\sourcecredit{The presheaf argument, the square of \(H_{\Z[i]}\) and the obstruction at \(\Q\) are due here to Gemini 4 Neon \cite[Sections~3--4]{GeminiRingPoints}. The two criteria for quasi-compactness, the argument over an arbitrary noninitial object and the uniform integer bound are due to GPT-6.3 Astra \cite[Sections~3--4]{Joint2026RingTopoi}.}

\subsection*{Ultralocal rings}

For line~5 Grothendieck puts a question mark after
\(X_{\mathrm{anultloc}}=\widetilde R_{\mathrm{fppf}}\)
on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s39}{scan~39, item~5}. The distinction between a covering sieve and its generators matters for the question. On \(R\) take as generators the finite jointly surjective families of flat morphisms. All arrows in \(R\) are of finite presentation. A family \emph{covers for the topology} if the sieve it generates contains such a family \cite[Lemma~1.1]{GabberKelly2015}. For instance, \(X\amalg Z\to X\) with the identity on the first summand has a section, so it covers even when \(Z\to X\) is a nonflat closed immersion.

A ring \(A\) in a topos must carry the generating families to epimorphic families. Equivalently, impose locality and require \(A(X')\to A(X)\) to be an epimorphism for every single faithfully flat arrow \(X'\to X\). Indeed the Zariski covers imply locality. Conversely, for a local ring the value on a finite sum of affine schemes is the sum of the values. The corresponding decomposition of \(1\) into orthogonal idempotents selects locally exactly one summand. Thus one may apply the single-arrow condition to \(\coprod_i X_i\to X\). Locality is essential here. A product \(k\times k\) of two algebraically closed fields passes the single-arrow tests by lifting each coordinate. On a two-part disjoint cover it can choose different parts in the two coordinates.

\begin{definition}\label{def:vi1-ultralocal}
  A ring \(A\) in \(\Set\) is \emph{ultralocal} if it is local and every faithfully flat \(A\)-algebra of finite presentation has a homomorphism of \(A\)-algebras to \(A\).
\end{definition}

These are the fppf-local rings of Schr\"oer \cite[Definition~4.1]{Schroeer2017}. Each monic polynomial of positive degree has a root, since adjoining one gives a finite free algebra of positive rank. Each localization at a prime is strictly local with algebraically closed residue field \cite[Propositions~4.2--4.3, Theorem~4.6]{Schroeer2017}. Indeed the monic splitting property passes to quotients by lifting coefficients, and to localizations by clearing denominators after rescaling the variable. In a local ring with this property a simple root in the residue field lifts, since reduction of the linear factors accounts for every root. Compare Gabber and Kelly \cite[Lemma~3.3]{GabberKelly2015} for the local schemes on their finite type site.

Can one recognize fppf covers in \(R\) by testing points? Grothendieck considers a map \(X'\to X\) for which every \(A\)-point of \(X\) lifts to \(X'\) whenever \(A\) is an ordinary ultralocal ring. To show that the map is an fppf cover he proposes the following lemma. Start with a Noetherian local ring \(B\) essentially of finite type over \(\Z\). Find a local map from \(B\) to an ultralocal ring expressible as a filtered colimit of faithfully flat \(B\)-algebras of finite type.

The quantifiers are important. On the sheet ``ordinaire'' describes the ultralocal rings used as tests. The Noetherian hypothesis occurs in the proposed lemma, on the \emph{source} of a local homomorphism. The answer for the tests as given is affirmative. Restricting the tests themselves to Noetherian rings would change it.

Indeed a Noetherian fppf-local ring is an algebraically closed field \cite[Proposition~4.4 and Corollary~4.5]{Schroeer2017}. Each element of the maximal ideal is the square of another such element, so Nakayama's lemma makes the ideal zero. Conversely over an algebraically closed field the assertion follows from the Nullstellensatz. In the example of GPT-6 Astra \cite[proof~40]{Astra161Rings}, every field-valued point of
\(\Spec(\F_2[\epsilon]/(\epsilon^2))\) factors through its reduction. This reduction does not cover for the fppf topology. Otherwise the product of the rings of a finite flat covering family refining it would be faithfully flat over the dual numbers and annihilate \(\epsilon\), contrary to injectivity. This example concerns only the restricted test.

\begin{proposition}\label{prop:vi1-ultralocal}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The rings in \(\Set\) that the fppf topology on \(R\) classifies are the ultralocal rings.
    \item A family \((X_i\to X)\) in \(R\) is covering for the fppf topology if and only if it is surjective on the points with values in every ultralocal ring. Equivalently, it admits a refinement by a finite jointly surjective family of flat maps.
    \item For every local ring \(O\) there is a local homomorphism from \(O\) to an ultralocal ring that is a filtered inductive limit of faithfully flat \(O\)-algebras of finite presentation.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~39]{GrothCote161-2}. For \textup{(a)} compare \cite[Theorem~4.9]{Schroeer2017} and \cite[Proposition~21.5, Lemma~21.8, Theorem~21.9 and Corollary~21.10]{BlechschmidtNotes}. Blechschmidt uses schemes locally of finite presentation over the base, or their affine subsite. Over \(\Spec\Z\) this affine subsite is \(R\). In the \hyperref[vi1-absolute-atlas]{example of the identity on the big site} we allow all test schemes over \(\C\) in the chosen universe. Part \textup{(b)} uses detection of covers as in \cite[Lemma~1.1(2)]{GabberKelly2015}. For a strictly local starting ring compare Schr\"oer's construction using finite algebras and limit ordinals \cite[Section~5, especially Theorem~5.5]{Schroeer2017}. The countable tower for arbitrary \(O\) in \textup{(c)} is the argument of Claude Fable 5.2 (max).}

\begin{proof}
  (a) Let \(A\) be ultralocal, \((X_i\to X)\) a generating fppf family in \(R\), and \(x\) a point of \(X\) with values in \(A\). The schemes \(X_i\times_X\Spec A\) are flat and of finite presentation over \(\Spec A\), and one of them has a point over the closed point. Its image in \(\Spec A\) is open \cite[2.4.6]{EGAIV2} and contains the closed point, so it is \(\Spec A\). So this scheme has a section, and \(x\) comes from a point of \(X_i\). Conversely, let \(A\) be classified by the fppf topology. Then \(A\) is local, by line~2 of the table. Let \(B\) be a faithfully flat \(A\)-algebra of finite presentation. There are a ring \(A_0\) of finite type over \(\Z\) with a homomorphism to \(A\) and an \(A_0\)-algebra \(B_0\) of finite presentation with \(B=A\otimes_{A_0}B_0\). After enlarging \(A_0\) the algebra \(B_0\) is flat over \(A_0\) \cite[11.2.6]{EGAIV3}. The image of \(\Spec B_0\) in \(\Spec A_0\) is open, and it contains the image of \(\Spec A\). As \(A\) is local, we may replace \(\Spec A_0\) by an affine open neighborhood of the image of the closed point of \(\Spec A\) that lies in this image, and then \(\Spec B_0\to\Spec A_0\) is an fppf covering. The point \(\Spec A\to\Spec A_0\) comes from a point of \(\Spec B_0\), and this is a homomorphism \(B\to A\) of \(A\)-algebras.

  (b) This is Lemma~\ref{lem:vi1-two-principles}(b), with (a).

  (c) Let \(A_0=O\). If \(A_n\) is defined, let \(A_{n+1}\) be the tensor product over \(A_n\) of a family of representatives of all faithfully flat \(A_n\)-algebras of finite presentation, that is the inductive limit of the tensor products of finite subfamilies. Let \(A_\omega\) be the inductive limit of the \(A_n\). Each finite tensor product is faithfully flat by base change and composition. Passage to the filtered inductive limit preserves faithful flatness, as explained below. Thus \(A_\omega\) is faithfully flat over every \(A_n\).

  Every faithfully flat \(A_\omega\)-algebra \(B\) of finite presentation has a homomorphism of \(A_\omega\)-algebras to \(A_\omega\). Indeed, \(B=A_\omega\otimes_{A_n}B_n\) for some \(n\) and some \(A_n\)-algebra \(B_n\) of finite presentation. As \(A_\omega\) is faithfully flat over \(A_n\), the algebra \(B_n\) is faithfully flat over \(A_n\). So \(B_n\) is one of the factors of \(A_{n+1}\), and the homomorphism \(B_n\to A_{n+1}\to A_\omega\) gives what we want.

  By faithful flatness the maximal ideal of \(O\) generates a proper ideal of \(A_\omega\). Choose a maximal ideal \(\mathfrak q\) containing it, and let \(A'\) be the localization of \(A_\omega\) at \(\mathfrak q\). Then \(O\to A'\) is local, and we show that \(A'\) is ultralocal. Let \(B'\) be a faithfully flat \(A'\)-algebra of finite presentation. There are \(f\notin\mathfrak q\) and an algebra \(B_f\) of finite presentation over \((A_\omega)_f\) with \(B'=A'\otimes_{(A_\omega)_f} B_f\). We may choose \(f\) such that \(B_f\) is flat \cite[11.2.6]{EGAIV3} and, since the image of \(\Spec B_f\) is open and contains \(\mathfrak q\), faithfully flat over \((A_\omega)_f\). As \(\mathfrak q\) is maximal, there are \(a\in A_\omega\) and \(g\in\mathfrak q\) with \(af+g=1\). Then \(C=B_f\times(A_\omega)_g\) is a faithfully flat \(A_\omega\)-algebra of finite presentation, so there is a homomorphism of \(A_\omega\)-algebras \(C\to A_\omega\). Its composite with \(A_\omega\to A'\) maps the idempotent \((1,0)\) to \(0\) or to \(1\), since \(A'\) is local. It cannot map it to \(0\), because then it would factor through \((A_\omega)_g\), and \(g\) is not invertible in \(A'\). So it factors through \(B_f\) and defines a homomorphism of \(A'\)-algebras \(B'\to A'\).

  To check the asserted filtered presentation, consider the factorization property for an \(O\)-algebra \(A\) that every map \(C\to A\) from a finitely presented \(O\)-algebra factors through a faithfully flat \(O\)-algebra of finite presentation. The category of the latter algebras mapping to \(A\) is then filtered. It contains \(O\), and two objects map to their tensor product. For parallel maps \(D_1\rightrightarrows D_2\) take the quotient of \(D_2\) identifying their values on a finite set of generators of \(D_1\). This is still finitely presented, so factor its map to \(A\) as required. The inductive limit is \(A\). Use \(O[t]\) to lift an element and the finitely presented quotient by a difference to witness an equality at some stage. Conversely a filtered inductive limit of these algebras has the property by finite presentation. Such a limit is faithfully flat. Flatness follows by exactness of filtered inductive limits, and each residue fiber is a filtered inductive limit of nonzero rings with unit-preserving maps, hence nonzero.

  The property is itself preserved by filtered inductive limits. If \(A\) has it and \(D\) is faithfully flat of finite presentation over \(A\), descend its presentation to one stage \(B_\lambda\) of \(A\) and enlarge the stage to achieve flatness \cite[11.2.6.1(ii)]{EGAIV3}. All further base changes \(D_\mu\) are then flat of finite presentation over \(B_\mu\), hence over \(O\). Each maps to \(D\), so its spectrum surjects onto \(\Spec O\) because \(\Spec D\) does. This gives the property for \(D\). It follows by induction using the finite tensor products that every \(A_n\), and hence \(A_\omega\), has the property.

  Finally express \(A_\omega\) as a filtered inductive limit of \(B_\lambda\) as above. Write \(\mathfrak q_\lambda\) for the inverse image of \(\mathfrak q\). For \(f\notin\mathfrak q_\lambda\) the algebra \((B_\lambda)_f\) is flat of finite presentation over \(O\). Its spectrum has open image containing the closed point, by the choice of \(\mathfrak q\), so the algebra is faithfully flat. The limit of these localizations is \(A'\). Indeed every numerator and denominator comes from a common stage, two denominators may be replaced by their product, and an equality after localization has a witness outside \(\mathfrak q\) which also comes from a finite stage.
\end{proof}

This proves (b) directly as Grothendieck proposes. For \(x\in X\) put \(O=\mathcal O_{X,x}\) and use (c). The map \(\Spec A'\to X\) lifts to some \(X_i\) by hypothesis. This lift descends to one faithfully flat finitely presented \(O\)-algebra, since \(X_i\to X\) is finitely presented. Descend the algebra and the lift to an affine open neighborhood of \(x\), shrinking to achieve flatness \cite[11.2.6.1(ii)]{EGAIV3}. The image is open and contains \(x\). Finitely many such images cover \(X\), so the corresponding flat maps give a refinement of the family. For the empty scheme use the empty refinement. As soon as \(O\) has a nonzero nilpotent, faithful flatness forces \(A'\) to retain it, and hence to be non-Noetherian.

\subsection*{Finite free algebras and monic polynomials}\label{vi1-monic-cover}

The parenthesis on scan~39 suggests progressively fewer tests. For local rings the quasi-finite flat tests suffice, and so do the finite flat ones. In the last suggestion, which includes the universal cases, we read the reference back to the coefficient space in item~4. The number in the reference is uncertain. Here \(F\) is the universal monic polynomial of positive degree and the cover adjoins a root of \(F\). These covers miss an obstruction already in rank three.

For the first two reductions see Blechschmidt \cite[Proposition~21.5]{BlechschmidtNotes} and \cite[Tags~0DET, 02LI, 05WN]{StacksProject}. Every fppf cover admits a refinement obtained by a Zariski cover, a surjective finite locally free map over each part, a Zariski cover of its source, and again surjective finite locally free maps. In outline, one first cuts down to quasi-finite flat maps \cite[17.16.2]{EGAIV4}. Near a point an \'etale neighborhood then separates a finite part through a chosen point of the fiber. Its image is open by flatness, so one can shrink to make it surjective. Refining the \'etale neighborhoods by Zariski, finite locally free and Zariski steps gives the stated refinement, with the final finite locally free maps obtained by base change. On our affine site one takes finite covers by affine opens in the Zariski steps. Thus the finite flat tests together with locality imply all the lifting axioms, also for rings in a topos.

For a local ring in sets these tests say that every finite free algebra of positive rank has a retraction. Indeed finite locally free modules over a local ring are free. Conversely a multiplication table and a unit in a chosen basis have only finitely many structure constants and relations. They descend to a finitely generated subring, giving a finite free cover in \(R\). In Schr\"oer's criterion \cite[Proposition~4.8]{Schroeer2017} henselianity is explicit. Here it already follows by applying the tests to monic polynomials and lifting simple roots as above.

For domains even the monic tests suffice \cite[Proposition~4.2]{Schroeer2017}. Let \(A\) be a local domain in which all monic polynomials of positive degree have roots. They then split by induction. Its fraction field is algebraically closed by clearing denominators, and \(A\) is integrally closed since a root of a split monic polynomial in the fraction field must be one of the roots in \(A\). A finite free algebra of positive rank has a point over the fraction field by taking a maximal ideal in its generic fiber. The images of all its elements are integral over \(A\), so the point takes values in \(A\). In the \hyperref[vi1-absolute-atlas]{example of the big fppf topos} a valuation ring with algebraically closed fraction field gives such a point. Passing to the field would lose the nonunit used in that argument.

The general converse is the question after Schr\"oer's Proposition~4.2. Blechschmidt \cite[Section~21.2]{BlechschmidtNotes} reads algebraic closedness in Wraith's proposed classification as splitting of monic polynomials. For the scope of Wraith's formulation \cite[p.~743]{Wraith1979Local} we follow the discussion in \cite[Section~1]{LowFppf}. The following example decides the splitting interpretation for the given generic ring. It makes no assertion about stronger meanings of algebraic closedness.

\emph{The counterexample.} For each countable field \(F\) there is a local \(F\)-algebra \(A\) in which every monic polynomial of positive degree splits, together with a commutative \(A\)-algebra free of rank three as an \(A\)-module which admits no \(A\)-algebra map to \(A\). Its residue field \(A/\mathfrak m_A\) is an algebraic closure of \(F\). We give the proof of \cite[Theorem~1.1]{LowFppf}.

\sourcecredit{Zhen Lin Low selected the question and directed the work \cite[p.~6]{LowFppf}. Claude Opus 5.5 with Haiku found the construction and proof. GPT-6.2 Astra and Sol and GPT-6 Luna drafted the paper. Claude and Gemini 4 Carbon and Neon contributed to the revision. The accompanying \href{https://github.com/zhenlin/fppf-local-rings/blob/aadbaa6/FppfLocal/Statement.lean}{Lean statements} give the rank-three example and the failure of fppf-locality in terms of roots. Division by a monic linear factor and induction give splitting. We follow the geometric proof in the preprint, using parafactoriality below. The description of the residue field and the minimality of the rank below are separate arguments.}

\emph{The cubic cover.} Over a ring \(B\) write
\(f=ax^3+bx^2y+cxy^2+dy^3\).
Use the Delone--Faddeev multiplication in the basis \(1,\omega,\theta\), with the signs of Wood \cite[p.~1304, (3)]{WoodQuartic2012} and \cite[(2.1)]{LowFppf},
\[
  \omega\theta=-ad,\qquad
  \omega^2=-ac+b\omega-a\theta,\qquad
  \theta^2=-bd+d\omega-c\theta .
\]
This gives a commutative algebra \(C_B\), free on the stated basis as a module. For associativity the two mixed triples suffice. Substituting for the squares gives
\((\omega^2)\theta=-ad\omega\) and \(\omega(\theta^2)=-ad\theta\).
The three relations also present the algebra, since they reduce every monomial to that basis. In particular we have a single finite free cover over \(\Spec\Z[a,b,c,d]\), an object of \(R\).

Suppose a retraction takes \(\omega,\theta\) to \(\lambda,\mu\). The three relations are exactly the vanishing of the two-row minors of
\[
           M=\begin{pmatrix}
                a&\lambda\\
                \mu&-d\\
                \lambda-b&-(\mu+c)
             \end{pmatrix}.
\]
For example, the last minor is \(-\mu^2-c\mu+d\lambda-bd\). If \(M=vw^{\mathrm t}\) with \(v\) of length three and \(w\) of length two, comparison of the entries gives
\[
      f=(w_1x+w_2y)(v_1x^2-v_3xy-v_2y^2).
\]

\emph{Why no section exists at a finite stage.} Suppose \(B\) is a Noetherian local complete intersection of dimension four, with \(a,b,c,d\) a system of parameters. Write \(U\) for its punctured spectrum. At every point of \(U\) some entry of \(M\) is invertible, since the entries generate an ideal containing the four parameters. Where the entry \(m_{ij}\) is invertible, the \(i\)-th row freely generates the submodule of \(\mathcal O_U^2\) spanned by the rows. Indeed the \(k\)-th row is \(m_{kj}/m_{ij}\) times that row by the minor identities. The rows therefore generate a line bundle.

Grothendieck's parafactoriality theorem gives \(\operatorname{Pic}(U)=0\) \cite[Expos\'e~XI, 3.13(ii)]{SGA2}, \cite[Tag~0F2I]{StacksProject}. Choose a generator \(w^{\mathrm t}\) of the line bundle and write the three rows as \(v_iw^{\mathrm t}\). Since \(B\) has depth four, \(B\to\Gamma(U,\mathcal O_U)\) is an isomorphism. Its kernel and cokernel are the local cohomology groups in degrees zero and one, which vanish by depth \cite[Tags~0BK0, 0AVZ]{StacksProject}. Hence \(M=vw^{\mathrm t}\) over \(B\) itself \cite[Lemma~2.1]{LowFppf}.

Reduce the factorization of \(f\) modulo an arbitrary prime. Over the resulting domain the product is the zero polynomial precisely when one factor is zero. Thus the union of the zero sets of the two coefficient ideals is just the closed point. At least one of the ideals has radical the maximal ideal. But the linear factor has only two coefficients and the quadratic one only three. Krull's height theorem would give \(\dim B\le3\), a contradiction \cite[Lemma~2.2 and Proposition~2.3]{LowFppf}.

\emph{Adjoining the roots.} Begin with \(B_0=F[a,b,c,d]_{(a,b,c,d)}\). At each step adjoin a root of a monic polynomial \(g\) of positive degree over the current local ring \(B\), then localize \(B[T]/(g)\) at a maximal ideal above the maximal ideal of \(B\). There is such a choice because the closed fiber is a nonzero finite-dimensional algebra. The step is flat and local, so the four parameters stay a regular sequence. Modulo them the new ring is a localization of a finite algebra over an Artinian ring. Thus the four parameters still cut out the closed point, and the dimension is four by regularity of the sequence and the height theorem.

Each stage remains a quotient of a regular local ring by a regular sequence. Given such a presentation, adjoin \(T\) to the ambient ring, append a monic lift of \(g\) to the sequence and localize at the inverse image of the chosen maximal ideal. The last element is a non-zero-divisor modulo its predecessors by monicity. The presentation remains regular on completion by faithful flatness \cite[Lemma~3.1]{LowFppf}. This is where the dimension bound in the parafactoriality theorem enters. We apply the theorem at these Noetherian stages only.

Each \(B_j\) is countable. Enumerate its monic polynomials of positive degree as \(g_{j,k}\), starting at \(k=0\). At step \(n\), starting with zero, take the \(n\)-th pair \((j,k)\) in order of increasing \(j+k\), breaking ties by \(j\). Then \(j\le n\), so \(g_{j,k}\) is available over \(B_n\). The limit \(A=\colim B_n\) is local because the transition maps are local. Each monic polynomial over it descends with its leading coefficient \(1\) to some \(B_j\), and hence acquires a root. The residue extensions are finite at each step. Their union is algebraic over \(F\) and algebraically closed by lifting monic polynomials to \(A\).

A retraction of \(C_A\) would give two elements satisfying three equations. They come from a common stage, and all three equalities hold at some further common stage, contrary to the obstruction just proved. Thus a point of the four-dimensional coefficient space with values in \(A\) fails to lift through the cubic cover, even though \(A\) passes every monic test on the sheet.

Finally, rank three is the first possible failure among positive finite free ranks \cite[Remark~3.2]{LowFppf}. Over a local ring one can include the unit in a basis by doing so in the residue algebra and lifting, since the change of basis has unit determinant. Rank one gives back the base ring. In rank two a basis \(1,t\) gives a presentation by one monic quadratic and any root gives a retraction. For the cubic example the residue algebra has basis \(1,\omega,\theta\) with all three quadratic products of \(\omega,\theta\) zero. Any one element generates a subalgebra of dimension at most two. This explains why testing algebras generated by a single root misses this cover.

\section{Rings with a characteristic and the union of two subtopoi}\label{sec:vi1-characteristic}

Number~20 of the list is the ``Anneau \`a car.'', the ring with a characteristic \cite[cote~161-2, scans~48--50]{GrothCote161-2}. A ring \(A\) of a topos \(E\) \emph{locally has a characteristic} if \(e_E\) is covered by subobjects over each of which \(A\) is an algebra over a field \(\F_p\) or over \(\mathbb Q\). He notes that this condition contains an infinite intersection, the subobject of \(e_E\) over which all integers \(n\ge1\) are invertible, and so does not by itself give a classifying topos. In other words, the morphism \(E\to X_{\mathrm{ann}}\) factors locally through one of two subtopoi: the open subtopos \(V=X_{\mathrm{car}>0}\), the union of the open subtopoi that classify the algebras over \(\F_p\), or the subtopos \(W=X_{\mathbb Q}\), which is not open. He then studies this situation in general.

Let \(B\) be a topos, let \(V\) and \(W\) be subtopoi, and let \(Z=\operatorname{Sup}(V,W)\) be the smallest subtopos that contains both. For a topos \(E\) let \(T'(E)\) be the full subcategory of \(\uHom_{\mathrm{top}}(E,B)\) of the morphisms \(f\) that factor locally through \(V\) or \(W\): there are subobjects \(e'\) and \(e''\) of \(e_E\) with \(e'\vee e''=e_E\) such that the restriction of \(f\) to \(E/e'\) factors through \(V\) and its restriction to \(E/e''\) factors through \(W\). One can take for \(e'\) and \(e''\) the largest subobjects with these properties.

\begin{proposition}\label{prop:vi1-union-of-subtopoi}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The following conditions are equivalent: there is a subtopos \(Z_0\) of \(B\) such that a morphism \(f\colon E\to B\) factors through \(Z_0\) if and only if \(f\in T'(E)\); the topos \(Z\) is the union of an open subtopos of \(Z\) that is contained in \(V\) and an open subtopos of \(Z\) that is contained in \(W\). Then \(Z_0=Z\).
    \item Suppose that \(I=V\cap W\) is open in \(V\) and in \(W\), and let \(Z^*\) be the topos that is obtained by gluing \(V\) and \(W\) along \(I\), with its morphism \(j\colon Z^*\to B\). For every topos \(E\) the functor \(g\mapsto j\circ g\) from \(\uHom_{\mathrm{top}}(E,Z^*)\) to \(\uHom_{\mathrm{top}}(E,B)\) is faithful, its essential image is \(T'(E)\), and every isomorphism \(j\circ g_1\cong j\circ g_2\) comes from a unique isomorphism \(g_1\cong g_2\). If \(V\) and \(W\) are intersections of open subtopoi of \(B\), the functor is fully faithful, so that \(Z^*\) classifies \(T'\).
    \item In the situation of \textup{(b)} the morphism \(j\) is an embedding if and only if \(V\) and \(W\) are open in \(Z\). Then \(Z^*=Z\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~48--49]{GrothCote161-2}. He gives the condition of \textup{(a)} as necessary and sufficient for the existence of a classifying topos, and he introduces \(Z^*\) for the proof that it is sufficient.}

\begin{proof}
  (a) Let \(Z\) be the union of open subtopoi \(Z'\subset V\) and \(Z''\subset W\), given by subobjects \(z'\) and \(z''\) of \(e_Z\). If \(f\) factors through \(Z\), then \(f^*(z')\vee f^*(z'')=e_E\), and \(f\in T'(E)\). If \(f\in T'(E)\), then \(f\) factors locally through \(Z\), and so it factors through \(Z\): an arrow that \(f^*\) makes invertible locally is made invertible by \(f^*\). Conversely, let \(Z_0\) be a subtopos with the property. The embeddings of \(V\) and of \(W\) in \(B\) are in \(T'\), so \(Z_0\) contains \(Z\). The embedding of \(Z_0\) is in \(T'(Z_0)\). So \(Z_0\) is the union of two open subtopoi \(Z'\) and \(Z''\) that are contained in \(V\) and in \(W\), and \(Z_0=\operatorname{Sup}(Z',Z'')\subset Z\). This is his argument.

  (b) An object of \(Z^*\) is a triple of an object of \(V\), an object of \(W\) and an isomorphism between their restrictions to \(I\). The topos \(Z^*\) is the union of its open subtopoi \(V\) and \(W\), and their intersection is \(I\). Let \(g\colon E\to Z^*\) be a morphism, and let \(u'\) and \(u''\) be the inverse images of the subobjects of \(e_{Z^*}\) that define \(V\) and \(W\). Then \(g\) induces morphisms \(g'\colon E/u'\to V\) and \(g''\colon E/u''\to W\), and \(g\) is determined by them. We claim that \(u'\) is the largest subobject \(u\) of \(e_E\) such that \(j\circ g\) restricted to \(E/u\) factors through \(V\). It is enough to consider \(u\subset u''\). Then the restriction of \(g''\) to \(E/u\) is a morphism to \(W\) whose composite with \(W\to B\) factors through \(V\). So it factors through \(V\cap W=I\), which is open in \(W\), and this means \(u\subset u'\). In particular \(j\circ g\in T'(E)\), and the subobjects \(u'\), \(u''\) and the morphisms \(g'\), \(g''\) are determined by \(j\circ g\) up to unique isomorphisms, because \(V\to B\) and \(W\to B\) are embeddings. This gives the statement about isomorphisms. Conversely, let \(f\in T'(E)\), with the largest subobjects \(e'\) and \(e''\) and the morphisms \(f'\colon E/e'\to V\) and \(f''\colon E/e''\to W\). For \(u\subset e'\) the restriction of \(f\) to \(E/u\) factors through \(W\) if and only if \(f'\) restricted to \(E/u\) factors through \(I\). So the inverse image of \(I\) by \(f'\) is \(e'\wedge e''\), and the same holds for \(f''\). Over \(e'\wedge e''\) the morphisms \(f'\) and \(f''\) are two factorizations of \(f\) through \(I\), so they are isomorphic. The data define a morphism \(g\colon E\to Z^*\) with \(j\circ g\cong f\).

  Let \(\theta\colon(j\circ g_1)^*\to(j\circ g_2)^*\) be a morphism of functors. If it comes from a morphism \(g_1^*\to g_2^*\), then \(u'_1\subset u'_2\) and \(u''_1\subset u''_2\). Conversely, suppose that these inclusions hold. Over \(u'_1\) both \(j\circ g_1\) and \(j\circ g_2\) factor through \(V\), and as \(V\to B\) is an embedding, \(\theta\) comes there from a unique morphism between \(g'_1\) and the restriction of \(g'_2\). The same holds over \(u''_1\) and \(W\), and the two morphisms agree over \(u'_1\wedge u''_1\), because \(I\to B\) is an embedding. So \(\theta\) comes from exactly one morphism \(g_1^*\to g_2^*\). This proves that the functor is faithful, and that it is full if the two inclusions follow from the existence of \(\theta\). If \(V\) is the intersection of the open subtopoi defined by subobjects \(s_\alpha\) of \(e_B\), then \(u'_1\) is the largest subobject contained in all \((j g_1)^*(s_\alpha)\), and these are contained in the \((j g_2)^*(s_\alpha)\). So \(u'_1\subset u'_2\), and in the same way \(u''_1\subset u''_2\).

  (c) If \(j\) is an embedding, then \(Z^*\) is a subtopos of \(B\) that is the union of its open subtopoi \(V\) and \(W\), so it is \(Z\). Conversely, if \(V\) and \(W\) are open in \(Z\), then \(Z\) is obtained by gluing them along their intersection.
\end{proof}

The marginal note on scan~49 suggests a question about change of base. Suppose for example that the largest open of factorization through \(V\) commutes with inverse image for \emph{every} \(f\colon E\to B\). Take first \(f=\id_B\) and then pull back by the embedding of \(V\). The open so obtained is all of \(V\). Since the original open factors through \(V\), it follows that \(V\) itself is open in \(B\). Conversely, for an open this compatibility is \cite[IV, 9.2.5]{SGA4}. If one tests only \(f\in T'(E)\), compatibility already follows in (b) from the description by inverse images of the two opens of \(Z^*\). It does not imply that \(j\) is an embedding, even when the functor in (b) is fully faithful. GPT-6.2 Astra distinguishes the two gluing questions on scans~48--50. Compare \cite[proofs~54--55]{Astra161Rings}.

The hypothesis for the last statement of (b) cannot be omitted, as Hutzler's example shows \cite{HutzlerDissolution}. Let \(B\) be the topos of sheaves on the space with two points of which one is closed and the other one is open. A morphism \(E\to B\) is a subobject \(u\) of \(e_E\), and a morphism between two of them is an inclusion. Let \(V\) be the closed point and \(W\) the open point. Then \(I\) is empty, \(T'(E)\) is the ordered set of the subobjects of \(e_E\) that have a complement, and \(Z^*\) is the sum of two points, for which the only morphisms between such subobjects are identities. In this case no topos classifies \(T'\) with all its morphisms. Indeed, such a topos would have two points \(p_0\) and \(p_1\), for \(u=\emptyset\) and \(u=e\) in \(\Set\), and a morphism between them in one direction; but the universal subobject \(U\) and its complement \(U'\) have the fibers \(\emptyset\) and \(e\) at \(p_0\) and the fibers \(e\) and \(\emptyset\) at \(p_1\), so that there is no morphism of fiber functors in either direction.

For the rings he finds the following. Let \(R_{\mathrm{car}}\) be the category of the affine schemes that are of finite type over a prime field \(\F_p\) or \(\mathbb Q\). It is the union of the categories \(R_{\F_p}\) and \(R_{\mathbb Q}\) of the schemes of finite type over these fields, which have only the empty scheme in common, and there are no arrows between nonempty objects of two of them. On scan~48 he puts \(X_{\mathrm{car}}=\widetilde R_{\mathrm{top\,car}}\), where ``top car'' is the lower bound of the topologies on \(R\) that define the subtopoi \(X_{\F_p}\) and \(X_{\mathbb Q}\), and on scan~50 he writes \(X_{\mathrm{car}}\simeq\widehat{R_{\mathrm{car}}}\).

\begin{proposition}\label{prop:vi1-rings-with-characteristic}
  Let \(B=X_{\mathrm{ann}}\), \(V=X_{\mathrm{car}>0}\) and \(W=X_{\mathbb Q}\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(V\cap W\) is the point that classifies the zero ring. It is open in \(V\) and in \(W\), and the glued topos \(Z^*\) is \(\widehat{R_{\mathrm{car}}}\). It classifies the rings that locally have a characteristic, with all homomorphisms of rings. It is not coherent.
    \item The morphism \(j\colon\widehat{R_{\mathrm{car}}}\to X_{\mathrm{ann}}\) is not an embedding.
    \item \(Z=\operatorname{Sup}(V,W)\) is the topos of sheaves for the topology ``top car'' of scan~48. A sieve of \(X\) is covering for it if and only if it contains \(X\otimes\Z[1/n]\to X\) for some \(n\ge1\) and \(X\otimes\F_p\to X\) for all prime numbers \(p\). The topology is generated by the families that consist of \(X\otimes\Z[1/p]\to X\) and \(X\otimes\F_p\to X\). So \(Z\) is coherent, and it classifies the rings in which every prime number is zero or invertible.
    \item The morphism \(Z^*\to Z\) induces an equivalence between the categories of points, and it is not an equivalence. No subtopos of \(X_{\mathrm{ann}}\) classifies the rings that locally have a characteristic.
  \end{enumerate}
\end{proposition}

\begin{proof}
  (a) The subtopos \(V\) is open in \(X_{\mathrm{ann}}\): it belongs to the sieve of the objects of \(R\) that are schemes over some \(\F_p\), and this sieve is the union of the categories \(R_{\F_p}\). The subtopos \(W\) is \(\widehat{R_{\mathbb Q}}\), the intersection of the open subtopoi where \(n\) is invertible (Proposition~\ref{prop:vi1-open-subtopoi}(c)). A ring that is an algebra over \(\F_p\) and over \(\mathbb Q\) is zero, so \(V\cap W\) is the point that belongs to the empty scheme in both categories, and it is open in both. A presheaf on \(R_{\mathrm{car}}\) is a pair of presheaves on the two parts with the same value at the empty scheme. So \(\widehat{R_{\mathrm{car}}}\) is the glued topos. By Proposition~\ref{prop:vi1-union-of-subtopoi}(b) it classifies \(T'\), and \(T'(E)\) is the category of the rings of \(E\) that locally have a characteristic. The final object of \(\widehat{R_{\mathrm{car}}}\) is the union of the subobjects defined by the spectra of the prime fields, and no finite number of them is enough. So it is not quasi-compact, and the topos is not coherent.

  (b) The functor \(j^*\) transforms the presheaf defined by an object \(X\) of \(R\) into the presheaf \(Y\mapsto\Hom(Y,X)\) on \(R_{\mathrm{car}}\). So for a presheaf \(G\) on \(R_{\mathrm{car}}\) the set \(j_*(G)(X)\) is the set of the morphisms from this presheaf to \(G\). Let \(G\) be the presheaf defined by \(\Spec\mathbb Q\). It has one section over the schemes over \(\mathbb Q\) and none over the nonempty schemes over a field \(\F_p\). If \(X\) is not empty, it has a point with values in a finite field, because it is of finite type over \(\Z\). So there is no morphism to \(G\). Hence \(j_*(G)\) is the presheaf defined by the empty scheme, and \(j^*j_*(G)\) is not \(G\).

  (c) The supremum of a family of subtopoi belongs to the intersection of their topologies \cite[IV, 9.1.7~e)]{SGA4}. A sieve is covering for the topology of \(X_{\F_p}\) if it contains \(X\otimes\F_p\to X\). It is covering for the topology of \(X_{\mathbb Q}\) if it contains a morphism \(Y\to X\) such that \(Y\otimes\mathbb Q\to X\otimes\mathbb Q\) has a section. As \(Y\) is of finite presentation, the section is defined over \(\Z[1/n]\) for some \(n\), and the sieve contains \(X\otimes\Z[1/n]\to X\). This gives the description of the covering sieves. Such a sieve contains the finite family of \(X\otimes\Z[1/n]\) and of the \(X\otimes\F_p\) with \(p\) dividing \(n\), which is covering, and this family is obtained by composition from the families named in the statement. The topos is coherent by Lemma~\ref{lem:vi1-two-principles}(b). A ring \(A\) transforms these families into epimorphic families if and only if for every \(p\) the final object is covered by the subobject where \(p\) is invertible in \(A\) and the subobject where \(p\cdot1=0\).

  (d) A ring in \(\Set\) in which every prime number is zero or invertible is an algebra over a prime field, or zero. So the two topoi have the same points. Let \(C\) be the product of the fields \(\F_p\) for all \(p\), and let \(A\) be the structure sheaf of \(\Spec C\). The element \(p\) of \(C\) is zero in one factor and invertible in the product of the others, so \(A\) is of the kind \(Z\). A point of \(\Spec C\) that is not one of the points defined by the factors has no neighborhood over which \(A\) is an algebra over a field: every neighborhood contains infinitely many of the points defined by the factors. So \(A\) is not of the kind \(Z^*\). The last statement follows from this and from Proposition~\ref{prop:vi1-union-of-subtopoi}(a).
\end{proof}

\begin{correction}[161-2, scans~48--50]\label{corr:vi1-characteristic}
  \begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
    \item On scan~48 he circles the words ``Topos non coh\'erent'' and writes that the family of the \(X_p\to X\), for \(p\) prime or zero, is covering for ``top car'' and that there are no finite covering families that are cofinal if \(X_{\mathbb Q}\) is not empty. When nonempty, \(X_{\mathbb Q}=X\otimes\mathbb Q\) is not an object of \(R\), since it has no point over a finite field. In \(R\) every covering sieve contains a finite covering family, and the topos \(\widetilde R_{\mathrm{top\,car}}\) is coherent. On the site of scan~50 it is the final \emph{presheaf} that has the cover by prime fields without a finite subcover. There is no final affine scheme in \(R_{\mathrm{car}}\).
    \item He concludes that any classifying topos \(Z\) for \(T'\) must embed in \(B\). This is the statement of Correction~\ref{corr:vi1-fully-faithful-not-embedding}. For the rings, \(T'\) has the classifying topos \(\widehat{R_{\mathrm{car}}}\), whose morphism to \(B=X_{\mathrm{ann}}\) is not an embedding.
    \item On scan~49 the morphism \(Z^*\to B\) is proposed as an embedding, subject to verification. It is one only if \(V\) and \(W\) are open in \(\operatorname{Sup}(V,W)\).
  \end{enumerate}
  So the two topoi called \(X_{\mathrm{car}}\) on scans~48 and~50 are different. His conclusion on scan~49 holds in the following sense. The rings that locally have a characteristic are classified by a topos, which is obtained by gluing \(X_{\mathrm{car}>0}\) and \(X_{\mathbb Q}\) along the point of the zero ring.
\end{correction}

\hypertarget{viacharparts}{\emph{Prescribing a property in each characteristic.}}
In number~21 on scan~50 Grothendieck chooses subtopoi \(Z(p)\subset X_{\F_p}\), where we write \(p=0\) for the case of \(\mathbb Q\) \cite{GrothCote161-2}. He takes the sum of those \(Z(p)\) which exclude the zero ring and of the topos obtained by gluing the others along the point of the zero ring. If there are no others, take just the sum. Discard the empty pieces, which contribute nothing. This construction classifies the rings which are locally of one of the specified kinds, with a qualification on the homomorphisms. \emph{It gives all homomorphisms if and only if either every nonempty piece admits the zero ring or every nonempty piece excludes it.} In the mixed case there is no classifying topos for the full sub-theory.

Here is the argument. Each \(Z(p)\) maps by an embedding into \(X_{\mathrm{ann}}\). The inverse image of the open point \(0=1\) is a subtopos of the topos of sets, hence empty or the whole point. The intersection for distinct indices is empty unless both pieces admit the zero ring, in which case it is this open point. Indeed a ring over two distinct prime fields is zero. In the proposed gluing the pieces form an open cover. It follows at once that it has enough points if and only if each \(Z(p)\) does \cite[IV, Corollary~6.7.3]{SGA4}. Points of the open pieces detect isomorphisms locally, and a conservative family on the whole restricts to one on each open.

For a ring \(A\) in the proposed class over \(E\), let \(u_p(A)\) be the largest subobject of \(e_E\) over which it is of kind \(Z(p)\). These subobjects exist since factorization through an embedding is local. On any open where \(A\) is of kind \(Z(q)\), the restriction of \(u_p(A)\) is the whole open for \(p=q\). For \(p\ne q\) it is the locus \(0=1\) if both admit zero and is empty otherwise. This also proves that the \(u_p(A)\) commute with inverse images. The maps to \(Z(p)\) on these opens glue as in Proposition~\ref{prop:vi1-union-of-subtopoi}(b). On each multiple intersection the comparisons are the unique ones over \(X_{\mathrm{ann}}\), so they satisfy the cocycle condition. Conversely, for any map to the glued topos the same intersection rule shows that the inverse image of the open piece \(Z(p)\) is precisely \(u_p(A)\). Thus the lift is unique up to unique isomorphism over \(X_{\mathrm{ann}}\).

More explicitly, a homomorphism \(A\to A'\) lifts precisely if \(u_p(A)\subset u_p(A')\) for every \(p\). Necessity follows by applying the transformation of inverse images to the opens. For sufficiency lift it on each \(u_p(A)\) by full faithfulness for the embedding of \(Z(p)\). The lifts agree on overlaps and are unique. In terms of Hutzler's presentation of a glued topos \cite[Corollary~3.5.3 and Theorem~3.5.4, pp.~25--27]{HutzlerGluing}, the covering propositions have these opens as their interpretations. Indeed require that they cover, that on the \(p\)-th open the ring be of kind \(Z(p)\), and that their pairwise intersections be as above. These conditions are geometric, since the conditions defining each subtopos can be given by covering sieves. Where the \(p\)-th proposition holds, the others are then determined by the ring, either by \(0=1\) or by falsity. Both are preserved by homomorphisms there. Thus the local universal models are exactly those of \(Z(p)\), as required in the corollary. Forgetting the propositions globally can add homomorphisms.

Indeed, on \(u_p(A)\cap u_q(A')\) with \(p\ne q\), a homomorphism makes \(A'\) zero, since it gives \(A'\) the prime field action of \(A\). If all pieces admit zero this open lies in \(u_p(A')\). If all exclude zero it is empty. In either case the inclusions follow by covering. In the mixed case take \(E=Z(p)\) nonempty and excluding zero. Its universal ring maps to the zero ring, which is allowed by a different piece. The required inclusion would be \(e_E\subset\varnothing\). This rules out any classifier with all homomorphisms. In such a classifier the universal ring would itself have the open \(u_p\). A transformation between the two inverse images would therefore have to give the inclusion \(u_p(A)\subset u_p(A')\). For example one can already take the nonzero \(\F_2\)-algebras and all \(\mathbb Q\)-algebras, with the map \(\F_2\to0\) in sets.

\subsection*{Rings of rank at most \(n\)}

Let \(n\ge1\). Number~22 is the ``anneau quasi connexe de rang \(\le n\)'' (scans~50--51). His definition is that locally \(A\) is a product \(A_1\times\dots\times A_n\) of connected rings, in the sense of line~9 of the table; equivalently there are locally orthogonal idempotents \(e_1,\dots,e_n\) with sum \(1\) such that the rings \(A/(1-e_j)A\) are connected. He constructs the object of these systems of idempotents with the help of largest subobjects \(\Pi_{nj}\) over which certain morphisms are epimorphisms, and doubts that their formation commutes with inverse images. This leaves him uncertain whether a modular topos exists.

\begin{proposition}\label{prop:vi1-rank-n}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The rings in which, of \(n+1\) orthogonal idempotents with sum \(1\), one is zero, are classified by the topos of presheaves on the objects of \(R\) with at most \(n\) connected components. This topos is coherent, and its points are the rings whose spectrum has at most \(n\) connected components.
    \item For \(n\ge2\) the rings that are locally products of \(n\) connected rings form a smaller class. It is not stable under filtered inductive limits, so it is not classified by a topos.
    \item Suppose that \(A\) is locally a product of \(n\) connected rings with \(0\ne1\). Then two such decompositions differ locally by a permutation, and the decompositions form a torsor under the symmetric group \(\mathfrak S_n\), as he says. For \(n\ge2\) this exact rank is unstable under filtered inductive limits if all ring homomorphisms are allowed.
  \end{enumerate}
\end{proposition}

\begin{proof}
  (a) In sets, begin with \(1\) if the ring is nonzero and split a nonzero idempotent into two orthogonal nonzero ones whenever possible. A list of length \(n+1\) is forbidden, so the procedure stops. Every idempotent is now a sum of members of the list, by multiplying it by each member. Thus the factors are connected. Conversely a partition into \(n+1\) nonempty clopens requires at least \(n+1\) components. The zero ring has no components \cite[proof~56]{Astra161Rings}.

  On the site the axiom says that a sum of \(n+1\) schemes is covered by the \(n+1\) sums obtained by omitting one summand. Each object of \(R\) is a finite sum of its connected components. Grouping the components into \(n+1\) nonempty parts and repeating the cover reduces their number to at most \(n\). Apply Lemma~\ref{lem:vi1-two-principles}. A local decomposition as in (b) implies (a) even in a topos. On each connected factor every member of the partition is locally \(0\) or \(1\). After a common refinement choose one index carrying the unit on each factor, with all the others zero there, using any index if all entries vanish. At least one index is left over.

  (b) Take the two-point space with one open and one closed point. Use the ring \(k\) of sections on the whole space and \(k\times k\) on the open point, with diagonal restriction, for a field \(k\). Condition (a) holds for \(n=2\), as one sees on the stalks. A decomposition near the closed point has only \(0\) and \(1\) available for its idempotents. One factor would be the whole sheaf, which is not connected on the open point. This works for every \(n\ge2\).

  For the obstruction involving filtered inductive limits use the one-point compactification \(X=\mathbb N\cup\{\infty\}\) of the discrete natural numbers. Let \(A\) consist of locally constant functions to \(k\times k\) whose value at \(\infty\), when defined, is in the diagonal. Let \(A^m\) impose the same condition at all \(i\ge m\). These subsheaves have union \(A\) as \emph{sheaves}. Indeed near \(\infty\) each section is eventually constant and elsewhere the points are isolated. Each \(A^m\) is constant with fiber \(k\) on a neighborhood of \(\infty\) and has fiber \(k\times k\) at the isolated points \(i<m\). It admits the required local decompositions, using zero factors to reach \(n\).

  A finite list of idempotents of \(A\) near \(\infty\) is constant on a smaller neighborhood, where every entry is \(0\) or \(1\). Again the factor carrying \(1\) cannot be connected, since every such neighborhood contains isolated points with fiber \(k\times k\). Thus the subterminal \(e'_n\) of
  \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/161-2/\#s51}{scan~51}
  has empty stalk at \(\infty\), whereas the ring at the stalk is \(k\) and admits a decomposition. Already along the constant tuple \((1,0,\ldots,0)\), the largest locus \(\Pi_{n1}\) misses \(\infty\) before passage to the stalk and contains the tuple afterwards. A condition given by a subtopos of \(X_{\mathrm{ann}}\) must survive filtered inductive limits in every topos. Indeed the values \(A(Y)\) for \(Y\in R\) use finite limits, which commute with filtered inductive limits, and the covering conditions are preserved since they require epimorphisms from sums.

  (c) The assertion about permutations marked for verification in the margin also has a version allowing zero factors. Given lists \((e_i)\), \((e'_j)\), form \(p_{ij}=e_i e'_j\). Connectedness gives, locally on a common refinement, a choice in each of
  \[
                 p_{ij}=0\ \text{or}\ e_i,\qquad
                 p_{ij}=0\ \text{or}\ e'_j.
  \]
  Mark the pairs where the second alternative was chosen both times. All unmarked entries vanish. A row without a mark has \(e_i=0\) by summation. A row with two marks has \(e_i=0\) by orthogonality. The same holds for columns. Each mark equates its two labels, so after keeping just marks which are unique both in their row and in their column, every unmatched label is zero. Match the remaining rows and columns arbitrarily. This proves local transitivity without deciding which factors vanish. With two zero factors there can be a stabilizer. If each factor satisfies \(0\ne1\), the entries in either list are pairwise distinct and the permutation is unique.

  For the last assertion of (c) repeat the endomorphism
  \[
          (a_1,\ldots,a_n)\longmapsto(a_1,\ldots,a_1)
                   \qquad\text{of } k^n.
  \]
  Its inductive limit is the image \(k\), since the endomorphism is idempotent. This is the obstruction of \cite[proof~58]{Astra161Rings} for \(n\ge2\). For \(n=1\) the exact condition is simply connectedness with \(0\ne1\).
\end{proof}

\emph{Change of base.} For any \(A\) the sheaf \(P(A)\) of the ordered decompositions into \(n\) connected factors with \(0\ne1\) is a pseudo-torsor. This means that the action gives an isomorphism \(P(A)\times\mathfrak S_n\to P(A)\times P(A)\). An inverse image preserves this property, which uses finite limits. Formation of \(P(A)\) asks more. GPT-6.2 Astra notes the change of base question on scan~51. Compare \cite[proof~57]{Astra161Rings}. On the same convergent sequence use locally constant functions to \(k^3\) whose value at \(\infty\) is of the form \((a,b,b)\). For \(n=2\) the stalk ring at \(\infty\) has two orderings of its two connected factors. But no neighborhood of \(\infty\) admits such a decomposition, since at each isolated point the ring has three components. Equivalently, near the limit point the second factor would be the sheaf of (b). Thus \(P(A)\) has empty stalk there.

If \(P(A)\) is a torsor, then its inverse image is again a torsor. The map from it to the pseudo-torsor of the pulled back ring is equivariant, since connectedness and \(0\ne1\) are geometric. It is an isomorphism, as one sees after choosing a local section of the source.

This gives the description at the foot of scan~51. Keep the torsor \(P\), the \(n\) connected nonzero rings \(A_i\) over \(P\), and the compatible action permuting their indices. On \(P\times P\) the unique permutation between the two orderings identifies the two pullbacks of \(\prod_i A_i\). The action law is precisely the cocycle condition on triples. The product descends to a ring, since along the epimorphism \(P\to1\) one can glue its underlying object and all its operations. Over \(P\) its displayed factors give an equivariant map to the sheaf of decompositions, an isomorphism by the preceding argument. Conversely, over the torsor of orderings the idempotents recover the factors \(e_iA\) and the permutation action. The same descent on arrows gives the maps respecting decompositions. These data are geometric. The torsor identities require an isomorphism and an epimorphism. The ring laws and action laws are equations over \(P\), and the other axioms are those of line~9 with \(0\ne1\) in the slice. The endomorphism used in (c) is excluded because it sends a factor idempotent to zero. This explains the role of the morphisms in the question.

\section{Fields and pseudo-fields}\label{sec:vi1-fields}

Can a full subtheory of commutative rings with unit single out
the fields? On scans~40 and~42 of cote~161-3 Grothendieck varies
the allowed projective and inductive limits and asks for existence
and uniqueness \cite{GrothCote161-3}. His first test uses just
finite products. A product of two fields taken in rings is already
an obstruction, as GPT-6.2 Astra (OpenAI, ChatGPT Work, max) points out on scan~40. There is also a
question about the maps of the theory itself. Which maps between
affine spaces over \(\Z\) become bijections on points with values
in every field? The canceled argument on scan~42 invokes Zariski's
main theorem. Here is a direct proof of the conclusion.

First consider an arbitrary ring homomorphism \(u\colon A\to B\).
Suppose that every map from \(A\) to a field extends uniquely along
\(u\). For \(\mathfrak p\in\Spec A\), extend \(A\to\kappa(\mathfrak p)\).
The kernel in \(B\) gives a prime above \(\mathfrak p\). For
\emph{any} prime \(\mathfrak q\) above it, the composite
\[
  B\longrightarrow\kappa(\mathfrak p)\longrightarrow\kappa(\mathfrak q)
\]
is the residue map by uniqueness. Its kernel is independent of
\(\mathfrak q\), and its image generates \(\kappa(\mathfrak q)\)
as a field. Thus the map on spectra is bijective and all residue
extensions are trivial. Conversely, these two conditions give
existence and uniqueness by factoring a field point through its
residue field. As GPT-6.2 Astra observes, it is the map on spectra
that is bijective here.

Now let \(A\) and \(B\) be polynomial rings in finitely many
variables over \(\Z\). Extending the inclusion of \(A\) in its
fraction field \(K\) shows that \(u\) is injective. The resulting
map \(B\to K\) followed by \(K\to\operatorname{Frac} B\) is the
inclusion, again by uniqueness. Thus \(A\subset B\subset K\).
Write \(b\in B\) as \(a/d\) in lowest terms in the factorial ring
\(A\). An irreducible factor \(p\) of \(d\) would allow us to
extend \(A\to\operatorname{Frac}(A/(p))\) to \(B\), where the
identity \(db=a\) would force \(p\mid a\). Thus \(d\) is a unit.
Inverting these maps between affine spaces leaves the entire
theory of rings unchanged.

With finite projective limits the picture changes.
On scan~42 Grothendieck considers the homomorphism
\[
  u_0\colon\Z[t]\longrightarrow\Z[t,t^{-1}]\times\Z\cong\Z[x,y]/(x^2y-x,\ xy^2-y),\qquad t\longmapsto(t,0),
\]
which every field transforms into a bijection. Indeed the ideals
\((x,y)\) and \((xy-1)\) are comaximal. Their intersection is
their product, giving the indicated decomposition by the Chinese
remainder theorem \cite[scan~42]{Astra161Products}. The image of
\(x\) is \((t,0)\), that of \(y\) is \((t^{-1},0)\).

In a ring \(A\), suppose \(a^2b=a\) and \(ab^2=b\).
Then \(ab\) is an idempotent generating \(aA\). Two idempotents
generating the same ideal are equal, since each is their product.
Thus if \(c\) is another solution then \(ab=ac\), whence
\(b=b(ac)=(ab)c=c\). Conversely, from \(a^2z=a\) one obtains
the solution \(b=az^2\). This is Olivier's punctual inverse
\cite[Lemme~2]{Olivier1968}. Hence a ring inverts \(u_0\) precisely
when each principal ideal \(aA\) equals \(a^2A\). These are the
\emph{absolutely flat} rings, or von Neumann regular rings,
including the zero ring. Locally at a prime such an ideal is zero
or the whole ring, so the local rings are fields. The converse
follows by checking the equality of ideals at each prime.
Equivalently the ring is reduced and all its primes are maximal.
Grothendieck calls these rings pseudo-fields. Olivier constructs
for every ring \(B\) a universal absolutely flat ring \(T(B)\)
under \(B\). Its spectrum is \(\Spec B\) with the constructible
topology. Its local rings are the corresponding residue fields
of \(B\) \cite[Propositions~3--5]{Olivier1968}.

Compare Lawvere's Example~2 \cite[pp.~79--80]{Lawvere2004},
as suggested in \cite[scan~42]{Astra161Products}. For division
rings he contrasts the failure of products with a theory admitting
a unary operation \(\theta\) such that \(x\theta(x)x=x\),
\(\theta(xy)=\theta(y)\theta(x)\) and \(\theta(1)=1\).
For the punctual inverse we also require \(b a b=b\). Even in \(\F_2\) the three
displayed identities alone allow the constant operation \(1\).

\begin{correction}[161-3, scan~42]\label{corr:vi1-field-connectedness}
  On this page, which is canceled, he writes that the map \(\Hom(u_0,C)\) is bijective if and only if \(C\) is a field, and begins an argument for connectedness of the spectrum.
  In the example of GPT-6.2 Astra the four elements of \(\F_2\times\F_2\) are their own punctual
  inverses, yet \((1,0)\) is neither zero nor invertible.
  The test also accepts
  \(\F_2\times\F_3\) and rejects \(\Z/4\Z\) at \(2\)
  \cite[scan~42]{Astra161Products}.
  On scan~93 of cote~161-2 Grothendieck gives the characterization
  by pseudo-fields. The direction of one implication sign is
  uncertain, but he explicitly affirms the converse. For a field
  one must also require \(0\ne1\) and no idempotents other than
  \(0,1\). Indeed, for \(a\ne0\) the idempotent \(ab\) must then
  be \(1\).
\end{correction}

\begin{proposition}\label{prop:vi1-pseudo-fields}
  Let \(\Sigma\) be the set of the morphisms \(Y\to X\) of \(R\) that are bijective and induce isomorphisms of all residue fields.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item For a ring \(C\) in \(\Set\) the following are equivalent: \(C\) inverts \(u_0\); \(C\) is absolutely flat; \(\Hom(B',C)\to\Hom(B,C)\) is bijective for every homomorphism of rings \(B\to B'\) such that \(\Spec B'\to\Spec B\) is bijective and induces isomorphisms of all residue fields.
    \item For a ring \(A\) of a topos \(E\) the following are equivalent: every section \(f\) of \(A\) has locally a section \(g\) with \(f^2g=f\); \(A\) inverts \(u_0\); the functor \(X\mapsto A(X)\) inverts \(\Sigma\). These rings are classified by the topos \(\widehat{R_{\mathrm{cons}}}\), where \(R_{\mathrm{cons}}\) is the opposite of the category of the rings \(T(B)\) with \(B\) of finite type over \(\Z\). The category \(R_{\mathrm{cons}}\) has finite projective limits, and \(X\mapsto T(\Gamma(X,\mathcal O_X))\) is a left exact functor \(R\to R_{\mathrm{cons}}\).
    \item A sieve of an object \(X\) of \(R\) is covering for the corresponding topology if and only if it contains an arrow of \(\Sigma\), or, what is the same, an arrow \(Y\to X\) such that every point of \(X\) has a rational point of \(Y\) over it.
    \item The rings \(A\) of \(E\) for which \(e\amalg A^*\to A\) is an isomorphism, where \(A^*\) is the object of the invertible sections and \(e\to A\) is the zero section, are the rings of line~11 of the table. They are classified by the topos of the sheaves on \(R_{\mathrm{cons}}\) for the topology generated by the finite partitions, that is of the functors \(R_{\mathrm{cons}}^\op\to\Set\) that transform finite sums into products.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~42--43, 93--96]{GrothCote161-2}. In \textup{(a)} he says of the implication from the second to the third condition that he considers it established; it follows from \cite[Proposition~5]{Olivier1968}. Barr, Kennison and Raphael note that the von Neumann regular rings are the closure of the fields under projective limits in the category of rings \cite[Examples~2.3.2(1)]{BarrKennisonRaphael2015}.}

\begin{proof}
  (a) The first two conditions are equivalent by what was said above, and \(u_0\) is one of the homomorphisms in the third condition. Let \(C\) be absolutely flat, and let \(B\to B'\) be as in the third condition. By the properties of \(T\) the homomorphism \(T(B)\to T(B')\) induces a continuous bijection between compact Hausdorff spaces, hence a homeomorphism of the spectra, and isomorphisms of the local rings. So it is an isomorphism. As \(\Hom(B,C)=\Hom(T(B),C)\), the claim follows.

  (b) The object \(A(\Spec\Z[x,y]/(x^2y-x,xy^2-y))\) is the object of the pairs \((f,g)\) with \(f^2g=f\) and \(fg^2=g\), and \(A(u_0)\) is its projection to \(A\), which is a monomorphism. If \(f^2g=f\), then \((f,fg^2)\) is such a pair. So the first two conditions are equivalent. If they hold, the ring of the sections of \(A\) over any object \(U\) is absolutely flat, and by (a) it inverts \(\Sigma\), for all \(U\). So \(X\mapsto A(X)\) inverts \(\Sigma\). Then \(T(B)\mapsto A(\Spec B)\) is a well defined functor on \(R_{\mathrm{cons}}\), because the sections of \(A(\Spec B)\) over \(U\) are the homomorphisms from \(B\), or from \(T(B)\), to the ring of the sections of \(A\) over \(U\).

  Here are details on the category used in this argument.
  Adjoin the unary operation of punctual inverse to the language
  of rings, with the two equations defining it. Homomorphisms
  between absolutely flat rings preserve this operation by
  uniqueness. In this language \(T(B)\) has the same presentation
  as \(B\) has in rings. Conversely, in any finite presentation in
  the enlarged language replace a term for the inverse of \(a\)
  by a fresh variable \(b\) and the two equations
  \(a^2b=a,\ ab^2=b\), beginning with the innermost terms.
  The resulting ordinary finite presentation gives a ring \(B\),
  and maps out of it to absolutely flat rings are precisely the
  solutions of the original presentation, with unique choices
  for the extra variables. Thus its reflection \(T(B)\) gives
  the required object. Finite type over \(\Z\) suffices because
  polynomial rings over \(\Z\) in finitely many variables are
  Noetherian.

  Finite coproducts in the enlarged language juxtapose disjoint
  presentations. A coequalizer adds equations identifying the
  images of finitely many generators. This proves closure under
  finite inductive limits even for arrows involving the inverse
  operation. It does not assert finite presentation of the
  underlying ring of \(T(B)\). The left adjoint \(T\) preserves
  finite inductive limits. On passage to opposites this gives
  the left exact functor of the statement.

  For each \(U\), the displayed description of the sections by
  \(\Hom(T(B),A(U))\) is functorial in all these arrows and
  takes the indicated inductive limits to projective limits.
  Yoneda gives the same assertions in \(E\). In the other
  direction a left exact functor gives the ring and its
  inverse operation on the image of the free algebra on one
  generator. Applying the functor to a finite presentation
  recovers the object of solutions of its equations. These
  constructions are mutually inverse up to natural isomorphism,
  also on morphisms, since a ring homomorphism carries each
  solution to the corresponding solution.

  (c) The ring \(T(B)\) is the filtered inductive limit of the rings \(B_F\), for the finite subsets \(F\) of \(B\), where \(B_F\) is obtained from \(B\) by adjoining a punctual inverse of every element of \(F\). The scheme \(\Spec B_F\) is a finite sum of subschemes of \(X=\Spec B\) that form a partition of \(X\), so \(\Spec B_F\to X\) is in \(\Sigma\). Let \(S\) be a covering sieve of \(X\). The ring \(T(B)\) is a point of the topos, so the point \(B\to T(B)\) of \(X\) comes from a point of some \(Y\) with \(Y\to X\) in \(S\). As \(Y\) is of finite presentation, this point comes from a morphism \(\Spec B_F\to Y\) over \(X\), and \(S\) contains \(\Spec B_F\to X\). Conversely the universal ring inverts the arrows of \(\Sigma\), so a sieve that contains one of them is covering. If \(Y\to X\) has rational points over all points of \(X\), there is a finite partition of \(X\) into affine subschemes over which it has sections, and their sum is an arrow of \(\Sigma\) that factors through \(Y\). This is the induction suggested in the canceled paragraph at the foot of scan~42 for the field test. The rational point at the generic point of an irreducible closed subset extends to an open in its reduction by clearing denominators. Apply Noetherian induction to the complement, treating the finitely many irreducible components on disjoint dense opens first. Refining the resulting strata into affine pieces gives the partition.

  (d) If \(e\amalg A^*\to A\) is an isomorphism, then \(0\ne1\), every section is zero or invertible, and \(A\) is local. Conversely, for a ring of line~11 this morphism is an epimorphism, and it is a monomorphism because \(0\) is not invertible. The rest is Proposition~\ref{prop:vi1-fields-in-categories} below, for the category \(E\): a left exact functor on \(R_{\mathrm{cons}}\) commutes with finite sums if and only if it transforms the finite partitions into epimorphic families. By Lemma~\ref{lem:vi1-two-principles}(b) the covering families of the corresponding topology on \(R\) are those of line~11.
\end{proof}

So line~13 of the table is as he says: the topology is generated by the morphisms \(X'\to X\) admitting a section on each fiber, and a family is covering if and only if one of its members is of this kind.

\emph{The smallest class closed under projective limits.}
The assertion on scan~93 also has a direct interpretation inside
the category of rings. Products and equalizers preserve absolute
flatness by uniqueness of the punctual inverse. To see the reverse
inclusion, specialize the argument with products of stalks of
Kennison \cite[Lemma~2.5, p.~42]{Kennison1976Domains} and Barr,
Kennison and Raphael \cite[Theorem~3.5.3 and Remark~3.5.4,
pp.~254--255]{BarrKennisonRaphael2015}. For the present spectra
one can use prime ideals in place of ultrafilters.

Let \(C\) be absolutely flat. It embeds in
\(P=\prod_{\mathfrak p\in\Spec C}\kappa(\mathfrak p)\) since it is
reduced. For each \(\mathfrak q\in\Spec P\), put
\(\mathfrak p=\mathfrak q\cap C\). Compare the maps
\[
 P\rightrightarrows
 \prod_{\mathfrak q\in\Spec P}\kappa(\mathfrak q)
\]
whose \(\mathfrak q\)-components are the residue map and the
projection to the \(\mathfrak p\)-factor followed by
\(\kappa(\mathfrak p)\to\kappa(\mathfrak q)\). They agree on \(C\).
Suppose they agree on \(b\in P\). For fixed \(\mathfrak p\)
choose \(r\in C\) representing \(b_{\mathfrak p}\), possible since
\(\kappa(\mathfrak p)=C/\mathfrak p\). Then \(D(b-r)\) misses
the whole fiber over \(\mathfrak p\). It is compact, and its image
in the Hausdorff space \(\Spec C\) is closed. On the complementary
neighborhood the coordinates of \(b\) agree with \(r\), as one
sees by taking the kernels of the coordinate projections.
The basic opens in \(\Spec C\) are given by idempotents. Refine a
finite subcover by such opens to a finite disjoint partition and
sum the corresponding representatives multiplied by its idempotents.
This gives \(b\) in \(C\), proving the equalizer assertion. The
empty product supplies the zero ring. Thus two successive limit
constructions suffice, first products of fields and then an
equalizer between products.

\emph{Two maps to the affine line.} On scan~94 Grothendieck
insists on forming the sum in the presheaf topos. On scan~95
he factors the map there as
\[
 e\amalg O^*\ \xrightarrow{\,j\,}\ D\ \xrightarrow{\,i\,}\ O .
\]
Here \(O\) denotes the universal ring. We read the instruction
concerning \(D\) as referring to the arrow \(i\), in accordance
with the next line, as GPT-6.2 Astra suggests.
The presheaf \(D\) is represented by the affine scheme of the
pairs \((a,b)\) above, and \(i\) forgets \(b\). Thus \(i\) is
monic. The map \(j\) supplies \(0\) on the first summand and
the ordinary inverse on the second. After inverse image, if
\(ij\) is invertible, \(i\) is also a split epimorphism, so both
maps are invertible. Making \(i\) invertible alone gives
pseudo-fields.

One must still impose both disjointness and covering
\cite[scans~94--96]{Astra161FieldSite}. The intersection of the
two summands over \(O\) is represented by the empty scheme.
The empty covering of that object makes the intersection initial.
This excludes the zero ring as a point, but the point
\(\F_2\times\F_2\) remains. Its section \((1,0)\) lies outside the
image of the sum in sets. In the regular ring of a test object
write \(b\) for the punctual inverse of \(a\). The quotients by
\(a\) and by \(1-ab\) give the two factors for the idempotent
\(ab\). They make \(a\) respectively zero and invertible.
Requiring these pairs to cover imposes the missing epimorphism.
Taking \(a\) idempotent gives every binary partition, hence
by iteration all finite partitions together with the empty one
\cite[Section~1, before Lemma~1.2]{CaramelloJohnstoneFields}.

On scan~93 he asks whether the structure of a field can be defined by projective and inductive limits together, at least in categories with suitable exactness properties, and whether the subobject \(A^*\) of a ring \(A\) can be defined by projective limits. GPT-6.2 Astra distinguishes the two questions. As GPT-6 Astra \cite[scans~93--95]{Astra161FieldSite} observes, he answers the second across the page break, since \(A^*\) is the object of the pairs \((x,y)\) with \(xy=1\). For the first he proposes on scan~94 to call a ring \(A\) of a category with finite projective limits and finite sums a field if \(e\amalg A^*\to A\) is an isomorphism. He proposes a description by left exact functors \(R'\to C\) preserving sums. In the proposed statement \(C\) has finite limits and arbitrary colimits, and every bimorphism in \(C\) is invertible. The parenthesis on scan~95 asks how far one can reduce the colimit hypothesis, first to finite colimits and then to finite sums.

Here \(R'\) is \(R_{\mathrm{cons}}\). Finite sums are enough, and the hypothesis on bimorphisms is not needed, if the sums have the two usual properties.

\begin{proposition}\label{prop:vi1-fields-in-categories}
  Let \(C\) be a category with finite projective limits and with finite sums that are disjoint and universal. The rings \(A\) of \(C\) for which \(e\amalg A^*\to A\) is an isomorphism correspond to the functors \(R_{\mathrm{cons}}\to C\) that are left exact and commute with finite sums, by \(F\mapsto F(T(\Z[t]))\).
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~94--95]{GrothCote161-2}.}

\begin{proof}
  Let \(A\) be such a ring, and write \(A(U)\) for the ring of the morphisms \(U\to A\). A morphism \(a\colon U\to A\) decomposes \(U\) into a sum \(U_0\amalg U_1\) such that \(a\) is zero on \(U_0\) and invertible on \(U_1\), because sums are universal. As \(A(U)=A(U_0)\times A(U_1)\), the element \(a\) has a punctual inverse. So \(A(U)\) is absolutely flat for all \(U\), and as in the proof of Proposition~\ref{prop:vi1-pseudo-fields}(b) the ring \(A\) defines a left exact functor \(F\) on \(R_{\mathrm{cons}}\), for which the morphisms \(U\to F(T(B))\) are the homomorphisms \(B\to A(U)\). We show that \(F\) commutes with finite sums. The sums in \(R_{\mathrm{cons}}\) are the products of rings. A homomorphism from a product \(B_1\times B_2\) to \(A(U)\) maps \((1,0)\) to an idempotent of \(A(U)\). This idempotent is zero on a part \(U_0\) and invertible, hence equal to \(1\), on a part \(U_1\) with \(U=U_0\amalg U_1\), and the homomorphism is a pair of homomorphisms \(B_2\to A(U_0)\) and \(B_1\to A(U_1)\). The decomposition is unique, since sums are disjoint. So the morphisms from \(U\) to \(F(T(B_1\times B_2))\) are the morphisms from \(U\) to \(F(T(B_1))\amalg F(T(B_2))\). The image of the zero ring is the kernel of the sections \(0\) and \(1\) of \(A\), and it is the initial object, because \(0\) and \(1\) lie in different summands of \(A\).

  Conversely let \(F\) be left exact and commute with finite sums, and let \(A=F(T(\Z[t]))\). In \(R_{\mathrm{cons}}\) the object \(T(\Z[t])\) is the sum of \(T(\Z[t,t^{-1}])\) and of \(T(\Z)\), since \(T(u_0)\) is an isomorphism. Their images are \(A^*\) and the final object. So \(A=A^*\amalg e\).
\end{proof}

GPT-6 Astra \cite[entry 099]{Astra161FieldSite} points out that balancedness alone gives no proof of the required exactness. Here is a counterexample to the proposed description with finite sums. The opposite of the category of sets has all small limits and colimits and every bimorphism is invertible. In this category the final object is the empty set, the sum is the product of sets, and the only ring is the zero ring, for which \(e\amalg A^*\to A\) is an isomorphism. But there is no functor \(F\) as in the proposition: it would transform the empty scheme into a set with one element, and the empty scheme is the fiber product of two copies of \(T(\Z)\) over \(T(\Z[t])\), which \(F\) would transform into the empty set.

On scan~96 Grothendieck identifies the classifier with the
sheaves for the Zariski topology on \(R_{\mathrm{cons}}\) and
the universal field with the structure sheaf. The transcription
has \(R\) without the prime in the parenthesis on functors. It
is \(R'\) that is needed there. Every basic open of an absolutely
flat ring is given by an idempotent, so a Zariski cover admits a
finite partition refining it. Conversely the partitions are
Zariski covers. The decomposition into a product of the
corresponding rings proves the sheaf condition for the
structure presheaf. This gives
Proposition~\ref{prop:vi1-pseudo-fields}(d).

The passage to sheaves matters even if one changes the site.
Beke \cite[Corollary~2.2 and Remark~2.3]{BekePresheaf2004}
shows that a coherent axiomatization of fields cannot have a
presheaf topos as classifier. Indeed the finitely presentable
objects in the category of fields include the prime fields.
A map out of \(\Q\) or \(\F_p\) exists precisely in the
corresponding characteristic and is unique there. Filtered
diagrams of fields have constant characteristic, so these
objects are finitely presentable and belong to infinitely many
distinct components. In the resulting presheaf category the
terminal object would be covered by the subterminals of those
components with no finite subcover, contrary to coherence.
Finite presentation here is in fields. The conclusion does
not extend to arbitrary infinitary presentations in an enriched
language.

\emph{Regular elements.} The second question on scan~96 concerns
the subobject \(O'\) of elements acting injectively by
multiplication. In the universal ring on \(\widehat R\) an element
of \(B\) must act injectively after every change of test object.
A nonunit \(a\) becomes zero in the nonzero ring \(B/(a)\), still
of finite type. Thus \(O'=O^*\), since units remain units.
At the point given by \(\Z\) the inverse image of this subobject
is \(\{1,-1\}\), whereas \(2\) acts injectively on \(\Z\).
For the question on scan~96 we follow the reading of GPT-6.2 Astra and for the quotient argument GPT-6 Astra \cite[entry 100]{Astra161FieldSite}.
In particular formation of \(O'\) does not commute with inverse
image. This rules out a construction from finite projective
limits and arbitrary inductive limits, all of which inverse
image preserves.

\section{Typical properties of modules and algebras}\label{sec:vi1-typical}

On scans~52 and~53 Grothendieck asks which properties of modules and of algebras are ``typiques'' \cite[cote~161-2, scans~52--53]{GrothCote161-2}. The pairs \((A,M)\) of a ring and an \(A\)-module are a kind of structure that is defined by finite projective limits. Its classifying topos is \(X_{\mathrm{mod}}\), the topos of presheaves on the opposite of the category of the pairs \((B,N)\), where \(B\) is a ring of finite presentation and \(N\) a \(B\)-module of finite presentation (Proposition~\ref{prop:vi1-classifying-topos}(a) and Proposition~\ref{prop:vi1-models-generators}). In the same way the homomorphisms of rings \(A\to B\), which we call algebras, have a classifying topos of presheaves. A property of such structures is \emph{typical} if the structures with this property are classified by a subtopos, that is, if the property is defined by axioms which say that arrows constructed from the structure by finite projective limits and by inductive limits are isomorphisms. If a property is defined only for the structures in \(\Set\), we call it typical if these structures are the points of a subtopos.

\begin{lemma}\label{lem:vi1-typical-necessary}
  Let \(B\) be a topos and \(B'\) a subtopos.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item For every topos \(E\) the full subcategory \(T_{B'}(E)\) of \(T_B(E)\) is stable under filtered inductive limits. In particular the points of \(B'\) are stable under filtered inductive limits in the category of the points of \(B\).
    \item Let \(E\) be a topos with enough points. A structure of the kind \(B\) in \(E\) is of the kind \(B'\) if and only if its fibers at all points of \(E\) are.
    \item If \(B\) is the topos of presheaves on a category with finite projective limits and countably many arrows, and \(B'\) is defined by countably many axioms that invert arrows between presheaves with countably many sections, then \(B'\) has enough points.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let \(\Sigma\) be a set of arrows of \(B\) with \(B'=B_\Sigma\) (Proposition~\ref{prop:vi1-classifying-topos}(c)). A filtered inductive limit of functors that invert \(\Sigma\) inverts \(\Sigma\), and an arrow of \(E\) is an isomorphism if its fibers at the points of a conservative family are. This gives (a) and (b). For (c), let \(u\colon F\to G\) be one of the arrows. A functor \(g^*\) transforms \(u\) into an epimorphism if and only if, for every section of \(G\) over an object \(c\), it transforms the sieve of the arrows \(d\to c\) over which this section comes from \(F\) into an epimorphic family. It transforms \(u\) into a monomorphism if and only if it transforms the diagonal \(F\to F\times_GF\) into an epimorphism. So \(B'\) is defined by a topology that is generated by countably many countable families, and one applies the theorem of Makkai and Reyes quoted in Remark~\ref{rem:vi1-noncoherent-points}.
\end{proof}

\begin{proposition}\label{prop:vi1-typical-properties}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Flat modules are typical. The following properties of a module are not typical, because they are not stable under filtered inductive limits: faithfully flat; free, locally free, or projective; free or locally free of rank \(n\ge1\); invertible; of finite type, of finite presentation, generated by one element; injective.
    \item The following properties of an algebra are typical: flat; integral; radicial; \(\Spec B\to\Spec A\) is a monomorphism; formally unramified; formally \'etale; \(\Spec B\to\Spec A\) is surjective. So the faithfully flat algebras and the algebras for which \(\Spec B\to\Spec A\) is a universal homeomorphism are typical.
    \item The following properties of an algebra are not typical, because they are not stable under filtered inductive limits: of finite type, of finite presentation, smooth, \'etale, unramified; formally smooth.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scans~52--53]{GrothCote161-2}. He gives the criterion for flat modules, counts the radicial, monomorphic, flat, integral and formally unramified algebras as typical, excludes the conditions of being of finite type, of finite presentation, smooth, \'etale or unramified, and puts question marks at the faithfully flat modules, at the surjective algebras and at the list of properties of modules.}

\begin{proof}
  (a) Let \(M\) be a module over a ring \(A\) of a topos \(E\). For \(n\ge1\) let \(t_1,\dots,t_n\) be the projections \(A^n\to A\), which are sections of \(A\) over the object \(A^n\), let \(I_n\) be the ideal that they generate, and let \(K_n\) be the kernel of \(I_n\otimes_AM\to M\), an object over \(A^n\). The formation of \(K_n\) commutes with inverse images. The axioms are \(K_n=0\) for all \(n\). They say that \((\sum f_iA)\otimes_AM\to M\) is injective for all sections \(f_1,\dots,f_n\) of \(A\) over an object \(U\), because this kernel is the inverse image of \(K_n\) by \((f_i)\colon U\to A^n\). This is his criterion, and his remark that it is enough to consider the universal sections. If \(N\mapsto M\otimes_AN\) is exact on the modules over every object of \(E\), the axioms hold. The converse is the usual criterion of flatness if \(E\) has enough points. It holds in general, because the topos that classifies the modules \(M\) with \(K_n=0\) for all \(n\), together with a second module and a submodule of it, has enough points by Lemma~\ref{lem:vi1-typical-necessary}(c).

  To pass from exactness on \(E\) itself to this assertion over \(U\), let
  \(j\colon E/U\to E\) be the localization. Extension by zero on modules
  is exact, detects zero objects and satisfies
  \[
     j_!(P\otimes_{A|_U}M|_U)\simeq j_!P\otimes_A M .
  \]
  Indeed, on \(V\) take the direct sum of \(P(V,u)\) over the maps
  \(u\colon V\to U\), then form the associated sheaf. A section in one summand
  can vanish there only if it vanishes locally. Injections are preserved,
  and surjections lift locally since each sum has finite support. For the
  formula distribute the tensor product over the sum before sheafification.
  Thus exactness over \(U\) follows on applying \(j_!\). This works for
  arbitrary \(U\) \cite[Tags~03DI, 03DJ, 0E8G, 0E8I and~0E8J]{StacksProject}.

  Here is also a direct proof of the converse. It makes the universal
  sections of scan~52 into the finite equations of
  \cite[19 November, scan~52, no.~59]{Astra161Rings}.
  We follow \cite[Tags~00HA and~08FC]{StacksProject}.
  Given \(\sum_i f_i m_i=0\), the axioms give
  \(\sum_i f_i\otimes m_i=0\) in the tensor product with the ideal
  generated by the \(f_i\). Presenting the ideal by those generators and
  using right exactness, we find locally a finite family satisfying
  \[
      m_i=\sum_j b_{ij}n_j,\qquad \sum_i f_i b_{ij}=0\quad\text{for every }j .
  \]
  In other words the map to \(M\) given by the \(m_i\) factors through
  a finite free module by a map killing the given relation. We can kill
  finitely many relations at once. After killing the first, apply the
  same argument to the image of the next. The earlier ones stay zero.

  Let \(P\subset Q\) be modules. A section of \(P\otimes_A M\) which dies
  in \(Q\otimes_A M\) can be written locally as a finite sum of simple
  tensors. Shrinking the base by a covering once more, it already dies
  in the tensor product of sections over some \(V\). Present \(M(V)\)
  by generators and relations over \(A(V)\). Vanishing in the tensor
  product with \(Q(V)\) involves only finitely many of the generators
  and relations, since an element of the image of the relation module
  is a finite sum. Use these and the original generators occurring in
  the expression. The resulting finite presentation maps locally to
  \(M\) through a finite free module by the preceding argument. Our
  section dies after tensoring \(Q\) with this free module, hence also
  after tensoring \(P\) with it. Its image in \(P\otimes_A M\) is
  therefore zero. This argument needs no points of \(E\).

  For the other properties we give inductive systems of pairs \((A,M)\) with the property whose limit does not have it. Let \(k\) be a field. The system \((k,k)\to(k,k)\to\cdots\), with the identity of the ring and the zero map of the module, has the limit \((k,0)\); this excludes the faithfully flat modules, the free and locally free modules of rank \(n\ge1\), with \(k^n\) in the place of \(k\), and the invertible ones. The system \((\Z,\Z)\to(\Z,\Z)\to\cdots\), with the multiplication by \(2\) on the module, has the limit \((\Z,\Z[1/2])\), and \(\Z[1/2]\) is neither of finite type nor projective. Denominators are unbounded, and every map to \(\Z\) vanishes by divisibility by all powers of \(2\). Thus it cannot embed in a free module. It also loses faithful flatness, as tensoring with \(\Z/2\Z\) shows \cite[19 November, scan~52, no.~60]{Astra161Rings}. Finally let \(A\) be the ring of the locally constant functions with values in \(k\) on the Cantor set. It is the union of subrings isomorphic to \(k^{2^n}\), over which every module is injective. But \(A\) is not an injective module over itself: write the space as the product of countably many two-point sets, take \(p=(0,0,\ldots)\), and let \(U_n\) consist of the sequences beginning with \(n\) zeros followed by a one. These disjoint open and closed sets cover the complement of \(p\). The homomorphism from the ideal of the functions that vanish near \(p\) to \(A\) that is the identity on the functions with support in \(U_n\) for even \(n\), and zero for odd \(n\), does not extend to \(A\). Indeed each such function is supported in a finite union of these sets by compactness, so the prescription defines a homomorphism. An extension would multiply by a function alternately one and zero on successive \(U_n\), impossible on any neighborhood of \(p\).

  GPT-6.2 Astra notes the question mark after injectivity on scan~53. If injective means an injective
  object of the category of modules of \(E\), even inverse image from
  sets to sheaves on a circle can destroy the property
  \cite[19 November, scan~53, no.~61]{Astra161Rings}. The field \(k\)
  is injective over itself. The constant sheaf with this fiber embeds
  as the first coordinate in the local system obtained by identifying
  the ends of the interval by
  \((x,y)\mapsto(x+y,y)\). On the interval a retraction would be a
  constant row \((1,c)\), since the interval is connected. At the ends
  it would have to agree with \((1,1+c)\). There are local splittings
  on arcs. The obstruction is to a single retraction on the circle.

  (b) Let \(A\to B\) be an algebra in a topos, and let \(I\) be the kernel of \(B\otimes_AB\to B\). Flatness is treated in (a). For the distinction between the finite presentation conditions and their formal counterparts compare \cite[19 November, scan~52, no.~62]{Astra161Rings}. The other properties are defined by the following axioms, which express the usual properties for algebras in \(\Set\).
  \begin{itemize}
    \item Integral: every section of \(B\) is locally a root of a monic polynomial with coefficients in \(A\).
    \item Radicial: every section of \(I\) is locally nilpotent. For rings in \(\Set\) this says that the diagonal of \(\Spec B\) over \(\Spec A\) is surjective \cite[1.8.7.1]{EGAIV1}.
    \item Monomorphism: \(I=0\).
    \item Formally unramified: \(I=I^2\), that is \(\Omega_{B/A}=0\) \cite[0, 20.7.4]{EGAIV1}.
    \item Formally \'etale: let \(P\) be the algebra of polynomials over \(A\) with the sections of \(B\) as variables, that is the symmetric algebra of the free \(A\)-module on the object \(B\), and \(J\) the kernel of \(P\to B\). The axiom is that \(J/J^2\to\Omega_{P/A}\otimes_PB\) is an isomorphism. For rings in \(\Set\) the algebra \(P\) is formally smooth over \(A\), so \(B\) is formally smooth over \(A\) if and only if this homomorphism has a left inverse \cite[0, 22.6.1]{EGAIV1}; and its cokernel is \(\Omega_{B/A}\).
    \item Surjective: for all sections \(a_1,\dots,a_r\) and \(f\) of \(A\) and all \(n\), if \(f^n\) is in the ideal of \(B\) generated by the \(a_i\), then locally some power of \(f\) is in the ideal of \(A\) generated by the \(a_i\).
  \end{itemize}
  Let us prove the last point for rings in \(\Set\). If \(\Spec B\to\Spec A\) is surjective and \(f^n\in(a_1,\dots,a_r)B\), then \(f\) lies in every prime ideal of \(A\) that contains the \(a_i\), since this is the inverse image of a prime ideal of \(B\). So \(f\) is nilpotent modulo \((a_1,\dots,a_r)A\). Conversely, let \(\mathfrak p\) be a prime ideal of \(A\) that is not the inverse image of a prime ideal of \(B\). Then \(\mathfrak pB_{\mathfrak p}=B_{\mathfrak p}\), so there are \(a_1,\dots,a_r\in\mathfrak p\) and \(s\in A\setminus\mathfrak p\) such that \(s\) is in the ideal of \(B\) generated by the \(a_i\). By the axiom a power of \(s\) lies in \(\mathfrak p\), which is absurd. The last statement of (b) follows, because a morphism of affine schemes is a universal homeomorphism if and only if it is integral, radicial and surjective \cite[18.12.11]{EGAIV4}.

  For a flat algebra the surjectivity test is precisely what makes
  extension of scalars faithful. In sets see
  \cite[Tags~00HP and~00HQ]{StacksProject}. For the same conclusion
  over \(E\), take \(f=1\) in the test. If a family generates the unit
  ideal in \(B\), it does so locally in \(A\). Indeed the expression
  for \(1\) uses only finitely many members locally.
  Now suppose \(B\otimes_A P=0\). For any section \(x\) of \(P\) over
  \(U\) with annihilator \(L\subset A|_U\), flatness over \(U\)
  carries \(A|_U/L\subset P|_U\) to a monomorphism. Thus
  \(B|_U/LB|_U=0\), whence \(1\in L\) and \(x=0\). This detects zero
  objects and hence zero maps by exactness. Conversely faithfulness
  passes to the slices by \(j_!\). If \(f^n\in IB\) there, the class
  of \(f^n\) gives a map \(A\to A/I\) killed by tensoring with \(B\).
  So already \(f^n\in I\).

  (c) The polynomial rings \(k[x_1,\dots,x_n]\) are smooth over \(k\), and their union is not of finite type. The algebras \(k^{2^n}\) of (a) are \'etale over \(k\), and their union is not of finite type. For the formally smooth algebras suppose that \(2\) is invertible in \(k\), and let \(B\) be the union of the polynomial rings \(k[x_n]\) with \(x_{n+1}^2=x_n\). The module \(\Omega_{B/k}\) is the inductive limit of the free modules \(B\,dx_n\) with \(dx_n=2x_{n+1}\,dx_{n+1}\), and \(dx_n\mapsto2^{-n}x_n\) is an isomorphism from it to the ideal \(\mathfrak m\) of \(B\) generated by all \(x_n\). Every homomorphism \(\varphi\colon\mathfrak m\to B\) is the multiplication by an element \(c\) of the field of fractions with \(cx_n\in B\) for all \(n\). Write \(c=b/x_0\) with \(b\in k[x_N]\). For \(n>N\) the element \(bx_n/x_0\) lies in \(B\) and in the field of fractions of \(k[x_n]\), hence in \(k[x_n]\), because \(B\) is integral over this ring. So \(b\) is divisible by \(x_n^{2^n-1}\) in \(k[x_n]\) for all \(n>N\). As \(b\) is a polynomial in \(x_N=x_n^{2^{n-N}}\), it is divisible by \(x_N^{2^N}=x_0\), and \(c\in B\). So the homomorphisms \(\mathfrak m\to B\) are the multiplications by elements of \(B\). If \(\mathfrak m\) were projective, split it off a free module and take the finitely many coordinates supporting the image of \(x_0\). By the description of its dual there would be finitely many \(c_i\in B\) and \(m_i\in\mathfrak m\) with \(x_0=\sum c_ix_0m_i\), and one would have \(1\in\mathfrak m\). But for a formally smooth algebra the module of differentials is projective \cite[0, 20.4.9]{EGAIV1}, \cite[Tag~031J]{StacksProject}.
\end{proof}

The faithfully flat algebras are typical and the faithfully flat modules are not; the difference is that a homomorphism of algebras respects the unit. In the margin of scan~52 he considers an algebra that is already of finite presentation and that one wants to make flat, or smooth. He asks whether a subtopos imposes this condition. It does. Consider the algebras \(B=A[T_1,\dots,T_n]/(F_1,\dots,F_m)\) with polynomials \(F_j\) of degree at most \(d\). A ring \(A\) with such polynomials is a ring with a finite number of given elements, and \(B\) is constructed from them by inductive limits. By (a) and (b), \(B\) is flat over \(A\), unramified, or \'etale exactly over a subtopos of the topos that classifies these data; \'etale means here flat and unramified \cite[17.6.2]{EGAIV4}. For smooth algebras one uses the Jacobian criterion in the form quoted above: \(B\) is smooth over \(A\) if and only if the homomorphism \(J/J^2\to B^n\) given by the partial derivatives has a left inverse, where \(J=(F_1,\dots,F_m)\). As \(J/J^2\) is generated by the classes of the \(F_j\), a left inverse is given by a matrix with coefficients in \(B\) that satisfies \(m\) equations in \(J/J^2\), and the axiom is that such a matrix exists locally.

\hypertarget{viach7invertible}{\emph{The inverse of a module.}}
On scan~53 the test for an invertible module is that evaluation
\(M\otimes_A\uHom_A(M,A)\to A\) be an isomorphism
\cite[cote~161-2, scan~53]{GrothCote161-2}. Grothendieck raises the
difficulty of change of base in the margin. For instance, take the
one-point compactification of the discrete positive integers, the
constant ring \(A\) with fiber a field \(k\), and \(M=\bigoplus_{n\ge1}A\).
A section of \(\uHom_A(M,A)=\prod_{n\ge1}A\) has for its \(n\)-th
component a locally constant function. Take the characteristic function
of \(\{n\}\) in that component. At infinity every component has zero
germ, but the tuple has nonzero germ. Thus taking the stalk of the
internal Hom need not give the Hom of the stalks.

There is more in the cancelled calculation at the foot of the page.
We follow the distinction made in
\cite[19 November, scans~51--53, item~8]{Astra161Rings}.
Suppose \(\psi\colon M\otimes_A N\simeq A\). Tensoring with \(M\) and
with \(N\) gives mutually inverse equivalences on every slice.
In particular both modules are faithfully flat. The right adjoint of
tensoring with \(M\) is then tensoring with \(N\), so
\(N\simeq\uHom_A(M,A)\) and evaluation is an isomorphism. Conversely
evaluation itself supplies an inverse when it is an isomorphism.

Write \(\psi^{-1}(1)=\sum_{i=1}^r x_i\otimes y_i\) locally. The map
\[
             x\longmapsto\sum_i \psi(x\otimes y_i)x_i
\]
is an automorphism. It is the composite of tensoring with
\(\psi^{-1}\), permuting the factors and applying \(\psi\) to two of
them. It factors through \(A^r\). Thus \(M\) is locally a direct summand
of a finite free module, as is \(N\). For such a summand the dual
commutes with inverse images, by applying the transpose idempotent on
the finite free dual. If \(A\) is a local ring internally, at least one
\(\psi(x_i\otimes y_i)\) is locally a unit. Then \(x_i\otimes y_i\)
generates \(M\otimes N\), and \(A\to M\), \(1\mapsto x_i\), is
surjective since this holds after tensoring with \(N\). It is split
injective by pairing with \(y_i\) and dividing by the unit.
See \cite[Tags~0B8N and~0B8Q]{StacksProject}.

The last line of the cancelled calculation would give a single
generator. Even in sets one has to allow localization on \(\Spec A\).
Take \(A=\Z[s]\), \(s=\sqrt{-5}\), and \(I=(2,1+s)\).
Then \(I^2=(2)\), since all three products are even and
\(2=2(1+s)-(1+s)^2-4\). Put \(J=\tfrac12 I\). Multiplication
\(I\otimes_A J\to A\) is an isomorphism. Indeed write
\(1=\sum_i u_i v_i\), \(u_i\in I\), \(v_i\in J\). Its inverse sends
\(1\) to \(\sum_i u_i\otimes v_i\), since for \(x\in I,\ y\in J\)
one has \(\sum_i u_i\otimes v_i x y=x\otimes y\) by \(v_i x\in A\).
But \(A/I\) has two elements, whereas the index of the principal
ideal generated by a nonzero \(a+bs\) is \(a^2+5b^2\), the determinant
of multiplication in the basis \(1,s\). It cannot be two. Thus local
freeness on the spectrum and local freeness in the given topos are
distinct here. The first inductive system in (a) concerns arbitrary
module maps. A map required to preserve a specified duality could not
be the zero map in that system.

\emph{Subrings of fields.} The second subject of the page is the embedding of a ring in a field. He says that such a ring has to be integral, that this is not sufficient, even for henselian local rings, and that a further necessary condition is that the zero section is a direct summand of \(A\). He suggests that this may suffice. A field is here a ring of line~11 of the table of Section~\ref{sec:ring-classifiers}.

\begin{proposition}\label{prop:vi1-subrings-of-fields}
  Let \(A\) be a ring of a topos \(E\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(A\) is a subring of a field of \(E\) if and only if \(A\) is integral and the zero section \(e\to A\) has a complement in \(A\). The complement \(A'\) is then stable under multiplication, its sections are not zero divisors, and \(A[A'^{-1}]\) is a field that contains \(A\).
    \item The universal integral ring is not a subring of a field: its sections that are nowhere zero are invertible, as he says, and the zero section has no complement.
    \item The rings that are subrings of fields are not typical.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-2, scan~53]{GrothCote161-2}. For the use of decidable equality in~(a) see also \cite[19 November, scan~53, no.~63]{Astra161Rings}.}

\begin{proof}
  (a) Let \(A\) be a subring of a field \(K\). Then \(K=e\amalg K^*\), so \(A\) is the sum of the zero section and of \(A'=A\cap K^*\). If \(fg=0\) for sections \(f\), \(g\) of \(A\), then locally \(f=0\) or \(f\) is invertible in \(K\) and \(g=0\); and \(0\ne1\) in \(A\). So \(A\) is integral. Conversely, let \(A\) be integral with \(A=e\amalg A'\). For sections \(f\) and \(g\) of \(A'\) the product \(fg\) is locally zero or in \(A'\); where it is zero, \(f\) or \(g\) is locally zero, which happens only over the empty object. So \(A'\) is stable under multiplication, and it contains \(1\) because \(0\ne1\). In the same way one sees that \(fg=0\) with \(f\) in \(A'\) implies \(g=0\). So \(A\to K=A[A'^{-1}]\) is a monomorphism. A section of \(K\) is locally of the form \(a/s\) with \(s\) in \(A'\), and locally \(a=0\) or \(a\) is in \(A'\), so that \(a/s\) is zero or invertible; and \(0\ne1\) in \(K\).

  (b) By Proposition~\ref{prop:vi1-ring-classifiers} the universal integral ring is the presheaf \(X\mapsto\Gamma(X,\mathcal O_X)\) on the category of the integral affine schemes of finite type over \(\Z\). Let \(f\) be a section over \(X=\Spec B\) whose restriction to every \(Y\to X\) is different from zero. Then \(f\) lies in no prime ideal of \(B\), so it is invertible. Let \(t\) be the coordinate on the affine line. If the zero section had a complement, the object defined by the affine line would be the sum of the subobject where \(t=0\) and of the subobject where \(t\) is in the complement. A representable presheaf is not a sum of two nonempty presheaves, and \(t\ne0\). So \(t\) would be nowhere zero, but it vanishes at the origin.

  (c) Let \(E\) be the topos of the maps of sets \(S_0\to S_1\), which is the topos of sheaves on the space with a closed point and an open point. A ring of \(E\) is a homomorphism of rings \(A_0\to A_1\), and its fibers at the two points are \(A_0\) and \(A_1\). If it is a field of \(E\), then \(A_0\) and \(A_1\) are fields, and \(A_0\to A_1\) is injective. So the ring \(\Z[x]\to\Z\), \(x\mapsto0\), is not a subring of a field of \(E\). Its fibers are subrings of fields. By Lemma~\ref{lem:vi1-typical-necessary}(b) the property is not typical.
\end{proof}

\section{Structures on given objects of a given topos}\label{sec:vi1-structures-on-given-objects}

Scans~109 and~110 return to a structure defined by finite projective limits and to the sections of its inverse images \cite[cote~161-2, scans~109--110]{GrothCote161-2}. Let \(C\) be a small category with finite projective limits, \(T\) the kind of structure that it defines, \(B=\widehat C\) the classifying topos, and \(f\colon E\to B\) the morphism that belongs to a structure in a topos \(E\), that is to a left exact functor \(f_0\colon C\to E\). For an object \(U\) of \(E\) the functor \(Y\mapsto\Hom_E(U,f_0(Y))\) on \(C\) is left exact. It is a structure of the kind \(T\) in \(\Set\), the structure of the sections over \(U\), which he writes \(O_E(U)\). In the same way an object \(X\) of \(B\) defines the structure \(O_B(X)\colon Y\mapsto\Hom_B(X,Y)\). The functor \(f^*\) gives a morphism \(O_B(X)\to O_E(f^*(X))\), and so a map
\[
  \Hom_E(U,f^*(X))\longrightarrow\Hom_{T(\Set)}\bigl(O_B(X),O_E(U)\bigr).
\]
He first calls it a bijection and then replaces the word by ``application''. For \(X\) in \(C\) it is bijective, as he shows on scan~110: \(O_B(X)\) is then the functor represented by \(X\), and by the lemma of Yoneda the right side is \(O_E(U)(X)=\Hom_E(U,f_0(X))\). For other \(X\) it need not be bijective. If \(X\) is the sum of two objects \(a\) and \(b\) of \(C\), then \(O_B(X)\) is the product of \(O_B(a)\) and \(O_B(b)\), while the left side consists of the morphisms from \(U\) to the sum of \(f_0(a)\) and \(f_0(b)\). For the kind of structure ``an object'' of Section~\ref{sec:vi1-object-classifier}, for a set \(M\) as the structure in \(E=\Set\), for \(U\) the final object and for the objects \(a\), \(b\) of \(C\) that are sets with one element, the left side is \(M\amalg M\) and the right side is \(M\).

For \(M\) a singleton this is the fold from two elements to one.
Surjectivity can fail too. Take \(C\) terminal, \(E=B=\Set\),
\(f=\id\), \(U=1\) and \(X=\varnothing\). Both structures on the
right are the unique left exact functor. The left side is empty
\cite[scans~109--110]{Astra161Stack}. For the change in wording
on scan~109 we also follow GPT-6.2 Astra.

\emph{How many points must one test?} In fact \(X\) is representable
if and only if the comparison is bijective for \(U=1\) at
\emph{every} point of \(B\). The distinction here is the one in
cote~115 between the double conjugate on scan~8 and the intersection
on scan~14 \cite{GrothCote115}. Compare the factorization of the
identity in Proposition~\ref{prop:vi5-category-e}(a) and
\cite[scan~14, entry~110]{Astra115Completion}. Here we have to make the
argument using only left exact functors.

Write \(y\) for Yoneda and
\(X^\vee(c)=\Hom_B(X,yc)\) for the conjugate of \(X\)
\cite[Section~2]{AveryLeinster2021}. This is \(O_B(X)\).
It preserves finite limits since \(y\) does. In particular
\(X^\vee\) itself defines a point. At a point given by a left
exact \(M\colon C\to\Set\), the inverse image of \(X\) is the
colimit of \(M(c)\) over the maps \(p\colon yc\to X\), since
\(X\) is the colimit of those representables. The comparison
takes the class of \(p\) and \(m\in M(c)\) to the transformation
\[
  X^\vee\longrightarrow M,\qquad
  (\alpha\colon X\to yd)\longmapsto M(\alpha p)(m),
\]
where \(\alpha p\) is read as an arrow of \(C\).

Surjectivity at \(M=X^\vee\) gives \(p\colon yc\to X\) and
\(s\colon X\to yc\) representing the identity. Thus
\(\alpha p s=\alpha\) for every \(\alpha\colon X\to yd\).
For \(a\in C\) take the evaluation point \(M=C(a,-)\).
Its comparison sends \(x\colon ya\to X\) to
\(\alpha\mapsto\alpha x\). Hence \(p s x\) and \(x\) have the
same image. Injectivity at the evaluation points now gives
\(p s=\id_X\). Thus \(X\) splits an idempotent on \(yc\).
That idempotent comes from one on \(c\), which splits by taking
its equalizer with the identity in \(C\). Hence \(X\) is
representable. The converse was proved on scan~110.

Evaluation points alone test the map to the double conjugate.
Here is why the extra point matters. Take the ordered set of
rationals in \([0,1]\), with finite limits given by minima and
the top element. Choose an irrational \(r\) in the interval.
Let \(X(q)\) be a singleton for \(q<r\) and empty otherwise.
Its conjugate is supported on \(q>r\), the upper bounds of the
lower cut. The lower bounds of this upper cut recover \(X\)
\cite[Example~6.10]{AveryLeinster2021}, as in
Proposition~\ref{prop:vi5-isbell-questions}(a).
Every evaluation comparison is therefore bijective. Yet at
\(M=X^\vee\) no \(c\) can supply both \(p\) and \(s\), so the
source is empty and the target contains the identity.

\emph{Inverse image of a stack.} At the foot of scan~110
Grothendieck proposes to extend the category fibered on \(C\)
to pro-objects and then take the associated stack. His word
\emph{cofibr\'ee} needs a variance convention. The extension
is covariant on \(T(\Set)\) and contravariant on
\(\Pro(C)=T(\Set)^\op\), as the formula following that word
requires \cite[scan~110]{Astra161Stack}.

Equip \(E\) with its canonical topology, enlarging the universe
for the site if necessary. Let \(\mathcal F_0\colon C^\op\to
\mathrm{Cat}\) describe the given fibered category. For every
object \(U\) of \(E\) let \(I_U\) have objects
\((c,u\colon U\to f_0(c))\), with arrows \(a\colon c\to d\)
satisfying \(f_0(a)u=v\) for target \((d,v)\).
It has finite limits since \(f_0\) preserves them. In particular
\(I_U^\op\) is filtered. The pairs are just the elements of
\(O_E(U)\). Their projections to \(C\) give the pro-object
corresponding to this structure, since
\[
 \colim_{(c,u)\in I_U^\op} C(c,d)\ \simeq\ O_E(U)(d).
\]
Indeed \(a\colon c\to d\) at \(u\) has the same class as
\(\id_d\) at \(f_0(a)u\), which also proves injectivity.

Form the pseudocolimit of the categories \(\mathcal F_0(c)\)
over \(I_U^\op\), using the restriction functors \(a^*\).
Concretely, take triples \((c,u,x)\) with \(x\in\mathcal F_0(c)\).
Start with arrows to \((d,v,z)\) consisting of \(a\) as above
and a map \(x\to a^*z\). Invert those for which the latter map
is an isomorphism. Indeed a functor out of the resulting
category amounts to functors on the fibers together with
coherent isomorphisms identifying the functor on each \(z\)
with that on \(a^*z\). This follows by factoring each arrow as
a map in one fiber followed by the cartesian arrow. This is the
localization of \cite[Tags~04WF and 04WG]{StacksProject} in
the fiber over \(U\).

Precomposition in \(u\) gives restriction in \(U\). Take the
associated stack. To verify the result, let \(\mathcal G\) be
a stack on \(E\). A cartesian functor to \(\mathcal G\) from
the construction before stackification gives at
\((c,\id_{f_0(c)},x)\) an object of \(\mathcal G(f_0(c))\),
compatibly with restrictions. Conversely, from such a cartesian
functor \(H\) on \(C\) send \((c,u,x)\) to \(u^*H_c(x)\).
The coherence of \(H\) sends the arrows to be inverted to
isomorphisms. Restricting along \(u\) gives the isomorphism
back to the original functor, and the same restriction recovers
every transformation from its components at the identities.
Stackification leaves this category of maps into \(\mathcal G\)
unchanged up to equivalence. This proves the inverse image
property \cite[Tags~04W9, 04WI, 04WJ and 04WK]{StacksProject}.

For a topology on \(C\) giving a subtopos of \(B\), take
\(\mathcal F_0\) a stack for that topology. If the morphism
\(E\to B\) factors through this subtopos, \(f_0\) takes covering families to jointly
epimorphic families and preserves finite limits. Thus
\(c\mapsto\mathcal G(f_0(c))\) still satisfies descent and
the same proof applies \cite[Tag~00X6]{StacksProject}.

\emph{What stackification adds.} Take \(C\) terminal and
\(E\) the topos of left \(G\)-sets for \(G=\Z/2\Z\).
Start with the groupoid with one object and automorphism group
\(G\). Each \(I_U\) is terminal, so before stackification one
gets that same groupoid everywhere. The associated stack is
the stack of right torsors under the constant group of \(E\).
Indeed the unique object gives the trivial torsor. Its
automorphisms are translations, now by equivariant maps from
\(U\) to \(G\) with trivial left action. These maps form the
sheafification of the constant presheaf of arrows, since their
fibers give invariant partitions. Every torsor becomes trivial
on a cover and torsors glue by descent of the objects and actions.
This proves the assertion by the characterization in
\cite[Tag~02ZN]{StacksProject}.

For instance take \(P=G\) with left translation and the commuting
right translations. It becomes trivial over \(P\to1\), by the
diagonal section after pullback. It has no global section, since
the left action has no fixed point. Thus over \(1\) the associated
stack has a second isomorphism class. Compare the two actions
after Proposition~\ref{prop:vi1-modular-topos}. The transcribed
pages pass from scan~110 to scan~112.

Scan~112 treats the modular topos for algebraic structures when both the ambient topos and the underlying objects are fixed \cite[cote~161-2, scan~112]{GrothCote161-2}. Let \(X\) be a topos with objects \(E_i\), \(i\in I\), and let \(T\) be a kind of structure with classifying topos \(B\) and base objects \(b_i\), \(i\in I\). For a topos \(X'\) over \(X\) one considers the structures of the kind \(T\) in \(X'\) whose base objects are the inverse images \(E'_i\) of the \(E_i\), that is the morphisms \(g\colon X'\to B\) with isomorphisms \(g^*(b_i)\cong E'_i\). They are classified by the 2-fiber product \(B\times_{B_I}X\), where \(B_I\) is the topos that classifies the families of objects indexed by \(I\). He leaves the verification open. The fiber product exists by Theorem~\ref{thm:vi1-limits-of-topoi}(a).

As GPT-6.2 Astra and GPT-6 Astra \cite[scan~112]{Astra161Stack}
observe, the isomorphisms are part of the data. Indeed after
fixing \(X'\to X\), a transformation between two choices of
\(g\) must respect each of them. This is precisely the condition
on arrows in the comparison category for the 2-fiber product.
For \(Y\to X\), replacing the \(E_i\) by their inverse images
replaces this classifier by its 2-fiber product with \(Y\)
over \(X\), by composing the two universal properties.

For an extension of contexts Vickers
\cite[Theorems~5.11--5.12, pp.~242--244]{VickersRelative2017}
treats a strict base model in an elementary topos with natural
numbers object. His proof reduces the extension to adjoining
an internal flat presheaf and forcing arrows to be invertible.
For example a new arrow is specified by its graph, with the
first projection required to be invertible. This explains the
same base change for the classifier of a binary operation below,
even when inverse image fails to preserve the exponential
representing the operations on slices.

\phantomsection\label{vi1-pair-examples}Two examples show what to expect. If \(T\) is the kind of structure of an object with a section, and \(E\) is an object of \(X\), the structures on the inverse image of \(E\) in \(X'\) are the sections of this inverse image, and these are the morphisms from \(X'\) to the localized topos \(X/E\) over \(X\) \cite[IV, 5.12]{SGA4}. So the fiber product is \(X/E\).

For the second example take a binary operation on a given object \(E\). Over the slices of \(X\) the operations are sections of \(Z=E^{E\times E}\), and a morphism fixing \(E\) is necessarily the identity. Thus the stack on \(X\) is discrete, represented by \(Z\). This description holds over every topos over \(X\) if inverse image preserves the indicated exponential, for example when \(E\) is finite locally constant. After trivializing \(E\) this uses only a finite product.

For \(X=\Set\) and \(E=\mathbb N\) put \(Z=\mathbb N^{\mathbb N\times\mathbb N}\). An operation on the constant sheaf \(\mathbb N\) on a space \(D\) gives one locally constant function on \(D\) for each pair \((m,n)\). These functions suffice, since any pair of local sections is locally a pair of constants. The operations thus correspond to continuous maps \(D\to Z\) with \(Z\) given the product of the discrete topologies. Take \(D\) to be this product itself. Evaluation at the coordinates gives the identity map \(D\to Z\), nowhere locally constant since a basic open fixes only finitely many coordinates.

This also excludes an equivalence with \(\Set_{/W}\) for \emph{any} set \(W\). Testing such an equivalence at \(\Set\) would give a bijection \(W\simeq Z\). Testing it at the points of \(D\) would then express the identity of \(D\) as a locally constant function to \(W\) followed by that bijection. Compare Proposition~\ref{prop:vi1-modular-topos}, which recovers a stack by testing on slices.

At the foot of the sheet Grothendieck takes \(T\) defined by finite projective limits. On a slice \(X_{/U}\) one can take the left exact functors from the modular category \(R\) to \(X_{/U}\) with specified identifications of the values at \(r_i\) with \(E_i|_U\), and the transformations respecting them. This is a stack in categories. Indeed the values and the arrows glue by descent in \(X\). Functoriality, the identifications and preservation of finite limits can all be tested on a cover. This realizes the first of his two stacks in the slice setting. He also introduces the stack of topoi \(X_{/U}\). The margin leaves the choice of a presentation in categories uncertain, and the sheet breaks off here.

\section{The questions and their answers}\label{sec:vi1-classifying-answers}

The table lists the statements and questions of these pages in the order of the scans, with the place in this chapter where each of them is treated.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~161-2}}\\* \addlinespace[0.35em]
18 & A structure defined by finite projective limits is classified by a topos of presheaves; axioms give a subtopos & Right: Proposition~\ref{prop:vi1-classifying-topos} \\ \addlinespace[0.35em]
19 & A full sub-theory defined by axioms is represented by a subtopos, and a small set of axioms is enough & Right: Proposition~\ref{prop:vi1-classifying-topos}(c) \\ \addlinespace[0.35em]
19 & A morphism of topoi is an embedding if the morphism of theories is fully faithful & See Correction~\ref{corr:vi1-fully-faithful-not-embedding} for the general obstruction and Theorem~\ref{thm:vi1-finite-limit-dictionary}(b) for the case of a left exact functor of small finitely complete categories \\ \addlinespace[0.35em]
19 & Th\'eor\`eme~4~a): an object of \(\Delta\) represents an algebraic theory if and only if it is a topos & Right: Theorem~\ref{thm:vi1-topoi-algebraic}(a), (b) \\ \addlinespace[0.35em]
19--21 & Th\'eor\`eme~4~b): \(b\) is basic if and only if the finite products of the base objects are strictly generating & Sufficient: Theorem~\ref{thm:vi1-topoi-algebraic}(c). Not necessary: Correction~\ref{corr:vi1-basic-not-products} \\ \addlinespace[0.35em]
24 & \(T_R(E)\) is stable under filtered inductive limits. Are there other shapes in general? Can \(T_R(\Set)\) be empty? & For pointwise inductive limits precisely the filtered shapes work in all cases. The category of points can be empty even for a nonempty topos. See the discussion before Counterexample~\ref{ce:vi1-chain-not-presheaf} \\ \addlinespace[0.35em]
24 & If all \(T_R(E)\) have finite projective limits preserved by inverse images, is \(R\) a topos of presheaves on a category with finite projective limits? & No: Counterexample~\ref{ce:vi1-chain-not-presheaf} \\ \addlinespace[0.35em]
24--25 & The topos that classifies objects has six subtopoi & There are infinitely many: Theorem~\ref{thm:vi1-subtopoi-object-classifier}, Correction~\ref{corr:vi1-six-subtopoi} \\ \addlinespace[0.35em]
25 & These subtopoi are determined by their points; \(V\) and \(R^+\cap V\) have only weak complements & Right: Theorem~\ref{thm:vi1-subtopoi-object-classifier}(b) and the remarks after it \\ \addlinespace[0.35em]
25 & The subtopoi for \(X\to Y\), \(X\to X\), \(e\to X\), \(X\times Y\to Z\), \(X\times Y\to X\), \(X\times X\to X\), \(X\times X\rightrightarrows X\)? & A chain for \(e\to X\), families of finite arrows closed under retracts for \(X\to Y\), and \(2^{2^{\aleph_0}}\) subtopoi in each other case. Proposition~\ref{prop:vi1-subtopoi-other-structures} \\ \addlinespace[0.35em]
37 & Noetherian, regular, Cohen--Macaulay, Gorenstein, complete intersection and local Artinian rings & These conditions, in their Noetherian senses, fail under filtered inductive limits. A fixed bound on powers of nonunits is geometric in local rings. See Section~\ref{sec:ring-classifiers}. \\ \addlinespace[0.35em]
38 & How do the smallest and largest subobjects in the description of an open subtopos agree? & Both are \(i_!e_{B/S}\). See Proposition~\ref{prop:vi1-open-subtopoi}(a). \\ \addlinespace[0.35em]
39--47 & The nineteen kinds of rings and their topologies & See Proposition~\ref{prop:vi1-ring-classifiers}. In line~4 restrict the universal family to \(U_n\). In line~9 the two restrictions must agree on the empty scheme. In line~12 the exponent is local. In line~13 use \((1-e)f=0\). In line~15 the finite families need only be jointly surjective. \\ \addlinespace[0.35em]
39 & Does the fppf topos classify ultralocal rings? Does surjectivity on all such points imply covering? & Yes, in the sense of a covering sieve. Restriction to Noetherian test rings misses nilpotents. See Proposition~\ref{prop:vi1-ultralocal}(a), (b). \\ \addlinespace[0.35em]
39 & Does a Noetherian local ring essentially of finite type over \(\Z\) map locally to an ultralocal ring obtained as a filtered inductive limit of faithfully flat algebras of finite type? & Yes. Any local ring can be used as source, with a filtered inductive limit of faithfully flat algebras of finite presentation. See Proposition~\ref{prop:vi1-ultralocal}(c). \\ \addlinespace[0.35em]
39 & Do finite flat covers suffice? Do the universal covers adjoining one root of a monic polynomial suffice? & For local rings, yes to the first. For the second, see the \hyperref[vi1-monic-cover]{rank-three counterexample} \cite[Theorem~1.1]{LowFppf}. The monic tests suffice for local domains. \\ \addlinespace[0.35em]
40, 42 & The topoi of rings with irreducible spectrum and of local rings of dimension~\(0\) are not coherent & Neither is locally coherent. In the first, every quasi-separated object is initial. See the proof after Remark~\ref{rem:vi1-noncoherent-points}. \\ \addlinespace[0.35em]
42 & Do the topoi 1) to~11) and their intersections have enough points? (Canceled note.) & Yes, even for countable intersections of the kinds in the table. See Remark~\ref{rem:vi1-noncoherent-points}. \\ \addlinespace[0.35em]
43 & Rings of dimension~\(0\). Are there enough points despite noncoherence? & There are enough points. Every quasi-compact object has empty fiber at \(\Q\). See Remark~\ref{rem:vi1-noncoherent-points} and the proof following it. \\ \addlinespace[0.35em]
43 & Pseudo-fields: the topology is generated by the morphisms with a section fiber by fiber; the topos is \(\widehat{R_{\mathrm{cons}}}\) & Right: Proposition~\ref{prop:vi1-pseudo-fields}(b), (c) \\ \addlinespace[0.35em]
45 & Does the open defined by the presheaf of a subterminal pro-object classify the structures over it? & No. See Correction~\ref{corr:vi1-pro-object-open} for \(\Q\). An application of Lazard's example also separates fractions from the full image of base change in the general case. \\ \addlinespace[0.35em]
46 & For decreasing filtered subterminals in \(C\), is the intersection of the \(\widehat{C/s_\alpha}\) the topos of presheaves on \(\colim C/s_\alpha\)? (tentative) & Yes, by Proposition~\ref{prop:vi1-open-subtopoi}(c). This applies to every ring epimorphism from \(\Z\) by the description of solid rings. \\ \addlinespace[0.35em]
48 & A subtopos classifies the structures that are locally of the kind \(V\) or \(W\) if and only if \(\operatorname{Sup}(V,W)\) is the union of open subtopoi contained in \(V\) and in \(W\) & Right: Proposition~\ref{prop:vi1-union-of-subtopoi}(a) \\ \addlinespace[0.35em]
48 & A classifying topos for these structures is a subtopos & No: Correction~\ref{corr:vi1-characteristic}(2) \\ \addlinespace[0.35em]
48 & The topos of the topology ``top car'' is not coherent & It is coherent: Proposition~\ref{prop:vi1-rings-with-characteristic}(c) \\ \addlinespace[0.35em]
49 & The glued topos \(Z^*\) has an embedding in \(B\) (to be checked) & Only if \(V\) and \(W\) are open in \(\operatorname{Sup}(V,W)\): Proposition~\ref{prop:vi1-union-of-subtopoi}(c) \\ \addlinespace[0.35em]
49--50 & The rings with a characteristic have a classifying topos, \(X_{\mathrm{car}}\simeq\widehat{R_{\mathrm{car}}}\) & Yes. It differs from the topos on scan~48 and does not embed in \(X_{\mathrm{ann}}\) by the given morphism. See Proposition~\ref{prop:vi1-rings-with-characteristic} and \hyperlink{viacharparts}{number~21} on homomorphisms. \\ \addlinespace[0.35em]
50--51 & Is there a classifying topos for rings locally products of \(n\) connected rings? & For \(n\ge2\) the local decomposition condition fails under filtered inductive limits. The bound by orthogonal idempotents is geometric for all \(n\ge1\). See Proposition~\ref{prop:vi1-rank-n}. \\ \addlinespace[0.35em]
51 & Are the decompositions locally equal up to permutation? Does formation of their pseudo-torsor commute with change of base? & Yes to the first. For factors with \(0\ne1\) the permutation is unique. Formation of the pseudo-torsor can fail to commute with pullback, but commutes when it is a torsor. See Proposition~\ref{prop:vi1-rank-n}(c) and what follows. \\ \addlinespace[0.35em]
52 & Is ``flat'' typical for modules? Is ``faithfully flat''? & Yes for flatness. Faithfulness can be lost even with injective transition maps. See Proposition~\ref{prop:vi1-typical-properties}(a). \\ \addlinespace[0.35em]
52 & Algebras: of finite type, of finite presentation, smooth, \'etale, unramified are not typical; radicial, monomorphic, flat, integral, formally unramified are & Right: Proposition~\ref{prop:vi1-typical-properties}(b), (c) \\ \addlinespace[0.35em]
52 & Algebras: surjective? faithfully flat, formally smooth, formally \'etale, universal homeomorphisms (no verdict) & Typical, except formally smooth: Proposition~\ref{prop:vi1-typical-properties}(b), (c) \\ \addlinespace[0.35em]
52 & Can an algebra of finite presentation be made flat or smooth by a subtopos? (margin) & Yes; see after Proposition~\ref{prop:vi1-typical-properties} \\ \addlinespace[0.35em]
53 & Locally free, free, projective, injective~(?), of finite type, of finite presentation, monogenic, invertible modules are not typical & Yes for arbitrary module maps. See Proposition~\ref{prop:vi1-typical-properties}(a) and \hyperlink{viach7invertible}{the cancelled calculation}. \\ \addlinespace[0.35em]
53 & A ring that embeds in a field is integral, and the zero section is a direct summand; does this suffice, as he expects? & Right, the two conditions together: Proposition~\ref{prop:vi1-subrings-of-fields} \\ \addlinespace[0.35em]
93 & The rings that invert \(u_0\) are the pseudo-fields, and they invert the homomorphisms that are bijective on spectra with trivial residue extensions & Right: Proposition~\ref{prop:vi1-pseudo-fields}(a) \\ \addlinespace[0.35em]
94--95 & Fields in a category \(C\): are finite projective limits and finite sums enough? & Yes for disjoint universal sums. Balancedness alone fails. See Proposition~\ref{prop:vi1-fields-in-categories} \\ \addlinespace[0.35em]
96 & The universal category with a field is the category of Zariski sheaves on \(R_{\mathrm{cons}}\) & Right: Proposition~\ref{prop:vi1-pseudo-fields}(d) \\ \addlinespace[0.35em]
96 & Does the formation of the regular sections \(O'\) commute with inverse images? & No, as he finds; see the end of Section~\ref{sec:vi1-fields} \\ \addlinespace[0.35em]
109--110 & The map \(\Hom_E(U,f^*X)\to\Hom(O_B(X),O_E(U))\) is bijective for \(X\) in \(C\) & Bijectivity at every point characterizes the representables. See Section~\ref{sec:vi1-structures-on-given-objects} \\ \addlinespace[0.35em]
112 & Does the 2-fiber product \(B\times_{B_I}X\) exist? & Yes, by Theorem~\ref{thm:vi1-limits-of-topoi}(a). See also the \hyperref[vi1-pair-examples]{two examples} above \\ \addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cote~161-3}}\\* \addlinespace[0.35em]
40, 42 & For finite products no full sub-theory of the theory of rings has the fields as its structures in \(\Set\) & The field test inverts only isomorphisms of affine spaces. See Section~\ref{sec:vi1-fields} \\* \addlinespace[0.35em]
42 & \(\Hom(u_0,C)\) is bijective if and only if \(C\) is a field (canceled page) & No: Correction~\ref{corr:vi1-field-connectedness} \\
\end{longtable}
}

%% file: 01g_spaces_and_topoi.tex
\chapter{Topological spaces and topoi}\label{ch:vi1-spaces-topoi}

A sheaf of sets on a topological space \(X\) is defined by means of the open sets of \(X\) alone. The points of \(X\) come back as functors: the functor \(F\mapsto F_x\), which assigns to a sheaf its fiber at \(x\), commutes with inductive limits and with finite projective limits, and under a weak condition on \(X\) every functor with these two properties is the fiber at exactly one point. So the space can be found again from the category \(\Top(X)\) of its sheaves. In his lecture plan Grothendieck proposes to retain the topology of \(X\) through the abstract category \(T(X)\) \cite[cote~161-3, scan~35]{GrothCote161-3}. A topos is a category in which one can argue as in \(\Top(X)\). There are topoi that do not come from spaces. Examples are the category of the sets on which a given group operates, if the group is not trivial, and the category of the functors from a small category \(C\) to the category of sets, if \(C\) is not an ordered set.

This chapter is about the comparison of the two notions. Scans~24--27 of cote~161-3 contain a series of exercises on the spaces that are defined by ordered sets. Scans~35--55 of the same cote are plans for lectures, partly in English, on topoi, their morphisms, and sites. Scans~77--82 of cote~19 contain a list of problems, ``Questions sur les topos'', and three pages on sequences of adjoint functors \cite[cote~19, scans~77--82]{GrothCote19}. Several of the problems are solved in definitions, propositions and exercises of the printed version of SGA~4 \cite[IV]{SGA4}. We answer the others as far as they are definite questions. A typed page of cote~123 \cite[scan~40]{GrothCote123} is a draft of a page of the same text. We find the following.

\begin{itemize}
  \item \emph{Ordered sets.} The lower parts of an ordered set are the open sets of a topology, and the sheaves for this topology are the same as the presheaves on the ordered set. He describes in four ways the topoi that one obtains (Theorem~\ref{thm:vi1-spatial-presheaf-topoi}). One statement needs a restriction, because between two such topoi there can be more morphisms than monotone maps between the ordered sets (Correction~\ref{corr:vi1-essential-morphisms}).
  \item \emph{What holds in every topos?} He asks how one can know that a few exactness properties imply every other one that comes up. For a property which says that a certain arrow is an isomorphism it suffices to verify it for sets. For an implication between such properties this is not always sufficient: there is a nonempty topos in which the set of the natural numbers is mapped onto an uncountable set (Theorem~\ref{thm:vi1-exactness-properties}, Counterexample~\ref{ce:vi1-uncountable-quotient}).
  \item \emph{Open and closed embeddings.} He proposes a criterion for each of them. The one for open embeddings is not sufficient, as he notes in the margin. We show what has to be added (Theorem~\ref{thm:vi1-open-embeddings}). The one for closed embeddings uses abelian sheaves. It is right for topological spaces and for the \'etale topos of a scheme, but not for all topoi (Theorem~\ref{thm:vi1-closed-embeddings}, Counterexample~\ref{ce:vi1-idempotent-topos}).
  \item \emph{Inverse and direct images.} We characterize the localization morphisms \(E_{/S}\to E\) (Theorem~\ref{thm:vi1-localizations}), and the morphisms whose direct image functor commutes with all inductive limits, or is conservative (Propositions~\ref{prop:vi1-exact-direct-image} and~\ref{prop:vi1-conservative-direct-image}).
  \item \emph{Points.} A noetherian topos is not determined by the category of its points. He asks whether one should consider this category with an additional structure. There are several theorems of this kind today, which we describe in Section~\ref{sec:vi1-points-structure}.
  \item \emph{Ringed topoi.} On the small \'etale topoi of schemes, requiring the morphisms to be local makes the Hom categories discrete up to equivalence. The \hyperref[vi1-absolute-atlas]{example of the big fppf topos} shows how locality enters even the choice of affine charts.
  \item \emph{Stacks.} A stack of essentially small groupoids over \(E\) can be recovered on the slices of \(E\) from a topos over~\(E\), the topos of the sheaves on the stack (Proposition~\ref{prop:vi1-modular-topos}).
  \item \emph{Sequences of adjoint functors.} He constructs, for every \(n\), a sequence of \(n\) functors between two topoi, none of them fully faithful, in which each functor is right adjoint to the preceding one, and asks whether such a sequence can be infinite in both directions. His own example shows that it can, and one can even have functors that are pairwise different (Proposition~\ref{prop:vi1-biinfinite-adjoints}). If one of the two topoi is the category of sets, a sequence with more than five members is periodic, by a theorem of Hora (Proposition~\ref{prop:vi1-chains-to-sets}).
\end{itemize}

The conventions are those of Chapter~\ref{ch:vi1-limits}. We denote the final object of a topos by~\(e\), and we call its subobjects the opens of the topos. An arrow \(f\to g\) between two morphisms of topoi is a morphism of functors \(g^*\to f^*\). The category of the points of \(E\) is \(\Pt(E)=\uHom_{\mathrm{top}}(\Set,E)\), and it is the opposite of the category of the fiber functors of~\(E\). For an object \(X\) of \(E\) and a morphism \(f\colon F\to E\) we denote by \(f_X\colon F_{/f^*X}\to E_{/X}\) the induced morphism.

\section{Ordered sets as topological spaces}\label{sec:vi1-ordered-spaces}

Let \(X\) be a topological space. We write \(y\le x\) if \(x\) belongs to the closure of \(\{y\}\), that is, if every neighborhood of \(x\) contains~\(y\). This is a preorder on the set \(X\). It is an order if and only if \(X\) is a \(T_0\)-space (``pr\'esobre'' in the notes). We denote by \(\alpha(X)\) the set \(X\) with this preorder. In SGA~4 \cite[IV, 4.2.2]{SGA4} and on scan~39 the opposite order is used. With our choice, which is the one of scan~24, a point \(y\le x\) defines an arrow \(y\to x\) in the category of the points of \(\Top(X)\).

Conversely, let \(I\) be a preordered set. A part \(U\) of \(I\) is a \emph{lower set} if \(x\in U\) and \(y\le x\) imply \(y\in U\). The lower sets are the open sets of a topology on \(I\), and we denote by \(\beta(I)\) the topological space that we obtain. The set \(O_x=\{y\in I\mid y\le x\}\) is the smallest neighborhood of \(x\) in \(\beta(I)\).

A point of a topological space is called \emph{essential} if it has a smallest neighborhood. A space is called essential if all its points are essential. These spaces were first studied by Alexandroff \cite[\S 1]{Alexandroff1937}, who calls them discrete spaces.

\begin{proposition}\label{prop:vi1-essential-spaces}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(\beta\) from preordered sets to topological spaces is left adjoint to \(\alpha\), and it is fully faithful. A space belongs to its image if and only if it is essential, and if and only if every intersection of open sets is open.
    \item \(\beta\) commutes with inductive limits and with finite projective limits, but not with infinite products.
    \item For every preordered set \(I\) the functor \(F\mapsto(x\mapsto F(O_x))\) is an equivalence from \(\Top(\beta(I))\) to the topos \(\widehat I\) of the presheaves on~\(I\).
    \item The irreducible closed parts of \(\beta(I)\) are the nonempty parts \(Y\) of \(I\) with the following two properties: if \(y\in Y\) and \(y\le y'\), then \(y'\in Y\); and for any \(y,y'\in Y\) there is a \(z\in Y\) with \(z\le y\) and \(z\le y'\). With the order opposite to inclusion they form the category \(\Pro(I)\), and this is the category of the points of~\(\widehat I\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~24--26, 49]{GrothCote161-3}. For \textup{(a)} see also \cite[\S 1, Satz~I]{Alexandroff1937}, for the points in \textup{(d)} \cite[IV, 6.8.6]{SGA4}.}

\begin{proof}
  (a) A map \(f\colon\beta(I)\to X\) is continuous if and only if \(f^{-1}(U)\) is a lower set for every open set \(U\) of \(X\). This means: if \(y\le x\), then every open set that contains \(f(x)\) contains \(f(y)\). So \(f\) is continuous if and only if it is a monotone map from \(I\) to \(\alpha(X)\). For two points \(x,y\) of \(\beta(I)\) the point \(x\) belongs to the closure of \(\{y\}\) if and only if \(y\in O_x\), so \(\alpha\beta(I)=I\), and \(\beta\) is fully faithful. If every intersection of open sets of \(X\) is open, then the intersection of the open neighborhoods of a point is its smallest neighborhood. Suppose that every point \(x\) of \(X\) has a smallest neighborhood \(O_x\). It is open, and it consists of the points \(y\) that lie in all neighborhoods of \(x\), that is, of the \(y\le x\). So the open sets of \(X\) are the lower sets for the preorder, and \(X=\beta\alpha(X)\). In \(\beta(I)\) every intersection of open sets is open.

  (b) A left adjoint functor commutes with inductive limits. The smallest neighborhood of a point \((x,y)\) of \(\beta(I)\times\beta(J)\) is \(O_x\times O_y\), and the smallest neighborhood of a point \(x\) of a subspace \(K\) of \(\beta(I)\) is \(O_x\cap K\). So \(\beta\) commutes with finite products and with kernels of double arrows. A product of infinitely many discrete spaces with two points has no essential point.

  (c) The sets \(O_x\) form a basis of the topology, and \(O_y\subset O_x\) if and only if \(y\le x\). If \(O_x\) is covered by open sets, then one of them contains \(x\), and so it is equal to \(O_x\). Therefore a sheaf on \(\beta(I)\) is the same as an arbitrary presheaf on the ordered set of the \(O_x\), by the comparison lemma \cite[III, 4.1]{SGA4}.

  (d) A part \(Y\) is closed if and only if it has the first property. It is irreducible if and only if it is not empty and for \(y,y'\in Y\) the open sets \(O_y\cap Y\) and \(O_{y'}\cap Y\) of \(Y\) meet, which is the second property. To a pro-object \((x_\lambda)\) of \(I\) we assign the set \(Y\) of the elements \(y\) with \(y\ge x_\lambda\) for some \(\lambda\). It has the two properties, and every \(Y\) with these properties is obtained from the pro-object that consists of all its elements. There is an arrow \((x_\lambda)\to(x'_\mu)\) if and only if for every \(\mu\) there is a \(\lambda\) with \(x_\lambda\le x'_\mu\), that is, if \(Y'\subset Y\), and then there is only one. The equivalence of \(\Pro(I)\) with the category of the points of \(\widehat I\) holds for every small category in the place of \(I\) \cite[IV, 6.8.6]{SGA4}.
\end{proof}

A space is \emph{sober} if every irreducible closed part is the closure of exactly one point. For every space \(X\) there is a universal continuous map \(X\to\widetilde X\) to a sober space \cite[IV, 4.2.1]{SGA4}. The points of \(\widetilde X\) are the irreducible closed parts of \(X\), and the open sets of \(\widetilde X\) are the sets \(\widetilde U\) of the irreducible closed parts that meet \(U\), for the open sets \(U\) of \(X\). The map \(U\mapsto\widetilde U\) is an isomorphism of ordered sets, and \(X\to\widetilde X\) carries \(x\) to the closure of \(\{x\}\).

\begin{lemma}\label{lem:vi1-essential-points-sober}
  For every topological space \(X\) the essential points of \(\widetilde X\) are the images of the essential points of~\(X\).
\end{lemma}

\begin{proof}
  Let \(Y\) be a point of \(\widetilde X\) with a smallest neighborhood \(\widetilde U\). Then \(U\) meets \(Y\). Let \(x\in U\cap Y\). An open set \(V\) that meets \(Y\) contains \(U\), because \(\widetilde U\subset\widetilde V\), and so it contains \(x\). It follows that \(Y\) is the closure of \(\{x\}\). It follows also that every open neighborhood of \(x\) contains \(U\), because it meets \(Y\). So \(x\) is an essential point. Conversely, if \(U\) is the smallest neighborhood of \(x\), then an open set \(V\) meets the closure of \(\{x\}\) if and only if \(x\in V\), and this means \(U\subset V\).
\end{proof}

\begin{proposition}\label{prop:vi1-artinian-orders}
  Let \(I\) be a preordered set and \(X=\beta(I)\). The following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item The map \(X\to\widetilde X\) is surjective.
    \item Every part \(Y\) of \(I\) as in Proposition~\ref{prop:vi1-essential-spaces}\textup{(d)} has a smallest element.
    \item If \(x_0\ge x_1\ge x_2\ge\cdots\) is a sequence in \(I\), there is an \(n\) such that \(x_m\ge x_n\) for all~\(m\).
    \item The space \(\widetilde X\) is essential.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~26--27]{GrothCote161-3}.}

\begin{proof}
  The closure of \(\{x\}\) is the set of the \(y\ge x\), so (i) and (ii) are equivalent. All points of \(X\) are essential, so (i) and (iv) are equivalent by Lemma~\ref{lem:vi1-essential-points-sober}. Suppose (ii), and let \((x_n)\) be a sequence as in (iii). The set of the \(y\) with \(y\ge x_n\) for some \(n\) has a smallest element \(z\). There is an \(n\) with \(z\ge x_n\), and \(x_m\ge z\) for all \(m\). Suppose (iii), and let \(Y\) be as in (ii). Then there is a \(z\in Y\) such that \(y\le z\) and \(y\in Y\) imply \(y\ge z\). For \(y\in Y\) there is a \(t\in Y\) with \(t\le y\) and \(t\le z\). So \(t\ge z\) and \(y\ge z\).
\end{proof}

For example, let \(I\) be the ordered set \(\Z\) of the integers. Then \(\widetilde X\) has one point more than \(X\), the irreducible closed part \(Y=\Z\). Its neighborhoods are the nonempty open sets of \(\widetilde X\), and there is no smallest one. As he notes on scan~25, the property that all intersections of open sets are open is lost when one passes from \(X\) to~\(\widetilde X\).

We say that a part \(X_0\) of a topological space \(X\) is \emph{very dense} if \(U\mapsto U\cap X_0\) is a bijection from the set of the open sets of \(X\) to the set of the open sets of \(X_0\). It is equivalent that every nonempty locally closed part of \(X\) meets \(X_0\) \cite[10.1.2, 10.1.3]{EGAIV3}. Then \(\Top(X_0)\to\Top(X)\) is an equivalence.

\begin{theorem}\label{thm:vi1-spatial-presheaf-topoi}
  For a topos \(E\) the following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(E\) is equivalent to \(\Top(X)\) for a topological space \(X\), and it is equivalent to \(\widehat C\) for a small category~\(C\).
    \item \(E\) is equivalent to \(\Top(X)\) for an essential space~\(X\).
    \item \(E\) is equivalent to \(\widehat I\) for an ordered set~\(I\).
    \item \(E\) is generated by its opens, and the family of the points \(p\) of \(E\) for which \(p^*\) commutes with projective limits is conservative.
  \end{enumerate}
  A topos \(\widehat C\) satisfies these conditions if and only if \(C\) is preordered, that is, if there is at most one arrow between any two objects of \(C\). A topos \(\Top(X)\) satisfies them if and only if the set of the essential points of \(X\) is very dense in~\(X\).
\end{theorem}
\sourcecredit{\cite[cote~161-3, scans~27, 41, 49]{GrothCote161-3}. That \textup{(iv)} implies \textup{(iii)} is a special case of a theorem of Roos \cite[IV, 7.6~d)]{SGA4}.}

\begin{proof}
  A preordered set is equivalent, as a category, to an ordered set. So (ii) implies (iii), and (iii) implies (i), by Proposition~\ref{prop:vi1-essential-spaces}(c).

  Suppose that \(\widehat C\) is generated by its opens, for example because it is equivalent to some \(\Top(X)\). For \(c\in C\) there is an epimorphic family of arrows \(U_i\to c\) where the \(U_i\) are opens. The functor \(\Hom(c,-)\) on \(\widehat C\) is the evaluation at \(c\), and it transforms epimorphic families into surjective families. So the identity of \(c\) factors through one of the arrows \(U_i\to c\). Then \(c\to U_i\) is a monomorphism, and so is \(c\to e\). Hence there is at most one arrow from any object to \(c\), and \(C\) is preordered. This proves that (i) implies (iii), and the statement on~\(\widehat C\).

  In \(\widehat I\) the objects of \(I\) are subobjects of \(e\), and they generate \(\widehat I\). The evaluations \(F\mapsto F(x)\) are inverse image functors of points, they commute with projective limits, and they form a conservative family. So (iii) implies (iv).

  Suppose (iv). Let \(p\) be a point such that \(p^*\) commutes with projective limits. Then \(p^*\) has a left adjoint \(p_!\), and with \(P=p_!(e)\) we have \(p^*(F)=\Hom(P,F)\). This functor transforms epimorphic families into surjective families. We cover \(P\) by opens and conclude as before that \(P\) is an open of \(E\). Let \(I\) be the ordered set of the opens \(P\) that are obtained in this way. By hypothesis the functors \(\Hom(P,-)\) form a conservative family, so \(I\) generates \(E\), and \(E\) is the topos of the sheaves on \(I\) for the topology induced by the canonical topology \cite[IV, 1.2.1]{SGA4}. In an epimorphic family of arrows \(P_i\to P\) with \(P_i\in I\) there is one with a section, so it is an isomorphism. Hence every presheaf on \(I\) is a sheaf, and (iii) is satisfied.

  Now let \(E=\Top(X)\), and let \(X_0\) be the set of the essential points of \(X\). If \(X_0\) is very dense, then \(E\) is equivalent to \(\Top(X_0)\), and \(X_0\) is an essential space, because \(O_x\cap X_0\) is the smallest neighborhood of \(x\) in \(X_0\). Conversely suppose (iv). The points of \(E\) are the points \(y\) of \(\widetilde X\). If \(p^*\) is the fiber functor at \(y\) and commutes with projective limits, then it is represented by an open \(P\), as we have seen. An open set \(V\) contains \(y\) if and only if \(\Hom(P,V)\) is not empty, that is, if \(P\subset V\). So \(P\) is the smallest neighborhood of \(y\). By Lemma~\ref{lem:vi1-essential-points-sober} the point \(y\) is the image of a point of \(X_0\). Hence the fiber functors at the points of \(X_0\) form a conservative family. If \(U\) and \(V\) are open sets with \(U\cap X_0=V\cap X_0\), then the inclusions of \(U\cap V\) in \(U\) and in \(V\) are bijective on these fibers, and so \(U=V\).
\end{proof}

\begin{correction}[161-3, scan~27]\label{corr:vi1-essential-morphisms}
  He writes that the topoi in Theorem~\ref{thm:vi1-spatial-presheaf-topoi}, the preordered sets, and the essential spaces form equivalent 2-categories. For preordered sets and essential spaces this is Proposition~\ref{prop:vi1-essential-spaces}(a). But a morphism \(\widehat I\to\widehat J\) is a monotone map from \(I\) to the ordered set \(\Pro(J)\) \cite[IV, 4.6.3, 6.8.6]{SGA4}, and not always a map from \(I\) to \(J\). If \(I\) has one element and \(J=\Z\), then \(P\mapsto\colim_{n\to-\infty}P(n)\) is the inverse image functor of a morphism \(\widehat I\to\widehat J\) that does not come from an element of~\(J\).

  The equivalence is right if one admits only the ordered sets that satisfy the conditions in Proposition~\ref{prop:vi1-artinian-orders}. It is also right for all ordered sets if one admits only the morphisms \(f\) for which \(f_!\) exists; this is a special case of \cite[IV, 7.6~f)]{SGA4}. Indeed, for \(x\in I\) the functor \(\Hom(f_!(x),-)=f^*(-)(x)\) commutes with inductive limits. So \(f_!(x)\) is a direct factor of an element of \(J\), and therefore it is an element of \(J\). Hence \(f_!\) restricts to a map from \(I\) to \(J\), and \(f^*\) is the composition with this map. For presheaves on arbitrary categories, scan~45 has the right formula \(\uHom_{\mathrm{top}}(\widehat C,\widehat{C'})\simeq\uHom(C,\Pro(C'))\).
\end{correction}

\section{A space and its topos}\label{sec:vi1-space-topos}

The first plan of a lecture begins with the question what one can recover from \(\Top(X)\). The basic facts are the following. We denote by \(\Op(E)\) the ordered set of the opens of a topos, and by \(\Op(X)\) that of the open sets of a space.

\begin{proposition}\label{prop:vi1-space-from-topos}
  Let \(X\) and \(Y\) be topological spaces and \(E\) a topos.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The map \(X\to\widetilde X\) induces an equivalence \(\Top(X)\simeq\Top(\widetilde X)\), and the topology of \(X\) is the inverse image of that of~\(\widetilde X\). The map is injective if and only if \(X\) is a \(T_0\)-space.
    \item If \(Y\) is sober, then \(\uHom_{\mathrm{top}}(\Top(X),\Top(Y))\) is equivalent to the set of the continuous maps from \(X\) to \(Y\) with the order in which \(f\le g\) if \(g(x)\) belongs to the closure of \(\{f(x)\}\) for all \(x\in X\). In particular the category of the points of \(\Top(X)\) is the set \(\widetilde X\) with the order of Section~\ref{sec:vi1-ordered-spaces}.
    \item The morphisms \(E\to\Top(Y)\) correspond to the maps \(\Op(Y)\to\Op(E)\) that commute with arbitrary suprema and with finite infima.
    \item If there is an isomorphism of ordered sets \(\Op(X)\simeq\Op(E)\), then the morphism \(E\to\Top(X)\) that belongs to it is universal for the morphisms from \(E\) to the topoi \(\Top(Y)\).
    \item Let \(D\) be the space that consists of a closed point and an open point, with the closed point in the closure of the open one. The morphisms \(E\to\Top(D)\) correspond to the opens of~\(E\). For every space \(X\) the map \(X\to D^{\Op(X)}\) that is given by all open sets induces the topology of \(X\), and it is injective if and only if \(X\) is a \(T_0\)-space.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~35, 37, 39, 43, 45]{GrothCote161-3}. \textup{(a)}--\textup{(c)} are \cite[IV, 4.2.1, 4.2.3, 7.1.6, 7.8~b)]{SGA4}. For \textup{(d)} compare \cite[IV, 7.8~d), e)]{SGA4}.}

\begin{proof}
  For (a), (b), and (c) see the places in SGA~4. In (d) the morphisms \(E\to\Top(Y)\) correspond by (c) to certain maps \(\Op(Y)\to\Op(E)\simeq\Op(X)\), and so to the morphisms \(\Top(X)\to\Top(Y)\). (e) The open sets of \(D\) are \(\varnothing\), the open point, and \(D\). A map from \(\Op(D)\) to \(\Op(E)\) as in (c) is determined by the image of the open point, and this can be any open of \(E\). The component of \(X\to D^{\Op(X)}\) with index \(U\) carries the points of \(U\) to the open point and the others to the closed point. So the inverse image of the open point is \(U\). Two points have the same image if and only if they lie in the same open sets.
\end{proof}

So a sober space can be recovered from its topos, and so can the continuous maps to it. If \(X\) is a Jacobson space, that is, if the closed points of \(X\) are very dense \cite[10.3.1]{EGAIV3}, then the subspace of the closed points defines the same topos. In the margin he recommends this case for the lecture. The statement (b) shows that between two points of \(\Top(X)\) there is at most one arrow; if the points of \(\widetilde X\) are closed, for instance if \(X\) is a Hausdorff space, there are only the identical arrows.

There are two slips of the pen. In the universal property of \(\widetilde X\) on scan~35 the two categories are interchanged: the continuous maps from \(X\) to a sober space \(Z\), in the category of all spaces, correspond to those from \(\widetilde X\) to \(Z\) in the category of the sober spaces. On scan~39 it is the neighborhoods of \(x\) that contain \(y\), if \(x\) is in the closure of \(\{y\}\), and not conversely. On scan~39 he also considers, for two spaces, the functor that carries a continuous map \(f\colon X\to Y\) to the functor \(f^*\), and he says that its essential image consists of all functors \(\Top(Y)\to\Top(X)\) that are left exact and commute with inductive limits. Here he assumes that \(X\) and \(Y\) are sober to simplify matters, and then this is (b). For arbitrary spaces these functors correspond to the continuous maps from \(X\) to \(\widetilde Y\). So for a given \(Y\) the statement is right for all \(X\) if and only if \(Y\to\widetilde Y\) is surjective. This is necessary, as one sees for a space \(X\) with one point. It is sufficient, because \(Y\) has the inverse image topology, so that one can lift a continuous map \(X\to\widetilde Y\) by choosing inverse images of its values.

On scan~35 he lists seven kinds of information that are contained in \(\Top(X)\).

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{The sheaves with an algebraic structure on \(X\).} They are the objects with this structure in the topos \(\Top(X)\). If the structure is defined by projective limits, direct images transform it into a structure of the same kind. If it is defined by finite projective limits and arbitrary inductive limits, inverse images do; this includes the structures of a field and of an integral domain. See Chapter~\ref{ch:vi1-structures}.
  \item \emph{The stacks over \(X\).} A stack over the category of the open sets of \(X\) extends to a stack over \(\Top(X)\) for the canonical topology, uniquely up to equivalence. The value of the extension on a sheaf \(F\) is the category of the cartesian functors that are defined on the pairs \((U,s)\) with \(s\in F(U)\). There is no other extension, because every sheaf is covered by open sets, and the objects of a stack can be glued.
  \item \emph{Connectedness, cohomology, homotopy invariants.} \(X\) is connected if \(e\) is not empty and not a sum of two nonempty objects. The cohomology groups are the derived functors of \(\Hom(e,-)\) on the abelian group objects of the topos \cite[V]{SGA4}. For the homotopy invariants see Artin and Mazur \cite{ArtinMazur1969}.
  \item \emph{The relation between the fundamental group and the coverings of \(X\).} The coverings are the locally constant objects of \(\Top(X)\).
  \item \emph{The noncommutative cohomology \(H^1(X,G)\).} Its elements are the isomorphism classes of the torsors under \(G\) in \(\Top(X)\).
  \item \emph{Local properties.} \(X\) is locally connected if and only if every object of \(\Top(X)\) is a sum of connected objects. \(X\) is quasi-compact if and only if every epimorphic family of opens \(U_i\to e\) contains a finite one.
  \item \emph{Operations on spaces.} For sums see \cite[IV, 8.7]{SGA4}, for a space that is glued from an open and a closed part see Theorem~\ref{thm:vi1-artin-gluing}, and for products and projective limits see Chapter~\ref{ch:vi1-limits}.
\end{enumerate}

On the same page he notes that a product of epimorphisms of sheaves need not be an epimorphism. For example, let \(F_n\) be the sum of all open intervals of length \(1/n\) of the real line, as a sheaf on the line. Then \(F_n\to e\) is an epimorphism. A section of the product of the \(F_n\) over a nonempty connected open set \(V\) would give, for every \(n\), an interval of length \(1/n\) that contains \(V\). So the product is empty.

As one reason for the notion of a topos he mentions on scan~37 that equivalence relations with poorly behaved topological quotients still admit quotients in this setting. This is the subject of two exercises in SGA~4. For an equivalence relation on a space \(X\) whose graph has a topology of its own, the sheaves with descent data form a topos, and it plays the role of the quotient \cite[IV, 9.8.2~a), b)]{SGA4}. The second exercise treats the leaves of a foliation and, more generally, a local equivalence relation \(r\) on \(X\) \cite[IV, 9.8.3]{SGA4}. If every point has arbitrarily small neighborhoods on which the classes of \(r\) are connected, the quotient is the category \(\Inv(X,r)\) of the sheaves on \(X\) that descend, locally on \(X\), to the local quotients.

\begin{remark}\label{rem:vi1-local-equiv-etendues}
  According to the second exercise \(\Inv(X,r)\) is a topos if \(r\) is strictly open \cite[IV, 9.8.3~j)]{SGA4}. In SGA~4 it is given with the reservation that it was written in haste, and this statement is not true in general. Suppose that \(X\) is locally connected and that \(r\) has only one class. Then \(r\) is strictly open, and the objects of \(\Inv(X,r)\) are the locally constant sheaves on \(X\). For a circle \(X\) this is the topos of the sets with an action of~\(\Z\). According to part~i) of the exercise it would be the topos of the quotient space, which is a point. If \(X\) is a union of infinitely many circles in the plane that have one point in common and whose radii converge to \(0\), then infinite sums do not exist in this category \cite[Theorem~6 and p.~314]{BarrDiaconescu1981}, and so it is not a topos \cite[Example~2.3]{KockMoerdijk1992}. Kock and Moerdijk proved that \(\Inv(X,r)\) is a topos if \(r\) is open and its classes are, in a suitable sense, locally path connected and locally simply connected. Then it is even locally equivalent to the topos of a space, that is, an \emph{\'etendue} \cite[Theorems~3.6, 4.1, and~A.4]{KockMoerdijk1996}. This includes the foliations of manifolds, and every \'etendue is of this form.

  There is also a criterion that does not suppose anything on fundamental groups. Suppose that \(X\) has a basis of open sets on which \(r\) is given by a continuous open surjection with connected fibers onto a sober space. Then the following conditions are equivalent \cite[Theorem~1]{Joint2026LocalEquiv}: small sums exist in \(\Inv(X,r)\); this category is a topos; it is an \'etendue; there is one covering of \(X\) by such open sets on which all objects of \(\Inv(X,r)\) descend. For the question which morphisms \(\Top(X)\to E\) one obtains in this way, see \cite[Part~II, Problem~9, pp.~541--542]{Hua2026OpenProblems} and \cite[Theorem~7]{Joint2026LocalEquiv}.
\end{remark}

\section{Presheaves, operations of groups, induced topoi}\label{sec:vi1-presheaves-groups}

Scans~41--52 describe the examples of topoi and of morphisms of topoi. We recall the results that we need, with their places in SGA~4.

Let \(C\) be a small category. A functor \(u\colon C\to C'\) between small categories defines three functors \(u_!\), \(u^*\), \(u_*\) between \(\widehat C\) and \(\widehat{C'}\), each one left adjoint to the next, where \(u^*(F)=F\circ u\). So \(\widehat C\) depends covariantly on \(C\) \cite[I, 5.1; IV, 4.6.1, 4.6.2]{SGA4}. For every topos \(E\) one has
\begin{equation}\label{eq:vi1-from-presheaves}
  \uHom_{\mathrm{top}}(\widehat C,E)\simeq\uHom(C,\Pt(E)),\qquad \Pt(\widehat C)\simeq\Pro(C)
\end{equation}
\cite[IV, 4.6.3, 6.8.6]{SGA4}. If finite projective limits exist in \(C\), then \(\uHom_{\mathrm{top}}(E,\widehat C)\) is the opposite of the category of the left exact functors from \(C\) to \(E\) \cite[IV, 4.9.4]{SGA4}. The final topos is \(\Set\), the topos of a space with one point. A morphism from \(E\) to the empty topos \(\Top(\varnothing)\) exists only if \(\varnothing\to e\) is an isomorphism in \(E\), and then \(E\) is equivalent to it \cite[IV, 2.2]{SGA4}.

For an object \(S\) of a topos \(E\) the category \(E_{/S}\) of the objects over \(S\) is a topos, and there is a morphism \(j\colon E_{/S}\to E\) with \(j^*(Y)=Y\times S\). The functor \(j_!\) forgets the arrow to \(S\), and \(j_*(Z)\) is the object of the sections of \(Z\) over \(S\), that is, \(\Hom(T,j_*(Z))=\Hom_S(T\times S,Z)\) \cite[IV, 5.1, 5.2]{SGA4}. For two objects \(S\), \(S'\) the category of the morphisms from \(E_{/S}\) to \(E_{/S'}\) over \(E\) is discrete, and it is the set \(\Hom(S,S')\). In SGA~4 this result is attributed to Deligne \cite[IV, 5.14~c)]{SGA4}.

Let \(G\) be a discrete group that operates on a topological space \(Z\). We denote by \(\Top(Z,G)\) the topos of the sheaves on \(Z\) with an operation of \(G\) that is compatible with that on \(Z\) \cite[IV, 2.3]{SGA4}. If \(Z\) is a point, this is the category \(B_G\) of the \(G\)-sets. We consider sheaves on \(Z\) as \'etale spaces over \(Z\).

\begin{proposition}\label{prop:vi1-points-automorphisms-slices}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(H\) be a subgroup of \(G\), and let \(Z'\) be the space \(Z\times(G/H)\) with the diagonal operation of \(G\), as an object of \(\Top(Z,G)\). The functor that assigns to an object \(P\) of \(\Top(Z,G)_{/Z'}\) the part \(P_H\) of \(P\) over \(Z\times\{H\}\) is an equivalence
    \[
      \Top(Z,G)_{/Z'}\longrightarrow\Top(Z,H).
    \]
    It transforms the localization functor \(j^*\) into the restriction of the operation from \(G\) to \(H\), and the functor \(j_!\) into \(F\mapsto G\times_HF\). If \(Z\) is a point, it transforms \(j_*\) into \(F\mapsto\Hom_H(G,F)\).
    \item For \(z\in Z\) let \(p_z\) be the point of \(\Top(Z,G)\) whose inverse image functor is \(F\mapsto F_z\). The arrows from \(p_z\) to \(p_{z'}\) correspond to the elements \(g\in G\) such that \(gz'\) belongs to the closure of \(\{z\}\). If \(Z\) is a \(T_0\)-space, the group of the automorphisms of \(p_z\) is the stabilizer of~\(z\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~41, 51, 52]{GrothCote161-3}. For \textup{(a)} compare \cite[IV, 5.8, 5.9; VI, 2.16]{SGA4}.}

\begin{proof}
  (a) The space \(P\) is the sum of its parts \(P_{gH}\) over \(Z\times\{gH\}\), and an element \(g\) of \(G\) induces a homeomorphism \(P_H\to P_{gH}\) over the homeomorphism \(g\) of \(Z\). So \(P\) is determined by \(P_H\) with the operation of \(H\): the map \(G\times_HP_H\to P\), \((g,x)\mapsto gx\), is an isomorphism, where \(G\times_HF\) is the quotient of \(G\times F\) by the relations \((gh,x)\sim(g,hx)\) with \(h\in H\). Conversely, for \(F\in\Top(Z,H)\) with the projection \(\pi\) to \(Z\) the space \(G\times_HF\) is \'etale over \(Z\) by \((g,x)\mapsto g\pi(x)\), and it is mapped to \(Z'\) by \((g,x)\mapsto(g\pi(x),gH)\). Its part over \(Z\times\{H\}\) is \(F\). For \(Y\in\Top(Z,G)\) the part of \(Y\times G/H\) over \(Z\times\{H\}\) is \(Y\) with the operation of \(H\). The rest follows by adjunction.

  (b) An arrow \(p_z\to p_{z'}\) is a natural map \(t\colon F_{z'}\to F_z\). If \(gz'\) belongs to the closure of \(\{z\}\), then one has the maps \(F_{z'}\to F_{gz'}\to F_z\), where the first one is given by \(g\), and the second one exists because every neighborhood of \(gz'\) contains \(z\).

  Conversely, let \(t\) be given. We consider the object \(Q=Z\times G\) with the diagonal operation, where \(G\) operates on itself by left multiplication. Its fibers are \(G\). Let \(g\in G\) be the image of \(1\) under \(t\colon Q_{z'}\to Q_z\). Let \(F\) be an object of \(\Top(Z,G)\) and \(a\in F_{z'}\). There are an open neighborhood \(U\) of \(z'\) and a section \(s\) of \(F\) over \(U\) with the value \(a\) at \(z'\). The space \(G\times U\) with the operation of \(G\) on the first factor is \'etale over \(Z\) by \((h,u)\mapsto hu\). In \(\Top(Z,G)\) we have two morphisms, \((h,u)\mapsto(hu,h)\) to \(Q\), and \((h,u)\mapsto h\,s(u)\) to \(F\). The point \((1,z')\) is mapped to \(1\in Q_{z'}\) and to \(a\). Its image under \(t\) is a point \((h,u)\) with \(hu=z\), and because of the first morphism we have \(h=g\). So \(g^{-1}z=u\in U\). As \(U\) can be arbitrarily small, every neighborhood of \(z'\) contains \(g^{-1}z\), and \(gz'\) lies in the closure of \(\{z\}\). The second morphism shows that \(t(a)=g\,s(g^{-1}z)\). This is the image of \(a\) under the maps in the first part of the proof.

  An automorphism of \(p_z\) corresponds to an element \(g\) for which \(gz\) and \(g^{-1}z\) lie in the closure of \(\{z\}\). Then \(gz\) and \(z\) have the same closure, and in a \(T_0\)-space \(gz=z\).
\end{proof}

On scan~52 the functor in (a) is written \(E\times_{Z'}(X,e)\) with \(X=G/H\). One has to read \(E\times_{Z'}(Z,e)\), where \(e\) is the section of \(Z'\) over \(Z\) that is defined by the class~\(H\).

Suppose that \(Z\) is a point and that \(G\) is the fundamental group, at a point \(z\), of a connected, locally connected and locally simply connected space \(T\). The \(G\)-sets are the coverings of \(T\). The object \(G/H\) is a connected covering \(X\) of \(T\) with a point \(x\) over \(z\), and \(\pi_1(X,x)=H\). A \(G\)-set over \(G/H\) is a covering of \(T\) with a morphism to \(X\), and this is the same as a covering of \(X\). So the equivalence \((B_G)_{/(G/H)}\simeq B_H\) is the theory of the coverings of \(X\), derived from that of the coverings of \(T\). He gives this interpretation on scan~51.

On scan~43 he remarks that \((Z,G)\mapsto\Top(Z,G)\) is no longer fully faithful. For example, a morphism from \(\Top(X)\) to \(B_G\) is the same as a \(G\)-torsor on \(X\) \cite[IV, 5.9~b)]{SGA4}, while there is only one continuous map from \(X\) to a point.

\section{What holds for sets, and what holds in every topos}\label{sec:vi1-sets-and-topoi}

On scan~39 a topos is defined by exactness properties and the existence of generators. He adds that many sets of equivalent exactness properties are possible, and asks how to tell whether a given list will entail all the further properties one may need. On scan~55 he notes in the margin that exactness laws in sets expressed by finite limits and arbitrary colimits should carry over to sheaves. We make this precise.

Let \(D\) be a small category. By Lemma~\ref{lem:vi1-functors-on-small-category} there is a topos \(P(D)\) such that the morphisms \(X\to P(D)\) are the diagrams \(d\colon D\to X\), for every topos \(X\). We denote by \(h_d\) the morphism that belongs to \(d\). For an object \(S\) of \(P(D)\) we put \(S(d)=h_d^*(S)\). The topos \(P(D)\) is the category of the presheaves on a category \(D^\flat\) that is obtained from \(D\) by adding finite projective limits. So every object \(S\) of \(P(D)\) is an inductive limit of finite projective limits of objects of \(D\), and \(S(d)\) is obtained from the diagram \(d\) in the same way. An arrow \(\varphi\colon S\to T\) of \(P(D)\) is a natural arrow \(\varphi(d)\colon S(d)\to T(d)\) between two such constructions. For example, let a diagram consist of arrows \(X_i\to Y\) and an arrow \(Y'\to Y\). That sums commute with base change means that a certain arrow \(\varphi(d)\), from the sum of the \(X_i\times_YY'\) to the fiber product of \(\coprod X_i\) and \(Y'\) over \(Y\), is an isomorphism.

Many properties are implications. For a set \(\Sigma\) of arrows of \(P(D)\) we consider the following statement on a topos~\(X\).

\begin{enumerate}[label=\((*)\),leftmargin=2.6em]
  \item If \(d\colon D\to X\) is a diagram for which the arrows \(\sigma(d)\), for all \(\sigma\in\Sigma\), are isomorphisms, then \(\varphi(d)\) is an isomorphism.
\end{enumerate}

\begin{theorem}\label{thm:vi1-exactness-properties}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(\varphi(d)\) is an isomorphism (a monomorphism, an epimorphism) for all diagrams of sets \(d\colon D\to\Set\), then it is one for all diagrams \(d\colon D\to X\) in all topoi~\(X\).
    \item If \((*)\) holds for sets, then it holds in every topos with enough points. If it holds in the topos of the sheaves on \(B\) for every complete Boolean algebra \(B\), then it holds in every topos.
    \item Suppose that \(\Sigma\) expresses that certain families \((z_i\to z)_{i\in I}\) of arrows of \(D^\flat\) become epimorphic. Suppose moreover that all these families are finite, or that \(D\) has countably many arrows and there are countably many families, all of them countable. If \((*)\) holds for sets, then it holds in every topos.
  \end{enumerate}
\end{theorem}
\sourcecredit{\textup{(a)}: \cite[cote~161-3, scan~55]{GrothCote161-3}. The second part of \textup{(b)} is a consequence of a theorem of Barr \cite[Theorem~4.1]{Barr1974Points}. For finite families \textup{(c)} follows from Deligne's theorem \cite[VI, 9.0]{SGA4}. For countable families it follows from a theorem of Makkai and Reyes \cite{MakkaiReyes1977} on the topoi that are defined by countable sites; see the introduction of \cite{Espindola2020}.}

\begin{proof}
  (a) \(P(D)\) is a topos of presheaves. The evaluations of presheaves are inverse image functors of points, so \(P(D)\) has enough points. A point of \(P(D)\) is a diagram \(d\) of sets, and the fiber of \(\varphi\) at this point is \(\varphi(d)\). So \(\varphi\) is an isomorphism (a monomorphism, an epimorphism) in \(P(D)\), and the functors \(h_d^*\) preserve this.

  (b) Let \(d\) be a diagram in \(X\) for which all \(\sigma(d)\) are isomorphisms. For every point \(p\) of \(X\) the arrow \(p^*(\sigma(d))=\sigma(p^*d)\) is an isomorphism, so \(p^*(\varphi(d))=\varphi(p^*d)\) is one, too. If \(X\) has enough points, \(\varphi(d)\) is an isomorphism. For an arbitrary topos \(X\) there are, by Barr's theorem, a complete Boolean algebra \(B\) and a morphism \(g\) from the topos of the sheaves on \(B\) to \(X\) for which \(g^*\) is conservative. The same argument applies to \(g\) in the place of~\(p\).

  (c) By Lemma~\ref{lem:vi1-subtopos-of-arrows} there is a subtopos \(P(D)_\Sigma\) of \(P(D)\) such that the morphisms \(X\to P(D)_\Sigma\) are the diagrams \(d\) for which the \(\sigma(d)\) are isomorphisms. So \((*)\) holds in all topoi if and only if \(\varphi\) becomes an isomorphism in \(P(D)_\Sigma\). It is therefore sufficient to prove that \(P(D)_\Sigma\) has enough points. This topos is the category of the sheaves on \(D^\flat\) for the coarsest topology such that the given families are covering families. If they are finite, then every object of \(D^\flat\) is quasi-compact, the topos is coherent, and it has enough points by Deligne's theorem.

  Suppose now that \(D\) has countably many arrows. Then \(D^\flat\) is equivalent to a category \(C\) with countably many arrows. Let \(G\) be a sheaf on \(C\), and let \(s\ne s'\) be two sections of \(G\) over an object \(x\) of \(C\). We construct a sequence
  \[
    x=x_0\longleftarrow x_1\longleftarrow x_2\longleftarrow\cdots
  \]
  in \(C\) such that \(s\) and \(s'\) have different restrictions to \(x_k\) for all \(k\), and such that the following holds: if \((z_i\to z)\) is one of the given families, and \(x_k\to z\) is an arrow, then for some \(l>k\) the composed arrow \(x_l\to z\) factors through one of the \(z_i\). For every \(k\) there are only countably many pairs that consist of a given family and an arrow \(x_k\to z\). So we can arrange that at each step one such pair is treated, for an index \(k\) that has been reached already, and that every pair is treated at some step. If \(x_l\) has been constructed, the objects \(x_l\times_zz_i\) form a covering family of \(x_l\). Since \(G\) is a sheaf, \(s\) and \(s'\) have different restrictions to one of them, and we take this one for~\(x_{l+1}\).

  The functor \(c\mapsto\colim_k\Hom(x_k,c)\) on \(C\) is left exact, and it transforms the given families into surjective families. So it defines a point \(p\) of the topos \cite[IV, 4.9.4]{SGA4}. The fiber of \(G\) at \(p\) is \(\colim_kG(x_k)\), and \(s\) and \(s'\) have different images in it. It follows that there are enough points: if \(T\) is a subobject of an object \(G'\) and \(T\ne G'\), then the two morphisms from \(G'\) to \(G'\amalg_TG'\) are different, so they are different at some point \(p\), and there \(T_p\ne G'_p\).
\end{proof}

Every set of conditions \(\Sigma\) can be brought into the form that is assumed in~(c), as one sees in the proof of Lemma~\ref{lem:vi1-subtopos-of-arrows}. So the only restriction in (c) is that certain sets are finite or countable.

By Giraud's theorem a category with the properties on scan~39 is a category of sheaves \cite[IV, 1.2]{SGA4}. The theorem therefore answers his question for the exactness properties in (a): all those that hold for sets follow from Giraud's. For an implication one cannot always argue with sets. In the topos of the sheaves on a complete Boolean algebra every subobject has a complement, and every epimorphism has a section. So by (b) one can use classical logic and the axiom of choice in order to deduce from the conditions on the \(\sigma(d)\) that \(\varphi(d)\) is an isomorphism, but not everything that is true for sets.

\begin{counterexample}\label{ce:vi1-uncountable-quotient}
  Let \(S\) be an uncountable set. We consider families of opens \(V_{n,s}\) of a topos, with \(n\in\mathbb N\) and \(s\in S\), such that
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item for every \(n\) the opens \(V_{n,s}\) with \(s\in S\) are disjoint, and they cover \(e\);
    \item for every \(s\) the opens \(V_{n,s}\) with \(n\in\mathbb N\) cover~\(e\).
  \end{enumerate}
  For sets there is no such family. Indeed, for every \(n\) there would be exactly one \(s\) with \(V_{n,s}\ne\varnothing\), and every \(s\) would occur, so that one had a map from \(\mathbb N\) onto \(S\). In sets, therefore, \textup{(i)} and \textup{(ii)} force \(\varnothing\to e\) to be an isomorphism. But there is a topos \(E\) with such a family in which \(\varnothing\ne e\).
\end{counterexample}

\begin{proof}
  Let \(T\) be the set of the finite sequences of elements of \(S\), where \(t'\le t\) if \(t'\) is a continuation of \(t\). We take the topology on the ordered set \(T\) for which a sieve \(R\) of \(t\) is covering if every \(t'\le t\) has a continuation in \(R\). Let \(E\) be the topos of the sheaves. The empty sieve is not covering, so \(\varnothing\ne e\). Let \(V_{n,s}\) be the open of \(E\) that belongs to the sieve of the sequences with more than \(n\) terms whose \(n\)-th term is \(s\), where we count the terms from~\(0\). For fixed \(n\) these sieves are disjoint, and every sequence has a continuation with more than \(n\) terms. For fixed \(s\) every sequence \(t\) has a continuation in which \(s\) occurs, for instance the one that is obtained by adding \(s\) at the end. So (i) and (ii) are satisfied.
\end{proof}

In this topos \(\coprod_{n\in\mathbb N}e=\coprod_{n,s}V_{n,s}\), and the projections \(V_{n,s}\to e\) define an epimorphism from the constant object \(\mathbb N\) to the constant object \(S\). For the same reason \(E\) has no point. The topos that represents the surjective maps from \(\mathbb N\) to \(S\) is used by Joyal and Tierney \cite[V.3]{JoyalTierney1984}; there is an elementary description in \cite[Section on locales]{Blechschmidt2021}. The example that is given in SGA~4 of a nonempty topos without points, which is due to Deligne, consists of sheaves on the measurable sets modulo sets of measure zero \cite[IV, 7.4]{SGA4}.

\section{Sites and the associated sheaf}\label{sec:vi1-sites}

Scans~53--55 are the plan of a lecture on sites. Its five theorems are the main theorems of the theory: the existence of the associated sheaf (Theorem~1, \cite[II, 3.4]{SGA4}); a family is covering if and only if it becomes epimorphic for the sheaves (Theorem~2, \cite[II, 4.4]{SGA4}); Giraud's theorem that the topologies on \(C\) correspond to the full subcategories of \(\widehat C\) whose inclusion functor has a left exact left adjoint (Theorem~3, \cite[II, 5.5]{SGA4}); the comparison lemma (Theorem~4, \cite[III, 4.1]{SGA4}); and Giraud's characterization of topoi (Theorem~5, \cite[IV, 1.2]{SGA4}). For the topologies that are defined by a family of presheaves or generated by a family of sieves see \cite[II, 2.2, 2.3]{SGA4}. In the margin of scan~55 he notes that the limit which defines \(LF\) has to be taken over a small set, and that one should not restrict to small sites, since a topos itself should be an admissible site. This leads to the \(\mathcal U\)-sites of \cite[II, 3.0.2]{SGA4}.

For a presheaf \(F\) on a category \(C\) with a topology and an object \(x\) of \(C\) let \(LF(x)=\colim_R\Hom(R,F)\), where \(R\) runs through the covering sieves of~\(x\).

\begin{proposition}\label{prop:vi1-associated-sheaf}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(L\) is left exact, and \(LF\) is separated for every presheaf \(F\). The morphism \(F\to LF\) is a monomorphism if and only if \(F\) is separated, and then \(LF\) is a sheaf. It is an isomorphism if and only if \(F\) is a sheaf. So \(LLF\) is the sheaf associated to~\(F\).
    \item A sieve \(R\) of \(x\) is covering if and only if the associated sheaves of \(R\) and of \(x\) are isomorphic by the morphism that is induced by the inclusion. So the category of the sheaves, as a full subcategory of the category of presheaves, determines the topology.
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-3, scans~54--55]{GrothCote161-3}. \textup{(a)} is \cite[II, 3.2, 3.4]{SGA4}. For \textup{(b)} see \cite[II, 4.4, 5.5]{SGA4}.}

\begin{proof}
  For (a) see the source. (b) If \(R\) is covering, then \(\Hom(x,G)\to\Hom(R,G)\) is bijective for every sheaf \(G\), and so the associated sheaves are isomorphic. Conversely, suppose that they are isomorphic. The image of the identity of \(x\) in the associated sheaf of \(x\) comes from the associated sheaf of \(R\). So there is a covering sieve of \(x\) such that for every arrow \(y\to x\) in it the image of this arrow in the associated sheaf of \(x\) is the image of an element of \(R(y)\). Two arrows \(y\to x\) that have the same image in the associated sheaf of \(x\) become equal on the arrows of a covering sieve of \(y\). Hence the arrow \(y\to x\) belongs to \(R\) after composition with the arrows of a covering sieve of~\(y\). It follows that \(R\) is covering.
\end{proof}

On scan~55 the criterion for sheaves and for separated presheaves is written with the words injective and bijective in the wrong order, and on scan~53 the limit that gives \(\Hom(R,F)\) has to be taken over the objects of \(R\), and not over those of~\(F\).

\section{Open and closed embeddings}\label{sec:vi1-embeddings}

The first problem on scan~78 of cote~19 is the definition and the study of the ``immersions'' of topoi. The word is used there for the morphisms that come from a locally closed part, and he asks whether they are characterized by the condition that \(f_*\) is fully faithful. The answer in the margin is no. In SGA~4 a morphism \(f\colon F\to E\) for which \(f_*\) is fully faithful is called an \emph{embedding}, and \(F\) is then equivalent to a subtopos of \(E\), the essential image of \(f_*\) \cite[IV, 9.1.1, 9.1.2]{SGA4}. An embedding need not come from a locally closed part. For every part \(A\) of a topological space \(X\) the morphism \(\Top(A)\to\Top(X)\) is an embedding, for example for the rational numbers in the real line.

He asks further how far \(f\) determines the part from which it comes, and whether an equivalence between two embeddings is unique. First fix the target in the category of topoi. For embeddings \(f\colon F\to E\) and \(f'\colon F'\to E\), a pair \((g,\alpha)\) with \(g\colon F\to F'\) and \(\alpha\colon f'g\simeq f\), if it exists, is unique up to unique isomorphism over \(E\). In fact for a second pair \((h,\beta)\) the isomorphism \(\beta^{-1}\alpha\) lifts uniquely to \(g\simeq h\) by full faithfulness of composition with \(f'\) \cite[IV, Proposition~9.1.4]{SGA4}. The qualification about the comparisons matters. Take both embeddings and the equivalence to be the identity on the topos of sets with an action of the group of order two. Action by the nonidentity element is a natural automorphism of the identity functor, nontrivial on the regular action. It cannot preserve the identity comparison. We use only the forward implication of the embedding criterion. For the converse in Exercise~9.1.6(c) see Correction~\ref{corr:vi1-fully-faithful-not-embedding}.

On scan~78 the inserted word means target \cite[cote~19, question~1]{GrothCote19}. GPT-6.2 Astra (OpenAI, ChatGPT Work, max) notes the uncertainty about the arrowheads. The second triangle has a common target for the \emph{inverse image functors} \(f^*,{f'}^*\). In geometric notation these are two embeddings \(f\colon F\to E\) and \(f'\colon F\to E'\) of the same topos, and an equivalence \(G\colon E'\to E\) with \(Gf'\simeq f\). The arrow \(g\) drawn on the sheet is \(G^*\colon E\to E'\), so that \({f'}^*g\simeq f^*\). Then \(g\) is not determined by \(f\) and \(f'\). For example, let \(F\) be a point, let \(E=E'\) be the topos of a discrete space with three points, and let \(f=f'\) be one of these points. Then \(g\) can be the identity or the interchange of the two other points.

For his criteria we use that a subtopos is determined by the arrows that become isomorphisms in it.

\begin{lemma}\label{lem:vi1-subtopos-determined}
  Let \(f\colon F\to E\) be an embedding, and let \(W\) be the class of the arrows of \(E\) that \(f^*\) transforms into isomorphisms. An object \(G\) of \(E\) belongs to the essential image of \(f_*\) if and only if \(\Hom(X,G)\to\Hom(X',G)\) is bijective for every arrow \(X'\to X\) in \(W\). The class \(W\) is determined by the monomorphisms \(T\to X\) in \(W\) for which \(X\) belongs to a given generating family of~\(E\).
\end{lemma}

\begin{proof}
  The condition is necessary, because \(\Hom(X,f_*(Y))=\Hom(f^*(X),Y)\). Suppose that it is satisfied, and let \(\eta\colon G\to f_*f^*(G)\) be the adjunction morphism. Since \(f^*f_*\) is isomorphic to the identity, \(\eta\) belongs to \(W\). So there is an arrow \(r\) with \(r\eta=\id\). As \(\eta r\eta=\eta\), and \(f_*f^*(G)\) satisfies the condition, we have \(\eta r=\id\). The last statement was shown in the proof of Lemma~\ref{lem:vi1-subtopos-of-arrows}: an arrow \(X'\to X\) belongs to \(W\) if and only if the monomorphisms \(X'\to X'\times_XX'\) and \(\operatorname{Im}(X')\to X\) do, and a monomorphism \(T\to X\) belongs to \(W\) if and only if the monomorphisms \(T\times_XV\to V\) do, for all arrows \(V\to X\) from objects of the generating family.
\end{proof}

An embedding is \emph{open} if it is isomorphic to the localization morphism \(E_{/U}\to E\) for an open \(U\) of \(E\). For an open embedding \(f^*\) commutes with all projective limits. He asks whether this property and the full faithfulness of \(f_*\) characterize the open embeddings, and gives a negative answer in the margin. The simplest counterexample is the closed point in the space \(D\) of Proposition~\ref{prop:vi1-space-from-topos}(e). Its smallest neighborhood is \(D\), so its fiber functor is \(F\mapsto F(D)\) \cite[IV, Exercise~7.6~b)]{SGA4}. In connection with the second problem he notes that one should look at the case in which \(f^*\) commutes with the internal \(\uHom\). This is what is missing in the criterion.

\begin{theorem}\label{thm:vi1-open-embeddings}
  For an embedding \(f\colon F\to E\) the following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(f\) is open.
    \item \(f^*\) commutes with projective limits, and \(f^*\uHom(X,Y)\to\uHom(f^*X,f^*Y)\) is an isomorphism for all \(X,Y\in E\).
    \item \(f^*\) has a left adjoint \(f_!\), and \(f_!f^*(X)\to f_!(e)\times X\) is an isomorphism for all \(X\in E\).
  \end{enumerate}
\end{theorem}
\sourcecredit{Answer to a question in \cite[cote~19, scan~78]{GrothCote19}. For the properties of open embeddings see \cite[IV, 9.2.4]{SGA4}. Other conditions under which an embedding is open, if \(f^*\) commutes with projective limits, are given by Borceux and Korostenski~\cite{BorceuxKorostenski1991}.}

\begin{proof}
  For an open embedding \(f^*\) is the functor \(X\mapsto X\times U\), and (ii) is clear. Suppose (ii). A functor between topoi that commutes with inductive and projective limits has a left adjoint \cite[IV, 7.6~a)]{SGA4}. For \(Z\in F\) and \(X,Y\in E\) we have
  \[
    \begin{aligned}
      \Hom(f_!(Z\times f^*X),Y)&=\Hom(Z,\uHom(f^*X,f^*Y))\\
      &=\Hom(Z,f^*\uHom(X,Y))=\Hom(f_!(Z)\times X,Y).
    \end{aligned}
  \]
  So \(f_!(Z\times f^*X)=f_!(Z)\times X\), and for \(Z=e\) this is (iii).

  Suppose (iii), and let \(S=f_!(e)\). As \(f_*\) is fully faithful, so is \(f_!\) \cite[I, 5.7~a)]{SGA4}. So \(f^*(S)=e\), and the adjunction morphism \(f_!f^*(S)\to S\) is an isomorphism. We apply (iii) to \(X=S\) and obtain an isomorphism \(S\to S\times S\) whose two components are isomorphisms. So the projections \(S\times S\to S\) are isomorphisms. This means that \(S\to e\) is a monomorphism, and \(S\) is an open of \(E\). If \(u\) is an arrow of \(E\) and \(f^*(u)\) is an isomorphism, then so is \(S\times u=f_!f^*(u)\). Conversely, if \(S\times u\) is an isomorphism, then so is \(f^*(S\times u)=f^*(u)\). So \(f^*\) and \(X\mapsto X\times S\) transform the same arrows into isomorphisms, and by Lemma~\ref{lem:vi1-subtopos-determined} the subtopos \(F\) is the open subtopos that belongs to~\(S\).
\end{proof}

For an open \(U\) of \(E\) the objects \(G\) with \(G\times U=U\) form a subtopos of \(E\), the \emph{closed} subtopos that is complementary to \(U\) \cite[IV, 9.3.4, 9.3.5]{SGA4}. If \(f\) is the embedding of a closed subtopos, then \(G\to f_*f^*(G)\) is an epimorphism for every abelian group \(G\) of \(E\). For a proper closed subtopos the empty sheaf fails this test, as he remarks. Indeed its image under \(f_*f^*\) is \(U\ne\varnothing\). He asks whether, conversely, an embedding with this property is closed. For topological spaces it is. In general one has to use abelian sheaves on all objects of~\(E\).

For an object \(X\) of a topos we denote by \(\Z^{(X)}\) the free abelian group that is generated by \(X\). We say that the diagonal of \(X\) has a complement if \(X\times X\) is the sum of the diagonal and another subobject. Such objects are also called decidable.

\begin{theorem}\label{thm:vi1-closed-embeddings}
  Let \(f\colon F\to E\) be an embedding.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(f\) is closed, then for every object \(X\) of \(E\) and every abelian group \(G\) of \(E_{/X}\) the morphism \(G\to f_{X*}f_X^*(G)\) is an epimorphism.
    \item Conversely, if this is true for all objects \(X\) of a generating family of \(E\), then \(f\) is closed.
    \item Suppose that \(E\) has a generating family of objects whose diagonals have complements, for example that \(E\) is generated by its opens. If \(G\to f_*f^*(G)\) is an epimorphism for every abelian group \(G\) of \(E\), then \(f\) is closed.
  \end{enumerate}
\end{theorem}
\sourcecredit{Answer to a question in \cite[cote~19, scan~78]{GrothCote19}. \textup{(a)} follows from \cite[IV, 9.4.1~b)]{SGA4}. We did not find \textup{(b)} and \textup{(c)} in the literature.}

\begin{proof}
  (a) If \(F\) is the closed subtopos that is complementary to \(U\), then \(f_X\) is the closed embedding that is complementary to the open \(U\times X\) of \(E_{/X}\). The morphism \(G\to f_{X*}f_X^*(G)\) is an epimorphism if \(G\times U\to U\times X\) is an epimorphism \cite[IV, 9.4.1~b)]{SGA4}, and this is the case because \(G\) has the section~\(0\).

  Let \(f\) be an arbitrary embedding. The object \(U=f_*(\varnothing)\) is an open of \(E\). For an object \(V\) of \(E\) there is an arrow \(V\to U\) if and only if \(f^*(V)=\varnothing\). Let \(i\) be the embedding of the closed subtopos that is complementary to \(U\). For \(G\) in the image of \(f_*\) there is exactly one arrow from any object over \(U\) to \(G\), so \(G\times U=U\). So \(F\) is contained in the closed subtopos, and by Lemma~\ref{lem:vi1-subtopos-determined} it is equal to it if \(i^*\) transforms into an isomorphism every monomorphism \(T\to X\) for which \(f^*(T)=f^*(X)\), where \(X\) runs through a generating family. As \(i^*(U)=\varnothing\), it is sufficient to prove that \(X=T\cup(U\times X)\).

  Suppose that the diagonal of \(X\) has a complement, that \(T\) is a subobject of \(X\) with \(f^*(T)=f^*(X)\), and that \(G\to f_*f^*(G)\) is an epimorphism for the group \(G=\Z^{(T)}\). We show that \(X=T\cup(U\times X)\). One has \(f^*(G)=\Z^{(f^*X)}\). The canonical arrow from \(f^*(X)\) to this group is a section of \(f_*f^*(G)\) over \(X\). By assumption there are an epimorphic family of arrows \(v\colon V\to X\) and for each of them a section \(\sum n_i[t_i]\) of \(G\) over \(V\), with \(n_i\in\Z\) and \(t_i\colon V\to T\), such that
  \begin{equation}\label{eq:vi1-lifted-section}
    \sum n_i[f^*(t_i)]=[f^*(v)]
  \end{equation}
  as sections of \(\Z^{(f^*X)}\) over \(f^*(V)\). Let \(K_i\) be the kernel of the arrows \(t_i\) and \(v\) from \(V\) to \(X\), and let \(K\) be the union of the \(K_i\). The restriction of \(v\) to \(K\) has its values in \(T\). The \(K_i\) are inverse images of the diagonal of \(X\), so they have complements, and \(V\) is the sum of \(K\) and a subobject \(K'\). Over \(f^*(K')\) the section \(f^*(v)\) is disjoint from all \(f^*(t_i)\). So there is a homomorphism from \(\Z^{(f^*X)}\) to the constant group \(\Z\) over \(f^*(K')\) that has the value \(1\) on \(f^*(v)\) and the value \(0\) on all sections that are disjoint from \(f^*(v)\). If we apply it to \eqref{eq:vi1-lifted-section}, we see that \(0=1\) in \(\Z\) over \(f^*(K')\). So \(f^*(K')=\varnothing\), and there is an arrow \(K'\to U\). Hence \(X\) is covered by \(T\) and \(U\times X\).

  This proves (c). For an open \(X\) of \(E\) the diagonal is an isomorphism. For (b) we apply the same argument to the embedding \(f_X\) and to the final object \(X\) of \(E_{/X}\), whose diagonal is an isomorphism. One has \(f_{X*}(\varnothing)=U\times X\).
\end{proof}

By (c) the criterion on scan~78 is right for the topoi \(\Top(X)\), for the topoi \(\Top(Z,G)\), and for the \'etale topos of a scheme \(X\). The topos \(\Top(Z,G)\) is generated by the objects \(G\times U\) in the proof of Proposition~\ref{prop:vi1-points-automorphisms-slices}(b), with \(U\) open in \(Z\). The product of \(G\times U\) with itself consists of the \((h,u,h',u')\) with \(hu=h'u'\), and the diagonal is the part \(h=h'\), which is open and closed. The \'etale topos of \(X\) is generated by the \'etale \(X\)-schemes that are separated over \(X\), and for these the diagonal is open and closed.

\begin{counterexample}\label{ce:vi1-idempotent-topos}
  Let \(E\) be the category of the pairs \((A,w)\) where \(A\) is a set and \(w\colon A\to A\) is a map with \(w^2=w\). For a set \(S\) let \(f_*(S)=(S,\id)\). Then \(f_*\) is the direct image functor of an embedding \(f\colon\Set\to E\) with the following properties: \(f^*\) commutes with all projective limits, and \(G\to f_*f^*(G)\) is an epimorphism for \emph{every} object \(G\) of \(E\). But \(f\) is neither open nor closed.
\end{counterexample}

\begin{proof}
  \(E\) is the category of presheaves on a category with two objects (see Proposition~\ref{prop:vi1-biinfinite-adjoints}(b)). A map \(\varphi\colon A\to S\) with \(\varphi w=\varphi\) is determined by its restriction to \(w(A)\), which can be any map. A map \(\psi\colon S\to A\) with \(w\psi=\psi\) is a map from \(S\) to \(w(A)\). So the functor \(f^*(A,w)=w(A)\) is left adjoint and right adjoint to \(f_*\), and it commutes with all limits. One has \(f^*f_*(S)=S\). The adjunction morphism \(G\to f_*f^*(G)\) is the map \(w\colon A\to w(A)\), which is surjective. The only opens of \(E\) are \(\varnothing\) and \(e\). So the only open or closed subtopoi are \(E\) and the empty topos.
\end{proof}

This is the presheaf topos of the five-arrow category on scan~80. For the bijection on scan~82 see Correction~\ref{corr:vi1-idempotent} and the discussion that follows it. The point \(f\) is dense in \(E\), since it lies in no closed subtopos except \(E\), and nevertheless \(G\to f_*f^*(G)\) is an epimorphism, as it is for the abelian sheaves at a closed point of a space.

\emph{Two global truth values.} This example also explains the use of \(\Omega\) in Theorem~\ref{thm:vi1-codense-topos}. In the category of sets Lawvere obtains characteristic functions with values in \(1+1\) by proving that every subset has a complement \cite[Theorem~5 and its proof, pp.~22--25]{LawvereETCSLong}. McLarty distinguishes the early use of this coproduct from the subsequent role of the subobject classifier in the construction of partial map classifiers \cite[pp.~360--362, especially p.~361 n.~9]{McLartyHistory}.

Codex describes the classifier in \(E\) as follows. Its underlying set is \(\{0,m,1\}\), with \(0,1\) fixed and \(m\) sent to \(1\). Given a stable subset \(U\subset A\), send \(x\) to \(1\) if \(x\in U\), to \(m\) if \(x\notin U\) but \(w(x)\in U\), and to \(0\) otherwise. This commutes with the idempotents. Conversely any such morphism with true fiber \(U\) must send \(w(x)\) to a fixed value, determined by membership in \(U\). This forces the three cases. Only \(0,1\) are global elements. For the use of this distinction in Hora's construction see \hyperlink{viahorasieve}{the nerve of an open} in Section~\ref{sec:vi1-open-subtopoi}.

\emph{The two tests on scan~78.} Take \(X=\{a,b\}\) with both elements sent to \(a\). The singleton \(\{a\}\) is stable, and its characteristic morphism has value \(m\) at \(b\). Its complement is not stable. The comparison for internal Hom in Theorem~\ref{thm:vi1-open-embeddings} takes the form
\[
  f^*(\Omega^X)=\Hom_E(X,\Omega)
  \longrightarrow \Hom_{\Set}(f^*X,f^*\Omega).
\]
Indeed \(f^*\) takes global elements. The three stable subsets \(\varnothing,\{a\},X\) restrict to just two subsets of \(\{a\}\). The last two have the same image.

For the other test, the abelian groups of \(E\) all have epimorphic units. But in \(E_{/X}\) take the group with fiber \(\Z/2\) at \(a\) and zero at \(b\), with idempotent the identity over \(a\) and the zero homomorphism from the fiber at \(b\) to the fiber at \(a\). The inverse image at \(f_X\) takes the fixed elements over \(a\). The right adjoint sends a group \(H\) to \(X\times f_*H\) over \(X\), by adjunction. Thus the unit on the fiber at \(b\) is \(0\to\Z/2\). Epimorphisms here are pointwise surjections, and \(X\) generates \(E\) since a map out of \(X\) is specified freely by the image of \(b\). Thus this one slice detects the failure of the condition in Theorem~\ref{thm:vi1-closed-embeddings}(b). To see why this generator does not serve in \textup{(c)}, observe that \((b,a)\) is off the diagonal but goes to \((a,a)\) under the idempotent.

Johnstone calls an embedding \emph{persistent} if \(G\to f_*f^*(G)\) is an epimorphism for every object \(G\) of~\(E\). This is the case if and only if the subtopos is stable under subobjects in \(E\), and also if and only if it is stable under finite sums and under quotients \cite[Theorem~2.1]{Johnstone1996}. A closed subtopos that is different from \(E\) is not persistent, since the empty sheaf does not belong to it. In the counterexample \(f^*\) is even left adjoint and right adjoint to \(f_*\). The embeddings of this kind correspond to the idempotent endomorphisms of the identity functor of \(E\) \cite[Theorem~1.3]{Johnstone1996}. Here it is the endomorphism that is given by \(w\) on \((A,w)\).

\section{Properties of the inverse and of the direct image}\label{sec:vi1-direct-inverse-images}

Let \(f\colon F\to E\) be a morphism of topoi. The functor \(f^*\) commutes with inductive limits and with finite projective limits. So it preserves every structure that can be defined by such limits, for example groups, modules, bialgebras and torsors, and it commutes with the construction of free modules and of tensor products. The functor \(f_*\) commutes with projective limits, and in general not with inductive limits. It preserves groups, rings and modules, but not the other structures and constructions. Grothendieck explains this on a typed page \cite[cote~123, scan~40]{GrothCote123}, with additions by hand, which is a draft of \cite[IV, 3.1.2, 3.1.3]{SGA4}. The page does not contain examples. One finds them all on one of the simplest topoi that are not topoi of spaces.

\begin{example}\label{ex:vi1-direct-image-structures}
  Let \(F\) be the topos of the sets with an operation of a group \(\Gamma=\{1,\sigma\}\) with two elements, let \(E\) be the topos of sets, and let \(f_*(X)=X^\Gamma\) be the set of the fixed points.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \emph{Epimorphisms and torsors.} Let \(P\) be the set \(\Gamma\) on which \(\Gamma\) operates by translations. It is a torsor under the constant group \(\Gamma\), and \(P\to e\) is an epimorphism. But \(f_*(P)\) is empty.
    \item \emph{Free modules.} The free abelian group on \(P\) is \(\Z[\Gamma]\), and \(f_*(\Z[\Gamma])=\Z(1+\sigma)\). The free abelian group on \(f_*(P)=\varnothing\) is zero.
    \item \emph{Tensor products.} Let \(M\) be the group \(\Z\) on which \(\sigma\) operates by multiplication with \(-1\). Then \(f_*(M)=0\), but \(M\otimes M\) is \(\Z\) with the trivial operation, and \(f_*(M\otimes M)=\Z\).
    \item \emph{Bialgebras.} Let \(C=\Z[a]/(a^3-1)\) be the group ring of a cyclic group of order \(3\), with \(\sigma(a)=a^2\) and with the comultiplication \(\Delta(a)=a\otimes a\). The ring \(f_*(C)\) has the basis \(1\), \(s=a+a^2\). The image of \(f_*(C)\otimes f_*(C)\) in \(C\otimes C\) has the basis \(1\otimes1\), \(1\otimes s\), \(s\otimes1\), \(s\otimes s\), and it does not contain \(\Delta(s)=a\otimes a+a^2\otimes a^2\). So \(\Delta\) does not define a comultiplication on~\(f_*(C)\).
  \end{enumerate}
\end{example}

On the same page he adds that for every functor between two topoi one should find all its exactness properties and its adjoints, in order to understand its geometric nature. The problems 2, 3, and 5 on scans~78 and~79 of cote~19 are of this kind. They concern morphisms \(f\colon F\to E\) that need not be embeddings. We take them one after the other.

\subsection*{When \(f^*\) commutes with projective limits}

This is the case if and only if \(f^*\) has a left adjoint \(f_!\) \cite[IV, 7.6~a)]{SGA4}, and he answers affirmatively in the margin. He asks how far the localization morphisms \(E_{/S}\to E\) are typical. They are not, he notes, because of the essential points: if \(x\) is a point of a \(T_0\)-space with the smallest neighborhood \(O_x\), then the functor \(f_!\) for this point is \(M\mapsto\coprod_MO_x\), and the point is not a localization morphism if \(O_x\ne\{x\}\).

\begin{theorem}\label{thm:vi1-localizations}
  Let \(f\colon F\to E\) be a morphism of topoi for which \(f_!\) exists.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(f^*\) commutes with the internal \(\uHom\) if and only if \(f_!(Z\times f^*X)\to f_!(Z)\times X\) is an isomorphism for all \(Z\in F\) and \(X\in E\).
    \item The functors \(f_X^*\) commute with the internal \(\uHom\) for all \(X\in E\) if and only if
    \begin{equation}\label{eq:vi1-frobenius}
      f_!(Z\times_{f^*X}f^*X')\longrightarrow f_!(Z)\times_XX'
    \end{equation}
    is an isomorphism for all arrows \(X'\to X\) of \(E\) and \(Z\to f^*X\) of~\(F\).
    \item \(f\) is isomorphic to a localization morphism \(E_{/S}\to E\) if and only if the condition in \textup{(b)} is satisfied and \(f_!\) is conservative. Then \(S=f_!(e)\).
  \end{enumerate}
\end{theorem}
\sourcecredit{\textup{(a)} and \textup{(b)} are due to Barr and Par\'e \cite[Theorems~2, 5, 6]{BarrPare1980}, for morphisms to a base topos. \textup{(c)} is due to Lurie, for \(\infty\)-topoi \cite[6.3.5.11]{LurieHTT}.}

\begin{proof}
  (a) For \(Y\in E\) one has \(\Hom(f_!(Z\times f^*X),Y)=\Hom(Z,\uHom(f^*X,f^*Y))\) and \(\Hom(f_!(Z)\times X,Y)=\Hom(Z,f^*\uHom(X,Y))\). (b) is (a) for the morphisms \(f_X\), because \(f_{X!}\) carries \(Z\to f^*X\) to \(f_!(Z)\to f_!f^*X\to X\).

  (c) For a localization morphism \(f_!\) is the functor that forgets the arrow to \(S\). It commutes with fiber products and is conservative, and so the conditions are satisfied. Conversely, let \(S=f_!(e)\), and let \(g^*\colon E_{/S}\to F\) be the functor
  \[
    (X\to S)\longmapsto f^*(X)\times_{f^*(S)}e,
  \]
  where \(e\to f^*(S)\) is the adjunction morphism. It has the left adjoint \(g_!(Z)=(f_!(Z)\to S)\). By \eqref{eq:vi1-frobenius} we have \(g_!g^*(X)=f_!(e)\times_SX=X\), so the adjunction morphism \(g_!g^*\to\id\) is an isomorphism. Then \(g_!\) transforms the adjunction morphism \(\id\to g^*g_!\) into an isomorphism. As \(g_!\) is conservative, this morphism is an isomorphism itself, and \(g_!\) is an equivalence from \(F\) to \(E_{/S}\). The functor \(X\mapsto f^*(X)\) corresponds to \(X\mapsto X\times S\).
\end{proof}

If \(E=\Set\), the conditions in (a) and (b) are satisfied for every \(f\) for which \(f_!\) exists. Then \(F\) is a \emph{locally connected} topos, and \(f_!(Z)\) is the set of the connected components of \(Z\). In general the morphisms with the property in (b) are called locally connected. The condition in (b) is stronger than that in (a), and Garner and Streicher give examples which show this \cite{GarnerStreicher2021}. For embeddings the two conditions are equivalent, by Theorem~\ref{thm:vi1-open-embeddings}.

\subsection*{When \(f^*\) is fully faithful}

If \(E=\Set\), this is the case if and only if \(F\) is connected and not empty \cite[IV, 4.3.5]{SGA4}. For continuous maps there is the following sufficient condition.

\begin{proposition}\label{prop:vi1-connected-fibres}
  Let \(f\colon X\to Y\) be a surjective continuous map with connected fibers, and suppose that the topology of \(Y\) is the quotient topology, for example that \(f\) is open or closed. Then \(f^*\colon\Top(Y)\to\Top(X)\) is fully faithful.
\end{proposition}
\sourcecredit{Known; compare \cite[cote~19, scan~79]{GrothCote19}.}

\begin{proof}
  We have to show that \(F(V)\to\Gamma(f^{-1}(V),f^*F)\) is bijective for every sheaf \(F\) on \(Y\) and every open set \(V\) of \(Y\). The restriction of \(f^*F\) to the fiber over a point \(y\) is the constant sheaf with the value \(F_y\). So a section \(s\) over \(f^{-1}(V)\) is constant on the fibers, and it is given by elements \(t(y)\in F_y\) for \(y\in V\). In particular the map is injective. Let \(y_0\in V\), and let \(\sigma\) be a section of \(F\) over a neighborhood \(W\) of \(y_0\) with the value \(t(y_0)\) at \(y_0\). The set of the points of \(f^{-1}(W)\) at which \(s\) and \(f^*(\sigma)\) are equal is open, and it is the inverse image of the set of the \(y\in W\) with \(t(y)=\sigma_y\). So this set is open in \(Y\). Hence \(t\) is a section of \(F\) over~\(V\).
\end{proof}

\subsection*{When \(f_*\) commutes with inductive limits}

In \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/19/\#s79}{problem~3 on scan~79} Grothendieck asks which inductive limits \(f_*\) preserves. The transcription reads \emph{quelc.}\ (arbitrary), then \emph{certaines} in brackets. The first abbreviation is difficult to read. We treat arbitrary inductive limits first and filtered ones as a particular case below. On the same lines he asks about preserving epimorphisms and adds a question about epimorphic families.

\begin{proposition}\label{prop:vi1-exact-direct-image}
  For a morphism of topoi \(f\colon F\to E\) the following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(f_*\) commutes with small inductive limits.
    \item \(f_*\) transforms epimorphic families, including the empty one, into epimorphic families.
    \item There is a morphism of topoi \(h\colon E\to F\) with \(h^*=f_*\).
    \item \(f_*\) has a right adjoint.
  \end{enumerate}
  If \(E=\Set\) and \(F=\Top(X)\), then these conditions are satisfied if and only if \(X\) has a point whose only neighborhood is~\(X\).
\end{proposition}
\sourcecredit{Answer to a question in \cite[cote~19, scan~79]{GrothCote19}; well known.}

\begin{proof}
  If \((Y_i\to Y)\) is an epimorphic family, then \(Y\) is the cokernel of the double arrow \(\coprod Y_i\times_YY_j\rightrightarrows\coprod Y_i\). As \(f_*\) commutes with fiber products, (i) implies (ii). If (ii) is satisfied, then \(f_*\) is left exact and transforms the covering families for the canonical topology of \(F\) into covering families, so (iii) follows from \cite[IV, 4.9.4]{SGA4}. One can see the right adjoint directly. For \(T\in E\), the presheaf
  \(Y\mapsto\Hom_E(f_*Y,T)\) on \(F\) is a sheaf for the canonical topology. Indeed the images of a covering family cover by (ii), and the images of its pairwise fiber products are their pairwise fiber products. A compatible family of maps to \(T\) therefore glues uniquely. This sheaf is representable \cite[IV, Theorem~1.2(iii)]{SGA4}. The representing objects give (iv), which implies (i) by adjunction. Conversely (iii) gives (iv) with right adjoint \(h_*\).

  Let \(F=\Top(X)\), so that \(f_*\) is the functor of the global sections. If \(x\) is a point whose only neighborhood is \(X\), then \(f_*(G)=G_x\). Conversely suppose (ii). The family of all open sets \(U\ne X\) is not covering, because none of them has a global section. So there is a point \(x\) that lies in none of them.
\end{proof}

For example, \(X\) can be the spectrum of a local ring. Its closed point has no proper open neighborhood.

\smallskip
\noindent\hypertarget{viaepifamilies}{\emph{From single epimorphisms to families.}}
An epimorphic family amounts to an epimorphism from a sum. What must one add to preservation of single epimorphisms? It suffices, and is necessary, that the unit \(U\to f_*f^*U\) be invertible for every \(U=\coprod_{i\in I}1_E\), including \(I=\varnothing\). Necessity follows from (i) since both functors then preserve sums and final objects. For sufficiency, map \(\coprod_i Y_i\) to \(f^*U\) by the indices. Its pullback over the \(i\)-th summand is \(Y_i\). Applying \(f_*\) preserves these squares and gives a map to \(U\) whose fibers over the summands are the \(f_*Y_i\). Since sums are disjoint and universal \cite[IV, 1.1.2 and Theorem~1.2]{SGA4}, this exhibits \(f_*(\coprod_iY_i)\) as \(\coprod_i f_*Y_i\). Apply preservation of epimorphisms to \(\coprod_iY_i\to Y\).

In particular, for a connected morphism (\(f^*\) fully faithful) it suffices to check single epimorphisms. Connectedness alone does not suffice. For a nontrivial group \(G\) the inverse image from sets to \(G\)-sets gives the trivial action and is fully faithful, but the epimorphism \(G\to1\) from the regular orbit has no fixed point over the point of \(1\). Conversely, global sections on the discrete two-point space take a pair of surjections to their product, a surjection. The two singleton opens cover and neither has a global section.

\smallskip
\noindent\hypertarget{vialocalmaps}{\emph{Local morphisms.}}
Suppose \(f^*\dashv f_*\dashv R\). For \(Z,T\in E\) the bijections
\[
 \Hom_E(Z,f_*RT)\simeq\Hom_F(f^*Z,RT)
 \simeq\Hom_E(f_*f^*Z,T)
\]
carry postcomposition by the counit \(f_*RT\to T\) to precomposition by \(Z\to f_*f^*Z\), by the two adjunction formulas. Thus \(R\) is fully faithful exactly when \(f\) is connected. Over \(\Set\) the coproduct argument above gives connectedness automatically, since every set is a sum of points. Over a general base consider Counterexample~\ref{ce:vi1-idempotent-topos}. There \(R\) takes an idempotent to its image and fails to be faithful. The identity of a two-element set with constant idempotent and the idempotent itself agree on its image.

The connected case here gives the local morphisms of Johnstone and Moerdijk \cite{JohnstoneMoerdijk1989}. See \cite[Definition~1.1 and the paragraph following the examples]{AwodeyBirkedalLocal}, where boundedness is required for elementary topoi. In our setting the sum of a small generating family of \(F\) gives a bound. Every object is covered by a sum of generators with repetitions, and such a sum embeds in the product of the bound with \(f^*\) of the corresponding sum of copies of \(1_E\).

For another example consider the category of arrows \(A\to B\) of sets. Write \(t,s\) for evaluation at target and source and \(d\) for the identity-arrow functor. Commutative squares give
\[
 t\dashv d\dashv s\dashv (T\mapsto(T\to1)).
\]
In the example of Codex with \(f^*=t\), the extra right adjoint \(s\) cannot distinguish different endomorphisms of \(\varnothing\to\{0,1\}\). For the structure morphism with inverse image \(d\), the last functor is fully faithful. Yet the image of \(d\) does not exhaust the decidable objects. An arrow is decidable precisely when \(A\to B\) is injective, since the complements of the two diagonals form a subdiagram precisely then. Thus \(\varnothing\to1\) is decidable and is not constant.

This distinguishes locality from the further conclusion in McLarty's stronger system \cite[publisher's extract]{McLartyPoints}. In the account of Ruiz-Hernández and Solórzano \cite[Motivation, PDF p.~2]{RuizSolorzanoConnected}, every noninitial object has a point and each object has a unique decidable subobject containing all its points. Already the first condition fails for \(\varnothing\to1\).

\smallskip
\noindent\emph{Filtered inductive limits.}
Let \(F\) be algebraic, \(E\) locally coherent and \(f\) coherent in the sense of \cite[VI, 2.3 and 3.1]{SGA4}. For sheaves of sets choose coherent generators \(U\) of \(E\). Their inverse images are coherent. The functors \(\Hom_E(U,-)\) and \(\Hom_F(f^*U,-)\) therefore commute with filtered inductive limits \cite[VI, Theorem~1.23(ii) and Propositions~2.1--2.2]{SGA4}. Applying the functors \(\Hom_E(U,-)\) to the comparison map for \(f_*\) gives bijections by adjunction, and the generators detect isomorphisms. For abelian sheaves every \(R^q f_*\), \(q\geq0\), commutes with these limits \cite[VI, Theorem~5.1]{SGA4}. The proof reduces to cohomology over the inverse images of generators. The acyclicity argument in Lemma~5.4 there uses finite covers, so the products in each degree of the \v{C}ech complex are finite.

For topological spaces quasi-compactness is not sufficient if one considers sheaves of sets. Let \(X\) be the space that one obtains from two copies \(A\) and \(B\) of the interval \([0,1]\) by identifying the points \(x>0\) of \(A\) with those of \(B\). It is quasi-compact. Let \(X_n\) be obtained in the same way by identifying only the points \(x>1/n\). Then \(X_n\) is an \'etale space over \(X\), and the inductive limit of the sheaves \(X_n\) is the final object \(X\). But \(X_n\) has no section over \(X\). As the interval \([0,1/n]\) is connected, such a section would have its values in \(A\) over the points \(x\le1/n\) of \(A\), and in \(B\) over those of \(B\), and this is a contradiction for \(0<x\le1/n\). The example from Johnstone \cite[Example~C.3.4.1]{Johnstone2002} as given in \cite[Example~3.5.3, arXiv v3]{MartiniWolf2023} doubles both endpoints, identifying just \(0<x<1\) in the limit.

For compact Hausdorff spaces the functor of global sections commutes with filtered inductive limits of sheaves of sets. Indeed a section of the inductive limit lifts locally to stages of the system, since stalks commute with inductive limits. Choose a finite open cover by such neighborhoods and shrink it to a still covering family of opens whose closures lie in the original neighborhoods. Take the finitely many lifts to one stage. On the intersection of any two of the closures, equality of the germs in the limit gives equality at a later stage on a neighborhood of each point. Compactness of the intersection gives finitely many such neighborhoods. Filteredness now gives one common stage at which the lifts agree on all the shrunken overlaps, so they glue. The same argument for two global lifts, using compactness of the whole space, proves injectivity. The morphisms \(f\) for which this holds, in a suitable sense also after base change, were studied by Moerdijk and Vermeulen under the name of tidy morphisms \cite{MoerdijkVermeulen2000}, and for \(\infty\)-topoi by Martini and Wolf~\cite{MartiniWolf2023}.

\subsection*{Dominant and conservative morphisms}

A morphism \(f\colon F\to E\) is \emph{dominant} if \(f_*(\varnothing)=\varnothing\). It is equivalent that \(f^*(X)=\varnothing\) implies \(X=\varnothing\), and it is sufficient to know this for the opens \(X\) of \(E\) \cite[IV, 8.8~a)]{SGA4}. For the morphism that belongs to a continuous map this means that the image is dense. He asks how this is related to the condition that \(f^*\) is conservative.

\begin{proposition}\label{prop:vi1-dominant-conservative}
  Let \(f\colon F\to E\) be a morphism of topoi. For an object \(X\) of \(E\) and an open \(W\) of \(E_{/X}\) let \(E_{X,W}\) be the closed subtopos of \(E_{/X}\) that is complementary to \(W\), and let \(F_{X,W}\) be its inverse image in \(F_{/f^*X}\). The functor \(f^*\) is conservative if and only if all morphisms \(F_{X,W}\to E_{X,W}\) are dominant. If every subobject in \(E\) has a complement, then \(f^*\) is conservative if and only if \(f\) is dominant.
\end{proposition}

\begin{proof}
  The opens of \(E_{X,W}\) are the subobjects \(V\) of \(X\) that contain \(W\), and the empty object is \(W\). The inverse image of \(V\) in \(F_{X,W}\) is \(f^*(V)\), and the empty object of \(F_{X,W}\) is \(f^*(W)\). So the morphism is dominant if and only if \(f^*(V)=f^*(W)\) implies \(V=W\) for all \(V\) with \(W\subset V\subset X\). This holds for all \(X\) and \(W\) if and only if \(f^*\) is conservative. If \(V\) is the sum of \(W\) and \(W'\), then \(f^*(V)=f^*(W)\) means \(f^*(W')=\varnothing\), and this proves the second statement.
\end{proof}

For a continuous map \(f\colon X'\to X\) it is sufficient to consider the closed parts \(Z\) of \(X\) itself. So \(f^*\) is conservative if and only if \(f(X')\cap Z\) is dense in \(Z\) for all closed \(Z\), that is, if \(f(X')\) is very dense in \(X\) \cite[10.1.2, 10.2.1]{EGAIV3}.

He next asks what one can deduce if \(f_*\) reflects isomorphisms.

\begin{proposition}\label{prop:vi1-conservative-direct-image}
  For a morphism of topoi \(f\colon F\to E\) the following conditions are equivalent.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
    \item \(f_*\) is conservative.
    \item \(f_*\) is faithful.
    \item \(f^*f_*(Y)\to Y\) is an epimorphism for all \(Y\in F\).
    \item Every object of \(F\) is a quotient of an object \(f^*(X)\) with \(X\in E\).
  \end{enumerate}
  If \(f\) comes from a continuous map \(X'\to X\), they are satisfied if and only if the topology of \(X'\) is the inverse image of that of \(X\), and then \(f\) is even an embedding. If \(f\) is the morphism \(B_H\to B_G\) that belongs to a homomorphism of discrete groups \(H\to G\), they are satisfied if and only if this homomorphism is injective.
\end{proposition}
\sourcecredit{Answer to a question in \cite[cote~19, scan~79]{GrothCote19}.}

\begin{proof}
  If \(f_*\) is conservative and \(f_*(u)=f_*(v)\) for two arrows \(u,v\colon Y\to Y'\), then the inclusion \(\Ker(u,v)\to Y\) becomes an isomorphism, and so \(u=v\). A faithful functor reflects monomorphisms and epimorphisms, and in a topos an arrow that is both is an isomorphism. So (i) and (ii) are equivalent. A right adjoint functor is faithful if and only if the adjunction morphisms in (iii) are epimorphisms. Clearly (iii) implies (iv). An epimorphism \(f^*(X)\to Y\) factors through \(f^*f_*(Y)\), so (iv) implies~(iii).

  Let \(f\) come from a continuous map \(\varphi\colon X'\to X\). An object \(f^*(G)\) is covered by the inverse images of open sets of \(X\). So if (iv) is satisfied, every open set of \(X'\) is a union of sets \(\varphi^{-1}(V)\) with \(V\) open in \(X\). Conversely, if the topology of \(X'\) is the inverse image topology, then the sets \(\varphi^{-1}(V)\) that contain a point \(x\) form a fundamental system of neighborhoods of~\(x\). So the fiber of \(f^*f_*(G)\) at \(x\), which is the limit of the \(G(\varphi^{-1}(V))\), is \(G_x\), and \(f^*f_*\) is isomorphic to the identity.

  In the case of groups \(f^*\) is the restriction of the operation. If (iv) is satisfied, then the \(H\)-set \(H\) is a quotient of a \(G\)-set, and the kernel of \(H\to G\) operates trivially on it. So the kernel is trivial. Conversely, if \(H\) is a subgroup of \(G\), then \(G\) is, as an \(H\)-set, a sum of sets isomorphic to \(H\). So there is an epimorphism of \(H\)-sets from \(G\) to \(H\), and every \(H\)-set is a quotient of a sum of copies of \(H\) and hence of a sum of copies of~\(G\).
\end{proof}

If \(H\) is a subgroup of \(G\) different from \(G\), then the direct image functor of \(B_H\to B_G\) is conservative, but not fully faithful.

\section{The remaining problems of the list}\label{sec:vi1-points-structure}

\subsection*{The category of the points}

In problem~8a he asks whether there is a structure theory of the noetherian topoi \`a la Artin, that is, by gluing. He connects this question with two functors: the one that assigns to a topos \(E\) the category of its fiber functors, and the one that assigns to a category \(C\) the topos \(\widehat C\). In the margin he asks whether a more specific target than categories would be appropriate for topoi.

By \eqref{eq:vi1-from-presheaves} the functor \(C\mapsto\widehat C\) is left adjoint to \(E\mapsto\Pt(E)\), if one disregards that the category \(\Pt(E)\) can be large. Let \(E=\Top(X)\) be a noetherian topos that is generated by its opens, where \(X\) is a sober noetherian space. Then \(E\) is determined by \(\Pt(E)\). Indeed, every closed part of \(X\) is a finite union of closures of points, so the order on \(X\) determines the topology. For other noetherian topoi the category of the points is not sufficient.

\begin{example}\label{ex:vi1-points-not-enough}
  For a profinite group \(G\) let \(B_G\) be the topos of the sets with a continuous operation of \(G\). It is noetherian, because the finite \(G\)-sets generate it \cite[VI, 2.12]{SGA4}. Up to isomorphism \(B_G\) has one point, the functor that forgets the operation, and the group of its automorphisms is \(G\). (For discrete groups see \cite[IV, 7.2.5]{SGA4}. For a profinite group one passes to the limit over its finite quotients.) So the category \(\Pt(B_G)\) determines only the abstract group \(G\). The topos \(B_G\) determines also the topology of \(G\), because the open subgroups of \(G\) are the stabilizers of the elements of the \(G\)-sets in~\(B_G\).

  Let \(p\) be a prime number, let \(A\) be the product of the groups \(\Z/p^i\Z\) for all \(i\ge1\), with the product topology, and let \(A'=\Z_p\times A\). The elements of finite order are dense in \(A\), but not in \(A'\). So \(A\) and \(A'\) are not isomorphic as topological groups, and the topoi \(B_A\) and \(B_{A'}\) are not equivalent. But their categories of points are equivalent, because \(A\) and \(A'\) are isomorphic as abstract groups. This is an example of Kiehlmann \cite[section ``Strange isomorphisms'']{Kiehlmann2013}, and it is proved as follows. For \(x\in A\) let \(\theta(x)_i\) be the difference of \(x_i\) and the image of \(x_{i+1}\) in \(\Z/p^i\Z\). The homomorphism \(\theta\colon A\to A\) is surjective, and its kernel is the group \(\Z_p\) of the compatible sequences. Choose an ultrafilter on the set of the indices~\(i\) that contains no finite set. For \(x\in A\) let \(\rho(x)\) be the limit in \(\Z_p\), along the ultrafilter, of representatives of the \(x_i\) in~\(\Z_p\). It does not depend on the choice of the representatives. So \(\rho\) is a homomorphism, and it is the identity on the kernel of \(\theta\). Hence \(A\) is the product of the kernels of \(\theta\) and of \(\rho\), and the latter is isomorphic to \(A\) by~\(\theta\).
\end{example}

Gluing along opens is not sufficient, either, if one wishes to reach simple pieces. Let \(U\) be an open of a noetherian topos \(E\) and \(Z\) the complementary closed subtopos. Then \(E\) is obtained by gluing \(E_{/U}\) and \(Z\) (Theorem~\ref{thm:vi1-artin-gluing}), and one can proceed in the same way with the opens of \(E_{/U}\) and of \(Z\). For a finite topological space one obtains points at the end. In general the process does not come to an end. For the \'etale topos of the spectrum of \(\Z\), for example, one has to pass to the limit over the open sets in order to obtain the generic point. In this way one obtains topoi that have only the opens \(\varnothing\) and \(e\). One would like them to be of the form \(B_G\) with a profinite group \(G\), but this is not so. The topos of the sets with an idempotent map in Counterexample~\ref{ce:vi1-idempotent-topos} is noetherian, since it is the category of presheaves on a finite category, and it is not of this form, because there are subobjects without a complement, for instance the fixed singleton of the two-element object above.

For the \'etale topoi of schemes there is a theorem that can be considered as an answer. Let \(X\) be a coherent scheme. Barwick, Glasman and Haine consider the category \(\operatorname{Gal}(X)\) of the geometric points of \(X\), in which an arrow \(x\to y\) is a lifting of \(y\) to the strict localization of \(X\) at \(x\). So \(x\) is a specialization of \(y\), and the arrow defines a map \(F_x\to F_y\) for every \'etale sheaf \(F\). By \cite[VIII, 7.9]{SGA4} this is the category of the fiber functors of the \'etale topos, that is, the opposite of the category of its points. They give it a topology, in which the automorphisms of a point form the Galois group of a field with its usual topology. The constructible sheaves of sets on \(X\) are then the continuous functors from \(\operatorname{Gal}(X)\) to finite sets. They prove this in the setting of \(\infty\)-topoi, for all topoi with a suitable stratification, and describe the topoi that one obtains in this way \cite[Introduction]{BGH2020}.

For other classes of topoi one knows today several structures of this kind on the category of the points.
\begin{itemize}
  \item The fiber functors of a topos form an accessible category in which filtered inductive limits exist. On the 2-category of these categories the functor that assigns to \(E\) its fiber functors has a left adjoint. It assigns to an accessible category \(A\) the topos of the functors from \(A\) to \(\Set\) that commute with filtered inductive limits \cite{Henry2019}, \cite[Theorem~2.1.1]{DiLiberti2020}.
  \item A coherent topos can be recovered from the category of its fiber functors with the structure that is given by the formation of ultraproducts. This is a theorem of Makkai in the form that was given to it by Lurie \cite[Theorem~2.2.2]{Lurie2018Ultra}.
  \item Every topos with enough points can be recovered from the category of its points with a notion of convergence of ultrafilters: it is the category of the \'etale spaces over it \cite[Corollary~6.1]{vanGoolMarquesTarantino2026}. See also~\cite{Saadia2026}.
\end{itemize}

\subsection*{Topoi in which every subobject has a complement}

This is problem 8b. Today these topoi are called \emph{Boolean}. We say that an object \(A\ne\varnothing\) is an atom if \(\varnothing\) and \(A\) are its only subobjects.

\begin{proposition}\label{prop:vi1-boolean-topoi}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item A topos \(\widehat C\) is Boolean if and only if \(C\) is a groupoid.
    \item A topos \(\Top(X)\) is Boolean if and only if every open set of \(X\) is closed. Then it is equivalent to the topos of a discrete space.
    \item A topos with enough points is Boolean if and only if each of its objects is a sum of atoms.
  \end{enumerate}
\end{proposition}
\sourcecredit{\textup{(c)}: see Barr and Diaconescu \cite[Theorem~A]{BarrDiaconescu1980}, who study the topoi in which every object is a sum of atoms.}

\begin{proof}
  (a) If \(C\) is a groupoid, then the complements of the sets \(T(c)\) in \(X(c)\) form a subobject, for every subobject \(T\) of \(X\). Suppose that \(\widehat C\) is Boolean, and let \(u\colon d\to c\) be an arrow. The sieve \(R\) of \(c\) that is generated by \(u\) has a complement. The identity of \(c\) does not belong to the complement, because then \(R\) would be empty. So it belongs to \(R\), and \(u\) has a section \(s\). In the same way \(s\) has a section. So \(s\) is an isomorphism, and so is~\(u\).

  (b) Suppose that every open set of \(X\) is closed. Then every closed set is open. For \(x\in X\) let \(X_x\) be the closure of \(\{x\}\). If \(y\in X_x\), then the closure of \(\{y\}\) is open and closed, and its complement in \(X_x\) is closed and different from \(X_x\), so it does not contain \(x\). So the closures of \(\{x\}\) and \(\{y\}\) are equal. It follows that \(X\) is the sum of the open sets \(X_x\), and that \(X_x\) has only the open sets \(\varnothing\) and \(X_x\). So \(\widetilde X\) is a discrete space, and \(\Top(X)=\Top(\widetilde X)\) is Boolean. The converse is clear.

  (c) If every object is a sum of atoms, then every subobject of \(\coprod A_i\) with atoms \(A_i\) is the sum of some of the \(A_i\), and it has a complement. Conversely let \(E\) be a Boolean topos with enough points, \(X\) an object of \(E\), \(p\) a point, and \(x\in p^*(X)\). We consider the subobjects \(T\) of \(X\) with \(x\notin p^*(T)\). Their union \(N\) has the same property, because \(p^*\) commutes with unions. Let \(A\) be the complement of \(N\). So \(x\in p^*(A)\). If \(T\) is a subobject of \(A\), then \(x\) does not belong to \(p^*(T)\) or not to \(p^*(A\smallsetminus T)\), since these two sets are disjoint. So one of the two subobjects is contained in \(N\), and it is empty. Hence \(A\) is an atom. Since there are enough points, \(X\) is the union of its atoms, and two different atoms in \(X\) are disjoint.
\end{proof}

For a discrete group \(G\) every invariant subset has an invariant complement, so \(B_G\) is Boolean. Here the category \(C_G\) of Section~\ref{sec:vi1-classifying-topoi} consists precisely of the quasi-compact objects. Each orbit is covered as soon as one member of a covering family meets it, and the orbit decomposition itself is a cover. If \(G\) is infinite, the product of the regular set with itself is not quasi-compact. Thus the final object is not quasi-separated and \(B_G\) is not noetherian. More generally the slice at \(G/H\) is \(B_H\), by taking the fiber at the identity coset, with inverse \(S\mapsto G\times^H S\). Hence \(G/H\) is coherent exactly when \(H\) is finite, and the regular set covers the final object with slice equivalent to \(\Set\). This gives local noetherianity for every discrete \(G\) \cite[VI, Example~1.33 and 2.11--12]{SGA4}. For a profinite group acting continuously on discrete sets all orbits are finite, and finite sets with action are closed under finite limits.

A noetherian Boolean topos need not be of the form \(B_G\) with a profinite group \(G\). For example, let \(G\) be the group of all permutations of \(\mathbb N\), with the topology of pointwise convergence. The atoms of the topos of the sets with a continuous operation of \(G\) are the sets \(G/H\) with open subgroups \(H\). The product of two of them is a sum of finitely many atoms, since the group of the permutations that fix the elements of a finite set \(A\) has only finitely many orbits in the set of the injective maps from another finite set to \(\mathbb N\). So the topos is noetherian. In the topos \(B_P\) of a profinite group \(P\) every atom is a finite set, and it becomes a constant object over a suitable atom \(P/N\) with an open normal subgroup \(N\). This is not so for the \(G\)-set \(\mathbb N\), because an open subgroup of \(G\) does not operate trivially on~\(\mathbb N\).

\subsection*{Topoi that are generated by their opens}

This is problem 8c, and it is solved in SGA~4 \cite[IV, 7.8~b), c)]{SGA4}. A topos \(E\) is generated by its opens if and only if it is the topos of the sheaves on an ordered set \(O\) with arbitrary suprema and finite infima in which \(\sup_i(x\wedge y_i)=x\wedge\sup_iy_i\), with the coverings \(x=\sup_iy_i\). Then \(O=\Op(E)\). It is equivalent to \(\Top(X)\) for a space \(X\) if and only if it has enough points as well.

\subsection*{Morphisms of ringed topoi}\label{vi1-ringed-local}

In \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/19/\#s79}{problem~9} Grothendieck asks for the category of morphisms of ringed topoi in familiar examples. He expects many of these categories to be discrete \cite[cote~19, scan~79]{GrothCote19}. For the small \'etale topoi of schemes the answer depends on the maps allowed on the structure sheaves. A map of local rings is local if it reflects units. The same condition makes sense for a homomorphism of local rings in a topos, by requiring the square of the rings and their subobjects of units to be cartesian.

\smallskip
\noindent\emph{Local morphisms.}
Let \(X,Y\) be schemes. Each local morphism of their ringed \'etale topoi comes from a unique morphism \(X\to Y\), up to isomorphism \cite[Tag~04I7]{StacksProject}. In fact the Hom category is equivalent to the discrete category on \(\Hom(X,Y)\). To see the extra assertion about arrows, take \emph{any} arrow \(f\to g\) between two such scheme maps on topoi. It gives a transformation \(g^{-1}\to f^{-1}\) compatible with both maps into \(\mathcal O_X\). Applied to an affine open \(V\subset Y\), it gives \(g^{-1}V\subset f^{-1}V\). On \(g^{-1}V\) the two maps to \(V\) agree, since naturality for each section of \(\mathcal O_Y\) over \(V\) gives the same pullback under both. These opens cover \(X\), so \(f=g\).

For completeness, work over an affine \(V\) again. Every affine \'etale \(W\to V\) embeds in an affine space over \(V\) by choosing algebra generators. Its base change to \(f^{-1}V\) therefore represents a subsheaf of a finite power of the structure sheaf there. The transformation fixes all these coordinates, hence is the identity on the inverse images of the sheaves represented by the \(W\). They generate, so the transformation is the identity everywhere. Compare \cite[Tags~04LW and 04IJ]{StacksProject} for the argument with opens for isomorphisms and the coordinate argument for endomorphisms.

\smallskip
\noindent\emph{Arbitrary homomorphisms of the structure sheaves.}
Take an algebraic closure \(K\) of \(\C(t)\) and a valuation ring \(R\) of \(K\) dominating \(\C[t]_{(t)}\) \cite[Tags~00IA and 00IC]{StacksProject}. The element \(t\) is nonzero and is a nonunit of \(R\). Every monic polynomial over \(R\) splits in \(R\), since it splits in \(K\) and \(R\) is integrally closed. In particular its residue field is algebraically closed, and every simple root in that field lifts. Thus \(R\) is strictly henselian. This choice of ring is due to GPT-6.0 Astra (OpenAI, ChatGPT Pro mode, 24~October 2026).

Let \(Y=\Spec R\) and \(X=\Spec K\). The \'etale topos of \(X\) is \(\Set\), since each \'etale \(K\)-scheme is a disjoint union of points with residue field \(K\). For the closed and generic geometric points of \(Y\) the inverse images are
\[
  g^{-1}F=\Gamma(Y,F),\qquad f^{-1}F=F_{\bar\eta}.
\]
Indeed every pointed \'etale neighborhood of the closed point has a section through its marked point \cite[Tag~03QO]{StacksProject}. Their inverse images of \(\mathcal O_Y\) are \(R\) and \(K\). Give them respectively the inclusion \(R\to K\) and the identity of \(K\) as structure maps. Taking the germ at \(\bar\eta\) is now a compatible transformation \(g^{-1}\to f^{-1}\), hence an arrow \(f\to g\). On the open \(D(t)\) it is the map from the empty set to a singleton. Here the map on rings for \(g\) fails locality precisely as witnessed by \(t\).

\smallskip
\noindent\emph{Forgetting the rings.}
What remains of the discrete category if one forgets the structure sheaves? In (8) of his \href{https://csg.igrothendieck.org/wp-content/uploads/2024/03/L5d.pdf\#page=7}{letter to Faltings of 27~June 1983} \cite[pp.~54--56]{GrothFaltingsRelative}, Grothendieck considers reduced schemes essentially of finite type over \(\mathbf Q\). He corrects the target of (8) as he goes. The morphisms of topoi must be taken over the \'etale topos of \(\mathbf Q\). He conjectures bijectivity for \(X\) normal. In general he asks whether every such morphism comes from a diagram
\[
             X\xleftarrow{\ g\ }X'\xrightarrow{\ f\ }Y .
\]
The reason for the backward arrow is that a universal homeomorphism \(g\) induces an equivalence of \'etale topoi even when it has no scheme inverse \cite[VIII, 1.1]{SGA4}. Note~3 of the \emph{Esquisse} \cite{GrothendieckEsquisse} specifies the localization for schemes of finite type over \(\mathbf Q\). One inverts the finite, radicial, surjective maps. See Leila Schneps and Pierre Lochak's translations of \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/GtoF.pdf\#page=6}{(8) and the diagram} and of \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf\#page=38}{note~3}, pp.~284--285 and 274--275 in the linked copies.

There is a further restriction. Over a field \(k\), a map of finite type \(k\)-schemes takes closed points to closed points, since their residue fields are finite over \(k\). The inverse of a homeomorphism does so too. Call a geometric morphism with this property \emph{pinned}, following Carlson, Haine and Wolf \cite[Definition~2.19]{CarlsonHaineWolf2025}. Voevodsky calls it \emph{admissible} in the language of sites \cite[pp.~512--513]{Voevodsky1991}.

Here is why the base alone does not impose this condition \cite[Example~2.30]{CarlsonHaineWolf2025}. In characteristic zero the restriction of absolute Galois groups \(G_{k(t)}\to G_k\) has a continuous section. To see this, take the algebraic closure of \(k(t)\) inside
\[
              \bigcup_{n\ge1}\bar k((t^{1/n})),
\]
using compatible roots. This union is algebraically closed. Indeed a finite extension of \(\bar k((u))\), \(u=t^{1/n}\), has a single valuation above the given one, residue field \(\bar k\) and ramification index equal to its degree \(e\) \cite[Tag~09E8]{StacksProject}. Write \(u\) as a unit times the \(e\)-th power of a uniformizer. The unit has an \(e\)-th root by Hensel's lemma, so the extension contains \(u^{1/e}\), which already generates an extension of degree \(e\) by Eisenstein. Every polynomial over the union is defined at a finite stage. Now let \(G_k\) act on the coefficients, fixing all powers of \(t\). This preserves the algebraic closure of \(k(t)\) just chosen and gives a section. Each algebraic element has only finitely many conjugates. Finitely many coefficients distinguish them, so its stabilizer is open.

On discrete sets with continuous Galois action, restriction along the section gives the inverse image of a geometric morphism \cite[VIII, 2.1]{SGA4}. It preserves finite limits and has continuous coinduction as right adjoint. Composing with the generic point gives
\[
  (\Spec k)_{\text{\'et}}\longrightarrow
  (\Spec k(t))_{\text{\'et}}\longrightarrow
  (\mathbf P^1_k)_{\text{\'et}} .
\]
This composite lies over the base, yet sends its unique underlying point to a nonclosed point. Even \(X=\Spec\mathbf Q\) is enough to see the difference.

For \(k\) infinite and finitely generated over its prime field, Carlson, Haine and Wolf prove that passage to the \'etale topos is fully faithful after that localization, with pinned geometric morphisms over the \'etale topos of \(k\) taken up to isomorphism \cite[Theorem~0.1 and Corollary~6.25]{CarlsonHaineWolf2025}. This includes positive characteristic in transcendence degree at least one. In characteristic zero and for \(X\) seminormal one can use \(\Hom_k(X,Y)\) itself \cite[Corollary~2.32]{CarlsonHaineWolf2025}. For \(X\) normal compare \cite[Theorem~3.1, p.~519]{Voevodsky1991} and \cite[Corollary~A.13 and Remark~A.14]{CarlsonHaineWolf2025}. For the distinction between normality and the weaker printed condition of regularity in codimension one on a reduced source see Berens \cite[Remark~1.3]{BerensEtale} and the calculation for \(k+(x,y)^2\subset k[x,y]\) in Tome~III.B \cite[§6.1, p.~133]{TomeIIIBDec28}.

What about the arrows of problem~9? For finite type \(k\)-schemes over \emph{any} field, the pinned morphisms over the base have no nonidentity automorphisms \cite[Proposition~2.22]{CarlsonHaineWolf2025}. In fact, even if we allow all natural transformations of inverse images compatible with the specified isomorphisms over the base, we still obtain a category equivalent to a discrete one. Take the stalk at a geometric point over a closed point of \(X\). The resulting arrow between fibre functors on \(Y\) corresponds, with direction reversed, to a specialization \cite[VIII, 7.4--7.5 and 7.9]{SGA4}. Both underlying points are closed, so they coincide. Over a single point the arrow amounts to an isomorphism of separable closures of its residue field, hence is invertible. Closed stalks detect isomorphisms \cite[VIII, 3.13(a)]{SGA4}, so the transformation is invertible. Rigidity now gives uniqueness whenever an arrow exists.

\subsection*{Locality over the base}\label{vi1-absolute-atlas}

The same nonunit gives an obstruction to describing a ringed topos by affine charts. It matters whether one first forgets locality on the base. SGA~4 \cite[IV, 3.2.2, footnote and reference~9]{SGA4} refers to Monique Hakim's Orsay thesis. For the spectrum see her book \cite[Chapter~IV, pp.~58--84]{Hakim1972}. Illusie \cite[II, 2.3.4--2.3.5]{Illusie1971} cites the thesis, where the corresponding chapter on the spectrum is numbered III. His proof uses the localization \(A(U)\to A(U)[1/s]\) on each basic open \((U,s)\).

We recall the two universal properties \cite[Sections~12.4--12.5]{BlechschmidtNotes}. The formulation follows GPT-6.0 Astra (OpenAI, ChatGPT Pro mode, 24~October 2026) and the revision by ChatGPT Pro of 25~October. Let \(A\) be a ring in a topos \(Y\). Fix a morphism \(z\colon Z\to Y\) of topoi, with \(Z\) equipped with a local ring \(\mathcal O_Z\).
\begin{itemize}
  \item Into the \emph{absolute} spectrum \(H(Y,A)\), local morphisms lifting \(z\) correspond to all homomorphisms \(z^{-1}A\to\mathcal O_Z\). The correspondence is composition with the canonical projection of ringed topoi to \((Y,A)\).
  \item If \(Y\) has a local ring \(\mathcal O_Y\) and \(A\) is an \(\mathcal O_Y\)-algebra, the \emph{relative} spectrum over the locally ringed base is tested on local maps to \(Y\). For such a map, lifts correspond to homomorphisms of \(z^{-1}\mathcal O_Y\)-algebras. Thus the relative spectrum of \(\mathcal O_Y\) is \(Y\) itself.
\end{itemize}
A lift includes its identification over the given map, so the category of lifts in each statement is equivalent to the indicated set. In terms of basic opens, a homomorphism \(\varphi\) sends \(D(a)\) by inverse image to the locus where \(\varphi(a)\) is a unit. The structure map there sends \(b/a^n\) to \(\varphi(b)/\varphi(a)^n\). In the relative problem the locus for each scalar is prescribed by its invertibility on the base.

\smallskip
\noindent\emph{The identity on the big fppf topos.}
Let \(E\) be the big fppf topos of \(\Spec\C\), with structure sheaf \(\mathcal O\). Allow all test schemes in a universe containing \(\Spec R\). The ring \(\mathcal O\) is local internally, since \(D(a)\) and \(D(1-a)\) cover each test scheme and the empty family covers the empty scheme.

There is no family \(U_i\to V_i\) in \(E\), with the \(U_i\) covering the final object, and rings \(A_i\) on \(E_{/V_i}\) for which
\[
  (E_{/U_i},\mathcal O|_{U_i})\simeq H(E_{/V_i},A_i)
  \qquad\text{over }E_{/V_i}.
\]
We require only an equivalence of ringed topoi above the indicated underlying topos. Thus the obstruction applies even to the identity, the universal torsor for the trivial group. The relative construction admits the identity as a single chart.

\sourcecredit{GPT-6.0 Astra (OpenAI, ChatGPT Pro mode, 24~October 2026) gave this example and the argument by taking a fiber. ChatGPT Pro supplied the base change step on 25~October. The following argument tests the universal property on the doublet of Proposition~\ref{prop:vi1-space-from-topos}(e).}

\begin{proof}
Evaluation at \(\Spec R\) is a point \(\xi\) of \(E\), with \(\xi^{-1}\mathcal O=R\). Indeed \(R\) is fppf-local by the domain case in \hyperref[vi1-monic-cover]{Chapter~\ref*{ch:vi1-classifying}} and \cite[Proposition~4.2]{Schroeer2017}. Each fppf cover of \(\Spec R\) splits through a member. Take an affine open in a member meeting the fiber at the closed point. Its image is open \cite[Tag~01UA]{StacksProject}, hence the whole local spectrum, and its algebra is faithfully flat of finite presentation. This gives a section. Evaluation preserves finite limits and has right adjoint
\[
  M\longmapsto
  \bigl(W\longmapsto\operatorname{Map}(\Hom_{\C}(\Spec R,W),M)\bigr).
\]
Indeed a matching family of functions glues uniquely, since every \(R\)-point lifts to a covering member after pulling back the cover, and two lifts give a point of the fiber product. The adjunction is restriction along all the \(R\)-points.

Choose \(u\in\xi^{-1}U_i\) for some \(i\) and write \(v\) for its image. Put \(Y=E_{/V_i}\), let \(y=(\xi,v)\) be the resulting point of \(Y\), and set \(B=y^{-1}A_i\). Regard \(U_i\to V_i\) as an object \(P\) of \(Y\). The chart on the left is \(Y_{/P}\) with the inverse image of \(\mathcal O_Y=\mathcal O|_{V_i}\). Over a fixed \(z\colon Z\to Y\) a local map to this slice consists of
\[
  w\in\Gamma(Z,z^{-1}P),\qquad
  \lambda\colon z^{-1}\mathcal O_Y\longrightarrow\mathcal O_Z
  \quad\text{local}.
\]
Indeed the section is the inverse image of the diagonal of \(P\), and the inverse image functor on objects over \(P\) is pullback along this section after applying \(z^{-1}\) \cite[IV, 5.12]{SGA4}. These data determine the lift up to unique isomorphism over \(z\).

For \((\Set,R)\) over \(y\), the pair \((u,\mathrm{id}_R)\) therefore determines a ring map \(\beta\colon B\to R\) by the asserted chart. Now take sheaves on the doublet, written as arrows from the closed stalk to the open stalk. Use the local ring \(R\to K\) on it. Both stalks are local rings, which suffices for internal locality. Let the underlying morphism to \(Y\) factor through \(y\). There is a homomorphism of ring objects
\[
 \begin{array}{ccc}
 B & \xrightarrow{\mathrm{id}} & B\\
 \big\downarrow{\scriptstyle\beta} && \big\downarrow{\scriptstyle\iota\beta}\\
 R & \xrightarrow{\iota} & K
 \end{array}
 \qquad(\iota\text{ the inclusion}).
\]
Its corresponding lift restricts at the closed point to the pair \((u,\mathrm{id}_R)\), by uniqueness and compatibility with restriction. But \(\lambda\) must be a local homomorphism from the constant diagram \(R\xrightarrow{\mathrm{id}}R\) to \(R\xrightarrow{\iota}K\). Its closed component is the identity, so its open component must be \(\iota\). This would make \(t\) a unit in \(R\), a contradiction.
\end{proof}

The fiber argument explains the geometry. We give the base change step from the revision by ChatGPT Pro. The absolute spectrum classifies the prime filter of elements to be inverted. Membership of \(1\), exclusion of \(0\), membership of \(ab\) exactly when both factors belong, and membership of \(a+b\) only if one summand belongs are geometric conditions. After change of base by \(y\), a map into the pullback still amounts to giving such a filter on the inverse image of \(B\). The fractions pull back too, since equality of two fractions is witnessed by a further denominator killing the cross difference. Thus the fiber of the spectrum is the ordinary ringed Zariski topos of \(\Spec B\). The other fiber is the discrete space \(y^{-1}P\) with stalk \(R\) everywhere. An equivalence identifies their opens and their rings on opens. The singleton at \(u\) would give a one-point open subscheme with ring \(R\). It would be affine, since one affine neighborhood covers it. Yet \(\Spec R\) has at least the two distinct primes \((0)\) and \(\mathfrak m_R\).

\smallskip
\noindent\emph{The source of the unit.}
There is a second way to see the effect of locality, this time on descent of modules. This example is also due to GPT-6.0 Astra, with the same revision by ChatGPT Pro. Put \(A=k[t]_{(t)}\) for a field \(k\), and \(Y=(\Set,A)\). Consider locally ringed topoi with a \emph{ringed} map to \(Y\), allowing only \emph{local} arrows between the sources over \(Y\). By the absolute universal property the terminal object is
\[
  f\colon X=H(\Set,A)\longrightarrow Y.
\]
Indeed each structural map lifts uniquely, up to unique isomorphism, to a local map to \(X\). Here \(X\) is the ringed Zariski topos of \(\Spec A\), with two points. Requiring the structural maps also to be local makes \(Y\) itself terminal.

In the first category take the terminal group acting on itself. Its unit has source \(X\). The shear map \((g,x)\mapsto(x,gx)\) is an isomorphism since both products in this category are terminal. Even \(f\) has a section as a ringed map, given by the closed point with its stalk \(A\). Yet pullback of modules along \(f\) misses some equivariant modules. Put \(K=k(t)\). On the two nonempty opens, in order from the whole space to the generic point, take
\[
          M=(0\longrightarrow K).
\]
Every open cover of either open contains it, so this is a sheaf. The identity gives the equivariance. A pullback has the form \(L\to K\otimes_A L\), which would require \(L=0\) at the closed point. This is impossible at the generic point. Also, pullback is exact on both stalks. Taking zeroth cohomology in simplicial degree zero gives the same obstruction for the constant complex \(M[0]\) on the constant action nerve. These products and this unit explain why the example does not apply to a torsor over \(Y\) in the category with local structure maps.

\subsection*{Stacks that are represented by topoi}

In problem~10 on the same sheet Grothendieck puts fibered categories and essentially representable stacks under the heading of modular topoi \cite[cote~19, scan~79]{GrothCote19}. On another sheet he names these topoi among the reasons for passing from spaces to topoi \cite[cote~161-3, scan~37, \textup{(d)}]{GrothCote161-3}. How does a topos remember the automorphisms in a moduli problem? We give the answer for stacks of groupoids, starting with Giraud's construction.

Let \(\mathcal X\) be a stack of groupoids over a topos \(E\) with its canonical topology. We assume small Hom sets in every fiber and an object \(\xi\in\mathcal X(Y)\) for some \(Y\in E\) such that every object is locally isomorphic to a pullback of \(\xi\). For instance, suppose that each fiber is essentially small. Take a small family of generators of \(E\) and choose representatives over each generator. Form \(Y\) by taking one copy of the corresponding generator for each representative. On this coproduct the representatives give \(\xi\) by descent. Pulling an arbitrary object back to a covering by generators proves the assertion. This argument needs no global object of \(\mathcal X\) over the final object \(e\).

An arrow \((T',x')\to(T,x)\) consists of \(v\colon T'\to T\) and an isomorphism \(x'\simeq v^*x\). A \emph{sheaf} on \(\mathcal X\) is a contravariant set-valued functor on this category whose restriction
\[
             (T'\to T)\longmapsto F(T',x|_{T'})
\]
is a sheaf on \(E_{/T}\) for each pair \((T,x)\). For the stack of curves of genus \(g\), for example, one can take the sheaf assigning to a family its set of sections, for a topology in which these sections descend. Write \(E_{\mathcal X}\) for the category of such sheaves. In a morphism over \(E\) we include the isomorphism identifying its composite with the given map to \(E\).

\begin{proposition}\label{prop:vi1-modular-topos}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item \(E_{\mathcal X}\) is a topos, and there is a morphism \(\pi\colon E_{\mathcal X}\to E\) with \(\pi^*(Z)(T,x)=\Hom(T,Z)\).
    \item For \(x\in\mathcal X(T)\) let \(s_x\colon E_{/T}\to E_{\mathcal X}\) be the morphism over \(E\) for which \(s_x^*(F)\) is the sheaf \(T'\mapsto F(T',x|_{T'})\). Then \(x\mapsto s_x\) is an equivalence from \(\mathcal X(T)\) to the category of the morphisms from \(E_{/T}\) to \(E_{\mathcal X}\) over~\(E\).
  \end{enumerate}
\end{proposition}
\sourcecredit{Giraud \cite[pp.~43, 46--48, Propositions~2.1 and~2.3]{Giraud1972} describes the site and refers to Chapter~VIII of his book. There the construction and the universal property are stated for a \emph{gerbe} \cite[VIII, 5.1.1, 5.2.1 and~5.2.5]{Giraud1971}. A gerbe has objects locally and any two are locally isomorphic. Neither assumption is needed here. See also Caramello and Zanfa \cite[Sections~2.11 and~5.3]{CaramelloZanfa2021} on the topology and size. Giraud's Proposition~2.4 for left exact stacks requires finite limits in the fibers. For \textup{(b)} we use descent along the family of objects above. For an object \(S\) of \(E\) regarded as a discrete stack, \(E_{\mathcal X}\simeq E_{/S}\) and \textup{(b)} is SGA~4 \cite[IV, Exercise~5.14~b), c)]{SGA4}, which credits Deligne and, over \(\Set\), Hakim.}

\begin{proof}
  (a) Write \(R\to Y\times Y\) for the sheaf of isomorphisms between the two pullbacks of \(\xi\), regarded as an object of \(E_{/Y\times Y}\). It is a sheaf because arrows descend. Identities, composition and inverses make \(R\rightrightarrows Y\) a groupoid in \(E\). Restriction of \(F\) to \(\xi\) gives an object \(F_\xi\) over \(Y\). An arrow of \(R\) identifies the two pullbacks of \(F_\xi\), contravariantly, and these identifications compose over \(R\times_Y R\).

  Conversely, given such data and \((T,x)\), choose a cover \(T_i\to T\) with isomorphisms \(x|_{T_i}\simeq c_i^*\xi\) for \(c_i\colon T_i\to Y\). On overlaps the two isomorphisms give an arrow of \(R\) and hence identify the two pullbacks of \(F_\xi\). The composition law gives the cocycle. Glue the objects \(c_i^*F_\xi\) and take sections over \(T\). Comparing two choices on their common refinement gives a canonical identification, transitive by the same law. Pulling the choices back along an arrow and composing the trivializations proves functoriality. The sections are a sheaf by construction, and maps glue in the same way. These two operations are inverse up to natural isomorphism.

  Thus the category is the category of cartesian sections for the three levels \(Y,R,R\times_Y R\) of the nerve, with their slice topoi. Normalizing at the identity gives the description above. Theorem~\ref{thm:vi1-cartesian-sections-topos} applies. Under this equivalence \(\pi^*Z\) is \(Y\times Z\) with its evident identifications. It preserves finite limits and small colimits, since these are computed on the underlying objects over \(Y\), and hence is an inverse image functor.

  (b) Denote by \(H_y\) the sheaf represented by \((V,y)\). Its value on \((W,z)\) consists of arrows \(W\to V\) with an isomorphism from \(z\) to the pullback of \(y\). Both data descend. The site over this representable is equivalent to \(E_{/V}\). Indeed every arrow to \((V,y)\) is cartesian, and the isomorphism in the arrow determines the identification with the chosen pullback uniquely over it. Covers correspond to covers of the domains in \(E\). Thus
  \[
       (E_{\mathcal X})_{/H_y}\simeq E_{/V},
  \]
  and the localization morphism has precisely the inverse image specified for \(s_y\).

  The site over \(\pi^*T\) adds to a pair \((W,z)\) just a map \(W\to T\). Its topos is that of the restricted stack over \(E_{/T}\). By the base change property of slices \cite[IV, Proposition~5.11]{SGA4}, morphisms from \(E_{/T}\) to \(E_{\mathcal X}\) over \(E\) correspond to sections of this new topos over \(E_{/T}\). We may therefore take \(T=e\).

  Let \(x,y\in\mathcal X(e)\), and let \(t\colon s_y^*\to s_x^*\) be a morphism of functors that is compatible with the isomorphisms \(s_x^*\pi^*\simeq\id\simeq s_y^*\pi^*\). The identity of \(y\) is an element of \(H_y(e,y)\), and its image under \(t\) is an element of \(H_y(e,x)\), that is, an isomorphism \(u\colon x\to y\). For an object \(T'\) of \(E\) one has \(H_{y|T'}=\pi^*(T')\times H_y\), so \(t\) carries the identity of \(y|_{T'}\) to \(u|_{T'}\). An element \(a\) of \(F(T',y|_{T'})\) is a morphism \(H_{y|T'}\to F\), and it follows that \(t(a)=F(u|_{T'})(a)\). So \(t\) is induced by \(u\). Conversely, every isomorphism \(u\) induces such a \(t\). This proves that \(x\mapsto s_x\) is fully faithful.

  Let \(s\colon E\to E_{\mathcal X}\) be a morphism over \(E\). By the choice of \(\xi\) the morphism \(H_\xi\to e\) is an epimorphism. So \(T'=s^*(H_\xi)\) covers the final object of \(E\). The diagonal section over \(T'\) gives a lift of the restriction of \(s\) to the slice over \(H_\xi\), which is \(E_{/Y}\) \cite[IV, 5.12]{SGA4}. So it is given by a morphism from \(E_{/T'}\) to \(E_{/Y}\) over \(E\), that is, by an arrow \(c\colon T'\to Y\) \cite[IV, 5.14~c)]{SGA4}, and it is isomorphic to \(s_{x'}\) with \(x'=c^*(\xi)\). As \(x\mapsto s_x\) is fully faithful over \(T'\times T'\) and \(T'\times T'\times T'\), the two inverse images of \(x'\) on \(T'\times T'\) are isomorphic, and the isomorphism is a descent datum. Since \(\mathcal X\) is a stack, \(x'\) comes from an object \(x\) of \(\mathcal X(e)\). The isomorphism between \(s\) and \(s_x\) over \(T'\) respects these data. Its components on the inverse images therefore descend in \(E\). Naturality and compatibility over \(E\) hold locally, hence globally.
\end{proof}

The equivalence is compatible with pullback in \(T\). Thus the stack is recovered by testing \(E_{\mathcal X}\) on slices of \(E\). More generally one can send \(p\colon E'\to E\) to the category of morphisms \(E'\to E_{\mathcal X}\) over \(E\). This gives an extension with descent for covers by slices. Indeed the inverse image functors glue object by object, and preservation of finite limits and small colimits can be tested after an epimorphic covering. The specified identifications over the base and the transformations glue as well.

\smallskip
\noindent\emph{The convention for a gerbe.}
There is an apparent reversal of arrows in this comparison. In Giraud's book \cite[VIII, \S~0 and \S~5, pp.~392, 416--425]{Giraud1971}, an object of the classifying topos assigns to \(x\) over \(T\) an object \(A_x\) of \(E_{/T}\), \emph{covariantly} in the fiber. Its value at a pullback of \(x\) is the corresponding pullback of \(A_x\). In the description above take \(A_x=s_x^*F\). On an isomorphism \(u\colon x\to y\) use \(F(u^{-1})\) for the map \(A_x\to A_y\), on each slice. Conversely, for an arrow given by \(v\colon T'\to T\) and \(u\colon x'\to v^*x\), restrict a section of \(A_x\) by pulling it back to \(T'\) and applying \(A(u^{-1})\). These operations are inverse by the composition law and the description of sheaves on a slice. Only the arrows in the fibers have been reversed. Compare \cite[2.2--2.3]{Giraud1972}.

Now \(u\) induces \(s_y^*\to s_x^*\) in our description. Evaluation with the covariant convention induces \(s_x^*\to s_y^*\), hence \(s_y\to s_x\). This accounts for the opposite category in Giraud's universal property. For a morphism \(q\colon D\to E\) his Theorem~5.2.5 identifies the category of morphisms \(D\to E_{\mathcal X}\) over \(E\) with the opposite of the groupoid of sections of \(q^*\mathcal X\), for \(\mathcal X\) a gerbe. On a slice, inversion gives just \textup{(b)}. He first chooses a local object of the gerbe, reducing to actions of its automorphism group by Lemma~5.1.2. The comparison in~5.2.1.5 then amounts to twisting by a torsor, and Proposition~5.2.2 allows change of base.

\smallskip
\noindent\emph{The two actions in the example of torsors.}
Let \(\mathcal X\) be the stack of right torsors under a group \(G\) in \(E\). Use the trivial torsor as \(\xi\). Its equivariant automorphisms are left translations. Consequently contravariant transport gives a right action on \(F_\xi\). We obtain the topos of right \(G\)-objects, equivalent by inversion of the action to the topos \(B_G\) of left \(G\)-objects in SGA~4 \cite[IV, Exercise~5.9~a), b)]{SGA4}. The external action defining an object of this topos and the internal action making it a torsor play different roles.

For a right torsor \(P\) over \(T\), write \(q\colon E_{/T}\to E\). In right action notation the formula for the inverse image is
\[
  s_P^*F=(P\times q^*F_\xi)/q^*G,\qquad
          (p,z)\cdot g=(pg,zg).
\]
Indeed a section \(p\) identifies the trivial torsor with \(P\) by \(h\mapsto ph\). Replacing \(p\) by \(pg\) composes this identification with left translation by \(g\), so that the coordinate \(z\) becomes \(zg\). The formula follows by gluing. Locally, with \(p\) fixed, the class of \((ph,z)\) goes to \(zh^{-1}\).

In these coordinates the universal right \(\pi^*G\)-torsor is \(Q=G\) with external action \(y\cdot g=g^{-1}y\) and internal action \(y\cdot h=yh\). The two actions commute, and
\[
               s_P^*Q\longrightarrow P,\qquad [p,y]\longmapsto py
\]
is an isomorphism with inverse \(p\mapsto[p,1]\). In the coordinate \(u=y^{-1}\) the external action is \(u\mapsto ug\), the internal one is \(u\mapsto h^{-1}u\), and the displayed map becomes \([p,u]\mapsto pu^{-1}\). In particular inversion matters even for the trivial torsor. GPT-6.0 Astra (OpenAI, ChatGPT Pro mode, 24~October 2026) gave both formulas for a flat group scheme locally of finite presentation on the big fppf site. The revision by ChatGPT Pro of 25~October uses the same conventions. With the ring on the classifying topos pulled back from the base, the inverse image on modules needs no further change of scalars and is exact.

\smallskip
\noindent\emph{What the slices determine.}
Reconstruction in \textup{(b)} starts from a stack and produces one extension. It does not say that testing on the slices determines an arbitrary classifying topos. For example, the \hyperref[vi1-pair-examples]{binary operations on a fixed infinite set} in Chapter~\ref{ch:vi1-classifying} give the same stack on \(\Set\) as a discrete set of operations. The two classification problems differ on sheaves over a space.

\subsection*{Three problems that are crossed out}

Problem~6 asks for the left exact functors along which two topoi can be glued. The question is crossed out and marked as settled in the margin, and the additional condition is accessibility by Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)}. In problem~7 he asks whether the isomorphism classes of the morphisms between two topoi form a small set, and the margin says no. For example, by Lemma~\ref{lem:vi1-functors-on-small-category} there is a topos \(P\) such that \(\uHom_{\mathrm{top}}(X,P)\) is the opposite of the category \(X\) for all topoi \(X\). For \(X=\Set\) the isomorphism classes of the objects do not form a small set. The last problem is a diagram of sober spaces and topoi suggesting a 2-adjoint given by the space of fiber functors. We denote by \(\lvert E\rvert\) the sober space that belongs to the points of~\(E\).

\begin{proposition}\label{prop:vi1-space-of-points}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item On the topoi with enough points \(E\mapsto\lvert E\rvert\) is left adjoint to the functor \(Y\mapsto\Top(Y)\) from sober spaces to topoi.
    \item On all topoi the functor \(Y\mapsto\Top(Y)\) does not have a left adjoint.
    \item \(E\mapsto\lvert E\rvert\) is not right adjoint to \(Y\mapsto\Top(Y)\), not even on the topoi with enough points.
  \end{enumerate}
\end{proposition}
\sourcecredit{\textup{(a)} is \cite[IV, 7.8~a), e)]{SGA4}.}

\begin{proof}
  (a) If \(E\) has enough points, there is a small set of points of \(E\) that form a conservative family. With the topology for which the open sets are the sets \(\{p\mid p^*(U)\ne\varnothing\}\) for the opens \(U\) of \(E\), it is a space \(X'\) with \(\Op(X')\simeq\Op(E)\). We take for \(\lvert E\rvert\) the sober space of \(X'\), and use Proposition~\ref{prop:vi1-space-from-topos}(b) and~(d).

  (b) Let \(E\) be the topos of the sheaves on a complete Boolean algebra \(B\ne0\) without atoms, so that \(\Op(E)=B\). Suppose that there is a sober space \(L\) with \(\uHom_{\mathrm{top}}(E,\Top(Y))\simeq\uHom_{\mathrm{top}}(\Top(L),\Top(Y))\) for all sober spaces \(Y\). For the space \(D\) of Proposition~\ref{prop:vi1-space-from-topos}(e) this gives an isomorphism of ordered sets \(B\simeq\Op(L)\). So every open set of \(L\) is closed, and by Proposition~\ref{prop:vi1-boolean-topoi}(b) the space \(L\) is discrete. But the ordered set of the parts of a nonempty set has atoms, and \(B\ne0\).

  (c) Let \(G\) be a group with two elements. Then \(\lvert B_G\rvert\) is a point. There is one continuous map from the circle to this point. But the circle has two torsors under \(G\), up to isomorphism, so there are two morphisms from the topos of the circle to \(B_G\).
\end{proof}

\section{Sequences of adjoint functors}\label{sec:vi1-adjoint-chains}

Let \(f\colon C\to C'\) and \(g\colon C'\to C\) be functors between small categories, and let \(g\) be right adjoint to \(f\). Then
\begin{equation}\label{eq:vi1-chain-step}
  f^*=g_!\qquad\text{and}\qquad f_*=g^*.
\end{equation}
Indeed, for \(F\in\widehat{C'}\) and \(x\in C\) one has \(g_!(F)(x)=\colim F(y)\), where the limit is taken over the pairs of an object \(y\) of \(C'\) and an arrow \(x\to g(y)\). These are the arrows \(f(x)\to y\), and among them there is a universal one, the identity of \(f(x)\). So the limit is \(F(f(x))\). The second equation follows by adjunction. In particular one has the sequence
\[
  f_!,\quad f^*=g_!,\quad f_*=g^*,\quad g_*
\]
in which each functor is left adjoint to the next one. A crossed-out calculation on scan~50 of cote~161-3 shows the same: \(f_!\) extends \(f\), \(f^*\) extends the right adjoint \(g\) of \(f\), if it exists, and \(f_*\) extends the right adjoint of \(g\), if it exists.

On scan~81 of cote~19 he uses this to construct sequences of \(n\) functors between two topoi such that each is right adjoint to the preceding one and none is fully faithful. Then he asks whether such a sequence can be infinite in both directions. He remarks that it is sufficient to find two functors \(f\) and \(g\) such that \(g\) is left adjoint and right adjoint to \(f\), and on scan~80 he gives an example. Let \(C\) be a category with an object \(e\) that is both initial and final, and let \(f\colon C\to C\) be the constant functor with the value~\(e\).

\begin{proposition}\label{prop:vi1-biinfinite-adjoints}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item Let \(C\) and \(f\) be as above, and suppose that \(C\) has an object \(a\) that is not isomorphic to \(e\). Then \(f\) is left adjoint and right adjoint to itself, and so is the functor \(f^*=f_!=f_*\) from \(\widehat C\) to \(\widehat C\). It is not fully faithful. So
    \[
      \ldots,\ f^*,\ f^*,\ f^*,\ \ldots
    \]
    is a sequence of functors between topoi, infinite in both directions, in which each functor is right adjoint to the preceding one and none is fully faithful.
    \item The smallest example is the category \(C\) with two objects \(e\) and \(a\) and the arrows \(u\colon a\to e\), \(v\colon e\to a\), \(w=vu\) besides the identities, with \(uv=\id\). In this case \(\widehat C\) is the category of the pairs \((A,w)\) of a set \(A\) and a map \(w\colon A\to A\) with \(w^2=w\), and \(f^*(A,w)=(w(A),\id)\).
    \item There are sequences of this kind in which no two functors are isomorphic.
  \end{enumerate}
\end{proposition}
\sourcecredit{\textup{(a)}: \cite[cote~19, scans~80--82]{GrothCote19}. For the possible shapes of maximal adjoint sequences between ordered sets see Hoffmann's account \cite[pp.~191--192]{Hoffmann1980} of Booth \cite{Booth1972}. The condition on full faithfulness is treated below. Compare \cite[Theorems~27.5--27.7]{Hua2026OpenProblems}.}

\begin{proof}
  (a) One has \(\Hom(f(x),y)=\Hom(e,y)\) and \(\Hom(x,f(y))=\Hom(x,e)\), and both sets have exactly one element. So \(f\) is right adjoint to itself. By \eqref{eq:vi1-chain-step} with \(g=f\) we have \(f^*=f_!\) and \(f_*=f^*\). For \(P\in\widehat C\) the presheaf \(f^*(P)\) is constant with the value \(P(e)\). The two endomorphisms \(\id\) and \(a\to e\to a\) of \(a\) are different, since \(a\) is not isomorphic to \(e\). They induce two different endomorphisms of the presheaf \(\Hom(-,a)\), and \(f^*\) transforms both into the identity, because \(\Hom(e,a)\) has one element.

  (b) A presheaf \(P\) on \(C\) consists of the sets \(A=P(a)\) and \(P(e)\) and maps \(P(e)\to A\to P(e)\) whose composition is the identity. So \(P(e)\) is identified with the image of the map \(w\colon A\to A\), and \(w^2=w\).

  (c) For an integer \(k\) let \(a_k\) and \(b_k\) be the monotone maps \(a_k(x)=2x+k\) and \(b_k(y)=\lfloor(y-k)/2\rfloor\) from the ordered set \(\Z\) to itself. The relation \(a_k(x)\le y\) is equivalent to \(x\le b_k(y)\), and \(b_k(y)\le x\) is equivalent to \(y\le a_{k+1}(x)\). So in the sequence
  \[
    \ldots,\ a_k,\ b_k,\ a_{k+1},\ b_{k+1},\ \ldots
  \]
  each functor is right adjoint to the preceding one. The functors \(b_k\) are not fully faithful, since \(b_k(k+1)=b_k(k)\). To have this for all members we take the ordered set \(I=\Z\times\Z\) and the sequence \(\ldots,\ a_k\times b_k,\ b_k\times a_{k+1},\ a_{k+1}\times b_{k+1},\ \ldots\) of functors from \(I\) to \(I\). They are pairwise different, and none is fully faithful. If \(f_n\) are the members of this sequence, then by \eqref{eq:vi1-chain-step} the functors \(f_n^*\) from \(\widehat I\) to \(\widehat I\) form a sequence in which each is right adjoint to the preceding one. They are pairwise not isomorphic, since \(f_n^*\) determines the map \(f_n\). The functor \(f_n^*\) is fully faithful if and only if \(f_{n-1}^*f_n^*=(f_nf_{n-1})^*\) is isomorphic to the identity by the adjunction morphism. This means that \(f_nf_{n-1}\) is the identity, and it is equivalent to the full faithfulness of~\(f_{n-1}\).
\end{proof}

A member of an infinite sequence has adjoints on both sides. So it commutes with all limits, and it is at the same time an inverse image functor and a direct image functor of morphisms of topoi, as he requires on scan~81.

For comparison, the disjoint union of two copies of \(\Z\) is used in \cite[Theorems~27.5--27.6, pp.~135--136]{HuaProblemTenV3} and \cite[Theorems~27.5--27.6, pp.~152--153]{Hua2026OpenProblems}. The same test proves even nonfaithfulness for the product used here. Every \(f_n\) misses a parity in one coordinate. Choose a pair \(q\) with this missing parity in that coordinate. Define a presheaf with two elements at \(q\) and a singleton elsewhere, with all maps into the two-element set from strictly larger elements taking value zero. These restrictions compose, since a chain that starts and ends at \(q\) is constant. By Yoneda there are two maps to this presheaf from the presheaf represented by \(q\). They agree on restriction along \(f_n\).

As GPT-6 Astra (OpenAI, ChatGPT Pro mode) observed in comparing the remark following the proof there with scans~80--82, the fully faithful restriction on a single copy is \(b_k^*\), denoted \(r_k^*\) in that notation. Indeed \(a_k^*\dashv b_k^*\) has invertible counit since \(b_ka_k=\id\), while \(a_k^*\) loses the same two maps at a missed integer. The two copies in that proof ensure that every term misses such an integer.

\begin{correction}[19, scans~80 and~82]\label{corr:vi1-idempotent}
  In the example in (b) on scan~80 he writes that one can choose \(w^2=\id\) or \(w^2=w\). There is no choice, because \(w=vu\) and \(uv=\id\) imply \(w^2=v(uv)u=w\). Accordingly the topos \(\widehat C\) does not consist of the sets \(A\) with a bijection \(w\) and a retraction of \(A/w\) onto a set of fixed points, as on scan~82, but of the sets with an idempotent map. His description of \(f\) remains right: \(f\) assigns to \((A,w)\) the set \(E=w(A)\) with the identity.
\end{correction}

In applying \textup{(a)} to scan~80 it matters that we require \(a\not\simeq e\). The condition \(a\ne e\) on the sheet allows two objects with just one arrow between each ordered pair. This category is not discrete, yet both objects are zero and the constant functor is an equivalence \cite[Theorem~27.7 and following remark, pp.~153--154]{Hua2026OpenProblems}. GPT-6.2 Astra and GPT-6 Astra checked the computation of \(w^2\) on scan~80 on 18 and 27~November 2026 respectively.

\emph{The data on scan~82.} There is a way to use the bijection on that sheet as it stands \cite[scan~82]{GrothCote19}. Denote it by \(\sigma\), reserving \(w\) for the idempotent. Each fixed point forms an orbit by itself. A subset \(E\subset A^\sigma\) with a retraction of the orbit set \(A/\langle\sigma\rangle\) onto \(E\) gives, by composition with the quotient and the inclusion, a map \(w\) with
\[
             w^2=w,\qquad w\sigma=\sigma w=w .
\]
Conversely these equations give \(E=w(A)\) and the desired retraction. With maps commuting with both operators this is the category of actions of the group \(\Z\) with an absorbing zero adjoined. Its generator acts by \(\sigma\), the zero by \(w\). Compare Johnstone's description by central idempotents \cite[Theorem~1.3 and Example~1.4]{Johnstone1996}.

The endofunctor on the sheet sends \(A\) to \(w(A)\) with both operators the identity. Maps from this object to \(B\) land in \(w(B)\), and maps from \(A\) to \(w(B)\) factor uniquely through \(w(A)\). The resulting bijections with the functions \(w(A)\to w(B)\) are natural. Thus the endofunctor is again self-adjoint. On a two-element set with \(\sigma=\id\) and \(w\) constant it identifies \(\id\) and \(w\). This gives a second reading of the infinite chain, with an extra automorphism in the data. Setting \(\sigma=\id\) recovers the five-arrow example.

If one of the two topoi is the category of sets, all possible sequences are known. For a topos \(E\) let \(\pi\) be the morphism from \(E\) to \(\Set\). So \(\pi_*(F)=\Hom(e,F)\), and \(\pi^*(S)\) is the sum of copies of the final object~\(e\), one for each element of \(S\).

\begin{proposition}[Hora]\label{prop:vi1-chains-to-sets}
  Let \(E\) be a topos. We consider sequences of functors, alternately from \(\Set\) to \(E\) and from \(E\) to \(\Set\), in which each functor is right adjoint to the preceding one. If such a sequence has more than five members, then \(\pi_*\) is also left adjoint to \(\pi^*\), and the sequence is a part of
  \[
    \ldots,\ \pi^*,\ \pi_*,\ \pi^*,\ \pi_*,\ \ldots
  \]
\end{proposition}
\sourcecredit{\cite[Theorem~2.7, Remark~2.8]{Hora2025}.}

\begin{proof}
  Let \(G\colon\Set\to E\) be a member of the sequence that is neither the first nor the last one. Then \(G\) commutes with projective and with inductive limits. So it preserves final objects and sums, and it is isomorphic to \(\pi^*\). If the sequence has at least six members, there are two functors of this kind with only one functor \(H\) between them. This \(H\) is right adjoint and left adjoint to \(\pi^*\), so it is \(\pi_*\). The other members are determined by the uniqueness of adjoint functors.
\end{proof}

Five members are possible. Let \(E\) be the topos of the maps \(A\to B\) between sets, that is, the topos of the space with two points of which exactly one is closed. The functors
\[
  S\mapsto(\emptyset\to S),\quad(A\to B)\mapsto B,\quad S\mapsto(S=S),\quad(A\to B)\mapsto A,\quad S\mapsto(S\to e)
\]
form such a sequence. It cannot be continued, because the first functor does not preserve the final object and the last one does not preserve the empty set \cite[Example~2.4]{Hora2025}.

The topoi \(\widehat C\) in Proposition~\ref{prop:vi1-biinfinite-adjoints}(a) are of the other kind. Since \(e\) is initial and final in \(C\), the value \(P(e)\) of a presheaf \(P\) is both its projective limit and its inductive limit. So \(\pi_*(P)=P(e)\) is also left adjoint to \(\pi^*\), and Grothendieck's functor is \(f^*=\pi^*\pi_*\). Lawvere calls a topos with this property a \emph{quality type}. For him the fundamental example consists of the sets with an idempotent map \cite[Definition~1 and Section~VI]{Lawvere2007}. This is the case of scan~80, with \(\sigma=\id\) in the description following Correction~\ref{corr:vi1-idempotent}.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi1-spaces-answers}

The table contains the pages of cote~161-3 that belong to this chapter, the page of cote~123, and the list of problems in cote~19. The problems have the numbers of the list.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote 161-3}} \\ \addlinespace[0.35em]
24, 25 & Topologies and preorders, the two adjoint functors & Right: Proposition~\ref{prop:vi1-essential-spaces}. On scan~24 one inequality is reversed (\(y\ge x\) instead of \(y\le x\)) \\ \addlinespace[0.35em]
25 & \(\beta\) is left exact and does not commute with infinite products & Right: Proposition~\ref{prop:vi1-essential-spaces}(b) \\ \addlinespace[0.35em]
26, 49 & Irreducible closed parts; \(\Top(\beta(I))\simeq\widehat I\); the points are the pro-objects & Right: Proposition~\ref{prop:vi1-essential-spaces}(c), (d) \\ \addlinespace[0.35em]
26, 27 & When is \(X\to\widetilde X\) surjective? & Proposition~\ref{prop:vi1-artinian-orders}. The remark in the margin is Lemma~\ref{lem:vi1-essential-points-sober} \\ \addlinespace[0.35em]
27, 41, 49 & When is a topos both of the form \(\Top(X)\) and of the form \(\widehat C\)? & Theorem~\ref{thm:vi1-spatial-presheaf-topoi} \\ \addlinespace[0.35em]
27 & Three equivalent 2-categories & Only with a restriction on the ordered sets or on the morphisms: Correction~\ref{corr:vi1-essential-morphisms} \\ \addlinespace[0.35em]
35, 37 & What can be recovered from \(\Top(X)\)? & Proposition~\ref{prop:vi1-space-from-topos} and the list after it \\ \addlinespace[0.35em]
35 & A product of epimorphisms need not be an epimorphism & Right: the example in Section~\ref{sec:vi1-space-topos} \\ \addlinespace[0.35em]
35 & \(\Top(X)\) consists of the functors \(\Top(X)^\op\to\Set\) that commute with projective limits & Right, for every topos: \cite[IV, 1.2]{SGA4} \\ \addlinespace[0.35em]
37 & Continuous maps and morphisms of topoi & Right if \(Y\) is sober: Proposition~\ref{prop:vi1-space-from-topos}(b) \\ \addlinespace[0.35em]
37 & Seven reasons for the notion of a topos & For quotients see Remark~\ref{rem:vi1-local-equiv-etendues}, for gluing Theorem~\ref{thm:vi1-artin-gluing}, for ``modular topoi'' Proposition~\ref{prop:vi1-modular-topos}, for algebraic structures Chapter~\ref{ch:vi1-structures} \\ \addlinespace[0.35em]
39 & The functors \(f^*\) for continuous maps \(f\colon X\to Y\) are all functors that are left exact and commute with inductive limits & Right, since he assumes that \(X\) and \(Y\) are sober: Proposition~\ref{prop:vi1-space-from-topos}(b). For a given \(Y\) it is true for all \(X\) if and only if \(Y\to\widetilde Y\) is surjective \\ \addlinespace[0.35em]
39, 55 & Do a few exactness properties imply all others? & Theorem~\ref{thm:vi1-exactness-properties}, Counterexample~\ref{ce:vi1-uncountable-quotient} \\ \addlinespace[0.35em]
41 & A generating subcategory \(C\) of \(E\) defines an embedding \(E\to\widehat C\) & Right: \cite[IV, 1.2.1]{SGA4} \\ \addlinespace[0.35em]
41 & Generators and their use for representable functors and cogenerators & Right: Theorem~\ref{thm:vi1-representable-accessible}, \cite[I, 8.12.7]{SGA4}; for strict cogenerators see Section~\ref{sec:vi1-codense} \\ \addlinespace[0.35em]
41 & The points of \(\Top(Z,G)\) have automorphisms & They form the stabilizer: Proposition~\ref{prop:vi1-points-automorphisms-slices}(b) \\ \addlinespace[0.35em]
43 & The 2-category of topoi, equivalences of topoi & \cite[IV, 3]{SGA4} \\ \addlinespace[0.35em]
43, 45 & Morphisms from \(E\) to \(\Top(X)\); the space \(D\); \(T_0\)-spaces are subspaces of products \(D^I\) & Right: Proposition~\ref{prop:vi1-space-from-topos}(c), (d), (e) \\ \addlinespace[0.35em]
45 & Morphisms from \(\widehat C\) and to \(\widehat C\) & Right: \eqref{eq:vi1-from-presheaves} and the text after it \\ \addlinespace[0.35em]
47 & Final and empty topos, induced topoi, sums & Right: Section~\ref{sec:vi1-presheaves-groups}; \cite[IV, 4.5, 8.7]{SGA4} \\ \addlinespace[0.35em]
50 & Presheaves and adjoint functors (crossed out) & Right: \eqref{eq:vi1-chain-step} \\ \addlinespace[0.35em]
51, 52 & Localization of \(B_G\) and of \(\Top(Z,G)\) & Right: Proposition~\ref{prop:vi1-points-automorphisms-slices}(a) \\ \addlinespace[0.35em]
53--55 & Sites, topologies, the associated sheaf & Right: Section~\ref{sec:vi1-sites} \\ \addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cote 123}} \\ \addlinespace[0.35em]
40 & Which structures are preserved by the inverse image, and which by the direct image? & Printed in \cite[IV, 3.1.2]{SGA4}. Examples for the direct image: Example~\ref{ex:vi1-direct-image-structures} \\ \addlinespace[0.35em]
\multicolumn{3}{@{}l}{\emph{Cote 19}} \\ \addlinespace[0.35em]
78 (1) & Is an ``immersion'' characterized by the full faithfulness of \(f_*\)? & No. These are the embeddings of SGA~4: Section~\ref{sec:vi1-embeddings} \\ \addlinespace[0.35em]
78 (1) & Is the equivalence \(g\) between two embeddings unique? & Unique over a fixed target with the comparisons given. The triangle of inverse images gives a different answer. See Section~\ref{sec:vi1-embeddings} \\ \addlinespace[0.35em]
78 (1) & Criterion for open embeddings & Not sufficient. What is missing: Theorem~\ref{thm:vi1-open-embeddings} \\ \addlinespace[0.35em]
78 (1) & Criterion for closed embeddings & Right for spaces and for the \'etale topos of a scheme: Theorem~\ref{thm:vi1-closed-embeddings}. Not in general: Counterexample~\ref{ce:vi1-idempotent-topos} \\ \addlinespace[0.35em]
78 (1) & Theory of \(f_!\) and \(f^!\) & \cite[IV, 14]{SGA4}; for abelian categories Section~\ref{sec:vi1-abelian-gluing} \\ \addlinespace[0.35em]
78 (1) & Application to ``bonnes corresp.''\ and to the commutation of the \(H^i\) with inductive limits & The word is not explained on these pages. For the commutation see \cite[VI, 5.1]{SGA4} \\ \addlinespace[0.35em]
78 (2) & If \(f^*\) commutes with projective limits, does \(f_!\) exist? Is \(E_{/S}\to E\) typical? & Yes; no, but Theorem~\ref{thm:vi1-localizations} characterizes this case \\ \addlinespace[0.35em]
79 (3) & \(f^*\) fully faithful & Proposition~\ref{prop:vi1-connected-fibres} \\ \addlinespace[0.35em]
79 (3) & \(f_*\) and inductive limits, epimorphisms and families & Proposition~\ref{prop:vi1-exact-direct-image}, the \hyperlink{viaepifamilies}{test for families} and the \hyperlink{vialocalmaps}{adjunctions} \\ \addlinespace[0.35em]
79 (4) & \(f_*\) fully faithful & Section~\ref{sec:vi1-embeddings} \\ \addlinespace[0.35em]
79 (5) & Dominant morphisms; \(f^*\) conservative; \(f_*\) conservative & Propositions~\ref{prop:vi1-dominant-conservative}, \ref{prop:vi1-conservative-direct-image} \\ \addlinespace[0.35em]
79 (6) & Along which functors can one glue? (crossed out) & Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)} \\ \addlinespace[0.35em]
79 (7) & Do the classes of morphisms between two topoi form a small set? (crossed out) & No, as he notes: Section~\ref{sec:vi1-points-structure} \\ \addlinespace[0.35em]
79 (8a) & Structure of the noetherian topoi; is the category of the fiber functors sufficient? & Not without an additional structure: Example~\ref{ex:vi1-points-not-enough} and the text after it \\ \addlinespace[0.35em]
79 (8b) & Topoi in which every subobject has a complement & Proposition~\ref{prop:vi1-boolean-topoi} \\ \addlinespace[0.35em]
79 (8c) & Topoi that are generated by their opens & \cite[IV, 7.8]{SGA4}: Section~\ref{sec:vi1-points-structure} \\ \addlinespace[0.35em]
79 (9) & The category of the morphisms between ringed topoi & For small \'etale topoi of schemes, \hyperref[vi1-ringed-local]{local morphisms} give a discrete category up to equivalence. With arbitrary maps on rings an arrow can fail to be invertible. After forgetting the rings, pinning over a field again gives discreteness up to equivalence for schemes of finite type. \\ \addlinespace[0.35em]
79 (10) & Topoi and stacks & For groupoids with the size assumptions above, Proposition~\ref{prop:vi1-modular-topos} \\ \addlinespace[0.35em]
79 (11) & The space of the fiber functors as an adjoint (crossed out) & A left adjoint on the topoi with enough points: Proposition~\ref{prop:vi1-space-of-points} \\ \addlinespace[0.35em]
80--82 & Sequences of adjoint functors that are not fully faithful, of any length and infinite in both directions & They exist: Proposition~\ref{prop:vi1-biinfinite-adjoints}. For the smallest example see Correction~\ref{corr:vi1-idempotent}, and for sequences between a topos and \(\Set\) Proposition~\ref{prop:vi1-chains-to-sets} \\
\end{longtable}
}

\subsection*{Two tests for sheaves}

Some of the sheets filed with these notes take up a different question about sheaves. How much of a cohomological comparison can one test on constant coefficients? Grothendieck's plan for Expos\'e~IX of SGA~4 and his notes on the reduction to direct images of constant sheaves are on scans~29, 31, 33 and~40 of cote~19 \cite{GrothCote19}. Compare SGA~4 \cite[IX, 2.3--2.7, 5.5 and~5.8]{SGA4} with Tome~I.A \cite[Theorems~5.49 and~5.51, pp.~312--315]{TomeIA}.

\smallskip
\noindent\textit{Testing vanishing.}
The last lines of scan~38 and the opening of scan~40 belong together. If \(H\) is additive and takes short exact sequences to sequences exact in the middle, its vanishing passes to direct summands and extensions. Can we test it on the sheaves \(i_!p_*\mathbb F_\ell\) of scan~40, with \(i\) a locally closed immersion and \(p\) a finite \'etale cover of \emph{constant} degree? Following GPT-6.2 Astra, we read scans~38 and~40 together. The parenthesis about the scheme \(X\) is uncertain. Here is what would happen if we allowed \(X\) to be non-quasi-compact.

Take a disjoint union of points \(\operatorname{Spec}k\), indexed by \(m\geq1\), with \(k\) algebraically closed of characteristic different from~\(\ell\). The sheaf \(F\) with stalk \(\mathbb F_\ell^m\) at the \(m\)-th point is constructible. Indeed each affine open meets only finitely many points \cite[IX, 2.3]{SGA4}. The example is due to GPT-6 Astra (OpenAI, ChatGPT Pro mode, 27~November 2026). As Codex (OpenAI GPT-6.3 Astra, Ultra) observed in studying the degree of the cover for Tome~I.A, using the orders of stalks also allows extensions of groups killed by different powers of~\(\ell\). In the abelian category \(\mathcal A\) of constructible abelian \(\ell\)-primary sheaves, the objects with a uniform finite bound on these orders form a Serre subcategory \(\mathcal B\). Subquotients inherit a bound and bounds multiply in extensions. A cover of degree \(d\) gives a bound \(\ell^d\), whereas \(F\) has none.

To pass from generation to vanishing, take Gabriel's exact quotient \(Q\colon\mathcal A\to\mathcal A/\mathcal B\) \cite[III, Section~1, pp.~365--368]{Gabriel1962}, \cite[Tag~02MS]{StacksProject}. Its kernel is precisely \(\mathcal B\). Thus
\[
  H(E)=\operatorname{Hom}_{\mathcal A/\mathcal B}(QF,QE)
\]
is left exact and vanishes on all the proposed test sheaves, while \(H(F)\) contains the nonzero identity. Restricted to constructible \(\mathbb F_\ell\)-sheaves, \(H\) is even exact. A short exact sequence splits on each point and the points are disjoint opens. Taking this exact functor in a single degree and zero in all other degrees gives a cohomological functor.

Two hypotheses matter here. First, the disjoint union of split covers of degrees \(m\) over the respective points is finite \'etale and its direct image of \(\mathbb F_\ell\) is \(F\) itself. Second, \(F\) is the filtered union of its restrictions to finite sets of points extended by zero. Our \(H\) kills each of these and hence fails to preserve this colimit. Expos\'e~IX, Proposition~5.5 assumes compatibility with filtered colimits on all \(\ell\)-sheaves and a quasi-compact and quasi-separated base. Its tests are \(q_*j_!\mathbb F_\ell\), with \(q\) finite and \(j\) open in the source of \(q\), the composite \(qj\) of finite presentation. Remark~5.8 gives the corresponding generation statement on such a base.

Scans~36 and~38 compare two cohomological functors. An isomorphism through degree \(n\) and a monomorphism in degree \(n+1\) play different roles in passing to subobjects and extensions. The use of these conditions in base change occupies scans~37, 39, 42 and~43. For the reduction of proper base change to the projective line over locally noetherian bases see Corollary~5.61 of Tome~I.A. Theorem~5.62 there treats the test on geometric fibres of scan~34. The proof on p.~321 assumes the base locally noetherian and uses both \((n-1)\)-acyclicity and local \((n-1)\)-acyclicity for \(\ell\). See also the table at the end of \cite[Section~5.4, pp.~311--323]{TomeIA}, by Claude Opus 5.6 (effort max), for the passages of Expos\'es~IX, XII, XV and~XVI.

\smallskip
\noindent\textit{Testing an isomorphism with supports.}
On scan~32 Grothendieck crosses out a criterion for purity, leaving a marginal warning about \'etale extensions. As GPT-6.2 Astra observes, within the cancelled passage he crosses out separately a condition in degree \(2c\), where \(c\) is the codimension. Concentration of local cohomology in that degree alone says nothing about which class generates it. Here is the stronger condition used in Proposition~5.63 of \cite[pp.~321--322]{TomeIA}. For a regular excellent scheme \(Y\), a regular closed subscheme \(i\colon Z\hookrightarrow Y\) of pure codimension \(c\) and \(\Lambda=\mathbb Z/m\) with \(m\) invertible on \(Y\), one tests the fundamental class
\[
 \operatorname{cl}(i)\colon
 \Lambda_Z\longrightarrow \mathrm Ri^!\Lambda_Y(c)[2c].
\]
Gabber's absolute purity theorem asserts that this map is an isomorphism. Thus \(\mathcal H^{2c}(\mathrm Ri^!\Lambda_Y)\simeq\Lambda_Z(-c)\). We use \(\mathrm Ri^!\) as in the theorem \cite[XVI, Theorem~3.1.1, p.~323]{Riou2014Purity}. At the introduction of the notation \(i^?\) on p.~312 the printed formula has \(i^\star\) in this place.

Scan~41 is a separate cancelled fragment. It shows a composite \(X_0\xrightarrow{j}Y\xrightarrow{i}X\) and suggests testing a map at a generic point \(z\) of \(X_0\) after applying \(\mathrm Rj^!\). GPT-6.2 Astra notes the abrupt end at the diagrams. The preceding identification of the map is missing. There is a precise reason why this test works \emph{if} \(j\) is closed and the cone \(C\) of the map is supported on \(X_0\) near~\(z\). For the complementary open immersion \(u\) the localization triangle is
\[
 j_*\mathrm Rj^!C\longrightarrow C\longrightarrow
 \mathrm Ru_*u^*C\longrightarrow (j_*\mathrm Rj^!C)[1].
\]
The third term vanishes there. Thus the vanishing of the stalk of \(\mathrm Rj^!C\) at a geometric point over \(z\) is equivalent to that of the corresponding stalk of \(C\). Transitivity gives \(\mathrm Rj^!\mathrm Ri^!\simeq\mathrm R(ij)^!\) for closed immersions. This explains the test without assigning a coefficient or a missing hypothesis to the fragment.

For instance, return to \(Z\subset Y\) and localize at a point \(z\) of \(Z\). In the proof by Riou \cite[XVI, Proposition~3.2.3]{Riou2014Purity} of a criterion he attributes to Fujiwara, one assumes point purity both on \(Z\) and on \(Y\) at every point of \(Z\). Let \(j\) now denote the inclusion of the closed point in the local scheme of \(Z\) at \(z\), and put \(e=\dim\mathcal O_{Z,z}\). By composition of Gysin maps \cite[XVI, Theorem~2.3.3]{Riou2014Purity},
\[
  \operatorname{cl}(ij)=
  \bigl(\mathrm Rj^!\operatorname{cl}(i)\bigr)(e)[2e]
  \circ\operatorname{cl}(j).
\]
The two point classes are isomorphisms, so \(\mathrm Rj^!\operatorname{cl}(i)\) is one too. Induct on \(e\). At \(e=0\) the point is the whole local scheme of \(Z\). For \(e>0\) the induction hypothesis makes the cone vanish on the punctured local scheme. The support test just proved finishes the induction.

\subsection*{Fiber functors and local systems}

The sheet filed upside down in cote~161-1 \cite[scan~17]{GrothCote161-1} concerns filtered \(F\)-crystals. In the box giving \(\rho\) the subscript appears to be \(\ell\). We use \(p\) for the calculation, following the scalar extension on the next line. Let \(\omega\) be a fiber functor on a neutral Tannakian category over \(\Q_p\), with group \(G\) of tensor automorphisms. Let \(\pi\) act on an extension field \(\Omega\) over \(\Q_p\) and on \(\omega\) by \(\rho\colon\pi\to G(\Q_p)\). A tensor grading \(\omega(M)_\Omega=\bigoplus_i M_\Omega(i)\) gives a cocharacter \(j_\Omega\colon\mathbf G_m\to G_\Omega\) acting by \(t^i\) on the summand of weight \(i\). Conversely, the coefficients of \(t^i\) in the Laurent polynomial coaction give the weight projections by coassociativity and the counit. This is the correspondence of Saavedra Rivano, IV.1.3, as stated by Ziegler \cite[Theorem~3.6, arXiv:1111.1981v4]{Ziegler2015}.

The grading is stable under the diagonal action \(x\mapsto\rho(\sigma)({}^{\sigma}x)\) if and only if
\[
  {}^\sigma j_\Omega=\operatorname{Int}(\rho(\sigma)^{-1})\circ j_\Omega
  \qquad(\sigma\in\pi).
\]
Indeed, the two sides have weight spaces \({}^\sigma M_\Omega(i)\) and \(\rho(\sigma)^{-1}M_\Omega(i)\), respectively. Equality of these spaces for all \(M,i\) says exactly that the diagonal action preserves the grading. It determines equality of the cocharacters since the actions on every object agree at the universal parameter \(t\). This is the calculation in the margin. For two lines over \(\Q_p\) of weights \(0,1\), interchanging the lines changes \(\operatorname{diag}(1,t)\) to \(\operatorname{diag}(t,1)\), whereas a diagonal matrix preserves the grading.

The formula alone also admits the trivial cocharacter. For a Hodge--Tate representation the grading is determined by requiring each weight space to be stable under the diagonal action and, after untwisting, generated by its invariants. For this \(p\)-adic interpretation and the splitting of the filtration in the de~Rham case, see the paragraphs by Claude Opus 5.6 (effort max) in Tome~II.A \cite[Appendix~A, Proposition~A.5 and the discussion following it, pp.~1278--1280]{TomeIIA}. References here to Tomes~I.A and~II.A follow the texts of 23~December 2026.

The cancelled page of a letter in cote~97 \cite[scan~17]{GrothCote97} asks how much of a space one recovers from complexes with locally constant cohomology. Chapter~\ref{ch:vi4-letters-to-breen} distinguishes recovery from the category itself from the test on a given map. For a map of connected CW complexes the latter detects homotopy equivalences when all integral local systems are admitted. For stalks of finite type and finitely many cells in each dimension it detects equivalences on profinite completions (Theorem~\ref{thm:vi4-detection-by-category}). For the question about exact functors see Proposition~\ref{prop:vi4-functors-and-maps}.

%% file: 02_quillen_carpet.tex
\chapter{The Quillen carpet}\label{ch:quillen-carpet}

In September 1968 Grothendieck wrote down what he had learned in conversations with Daniel Quillen. He gave the notes the title \emph{Tapis de Quillen}, the Quillen carpet. They are in cotes~162-5 and~111 \cite{GrothCote162-5,GrothCote111}. The first of these files also contains his notes of 6~September 1968 on formal categories and connections and a typescript by Quillen on a conjecture of Adams. (It also has a typed list of Quillen's publications up to 1970, on scan~20, and a printed article of Quillen on hermitian forms, on scans~51--56.)

The notes begin with the idea from which \emph{Pursuing Stacks} starts fifteen years later: small categories are as good as simplicial sets for describing homotopy types. A category \(C\) has a nerve, which is a simplicial set, and a simplicial set \(X\) has a category of simplices \(\Delta/X\). Up to homotopy these two constructions are inverse to each other (Proposition~\ref{prop:vi2-nerve-simplex}). From here the notes go in several directions. If a category has a sum, so has its nerve, and this leads to the groups \(K_0\) and~\(K_1\) of a ring. Closed manifolds form a category in which the morphisms from \(X\) to~\(Y\) are the bordism classes of maps to \(X\times Y\), in the same way as algebraic varieties and correspondences give the category of motives. And groupoids that are infinitely close to the identity are described by differential forms, connections, and curvature.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{A criterion for homotopy equivalences.} For topoi that are locally homotopically trivial he gives three conditions on a morphism in terms of the cohomology of local systems and of the derived category \(D^b_{\mathrm{lc}}\), and says that they are equivalent. We prove this (Theorem~\ref{thm:vi2-criterion}). In the margin he asks whether commutative local systems are sufficient in the first condition. They are not (Counterexample~\ref{ce:vi2-commutative-local-systems}). He also says that one can take any base ring different from~\(0\). This is true exactly for the rings in which no prime number is invertible (Proposition~\ref{prop:vi2-criterion-base-ring}).
  \item \emph{Multiple categories.} He wants to ask Quillen how the \(m\)-categories in the category of \(n\)-categories are related to \((m+n)\)-fold simplicial sets. We describe them as special \((m+n)\)-fold simplicial sets and say when such an object is an \((m+n)\)-category (Proposition~\ref{prop:vi2-multiple-categories}). Abelian groups in \(n\)-categories are the same as chain complexes of length~\(n\), and after localization they give the complexes with homology in the degrees \(0,\dots,n\) (Theorem~\ref{thm:vi2-abelian-groups-in-n-cat}). The notes contain the cases \(n\le2\), after Quillen, and announce the general one.
  \item \emph{Loop spaces.} Another question to Quillen is whether the connected pointed homotopy types are equivalent to the groups in the homotopy category. The loop functor is neither faithful, nor full, nor essentially surjective (Proposition~\ref{prop:vi2-loop-functor-not-full}).
  \item \emph{The groups \(K_i\).} For a monoidal category the universal Gr-\(n\)-category is obtained by group completion and truncation. By a theorem of Segal, when the components already form a group only the truncation is needed (Proposition~\ref{prop:vi2-h-space-of-a-tensor-category}). The nerve of an additive category is contractible. For its split \(K\)-theory one uses the isomorphisms (Proposition~\ref{prop:vi2-two-k0}). He supposes that the right groups \(K_i\) of an abelian category are defined by ``true'' triangulated categories. For a small abelian category the usual triangulated category \(D^b\) determines the groups up to isomorphism (Proposition~\ref{prop:vi2-k-theory-derived-category}).
  \item \emph{Bordism.} By a theorem of Quillen the category of manifolds and bordism classes has a universal property, in which one starts from the homotopy classes of maps between manifolds. Grothendieck wants to replace homotopy by homological equivalence. This changes nothing: if two maps induce the same homomorphism on cohomology modulo~\(2\), they already have the same direct and inverse images in the category of bordism classes (Proposition~\ref{prop:vi2-bordism-corr}). There is a natural lifting of cohomology modulo~\(2\) to bordism that respects products, by a theorem of Quillen and tom Dieck, but none that respects inverse images and Gysin homomorphisms (Proposition~\ref{prop:vi2-bordism-liftings}). Grothendieck characterizes the cohomology classes of submanifolds as those on which all Steenrod operations of positive degree vanish. This condition is neither necessary nor sufficient (Proposition~\ref{prop:vi2-steenrod-submanifolds}). The classes of submanifolds are closed under products, but not under sums or under composition of correspondences (Proposition~\ref{prop:vi2-submanifold-classes}). As he supposes, the representations of the group scheme of the Steenrod algebra that come from manifolds do not form an abelian category (Proposition~\ref{prop:vi2-representations-from-manifolds}).
  \item \emph{Formal categories.} With nilpotent augmentation ideals at every level, a formal category is a groupoid (Proposition~\ref{prop:vi2-formal-groupoid-diff}), and every formal category has a de~Rham complex; whether \(\delta\delta=0\) is always true was a question of Illusie (Theorem~\ref{thm:vi2-de-rham-complex-of-a-formal-category}). The notes attribute to Quillen the theorem that over \(\Q\) the arrow algebras of adic formal categories with flat \(\Omega\) are equivalent to the de~Rham complexes with flat~\(\Omega\). The theorem is printed in Illusie's book on the cotangent complex, with an indication of the proof. We prove it, with divided powers and over every ring (Theorem~\ref{thm:vi2-quillen-formal-categories}). We also prove what the notes add to it: structures of descent on a module are the same as integrable connections, and the cohomology of the formal category is de~Rham cohomology (Theorem~\ref{thm:vi2-descent-data-and-connections}). In the adic case over \(\Q\), if \(\Omega\) is locally free of finite type, the formal category is the dual of an enveloping algebra (Theorem~\ref{thm:vi2-formal-categories-lie-rinehart}). For a de~Rham complex the bracket on the dual of \(\Omega\) satisfies the identity of Jacobi. For this one needs \(\delta\delta=0\) not only on functions but also on~\(\Omega\) (Proposition~\ref{prop:vi2-theta-lie-jacobi}). The cyclic sum in the margin need not vanish. We trace the sign to the interchange of two arguments. His two definitions of the curvature of a connection differ by a sign (Proposition~\ref{prop:vi2-curvature-signs}).
  \item \emph{The conjecture of Adams.} We explain the proof by algebraic geometry in characteristic~\(p\) that Quillen sketches in the typescript, prove the steps that he carries out there (Proposition~\ref{prop:vi2-quillen-adams}), and say how it was completed.
\end{enumerate}

\section{Categories and simplicial sets}\label{sec:carpet}

A small category \(C\) has a \emph{nerve} \(S(C)\). This is the simplicial set whose \(n\)-simplices are the chains \(c_0\to c_1\to\dots\to c_n\) of arrows of~\(C\), that is, the functors \([n]\to C\). A functor \(C\to D\) is the same as a map of simplicial sets \(S(C)\to S(D)\), and a simplicial set \(X\) is isomorphic to a nerve if and only if for every \(n\ge2\) the map
\[
  X_n\longrightarrow X_1\times_{X_0}X_1\times_{X_0}\dots\times_{X_0}X_1
\]
that takes a simplex to its \(n\) consecutive edges is bijective (Grothendieck \cite[Proposition~4.1]{GrothendieckFGA212}). The objects of the category are then the elements of~\(X_0\), its arrows are those of~\(X_1\), and the composite of two arrows is the third side of the triangle in \(X_2\) that they determine. The bijection for \(n=3\) says that the composition is associative. So categories are special simplicial sets.

What he learned from Quillen is that up to homotopy every simplicial set is of this kind \cite[cote~111, scans~2--4]{GrothCote111}, \cite[cote~162-5, scans~3--5, 33--35]{GrothCote162-5}. The \emph{category of simplices} \(T(X)=\Delta/X\) of a simplicial set \(X\) has as objects the simplices of~\(X\). An arrow from \(x\in X_m\) to \(y\in X_n\) is a monotone map \(\alpha\colon[m]\to[n]\) with \(\alpha^*y=x\). We call a functor a \emph{weak equivalence} if the map of the nerves is one. The notes call it an \emph{homotopisme}.

\begin{proposition}[Quillen]\label{prop:vi2-nerve-simplex}
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every simplicial set \(X\) there is a weak equivalence \(ST(X)\to X\), natural in~\(X\). A map \(f\) of simplicial sets is a weak equivalence if and only if the functor \(T(f)\) is one.
  \item For every small category \(C\) there is a weak equivalence \(TS(C)\to C\), natural in~\(C\).
  \item If one inverts the weak equivalences on both sides, \(S\) and \(T\) become equivalences of categories that are inverse to each other.
  \item A category \(C\) and its opposite \(C^{\op}\) are connected by two natural weak equivalences. They take a contravariant functor \(F\) on \(C\) for which all maps \(F(u)\) are bijective to the covariant functor that has the same values on the objects, and \(F(u)^{-1}\) in the place of~\(F(u)\).
  \item Let \(F\) be a covariant functor from \(C\) to abelian groups for which all \(F(u)\) are bijective. Then \(H^i(SC;F)\simeq\lim^iF\) for all~\(i\), where on the left \(F\) is taken as a system of local coefficients on the nerve, and on the right are the derived functors of the inverse limit over~\(C\).
\end{enumerate}
\end{proposition}

\sourcecredit{The statements of \cite[cote~111, scans~2--4]{GrothCote111}, where they are attributed to Quillen. Parts~\textup{(a)} to~\textup{(c)} are in Illusie \cite[Chap.~VI, Th\'eor\`eme~3.3 and Corollaire~3.3.1, p.~21]{Illusie1972CCDII}; see also Latch \cite{Latch1977}. The category of arrows used for~\textup{(d)} is in Quillen \cite[\S 1, p.~94]{Quillen1973}. Small categories with these weak equivalences form a model category (Thomason \cite[Theorem~4.9, p.~321]{Thomason1980}).}

\begin{proof}
(a) A \(k\)-simplex of \(ST(X)\) consists of a chain \([n_0]\to[n_1]\to\dots\to[n_k]\) of monotone maps and a simplex \(x\in X_{n_k}\). Let \([k]\to[n_k]\) be the map that takes \(i\) to the image of the last element of~\([n_i]\). It is monotone. If one restricts \(x\) along it, one obtains a \(k\)-simplex of~\(X\), and this defines a natural map \(\lambda_X\colon ST(X)\to X\).

If \(X=\Delta[n]\), the category \(T(X)\) has a final object. So both sides are contractible, and \(\lambda_X\) is a weak equivalence. The set \(ST(X)_k\) is the sum of the sets \(X_{n_k}\) over the chains above. Hence \(ST\) commutes with colimits and respects injective maps. Every \(X\) is obtained by attaching simplices along their boundaries, one dimension after the other, and weak equivalences are compatible with pushouts along injective maps and with unions of increasing sequences. So \(\lambda_X\) is a weak equivalence for every~\(X\). The second assertion follows from \(\lambda_Y\circ ST(f)=f\circ\lambda_X\).

(b) The functor takes a chain \(c_0\to\dots\to c_n\) to its last object~\(c_n\). By Quillen's Theorem~A \cite[\S 1, p.~93]{Quillen1973} it is enough to show that the category \(TS(C)/c\) is contractible for every object \(c\) of~\(C\). Its objects are the chains \(c_0\to\dots\to c_n\) with an arrow \(c_n\to c\), and these are the simplices of the nerve of~\(C/c\). So \(TS(C)/c=TS(C/c)\). By~(a) this category has the homotopy type of \(C/c\), which has a final object.

(c) This follows from (a) and~(b).

(d) Let \(A\) be the category whose objects are the arrows \(u\colon a\to b\) of~\(C\), and whose morphisms from \(u\) to \(u'\colon a'\to b'\) are the pairs of arrows \(v\colon a'\to a\), \(w\colon b\to b'\) with \(u'=wuv\). The source is a functor \(s\colon A\to C^{\op}\) and the target is a functor \(t\colon A\to C\). Both are cofibered. The fiber of \(s\) at \(a\) is the category of the arrows of \(C\) with source~\(a\), and the fiber of \(t\) at \(b\) is the opposite of \(C/b\). Both have an initial object. So \(s\) and \(t\) are weak equivalences, by the corollary of Theorem~A \cite[\S 1, p.~93]{Quillen1973}. Let \(F'\) be the covariant functor made from \(F\) as in the statement. For \(u\colon a\to b\) the map \(F(u)\colon F'(b)=F(b)\to F(a)\) is bijective, and it is natural in~\(u\): if \(u'=wuv\), then \(F(u')F(w)^{-1}=F(v)F(u)\). So the functors \(F't\) and \(Fs\) on \(A\) are isomorphic.

(e) For every functor \(F\) from \(C\) to abelian groups let \(C^\bullet(F)\) be the complex with the terms \(C^n(F)=\prod_{c_0\to\dots\to c_n}F(c_n)\) and the usual differential. It is exact in~\(F\), and its cohomology in degree \(0\) is \(\lim F\). Let \(I\) be an injective abelian group, \(c\) an object of~\(C\), and \(F(x)=I^{\Hom(x,c)}\). Then \(C^\bullet(F)\) is the complex of the cochains of the nerve of \(C/c\) with values in~\(I\). Since \(C/c\) is contractible, its cohomology is zero in positive degrees. Every functor can be embedded in a product of functors of this kind. So the cohomology of \(C^\bullet(F)\) is given by the derived functors of the inverse limit. If all \(F(u)\) are bijective, \(C^\bullet(F)\) is also the complex by which one defines the cohomology of the simplicial set \(SC\) with the local coefficients~\(F\).
\end{proof}

With this the notes give a criterion for a functor \(C\to C'\) to be a weak equivalence. For every local system \(F'\) on~\(C'\), with inverse image \(F\) on~\(C\), the maps \(\lim^iF'\to\lim^iF\) have to be bijective for all \(i\) for which they are defined: for \(i=0\) if \(F'\) is a system of sets, for \(i\le1\) if it is one of groups, for all \(i\) if it is one of abelian groups. This is the criterion of Artin and Mazur in the form that Illusie gives, after Quillen, for simplicial sets \cite[Chap.~VI, Crit\`ere~3.2.1, p.~21]{Illusie1972CCDII}. Subsection~\ref{subsec:vi2-criterion} treats it for topoi.

\begin{remark}[The passage from a category to its topos is not full]
\label{rem:vi2-category-to-topos-not-full}
After the nerve, the typescript associates to \(C\) the topos \(\widetilde{C}\) of presheaves on \(C\), and expresses doubt in parentheses about full faithfulness of \(C\mapsto\widetilde{C}\) \cite[cote~111, scan~2]{GrothCote111}.
It is not full, already for morphisms from the point.
Let \(C\) be the category with one object and one non-identity arrow \(e\), with \(e^2=e\).
A presheaf on \(C\) is a set \(X\) with an idempotent map \(e_X\).
The functor \(X\mapsto\{x\in X\mid e_X(x)=x\}\) is the equalizer of the identity and \(e_X\), and also their coequalizer, since \(e_X\) maps \(X\) onto this subset and is the identity on it; so it commutes with all limits and all colimits, and it is the fiber functor of a point of the topos \(\widetilde{C}\).
It is not isomorphic to the fiber functor \(X\mapsto X\) of the point defined by the unique object of \(C\): on the representable presheaf \(\{1,e\}\) the first has one element and the second has two.
So the topos \(\widetilde{C}\) has a point that comes from no functor from the one-point category to \(C\).
\end{remark}

For a simplicial set \(X\) the presheaves on \(T(X)\) are the simplicial sets over~\(X\) \cite[Expos\'e~I, Proposition~5.11]{SGA4}. The presheaf that belongs to \(p\colon Y\to X\) takes a simplex \(x\) of \(X\) to \(p^{-1}(x)\), and all its restriction maps are bijective if and only if \(Y\) is a covering of~\(X\). So a local system \(F\) of abelian groups on \(X\) is a sheaf on a topos, the topos of the simplicial sets over~\(X\), and by Proposition~\ref{prop:vi2-nerve-simplex} its cohomology there is the classical cohomology of \(X\) with the coefficients~\(F\). Classically it is defined by the cochains \(\prod_{x\in X_n}F(x)\). The typescript has the sign \(\coprod\) here, and a note in the margin asks whether it should be~\(\prod\). It should.

On \cite[cote~111, scan~4]{GrothCote111} the typescript names what is still missing: an interpretation by sheaves of the classical cohomology groups of a covariant system of coefficients and of the homology groups of a contravariant one, and conversely an interpretation in classical terms of the sheaf cohomology of a contravariant system.
His affirmative answer in the margin holds in all three cases.
Let \(C=\Delta/X\) be the category of simplices of \(X\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item A covariant system is a functor \(F\) from \(C\) to abelian groups, that is, an abelian object of the topos of covariant functors from \(C\) to sets.
  The global sections of this topos are the inverse limit over \(C\).
  The right Kan extension of \(F\) along \(C\to\Delta\) is \([n]\mapsto\prod_{x\in X_n}F(x)\), since for an \(m\)-simplex \(x\) every arrow \([n]\to[m]\) of \(\Delta\) comes from exactly one arrow of \(C\) with target~\(x\).
  It is exact in \(F\), and the derived functors of the inverse limit of a cosimplicial abelian group are the cohomology groups of its complex.
  So the classical cohomology groups of \(F\) are the cohomology groups of this topos.
  \item In the same way, for a contravariant system \(F\) the complex with the terms \(\bigoplus_{x\in X_n}F(x)\) computes the left derived functors of the direct limit over \(C^{\op}\), that is, of the left adjoint of the constant sheaf functor on the topos of presheaves on \(C\); compare \cite[\S 1, pp.~90--91]{Quillen1973}, where the reference is to Gabriel and Zisman.
  \item The cohomology of a contravariant system \(F\) on the topos of presheaves on \(C\) is computed by the cochains \(\prod_{c_0\to\dots\to c_n}F(c_0)\) on the nerve of \(C\).
\end{enumerate}

\subsection{A criterion for homotopy equivalences of topoi}\label{subsec:vi2-criterion}

Let \(C\to C'\) be a functor between small categories. Quillen had shown that it is a homotopy equivalence if and only if it induces an equivalence \(D^b_{\mathrm{lc}}(C')\to D^b_{\mathrm{lc}}(C)\). Here \(D^b_{\mathrm{lc}}\) is the category of the bounded complexes of abelian sheaves whose cohomology sheaves are locally constant, a full subcategory of the derived category. Grothendieck thinks that this easy result can be generalized to topoi, and he writes down the condition that one needs \cite[scans~4--5]{GrothCote111}, \cite[scans~5--6]{GrothCote162-5}. A \emph{local system} on a topos is a locally constant sheaf of sets, of groups, or of abelian groups.

\begin{definition}\label{def:vi2-locally-homotopically-trivial}
A topos \(\mathcal X\) is \emph{locally homotopically trivial} if for every object \(U\) of \(\mathcal X\) and every integer \(n\ge1\) there is a covering \((U_i\to U)\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every local system of sets on \(U\) becomes constant on \(U_i\), and every section over \(U\) of a constant sheaf becomes constant on \(U_i\).
\item For every abelian group \(G\) and \(1\le j\le n\) the map \(H^j(U,G)\to H^j(U_i,G)\) is zero.
\end{enumerate}
\end{definition}
\sourcecredit{\cite[scan~4]{GrothCote111}.}

The topos of presheaves on a small category has this property: one covers an object by representable presheaves. So has the topos of sheaves on a CW complex. In a note at the foot of the page he warns that the condition is typically not satisfied by schemes with the \'etale topology, but that it is satisfied by locally noetherian schemes with the Zariski topology. We first check these two remarks.

\begin{proposition}\label{prop:vi2-zariski-etale}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The topos of sheaves on a locally noetherian topological space is locally homotopically trivial.
\item Let \(U\) be an integral normal scheme that has connected Galois coverings of arbitrarily high degree, for instance the spectrum of a field whose absolute Galois group is infinite, or a smooth connected affine curve over an algebraically closed field of characteristic zero that is not isomorphic to the affine line. A scheme \(X\) for which there is an \'etale morphism \(U\to X\) is not locally homotopically trivial for the \'etale topology.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(x\) be a point and \(U_0\) a noetherian open neighborhood of~\(x\). Let \(\mathcal F\) be the smallest set of irreducible closed subsets of \(U_0\) that contains the irreducible components of \(U_0\) and, with \(Z\) and \(Z'\), the irreducible components of \(Z\cap Z'\). It is finite. For it is the union of finite sets \(\mathcal F_0\subset\mathcal F_1\subset\cdots\), and an element of \(\mathcal F_{k+1}\) that is not in \(\mathcal F_k\) is strictly contained in an element of \(\mathcal F_k\) that is not in \(\mathcal F_{k-1}\). If \(\mathcal F\) were infinite, there would be an infinite strictly decreasing sequence of closed subsets, by K\"onig's lemma. Let \(U\) be the complement in \(U_0\) of the elements of \(\mathcal F\) that do not contain~\(x\). These \(U\) form a base of neighborhoods of~\(x\), since one can start with any~\(U_0\).

Let \(Z\) be the union of finitely many, and at least one, of the sets \(Z'\cap U\) with \(x\in Z'\in\mathcal F\). We show by noetherian induction that \(Z\) is connected, that every local system on \(Z\) is constant, and that \(H^j(Z,G)=0\) for \(j\ge1\) and every abelian group~\(G\). If \(Z\) is irreducible, this is true, because every non-empty open subset of \(Z\) is connected, and constant sheaves are flasque. Otherwise let \(A\) be an irreducible component of~\(Z\), and \(B\) the union of the others. Then \(B\) and \(A\cap B\) are smaller sets of the same kind, because an irreducible component of \(Z'\cap Z''\) that does not contain \(x\) does not meet~\(U\). As \(A\cap B\) is connected, a sheaf on \(Z\) that is constant on \(A\) and on~\(B\) is constant. The exact sequence \(0\to G_Z\to G_A\oplus G_B\to G_{A\cap B}\to0\) shows that \(H^j(Z,G)=0\) for \(j\ge1\). For \(Z=U\) we obtain (i) and~(ii), for all \(n\) at once.

(b) Let \(U'\to U\) be \'etale of finite type with \(U'\) connected and non-empty, and let \(K'/K\) be the extension of the function fields, which is finite. If a connected Galois covering \(V\) of \(U\) becomes constant on~\(U'\), then the function field of \(V\) is contained in~\(K'\), and the degree of the covering is at most \([K':K]\). Every covering of \(U\) has a refinement by schemes~\(U'\) of this kind. So no covering of \(U\) makes all local systems on \(U\) constant.
\end{proof}

\begin{lemma}\label{lem:vi2-locally-trivial}
Let \(\mathcal X\) be a locally homotopically trivial topos.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\mathcal X\) is locally connected. If it is connected, there is a group \(\pi_1(\mathcal X)\) such that the category of local systems of sets on \(\mathcal X\) is equivalent to that of the sets with an action of \(\pi_1(\mathcal X)\).
\item Let \(A\) be a ring, let \(M\) and \(N\) be \(A\)-modules, and let \(A_{\mathcal X}\), \(M_{\mathcal X}\), \(N_{\mathcal X}\) be the constant sheaves. Then \(\underline{\Ext}^q_{A_{\mathcal X}}(M_{\mathcal X},N_{\mathcal X})\) is the constant sheaf \(\Ext^q_A(M,N)_{\mathcal X}\), for all~\(q\).
\end{enumerate}
\end{lemma}
\sourcecredit{For (b) with \(A=\Z\) see \cite[scan~5]{GrothCote111}.}

\begin{proof}
(a) Let \((S_\alpha)\) be a family of sets, and for every \(\alpha\) let \(s_\alpha\) be a section over \(U\) of the constant sheaf \((S_\alpha)_{\mathcal X}\). By (i) there is one covering of \(U\) on which all \(s_\alpha\) are constant. So the family \((s_\alpha)\) comes locally from sections of \((\prod S_\alpha)_{\mathcal X}\). These are unique, because \((\prod S_\alpha)_{\mathcal X}\to\prod(S_\alpha)_{\mathcal X}\) is always injective, and hence they glue. This shows that the functor \(S\mapsto S_{\mathcal X}\) commutes with products. Hence it commutes with all limits, and it has a left adjoint. This means that every object of \(\mathcal X\) is a sum of connected objects. The covering of the final object given by~(i) makes all local systems constant. For the existence of \(\pi_1(\mathcal X)\) under these conditions see \cite[Corollary~3, p.~309]{BarrDiaconescu1981}.

(b) Let \(P=A^{(I)}\) be a free module. The sheaf \(\underline{\Ext}^q_{A_{\mathcal X}}(P_{\mathcal X},N_{\mathcal X})\) is associated with the presheaf \(U\mapsto\prod_IH^q(U,N)\). By~(ii) it is zero for \(q\ge1\), and for \(q=0\) it is the product \(\prod_IN_{\mathcal X}\), that is, the constant sheaf \(\Hom_A(P,N)_{\mathcal X}\) by~(a). Now take a free resolution of \(M\), and use that \(S\mapsto S_{\mathcal X}\) is exact.
\end{proof}

He calls a morphism of topoi a homotopy equivalence if it satisfies the following condition~(a), and he states that three conditions are equivalent.

\begin{theorem}\label{thm:vi2-criterion}
Let \(f\colon\mathcal X\to\mathcal X'\) be a morphism between locally homotopically trivial topoi. The following conditions are equivalent.
\begin{enumerate}[leftmargin=2.7em]
\item[\textup{(a)}] For every local system \(F\) on \(\mathcal X'\) the maps \(H^i(\mathcal X',F)\to H^i(\mathcal X,f^*F)\) are bijective: for \(i=0\) if \(F\) is a sheaf of sets, for \(i\le1\) if \(F\) is a sheaf of groups, and for all \(i\) if \(F\) is a sheaf of abelian groups.
\item[\textup{(a\('\))}] The functor \(f^*\) from the abelian local systems on \(\mathcal X'\) to those on \(\mathcal X\) is an equivalence, and for every abelian local system \(F\) on \(\mathcal X'\) and every \(i\) the map \(H^i(\mathcal X',F)\to H^i(\mathcal X,f^*F)\) is bijective.
\item[\textup{(b)}] The functor \(f^*\colon D^b_{\mathrm{lc}}(\mathcal X')\to D^b_{\mathrm{lc}}(\mathcal X)\) is an equivalence.
\end{enumerate}
They imply that \(f^*\) is an equivalence between the local systems of sets, and that \(D^b_{\mathrm{lc}}(\mathcal X',A)\to D^b_{\mathrm{lc}}(\mathcal X,f^*A)\) is an equivalence for every locally constant sheaf of rings \(A\) on~\(\mathcal X'\). In \textup{(a)} it is enough to take the constant sheaves of sets for \(i=0\), the constant sheaves of groups for \(i=1\), and all abelian local systems.
\end{theorem}
\sourcecredit{\cite[scans~4--5]{GrothCote111} and \cite[scans~5--6]{GrothCote162-5}, with the main steps of the proof. In (a) on scans~5 and~6 respectively a restriction on \(i\) is crossed out. In (a\('\)) the superscript \(i\) is clearer in cote~111. Compare the all-degree criterion of Artin and Mazur \cite[Theorem~4.3, p.~36, and Corollary~4.4]{ArtinMazur1969}. For pointed connected pro-homotopy types their test uses the completed fundamental pro-group and twisted abelian cohomology. Here we may work component by component and take all groups. The \(H^1\) test below recovers the fundamental group. For simplicial sets compare Quillen \cite[Chapter~II, \S3]{Quillen1967}. For locally connected topoi Berner \cite[Proposition~1.16]{Berner2017} gives a criterion for equivalence of protruncated shapes using \(H^0\) of locally constant sets, \(H^1\) of constant groups and all degrees for locally constant abelian groups. Local connectedness here follows from Lemma~\ref{lem:vi2-locally-trivial}(a). For the change brought about by stopping in a given degree see Theorem~\ref{thm:vi4-criteria}.}

\begin{proof}
Assume (a) in the weaker form of the last sentence. The set \(H^0(\mathcal X,S_{\mathcal X})\) is the set of maps \(\pi_0(\mathcal X)\to S\). For \(S=\{0,1\}\) we see that \(\pi_0(\mathcal X)\to\pi_0(\mathcal X')\) is bijective, and we may assume that \(\mathcal X\) and \(\mathcal X'\) are connected. Let \(\varphi\colon\pi_1(\mathcal X)\to\pi_1(\mathcal X')\) be the homomorphism that is given by~\(f\) up to conjugation. If \(G\) is a group, the \(G\)-torsors on \(\mathcal X\) are local systems, so \(H^1(\mathcal X,G)\) is the set of the homomorphisms \(\pi_1(\mathcal X)\to G\) up to conjugation. By Yoneda's lemma, applied to the category of groups and conjugacy classes of homomorphisms, there is a homomorphism \(\psi\) in the opposite direction such that \(\varphi\psi\) and \(\psi\varphi\) are inner automorphisms. So \(\varphi\) is bijective, and \(f^*\) is an equivalence for local systems of sets, hence also for those of groups and of abelian groups. This gives~(a\('\)).

Assume (a\('\)). The maps \(\pi_0(\mathcal X')\to\Z\) are the elements of \(H^0(\mathcal X',\Z)\), so \(\pi_0(\mathcal X)\to\pi_0(\mathcal X')\) is bijective, and we may again assume that the topoi are connected. The abelian local systems on \(\mathcal X\) are the left modules over the ring \(\Z[\pi_1(\mathcal X)]\), and this is the ring of endomorphisms of the forgetful functor from these modules to the abelian groups. Since \(f^*\) is an equivalence and commutes with the forgetful functors, \(\Z[\pi_1(\mathcal X)]\to\Z[\pi_1(\mathcal X')]\) is bijective, and so is~\(\varphi\). So \(f^*\) is an equivalence for local systems of sets and of groups. As \(H^0(\mathcal X,F)\) is the set of morphisms from the final object to~\(F\), and as the torsors under a local system of groups are local systems, (a)~follows.

Assume (a\('\)), and let \(A\) be a locally constant sheaf of rings on~\(\mathcal X'\). Let \(F\) and \(G\) be \(A\)-modules that are locally constant. Locally \(A\), \(F\), \(G\) and, by~(i), the operations on them are constant. So by Lemma~\ref{lem:vi2-locally-trivial}(b) the sheaves \(\underline{\Ext}^q_A(F,G)\) are abelian local systems, and their inverse images on \(\mathcal X\) are the sheaves \(\underline{\Ext}^q_{f^*A}(f^*F,f^*G)\). The spectral sequences
\[
  H^p\bigl(\mathcal X',\underline{\Ext}^q_A(F,G)\bigr)\Longrightarrow\Ext^{p+q}_A(F,G)
\]
for \(\mathcal X'\) and for \(\mathcal X\) show that the maps \(\Ext^n_A(F,G)\to\Ext^n_{f^*A}(f^*F,f^*G)\) are bijective. By induction on the number of cohomology sheaves that are not zero, \(f^*\) is fully faithful on \(D^b_{\mathrm{lc}}(\mathcal X',A)\). Its image is a triangulated subcategory that contains all locally constant \(f^*A\)-modules, because \(f^*\) is an equivalence for local systems. So \(f^*\) is an equivalence. For \(A=\Z\) this is~(b).

Assume (b). The functor \(f^*\) is exact, so it commutes with the formation of the cohomology sheaves. An abelian local system \(F\) on \(\mathcal X'\) with \(f^*F=0\) is zero by~(b). So an object of \(D^b_{\mathrm{lc}}(\mathcal X')\) is an abelian local system, placed in degree~\(0\), if and only if its image is one. This gives the first part of~(a\('\)). The second part follows from \(H^i(\mathcal X',F)=\Hom(\Z,F[i])\).
\end{proof}

He leaves open whether commutative local systems suffice in~(a), marking the issue again in the margin. One cannot, not even for finite ordered sets.

\begin{counterexample}[Commutative local systems do not suffice]\label{ce:vi2-commutative-local-systems}
There is a finite ordered set \(P\) such that \(P\) is connected, \(H^i(P,G)=0\) for all \(i\ge1\) and all abelian groups~\(G\), and \(\pi_1(P)\ne1\). The functor from \(P\) to the one-point category induces bijections on the cohomology of all abelian local systems on the point, but it is not a homotopy equivalence.
\end{counterexample}
\sourcecredit{Answers the question in the margin of \cite[scan~5]{GrothCote111}.}

\begin{proof}
Let \(K\) be a finite simplicial complex with the homotopy type of a finite connected CW complex whose reduced homology is zero and whose fundamental group is not trivial, for instance of the complex of dimension~\(2\) in \cite[Example~2.38]{Hatcher2002}. Let \(P\) be the set of the simplices of~\(K\), ordered by inclusion. Its nerve is the barycentric subdivision of~\(K\).
\end{proof}

Another example is the map \(BG\to BG^+\) of Quillen's plus construction, for a perfect group \(G\ne1\). The class of the maps that preserve the cohomology of all abelian local systems on the target does not even have the ``two out of three'' property (Proposition~\ref{prop:vi4-bl-homology}(c)).

In (a\('\)) it is not enough to consider the cohomology of constant sheaves. There are a finite CW complex \(X\) and an inclusion \(S^1\to X\) that induces isomorphisms of the fundamental groups and of the cohomology with constant coefficients, but is not a homotopy equivalence \cite[Example~4.35]{Hatcher2002}.

He says that one can take an arbitrary base ring in Quillen's theorem, provided the ring is nonzero for the converse \cite[scan~4]{GrothCote111}. The converse needs more than that.

\begin{proposition}[Base rings]\label{prop:vi2-criterion-base-ring}
Let \(R\) be a ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that no prime number is invertible in~\(R\). If \(f\colon\mathcal X\to\mathcal X'\) is a morphism between locally homotopically trivial topoi and \(f^*\colon D^b_{\mathrm{lc}}(\mathcal X',R)\to D^b_{\mathrm{lc}}(\mathcal X,R)\) is an equivalence, then \(f\) satisfies the conditions of Theorem~\textup{\ref{thm:vi2-criterion}}.
\item Suppose that a prime number \(p\) is invertible in~\(R\). There is a finite ordered set \(P\) that is simply connected, but not contractible, such that the functor from \(P\) to the one-point category \(e\) induces an equivalence \(D^b_{\mathrm{lc}}(e,R)\to D^b_{\mathrm{lc}}(P,R)\).
\end{enumerate}
\end{proposition}
\sourcecredit{Corrects \cite[scan~4]{GrothCote111}.}

\begin{proof}
(b) Let \(P\) be the ordered set of the simplices of a finite triangulation of the space \(S^2\cup_pe^3\), where the cell \(e^3\) is attached by a map of degree~\(p\). Its only reduced homology group is \(H_2(P,\Z)=\Z/p\). So \(P\) is not contractible, but \(H^i(P,G)=0\) for \(i\ge1\) and every abelian group \(G\) on which the multiplication by \(p\) is bijective. The local systems on \(P\) are constant. For \(R\)-modules \(M,N\) the multiplication by \(p\) is bijective on the groups \(\Ext^q_R(M,N)\), and the proof of the theorem shows that \(f^*\) is an equivalence on \(D^b_{\mathrm{lc}}(-,R)\).

(a) We have \(R\ne0\). As in the proof of the theorem one sees that \(\pi_0(\mathcal X)\to\pi_0(\mathcal X')\) is bijective, that for connected topoi \(R[\pi_1(\mathcal X)]\to R[\pi_1(\mathcal X')]\) is bijective, so that \(f^*\) is an equivalence for local systems of sets and of groups, and that \(H^i(\mathcal X',M)\to H^i(\mathcal X,f^*M)\) is bijective for all local systems of \(R\)-modules~\(M\). For a bounded complex \(F\) of abelian local systems on \(\mathcal X'\) let \(C(F)\) be the cone of \(\mathbf R\Gamma(\mathcal X',F)\to\mathbf R\Gamma(\mathcal X,f^*F)\). It is an exact functor of~\(F\). It commutes with products: by (i) and~(ii) a product of local systems \(F_\alpha\) is a local system, and the derived functors of the product vanish on them, so that \(\mathbf R\Gamma(\mathcal X,\prod F_\alpha)=\prod\mathbf R\Gamma(\mathcal X,F_\alpha)\). By Lemma~\ref{lem:vi2-locally-trivial}(a) \(f^*\) commutes with these products. We know that \(C(M)=0\) for the local systems of \(R\)-modules, and we have to show that \(C(F)=0\) for all abelian local systems~\(F\).

If \(pF=0\) for a prime number~\(p\), then \(F\otimes_{\F_p}(R/pR)\) is a local system of \(R\)-modules. As an abelian local system it is a sum of copies of~\(F\), and \(F\) is a direct factor, because \(R/pR\ne0\). So \(C(F)=0\). It follows that \(C(F)=0\) if \(nF=0\) for an integer \(n\ge1\). If \(F\) is a local system of vector spaces over~\(\Q\), the same argument applies with \(F\otimes_\Q(R\otimes\Q)\), since \(R\otimes\Q\ne0\): if we had \(n\cdot1=0\) in \(R\) for some \(n\ge1\), the prime numbers that do not divide \(n\) would be invertible.

Let now \(F\) be arbitrary. The sequence \(0\to\Z\to\Q\to\Q/\Z\to0\) gives a distinguished triangle
\[
  \mathbf R\!\Hom(\Q/\Z,F)\longrightarrow\mathbf R\!\Hom(\Q,F)\longrightarrow F\longrightarrow\mathbf R\!\Hom(\Q/\Z,F)[1].
\]
Here the complexes are computed with free resolutions of length~\(1\), so they are complexes of products of copies of~\(F\). The cohomology of the second one consists of local systems of vector spaces over~\(\Q\), so \(C\) vanishes on it. The group \(\Q/\Z\) is the union of its subgroups \(\frac1{k!}\Z/\Z\), so \(\mathbf R\!\Hom(\Q/\Z,F)\) is part of a triangle whose two other terms are \(\prod_k\mathbf R\!\Hom(\Z/k!,F)\). The cohomology of \(\mathbf R\!\Hom(\Z/k!,F)\) is killed by~\(k!\). So \(C\) vanishes on the first complex, too, and \(C(F)=0\).
\end{proof}

In the equivalence of (a) and~(b) he sees a first justification for defining homotopy types by means of the category \(D^b_{\mathrm{lc}}(\mathcal X)\), if necessary together with the subcategory of local systems, the cohomology functor and the tensor product \cite[scans~5--6]{GrothCote111}. He came back to this idea in 1975 and in 1983. It is the subject of Section~\ref{sec:vi4-linearization-letter}: this category with its tensor product contains more than the cohomology of the space, but it does not determine the homotopy type.

\section{Multiple categories and the groups \texorpdfstring{\(K_i\)}{Ki}}\label{sec:multinerve}

The second section of the notes is about \(n\)-categories \cite[cote~111, scans~6--11]{GrothCote111}, \cite[cote~162-5, scans~7--12, 37--42]{GrothCote162-5}. It begins with the categories in the category \((\Cat)\), the \emph{double categories}. Such an object consists of two categories \(C_0\) and \(C_1\) with functors for source, target, identities and composition. If one replaces the categories by their nerves, it becomes a bisimplicial set. For example, every category \(C\) gives the double category with \(C_0=C\) in which \(C_1\) is the category of the arrows of~\(C\). The corresponding bisimplicial set is \(X_{pq}=\Hom([p]\times[q],C)\). The elements of \(X_{11}\) are the commutative squares of~\(C\), and one can read such a square in two ways as a morphism of arrows. An \emph{\(n\)-fold category} is a category in the category of \((n-1)\)-fold categories. A \(2\)-category is a double category for which \(C_0\) is a set, that is, for which \(C_0\) has no arrows except the identities. A strict \(n\)-category is a category in the category of strict \((n-1)\)-categories whose objects form a set.

Grothendieck reports tentatively that \(n\)-categories have a simple description by \(n\)-fold simplicial sets, and he wants to ask Quillen how the \(m\)-categories in \((n\text{-}\Cat)\) are related to \((m+n)\)-fold simplicial sets. In the following proposition, that \(X_{p_1\dots p_n}\) \emph{does not depend} on some of the variables means that all the operators in these variables act on it as bijections.

\begin{proposition}\label{prop:vi2-multiple-categories}
Let \(m,n\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The nerve identifies the \(n\)-fold categories with the \(n\)-fold simplicial sets that are nerves in each variable, for all values of the other variables. The symmetric group \(\mathfrak S_n\) acts on them by permutation of the variables.
  \item The strict \(n\)-categories are the \(n\)-fold categories \(X\) with the following property. If \(p_i=0\) for some \(i<n\), then \(X_{p_1\dots p_n}\) does not depend on \(p_{i+1},\dots,p_n\).
  \item An \(m\)-category in the category of strict \(n\)-categories is an \((m+n)\)-fold category that has the property of~\textup{(b)} in the first \(m\) variables, for all values of the other~\(n\), and in the last \(n\) variables, for all values of the first~\(m\). For \(0\le j\le m\) its cells of dimension \(j\) form an \(n\)-category~\(C_j\). It is an \((m+n)\)-category if and only if \(C_{m-1}\) is a set.
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the question to Quillen on \cite[cote~111, scan~7]{GrothCote111}. The case \(n=2\) of~\textup{(a)} and~\textup{(b)} is on scans~6 and~7. The description of the strict \(n\)-categories in~\textup{(b)} is the one that Tamsamani weakens \cite{Tamsamani1999}. Grothendieck remembers it in 1983 in the letter to Quillen (Section~\ref{sec:vi4-other-models}).}

\begin{proof}
(a) In a category \(\mathcal D\) with fiber products the categories are the simplicial objects \(K\) for which all the maps \(K_p\to K_1\times_{K_0}\dots\times_{K_0}K_1\) are isomorphisms \cite[Corollaire~4.2]{GrothendieckFGA212}. We take for \(\mathcal D\) the category of \((n-1)\)-fold categories. By induction it is a full subcategory of the category of \((n-1)\)-fold simplicial sets. It is closed under fiber products, because it is defined by conditions on fiber products.

(b) The full subcategory of the strict \((n-1)\)-categories is closed under fiber products, too. So a strict \(n\)-category is an \(n\)-fold category \(X\) such that \(X_{0,p_2,\dots,p_n}\) does not depend on \(p_2,\dots,p_n\), and such that for every \(p_1\) the other variables give a strict \((n-1)\)-category. By induction the second condition is the property of~(b) for \(2\le i<n\), and the first is the one for \(i=1\).

(c) The \(m\)-categories in a category \(\mathcal D\) with fiber products are described by~(b), with \(m\)-fold simplicial objects of~\(\mathcal D\). This gives the first assertion. The \(n\)-category \(C_j\) is obtained if one takes \(1\) for the first \(j\) of the first \(m\) variables and \(0\) for the others. If \(X\) is an \((m+n)\)-category, the property of~(b) for \(i=m\) shows that \(C_{m-1}\) is a set.

Conversely, let \(C_{m-1}\) be a set. We have to show that for \(i\le m\) and \(p_i=0\) the set \(X_{p_1\dots p_{m+n}}\) does not depend on the last \(n\) variables. If \(i<m\), it does not depend on~\(p_m\), and we can take \(p_m=0\). So let \(p_m=0\). Since \(X\) is a nerve in each of the first \(m-1\) variables, we obtain from the sets with \(p_1,\dots,p_{m-1}\le1\) all others by fiber products. For these values of the variables we have one of the \(n\)-categories \(C_j\) with \(j\le m-1\). The identities embed \(C_j\) in \(C_{m-1}\) as a retract. So all these \(n\)-categories are sets, and so are their fiber products.
\end{proof}

If one asks in~(b) for equivalences where there are bijections, one comes to weak \(n\)-categories (Section~\ref{sec:vi4-other-models}). The property of~(b) is not symmetric in the variables. A category \(C\) is also a \(2\)-category without \(2\)-cells other than identities, with \(X_{pq}=S(C)_p\). If one exchanges \(p\) and~\(q\), one obtains a double category that is not a \(2\)-category, unless \(C\) is a set.

Exchanging the directions as on \cite[cote~111, scan~7]{GrothCote111} and \cite[cote~162-5, scan~8]{GrothCote162-5} leaves the diagonal \(Y_{k,k}\) unchanged. It can change the answer to a test on one direction. Consider K\"unzer's question \cite[\S\S1--2]{KunzerDirection} and the following example by Codex. Take two objects \(a,b\), with \(a\to b\) horizontally, \(b\to a\) vertically, and only the squares forced by identities. Include the point \(a\). For this inclusion, K\"unzer's test at \(n=0\) takes the horizontal simplicial set of vertical arrows starting at the constant horizontal string on \(a\) and maps it by target to the horizontal nerve of objects. Indeed the preceding vertical string at \(a\) consists of identities, so its length \(m\) makes no difference.

Before the exchange only the identity is available. The test map includes one endpoint in an interval and is a weak equivalence. After the exchange there are two choices, the identity and the former horizontal arrow. They give a constant two-point simplicial set, since there is no square joining them with constant source at \(a\). The test map now includes both endpoints of the horizontal interval and fails on components. The diagonal throughout consists of two intervals joined at both ends. See the discussion in Chapter~2 of Tome~VI.B, \emph{What a single diagonal can miss}, for the two questions of \cite[\S\S2--3]{KunzerDirection} and the distinction from testing over every simplex \cite{KunzerSimplex}.

In the same way the groups in \((\Cat)\), which the notes call \((\Cat)\)-groups, are the simplicial groups that are nerves. They are also the same as the crossed modules of J.~H.~C.~Whitehead. This was clear to Verdier and others in the sixties, and Brown and Spencer published a proof in 1976 \cite[Section~1]{BaezLauda2004}. For abelian groups in \((\Cat)\) the theorem of Dold and Kan gives an equivalence with the complexes \(0\leftarrow C_0\leftarrow C_1\leftarrow0\) of abelian groups. The objects of the category that belongs to such a complex are the elements of~\(C_0\), and the arrows from \(x\) to \(y\) are the \(z\in C_1\) with \(dz=y-x\). Grothendieck calls it his cherished construction of the Picard category of a complex.

An important complement, he writes, is that every Picard category is equivalent to a true \((\Cat)\)-group. Here a Picard category is what he also calls a Gr-category: a groupoid with an associative tensor product and a unit in which every object has an inverse (Chapter~\ref{ch:gr-categories-sinh}). A proof is in Baez and Lauda \cite[Proposition~8.3.9]{BaezLauda2004}. The typescript had the same statement for commutative Picard categories and commutative \((\Cat)\)-groups, but the words are crossed out, and a note in the margin says that a commutative Picard category can only be realized by a \((\Cat)\)-group that is not commutative. The obstruction is the symmetry \(x\otimes x\to x\otimes x\). It is the identity in a commutative \((\Cat)\)-group, while in a commutative Picard category it is given by a homomorphism from \(\pi_0\) to the elements of \(\pi_1\) that are killed by~\(2\), and every such homomorphism occurs (Theorem~\ref{thm:vi3-picard-twist}). If one forgets the symmetry, the category becomes equivalent to a commutative \((\Cat)\)-group again, by the same theorem.

For \((2\text{-}\Cat)\) Grothendieck explains Quillen's method. An abelian group among the double categories is a bisimplicial abelian group. By the theorem of Dold and Kan, applied in both directions, it is given by a double complex in the square \(0\le i,j\le1\). For a \(2\)-category the first row has only its term of degree zero. So three groups remain, and they form a chain complex of length~\(2\). The idea, he continues, is that the abelian groups in \((n\text{-}\Cat)\) correspond to the chain complexes of length~\(n\), ``up to isomorphism'' on both sides, or up to a natural notion of \(n\)-equivalence on the one side and in the derived category on the other. He hopes that Quillen will work this out. A direct proof is short.

\begin{theorem}\label{thm:vi2-abelian-groups-in-n-cat}
Let \(n\ge1\), and let \(A\) be an abelian group object of the category of strict \(n\)-categories. Its cells form abelian groups \(A_0,\dots,A_n\), with homomorphisms \(s,t\colon A_k\to A_{k-1}\) (source and target) and \(i\colon A_{k-1}\to A_k\) (identities) such that \(ss=st\), \(ts=tt\) and \(si=ti=\id\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The compositions are determined by these homomorphisms. If \(x\) and \(y\) are \(k\)-cells and \(s^{k-j}x=t^{k-j}y\) for some \(j<k\), then
\[
  x\circ_jy=x+y-i^{k-j}s^{k-j}x .
\]
Conversely, for all abelian groups \(A_k\) and homomorphisms \(s,t,i\) with the relations above, this formula defines an abelian group object of the category of strict \(n\)-categories. Every cell is invertible for every composition.
\item Let \(C_0=A_0\), let \(C_k=\Ker(s\colon A_k\to A_{k-1})\) for \(k\ge1\), and let \(d\) be the restriction of~\(t\). The functor \(A\mapsto(C_\bullet,d)\) is an equivalence from the category of abelian group objects of strict \(n\)-categories to the category of chain complexes of abelian groups in the degrees \(0,\dots,n\).
\item Let \(\pi_0(A)\) be the group of the objects modulo the \(1\)-cells, and for \(k\ge1\) let \(\pi_k(A)\) be the group of the \(k\)-cells from the identity of \(0\) to itself modulo the \((k+1)\)-cells. Then \(\pi_k(A)=H_k(C)\). If one inverts the homomorphisms that induce isomorphisms of all \(\pi_k\), one obtains the full subcategory of the derived category of abelian groups whose objects are the complexes with homology in the degrees \(0,\dots,n\).
\end{enumerate}
\end{theorem}

\sourcecredit{The statement of \cite[cote~111, scan~10]{GrothCote111}, \cite[cote~162-5, scans~11, 41]{GrothCote162-5}, in both of its forms. For strict \(\omega\)-categories it is in print: \textup{(b)} in Bourn \cite[Theorem~3.3]{Bourn1990}, and all three parts in Milburn \cite[Propositions~3.2 and~3.8, Theorem~3.7, Corollary~3.9]{Milburn2012}; see also Hubert \cite{Hubert2025}.}

\begin{proof}
(a) That the addition \(A\times A\to A\) is an \(n\)-functor means that every composition is a homomorphism on the group of composable pairs. Fix \(j<k\) and write \(\sigma=s^{k-j}\), \(\tau=t^{k-j}\), \(\iota=i^{k-j}\). If \(\sigma x=\tau y\), then
\[
  (x,y)=(x,\iota\sigma x)+(\iota\tau y,y)-(\iota\sigma x,\iota\sigma x)
\]
in the group of composable pairs. Since identities are units, the composition takes the three pairs to \(x\), \(y\) and \(\iota\sigma x\). This is the formula.

Conversely, define \(\circ_j\) by the formula. It is a homomorphism on composable pairs. As \(\sigma\iota=\tau\iota=\id\), we have \(\sigma(x\circ_jy)=\sigma y\) and \(\tau(x\circ_jy)=\tau x\). Identities are units, and both \((x\circ_jy)\circ_jz\) and \(x\circ_j(y\circ_jz)\) are equal to \(x+y+z-\iota\sigma x-\iota\sigma y\). The maps \(s\), \(t\) and \(i\) between neighboring levels are homomorphisms, and they commute with the iterated sources and identities that occur in the formula. So they respect the compositions. For the interchange law let \(l<j<k\), and let \(e=\iota\sigma\) be the map that takes a \(k\)-cell to the identity of its source of dimension~\(j\). It respects \(\circ_l\), and \(\circ_l\) is a homomorphism. Hence
\[
  (x\circ_jy)\circ_l(z\circ_jw)=(x\circ_lz)+(y\circ_lw)-e(x)\circ_le(z)=(x\circ_lz)+(y\circ_lw)-e(x\circ_lz),
\]
and this is \((x\circ_lz)\circ_j(y\circ_lw)\). Finally \(\iota\sigma x+\iota\tau x-x\) is inverse to \(x\) for~\(\circ_j\).

(b) We have \(sd=st=ss=0\) on \(C_k\), so \(d\) has values in \(C_{k-1}\), and \(dd=tt=ts=0\) on~\(C_k\). The map \(i\) splits \(s\), so that \(A_k=i(A_{k-1})\oplus C_k\), and by induction \(A_k\simeq C_0\oplus\dots\oplus C_k\). In these coordinates
\begin{gather*}
  s(c_0,\dots,c_k)=(c_0,\dots,c_{k-1}),\qquad i(c_0,\dots,c_{k-1})=(c_0,\dots,c_{k-1},0),\\
  t(c_0,\dots,c_k)=(c_0,\dots,c_{k-2},c_{k-1}+dc_k).
\end{gather*}
For every chain complex these formulas define homomorphisms with the required relations; \(tt=ts\) follows from \(dd=0\). Together with~(a) this gives a functor in the other direction, and the two functors are inverse to each other up to isomorphism.

(c) A \(k\)-cell with source zero is an element \(x\) of \(C_k\), and its target is \(dx\). So the \(k\)-cells from the identity of \(0\) to itself are the cycles. A \((k+1)\)-cell with the source \(x\) is of the form \(ix+c\) with \(c\in C_{k+1}\), and its target is \(x+dc\). So \(\pi_k(A)=H_k(C)\), also for \(k=0\) and for \(k=n\). It remains to invert the quasi-isomorphisms of complexes in the degrees \(0,\dots,n\). For all complexes in degrees \(\ge0\) this gives the full subcategory of the derived category whose objects have their homology in these degrees. For such a complex \(P\) let \(\tau P\) be the complex obtained from it if one replaces \(P_n\) by \(P_n/dP_{n+1}\) and omits the groups of higher degree. This is the left adjoint of the inclusion of the complexes of length~\(n\). Both functors respect quasi-isomorphisms, and \(\tau\) is the identity on complexes of length~\(n\). So they define adjoint functors between the localized categories, and the inclusion becomes fully faithful. Its image consists of the \(P\) for which \(P\to\tau P\) is a quasi-isomorphism, that is, \(H_k(P)=0\) for \(k>n\).
\end{proof}

He also wants to describe the homomorphisms between two such objects, in a sense he leaves open, by means of a complex \(\mathrm{RHom}\) \cite[cote~111, scan~10]{GrothCote111}. For \(n=1\) this is a theorem of Deligne, and it settles two notes in the margin of scan~8. Let \(P\) and \(P'\) be the categories that belong to the complexes \(C\) and \(C'\) of length~\(1\). The functors \(P\to P'\) with natural isomorphisms \(F(x+y)\simeq F(x)+F(y)\), compatible with associativity and commutativity, are the objects of a category of the same kind. It belongs to the complex \(\tau_{\le0}\mathrm{RHom}(C,C')\), where \(C\) and \(C'\) are placed in the degrees \(-1\) and~\(0\) \cite[Expos\'e~XVIII, 1.4.18]{DeligneSGA4XVIII}. So the isomorphism classes of these functors are the morphisms \(C\to C'\) of the derived category. There \(C\) is isomorphic to the sum of its homology groups, because \(\Ext^2_\Z=0\). So \(\pi_0\) and \(\pi_1\) are the only invariants of \(P\) up to equivalence, as the second note says.

The morphisms of the derived category describe the homomorphisms that respect the additive structure in the strict sense. For \(n\ge2\) there are more functors that are compatible with the symmetric tensor products only up to isomorphism. They correspond to maps of spectra. Take the group \(\F_2\) once as a set of objects, and once as the group of \(2\)-cells of a \(2\)-category with one object and one \(1\)-cell. In the derived category every morphism from the first to the second is zero, since \(\Ext^2_{\Z}(\F_2,\F_2)=0\). But the Steenrod operation \(\operatorname{Sq}^2\) is a map between the corresponding spectra that is not zero.

The classification by \((\Cat)\)-groups is much more restricted than the one of the groups in the homotopy category, Grothendieck remarks on scan~8, and he gives the reason. For a group in the homotopy category one only asks that there is an isomorphism of associativity. In a Gr-category it is given, and it has to satisfy conditions of compatibility. On scan~9 he wants to ask Quillen whether the loop space gives an equivalence between the connected objects of the pointed homotopy category and its group objects. A later note in the margin answers no: the functor is fully faithful, with a question mark, but not essentially surjective. It has none of these properties.

\begin{proposition}[The loop functor to group objects of the homotopy category]
\label{prop:vi2-loop-functor-not-full}
Let \(\Omega\) be the functor from connected pointed homotopy types to group objects of the pointed homotopy category.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \(\Omega\) is not faithful: there is a map \(f\colon\mathbb{RP}^\infty\to K(\Z/2\Z,2)\) that is not null-homotopic, with \(\Omega f=0\).
  \item \(\Omega\) is not full: there is a morphism of group objects \(S^1=\Omega\,\mathbb{CP}^\infty\to\Omega\,\mathbb{CP}^2\) which is not of the form \(\Omega f\) for any pointed map \(f\colon\mathbb{CP}^\infty\to\mathbb{CP}^2\).
  \item \(\Omega\) is not essentially surjective: the sphere \(S^5\) localized at the prime \(5\) carries the structure of a group object, and it is not homotopy equivalent to a loop space.
\end{enumerate}
\end{proposition}

\sourcecredit{Decides the margin of \cite[cote~111, scan~9]{GrothCote111}: apparently a negative answer, with full faithfulness in question and essential surjectivity denied (the words ``pl.''\ and ``pas'' are hard to read). The same questions are asked in \cite{MO211564}, and \textup{(a)} is a case of the example that Yuan gives there. Part~\textup{(c)} is a case of a known theorem: for an odd prime \(p\) the localization of \(S^{2n-1}\) at \(p\) is an \(H\)-space (Adams \cite{Adams1961}), and it is a loop space if and only if \(n\) divides \(p-1\) (Sullivan \cite[pp.~43--44]{Sullivan2005}, who attributes the necessity of the condition to Adem, Steenrod, Adams and Liulevicius). In part~\textup{(b)} the map adjoint to \(s\) extends to the second of Stasheff's projective spaces of \(S^1\), which is \(\mathbb{CP}^2\), and not to all of them \cite{Stasheff1963}.}

\begin{proof}
\textup{(a)} The square of the generator of \(H^1(\mathbb{RP}^\infty;\F_2)\) is not zero, and it is the class of a map \(f\) as in the statement. The space \(\Omega\,\mathbb{RP}^\infty\) has the homotopy type of a set with two elements, and \(\Omega K(\Z/2\Z,2)\) is connected. So \(\Omega f=0\). An example with simply connected spaces is the map \(K(\Z/2\Z,2)\to K(\Z/2\Z,4)\) that belongs to the square \(\iota^2=\operatorname{Sq}^2\iota\) of the fundamental class. It is not zero, and its image under \(\Omega\) is, because \(\operatorname{Sq}^2\) is zero on classes of degree~\(1\).

\textup{(b)} Let \(G=\Omega\,\mathbb{CP}^2\), a group object, and let \(s\colon S^1\to G\) be adjoint to the inclusion \(S^2=\mathbb{CP}^1\subset\mathbb{CP}^2\).
The two maps \(S^1\times S^1\to G\), \((a,b)\mapsto s(ab)\) and \((a,b)\mapsto s(a)s(b)\), are homotopic on \(S^1\vee S^1\).
Because \(G\) is a group object, the pointed homotopy classes of maps into \(G\) form groups, and the cofiber sequence \(S^1\vee S^1\to S^1\times S^1\to S^2\) gives an exact sequence of groups
\[
  \pi_2(G)\longrightarrow[S^1\times S^1,G]\longrightarrow[S^1\vee S^1,G].
\]
Now \(\pi_2(G)=\pi_3(\mathbb{CP}^2)=\pi_3(S^5)=0\), by the fibration \(S^1\to S^5\to\mathbb{CP}^2\).
So the two maps are homotopic: \(s\) is a morphism of group objects (a morphism of monoid objects between group objects preserves inverses).

Suppose \(s=\Omega f\) in the homotopy category, with \(f\colon\mathbb{CP}^\infty\to\mathbb{CP}^2\).
On \(\pi_1\) the map \(s\) is the isomorphism \(\pi_1(S^1)\to\pi_2(\mathbb{CP}^2)\), so \(f\) induces an isomorphism on \(\pi_2\), hence on \(H_2\) and on \(H^2\) with integral coefficients.
If \(c\) generates \(H^2(\mathbb{CP}^2;\Z)\), then \(f^*c\) generates \(H^2(\mathbb{CP}^\infty;\Z)\) and \((f^*c)^3\neq 0\), while \(c^3=0\).
This is a contradiction.

\textup{(c)} Let \(K\) be the localization of \(S^5\) at \(5\).
By Serre \cite[Ch.~IV, Proposition~11, p.~285]{Serre1953} the group \(\pi_i(S^5)\) has no element of order \(5\) for \(i<12\) and for \(12<i<19\); in particular \(\pi_9(K)=0\) and \(\pi_{15}(K)=0\).
The Whitehead square of the generator of \(\pi_5(S^5)\) lies in \(\pi_9(S^5)\) and so dies in \(\pi_9(K)\); hence the map \(S^5\vee S^5\to K\) which is the localization on each summand extends to \(S^5\times S^5\), and then to a multiplication \(\mu\colon K\times K\to K\) with unit, because \(K\) is local.
By the homotopy extension property we may take the base point to be a strict unit. Then the two maps \(\mu(\mu\times 1)\) and \(\mu(1\times\mu)\colon K^3\to K\) agree on the subspace \(T\) of triples with one coordinate at the base point, and \(K^3/T\) is the localization of \(S^{15}\).
For a connected space with multiplication and unit, the pointed homotopy classes of maps into it form a set with a product in which the equations \(xa=b\) have unique solutions; so the two maps differ by a class which is trivial on \(T\), that is, by a class in the image of \(\pi_{15}(K)=0\).
So \(\mu\) is associative up to homotopy, and a connected space with a homotopy associative multiplication with unit is a group object of the homotopy category.

Suppose \(K\simeq\Omega B\) with \(B\) connected; then \(B\) is simply connected.
In the Serre spectral sequence of the path fibration over \(B\) with coefficients \(\F_5\), the fiber has the cohomology of \(S^5\), and it follows that \(H^*(B;\F_5)\) is a polynomial ring \(\F_5[x]\) on a class \(x\) of degree \(6\).
The Steenrod power \(P^3\) satisfies \(P^3x=x^5\neq 0\) \cite[Section~4.L, p.~490]{Hatcher2002}.
But \(P^1P^1=2P^2\) and \(P^1P^2=3P^3\) by the Adem relations \cite[Section~4.L, p.~496]{Hatcher2002}, so \(P^3=(P^1)^3\) in characteristic \(5\), and \(P^1x\) has degree \(14\), where \(H^*(B;\F_5)\) is zero.
This is a contradiction.
\end{proof}

What is equivalent to the connected pointed homotopy types is a finer structure than a group in the homotopy category: simplicial groups (Kan \cite{Kan1958CSS}), or spaces with a multiplication that is associative up to all higher homotopies and whose components form a group (Stasheff \cite{Stasheff1963}).

On the same scan he expects that the Gr-\(2\)-categories give an approximation that is better by one step: they should describe the homotopy types with a multiplication whose homotopy groups vanish above degree~\(2\). With the definitions of the next subsection this is true. He mentions two operations. A Gr-category gives a Gr-\(2\)-category in which all \(2\)-cells are identities, and its homotopy groups remain the same. A Gr-\(2\)-category gives the Gr-category of the automorphisms of its unit object, and he compares this with the killing of the homotopy groups in the dimensions \(>1\). But it corresponds to the loop space: the groups \(\pi_0\) and \(\pi_1\) of this Gr-category are the groups \(\pi_1\) and \(\pi_2\) of the \(2\)-category. One kills \(\pi_2\) if one takes the isomorphism classes of \(1\)-cells as arrows.

\subsection{The groups \texorpdfstring{\(K_i\)}{Ki} of a category}\label{subsec:vi2-k-theory-programme}

On the last two pages of Section~II \cite[cote~111, scans~10--11]{GrothCote111}, \cite[cote~162-5, scans~11--12, 41--42]{GrothCote162-5} Grothendieck sketches a program. Let \(C\) be a category with an associative tensor product. A monoid has a universal homomorphism to a group. In the same way \(C\) should have a universal Gr-category, and its invariants \(\pi_0\) and~\(\pi_1\) could be called \(K_0(C)\) and~\(K_1(C)\). For every \(n\) there should be a universal Gr-\(n\)-category that receives~\(C\), and its \(\pi_n\) would be \(K_n(C)\) by definition. For an abelian category there is a better group~\(K_0\), which should belong to a better sequence of groups~\(K_i\). He supposes that it has to be defined by means of ``true'' triangulated categories. Perhaps, he adds, Quillen has a more direct definition, without \(n\)-categories, of the groups and of the \(H\)-space that should correspond to~\(C\). The copies differ in the margin. The word next to the question about Quillen can be read as \emph{oui} or \emph{sic} on 162-5, scan~12. The reading \emph{oui} is supported by scan~42 and by 111, scan~11.

There are two choices to make. Do we keep all the arrows of \(C\)? Do we impose relations coming from exact sequences? The first answer below keeps all the arrows and uses only the tensor product. We work with spaces. By a \emph{Gr-\(n\)-category} we mean in this section a space with a multiplication that is associative up to all higher homotopies (an \(E_1\)-space), whose components form a group and whose homotopy groups vanish in the degrees above~\(n\). For \(n=1\) one recovers a Gr-category by taking the fundamental groupoid. Multiplication gives the tensor product, the associating paths give its constraint and the next homotopies give the pentagon.

Let \(C\) be a small monoidal category. We take coherent associativity and unit constraints and maps preserving them. The unit is optional on scan~10. For an associative tensor product without a specified unit, adjoin a new object with only its identity arrow as a separate summand, and make it a strict unit. A tensor functor out of the original category extends by sending the new object to the unit and using the target unit constraints. Any unital extension is isomorphic to this one by its unit constraint.

We may replace \(C\) by an equivalent strict monoidal category. For example, represent \(Z\) by the endofunctor \(Z\otimes-\) with its constraints for right multiplication. Every such right module endofunctor \(F\) is isomorphic to \(F(1)\otimes-\), by the constraints, and the same formula determines transformations by their component at \(1\). Composition is strictly associative with a strict unit \cite[Theorem~1.2.15 and its proof]{Leinster2004}. The nerve \(SC\) of the strict category is a simplicial monoid. We also write \(SC\) for its realization. Let \(B_\otimes C\) be its classifying space, that is, the realization of the simplicial space \([m]\mapsto S(C^m)\) whose faces are given by the tensor product and the projections, and let \(K(C)=\Omega B_\otimes C\).

\begin{proposition}\label{prop:vi2-h-space-of-a-tensor-category}
Let \(C\) be a small monoidal category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map \(SC\to K(C)\) is universal among the maps of \(E_1\)-spaces from \(SC\) to those whose components form a group. So the universal Gr-\(n\)-category that receives \(C\) is the \(n\)-th Postnikov section of \(K(C)\), and its invariant \(\pi_n\) is \(\pi_{n+1}(B_\otimes C)\).
\item The map \(SC\to K(C)\) is a homotopy equivalence if and only if the connected components of \(C\) form a group under the tensor product. This is so if \(C\) is a Gr-category. In this case \(K(C)\) has the homotopy groups \(\pi_0(C)\) and \(\pi_1(C)\), and no others.
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the questions on \cite[cote~111, scans~10--11]{GrothCote111}. For the universal property in \textup{(a)} we use the mapping spaces in the first part of the proof of \cite[Theorem~1, p.~2]{Nikolaus2017GroupCompletion}. The condition on fractions enters later in that proof. Part~\textup{(b)} is due to Segal \cite[Proposition~1.5 and the note before it, p.~296]{Segal1974}.}

\begin{proof}
(a) For an \(E_1\)-space \(M\), the realization \(BM\) of its bar construction is pointed and connected, since the space of vertices is a point. The bar and loop functors are adjoint and restrict to inverse equivalences between grouplike \(E_1\)-spaces and pointed connected spaces. See Stasheff \cite{Stasheff1963} for recognition of loop spaces and \cite[Notation~5.2.6.11, Example~5.2.6.13 and Theorem~5.2.6.15]{LurieHA} for the adjunction and equivalence. Thus for pointed connected \(Y\) one has
\[
  \operatorname{Map}_{E_1}(\Omega BM,\Omega Y)
  \simeq \operatorname{Map}_*(BM,Y)
  \simeq \operatorname{Map}_{E_1}(M,\Omega Y).
\]
The composite is restriction along the unit. Take \(M=SC\). If the target is \(n\)-truncated, the last mapping problem only sees the \(n\)-th Postnikov section of \(\Omega BM\). Indeed, truncation preserves finite products. Apply it in each simplicial degree to the monoid and use the truncation adjunction there. The product identities for the monoid still hold and the components still form a group. This proves universality on mapping spaces, including the homotopies between maps.

(b) If the map is an equivalence, the components of \(SC\) form the group \(\pi_1(B_\otimes C)\). Conversely, suppose that they form a group. The bar construction has a point in degree zero. Its maps to the products of its edges are isomorphisms before realization and equivalences afterwards. Since \(SC\) has CW type, the note preceding Segal's proposition gives a homotopy inverse for the multiplication in the sense of \(H\)-spaces. Segal compares the simplicial path space to the bar construction. The square for transport along an edge is homotopy cartesian because translation by an element has a homotopy inverse, given by translation by any representative of the inverse component. The comparison survives realization \cite[Proposition~1.6]{Segal1974}. The path space is contractible, so its fiber \(SC\) maps by an equivalence to the loops. In a Gr-category every object has an inverse up to isomorphism. Moreover a Gr-category is a groupoid, and the nerve of a groupoid has no homotopy groups in degrees \(\ge2\).
\end{proof}

A handwritten note at the foot of scan~11 says that the groups \(\pi_i\) of a Gr-\(n\)-category as a homotopy type are also its groups \(\pi_i\) as a Gr-\(n\)-category, that is, the objects up to isomorphism in iterated \(\uHom(1,1)\). In the present language both are the groups of homotopy classes of \(i\)-fold loops at the unit.

Even if \(C\) is only a monoid, considered as a category in which all arrows are identities, the groups \(K_n(C)\) can be large. In this case \(B_\otimes C\) is the usual classifying space of the monoid. Take the five elements \(1\) and \(x_{ij}\) for \(i,j\in\{1,2\}\), with \(x_{ij}x_{kl}=x_{il}\). The classifying space of this monoid has the homotopy type of the sphere \(S^2\) \cite[Lemma, p.~33]{Fiedorowicz2002}. So \(K_n=\pi_{n+1}(S^2)\) for all~\(n\). The universal group of the monoid is trivial, but its universal Gr-category has \(\pi_1=\Z\). By a theorem of McDuff every connected homotopy type is the classifying space of a monoid \cite{McDuff1979}. For a discrete commutative monoid \(M\), put \(G=M^{\rm gp}\). The category with objects \(g\in G\) and arrows \(g\to g+[m]\) labeled by \(m\in M\) has contractible nerve. Indeed, any two objects have a common successor since their difference is a difference of elements of \(M\). Parallel arrows labeled \(m,m'\) become equal after composition with an arrow labeled \(t\) for some \(t\) with \(m+t=m'+t\), by the equality criterion in \(G\). Thus the category is filtered. Its nerve covers \(BM\) with group \(G\), since a string of labels has exactly one lift for a prescribed value at any vertex, and \(G\) acts simply transitively on that value. Hence \(BM\) is a \(K(G,1)\) and \(K_n=0\) for \(n\ge1\).

If the tensor product is symmetric, there is the same statement for multiplications that are associative and commutative up to all higher homotopies \cite[Section~4]{GepnerGrothNikolaus2015}. To see why the underlying group completion is the same, regard the commutative monoid as a diagram on finite pointed sets, with its value on \(r\) nonbase points equivalent to the \(r\)-th power of its value on one. It is also an associative monoid in such diagrams in a unique way up to contractible choice. Indeed, in commutative monoids finite products are coproducts \cite[Corollary~2.5]{GepnerGrothNikolaus2015}, so the multiplication is the fold map \cite[Proposition~2.4.3.9]{LurieHA}. Interchange the two diagram indices. We can now apply associative group completion at each finite pointed set. This preserves the product condition since realization of simplicial spaces and taking loops preserve finite products. Its adjunction with inclusion holds on diagrams and therefore on the full subcategories satisfying the product condition. This proves the assertion. The resulting space \(K(C)\) is an infinite loop space \cite[Remark~5.2.6.26]{LurieHA}. For \(n=1\) one obtains the enveloping Picard category of Proposition~\ref{prop:vi3-enveloping-picard}. All connective spectra arise in this way from symmetric monoidal categories, by a theorem of Thomason \cite[Theorem~5.1]{Thomason1995}.

Grothendieck mentions especially the categories with finite products, for example the additive ones, with the product as tensor product. Here one has to be careful. A functor from \(C\) to a Gr-category makes all arrows of \(C\) invertible. If \(C\) is additive and one takes all its arrows, everything becomes trivial. He notices this himself for the nerve, on scan~11.

\begin{proposition}\label{prop:vi2-two-k0}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The nerve of a category with an initial or a final object is contractible. In particular the nerve of an additive category is contractible.
\item Let \(\mathcal E\) be the category of the finite abelian \(p\)-groups. The group \(K_0\) defined by direct sums is free, and the classes \([\Z/p^n]\) for \(n\ge1\) form a basis. The group \(K_0\) defined by short exact sequences is isomorphic to~\(\Z\), and the isomorphism takes \([\Z/p^n]\) to~\(n\).
\end{enumerate}
\end{proposition}

\sourcecredit{Part~\textup{(a)} is Grothendieck's argument on \cite[cote~111, scan~11]{GrothCote111}; see also Quillen \cite[\S 1, Corollary~2, p.~92]{Quillen1973}. Part~\textup{(b)} is an example for the two groups that he distinguishes on scan~10.}

\begin{proof}
(a) If \(0\) is a final object, the arrows \(x\to0\) form a natural transformation from the identity to a constant functor, and this gives a homotopy on the nerve. If \(0\) is an initial object, one takes the arrows \(0\to x\).

(b) A finite abelian \(p\)-group is a direct sum of groups \(\Z/p^n\), and the numbers of the summands of each kind are determined by the group. So the isomorphism classes form the free commutative monoid on the classes \([\Z/p^n]\). For the second group the sequences \(0\to\Z/p^{n-1}\to\Z/p^n\to\Z/p\to0\) give \([\Z/p^n]=n[\Z/p]\), and the length is a homomorphism to \(\Z\) that takes \([\Z/p]\) to~\(1\).
\end{proof}

Thus the category with all arrows already agrees with its group completion in the additive case. Both spaces are contractible. For split \(K\)-theory one starts instead with the isomorphisms of \(C\). For the finitely generated projective modules over a ring this gives the groups \(K_i\) of the ring.

\begin{example}\label{ex:vi2-symmetry-minus-one}
Let \(k\) be a field and \(\mathcal V\) the category of the finite-dimensional vector spaces over~\(k\), with the isomorphisms as arrows. Its nerve has the homotopy type of \(\coprod_{n\ge0}B\mathrm{GL}_n(k)\), and the enveloping Gr-category has the invariants \(K_0(k)=\Z\) and \(K_1(k)=k^\times\). The symmetry of \(k\oplus k\) interchanges two basis vectors. Its determinant is \(-1\), so if the characteristic of \(k\) is not~\(2\), it gives an element of \(K_1(k)\) different from~\(1\). This sign is the reason why the enveloping Picard category is in general not strict (Remark~\ref{rem:vi3-envelope-groupoid-complex}).
\end{example}

\subsubsection*{Quillen's definition}

Quillen published two definitions in the following years. One of them starts from the groups \(\mathrm{GL}_n(A)\) of a ring~\(A\). The other one applies to every category \(M\) with a suitable notion of short exact sequences. He forms a new category \(QM\) with the same objects and puts \(K_i(M)=\pi_{i+1}(BQM)\) \cite[\S 2, p.~103]{Quillen1973}. For the finitely generated projective modules over a ring the two definitions agree \cite[Corollary~IV.7.2]{Weibel2013Kbook}. For an abelian category the second one gives the better group~\(K_0\), in which short exact sequences are taken into account (Proposition~\ref{prop:vi2-two-k0}(b)).

\subsubsection*{Triangulated categories}

At the end of page~9 of the \emph{Tapis} Grothendieck changes the question. For an abelian category he wants the relation furnished by a short exact sequence, and conjectures a role for ``true'' triangulated categories \cite[scans~11--12 and 41--42]{GrothCote162-5}, \cite[scans~10--11]{GrothCote111}. Take the bounded derived category. In its stable \(\infty\)-categorical enhancement we can form the space of filtrations, with all the choices of subquotients and their compatibilities. This gives a definition of the desired connective \(K\)-theory. How much does one need to know about the enhancement to determine the groups?

\begin{proposition}\label{prop:vi2-k-theory-derived-category}
Let \(\mathcal A\) and \(\mathcal B\) be small abelian categories. If \(D^b(\mathcal A)\) and \(D^b(\mathcal B)\) are equivalent as triangulated categories, then \(K_i(\mathcal A)\simeq K_i(\mathcal B)\) for every \(i\geq 0\).
\end{proposition}

\sourcecredit{Neeman \cite[\S10, Theorem~3(ii) and Remark~22]{Neeman2005}. Neeman uses diagrams of triangles. We give his two-hearts argument using Barwick's theorem.}

\begin{proof}
Take just one stable \(\infty\)-category \(\mathcal D\), the localization of the bounded complexes in \(\mathcal A\) at quasi-isomorphisms. Its homotopy category carries two bounded \(t\)-structures, the standard one and the one transported from \(D^b(\mathcal B)\). Each gives a \(t\)-structure on \(\mathcal D\). Indeed, take the full subcategories on the prescribed objects. The orthogonality of all the required nonnegative shifts makes the corresponding mapping spaces contractible, and a truncation triangle is represented by a cofiber sequence. Boundedness is a condition on the objects. The two hearts are therefore equivalent to \(\mathcal A\) and \(\mathcal B\), respectively, with their abelian exact structures. By Barwick's theorem of the heart \cite[Theorem~6.1]{Barwick2015}, inclusion of either heart induces an equivalence on connective \(K\)-theory. On a heart this is Quillen's theory. Taking homotopy groups in
\[
 K(\mathcal A)\ \xrightarrow{\ \sim\ }\ K(\mathcal D)\
 \xleftarrow{\ \sim\ }\ K(\mathcal B)
\]
proves the assertion.
\end{proof}

In particular the argument needs no lift of the given triangulated equivalence. There is also a uniqueness result. Up to equivalence the stable enhancement of \(D^b(\mathcal A)\) is unique by Antieau \cite[Corollaries~2 and~6.5]{Antieau2018}. The corresponding statement for differential graded enhancements is in \cite[Theorem~A(1)]{CanonacoNeemanStellari2022}. One can thus compare the two enhancements and apply Gillet--Waldhausen \cite[Theorem~V.2.2]{Weibel2013Kbook} to bounded complexes on each side. Uniqueness up to equivalence alone supplies no prescribed lift of a functor.

\paragraph{What can be lost on taking the homotopy category.}
Schlichting's example \cite[\S\S1.1--1.7]{Schlichting2002} explains the importance of the hypothesis on \(D^b\). Put \(k=\F_p\) and compare
\[
 R=\Z/p^2,\qquad R'=k[\varepsilon]/(\varepsilon^2).
\]
For \(S=R,R'\) use the category \(W_S\) of finitely generated modules, with monomorphisms as cofibrations and stable isomorphisms as weak equivalences. The homotopy category is the quotient by maps through projectives. Each module is a sum of copies of \(S\) and \(k\). No nonzero map between sums of copies of \(k\) factors through a free module, since the socle of \(S\) is its maximal ideal. In the quotient we therefore get finite dimensional \(k\)-vector spaces. The sequence \(k\hookrightarrow S\twoheadrightarrow k\), with first map given by \(p\) or \(\varepsilon\), identifies suspension with the identity naturally on vector spaces. Every linear map is a sum of an isomorphism and zero maps. Its triangle splits into elementary triangles and their rotations. Thus the two triangulated categories agree.

The \(K\)-groups of the stable theories can still differ. Schlichting's fibration, by Waldhausen localization and Quillen d\'evissage, is
\[
 K(S)\longrightarrow K(k)\longrightarrow K(W_S).
\]
Write \(G_{(p)}\) for localization of an abelian group at \(p\). Quillen's calculation gives \(K_{2a}(k)=0\) and \(K_{2a-1}(k)=\Z/(p^a-1)\) for \(a>0\) \cite[IV, Corollary~1.13]{Weibel2013Kbook}. Thus \(K_{j+1}(W_S)_{(p)}\simeq K_j(S)_{(p)}\) for \(j>0\).

For \(p\geq5\) it is the mixed characteristic ring \(R\) that gives a cyclic group of order \(p^2\) in degree four of \(W_S\). At \(p=3\) the cyclic group occurs on the other side. Here are the details of this distinction. Dugger and Shipley \cite[Remark~4.9]{DuggerShipley2009Stmod} explain the restriction on the computation used in \cite[\S1.6]{Schlichting2002}. Geisser \cite[Theorem~1.1, with \(f=1\)]{Geisser1997Witt} gives
\[
 K_3(R)_{(p)}\simeq \Z/p^2\quad(p\geq5),\qquad
 K_3(\Z/9)_{(3)}\simeq (\Z/3)^2 .
\]
For \(R'\) the augmentation splits. By Hesselholt and Madsen \cite[Theorem~A and (4.1.12)]{HesselholtMadsen1997Poly} the relative group in degree three is the multiplicative group
\[
 \bigl(1+Tk[T]/(T^5)\bigr)\big/\{1+aT^2+bT^4\mid a,b\in k\}.
\]
Indeed the Verschiebung in the big Witt vectors substitutes \(T^2\) for \(T\). The quotient has order \(p^2\). For \(p\geq5\), taking the \(p\)-th power of a series gives \(1\) modulo \(T^5\), whereas \((1+T)^3=1+T^3\) survives for \(p=3\). This proves the distinction for every odd prime. The same fibration argument rules out a functor on small triangulated categories agreeing with Quillen's spaces on bounded derived categories of all exact categories and taking Verdier localization sequences to homotopy fibrations \cite[Proposition~2.2]{Schlichting2002}. Indeed, quotient the bounded derived category of finitely generated modules by the bounded complexes of projectives. The quotient is the stable category above, and the same two incompatible groups would be required of it.

Muro and Raptis \cite[proof of Theorem~1.2]{MuroRaptis2011} also distinguish the theories at \(3\) in degree five and at \(2\) in degree three. Apply the same sequence with \(j=2p-2\). Hesselholt and Madsen give zero in even relative degrees. Over the length-two Witt ring \(R\), Angeltveit \cite[Theorem~C]{AngeltveitWitt} gives in this degree the cokernel of Frobenius minus the identity on \(k\), hence \(\Z/p\). The passage from relative to absolute groups after localization follows from the same finite field calculation. For \(K_4(\Z/9)\) see also \cite[\S3.4]{AKN2022Announce}.

\paragraph{Two universal properties.}
There is a sense in which a stable \(\infty\)-category determines \(K\)-theory by a universal property. Blumberg, Gepner and Tabuada \cite[Definition~6.1 and Theorems~1.3 and~7.13]{BlumbergGepnerTabuada2013} take the universal additive invariant \(U_{\rm add}\) of small stable \(\infty\)-categories. Additive invariants invert Morita equivalences, preserve filtered colimits and take \emph{split} exact sequences to cofiber sequences. For \(\mathcal C\) idempotent complete the spectrum of maps
\[
 \operatorname{Map}\bigl(U_{\rm add}(\mathrm{Sp}^{\omega}),
                             U_{\rm add}(\mathcal C)\bigr)
 \simeq K(\mathcal C)
\]
represents connective \(K\)-theory, where \(\mathrm{Sp}^{\omega}\) consists of the finite spectra. The analogous formula with the universal \emph{localizing} invariant, which takes all exact sequences to cofiber sequences, gives nonconnective \(K\)-theory \cite[Theorem~9.8 and Remark~9.33]{BlumbergGepnerTabuada2013}.

Grothendieck later asked about exact triangles and higher \(K\)-groups of a homotopy theory \cite[scan~5]{GrothCote117}. See Section~\ref{sec:vi5-why-derivators}. A derivator records the homotopy categories of coherent diagrams together with restriction and its action on transformations. For the convention on coherent squares see Tome~VI.B, Chapter~8 \cite{TomeVIB}. Here we need only finite direct shapes \(I\). Take
\[
 \mathbb D_{\mathcal C}(I)=
 h\operatorname{Fun}(NI,\mathcal C).
\]
Our diagrams are covariant. The opposite shapes occur in Maltsiniotis \cite[\S\S4--5]{Maltsiniotis2007KTheory}. His three conjectures concern comparison with Quillen for exact categories, localization for sequences that are Verdier quotients at every shape, and additivity. The last is the theorem of Cisinski and Neeman \cite[Theorem~3.17 and Proposition~11.12]{CisinskiNeeman2008}. Passing from exact sequences to their two end terms gives an equivalence on derivator \(K\)-theory.

In this setting a different universal property holds. Muro and Raptis \cite[Definition~5.2.1 and Theorem~5.2.2]{MuroRaptis2017} use pointed right derivators and strict cocontinuous morphisms, with their smallness convention in \S5.2. Among maps from their delooped object model of Waldhausen \(K\)-theory to functors taking equivalences of derivators to weak equivalences, comparison with delooped derivator \(K\)-theory is homotopically initial. The construction in their proof applies a functor also to strings of isomorphisms and takes the diagonal. For an invariant functor this gives back the original functor up to weak equivalence. For the object model it gives the nerve of the groupoids of isomorphisms in the \(S\)-construction. This explains which information is retained.

\paragraph{Where comparison first loses information.}
Write \(X_m\) for the space of filtrations \(0=C_0\to\cdots\to C_m\) in the small stable \(\infty\)-category \(\mathcal C\), with coherent quotients, retaining only equivalences between such diagrams. The face omitting \(C_0\) divides out \(C_1\). With \(X_0=*\), the comparison in this model is
\[
 \rho\colon K(\mathcal C)=\Omega|X_\bullet|
 \longrightarrow
 \Omega|\tau_{\leq1}X_\bullet|\simeq K^{\rm der}(\mathcal C).
\]
Truncation is taken \emph{before} realization. In the rectangular model of Maltsiniotis a bicartesian rectangle is recovered by pushouts from its first column and first row. Fibers down the column followed by the row give the corresponding flag. The isomorphisms in the homotopy category give its fundamental groupoid. See Raptis \cite[\S5.3]{Raptis2022} and the preprint of Chen Chen and Zhenyu Sun \cite[Proposition~2.1]{ChenSun2026} for the comparison, including the passage by subdivision from rectangles to flags.

Raptis \cite[Theorem~5.5]{Raptis2022} gives isomorphisms in degrees zero and one and a surjection in degree two. Indeed the map is an equivalence in simplicial degree zero and \(2\)-connected in every positive simplicial degree. Realization therefore gives a \(3\)-connected map and looping lowers this bound by one.

Chen and Sun \cite[Theorem~2.2 and Corollary~2.3]{ChenSun2026} identify the kernel. It is generated by the images of the based \(2\)-spheres in \(X_1=\mathcal C^\simeq\), one base point \(P\) per component. Send an object to its edge in the realization and translate by the inverse of the edge of \(P\) in the loop space. To see the assertion, use fat realization and first replace just the edges by their \(1\)-types, composing the faces of the triangles with truncation. The remaining replacements have connectivity at least \(2\) in degrees \(m\geq2\), so induce a \(4\)-connected map on realizations. Changing the edges is a homotopy pushout from the first skeleton. Build the \(1\)-type of each component by attaching \(3\)-cells along generators of \(\pi_2\) and then cells of dimension at least four. In the pushout the cell dimensions go up by one, since the two ends of each edge go to the vertex. Thus only the suspended attaching spheres contribute to the kernel on \(\pi_3\). Relative Hurewicz on universal covers allows their translates by the fundamental group, whose action is trivial by the connected \(H\)-space structure from direct sum. The meridian at \(P\) accounts for the translation on looping.

A bounded \(t\)-structure kills these images. On a given component all the objects have a common finite range of homology. The truncation tower is functorial and each cofiber sequence gives a triangle of edges in the realization. Hence on that component the edge map is the alternating sum, up to homotopy, of the edge maps of the homology objects. Each factors through the groupoid of isomorphisms of the heart, a \(1\)-type. Thus \(\rho_2\) is an isomorphism. For the bounded derived category of a small abelian category, Garkusha \cite[Corollary~7.5 and Theorem~7.1]{Garkusha2007} obtains a retraction of comparison in homotopy. He sends coherent rectangles to diagrams with their connecting morphisms and uses the graded cohomology comparison of Neeman. This gives split injections on all groups. Antieau's question, as reported in \cite[Remark~5.8]{Raptis2022}, asks for a weak equivalence for stable \(\infty\)-categories with a bounded \(t\)-structure, also for the higher derivator comparisons. These low-degree calculations leave the general question open here.

\paragraph{The projectives over \(\Z/4\).}
Muro and Raptis \cite[Theorem~1.3]{MuroRaptis2011} proved that comparison and localization cannot both hold. Chen and Sun give separate obstructions \cite[Theorems~1.1 and~1.2]{ChenSun2026}. For the first, take finitely generated projectives over \(A=\Z/4\). This exact category has split exact sequences. Its bounded derived theory is that of perfect complexes. For finite direct diagrams the comparison with coherent diagrams follows by taking the left Kan extensions of \(A\) from single vertices. They compute maps to any complex by evaluation, and generate by cones, sums and shifts. Indeed, proceed from sources to sinks, taking the cofiber of the map from the extension of the value at the current vertex. This kills that value and leaves the earlier zeros unchanged. Each value is built from \(A\) since finite projectives over a local ring are free. This is the comparison in \cite[Proposition~2.1, equation~(3)]{ChenSun2026}.

Here is the calculation of \cite[Proposition~3.1 and \S4.1]{ChenSun2026}. For a commutative local ring write \(d(r,s)\) for the Dennis--Stein symbol with \(1-rs\) invertible. The presentation in \cite[III, Definition~5.11 and Theorem~5.11.1]{Weibel2013Kbook} has the relations
\[
 \begin{aligned}
 d(r,s)&=-d(s,r),\\
 d(r,s)+d(r,t)&=d(r,s+t-rst),\\
 d(r,st)&=d(rs,t)+d(tr,s)
 \end{aligned}
\]
whenever defined. For \(\Z/4\), entries \(0,1\) give zero, and two odd entries are inadmissible. We have \(d(2,3)=d(2,2)\) and \(2d(2,2)=0\). The high binary digit \(\beta\) detects the generator by \(d(r,s)\mapsto\beta(r)\beta(s)\) in \(\F_2\). In the second relation with \(r=2\) the term \(2st\) cancels the carry, and with \(r=3\) both \(s,t\) are even. The product relation follows by expanding \(\beta(st)=\bar s\beta(t)+\bar t\beta(s)\), with bars denoting reduction modulo two. Hence \(K_2(\Z/4)=\Z/2\).

More generally, for \(rs=0\) the symbol lies in the comparison kernel. On the two-term complex \(P\) with differential \(D=\operatorname{diag}(r,1)\) from \(A^2\) to \(A^2\) in degrees \(1,0\), use the two homotopies \(h=E_{21}\), \(\ell=sE_{12}\) from degree zero to degree one. The maps \(1+Dh+hD\) and \(1+D\ell+\ell D\) are commuting automorphisms. In degree zero they are \(1+E_{21}\) and \(1\). In degree one they are \(a=1+rE_{21}\) and \(b=1+sE_{12}\). They give a torus in the space of perfect complexes. Both coordinate circles contract by the homotopies, so this torus factors up to homotopy through the quotient sphere.

By additivity the torus in \(K\)-theory is the difference of the two graded tori, translated to the zero component. The first is null since its only loop is elementary. For the second, the plus construction identifies \(K_2(A)\) with \(H_2(E(A),\Z)\) for the stable elementary group \(E(A)\) \cite[IV, Corollary~1.7.1]{Weibel2013Kbook}. The cycle \([a|b]-[b|a]\) goes to the commutator of lifts to the Steinberg group, up to sign. Indeed the two factors from lifting \(ab=ba\) cancel in the central extension cocycle. This is \(\pm d(r,s)\) by the defining word with \(1-rs=1\). The quotient of the torus has degree one, so the sphere gives this class up to sign. Comparison kills it. Taking \(r=s=2\) gives \(K_2^{\rm der}(\Z/4)=0\). Passing to all finitely generated modules over this ring would change the question to the abelian case.

\paragraph{Why a different boundary cannot restore localization.}
Take the rank-two example of Chen and Sun \cite[Lemmas~4.1--4.2 and \S6]{ChenSun2026}. Put \(O=\Z_{(p)}\), \(L=O^2\), \(B=O\oplus L\) with \(L^2=0\), and \(R=B[1/p]\). In \(\operatorname{Perf} B\) let \(\mathcal A\) consist of the perfect complexes that vanish over \(R\). At each finite direct shape \(I\) the induced sequence
\[
 \mathbb D_{\mathcal A}(I)\longrightarrow
 \mathbb D_{\operatorname{Perf} B}(I)\longrightarrow
 \mathbb D_{\operatorname{Perf} R}(I)
\]
is a Verdier localization. Vanishing is pointwise. For the generators extended from single vertices, flat base change simply inverts \(p\) on the groups of maps out of them. The same holds for all objects by the long exact sequences of maps. In the quotient multiplication by \(p\) is invertible since its cone vanishes over \(R\). Conversely, after inverting \(p\) on maps the category embeds fully faithfully into the target, so all maps with cone in the kernel become invertible. Every map between images can be written \(p^{-m}F(f)\), with \(F\) extension of scalars and \(f\) a map in the source. Its cone is isomorphic to the image of the cone of the numerator. The image therefore contains the generators and is closed under the operations that build the target, even before taking retracts \cite[Proposition~6.3]{ChenSun2026}.

We compute what a boundary from degree two to degree one would have to do. For \(S=O,\Q\) write \(A=S\oplus M\), with \(M=S^2\) of square zero. Reduction to \(S\) splits. Its kernel on \(K_2\) is generated by \(d(u,v)\) for \(u,v\in M\). In fact
\[
 d(a,b+v)-d(a,b)=d\bigl(a,(1-ab)^{-1}v\bigr).
\]
Thus symbols with one entry in \(M\) generate the kernel. Modulo those with two entries there, \(d(u,b)\) depends only on the reduction of \(b\) and is additive in it by the second relation. It is also additive in \(u\). By the product relation the map \(b\mapsto (u\mapsto d(u,b))\) is a derivation on \(S\), with scalars acting by precomposition on \(M\). Every such derivation is zero since \(S\) is a localization of \(\Z\).

All these kernel generators die under comparison by the torus calculation. For \(S\) itself comparison is an isomorphism in degree two by the bounded \(t\)-structure on perfect complexes. Indeed \(S\) is a field or a discrete valuation ring, so its finite modules have finite projective resolutions. By the splitting and surjectivity of comparison we obtain \(K^{\rm der}_2(A)\simeq K_2(S)\). Hence the cokernel on derivator \(K_2\) from \(B\) to \(R\) is the finite group \(\F_p^\times\), by the residue sequence for \(O\) \cite[V, Corollary~6.6.2]{Weibel2013Kbook}.

The ordinary cokernel is infinite. To see just what is needed, use the alternating component of the differential symbol of \cite[Lemma~4.1]{ChenSun2026},
\[
 d(a+u,b+v)\longmapsto
 (1-ab)^{-1} u\wedge v \quad\text{in }\bigwedge\nolimits^2_S M .
\]
This respects skew symmetry. The correction in the sum relation gives the vector \((1-ac)v+(1-ab)w-bc\,u\) in the second entry, for third argument \(c+w\). Wedging with \(u\) eliminates the last term and the denominator is \((1-ab)(1-ac)\). The product relation follows by bilinearity and skew symmetry with common denominator \(1-abc\). This map is onto since \(d(u,v)\) gives \(u\wedge v\). The two exterior squares are \(O\) and \(\Q\), with their usual inclusion, so the ordinary cokernel surjects onto \(\Q/O\).

By localization for nonconnective \(K\)-theory and agreement in positive degrees \cite[Proposition~5.15, Theorem~9.8 and Remark~9.33]{BlumbergGepnerTabuada2013}, the ordinary cokernel is the kernel on \(K_1\) from \(\mathcal A\) to \(\operatorname{Perf} B\). The three stable categories are idempotent complete, since the kernel is closed under retracts, and exactness was checked already at the point. Comparison preserves this kernel by the degree-one isomorphisms. Exactness at both middle terms would therefore identify a finite cokernel with an infinite kernel. This is the obstruction of \cite[Theorem~1.2]{ChenSun2026}.

\section{Bordism and motives}\label{sec:bordism}

The third section of the notes has the title ``Point de vue `motivique' en th\'eorie du cobordisme'' \cite[cote~111, scans~12--17]{GrothCote111}, \cite[cote~162-5, scans~13--18, 44--49]{GrothCote162-5}. Motives are made from algebraic varieties and the correspondences between them. Quillen had made the same construction with manifolds and bordism classes, and he had characterized the result by a universal property.

Let \(\mathcal M\) be the category of closed smooth manifolds, orientable or not, with the homotopy classes of maps as morphisms. We consider pairs of a covariant and a contravariant functor from \(\mathcal M\) to an additive category that have the same value \(F(X)\) on every object~\(X\). For a map \(f\) we write \(f_*\) and \(f^*\) for its images. There are two conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(X\) is the disjoint union of \(X_1\) and \(X_2\), then \(F(X)\) is the direct sum of \(F(X_1)\) and \(F(X_2)\), by means of the maps \(i_*\) and \(i^*\) for the two inclusions.
\item If \(f\colon X\to Y\) and \(g\colon Y'\to Y\) are transversal smooth maps, and \(f'\) and \(g'\) are the projections of \(X\times_YY'\) to \(Y'\) and to~\(X\), then \(g^*f_*=f'_*g'^*\).
\end{enumerate}

Let \(N_*(X)\) be the group of the bordism classes of maps \(Z\to X\), where \(Z\) is a closed manifold, and let \(\Lambda=N_*(\mathrm{pt})\). The closed manifolds are the objects of an additive category \(\mathcal B\) in which the morphisms from \(X\) to \(Y\) are the elements of \(N_*(X\times Y)\). The composite of \(Z\to X\times Y\) and \(W\to Y\times V\) is \(Z\times_YW\to X\times V\), after a small change that makes the two maps to \(Y\) transversal. For a map \(f\colon X\to Y\) let \(f_*\) be the class of \((\id,f)\colon X\to X\times Y\), and let \(f^*\) be the class of \((f,\id)\colon X\to Y\times X\). Then the class of a map \((a,b)\colon Z\to X\times Y\) is the composite \(b_*a^*\).

\begin{proposition}\label{prop:vi2-bordism-corr}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Quillen.)} The pair of functors from \(\mathcal M\) to \(\mathcal B\) is universal: every pair with the properties \textup{(i)} and~\textup{(ii)} is obtained from it by exactly one additive functor on~\(\mathcal B\).
\item If two maps \(f,g\colon X\to Y\) induce the same homomorphism \(H^*(Y;\F_2)\to H^*(X;\F_2)\), then \(f_*=g_*\) and \(f^*=g^*\) in~\(\mathcal B\), and so in every pair with the properties \textup{(i)} and~\textup{(ii)}.
\item Let \(\Lambda^+\subset\Lambda\) be the ideal of the classes of positive dimension. If one divides the groups of morphisms of \(\mathcal B\) by the subgroups \(\Lambda^+N_*(X\times Y)\), one obtains the category of all cohomological correspondences, whose morphisms from \(X\) to \(Y\) are the elements of \(H^*(X\times Y;\F_2)\). It is universal for the pairs that also have the property that \(p_*p^*=0\) for the projections \(p\colon X\times V\to X\) for which all components of \(V\) have positive dimension.
\end{enumerate}
\end{proposition}

\sourcecredit{Part~\textup{(a)} is the theorem that is attributed to Quillen on \cite[cote~111, scans~12--14]{GrothCote111}, with the proof given there. Quillen proves such a universal property for complex cobordism in \cite{Quillen1971}. The statement on the page is recorded in \cite[pp.~167--168]{Hua2026OpenProblems}, with the remark that the sketch says nothing about composition or uniqueness. Parts~\textup{(b)} and~\textup{(c)} answer the question on scan~15 what one obtains with homological equivalence of maps.}

\begin{proof}
(a) A functor on \(\mathcal B\) as in the statement must take the class of \((a,b)\colon Z\to X\times Y\) to \(b_*a^*\), and so it is unique. We show that \(b_*a^*\) depends only on the bordism class. Then we have a functor, because it is compatible with composition by~(ii), and it is additive by~(i).

Let \(T\to X\times Y\) be a map from a compact manifold with the boundary \(Z_0\amalg Z_1\). We glue two copies of \(T\) along the boundary and obtain a closed manifold \(\overline T\) with a map \((\overline a,\overline b)\) to \(X\times Y\). Take a function on \(T\) with values in \([0,1]\) that is \(0\) exactly on \(Z_0\) and \(1\) exactly on~\(Z_1\), and that is near the boundary the coordinate of a collar. The two copies of this function give a smooth map \(p\) from \(\overline T\) to a circle, with two regular values whose inverse images are \(Z_0\) and~\(Z_1\). For a regular value \(s\) let \(\alpha_s\) be the inclusion of \(p^{-1}(s)\) in \(\overline T\), and let \(i_s\colon\overline T\to S^1\times\overline T\) be the map \(t\mapsto(s,t)\). The square
\[
  \begin{tikzcd}[column sep=large]
    p^{-1}(s) \arrow[r, "\alpha_s"] \arrow[d, "\alpha_s"'] & \overline T \arrow[d, "{(p,\id)}"] \\
    \overline T \arrow[r, "i_s"'] & S^1\times\overline T
  \end{tikzcd}
\]
is cartesian, and the two maps to \(S^1\times\overline T\) are transversal. So \(\alpha_{s*}\alpha_s^*=(p,\id)^*i_{s*}\). The homotopy class of \(i_s\) does not depend on~\(s\). Hence \(\overline b_*\alpha_{s*}\alpha_s^*\overline a^*\) does not depend on~\(s\), and for the two values of \(s\) this is the element \(b_*a^*\) for \(Z_0\) and for~\(Z_1\).

(b) The bordism class of a map \(h\colon Z\to W\) of closed manifolds is determined by its image under the injective homomorphism \(\beta_t\) in the proof of Proposition~\ref{prop:vi2-bordism-liftings}. So it is determined by the images of the characteristic classes \(w(\nu_h)\in H^*(Z;\F_2)\) under the Gysin homomorphism of~\(h\), where \(\nu_h=h^*T_W-T_Z\). Let \(h=(\id,f)\colon X\to X\times Y\). Then \(\nu_h=f^*T_Y\), and for \(x\in H^*(X;\F_2)\) and \(y\in H^*(Y;\F_2)\) the product of the image of \(w(\nu_h)\) with \(x\times y\) has the degree
\[
  \int_X x\cdot f^*\bigl(w(T_Y)\,y\bigr).
\]
By the duality of Poincar\'e these numbers determine the image, and they depend only on the homomorphism \(f^*\) on cohomology. So \(f_*=g_*\) in~\(\mathcal B\), and one obtains \(f^*=g^*\) if one exchanges the two factors.

(c) By Proposition~\ref{prop:vi2-bordism-liftings}(a) the quotient of \(N_*(X\times Y)\) by \(\Lambda^+N_*(X\times Y)\) is the cohomology group \(H^*(X\times Y;\F_2)\). The homomorphism from bordism to cohomology is compatible with products, inverse images and Gysin homomorphisms, and therefore with the composition of correspondences. For a projection \(p\colon X\times V\to X\) the morphism \(p_*p^*\) is the product of the identity of \(X\) with the class of \(V\) in~\(\Lambda\). So an additive functor on \(\mathcal B\) takes these morphisms to zero if and only if it takes all the groups \(\Lambda^+N_*(X\times Y)\) to zero.
\end{proof}

The construction resembles a theory of motives in which one has kept rational equivalence of cycles, Grothendieck writes on scan~15, and this is much too fine for many purposes. So he wants to pose the same universal problem with homological equivalence of maps in the place of homotopy. A canceled passage says that then all cohomological correspondences come out, by Thom's theorem, and that this is a little too trivial. In fact nothing changes. By~(b) the two problems have the same solution~\(\mathcal B\). One obtains the cohomological correspondences if one makes the classes of positive dimension zero, as in~(c).

On \cite[cote~111, scan~14]{GrothCote111} the homomorphism \(\gamma\colon B_\bullet(X)\to H^\bullet(X)=H^*(X;\F_2)\), which sends the class of \(f\colon Z\to X\) to the image of \(1\) under the Gysin homomorphism of \(f\), is surjective by Thom's theorem, and the page goes on: there is a lifting \(H^\bullet(X)\to B_\bullet(X)\), functorial in \(X\), for which \(H^\bullet(X)\otimes_{\F_2}\Lambda\to B_\bullet(X)\) is an isomorphism. The note doubts compatibility with multiplication and records that Quillen leaves compatibility with the Gysin homomorphisms open (the same text is on \cite[cote~162-5, scan~15]{GrothCote162-5}). The two doubts are added by hand to a typed text that had affirmed both compatibilities.
The first point was settled shortly afterwards by Quillen and tom Dieck, in the work reported in the Bourbaki talk that a later margin of the typescript cites \cite[cote~111, scan~17]{GrothCote111}; the second has a short answer.

\begin{proposition}[The two compatibilities of the lifting]
\label{prop:vi2-bordism-liftings}
Let \(X\) run through the closed smooth manifolds, let \(N^*(X)\) be the unoriented cobordism ring of \(X\) (the ring \(B_\bullet(X)\) of the typescript) and \(\Lambda=N^*(\mathrm{pt})\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Quillen, tom Dieck.)} There are ring homomorphisms \(\lambda_X\colon H^*(X;\F_2)\to N^*(X)\), compatible with inverse images, such that \(\gamma\lambda_X=\id\).
  The induced homomorphisms \(H^*(X;\F_2)\otimes_{\F_2}\Lambda\to N^*(X)\) are isomorphisms of rings.
  \item There is no family of maps \(s_X\colon H^*(X;\F_2)\to N^*(X)\) with \(\gamma s_X=\id\) and \(s_X(0)=0\) that is compatible with inverse images and with the Gysin homomorphisms.
  It is enough to ask this compatibility for the maps \(X\to\mathrm{pt}\).
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the two doubts of \cite[cote~111, scan~14]{GrothCote111}. Part~\textup{(a)} is the theorem of Quillen and tom Dieck in the form of Karoubi's report \cite[\S 11, Th\'eor\`eme~10 and Corollaire~4, p.~408-23]{Karoubi1973}; part~\textup{(b)} is a remark.}

\begin{proof}
\textup{(a)} Karoubi \cite[\S 9, p.~408-19; \S 11, pp.~408-22, 408-23]{Karoubi1973} defines the reduced Boardman homomorphism
\[
  \beta_t\colon N^*(X)\longrightarrow H^*(X;\F_2)[t],\qquad t=(t_2,t_4,t_5,\dots),
\]
as the composite of \(\gamma\) with the total Landweber--Novikov operation \(s_t\colon N^*(X)\to N^*(X)[t]\), which sends the class of \(f\colon Z\to X\) to the image under the Gysin homomorphism of \(f\) of the total characteristic class \(w_t(\nu_f)\) of the normal bundle \cite[\S 5]{Karoubi1973}; it is a multiplicative transformation of cohomology theories, and it is an isomorphism for every \(X\) \cite[\S 11, Th\'eor\`eme~10 and Corollaire~4]{Karoubi1973}.
Since \(w_t\) has constant term \(1\), setting \(t=0\) in \(s_t\) gives the identity and setting \(t=0\) in \(\beta_t\) gives \(\gamma\).
Let \(\lambda_X\) be the composite of the inclusion \(H^*(X;\F_2)\subset H^*(X;\F_2)[t]\) with \(\beta_t^{-1}\).
It is a ring homomorphism, it commutes with inverse images because \(\beta_t\) does, and \(\gamma\lambda_X=\id\).
For \(X\) a point \(\beta_t\) is an isomorphism \(\Lambda\cong\F_2[t]\), and \(\beta_t\) carries the homomorphism \(H^*(X;\F_2)\otimes\Lambda\to N^*(X)\), \(x\otimes a\mapsto\lambda_X(x)\,a\), to the identification \(H^*(X;\F_2)\otimes\F_2[t]=H^*(X;\F_2)[t]\).

\textup{(b)} Let \(s\) be such a family and \(p\colon X\to\mathrm{pt}\).
Put \(\varepsilon=s_{\mathrm{pt}}(1)\in\Lambda\); since \(\gamma(\varepsilon)=1\), its component of degree \(0\) is \(1\), and \(\varepsilon\neq 0\).
By compatibility with inverse images \(s_X(1)=p^*\varepsilon\), and by the projection formula \(p_*(s_X(1))=\varepsilon\cdot p_*(1)=\varepsilon\cdot[X]\), where \([X]\in\Lambda\) is the cobordism class of \(X\).
In cohomology \(p_*(1)\in H^{-\dim X}(\mathrm{pt})\) is zero when \(\dim X>0\).
Compatibility with \(p_*\) then gives \(\varepsilon\cdot[X]=s_{\mathrm{pt}}(0)=0\).
As \(\Lambda\) is a polynomial ring, this forces \([X]=0\) for every closed manifold of positive dimension, which is false for \(X=\mathbb{RP}^2\).
\end{proof}

\begin{remark}[What replaces the compatibility with Gysin homomorphisms]
\label{rem:vi2-boardman-riemann-roch}
The isomorphism \(\beta_t\) of the proof does not commute with Gysin homomorphisms, and the defect is a characteristic class of the normal bundle.
In the complex case Karoubi's Proposition~1 \cite[\S 9, p.~408-19]{Karoubi1973} reads \(\beta_t(f_*z)=f_*(c_t(\nu_f)\cdot\beta_t(z))\), with \(f_*\) the Gysin homomorphisms of the two theories and \(c_t\) the total characteristic class with indeterminates \(t\); in the real case the Chern classes are replaced by Stiefel--Whitney classes \cite[\S 11]{Karoubi1973}.
Karoubi calls the corresponding formula for \(s_t\) the Riemann--Roch formula \cite[\S 5, Lemme~3]{Karoubi1973}.
\end{remark}

By a theorem of Thom, \(\Lambda\) is a polynomial ring over \(\F_2\) with one generator in every degree \(i\ge1\) that is not of the form \(2^\nu-1\) \cite[Th\'eor\`eme~IV.12, p.~79]{Thom1954}. The notes go on to describe \(\mathcal B\) by means of modules over~\(\Lambda\) \cite[cote~111, scans~14--15]{GrothCote111}. For this one must take only the morphisms of degree zero. Let \(\mathcal B_0\) be the category with the same objects as~\(\mathcal B\), in which the morphisms from \(X\) to \(Y\) are the classes of the maps \(Z\to X\times Y\) for which \(Z\) has the same dimension as~\(X\), over each component of~\(X\). It contains the direct images~\(f_*\).

\begin{proposition}\label{prop:vi2-bordism-coherence}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(X\mapsto N_*(X)\) from \(\mathcal B_0\) to the graded \(\Lambda\)-modules is fully faithful. It identifies the Karoubi envelope of \(\mathcal B_0\) with the category of the graded free modules that have finitely many generators, all of them in degrees \(\ge0\).
\item In this envelope the circle is the sum of the point and of an object that corresponds to the free module with one generator of degree~\(1\). If one makes this object invertible for the tensor product, one obtains the category of all graded free modules with finitely many generators. It has internal \(\uHom\), given by \(M^\vee\otimes_\Lambda N\).
\item The ring \(\Lambda\) is coherent, and the graded \(\Lambda\)-modules of finite presentation form an abelian category.
\end{enumerate}
\end{proposition}

\sourcecredit{The statements of \cite[cote~111, scans~14--15]{GrothCote111}, \cite[cote~162-5, scans~15--16, 46--47]{GrothCote162-5}. There the modules are the graded groups \(N^*(X)\) with inverse images, which are dual to the groups \(N_*(X)\). Then the generators have degrees \(\le0\), and the object that one makes invertible is \(\Lambda(-1)\), the cokernel of \(p^*\) for \(p\colon S^1\to\mathrm{pt}\).}

\begin{proof}
(a) The modules \(N_*(X)\) are free, and \(N_*(X)/\Lambda^+N_*(X)=H_*(X;\F_2)\) (Proposition~\ref{prop:vi2-bordism-liftings}(a)). A homomorphism between graded free modules with finitely many generators is bijective if it is bijective modulo~\(\Lambda^+\). So \(N_*(X)\otimes_\Lambda N_*(Y)\to N_*(X\times Y)\) is an isomorphism, because modulo \(\Lambda^+\) it is the one of K\"unneth. For the same reason the pairing \(N_*(X)\times N_*(X)\to\Lambda\) that takes two maps to the class of their fiber product is perfect, because modulo \(\Lambda^+\) it is the duality of Poincar\'e. Hence
\[
  N_*(X\times Y)\simeq N_*(X)\otimes_\Lambda N_*(Y)\simeq\Hom_\Lambda\bigl(N_*(X),N_*(Y)\bigr),
\]
and a correspondence \((a,b)\) goes to the homomorphism \(b_*a^*\). It has degree zero exactly for the morphisms of~\(\mathcal B_0\). The module \(N_*((S^1)^k)\) has a direct summand with one generator of degree~\(k\), and disjoint unions give direct sums. So one obtains all graded free modules with finitely many generators in degrees \(\ge0\), and a direct summand of such a module is again of this kind.

(b) This follows from (a).

(c) Let \(I\) be an ideal with finitely many generators. They lie in a polynomial ring \(R\subset\Lambda\) in finitely many of the variables. As \(R\) is noetherian, the relations between the generators with coefficients in \(R\) form an \(R\)-module of finite type. Since \(\Lambda\) is free over~\(R\), these relations also generate the module of the relations with coefficients in~\(\Lambda\). So \(I\) is of finite presentation. This means that \(\Lambda\) is coherent, and over a coherent ring the modules of finite presentation form an abelian category \cite[Tag~05CU]{StacksProject}. The same is true with gradings.
\end{proof}

To define the abelian category that is generated by the free modules, he expects to find the modules of finite presentation, which form an abelian category although \(\Lambda\) is not noetherian, because \(\Lambda\) is a direct limit of noetherian rings with flat transition maps. The expectation is right if one asks for right exact functors. An additive functor \(F\) from the category in~(b) to an abelian category extends to a right exact functor on the modules of finite presentation, by \(F(\Coker u)=\Coker F(u)\), and the extension is unique up to isomorphism. It is not right for exact functors: the extension of the functor that takes a free module \(M\) to \(M/\Lambda^+M\) is given by the same formula, and it is not exact.

What does the group of the Steenrod algebra have to do with submanifolds?
For a closed smooth manifold \(X\) let \(S(X)\subset H^*(X;\F_2)\) consist of the classes dual to closed submanifolds. Grothendieck would like to use \(S(X\times Y)\) as a smaller set of correspondences. He considers the algebra \(A\) of stable mod~\(2\) cohomology operations, its graded dual \(A_*\), a commutative Hopf algebra, and the affine group scheme \(G=\operatorname{Spec}A_*\) over \(\F_2\). He describes \(G\) in terms of additive tensor automorphisms of cohomology \cite[scans~12, 16]{GrothCote111}. A marginal query stands by the altered description of stable operations. Its precise bearing is uncertain. We read the normalization added at the foot of the page as fixing \(H^1(S^1)\), following in particular the copy on scan~48 of cote~162-5 \cite[scans~17, 48]{GrothCote162-5}. On scan~16 of cote~111 the reading of the circle is doubtful. Reading a simplex there would leave the normalization vacuous.

On the next page he attributes to Thom the assertion that \(x\) belongs to \(S(X)\) if and only if \(G\) fixes \(x\), equivalently \(A^+x=0\), where \(A^+\) consists of the operations of positive degree. He immediately asks why the condition should even be necessary. The distinction between an automorphism of cohomology and a geometric correspondence is essential here. The description of the group works with the following conventions. The proposed criterion for a submanifold is neither necessary nor sufficient.

\begin{proposition}\label{prop:vi2-steenrod-submanifolds}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(R\) be any commutative \(\F_2\)-algebra. Then \(G(R)\) acts as the group of all natural \(R\)-algebra automorphisms of
\[
  X\longmapsto H^*(X;\F_2)\otimes_{\F_2} R
\]
on \(\mathcal M\) which fix the generator on \(S^1\). Here we take total cohomology and allow the automorphisms to mix degrees. On real projective spaces they are precisely the substitutions \(P(x)\mapsto P(f(x))\), with a single series
\[
   f(x)=x+a_1x^2+a_2x^4+\cdots,\qquad a_i\in R,
\]
and this determines the automorphism everywhere. For the ordinary composition of series the isomorphism sends the automorphism to \(f^{-1}\). The group scheme \(G\) is a projective limit of smooth unipotent algebraic groups.
\item Let \(i\colon W\to X\) be the inclusion of a closed submanifold with the normal bundle~\(\nu\), and let \(x=i_*(1)\) be its class. Then \(\operatorname{Sq}^jx=i_*(w_j(\nu))\) for all~\(j\). So \(A^+x=0\) if \(w_j(\nu)=0\) for all \(j>0\). For a line in the projective plane \(\operatorname{Sq}^1x=x^2\ne0\).
\item Let \(L=S^3/(\Z/4)\) be the lens space, let \(t_1\) and \(t_2\) be the elements of \(H^1(L\times L;\F_2)\) that come from the generators for the two factors, and let \(s_1,s_2\in H^1\) and \(\alpha\in H^2\) be the generators for two circles and a sphere. The class
\[
  x=t_1s_1+t_2s_2+\alpha\in H^2(L\times L\times S^1\times S^1\times S^2;\F_2)
\]
satisfies \(A^+x=0\), but it is not the class of a submanifold.
\end{enumerate}
\end{proposition}

\sourcecredit{See \cite[scans~16--17]{GrothCote111} and \cite[scans~17--18, 48--49]{GrothCote162-5}. The pro-unipotence is attributed there to Quillen. GPT-6 Astra (OpenAI, ChatGPT Pro) pointed out the need to specify the grading in the automorphism question on scans~16--17 of cote~111 and referred to Milnor \cite[Theorem~3, p.~162, and Appendix~1, p.~171]{Milnor1958Steenrod}. For~\textup{(c)} we use Thom's computation for classes of degree~\(2\) \cite[pp.~44--45]{Thom1954}.}

\begin{proof}
(a) \emph{Why the circle suffices.}
We take the compact case suggested in the parenthesis on scan~12 of cote~111, with homotopy classes of continuous maps. To see the effect of an automorphism \(T\) on a suspension, we first extend it to finite CW complexes.

Every such complex \(K\) is a homotopy retract of a closed smooth manifold \(D\) with stably trivial tangent bundle. Indeed, replace \(K\) up to homotopy by a finite simplicial complex. One can do this by simplicial approximation of the attaching maps, using their mapping cylinders. Embed the complex in a Euclidean space and take an open neighborhood \(U\) retracting onto it. For instance, embed it as a subcomplex of a simplex, project onto the simplex and use its barycentric subdivision. Wherever the sum of the coordinates at vertices of the subdivided subcomplex is positive, discard the other coordinates and renormalize. This lands in the subcomplex since the vertices of each subdivided simplex form a chain of faces.
Take a smooth function \(h\) supported on a compact subset of \(U\), equal to~\(1\) near the complex. For a regular value \(0<c<1\) of \(h\) use the hypersurface
\[
          D=\{(z,t)\in U\times\mathbf R\mid h(z)-t^2=c\}.
\]
It is compact, with trivial normal line given by the gradient. The section \(t=\sqrt{1-c}\) over the complex and the projection followed by the retraction give the required maps.

For \(K\xrightarrow{i}D\xrightarrow{r}K\) with \(ri\simeq\id\), set \(T_K=i^*T_Dr^*\). For a map \(v\colon K\to K'\) use naturality on \(i'vr\colon D\to D'\). This proves naturality on complexes and, taking \(v=\id\), independence of the retraction. The same formula extends the inverse. Naturality for the two projections and multiplicativity give compatibility with external products. Conversely the diagonal recovers multiplication from external products.

Write \(u\) for the generator of \(H^1(S^1;\F_2)\). The quotient \(S^1\times K\to S^1\wedge K\) for a pointed complex induces an injection on reduced cohomology, with image \(u\times\widetilde H^*(K)\) by the K\"unneth formula. This remains true over \(R\). Reduced classes are preserved by naturality at the base point. Thus \(T(u)=u\) gives \(T(\Sigma y)=\Sigma T(y)\). Without the normalization one could, for instance, multiply classes of degree \(q\) by \(\lambda^q\) for any unit \(\lambda\) of \(R\).

\smallskip
\noindent\emph{Which stable operations occur?}
For a fixed integer \(j\), project the value of \(T\) on a class of degree \(q\) to degree \(q+j\). Take \(q>|j|+1\) and evaluate on the fundamental class \(\iota_q\) of \(K_q=K(\F_2,q)\), using finite skeleta. One model has as its \(m\)-simplices the normalized \(q\)-cocycles on the standard \(m\)-simplex. There are finitely many in each dimension. The skeleton of dimension \(q+j+1\) already computes cohomology in degree \(q+j\). The values obtained on all larger skeleta therefore specify a single element of \(H^{q+j}(K_q;\F_2)\otimes R\). It determines this component on each finite complex by pulling back along a classifying map, which can be taken cellular.

For \(j<0\) the group vanishes. For \(0\le j<q\), Serre's computation \cite[\S2, Th\'eor\`eme~2, p.~203, and \S4, no.~31, pp.~222--223]{Serre1953Cohomologie} gives a basis consisting of the admissible iterated squares of degree \(j\) applied to \(\iota_q\). Indeed their excess is at most \(j\), and a product of two generators has degree at least \(2q\). These squares commute with suspension. Comparing consecutive values of \(q\) on suspensions and using the independence just proved shows that the coefficients are independent of \(q\). Repeated suspension then gives the same formula in every degree on reduced cohomology. The unit and pullback from the finite set of components fix \(H^0\). Thus
\[
           T=\sum_{j\ge0}t_j,\qquad
           t_j\in A^j\otimes R,\qquad t_0=1,
\]
where \(A^j\) is the space of stable operations of degree \(j\). The value of \(t_0\) also follows by suspension from the circle. Only finitely many terms act on each finite complex. In particular, requiring preservation of the grading over an ordinary algebra \(R\) would give only the identity.

The coproduct \(\Delta_A\) describes the action on external products by Cartan's formula. Multiplicativity of \(T\) is precisely
\[
       \Delta_A t_j=\sum_{i=0}^j t_i\otimes_R t_{j-i}.
\]
Indeed, for necessity test on the external product of two universal classes in degrees greater than \(j+1\), on sufficiently large finite skeleta. The bidegrees separate the different \(i\), and the two Serre bases detect every coefficient. Sufficiency follows by taking the diagonal. Since each \(A^j\) is finite dimensional, these identities and \(t_0=1\) say that the functional \(A_*\to R\) given by the \(t_j\) is a unital algebra map. Conversely such a map gives a natural multiplicative operation, invertible since it is the identity plus a degree-raising endomorphism. The coproduct of \(A_*\) is dual to composition in \(A\). Thus this bijection respects the group laws.

\smallskip
\noindent\emph{The order of substitution.}
By Milnor \cite[pp.~162, 171]{Milnor1958Steenrod},
\[
  A_*=\F_2[\xi_1,\xi_2,\ldots],\qquad
  |\xi_i|=2^i-1,\qquad
  \Delta\xi_r=\sum_{i=0}^r\xi_{r-i}^{\,2^i}\otimes\xi_i,\qquad \xi_0=1.
\]
The universal point sends the degree-one class \(x\) on real projective space to \(\sum_i x^{2^i}\otimes\xi_i\), truncated in the dimension of the space. This gives the asserted description for \(a_i\) the image of \(\xi_i\). Writing \(T_f(x)=f(x)\) and \(T_g(x)=g(x)\) on these successive truncations, we have
\[
   (T_f\circ T_g)(x)=g(f(x)),\qquad
   [x^{2^r}]\,g(f(x))=\sum_{i=0}^r a_{r-i}^{\,2^i}b_i
\]
for \(g(x)=\sum_i b_ix^{2^i}\) and \(a_0=b_0=1\). Codex (OpenAI GPT-6.3 Astra, Ultra) obtained this order in comparing the two coproducts on cote~136, scan~367, for Tome~II.A. Already on \(\mathbf{RP}^4\) over \(R=\F_2[t]\), \(f=x+tx^2\) and \(g=x+x^2\) give coefficients \(t^2\) and \(t\) of \(x^4\) in the two orders. Inverting the series reverses the order once more.

Compare Luecke \cite[Definition~2.2.4, Remark~2.2.5, Definition~2.3.1, Lemmas~2.3.5 and 2.3.9, Theorem~2.3.11]{LueckeDual2026}. He composes continuous algebra maps and evaluates at \(BC_2\), using real orientations and the splitting of the mod~\(2\) Eilenberg--Mac~Lane spectrum off unoriented bordism. In his graded setting compatibility with suspension is part of the data and forces the linear coefficient to be~\(1\). Here the normalization on the circle gave suspension compatibility.

Modulo \(x^{2^{n+1}}\), substitution \(P\mapsto P(f(x))\) acts \(R\)-linearly on the span of \(x,x^2,\ldots,x^{2^n}\). Its matrix is unitriangular. Its first column is \(1,a_1,\ldots,a_n\), and every other entry is a polynomial in these coordinates. This realizes the group \(G_n\) of truncated substitutions as a closed subgroup of the unitriangular group. Its scheme is affine \(n\)-space. Forgetting \(a_n\) gives a smooth projection \(G_n\to G_{n-1}\) with kernel the additive group. Thus \(G=\varprojlim G_n\) has the claimed properties.

Finally a class is fixed by the group scheme exactly when it is fixed at the universal point \(A_*\to A_*\). Pairing its coaction with the homogeneous basis elements of \(A\) then gives precisely \(A^+x=0\). The same test says that a linear map is equivariant exactly when it commutes with the operations in \(A\).

(b) Let \(U\) be the Thom class of~\(\nu\). Then \(\operatorname{Sq}^jU=w_j(\nu)\,U\), by Thom's definition of the Stiefel--Whitney classes. The homomorphism \(i_*\) is the multiplication by~\(U\), followed by excision and by the restriction to~\(X\), and the last two commute with \(\operatorname{Sq}^j\). The class of a line in the projective plane is the generator of \(H^1\), and its square is not zero.

(c) \emph{A relation for the classes of submanifolds of codimension two.} Let \(M\) be the Thom space of the universal bundle over \(BO(2)\), with the Thom class~\(U\). Let \(\mathfrak P\colon H^2(-;\F_2)\to H^4(-;\Z/4)\) be the Pontryagin square, and let \(2\colon H^4(-;\F_2)\to H^4(-;\Z/4)\) be the homomorphism that comes from the inclusion \(\Z/2\subset\Z/4\). We show that
\begin{equation}\label{eq:vi2-pontryagin-thom}
  \mathfrak P(U)=\overline E+2\,(w_1^2U),
\end{equation}
where \(\overline E\) is the reduction modulo~\(4\) of an integral class \(E\). We give the coefficient calculation, since reduction modulo~\(2\) alone loses the second term.

Write \(\Z'\) for the sign system of the determinant on \(BO(2)\). By the Thom isomorphism,
\[
  \widetilde H_{j+2}(M;\Z)=H_j(BO(2);\Z'),\qquad
  H_1(BO(2);\Z')=0,\qquad H_2(BO(2);\Z')\simeq\Z\oplus\Z/2.
\]
Indeed, use the fibration \(BSO(2)\to BO(2)\to BC_2\). The fiber is complex projective space of infinite dimension. In its homology in degrees~\(0\) and~\(2\) the involution acts by \(1\) and \(-1\), respectively. After twisting, the bottom row in the homology spectral sequence is the homology of \(C_2\) with sign coefficients. The periodic resolution gives \(\Z/2\) in even degrees and zero in odd degrees. The term in bidegree \((0,2)\) is \(\Z\) and has no incoming differential, since the fiber has \(H_1=0\) and the term in \((3,0)\) is zero. The reflection section of the fibration splits off the bottom row. On this section \(w_1^2\) detects the torsion generator, as the twisted cellular generator in dimension~\(2\) reduces to the nonzero class in mod~\(2\) homology. The twisted Euler class \(e\) restricts to a generator on the fiber.

Let \(U_{\Z'}\) be the integral Thom class with the same twist, written on the disk and sphere bundle pair. The product \(eU_{\Z'}\) has untwisted coefficients and reduces to \(w_2U=U^2\). By universal coefficients \(H^4(M;\Z/4)=\Hom(\Z\oplus\Z/2,\Z/4)\). Hence \(\mathfrak P(U)\) is an odd multiple of the reduction of \(eU_{\Z'}\), possibly plus \(2(w_1^2U)\). To decide this last coefficient use the calculation of Thom \cite[pp.~44--45]{Thom1954}. For the integral connecting map \(\beta_4\) for reduction modulo~\(4\) and reduction \(\rho_2\) modulo~\(2\), he obtains
\[
  \rho_2\beta_4\mathfrak P(U)
  = U\operatorname{Sq}^1U+\operatorname{Sq}^2\operatorname{Sq}^1U
  = w_1^3U\ne0 .
\]
Indeed \(\operatorname{Sq}^2(w_1U)=w_1^3U+w_1U^2\) by Cartan, and the two terms \(w_1U^2\) cancel. Thus the second term of~\eqref{eq:vi2-pontryagin-thom} must be present. Its Bockstein reduces to \(\operatorname{Sq}^1(w_1^2U)=w_1^3U\), as required.

\emph{The example.} The manifold \(X\) in~\textup{(c)} has dimension~\(10\). On \(L\) a generator of \(H^1(L;\Z/4)\) reduces to \(t\), and its integral Bockstein generates \(H^2(L;\Z)=\Z/4\), since \(H_1(L;\Z)=\Z/4\) and \(H^1(L;\Z)=0\). Denote the reduction of that Bockstein by \(u\). We have \(t^2=\operatorname{Sq}^1t=0\) by the lift modulo~\(4\), and \(tu\) generates the top group by duality. Hence \(1,t,u,tu\) form a basis modulo~\(2\). All the generators on all the factors of \(X\) lift modulo~\(4\), so \(\operatorname{Sq}^1\) is zero on the whole ring. In particular \(x\) lifts to \(\widetilde x\) given by the same formula with the lifted generators. Each summand of the lift squares to zero, by the circle or the sphere factor. In the cochain formula for the Pontryagin square \cite[p.~44]{Thom1954} the correction involving the coboundary of an integral lift vanishes modulo~\(4\) for a cocycle modulo~\(4\). Thus
\[
  \mathfrak P(x)=\widetilde x^2=2q,\qquad q=t_1s_1t_2s_2+\alpha(t_1s_1+t_2s_2).
\]
In particular \(x^2=0\) and \(\operatorname{Sq}^1x=0\), so that \(A^+x=0\).

Suppose that \(x\) is the class of a submanifold. Then there is a map \(c\colon X\to M\) with \(c^*U=x\) \cite[Th\'eor\`eme~II.1, p.~29]{Thom1954}. Let \(y=c^*(w_1^2U)\). By~\eqref{eq:vi2-pontryagin-thom} we have \(2q=\overline E_X+2y\), where \(\overline E_X\) is the reduction of an integral class. This class is zero modulo~\(2\), because \(x^2=0\), so it is twice an integral class~\(z\). Let \(\overline z\) be the reduction of \(z\) modulo~\(2\). Then \(2(q+y+\overline z)=0\), and \(q+y+\overline z\) is in the image of \(\operatorname{Sq}^1\). But \(\operatorname{Sq}^1=0\) on \(H^*(X;\F_2)\). Hence \(y=q+\overline z\). In \(H^*(M;\F_2)\) we have \(U\cdot w_1^2U=(w_1U)^2=(\operatorname{Sq}^1U)^2\). So \(xy=(\operatorname{Sq}^1x)^2=0\), and we obtain
\[
  x\,\overline z=xq=t_1t_2\,s_1s_2\alpha .
\]
This is impossible. The integral cohomology of \(X\) is the tensor product of that of \(L\times L\) with the free group \(H^*(S^1\times S^1\times S^2;\Z)\). So the coefficient of \(s_1s_2\alpha\) in \(x\overline z\) is \(k+t_1k_2+t_2k_1\), where \(k\), \(k_1\) and \(k_2\) are the coefficients of \(s_1s_2\), \(s_1\alpha\) and \(s_2\alpha\) in~\(\overline z\), and they are reductions of integral classes of \(L\times L\) of the degrees \(2\), \(1\) and~\(1\). The group \(H^1(L\times L;\Z)\) is zero, and \(H^2(L\times L;\Z)\) is generated by the two Bocksteins, with the reductions \(u_1\) and~\(u_2\). But \(t_1t_2\) is not a combination of these.
\end{proof}

The condition is necessary for the submanifolds with a trivial normal bundle. Their classes are the inverse images of the generator of \(H^k(S^k;\F_2)\) under maps \(X\to S^k\); compare \cite[Th\'eor\`eme~II.2, p.~31]{Thom1954}. But for these submanifolds it is not sufficient either. On the lens space \(L\) we have \(A^+t=0\), and \(t\) is not the inverse image of a class of the circle, because \(H^1(L;\Z)=0\).

There is an immersion representing the class of~\textup{(c)}. Each \(t_i\) is dual to a hypersurface, for example the zero set of a transverse section of the real line bundle with first Stiefel--Whitney class \(t_i\). Take its product with a point of the corresponding circle and with the remaining factors. For \(\alpha\) take the inverse image of a point on the sphere. The maps of these three submanifolds into \(X\) define the required immersion from their disjoint union. The obstruction above concerns replacing it by an embedding.

Thom proved that \(S(X)\) contains all classes of degree~\(1\), those of degree \(2\) if \(\dim X<6\), those of degree \(3\) if \(\dim X<8\), and those of degree \(\ge\frac12\dim X\) \cite[Th\'eor\`eme~II.26, p.~55]{Thom1954}. He left open degree~\(2\) in dimension~\(6\). Teichner's examples in that dimension exhibit a different obstruction \cite[Lemmas~1 and~2, pp.~2911--2913]{Teichner1995}. Take a closed connected four-manifold \(B\) with fundamental group \(\Z/4\). His Lemma~2 gives a real three-plane bundle \(V\) with \(w_1(V)=w_1(B)\), \(w_3(V)=0\) and \(w_2(V)\) having no integral lift with coefficients twisted by \(w_1(V)\). On the sphere bundle \(S(V)\) there is a class \(z\) restricting to the generator in degree~\(2\) of the fiber, by the vanishing of \(w_3(V)\). The boundary for the disk and sphere bundle pair sends \(z\) to the Thom class \(U_V\) and \(z^2=\operatorname{Sq}^2z\) to \(w_2(V)U_V\). An integral lift of \(z^2\) would therefore give the forbidden twisted lift by the integral Thom isomorphism. See also Crowley and Grant \cite[Remark~1.7 and Lemmas~5.1--5.2]{CrowleyGrant2020}.

In fact the integral Bockstein of \(z^2\) obstructs even an immersion. This is the case \(I=(2)\) of Grant and Sz\H{u}cs \cite[Theorem~1.2 and Proposition~2.1]{GrantSzucs2013}. An immersion gives a pullback of the suspended universal Thom class. The stable operation \(\beta_2\operatorname{Sq}^2\), with \(\beta_2\) the integral Bockstein for reduction modulo~\(2\), vanishes on \(U\), since \(U^2\) lifts to \(eU_{\Z'}\). It must then vanish on the class of the immersion. In~\textup{(c)} already \(x^2=0\). There the obstruction to an embedding is that the product \(xq\) coming from the square modulo~\(4\) cannot lie in the image of multiplication by \(x\) on reductions of integral classes.

\begin{proposition}[Classes of submanifolds: products, sums and composition]
\label{prop:vi2-submanifold-classes}
For a closed smooth manifold \(X\) let \(S(X)\subset H^*(X;\F_2)\) be the set of classes dual to closed submanifolds of \(X\), as on \cite[cote~111, scan~16]{GrothCote111}.
For classes \(u\in H^*(X\times Y;\F_2)\) and \(v\in H^*(Y\times Z;\F_2)\) let \(v\circ u=p_{XZ*}(p_{XY}^*u\cdot p_{YZ}^*v)\) be the composite correspondence.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \(S(X)\) contains \(1\) and is closed under products.
  \item If \(x\in S(X)\) has degree \(2\), then \((\operatorname{Sq}^2\operatorname{Sq}^1x)\,x^2+(\operatorname{Sq}^1x)^3+(\operatorname{Sq}^1x)\,x^3=0\).
  \item \(S(X)\) is not closed under sums in general.
  Let \(X=S^1\times\mathbb{RP}^2\times\mathbb{RP}^3\times\mathbb{RP}^3\), so that \(H^*(X;\F_2)=\F_2[t_1,t_2,t_3,t_4]/(t_1^2,t_2^3,t_3^4,t_4^4)\).
  Then \(t_1t_2\) and \(t_3t_4\) lie in \(S(X)\) and \(t_1t_2+t_3t_4\) does not.
  \item The sets \(S(X\times Y)\) are not stable under composition: with \(X\) as in \textup{(c)} there is a class \(v\in S(S^1\times X)\) such that \(v\circ 1=t_1t_2+t_3t_4\), where \(1\in S(S^1)\) is regarded as a correspondence from a point to \(S^1\).
  Moreover every class \(c\in H^*(X\times Y;\F_2)\), for closed manifolds \(X\), \(Y\), is a composite \(c=v\circ u\) of two classes of submanifolds, \(u\in S(X\times(S^m\times X))\) and \(v\in S((S^m\times X)\times Y)\), for \(m\) large.
\end{enumerate}
\end{proposition}
\sourcecredit{Decides the two statements of \cite[cote~111, scan~16]{GrothCote111} and \cite[cote~162-5, scans~17, 48]{GrothCote162-5} that \(S(X)\) is a subring and that the \(S(X\times Y)\) are stable under composition. For products and sums the answers are Thom's: he derives closure under products from his transversality theorem and says, without an example, that the sum of two realizable classes need not be realizable \cite[Ch.~II, p.~56]{Thom1954}. The relation in~\textup{(b)} was indicated to him by Serre \cite[Ch.~II, p.~57]{Thom1954}. Part~\textup{(d)} uses \cite[Ch.~III, Th\'eor\`eme~III.2]{Thom1954}.}

\begin{proof}
For a closed submanifold \(W\subset X\) with normal bundle \(\nu\), let \(u_W\in H^*(X,X\setminus W;\F_2)\) be the image of the Thom class of \(\nu\) under excision, and let \(j\colon H^*(X,X\setminus W;\F_2)\to H^*(X;\F_2)\) be the restriction; the class dual to \(W\) is \(j(u_W)\).

\textup{(a)} The class \(1\) is dual to \(X\).
Let \(W_1\), \(W_2\) be closed submanifolds.
After moving \(W_1\) by a diffeomorphism of \(X\) isotopic to the identity, which does not change its class, \(W_1\) and \(W_2\) are transversal.
Then \(W=W_1\cap W_2\) is a closed submanifold with normal bundle \(\nu_1|_W\oplus\nu_2|_W\), and the product \(u_{W_1}\cdot u_{W_2}\in H^*(X,X\setminus W;\F_2)\) restricts to the generator on each fiber of a tubular neighborhood of \(W\); so it is \(u_W\), and \(j(u_{W_1})j(u_{W_2})=j(u_W)\).

\textup{(b)} By \cite[Ch.~II, Th\'eor\`eme~II.1]{Thom1954} there is a map \(c\) from \(X\) to the Thom space \(M(O(2))\) of the universal plane bundle with \(x=c^*U\), where \(U\) is the Thom class; so it is enough to prove the relation for \(U\).
Restriction to the zero section is an injective homomorphism from \(H^*(M(O(2));\F_2)\) to \(H^*(BO(2);\F_2)\) that commutes with the Steenrod operations and sends \(U\) to \(w_2\), and \(H^*(BO(2);\F_2)\) is the ring of symmetric polynomials in two variables \(a\), \(b\) of degree \(1\), with \(w_2=ab\).
There
\[
  \operatorname{Sq}^1(ab)=ab(a+b),\qquad \operatorname{Sq}^2\operatorname{Sq}^1(ab)=a^4b+ab^4=ab(a+b)(a^2+ab+b^2),
\]
and the left-hand side of the relation becomes \(a^3b^3(a+b)\bigl((a^2+ab+b^2)+(a+b)^2+ab\bigr)=0\).

\textup{(c)} The class \(t_1t_2\) is dual to \(\{\mathrm{pt}\}\times\mathbb{RP}^1\times\mathbb{RP}^3\times\mathbb{RP}^3\), and \(t_3t_4\) to \(S^1\times\mathbb{RP}^2\times\mathbb{RP}^2\times\mathbb{RP}^2\).
Let \(x=t_1t_2+t_3t_4\), \(p=t_1t_2^2\) and \(q=t_3t_4(t_3+t_4)\).
Since \(t_1^2=0\), we have \(\operatorname{Sq}^1x=p+q\).
Since \(t_1^2=t_2^3=t_3^4=t_4^4=0\), we have \(\operatorname{Sq}^2\operatorname{Sq}^1x=t_1^4t_2+t_1t_2^4+t_3^4t_4+t_3t_4^4=0\), and \(p^2=q^2=0\), so \((\operatorname{Sq}^1x)^3=0\).
Finally \(x^3=t_1t_2t_3^2t_4^2+t_3^3t_4^3\), and in the product with \(p+q\) only one term is not zero:
\[
  (\operatorname{Sq}^1x)\,x^3=t_1t_2^2t_3^3t_4^3,
\]
the generator of \(H^9(X;\F_2)\).
By \textup{(b)}, \(x\) is not in \(S(X)\).

\textup{(d)} Let \(W_1\), \(W_2\subset X\) be the two submanifolds of \textup{(c)} and let \(s_1\neq s_2\) be two points of \(S^1\).
Then \(V=\{s_1\}\times W_1\cup\{s_2\}\times W_2\) is a closed submanifold of \(S^1\times X\); let \(v\) be its class.
By definition \(v\circ 1=p_{X*}(v)\), and under Poincar\'e duality \(p_{X*}\) is the direct image of homology classes, so \(p_{X*}(v)\) is dual to the sum of the classes of \(W_1\) and \(W_2\), that is, \(v\circ 1=t_1t_2+t_3t_4\), which is not in \(S(X)\) by \textup{(c)}.

For the last assertion let \(c\in H^*(X\times Y;\F_2)\).
By Thom's theorem \cite[Ch.~III, Th\'eor\`eme~III.2]{Thom1954} the homology class dual to \(c\) is the image of the fundamental class of a closed manifold \(W\) under a map \(f\colon W\to X\times Y\), which we may take smooth; if \(c\) is not homogeneous, \(W\) has components of several dimensions.
Choose an embedding \(e\colon W\to S^m\).
Then \(V=(e,f)(W)\) is a closed submanifold of \(S^m\times X\times Y\); let \(v\in S((S^m\times X)\times Y)\) be its class.
Let \(u\in S(X\times(S^m\times X))\) be the class of the submanifold \(D=\{(x,s,x)\}\).
In \(X\times S^m\times X\times Y\) the submanifolds \(D\times Y\) and \(X\times V\) are transversal, and their intersection is \(\{(x,s,x,y)\mid(s,x,y)\in V\}\), which projects to \(X\times Y\) by \((x,s,x,y)\mapsto(x,y)\), that is, by \(f\) on \(W\cong V\).
By \textup{(a)} the product \(p^*u\cdot p^*v\) of the inverse images is dual to this intersection, and its direct image in \(X\times Y\) is dual to \(f_*[W]\).
Hence \(v\circ u=c\).
\end{proof}

The sum in \textup{(c)} is the class of an immersion, the union of the two submanifolds. Not every class is the class of an immersion either: in every codimension greater than \(1\) there are classes modulo \(2\) that no immersion realizes, by a theorem of Grant and Sz\H{u}cs \cite[Theorem~1.1]{GrantSzucs2013}.

So the classes of submanifolds do not form an additive category of correspondences: \(S(X)\) is only a multiplicative subset of \(H^*(X;\F_2)\), and already the composites of two classes of submanifolds give all cohomological correspondences. The typescript derives the two statements from the criterion by Steenrod operations, which fails in both directions (Proposition~\ref{prop:vi2-steenrod-submanifolds}).

\subsection*{The representations of \texorpdfstring{\(G\)}{G} that come from manifolds}

On the last page of the notes the statement on submanifolds is put in another form \cite[cote~111, scan~17]{GrothCote111}, \cite[cote~162-5, scan~18]{GrothCote162-5}. With the elements of the sets \(S(X\times Y)\) as morphisms, \(H^*\) should be a fully faithful functor to the representations of~\(G\) over~\(\F_2\). Then the pseudo-abelian envelope of this category is a full subcategory of the category of the representations, and \(G\) plays the role of a motivic Galois group. Grothendieck doubts that one obtains an abelian category in this way, or even all representations of finite dimension. As the sets \(S(X\times Y)\) are not stable under composition, we start from the homomorphisms of representations. Let \(\mathcal R\) be the category of the representations of \(G\) of finite dimension over~\(\F_2\), and let \(\mathcal R_{\mathrm v}\) be the full subcategory of those that are isomorphic to a direct summand of \(H^*(X;\F_2)\) for a closed manifold~\(X\). For this category his doubt is right.

\begin{proposition}\label{prop:vi2-representations-from-manifolds}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(X\) and \(Y\) be closed manifolds and \(x\in H^*(X\times Y;\F_2)\). The map from \(H^*(Y;\F_2)\) to \(H^*(X;\F_2)\) that takes \(y\) to \(p_{X*}(x\cdot p_Y^*y)\) commutes with the operation of \(G\) if and only if
\[
  \operatorname{Sq}^jx=x\cdot p_Y^*w_j(Y)\qquad\text{for all \(j\ge0\),}
\]
where \(w_j(Y)\) are the Stiefel--Whitney classes of the tangent bundle of~\(Y\).
\item Every object of \(\mathcal R\) is a quotient of an object of \(\mathcal R_{\mathrm v}\), and it is a subobject of another one.
\item For \(i\ge0\) let \(M_i\) be the representation with the basis \(e\), \(e'\) in which a power series \(x+a_1x^2+a_2x^4+\cdots\) takes \(e\) to \(e+a_1^{2^i}e'\) and \(e'\) to~\(e'\). It belongs to \(\mathcal R_{\mathrm v}\) if and only if \(i\le3\).
\item The category \(\mathcal R_{\mathrm v}\) is not abelian.
\end{enumerate}
\end{proposition}
\sourcecredit{Answers the doubt on \cite[cote~111, scan~17]{GrothCote111}, \cite[cote~162-5, scan~18]{GrothCote162-5}. Part~\textup{(a)} is a form of the formula of Wu. Part~\textup{(c)} rests on the theorem by which Adams solved the problem of the Hopf invariant \cite[Theorem~4.6.1, p.~99]{Adams1960}.}

\begin{proof}
(a) Let \(\operatorname{Sq}_t=\sum_jt^j\operatorname{Sq}^j\) and \(w_t=\sum_jt^jw_j(Y)\) with a variable~\(t\), and let \(\int_Yy\) be the value of \(y\) on the fundamental class. For clarity, embed \(Y\) in a Euclidean space and use the collapse from its one-point compactification to the Thom space of the normal bundle \(\nu\). Taking the image of \(y\) times the Thom class amounts to integrating \(y\) and multiplying by the top class of the sphere. The positive squares of that class vanish. Applying the total square before the collapse and using \(w_t(\nu)=w_t^{-1}\) therefore gives
\[
  \int_Y\operatorname{Sq}_t(y)\,w_t^{-1}=\int_Y y .
\]
This is Wu's formula in the form we need. Indeed, put \(v_t=\operatorname{Sq}_t^{-1}(w_t)\), using the inverse of the \(\F_2[t]\)-linear total operation, which is the identity plus a degree-raising map. Substitution of \(yv_t\) gives \(\int_Y\operatorname{Sq}_t(y)=\int_Y yv_t\). Conversely, \(w_t=\operatorname{Sq}_t(v_t)\) and this last identity give the displayed formula by applying the identity to \(yv_t^{-1}\). For the proof with the diagonal of \(Y\) see Milnor and Stasheff \cite[Theorem~11.14]{MilnorStasheffClasses}.
It follows that \(p_{X*}\bigl(\operatorname{Sq}_t(z)\cdot p_Y^*w_t^{-1}\bigr)=\operatorname{Sq}_t(p_{X*}z)\) for all \(z\in H^*(X\times Y;\F_2)\), since it is enough to check this for the products \(p_X^*a\cdot p_Y^*b\). Let \(u\) be the map of the statement. Then
\[
  \operatorname{Sq}_t(u(y))=p_{X*}\bigl(\operatorname{Sq}_t(x)\,p_Y^*w_t^{-1}\cdot p_Y^*\operatorname{Sq}_t(y)\bigr),\qquad
  u(\operatorname{Sq}_t(y))=p_{X*}\bigl(x\cdot p_Y^*\operatorname{Sq}_t(y)\bigr).
\]
By the invertibility just used, the elements \(\operatorname{Sq}_t(y)\) generate \(H^*(Y;\F_2)[t]\) over \(\F_2[t]\). So by Poincar\'e duality on \(Y\) the two sides are equal for all \(y\) if and only if \(\operatorname{Sq}_t(x)\,p_Y^*w_t^{-1}=x\). This is the condition of the statement, and the operations \(\operatorname{Sq}^j\) generate~\(A\).

(b) A finite dimensional representation of \(G\) has a coaction with values in \(M\otimes A_*\). Its finitely many matrix coefficients involve only finitely many degrees. Pairing with \(A\) therefore gives an \(A\)-module killed by the ideal \(A_{>n}=\bigoplus_{j>n}A^j\) for some \(n\). Conversely, dualizing the action of the finite dimensional quotient \(A/A_{>n}\) gives such a coaction since the dual of the quotient is a subcoalgebra of \(A_*\). These are the objects of \(\mathcal R\), with no choice of grading on \(M\). Each \(M\) is a quotient of a finite direct sum of copies of \(A/A_{>n}\).

Take \(d>n+1\) and let \(Z\) be the \((d+n)\)-skeleton of \(K_d\) in the model used in Proposition~\ref{prop:vi2-steenrod-submanifolds}\textup{(a)}. By the same calculation of Serre \cite[pp.~203, 223]{Serre1953Cohomologie}, evaluation on \(\iota_d\) identifies \(A^j\) with \(H^{d+j}(K_d;\F_2)\) for \(0\le j\le n\). Restriction to \(Z\) is bijective in degrees below \(d+n\) and injective in degree \(d+n\). There is no cohomology in degrees strictly between \(0\) and \(d\). Thus the submodule generated by the restriction of \(\iota_d\) is \(A/A_{>n}\). It splits off, since the constants and any vector space complement in top degree are killed by \(A^+\).

Apply the hypersurface construction of the same proof to \(Z\). Retraction makes \(H^*(Z;\F_2)\) a direct summand of \(H^*(D;\F_2)\). Thus \(A/A_{>n}\) belongs to \(\mathcal R_{\mathrm v}\). Disjoint unions give the finite sums needed above. Since \(D\) is stably parallelizable, \(w_t=1\) on \(D\). The integration formula in~\textup{(a)} then gives \(\int_D\operatorname{Sq}_t(yz)=\int_Dyz\). By Cartan and the equivariance test, the perfect pairing \((y,z)\mapsto\int_Dyz\) identifies \(H^*(D;\F_2)\) with its dual as a representation. Hence the dual of \(A/A_{>n}\) is also in \(\mathcal R_{\mathrm v}\). Applying the quotient assertion to the dual of \(M\) and dualizing gives the required embedding.

(c) On real projective space \(\operatorname{Sq}_t\) acts by the substitution \(x\mapsto x+tx^2\). Its coefficient \(a_1=t\) is unchanged on passing to the inverse series in characteristic~\(2\). So on \(M_i\) one has \(\operatorname{Sq}^{2^i}e=e'\), and all other \(\operatorname{Sq}^j\) with \(j>0\) are zero. For \(i\le3\) let \(P\) be the projective plane over the real numbers, the complex numbers, the quaternions or the octonions, and let \(y\) be the generator of \(H^{2^i}(P;\F_2)\). Then \(\operatorname{Sq}^{2^i}y=y^2\), and the elements \(y\) and \(y^2\) span a direct summand that is isomorphic to~\(M_i\).

Now let \(i\ge4\) and \(n=2^i\), and suppose that \(M_i\) is a direct summand of \(H^*(X;\F_2)\). We give \(e\) and \(e'\) the degrees \(0\) and~\(n\). Since \(A\) is graded, the homogeneous components of a homomorphism of \(A\)-modules are homomorphisms. Let \(f_r\) and \(g_r\) be the components of degree \(r\) of the inclusion of \(M_i\) and of the projection to~\(M_i\). Then the identity of \(M_i\) is the sum of the composites \(g_{-r}f_r\). As an endomorphism of \(M_i\) of degree zero is \(0\) or~\(1\), there is an \(r\) with \(g_{-r}f_r=\id\). We write \(f\) and \(g\) for \(f_r\) and~\(g_{-r}\). Let \(m\) be the degree of \(u=f(e)\). We have \(\operatorname{Sq}^nu=f(e')\neq0\), so \(m>0\), and \(\operatorname{Sq}^{2^j}u=0\) for \(j<i\).

\emph{The secondary operations.}
Put \(k=i-1\), so that \(k\ge3\) and \(n=2^{k+1}\). The vanishings just obtained are exactly the hypotheses on \(u\) in Adams \cite[Theorem~4.6.1, pp.~99--100]{Adams1960}. His relation has the form
\[
  \operatorname{Sq}^{n}u
     =\sum_{\substack{0\le a\le b\le k\\ b\ne a+1}}
            A_{a,b,k}\,\Phi_{a,b}(u)
        \quad\text{modulo the total indeterminacy}.
\]
Here \(\Phi_{a,b}(u)\) is a coset in \(H^{m+d}(X;\F_2)\), with \(d=2^a+2^b-1\), and \(A_{a,b,k}\) is a primary operation of degree \(n-d\). In particular \(1\le d\le n-1\). By the meaning of total indeterminacy \cite[Theorem~3.7.1, p.~75, and \S4.2, p.~88]{Adams1960}, changing the representatives changes the sum by elements of the sum of the images under the same \(A_{a,b,k}\) of the respective indeterminacy groups. Thus the relation implies the inclusion
\[
   \operatorname{Sq}^{n}u
     \in\sum_{d=1}^{n-1} A^{n-d} H^{m+d}(X;\F_2).
\]
The projection \(g\) of degree \(-m\) kills all the displayed intermediate cohomology groups, since \(M_i\) is concentrated in degrees \(0,n\). It commutes with the primary operations. This suffices, without applying naturality of a secondary operation to \(g\). We obtain \(e'=g(\operatorname{Sq}^nu)=0\), a contradiction.

(d) The trivial representation \(\F_2\) belongs to \(\mathcal R_{\mathrm v}\), and every object \(C\neq0\) of \(\mathcal R\) has it as a quotient, because \(G\) is pro-unipotent. Indeed \(C\) is killed by \(A_{>n}\) for some \(n\), so \((A^+)^{n+1}C=0\). Thus \(C/A^+C\ne0\) and any nonzero functional on it gives such a quotient. So every epimorphism \(P\to C\) of the category \(\mathcal R_{\mathrm v}\) is surjective, since otherwise the quotient of \(C\) by the image would have a homomorphism onto~\(\F_2\). Suppose that \(\mathcal R_{\mathrm v}\) is abelian. By~(b) there are an exact sequence \(P_1\to P_0\to M_4\to0\) and an injection \(M_4\to Q\) with objects \(P_0\), \(P_1\), \(Q\) of~\(\mathcal R_{\mathrm v}\). Let \(P_0\to C\) be the cokernel of \(P_1\to P_0\) in~\(\mathcal R_{\mathrm v}\). It is surjective, and it defines a surjection \(M_4\to C\). The composite \(P_0\to M_4\to Q\) factors through~\(C\), so \(M_4\to C\) is also injective. Hence \(M_4\) belongs to \(\mathcal R_{\mathrm v}\), in contradiction to~(c).
\end{proof}

The class of the graph of a map \(X\to Y\) satisfies the condition in~(a) by Proposition~\ref{prop:vi2-steenrod-submanifolds}(b), because the normal bundle of the graph is the inverse image of the tangent bundle of~\(Y\). If the classes \(w_j(Y)\) with \(j>0\) are zero, the condition says that \(x\) is fixed by~\(G\). For such manifolds the classes that are fixed by \(G\) are therefore the same as the homomorphisms of representations. In general one needs the twist by the tangent bundle of~\(Y\).

At the end of the section Quillen's construction is extended to manifolds that need not be compact, with direct images for proper maps only, and to maps with a stable orientation \cite[cote~111, scan~17]{GrothCote111}, \cite[cote~162-5, scan~18]{GrothCote162-5}. The kind of orientation is given by a map \(H\to BO\). An orientation of \(f\colon X\to Y\) is a lifting to \(H\) of the map \(X\to BO\) that classifies \(T_X-f^*T_Y\). The morphisms from \(X\) to \(Y\) are then the bordism classes of pairs of oriented maps \(Z\to X\) and \(Z\to Y\), of which the second is proper. This is the setting in which Quillen later treated complex cobordism \cite{Quillen1971}. For a compact manifold \(X\) a note at the foot of the page describes the groups by homotopy theory, after Thom: they are the stable homotopy groups of the spaces of maps from \(X\) to the Thom spaces that belong to~\(H\).

\section{Formal categories and connections}\label{sec:formalcat}

The notes dated 6~September~1968 \cite[cote~162-5, scans~22--31]{GrothCote162-5} are about categories whose objects form a given scheme \(X_0\) and whose arrows are infinitely near to the identities. The main example is the category of the pairs of infinitely near points of~\(X_0\). A formal group over a field is another one, with only one object. Such a \emph{formal category} has a de~Rham complex \((\bigwedge^*\Omega,\delta)\), where \(\Omega\) is the conormal module of the identities. If \(\Omega\) is locally free of finite type, then \(\delta\) is the same thing as an anchor and a bracket on the dual of~\(\Omega\), which makes it a Lie--Rinehart algebra. For an adic category over \(\Q\) with flat \(\Omega\), the theorem attributed in the notes to Quillen recovers the category from its de~Rham complex. In this case a module with descent data is a module with an integrable connection.

Let \(X_0\) be a scheme, or more generally a ringed space, with the structure sheaf~\(\mathcal O\). A formal category on \(X_0\) is given by a projective system \(A\) of sheaves of commutative rings with homomorphisms of rings
\[
  s,t\colon\mathcal O\longrightarrow A,\qquad\varepsilon\colon A\longrightarrow\mathcal O,\qquad\Delta\colon A\longrightarrow A\otimes_{\mathcal O}A
\]
for the source, the target, the identities and the composition, which satisfy the axioms of a category. In the tensor product the first factor is an \(\mathcal O\)-module by \(t\) and the second one by~\(s\). The kernel \(I\) of \(\varepsilon\) is supposed to be nilpotent in every ring of the system, and this says that the arrows are infinitely near to the identities. The formal category is \emph{adic} if \(A\) is the system of the quotients~\(A/I^n\). These are statements about pro-objects. We keep the quotients themselves and do not assume that forming the ordinary inverse limit and then taking its ideal quotients recovers a given system. In the nonadic case even the conormal module below can be a pro-module.

Let \(\Omega=I/I^2\). The two structures of \(\mathcal O\)-module on \(\Omega\) are the same, and \(\delta f=t(f)-s(f)\) defines a derivation \(\delta\colon\mathcal O\to\Omega\). For the pairs of infinitely near points of the affine line over a field \(k\) we have \(A=k[x][[h]]\) with \(s(f)=f(x)\), \(t(f)=f(x+h)\) and \(\Delta h=h\otimes1+1\otimes h\), and \(\delta f=f'(x)\,h\).

At the foot of scan~22 Grothendieck asks how the arrows act by differential operators. Compare \cite[cote~162-5, scans~22--23]{GrothCote162-5} and \cite[IV, 16.8.1, 16.8.4 and 16.8.8]{EGAIV4}. At a level with \(I_\alpha^{n+1}=0\), give \(A_\alpha\) its left structure by \(s\). The commutator of \(t\) with multiplication by \(f\), applied to \(g\), is
\[
 t(fg)-s(f)t(g)=(t(f)-s(f))t(g).
\]
Each further commutator contributes another factor in \(I_\alpha\). Thus \(t\), and hence \(f\mapsto\varphi(t(f))\) for any left linear form \(\varphi\) on \(A_\alpha\), has order at most \(n\). The order can drop, even to zero when \(s=t\).

These actions respect multiplication. Given two such forms \(\varphi,\psi\), first evaluate the second factor of \(\Delta a=\sum a'\otimes a''\) by \(\psi\), then apply \(\varphi\) to \(\sum a't(\psi(a''))\). The balancing relation holds by left linearity of \(\psi\). Choose a level representing \(\Delta\) into the two prescribed levels. Passing to finer levels gives the same element of the filtered colimit of the sheaves of left linear forms. Coassociativity and the counit give associativity and unit \(\varepsilon\), and \(\Delta t(f)=1\otimes t(f)\) gives composition of operators in the indicated order. For the completed diagonal over \(\Spec\Z\) the levels are the sheaves of principal parts. The action then identifies this colimit with the sheaf of differential operators by the cited 16.8.4. This need not be faithful in general. For the additive formal group over a field the coefficient of the linear term defines a nonzero form acting by zero. No finite duality is used here. We return to that question in Subsection~\ref{subsec:vi2-formal-categories-of-finite-type}.

In brackets he asks on scan~22 whether every formal category is a groupoid. The inverse must exist for arrows over every test scheme. The nilpotence at each level suffices.

\begin{proposition}\label{prop:vi2-formal-groupoid-diff}
Every formal category is a groupoid: there is exactly one homomorphism \(\sigma\colon A\to A\) of projective systems of rings that describes an inverse for every arrow.
\end{proposition}

\sourcecredit{See \cite[cote~162-5, scan~22]{GrothCote162-5}. For a topologically flat infinitesimal formal monoid over a pseudocompact ring, P.~Gabriel constructs the antipode by induction on the coalgebra filtration and traces the result to Lie \cite[Expos\'e~VII\textsubscript{B}, \S2.7]{SGA3}. In the flat adic case over \(\Q\), \cite[Lemma~12.4]{AstraFormalJets} uses the map \((g,h)\mapsto(g,hg)\) on composable arrows. On the first graded piece it is triangular with invertible diagonal, and Lemma~12.3 there gives the symmetric associated graded. For PD-adic categories with flat \(\Omega\), see \cite[Ch.~VIII, Th\'eor\`eme~1.3.6, p.~267]{Illusie1972CCDII}. Here we need neither flatness nor an adic filtration.}

\begin{proof}
For every sheaf \(R\) of commutative rings on the space of \(X_0\) we have a category \(\mathcal C(R)\). Its objects are the homomorphisms \(a\colon\mathcal O\to R\), and its arrows are the homomorphisms \(x\colon A\to R\), which are defined on one of the rings of the system. The composite of \(x\) and \(y\), first \(x\) and then~\(y\), is \(\Delta\) followed by \(u\otimes v\mapsto x(u)\,y(v)\). We show that all arrows of \(\mathcal C(R)\) are invertible. For the projections of \(A\) to the rings of the system, which are the universal arrows, this gives~\(\sigma\). Indeed uniqueness makes these inverses compatible with all the transition maps.

It is enough to find for every arrow \(x\colon a\to b\) an arrow \(y\colon b\to a\) such that the composite of \(y\) and~\(x\) is the identity of~\(b\). For then there is such an arrow for \(y\) too, and \(x\) and \(y\) are inverse to each other. Let \(J\subset R\) be the ideal generated by \(x(I)\). It is nilpotent, and we use induction on the number \(n\) with \(J^n=0\). For \(n=1\) the arrow \(x\) is an identity. For \(n\ge2\) let \(K=J^{n-1}\). By induction there is an arrow \(\overline y\) with values in \(R/K\) whose composite with \(x\) is an identity modulo~\(K\). As \(KJ=0\), the ideal \(J\) is a module over \(R/K\), and we can define
\[
  N\colon A\otimes_{\mathcal O}I\longrightarrow J,\qquad N(u\otimes v)=\overline y(u)\,x(v).
\]
This is well defined, since \(\overline y(t(f))\) and \(x(s(f))\) are both given by~\(a(f)\), and \(N\) respects products. For \(v\in I\) we have \(\Delta v=v\otimes1+z_v\) with \(z_v\in A\otimes_{\mathcal O}I\), because \(1\otimes\varepsilon\) takes \(\Delta v\) to~\(v\). The property of \(\overline y\) says that \(\overline y(v)\) is the class of \(-N(z_v)\). We define \(y\) on \(A=s(\mathcal O)\oplus I\) by
\[
  y(s(f))=b(f),\qquad y(v)=-N(z_v)\quad(v\in I).
\]

From \(\Delta(vw)=\Delta v\,\Delta w\) we get \(z_{vw}=(v\otimes1)z_w+(w\otimes1)z_v+z_vz_w\) for \(v,w\in I\), and therefore
\[
  N(z_{vw})=\overline y(v)N(z_w)+\overline y(w)N(z_v)+N(z_v)N(z_w)=-N(z_v)N(z_w).
\]
So \(y(vw)=y(v)\,y(w)\). In the same way \(z_{s(f)v}=(s(f)\otimes1)z_v\) gives \(y(s(f)v)=b(f)\,y(v)\), and \(y\) is a homomorphism of rings. For \(v=t(f)-s(f)\) we have \(\Delta v=v\otimes1+1\otimes v\), because \(t(f)\otimes1=1\otimes s(f)\). Hence \(y(v)=-x(v)=a(f)-b(f)\) and \(y(t(f))=a(f)\). So \(y\) is an arrow from \(b\) to~\(a\). Its class modulo \(K\) is \(\overline y\), and so the composite of \(y\) and \(x\) takes \(v\in I\) to \(y(v)+N(z_v)=0\). This means that it is the identity of~\(b\).
\end{proof}

On scans~23 to~27 he passes from the de~Rham complex to the dual of~\(\Omega\).

\begin{definition}\label{def:vi2-theta-lie}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A \emph{de~Rham complex} over \(\mathcal O\) is the exterior algebra \(\bigwedge^*\Omega\) of an \(\mathcal O\)-module \(\Omega\), with an antiderivation \(\delta\) of degree \(1\) such that \(\delta\delta=0\).
\item A \emph{\(\Theta\)-Lie algebra} is an \(\mathcal O\)-module \(\mathcal T\) with a Lie bracket and an \(\mathcal O\)-linear homomorphism of Lie rings \(X\mapsto\Theta_X\) from \(\mathcal T\) to the derivations of~\(\mathcal O\), such that \([X,fY]=f[X,Y]+\Theta_X(f)\,Y\).
\end{enumerate}
\end{definition}

The \(\Theta\)-Lie algebras are the algebraic form of the Lie algebroids and are now called Lie--Rinehart algebras. They were introduced by Herz, Palais and Rinehart; the name is due to Huebschmann \cite[Section~1]{MoerdijkMrcun2010}.

In the first remark on scan~23, condition \(\beta\) has the product \(\delta_0(f)\delta_1(\omega)\) of degrees one and two in an equation of degree two. We read the first term as \(\delta_0(f)\wedge\omega\), following GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max, 18~November 2026). This gives two terms of degree two. The extra condition needed in the continuation on scan~24 concerns the extension from generators. The definition itself already asks for a differential.

An antiderivation \(\delta\) is determined by its values on \(\mathcal O\) and on~\(\Omega\), with \(\delta(f\omega)=\delta f\wedge\omega+f\,\delta\omega\), and its square is a derivation. Conversely these data on generators extend uniquely. The displayed product rule respects the scalar relations and the derivative of \(\omega\wedge\omega\) is zero since \(\delta\omega\) has even degree. So \(\delta\delta=0\) if this is true on \(\mathcal O\) and on~\(\Omega\). The condition \(\gamma\) on functions alone does not suffice \cite[Proposition~12.1]{AstraFormalJets}. For example let \(\mathcal O\) be a field on which \(\delta\) is zero, and let \(\Omega\) have the basis \(a,b,c\) with \(\delta a=a\wedge b\), \(\delta b=b\wedge c\) and \(\delta c=0\). Then \(\delta\delta a=-a\wedge b\wedge c\).

For a section \(X\) of \(\mathcal T=\uHom(\Omega,\mathcal O)\) let \(i_X\) be the antiderivation of degree \(-1\) of \(\bigwedge^*\Omega\) with \(i_X\omega=\langle\omega,X\rangle\) for \(\omega\in\Omega\), and let \(\Theta_X=i_X\delta+\delta i_X\). This is a derivation of degree zero, with \(\Theta_Xf=\langle\delta f,X\rangle\) for \(f\in\mathcal O\). We use the sheaf dual. Even on an affine scheme its formation need not commute with localization for flat \(\Omega\). For \(R=\Q[x]\), a map \(R[1/x]\to R\) of modules vanishes, since every image lies in \(\bigcap_{n\ge1}x^nR=0\). On the open where \(x\) is invertible the dual is free of rank one. Compare \cite[after Proposition~12.1]{AstraFormalJets} for the question of localization.

\begin{proposition}\label{prop:vi2-theta-lie-jacobi}
Let \(\delta\) be an antiderivation of degree \(1\) of \(\bigwedge^*\Omega\) such that \(\delta\delta=0\) on~\(\mathcal O\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(X,Y\in\mathcal T\) there is exactly one \([X,Y]\in\mathcal T\) with \([\Theta_X,i_Y]=i_{[X,Y]}\). It is given by
\begin{equation}\label{eq:vi2-bracket-def}
  \langle\omega,[X,Y]\rangle=\Theta_X\langle\omega,Y\rangle-\Theta_Y\langle\omega,X\rangle-i_Yi_X\delta\omega\qquad(\omega\in\Omega).
\end{equation}
We have \([X,X]=0\) and \([X,fY]=f[X,Y]+\Theta_X(f)\,Y\), and \(\Theta_{[X,Y]}=[\Theta_X,\Theta_Y]\) on~\(\mathcal O\).
\item For \(\omega\in\Omega\) and \(X,Y,Z\in\mathcal T\) we have
\[
  i_Zi_Yi_X\,\delta\delta\omega=\bigl\langle\omega,\,[[X,Y],Z]+[[Y,Z],X]+[[Z,X],Y]\bigr\rangle .
\]
So \(\mathcal T\) is a \(\Theta\)-Lie algebra if \(\bigwedge^*\Omega\) is a de~Rham complex.
\item If \(\Omega\) is locally free of finite type, every structure of \(\Theta\)-Lie algebra on \(\mathcal T\) comes from exactly one de~Rham complex on~\(\bigwedge^*\Omega\).
\end{enumerate}
\end{proposition}

\sourcecredit{The calculation of \cite[cote~162-5, scans~23--27]{GrothCote162-5}, with the condition \(\delta\delta=0\) on~\(\Omega\). The bracket and its properties are in Illusie \cite[Ch.~VIII, 1.1.7 and Proposition~1.1.8, pp.~248--251]{Illusie1972CCDII}, where Quillen is thanked for notes and explanations (p.~245), and \textup{(c)} is stated there too \cite[Ch.~VIII, 1.1.9, pp.~251--252]{Illusie1972CCDII}. See also Huebschmann \cite[\S 1]{Huebschmann2004}. The section following formula \((x)\) on scan~24 pairs with one form, so we read it as \([X,Y]\). As GPT-6.2 Astra observed, the exterior product \(X\wedge Y\) pairs with the two-form in that formula. Compare the computation by expansion for item~3 of \cite[scans~24--26]{GrothCote162-5} in \cite[Proposition~12.2]{AstraFormalJets}.}

\begin{proof}
(a) The commutator \([\Theta_X,i_Y]\) of a derivation of degree \(0\) and an antiderivation of degree \(-1\) is an antiderivation of degree~\(-1\). It is zero on~\(\mathcal O\), and so it is \(\mathcal O\)-linear and equal to \(i_{[X,Y]}\) for exactly one element \([X,Y]\) of~\(\mathcal T\). Its value on \(\omega\) is \(\Theta_Xi_Y\omega-i_Y(i_X\delta\omega+\delta i_X\omega)\), and this is the formula. As \(i_Xi_X=0\), we have \([X,X]=0\). The rule for \([X,fY]\) follows from \([\Theta_X,f\,i_Y]=\Theta_X(f)\,i_Y+f\,[\Theta_X,i_Y]\). For \(\omega=\delta f\) the last term in~\eqref{eq:vi2-bracket-def} is zero, and one obtains \(\Theta_{[X,Y]}f=\Theta_X\Theta_Yf-\Theta_Y\Theta_Xf\).

(b) Let \(D=\delta\delta\). This is a derivation of degree~\(2\), and it is zero on~\(\mathcal O\). We use the identity of Jacobi for graded commutators. We have \([\Theta_X,\delta]=i_XD-Di_X=[i_X,D]\), and therefore
\[
  [\Theta_X,\Theta_Y]=\bigl[\Theta_X,[i_Y,\delta]\bigr]=\bigl[[\Theta_X,i_Y],\delta\bigr]+\bigl[i_Y,[\Theta_X,\delta]\bigr]=\Theta_{[X,Y]}+\bigl[i_Y,[i_X,D]\bigr].
\]
We take the commutator with~\(i_Z\). By~(a) the left-hand side gives \(i_{[X,[Y,Z]]}-i_{[Y,[X,Z]]}\), and \(\Theta_{[X,Y]}\) gives \(i_{[[X,Y],Z]}\). Now we apply both sides to~\(\omega\). In the last commutator on the right all terms in which \(D\) is applied to a function are zero, and only \(-i_Zi_Yi_XD\omega\) remains. So
\[
  \bigl\langle\omega,\,[X,[Y,Z]]-[Y,[X,Z]]-[[X,Y],Z]\bigr\rangle=-i_Zi_Yi_X\,\delta\delta\omega,
\]
and this is the statement.

(c) Let \(\Theta\) and the bracket be given. We define \(\delta f\in\Omega\) by \(\langle\delta f,X\rangle=\Theta_Xf\), and \(\delta\omega\in\bigwedge^2\Omega\) by~\eqref{eq:vi2-bracket-def}. This is possible, since the expression for \(i_Yi_X\delta\omega\) is alternating and, by the rule for \([X,fY]\), linear over \(\mathcal O\) in \(X\) and~\(Y\). Then \(\delta(f\omega)=\delta f\wedge\omega+f\,\delta\omega\), and \(\delta\) extends to an antiderivation of \(\bigwedge^*\Omega\). It is the only one that gives \(\Theta\) and the bracket. Its square is zero on \(\mathcal O\) because \(\Theta\) respects the brackets, and it is zero on \(\Omega\) by~(b) and the identity of Jacobi.
\end{proof}

On scans~26 and~27 he describes the complex of~(c) as the complex of the alternating forms on~\(\mathcal T\), with Cartan's formula for the differential. His proof of the identity of Jacobi on scans~25 and~26 leads to the sum \(\sum[i_Yi_X,\Theta_Z]\,\delta\omega\) over the cyclic permutations of \(X,Y,Z\), which should be zero. The margin asks for the reason for this vanishing. In general the sum survives. By~(a) the sum is \(-2\sum i_Zi_{[X,Y]}\delta\omega\). In affine space over \(\Q\), with \(X=\partial_x\), \(Y=x\,\partial_y\), \(Z=\partial_z\) and \(\omega=y\,dz\), it is equal to~\(-2\). It comes from an error of sign on scan~25, where \(-\langle\delta\omega,[X,Y]\wedge Z\rangle\) is replaced by \(-\langle i_Z\delta\omega,[X,Y]\rangle\). Indeed \(i_Z\delta\omega\) inserts \(Z\) first. With this convention the second expression must have the sign~\(+\), and then the calculation leads to~(b).

\subsection{The de~Rham complex of a formal category}
\label{subsec:vi2-de-rham-complex-of-a-formal-category}

On \cite[cote~162-5, scan~22]{GrothCote162-5} Grothendieck says that the exterior algebra \(\bigwedge^*\Omega\) of a formal category carries a differential, and he gives it in degree~\(0\). Illusie constructs it as a derivation of degree~\(1\) \cite[Ch.~VIII, Proposition~1.2.8, p.~258]{Illusie1972CCDII}. It is proved there that the square is zero in three cases, one of them being that \(\Omega\) is flat, and the general case is left as a question \cite[Ch.~VIII, Question~1.2.9, p.~260]{Illusie1972CCDII}. We show that the square is always zero.

We first write the argument for a fixed commutative object ring \(R\) and a commutative pro-ring \(A\) of arrows. The same argument applies to sheaves. In the affine notation \(X_0=\Spec R\) we use the algebra description for quasi-coherent levels. We take \(s\) for the left action of \(R\) and \(t\) for the right one. Tensor products are relative tensor products of pro-modules and the graded objects are taken degree by degree. We explain below why the proof also covers the variable pro-ring of objects in Illusie's question.

We also need formal categories with divided powers \(\gamma_n\) on the ideal~\(I\). The kernel of \(A\otimes_RA\to R\) then has a unique structure of divided powers for which the maps \(a\mapsto a\otimes1\) and \(a\mapsto1\otimes a\) are compatible with the~\(\gamma_n\), and \(\Delta\) is required to be compatible with them \cite[Ch.~VIII, D\'efinition~1.2.3 and Remarque~1.2.4~a), p.~254]{Illusie1972CCDII}. For divided powers given on the levels let \(I^{[n]}\) be the ideal generated by the products \(\gamma_{k_1}(x_1)\cdots\gamma_{k_r}(x_r)\) with \(x_i\in I\) and \(k_1+\dots+k_r\ge n\). In particular \(I^{[2]}\) consists of the sums of products \(xy\) with \(x,y\in I\) and of elements \(s(f)\gamma_k(x)\) with \(f\in R\), \(x\in I\) and \(k\ge2\). If \(R\) contains \(\Q\), every ideal has exactly one structure of divided powers, \(\gamma_k(x)=x^k/k!\), and \(I^{[n]}=I^n\).

\begin{theorem}[The de~Rham complex of a formal category]
\label{thm:vi2-de-rham-complex-of-a-formal-category}
Let \(A\) be a formal category on \(\Spec R\), and let \(\Omega=I/I^2\). If \(A\) has divided powers, one can also take \(\Omega=I/I^{[2]}\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For every \(n\) the map \(I^{\otimes n}\to A^{\otimes n}\) is injective, and its image is the intersection of the kernels of the \(n\) maps \(A^{\otimes n}\to A^{\otimes(n-1)}\) that apply \(\varepsilon\) to one of the factors. So the tensor algebra \(T_R(I)=\bigoplus_nI^{\otimes n}\) is the complex of the normalized cochains of the nerve of the category. Its differential \(D\) is the antiderivation with
  \[
    Df=t(f)-s(f)\quad(f\in R),\qquad Dx=x\otimes1+1\otimes x-\Delta x\quad(x\in I).
  \]
  \item There is exactly one differential \(\delta\) on \(\bigwedge^*_R\Omega\) for which the projection \(T_R(I)\to\bigwedge_R^*\Omega\) is a homomorphism of complexes. With it \(\bigwedge_R^*\Omega\) is a de~Rham complex in the sense of Definition~\textup{\ref{def:vi2-theta-lie}}.
\end{enumerate}
\end{theorem}

\sourcecredit{For an ordinary coring with a group-like element, the square-zero differential on the tensor algebra is the theorem attributed to Roiter \cite{Roiter1980} by Brzezi\'nski \cite[Theorem~3, p.~4]{Brzezinski2006}. Here the group-like element is \(1\). Illusie asks about the comparison with normalized cochains and the square on this tensor algebra \cite[Ch.~VIII, (1.2.6.6), p.~257]{Illusie1972CCDII}. Part~\textup{(a)} identifies the two complexes. We give the calculation for the exterior quotient as well.}

\begin{proof}
\textup{(a)} The sequence \(0\to I\to A\to R\to0\) is split by \(t\) as a sequence of right modules. So \(0\to I\otimes N\to A\otimes N\to N\to0\) is exact for every left module~\(N\). For \(N=R\) it is split by \(s\) as a sequence of left modules, and for \(N=A\otimes N'\) it is split by \(\Delta\otimes1\), because \((\varepsilon\otimes1)\Delta=1\). In these cases it remains exact if one forms the tensor product with a right module from the left. It follows that \(I^{\otimes k}\otimes A^{\otimes(n-k)}\) is the kernel of the map
\[
  I^{\otimes(k-1)}\otimes A^{\otimes(n-k+1)}\longrightarrow I^{\otimes(k-1)}\otimes A^{\otimes(n-k)}
\]
that applies \(\varepsilon\) to the \(k\)-th factor. By induction on \(n\) we may suppose that the module on the right is contained in \(A^{\otimes(n-1)}\). So induction on \(k\) shows that \(I^{\otimes k}\otimes A^{\otimes(n-k)}\) is contained in \(A^{\otimes n}\), and that it consists of the elements that are sent to zero if one applies \(\varepsilon\) to any of the first \(k\) factors. This is the first assertion, for \(k=n\).

The differential of the nerve is the alternating sum of \(y\mapsto1\otimes y\), of the \(n\) maps that apply \(\Delta\) to a factor of \(A^{\otimes n}\), and of \(y\mapsto y\otimes1\); on \(R=A^{\otimes0}\) it is \(t-s\). This gives the formulas for \(D\) on \(R\) and on \(I\), and the two terms inserting \(1\) at the join cancel in the following product rule, so that \(D(y\otimes z)=Dy\otimes z+(-1)^py\otimes Dz\) for \(y\in A^{\otimes p}\).

\textup{(b)} For the direct calculation with ordinary ideals or levelwise divided powers write \(I'\) for \(I^2\), or for \(I^{[2]}\) if there are divided powers and \(\Omega=I/I^{[2]}\). Since \((t(f)-s(f))x\in I^2\) for \(f\in R\) and \(x\in I\), the two module structures of \(I\) coincide on~\(\Omega\), and \(\bigwedge_R^*\Omega\) is the quotient of \(T_R(I)\) by the ideal \(K\) generated by \(I'\) and by the elements \(x\otimes x\) with \(x\in I\). So we have to show that \(D\) maps these generators into~\(K\).

Let \(x,y\in I\). We compute in the ring \(A\otimes_RA\). As \(\Delta\) is a ring homomorphism and \(\Delta x=x\otimes1+1\otimes x-Dx\), we get
\[
  D(xy)=-(x\otimes y+y\otimes x)+(x\otimes1+1\otimes x)\,Dy+(y\otimes1+1\otimes y)\,Dx-Dx\,Dy .
\]
Here \(Dx\) and \(Dy\) are in \(I\otimes I\) by~\textup{(a)}. So the last three terms are in \(I^2\otimes I+I\otimes I^2\). The first one is in \(K\) as well, since \(x\otimes y+y\otimes x\) is the difference of \((x+y)\otimes(x+y)\) and \(x\otimes x+y\otimes y\).

If there are divided powers, we use \(\gamma_k(u\otimes v)=u^k\otimes\gamma_k(v)\) for \(u,v\in I\). In the same way as above we find
\[
  D\gamma_2(x)=-x\otimes x+(x\otimes1+1\otimes x)\,Dx-\gamma_2(Dx),
\]
and this is in~\(K\), because \(\gamma_2(Dx)\in I^2\otimes I\). For \(k\ge3\) we have \(\gamma_k(\Delta x)=\sum(-1)^c(\gamma_a(x)\otimes\gamma_b(x))\,\gamma_c(Dx)\), where the sum is over \(a+b+c=k\). The terms with \(a=k\) and \(b=k\) are \(\gamma_k(x)\otimes1\) and \(1\otimes\gamma_k(x)\), and all others are in \(I'\otimes I+I\otimes I'\). So \(D\gamma_k(x)\in K\). The same follows for the multiples \(s(f)\gamma_k(x)\), because \(D\) is an antiderivation.

Finally \(D(x\otimes x)=Dx\otimes x-x\otimes Dx\). Modulo \(K\) neighboring elements of \(I\) anticommute, so \(u\otimes v\otimes x\) and \(x\otimes u\otimes v\) are congruent for \(u,v\in I\), and \(D(x\otimes x)\in K\).
\end{proof}

We spell out the scope of the comparison with Illusie. In his Definition~1.2.1 the category is internal to the opposite of the category of pro-\(K\)-algebras in a topos. Even the ring of objects can be a pro-object, and there is no nilpotence assumption. Part~\textup{(a)} works in precisely this generality. Use the tensor product of pro-\(K\)-modules, which is right exact since a finite diagram for a cokernel can be represented on a common index system and cokernels and tensor products computed there. The relative tensor product over the ring of objects is the coequalizer of the two actions, hence again right exact. Kernels inherit their actions by the kernel property, and cokernels by right exactness. All the splittings in~\textup{(a)} are maps of the indicated one-sided modules in this category. This proves that Illusie's map \(N'R\to NR\) in (1.2.6.6) is an isomorphism in every degree, without making the category laws strict at any fixed level.

For divided powers in this generality, take Illusie's projection \(p\) of (1.2.7.2). It is an epimorphism degree by degree, since the map in degree one is a quotient and tensor products preserve epimorphisms. Proposition~1.2.8 gives \(\delta p=pD\) without flatness. Thus \(\delta^2p=pD^2=0\), which answers Question~1.2.9 \cite[Ch.~VIII, pp.~253, 256--260]{Illusie1972CCDII}. The inversion argument above uses nilpotence. For instance the multiplicative monoid of the affine line belongs to the wider setting and has a noninvertible zero.

One can see the point of using the full arrow ring in the diagram on p.~260 of \cite{Illusie1972CCDII}. Over a field \(k\) of characteristic zero take the relation \(x^2=y^2\) on the line and complete it along the diagonal. Write \(R=k[x]\), \(h=y-x\) and \(P=A/I^2\). In \(P\) we have \(h^2=xh=0\), so \(\Omega=(R/(x))h\). In \(P^{\otimes3}\) write \(h_i\) for the successive increments. Then
\[
 h_i^2=0,\qquad xh_1=(x+h_1)h_2=(x+h_1+h_2)h_3=0.
\]
Multiplying the last relation by \(h_1\) gives \(h_1h_2h_3=0\). Thus the nonzero module \(\Omega^{\otimes3}\simeq R/(x)\) maps to zero in \(P^{\otimes3}\). This is the arrow for which Illusie uses flatness. The full map \(I^{\otimes3}\to A^{\otimes3}\) is always injective by~\textup{(a)}.

\subsection{Quillen's theorem}
\label{subsec:vi2-theorem-attributed-to-quillen}

On \cite[cote~162-5, scan~27]{GrothCote162-5} the notes state, under the name ``Th.\ de Quillen'': if \(X_0\) is over \(\Q\), the functor \(A\mapsto(\bigwedge^*\Omega,\delta)\) is an equivalence between the arrow algebras of adic formal categories on \(X_0\) whose \(\Omega\) is flat and the de~Rham complexes on \(X_0\) whose \(\Omega\) is flat. We take the uncertain insertion to specify the adic case, so that the truncations are by ordinary powers of the ideal. The notes add that for these \(A\) the homomorphism \(\operatorname{Sym}\Omega\to\operatorname{Gr}(A)\) is an isomorphism, that the theorem contains Cartier's theorem on formal groups in characteristic zero, and that there is a variant with divided powers. We read the name as Cartier, following GPT-6 Astra (OpenAI, ChatGPT Pro mode, 26~November 2026). The final strokes are compressed. One can also read Cartan here. The comparison with formal groups favours Cartier. Illusie names Cartier immediately after his theorem. He published this variant, which is valid over every base \cite[Ch.~VIII, Th\'eor\`eme~1.3.6, p.~267]{Illusie1972CCDII}. According to Illusie, Quillen reconstructs the truncations \(A/I^{[n+1]}\) step by step from the de~Rham complex. The method is described there in a few lines, with the remark that the verification is somewhat long but not difficult \cite[Ch.~VIII, 1.3.5, p.~266]{Illusie1972CCDII}. We give a complete proof, in which all truncations are described at once.

Is the assertion in brackets about \(\operatorname{gr}_I A\) a further condition? It follows from composition, without a new hypothesis on the graded pieces. Here is the direct argument over \(\Q\) from \cite[Lemma~12.3]{AstraFormalJets}. Induct on \(n\) to prove injectivity of the canonical surjection from \(\operatorname{Sym}^n_R\Omega\). Degrees zero and one are clear. For \(n\ge2\) compose a first jet with a jet of order \(n-1\), thus mapping \(A\) to
\[
 (A/I^2)\otimes_{R,t,s}(A/I^n).
\]
If \(J\) is the sum of the two augmentation ideals here, \(J^{n+1}=0\) and \(J^n=\Omega\otimes_R(I^{n-1}/I^n)\). Indeed only the product of bidegree \((1,n-1)\) survives. The first augmentation splits on the right, and flatness of \(\Omega\) preserves the inclusion of the last power in the second factor. The unit laws give \(\Delta x=x\otimes1+1\otimes x\bmod J^2\) for \(x\in I\). By induction the composite through \(I^n/I^{n+1}\) into \(J^n\) therefore sends
\[
 \prod_{i=1}^n w_i\longmapsto
 \sum_{i=1}^n w_i\otimes\prod_{j\ne i}w_j
 \quad\text{in }\Omega\otimes_R\operatorname{Sym}^{n-1}_R\Omega .
\]
Multiplication gives \(n\) times the identity, proving injectivity. This also makes every finite jet flat on either side, since each symmetric power is a summand of a flat tensor power. In the proof over an arbitrary base we shall use all the first jets at once.

Let \(P=A/I^{[2]}\). As a ring \(P\) is \(R\oplus\Omega\) with \(\Omega^2=0\), and \(t(f)=s(f)+\delta f\). If one composes \(n\) arrows that are infinitely near to the identity to first order, one obtains an arrow. So there is a homomorphism \(A\to P\otimes_R\dots\otimes_RP\) with \(n\) factors. We shall see that its kernel is \(I^{[n+1]}\), and that its image is given by quadratic relations, one for every two neighboring factors. These relations express~\(\delta\) in degree~\(1\).

We say that a formal category with divided powers is \emph{PD-adic} if \(A\) is a projective system of rings \(A_0=R,A_1,A_2,\dots\) with surjective transition maps and if the kernel of \(A_n\to A_m\) is \(I_n^{[m+1]}\) for \(m\le n\), where \(I_n\) is the kernel of \(A_n\to R\) \cite[Ch.~VIII, D\'efinition~1.2.3 and pp.~254--255]{Illusie1972CCDII}. Then \(A_n=A/I^{[n+1]}\). If \(R\) contains \(\Q\), these are the adic formal categories. For the equivalence below we use the direction of the homomorphisms of pro-rings that are compatible with \(s\), \(t\), \(\varepsilon\), \(\Delta\) and the divided powers. A functor over the identity on the objects goes in the opposite direction, by pullback of functions. The morphisms of de~Rham complexes are the homomorphisms of graded rings that commute with \(\delta\) and are the identity on~\(R\).

\begin{theorem}[Quillen]
\label{thm:vi2-quillen-formal-categories}
Let \(R\) be a commutative ring. The functor \(A\mapsto(\bigwedge_R^*\Omega,\delta)\), with \(\Omega=I/I^{[2]}\), is an equivalence between the category of the PD-adic formal categories on \(\Spec R\) for which \(\Omega\) is flat and the category of the de~Rham complexes over \(R\) for which \(\Omega\) is flat. For such an \(A\) the following is true.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The homomorphism \(\Gamma_R(\Omega)\to\bigoplus_nI^{[n]}/I^{[n+1]}\) from the divided power algebra, which sends \(\gamma_n(\omega)\) to the class of \(\gamma_n(x)\) if \(\omega\) is the class of \(x\in I\), is an isomorphism.
  \item The category is a groupoid. Its inversion is the isomorphism with the opposite category that corresponds to the multiplication by \((-1)^n\) on \(\bigwedge_R^n\Omega\).
  \item If \(R\) contains \(\Q\), then PD-adic means adic, and \(\operatorname{Sym}_R\Omega\to\operatorname{Gr}_I(A)\) is an isomorphism.
\end{enumerate}
\end{theorem}

\sourcecredit{Quillen, according to \cite[cote~162-5, scan~27]{GrothCote162-5} and to Illusie \cite[Ch.~VIII, 1.3.4--1.3.6, pp.~264--267]{Illusie1972CCDII}, who proves~\textup{(a)}. The construction in the proof below is a non-homogeneous quadratic duality. Adjoining \(e\) in Step~1 is the zero-curvature case of Positselski's construction \cite[proof of Theorem~4.5]{Positselski2021}. His Theorem~4.10(a) already gives preservation of right flat Koszulity by this construction, by change of rings. His contravariant functor in Theorem~4.17 uses finite projectivity in low degrees, and the reconstruction in Theorem~4.19 is for right finitely projective Koszul rings with curved differential. Here we retain the kernels themselves. This lets us recover multiplication, divided powers and composition for flat \(\Omega\) without dualizing it.}

Over \(\Q\) this also explains the flatness hypothesis in the proposition of Beilinson and Drinfeld \cite[1.4.14--1.4.15, pp.~41--44]{BDChiral140}. Their flat formal groupoid has both flat conormal and symmetric associated graded. Starting with an adic category, the second condition and inversion follow from the first by the theorem. Their Lie coalgebroid is given by the differential on the exterior algebra itself, so no passage to a double dual is required. In their proof sketch the invariant forms along the first projection are determined by their restriction to the identities. The product and the second projection have the same pullback on these forms. This gives the differential used below in the calculation on each source fibre. Compare also \cite[Theorem~12.5]{AstraFormalJets} for this application to the notes.

For sheaves on a ringed space the construction below uses only finite operations at each order. The exact sequences are checked on stalks and the maps glue by functoriality. On schemes the construction preserves quasi-coherence of the finite levels. For the proof we need the exactness of three complexes. We write \(\operatorname{TS}^nV\subset V^{\otimes n}\) for the module of the symmetric tensors.

\begin{lemma}
\label{lem:vi2-koszul-complexes}
Let \(V\) be a flat \(R\)-module and \(n\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The module \(\operatorname{TS}^nV\) is flat, and \(\Gamma_R^nV\to\operatorname{TS}^nV\) is an isomorphism, where \(\gamma_{k_1}(v_1)\cdots\gamma_{k_r}(v_r)\) goes to the shuffle product of the tensors \(v_i^{\otimes k_i}\).
  \item The complex
  \[
    0\to\operatorname{TS}^nV\to V^{\otimes n}\to\bigoplus_{i+j=n-2}V^{\otimes i}\otimes{\textstyle\bigwedge^2}V\otimes V^{\otimes j}\to\dots\to{\textstyle\bigwedge^n}V\to0
  \]
  is exact. Its terms are, after the first one, the sums of the modules \(\bigwedge^{n_1}V\otimes\dots\otimes\bigwedge^{n_r}V\) with \(n_1+\dots+n_r=n\) and \(n_i\ge1\), for \(r=n,n-1,\dots,1\), and the differential is the alternating sum of the products of two neighboring factors.
  \item The complex
  \[
    0\to\operatorname{TS}^nV\to\bigoplus_{i+j=n,\ i,j>0}\operatorname{TS}^iV\otimes\operatorname{TS}^jV\to\dots\to V^{\otimes n}\to{\textstyle\bigwedge^n}V\to0
  \]
  is exact. Its terms are, before the last one, the sums of the modules \(\operatorname{TS}^{n_1}V\otimes\dots\otimes\operatorname{TS}^{n_r}V\) with \(n_1+\dots+n_r=n\) and \(n_i\ge1\), for \(r=1,\dots,n\), and the differential is the alternating sum of the inclusions \(\operatorname{TS}^{i+j}V\subset\operatorname{TS}^iV\otimes\operatorname{TS}^jV\).
\end{enumerate}
\end{lemma}

\begin{proof}
By a theorem of Lazard \(V\) is a filtered colimit of free modules of finite type \cite[\href{https://stacks.math.columbia.edu/tag/058G}{Tag~058G}]{StacksProject}, and all the functors commute with filtered colimits. So let \(V\) be free of finite type. Then \textup{(a)} is well known: the sums over the orbits of the symmetric group in a basis of \(V^{\otimes n}\) form a basis of \(\operatorname{TS}^nV\), and they are the images of the elements of the usual basis of~\(\Gamma_R^nV\).

For \textup{(b)} we consider the ring \(B=\bigwedge^*V\). The groups \(\operatorname{Tor}^B_r(R,R)\) are the homology of the bar complex, whose part of weight \(n\) is the complex of~\textup{(b)} without its first term; the module with \(r\) factors is in degree~\(r\). By the exactness of the Koszul complex \cite[Ch.~I, 4.3.1.7, p.~110]{Illusie1971}, applied to \(0\to0\to V\xrightarrow{1}V\to0\), the modules \(B\otimes\Gamma^r_RV\) form a free resolution of~\(R\), and \(\operatorname{Tor}^B_r(R,R)=\Gamma_R^rV\) has weight~\(r\). So the complex is exact except at \(V^{\otimes n}\). The kernel there consists of the tensors that have the image zero in every \(V^{\otimes i}\otimes\bigwedge^2V\otimes V^{\otimes j}\). They are the tensors that are invariant under the transpositions of neighbors, that is, the symmetric ones.

For \textup{(c)} we take in the same way the symmetric algebra of the dual module \(V^\vee\). Here \(\operatorname{Tor}_r\) is \(\bigwedge^r(V^\vee)\), of weight~\(r\). So there is an exact complex of free modules of finite type
\[
  0\to{\textstyle\bigwedge^n}(V^\vee)\to(V^\vee)^{\otimes n}\to\dots\to\operatorname{Sym}^n(V^\vee)\to0,
\]
where the first map is antisymmetrization. Indeed the adjacent symmetric products kill precisely the alternating tensors in a basis, with coefficients zero at repeated indices. The bounded exact sequence splits as modules, starting from the right. The complex of~\textup{(c)} is its dual.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:vi2-quillen-formal-categories}}]
\emph{Step 1: the modules \(C_n\).}
Let \((\bigwedge^*_R\Omega,\delta)\) be a de~Rham complex, and let \(\Omega\) be flat. We adjoin to the graded ring \(\bigwedge_R^*\Omega\) an element \(e\) of degree \(1\) with the relations
\[
  e^2=0,\qquad el=(-1)^p\,le+\delta l\quad\text{for }l\in{\textstyle\bigwedge_R^p}\Omega .
\]
There is such a ring \(B=\bigwedge_R^*\Omega\oplus(\bigwedge_R^*\Omega)e\). Indeed, let \(\eta\) be another element of degree~\(1\), with \(\eta^2=0\), that anticommutes with~\(\Omega\). As \(\delta\) is an antiderivation of square zero, the operators \(l+m(\delta+\eta)\) on \(\bigwedge_R^*\Omega\oplus(\bigwedge_R^*\Omega)\eta\), with \(\delta\eta=0\), form a ring of this kind. Applying such an operator to \(1\) gives \(l+m\eta\), so the two coefficients are unique.

We have \(B_0=R\), and we put \(P=B_1=Re\oplus\Omega\). This is a bimodule over \(R\), with \(ef=fe+\delta f\) for \(f\in R\). It becomes a commutative ring if we take \(e\) as the unit and put \(\Omega^2=0\). Then \(s(f)=fe\) and \(t(f)=ef\) are ring homomorphisms \(R\to P\), and they induce the two module structures. So the tensor product \(P^{\otimes n}\) over \(R\) is a commutative ring, too, with the unit \(e\otimes\dots\otimes e\). The product of \(B\) gives a surjective map of bimodules
\begin{equation}\label{eq:vi2-product-of-b}
  \begin{gathered}
    P\otimes_RP\longrightarrow B_2=\Omega e\oplus{\textstyle\bigwedge^2_R}\Omega,\\
    e\otimes e\mapsto0,\qquad w\otimes e\mapsto we,\qquad e\otimes w\mapsto-we+\delta w,\qquad w\otimes w'\mapsto w\wedge w' .
  \end{gathered}
\end{equation}
Let \(C_0=R\) and \(C_1=P\). For \(n\ge2\) let \(C_n\subset P^{\otimes n}\) be the set of the elements whose images in \(P^{\otimes i}\otimes B_2\otimes P^{\otimes j}\) are zero for all \(i,j\) with \(i+j=n-2\).

Let \(V=\Omega\oplus Re\). We filter \(B\) by the submodules \(\bigwedge_R^*\Omega\subset B\). On the quotients the two module structures coincide, they are flat, and the associated graded ring is \(\bigwedge_R^*V\). We give the tensor products of the \(B_i\) the induced filtrations, by the number of the factors~\(e\). The complex
\begin{equation}\label{eq:vi2-bar-complex-of-b}
  0\to C_n\to P^{\otimes n}\to\bigoplus_{i+j=n-2}P^{\otimes i}\otimes B_2\otimes P^{\otimes j}\to\dots\to B_n\to0,
\end{equation}
is formed like that of Lemma~\ref{lem:vi2-koszul-complexes}\textup{(b)}. Temporarily omit \(C_n\). Flatness of the graded factors gives the graded complex in that lemma with its first term omitted. Hence the filtered complex is exact strictly to the right of \(P^{\otimes n}\). Indeed, subtract a lift of a graded preimage of the leading term of a cycle and repeat in lower filtration. Now lift a graded cycle at \(P^{\otimes n}\). Its differential lies one step lower and is a cycle in the next term, so by the same argument it has a preimage one step lower. Subtract this preimage. This lifts the graded cycle to \(C_n\), and proves
\begin{equation}\label{eq:vi2-graded-c}
  \operatorname{gr}C_n=\operatorname{TS}^n(\Omega\oplus Re)=\bigoplus_{i=0}^n\operatorname{TS}^i\Omega .
\end{equation}
Here \(y\in\operatorname{TS}^i\Omega\) corresponds to the class of the sum of the \(\binom ni\) tensors that one gets from \(y\) by inserting \(n-i\) factors \(e\) in all possible ways. All modules in \eqref{eq:vi2-bar-complex-of-b}, and all kernels, are flat as left and as right modules. For the kernels, start at the right end and use the exact sequences successively.

\emph{Step 2: the rings \(C_n\).}
By \eqref{eq:vi2-product-of-b} the elements of \(C_2\) are
\begin{equation}\label{eq:vi2-c-two}
  f(e\otimes e)+w\otimes e+e\otimes w-\tau,\qquad f\in R,\ w\in\Omega,\ \tau\in\Omega\otimes\Omega,\ {\wedge\tau}=\delta w,
\end{equation}
where \(\wedge\tau\) is the image of \(\tau\) in \(\bigwedge^2_R\Omega\). They form a subring of \(P\otimes P\). For, since \(\Omega^2=0\) in~\(P\), the product of \(w\otimes e+e\otimes w-\tau\) and \(w'\otimes e+e\otimes w'-\tau'\) is \(w\otimes w'+w'\otimes w\), which is again of this kind. By flatness \(P^{\otimes i}\otimes C_2\otimes P^{\otimes j}\) is the kernel of \(P^{\otimes n}\to P^{\otimes i}\otimes B_2\otimes P^{\otimes j}\). So \(C_n\) is an intersection of subrings of \(P^{\otimes n}\), and it is a subring.

Let \(\varepsilon\colon P\to R\) be the ring homomorphism with \(\varepsilon(e)=1\) and \(\varepsilon(\Omega)=0\). The maps \(\varepsilon\otimes1\) and \(1\otimes\varepsilon\) agree on \(C_2\); both send the element \eqref{eq:vi2-c-two} to \(fe+w\). Therefore the \(n\) maps \(P^{\otimes n}\to P^{\otimes(n-1)}\) that apply \(\varepsilon\) to one factor all agree on~\(C_n\). They map \(C_n\) into \(C_{n-1}\), as one sees by taking the last factor. The projection lowers the filtration by one. In each sum of insertions only tensors with \(e\) in the chosen place survive, each once. On the graded modules \eqref{eq:vi2-graded-c} the map is the identity of \(\operatorname{TS}^i\Omega\) for \(i<n\) and zero for \(i=n\). So \(C_n\to C_{n-1}\) is surjective. Let \(F^mC_n\) be the kernel of \(C_n\to C_{m-1}\), where \(C_{-1}=0\). It consists of the elements of \(C_n\) that are sums of pure tensors with at least \(m\) factors in~\(\Omega\), and
\[
  F^mC_n/F^{m+1}C_n=\operatorname{TS}^m\Omega\quad(m\le n),\qquad F^{n+1}C_n=0 .
\]
Since \(\Omega^2=0\) in \(P\), we have \(F^iC_n\cdot F^jC_n\subset F^{i+j}C_n\), and the induced products \(\operatorname{TS}^i\Omega\otimes\operatorname{TS}^j\Omega\to\operatorname{TS}^{i+j}\Omega\) are the shuffle products.

\emph{Step 3: the category.}
Impose the conditions on the first \(m\) factors, then those on the last \(n\). Tensoring the exact sequence \eqref{eq:vi2-bar-complex-of-b} first with \(P^{\otimes n}\) on the right and then the corresponding sequence with \(C_m\) on the left shows that \(C_m\otimes_RC_n\) is the set of the elements of \(P^{\otimes(m+n)}\) that satisfy the conditions for the neighbors among the first \(m\) and among the last \(n\) factors. So it contains \(C_{m+n}\). The rings \(C_n\) with the inclusions \(C_{m+n}\to C_m\otimes_RC_n\) as~\(\Delta\), with \(\varepsilon\colon C_n\to C_0=R\), and with \(s\) and \(t\) given by the left and right multiplication of \(R\) on the unit element, form a formal category \(C\) on \(\Spec R\). The associativity of \(\Delta\) is evident, and \(\varepsilon\) is a counit because \(C_{m+n}\to C_n\) can be computed by applying \(\varepsilon\) to the first \(m\) factors.

\emph{Step 4: divided powers.}
On the ideal \(\Omega\) of \(P\) we put \(\gamma_k=0\) for \(k\ge2\), which is possible because \(\Omega^2=0\). As for the nerve of a formal category, the kernel of \(P^{\otimes n}\to R\) then has a unique structure of divided powers for which the \(n\) maps \(P\to P^{\otimes n}\) are compatible with the~\(\gamma_k\). An element of this kernel is a sum \(\sum_\lambda x_\lambda\) of pure tensors with a factor in~\(\Omega\). We have \(\gamma_k(x_\lambda)=0\) for \(k\ge2\), since \(x_\lambda\) is a multiple of the image of an element of~\(\Omega\) under one of the \(n\) maps. So
\begin{equation}\label{eq:vi2-divided-powers-on-tensors}
  \gamma_k\Bigl(\sum_\lambda x_\lambda\Bigr)=\sum_{\lambda_1<\dots<\lambda_k}x_{\lambda_1}\cdots x_{\lambda_k} .
\end{equation}
In \(C_2\) this gives \(\gamma_2(w\otimes e+e\otimes w-\tau)=w\otimes w\) and \(\gamma_k(w\otimes e+e\otimes w-\tau)=0\) for \(k\ge3\). Hence the kernel of \(C_2\to R\) is stable under the \(\gamma_k\). The augmentation ideal of a tensor product is generated by the images of the individual augmentation ideals. The divided power sum and scalar rules therefore give stability for the rings \(P^{\otimes i}\otimes C_2\otimes P^{\otimes j}\), and for their intersection~\(C_n\). So the ideal \(I_n=F^1C_n\) has divided powers. The transition maps and \(\Delta\) are compatible with them.

We show that \(I_n^{[m]}=F^mC_n\). If \(k>n\), then \(\gamma_k=0\) on \(I_n\) by \eqref{eq:vi2-divided-powers-on-tensors}, because among \(k\) pure tensors two have a factor in \(\Omega\) at the same place. We apply this to \(C_{k-1}\) and see that \(\gamma_k(I_n)\subset F^kC_n\). So \(I_n^{[m]}\subset F^mC_n\). Let \(x\in I_n\) have the image \(w\) in \(C_1=P\), and let \(k\le n\). By \eqref{eq:vi2-graded-c} the image of \(x\) in \(C_k\) is the sum of the \(k\) tensors with one factor \(w\) and \(k-1\) factors \(e\), and of pure tensors with at least two factors in~\(\Omega\). By \eqref{eq:vi2-divided-powers-on-tensors} the image of \(\gamma_k(x)\) in \(C_k\) is then \(w^{\otimes k}\), since in every other product of \(k\) terms two factors in \(\Omega\) meet. So \(\gamma_k(x)\) has the class \(w^{\otimes k}\) in \(F^kC_n/F^{k+1}C_n=\operatorname{TS}^k\Omega\). By Lemma~\ref{lem:vi2-koszul-complexes}\textup{(a)} the shuffle products of these classes generate \(\operatorname{TS}^m\Omega\), and \(I_n^{[m]}+F^{m+1}C_n=F^mC_n\) for \(m\le n\). As \(F^{n+1}C_n=0\), it follows by descending induction on \(m\) that \(I_n^{[m]}=F^mC_n\).

So \(C\) is PD-adic, and its module \(I/I^{[2]}\) is~\(\Omega\). Its de~Rham complex is the given one. In degree \(0\) we have \(t(f)-s(f)=ef-fe=\delta f\). In degree \(1\) we lift \(w\in\Omega\) to an element \(x=w\otimes e+e\otimes w-\tau\) of~\(C_2\). Then \(\Delta x\) has the image \(x\) in \(C_1\otimes C_1=P\otimes P\), so \(Dx=x\otimes1+1\otimes x-\Delta x\) has the image \(\tau\) in \(\Omega\otimes\Omega\), and \(\wedge\tau=\delta w\).

\emph{Step 5: the equivalence.}
Let \(A\) be a PD-adic formal category for which \(\Omega=I/I^{[2]}\) is flat, and let \(C\) be the formal category that belongs to its de~Rham complex. The ring \(A/I^{[2]}=s(R)\oplus\Omega\) is~\(P\). Let \(\varphi_n\colon A\to A^{\otimes n}\to P^{\otimes n}\) be the \(n\)-fold iterate of \(\Delta\) followed by the projection. For \(x\in I\) with the class \(w\in\Omega\) we have \(\varphi_2(x)=w\otimes e+e\otimes w-\tau\), where \(\tau\) is the image of~\(Dx\), and \(\wedge\tau=\delta w\) by the definition of~\(\delta\). So \(\varphi_2(A)\subset C_2\). By the associativity of~\(\Delta\) the image of \(\varphi_n\) is contained in \(P^{\otimes i}\otimes C_2\otimes P^{\otimes j}\) for all \(i+j=n-2\), hence in~\(C_n\). The homomorphism \(\varphi_n\) is compatible with the divided powers, so it vanishes on \(I^{[n+1]}\). For \(m\le n\) it induces the second map in
\[
  \Gamma_R^m\Omega\longrightarrow I^{[m]}/I^{[m+1]}\longrightarrow F^mC_n/F^{m+1}C_n=\operatorname{TS}^m\Omega .
\]
The first map is surjective since products of divided powers of total weight \(m\) generate the quotient. A change of lift by an element of \(I^{[2]}\) has no effect, since \(\gamma_j(I^{[2]})\subset I^{[2j]}\) by the sum and iteration rules. Also, by Step~4 the composite is the isomorphism of Lemma~\ref{lem:vi2-koszul-complexes}\textup{(a)}. So both maps are isomorphisms. This proves~\textup{(a)}, and it shows that \(\varphi_n\colon A/I^{[n+1]}\to C_n\) is an isomorphism. These isomorphisms are natural in~\(A\) and compatible with all structures, and \(C\) depends functorially on the de~Rham complex. With Step~4 this proves that the functor is an equivalence. If \(R\) contains \(\Q\), then \(I^{[n]}=I^n\) and \(\Gamma_R\Omega=\operatorname{Sym}_R\Omega\), and this is~\textup{(c)}.

\emph{Step 6: the inversion.}
In the opposite category \(s\) and \(t\) are exchanged, and \(\Delta\) is followed by the exchange of the two factors. The formulas for \(D\) in Theorem~\ref{thm:vi2-de-rham-complex-of-a-formal-category} show that the de~Rham complex of the opposite category is \((\bigwedge_R^*\Omega,-\delta)\). The multiplication by \((-1)^n\) in degree \(n\) is an isomorphism of it with \((\bigwedge_R^*\Omega,\delta)\). On the other hand \(A\) is a groupoid by Proposition~\ref{prop:vi2-formal-groupoid-diff}. The inversion is compatible with the divided powers. In fact, in a groupoid the homomorphism \(a\otimes b\mapsto(a\otimes1)\Delta(b)\), from the tensor product of \(A\) with itself in which \(R\) acts on both factors by~\(s\) to \(A\otimes_RA\), is an isomorphism. It is compatible with the divided powers, so its inverse is, and the inversion is obtained from this inverse by \(b\mapsto1\otimes b\) and \(a\otimes b\mapsto a\,s\varepsilon(b)\). So the inversion is an isomorphism of \(A\) with the opposite category. It is \(-1\) on~\(\Omega\), because \(\Delta x\) and \(x\otimes1+1\otimes x\) are congruent modulo \(I\otimes I\). This proves~\textup{(b)}.
\end{proof}

The hypotheses are needed. Without flatness \(\operatorname{Sym}_R\Omega\to\operatorname{Gr}_I(A)\) need not be an isomorphism. Let \(k\) be a field of characteristic zero, and let \(A=R\otimes_kR\) for \(R=k[x]/(x^2)\), which is the category of all pairs of points of~\(\Spec R\). For \(u=1\otimes x-x\otimes1\) we get \(u^2=-2xu\) and \(u^3=0\). So \(\Omega\) has dimension \(1\) over~\(k\) and \(\operatorname{Sym}^3_R\Omega\ne0\), but \(I^3=0\).

Grothendieck asks in brackets whether in the variant with divided powers one has to suppose relations between the divided powers and~\(\Delta\). One has to. Let \(A\) be the completed divided power algebra over \(\F_2\) in one variable~\(x\), with \(s=t\). As a ring it is the completion of \(\F_2[x_0,x_1,\dots]/(x_0^2,x_1^2,\dots)\), where \(x_i=\gamma_{2^i}(x)\) has weight \(2^i\) and completion is by weight. Indeed the square of \(x_i\) is zero by the divided power product formula. Products at distinct indices give the basis \(\gamma_n(x)\) by binary expansion, since \((1+T)^n=\prod_{i}(1+T^{2^i})\) over \(\F_2\), with the product over the nonzero bits of \(n\). There is the usual \(\Delta\) with \(\Delta\gamma_n(x)=\sum\gamma_i(x)\otimes\gamma_{n-i}(x)\), which is compatible with the divided powers. But one can also define \(\Delta\) by \(\Delta x_i=x_i\otimes1+1\otimes x_i\) for all~\(i\). The second rule respects the squares and the weights, but omits \(x\otimes x\) from \(\Delta x_1\). With the same divided powers on the ideal the quotient \(I/I^{[2]}\) has dimension \(1\) and the only possible differential is zero. The two formal categories are not isomorphic. In the second one the elements \(a\) with \(\Delta a=a\otimes1+1\otimes a\) form a space of infinite dimension, and in the first one they are the multiples of~\(x\). Indeed the coefficient of \(\gamma_1(x)\otimes\gamma_{j-1}(x)\) detects the coefficient of \(\gamma_j(x)\) for every \(j\ge2\).

In positive characteristic the divided powers matter. Over \(\F_p\) the additive and multiplicative formal groups give adic formal categories with the same de~Rham complex. In each case \(\Omega\) has rank one and \(\delta=0\). Yet multiplication by \(p\) is zero on the additive formal group and sends \(x\) to \((1+x)^p-1=x^p\) on the multiplicative formal group. Thus the formal groups are not isomorphic.

\begin{theorem}[Descent data, connections and cohomology]
\label{thm:vi2-descent-data-and-connections}
Let \(A\) be a PD-adic formal category on \(\Spec R\) for which \(\Omega\) is flat, and let \(M\) be an \(R\)-module.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The structures of descent on \(M\) with respect to \(A\), that is, the maps \(\rho\colon M\to M\otimes_RA\) with
  \[
    \rho(mf)=\rho(m)t(f),\qquad(\rho\otimes1)\rho=(1\otimes\Delta)\rho,\qquad(1\otimes\varepsilon)\rho=1,
  \]
  correspond bijectively to the connections \(\nabla\colon M\to M\otimes_R\Omega\) with \(\nabla^2=0\). Here \(\nabla m\) is the class of \(\rho(m)-m\otimes1\).
  \item Let \(M\) have such a structure, and let \(C^*(A,M)\) be the complex of the normalized cochains of the category with coefficients in~\(M\), whose terms are \(M\otimes_RI^{\otimes n}\). The projections \(I^{\otimes n}\to\bigwedge_R^n\Omega\) give a quasi-isomorphism
  \[
    C^*(A,M)\longrightarrow M\otimes_R{\textstyle\bigwedge_R^*}\Omega .
  \]
  More precisely, let \(C_{(m)}^*(A,M)\) be the quotient of \(C^*(A,M)\) by the images of the modules \(M\otimes I^{[r_1]}\otimes\dots\otimes I^{[r_n]}\) with \(r_i\ge1\) and \(r_1+\dots+r_n>m\). Then \(C_{(m)}^*(A,M)\to M\otimes_R\bigwedge_R^{\le m}\Omega\) is a quasi-isomorphism for every~\(m\).
\end{enumerate}
\end{theorem}

\sourcecredit{Item~11 of \cite[cote~162-5, scan~31]{GrothCote162-5} refers back to the hypotheses in characteristic zero and ends with a heading for a variant with divided powers. We use the PD-adic hypotheses above for that variant. The word \emph{integrable} is supplied from item~7 on scan~28, where the square of the differential is required to vanish. The choice of normalized cochains spells out the two names Grothendieck gives the cohomology. These readings also occur in an AI interpretation by Claude Opus 5.5 and Claude Fable 5.2 (Anthropic). For the smooth case compare Grothendieck's lectures recorded by I.~Coates and O.~Jussila \cite[Appendix, pp.~356--357, and \S6.5, pp.~349--350]{Grothendieck1968Crystals}. For \(M=R\), \textup{(b)} is a theorem of Illusie \cite[Ch.~VIII, Th\'eor\`eme~1.4.4 and Corollaire~1.4.4.1, p.~271]{Illusie1972CCDII}. For the tensor algebra \(T_R(I)\) in place of \(\bigwedge_R^*\Omega\) the statement corresponding to~\textup{(a)} is true for every coring with a group-like element \cite[Theorem~5, p.~5]{Brzezinski2006}.}

We have written \(M\) on the left. The exchange of the factors identifies \(M\otimes_R\bigwedge^*_R\Omega\), with \(\nabla(m\otimes l)=\nabla m\wedge l+m\otimes\delta l\), with the complex \(\bigwedge^*_R\Omega\otimes_RM\) of Proposition~\ref{prop:vi2-curvature-signs}. The complex \(C^*(A,M)\) has pro-module terms and additive differentials. In each fixed cochain degree \(q>0\), the system by total order represents the given pro-object. Killing order \(r+1\) in each of the \(q\) factors kills every tensor of total order greater than \(qr\). Conversely, truncating at total order \(r\) kills every tensor having a factor of order greater than \(r\). If one prefers modules, one can take the limit of the complexes \(C_{(m)}^*(A,M)\), because their transition maps are surjective. The assertion with quasi-coherent coefficients on a scheme follows on affine open sets. In every degree the finite-order kernels are quasi-coherent, so the transitions are surjective on sections there. The cone of the comparison at each order is an exact bounded complex of quasi-coherent terms with additive differentials. Its sections on such an open are exact by the hypercohomology spectral sequence, since the terms are acyclic there. The difference map on the product of the towers of these sections is surjective by successive lifting, with kernel their limit. Thus the limit cone is exact. For general sheaves the levelwise comparison gives one on derived inverse limits. We make no inference of exactness of an ordinary limit from epimorphisms of sheaves alone. Compare the distinction made for the relative complex in \cite[Proposition~12.7]{AstraFormalJets}.

\begin{proof}
We identify \(A/I^{[n]}\) with \(C_{n-1}\) as in the proof of Theorem~\ref{thm:vi2-quillen-formal-categories} and use the notation introduced there.

\textup{(a)} Let \(\nabla\) be a connection, that is, \(\nabla(mf)=(\nabla m)f+m\otimes\delta f\). We put \(\rho_1(m)=m\otimes e+\nabla m\in M\otimes P\). Then \(\rho_1(mf)=\rho_1(m)t(f)\), so \(\rho_1\) can be iterated, and we get maps \(\rho_n\colon M\to M\otimes P^{\otimes n}\) with \((\rho_i\otimes1)\rho_j=\rho_{i+j}\). If \(\nabla m=\sum m_\lambda\otimes w_\lambda\), then
\[
  \rho_2(m)=m\otimes e\otimes e+\sum m_\lambda\otimes(w_\lambda\otimes e+e\otimes w_\lambda)+\sum\nabla m_\lambda\otimes w_\lambda .
\]
By \eqref{eq:vi2-product-of-b} its image in \(M\otimes B_2\) is \(\sum(m_\lambda\otimes\delta w_\lambda+\nabla m_\lambda\wedge w_\lambda)=\nabla^2m\). The sequence \eqref{eq:vi2-bar-complex-of-b} remains exact after the tensor product with \(M\), because all the successive cokernels are flat, as shown in Step~1. So \(\rho_2\) maps \(M\) into \(M\otimes C_2\) if and only if \(\nabla^2=0\). In this case \(\rho_n\) maps \(M\) into \(M\otimes C_n\) for every~\(n\), because one can write \(\rho_n=(\rho_i\otimes1)(\rho_2\otimes1)\rho_j\) for \(i+j=n-2\). Indeed the middle operation inserts two neighboring factors in \(C_2\), so all the neighboring products vanish in turn. Applying \(\varepsilon\) to any one factor deletes that iteration, by \((1\otimes\varepsilon)\rho_1=1\). This gives compatibility with the transition maps. For composition, the inclusion
\[
 M\otimes C_i\otimes C_j\longrightarrow M\otimes P^{\otimes(i+j)}
\]
is still injective. Insert \(C_j\) on the right of the inclusion for \(C_i\), then replace \(C_j\) by its tensor power of \(P\). The two cokernels before applying \(M\otimes-\) are flat on the left by the same exact sequences and flatness on both sides. In the target the required equality is just the rule for iterating \(\rho_1\).

Conversely let \(\rho\) be a structure of descent, and let \(\rho_1(m)=m\otimes e+\nabla m\) be its reduction modulo \(I^{[2]}\). Then \(\nabla\) is a connection. Because of \((\rho\otimes1)\rho=(1\otimes\Delta)\rho\) the reduction of \(\rho\) modulo \(I^{[n+1]}\) is the \(n\)-fold iterate of~\(\rho_1\), considered as a map to \(M\otimes C_n\subset M\otimes P^{\otimes n}\). So \(\rho\) is determined by~\(\nabla\), and \(\nabla^2=0\).

\textup{(b)} The splittings in the proof of Theorem~\ref{thm:vi2-de-rham-complex-of-a-formal-category}\textup{(a)} allow the extra factor \(M\) on the left throughout. Hence the normalized terms are exactly those displayed in~\textup{(b)}. The differential of \(C^*(A,M)\) is \(D(m\otimes y)=(\rho(m)-m\otimes1)\otimes y+m\otimes Dy\). So the projection to \(M\otimes_R\bigwedge_R^*\Omega\) is a homomorphism of complexes. We filter \(C^*(A,M)\) by the images of the modules \(M\otimes I^{[r_1]}\otimes\dots\otimes I^{[r_n]}\) with \(r_i\ge1\) and \(r_1+\dots+r_n\ge m\). They form a subcomplex \cite[Ch.~VIII, 1.4.2, p.~269]{Illusie1972CCDII}. In the graded complex the term with \(\rho(m)-m\otimes1\in M\otimes I\) disappears. So its part of weight \(m\ge1\) is the tensor product of \(M\) with a complex whose terms are the sums of the modules \(\operatorname{TS}^{r_1}\Omega\otimes\dots\otimes\operatorname{TS}^{r_n}\Omega\) with \(r_1+\dots+r_n=m\) and \(r_i\ge1\). Since \(\Delta\) is given by the inclusions \(C_{i+j}\subset C_i\otimes C_j\), the graded differential splits the \(j\)-th factor with sign \((-1)^j\), counting from one. This gives the complex of Lemma~\ref{lem:vi2-koszul-complexes}\textup{(c)} without its last term. By the lemma it is a resolution of \(\bigwedge_R^m\Omega\), placed in degree~\(m\), and this remains true after the tensor product with \(M\), by flatness of the terms of the augmented resolution. The part of weight \(0\) is~\(M\). We filter \(M\otimes_R\bigwedge_R^*\Omega\) by the degree. The projection is compatible with the filtrations, for if \(r_1+\dots+r_n\ge m>n\), one of the \(r_i\) is at least \(2\), and \(I^{[r_i]}\) goes to zero in~\(\Omega\). So \(C^*_{(m)}(A,M)\to M\otimes_R\bigwedge_R^{\le m}\Omega\) is a quasi-isomorphism by induction on~\(m\).

Here no flatness of \(M\) is implicit. Each jet of \(A\) has a finite filtration with flat quotients \(\Gamma^i_R\Omega\) for either action of \(R\), by Theorem~\ref{thm:vi2-quillen-formal-categories} and Lemma~\ref{lem:vi2-koszul-complexes}\textup{(a)}. Hence each filtration sequence stays exact under tensor product. Filter successive factors in turn and add their orders. This gives the indicated graded terms even after tensoring with~\(M\). The bounded exact complex ending in \(\bigwedge^m_R\Omega\) likewise stays exact, by descending induction on the flat kernels starting at this last term.
\end{proof}

On scan~28 Grothendieck asks, with two question marks, whether \(\nabla^2=0\) follows already if the condition of descent holds to second order. It does in the setting of the theorem. Two first jets kill total divided power order three. The second-order cocycle law thus identifies the image of the second jet in \(M\otimes P^{\otimes2}\) with the second iterate of \(\rho_1\). This image determines the jet by injectivity above, and its image in \(M\otimes B_2\) must vanish. So a structure of descent to second order extends to all orders, and in one way only, while the structures to first order are the connections, with or without curvature.

Another way to see the role of an arbitrary coefficient module, over \(\Q\), is the square-zero argument of \cite[Theorem~12.6]{AstraFormalJets}. Extend \(\delta\) to \((R\oplus M)\otimes_R\bigwedge^*\Omega\), with \(M^2=0\), by sending \(m\) to \(\nabla m\). The scalar relation is Leibniz's rule, and the extra condition for the square to vanish is integrability. The conormal is still flat over the new base by extension of scalars. In the construction of Theorem~\ref{thm:vi2-quillen-formal-categories}, inclusion and projection induce maps on all the \(C_n\), since they respect the products defining the kernels. The new arrow ring at order \(n\) is
\[
 A_n\otimes_{R,s}(R\oplus M).
\]
Indeed the map from this ring given by inclusion and the new source is an isomorphism on associated graded by base change for symmetric powers and the flat quotients just used. Projection therefore has square-zero kernel \(A_n\otimes_{R,s}M\). The new target on \(M\) takes values in that kernel and gives \(\rho\) by the unit and composition laws. Its first-order part is \(\nabla\), so uniqueness identifies the two constructions.

For the differentials of a smooth scheme over a \(\Q\)-algebra \(\rho\) is given by the formula of Taylor. If \(x_1,\dots,x_d\) are local coordinates, \(h_i=1\otimes x_i-x_i\otimes1\), and \(\nabla_i\) is the covariant derivative in the direction of~\(x_i\), then
\[
  \rho(m)=\sum_\alpha\nabla^\alpha m\otimes\frac{h^\alpha}{\alpha!},\qquad\nabla^\alpha=\nabla_1^{\alpha_1}\cdots\nabla_d^{\alpha_d},
\]
and \(\nabla^2=0\) means that the \(\nabla_i\) commute. With divided powers one replaces \(h^\alpha/\alpha!\) by \(\gamma_{\alpha_1}(h_1)\cdots\gamma_{\alpha_d}(h_d)\), and the formula makes sense in every characteristic.

The completion matters here. For \(R=\F_p[x]\) take \(M=Re\) with \(\nabla e=e\otimes dx\). This is integrable since \(\bigwedge^2\Omega=0\). Every iterate of \(\nabla_x\) takes \(e\) to \(e\), so the coefficient of \(\gamma_n(h)\) in \(\rho(e)\) is \(e\) for every \(n\). This gives a compatible element of all the PD-order quotients. In the \(p\)-adic completion of the divided power polynomial algebra over \(R\) it gives no element at all. Here \(p=0\) and a polynomial has finite support. Compare the topological quasi-nilpotence condition for crystals in quasi-coherent modules in \cite[Tags 07J7, 07JG and 07JH]{StacksProject}. For this example take the identity presentation of \(\F_p[x]\) over \(\F_p\). The infinitely many nonzero iterates modulo \(p\) violate that condition.

\medskip
\noindent\hypertarget{vi2-crystal-comparison}{\emph{The question in the margin.}}
In the margin of scan~31 Grothendieck asks whether one can get back to his theorem on crystals, by choosing the topos appropriately. For the role of that theorem we read \emph{démarrage}, following the collation by GPT-6 Astra on 26~November. The alternative reading \emph{dévissage} cannot be excluded. The note gives no reference. The two comparisons in the lectures on crystals explain why the question arises here. One passes from an integrable connection to compatible identifications on the infinitesimal neighbourhoods of the diagonal. One then computes cohomology with those coefficients. We explain what becomes of the first step for the groupoid in the theorem.

Write \(X_1\rightrightarrows X_0\) for the arrows and objects of \(C\), viewed as Zariski sheaves on affine schemes, with \(X_1\) the union of its jets. In the topos \(\mathcal B_C\) of sheaves over \(X_0\) with a \(C\)-action, let \(E\) consist of arrows with the target as structure map and action by postcomposition. It covers the final object since locally we can take the identity. On \(E\) the source is unchanged by the action. Every arrow \(a\) is carried to the identity of its source by the unique multiplier \(a^{-1}\). Thus the slice over \(E\) is equivalent to sheaves over \(X_0\). A pair \(a,b\) with common target similarly reduces to \((b^{-1}a,1)\). Hence the slice over \(E\times E\) is sheaves over \(X_1\), and successive differences of a triple give two composable arrows. This is the pair groupoid description after passage to the action topos.

To retain the infinitesimal structure, take in degree \(q\) the scheme of composable \(q\)-tuples cut off at total PD order \(r\), for every \(r\ge0\). Its ideal of truncation is the \((r+1)\)-st divided power of the ideal of the identity tuples. Faces and degeneracies preserve the filtration by compatibility with composition. Take the site of opens of these schemes with Zariski coverings, allowing also the maps induced by simplicial operators and the inclusions of lower jets. For modules require the pullback maps along the latter two kinds of maps to be isomorphisms. This adapts the construction for ordinary jets in \cite[Proposition~12.8]{AstraFormalJets} to divided power jets. Such a cartesian module is determined by its value on \(X_0\) and the identification between the two pullbacks on the arrows. The degeneracy gives the unit and the two-simplex gives the cocycle. Conversely, use the pullback from the first vertex. To change the chosen vertex, transport along the edge between them. The triangle identity composes these changes, and compatibility on the jets gives all transition maps. In particular these data for \(M\) are exactly the structures in~\textup{(a)}.

For a smooth \(X/S\) over \(\Q\) and its completed diagonal, this recovers crystals on nilpotent infinitesimal thickenings. Indeed, given an open \(U\subset X\) and an \(S\)-thickening \(U\hookrightarrow T\) with nilpotent ideal, lift \(U\to X\) locally to \(T\to X\) by smoothness. Any two lifts agree on \(U\), so their pair factors through a jet. Thus the pullbacks of the module glue by the cocycle, compatibly with morphisms of thickenings. Evaluation on the jets is inverse to this construction. The divided powers are forced by \(n!\gamma_n(u)=u^n\). This is the comparison in \cite[\S\S4.2--4.3 and pp.~344--345]{Grothendieck1968Crystals}, with the lifting argument of \cite[Proposition~12.8]{AstraFormalJets}.

\emph{How far does the reduction go?}
On passing to \(E\) the projection \(E\times E\to E\) is represented by the source projection, up to inversion. If \(\Omega\) is finite locally free, choose a local basis and lift it to the augmentation ideal at successive orders. The induced map from the completed divided power polynomial algebra is an isomorphism at every order by Theorem~\ref{thm:vi2-quillen-formal-categories}\textup{(a)} on associated graded. These are formal coordinates. Flatness alone does not give such a reduction to a smooth scheme. For instance over \(R=\Q[x]\) take \(\Omega=\Q(x)\) with zero differential. The associated category exists by the theorem. The conormal is zero on every closed fibre and nonzero at the generic point. If it became finite locally free on the source projection it would already be so by restriction to the identity section.

There is nevertheless a reduction to the formal Poincaré argument for every flat \(\Omega\). Keep the source fixed and vary the target. For a variable arrow \(a\) the operation of following \(a\) by one more arrow gives Illusie's décalage \cite[Ch.~VIII, 1.3.1--1.3.4.3, pp.~261--265]{Illusie1972CCDII}. The relative differential of \(u\in A\) is the class of \(\Delta u-u\otimes1\) to first order in the second arrow. It kills \(s(f)\) and takes \(t(f)\) to \(1\otimes\delta f\). The relative forms are \(A\otimes_{R,t}\bigwedge^*\Omega\), with differential on the invariant factor given by \(\delta\). Pull the integrable connection back by \(t\), obtaining the complex
\[
  A\otimes_{R,t}(M\otimes_R{\textstyle\bigwedge^*}\Omega)
\]
with the sum of the relative differential on \(A\) and the connection differential on the second factor. To lift \(m\in M\) horizontally from the identity, give a form of degree \(q\) with coefficient in \(I^{[i]}\) order at least \(i+q\). In weight \(n>0\) the graded complex has terms
\[
  M\otimes_R\Gamma_R^{n-q}\Omega\otimes_R{\textstyle\bigwedge^q}\Omega
  \qquad(0\le q\le n).
\]
Indeed the connection term raises order. Only differentiation of the divided powers remains, sending \(\gamma_j(w)\) to \(\gamma_{j-1}(w)\otimes w\). This complex is exact. For a finite free module split it by multidegree in a basis. Each positive component of the multidegree gives a two-term identity complex, so one such component contracts the tensor product even after tensoring with \(M\). Pass to filtered colimits for flat \(\Omega\). Over \(\Q\) a contraction is also obtained by contraction with the Euler field divided by \(n\) \cite[Proposition~12.7]{AstraFormalJets}.

At each step lift a section horizontal through order \(n-1\) arbitrarily to order \(n\). Its differential in weight \(n\) is closed by integrability. Subtract the unique primitive of that weight in degree zero. Thus horizontal extension is unique at each order and commutes with the addition of parameters, since the same graded calculation works after scalar extension. The resulting transport \(H_a\colon M_{s(a)}\to M_{t(a)}\) is linear over the fixed source. For composable \(a,b\), both \(H_{ba}\) and \(H_bH_a\) are horizontal in \(b\), since varying \(b\) by postcomposition varies \(ba\) by the same postcomposition. They agree for \(b=1\), hence everywhere. This identity at finite jets may be checked with \(a\) fixed at any order and \(b\) varying to any order, taking a sufficiently high jet of the composite. Inversion gives inverse transport. Modulo order two the horizontal correction to \(1\otimes m\) is \(-\nabla m\), so inverse transport has first term \(+\nabla m\) as required for \(\rho\). This proves the reduction in the formal sense without a choice of coordinates.

One can also ask what tangent data determine a derived thickening. Let \(k\) be a connective commutative differential graded algebra containing \(\Q\), and \(R\) a connective, eventually coconnective commutative differential graded \(k\)-algebra. Nuiten \cite[arXiv v1, Theorems~1.3 and~6.1]{Nuiten2019} identifies the \(\infty\)-category of formal moduli problems over \(R\) with that of differential graded Lie algebroids over \(R\) up to quasi-isomorphism. The test algebras are built by square-zero extensions by \(R[n]\), \(n\geq0\). Brantner, Magidson and Nuiten \cite[v2, Theorem~1.7]{BrantnerMagidsonNuiten2025} work over a coherent animated ring \(k\). For a locally coherent, quasi-compact and quasi-separated derived \(k\)-scheme \(X\), the shifted tangent fiber \(T_{X/Y}[1]\to T_{X/k}[1]\) identifies formal moduli stacks \(X\to Y\) under \(X\) with partition Lie algebroids. The tangent tests here use coherent modules. For formal groupoids without divided powers we saw that the de~Rham differential alone can lose information in positive characteristic. On a smooth scheme To\"en and Vezzosi \cite[v1, Corollary~4.2]{ToenVezzosi2023} recover formally smooth formal groupoids from smooth infinitesimal derived foliations and conversely. They use the loop object of the foliation in one direction and the filtered functions on the nerve in the other.

\subsection{Formal categories of finite type}
\label{subsec:vi2-formal-categories-of-finite-type}

When \(\Omega\) is locally free of finite type there is a second description of the formal category.
By Proposition~\ref{prop:vi2-theta-lie-jacobi}(c) a de~Rham complex on such an \(\Omega\) is the same thing as a Lie--Rinehart algebra structure on its dual \cite[Ch.~VIII, 1.1.9, p.~252]{Illusie1972CCDII}, and for Lie--Rinehart algebras the statement is the transpose of a theorem of Cartier--Milnor--Moore type proved by Moerdijk and Mr\v{c}un \cite[Theorem~4.1]{MoerdijkMrcun2010}: the formal category is the dual of the enveloping algebra.
The question is local on \(X_0\), so we take \(X_0=\Spec R\).

Let \(R\) be a commutative \(\Q\)-algebra and let \(A\) be an adic formal category on \(\Spec R\), regarded as an \(R\)-algebra by~\(s\).
We say that \(A\) is \emph{of finite type} if the \(R\)-modules \(I^n/I^{n+1}\), \(n\ge 1\), are projective of finite type.
Let \(D=\colim_n\Hom_R(A/I^{n+1},R)\), with the product \((\varphi\psi)(a)=\varphi\bigl(\sum a'\,t(\psi(a''))\bigr)\) for \(\Delta a=\sum a'\otimes a''\).
For \(\varphi,\psi\) of orders at most \(m,n\) respectively, this uses the image of \(\Delta a\) in \(A/I^{m+1}\otimes_{R,t,s} A/I^{n+1}\). The formula respects the balancing since \(\psi\) is linear over \(s\). As \(\Delta I\) lies in the sum of the two augmentation ideals, the image of \(I^{m+n+1}\) is zero. Coassociativity and the counit give associativity and the unit \(\varepsilon\).
The algebra \(D\) acts on \(R\) by \(\varphi\cdot f=\varphi(t(f))\).
Let \(\Theta=\Hom_R(\Omega,R)\) with \(\Omega=I/I^2\), considered as the module of the \(\varphi\in D\) that are zero on \(1\) and on~\(I^2\). They act on \(R\) by the derivations \(f\mapsto\varphi(\delta f)\).
A Lie--Rinehart algebra over \(R\) is a \(\Theta\)-Lie algebra in the sense of Definition~\ref{def:vi2-theta-lie}; \(U(R,\Theta)\) denotes its enveloping algebra, filtered by the order.

\begin{theorem}[Formal categories of finite type in characteristic zero]
\label{thm:vi2-formal-categories-lie-rinehart}
Let \(R\) be a commutative \(\Q\)-algebra.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Let \(A\) be an adic formal category of finite type on \(\Spec R\).
  Then \(\Theta\) is stable under the commutator of \(D\), it is a Lie--Rinehart algebra over \(R\) for the action of \(D\) on \(R\), and the homomorphism \(U(R,\Theta)\to D\) that extends the inclusions of \(R\) and \(\Theta\) is an isomorphism of filtered algebras.
  \item In that case the canonical homomorphism \(\operatorname{Sym}_R\Omega\to\operatorname{Gr}_I(A)\) is an isomorphism, and \(A\) is the dual of the enveloping algebra: \(A\cong\lim_n\Hom_R(U_n(R,\Theta),R)\).
  \item The functor \(A\mapsto\Theta\) is an equivalence from the category of adic formal categories of finite type on \(\Spec R\), with the functors that are the identity on \(\Spec R\) as morphisms (a functor from the category of \(A\) to that of \(A'\) is a homomorphism \(A'\to A\)), to the category of Lie--Rinehart algebras over \(R\) that are projective of finite type as \(R\)-modules; a quasi-inverse is \(\Theta\mapsto\lim_n\Hom_R(U_n(R,\Theta),R)\).
  \item If \(R=k\) is a field of characteristic zero and \(\Omega\) has finite dimension \(d\), then \(A\) is of finite type and \(A\cong k[[x_1,\dots,x_d]]\). If moreover \(s=t\), so that \(A\) is a formal group over \(k\), then \(\Theta\) is a Lie algebra over \(k\), and \(A\) is determined by it up to isomorphism. This is the statement on formal groups in characteristic zero that the page, and Illusie after \cite[Ch.~VIII, Th\'eor\`eme~1.3.6]{Illusie1972CCDII}, call Cartier's theorem.
\end{enumerate}
\end{theorem}

\sourcecredit{That \(A\) and \(\Theta\) determine each other is Theorem~\ref{thm:vi2-quillen-formal-categories} together with Proposition~\ref{prop:vi2-theta-lie-jacobi}(c). What is added is the description of the formal category as the dual of an enveloping algebra, which gives a second proof. Kapranov constructs a formal groupoid from a Lie--Rinehart algebra in this way \cite[Appendix, Proposition~(A.5.10)]{Kapranov2007}. The proof is by duality from Moerdijk and Mr\v{c}un \cite[Theorem~4.1 and Corollary~4.2]{MoerdijkMrcun2010} and from the Poincar\'e--Birkhoff--Witt theorem of Rinehart \cite{Rinehart1963}, used as stated in \cite[Section~2]{MoerdijkMrcun2010}. The dual of the enveloping algebra of a finitely generated projective Lie--Rinehart algebra is studied as a complete commutative Hopf algebroid, with its antipode, by El~Kaoutit and Saracco \cite[Theorem~A and Section~3]{ElKaoutitSaracco2019}. The statement of the page is recorded, without proof, in \cite[p.~168]{Hua2026OpenProblems}, where the case of a locally free \(\Omega\) of finite type is related to Lie algebroids.}

\begin{proof}
Put \(A_n=A/I^{n+1}\) and \(D_n=\Hom_R(A_n,R)\).
Each \(A_n\) is a successive extension of the modules \(I^m/I^{m+1}\), \(m\le n\), and of \(R\), so it is projective of finite type; hence \(A_n=\Hom_R(D_n,R)\) and \(\Hom_R(A_n\otimes_RA_n,R)=D_n\otimes_RD_n\).

\emph{Step 1: \(D\) is a Rinehart bialgebra.}
The algebra \(D\) contains \(R\) as the multiples of its unit \(\varepsilon\).
The transpose of the multiplication of \(A\) is a homomorphism of \(R\)-modules \(\Delta_D\colon D\to D\otimes_RD\), \((\Delta_D\varphi)(a\otimes b)=\varphi(ab)\), which is coassociative and cocommutative because the multiplication of \(A\) is associative and commutative, with counit \(\varphi\mapsto\varphi(1)\).
With these data \(D\) satisfies the conditions of \cite[Definition~3.1]{MoerdijkMrcun2010}; each of them is the transpose of an axiom of the formal category.
We write out the main one, that \(\Delta_D\) is multiplicative.
For \(\varphi,\psi\in D\) and \(a,b\in A\), since \(\Delta\) is a ring homomorphism,
\begin{align*}
  (\varphi\psi)(ab)&=\varphi\Bigl(\sum a'b'\,t\bigl(\psi(a''b'')\bigr)\Bigr)
  =\sum\varphi\Bigl(a'\,t\bigl(\psi'(a'')\bigr)\cdot b'\,t\bigl(\psi''(b'')\bigr)\Bigr)\\
  &=\sum(\varphi'\psi')(a)\,(\varphi''\psi'')(b),
\end{align*}
where \(\Delta_D\varphi=\sum\varphi'\otimes\varphi''\) and \(\Delta_D\psi=\sum\psi'\otimes\psi''\); this says \(\Delta_D(\varphi\psi)=\Delta_D(\varphi)\Delta_D(\psi)\).
Here the two actions of \(R\) on \(D\) are different in general. Left multiplication by \(r\) is scalar multiplication, while \((\varphi r)(a)=\varphi(a\,t(r))\) by the counit identity. Thus the two right actions on \(\Delta_D\varphi\) give the same functional \(a\otimes b\mapsto\varphi(ab\,t(r))\). This puts \(\Delta_D\varphi\) in the subalgebra \(D\times_RD\) of \cite[Section~3]{MoerdijkMrcun2010} where the product above makes sense. The unit is group-like since \(\varepsilon\) is a ring homomorphism, and \((\varphi\psi)(1)=(\varphi\,\psi(1))(1)\) since \(\Delta(1)=1\otimes1\).

\emph{Step 2: the primitive filtration of \(D\).}
Let \(\overline{D}\) be the kernel of the counit; restriction to \(I\) identifies it with \(\colim_n\Hom_R(I/I^{n+1},R)\).
The reduced coproduct of \(\varphi\in\overline{D}\) is the functional \(a\otimes b\mapsto\varphi(ab)\) on \(I\otimes I\), and its \(n\)-fold iterate is \(a_0\otimes\dots\otimes a_n\mapsto\varphi(a_0\cdots a_n)\).
So the \(n\)-th term of the primitive filtration \cite[Section~3]{MoerdijkMrcun2010} is the set of \(\varphi\) that vanish on \(I^{n+1}\), that is, \(\overline{D}_n=\Hom_R(I/I^{n+1},R)\).
Hence \(D\) is the union of its primitive filtration (it is cocomplete), the quotients \(\overline{D}_n/\overline{D}_{n-1}=\Hom_R(I^n/I^{n+1},R)\) are projective (it is graded projective), and its module of primitive elements is \(\overline{D}_1=\Theta\).

\emph{Step 3: proof of \textup{(a)}.}
By \cite[Section~3]{MoerdijkMrcun2010} the primitive elements of a Rinehart bialgebra form a Lie--Rinehart algebra under the commutator, with anchor \(X(r)=(Xr)(1)\); for \(D\) this is the action on \(R\) by differential operators.
By \cite[Corollary~4.2]{MoerdijkMrcun2010}, for a cocomplete graded projective Rinehart bialgebra the canonical homomorphism \(U(R,\Theta)\to D\) is an isomorphism of Rinehart bialgebras.
It respects the filtrations because the primitive filtration of \(U(R,\Theta)\) is its filtration by the order \cite[Example~3.3]{MoerdijkMrcun2010}; here \(\Theta\) is projective of finite type, as the dual of \(\Omega\).

\emph{Step 4: proof of \textup{(b)}.}
By the Poincar\'e--Birkhoff--Witt theorem \cite[Section~2]{MoerdijkMrcun2010}, \(\operatorname{Sym}_R\Theta\to\operatorname{Gr}U(R,\Theta)\) is an isomorphism of algebras; it is also compatible with the coproducts, since on both sides the coproduct is a homomorphism of algebras for which the elements of \(\Theta\) are primitive.
By \textup{(a)}, \(\operatorname{Gr}D\cong\operatorname{Sym}_R\Theta\) as graded coalgebras.
The graded algebra \(\operatorname{Gr}_I(A)\) is the graded dual of \(\operatorname{Gr}D\); so \(I^n/I^{n+1}=\Hom_R(\operatorname{Sym}^n_R\Theta,R)\), the module of symmetric \(n\)-linear forms on \(\Theta\), and the product of \(\omega_1,\dots,\omega_n\in\Omega\) is the form \((X_1,\dots,X_n)\mapsto\sum_{\sigma}\prod_i\omega_{\sigma(i)}(X_i)\).
Since \(n!\) is invertible in \(R\) and \(\Omega\) is projective of finite type, this identifies \(\operatorname{Sym}^n_R\Omega\) with the symmetric \(n\)-linear forms.
So \(\operatorname{Sym}_R\Omega\to\operatorname{Gr}_I(A)\) is an isomorphism.
Finally \(A=\lim A_n=\lim\Hom_R(D_n,R)\cong\lim\Hom_R(U_n(R,\Theta),R)\).

\emph{Step 5: proof of \textup{(c)}.}
The multiplication of \(A=\lim\Hom_R(D_n,R)\) is the transpose of \(\Delta_D\), and \(t(r)\) sends \(\varphi\) to \((\varphi r)(1)\). To recover composition, fix \(m,n\). For \(\psi\in D_n\) the functional \(\varphi\mapsto(\varphi\psi)(a)\) on \(D_m\) gives an element of \(A_m\). This depends linearly on \(\psi\) for the action of \(R\) on \(A_m\) via \(t\), since \(\varphi(r\psi)=(\varphi r)\psi\) in \(D\). As \(D_n\) is finite projective, the resulting map \(D_n\to A_m\) is a tensor in \(A_m\otimes_{R,t,s} A_n\). The product formula identifies this tensor with the image of \(\Delta a\). These identifications commute with truncation.
So a functor between formal categories of finite type is the same thing as a homomorphism of Rinehart bialgebras in the same direction, and by \cite[Theorem~4.1]{MoerdijkMrcun2010} the functor of primitive elements is fully faithful on cocomplete graded projective Rinehart bialgebras.
Hence \(A\mapsto\Theta\) is fully faithful.
Conversely let \(\Theta\) be a Lie--Rinehart algebra over \(R\), projective of finite type.
Then \(U=U(R,\Theta)\) is a cocomplete graded projective Rinehart bialgebra with \(\operatorname{Gr}U=\operatorname{Sym}_R\Theta\) \cite[Examples~3.2~(2) and~3.3]{MoerdijkMrcun2010}.
Let \(A=\lim\Hom_R(U_n,R)\) with the transposed structures and let \(F^n\) be the ideal of the forms that vanish on \(U_{n-1}\).
As in Step~4 the graded ring \(\bigoplus F^n/F^{n+1}\) is \(\operatorname{Sym}_R\Omega\) with \(\Omega=\Hom_R(\Theta,R)\); it is generated by finitely many elements of degree \(1\), and \(A\) is complete for the filtration \(F\). By successive approximation every element of \(F^n\) is a combination, with coefficients in \(A\), of the finitely many monomials of degree \(n\) in lifts of these generators; so \(F^n=I^n\) for \(I=F^1\), and \(A\) is \(I\)-adic and of finite type.
Write \(e\) for the counit of \(U\) and \(\Delta_Uu=\sum u'\otimes u''\). Then \(t(r)(u)=e(ur)\) is multiplicative in \(r\), since applying \(e\otimes e\) to \(\Delta_U(u)(r\otimes q)\) gives \(\sum e(u'r)e(u''q)=e(urq)\). Here \(r\otimes q=1\otimes rq\). Likewise \(\sum e(u'r)u''=ur\), so multiplication by \(t(r)\) on the dual transposes right multiplication by \(r\). The preceding construction now gives the composition law on the dual. The source and target identities follow from \(e(uvr)=e(u\,e(vr))\) and left linearity. Associativity and the unit give the category identities by the same pairing on three and on one factor. The product computation in Step~1 read backwards proves multiplicativity of \(\Delta\), and the counit identity of \cite[Definition~3.1]{MoerdijkMrcun2010} gives \(\Delta(1)=1\otimes1\). Thus \(A\) is a formal category and its algebra \(D\) is \(U\) by biduality.

\emph{Step 6: proof of \textup{(d)}.}
Over a field every \(I^n/I^{n+1}\) is a quotient of \(\operatorname{Sym}^n\Omega\), hence of finite dimension, so \(A\) is of finite type.
By \textup{(b)}, \(\operatorname{Gr}_I(A)\) is a polynomial ring in \(d\) variables; lifting a basis of \(\Omega\) to \(x_1,\dots,x_d\in I\) gives an isomorphism \(k[[x_1,\dots,x_d]]\to A\), since both sides are complete.
If \(s=t\), the anchor \(X(r)=X(t(r))=X(s(r))=rX(1)\) is zero for \(X\in\Theta\), so \(\Theta\) is a Lie algebra over \(k\), and by \textup{(c)} it determines \(A\).
\end{proof}

The condition in \textup{(d)} cannot be left out.
For \(k=\Q(x)\) the formal category \(A=k[[h]]\) with \(s(f)=f\), \(t(f)=\sum f^{(n)}h^n/n!\) and \(\Delta h=h\otimes 1+1\otimes h\) has \(\Theta=k\,\tfrac{d}{dx}\), whose bracket is not \(k\)-bilinear.
For a field \(k\) that is algebraic over \(\Q\) the condition holds by itself, because then \(k\) has only one lifting to \(A\).

\begin{remark}[Why the proof by duality stops at finite type]
\label{rem:vi2-duality-needs-finite-type}
The proof above passes through the dual \(\Theta\) of \(\Omega\), which can be zero for a flat module.
Over \(R=\Q[x]\) the module \(\Omega=\Q(x)\) carries the de~Rham complex with \(\delta f=f'\) and \(\bigwedge^2\Omega=0\); it is the complex of the formal category of the series \(\sum a_nh^n\) with \(a_0\in\Q[x]\) and \(a_n\in\Q(x)\) for \(n\ge 1\), with \(t(f)=\sum f^{(n)}h^n/n!\) and \(\Delta h=h\otimes 1+1\otimes h\), and here \(\Hom_R(\Omega,R)=0\). Indeed, after inverting the nonzero polynomials the formula for composition substitutes \(h_1+h_2\) for \(h\) with coefficients at the source. It restricts to the indicated rings at every pair of orders. The second factor splits over its source as \(R\) plus copies of \(\Q(x)\) in positive degrees. Tensoring the latter with the first factor via \(t\) localizes it at the \(t(f)\) for \(f\ne0\), equivalently at the \(f\) since \(h_1\) is nilpotent. Thus only the constant coefficient must be polynomial. Finally the image of \(1\) under any linear form on \(\Q(x)\) would have to be divisible by every nonzero polynomial, and the target has no torsion.
For flat \(\Omega\) one has to work with the de~Rham complex itself, as in the proof of Theorem~\ref{thm:vi2-quillen-formal-categories}.
\end{remark}

\subsection{The curvature of a connection}
\label{subsec:vi2-curvature-of-a-connection}

It remains to compare two definitions of the curvature. The warning on scan~30 concerns the signs \cite[cote~162-5, scans~28--30]{GrothCote162-5}. Let \(\bigwedge^*\Omega\) be a de~Rham complex, and let \(M\) be an \(\mathcal O\)-module with a connection. This is an additive map \(\delta_M\colon M\to\Omega\otimes M\) with \(\delta_M(fm)=\delta f\otimes m+f\,\delta_Mm\). It extends to \(\bigwedge^*\Omega\otimes M\) by \(\delta_M(\omega\otimes m)=\delta\omega\otimes m+(-1)^p\omega\wedge\delta_Mm\) for \(\omega\in\bigwedge^p\Omega\). (On scan~28 the sign is there, on scan~29 it is missing.) Then \(\delta_M\delta_M\) is linear over \(\bigwedge^*\Omega\), and so it is determined by the first form of the curvature, the map \(K'=\delta_M\delta_M\) from \(M\) to \(\bigwedge^2\Omega\otimes M\). For \(X\in\mathcal T\) let \(\nabla_X=i_X\delta_M\colon M\to M\). The second form of the curvature is \(K(X,Y)=\nabla_{[X,Y]}-[\nabla_X,\nabla_Y]\).

\begin{proposition}\label{prop:vi2-curvature-signs}
For \(X,Y\in\mathcal T\) and \(m\in M\) we have \(K(X,Y)\,m=-i_Yi_XK'(m)\). If \(\Omega\) is locally free of finite type, then \(K=0\) if and only if \(\delta_M\delta_M=0\).
\end{proposition}

\sourcecredit{The last formula of item~9 on \cite[cote~162-5, scan~30]{GrothCote162-5} evaluates the two-form on \((X,X)\), which always gives zero. With the order \((X,Y)\) and the bracket convention above, the contraction gives the commutator minus the derivative along the bracket, the negative of \(K\). For the Lie--Rinehart setting see Huebschmann \cite[\S1, pp.~3--5]{Huebschmann2004}.}

\begin{proof}
Let \(\Theta_X^M=i_X\delta_M+\delta_Mi_X\) on \(\bigwedge^*\Omega\otimes M\). Then \(\Theta_X^M(\omega\otimes m)=\Theta_X\omega\otimes m+\omega\otimes\nabla_Xm\), and \([\Theta_X^M,i_Y]=i_{[X,Y]}\) by Proposition~\ref{prop:vi2-theta-lie-jacobi}(a). For \(\eta\in\Omega\otimes M\) it follows that
\[
  i_Yi_X\,\delta_M\eta=i_Y\Theta_X^M\eta-i_Y\delta_Mi_X\eta=\nabla_Xi_Y\eta-i_{[X,Y]}\eta-\nabla_Yi_X\eta .
\]
For \(\eta=\delta_Mm\) this is \(i_Yi_XK'(m)=\nabla_X\nabla_Ym-\nabla_{[X,Y]}m-\nabla_Y\nabla_Xm\). If \(\Omega\) is locally free of finite type, an element of \(\bigwedge^2\Omega\otimes M\) is zero if all the maps \(i_Yi_X\) take it to zero.
\end{proof}

For example, on the affine plane let \(M=\mathcal O e\) with \(\delta_Me=x\,dy\otimes e\). Then \(K'(e)=dx\wedge dy\otimes e\), while \(\nabla_{\partial_x}e=0\) and \(\nabla_{\partial_y}e=xe\), so that \(K(\partial_x,\partial_y)\,e=-\nabla_{\partial_x}(xe)=-e\).

\section{A typescript of Quillen on a conjecture of Adams}\label{sec:adams}

The file with the notes on formal categories also contains twelve pages by Quillen with the title ``On a conjecture of Adams'' \cite[cote~162-5, scans~58--69]{GrothCote162-5}. He published the argument in 1968, in a revised form \cite{Quillen1968Adams}. The conjecture is about sphere bundles. For a finite complex \(X\) let \(J(X)\) be the quotient of \(K(X)\) by the differences \(E-F\) of complex vector bundles whose sphere bundles are fiber homotopy equivalent after one has added trivial bundles to \(E\) and~\(F\). The Adams operation \(\psi^p\) is the natural endomorphism of the ring \(K(X)\) that takes a line bundle \(L\) to~\(L^{\otimes p}\). Adams conjectured that for every \(x\in K(X)\) and every prime number \(p\) the element \(p^m(\psi^px-x)\) becomes zero in \(J(X)\) if \(m\) is large enough \cite{Adams1963}. (He states this for real vector bundles, too, and for all integers in the place of~\(p\).)

He proved this for sums of line bundles, by means of a criterion. We write \(E-0\) for the complement of the zero section. If there is a map \(E-0\to F-0\) over \(X\) whose degree on every fiber is a power of~\(p\), then \(p^m(E-F)\) becomes zero in \(J(X)\) for large~\(m\). For a line bundle \(L\) the map \(v\mapsto v^{\otimes p}\) from \(L-0\) to \(L^{\otimes p}-0\) has the degree~\(p\). In higher rank \(\psi^pE\) is given in general as a virtual bundle, and one sees no such map. Quillen's idea is that there is one in characteristic~\(p\), the Frobenius homomorphism. He explains the decision to publish a partial argument by the unexpected application of this method to CW complexes.

It is enough to consider the Grassmann varieties with their universal quotient bundles. Let \(G\) be the scheme over \(\Z\) of the quotients of rank \(n\) of \(\mathcal O^{n+N}\), with the universal quotient~\(Q\). Let \(R\) be a strict localization of \(\Z\) at~\(p\), embedded in~\(\C\), and let \(k\) be its residue field. By the comparison theorems of Artin and Mazur the \'etale homotopy types of \(G_{\C}\), \(G_R\) and \(G_k\) become isomorphic to that of the space \(G(\C)\) if one completes them with respect to the finite groups of order prime to~\(p\). For the moment suppose that \(E-0\) gives a stable class \(\$E\) of completed sphere fibrations, natural under pullback, compatible with the comparison isomorphisms, zero for trivial bundles and additive on exact sequences. Allow all fiber equivalences, without fixing a generator of top cohomology. One can add trivial summands before forming the sphere bundle. Over \(G_R\) one can write \(\psi^pQ-Q\) in the form \(E-r\) with a vector bundle \(E\) of rank~\(r\). Over \(G_k\) this is \(Q^{(p)}-Q\), where \(Q^{(p)}\) is the inverse image of \(Q\) by the Frobenius morphism, and \(\$Q^{(p)}=\$Q\) because of the Frobenius homomorphism. Thus the stable class \(\$E\) vanishes over \(G_k\), hence over \(G_R\) and over \(G(\C)\). This is a statement about completions. But then there is a map \((E\oplus\C^M)-0\to\C^{r+M}-0\) with a power of \(p\) as degree on the fibers, and the criterion of Adams can be applied.

Here are the steps in Quillen's argument. In~\textup{(b)} we work in the pro-category of the stable homotopy category, applying stabilization to the terms of the completed spaces.

\begin{proposition}[Quillen]\label{prop:vi2-quillen-adams}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(V\) be a scheme of characteristic~\(p\), and let \(E^{(p)}\) be the inverse image of a vector bundle \(E\) over \(V\) by the Frobenius morphism of~\(V\). Then \(E^{(p)}=\psi^p(E)\) in~\(K(V)\). The Frobenius homomorphism \(E\to E^{(p)}\) over \(V\) gives an equivalence of the \'etale topologies of \(E-0\) and \(E^{(p)}-0\).
\item Let \(E\) be a complex vector bundle of rank \(r>0\) over a finite connected complex~\(X\), and let \(\varepsilon\colon S^{2r-1}\to E-0\) be the inclusion of the unit sphere of a fiber. If the completion of \(\varepsilon\) with respect to the finite groups of order prime to \(p\) has a left inverse in the category of stable maps, then for large \(M\) there is a map \((E\oplus\C^M)-0\to\C^{r+M}-0\) whose degree on every fiber is a power of~\(p\).
\item For \(M\ge r\ge q\) let \(D\) be the scheme over \(\Z\) of the pairs of successive quotients \(\mathcal O^M\to Q\to Q''\) of the ranks \(r\) and~\(q\). Suppose that \(\$\) is defined for the vector bundles over \(G_k\) and over all schemes \(D_R\) and~\(D_k\), with values in commutative monoids that depend contravariantly on the scheme, that it is compatible with inverse images and zero for trivial bundles, and that it is additive for the universal exact sequences over the schemes~\(D_R\). Then for every vector bundle \(E\) over \(G_k\) the element \(\$E\) is invertible, and \(\$\) is additive for all exact sequences of vector bundles over~\(G_k\).
\item Let \(X\) be a noetherian scheme with an ample line bundle. Then every element of \(K(X)\) is of the form \(E-m\), where \(E\) is a vector bundle and \(m\) is the class of the trivial bundle of rank~\(m\).
\end{enumerate}
\end{proposition}

\sourcecredit{\cite[cote~162-5, scans~59, 62--63 and 66--69]{GrothCote162-5}, for the argument, with \textup{(b)} taken from the proof of the lemma on stable triviality. The four statements are also in the paper \cite{Quillen1968Adams}: \textup{(a)} in nos.~3, 4 and~18, \textup{(b)} in Lemma~19, \textup{(c)} in Proposition~11 and no.~21, and \textup{(d)} in Lemma~14. In~\textup{(b)} Quillen refers to the preprint of the book of Artin and Mazur \cite{ArtinMazur1969}. Codex (OpenAI GPT-6.3 Astra, Ultra) supplied the multidegree calculation in~\textup{(a)} and the test by Moore spectra in~\textup{(b)}.}

\begin{proof}
(a) For a line bundle the transition functions are raised to their \(p\)-th powers, so \(L^{(p)}=L^{\otimes p}\). Quillen deduces the general formula by the splitting principle. For a direct verification on an arbitrary scheme, take the weight \(p\) Koszul complex \(C^i=\operatorname{Sym}^{p-i}E\otimes\bigwedge^i E\). Write \(\kappa\) for the Koszul boundary and \(Z^i=\ker(\kappa\colon C^i\to C^{i-1})\). Grayson's formula \cite[\S3, (3.1)]{GraysonAdams1992} gives
\[
 \psi^p[E]=\sum_i(-1)^{i+1}i[C^i]=\sum_i(-1)^i[Z^i].
\]
Indeed, if \(L(t)=\sum_i(-t)^i[\bigwedge^i E]\), the Newton polynomial is the coefficient of \(t^p\) in \(-tL'(t)/L(t)\). The positive weight Koszul complexes are exact, giving \(1/L(t)=\sum_j[\operatorname{Sym}^j E]t^j\) and \([C^i]=[Z^i]+[Z^{i-1}]\) in weight \(p\), with \(Z^{-1}=0\).

Now use the polynomial de~Rham differential \(d\) on the symmetric algebra. Since \(d\kappa+\kappa d=p=0\) in this weight, \(d\) acts on \(Z^*\). To compute it, choose a local basis and a multidegree \(\alpha\) of weight \(p\). The corresponding part of \(C^*\) is the exterior algebra on symbols \(e_j\) for the indices with \(\alpha_j>0\). A wedge on an index set \(J\) has polynomial exponents \(\alpha_j-1\) on \(J\) and \(\alpha_j\) elsewhere. Thus \(\kappa\) contracts with the form sending every \(e_j\) to \(1\), which also proves the exactness just used in every positive weight. Its kernel is the exterior algebra on the kernel of this form. There \(d\) is exterior multiplication by \(\sum_j\alpha_j e_j\). With at least two indices, one coefficient is a unit, so contraction with a functional taking this vector to \(1\) contracts the complex. With just one index only degree zero survives. These local splittings give vector bundle boundaries. The surviving powers are globally the image of \(E^{(p)}\to\operatorname{Sym}^p E\) induced by \(v\mapsto v^p\). Taking the Euler characteristic gives the assertion.

In local coordinates the Frobenius homomorphism is \((x_i)\mapsto(x_i^p)\). It is finite, radicial and surjective, also between the complements of the zero sections, and such a morphism gives an equivalence of the \'etale topologies \cite[Expos\'e~VIII, Th\'eor\`eme~1.1]{SGA4}.

(b) Put \(Y=E-0\) and \(n=2r-1\). Write \(\{A,B\}\) for stable maps. The image of \(\varepsilon^*\colon\{Y,S^n\}\to\{S^n,S^n\}=\Z\) is \(d\Z\) with \(d\geq0\). Quillen uses completion of this map, as does Friedlander \cite[p.~43]{Friedlander1973}. Artin and Mazur state their Corollary~7.5 for profinite completion. Here we can test the needed consequence one prime at a time.

Fix \(\ell\ne p\). Let \(T_a\) be the cofiber of multiplication by \(\ell^a\) on the sphere spectrum shifted by \(n\), for \(a\geq1\). Its homotopy groups are finite \(\ell\)-groups by the cofiber sequence and finite generation of the stable stems. Its infinite loop space is connected since \(n>0\). By the universal property of completion \cite[Theorem~3.4 and Lemma~7.1]{ArtinMazur1969}, the bottom cell \(S^n\to\Omega^\infty T_a\) factors through the prime-to-\(p\) completion. Stabilize and compose with the given retraction and \(Y\to\widehat Y\). By adjunction this gives a stable map \(Y\to T_a\) restricting on the fiber to \(1\in\Z/\ell^a\). Indeed the factorization to the constant target is represented at a stage of the pro-object, where we can apply the evaluation map from the suspension spectrum of \(\Omega^\infty T_a\).

The obstruction to lifting this map to \(S^n\) lies in \(\{Y,S^{n+1}\}[\ell^a]\). This group is contained in the finite \(\ell\)-primary torsion subgroup of \(\{Y,S^{n+1}\}\), since \(Y\) has finite CW type. In fact its unit sphere bundle is built up to homotopy over the successive cells of the base by attaching products of disks with the fiber sphere along the corresponding products of their boundaries with the sphere. In the map of cofiber sequences from \(T_a\) to \(T_1\) use multiplication by \(\ell^{a-1}\) on the source sphere and the identity on the target sphere. The obstruction is therefore multiplied by \(\ell^{a-1}\), while the degree reduces modulo \(\ell\). For large \(a\) the reduced map lifts. Thus \(d\Z\) contains an integer congruent to \(1\) modulo \(\ell\). This holds for every \(\ell\ne p\), so \(d\) is a power of \(p\).

Represent a stable map of degree \(d\) on the chosen fiber after \(2M\) suspensions, for large \(M\). Collapse the union of the two subjoins with the respective basepoints in \(Y*S^{2M-1}\) to obtain this reduced suspension. On the chosen fiber this collapse is a homotopy equivalence. Precompose with the map from the fiberwise join to the join, forgetting the base point of the trivial sphere bundle. Using a metric, the fiberwise join of the unit sphere bundles is the unit sphere bundle of \(E\oplus\C^M\). Radial retraction gives the required map, with the same degree on every fiber by connectedness.

(c) Let us say that a vector bundle over \(G_k\) is \emph{full} if it is generated by its global sections. We first consider an exact sequence \(0\to E'\to E\to E''\to0\) in which \(E\) is full. It is the inverse image of the universal sequence by a morphism from \(G_k\) to one of the schemes~\(D_k\), and the universal sequence over \(D_k\) comes from~\(D_R\). So \(\$E=\$E'+\$E''\). If \(E\) is full and \(F\) is the kernel of a surjective homomorphism \(\mathcal O^M\to E\), it follows that \(\$F+\$E=0\). So \(\$E\) is invertible.

Now let \(E\) be an arbitrary vector bundle. If \(L\) is an ample line bundle and \(m\) is large, then \(L^{\otimes m}\) and \(E^\vee\otimes L^{\otimes m}\) are full. A surjective homomorphism \(\mathcal O^a\to E^\vee\otimes L^{\otimes m}\) gives an embedding of \(E\) as a subbundle of the full bundle \((L^{\otimes m})^a\). So every \(E\) is a subbundle of a full bundle~\(F_1\). The quotient \(F_3=F_1/E\) is full, too, and \(\$E+\$F_3=\$F_1\). Hence \(\$E\) is invertible.

Finally let \(0\to E'\to E\to E''\to0\) be an arbitrary exact sequence. We embed \(E\) in \(F_1\) as before and put \(F_2=F_1/E'\). This is a full bundle, and \(E''\) is the kernel of \(F_2\to F_3\). By what we have shown,
\[
  \$F_1=\$E'+\$F_2,\qquad\$F_1=\$E+\$F_3,\qquad\$F_2=\$E''+\$F_3 .
\]
So \(\$E=\$F_1-\$F_3=\$E'+\$F_2-\$F_3=\$E'+\$E''\).

(d) It is enough to find for every vector bundle \(E\) another one, \(E'\), such that \(E+E'=m\) in \(K(X)\) for some~\(m\). As in~(c) there is an exact sequence \(0\to E\to(L^{\otimes i})^a\to F\to0\), and if \(i\) is large there is also an exact sequence \(0\to H\to\mathcal O^b\to L^{\otimes i}\to0\). So \(E=a(b-H)-F\), and we can take \(E'=F\oplus H^a\).
\end{proof}

In the application over \(G_R\) and \(D_R\), compatibility with comparison gives additivity because complex vector bundles in a short exact sequence split topologically. Over \(G_k\) we need no lift of a given exact sequence to \(G_R\). Part~\textup{(c)} reduces additivity to sequences on flag schemes that do lift.

What is missing is the construction of~\(\$\). In the paper Quillen states it as a conjecture, in which he expresses considerable confidence \cite[p.~111 and Conjecture~10]{Quillen1968Adams}. Both texts describe an oriented sphere fibration by a pro-object in the homotopy category of maps, an identification of its base and an identification of the completed sphere with its homotopy fiber after completion. To obtain one from a vector bundle \(E\) over~\(V\), Quillen assumes that the map from the \'etale homotopy type of \(E-0\) to that of \(E\) is given by such a pro-object, and that the cohomology of its cone is the local cohomology \(H^*_V(E)\) of \(E\) along the zero section, where a Thom class is known \cite[cote~162-5, scans~64--65]{GrothCote162-5}. Friedlander's construction \cite[Theorem~5.3, Definition~6.4 and Propositions~6.6--6.7, pp.~37, 41--45]{Friedlander1973} supplies what is needed for Adams' conjecture. For the smooth projective schemes over \(R\) used here the complex fibers are simply connected. Indeed the Grassmann and flag varieties have cell decompositions in even real dimensions with one zero-cell. For bundles of rank at least two Friedlander identifies the completed fiber of the punctured bundle with the completed sphere and passes to limits. His classes use fiber homotopy equivalence. There is no requirement to preserve a chosen Thom class. For a lower rank first add a trivial bundle of rank at least two. Two such choices give the same stable class by adding both trivial bundles and using additivity in ranks at least two. In the proof of additivity one can increase the ranks of the subbundle and quotient separately by adding split sequences, and enlarge the number of generators to increase the rank of the kernel. The last step \cite[Theorem~6.8, pp.~45--46]{Friedlander1973} applies the purely inseparable map over the special fiber.

Quillen's later proof uses Brauer induction and cohomology comparisons with finite classical groups \cite[\S1, especially Theorem~1.6]{Quillen1971Adams}. Sullivan uses the Galois action on completed Grassmannians \cite[pp.~66--71]{Sullivan1974}. Becker and Gottlieb use the transfer to obtain an injective pullback on stable spherical fibrations \cite[Theorems~6.1 and~7.1]{BeckerGottlieb1975}.

For maps of spectra one must distinguish the rank from the orientation. Friedlander's comparison of \(J\) and \(J\psi^r\) in \cite[Theorem~10.4, p.~145]{Friedlander1980} has source connective complex \(K\)-theory and target \(BSG\), with \(\Z[1/r]\)-completion. Take \(r=p\) prime and complete at a prime \(\ell\ne p\). On the completed algebraic \(2n\)-sphere of a rank \(n\) bundle, Frobenius has degree \(p^n\) \cite[Proposition~2.10]{Friedlander2026}. This is a unit of \(\Z_\ell\), but for \(n>0\) it does not preserve the chosen generator. Thus the comparison of the sphere fibrations alone does not give a comparison respecting the Thom class of scan~64.

Friedlander first keeps the rank and allows all degrees in \(\Z_\ell^\times\). The source is then
\[
  (kU)_\ell\times_{K(\Z_\ell,0)}K(\Z,0),
\]
with integral rank, and the two maps to \(BG_\ell(S)\) agree in the homotopy category of spectra \cite[Theorems~0.1 and~9.2]{Friedlander2026}. To recover the oriented comparison he restricts to \((BU)_\ell\). Indeed, passing to the oriented cover of the connected target takes the fiber of the degree map to \(K(\Z_\ell^\times,1)\). Two lifts differ by a class of maps of spectra to \(K(\Z_\ell^\times,0)\), and this group vanishes on \((BU)_\ell\), since its zeroth homotopy group is zero. On the displayed source it need not vanish \cite[Theorem~9.3 and Remark~9.4]{Friedlander2026}.

The local formulation of Bhattacharya and Kitchloo \cite[v5, \S1 and Theorem~5.12]{BhattacharyaKitchloo2026} makes the unit visible. The reference is to the 2026 argument. For the retraction of the earlier article see \cite{BhattacharyaKitchlooNotice}. In our notation they localize at \(\ell\), retain integral rank and map to the even Picard spectrum of the \(\ell\)-local sphere. The map factors through the homotopy coequalizer of the identity and \(\psi^p\). On the rank-one component the homotopy gives a loop acting on the sphere by degree \(p\). Thus a generator of the fundamental group of the homotopy coequalizer goes to \(p\in\Z_{(\ell)}^\times\).

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi2-answers}

The numbers of the scans are those of cote~162-5. The text of its scans~3 to~18 is also in cote~111, where the numbers are smaller by one, and once more on scans~33 to~49 of cote~162-5.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
3--5 & Up to homotopy categories and simplicial sets are the same, and a category is equivalent to its opposite (Quillen). & Proposition~\ref{prop:vi2-nerve-simplex}. \\ \addlinespace[0.35em]
3 & The functor from categories to topoi is no longer fully faithful, it seems. & It is not full: Remark~\ref{rem:vi2-category-to-topos-not-full}. \\ \addlinespace[0.35em]
5, margin & In the cochains of a local system, should \(\coprod\) be \(\prod\)? & Yes: Section~\ref{sec:carpet}, after Remark~\ref{rem:vi2-category-to-topos-not-full}. \\ \addlinespace[0.35em]
5 & There is no interpretation by sheaves of the cohomology of a covariant system and of the homology of a contravariant one, and none in classical terms of the sheaf cohomology of a contravariant system. & His affirmative answer in the margin holds in all three cases. See Section~\ref{sec:carpet}, before Subsection~\ref{subsec:vi2-criterion}. \\ \addlinespace[0.35em]
5--6 & Three conditions on a morphism between locally homotopically trivial topoi are equivalent. & True: Theorem~\ref{thm:vi2-criterion}. \\ \addlinespace[0.35em]
5 & One can take any base ring different from~\(0\). & The converse is true if and only if no prime number is invertible in the ring: Proposition~\ref{prop:vi2-criterion-base-ring}. \\ \addlinespace[0.35em]
5, note & The condition is typically not satisfied by schemes with the \'etale topology, but it is satisfied by locally noetherian schemes with the Zariski topology. & True: Proposition~\ref{prop:vi2-zariski-etale}. \\ \addlinespace[0.35em]
6, margin & Is it enough to consider commutative local systems in the first condition? & No: Counterexample~\ref{ce:vi2-commutative-local-systems}. \\ \addlinespace[0.35em]
6--7 & Can one define homotopy types by the category \(D^b_{\mathrm{lc}}\), with the local systems, the cohomology and the tensor product? & Not completely: Section~\ref{sec:vi4-linearization-letter}. \\ \addlinespace[0.35em]
8 & \(n\)-categories should have a simple description by \(n\)-fold simplicial sets. & Yes: Proposition~\ref{prop:vi2-multiple-categories}(b). \\ \addlinespace[0.35em]
8 & How are the \(m\)-categories in the category of \(n\)-categories related to \((m+n)\)-fold simplicial sets? & Proposition~\ref{prop:vi2-multiple-categories}(c). \\ \addlinespace[0.35em]
9 & Every Picard category is equivalent to a \((\Cat)\)-group. & True: Section~\ref{sec:multinerve}, after Proposition~\ref{prop:vi2-multiple-categories}. \\ \addlinespace[0.35em]
9, margin & A commutative Picard category can only be realized by a \((\Cat)\)-group that is not commutative. & True if one keeps the symmetry. Without it the category is equivalent to a commutative \((\Cat)\)-group: same place, and Theorem~\ref{thm:vi3-picard-twist}. \\ \addlinespace[0.35em]
9, margin & The category of additive functors is given by \(\mathrm{RHom}(C,C')\), and up to equivalence \(\pi_0\) and \(\pi_1\) are the only invariants. & True, by a theorem of Deligne: after Theorem~\ref{thm:vi2-abelian-groups-in-n-cat}. \\ \addlinespace[0.35em]
10 & Are the connected pointed homotopy types and the groups in the homotopy category equivalent by the loop functor? (In the margin: no, it is fully faithful (?), but not essentially surjective.) & It has none of these properties: Proposition~\ref{prop:vi2-loop-functor-not-full}. \\ \addlinespace[0.35em]
10 & To take the automorphisms of the unit of a commutative Gr-\(2\)-category is analogous to the killing of the homotopy groups in dimensions \(>1\). & It is analogous to the loop space: after Proposition~\ref{prop:vi2-loop-functor-not-full}. \\ \addlinespace[0.35em]
11 & Do the abelian groups in \((n\text{-}\Cat)\) correspond to the chain complexes of length~\(n\), up to isomorphism, and also in the derived category? & Yes, for every~\(n\): Theorem~\ref{thm:vi2-abelian-groups-in-n-cat}. \\ \addlinespace[0.35em]
11 & The homomorphisms between two such objects should be described by a complex \(\mathrm{RHom}\). & True for those that are additive in the strict sense. For \(n\ge2\) there are others: after Theorem~\ref{thm:vi2-abelian-groups-in-n-cat}. \\ \addlinespace[0.35em]
11 & Is there a universal Gr-category for a category with a tensor product, and for every \(n\) a universal Gr-\(n\)-category, from which one can define the groups \(K_n\)? & For a small monoidal category, take the \(n\)-th Postnikov section after group completion. See Proposition~\ref{prop:vi2-h-space-of-a-tensor-category}(a). \\ \addlinespace[0.35em]
11--12 & Can the right groups \(K_i\) of an abelian category be defined by means of (``true'') triangulated categories? & For a small abelian category take the connective \(K\)-theory of a stable enhancement of \(D^b\). Even \(D^b\) determines the groups up to isomorphism (Proposition~\ref{prop:vi2-k-theory-derived-category}). The conclusion fails for general stable homotopy theories. \\ \addlinespace[0.35em]
12 & Has Quillen a more direct definition of the \(K_i\) and of the \(H\)-space? & Yes, the category \(QM\): Subsection~\ref{subsec:vi2-k-theory-programme}. \\ \addlinespace[0.35em]
12 & Is the nerve \(SC\) the \(H\)-space that should correspond to~\(C\)? & Yes for a Gr-category by Proposition~\ref{prop:vi2-h-space-of-a-tensor-category}(b). An additive category with all arrows gives a contractible space by Proposition~\ref{prop:vi2-two-k0}(a). Start with its isomorphisms for split \(K\)-theory. \\ \addlinespace[0.35em]
12, note & The \(\pi_i\) of a Gr-\(n\)-category as a homotopy type are its \(\pi_i\) as a Gr-\(n\)-category. & True: after Proposition~\ref{prop:vi2-h-space-of-a-tensor-category}. \\ \addlinespace[0.35em]
13--15 & The category of manifolds and bordism classes has a universal property (Quillen). & True: Proposition~\ref{prop:vi2-bordism-corr}(a). \\ \addlinespace[0.35em]
15 & There is a natural lifting \(H^*(X)\to N^*(X)\). Is it compatible with products and with Gysin homomorphisms? & With products: a natural lifting that respects them exists (Quillen, tom Dieck). With Gysin homomorphisms: no lifting that respects inverse images is. Proposition~\ref{prop:vi2-bordism-liftings}. \\ \addlinespace[0.35em]
15--16 & The Karoubi envelope of this category consists of graded free \(\Lambda\)-modules with generators in degrees \(\le0\), and if one inverts \(\Lambda(-1)\) one obtains all of them. & True for the morphisms of degree zero: Proposition~\ref{prop:vi2-bordism-coherence}(a), (b). \\ \addlinespace[0.35em]
16 & The abelian category that it generates should be that of the \(\Lambda\)-modules of finite presentation. & These modules form an abelian category, since \(\Lambda\) is coherent. It is universal for right exact functors, but not for exact ones: Proposition~\ref{prop:vi2-bordism-coherence}(c) and the text after it. \\ \addlinespace[0.35em]
16--17 & What is the solution of the same universal problem if one replaces homotopy by homological equivalence of maps? All cohomological correspondences? (The second part is canceled.) & The same category as before. One obtains the cohomological correspondences if one makes the classes of positive dimension zero: Proposition~\ref{prop:vi2-bordism-corr}(b), (c). \\ \addlinespace[0.35em]
17 & The set \(S(X)\) of the classes of submanifolds is a subring of \(H^*(X;\F_2)\), and the sets \(S(X\times Y)\) are stable under composition of correspondences. & It is closed under products (Thom), but not under sums, and the composites of two classes of submanifolds give all classes: Proposition~\ref{prop:vi2-submanifold-classes}. \\ \addlinespace[0.35em]
17, margin & Is the group scheme \(G\) that belongs to the Steenrod algebra the group of the automorphisms of \(H^*(-;\F_2)\) that respect sums and products and are trivial on \(H^1(S^1)\)? & Yes, on total cohomology after extension of scalars. See Proposition~\ref{prop:vi2-steenrod-submanifolds}\textup{(a)} for the order of substitution and the introduction to that proposition for the reading of the circle. \\ \addlinespace[0.35em]
18 & A class \(x\) is in \(S(X)\) if and only if \(A^+x=0\) (attributed to Thom). Why is the condition necessary? & Neither implication holds. The class in Proposition~\ref{prop:vi2-steenrod-submanifolds}\textup{(c)} comes from an immersion but has no embedded representative. Part~\textup{(b)} treats necessity. \\ \addlinespace[0.35em]
18 & With the submanifolds as morphisms \(H^*\) is a fully faithful functor to the representations of~\(G\). It is doubtful that the pseudo-abelian envelope is an abelian category, or even the category of all representations of finite dimension. & Submanifold classes do not compose in general. For equivariant maps the summands give a proper subcategory that fails to be abelian by Proposition~\ref{prop:vi2-representations-from-manifolds}, using Adams. Every finite dimensional representation still occurs as a subobject and as a quotient. \\ \addlinespace[0.35em]
18 & What is the structure of~\(G\)? According to Quillen it is pro-unipotent. & The transition maps between groups of truncated substitutions have additive kernels. See Proposition~\ref{prop:vi2-steenrod-submanifolds}\textup{(a)}. \\ \addlinespace[0.35em]
18 & Quillen's construction for manifolds that need not be compact, with orientations given by \(H\to BO\). & End of Section~\ref{sec:bordism}. \\ \addlinespace[0.35em]
22 & Is every formal category a groupoid? & Yes: Proposition~\ref{prop:vi2-formal-groupoid-diff}. \\ \addlinespace[0.35em]
22 & Is there a differential on \(\bigwedge^*\Omega\) for every formal category? & Yes, without an assumption on \(\Omega\): Theorem~\ref{thm:vi2-de-rham-complex-of-a-formal-category}. \\ \addlinespace[0.35em]
23--24 & An antiderivation \(\delta\) of \(\bigwedge^*\Omega\) has the square zero if \(\delta\delta=0\) on functions. & No, one also needs \(\delta\delta=0\) on~\(\Omega\): after Definition~\ref{def:vi2-theta-lie}. \\ \addlinespace[0.35em]
24--26 & The dual of \(\Omega\) has a bracket that satisfies the identity of Jacobi. & True if \(\delta\delta=0\): Proposition~\ref{prop:vi2-theta-lie-jacobi}(a), (b). \\ \addlinespace[0.35em]
26, margin & Why is the sum of the terms \([i_Yi_X,\Theta_Z]\,\delta\omega\) over the cyclic permutations zero? & It is not zero. It comes from an error of sign on scan~25: after the proof of Proposition~\ref{prop:vi2-theta-lie-jacobi}. \\ \addlinespace[0.35em]
26--27 & If \(\Omega\) is locally free of finite type, the \(\Theta\)-Lie algebras on its dual are the same as the de~Rham complexes. & True: Proposition~\ref{prop:vi2-theta-lie-jacobi}(c). \\ \addlinespace[0.35em]
27 & In characteristic~\(0\) the adic formal categories with flat \(\Omega\) are equivalent to the de~Rham complexes with flat \(\Omega\) (Quillen). With divided powers, does one need relations between them and \(\Delta\)? & Yes over \(\Q\), with morphisms in the direction of the arrow algebra maps. For PD-adic categories the result holds over every base. See Theorem~\ref{thm:vi2-quillen-formal-categories}. One has to suppose that \(\Delta\) is compatible with the divided powers, as an example after the theorem shows. \\ \addlinespace[0.35em]
28 & Is it enough for \(\delta_M\delta_M=0\) that the condition of descent holds to second order? & Yes: Subsection~\ref{subsec:vi2-theorem-attributed-to-quillen}, after the proof of Theorem~\ref{thm:vi2-descent-data-and-connections}. \\ \addlinespace[0.35em]
30, margin & Signs. How are the two definitions of the curvature related? & They differ by the sign: Proposition~\ref{prop:vi2-curvature-signs}. \\ \addlinespace[0.35em]
31 & Are the structures of descent on a module \(M\) the same as the integrable connections, and is the cohomology of the formal category with coefficients in \(M\) the de~Rham cohomology of~\(M\)? & Yes for flat \(\Omega\) in the PD-adic setting, at each total order. See Theorem~\ref{thm:vi2-descent-data-and-connections}. \\ \addlinespace[0.35em]
31, margin & Can the theorem on the structures of descent be reduced to the case of a smooth scheme by reasoning in a suitable topos? & The \hyperlink{vi2-crystal-comparison}{formal Poincaré argument} works on the jets for flat \(\Omega\). Smooth coordinates require more. See Subsection~\ref{subsec:vi2-theorem-attributed-to-quillen}. \\ \addlinespace[0.35em]
58--69 & Quillen's proposed proof of the conjecture of Adams using Frobenius in characteristic~\(p\). & Proposition~\ref{prop:vi2-quillen-adams} gives the steps in the typescript. Friedlander supplied the sphere fibrations in 1973. For the further question about spectra see the end of Section~\ref{sec:adams}. \\
\end{longtable}}

%% file: 03_gr_categories_sinh.tex
\chapter{Gr-categories, Picard stacks, and the thesis of Ho\`ang Xu\^an S\'inh}
\label{ch:gr-categories-sinh}

A \emph{Gr-category} is a groupoid with a tensor product in which every object has an inverse up to isomorphism. The isomorphism classes of its objects form a group~\(G\), and the automorphisms of the unit object form an abelian group~\(M\) on which \(G\) acts. Gr-categories are an algebraic description of the connected homotopy types that have no homotopy groups except \(\pi_1=G\) and \(\pi_2=M\). If the tensor product is commutative, in a sense that has to be made precise, one speaks of a \emph{Picard category}. The classification and the problem of inverting objects were the subject of Ho\`ang Xu\^an S\'inh's thesis \cite{Sinh1975Thesis}. All references to it here use the numbering of the \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/SinhThesis.pdf}{text typeset by Cristian David Gonzalez Avil\'es}. See also \href{https://pnp.mathematik.uni-stuttgart.de/lexmath/kuenzer/sinh.html}{the manuscript in three chapters}.

Grothendieck dates their first meeting to December 1967 in Hanoi and his proposal of the subject to the following year \cite[Note~19, pp.~298--299, and p.~523]{GrothendieckRecoltes19}. His letter of 23~June 1974 relates the work to his visit of 1967 \cite[cote~103, scan~17]{GrothCote103}. S\'inh herself recalls receiving the problem by letter. She describes the difficulty of inverting objects in the presence of a symmetry which need not be strict. She recalls finishing the manuscript in 1972 and defending it in 1975 \cite[pp.~2--3]{Baez2025Sinh}. Ronald Brown also gives 1975 in his bibliographical note \cite[cote~134-2, scan~118, no.~2]{GrothCote134-2}.

The manuscripts of this chapter are in cotes~103, 134-1, 134-2, 135, 161-1, and~161-3 \cite{GrothCote103,GrothCote134-1,GrothCote134-2,GrothCote135,GrothCote161-1,GrothCote161-3}. The French \emph{Esquisse d'une th\'eorie des Gr-Cat\'egories} bears S\'inh's name on both copies. One records that Grothendieck sent it \cite[cote~103, scans~2--7]{GrothCote103}. The other names Henri Cartan as presenting the note \cite[cote~135, scans~40--45]{GrothCote135}. Matthias K\"unzer lists the latter copy as \emph{Summary Grothendieck} in his \href{https://pnp.mathematik.uni-stuttgart.de/lexmath/kuenzer/sinh.html}{collection of texts}. We follow the byline. The longer English \emph{Gr-categories. Summary} occupies \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/135/\#s47}{scans~47--59 of cote~135}. This is a typescript. Baez lists a handwritten summary under S\'inh's name \cite[reference~25]{Baez2025Sinh}. The comparison on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/135/\#s58}{p.~12 of the typescript} has its counterpart in the thesis, Chapter~III, pp.~221--223, Proposition~4.91 and the example just before it \cite{Sinh1975Thesis}. The correspondence with Deligne and the notes on the extension to sheaves give Grothendieck's own development of these questions. The \emph{Esquisse} ends with the suggestion that homological, homotopical and categorical algebra will largely merge \cite[cote~103, scan~7]{GrothCote103}. In a letter to Deligne of August 1974 and in the notes he takes a first step and replaces groups by sheaves of groups on a topos. A Picard category then becomes a \emph{Picard stack} and a Gr-category a \emph{Gr-stack}. He also makes a list of twelve points about \(n\)-stacks, which reads like a first plan of \emph{Pursuing Stacks} \cite[cote~135, scans~26--30]{GrothCote135}.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Classification.} We prove the theorems of S\'inh. The Gr-categories with given \(G\) and~\(M\) correspond to the elements of \(H^3(G,M)\) (Theorem~\ref{thm:vi3-sinh-gr-classification}). The Picard categories with given groups \(M\) and~\(N\) correspond to the homomorphisms \(\sigma\) from \(M\) to the group \({}_2N\) of the elements \(u\in N\) with \(2u=0\) (Theorem~\ref{thm:vi3-picard-twist}). Here \(\sigma\) is the symmetry that exchanges the two factors of \(X\otimes X\). By a lemma of Grothendieck every Picard category becomes strictly commutative if one changes only its symmetry. The bitorsors under the units of a sheaf of rings do not in general correspond to the invertible bimodules, as is said in the \emph{Esquisse} (Correction~\ref{corr:vi3-bitorsor-bimodules}).
\item \emph{Products of finite families.} In a symmetric monoidal category the product of a finite family is defined without an order on the factors. For an invertible object \(L\) the permutations of the factors of \(L\otimes\dots\otimes L\) act through one element \(\varepsilon(L)\) with \(\varepsilon(L)^2=1\). This element is also the answer to his question about two contractions of \(L\) with its inverse (Section~\ref{sec:vi3-finite-families}).
\item \emph{The enveloping Picard category.} For a small symmetric monoidal groupoid the invariants of the enveloping Picard category are the group of differences of objects and the group of stable automorphisms after abelianization (Proposition~\ref{prop:vi3-enveloping-picard}). The higher invariants depend on which arrows and exact sequences one keeps. For the isomorphisms of finite projective modules the Picard \(n\)-category recovers the groups of Quillen through degree~\(n\). The suspension example in the English summary turns on which permutations become trivial. The sign of a transposition survives when one inverts the circle (Correction~\ref{corr:vi3-suspension-s1}).
\item \emph{Picard stacks.} The Picard stacks on a topos with given invariants \(M\) and \(N\) form themselves a strict Picard \(2\)-stack, as he says. Its description in the letter has to be corrected in one place (Theorem~\ref{thm:vi3-picard-stacks}). The reason is that over a topos not every homomorphism \(\sigma\colon M\to{}_2N\) is the symmetry of a Picard stack. In 1975 Grothendieck withdrew his argument for universal vanishing. His construction of the obstruction works. Over a space one can begin with a bilinear form on a suitable free presentation. Even on a space the choice of generators matters (Proposition~\ref{prop:vi3-step-one-decidable} and Correction~\ref{corr:vi3-free-antisym}). The second step fails already for the functors on a category with three objects and for a local system on a compact manifold (Correction~\ref{corr:vi3-universal-ext3} and Counterexample~\ref{ce:vi3-obstruction-over-a-space}). In characteristic two the symmetry with values in the additive group must vanish on the kernel of Frobenius under the hypotheses of Proposition~\ref{prop:vi3-symmetry-and-frobenius}. The projective line example that follows it shows what one can miss even by testing realizability on an affine covering.
\item \emph{Matrix algebras.} Let \(A\) be an algebra on a locally ringed topos such that \(A\otimes\uEnd(E)\) is isomorphic to \(\uEnd(F)\) for locally free modules \(E\) and~\(F\). Then \(A\) is isomorphic to \(\uEnd(G)\) for a locally free module \(G\), and \(G\) is determined by the isomorphism (Theorem~\ref{thm:vi3-matrix-gerbe}). This is a statement on the gerbe that belongs to an algebra which is locally a matrix algebra.
\item \emph{Gr-stacks.} The Gr-stacks on a topos with given \(G\) and~\(N\) are the \(2\)-gerbes with band \(N\) on the classifying topos \(B_G\) together with a trivialization over the base. We prove this together with the generalizations that he asks for, from the extensions of groups to the Gr-\(n\)-stacks (Theorem~\ref{thm:vi3-gr-stacks-relative-2gerbes}). The relative cohomology that one needs for it can be defined as a functor on the derived category; the construction is Illusie's (Proposition~\ref{prop:vi3-relative-cohomology}).
\item \emph{The program for \(n\)-stacks.} We go through the twelve points and say where they are treated in this volume. At the end he asks for the structure of the Picard \(n\)-stacks that are not strict. For \(n=2\) and over a point we give the classification: the invariants are three groups and four homomorphisms between them (Theorem~\ref{thm:vi3-picard-two-categories}).
\item \emph{Homotopy cartesian squares.} He gives four conditions for a square of pointed spaces to be homotopy cartesian. The first three are equivalent to it if \(X\) and~\(Y\) are connected, and in general they are not. The fourth is neither necessary nor sufficient (Proposition~\ref{prop:vi3-hcartesian-grid} and Correction~\ref{corr:vi3-hcartesian-condition-d}).
\end{enumerate}

\section{Gr-categories}
\label{sec:vi3-gr-categories}

A \emph{Gr-category} is a groupoid \(\mathcal C\) with a tensor product, an associativity isomorphism that satisfies the pentagon axiom, and a unit object~\(\mathbf 1\), such that every object \(X\) has an inverse: there is an object \(Y\) with \(X\otimes Y\cong\mathbf 1\cong Y\otimes X\). In both typescripts of the \emph{Esquisse} the words that \(\mathcal C\) is a groupoid are added by hand \cite[cote~103, scan~2]{GrothCote103}, \cite[cote~135, scan~40]{GrothCote135}. Other names for the same notion are categorical group and coherent \(2\)-group \cite[\S 3]{BaezLauda2004}.

Let \(\pi_0(\mathcal C)\) be the group of isomorphism classes of objects, and let \(\pi_1(\mathcal C)=\Aut(\mathbf 1)\). For automorphisms of \(\mathbf 1\) the tensor product is the same as the composition, by the exchange law, and so \(\pi_1(\mathcal C)\) is commutative. Tensoring with an object \(X\), from the left or from the right, is an equivalence of \(\mathcal C\) with itself. So \(u\mapsto u\otimes\id_X\) and \(u\mapsto\id_X\otimes u\) are isomorphisms from \(\pi_1(\mathcal C)\) to \(\Aut(X)\), and the formula
\begin{equation}\label{eq:vi3-gr-action}
  \id_X\otimes u=([X]\cdot u)\otimes\id_X
\end{equation}
defines an action of \(\pi_0(\mathcal C)\) on \(\pi_1(\mathcal C)\). We identify the automorphisms of every object \(X\) with the elements of \(\pi_1(\mathcal C)\) by means of \(u\mapsto u\otimes\id_X\).

Let \(G\) be a group and \(M\) a \(G\)-module. We say that \(\mathcal C\) has the invariants \((G,M)\) if isomorphisms \(G\cong\pi_0(\mathcal C)\) and \(M\cong\pi_1(\mathcal C)\) are given that are compatible with the actions. Equivalences between Gr-categories with the invariants \((G,M)\) are supposed to induce the identity on \(G\) and on~\(M\). S\'inh and Grothendieck call such a \(\mathcal C\) ``\'epingl\'ee''.

\begin{theorem}\label{thm:vi3-sinh-gr-classification}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\mathcal C\) be a Gr-category with the invariants \((G,M)\). Choose an object \(L_g\) in every class \(g\in G\) and isomorphisms \(\varphi_{g,h}\colon L_g\otimes L_h\to L_{gh}\). From \((L_g\otimes L_h)\otimes L_k\) to \(L_{ghk}\) one has two isomorphisms, one of them with the associativity~\(a\), and they differ by an element \(f(g,h,k)\) of~\(M\):
\begin{equation}\label{eq:vi3-cocycle-of-gr}
  \varphi_{g,hk}\,(\id\otimes\varphi_{h,k})\,a=f(g,h,k)\,\varphi_{gh,k}\,(\varphi_{g,h}\otimes\id).
\end{equation}
The function \(f\) is a cocycle, and its class \(k(\mathcal C)\in H^3(G,M)\) does not depend on the choices. The map \(\mathcal C\mapsto k(\mathcal C)\) is a bijection from the equivalence classes of Gr-categories with the invariants \((G,M)\) to \(H^3(G,M)\).
\item Let \(\mathcal C\) and \(\mathcal C'\) have the invariants \((G,M)\) and \((G',M')\), and let \(u\colon G\to G'\) and \(v\colon M\to M'\) be homomorphisms that are compatible with the actions. There is a monoidal functor \(\mathcal C\to\mathcal C'\) that induces \(u\) and~\(v\) if and only if \(v_*k(\mathcal C)=u^*k(\mathcal C')\) in \(H^3(G,M')\). If this is so, the isomorphism classes of these functors form a torsor under \(H^2(G,M')\), and the automorphism group of each of them is the group \(Z^1(G,M')\) of the crossed homomorphisms.
\item Let \(B\mathcal C\) be the classifying space of the bicategory with one object whose arrows are the objects of \(\mathcal C\) and whose \(2\)-cells are the arrows of~\(\mathcal C\). The construction \(\mathcal C\mapsto B\mathcal C\) is an equivalence from the \(2\)-category of the Gr-categories to the \(2\)-category of the pointed connected spaces whose homotopy groups vanish above degree~\(2\). The groups \(\pi_0\) and \(\pi_1\) of \(\mathcal C\) are the groups \(\pi_1\) and \(\pi_2\) of \(B\mathcal C\), and \(k(\mathcal C)\) is the first Postnikov invariant of \(B\mathcal C\).
\end{enumerate}
\end{theorem}

\sourcecredit{Part~\textup{(a)} is the theorem of S\'inh \cite[Ch.~II, \S 3.1, Proposition~3.47]{Sinh1975Thesis}, announced on \cite[cote~103, scans~3--4]{GrothCote103} and \cite[cote~135, scans~41--42, 50--51]{GrothCote135}. Part~\textup{(b)} is in Grothendieck's notes, in other words, on \cite[cote~135, scans~9--10, 20]{GrothCote135}; compare \cite[Theorem~8.3.7 and Corollary~8.3.8]{BaezLauda2004}. Part~\textup{(c)} confirms the remark on \cite[cote~103, scan~4]{GrothCote103} that one finds the first Postnikov invariant of a space again in this way, and it answers the wish on scan~5 for a description of the \(2\)-category of the Gr-categories. In terms of crossed modules it goes back to Mac~Lane and Whitehead \cite{MacLaneWhitehead1950}.}

\begin{proof}
(a) For four elements \(g,h,k,l\) there are five ways to put brackets in \(L_g\otimes L_h\otimes L_k\otimes L_l\), and for each of them the \(\varphi\) give an isomorphism to \(L_{ghkl}\). If one compares these five isomorphisms with the help of~\eqref{eq:vi3-cocycle-of-gr} along the sides of the pentagon, one obtains
\begin{equation}\label{eq:vi3-cocycle-condition}
  g\cdot f(h,k,l)-f(gh,k,l)+f(g,hk,l)-f(g,h,kl)+f(g,h,k)=0.
\end{equation}
In the first term \(g\) acts, because the automorphism \(f(h,k,l)\) stands to the right of~\(L_g\), see~\eqref{eq:vi3-gr-action}. So \(f\) is a cocycle. If \(\varphi_{g,h}\) is multiplied by \(c(g,h)\in M\), then the coboundary of \(c\) is added to~\(f\). If one takes other objects \(L_g\) and transports the \(\varphi_{g,h}\) to them, \(f\) does not change. So the class of \(f\) is well defined.

Every class in \(H^3(G,M)\) contains a cocycle \(f\) that is zero as soon as one of its arguments is~\(1\). For such an \(f\) let \(\mathcal C(G,M,f)\) be the following Gr-category. The objects are the elements of~\(G\), every arrow is an automorphism, and \(\Aut(g)=M\). The tensor product is \(gh\) for objects and \(m+g\cdot m'\) for \(m\in\Aut(g)\) and \(m'\in\Aut(h)\). The associativity is \(f(g,h,k)\), and \(1\) is a unit. By~\eqref{eq:vi3-cocycle-condition} the pentagon commutes. With \(L_g=g\) and \(\varphi_{g,h}=\id\) one gets back~\(f\). Now let \(\mathcal C\) be any Gr-category with \(k(\mathcal C)=[f]\). We can choose the \(\varphi_{g,h}\) such that \(f\) is the function in~\eqref{eq:vi3-cocycle-of-gr}. Then \(g\mapsto L_g\), together with the \(\varphi_{g,h}\), is a monoidal functor \(\mathcal C(G,M,f)\to\mathcal C\), and it is an equivalence.

(b) We may assume that \(\mathcal C=\mathcal C(G,M,f)\) and \(\mathcal C'=\mathcal C(G',M',f')\). A monoidal functor that induces \(u\) and \(v\) is \(u\) on objects and \(v\) on automorphisms, and the isomorphisms from \(F(g)\otimes F(h)\) to \(F(gh)\) are given by a function \(b\colon G\times G\to M'\). The compatibility with the associativity is the equation \(\delta b=v_*f-u^*f'\). An isomorphism from the functor with \(b\) to the functor with \(b'\) is a function \(\lambda\colon G\to M'\) with \(\delta\lambda=b-b'\). This gives all assertions.

(c) The nerve of \(\mathcal C\) is an \(A_\infty\)-space whose components form a group. One obtains in this way all such spaces with homotopy groups in the degrees \(0\) and \(1\) only, because such a space is the nerve of its fundamental groupoid. So the first assertion is a case of the theorem that the loop space is an equivalence from the pointed connected spaces to the \(A_\infty\)-spaces whose components form a group \cite[Theorem~5.2.6.10]{LurieHA}. The spaces of pointed maps between pointed connected spaces without homotopy groups above degree~\(2\) have no homotopy groups above degree~\(1\). So the latter spaces form a \(2\)-category. The \(L_g\) are loops in \(B\mathcal C\), and the \(\varphi_{g,h}\) are homotopies from \(L_gL_h\) to~\(L_{gh}\). Together they are a map from the \(2\)-skeleton of the simplicial set \(BG\) to~\(B\mathcal C\). On the boundary of the \(3\)-simplex \((g,h,k)\) this map is the element \(f(g,h,k)\) of \(\pi_2(B\mathcal C)=M\). So \(f\) is the obstruction to an extension of the map to the \(3\)-skeleton, and its class is by definition the first Postnikov invariant.
\end{proof}

The group law of \(H^3(G,M)\) has a geometric interpretation in the manner of Baer, by operations on Gr-categories, as is said on \cite[cote~103, scan~4]{GrothCote103}. Let \(\mathcal C\) and \(\mathcal C'\) have the invariants \((G,M)\). The pairs of objects that have the same class in \(G\), with the pairs of arrows, form a Gr-category \(\mathcal C\times_G\mathcal C'\) with the invariants \((G,M\oplus M)\). If one identifies the pairs of arrows \((um,u')\) and \((u,u'm)\), where \(m\in M\) is an automorphism of the source, one obtains a Gr-category \(\mathcal C+\mathcal C'\) with the invariants \((G,M)\), and
\[
  k(\mathcal C+\mathcal C')=k(\mathcal C)+k(\mathcal C').
\]
Indeed, by part~(b) of the theorem the two projections show that \(k(\mathcal C\times_G\mathcal C')\) is the pair of the classes \(k(\mathcal C)\) and \(k(\mathcal C')\), and the functor \(\mathcal C\times_G\mathcal C'\to\mathcal C+\mathcal C'\) induces the addition \(M\oplus M\to M\). In the same way one sees what is said on \cite[cote~135, scan~3]{GrothCote135}: the product of \(\mathcal C\) with a group \(\Gamma\), taken as a Gr-category without arrows except the identities, has the invariants \((\Gamma\times G,M)\) and the class \(p^*k(\mathcal C)\), where \(p\colon\Gamma\times G\to G\) is the projection.

The \emph{Esquisse} has three examples \cite[cote~103, scans~2--4]{GrothCote103}. The first is the Gr-category of the loops at a point \(x\) of a space~\(X\), with the homotopy classes of homotopies as arrows. If \(X\) is connected, its classifying space is \(X\) without the homotopy groups above degree~\(2\). So the invariants are \(\pi_1(X,x)\), \(\pi_2(X,x)\) and the first Postnikov invariant, as is said on scan~4. In 1983 Grothendieck remarks that the Postnikov invariant of a fibration with the fibers \(K(\pi,n)\) comes from the class of a universal torsor, and Proposition~\ref{prop:vi4-sch-torsor} makes this precise. For the map \(B\mathcal C\to BG\) this is another way to~\(k(\mathcal C)\).

The second example is the category of torsors under an abelian sheaf \(F\) on a topos~\(X\). The word \emph{ab\'elien} is inserted on 135, scan~40 and is absent on 103, scan~2. It is just what permits the Baer sum. For two \(F\)-torsors \(P,Q\), push the \(F\times F\)-torsor \(P\times Q\) forward by addition \(F\times F\to F\), a group homomorphism because \(F\) is abelian. On \(P+P\) the interchange is the identity. Locally choose a section of \(P\), so that the class of a pair of sections is given by the sum of their coordinates. Here \(\pi_0=H^1(X,F)\) and \(\pi_1=H^0(X,F)\). The tensor product is symmetric, and therefore the class in \(H^3\) is zero (Theorem~\ref{thm:vi3-picard-twist}\textup{(c)}).

In the third example the objects are the equivalences of a category \(\mathcal A\) with itself, or of an object of a \(2\)-category, and the tensor product is the composition. Then \(\pi_1\) is the group of automorphisms of the identity functor. We consider two cases: the torsors under a group, and the modules over a ring.

\begin{remark}[The \(3\)-category of the Gr-categories]\label{rem:vi3-three-category}
In his own notes Grothendieck works with \(3\)-categories \cite[cote~135, scans~9, 19, 20]{GrothCote135}. Between two isomorphisms \(\lambda,\lambda'\colon G\to M\) of the same functors he admits further arrows, namely the elements \(m\in M\) with \(\lambda'(g)=\lambda(g)+g\cdot m-m\). In terms of spaces they are the homotopies that move the base point. So one leaves the pointed spaces of the theorem. One obtains the spaces over \(BG\) with the fibers \(K(M,2)\), or in other words the \(2\)-gerbes with band \(M\) on the topos \(B_G\) of the \(G\)-sets. This is the equivalence of \(3\)-categories that he states on scan~9, and it is right. The classes are still the elements of \(H^3(G,M)\), but the arrows from an object to itself now give the groups \(H^2(G,M)\), \(H^1(G,M)\) and \(H^0(G,M)\). In the theorem one has \(H^2(G,M)\) and \(Z^1(G,M)\), as he finds for the splittings on scan~20. This comparison concerns the part with fixed \(G,M\) and arrows inducing their identities. Indeed the \(3\)-groupoid of \(2\)-gerbes banded by \(M\) is the space of sections of \(K(M,3)\) with the given action on \(BG\), by \cite[7.2.2.26]{LurieHTT}. In normalized cochains its objects are \(3\)-cocycles, its arrows are \(2\)-cochains with prescribed coboundary, and likewise its second and third arrows are \(1\)- and \(0\)-cochains. Successive compositions are additions. The first two comparisons are exactly the formulas in the proof of the theorem, and the last is the formula for \(m\) above. This proves the equivalence with the additional arrows. In the \(2\)-category of the theorem we keep a trivialization over the point. The relative cochains then start in degree one.

Two details on scans~19--20 matter for this calculation. The law \(m+m'\) displayed for the tensor product of arrows in the split model is the case of trivial action. In general it is \(m+g\cdot m'\). Also the self-equivalences of this model inducing the two identities require \(2\)-\emph{cocycles}, whatever the abbreviation on scan~20. Requiring coboundaries would retain only the identity class. For example, with trivial \(C_2\)-action on \(C_2\) the normalized cochain equal to \(1\) on the pair of generators is a cocycle. Every normalized coboundary is zero there. The version with a trivialization has a relative analogue. Grothendieck proposes it for sheaves of groups on scan~10, and we come back to it in Section~\ref{sec:vi3-relative-cohom-gerbes}.
\end{remark}

\subsection*{Bitorsors and extensions of groups}

Let \(F\) be a group. An \emph{\(F\)-bitorsor} is a set \(P\) on which \(F\) acts from the left and from the right, such that the actions commute and \(P\) is a torsor for each of them. The bitorsors form a Gr-category \(\mathcal P(F)\). The tensor product \(P\otimes Q\) is the quotient of \(P\times Q\) by the relation \((px,q)\sim(p,xq)\) for \(x\in F\). It acts on left \(F\)-torsors by \(P\otimes -\). This identifies it with the Gr-category of self-equivalences of that category. Indeed, the value of an equivalence on the regular left torsor has a right action by the images of right translations. Full faithfulness makes this action simply transitive. Every torsor is isomorphic to the regular one, and compatibility with all changes of this isomorphism is precisely compatibility with the right action. Thus both the functor and its transformations are recovered. Breen uses right torsors and \(-\otimes P\), so the order of the products is reversed in \cite[Lemma~1.4 and Proposition~1.6(ii)]{Breen1994}. In topological terms \(B\mathcal P(F)\) is the classifying space for fibrations with the fiber~\(BF\).

For an automorphism \(\alpha\) of \(F\) let \(F_\alpha\) be the set \(F\) with the left multiplication and the right action \(u\cdot x=u\,\alpha(x)\). Every bitorsor is isomorphic to one of these: for a point \(p\in P\) there is an \(\alpha\) with \(px=\alpha(x)p\), and \(u\mapsto up\) is an isomorphism \(F_\alpha\to P\). One has \(F_\alpha\otimes F_\beta\cong F_{\alpha\beta}\) by \(u\otimes v\mapsto u\,\alpha(v)\).

\begin{proposition}\label{prop:vi3-bitorsor-kernel}
Let \(Z(F)\) be the center of~\(F\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group \(\pi_0(\mathcal P(F))\) is the group \(\operatorname{Out}(F)\) of outer automorphisms, and \(\pi_1(\mathcal P(F))\) is \(Z(F)\) with the evident action.
\item Let \(\psi\colon G\to\operatorname{Out}(F)\) be a homomorphism, and let \(\mathcal P(\psi)\) be the inverse image of \(\mathcal P(F)\) along \(\psi\). Its objects are pairs \((g,P)\) with \([P]=\psi(g)\). Its arrows are bitorsor maps at fixed \(g\), and the product multiplies the labels as well as tensoring the bitorsors. Its invariants are \((G,Z(F))\). The class \(k(\mathcal P(\psi))\in H^3(G,Z(F))\) is Mac~Lane's obstruction to the existence of an extension \(1\to F\to E\to G\to1\) that induces~\(\psi\).
\item The extensions that induce \(\psi\), with the isomorphisms that are the identity on \(F\) and on~\(G\), form a category that is equivalent to the category of the monoidal functors \(G\to\mathcal P(\psi)\) over~\(G\).
\end{enumerate}
\end{proposition}

\sourcecredit{For \textup{(a)}, \textup{(b)} and the question answered in \textup{(c)}, see S\'inh's \emph{Esquisse} \cite[cote~103, scan~4]{GrothCote103}, \cite[cote~135, scan~42]{GrothCote135}, and Grothendieck's treatment of a prescribed outer action \cite[cote~135, scan~11]{GrothCote135}. The bitorsor description of an extension is Grothendieck's \cite[Expos\'e~VII, 1.1.2--1.1.5]{SGA7I}. For the factor sets see Mac~Lane \cite[Ch.~IV, Lemmas~8.3--8.6 and Theorems~8.7--8.8]{MacLaneHomology}. Breen \cite[\S 1.2 and Proposition~1.6]{Breen1994} treats bitorsors in a topos. For the further step to extensions by a Gr-stack see his description of bitorsors under a stack of bitorsors and his higher Schreier theorem \cite[Corollaire~3.1.14 and Th\'eor\`eme~3.2.2]{Breen1992}.}

\begin{proof}
(a) An isomorphism \(F_\alpha\to F_\beta\) has the form \(u\mapsto uy\) with \(y\in F\), and such a map is compatible with the right actions if and only if \(\alpha(x)=y\beta(x)y^{-1}\). So the classes are the outer automorphisms. For \(\alpha=\beta=\id\) one finds that \(y\) is in the center. The element \(z\in Z(F)\) acts on \(F_\alpha\) from the right by \(u\mapsto u\,\alpha(z)=\alpha(z)u\), and this gives the action.

(b) Choose automorphisms \(\theta_g\) in the classes \(\psi(g)\), and elements \(f(g,h)\) of \(F\) such that \(\theta_g\theta_h\) is the composite of \(\theta_{gh}\) with the conjugation by \(f(g,h)\). Normalize \(\theta_1=\id\), \(f(1,g)=f(g,1)=1\). We take \(L_g=F_{\theta_g}\) and \(\varphi_{g,h}(u\otimes v)=u\,\theta_g(v)\,f(g,h)\). Then~\eqref{eq:vi3-cocycle-of-gr} says that
\begin{equation}\label{eq:vi3-mac-lane-cocycle}
  \theta_g(f(h,k))\,f(g,hk)=c(g,h,k)\,f(g,h)\,f(gh,k)
\end{equation}
with \(c(g,h,k)\in Z(F)\). This is the cocycle by which Mac~Lane defines the obstruction \cite[Ch.~IV, (8.5\('\)), (8.6)]{MacLaneHomology}.

(c) Let \(E\) be an extension that induces~\(\psi\). Each fiber \(E_g\) is an \(F\)-bitorsor of class \(\psi(g)\). Multiplication induces an isomorphism \(E_g\otimes E_h\to E_{gh}\), since any equivariant map between torsors is an isomorphism. The inclusion \(F\to E_1\) gives the unit constraint. Conversely these data for a monoidal splitting give an associative multiplication on \(\coprod_g E_g\) with unit the image of \(1\in F\). The unit constraints identify the products with \(E_1\) with the two given actions of \(F\). For \(p\in E_g\), the maps \(q\mapsto pq\) and \(q\mapsto qp\) from \(E_{g^{-1}}\) to \(E_1\) are bijections by right and left equivariance respectively. Thus \(p\) has an inverse. Its conjugation on \(F\) is the automorphism determined by \(px=\alpha(x)p\), as required. Monoidal isomorphisms are exactly the families of bitorsor maps respecting products and unit. Taking their disjoint union gives precisely the isomorphisms of extensions in the statement.
\end{proof}

In terms of spaces an extension gives the fibration \(BF\to BE\to BG\) with the fiber identified. Indeed the surjective group homomorphism gives a fibration of nerves with that fiber. Conversely a pointed fibration with this identified fiber has connected total space with no homotopy above degree one, by the homotopy exact sequence. The same sequence gives the extension on fundamental groups, and passage to the fundamental groupoids recovers the fibration up to equivalence.

\phantomsection\label{vi3-extension-arrows}\noindent\textit{The second arrows.}
The last paragraph of \cite[cote~135, scan~11]{GrothCote135} asks for a comparison of \(2\)-categories. The distinction matters even for a split extension. Keep the outer action fixed and put \(M=Z(F)\). Choose a lift \(t_g\in E_g\) inducing \(\theta_g\), with \(t_1=1\). This is possible by multiplying any lift on the left by an element of \(F\). Then
\[
 t_gt_h=z(g,h)f(g,h)t_{gh},\qquad z(g,h)\in M.
\]
Conjugation on \(F\) proves centrality of the correction \(z\). Associativity gives \(\delta z=c^{-1}\) by~\eqref{eq:vi3-mac-lane-cocycle}. Conversely this equation gives the associative product
\[
 (u t_g)(v t_h)=u\theta_g(v)z(g,h)f(g,h)t_{gh}
\]
on copies of \(F\) indexed by \(G\). Indeed, moving the third coefficient past \(t_gt_h\) uses \(\theta_g\theta_h=\operatorname{Inn}(f(g,h))\theta_{gh}\), and the remaining factors agree by that equation. We use normalized cochains throughout.

An isomorphism \(T\) from the extension for \(z\) to that for \(z'\) sends \(t_g\) to \(a(g)t'_g\) with \(a(g)\in M\), since both lifts act by \(\theta_g\). Multiplication says exactly \(\delta a=z/z'\). In particular the automorphism group here is \(Z^1(G,M)\), as in Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(b)}. Now admit a \(2\)-arrow \(T\Rightarrow T'\) for each \(b\in F\) with \(T'=\operatorname{Inn}(b)T\). On \(F\) this forces \(b\in M\), and on the lifts it says
\[
 a'(g)=a(g)b\,({}^{g}b)^{-1}.
\]
Thus on passing to classes of arrows we obtain \(H^1(G,M)\), and the automorphisms of the identity arrow form \(H^0(G,M)\). For instance let \(C_2\) act on \(C_3\) by inversion, as in the computation of GPT-6 Astra for cote~103, scans~15--16. Compare the same action for cote~135, scans~19--20 \cite[\S6.1]{AstraPicardFollowup}. A crossed homomorphism can send the generator to any of the three elements, since \(xx^{-1}=1\). All three are principal since squaring permutes \(C_3\). The classes of objects, when nonempty, form a torsor under \(H^2(G,M)\). In fact multiplication of \(z,a,b\) by the corresponding data for \(c=1\) gives the action in all three degrees. Division recovers the difference, including on arrows. This is the Picard \(2\)-category of \(M\)-gerbes on the classifying topos of \(G\) acting on realizations of the band.

To see the last identification, use the cover by the regular \(G\)-set. Its slice is the category of sets, and the nerve of the cover has successive indices \(g,(g,h),(g,h,k),\ldots\). Choose an object of the pulled back gerbe and identify its automorphism group with \(F\) in the prescribed band. In the descent data the isomorphisms from the translate by \(g\) of this object to the object form \(E_g\). Composition with a translated isomorphism, using the descent constraint, gives the products above. Conversely the bitorsors give transition equivalences of the torsor gerbe by tensor product. The multiplication maps give their coherence isomorphisms, and associativity is precisely descent on triples. These constructions are inverse by descent of stacks. For a band-preserving equivalence choose an identification of its value at the chosen object with the target object. The induced map on \(F\) is inner, so the identification can be adjusted to induce the identity. This gives an isomorphism of extensions. A transformation between two such equivalences is determined by its component there, since locally every object is isomorphic to that one. Naturality on \(F\) makes the component central and compatibility on the overlaps gives exactly \(T'=\operatorname{Inn}(b)T\). This proves the equivalence on the categories of arrows as well. Taking the abelian band \(M\) with its given action yields the case \(c=1\) used above. Compare Breen \cite[\S6.2, p.~114]{Breen1994} and Proposition~\ref{prop:vi4-band-gerbes} below.

\phantomsection\label{vi3-kernel-realization}\noindent\textit{Realizing an arbitrary class.}
On the same sheet Grothendieck asks how the realization of every class by a kernel fits into the general picture. In the opening construction he has substituted Gr-category for Picard category. The parenthesis at the end still says Picard. For arbitrary \((G,M)\) the classification in question is that of Gr-categories with the two invariants identified. Indeed the components of a Picard category must commute, whereas \(G\) here can even be nonabelian.

Mac~Lane \cite[Ch.~IV, p.~129]{MacLaneHomology} attributes the unrestricted result to Eilenberg and Mac~Lane \cite{EilenbergMacLane1947}. As GPT-6 Astra observed for cote~135, scan~11 \cite[\S6.1]{AstraPicardFollowup}, Mac~Lane excludes the cyclic group of order two from the statement of his Theorem~9.2. Here is the construction of \cite[Ch.~IV, pp.~129--131]{MacLaneHomology} with a reduction that covers this case too. Take a normalized cocycle \(k\) representing the given class in \(H^3(G,M)\), written multiplicatively. Use a group \(H\) of order greater than two and maps
\[
 G\xrightarrow{s}H\xrightarrow{r}G,\qquad rs=\id.
\]
One may always use \(H=G\times C_3\), or simply \(G\) when it is large enough. Pull the module and cocycle back by \(r\), keeping their names.

Let \(F\) be the direct product of \(M\) with the free group on symbols \(x_{g,h}\) for \(g,h\in H\) both different from \(1\). Put \(x_{1,h}=x_{g,1}=1\). There are at least two generators, so \(Z(F)=M\). Indeed a reduced word commuting with a generator is a power of it, as one sees by removing the terminal power of that generator before conjugating it. Two different generators have no common nonidentity power. Define \(\theta_g\) on \(M\) by the action of \(g\) and on the free generators by
\[
 \theta_g(x_{h,t})=k(g,h,t)\,x_{g,h}x_{gh,t}x_{g,ht}^{-1}.
\]
These prescriptions give endomorphisms since \(M\) is central. Normalization makes the formula valid also for the omitted symbols and gives \(\theta_1=\id\). In \(\theta_g\theta_h(x_{u,v})\) the central factor is
\[
 {}^{g}k(h,u,v)\,k(g,h,u)\,k(g,hu,v)\,k(g,h,uv)^{-1}=k(gh,u,v).
\]
The remaining word reduces to \(x_{g,h}x_{gh,u}x_{ghu,v}x_{gh,uv}^{-1}x_{g,h}^{-1}\). Thus
\(\theta_g\theta_h=\operatorname{Inn}(x_{g,h})\theta_{gh}\), also on \(M\). Taking \(h=g^{-1}\) in both orders proves that \(\theta_g\) is invertible. Its outer class therefore gives a homomorphism on \(H\), and the defining formula for \(\theta_g\) is exactly~\eqref{eq:vi3-mac-lane-cocycle} with \(f(g,h)=x_{g,h}\) and \(c=k\). Restriction along \(s\) gives the original action and cocycle. By Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(a)} every Gr-category is consequently equivalent, with the given invariants, to one of the form~\(\mathcal P(\psi)\).

\subsection*{Invertible bimodules}

Let \(\mathcal O\) be a sheaf of rings on a topos, not necessarily commutative. In the \emph{Esquisse} the bitorsors under the sheaf of groups \(\mathcal O^\times\) are interpreted as invertible \(\mathcal O\)-bimodules \cite[cote~103, scan~3]{GrothCote103}, \cite[cote~135, scan~41]{GrothCote135}. If \(\mathcal O\) is commutative and the left and the right actions agree, this is the usual correspondence between torsors under \(\mathcal O^\times\) and invertible modules. In general let \(L\) be an invertible bimodule that is locally isomorphic to \(\mathcal O\) as a left module. For a local basis \(e\) one has \(ea=\alpha(a)e\) with an automorphism \(\alpha\) of the ring~\(\mathcal O\), because the right multiplications are all the endomorphisms of the left module~\(L\). So \(e\) is also a basis for the right module, and the local bases form a bitorsor \(P(L)\) under~\(\mathcal O^\times\).

\begin{correction}\label{corr:vi3-bitorsor-bimodules}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In general the functor \(P\) is not an equivalence. The bitorsor \(\F_5^\times\) with the right action \(u\cdot x=ux^{-1}\) does not come from a bimodule over~\(\F_5\). For the ring \(\F_2[t]\) let \(L\) be the bimodule \(\F_2[t]\) on which \(t\) acts from the right as \(t+1\). It is not isomorphic to the bimodule \(\F_2[t]\), but the two bitorsors are isomorphic.
\item Suppose that the sheaf of rings \(\mathcal O\) is locally generated by its units. This is so, for example, if \(\mathcal O\) is a sheaf of local rings. Then \(P\) is fully faithful. A bitorsor \(Q\) is isomorphic to some \(P(L)\) if and only if for the local sections \(q\) of \(Q\) the automorphism \(x\mapsto qxq^{-1}\) of \(\mathcal O^\times\) extends locally to an automorphism of the ring~\(\mathcal O\).
\end{enumerate}
\end{correction}

\begin{proof}
(a) For a local section \(q\) of \(P(L)\) the automorphism \(x\mapsto qxq^{-1}\) of \(\mathcal O^\times\) is the restriction of an automorphism of the ring. The field \(\F_5\) has only the identity, and \(x\mapsto x^{-1}\) is not the identity on \(\F_5^\times\). The ring \(\F_2[t]\) has only the unit~\(1\), so there is only one bitorsor. An isomorphism from \(\F_2[t]\) to \(L\) would take \(1\) to a basis, that is, to~\(1\). But \(t\cdot1=1\cdot t\) holds in \(\F_2[t]\) and not in~\(L\).

(b) An automorphism of the ring is now determined by its values on the units. So an isomorphism \(P(L)\to P(L')\) takes a local basis \(e\) of \(L\) to a basis \(e'\) of \(L'\) with the same~\(\alpha\), and \(ae\mapsto ae'\) is an isomorphism of bimodules. It is the only one that takes \(e\) to~\(e'\), so these isomorphisms agree where they are both defined. If \(Q\) has the property in the statement, it comes locally from bimodules, and because \(P\) is fully faithful they can be glued. In a local ring \(a\) or \(1-a\) is a unit, and so every element is a sum of units.
\end{proof}

For the Gr-category of the invertible bimodules of a ring \(\Lambda\) it is said on \cite[cote~103, scan~4]{GrothCote103} that the invariant \(k(\mathcal C)\) seems to be new. Its restriction to the outer automorphisms of \(\Lambda\) was known. Let \(Q\to\operatorname{Out}(\Lambda)\) be a homomorphism of groups, choose automorphisms \(\theta_q\) of \(\Lambda\) in the given classes, and units \(f(p,q)\) such that \(\theta_p\theta_q\) is the composite of \(\theta_{pq}\) with the conjugation by \(f(p,q)\). The bimodules \(\Lambda_{\theta_q}\) are defined like the bitorsors~\(F_\alpha\). With them the computation in the proof of Proposition~\ref{prop:vi3-bitorsor-kernel} remains the same, and \eqref{eq:vi3-mac-lane-cocycle} defines a cocycle \(c\) with values in the units of the center of~\(\Lambda\). For simple algebras and a group of automorphisms of the center this is the cocycle that Teichm\"uller found in 1940 \cite{Teichmueller1940}. Eilenberg and Mac~Lane studied it in 1948 \cite{EilenbergMacLane1948Galois}, and Huebschmann treats it for arbitrary algebras \cite{Huebschmann2018Normality}.

\section{Picard categories}
\label{sec:vi3-picard-categories}

A \emph{Picard category} is a Gr-category \(\mathcal C\) with a symmetry, that is, with natural isomorphisms \(c_{X,Y}\colon X\otimes Y\to Y\otimes X\) that satisfy the hexagon axiom and \(c_{Y,X}\,c_{X,Y}=\id\) \cite[cote~103, scan~4]{GrothCote103}. Then \(\pi_0(\mathcal C)\) is commutative and acts trivially on \(\pi_1(\mathcal C)\). The symmetry of \(X\otimes X\) is an element \(s(X)\) of \(\pi_1(\mathcal C)\). It satisfies \(2s(X)=0\), and the hexagon axiom gives \(s(X\otimes Y)=s(X)+s(Y)\). So one has a homomorphism
\[
  s\colon\pi_0(\mathcal C)\longrightarrow{}_2\pi_1(\mathcal C)
\]
to the group of the elements \(u\) with \(2u=0\). If \(s=0\), the Picard category is called \emph{strict} \cite[Expos\'e~XVIII, D\'efinition~1.4.2]{DeligneSGA4XVIII}.

A Picard category \(\mathcal C\) defines a connective spectrum with the homotopy groups \(\pi_0(\mathcal C)\) and \(\pi_1(\mathcal C)\). In this way the Picard categories are the same as the spectra whose homotopy groups vanish outside the degrees \(0\) and~\(1\) \cite[Theorem~1.5]{JohnsonOsorno2012}, \cite[Remark~5.2.6.26]{LurieHA}. The free Picard category with one generator corresponds to the sphere spectrum \(\mathbb S\) without its homotopy groups above degree~\(1\) \cite[Propositions~3.1 and~3.3]{JohnsonOsorno2012}. It has the groups \(\Z\) and \(\Z/2\), and \(s\) is not zero, because the symmetry of two copies of the generator is an odd permutation. So in every Picard category \(s\) is the multiplication by the element \(\eta\neq0\) of~\(\pi_1(\mathbb S)\).

The next lemma contains all the homotopy theory that we need. We state it for sheaves, since we use it again in Section~\ref{sec:vi3-picard-stacks}. For an abelian sheaf \(M\) let \(HM\) be the sheaf of spectra with \(M\) as its only homotopy sheaf, in degree~\(0\), and let \(\Z^{\mathrm{st}}(M)=\Z\otimes HM\) be the complex of its integral chains. It is the direct limit of the complexes of reduced chains of the Eilenberg--Mac~Lane spaces \(K(M,m)\), shifted by~\(m\).

\begin{lemma}\label{lem:vi3-chains-of-hm}
Let \(M\) and \(N\) be abelian groups, or abelian sheaves on a topos.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The first homology sheaves of \(\Z^{\mathrm{st}}(M)\) are \(H_0=M\), \(H_1=0\) and \(H_2=M/2M\).
\item Let \([HM,\Sigma^iHN]\) be the group of homotopy classes of maps. It is \(\Hom(M,N)\) for \(i=0\) and \(\Ext^1(M,N)\) for \(i=1\), and for \(i=2\) there is an exact sequence
\begin{equation}\label{eq:vi3-picard-obstruction-seq}
  0\longrightarrow\Ext^2(M,N)\longrightarrow[HM,\Sigma^2HN]\longrightarrow\Hom(M/2M,N)\longrightarrow\Ext^3(M,N).
\end{equation}
\end{enumerate}
\end{lemma}

\sourcecredit{The groups in~\textup{(a)} are due to Eilenberg and Mac~Lane; see the introduction of \cite{JohnsonOsorno2012}, and \cite[Remarque~(3.2)~a), p.~75]{Breen1978} for sheaves.}

\begin{proof}
(a) Let \(\mathbb S_{\ge1}\) be the fiber of \(\mathbb S\to\Z\). Its first homotopy group is \(\pi_1(\mathbb S)=\Z/2\). So \(\mathbb S_{\ge1}\otimes HM\) has no homotopy sheaves in degrees \(\le0\), and in degree~\(1\) it has \(\Z/2\otimes M\). The fiber sequence \(\mathbb S_{\ge1}\otimes HM\to HM\to\Z\otimes HM\) gives the assertion, because \(HM\) has no homotopy sheaf in positive degrees.

(b) Since \(HN\) is a module over~\(\Z\), the maps \(HM\to\Sigma^iHN\) are the morphisms \(\Z^{\mathrm{st}}(M)\to N[i]\) in the derived category. By~(a) there is a distinguished triangle \(K\to\Z^{\mathrm{st}}(M)\to M\to K[1]\) in which \(K\) has no homology in degrees \(\le1\) and \(H_2(K)=M/2M\). The long exact sequence of the groups \(\Ext^i(\ ,N)\) gives the assertion.
\end{proof}

\begin{theorem}\label{thm:vi3-picard-twist}
Let \(M\) and \(N\) be abelian groups.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Grothendieck.)} For every homomorphism \(\sigma\colon M\to{}_2N\) there is an antisymmetric bilinear map \(\varphi\colon M\times M\to N\) with \(\varphi(x,x)=\sigma(x)\) for all~\(x\).
\item \textup{(S\'inh.)} For every homomorphism \(\sigma\colon M\to{}_2N\) there is a Picard category with \(\pi_0=M\), \(\pi_1=N\) and \(s=\sigma\), and it is unique up to equivalence. Let \(\mathcal C\) and \(\mathcal C'\) be Picard categories with the invariants \((M,N,s)\) and \((M',N',s')\). Homomorphisms \(m\colon M\to M'\) and \(n\colon N\to N'\) are induced by a symmetric monoidal functor \(\mathcal C\to\mathcal C'\) if and only if \(ns=s'm\). If this is so, the isomorphism classes of these functors form a torsor under \(\Ext^1(M,N')\), and the automorphism group of each of them is \(\Hom(M,N')\).
\item \textup{(Grothendieck.)} Let \(\mathcal C\) be a Gr-category with \(\pi_0=M\) and \(\pi_1=N\), and let the action of \(M\) on \(N\) be trivial. There is a symmetry on \(\mathcal C\) if and only if \(k(\mathcal C)=0\) in \(H^3(M,N)\). If this is so, the symmetries form a torsor under the group of the antisymmetric bilinear maps \(\varphi\colon M\times M\to N\). If one multiplies a symmetry by~\(\varphi\), then \(\varphi(x,x)\) is added to \(s(x)\). One can always reach \(s=0\) in this way, and the symmetries with \(s=0\) form a torsor under the group of the alternating maps, for which \(\varphi(x,x)=0\).
\end{enumerate}
\end{theorem}

\sourcecredit{Part~\textup{(a)} is the lemma on \cite[cote~135, scan~5]{GrothCote135}, and part~\textup{(c)} is on scans~3, 5 and~13. The classification in part~\textup{(b)} is the theorem of S\'inh \cite[Ch.~II, \S 3.2, Propositions~3.59 and~3.73]{Sinh1975Thesis}, announced on \cite[cote~103, scan~5]{GrothCote103} and \cite[cote~135, scans~43, 52--53]{GrothCote135}. She states the existence for all \(\sigma\) if \(M\) is free; by~\textup{(a)} it holds for every~\(M\). The functors are on \cite[cote~135, scans~12--14]{GrothCote135}; see also \cite[Theorem~2.4]{Szegedy2023}. For strict Picard categories see Deligne \cite[Expos\'e~XVIII, 1.4]{DeligneSGA4XVIII}; compare also \cite[Theorem~2.2 and Corollary~2.8]{JohnsonOsorno2012}.}

\begin{proof}
(a) The homomorphism \(\sigma\) is defined on the vector space \(M/2M\) over~\(\F_2\). Let \((e_i)\) be a basis, and let \(\varphi\colon M/2M\times M/2M\to{}_2N\) be the bilinear map with \(\varphi(e_i,e_i)=\sigma(e_i)\) and \(\varphi(e_i,e_j)=0\) for \(i\neq j\). It is symmetric, and because of \(2\varphi=0\) it is antisymmetric. For \(x=\sum_ix_ie_i\) with \(x_i\in\F_2\) one has \(\varphi(x,x)=\sum_ix_i^2\sigma(e_i)=\sum_ix_i\sigma(e_i)=\sigma(x)\).

(b) A spectrum whose only homotopy groups are \(\pi_0=M\) and \(\pi_1=N\) is the fiber of a map \(\kappa\colon HM\to\Sigma^2HN\). For abelian groups \(\Ext^2\) and \(\Ext^3\) are zero. So by Lemma~\ref{lem:vi3-chains-of-hm} the class of \(\kappa\) is an element of \(\Hom(M/2M,N)\), and every element occurs. This element is~\(s\). Indeed, both are compatible with functors, so it is enough to compare them for the free Picard category with one generator. There both are elements of \(\Hom(\Z/2,\Z/2)\), and none of them is zero: if \(\kappa\) were zero, the spectrum would be a sum of \(H\Z\) and \(\Sigma H\Z/2\), and \(\eta\) would act as zero.

The functors \(\mathcal C\to\mathcal C'\) that induce \(m\) and \(n\) are the homotopies between the two maps \(n\kappa\) and \(\kappa'm\) from \(HM\) to \(\Sigma^2HN'\). They exist if and only if \(ns=s'm\). Then the space of these homotopies is a torsor under the space of the maps \(HM\to\Sigma HN'\), and by the lemma the homotopy groups of the latter are \(\Ext^1(M,N')\) and \(\Hom(M,N')\).

(c) Let \(c\) and \(c'\) be symmetries on \(\mathcal C\). They differ by a function \(\varphi\) on \(M\times M\) with values in~\(N\). The hexagon axiom for both says that \(\varphi\) is bilinear, and \(c'_{Y,X}\,c'_{X,Y}=\id\) says that it is antisymmetric. Conversely, one can multiply a symmetry by every such~\(\varphi\). If \(\mathcal C\) has a symmetry with the homomorphism~\(s\), we take the \(\varphi\) of~(a) for \(\sigma=s\) and obtain a symmetry for which the homomorphism is \(2s=0\). By~(b) the category is then equivalent to the one with the objects~\(M\), the automorphism groups \(N\), and identities as associativity and symmetry. So \(k(\mathcal C)=0\). Conversely, if \(k(\mathcal C)=0\), then \(\mathcal C\) is equivalent to this category by Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(a)}, and it has a symmetry.
\end{proof}

So every Picard category becomes strict if one changes only its symmetry, and as a Gr-category it is trivial. This is the corollary on scan~5. He builds the general Picard category in this way. For a Picard category~\(\mathcal C\), a commutative group \(\Gamma\) and an antisymmetric bilinear map \(\varphi\colon\Gamma\times\Gamma\to\pi_1(\mathcal C)\) he denotes by \(\Gamma\overset{\varphi}{\times}\mathcal C\) the product of \(\Gamma\) and~\(\mathcal C\) with the symmetry multiplied by~\(\varphi\) \cite[cote~135, scans~3--5]{GrothCote135}. By the theorem every Picard category with the invariants \((M,N,s)\) has the form \(M\overset{\varphi}{\times}BN\), where \(BN\) has one object with the automorphism group~\(N\).

\begin{example}[Graded lines]\label{ex:vi3-graded-lines}
On \cite[cote~135, scan~33]{GrothCote135} there is a ``typical'' Picard category that is not strict. Let \(A\) be a commutative ring with \(2\neq0\). The objects are the free \(A\)-modules of rank~\(1\) with a degree in \(\Z/2\) and with a basis element that is given up to its sign. The arrows are the isomorphisms that respect these data. The symmetry is \(x\otimes y\mapsto(-1)^{pq}\,y\otimes x\) for elements of the degrees \(p\) and~\(q\), after Koszul. Here \(\pi_0=\Z/2\), \(\pi_1=\{1,-1\}\), and \(s\) is the isomorphism between them. The category is \(\Z/2\overset{\varphi}{\times}\mathcal C\), where \(\mathcal C\) is the category of torsors under \(\{1,-1\}\) and \(\varphi(p,q)=(-1)^{pq}\).
\end{example}

\begin{remark}\label{rem:vi3-functors-and-invariants}
On \cite[cote~135, scan~14]{GrothCote135} it is first said that two symmetric monoidal functors \(\mathcal C\to\mathcal C'\) are isomorphic if and only if they induce the same homomorphisms \(m\) and~\(n\). A few lines later he reconsiders the assertion and gives the torsor of part~(b). This second statement is right. The first one holds if and only if \(\Ext^1(M,N')=0\). For example, let \(\mathcal C=\mathcal C'\) be the strict Picard category with \(\pi_0=\pi_1=\Z/2\) and trivial associativity. The functors \(\mathcal C\to\mathcal C\) that induce the identity on \(\pi_0\) and~\(\pi_1\) form two classes, since \(\Ext^1(\Z/2,\Z/2)=\Z/2\). So the category of the triples \((M,N,s)\) is not the quotient of the \(2\)-category of the Picard categories by its \(2\)-arrows.
\end{remark}

\subsection*{The \texorpdfstring{\(2\)}{2}-category of the Picard categories}

Deligne describes the \(2\)-category of the strict Picard categories by means of the derived category of abelian groups. They correspond to the complexes \(K\) with \(H_i(K)=0\) for \(i\neq0,1\) \cite[Expos\'e~XVIII, 1.4]{DeligneSGA4XVIII}. In the \emph{Esquisse} it is asked for a similar description of all Picard categories, and also of the Gr-categories \cite[cote~103, scan~5]{GrothCote103}. For the Picard categories one has to replace the complexes by spectra, and for the Gr-categories by pointed connected spaces. A strict Picard category is a spectrum of this kind that is a module over~\(\Z\). By Lemma~\ref{lem:vi3-chains-of-hm} the homology of \(\Z\otimes\Z\) is zero in degree~\(1\). It follows that the symmetric monoidal functors between strict Picard categories are the same as the morphisms of complexes in the derived category, which is Deligne's result.

If one drops the condition \(c_{Y,X}\,c_{X,Y}=\id\), one obtains the braided Gr-categories of Joyal and Street \cite{JoyalStreet1993}. They correspond to the pointed spaces with homotopy groups in the degrees \(2\) and \(3\) only, and \(X\mapsto c_{X,X}\) is now a quadratic map from \(\pi_0\) to~\(\pi_1\). Part~(c) of the theorem becomes false. For \(\pi_0=\Z/2\) and \(\pi_1=\Z/4\), and the quadratic map that takes the generator to~\(1\), the two hexagon axioms give \(f(1,1,1)=2\) for the associativity. This cocycle is not a coboundary.

\subsection*{The complexes of S\'inh}

In the thesis the Picard categories are classified with the help of two complexes of free abelian groups \cite[Ch.~II, \S 3.2]{Sinh1975Thesis}, \cite[cote~135, scans~52--53]{GrothCote135}. For an abelian group \(M\) let \({}'L(M)\) be the complex with the groups
\[
  \Z[M],\qquad \Z[M^2],\qquad \Z[M^3]\oplus\Z[M^2],\qquad \Z[M^4]\oplus\Z[M^3]\oplus\Z[M^2]
\]
in the degrees \(0\), \(1\), \(2\), \(3\). The differential is
\begin{align*}
  d[x,y]&=[y]-[x+y]+[x] && \text{in degree \(1\)},\\
  d[x,y,z]&=[y,z]-[x+y,z]+[x,y+z]-[x,y],\\
  d[x,y]&=[x,y]-[y,x] && \text{in degree \(2\)},\\
  d[x,y,z,t]&=[y,z,t]-[x+y,z,t]+[x,y+z,t]-[x,y,z+t]+[x,y,z],\\
  d[x,y,z]&=[x,y,z]-[x,z,y]+[z,x,y]-[y,z]+[x+y,z]-[x,z],\\
  d[x,y]&=[x,y]+[y,x] && \text{in degree \(3\)}.
\end{align*}
The complex \(L(M)\) has one more summand \(\Z[M]\) in degree~\(3\), with \(d[x]=[x,x]\).

\begin{proposition}\label{prop:vi3-sinh-complexes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The classes of \(H^2(\Hom({}'L(M),N))\) correspond to the Picard categories with \(\pi_0=M\) and \(\pi_1=N\), and the classes of \(H^2(\Hom(L(M),N))\) to the strict ones. The first group is \(\Hom(M/2M,N)\), and the second one is zero.
\item For both complexes one has \(H_0=M\) and \(H_1=0\). Moreover \(H_2(L(M))=0\), and \(H_2({}'L(M))=M/2M\) is generated by the classes of the elements \([x,x]\).
\end{enumerate}
\end{proposition}

\sourcecredit{The correspondence in~\textup{(a)} and the exactness of \(L(M)\) are in \cite[Ch.~II, \S 3.2, Propositions~3.59, 3.60, 3.65, 3.69]{Sinh1975Thesis}. On \cite[cote~135, scan~53]{GrothCote135} Grothendieck writes in the margin that \(H^2(\Hom({}'L(M),N))\) should be determined.}

\begin{proof}
(a) A homomorphism from the group in degree~\(2\) to \(N\) is a pair of functions \(\alpha(x,y,z)\) and \(\beta(x,y)\). We take them as associativity and symmetry on the category with the objects~\(M\) and the automorphism groups~\(N\), where the associativity now goes from \(x\otimes(y\otimes z)\) to \((x\otimes y)\otimes z\). The three kinds of generators of \({}'L_3(M)\) give the pentagon axiom, the hexagon axiom, and \(c_{Y,X}\,c_{X,Y}=\id\). Every Picard category with \(\pi_0=M\) and \(\pi_1=N\) is equivalent to one of this form. The pairs that come from degree~\(1\) are those for which the category is equivalent to the one with \(\alpha=\beta=0\). So we obtain the group of all classes, and Theorem~\ref{thm:vi3-picard-twist}\textup{(b)} gives the isomorphism with \(\Hom(M/2M,N)\), which takes \((\alpha,\beta)\) to \(x\mapsto\beta(x,x)\). The additional generators \([x]\) of \(L_3(M)\) give the condition \(\beta(x,x)=0\).

(b) By the formula for \(d\) in degree~\(1\) one has \(H_0=M\). For both complexes \(H^1(\Hom(\ ,N))\) is the group of the symmetric \(2\)-cocycles modulo coboundaries, that is, \(\Ext^1(M,N)\), and this identification is the natural map \(\Ext^1(H_0,N)\to H^1(\Hom(\ ,N))\). The groups are free. So the universal coefficient theorem gives \(\Hom(H_1,N)=0\) for all~\(N\), hence \(H_1=0\), and then \(\Hom(H_2,N)=H^2(\Hom(\ ,N))\) for all~\(N\). With~(a) this determines~\(H_2\).
\end{proof}

So \({}'L(M)\) has the same homology groups as the complex \(\Z^{\mathrm{st}}(M)\) of Lemma~\ref{lem:vi3-chains-of-hm} in the degrees \(\le2\), and \(L(M)\) the same as~\(M\).

\section{Products of finite families and the sign of an invertible object}\label{sec:vi3-finite-families}

The product of a finite family of numbers does not depend on an order of the factors. In a symmetric monoidal category one would like to form the product \(\bigotimes_{i\in I}L_i\) of a finite family of objects in the same way. This is possible, but the product is determined only up to canonical isomorphisms, and these can hide a sign. If \(L\) is a graded line of odd degree, the exchange of the two factors of \(L\otimes L\) is multiplication by \(-1\). For determinants of complexes such signs are a well-known difficulty. Knudsen and Mumford describe a sign difficulty they resolved with the sign rule of Koszul, on the advice of Grothendieck \cite[p.~19]{KnudsenMumford1976}.

On four pages of cote~161-1 \cite[scans~10--13]{GrothCote161-1} Grothendieck treats these facts in an arbitrary symmetric monoidal category \(C\). He defines the product of a finite family by a universal property. He describes how factors cancel that are paired with each other. To an invertible object \(L\) he attaches an element \(\varepsilon(L)\) of \(\Aut(1)\) with \(\varepsilon(L)^2=1\). The permutations of the factors of \(L\otimes\dots\otimes L\) act through this element. If \(C\) is a Picard category, this is the element \(s(L)\) of Section~\ref{sec:vi3-picard-categories}. The pages end with a question about two isomorphisms \(L'\otimes L\cong1\), where \(L'\) is an inverse of \(L\). They differ by \(\varepsilon(L)\).

We write \(c_{X,Y}\colon X\otimes Y\to Y\otimes X\) for the symmetry of \(C\) and \(1\) for the unit object. A symmetric monoidal functor \(F\) comes with isomorphisms \(F(X)\otimes F(Y)\cong F(X\otimes Y)\) and \(1\cong F(1)\) that are compatible with the associativity, commutativity and unit isomorphisms.

\subsection*{The free symmetric monoidal category}

For a category \(A\) let \(\Phi(A)\) be the category of the finite families \((x_i)_{i\in I}\) of objects of \(A\). A morphism from \((x_i)_{i\in I}\) to \((y_j)_{j\in J}\) consists of a bijection \(\tau\colon I\to J\) and of morphisms \(f_i\colon x_i\to y_{\tau(i)}\) of \(A\). With the disjoint union of families as product, \(\Phi(A)\) is a symmetric monoidal category. Its unit object is the empty family. We identify \(A\) with the full subcategory of the families with one element.

\begin{theorem}\label{thm:vi3-free-symmetric}
  Let \(C\) be a symmetric monoidal category. The restriction to \(A\) is an equivalence from the category of symmetric monoidal functors \(\Phi(A)\to C\) to the category of functors \(A\to C\).
\end{theorem}
\sourcecredit{\cite[cote~161-1, scan~10, Proposition]{GrothCote161-1}, without proof. When \(A\) has one object and one morphism, \(\Phi(A)\) is the category of finite sets and bijections. That this is the free symmetric monoidal category on one object is due to Kelly; see Joyal and Street \cite[\S\,4]{JoyalStreet1986}.}

On scan~10 the components \(f_i\) are supposed to be isomorphisms. Then \(\Phi(A)\) contains only the isomorphisms of \(A\), and the statement holds when \(A\) is a groupoid. In general one has to admit all morphisms.

\begin{proof}
  We use the coherence theorem of Mac~Lane \cite[Theorems~4.2 and~5.1]{MacLane1963}. Consider products of the variables \(X_1,\dots,X_n\), each of which occurs once, in any order, with any brackets and with additional factors~\(1\). Two isomorphisms between such products that are composed of associativity, commutativity and unit isomorphisms are equal.

  Let \(F\colon A\to C\) be a functor, and let \(\xi=(x_i)_{i\in I}\) be a finite family. Every total order \(i_1<\dots<i_n\) on \(I\) gives a product \(F(x_{i_1})\otimes\dots\otimes F(x_{i_n})\), with the brackets from the left. By the theorem the products for different orders are connected by a transitive system of isomorphisms. We choose one order on every finite set, and let \(\widehat F(\xi)\) be the corresponding product. Let \((\tau,(f_i))\) be a morphism from \(\xi\) to \(\eta\). An order on \(I\) defines an order on \(J\), and \(\bigotimes F(f_i)\) is a morphism between the products for these orders. The resulting morphism \(\widehat F(\xi)\to\widehat F(\eta)\) does not depend on the order, because the isomorphisms between the products are functorial. So \(\widehat F\) is a functor. For two families \(\xi\), \(\eta\) with ordered index sets the associativity gives an isomorphism \(\widehat F(\xi)\otimes\widehat F(\eta)\cong\widehat F(\xi\otimes\eta)\). By the theorem it does not depend on the orders, and it is compatible with associativity, commutativity and unit. So \(\widehat F\) is a symmetric monoidal functor, and its restriction to \(A\) is \(F\).

  Let \(G\), \(G'\) be symmetric monoidal functors from \(\Phi(A)\) to \(C\), and let \(t\) be a morphism between their restrictions to \(A\). In \(\Phi(A)\) a family \(\xi\) with an ordered index set is the product of its members. So \(G(\xi)\cong G(x_{i_1})\otimes\dots\otimes G(x_{i_n})\), and similarly for \(G'\). A morphism of symmetric monoidal functors \(T\colon G\to G'\) that extends \(t\) is therefore given on \(\xi\) by \(t(x_{i_1})\otimes\dots\otimes t(x_{i_n})\). So there is at most one. Conversely, we can define \(T\) by this formula. If the order is changed, the isomorphisms for \(G\) and \(G'\) change by isomorphisms that are composed of associativity and commutativity isomorphisms of \(C\), and the products of the \(t(x_i)\) are compatible with these. So \(T\) is well defined, and it is compatible with all morphisms of \(\Phi(A)\) and with products.
\end{proof}

\begin{corollary}[The product of a finite family]\label{cor:vi3-product-of-family}
  There are a symmetric monoidal functor \(\Pi\colon\Phi(C)\to C\) and an isomorphism between its restriction to \(C\) and the identity. The pair is unique up to a unique isomorphism.
\end{corollary}
\sourcecredit{\cite[cote~161-1, scans~10--11, Corollaire]{GrothCote161-1}.}

The object \(\Pi((L_i)_{i\in I})\) is called the \emph{product} of the family, and we write \(\bigotimes_{i\in I}L_i\) for it. Every total order \(i_1<\dots<i_n\) on \(I\) gives an isomorphism with \(L_{i_1}\otimes\dots\otimes L_{i_n}\).

In \(\Phi(C)\) the product of a finite family of objects \(\xi_j=(L_i)_{i\in I_j}\), \(j\in J\), is the family of all \(L_i\), as he observes. As \(\Pi\) commutes with products, we obtain for every map \(\pi\colon I\to J\) of finite sets, with the fibers \(I_j=\pi^{-1}(j)\), an isomorphism
\begin{equation}\label{eq:vi3-associativity-of-families}
  \bigotimes_{i\in I}L_i\;\cong\;\bigotimes_{j\in J}\Bigl(\,\bigotimes_{i\in I_j}L_i\Bigr).
\end{equation}
It is functorial. For two maps \(I\to J\to K\) the two ways from \(\bigotimes_{i\in I}L_i\) to the threefold product over \(K\), the \(J_k\) and the \(I_j\) agree.

\begin{correction}[Scan 11]\label{corr:vi3-unordered-products}
  Let \(C\) be a category with a functor \(\otimes\colon C\times C\to C\). He states that a symmetric monoidal structure with this product is the same as a functor \(\Pi\colon\Phi(C)\to C\) which is the identity on \(C\) and is given by \(\otimes\) on families with two elements. Such a functor contains no associativity. A deleted clause would also have required an isomorphism \(\Pi(X\otimes Y)\simeq\Pi(X)\otimes\Pi(Y)\). For example, let \(C\) be a set with a commutative operation that is not associative, regarded as a category with only identities, and let \(\Pi\) be constant on the families whose number of elements is not \(1\) or~\(2\).

  The statement becomes true if one also gives the isomorphisms~\eqref{eq:vi3-associativity-of-families}. They have to be functorial, they have to be identities if \(I\) and \(J\) have one element, they have to be given by \(\Pi\) if \(\pi\) is bijective, and they have to satisfy the condition for two maps \(I\to J\to K\).
\end{correction}
\sourcecredit{The second part is in Deligne and Milne \cite[Proposition~1.5 and the remarks after it]{DeligneMilne1982}.}

\begin{proof}
  For a symmetric monoidal category the data were constructed above. Conversely, let \(\Pi\) and the isomorphisms~\eqref{eq:vi3-associativity-of-families} be given, and let \(1\) be the product of the empty family. The two increasing surjections \(\{1,2,3\}\to\{1,2\}\) give isomorphisms
  \[
    X\otimes(Y\otimes Z)\;\cong\;\Pi(X,Y,Z)\;\cong\;(X\otimes Y)\otimes Z .
  \]
  The exchange of the elements of \(\{1,2\}\) gives \(X\otimes Y\cong Y\otimes X\), and the two maps \(\{1\}\to\{1,2\}\) give \(X\cong X\otimes1\) and \(X\cong1\otimes X\). In the diagrams that have to commute every vertex is a repeated product of certain objects \(X_1,\dots,X_n\) and of factors~\(1\). By~\eqref{eq:vi3-associativity-of-families} it is isomorphic to \(\Pi(X_1,\dots,X_n)\), and by the condition for \(I\to J\to K\) this isomorphism is compatible with the edges of the diagrams. So the diagrams commute. The isomorphisms~\eqref{eq:vi3-associativity-of-families} for maps \(I\to\{1,2\}\) make \(\Pi\) a symmetric monoidal functor. By Corollary~\ref{cor:vi3-product-of-family} it is the one that belongs to the structure on \(C\).
\end{proof}

\subsection*{Contraction}

Consider a finite family \(\xi=(L_i)_{i\in I}\) and a set \(P\) of disjoint subsets of \(I\) with two elements. For every \(J\in P\) let a morphism \(\gamma_J\colon\bigotimes_{i\in J}L_i\to1\) be given. Here \(J\) has no order, so \(\gamma_J\) can be read as a morphism \(L_j\otimes L_{j'}\to1\) or as a morphism \(L_{j'}\otimes L_j\to1\). He has in mind that the two objects are dual to each other. These data are the objects of a symmetric monoidal category \(\Phi^c(C)\). Its morphisms are the morphisms of \(\Phi(C)\) that respect \(P\) and the \(\gamma_J\). Let \(I_0\) be the set of the indices that do not belong to any \(J\in P\).

\begin{proposition}\label{prop:vi3-contraction}
  The morphisms
  \[
    \bigotimes_{i\in I}L_i\;\cong\;\Bigl(\,\bigotimes_{i\in I_0}L_i\Bigr)\otimes\bigotimes_{J\in P}\Bigl(\,\bigotimes_{i\in J}L_i\Bigr)\longrightarrow\bigotimes_{i\in I_0}L_i
  \]
  given by the \(\gamma_J\) form a morphism of symmetric monoidal functors from \(\Phi^c(C)\) to \(C\).
\end{proposition}
\sourcecredit{\cite[cote~161-1, scan~12]{GrothCote161-1}.}

\begin{proof}
  The first isomorphism is~\eqref{eq:vi3-associativity-of-families} for the map from \(I\) to the disjoint union of \(I_0\) and \(P\) that is the identity on \(I_0\). It is functorial for the morphisms of \(\Phi^c(C)\), and so is the second morphism. For two families the disjoint unions are compatible with these maps, and the condition for \(I\to J\to K\) shows that the morphism for the product is the product of the two morphisms.
\end{proof}

\subsection*{Invertible objects}

An object \(L\) is \emph{invertible} if there are an object \(L'\) and an isomorphism \(L\otimes L'\cong1\). He observes that this relation becomes symmetric if one regards the isomorphism as defined on the product of the family \((L,L')\) without an order. So a pair of inverse objects is given by an isomorphism \(\varphi\) from this product to~\(1\), that is by two isomorphisms
\[
  \varphi_{L,L'}\colon L\otimes L'\to1,\qquad \varphi_{L',L}=\varphi_{L,L'}\circ c_{L',L}\colon L'\otimes L\to1 .
\]
Deligne and Milne define inverses in the same way \cite[\S\,1]{DeligneMilne1982}. On the other hand, there is exactly one isomorphism \(\psi_{L',L}\colon L'\otimes L\to1\) such that the two morphisms
\begin{equation}\label{eq:vi3-two-contractions}
  \varphi_{L,L'}\otimes\id_L\quad\text{and}\quad\id_L\otimes\psi_{L',L}\quad\text{from }L\otimes L'\otimes L\text{ to }L
\end{equation}
are equal, because \(X\mapsto L\otimes X\) is an equivalence. Scan~13 asks how \(\varphi_{L',L}\) compares with \(\psi_{L',L}\).

\begin{proposition}\label{prop:vi3-sign-of-invertible}
  Let \(L\) be an invertible object of \(C\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item There is a unique \(\varepsilon(L)\in\Aut(1)\) such that \(c_{L,L}\) is multiplication by \(\varepsilon(L)\) on \(L\otimes L\), and \(\varepsilon(L)^2=1\). An even permutation of the factors of \(L^{\otimes n}\) acts as the identity, and an odd one as \(\varepsilon(L)\).
    \item Let \(I\) be a set with \(n\) elements, and let \(L_i=L\) for all \(i\in I\). The isomorphisms \(\bigotimes_{i\in I}L_i\cong L^{\otimes n}\) that belong to two total orders on \(I\) are equal if the orders differ by an even permutation, and they differ by \(\varepsilon(L)\) otherwise.
    \item \(\varphi_{L',L}=\varepsilon(L)\,\psi_{L',L}\).
    \item \(\varepsilon(L)\) is the trace of the identity of \(L\), that is, the composite of \(1\cong L\otimes L'\cong L'\otimes L\cong1\) given by \(\varphi_{L,L'}^{-1}\), \(c_{L,L'}\) and \(\psi_{L',L}\).
  \end{enumerate}
\end{proposition}
\sourcecredit{\cite[cote~161-1, scan~13]{GrothCote161-1}; \textup{(c)} answers his question. For~\textup{(d)}, and for the fact that \(\varepsilon\) is multiplicative, see Dugger \cite[Propositions~4.23 and~4.24]{Dugger2014}.}

\begin{proof}
  (a) The functor \(X\mapsto X\otimes L\otimes L\) is an equivalence, so \(\Aut(1)\to\Aut(L\otimes L)\) is bijective. This gives \(\varepsilon(L)\), and \(c_{L,L}^2=\id\) gives \(\varepsilon(L)^2=1\). Every permutation is a product of transpositions of neighbors, and each of these acts as \(\varepsilon(L)\). (b) follows from (a).

  (c) Consider the family \((L_1,L_2,L_3)=(L,L',L)\). We can contract the indices \(1,2\) or the indices \(2,3\) by means of \(\varphi\). This gives two objects of \(\Phi^c(C)\), and the exchange of \(1\) and \(3\) is an isomorphism between them. Under the isomorphism of the product with \(L\otimes L'\otimes L\) the first contraction is \(\varphi_{L,L'}\otimes\id_L\), and the second is \(\id_L\otimes\varphi_{L',L}\). The exchange of \(1\) and \(3\) acts on the product as \(\varepsilon(L)\), since it exchanges the two factors \(L\) in \((L\otimes L)\otimes L'\). By Proposition~\ref{prop:vi3-contraction} contraction is functorial, so
  \[
    \varepsilon(L)\,(\id_L\otimes\varphi_{L',L})=\varphi_{L,L'}\otimes\id_L=\id_L\otimes\psi_{L',L}.
  \]

  (d) By (c), \(\psi_{L',L}\,c_{L,L'}=\varepsilon(L)\,\varphi_{L',L}\,c_{L,L'}=\varepsilon(L)\,\varphi_{L,L'}\). The composite in (d) is the trace because \(\varphi_{L,L'}^{-1}\) and \(\psi_{L',L}\) make \(L'\) the dual of \(L\); this is the equality in~\eqref{eq:vi3-two-contractions}.
\end{proof}

So there is a canonical isomorphism \(\bigotimes_{i\in I}L_i\cong L^{\otimes n}\) in~(b) if \(\varepsilon(L)=1\). Otherwise one has to choose an orientation of \(I\). When \(L\) is not invertible, all \(n!\) isomorphisms can be different, for example when \(L\) is a vector space of dimension at least two. If all objects of \(C\) are invertible and all \(\varepsilon(L)\) are \(1\), even the products \(\bigotimes L_i^{\otimes n_i}\) with positive and negative exponents are defined without ambiguity \cite[XVIII, Lemma~1.4.3]{SGA4}. On scan~13 he uses the name ``cat\'egories de Picard'' for this case; Deligne calls them strictly commutative Picard categories.

\begin{example}\label{ex:vi3-signs}
  (i) For graded modules with the sign rule of Koszul, a line \(L\) of degree \(d\) has \(\varepsilon(L)=(-1)^d\). In the stable homotopy category the sphere \(S^d\) is invertible with \(\varepsilon(S^d)=(-1)^d\).

  (ii) The element \(\varepsilon(L)\) need not be \(1\) or \(-1\). In the stable motivic homotopy category over a field the multiplicative group, with its base point \(1\), defines an invertible object, and its element \(\varepsilon\) appears in the commutation rule for homotopy groups \cite[Section~1.17]{Dugger2014}. Over the real numbers it is different from \(1\) and from \(-1\): the functor of complex points turns the multiplicative group into \(S^1\) and \(\varepsilon\) into \(-1\), and the functor of real points turns them into \(S^0\) and~\(1\).
\end{example}

Suppose that several invertible objects \(L_1,\dots,L_r\) are given with inverses. Then there are many isomorphisms between products of these objects that are composed of the structure isomorphisms of \(C\) and of the isomorphisms \(\varphi\) and \(\psi\). Dugger proved that two of them, from the same product to the same product, are equal if for every \(k\) the number of exchanges of a factor \(L_k\) or \(L_k'\) with a factor \(L_k\) or \(L_k'\) has the same parity in both \cite[Theorem~1.14]{Dugger2014}. So the elements \(\varepsilon(L_k)\) are the only source of ambiguity. For objects that have a dual but need not be invertible, the corresponding question was answered by Kelly and Laplaza. In their description of the free category of this kind a morphism consists of a permutation, of contractions and their duals, and of a number of closed loops, one for each trace that has been formed; see \cite[Section~3]{Dugger2014}.

\section{The enveloping Picard category}
\label{sec:vi3-picard-envelope}

Let \(\mathcal C\) be a symmetric monoidal category and \(S\) a class of objects. The third part of the \emph{Esquisse} is about the universal symmetric monoidal functor \(\mathcal C\to S^{-1}\mathcal C\) that makes the objects of \(S\) invertible \cite[cote~103, scans~5--6]{GrothCote103}, \cite[Ch.~III, \S 4.2]{Sinh1975Thesis}. The construction is called natural, but very long and tedious. If \(\mathcal C\) is a groupoid and \(S\) consists of all objects, \(S^{-1}\mathcal C\) is a Picard category. It is called the enveloping Picard category of~\(\mathcal C\), and its groups \(\pi_0\) and \(\pi_1\) deserve the names \(K_0(\mathcal C)\) and~\(K_1(\mathcal C)\). For the finitely generated projective modules over a ring they are the classical groups. The same result, one reads, holds no doubt for every additive category.

On scan~6 the category \(S^{-1}\mathcal C\) is called a Picard category for every symmetric monoidal category~\(\mathcal C\). With the definition as it was typed on scan~2 this was right. With the words that were added there by hand inverting objects need not suffice. For the application to modules one takes the category of isomorphisms as input, as in the English summary \cite[cote~135, scan~57]{GrothCote135}. For example, let \(\mathcal C\) have only one object, with the monoid \(\mathbb N\) of endomorphisms and with addition as tensor product. The object is invertible, but the category is not a groupoid.

There is a further distinction in the ring example. The English summary on scan~57 says finitely generated modules. The \emph{Esquisse} on 103, scan~6 and S\'inh's thesis \cite[Ch.~III, immediately before Proposition~4.74, p.~201]{Sinh1975Thesis} specify finitely generated \emph{projective} modules. Take \(A=\Z/4\). Every finite \(A\)-module is a sum of copies of \(A\) and \(\Z/2\), with unique multiplicities by the structure theorem for finite abelian groups. The latter summand is not projective, since the quotient \(A\to\Z/2\) has no section. Thus the group for direct sum is \(\Z^2\) for all finite modules and \(\Z\) for the projectives. This already affects \(\pi_0\). The second French copy also specifies projectives \cite[cote~135, scan~44]{GrothCote135}.

Let \(\mathcal C\) be a small symmetric monoidal groupoid. We define \(K_0(\mathcal C)\) as the commutative group with a generator \([X]\) for every object and the relations \([X\otimes Y]=[X]+[Y]\), and \([X]=[Y]\) if \(X\cong Y\). Following Bass (see \cite[Ch.~IV, the text before Corollary~4.8.1]{Weibel2013Kbook}), we define \(K_1(\mathcal C)\) as the commutative group with a generator \([u]\) for every automorphism \(u\) of an object and the relations
\begin{equation}\label{eq:vi3-bass-relations}
  [uv]=[u]+[v],\qquad[wuw^{-1}]=[u],\qquad[u\otimes v]=[u]+[v].
\end{equation}
In the first relation \(u\) and \(v\) are automorphisms of the same object, and in the second \(w\) is an isomorphism to another object.

\begin{proposition}\label{prop:vi3-enveloping-picard}
Let \(\mathcal C\) be a small symmetric monoidal groupoid.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a symmetric monoidal functor from \(\mathcal C\) to a Picard category \(\operatorname{Pic}(\mathcal C)\) that is universal: for every Picard category \(\mathcal G\) the composition with it is an equivalence from the category of symmetric monoidal functors \(\operatorname{Pic}(\mathcal C)\to\mathcal G\) to the category of symmetric monoidal functors \(\mathcal C\to\mathcal G\).
\item One has \(\pi_0(\operatorname{Pic}(\mathcal C))=K_0(\mathcal C)\) and \(\pi_1(\operatorname{Pic}(\mathcal C))=K_1(\mathcal C)\), and \(s([X])=[c_{X,X}]\).
\item If \(\mathcal C\) is the category of finitely generated projective modules over a ring \(A\), with the isomorphisms as arrows and the direct sum as tensor product, one obtains \(K_0(A)\) and \(K_1(A)=\mathrm{GL}(A)/E(A)\), and \(s([A])=[-1]\).
\end{enumerate}
\end{proposition}

\sourcecredit{S\'inh gives an explicit construction of \(\operatorname{Pic}(\mathcal C)\) and proves~\textup{(a)} and~\textup{(c)} \cite[Ch.~III, \S\S 4.1--4.3, Propositions~4.43, 4.56, Definition~4.63 and Propositions~4.74, 4.75]{Sinh1975Thesis}; see \cite[cote~135, scans~53--57]{GrothCote135}. Part~\textup{(b)} confirms the expectation about additive categories on \cite[cote~103, scan~6]{GrothCote103}. Weibel gives the calculation of \(K_1\) under the assumption that translations are faithful \cite[Ch.~IV, Theorem~4.8 and Corollary~4.8.1]{Weibel2013Kbook}. For the calculation by stabilization and conjugation without this assumption compare Lehner \cite[Theorem~6.5 and Example~6.6]{Lehner2026Action}. We give the argument in degree one by homology localization.}

\begin{proof}
(a) The nerve \(N\mathcal C\) is an \(E_\infty\)-space. Its group completion \(K(\mathcal C)\) corresponds to a connective spectrum. By Proposition~\ref{prop:vi2-h-space-of-a-tensor-category} and the discussion following it, its underlying space is \(\Omega B_\otimes\mathcal C\). Take the fundamental groupoid of this space with the induced symmetric monoidal structure for \(\operatorname{Pic}(\mathcal C)\).

The margin on 135, scan~57 asks for the equivalence of categories. The \emph{Esquisse} on 103, scan~6 uses the stronger word \emph{isomorphism}. Here we allow coherent structure isomorphisms on the functors and assert equivalence. Thus we need to keep track of the isomorphisms between functors. For a groupoid \(\mathcal G\), the mapping space into \(N\mathcal G\) is the nerve of the groupoid of functors from the fundamental groupoid of the source into \(\mathcal G\). Apply this fact to the diagrams on finite pointed sets for the two symmetric monoidal structures, as in the proof of \cite[Theorem~1.5]{JohnsonOsorno2012} with the fundamental groupoid. The product identifications express the functor on each power in terms of its value on one factor. The comparison isomorphisms for the fold of two factors and for the empty product give the tensor and unit constraints. Composition and permutation of folds impose associativity, the unit identities and symmetry. Conversely these identities give the comparisons for every pointed map, by tensoring over its fibers. Coherence makes this independent of ordering and bracketing. A path between such maps is therefore a monoidal natural isomorphism, and there is no further choice of higher homotopies since the targets are nerves of groupoids. For a Picard category \(\mathcal G\) the two steps, group completion and passage to the fundamental groupoid, preserve this mapping space into \(N\mathcal G\). This gives the equivalence asserted in (a).

(b) Put \(M=N\mathcal C\) and \(S=\pi_0 M\), written additively. Testing the universal property against discrete abelian groups gives \(\pi_0K(\mathcal C)=S^{\rm gp}=K_0(\mathcal C)\). The fundamental group of the component of the unit is abelian, by interchange of loop composition and multiplication. It is therefore the first integral homology group of this component.

Write \(t_x\) for the class of a point in component \(x\) of \(M\). The symmetry interchanges multiplication on the left and on the right up to homotopy. Hence the \(t_x\) are central in the Pontryagin ring. The group completion theorem of McDuff and Segal \cite[Proposition~1 and Remark~1, p.~279]{McDuffSegal1976Completion}, also \cite[Theorem~1 and Example~2]{Nikolaus2017GroupCompletion}, gives
\[
  H_*(K(\mathcal C),\Z)
  \simeq H_*(M,\Z)[t_x^{-1}\mid x\in S].
\]
Here we use ordinary integral homology. We want degree one and component zero in the grading by \(S^{\rm gp}\).

For \(x\in S\) choose a representative \(X\) and put \(A_x=H_1(\Aut(X),\Z)\), since the component of \(X\) is \(B\Aut(X)\). Multiplication by \(t_y\) sends \(A_x\) to \(A_{x+y}\) by \(u\mapsto u\otimes\id_Y\). The choice of an isomorphism to a representative changes this map before abelianization by conjugation. Thus these are well-defined transition maps. In their indexing category the objects are \(x\in S\) and an arrow \(x\to z\) is a \(y\) with \(x+y=z\). It is filtered. Two objects map to their sum, and parallel arrows from \(x\) are equalized by adding \(x\).

The map from the direct limit to the component in question sends \(a\in A_x\) to \(a/t_x\). To see surjectivity, take a common denominator and decompose the numerator by components. A summand \(b/t_z\) with \(b\in A_w\) has component zero if \(w=z\) in \(S^{\rm gp}\). Then \(w+y=z+y\) in \(S\) for some \(y\). Multiplying above and below by \(t_y\) gives the desired form. For injectivity, \(a/t_x=0\) means \(t_y a=0\) for some \(y\), precisely vanishing at a later object. Thus cancellation in \(S\) and injectivity of translations are both unnecessary.

The direct limit has the first two relations of~\eqref{eq:vi3-bass-relations} and \([u\otimes\id_Y]=[u]\). These imply the third, since \(u\otimes v=(u\otimes\id)(\id\otimes v)\) and the symmetry conjugates \(\id\otimes v\) to \(v\otimes\id\). Conversely, the first relation gives \([\id_Y]=0\), so the third implies stabilization. This identifies the direct limit with \(K_1(\mathcal C)\). Under this identification the symmetry of \(X\) with itself gives \([c_{X,X}]\), since the functor in (a) preserves the symmetry and the fraction translates the automorphism to component zero.

(c) Every finitely generated projective \(P\) has a complement \(Q\) with \(P\oplus Q\simeq A^m\). Send an automorphism \(u\) of \(P\) to the class of \(u\oplus\id_Q\) in the abelianization of \(\mathrm{GL}(A)\). Two choices of basis give conjugate matrices. For a second complement \(Q'\), add \(P\oplus Q'\) to the first free module and \(P\oplus Q\) to the second. The resulting automorphisms are conjugate by interchanging the two copies of \(P\) and reordering the summands. This works even if the free ranks differ. Taking direct sums of complements shows compatibility with tensor addition, since a block sum is a product of the two stabilized matrices up to conjugation. This gives an inverse to the map from the abelianized stable linear group induced by the free modules. Whitehead's lemma identifies that group with \(\mathrm{GL}(A)/E(A)\) \cite[Ch.~III, Whitehead's Lemma in \S1.3]{Weibel2013Kbook}.

The symmetry of \(A\oplus A\) is
\[
  \begin{pmatrix}0&1\\1&0\end{pmatrix}=\begin{pmatrix}0&1\\-1&0\end{pmatrix}\begin{pmatrix}-1&0\\0&1\end{pmatrix},
\]
and the first factor is \(e_{12}(1)e_{21}(-1)e_{12}(1)\), a product of elementary matrices.
\end{proof}

\begin{remark}[A complex with the homology groups \(K_0\) and \(K_1\)]\label{rem:vi3-envelope-groupoid-complex}
In S\'inh's \emph{Esquisse} (103, scan~6 and 135, scan~44) the difficulty with a canonical complex is the symmetry. There is always the complex \(K_1(A)\to K_0(A)\) in degrees one and zero with zero differential. Its strict Picard category has the required two groups. It gives the enveloping Picard category up to symmetric monoidal equivalence exactly when \(s=0\), by Theorem~\ref{thm:vi3-picard-twist}(b), since every strict Picard category has trivial self-symmetries. This criterion concerns existence of an equivalence. It does not choose one.

For \(A=\Z\) the class of \(-1\) is nontrivial, as one sees by the determinant. No complex can give this symmetry. For \(A=\F_2\) one has \(K_1(A)=\F_2^\times=1\) by elementary elimination. Here \(s=0\). The warning in the margin of 135, scan~57 thus applies in the first example. The spectrum associated with \(K(\mathcal C)\) retains the symmetry in both.

\end{remark}

\subsection*{The higher groups}

S\'inh asks for a geometric interpretation of the higher \(K^i\) of an arbitrary symmetric monoidal category, or even a monoidal \(n\)-category with symmetry \cite[cote~103, scans~6--7]{GrothCote103}, \cite[cote~135, scans~44--45]{GrothCote135}. Both copies break off a separate, cancelled question on fractions without commutativity. In point~11 of his program Grothendieck changes ``category'' to ``stack'', adds that the Picard stack need not be strict, and writes \(\underline K_i(A)\) with a lower index \cite[cote~135, scan~29]{GrothCote135}. We use lower indices for both questions.

\emph{Which arrows?} A functor to a Picard groupoid takes every arrow to an isomorphism. If one starts with all the arrows of an ordinary category \(C\), the corresponding space is the realization of its nerve. This amounts to making every arrow invertible, with all higher homotopies retained. For a symmetric monoidal category the operation respects the product diagrams on finite pointed sets \cite[Proposition~8.14, preprint version~1]{GepnerGrothNikolaus2015}. Thus one gets the group completion of \(SC\) of Chapter~\ref{ch:quillen-carpet}. This gives a point for any additive category, since it has a zero object.

For direct sum \(K\)-theory one first takes the groupoid \(C^\simeq\) of isomorphisms, or the maximal \(\infty\)-groupoid for a symmetric monoidal \(\infty\)-category \cite[(8.1), Definition~8.3 and Remark~8.5, preprint version~1]{GepnerGrothNikolaus2015}. This operation discards the other arrows. For instance, for finite abelian \(p\)-groups we get a free abelian group on the nonzero cyclic groups in degree zero. Requiring additivity also on short exact sequences gives just~\(\Z\) (Proposition~\ref{prop:vi2-two-k0}). These three answers already differ in degree zero.

\emph{The universal property.} Let \(M\) be the resulting \(E_\infty\)-space, with the choice of arrows specified. Write \(M^{\mathrm{gp}}\) for its group completion. A Picard \(n\)-category is understood here as a grouplike \(E_\infty\)-space truncated in degree~\(n\), with \(n\ge0\). For any such \(P\), restriction induces equivalences
\[
  \operatorname{Map}_{E_\infty}(\tau_{\le n} M^{\mathrm{gp}},P)
    \simeq \operatorname{Map}_{E_\infty}(M^{\mathrm{gp}},P)
    \simeq \operatorname{Map}_{E_\infty}(M,P).
\]
Indeed the second equivalence is the adjunction after Proposition~\ref{prop:vi2-h-space-of-a-tensor-category}. For the first, apply the truncation adjunction to the entire diagram on finite pointed sets. Truncation preserves finite products \cite[Lemma~6.5.1.2]{LurieHTT}, so the product decompositions persist, and \(\pi_0\) remains a group. The mapping spaces here include the coherence data. This proves universality and recovers Proposition~\ref{prop:vi3-enveloping-picard}(a) for groupoids at \(n=1\). With only an associative product the corresponding construction of Chapter~\ref{ch:quillen-carpet} gives a Gr-\(n\)-category.

\emph{Comparison with exact sequences.} Take \(M=|N(\mathcal E^\simeq)|\) for a small split exact category~\(\mathcal E\) under direct sum. Quillen's comparison gives
\[
    M^{\mathrm{gp}}\simeq B(S^{-1}S)\simeq\Omega BQ\mathcal E,
    \qquad S=\mathcal E^\simeq ,
\]
where \(S^{-1}S\) here denotes Quillen's construction \cite[Ch.~IV, Theorems~4.8 and~7.1]{Weibel2013Kbook}. Translation by an object of \(S\) is faithful, since one can recover a map of the first summands by inclusion and projection. Thus the first comparison applies. For the second, the auxiliary category of exact sequences maps to \(Q\mathcal E\) by the quotient term. After stabilization in the kernel term, the total space is contractible and the fiber over zero is \(B(S^{-1}S)\). Splitting identifies the stabilized fibers over arbitrary quotients up to homotopy. The two base changes to zero then act by the identity and by translation, both equivalences \cite[Ch.~IV, Proposition~7.6 and Theorem~7.8]{Weibel2013Kbook}. In particular the isomorphisms of finitely generated projective modules over a ring \(R\) give Quillen's \(K_i(R)\) for \(0\le i\le n\). Every exact sequence in these modules splits by projectivity of the quotient. Compare also \cite[Ch.~IV, Corollary~4.11.1]{Weibel2013Kbook}.

For a general exact category a determinant functor supplies extra data. For each admissible sequence \(X\rightarrowtail Y\twoheadrightarrow Z\) it gives an isomorphism \(D(Z)\otimes D(X)\simeq D(Y)\), natural in isomorphisms of sequences. A filtration with two proper steps compares the two successive applications of additivity. The two split sequences for \(X\oplus Z\) must give the prescribed symmetry. GPT-6 Astra distinguishes these data from the direct sum alone in discussing cote~135, scans~29 and~44--45 \cite[entry~124]{AstraPicardFollowup}. Muro, Tonks and Witte construct the universal Picard target \cite[Theorems~1.5.4 and~4.3.4]{MuroTonksWitte2015}. In their Waldhausen case take admissible monomorphisms as cofibrations and isomorphisms as weak equivalences. The presentation has objects in degree zero, isomorphisms and sequences in degree one. The relations impose the compatibilities just described. The associated stable quadratic module models the first two stages of the connective \(K\)-theory spectrum, including the action of \(\eta\) \cite[Theorem~1.7 and Corollary~1.9]{MuroTonks2007}. This description of degrees zero and one requires no choice of splittings.

\emph{Passage to a site.} Let \(A\) be a presheaf of symmetric monoidal groupoids, more generally of \(E_\infty\)-spaces, on a small site. One may in particular take the spaces of objects and equivalences of a stack of symmetric monoidal categories. Let \(a\) denote sheafification of spaces. The enveloping Picard \(n\)-stack for this input is
\[
   a\bigl(U\longmapsto\tau_{\le n} A(U)^{\mathrm{gp}}\bigr).
\]
Indeed the two mapping space equivalences above hold in diagrams on the site, by the units and counits of the same adjunctions applied objectwise. Sheafification preserves finite limits and commutes with truncation \cite[Propositions~6.2.2.7 and~5.5.6.28]{LurieHTT}. Thus it preserves the product diagrams, the group condition and the truncation bound. Its adjunction now gives exactly the desired equivalence on maps into any Picard \(n\)-stack. Taking loops at the unit and then components shows that its \(i\)-th homotopy sheaf is
\[
   \underline K_i(A)=a\bigl(U\longmapsto\pi_i(A(U)^{\mathrm{gp}})\bigr),
   \qquad 0\le i\le n .
\]
This is a construction of the sheaves of point~11. A statement about their sections over an arbitrary \(U\) would require a further descent argument.

\subsection*{Making objects into unit objects}

S\'inh obtains \(\operatorname{Pic}(\mathcal C)\) from another universal construction. Let \(T\colon\mathcal A'\to\mathcal A\) be a symmetric monoidal functor, where \(\mathcal A'\) is a groupoid. One looks for the universal symmetric monoidal functor \(D\colon\mathcal A\to\mathcal P\) with an isomorphism of \(D\circ T\) with the constant functor~\(\mathbf 1\). Grothendieck asks for examples in the margin of the English summary \cite[cote~135, scan~56]{GrothCote135}.

If \(\mathcal A'\) and \(\mathcal A\) are Picard categories, \(\mathcal P\) is the cokernel of~\(T\). The spectrum of \(\mathcal P\) is the cofiber of the map between the spectra of \(\mathcal A'\) and~\(\mathcal A\), without its group~\(\pi_2\). So there is an exact sequence
\[
  \pi_1(\mathcal A')\to\pi_1(\mathcal A)\to\pi_1(\mathcal P)\to\pi_0(\mathcal A')\to\pi_0(\mathcal A)\to\pi_0(\mathcal P)\to0;
\]
compare \cite[Theorem~4.4]{JohnsonOsorno2012}, where the cokernel is a \(2\)-category and \(\pi_2\) is kept. Here is an example. Let \(I\) be an ideal of a ring~\(A\), and let \(T\) be the functor between the enveloping Picard categories of the projective modules over \(A\) and over~\(A/I\). Then the sequence is
\[
  K_1(A)\to K_1(A/I)\to\pi_1(\mathcal P)\to K_0(A)\to K_0(A/I)\to\pi_0(\mathcal P)\to0,
\]
and \(\pi_1(\mathcal P)\) is the group \(K_0(A,I)\) of algebraic \(K\)-theory. It is generated by the classes of pairs of projective modules over \(A\) with an isomorphism over~\(A/I\) \cite[Ch.~II, Definition~2.10, Ex.~2.4~(e), 2.17]{Weibel2013Kbook}.

\subsection*{The suspension category}

The last example of the English \emph{Summary} turns on the difference between interchanging two factors and cycling three. S\'inh considers two universal problems \cite[scans~57--58]{GrothCote135}, \cite[Ch.~III, Propositions~4.56, 4.80 and 4.82]{Sinh1975Thesis}. Let \(Z\) be an object of a symmetric monoidal category \(\mathcal C\).

In the first problem one makes the \emph{functor} \(X\mapsto X\otimes Z\) an equivalence. Write \(i\colon\mathcal C\to\mathcal C[Z^{-1}]\) for the resulting functor into the suspension category. Its objects are the pairs \((X,m)\) with \(m\in\Z\), and
\[
  \Hom((X,m),(Y,n))=\colim_k
    \Hom_{\mathcal C}(X\otimes Z^{\otimes(m+k)},Y\otimes Z^{\otimes(n+k)}).
\]
Here \(k\ge\max(-m,-n)\), and a transition tensors on the right with \(\id_Z\). The functor \(i\) takes \(X\) to \((X,0)\). The shift adds one to the index and \((X,m+1)\cong(X\otimes Z,m)\). We use the signs of Proposition~4.82. The pair \((X,a)\) with \(a\) a nonnegative denominator in Proposition~4.80 becomes \((X,-a)\) here.

To see the universal property, let \(j\colon\mathcal C\to\mathcal Q\) be a functor, \(q\) an equivalence of \(\mathcal Q\) with itself, and \(j(-\otimes Z)\cong qj\) a given natural isomorphism. Choose an inverse equivalence for negative powers. Send \((X,m)\) to \(q^m jX\). Applying \(j\) to a representative at stage \(k\ge0\) gives, by iterating the isomorphism, an arrow
\[
 q^{k+m}jX\longrightarrow q^{k+n}jY.
\]
Cancel \(q^k\). Increasing \(k\) applies \(q\) to the displayed arrow by naturality, so the result is independent of \(k\). Composition can be checked at a common stage. Conversely the compatibility with the shift forces these values up to isomorphism, since shifting an arrow \(k\) times identifies it with the image under \(i\) of its representative.

In the second problem the functor \(D\colon\mathcal C\to S^{-1}\mathcal C\) is universal among strong symmetric monoidal functors making the \emph{object} \(Z\) invertible. Take for \(S\) the monoidal groupoid generated by \(Z\), with the structural isomorphisms as in \cite[Definition~4.90]{Sinh1975Thesis}. The objects to be inverted are the powers of \(Z\). This convention does not include arbitrary maps between the powers.

The comparison \(G\colon\mathcal C[Z^{-1}]\to S^{-1}\mathcal C\) sends \((X,m)\) to \(DX\otimes(DZ)^{\otimes m}\). To send an arrow represented at \(k\), apply \(D\) to its representative and cancel \(k\) copies of \(DZ\), increasing \(k\) to be nonnegative first. This makes sense since tensoring by \(DZ\) is fully faithful. If the suspension category has a symmetric monoidal structure for which \(i\) is strong symmetric monoidal and \(iZ\) invertible, then \(G\) is faithful. Indeed the second universal property gives a functor \(H\) with \(HD\simeq i\). Two representatives at the same \(k\) with equal images under \(G\) have equal images under \(D\), hence under \(i\). By the direct limit this is precisely equality after finitely many more suspensions. This proves the implication on scan~58 and in particular the obstruction of \cite[Proposition~4.91]{Sinh1975Thesis}, where the shift is required to be tensoring with \(iZ\).

S\'inh gives an example with the direct sum of modules over a ring \cite[pp.~221--222]{Sinh1975Thesis}. Take any nonzero module \(Z\), for instance the ring itself if it is nonzero. The transpositions \((12)\) and \((34)\) on four copies give different endomorphisms of \((0,0)\) at stage four, since adding identity summands never identifies them. Their images under \(G\) agree by Proposition~\ref{prop:vi3-sign-of-invertible}. On the same page she proposes the circle in the homotopy category of pointed spaces with smash product. This time both transpositions already have degree \(-1\) on \(S^4\) and are homotopic.

\begin{correction}\label{corr:vi3-suspension-s1}
Let \(\mathcal C\) be the homotopy category of pointed spaces with the smash product, and \(Z=S^1\). Then \(\mathcal C[Z^{-1}]\) has a symmetric monoidal structure compatible with the smash product and making \(S^1\) invertible. The comparison \(G\) is an equivalence.
\end{correction}

\sourcecredit{See \cite[scan~58, p.~12]{GrothCote135}, \cite[p.~222]{Sinh1975Thesis}. For the general criterion see Voevodsky \cite[Theorem~4.3, p.~588]{Voevodsky1998ICM} and Robalo \cite[Theorem~2.14 and Remark~2.15, pp.~445--446]{Robalo2015Bridge}. GPT-6 Astra applied this ordinary categorical criterion to the two assertions of the \emph{Summary} on scan~58 \cite[entry~137]{AstraPicardFollowup}.}

\begin{proof}
It suffices in general that the cycle \((123)\) on \(Z^{\otimes3}\) become the identity after tensoring by sufficiently many copies of \(Z\). This condition is necessary even for faithfulness of \(G\), by the sign of a permutation of an invertible object. We give the construction, using the tensor product of \cite[formulas (4.84)--(4.86), pp.~214--218]{Sinh1975Thesis} with the \emph{double} suspension.

Put \(W=Z\otimes Z\). The interchange of two copies of \(W\) is \((13)(24)\). It is a product of three-cycles. Every three-cycle on four letters is conjugate to \((123)\) in the symmetric group on four letters. Thus \(c_{W,W}\) becomes the identity after tensoring with enough copies of \(W\), adding a further \(Z\) if necessary to make the number of added factors even. In particular any permutation of finitely many \(W\)'s is the identity after such an enlargement.

On \(\mathcal C[W^{-1}]\) take the product \((X,m)\otimes(Y,n)=(X\otimes Y,m+n)\). For arrows represented at \(k,l\), tensor the representatives and move the \(W\)'s to the right in source and target. This gives a representative at \(k+l\). To check independence, increase \(k\) by one. Move the extra \(W\) across the second arrow by naturality of the symmetry. The difference from stabilizing the product is a permutation of \(W\)'s at each end, hence disappears in the direct limit. The same check applies to \(l\). For composition use common stages for consecutive arrows, so that the two middle reorderings cancel. Associativity and the unit now come from \(\mathcal C\). For symmetry use \(c_{X,Y}\) with identity on the remaining factors. Naturality compares the two orders of the blocks of \(W\)'s and follows by the same permutation argument. The pentagon, triangle, hexagon and involution are the diagrams in \(\mathcal C\) tensored with identities. The inclusion is strong symmetric monoidal and \((1,-1)\) inverts \((W,0)\).

This product solves the second universal problem for \(W\). In fact let \(F\) be strong symmetric monoidal with \(U=FW\) invertible. Then \(c_{U,U}=1\) by cancellation. Extend \(F\) by sending \((X,m)\) to \(FX\otimes U^{\otimes m}\), and use cancellation on arrows as for \(G\). To compare the tensor of two such values with the value on the product, tensor both by \(U^{\otimes(k+l)}\) and distribute the \(k\) and \(l\) copies to the two values. With \(m+k,n+l\ge0\), the comparison is just the tensor constraint of \(F\) and the reordering above. Increasing either index gives the same comparison by \(c_{U,U}=1\). Cancel to obtain the constraint. For naturality or coherence add enough copies for all the objects and arrows in the diagram at once. The result is the corresponding diagram for \(F\), since permutations of the added factors act trivially. Cancellation is faithful. The same cancellation forces the extension and its constraints up to monoidal isomorphism, since shifting every object and arrow far enough brings it into the image of \(\mathcal C\).

Finally the functor
\[
    \mathcal C[W^{-1}]\longrightarrow\mathcal C[Z^{-1}],
                 \qquad (X,m)\longmapsto(X,2m)
\]
is fully faithful by cofinality of the even stages. It is essentially surjective since \((X,2m+1)\cong(X\otimes Z,2m)\). Inverting \(W\) and inverting \(Z\) have the same universal property, since an inverse of \(W\) tensored with \(Z\) inverts \(Z\). The composite of the displayed functor with \(G\) is the extension of \(D\) just constructed, by cancellation at even stages. It is an equivalence by the two universal properties. This proves the assertion about \(G\) and transports the product to the suspension category, where the shift corresponds via \(G\) to tensoring with \(DZ\).

For \(Z=S^1\), identify \(S^3\) with the one-point compactification of \(\mathbf R^3\). The cycle is a rotation through a third of a turn around the diagonal. Rotating back fixes infinity throughout. Equivalently, the interchange of two copies of \(S^2\) is already the identity in the homotopy category.
\end{proof}

Why use the double suspension? On \(S^1\wedge S^1\) the transposition has degree \(-1\) and every suspension retains that degree. If one uses the reordering formula directly with \(Z=S^1\), tensor the identity of \((1,0)\) with the isomorphism \((Z,0)\to(1,1)\) represented by \(\id_Z\). With both representatives at stage zero one gets \(\id_Z\). Increase the stage of the first representative alone to one. Its new factor crosses \(Z\) in the source and only the unit in the target, so the result is \(c_{Z,Z}\) instead of \(\id_{Z\otimes Z}\). Thus the difficulty with this formula on p.~217 is real. Forcing the single interchange to be the identity, as in the intermediate quotient of Propositions~4.87--4.89, loses the sign. Tensor inversion allows it.

The \emph{Summary} cites Freyd \cite[scan~59, reference~8]{GrothCote135}. His construction includes all pointed CW complexes at the outset \cite[pp.~121, 124--125, Proposition~2.1]{Freyd1966Stable}. The sign calculation is on p.~137. Heller gives the product on pairs for finite pointed CW complexes \cite[\S1, p.~356]{Heller1966Chain}. Here the homotopy category is the ordinary one with its symmetric derived smash product, for instance using pointed CW models. The proof tests only the suspension object. It requires no finiteness of the other spaces and makes no identification of this direct-limit category on all pointed spaces with the full category of spectra.

\begin{remark}[Categorical rings]\label{rem:vi3-suspension-and-rings}
If the ring \(A\) is commutative, the enveloping Picard category of the projective modules has a second operation, which comes from the tensor product. On \cite[cote~103, scan~7]{GrothCote103} and \cite[cote~135, scan~45]{GrothCote135} it is asked for a theory of the categories with a Picard structure \(\oplus\) and a symmetric monoidal structure \(\otimes\) that is distributive over~\(\oplus\). The group \(\pi_0\) is then a commutative ring~\(R\), and \(\pi_1\) is an \(R\)-module~\(B\). Which further invariants determine the category?

In the language of spectra these categories are the \(E_\infty\)-ring spectra whose only homotopy groups are \(R\) in degree~\(0\) and \(B\) in degree~\(1\) \cite{GepnerGrothNikolaus2015}. By a theorem of Lurie there is exactly one further invariant, an element of the group \([L_R,\Sigma^2HB]\), where \(L_R\) is the cotangent complex of the ring spectrum \(HR\) \cite[Theorem~7.4.1.26]{LurieHA}. For the ring \(\Z\) the first homotopy group of the cotangent complex is \(\Z/2\) in degree~\(2\) \cite[Theorem~7.4.3.1]{LurieHA}. This gives an exact sequence
\[
  0\longrightarrow[L_{R/\Z},\Sigma^2HB]\longrightarrow[L_R,\Sigma^2HB]\longrightarrow{}_2B\longrightarrow[L_{R/\Z},\Sigma^3HB],
\]
where the brackets denote homotopy classes of maps of modules over \(HR\), and \(L_{R/\Z}\) is the cotangent complex of \(HR\) as an \(E_\infty\)-algebra over~\(H\Z\). The map to \({}_2B\) takes a category to the symmetry \(s(1)\) for~\(\oplus\).

This has also been studied with cocycles. If the product is only associative and has a unit, the categories are classified by the third cohomology group \(H^3(R;B)\) of Mac~Lane. This is a theorem of Nguyen Tien Quang \cite{Quang2013}. The \emph{Ann-categories} of the same author \cite{Quang1987} are the categories in which the multiplication by an object, from the left or from the right, is a monoidal functor for~\(\oplus\). Jibladze and Pirashvili have the same result with other axioms \cite[Theorem~4.4]{JibladzePirashvili2007}, to which this condition has to be added \cite[Appendix]{Quang2013}. For a product with a braiding Quang and Dang Dinh Hanh find a group \(H^3_{\mathrm{ab}}(R,B)\) \cite{QuangHanh2015}. In a reduced model the braiding is a function \(\beta(x,y)\) with values in~\(B\), and its square \(\beta(x,y)+\beta(y,x)\) depends only on the class. So the categories of the question correspond to the classes in \(H^3_{\mathrm{ab}}(R,B)\) for which this sum is zero.
\end{remark}

\section{Picard stacks on a topos}
\label{sec:vi3-picard-stacks}

In a letter to Deligne, dated 27~August 1974 on the combined evidence of the two copies, Grothendieck passes from Picard categories to stacks of Picard categories on a topos \(X\) \cite[cote~103, scans~9--12]{GrothCote103}. On a second copy Deligne passes the question on to Breen \cite[cote~134-1, scans~4--7]{GrothCote134-1}. More details are in the notes \cite[cote~135, scans~14--18]{GrothCote135}.

A \emph{Picard stack} is a stack \(\mathcal P\) of Picard categories. It has the homotopy sheaves \(\pi_0(\mathcal P)\) and \(\pi_1(\mathcal P)\), and its symmetry is a homomorphism \(\sigma\colon\pi_0(\mathcal P)\to{}_2\pi_1(\mathcal P)\) of sheaves. As in Section~\ref{sec:vi3-picard-categories} these stacks correspond to sheaves of spectra in degrees \(0\) and~\(1\). We explain the precise sense of this comparison, since a sheaf of spectra on \(X\) may have sections with negative homotopy groups even if all its negative homotopy sheaves vanish.

For \(n<\infty\), take a sheaf \(P\) of grouplike \(E_\infty\)-spaces truncated in degree~\(n\). On each object \(U\) of the site use the connective spectrum with infinite loop space \(P(U)\) \cite[Remark~5.2.6.26]{LurieHA}. The \(r\)-th space of this spectrum is the \(r\)-fold delooping of \(P(U)\). Sheafify these spaces. Sheafification preserves loops and homotopy sheaves, so the resulting spaces form a spectrum \(E\) with \(E_0=P\), and \(E_r\) is \((n+r)\)-truncated. In particular its spaces are hypercomplete \cite[Proposition~6.2.2.7, Remark~6.5.1.4 and Lemma~6.5.2.9]{LurieHTT}. The homotopy sheaves of \(E\) vanish outside \([0,n]\).

Conversely take a sheaf of spectra with hypercomplete spaces and these bounds on its homotopy sheaves. Then \(E_r\) is \((n+r)\)-truncated, since the map to its truncation induces isomorphisms on all homotopy sheaves. The infinite loop space \(E_0\) therefore gives such a \(P\). The spectrum constructed objectwise from \(P(U)\) is the connective cover of \(E(U)\). Its natural map to \(E(U)\) induces isomorphisms on homotopy groups in nonnegative degrees. After sheafification it induces isomorphisms on all homotopy sheaves, since the negative ones on both sides vanish. It is an equivalence by hypercompleteness. These two natural comparisons prove the assertion. We use this bounded interpretation for Picard stacks and for the spectra \(HM\). In particular we may use Lemma~\ref{lem:vi3-chains-of-hm} again.

Let \(M\) and \(N\) be abelian sheaves on~\(X\). For the Picard stacks with the invariants \((M,N)\) we suppose as before that isomorphisms \(\pi_0\cong M\) and \(\pi_1\cong N\) are given, and that the equivalences respect them. We put
\[
  E(M,N)=\tau_{\le2}R\uHom(M,N),\qquad E'(M,N)=\tau_{\le2}R\uHom(\Z^{\mathrm{st}}(M),N).
\]
A complex of abelian sheaves with cohomology in the degrees \(0\), \(1\), \(2\) corresponds to a strict Picard \(2\)-stack, whose homotopy sheaf \(\pi_i\) is the cohomology sheaf in the degree~\(2-i\).

\begin{theorem}\label{thm:vi3-picard-stacks}
\begin{enumerate}[label=\textup{(\alph*)}]
\item On the objects \(U\) of \(X\) the Picard stacks with the invariants \((M|_U,N|_U)\) form the strict Picard \(2\)-stack that corresponds to~\(E'(M,N)\). The strict ones among them form the strict Picard \(2\)-stack that corresponds to~\(E(M,N)\).
\item The equivalence classes of Picard stacks on \(X\) with the invariants \((M,N)\) form the group \([HM,\Sigma^2HN]\). In the exact sequence~\eqref{eq:vi3-picard-obstruction-seq} its subgroup \(\Ext^2(M,N)\) consists of the classes of the strict Picard stacks, and the map to \(\Hom(M/2M,N)=\Hom(M,{}_2N)\) takes a Picard stack to its symmetry. For a given Picard stack the classes of equivalences with itself form the group \(\Ext^1(M,N)\), and the automorphisms of the identity functor form the group \(\Hom(M,N)\).
\item Let \(Q\) be the subsheaf of \(\uHom(M,{}_2N)\) whose sections are locally the symmetry of a Picard stack. There is a homomorphism \(\uHom(M,{}_2N)\to\uExt^3(M,N)\) with the kernel \(Q\), and there is a distinguished triangle
\[
  E(M,N)\longrightarrow E'(M,N)\longrightarrow Q[-2]\longrightarrow E(M,N)[1].
\]
\item Let \(\mathcal P\) and \(\mathcal P'\) be Picard stacks with the invariants \((M,N)\) and \((M',N')\) and the symmetries \(\sigma\) and~\(\sigma'\), and let \(m\colon M\to M'\) and \(n\colon N\to N'\) be homomorphisms with \(n\sigma=\sigma'm\). There is an element of \(\Ext^2(M,N')\) that is zero if and only if there is a symmetric monoidal functor \(\mathcal P\to\mathcal P'\) that induces \(m\) and~\(n\). In this case these functors form a torsor under the strict Picard category that corresponds to \(\tau_{\le1}R\Hom(M,N')\).
\end{enumerate}
\end{theorem}

\sourcecredit{Part~\textup{(a)} is on \cite[cote~103, scans~10--11]{GrothCote103} and \cite[cote~135, scans~16, 18]{GrothCote135}; part~\textup{(c)} corrects the triangle and the exact sequence that are given there with \(\uHom(M,{}_2N)\) in the place of~\(Q\); part~\textup{(d)} is on \cite[cote~135, scans~14--15]{GrothCote135}. For the strict Picard stacks the theorem is due to Deligne \cite[Expos\'e~XVIII, Proposition~1.4.15]{DeligneSGA4XVIII}. The exact sequence in~\textup{(b)} is due to Breen \cite[(7.9.2), p.~136]{Breen1994}.}

\begin{proof}
(a) A Picard stack with the invariants \((M,N)\) is the fiber of a map \(HM\to\Sigma^2HN\) of sheaves of spectra, and the equivalences between two such stacks are the homotopies between the two maps. So the \(2\)-category of these Picard stacks is the space of the maps \(HM\to\Sigma^2HN\). As \(N\) is a module over \(\Z\), these are the morphisms \(\Z^{\mathrm{st}}(M)\to N[2]\) in the derived category. The strict Picard stacks are the sheaves of modules over~\(\Z\), and for them one obtains in the same way the morphisms \(M\to N[2]\).

(b) The homotopy groups of the space in~(a) are the groups \([HM,\Sigma^{2-i}HN]\) of Lemma~\ref{lem:vi3-chains-of-hm}. The map to \(\Hom(M/2M,N)\) has been identified in the proof of Theorem~\ref{thm:vi3-picard-twist}\textup{(b)} for the free Picard category with one generator. This is enough, because a section \(x\) of \(M\) comes locally from an object of \(\mathcal P\), and an object is the same as a symmetric monoidal functor from this free category to~\(\mathcal P\).

(c) We have the exact sequence of the lemma also for the cohomology sheaves. It says that \(E(M,N)\) and \(E'(M,N)\) have the same cohomology sheaves in the degrees \(0\) and~\(1\), and in degree~\(2\) there is the exact sequence
\[
  0\longrightarrow\uExt^2(M,N)\longrightarrow H^2(E'(M,N))\longrightarrow\uHom(M,{}_2N)\longrightarrow\uExt^3(M,N).
\]

(d) Let \(\mathcal P\) and \(\mathcal P'\) be the fibers of \(\kappa\) and~\(\kappa'\). The functors that induce \(m\) and \(n\) are the homotopies between the maps \(n\kappa\) and \(\kappa'm\) from \(HM\) to~\(\Sigma^2HN'\). The difference of these two maps goes to zero in \(\Hom(M,{}_2N')\), because \(n\sigma=\sigma'm\). So it is an element of~\(\Ext^2(M,N')\). If this element is zero, the homotopies form a torsor under the space of the maps \(HM\to\Sigma HN'\), and its homotopy groups are \(\Ext^1(M,N')\) and~\(\Hom(M,N')\).
\end{proof}

In Breen's form of the sequence~\eqref{eq:vi3-picard-obstruction-seq} the group in the middle is the reduced cohomology group of \(K(M,3)\) in degree~\(5\) with values in~\(N\). This is the same group, because the homology of \(K(M,3)\) is stable in the degrees \(\le5\). The last map is then a differential \(d_3\) of the spectral sequence that begins with the groups \(\Ext^i(H_j(K(M,3)),N)\).

This also answers the question on \cite[cote~135, scan~18]{GrothCote135} about the Baer sum. Pull the product back along the diagonal of \(M\), then push the two copies of \(N\) out by addition. On Postnikov maps these operations give the sum in the mapping complex of~\textup{(a)}, so the resulting Picard \(2\)-category is strict. For the pushout the subgroup divided out on arrows consists of the pairs \((n,-n)\). The sheet calls the subgroup diagonal. An ordinary diagonal would give the difference under the identification by \((a,b)\mapsto a-b\). The second \(\pi_0\) on the sheet describes automorphisms of the identity functor and thus gives \(\pi_2\). 

For scan~15 distinguish a fixed pair of stacks from the assertion for all pairs. Once one lift of \((m,n)\) exists, every two lifts are isomorphic if and only if \(\Ext^1(M,N')=0\), by the torsor in~\textup{(d)}. Now fix only \(M,N'\). Every compatible \((m,n)\) lifts for all choices of the other data if and only if \(\Ext^2(M,N')=0\). For necessity take \(M'=M,\ N=N'\), both maps identities, the source split and the target strict with arbitrary class in \(\Ext^2(M,N')\). A lift is then an equivalence, so that class must vanish. With the same quantifiers on every slice and lifts or isomorphisms required only locally, one obtains the corresponding criteria with \(\uExt^1\) and \(\uExt^2\), by sheafifying the obstruction and difference classes.

In the letter he asks for ``higher'' variants and supposes that they come from Picard \(n\)-stacks \cite[cote~103, scan~12]{GrothCote103}. This is so. The Picard \(n\)-stacks with \(\pi_0=M\) and \(\pi_n=N\) and no other homotopy sheaves correspond to the complex \(\tau_{\le n+1}R\uHom(\Z^{\mathrm{st}}(M),N)\), by Proposition~\ref{prop:vi4-picard-two-sheaves}. The homology sheaves of \(\Z^{\mathrm{st}}(M)\) are the stable homology groups of the spaces \(K(M,m)\), which were calculated by Eilenberg, Mac~Lane and Cartan. In degree~\(3\) one has \({}_2M\) \cite[Ch.~VI, 9.5.12]{Illusie1972CCDII}. So for \(n=2\) the invariants of these stacks are made up from \(\Ext^3(M,N)\), \(\Ext^1(M/2M,N)\) and \(\Hom({}_2M,N)\).

\begin{example}\label{ex:vi3-stack-of-projective-modules}
In the example of the letter \cite[cote~103, scan~12]{GrothCote103}, \cite[cote~134-1, scan~7]{GrothCote134-1} the qualification after ``projective'' reads like ``v.~f.'' in both copies. We take finitely generated projectives, as in the \emph{Esquisse}. For a sheaf of rings \(A\) let \(\mathcal C(U)\) be the groupoid of finitely generated projective \(A(U)\)-modules, with direct sum and with scalar extension for restriction. The Picard stack associated with the presheaf of enveloping Picard categories \(\operatorname{Pic}(\mathcal C(U))\) has homotopy sheaves \(K_i\) associated with \(U\mapsto K_i(A(U))\), \(i=0,1\), by Section~\ref{sec:vi3-picard-envelope}. Its Postnikov map
\[
           HK_0\longrightarrow\Sigma^2HK_1
\]
gives the canonical class in \([HK_0,\Sigma^2HK_1]\) asked for in the letter. For ring maps the two ways of carrying this class to \([HK_0(A),\Sigma^2HK_1(A')]\) agree, by functoriality of scalar extension and of the Postnikov triangle for \(A\to A'\).

Suppose now that \(A\) is commutative and that \((X,A)\) is a locally ringed topos. We require that \(0=1\) only over the initial object and that a finite family of sections generating the unit ideal contain a unit locally \cite[Tag~04ER]{StacksProject}. Then
\[
                     K_0=\underline{\Z},\qquad K_1=A^\times .
\]
Indeed a finitely generated projective module is the image of an idempotent matrix \(e\). The columns of \(e\) together with those of \(1-e\) span the free module. Their maximal minors generate the unit ideal by the determinant formula for a product with a right inverse. Locally one of the minors is invertible. This gives a basis adapted to the two summands. The rank is locally unique, since free modules of different ranks over a nonzero commutative ring are distinguished after passage to a residue field. Thus rank induces the first isomorphism. In an invertible matrix the first column generates the unit ideal. After a covering we may use a unit entry as pivot. Signed row exchanges are elementary, so successive elimination reduces the matrix locally to a diagonal matrix. In the stable abelianization each diagonal entry gives the same class in every position, and the classes multiply to that of the determinant in the first position. This proves the second isomorphism without any assumption about points of the topos.

The determinant with its rank gives a symmetric monoidal functor to invertible modules graded by a locally constant integer. In local bases its product map concatenates the two exterior products, so it respects associativity and the unit. Interchanging blocks of ranks \(p,q\) makes \(pq\) transpositions. The symmetry must therefore be
\[
                x\otimes y\longmapsto(-1)^{pq}\,y\otimes x .
\]
Bilinearity extends this rule to all integer degrees. This gives the product \(\alpha(x)\beta(x)\) in the exponent in the construction of Knudsen and Mumford \cite[Ch.~I, pp.~20--21]{KnudsenMumford1976}, where p.~20 prints a sum. Already for two lines the exchange has determinant \(-1\). Compare \cite[Tag~0FJ9, Lemma~15.120.5]{StacksProject}. The target has homotopy sheaves \(\underline{\Z}\) and \(A^\times\), since a line is locally trivial and its automorphisms are the units. The induced map from the enveloping stack is an equivalence, as it induces the two isomorphisms just proved and both stacks are \(1\)-truncated. The symmetry invariant is \(p\mapsto(-1)^p\).
\end{example}

\subsection*{Which homomorphisms are the symmetry of a Picard stack?}

The two copies of the 1974 letter clarify the proposed range of degrees. As GPT-6 Astra observed, one transcription gives \(0=i\le 2\) \cite[scan~9]{GrothCote103}, the other \(0\le i\le 2\) \cite[scan~4]{GrothCote134-1}. The latter reading includes the term in degree two discussed in both copies \cite[scan~10]{GrothCote103}, \cite[scan~5]{GrothCote134-1}. The degree range alone does not establish exactness. In the letter of 1974 Grothendieck suggests that every homomorphism \(\sigma\colon M\to{}_2N\) is the symmetry of a Picard stack \cite[scan~11]{GrothCote103}, \cite[scan~6]{GrothCote134-1}. His argument has two steps \cite[cote~135, scans~16--17]{GrothCote135}. First he writes \(M\) as a quotient of a free abelian sheaf \(L\) with the kernel~\(R\). He proposes to realize the composite \(L\to M\to{}_2N\) by writing it in the form \(x\mapsto\varphi(x,x)\) with an antisymmetric bilinear map~\(\varphi\). The restriction of the stack to \(R\) gives an element of \(\Ext^2(R,N)\), and from it one gets the obstruction in \(\Ext^3(M,N)\). The second step is a ``universal'' argument. The obstruction is compatible with inverse images, so it is enough to consider the topos that classifies the triples \((M,N,\sigma)\). There, he writes, one easily finds that \(\Ext^i(M,N)=0\) for all \(i>0\).

On 5~February 1975 he wrote to Breen that Breen's doubts about the exact sequence had been justified. He explains that a calculation had led him astray about the vanishing \cite[p.~1]{Groth1975LetterBreenIHES}. This beginning of the letter is missing in \emph{Pursuing Stacks} \cite[cote~134-2, scans~38--39]{GrothCote134-2}. He retains the obstruction and the reduction to the universal \(\F_2\)-vector space. He does not claim to have found a nonzero value. The omitted passage is noted and that value is asked for in Problem~10 of \cite[pp.~449--450]{HuaProblemTenV3}, \cite[pp.~542--543]{Hua2026OpenProblems}.

There are two assertions to distinguish already in the first step. One needs a realization after passing to a free presentation. The construction on scan~16 asks in addition for a bilinear form. There Grothendieck considers freeness of \(M_2\), which we read as \(M/2M\), and gives freeness of \(M\) as an example.

For a free abelian sheaf \(L=\Z^{(U)}\) on a sheaf of sets \(U\) every homomorphism \(\sigma\colon L\to{}_2N\) is indeed the symmetry of a Picard stack. On each object \(T\) of the site take the suspension spectrum \(\Sigma^\infty_+U(T)\), a wedge of spheres indexed by \(U(T)\). Truncate above degree one and sheafify as at the beginning of Section~\ref{sec:vi3-picard-stacks}. The homotopy sheaves are \(\pi_0=L\) and \(\pi_1=\F_2^{(U)}\), since the sphere and its suspension are compact and sheafification gives the free sheaves from the free presheaves. On each summand the transposition of two copies of the generator gives the nonzero class of \(\pi_1\) \cite[Propositions~3.1 and~3.3]{JohnsonOsorno2012}. Thus the symmetry of the free Picard stack is reduction modulo~\(2\).

Write \(\bar\sigma\colon\F_2^{(U)}\to N\) for the map induced by \(\sigma\). Take the fiber of the composite
\[
  HL\xrightarrow{\ \kappa\ }\Sigma^2 H(\F_2^{(U)})
     \xrightarrow{\ \Sigma^2H\bar\sigma\ }\Sigma^2 HN ,
\]
where \(\kappa\) is the Postnikov map of the free stack. The map from the old fiber to the new one induces the identity on \(L\) and \(\bar\sigma\) on the first homotopy sheaf. By naturality the new symmetry is \(\sigma\).

\emph{The restriction to the relations.}
As GPT-6 Astra emphasized for Breen's sequence \cite[\S6.2]{AstraPicardFollowup}, nonvanishing of the target \(\Ext^3(M,N)\) by itself gives no test of realizability. What matters is the image of the specified symmetry. We verify that the construction on scans~16--17 gives the last arrow of~\eqref{eq:vi3-picard-obstruction-seq}. Write \(C(A)=\Z^{\mathrm{st}}(A)\) and let \(K(A)\) be the fiber of \(C(A)\to A\), as in Lemma~\ref{lem:vi3-chains-of-hm}. Thus maps \(K(A)\to N[2]\) in the derived category are precisely homomorphisms \(A/2A\to N\). For \(0\to R\to L\to M\to0\) take the homotopy pullback
\[
             B=L\times^h_M C(M).
\]
Its fiber over \(M\) is \(R\oplus K(M)\). The components of the connecting map \(M\to R[1]\oplus K(M)[1]\) are the two connecting maps, by projection. Also the fiber of \(C(L)\to B\) is \(K(R)\). Indeed the map on the fibers over \(L\) is \(K(L)\to K(M)\), and applying integral chains to \(HR\to HL\to HM\) preserves the fiber sequence.

A realization over \(L\) gives \(u\colon C(L)\to N[2]\). Its restriction to \(K(R)\) corresponds to the composite \(R/2R\to L/2L\to M/2M\to N\), which is zero. Hence \(u\) extends across \(C(L)\to B\). The resulting map \(B\to N[2]\) on the two summands of the fiber is
\[
            (r,\sigma)\colon R\oplus K(M)\longrightarrow N[2].
\]
Indeed the map \(C(R)\to B\) factors through the projection \(C(R)\to R\) and the inclusion of that summand. Hence the component on \(R\) maps to the class of the restricted stack and is its unique preimage \(r\in\Ext^2(R,N)\) by~\eqref{eq:vi3-picard-obstruction-seq}. On \(K(M)\) it is determined on \(K(L)\), since \(L/2L\to M/2M\) is onto. Composing the connecting map with \((r,\sigma)[1]\) gives zero. Thus the boundary of \(r\) is the negative of the transgression of \(\sigma\), which is its own negative because \(2\sigma=0\). This proves independence of the presentation and of the realization on \(L\). It also explains why the obstruction is compatible with inverse images of topoi. Inverse image is exact and commutes with the free abelian sheaves, finite products and colimits used to form the chains.

\emph{The extra condition for the bilinear construction.}

\begin{proposition}\label{prop:vi3-step-one-decidable}
Let \(U\) be a sheaf of sets whose diagonal has a complement \(D\subset U\times U\). Let \(L=\Z^{(U)}\), let \(e_u\) be the generator that belongs to a section \(u\) of \(U\), and let \(\sigma\colon L\to{}_2N\) be a homomorphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is exactly one bilinear map \(\varphi\colon L\times L\to N\) with \(\varphi(e_u,e_u)=\sigma(e_u)\) and with \(\varphi(e_u,e_v)=0\) for the sections \((u,v)\) of~\(D\). It is antisymmetric, and \(\varphi(x,x)=\sigma(x)\) for all local sections \(x\) of~\(L\).
\item A sum \(U=\coprod_iU_i\) of subobjects of the final object has a diagonal with a complement. So on a topological space every abelian sheaf \(M\) is a quotient of a sheaf \(L=\bigoplus_i\Z_{U_i}\) with open sets \(U_i\), for which every \(\sigma\) is of the form \(x\mapsto\varphi(x,x)\).
\end{enumerate}
\end{proposition}

\sourcecredit{This gives a sufficient hypothesis for the bilinear construction on \cite[cote~135, scan~16]{GrothCote135}. If only \(M/2M\) is free over \(\F_2\) on such a \(U\), apply the same prescription to the basis of \(M/2M\) with values in \({}_2N\) and pull back along \(M\to M/2M\).}

\begin{proof}
(a) Because of \(L\otimes L=\Z^{(U\times U)}\) a bilinear map \(L\times L\to N\) is the same as a map of sheaves of sets \(U\times U\to N\). So \(\varphi\) exists and is unique. The exchange of the two factors takes the diagonal to itself, where it is the identity, and it takes \(D\) to itself. So \(\varphi\) is symmetric, and because of \(2\varphi=0\) it is antisymmetric. A section \(x\) of \(L\) is locally a finite sum \(\sum_in_ie_{u_i}\). For \(i\neq j\) the base is the disjoint sum of the part where \(u_i=u_j\) and the part where \((u_i,u_j)\) is in~\(D\). After refining by these finitely many decompositions and collecting equal generators, we may suppose that \((u_i,u_j)\) is in \(D\) for all \(i\neq j\). Then \(\varphi(x,x)=\sum_in_i^2\sigma(e_{u_i})=\sum_in_i\sigma(e_{u_i})=\sigma(x)\).

(b) For subobjects of the final object \(U_i\times U_j=U_i\cap U_j\). So in \(U\times U=\coprod_{i,j}U_i\cap U_j\) the terms with \(i=j\) form the diagonal, and the terms with \(i\neq j\) form a complement. On a space take one summand for each pair consisting of an open set \(V\) and a section of \(M\) on \(V\). Sending the corresponding generator to that section gives an epimorphism, since every germ is so obtained.
\end{proof}

So over a topological space the first step can be carried out with bilinear maps, if one takes for \(L\) a sum of sheaves \(\Z_{U_i}\) with open sets~\(U_i\). For an arbitrary free sheaf this is not possible.

\phantomsection\label{ce:vi3-free-sheaf-twist}\emph{One representable generator.}
In Gemini 4 Neon's example take the category with three objects \(d',d,c\). Its nonidentity arrows are an involution \(\tau\) of \(d\), an arrow \(\alpha\colon d'\to d\), two distinct arrows \(f,g\colon d\to c\) and a single arrow \(h\colon d'\to c\). The relations are
\[
 \tau\alpha=\alpha,\qquad f\tau=g,\qquad g\tau=f,\qquad f\alpha=g\alpha=h.
\]
Thus the involution exchanges the two arrows out of \(d\) to \(c\) and fixes the arrow into \(d\) from \(d'\). In the presheaf topos take \(U=\Hom(-,c)\), \(L=\Z^{(U)}\), \(N=L/2L\) and \(\sigma\) the quotient map. Already on the full subcategory on \(d',d\) the restriction of \(U\) is representable. Composition with \(f\) identifies \(\Hom(-,d)\) there with \(U\), taking \(1,\tau\) to \(f,g\) and \(\alpha\) to \(h\).

Suppose there is an antisymmetric bilinear form \(\varphi\colon L\times L\to N\) with diagonal \(\sigma\). Since \(2N=0\), it is symmetric. Naturality under \(\tau\) forces \(\varphi(e_f,e_g)\) to be fixed by the exchange of the two basis elements in \(N(d)\). Its only possible values are \(0\) and \(\bar e_f+\bar e_g\), where the bar denotes reduction. Both restrict along \(\alpha\) to zero. Yet the same restriction must give \(\varphi(e_h,e_h)=\bar e_h\ne0\). Thus the failure occurs even when \(L\) is projective, since maps from \(L\) into an abelian presheaf are given by evaluation at \(c\).

In the following example of Claude Opus~5.6, monodromy exchanges the sheets and restriction to an open set identifies the two generators.

\begin{correction}\label{corr:vi3-free-antisym}
Let \(X=S^1\times[0,1)\) and \(Z=S^1\times\{0\}\). Let \(U\) be the sheaf of sets on \(X\) that one obtains from the connected double covering of \(X\) if one identifies the two sheets outside of~\(Z\). Let \(L=\Z^{(U)}\) and \(N=L/2L\), and let \(\sigma\) be the reduction modulo~\(2\). There is no antisymmetric bilinear map \(\varphi\colon L\times L\to N\) with \(\varphi(x,x)=\sigma(x)\) for all local sections \(x\) of~\(L\).
\end{correction}

\begin{proof}
Because of \(2N=0\) an antisymmetric map is symmetric. Let \(a\) and \(b\) be the two germs of \(U\) at a point of~\(Z\). If one goes once around the circle, \(a\) and \(b\) are exchanged. So \(\varphi(a,b)=\varphi(b,a)\) is invariant under this exchange, and it is \(0\) or \(a+b\) in the stalk \(\F_2a\oplus\F_2b\) of~\(N\). Choose local sections representing \(a,b\) on a small open neighbourhood. The equality of germs with \(0\) or \(a+b\) holds for the corresponding sections after shrinking. The neighbourhood still meets \(X\setminus Z\) in a nonempty open set. There both sections restrict to the same generator \(e\), so either value restricts to \(0\), whereas \(\varphi(e,e)=\sigma(e)\neq0\).
\end{proof}

In the margin of scan~16 it is noted that \(\sigma\) is of the form \(x\mapsto\varphi(x,x)\) if and only if a Picard stack with the symmetry \(\sigma\) has a second symmetry that makes it strict. The quotient of the two symmetries depends only on the local isomorphism classes of the arguments. These values glue in \(N\) and give the antisymmetric bilinear map by the two hexagons and the symmetry axiom, as in Theorem~\ref{thm:vi3-picard-twist}\textup{(c)}. Conversely twisting by such a map with diagonal \(\sigma\) changes the self-symmetry to \(2\sigma=0\). In both examples the free Picard stack exists and no change of its symmetry makes it strict. Over a point there is no such example.

We come to the second step. The next lemma contains the reason why it fails. For a Picard stack \(\mathcal P\) let \(E\) be the sheaf of homotopy classes of maps from the Moore spectrum \(\mathbb S/2\) to~\(\mathcal P\). In the homotopy category of spectra twice the identity of \(\mathbb S/2\) is the composite \(\mathbb S/2\to\Sigma\mathbb S\to\mathbb S\to\mathbb S/2\), whose second map is~\(\eta\). For a proof see \cite[Proposition~4.1]{Strickland2013}. If twice the identity were zero, its cofiber would split as the sum of \(\mathbb S/2\) and its suspension. But that cofiber is \(\mathbb S/2\wedge\mathbb S/2\). On the bottom class of each factor \(\mathrm{Sq}^1\) is nonzero, so \(\mathrm{Sq}^2\) is nonzero on the product by the Cartan formula, whereas it vanishes on the proposed sum. Exactness for the Moore cofiber sequence now gives the stated composite, since it is the only possible nonzero map restricting to zero on the bottom cell. This gives the formula in the lemma. For the direct construction by pairs see Gemini 4 Neon's account \cite[Section~2]{NeonSymmetry2026} and Gemini 4 Neon and GPT-6.3 Astra \cite[Section~4, Lemma~3]{GeminiAstra2026Picard}. The reduction in this formula is essential. For instance, for \(N=\Z/4\) the map \({}_2N\to N/2N\) is zero.

\begin{lemma}\label{lem:vi3-mod-two-extension}
Let \(\mathcal P\) be a Picard stack with the invariants \((M,N)\) and the symmetry~\(\sigma\). There is an exact sequence of abelian sheaves
\[
  0\longrightarrow N/2N\xrightarrow{\ \iota\ }E\xrightarrow{\ \pi\ }{}_2M\longrightarrow0
\]
such that \(2e=\iota(\overline{\sigma(\pi(e))})\) for all local sections \(e\) of~\(E\), where the bar denotes reduction in \(N/2N\).
\end{lemma}

\begin{proof}
For an object \(T\) of \(X\) let \(E_0(T)\) be the set of isomorphism classes of pairs \((P,\alpha)\), where \(P\) is an object of \(\mathcal P(T)\) and \(\alpha\colon P\otimes P\to\mathbf 1\) is an isomorphism. An isomorphism from \((P,\alpha)\) to \((P',\alpha')\) is an isomorphism \(u\colon P\to P'\) with \(\alpha'(u\otimes u)=\alpha\). The sum of \((P,\alpha)\) and \((Q,\beta)\) is the pair of \(P\otimes Q\) and \((\alpha\otimes\beta)m\), where
\[
  m\colon(P\otimes Q)\otimes(P\otimes Q)\longrightarrow(P\otimes P)\otimes(Q\otimes Q)
\]
exchanges the two factors in the middle. By the coherence theorem for symmetric monoidal categories \(E_0(T)\) is a commutative monoid. It is a group. Indeed, if \(P'\) is an inverse of \(P\), there is an isomorphism \(\alpha'\colon P'\otimes P'\to\mathbf 1\). The sum of \((P,\alpha)\) and \((P',\alpha')\) is isomorphic to a pair \((\mathbf 1,n)\) with an automorphism \(n\) of~\(\mathbf 1\), and one can change \(\alpha'\) such that \(n=0\). Let \(E\) be the sheaf associated with \(E_0\), and let \(\pi\) take \((P,\alpha)\) to the class of~\(P\).

A section \(x\) of \({}_2M\) is locally the class of an object \(P\), and because of \(2x=0\) there is locally an isomorphism \(P\otimes P\to\mathbf 1\). So \(\pi\) is an epimorphism. A section of its kernel is locally of the form \((\mathbf 1,n)\) with a section \(n\) of~\(N\). An isomorphism from \((\mathbf 1,n)\) to \((\mathbf 1,n')\) is a section \(u\) of \(N\) with \(n=n'+2u\). So the kernel is \(N/2N\).

For \(Q=P\) the isomorphism \(m\) is an automorphism of \((P\otimes P)\otimes(P\otimes P)\), and as an element of \(N\) it is the symmetry \(\sigma([P])\) of the two factors in the middle. We have \(2(P,\alpha)=(P\otimes P,(\alpha\otimes\alpha)m)\). The isomorphism \(\alpha\colon P\otimes P\to\mathbf 1\) takes this pair to \((\mathbf 1,n)\), where \(n\) is the conjugate of \(m\) by \(\alpha\otimes\alpha\). So \(n=\sigma([P])\).
\end{proof}

\begin{correction}\label{corr:vi3-universal-ext3}
Let \(\mathcal D\) be the category of the vector spaces \(0\), \(\F_2\) and \(\F_2^2\) with all linear maps. On the topos of the functors \(\mathcal D\to\Set\) let \(I\) be the abelian sheaf \(V\mapsto V\). The identity of \(I\) is not the symmetry of a Picard stack with the invariants \((I,I)\), not even locally. It follows that on the topos that classifies the triples \((M,N,\sigma)\) the universal homomorphism \(\sigma\) is not the symmetry of a Picard stack, and that \(\Ext^3(M,N)\) is not zero there.
\end{correction}

\sourcecredit{For the assertions on \cite[cote~135, scans~17--18]{GrothCote135} and \cite[cote~103, scans~10--11]{GrothCote103}, see Problem~10 in the two editions cited above. M.~Danilaitis announces the failure of realization on the classifying topos of \(\F_2\)-vector spaces and on classifying topoi of finite groups in the description of his programs \cite{Danilaitis2026PicardPrograms}. This attribution rests on the announcement. The proof here uses Strickland's splitting argument \cite[Proposition~3.8, Lemma~3.9 and the remark following its proof]{Strickland2013}, applied to the three objects as in \cite[Section~3.1]{NeonSymmetry2026}, \cite[Section~5]{GeminiAstra2026PicardV3}.}

\begin{proof}
Suppose that there is such a Picard stack. The lemma gives an exact sequence \(0\to I\to E\to I\to0\) of functors from \(\mathcal D\) to the abelian groups, and multiplication by \(2\) in \(E(\F_2)\) is not zero. We have \(E(0)=0\). By the five lemma the two projections define an isomorphism \(E(\F_2^2)\to E(\F_2)\oplus E(\F_2)\). So \(E\) respects the direct sum \(\F_2\oplus\F_2\), and therefore \(E(f+g)=E(f)+E(g)\) for all linear maps \(f,g\colon\F_2\to\F_2\). For \(f=g=\id\) this gives \(2\,\id_{E(\F_2)}=E(0)=0\), a contradiction.

The final object of the topos is the functor that is represented by the vector space~\(0\). So every covering of it has a section, and a Picard stack that exists locally exists on the whole topos. The last assertion holds because the triple \((I,I,\id)\) is an inverse image of the universal triple.
\end{proof}

\emph{The exchange and the fold.}
Gemini 4 Neon also gives a direct argument. Write \(k=\F_2\). Suppose a realization exists on \(\mathcal D\), and choose an object \(X\) of class \(1\) at \(k\). Let \(X_1,X_2,Y\) be its images at \(k^2\) by the inclusions and the diagonal, respectively. The set
\[
                    \operatorname{Isom}(X_1\otimes X_2,Y)
\]
is a torsor under \(k^2\), since both objects have class \((1,1)\). We work on the presheaf site with the trivial topology. The exchange of the coordinates acts on this torsor. Transport the isomorphism by the exchange, identify the transported \(Y\) with \(Y\) and use the symmetry to put the two factors back in order. The coherence isomorphisms for composition and the symmetry equation make this an involution. If it moves an isomorphism by \(u\in k^2\), then \(u+\tau u=0\), where \(\tau\) exchanges coordinates. Thus \(u\) has equal coordinates.

Now transport to \(k\) by the fold \(\nabla\colon k^2\to k\). The displacement becomes \(\nabla u=0\). On the other hand \(\nabla\tau=\nabla\), so the composition constraints identify the two transports of \(Y\), and both inclusions followed by the fold are the identity. The symmetry used to put the factors back in order therefore acts by the self-symmetry of \(X\), which is \(1\). This is the contradiction.

\emph{The value of the universal obstruction.}
There are three nonzero elements in the target on this small category. We give the calculation that distinguishes them, following Gemini 4 Neon and GPT-6.3 Astra \cite[Theorem~5]{GeminiAstra2026Picard}, \cite[Section~5]{GeminiAstra2026PicardV3}. The finite diagram calculation is due to the first author and the proof with bar chains to the second.

Put \(k=\F_2\), \(V=k^2\). We may work with functors vanishing at zero since the maps to and from zero split off the constant part naturally. Write \(P_0(W)\) for the free abelian group on nonzero \(a\in W\) and \(P_1(W)\) for the free abelian group on pairs of nonzero elements. A symbol with a zero entry stands for zero. These functors are projective. They are summands of the free representables at \(k,V\), respectively. For the second apply \((1-e_1)(1-e_2)\), where \(e_i\) sets coordinate \(i\) to zero. The presentation of addition gives an exact sequence
\[
  0\longrightarrow L\longrightarrow P_1\xrightarrow{\delta}P_0
    \longrightarrow I\longrightarrow0,\qquad
  \delta[a,b]=[a]+[b]-[a+b].
\]
The two complementary projections on \(V\) give \(\Hom(P_1,I)=0\), by the same idempotent on \(I(V)\). Also \(L(k)=0\) since \(\delta(k)\) is multiplication by two. Projecting \(V\) onto its coordinates now gives \(\Hom(L,I)=0\). Thus \(\Ext^1(I,I)=\Ext^2(I,I)=0\), and \(\Ext^3(I,I)=\Ext^1(L,I)\).

Embed \(I\) by evaluation in \(J(W)\), the functions \(W^*\to k\) vanishing at zero. Put \(T=J/I\). Only \(T(V)\) is nonzero. It is \(k\) by summing the three nonzero arguments, since the functions of sum zero are exactly the linear ones. The formula for \(J\), with any abelian group as target, gives the exact right adjoint to evaluation at \(k\), by evaluation of a natural map at \(\id_k\). This adjoint preserves injectives. Hence \(\Ext^i(L,J)=\Ext^i_{\Z}(L(k),k)=0\) for every \(i\). We obtain
\[
  \Ext^3(I,I)\simeq\Hom(L,T)
           \simeq\Hom_{\Gamma}(L(V),k),\qquad \Gamma=\mathrm{GL}(V).
\]
Indeed every singular endomorphism factors through \(k\) or zero.

Choose a basis \(x,y\) of \(V\). The off-diagonal pairs \([gx,gy]\) identify \(L(V)\) by projection with the elements of even augmentation in \(\Z[\Gamma]\). Their boundaries all reduce modulo two to the sum of the three generators of \(P_0(V)\), while \(\delta[a,a]=2[a]\). Thus an even sum has exactly one correction by diagonal terms. If \(\tau\) exchanges \(x,y\), take as coordinates of an invariant functional \(f\)
\[
                     f(2\cdot 1),\qquad f(\tau-1).
\]
They suffice since \(g\mapsto f(g-1)\) is a homomorphism on \(\Gamma\simeq\mathfrak S_3\). Half the augmentation modulo two and the sum modulo two of the coefficients at odd permutations give the two dual functionals. The second is invariant because the even and odd sums agree modulo two.

It remains to locate the transgression. Use three bar directions, with arrays in \(W^{abc}\) in degrees \((a,b,c)\). Faces delete an end slice or add adjacent slices. Degeneracies insert zero slices. Take reduced free integral chains, normalize in all directions, totalize and shift down by three. Call the result \(C\). Before taking free chains, normalization leaves \(W\) in degree \((1,1,1)\) alone, since a tuple of length at least two is a sum of tuples with a zero entry. Thus the diagonal models \(K(W,3)\), by the Eilenberg--Zilber and Dold--Kan comparisons \cite[I, 1.2.2 and 1.3.1--1.3.5]{Illusie1971}. Applying Eilenberg--Zilber again after taking reduced free chains computes its reduced integral homology, naturally in \(W\). Hence \(H_0C=I,\ H_1C=0,\ H_2C=I\) by the stable range above.

Here \(C_0=P_0\) and \(C_1\) has three copies of \(P_1\), oriented to have boundary \(\delta\). In \(C_2\) we have triples and squares. For directions \(h,v\) orient a square so that its boundary is
\begin{align*}
 \partial\begin{pmatrix}a&b\\ c&e\end{pmatrix}
  &=[a,b]_h+[c,e]_h-[a+c,b+e]_h\\
  &\quad-[a,c]_v-[b,e]_v+[a+b,c+e]_v .
\end{align*}
Send triples to zero and each square to the function \(\lambda\mapsto\lambda(b)\lambda(c)\) in \(J(W)\). This gives a cocycle \(\theta\). It vanishes on degenerate squares. For the boundary of a \(3\)-chain of shape \((4,1,1)\) all terms vanish. For \((3,2,1)\) use bilinearity in the two rows or columns, and the same applies after permuting directions. In a cube \((2,2,2)\) only products at opposite vertices survive the cancellation of the two end faces against the middle face in each direction. For a vertex with \(j\) bits equal to one, its product with the opposite vertex occurs \(j(3-j)\) times, once for each pair of unequal bits. This is even. At \(k\) the difference of the antidiagonal and diagonal squares with two ones is a cycle on which \(\theta\) takes the value one at \(\id_k\). Thus \(\theta\) induces \(I\hookrightarrow J\) on \(H_2\), by adjunction.

The boundary of the identity on \(H_2\) is represented by
\[
  0\to I\to C_2/\partial C_3\to C_1\to C_0\to I\to0,
\]
the extension of the two nonzero homology groups of the truncation. For the first dimension shift put \(P_1\) in the \(h\) summand. Pulling back to \(L\) gives the extension whose sections over \(l\) are fillings of \(l_h\) modulo boundaries. Applying \(\theta\) to a filling extends \(I\hookrightarrow J\). Thus the corresponding map \(L\to T\) is obtained by summing its values over the nonzero \(\lambda\). This is independent of the filling because cycles go to \(I\). On one square the sum is \(\det(b,c)\), by expanding the three products.

Write \(D(a,b)\) for the diagonal square with entries \(a,b\). For \(\tau-1\) subtract from \(D(x,y)\) the square with \(b=x,c=y\) and zero diagonal. Its boundary is \([y,x]_h-[x,y]_h\) and its value is one. For \(2\cdot1\) use the square with both rows \((x,y)\) and add \(D(x,x)+D(y,y)-D(x+y,x+y)\). Its boundary in direction \(v\) cancels and the remaining boundary is
\[
              2[x,y]_h-[x,x]_h-[y,y]_h+[x+y,x+y]_h .
\]
The value is again one. This proves \(d_3(\id_I)=(1,1)\). Restriction to \(\mathcal D\) in the covariant functor topoi on finite-dimensional \(k\)-spaces and on finitely presented abelian groups is exact and preserves these chains. Hence both the universal identity and the quotient \(U\to U/2U\) of the universal abelian group have nonzero transgression. This answers the two tests in Problem~10 above.

\phantomsection\label{vi3-universal-target}\emph{The group before restriction.}
On scan~17 Grothendieck considers the topos classifying triples \cite[scan~17]{GrothCote135}. In that topos we have
\[
 \Hom(M,N)=k\cdot\sigma,\qquad
 \Ext^1(M,N)=\Ext^2(M,N)=0,\qquad
 \Ext^3(M,N)=k\cdot d_3(\bar\sigma).
\]
Here \(M,N,\sigma\) are universal, \(k=\F_2\), and \(\bar\sigma\colon M/2M\to N\) is induced by \(\sigma\). We take global \(\Ext\) in the category of abelian sheaves. We give Gemini 4 Neon's representability argument using the three bar directions above.

A triple consists of two abelian groups and a homomorphism \(\sigma\colon M\to N\) with \(2\sigma=0\). Take a small category \(\mathcal A\) of representatives of the finitely presented triples. They are given by finitely many generators of the two sorts and finitely many relations. Thus \(\mathcal A^\op\) has finite limits and its left exact functors into a topos give the triples there. Indeed the free objects give the two sorts and the operations, and a presentation gives the object of solutions of its relations by a finite limit. Conversely taking solutions sends finite colimits of presentations to limits. By Proposition~\ref{prop:vi1-classifying-topos}\textup{(a)} the classifying topos consists of covariant functors on \(\mathcal A\). Its abelian sheaves are all functors to abelian groups, with no additivity condition on the functors.

The underlying set of \(M\) is represented by \(T=(\Z,k,\mathrm{red}_2)\), free on one generator of the first sort. Consequently \(\Z[M^r]\) is projective, and every map from it to \(N\) has the form
\[
     [m_1,\ldots,m_r]\longmapsto
          \sum_{i=1}^r c_i\sigma(m_i),\qquad (c_i)\in N(T^{\oplus r})=k^r ,
\]
by Yoneda. Such a map vanishes at the zero tuple. In the threefold bar complex \(C\) for \(M\), the term of multidegree \((a,b,c)\) is a direct summand of \(\Z[M^{abc}]\). Reduction splits off the zero tuple and normalization splits off the degeneracies \cite[I, 1.3.3 and 1.3.5]{Illusie1971}. Thus \(C\) is a nonnegative complex of projectives after the shift by three. If \(a+b+c>3\) and \(a,b,c\ge1\), every array supported at a single entry has a zero slice, hence is degenerate. A map out of the normalized quotient must kill these arrays. The displayed formula then forces every coefficient to vanish.

It follows that \(\Hom(C,N)\) is \(k\) in degree zero alone. In the spectral sequence
\[
 \Ext^p(H_q C,N)\ \Longrightarrow\ H^{p+q}\bigl(\Hom(C,N)\bigr)
\]
we have \(H_0C=M,\ H_1C=0,\ H_2C=M/2M\). Nothing can hit the terms \((1,0)\) and \((2,0)\). The only possible differential into \((3,0)\) or out of \((0,2)\) is
\[
  d_3\colon\Hom(M/2M,N)\longrightarrow\Ext^3(M,N).
\]
It is therefore an isomorphism. The source is generated by \(\bar\sigma\), since the unary formula above gives all maps \(M\to N\) and they kill \(2M\).

The same proof applies to the two universal examples of Problem~10. For finite-dimensional \(k\)-spaces take \(T=k\) with both functors the underlying group. For finitely presented abelian groups take \(T=\Z\) with the underlying group and its quotient modulo two. In both cases \(N(T^{\oplus r})=k^r\) again. In all three cases restriction to \(\mathcal D\), using \(W\mapsto(W,W,\id)\) for triples, sends the generator to \((1,1)\) by naturality of the boundary. The image is precisely the diagonal subgroup of \(k^2\). The argument with all powers cannot be repeated on \(\mathcal D\). Already the third power of the underlying set functor would need a representing space of dimension three, as evaluation at \(k\) shows.

\begin{counterexample}\label{ce:vi3-obstruction-over-a-space}
Let \(F\) be the field with four elements, \(\omega\in F\) an element outside of \(\F_2\), and \(V=F^2\), considered as a vector space over~\(\F_2\). The matrices
\[
  g=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad h=\begin{pmatrix}1&\omega\\0&1\end{pmatrix}
\]
commute, and \(g^2=h^2=1\). Let \(X=\mathbb{RP}^2\times\mathbb{RP}^2\), and let \(M\) be the locally constant sheaf on \(X\) with the stalk \(V\) on which the two generators of \(\pi_1(X)=(\Z/2)^2\) act by \(g\) and~\(h\). The identity of \(M\) is not the symmetry of a Picard stack with the invariants \((M,M)\). So its image in \(\Ext^3(M,M)\) is not zero, although the first step can be carried out on~\(X\).
\end{counterexample}

\sourcecredit{Khare and Merkurjev show that the representation given by \(g\) and \(h\) cannot be lifted to \(\Z/4\) \cite[Proposition~4.1]{KhareMerkurjev2026}. We use their computation. The use of \(\mathbb{RP}^2\times\mathbb{RP}^2\) is the adaptation of Claude Fable 5.2 and Claude Opus 5.6 in this chapter. For three factors and the connection with this representation see \cite[Sections~3.3--3.4, Lemma~3.5 and Theorems~3.6--3.7]{NeonSymmetry2026} and the comparison below.}

\begin{proof}
Suppose that there is such a Picard stack. The lemma gives an extension \(0\to M\xrightarrow{\iota}E\xrightarrow{\pi}M\to0\) with \(2e=\iota(\pi(e))\). So in the stalks of \(E\), which are modules over \(\Z/4\), the elements killed by \(2\) are the multiples of~\(2\). Therefore the stalks are free modules of rank~\(4\), and \(E/2E\cong M\). On an open set \(W\) that is homeomorphic to \(\mathbb R^4\) the sheaf \(M\) is constant and \(H^1(W,M)=0\). So \(E(W)\to M(W)\) is surjective, and by the five lemma \(E\) is constant on~\(W\). It follows that \(E\) is locally constant. It is given by two commuting automorphisms \(A\) and \(B\) of \((\Z/4)^4\) with \(A^2=B^2=1\), which are \(g\) and \(h\) modulo~\(2\).

We show that this is impossible. Let \(S=Fe_1\subset V\). The maps \(n_g=g-1\) and \(n_h=h-1\) have the kernel~\(S\) and the image~\(S\). If one takes a basis of \((\Z/4)^4\) that lifts the basis \(e_1\), \(\omega e_1\), \(e_2\), \(\omega e_2\) of \(V\), one finds liftings \(\tilde n_g\) and \(\tilde n_h\) of \(n_g\) and \(n_h\) for which all products of two factors are zero. Then \(A=1+\tilde n_g+2x\) and \(B=1+\tilde n_h+2y\) with endomorphisms \(x\) and \(y\) of~\(V\), and modulo~\(4\) one has
\begin{gather*}
  A^2=1+2(n_g+n_gx+xn_g),\qquad B^2=1+2(n_h+n_hy+yn_h),\\
  AB-BA=2(n_gy+yn_g+n_hx+xn_h).
\end{gather*}
So the conditions are \(n_gx+xn_g=n_g\), \(n_hy+yn_h=n_h\) and \(n_gy+yn_g=n_hx+xn_h\). By the first one \(n_gx\) is zero on~\(S\), so \(x\) maps \(S\) into itself, and by the second one so does~\(y\). Let \(x_S\) and \(y_S\) be the restrictions to \(S\), and let \(x_T\) and \(y_T\) be the endomorphisms of \(V/S\). We identify \(V/S\) with \(S\) by means of~\(n_g\). Then \(n_h\) is the multiplication by~\(\omega\), and the conditions are
\[
  x_S+x_T=1,\qquad y_S\omega+\omega y_T=\omega,\qquad y_S+y_T=x_S\omega+\omega x_T
\]
in the ring of the endomorphisms of \(S\) over~\(\F_2\). If one eliminates \(x_T\) and then \(y_T\), the second one becomes
\[
  (y_S\omega+\omega y_S)+\omega(x_S\omega+\omega x_S)=\omega+\omega^2=1.
\]
We identify \(S\) with~\(F\). The endomorphisms of \(F\) over \(\F_2\) are the maps \(z=z_0+z_1\phi\) with \(z_0,z_1\in F\), where \(\phi\) is the Frobenius map. Because of \(\phi\omega=\omega^2\phi\) one has \(z\omega+\omega z=z_1(\omega^2+\omega)\phi=z_1\phi\). So the left side is in \(F\phi\), and it cannot be equal to~\(1\).
\end{proof}

\begin{remark}\label{rem:vi3-obstruction-is-a-lifting-problem}
Let \(M\) be a sheaf of vector spaces over~\(\F_2\). A Picard stack with the invariants \((M,M)\) and the symmetry \(\id_M\) gives a sheaf \(E\) of flat modules over \(\Z/4\) with \(E/2E\cong M\). So the identity of \(M\) can be a symmetry only if \(M\) can be lifted to~\(\Z/4\). The functor \(I\) of Correction~\ref{corr:vi3-universal-ext3} cannot be lifted, and in the last example the reason is that a representation of \((\Z/2)^2\) over \(\F_2\) cannot always be lifted. Khare and Merkurjev show that all finite-dimensional representations of a finite group over \(\F_2\) can be lifted to \(\Z/4\) only if its Sylow \(2\)-subgroups are cyclic \cite[Propositions~2.3, 4.1, 4.2 and the proof of Theorem~1.1]{KhareMerkurjev2026}. Indeed liftability passes to subgroups by induction and restriction and the direct summand argument of their Section~2. Thus neither the Klein group nor the quaternion group of order eight can occur. A finite \(2\)-group with all abelian subgroups cyclic is cyclic or generalized quaternion, and in the latter case contains that quaternion group. So for every other finite group \(G\) there is an example on the topos of the \(G\)-sets. 

The representation in \cite[Lemma~3.5]{NeonSymmetry2026} acts on \(\F_2^2\oplus\F_2^2\) by three upper block triangular matrices \(g_i\) with identity blocks on the diagonal and upper right blocks
\[
           A_1=E_{11},\qquad A_2=E_{22},\qquad A_3=E_{12}+E_{21}.
\]
It contains the preceding test on restriction. Products add these blocks. The generators \(g_1g_2,g_2g_3\) of a subgroup of order four have blocks \(1\) and \(E_{12}+E_{21}+E_{22}\). In the basis \(1,\omega\) of \(F\) the latter is multiplication by \(\omega\), since \(\omega^2=1+\omega\). A lift of the three generators would restrict to the impossible lift just considered. This also explains the scope of the calculation reported in \cite[p.~543]{Hua2026OpenProblems}. Testing the three pairs of original generators misses this subgroup.

Indeed each of those pairs lifts. For an upper right block \(A_i\) take as lift over \(\Z/4\) the upper triangular block matrix with the same \(0,1\) entries above the diagonal, and diagonal blocks \(1+2P_i,1+2S_i\). It squares to the identity when \(P_iA_i+A_iS_i=A_i\) modulo two. For commutation we need \(P_iA_j+A_jS_i=P_jA_i+A_iS_j\). For the first pair use \(P_i=A_i,\ S_i=0\) for \(i=1,2\). For \(1,3\) take \(P_1=1,\ S_1=0,\ P_3=E_{11}+E_{21},\ S_3=E_{11}+E_{12}\). Both sides of the commutation test are \(A_3\). Swapping the two basis vectors in both blocks gives the case \(2,3\). The calculation concerns representations. The passage from stacks to extensions still requires Lemma~\ref{lem:vi3-mod-two-extension}.

There is a separate question after a lift has been chosen. For \(\mathrm{GL}_n(\Z/4)\) acting by reduction on \(\F_2^n\), the tautological lift already exists. Danilaitis describes a further class \(\kappa_n\) in \(H^3(\mathrm{GL}_n(\Z/4),M_n(\F_2))\). The description of the archive \cite{Danilaitis2026PicardPrograms} covers \(n\le3\). Its accompanying guide reports \(\kappa_3=0\) and also announces \(\kappa_4\ne0\) (Computations~8.5 and~8.6). The files named for the latter computation are absent from that deposit. We leave this assertion with its source and use only the necessary condition proved here.
\end{remark}

\subsection*{Group schemes in characteristic two}

In algebraic geometry the obstruction is related to the Frobenius morphism.

\begin{proposition}\label{prop:vi3-symmetry-and-frobenius}
Let \(S\) be a scheme of characteristic~\(2\). We consider Picard stacks on the category of all schemes over \(S\) with the fppf topology.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M\) be a flat commutative group scheme over \(S\) with \(2M=0\), and let \(\sigma\colon M\to\mathbb G_a\) be the symmetry of a Picard stack. Then \(\sigma\) is zero on the kernel of the Frobenius \(M\to M^{(2)}\).
\item A homomorphism \(\sigma\colon\mathbb G_a\to\mathbb G_a\), written \(x\mapsto\sum_{i\ge0}a_ix^{2^i}\), is the symmetry of a Picard stack if and only if \(a_0=0\). Here \(a_i\in\Gamma(S,\mathcal O_S)\), with only finitely many nonzero on each affine open.
\end{enumerate}
\end{proposition}

\sourcecredit{For affine \(S\) part~\textup{(b)} is in \cite[Section~4]{GeminiAstra2026Picard}, and for finite locally free \(M\) of additive type part~\textup{(a)} is contained in Theorem~4 there.}

\begin{proof}
(a) Lemma~\ref{lem:vi3-mod-two-extension} gives an extension \(0\to\mathbb G_a\xrightarrow{\iota}E\xrightarrow{\pi}M\to0\) with \(2e=\iota(\sigma(\pi(e)))\). Over any affine open of \(M\) this \(\mathbb G_a\)-torsor is trivial, by fppf cohomology of quasi-coherent modules \cite[Tags 03AJ, 03P2 and 01XB]{StacksProject}. Thus \(E\) is obtained by gluing affine lines over the opens of \(M\) and is flat over~\(S\). Therefore the multiplication by \(2\) in \(E\) is the composite of the Frobenius \(F_E\colon E\to E^{(2)}\) and the Verschiebung \(V_E\colon E^{(2)}\to E\) \cite[Expos\'e~VII\(_{\mathrm A}\), 4.3, formula \textup{(*)} and the last example in~4.3.1]{SGA3}. Here flatness suffices for the functorial Verschiebung. Let \(x\) be a section of \(M\) that is killed by the Frobenius. Locally \(x=\pi(e)\) with a section \(e\) of~\(E\). Then \(F_E(e)\) goes to \(0\) in \(M^{(2)}\), so it is a section of the subgroup \(\mathbb G_a^{(2)}\) of~\(E^{(2)}\). On this subgroup \(V_E\) is the Verschiebung of~\(\mathbb G_a\), and this is zero. So \(2e=0\), and hence \(\sigma(x)=0\).

(b) On each affine open the additive polynomials have the displayed form \cite[Proposition~3.9]{Poguntke2017}. Indeed for an exponent with at least two nonzero binary digits some intermediate binomial coefficient is odd, by expanding \((1+T)^m\) as a product of the corresponding \(1+T^{2^i}\). Thus the coefficient of that exponent is zero. Uniqueness glues the coefficients without a uniform bound on the degree. The kernel of the Frobenius of \(\mathbb G_a\) is the group \(\alpha_2\) of the sections \(x\) with \(x^2=0\), and on it \(\sigma\) is the multiplication by~\(a_0\). This is zero only if \(a_0=0\). Conversely, for \(a_0=0\) we have \(\sigma(x)=\varphi(x,x)\) with the bilinear map \(\varphi(x,y)=\sum_{i\ge1}a_i(xy)^{2^{i-1}}\). It is antisymmetric, because we are in characteristic~\(2\). So one obtains the Picard stack from the strict one with the trivial class by multiplying the symmetry by~\(\varphi\).
\end{proof}

Thus on a nonempty base neither the identity of \(\mathbb G_a\) nor the inclusion \(\alpha_2\to\mathbb G_a\) is the symmetry of a Picard stack, and \(\Ext^3(\mathbb G_a,\mathbb G_a)\) is nonzero. This changes if one admits only perfect schemes, on which \(x\mapsto x^2\) is bijective. There one has \(x=\varphi(x,x)\) with \(\varphi(x,y)=x^{1/2}y^{1/2}\).

\emph{A section of \(Q\) which does not lift globally.}
Take the example of Gemini 4 Neon and GPT-6.3 Astra \cite[Sections~3--4, Theorem~4]{GeminiAstra2026PicardV3}. The Frobenius calculation and the example are due to GPT-6.3 Astra. We give the cocycle argument directly for this group. For its interpretation by the co-Lie complex see Book~II, Tome~A, Proposition~4.180 and the following remark \cite[pp.~262--263]{TomeIIA}. Our \(M\) is the group denoted there by \(H\). The map below is the differential \(\rho\) of its co-Lie complex, whose shifted dual has differential \(\rho^\vee\).

On \(S=\mathbb P^1_{\F_2}\) with coordinates \(s,t\) put
\[
  D=\mathcal O\oplus\mathcal O(-1)^{\oplus2},\qquad
  \rho\colon F_S^*D\longrightarrow D,\quad
          (a,b,c)\longmapsto(s^2 b+t^2 c,0,0).
\]
Here \(F_S\) is absolute Frobenius. Take the algebra generated by the primitive functions \(D\) with relations \(u^2=\rho(1\otimes u)\) as in \cite[Definition~3.10 and Theorem~3.13]{Poguntke2017}. Let \(M\) be its relative spectrum. In a common frame of the two copies of \(\mathcal O(-1)\), write \(x,y,z\) for the generators, and \(s',t'\) for the coordinates of \(s,t\) in the dual frame. The relations are
\[
                   x^2=0,\qquad y^2=(s')^2 x,\qquad z^2=(t')^2 x .
\]
They respect addition since their two sides are primitive. Successive division by monic quadratics gives the eight square-free monomials as basis. Thus \(M\) is finite locally free of rank eight, commutative and killed by two.

Take \(\sigma=x\colon M\to\mathbb G_a\). Where \(s\) is invertible use the pairing \((s')^{-2}y(g)y(h)\), and where \(t\) is invertible use \((t')^{-2}z(g)z(h)\). Each is biadditive and symmetric, with diagonal \(x\). Translate the symmetry on the split stack \(M\times B\mathbb G_a\) by this pairing. Biadditivity gives the two hexagons and twice the pairing is zero. Thus \(\sigma\) belongs to \(Q(S)\).

Suppose now that there were a global realization. By Lemma~\ref{lem:vi3-mod-two-extension} its extension has doubling \(x\). On each affine chart choose a section of the torsor over \(M\), normalized at zero. In these coordinates the group law adds a symmetric cocycle \(c(g,h)\) in the last coordinate. It vanishes on the axes, and \(c(g,g)=x(g)\). Write it in the square-free basis in each variable. The coefficients of
\[
                      x(g)x(h),\qquad y(g)y(h),\qquad z(g)z(h)
\]
do not depend on the section. A change of section adds the coboundary of a function \(f\), and in \(f(g+h)\) no square-free monomial can give the same generator in both variables. Under change of frame these three coefficients therefore give a global section \((a,b,c')\) of \(F_S^*D=\mathcal O\oplus\mathcal O(-2)^{\oplus2}\). In evaluating on the diagonal, unequal monomials cancel in pairs. A monomial of degree at least two has square zero by the relations. Hence
\[
              x=(s^2b+t^2c')x.
\]
This requires a global lift of \((1,0,0)\) through \(\rho\). But both \(b\) and \(c'\) vanish since \(H^0(S,\mathcal O(-2))=0\). Thus the global obstruction in \(\Ext^3(M,\mathbb G_a)\) is nonzero although it vanishes on the two charts. In particular the assertion about lifting sections in the letter \cite[scan~6]{GrothCote134-1} needs a global condition even after replacing the last sheaf by \(Q\).

\section{Matrix algebras on a topos and gerbes}\label{sec:vi3-matrix-gerbes}

Let \(\mathcal O\) be a sheaf of commutative rings on a space or on a topos. The sheaves of algebras that are locally isomorphic to a matrix algebra \(M_r(\mathcal O)\), with \(r\ge1\), are called \emph{Azumaya algebras}. The simplest ones are the algebras \(\uEnd(G)\), where \(G\) is a locally free module of finite positive rank. The Brauer group measures how far an Azumaya algebra \(A\) is from being of this form. The definition for a locally ringed topos allows a stabilization. The class of \(A\) is zero if there exist locally free modules \(E\) and \(F\) of finite positive rank and an isomorphism \(A\otimes\uEnd(E)\cong\uEnd(F)\). On scans~31 and~33 of cote~161-3 \cite{GrothCote161-3} Grothendieck shows that \(A\) is then isomorphic to \(\uEnd(G)\) for a locally free module \(G\), and the given isomorphism allows us to recover \(G\) with its identification \(G\otimes E\cong F\). He proves this by comparing two gerbes. We give another proof, which is shorter, and then explain what the statement means for the gerbe that belongs to an Azumaya algebra. Between the two pages lies a sheet with formulas on cocycles and torsors of higher order (scan~32), with which we end.

Let \(T\) be a topos with a commutative ring \(\mathcal O\). It is \emph{locally ringed} if for every object \(U\) and every \(f\in\mathcal O(U)\) the two subobjects of \(U\) on which \(f\) and \(1-f\) are invertible cover \(U\) \cite[IV, 13.9]{SGA4}. Modules and algebras are \(\mathcal O\)-modules and \(\mathcal O\)-algebras. A module is \emph{locally free of rank \(\ge1\)} if it is locally isomorphic to \(\mathcal O^e\) with a natural number \(e\ge1\), which need not be the same everywhere.

In particular, when we use the Brauer relation, neither of the stabilizing modules can have rank zero. Otherwise \(E=F=0\) would give the same test for every algebra. This is the force of the insertions on scan~31. For the scheme version compare \cite[Tag~0A2J]{StacksProject}.

There is a convention about zero rings in the condition of \cite[IV, Exercise~13.9(b)]{SGA4}. The cover by the invertibility loci of \(f\) and \(1-f\) suffices for the module arguments below. When speaking of a decomposition into disjoint ranks we also require that \(\mathcal O(U)=0\) imply that \(U\) is initial, as in \cite[arXiv v2, §2.5]{FirstWilliams2020}. Without this convention, on any piece where the ring is zero all free modules are isomorphic. Thus a calculation giving unequal finite ranks there allows us to choose the same positive rank on both sides. Indeed on a piece where two free modules of different ranks are isomorphic, taking sections and reducing modulo any maximal ideal would give vector spaces of different dimensions, so the ring of sections is zero.

\subsection*{Modules over a matrix algebra}

\begin{lemma}\label{lem:vi3-modules-over-matrix-algebra}
  Let \(T\) be a topos with a commutative ring \(\mathcal O\), let \(E\) be a locally free module of rank \(\ge1\), and let \(M=\uEnd(E)\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The functor \(G\mapsto G\otimes E\) is an equivalence from the category of \(\mathcal O\)-modules to the category of \(M\)-modules, and \(F\mapsto\uHom_M(E,F)\) is quasi-inverse to it.
    \item For every algebra \(A\) the elements of \(A\otimes M\) that commute with \(1\otimes M\) are the elements \(a\otimes1\) with \(a\in A\).
  \end{enumerate}
\end{lemma}
\sourcecredit{This is the matrix case of Morita's theorem. For the module equivalence over a ring see \cite[§17, pp.~44--45]{Bass1964Stable}.}

\begin{proof}
  The adjunction morphisms \(G\to\uHom_M(E,G\otimes E)\) and \(\uHom_M(E,F)\otimes E\to F\) are defined on all of \(T\), and one can verify locally that they are isomorphisms. The same is true for (b). So we can suppose that \(E=\mathcal O^e\) and \(M=M_e(\mathcal O)\). Let \(e_{ij}\) be the elementary matrices, and let \(F\) be an \(M\)-module. Then \(F\) is the direct sum of the \(e_{ii}F\), and \(e_{i1}\) defines an isomorphism from \(e_{11}F\) to \(e_{ii}F\). A homomorphism of \(M\)-modules \(E\to F\) is determined by the image of the first basis vector, which can be any section of \(e_{11}F\). So \(\uHom_M(E,F)=e_{11}F\), and the second adjunction morphism is the isomorphism \((e_{11}F)^e\to F\). If \(F=G\otimes E\), then \(e_{11}F=G\). In (b) one has \(A\otimes M=M_e(A)\), and a matrix with entries in \(A\) that commutes with all \(e_{ij}\) is a scalar matrix.
\end{proof}

\begin{lemma}\label{lem:vi3-direct-factor-locally-free}
  On a locally ringed topos every direct factor of \(\mathcal O^n\) is locally free of finite rank.
\end{lemma}
\sourcecredit{Well known; for factors of rank \(1\) see \cite[Tag~0B8Q]{StacksProject}.}

\begin{proof}
  Let \(p\) be an \((n\times n)\)-matrix over \(\mathcal O(U)\) with \(p^2=p\). For a subset \(I\) of \(\{1,\dots,n\}\) let \(g_I\) be the matrix whose column with the index \(j\) is that of \(p\) if \(j\in I\), and that of \(1-p\) if \(j\notin I\). Since the determinant is linear in each column, we have
  \[
    \sum_I\det(g_I)=\det\bigl(p+(1-p)\bigr)=1.
  \]
  If a sum of two elements is a unit, divide both terms by the sum and apply the cover condition. Induction on the number of terms now covers \(U\) by the subobjects on which one of the \(\det(g_I)\) is invertible. On such a subobject the columns of \(g_I\) are a basis of \(\mathcal O^n\). Those with an index in \(I\) belong to the image of \(p\), and the others to the kernel of~\(p\). As \(\mathcal O^n\) is the direct sum of the image and the kernel, those with an index in \(I\) are a basis of the image.
\end{proof}

\begin{theorem}\label{thm:vi3-matrix-gerbe}
  Let \(T\) be a locally ringed topos. Let \(\mathcal C\) be the category of the pairs \((G,E)\) of locally free modules of rank \(\ge1\). Let \(\mathcal C'\) be the category of the quadruples \((A,E,F,\varphi)\), where \(A\) is an algebra, \(E\) and \(F\) are locally free modules of rank \(\ge1\), and \(\varphi\colon A\otimes\uEnd(E)\to\uEnd(F)\) is an isomorphism of algebras. In both cases we take only the isomorphisms as morphisms. Then
  \[
    (G,E)\longmapsto\bigl(\uEnd(G),\,E,\,G\otimes E,\,\varphi_{G,E}\bigr),\qquad\varphi_{G,E}(x\otimes y)=x\otimes y,
  \]
  is an equivalence from \(\mathcal C\) to \(\mathcal C'\). Let \(\uEnd(E)\) operate on \(F\) by \(\varphi\). Then \((A,E,F,\varphi)\mapsto\bigl(\uHom_{\uEnd(E)}(E,F),E\bigr)\) is a quasi-inverse functor.
\end{theorem}
\sourcecredit{\cite[cote~161-3, scans~31, 33]{GrothCote161-3}, for algebras \(A\) that are locally isomorphic to a matrix algebra. GPT-6 Astra (OpenAI, ChatGPT Pro mode, 4~December 2026) gave the centralizer calculation, distinguished projective from locally free modules and identified the scalar in the fixed-rank argument.}

An isomorphism from \((A,E,F,\varphi)\) to \((A',E',F',\varphi')\) consists of isomorphisms \(\lambda\colon A\to A'\), \(v\colon E\to E'\) and \(w\colon F\to F'\) with
\[
  w\,\varphi(a\otimes y)\,w^{-1}=\varphi'\bigl(\lambda(a)\otimes vyv^{-1}\bigr).
\]

\begin{proof}
  Let \((A,E,F,\varphi)\) be an object of \(\mathcal C'\), and let \(M=\uEnd(E)\). An element \(y\) of \(M\) operates on \(F\) by \(\varphi(1\otimes y)\). Let \(G=\uHom_M(E,F)\). By Lemma~\ref{lem:vi3-modules-over-matrix-algebra}(a) the canonical morphism \(\theta\colon G\otimes E\to F\) is an isomorphism of \(M\)-modules. Locally \(F\) is a direct sum of \(e\ge1\) modules isomorphic to \(G\), so \(G\) is locally a direct factor of a free module of finite rank. By Lemma~\ref{lem:vi3-direct-factor-locally-free} it is locally free, and its rank is \(\ge1\), because this is true for \(F\). By Lemma~\ref{lem:vi3-modules-over-matrix-algebra}(b) the isomorphism \(\varphi\) maps \(A\) onto the algebra of the endomorphisms of the \(M\)-module \(F\), and by part (a) of that lemma these are the endomorphisms \(\theta(x\otimes1)\theta^{-1}\) with \(x\in\uEnd(G)\). So there is an isomorphism \(\psi\colon A\to\uEnd(G)\) with
  \[
    \varphi(a\otimes y)=\theta\,(\psi(a)\otimes y)\,\theta^{-1}.
  \]
  This means that \((\psi,\id,\theta^{-1})\) is an isomorphism from \((A,E,F,\varphi)\) to the image of \((G,E)\).

  Now let \((\lambda,v,w)\) be an isomorphism between the images of \((G,E)\) and \((G',E')\). So we have \(w(x\otimes y)w^{-1}=\lambda(x)\otimes vyv^{-1}\). It follows that the isomorphism \((1\otimes v^{-1})w\) from \(G\otimes E\) to \(G'\otimes E\) commutes with the operation of \(\uEnd(E)\). By Lemma~\ref{lem:vi3-modules-over-matrix-algebra}(a) it is equal to \(u\otimes1\) for exactly one isomorphism \(u\colon G\to G'\). So \(w=u\otimes v\), and then \(\lambda(x)=uxu^{-1}\). Hence \((\lambda,v,w)\) is the image of exactly one isomorphism \((u,v)\).
\end{proof}

Grothendieck's proof is the following. Both categories are the categories of global sections of stacks over \(T\), and he works on the parts in which the ranks \(g\) of \(G\) and \(e\) of \(E\) are fixed. Here the algebra in \(\mathcal C'\) is initially assumed to be locally a matrix algebra. For varying ranks the sum in the manuscript is a sum of stacks, so the choice of a part is local. He shows that in each part all objects are locally isomorphic to \((\mathcal O^g,\mathcal O^e)\) or to its image. So the two parts are gerbes, and it is sufficient to compare the automorphisms of these two objects. This leads to the statement: if \(\lambda\), \(v\) and \(w\) are automorphisms of \(M_g(\mathcal O)\), \(\mathcal O^e\) and \(\mathcal O^g\otimes\mathcal O^e\) with \(w(x\otimes y)w^{-1}=\lambda(x)\otimes vyv^{-1}\), then there is locally exactly one \(u\in\GL_g(\mathcal O)\) with \(\lambda(x)=uxu^{-1}\) and \(w=u\otimes v\). For the second step, choose \(u_0\) locally with \(\lambda=\operatorname{Ad}(u_0)\). Then \((u_0\otimes v)^{-1}w\) commutes with the full matrix algebra, so is multiplication by a unit \(a\). Thus \(u=au_0\) works, and uniqueness follows by choosing a basis of \(E\) and using its first vector. Both steps use that every automorphism of a matrix algebra is locally inner. In the proof above this is not used. It follows from the two lemmas.

\begin{corollary}\label{cor:vi3-locally-inner}
  Let \(G\) and \(G'\) be locally free modules of rank \(\ge1\) on a locally ringed topos, and let \(\lambda\colon\uEnd(G)\to\uEnd(G')\) be an isomorphism of algebras. Then there is locally an isomorphism \(u\colon G\to G'\) with \(\lambda(x)=uxu^{-1}\), and \(u\) is determined up to multiplication by a unit of~\(\mathcal O\).
\end{corollary}
\sourcecredit{Auslander and Goldman; see \cite[Th\'eor\`eme~5.10, 5.12]{GrothendieckBrauerI}. For locally ringed topoi see Giraud \cite[V, Lemma~4.1, pp.~340--341]{Giraud1971} and \cite[arXiv v2, §2.5, Proposition~2.5.2]{FirstWilliams2020}. The lifting to a matrix is local, so the quotient by scalars here is the sheaf quotient.}

\begin{proof}
  Let \(\uEnd(G)\) operate on \(G'\) by \(\lambda\), and let \(L=\uHom_{\uEnd(G)}(G,G')\). By Lemma~\ref{lem:vi3-modules-over-matrix-algebra}(a) we have an isomorphism \(L\otimes G\cong G'\) that is compatible with \(\lambda\). By Lemma~\ref{lem:vi3-direct-factor-locally-free} \(L\) is locally free. The modules \(G\) and \(G'\) have the same rank, because \(\uEnd(G)\) and \(\uEnd(G')\) do. So \(L\) has the rank \(1\). Locally \(L\) is isomorphic to \(\mathcal O\), and we obtain an isomorphism \(u\colon G\to G'\) with \(ux=\lambda(x)u\). If \(u'\) is another one, then \(u^{-1}u'\) commutes with \(\uEnd(G)\), and by Lemma~\ref{lem:vi3-modules-over-matrix-algebra}(b) it is a unit of~\(\mathcal O\).
\end{proof}

\begin{corollary}\label{cor:vi3-stably-trivial-algebra}
  Let \(A\) be an algebra on a locally ringed topos, let \(E\) and \(F\) be locally free modules of rank \(\ge1\), and let \(\varphi\colon A\otimes\uEnd(E)\to\uEnd(F)\) be an isomorphism of algebras. There are a locally free module \(G\) of finite positive rank and isomorphisms \(\psi\colon A\to\uEnd(G)\) and \(\theta\colon G\otimes E\to F\) with \(\varphi(a\otimes y)=\theta(\psi(a)\otimes y)\theta^{-1}\). The triple \((G,\psi,\theta)\) is unique up to a unique isomorphism.
\end{corollary}
\sourcecredit{\cite[cote~161-3, scan~33]{GrothCote161-3}. For comparison, Bass \cite[Corollary~17.2(2), p.~46]{Bass1964Stable} recovers the Brauer class of an Azumaya algebra over a commutative ring from its module category over that ring, assuming that the maximal spectrum is noetherian of finite dimension. For the equivalence of the Brauer and Morita relations over an arbitrary commutative ring see First \cite[arXiv v5, Theorem~9.2 and Proposition~9.4]{First2015}. Here \(A\) is not assumed to be Azumaya. If \(A\) is an Azumaya algebra on \(T\), it follows also from the injectivity of the map \(\operatorname{Br}(T)\to H^2(T,\mathcal O^*)\) \cite[Proposition~1.4, Section~2]{GrothendieckBrauerI}.}

\begin{proof}
  Such a triple is the same as an object of \(\mathcal C\) of the form \((G,E)\) with an isomorphism from \((A,E,F,\varphi)\) to its image that is the identity on~\(E\). So the statement follows from Theorem~\ref{thm:vi3-matrix-gerbe}.
\end{proof}

He first supposed that \(A\) is an Azumaya algebra. Then he crossed this out, and at the end of the page he begins to show that it follows from the other hypotheses.

\begin{correction}[161-3, scan~33]\label{corr:vi3-unique-module}
  He writes that \(G\) and \(\psi\) are determined up to a unique isomorphism. This is right if one adds the isomorphism \(\theta\), and not otherwise. If \(L\) is an invertible module, then \(\uEnd(L\otimes G)=\uEnd(G)\), so \(L\otimes G\) can take the place of \(G\); by the proof of Corollary~\ref{cor:vi3-locally-inner} one obtains all possible modules in this way. And every unit of \(\mathcal O\) is an automorphism of \((G,\psi)\). For example, if \(A=\mathcal O\), then \(G\) can be any invertible module. In the example of GPT-6.2 Astra (OpenAI, ChatGPT Work, max) for scan~33, the two automorphisms \(1,-1\) of a line over \(\mathbf F_3\) act identically on its endomorphism algebra. With \(\theta\) fixed, an automorphism \(u\) must satisfy \(\theta(u\otimes1)=\theta\), which forces \(u=1\).
\end{correction}

\begin{example}\label{ex:vi3-not-locally-ringed}
  On scan~31 he first wrote that \(T\) is a ringed topos, and then he inserted that it is locally ringed. This is necessary. Let \(T\) be the topos of sets with the ring \(R=\Z[\sqrt{-5}]\), so that the locally free modules of finite rank are the free ones. Write \(s=\sqrt{-5}\) and \(P=(2,1+s)\). The quotient by \(P\) has order two, whereas no element of \(R\) has norm \(a^2+5b^2=2\), so \(P\) is not principal. We have \(P^2=2R\), since all generator products lie in \(2R\) and \(4,(1+s)(1-s)=6\) lie in \(P^2\). The two columns \((2,1-s)\) and \((1+s,4)\) give an isomorphism \(R^2\to P\oplus P\). Indeed their determinant is \(2\) and the entries of the adjugate belong to \(P\), so division by \(2\) after applying the adjugate takes \(P\oplus P\) back into \(R^2\). Thus \(P\oplus P\cong R\oplus P^2=R\oplus2R\) is free. An isomorphism \(\theta\colon P\otimes R^2\to R^2\) defines an isomorphism of algebras \(\varphi\colon\uEnd(R^2)\to\uEnd(P\otimes R^2)\to\uEnd(R^2)\). The quadruple \((R,R^2,R^2,\varphi)\) does not come from two free modules, because \(\uHom_{\uEnd(R^2)}(R^2,R^2)\), with the operation on the second \(R^2\) that is defined by \(\varphi\), is isomorphic to~\(P\). On an arbitrary ringed topos one has to admit for \(G\) and for \(F\) all modules that are locally direct factors of free modules of finite rank, and then the proof of the theorem remains valid.
\end{example}

\subsection*{The gerbe of an Azumaya algebra}

A \emph{gerbe} on \(T\) is a stack of groupoids over \(T\) that has objects locally, and in which any two objects are locally isomorphic. Let \(A\) be an Azumaya algebra on the locally ringed topos \(T\). For an object \(U\) of \(T\) let \(\mathcal G_A(U)\) be the category of the pairs \((G,\psi)\) of a locally free module \(G\) on \(U\) and an isomorphism \(\psi\colon A|_U\to\uEnd(G)\), with the isomorphisms as morphisms. By Corollary~\ref{cor:vi3-locally-inner} \(\mathcal G_A\) is a gerbe, and the automorphisms of each of its objects are the units of \(\mathcal O\). Such gerbes are classified by the group \(H^2(T,\mathcal O^*)\). The class of \(\mathcal G_A\) is zero if and only if there is an object over all of \(T\), that is, if \(A\) is isomorphic to \(\uEnd(G)\) for a locally free module \(G\) on \(T\) (see \cite[V, \S 4]{Giraud1971}). In a letter to Breen Grothendieck considers these gerbes for all Azumaya algebras together (Proposition~\ref{prop:vi4-azumaya}).

For a locally free module \(E\) of rank \(\ge1\) Theorem~\ref{thm:vi3-matrix-gerbe} says that \((G,\psi)\mapsto(G\otimes E,\psi\otimes1)\) is an equivalence from \(\mathcal G_A\) to \(\mathcal G_{A\otimes\uEnd(E)}\). So \(A\) and \(A\otimes\uEnd(E)\) have the same class. An isomorphism from \(A\otimes\uEnd(E)\) to \(\uEnd(F)\) is an object of the second gerbe, and Corollary~\ref{cor:vi3-stably-trivial-algebra} describes the object of the first gerbe that corresponds to it.

This explains the definition of the Brauer group. In his lecture of 1965 Grothendieck calls two Azumaya algebras \(A\) and \(A'\) equivalent if there are locally free modules \(E\) and \(E'\) of finite positive rank with \(A\otimes\uEnd(E)\cong A'\otimes\uEnd(E')\). The equivalence classes form the group \(\operatorname{Br}(T)\), and the class of \(\mathcal G_A\) defines an injective homomorphism from \(\operatorname{Br}(T)\) to \(H^2(T,\mathcal O^*)\) \cite[1.2--1.4, Section~2]{GrothendieckBrauerI}. There he deduces from the cohomology that an algebra which is equivalent to \(\mathcal O\) is isomorphic to some \(\uEnd(G)\). The lemma on scan~31 proves this directly.

\subsection*{Cocycles and torsors}

The intervening sheet \cite[cote~161-3, scan~32]{GrothCote161-3} has formulas and diagrams, with no prose explaining the arrows. Beside two comparisons in degree one there is a diagram between \(T^n\), a category of higher torsors, and \(\mathbb H^n(X;\Pi)\), with the conclusion
\[
           \pi_0(T^n)\xrightarrow{\sim}H^n(X;\Pi).
\]
As GPT-6.2 Astra observes on scan~32, the subscripts on the expressions for torsors are uncertain. In particular a \(U\) need not specify one fixed covering. We shall distinguish the calculation on one covering from that in the whole topos. We read the double-stemmed \(\mathbb H\) as retaining cocycles and the arrows between them.

Let \(C\) be a complex of abelian groups, with the differentials \(d\colon C^i\to C^{i+1}\), and let \(Z^i\) be the kernel of \(d\) on \(C^i\). The objects of \(\mathbb H^n(C)\) are the elements of \(Z^n\). An arrow from \(z\) to \(z'\) is an element \(b\) of \(C^{n-1}\) with \(db=z'-z\), and the composition of arrows is the addition. If \(b\) and \(b'\) are two arrows from \(z\) to \(z'\), an arrow of order two from \(b\) to \(b'\) is an element \(a\) of \(C^{n-2}\) with \(da=b'-b\), and so on. All these arrows are invertible.

\begin{proposition}\label{prop:vi3-cocycle-categories}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The isomorphism classes of the objects of \(\mathbb H^n(C)\) form the group \(H^n(C)\). The automorphisms of an object, with the arrows of higher order between them, form \(\mathbb H^{n-1}(C)\).
    \item Let \(K\) and \(K'\) be complexes of abelian groups and \(C=\operatorname{Hom}(K,K')\). The objects of \(\mathbb H^0(C)\) are the morphisms of complexes from \(K\) to \(K'\), and the arrows are the homotopies.
    \item Let \(U\) be an object of a topos \(X\) that covers the final object, let \(\Pi\) be an abelian group of \(X\), and let \(C\) be the complex of the cochains of the covering, \(C^p=\Pi(U^{p+1})\) for \(p\ge0\). Then \(\mathbb H^1(C)\) is equivalent to the category of the torsors \(P\) under \(\Pi\) for which \(P(U)\) is not empty.
  \end{enumerate}
\end{proposition}
\sourcecredit{A reading of \cite[cote~161-3, scan~32]{GrothCote161-3}. For~(c) compare Duskin \cite[Definition~7 and Theorem~3, pp.~174--175, and pp.~180--181]{Duskin1982Bouquets} on torsors under a groupoid and descent along a given covering.}

\begin{proof}
  (a) follows from the definition, because an automorphism of an object is an element of \(Z^{n-1}\). In (b) an element \(k\) of \(C^{-1}\) is a family of homomorphisms \(K^i\to K'^{\,i-1}\), and its differential in \(C\) is the morphism of complexes \(d\circ k+k\circ d\). Indeed the degree \(j\) group is the product over \(i\) of the groups \(\Hom(K^i,K'^{\,i+j})\), with differential \(u\mapsto d_{K'}u-(-1)^j u d_K\). This gives the plus sign in the homotopy formula, where a slanting stroke on the sheet crosses the sign. For the order \(f-f'=dk+kd\) the arrow of~(b) goes from \(f'\) to \(f\).

  (c) Let \(p_0,p_1\colon U\times U\to U\) be the two projections. For \(b\in\Pi(U)\) we have \(db=p_1^*b-p_0^*b\). We choose for every torsor \(P\) an element \(s\) of \(P(U)\). There is exactly one \(z\in\Pi(U\times U)\) with \(p_1^*s=p_0^*s+z\), and it is a cocycle. Let \(P'\), \(s'\), \(z'\) be other data of this kind. A morphism \(h\colon P\to P'\) is determined by the \(b\in\Pi(U)\) with \(h(s)=s'-b\), and an element \(b\) defines a morphism over all of \(X\) if and only if the two inverse images of the morphism over \(U\) are equal, that is, if \(z'-z=db\). So the category of the torsors is mapped by a fully faithful functor to \(\mathbb H^1(C)\). In fact a cocycle \(z\) gives the quotient of \(U\times\Pi\) by
\[
     (u,a)\sim(v,b)\quad\Longleftrightarrow\quad a-b=z(u,v).
\]
The cocycle identity makes this an equivalence relation. Translation in the second coordinate descends and \([u,0]\) trivializes the quotient over \(U\). Thus every cocycle occurs, up to changing the chosen section by a \(0\)-cochain.
\end{proof}

For example, consider the complex with \(\Z\xrightarrow{2}\Z\) in degrees \(n-2,n-1\) and zero elsewhere. The unique \(n\)-cocycle has one automorphism for each integer. Two automorphisms are joined by a \(2\)-arrow precisely when they have the same parity. In general the group of automorphisms up to \(2\)-arrows is \(H^{n-1}(C)\), whereas the group of arrows to oneself is \(Z^{n-1}(C)\). GPT-6 Astra (OpenAI, ChatGPT Pro mode) gave the example on 4~December 2026. Gemini 4 Neon (Google, extra high effort) also gave it in the account written with Claude Opus 5.6 (Anthropic, effort max) on 21--22~December.

A single cover can miss classes even in degree one. For the identity cover the only torsor of~(c) up to isomorphism is the trivial one. In the topos of sets with an action of the group of order two, let \(\Pi=\Z/2\Z\) with trivial action. Translation makes the two-element set with the transposition action a \(\Pi\)-torsor. It has no fixed point, hence no global section.

\phantomsection\label{vi3-torsor-comparison}
\emph{The comparison by hypercoverings.}
Take an abelian group object \(\Pi\) in a Grothendieck topos \(X\) and \(n\ge1\). There are two ways to interpret the objects on the left of the diagram. In Beke's broad sense one takes simplicial maps \(T\to K(\Pi,n)\) with \(T\to1\) a local weak equivalence, and simplicial maps over the target as arrows. The components of this category give \(H^n(X,\Pi)\). Indeed a map represents the fraction \(1\leftarrow T\to K(\Pi,n)\). Beke \cite[Theorem~1 and Propositions~4 and~2.2]{Beke2001Torsors}, \cite[Theorem~2.2]{Beke2004} identifies components with morphisms in the local homotopy category for a locally Kan target. For this target the free abelian group and normalization adjunctions give \(\Ext^n_X(\Z,\Pi)\).

In the more restrictive sense of Duskin and Glenn, as recalled in \cite[Definitions~2.7 and 2.11--2.14]{Bakovic2008}, the source is an \((n-1)\)-coskeletal hypercovering of \(1\), and the map is an exact fibration in dimensions \(m\ge n\). Thus, given an \(m\)-simplex of the target and a lift of all but one of its faces, compatible on their intersections, there must be exactly one lift of the simplex. A hypercovering here has local fillers for all boundaries, including local existence of vertices. Being \((n-1)\)-coskeletal means that simplices above dimension \(n-1\) are uniquely specified by compatible boundaries.

Take for \(K(\Pi,n)\) the standard simplicial object whose \(m\)-simplices are normalized \(n\)-cocycles on \(\Delta^m\) with values in \(\Pi\). A map from \(T\) to this object just labels the \(n\)-simplices of \(T\) by a cocycle, zero on degeneracies. Indeed its value on any simplex is determined on its \(n\)-faces. The target has unique horn fillers above dimension \(n\). In dimension \(n+1\) solve the alternating sum for the missing value. In dimension \(n+2\) the missing equation follows from the others by taking the boundary twice. In higher dimensions all the equations are already present.

For \(n=1\) the hypercovering is the nerve of \(P\to1\), so its terms are \(P^{m+1}\). If \(z(p,q)\) labels the edge \((p,q)\), exactness says in particular that
\[
    P\times P\longrightarrow P\times\Pi,\qquad
                   (p,q)\longmapsto(p,z(p,q))
\]
is an isomorphism. Its inverse defines \(q=p+z(p,q)\), and the cocycle identity gives the action law. Conversely a torsor gives this isomorphism and its counterpart with the other endpoint fixed. This recovers the action and the first stages of the simplicial object drawn at the foot of the sheet. Coskeletality alone would allow the zero label on the nerve of \(1\to1\) even for \(\Pi\ne0\).

Here is a direct comparison for every \(n\). We give the construction to explain how the extra lifting condition enters. By Beke \cite[Propositions~2.10--2.11 and Theorem~2.15]{Beke2004} it suffices to take normalized cocycles on \((n-1)\)-coskeletal hypercoverings, identifying classes after common refinement. Indeed these hypercoverings are his \(n\)-covers. The standard \(K(\Pi,n)\) is locally Kan, since it is simplicial abelian, and has the unique fillers just described. Simplicial homotopy gives cohomologous labels by the prism formula. Conversely if \(z'=z+\delta b\), extend \(b\) from the second end of \(T\times\Delta^1\) by zero on simplices outside that end. This is still a normalized cochain. Adding its coboundary to the pullback of \(z\) gives a homotopy.

Write \(C_i\) for the normalized free abelian sheaf of chains of \(T\), augmented by \(C_{-1}=\Z\), and \(Z_i=\ker(\partial\colon C_i\to C_{i-1})\) for \(i\ge0\). This complex is exact \cite[Exposé~V, 7.3.2(3)]{SGA4}. To see this, first keep the degenerate simplices. Locally a cycle is a finite sum of signed simplices, with a pairing of opposite occurrences of equal faces in the boundary. Choose a vertex locally. Cone the simplices and their faces to this common first vertex, respecting the pairings and the identifications they induce on lower faces. Indeed, after the cone on the empty face has been chosen, each successive choice is a local boundary filling. The cone of \(t\) has zeroth face \(t\) and remaining faces the cones on its faces, in order. Thus the sum of the signed cones has the given boundary.

The normalized chains are a direct summand. In degree \(q\), apply \(1-s_{i-1}d_i\) successively for \(i=q,\ldots,1\). Each step kills \(d_i\) and preserves the vanishing of the higher faces. The composite fixes the intersection of these kernels and kills every \(s_j\), since the steps with \(i>j+1\) preserve its image and the step \(i=j+1\) kills it. Both this intersection and the degenerate chains are subcomplexes, and the projection changes a chain only by degeneracies. This gives the asserted splitting. Consequently \(z\colon C_n\to\Pi\) factors uniquely as \(\bar z\partial\), where \(\bar z\colon Z_{n-1}\to\Pi\).

Keep \(T\) below dimension \(n-1\). In dimension \(n-1\) take the sheaf quotient of \(T_{n-1}\times\Pi\) given, for simplices \(v,w\) with identical boundary, by
\[
      (v,a)\sim(w,b)
          \quad\Longleftrightarrow\quad
      \bar z([v]-[w])+a-b=0.
\]
Only such parallel simplices are compared. For \(n=1\) the augmentation makes the difference of two vertices a cycle. The faces are inherited from \(v\), and a degeneracy from the preceding degree carries coordinate zero. Take the \((n-1)\)-coskeleton to obtain \(P\). This is again a hypercovering since every boundary in degree \(n-1\) was already filled locally in \(T\). Give an \(n\)-simplex with faces represented locally by \((v_i,a_i)\) the label
\[
    \bar z\Bigl(\sum_{i=0}^n(-1)^i[v_i]\Bigr)
              +\sum_{i=0}^n(-1)^i a_i .
\]
The sum inside \(\bar z\) is a cycle. The relation makes the value independent of representatives, so the labels glue. For a degenerate simplex the two repeated faces cancel and the other faces are degenerate with coordinate zero. On an \((n+1)\)-simplex choose one representative for each common \((n-1)\)-face. Each term then occurs twice with opposite signs. Thus the label is a normalized cocycle and the map \(T\to P\) given by coordinate zero preserves labels.

For a prescribed \(n\)-horn and label, fill the boundary of the missing face locally in \(T\) and solve for its coordinate. Its coefficient is \(1\) or \(-1\), and a different choice of filler gives exactly the same class in the quotient. Uniqueness gives a global lift. In higher dimensions a horn already contains the \((n-1)\)-skeleton, and the target has unique horn fillers. This proves exactness.

If \(T\) already satisfies the lifting condition, \(T\to P\) is an isomorphism. Indeed keep all faces of \(s_0v\) except face zero. Prescribing label \(a\) gives a unique new face \(w\). The boundary formula says \(\bar z([w]-[v])=a\), so \((w,0)\sim(v,a)\). Conversely every such \(w\) gives this filler by coskeletality. This proves both existence and uniqueness of a representative with coordinate zero.

Finally a refinement preserving labels induces a map on the quotients by functoriality of chains. Changing \(z\) to \(z+\delta b\) adds the restriction of \(b\) to \(\bar z\), so \((v,a)\mapsto(v,a-b(v))\) identifies the two labelled quotients. Thus the components for the restrictive interpretation too are \(H^n(X,\Pi)\). Here components allow zigzags of maps. The calculation asserts no equivalence of the two categories of representatives. For the relation with the letter of 17~February 1975 see Section~\ref{sec:vi4-three-constructions}.

\section{Relative cohomology and Gr-stacks}
\label{sec:vi3-relative-cohom-gerbes}

\subsection*{The cohomology of a topos relative to another}

The letter to Deligne goes on with a question on relative cohomology \cite[cote~103, scans~13--14]{GrothCote103}. Let \(q\colon X\to Y\) be a morphism of topoi. For a complex \(F\) of abelian sheaves on \(Y\) one wants a complex \(R\Gamma(Y\bmod X,F)\) with a distinguished triangle
\begin{equation}\label{eq:vi3-relative-triangle}
  R\Gamma(Y\bmod X,F)\longrightarrow R\Gamma(Y,F)\longrightarrow R\Gamma(X,q^*F)\longrightarrow R\Gamma(Y\bmod X,F)[1].
\end{equation}
It should be a functor on the derived category. The third side of a triangle is not a functor of the arrow, so this needs a construction. He thinks that there must be one, because \(R\Gamma(Y\bmod X,F)\) has a geometric meaning in terms of Picard \(n\)-stacks, but he sees it only in two special cases.

Illusie had already given a construction in the book on the cotangent complex \cite[Ch.~III, 4.10]{Illusie1971}. It uses the topos of the triples \((F,G,u)\), where \(F\) is a sheaf of sets on \(Y\), \(G\) is a sheaf of sets on \(X\) and \(u\colon q^*F\to G\) is a map. We write \(\operatorname{Cyl}(q)\) for it, since it plays the role of the mapping cylinder of~\(q\). It is obtained by gluing along the functor~\(q_*\), with \(X\) as an open and \(Y\) as the complementary closed subtopos (Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)}). Let \(r\colon\operatorname{Cyl}(q)\to Y\) be the projection, with \(r^*F=(F,q^*F,\id)\).

\begin{proposition}\label{prop:vi3-relative-cohomology}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(R\Gamma(Y\bmod X,F)\) be the cohomology of \(\operatorname{Cyl}(q)\) with support in the closed subtopos \(Y\) and with values in~\(r^*F\). This is an exact functor from the derived category of the abelian sheaves on \(Y\) to the derived category of abelian groups, with a functorial distinguished triangle~\eqref{eq:vi3-relative-triangle}.
\item Suppose that \(F\to q_*q^*F\) is injective for every abelian sheaf \(F\) on~\(Y\). Then \(R\Gamma(Y\bmod X,F)=R\Gamma(Y,\Coker(F\to q_*C(q^*F)))[-1]\), where \(C(q^*F)\) is an injective resolution of \(q^*F\).
\item Suppose that for every injective abelian sheaf \(F\) on \(Y\) the sheaf \(q^*F\) is injective and \(F\to q_*q^*F\) is an epimorphism. Then \(R\Gamma(Y\bmod X,F)=R\Gamma(Y,\Ker(C(F)\to q_*q^*C(F)))\), where \(C(F)\) is an injective resolution of~\(F\).
\end{enumerate}
\end{proposition}

\sourcecredit{The question and the cases~\textup{(b)} and~\textup{(c)} are on \cite[cote~103, scans~13--14]{GrothCote103}. Part~\textup{(a)} is due to Illusie \cite[Ch.~III, 4.2, 4.10]{Illusie1971}, who writes it with \(R\Hom\) in place of the cohomology with support. Illusie remarks that Grothendieck had introduced these groups by means of the triangle, and that the new definition has the advantage of being functorial \cite[Ch.~III, Remark~4.11~a)]{Illusie1971}.}

\begin{proof}
(a) A map from \(r^*F'=(F',q^*F',\id)\) to \((F,G,u)\) is the same as a map \(F'\to F\). So \(r_*(F,G,u)=F\). For abelian sheaves this functor is exact, and therefore \(R\Gamma(\operatorname{Cyl}(q),r^*F)=R\Gamma(Y,r_*r^*F)=R\Gamma(Y,F)\). The restriction of \(r^*F\) to the open subtopos \(X\) is~\(q^*F\). So the triangle of the cohomology with support \cite[Expos\'e~V, 6.5]{SGA4} is the triangle~\eqref{eq:vi3-relative-triangle}. The functor \(r^*\) is exact, and the cohomology with support is a derived functor.

(b), (c) By~(a) the complex \(R\Gamma(Y\bmod X,F)\) is the value of \(R\Gamma(Y,\cdot)\) on the fiber of \(F\to Rq_*q^*F\). In~(b) the map \(F\to q_*C(q^*F)\) is injective, and this fiber is the cokernel, shifted by~\(-1\). In~(c) the complex \(q^*C(F)\) is an injective resolution of \(q^*F\), and \(C(F)\to q_*q^*C(F)\) is an epimorphism, so the fiber is the kernel.
\end{proof}

Case~(b) occurs if \(q\) is the localization at an object that covers the final object of~\(Y\). The morphism \(X\to B_G\) is of this kind, where \(B_G\) is the topos of the sheaves on \(X\) with an action of a sheaf of groups~\(G\). An example of case~(c) is the inclusion of an open subtopos \(X\subset Y\). Then \(R\Gamma(Y\bmod X,F)\) is the cohomology of \(Y\) with support in the complement, and it is the derived functor of \(F\mapsto\Ker(\Gamma(Y,F)\to\Gamma(X,q^*F))\). In general it is not the derived functor of this kernel, not even in case~(c). Let \(X\) consist of two closed points of an irreducible scheme~\(Y\). The constant sheaf \(\Q\) on \(Y\) is injective, but \(H^1(Y\bmod X,\Q)\) is the cokernel of the diagonal \(\Q\to\Q^2\).

\subsection*{Representations of simplicial sets in Gr-categories}

In his notes Grothendieck studies a Gr-category by its representations \cite[cote~135, scans~8--10, 20--24]{GrothCote135}. Let \(\mathcal P\) be a Gr-category with the invariants \((G,M)\), and let \(K\) be a simplicial set. A \emph{representation} of \(K\) in \(\mathcal P\) consists of an object \(\Lambda(u)\) for every edge \(u\) of \(K\) and of an isomorphism \(\Lambda(u)\otimes\Lambda(v)\cong\Lambda(w)\) for every \(2\)-simplex with the first edge \(u\), the last edge \(v\) and the long edge~\(w\). On every \(3\)-simplex these isomorphisms have to be compatible with the associativity. In other words, a representation is a map from \(K\) to~\(B\mathcal P\). The classes of the objects \(\Lambda(u)\) define a map \(\alpha\colon K\to BG\). He fixes \(\alpha\) and wants to classify the representations over~\(\alpha\). Let \(\overline M\) be the local system on \(K\) that belongs to \(\alpha\) and the action of \(G\) on~\(M\).

\begin{proposition}\label{prop:vi3-simplicial-rep-2gerbe}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a representation of \(K\) in \(\mathcal P\) over \(\alpha\) if and only if \(\alpha^*k(\mathcal P)=0\) in \(H^3(K,\overline M)\). In this case the representations over \(\alpha\) form a \(2\)-category that is a torsor under a strict Picard \(2\)-category with the homotopy groups \(H^2(K,\overline M)\), \(H^1(K,\overline M)\) and \(H^0(K,\overline M)\).
\item For a \(G\)-set \(X\) let \(K\) be the nerve of the category with the set of objects \(X\) and an arrow \(gx\to x\) for every \(x\in X\) and \(g\in G\), and let \(\alpha\) be the map that takes this arrow to~\(g\). If one takes for every \(X\) the \(2\)-category of the representations of \(K\) over \(\alpha\), one obtains the \(2\)-gerbe on the topos \(B_G\) that corresponds to \(\mathcal P\) by Remark~\ref{rem:vi3-three-category}. Its global sections are the splittings of~\(\mathcal P\).
\end{enumerate}
\end{proposition}

\sourcecredit{\cite[cote~135, scans~8--10, 19--20, 24]{GrothCote135}; see also Breen \cite[\S 7]{Breen1994}.}

\begin{proof}
(a) The representations over \(\alpha\) are the lifts of \(\alpha\colon K\to BG\) to~\(B\mathcal P\). By Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(c)} the map \(B\mathcal P\to BG\) is the fibration with the fiber \(K(M,2)\) that belongs to~\(k(\mathcal P)\). So \(\alpha^*k(\mathcal P)\) is the obstruction, and if it is zero, the space of the lifts is a torsor under the space of the sections of \(K(\overline M,2)\) over~\(K\). The \(i\)-th homotopy group of the latter is \(H^{2-i}(K,\overline M)\). Explicitly, let \(\mathcal P=\mathcal C(G,M,f)\). Then a representation over \(\alpha\) is a function \(\varphi\) on the \(2\)-simplices with values in~\(\overline M\) and with \(\delta\varphi=-\alpha^*f\). The arrows are functions on the edges, and the \(2\)-arrows are functions on the vertices.

(b) The nerve \(K\) is the homotopy quotient of \(X\) by~\(G\). A space over \(BG\) is the same as a stack on the topos \(B_G\) of the \(G\)-sets, and the sections of this stack over \(X\) are the lifts of \(K\to BG\) to the space. The \(2\)-gerbe of Remark~\ref{rem:vi3-three-category} is the stack that belongs to \(B\mathcal P\to BG\) in this way. If \(X\) has one element, then \(K=BG\), and the lifts are the splittings of~\(\mathcal P\) with the extra arrows of Remark~\ref{rem:vi3-three-category}.
\end{proof}

On scan~24 there is a formula with a question mark. An arrow \(\lambda\) between two representations consists of isomorphisms \(\lambda_u\), and a \(2\)-arrow from \(\lambda\) to \(\mu\) is a function \(m\) on the vertices with
\[
  \mu_u=\lambda_u+\bigl(m(y)-\alpha(u)\,m(x)\bigr)\qquad\text{for an edge \(u\) from \(x\) to~\(y\).}
\]
This is right if \(uv\) means, as usual for arrows, that first \(v\) and then \(u\) is applied. Indeed \(f(u)=m(y)-\alpha(u)m(x)\) then satisfies the condition \(f(uv)=f(u)+\alpha(u)f(v)\) that stands on the same page. With our notation for simplicial sets, where the first edge is written first, one has to take \(\alpha(u)m(y)-m(x)\). Thus \(m\) ranges over \(C^0\). The \(Z^0\) written on scan~24 occurs for endomorphisms, when the difference vanishes. In the multiplicative description of extensions above we took \(b\) to act on the target by conjugation. This gives the same convention on writing \(m=-b\) additively.

For the nerve of a category \(\Gamma\) and the Gr-category \(\mathcal P(F)\) of the bitorsors under a group~\(F\) he calls the representations the \emph{extensions} of \(\Gamma\) by~\(F\) \cite[cote~135, scan~21]{GrothCote135}. These are the same as the categories \(E\) with a functor \(E\to\Gamma\) that is the identity on objects, such that the arrows over every identity form the group \(F\) and the arrows over any given arrow of \(\Gamma\) form a bitorsor under~\(F\). If \(\Gamma\) is a group, one has the extensions of groups as in Proposition~\ref{prop:vi3-bitorsor-kernel}. If \(F=M\) is commutative and one takes gerbes with band \(M\) instead of bitorsors, one obtains his \(2\)-extensions of \(\Gamma\) by \(M\) \cite[cote~135, scans~21--23]{GrothCote135}. They are the maps from the nerve \(N\Gamma\) to~\(K(M,3)\), and their classes are the elements of~\(H^3(N\Gamma,M)\). If \(\Gamma\) is a group, they are the Gr-categories with the invariants \((\Gamma,M)\) and the trivial action, by Theorem~\ref{thm:vi3-sinh-gr-classification}.

\subsection*{Gr-stacks}

On scans~15 and~16 of the letter the results on Gr-categories are carried over to a topos~\(X\) \cite[cote~103]{GrothCote103}, \cite[cote~135, scan~10]{GrothCote135}. Let \(G\) be a sheaf of groups on \(X\) and \(N\) a \(G\)-module. The Gr-stacks with the invariants \((G,N)\) are the same as the \(2\)-gerbes with band \(N\) on the topos \(B_G\), together with a trivialization over \(X\to B_G\). He suggests placing these in the same sequence as the extensions of \(G\) by~\(N\), which correspond to the \(1\)-gerbes with a trivialization. On scan~29 he writes that for \(n=2\) he does not know what to say about \(n\)-Gr-stacks, even over a point. The following statement contains all these cases.

By a \emph{Gr-\(n\)-stack} on \(X\) we mean a stack of \(n\)-groupoids with a multiplication that is associative up to all higher homotopies and whose sheaf \(\pi_0\) is a sheaf of groups. So a Gr-\(0\)-stack is a sheaf of groups, and a Gr-\(1\)-stack is a Gr-stack. A Gr-\(n\)-stack \(C\) is the loop stack of a pointed connected stack \(BC\) \cite[Theorem~5.2.6.15]{LurieHA}. For \(C=G\) the sheaves on \(BC\) form the topos~\(B_G\). We write \(H^i(BC\bmod X,N)\) for the relative cohomology with respect to the base point \(X\to BC\). For a sheaf \(N\) of abelian groups let \(B^kN\) be the Gr-\(k\)-stack whose only homotopy sheaf is \(N\) in the degree~\(k\).

\begin{theorem}\label{thm:vi3-gr-stacks-relative-2gerbes}
Let \(C\) be a Gr-\(n\)-stack on \(X\), let \(G=\pi_0(C)\), let \(N\) be a \(G\)-module and \(k\ge0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The extensions of \(C\) by \(B^kN\) with the given action of \(G\) on \(N\) form the strict Picard \((k+1)\)-category that corresponds to the complex
\[
  \tau_{\le k+1}\bigl(R\Gamma(BC\bmod X,N)[1]\bigr).
\]
Its homotopy groups are \(\pi_i=H^{k+2-i}(BC\bmod X,N)\) for \(0\le i\le k+1\), and \(H^0(BC\bmod X,N)=0\).
\item For \(C=G\) and \(k=0\) these are the extensions of the sheaf of groups \(G\) by~\(N\). For \(C=G\) and \(k=1\) they are the Gr-stacks with the invariants \((G,N)\), and the homotopy groups are \(H^3\), \(H^2\) and \(H^1\) of \(B_G\bmod X\) with values in~\(N\). If \(C\) is a Gr-\((k-1)\)-stack with \(k\ge1\), they are the Gr-\(k\)-stacks \(D\) with \(\pi_k(D)=N\) that become \(C\) if one leaves out~\(\pi_k\).
\item Let \(p\colon B_G\to X\) be the projection and \(q\colon X\to B_G\) the base point. The Gr-stacks with the invariants \((G,N)\) on the objects of \(X\) form the strict Picard \(2\)-stack that corresponds to the complex
\[
  \tau_{\le2}\,Rp_*\Coker\bigl(N\to q_*C(q^*N)\bigr),
\]
where \(C(q^*N)\) is an injective resolution of~\(q^*N\).
\end{enumerate}
\end{theorem}

\sourcecredit{For \(C=G\) and \(k\le1\) the theorem is on \cite[cote~103, scans~15--16]{GrothCote103} and \cite[cote~135, scan~10]{GrothCote135}, without proof; see also Proposition~\ref{prop:vi4-gr-stacks-given}. For the extensions of a sheaf of groups by a Gr-stack see Breen \cite[Th\'eor\`eme~3.2.2, Corollaire~3.2.4]{Breen1992}, for the functors between Gr-stacks Aldrovandi and Noohi \cite{AldrovandiNoohi2009}. GPT-6 Astra pointed out the distinction between the relative complex in the letter (cote~103, scans~15--16) and the classification on objects (cote~135, scans~9--10). The proof below uses the theory of gerbes of Giraud and Lurie.}

\begin{proof}
(a) We keep the identifications of the kernel and quotient. The extension is a fiber sequence of group objects
\(B^kN\to D\to C\) with \(\pi_0D\to\pi_0C\) an epimorphism. Passing to pointed connected objects by the bar construction gives \(BD\to BC\) with fiber \(K(N,k+1)\). Indeed its fiber is connected by the epimorphism condition, and its loops give the specified kernel. Conversely looping gives the extension, by the homotopy exact sequence. This correspondence includes equivalences and all homotopies by \cite[Example~5.2.6.13 and Theorem~5.2.6.15]{LurieHA}.

The point \(q\colon X\to BC\) is an effective epimorphism. Hence \(BD\) over \(BC\) is locally a \(K(N,k+1)\) with the prescribed identification of its sole homotopy sheaf. This sheaf descends along \(q\) by the given action of \(\pi_0C\), since its automorphisms form a sheaf of sets. Conversely a \((k+1)\)-gerbe with that band and a section above \(q\) has connected total stack and the required pointed fiber. Over \(q\) the section identifies the gerbe with the pointed \(K(N,k+1)\). The space of identifications respecting the point and the band is contractible, by the pointed classification \cite[7.2.2.12]{LurieHTT}. For \(k=0\) this just identifies a neutral gerbe with the stack of torsors under the automorphism sheaf of its chosen object, by taking the sheaves of isomorphisms out of that object.

For \(k\ge1\) use the classifying object for banded gerbes \cite[7.2.2.26--7.2.2.28]{LurieHTT}. For \(k=0\) the same description by \(K(N,2)\) follows from the action of \(N\)-torsors on an abelian gerbe. Locally it is translation on \(BN\), so the gerbe is a \(BN\)-torsor, and conversely such a torsor has the canonical band \(N\) \cite[IV, 3.4.2]{Giraud1971}. Thus, writing \(N\) also for the local system on \(BC\), the space of extensions is the homotopy fiber at zero of
\[
 \Gamma(BC,K(N,k+2))\longrightarrow\Gamma(X,K(q^*N,k+2)).
\]
The path to zero records the chosen trivialization. This matters for arrows as well as objects.

The displayed map is induced by restriction on complexes of abelian groups. Taking its fiber before passing to the underlying space gives the relative complex shifted by \(k+2\), with only cohomological degrees \(\le0\) contributing to the space. The operation is addition, equivalently pullback of a pair of gerbes along the diagonal followed by addition of the coefficients. This gives the Baer sum, since on local trivializations the transition data add. We obtain \(\pi_i=H^{k+2-i}(BC\bmod X,N)\). Restriction on \(H^0\) is injective by the epimorphism property of \(q\). Thus the relative complex starts in degree one up to quasi-isomorphism, which gives the displayed truncation in the convention of~\eqref{eq:vi4-picard-complex}.

(b) For \(C=G\) the fiber sequence gives a sheaf extension for \(k=0\). For \(k=1\) the map to \(G\) identifies the components and the fiber over \(1\) is \(BN\). More generally when \(C\) is \((k-1)\)-truncated, the sequence identifies \(C\) with the truncation of \(D\) below \(k\) and \(N\) with \(\pi_kD\). Conversely the truncation map gives this sequence.

(c) Take the fiber of \(Rp_*N\to q^*N\) on \(X\). Its derived sections over every \(U\) compute the relative complex in~(a) on the slice, since \(pq=\id\) and sections on the slice are sections over \(U\). Equivalently this fiber is
\(Rp_*\operatorname{fib}(N\to Rq_*q^*N)\). The unit \(N\to q_*q^*N\) is monic, since it is so after the conservative \(q^*\) by the triangular identity. Thus Proposition~\ref{prop:vi3-relative-cohomology}\textup{(b)} represents the inner fiber by the indicated cokernel shifted by \(-1\). This cancels the shift by one. The construction is natural on slices. Pulling back an extension and then changing \(G\) by restriction and \(N\) by an equivariant coefficient map corresponds to pulling back the gerbe and changing its band. This gives the comparison maps without assuming a base change isomorphism for arbitrary \(Rp_*\).
\end{proof}

The parenthesis on \cite[cote~103, scan~16]{GrothCote103} is precise. A third arrow whose source equals its target is the identity. Equivalently, two parallel second arrows admit at most one third arrow between them. Vanishing of \(H^0(B_G\bmod X,N)\) gives this assertion and permits passage to a \(2\)-category up to equivalence. In the local formula on the same page the phrase Picard stacks follows the discussion of Gr-stacks. The two invariants \((G,N)\) here concern Gr-stacks, with \(G\) possibly nonabelian. It is the category of these objects with the two identifications that has the Picard structure.

If \(X\) is a point, then \(H^i(B_G\bmod X,N)=H^i(G,N)\) for \(i\ge2\), and \(H^1(B_G\bmod X,N)=Z^1(G,N)\). So one obtains Theorem~\ref{thm:vi3-sinh-gr-classification} again. For \(k=2\) the theorem says that a Gr-\(2\)-category \(D\) consists of a Gr-category \(C\), a module \(N=\pi_2(D)\) over \(\pi_0(C)\) and a class in~\(H^4(BC,N)\). In this way one can go on. The next invariant is always a cohomology class of the space that has been constructed before. The Gr-\(n\)-categories are the loop spaces of the pointed connected spaces without homotopy groups above degree~\(n+1\), and these classes are the Postnikov invariants. The example that he wants to study on scan~29, the Gr-\(n\)-category of a simplicial group, is the general case, because every connected space is the classifying space of a simplicial group.

\phantomsection\label{vi3-sheaf-extensions}\noindent\textit{When the kernel is nonabelian.}
The last line on \cite[cote~135, scan~10]{GrothCote135} asks for this comparison too. Let \(F\) be a sheaf of groups on \(X\). The groupoid of extensions with kernel identified with \(F\) and quotient identified with \(G\) is the space of pointed maps \(BG\to B\mathcal P(F)\), where \(\mathcal P(F)\) is now the stack of \(F\)-bitorsors. Indeed by looping, the maps are multiplicative functors \(G\to\mathcal P(F)\). A functor from the underlying sheaf \(G\) amounts to a bitorsor \(E\) over \(G\), by evaluation on the universal section. Its product constraint over \(G\times G\) is
\[
  \operatorname{pr}_1^*E\otimes\operatorname{pr}_2^*E\xrightarrow{\sim}\mu^*E
\]
for the multiplication \(\mu\), with associativity on \(G^3\). The product, unit and inverse in the proof of Proposition~\ref{prop:vi3-bitorsor-kernel} now apply on each slice. In particular a section \(p\) over \(g\) identifies the sheaf \(E_{g^{-1}}\) with \(E_1\) by multiplication. The inverse image of the unit gives \(p^{-1}\), compatibly with restriction. This proves the equivalence, including on arrows, without choosing sections of \(E\) over \(G\).

Grothendieck \cite[Expos\'e~VII, 1.1.3--1.1.5]{SGA7I} even recovers the unit from the product. Tensoring \(E_1\otimes E_1\simeq E_1\) on the left by the inverse bitorsor gives \(E_1\simeq F\), under which the distinguished section \(e\) satisfies \(ee=e\). Multiplication by \(e\) on either side is idempotent and bijective on each fiber, hence the identity. Giraud \cite[VIII, 7.2.2 and 7.2.5]{Giraud1971} recovers the group epimorphism from an extension of the classifying topos and a lift of the point. In his proof the sheaf of lifts of a section of the quotient is an isomorphism sheaf in the gerbe, hence a torsor. Breen describes the resulting gerbe by descent from the universal torsor \cite[(7.4.4)--(7.5.1)]{Breen1994}. In the next dimension he uses the action on the stack of torsors to descend a \(2\)-gerbe \cite[\S\S7.6--7.7]{Breen1994}. The reduced cohomology in \cite[Corollaire~3.2.4]{Breen1992} retains the trivialization. For example, in the case \(k=1\) the restriction of \(BD\) to \(X\) is \(B^2N\) with its distinguished object. Its transition on \(G\) is given by the fibers of \(D\to G\) acting by multiplication. The product and associator supply the double and triple compatibilities. This is the descent description of the same relative gerbe.

\emph{Which identification is fixed?}
For an extension by a band, Giraud \cite[VIII, 7.3.1, pp.~445--446]{Giraud1971} allows an isomorphism inducing the identity on the band. Even when both kernels are \(F\) it can induce a locally inner automorphism of \(F\). Locally one can compose with an inner automorphism of the target and obtain the identity on \(F\). Thus the sheaf of isomorphisms inducing the identity on both ends is a torsor under the automorphisms of the source fixing both ends. Its class in \(H^1\) on \(X\) measures exactly whether such an isomorphism exists globally.

For a concrete instance work in the topos of \(C_2\)-sets. Let \(F=Q_8\times Q_8\), where \(Q_8=\{\pm1,\pm i,\pm j,\pm ij\}\) is the quaternion group. The generator of the ambient \(C_2\) acts by conjugation by \((i,i)\). Let the quotient \(G=C_2\) have trivial ambient action. Write \(\theta\) for the interchange of factors and \(\alpha\) for conjugation by \((j,1)\). Both commute with the ambient action, since \(ij=-ji\) and the sign is central. Consider the two semidirect products with actions
\(\theta\) and \(\theta'=\alpha\theta\alpha^{-1}\), the ambient action fixing their chosen lifts \(t,t'\) of the generator of \(G\). The isomorphism \((\alpha,\id)\) respects the band. A map fixing \(F\) pointwise would take \(t\) to \(a t'\) with \(a\) fixed by the ambient action. But
\[
 \theta=\operatorname{Inn}(a)\theta',\qquad
 \theta'=\operatorname{Inn}((j,j^{-1}))\theta
\]
force \(a\) to be a central multiple of \((j^{-1},j)\). Conjugation by \((i,i)\) changes both signs, so there is no such fixed element. Forgetting the ambient action, \(a=(j^{-1},j)\) does work, since \(a\theta'(a)=1\). This is precisely the local comparison on the cover by the regular \(C_2\)-set.

\emph{Presentations by crossed modules.}
Aldrovandi and Noohi \cite[Theorems~4.3.1 and~5.3.6]{AldrovandiNoohi2009} describe Gr-stacks by crossed modules with butterflies as arrows. For a morphism between two such presentations the middle group of the butterfly is the pullback of the target group of objects along the functor on the source group of objects. Its fibers are bitorsors, and their products recover the extension as above. Evaluating a transformation on these fibers determines the map of butterflies. Conversely the induced transformation extends by descent from the trivialized torsors \cite[\S4.4]{AldrovandiNoohi2009}. This describes the morphisms before fixing their maps on the two invariants.

For the passage to a presentation in \cite[Proposition~5.3.7 and Lemmas~5.3.8--5.3.9]{AldrovandiNoohi2009} one can ensure that the local objects are taken with their descent data as follows. In Lemma~5.3.8 the presheaf of isomorphism classes need not be separated. For example the regular \(C_2\)-torsor on the classifying topos of \(C_2\) becomes trivial on itself but has no global section. Its class and the trivial class in the stack of \(C_2\)-torsors agree locally. Instead take the coproduct \(Y\) of the sheaves represented after sheafification by the objects \(U\) of a small site, with a summand for each chosen representative in \(\mathcal D(U)\), where \(\mathcal D\) is the Gr-stack. Each object gives a map of its summand to \(\mathcal D\). Together they give the required locally essentially surjective map. This uses the representatives individually and requires no compatibility between choices on different objects.

For completeness let \(P\) be the free sheaf of groups on \(Y\). The map extends to a monoidal map \(P\to\mathcal D\). Indeed \(BP\) is the reduced suspension of \(Y\) with a disjoint base point. Before sheafification the suspension is objectwise a bouquet of circles, a classifying space for the free group since its universal cover is a tree. Sheafification preserves the suspension and the bar construction by preservation of colimits and finite products. Now use the suspension and loop adjunction with \(B\mathcal D\). The groupoid \(P\times_{\mathcal D}P\rightrightarrows P\) is internal to sheaves of groups. Its arrows form a sheaf of sets since \(\mathcal D\) is a \(1\)-stack. The kernel of the source maps by the target to \(P\), with \(P\) acting by conjugation through the identities. These data form a crossed module. Indeed the kernels of source and target commute by interchange, so conjugation by an element of the source kernel agrees there with conjugation by the identity of its target. The associated stack is \(\mathcal D\) by effective descent for the cover \(P\to\mathcal D\). This gives the presentation needed for the comparison.

\subsection*{A question to Illusie}\label{vi3-question-illusie}

\emph{Which object is to be lifted?}
The last question on \cite[scan~14]{GrothCote103} is for Illusie. In his deformation theory one meets a relative \(H^3\) and an \(\Ext^2\). Could one get there more directly with Gr-stacks and Picard stacks? The coefficient slots are blank and even the first argument of \(\Ext\) is hard to read. The sheet breaks off at the start of a first-person sentence. We supply the following groups from Illusie's theorems.

Let \(i\colon S\hookrightarrow S'\) be a thickening defined by a quasi-coherent ideal \(J\) of square zero, and let \(G/S\) be a flat group scheme locally of finite presentation. Put
\[
 \ell_G=\mathbf L e^* L_{G/S},\qquad
 \mathrm{Lie}_G=\ell_G^\vee,\qquad
 D_G=\mathrm{Lie}_G\otimes^{\mathbf L}J,
\]
where \(e\) is the identity section. The co-Lie complex \(\ell_G\) is perfect of amplitude \([-1,0]\). In the classifying topos use its equivariant form for the adjoint action. Use the big fpqc site, with a quasi-coherent module \(P\) read as the additive sheaf \(W(P)\) of sections of its pullbacks \cite[Ch.~VII, 1.1 and 3.1]{Illusie1972CCDII}. Thus \(D_G\) has degrees \(0,1\).

The obstruction to deforming \(G\) lies in \(H^3(B_G\bmod S,D_G)\). Its vanishing is necessary and sufficient. The isomorphism classes of deformations then form a torsor under \(H^2\), and the automorphisms inducing the identity on \(G\) form \(H^1\), with the same arguments. For a commutative \(G\) and commutative deformations the three groups are
\[
  \Ext^2_{\Z}(G,D_G),\qquad \Ext^1_{\Z}(G,D_G),\qquad
  \Hom_{D}(G,D_G).
\]
These are Illusie's Theorems~3.2.1 and 4.2.1 in \cite[Ch.~VII]{Illusie1972CCDII}. In the latter take the constant ring scheme \(\Z\). Why does this choice matter? The proof uses the spectral nerve \cite[Ch.~VII, 4.2.0--4.2.1, pp.~238--239]{Illusie1972CCDII}. At a level with \(r\) scalar variables the ideal of the thickening must be the pullback of \(J\). For \(\Z\) each finite power is a disjoint union of copies of the ground scheme. The ideal comparison is the identity on each copy.

For a general ring scheme, Tor independence of the scheme itself from both bases need not give this comparison on its square. Here is the calculation of GPT-6 Astra, Gemini 4 Neon and Claude Opus 5.5 \cite[Theorem~1.3 and \S5.1, pp.~3, 9]{TwoScalarPowers}. Over \(R=k[x,y]\), with \(k\) a field, take triples \((a,u,v)\) with \(yu=xv\), componentwise addition and product
\[
 (a,u,v)(b,u',v')=(ab,au'+bu,av'+bv).
\]
This is the square-zero extension of the scalar line by the module of pairs satisfying the relation. Its coordinate ring is a domain since \(yu-xv\) is primitive and linear in \(u\). Thus multiplication by \(y\) and by \(y^2\) is injective, giving Tor independence for the bases \(R/(y)\) and \(R/(y^2)\). In the coordinate ring \(C\) of the square, \(f=uv'-u'v\) survives modulo \((x,y)\), yet \(yf=xvv'-xv'v=0\). The comparison \(C/yC\to yC/y^2C\), multiplication by \(y\), kills the nonzero class of \(f\). The argument for the constant scalars above avoids precisely this difficulty.

Return to the constant ring \(\Z\) and to flat group schemes locally of finite presentation. For a homomorphism \(H\to G\) of commutative groups under the same hypotheses, with \emph{both} deformations given, Theorem~4.2.3 puts the obstruction in \(\Ext^1_{\Z}(H,D_G)\) and the ambiguity in degree zero. Already the change of degree matters here. Also, the classification of Gr-stacks by an action on a single sheaf does not by itself give the theorem with this complex of coefficients.

\emph{The argument with a Picard stack.}
Illusie envisaged another proof using Deligne's theory \cite[Ch.~VII, p.~244]{Illusie1972CCDII}. Breen attributes to Deligne an unwritten proof of the commutative deformation theorem \cite[p.~41]{Breen1978}. We can follow the idea on the problem of lifting a homomorphism. Its source is earlier still. In the letter of 2--4 December 1969, following work of Mazur and Roberts, Grothendieck considers a relative derived direct image for a \emph{given} group over the thickening. Compare (4.1.9) with the sequence (4.1.10) and the questions about the higher direct images in (4.1.11)--(4.1.12) \cite[pp.~12--13]{GrothIllusie1969}. Replacing \(R i_*\) by \(i_*\) keeps the kernel and cokernel of reduction as the two cohomology sheaves of the fiber. For \(R i_*\) one must also account for \(R^q i_*\), \(q>0\). Illusie reports Deligne's proof of the fiber formula in \cite[2.4]{Illusie2023Chicago}.

Here is a precise setting for the calculation. Take \(S'=\operatorname{Spec}R'\) and \(G'/S'\) flat, affine, commutative and of finite presentation, with reduction \(G\). Use the fppf topology on schemes \emph{flat over \(S'\)}. Write \(i_*G\) for the sheaf \(T\mapsto G(T\times_{S'} S)\) and \(L=i_*D_G\), evaluating a two-term representative of \(D_G\) in the same way. On an affine test scheme \(\operatorname{Spec}B\), put \(B_0=B/JB\). Writing \(J\) also for the ideal of \(R'\), flatness gives
\[
        JB=J\otimes_{R'}B=J\otimes_{R'/J} B_0.
\]
For arbitrary tests this identification would require a change. Take \(R'=k[\varepsilon]/(\varepsilon^2)\), \(J=(\varepsilon)\), \(B=k\) over a field \(k\), and \(G'=\mathbb G_a\). Reduction \(k\to k\) is the identity. Its kernel is zero whereas \(J\otimes_{R'} k=k\). Thus the formula of \cite[2.4]{Illusie2023Chicago} with ordinary pullback of \(J\) needs the restriction on tests or a calculation with the actual ideal \(JB\) instead.

By \v{C}esnavi\v{c}ius and Scholze \cite[5.1.11--5.1.14]{CesnaviciusScholze2024}, who credit Lurie for the proof, there is a fiber sequence of animated abelian groups
\[
 G'(B)\longrightarrow G(B_0)\longrightarrow
 R\Hom_{R'}(\ell_{G'},JB[1]).
\]
Indeed \(B\) is the homotopy pullback of the two maps from \(B_0\) to \(B_0\oplus JB[1]\) given by zero and the derivation classifying the extension. The functor of points preserves this pullback. Split off \(G(B_0)\) by the zero section. In the remaining factor a point over the identity is a derivation at the identity, represented by the co-Lie complex. Translation gives the indicated map for every point. Since \(G'/S'\) is flat, the base change to the closed subscheme is Tor-independent and gives \(\ell_{G'}\otimes^{\mathbf L}_{R'}(R'/J)=\ell_G\). Dualizing the two-term complex therefore identifies the last term with the complex for \(L[1]\) on this affine. Its degrees are \(-1,0\).

On passing to stacks, the last term gives the strict Picard stack of \(L[1]\) \cite[Exp.~XVIII, 1.4.11, 1.4.15--18]{DeligneSGA4XVIII}. In the presentation \(L^0\to L^1\) of the shifted complex, objects locally are sections of \(L^1\), and an arrow adds the differential of a section of \(L^0\). Stackification preserves the fiber. A lift of a point amounts to a trivialization of its image. For a flat commutative \(H'/S'\) reducing to \(H\), the obstruction for \(f\colon H\to G\) is thus the additive functor
\[
 H'\longrightarrow i_*H\xrightarrow{i_*f} i_*G
                  \longrightarrow L[1].
\]
Its class belongs to \(\Ext^1(H',L)\) on this site. Vanishing means that there is an \emph{additive} trivialization. These trivializations are the lifts by the fiber description and Yoneda, since \(H'\) and its square belong to the site. They form, when nonempty, a torsor under \(\Hom_D(H',L)\). This argument takes place over \(S'\). Illusie's Theorem~4.2.3 above calculates over \(S\).

On points the last arrow of the fiber sequence need not be onto on components \cite[Remark~5.1.14]{CesnaviciusScholze2024}. For smooth or finite locally free \(G'\), Theorem~5.2.8 there gives a distinguished triangle with the first two terms replaced by fppf cohomology. For the smooth case the authors use \'etale descent and for the finite locally free case B\'egueri's resolution by smooth groups. Accordingly the cokernel on components embeds in \(H^1_{\mathrm{fppf}}(B,G')\) and vanishes locally on our site, since torsors are locally trivial. In these cases we obtain the derived fiber formula
\[
                  L\simeq\operatorname{fib}(G'\to i_*G)
\]
for abelian sheaves. Indeed the stack fiber describes the connective cover of the derived fiber of \(i_*G\to L[1]\). Its only possible omitted cohomology sheaf is the cokernel of \(i_*G\to \mathcal H^1(L)\), now zero. Rotate the resulting triangle.

This does not construct \(G'\) from \(G\). For the noncommutative question there is a direct description over the dual numbers. For smooth affine groups over \(k[\varepsilon]/(\varepsilon^2)\), with \(k\) any ring, Weil restriction gives extensions of the reduction by the vector group of its Lie algebra with the adjoint action. The kernel consists of derivations at the identity and smoothness gives local lifts. The converse, by Weil extension, and the equivalence on morphisms, with the differential on the kernels, are due to Romagny and Tossici \cite[Theorem~A and \S5]{RomagnyTossici2019}. This comparison uses the split thickening. The two general obstruction theorems remain separate inputs.

\emph{What vanishing of the second Ext gives.}
The parenthetical note on \cite[scan~96, manuscript p.~97]{GrothCote129} concerns the underlined \(\uExt^2_{\Z}\) for all finite locally free commutative groups. The theorem above it concerns a truncated Barsotti--Tate group and changes the ring of coefficients. The abbreviation qualifying the module is uncertain. We take a quasi-coherent module, as in Illusie \cite[Proposition~2.2.4]{IllusieBT1985}. We owe this comparison to GPT-6 Astra (OpenAI, ChatGPT Pro mode, as credited in Tome~II.A). For the question with these coefficients see Problem~4 in \cite[pp.~442--443]{HuaProblemTenV3} and \cite[pp.~532--533]{Hua2026OpenProblems}. The latter gives a resolution argument and distinguishes the global group.

Let \(S=\operatorname{Spec}R\) with \(2\) invertible, \(G/S\) finite locally free commutative and \(P\) any \(R\)-module. Then
\[
                        \Ext^2_{\Z}(G,W(P))=0.
\]
We use the degree-two argument of Gemini 4 Neon \cite[Sections~2--4]{NeonAffine2026} as developed jointly with GPT-6.3 Astra in \cite[Theorem~1]{GeminiAstra2026Picard}, \cite[Section~2]{GeminiAstra2026PicardV3}. We explain why the same calculation works on Illusie's fpqc site. The distinction between the two results of Breen is important. His theorem on p.~339 of \cite{Breen1975} concerns \'etale sheafification of fppf Ext with smooth commutative quasi-projective target and hypotheses on the primes acting invertibly on \(G\). We shall use his calculation over an algebraically closed field on p.~347.

By Lemma~\ref{lem:vi3-chains-of-hm}, \(\Ext^2_{\Z}(G,W(P))\) is computed by mapping the stable integral chains to \(W(P)[2]\), since \(\Hom(G/2G,W(P))=0\). We may use reduced chains on \(K(G,3)\), shifted down three degrees. Indeed in passing from \(K(G,n)\) to its classifying space, simplicial degree one gives the suspension. After removing degeneracies the terms of simplicial degree \(a\ge2\) are reduced chains of \(a\)-fold smash powers. They start in total homology degree \(an+a\) by connectivity and the tensor product of reduced chains. Thus for \(n\ge3\) they do not affect suspension through degree \(n+2\) in the source, even by a boundary. This argument works sectionwise before sheafification.

In simplicial degree \(3+j\) there is one factor of \(G\) for each order-preserving surjection \([3+j]\to[3]\). These products are affine, hence acyclic for \(W(P)\) on the big Zariski, \'etale and fppf sites \cite[Tags 03P2 and 01XB]{StacksProject}, and likewise on the big fpqc site by \cite[Ch.~VII, (1.1.2.1)]{Illusie1972CCDII}. Thus the desired group is degree-two cohomology of
\[
 C^j=\ker\bigl(\Gamma(G^{m_j},\mathcal O)\longrightarrow R\bigr)
                         \otimes_R P,\qquad m_j=\binom{3+j}{3},
\]
with the alternating sum of pullbacks along the faces. The map in the kernel is evaluation at zero. It splits, so for \(P=R\) the terms are finite projective and commute with arbitrary base change. On each geometric fiber the same calculation with additive target gives zero in degree two by \cite[Proposition~1, p.~347]{Breen1975}. The field has characteristic zero or at least three. In particular exactness holds over each residue field by faithful flatness.

Localize at any prime, still with \(P=R\). Lift a basis of the image in degree two over the residue field by taking images of lifts from degree one. Complete to a basis of the middle term. The remaining basis vectors have independent images modulo the maximal ideal by exactness. Their images therefore extend to a basis in degree three. The incoming differential surjects onto the first summand and the outgoing differential is split injective on the complement. The composite is zero, so this is split exactness in the middle. Tensoring by any \(P\) preserves it. This proves the assertion and by applying it on affine tests also proves the sheaf vanishing.

For the obstruction to lifting \(G\) write \(\mathrm{Lie}_G=[E^0\to E^1]\) with both terms finite projective. The subcomplex consisting of \(E^1\) in degree one gives, with \(P_j=E^j\otimes_R J\),
\[
 \Ext^1_{\Z}(G,W(P_0))\longrightarrow\Ext^1_{\Z}(G,W(P_1))
       \longrightarrow\Ext^2_{\Z}(G,D_G)\longrightarrow 0.
\]
Here the final zero uses the vanishing just proved for \(P_0\). Thus the first term of the Lie complex gives the relations on the representing extension. It cannot simply be dropped. For instance, adding a contractible summand \([R\xrightarrow{1}R]\) adds the same group on both sides of the first map with identity between them.

Two limits of this argument deserve mention. Over a scheme of characteristic three the resolution \(\Z\xrightarrow{3}\Z\) of the constant group \(\Z/3\) gives
\[
 \Ext^2_{\Z}(\Z/3,W(\mathcal O_S))
      \simeq H^2(S,\mathcal O_S)\oplus H^1(S,\mathcal O_S).
\]
Indeed multiplication by three is zero on the coefficients. GPT-6 Astra pointed out the contribution from \(H^1\). An elliptic curve over \(\F_3\) already gives a nonzero global group \cite[p.~532]{Hua2026OpenProblems}. In the other direction, to lift a truncated Barsotti--Tate group of level \(n\) one keeps the \(\Z/p^n\)-module structure. For the comparison with ordinary extensions see \cite[(4.1.3), Theorem~4.4 and Remark~4.6(a)]{IllusieBT1985}. Illusie explicitly applies Breen for odd \(p\) over a field. In the ordinary calculation even over \(\F_p\) with \(p\) odd the second Lie term can contribute. In comparing the two Ext assertions on cote~129, scan~96, for the chapter of GPT-6 Astra (OpenAI, ChatGPT Pro) in Tome~II.A, Codex (OpenAI GPT-6.3 Astra, Ultra) took \(G=\mu_p\times\Z/p\) and the thickening by the dual numbers. The derivative of \(X^p-1\) is zero, and the constant factor is \'etale. Thus the differential of the Lie complex in this presentation is zero and \(P_1=\F_p\). The cyclic resolution gives the direct summand \(\Ext^1_{\Z}(\Z/p,\mathbb G_a)=\F_p\) of the ordinary obstruction group. The product itself lifts by the same equations. Thus its obstruction class is zero although this summand is nonzero.

\section{The program for \texorpdfstring{\(n\)}{n}-stacks}
\label{sec:vi3-higher-program}

Five pages of cote~135 contain a list of twelve points, with the numbers 1, 2, 2\('\) and 3 to 11, for a theory of \(n\)-categories and \(n\)-stacks, and a question \cite[cote~135, scans~26--30]{GrothCote135}. It is the first plan of what became the letters to Breen of 1975 and later \emph{Pursuing Stacks}. We go through the points and say where they are treated in this volume. By \(n\)-categories we mean here \(n\)-groupoids, except in the first paragraph.

\emph{Points \textup{1}, \textup{2} and \textup{2\('\)}: \(n\)-categories.} Grothendieck thinks it likely that \(n\)-categories that are not strict can be reduced to strict ones. For \(n\le2\) this is so, and for \(n\ge3\) it is not: the homotopy type of the sphere \(S^2\) without its homotopy groups above degree~\(3\) does not come from a strict \(3\)-groupoid (Proposition~\ref{prop:vi4-strict}). In point~2 he considers categories \(\mathcal A\) in which one has a simplicial set \(\Hom_\bullet(A,B)\) for any two objects, with a composition. For a simplicial set \(K\) let \(\varphi_K\) be the functor on the presheaves on \(\mathcal A\) that commutes with inductive limits and takes the object \(B\) to the presheaf \(A\mapsto\Hom(K,\Hom_\bullet(A,B))\). The composition corresponds to morphisms \(\varphi_K\circ\varphi_L\to\varphi_{K\times L}\). In the margin he asks when they are isomorphisms, and answers: if and only if \(\Hom_\bullet(A,\underline{\Hom}(L,B))\to\underline{\Hom}(L,\Hom_\bullet(A,B))\) is an isomorphism. Here \(\underline{\Hom}(L,B)\) is the presheaf \(\varphi_L(B)\), and for a presheaf \(F\) the \(n\)-simplices of \(\Hom_\bullet(A,F)\) are the elements of \(\varphi_{\Delta^n}(F)(A)\). If \(K\) runs through the simplices, this is right by the definitions. It is right for all \(K\) if the presheaves \(\varphi_L(B)\) can be represented by objects of~\(\mathcal A\); in today's language \(\mathcal A\) then has powers as an enriched category. In general it is not right for all~\(K\). Let \(\mathcal A\) be a finite group \(G\ne1\), considered as a category with one object and with discrete \(\Hom_\bullet\). Then the condition is satisfied. But if \(K\) and \(L\) have two points each and nothing else, \(\varphi_K\varphi_L\) takes the object to a presheaf with \(|G|^3\) elements, and \(\varphi_{K\times L}\) takes it to one with \(|G|^4\) elements. On scan~27 a functor \(\mathcal A\to\mathcal B\) that induces homotopy equivalences of the simplicial sets \(\Hom_\bullet\) is called a homotopy equivalence, and it is said that it gives an equivalence of the associated \(n\)-categories. For this one has to add that every object of \(\mathcal B\) is homotopy equivalent to the image of an object of~\(\mathcal A\). Point~2\('\), strict \(n\)-categories as \(n\)-fold simplicial sets, is the subject of Chapter~\ref{ch:quillen-carpet}.

\emph{Point \textup{3}: \(n\)-stacks on a site and on its topos.} The three statements are true. For stacks of \(n\)-groupoids they follow from the theorem that they can be represented by simplicial sheaves on the site, up to local weak equivalence \cite[Lemma~6.5.2.9, Proposition~6.5.2.14]{LurieHTT}. The simplicial sheaves depend only on the topos. The associated \(n\)-stack is the stack that is represented by a given simplicial presheaf. For the inverse image and the direct image, with the adjunction that he wants to use as a definition, see Proposition~\ref{prop:vi4-direct-image-stacks}.

\emph{Points \textup{4}, \textup{5} and \textup{6}: depth, base change, and theorems of Lefschetz type.} For \(Y\) closed in \(X\), point~4 puts the range of depths between \(0\) and \(n+2\). The insertion on scan~28 appears to place the stacks on \(Y\). To compare sections across the complement as in Section~\ref{sec:vi4-lefschetz}, we take the stack on \(X\) and measure depth along \(Y\). See the \hyperref[vi4-depth-range]{two endpoints of the range} after Theorem~\ref{thm:vi4-devissage-range}.

In point~5 Grothendieck distinguishes ordinary and étale topology and notes at least three kinds of base change. He mentions constructible ind-finite \(n\)-stacks in the margin. Point~6 includes the complex analytic case. As GPT-6 Astra observed for scan~28 \cite[entry~119]{AstraPicardFollowup}, these headings leave the maps and conclusions unspecified. For the three étale comparisons see the first letter to Breen \cite[cote~134-2, scans~42--43]{GrothCote134-2} and Section~\ref{sec:vi4-lefschetz}, in particular the \hyperref[vi4-generic-base]{quantifiers in the third comparison}.

\phantomsection\label{vi3-local-systems}\emph{Point \textup{7}. Locally constant \(n\)-stacks.}
Grothendieck proposes to recognize an \(n\)-homotopy equivalence of topoi \(f\colon X\to Y\) by requiring
\[
  \Gamma(Y,A)\longrightarrow\Gamma(X,f^*A)
\]
to be an equivalence for every locally constant \(n\)-stack \(A\) on~\(Y\). Compare his letter of 17~February 1975 \cite[scans~49--50, 54--55]{GrothCote134-2}. For spaces, and for topoi locally of constant shape on passing to their shapes, the test on stacks of groupoids gives a bijection on \(\pi_0\), isomorphisms on \(\pi_i\) for \(1\le i\le n\) and a surjection on \(\pi_{n+1}\) at every base point. All these conditions are needed (Theorem~\ref{thm:vi4-criteria}).

The two questions at the end of point~7 concern completion and the passage between neighboring degrees. Even for a general topos one can test the \emph{protruncated} shape by the sections of constant stacks of all finite degrees. For the \emph{profinite} shape one uses spaces with finitely many components and finite homotopy groups, zero above some degree. Lurie gives an equivalent comparison of whole categories \cite[Corollary~E.2.3.3, Definition~E.2.5.1]{LurieSAG}. See the \hyperref[vi4-finite-tests]{tests in one degree} and Section~\ref{sec:vi4-fiber-functors}. For the need to specify the tests on scan~28 see GPT-6 Astra \cite[entry~120]{AstraPicardFollowup}.

\emph{Points \textup{8} and \textup{9}: Picard \(n\)-stacks that are strict.} They are the complexes of abelian sheaves with cohomology in the degrees from \(0\) to~\(n\), and the inverse images, the direct images and the \(\uHom\) are obtained from the operations \(f^*\), \(Rf_*\) and \(R\uHom\) of the derived category, where one has to cut off the last two above degree~\(n\); see Section~\ref{sec:vi4-stacks-sections}. For \(n=1\) this is due to Deligne \cite[Expos\'e~XVIII, 1.4.15--1.4.19]{DeligneSGA4XVIII}. For \(n=2\) Tatar proves it for the \(2\)-stacks with a strictly commutative group law that satisfies explicit axioms \cite[Theorems~6.4 and~7.2]{Tatar2011}. Grothendieck also asks for a description of the tensor product by universal pairings. For \(n=1\) this is also in Deligne's text \cite[Expos\'e~XVIII, 1.4.20]{DeligneSGA4XVIII}. If one considers a sheaf of rings \(\mathcal O\) instead of \(\Z\), the complexes of \(\mathcal O\)-modules correspond to the strict Picard stacks on which \(\mathcal O\) acts. In terms of spectra they are the modules over the sheaf of ring spectra \(H\mathcal O\) \cite[Remark~7.1.1.16]{LurieHA}.

\emph{Points \textup{10} and \textup{11}.} The Gr-\(n\)-stacks are treated in Theorem~\ref{thm:vi3-gr-stacks-relative-2gerbes}, and the enveloping Picard \(n\)-stack in Section~\ref{sec:vi3-picard-envelope}.

\subsection*{Picard \texorpdfstring{\(n\)}{n}-categories that are not strict}

Grothendieck ends the list by asking what can be said of the Picard \(n\)-stacks without strict commutativity \cite[cote~135, scan~30]{GrothCote135}. He refers to the correspondence with Breen and Deligne for \(n=1\) and leaves \(n\ge2\) open. The comparison at the start of Section~\ref{sec:vi3-picard-stacks} identifies them with hypercomplete sheaves of spectra with homotopy sheaves in degrees \(0,\ldots,n\). Over a point the free Picard \(n\)-category on one generator corresponds to \(\tau_{\le n}\mathbb S\). Indeed mapping from this spectrum into a connective \(n\)-truncated spectrum gives the same space as mapping from the sphere, namely the space in which to choose the generator's image. Thus the invariants through degree \(n\) are the corresponding initial segment of the stable stems. The first eight, starting at degree zero, are \cite[\S4.2, p.~384, table from Toda]{Hatcher2002}
\[
  \Z,\quad\Z/2,\quad\Z/2,\quad\Z/24,\quad0,\quad0,\quad\Z/2,\quad\Z/240,\ \dots
\]
For \(n=2\) over a point we can also use an algebraic model. Gurski, Johnson and Osorno \cite[Theorem~6.1 and Propositions~6.2 and~6.4]{GurskiJohnsonOsorno2019} identify the homotopy theory of Picard permutative Gray-monoids, taking biequivalences as weak equivalences, with the homotopy theory of spectra in degrees \(0,1,2\). The comparison with Picard bicategories uses their Lemma~3.35. In the proof of Theorem~6.5 the passage to the Picard case uses group completion of the classifying space followed by the Whitehead \(2\)-groupoid. It retains the stable groups through degree two. For a Picard object these groups already detect biequivalences. We use ``Picard \(2\)-category'' in this sense.

In a Picard \(2\)-category \(\mathcal D\) with the homotopy groups \(M\), \(N\), \(P\) the multiplication by \(\eta\) gives two homomorphisms
\[
  s\colon M/2M\longrightarrow N,\qquad t\colon N/2N\longrightarrow P.
\]
The first one is the symmetry of \(X\otimes X\) as in Section~\ref{sec:vi3-picard-categories}, and the second one is the same for the Picard category of the automorphisms of the unit object. Gurski, Johnson, Osorno and Stephan give formulas for both in a permutative Gray-monoid \cite[Corollary~3.8, Lemma~3.12]{GurskiJohnsonOsornoStephan2017}. They remark that one cannot simply choose three groups and two homomorphisms \cite[Remark~3.18]{GurskiJohnsonOsornoStephan2017}, and that it remains to describe how \(\pi_2\) is connected with \(\pi_0\) \cite[Section~1.2]{GurskiJohnsonOsornoStephan2017}. We show that this connection consists of two more homomorphisms, and that the three groups and the four homomorphisms determine the Picard \(2\)-category.

Let \(Y\) be the spectrum of~\(\mathcal D\), and let \(\mathbb S/2\) and \(\mathbb S/\eta\) be the cofibers of the maps \(2\colon\mathbb S\to\mathbb S\) and \(\eta\colon\Sigma\mathbb S\to\mathbb S\). The group \(\pi_2(\mathbb S/2)\) is cyclic of order~\(4\), because twice the identity of \(\mathbb S/2\) is the composite \(\mathbb S/2\to\Sigma\mathbb S\xrightarrow{\eta}\mathbb S\to\mathbb S/2\), as we have seen before Lemma~\ref{lem:vi3-mod-two-extension}. Indeed the exact sequence presents this group as an extension of \(\pi_1(\mathbb S)\) by \(\pi_2(\mathbb S)\). Any lift of \(\eta\) doubles to the image of \(\eta^2\ne0\) by this formula \cite[\S4.L, pp.~498--499]{Hatcher2002}. Let \(\tilde\eta\) be a generator. It goes to \(\eta\) under the projection \(\mathbb S/2\to\Sigma\mathbb S\), and \(2\tilde\eta\) is the image of \(\eta^2\in\pi_2(\mathbb S)\). The group \(\pi_2(\mathbb S/\eta)\) is infinite cyclic. Indeed \(\eta\colon\pi_1(\mathbb S)\to\pi_2(\mathbb S)\) is surjective, so the projection identifies the group with the kernel of \(\eta\colon\Z\to\Z/2\). Let \(\omega\) be the generator that goes to \(2\) under the projection \(\mathbb S/\eta\to\Sigma^2\mathbb S\).
\begin{itemize}
\item Let \(x\in M\) with \(2x=0\). Then \(x\) extends to a map \(\bar x\colon\mathbb S/2\to Y\). Two extensions differ by the composite of the projection to \(\Sigma\mathbb S\) with an element \(n\) of~\(N\), and this changes the element \(\bar x(\tilde\eta)\) of \(P\) by \(t(n)\). So the class of \(\bar x(\tilde\eta)\) in \(P/t(N)\) depends only on~\(x\). We call it \(u(x)\).
\item Let \(x\in M\) with \(s(x)=0\). Then \(x\) extends to a map \(\hat x\colon\mathbb S/\eta\to Y\). Two extensions differ by the composite of the projection to \(\Sigma^2\mathbb S\) with an element \(p\) of~\(P\), and this changes \(\hat x(\omega)\) by~\(2p\). So the class of \(\hat x(\omega)\) in \(P/2P\) depends only on~\(x\). We call it \(v(x)\).
\end{itemize}
In the language of Toda brackets \(u(x)=\langle x,2,\eta\rangle\) and \(v(x)=\langle x,\eta,2\rangle\).

Both brackets have interpretations in the \(2\)-category \cite[Proposition~2.3]{OpusPicardTwo2026}. Use the free Picard \(2\)-category on one generator, obtained from finite sets and bijections by group completion and truncation \cite[Proposition~3.5]{Segal1974}, \cite[Ch.~IV, Theorem~4.9.3]{Weibel2013Kbook}. A transposition represents \(\eta\) by its sign, and its square is the identity. Thus the specified isomorphism from the square of the symmetry to the identity gives a null-homotopy of \(2\eta\). The symmetry interchanging two blocks of two letters is even. It admits two isomorphisms to the identity in this free \(2\)-category, differing by \(\eta^2\).

Let \(X\) represent \(x\) with \(2x=0\). An equivalence \(X\otimes X\to\mathbf 1\) makes the block symmetry trivial by naturality. Compare this trivialization with either one carried over from the free \(2\)-category by the functor taking the generator to~\(X\). These are the two null-homotopies of \(x\circ 2\circ\eta\) obtained by contracting the first pair and the last pair of maps. Gluing them gives \(\bar x\) evaluated on a lift of \(\eta\) to \(\mathbb S/2\), since collapsing the bottom cell leaves \(\eta\). The two possible lifts differ by the image of \(\eta^2\), which contributes \(t(s(x))\). Thus the difference in \(P/t(N)\) is exactly \(u(x)\).

One can see \(v\) in the \(2\)-category itself. Let \(X\) be an object for which there is an isomorphism \(\theta\) from the symmetry \(c\colon X\otimes X\to X\otimes X\) to the identity. Then \(\theta\) gives an isomorphism from \(c\circ c\) to the identity, and another one belongs to the structure of~\(\mathcal D\). They differ by an element of~\(P\). If one changes \(\theta\) by \(p\in P\), this element changes by~\(2p\), and its class in \(P/2P\) is the value of \(v\) on~\(X\). (The map \(\hat x\) is the same thing as~\(\theta\). The element \(\omega\) consists of two copies of the \(2\)-cell of \(\mathbb S/\eta\) and of a homotopy from \(2\eta\) to zero in~\(\mathbb S\).)

\begin{lemma}\label{lem:vi3-two-brackets}
Let \(\Ker(s)\) be the group of the \(x\in M\) with \(s(x)=0\). The maps \(u\colon{}_2M\to P/t(N)\) and \(v\colon\Ker(s)\to P/2P\) are homomorphisms, and
\begin{equation}\label{eq:vi3-two-brackets}
  2u(x)=t(s(x))\ \text{ for }x\in{}_2M,\qquad v(2y)=t(s(y))\bmod2P\ \text{ for }y\in M.
\end{equation}
\end{lemma}

The element \(2u(x)\) of \(P\) is well defined, because \(2t(N)=0\).

\begin{proof}
If \(\bar x\) and \(\bar x'\) are extensions of \(x\) and \(x'\), then \(\bar x+\bar x'\) is an extension of \(x+x'\). So \(u\) is a homomorphism, and it is the same for~\(v\). The first equation holds because \(\bar x(2\tilde\eta)=\eta^2x=t(s(x))\).

Since \(2\eta=0\), the map \(2\colon\mathbb S\to\mathbb S\) extends to a map \(h\colon\mathbb S/\eta\to\mathbb S\). For \(y\in M\) the composite \(yh\) is an extension of \(2y\), and so \(v(2y)\) is the class of \(y(h(\omega))\). We have to show that \(h(\omega)=\eta^2\). Let \(i\colon\mathbb S\to\mathbb S/2\) be the inclusion. The composite \(ih\) is zero on~\(\mathbb S\), so it is the composite of the projection \(\mathbb S/\eta\to\Sigma^2\mathbb S\) with an element \(g\) of \(\pi_2(\mathbb S/2)\), and \(i(h(\omega))=2g\). Suppose that \(g\) is not a generator. Then \(g=i(g')\) with \(g'\in\pi_2(\mathbb S)\). We subtract from \(h\) the composite of the projection with \(g'\) and obtain an extension \(h'\) of \(2\) with \(ih'=0\). So \(h'=2h''\) for a map \(h''\colon\mathbb S/\eta\to\mathbb S\). It has degree \(1\) on \(\mathbb S\), and therefore \(\eta=0\), a contradiction. Hence \(g\) is a generator, \(i(h(\omega))=2g\) is not zero, and \(h(\omega)=\eta^2\).
\end{proof}

\begin{theorem}\label{thm:vi3-picard-two-categories}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M\), \(N\), \(P\) be abelian groups, and let
\[
  s\colon M/2M\to N,\quad t\colon N/2N\to P,\quad u\colon{}_2M\to P/t(N),\quad v\colon\Ker(s)\to P/2P
\]
be homomorphisms that satisfy~\eqref{eq:vi3-two-brackets}. Then there is a Picard \(2\)-category with the homotopy groups \(M\), \(N\), \(P\) and with these four homomorphisms.
\item Let \(\mathcal D\) and \(\mathcal D'\) be Picard \(2\)-categories. Three homomorphisms \(m\colon M\to M'\), \(n\colon N\to N'\) and \(p\colon P\to P'\) between their homotopy groups are induced by a symmetric monoidal functor \(\mathcal D\to\mathcal D'\) if and only if they are compatible with \(s\), \(t\), \(u\) and~\(v\).
\item Two Picard \(2\)-categories are equivalent if and only if there are isomorphisms between their homotopy groups that are compatible with \(s\), \(t\), \(u\) and~\(v\).
\item If only \(M\), \(N\), \(P\), \(s\) and \(t\) are given, there is a Picard \(2\)-category if and only if
\[
  t(s(x))\in2P\qquad\text{for all }x\in M\text{ with }2x=0.
\]
Then the pairs \((u,v)\) that occur form a torsor under \(\Hom({}_2M,{}_2P/t(N))\oplus\Hom(\Ker(s)/2M,P/2P)\).
\end{enumerate}
\end{theorem}
\sourcecredit{The question is on scan~30 of cote~135 \cite{GrothCote135}. For the theorem and its proof see also Claude Opus 5.6 \cite[Theorem~1.1 and \S\S2--4]{OpusPicardTwo2026}. It concerns a point. Under suspension through \(d\) degrees it also classifies \((d-1)\)-connected \((d+2)\)-types for \(d\ge4\). Indeed Freudenthal gives stabilization through degree \(2d-2\ge d+2\) \cite[Corollary~4.24]{Hatcher2002}. Applying the suspension spectrum functor followed by truncation, and in the other direction the infinite loop space functor, recovers the respective types by the unit and counit. Baues and Hennes classify the same homotopy types by their homology groups with additional structure \cite{BauesHennes1991}, \cite[Theorem~8.1.6]{Baues1996}. Baues calls the analogue for the Postnikov invariants an open problem \cite[p.~255]{Baues1996}. For the group that contains the second of these invariants he has a split exact sequence, and he adds that one also has to know how the self-equivalences of the \(1\)-truncation act on it \cite[Remark~10.5.5]{Baues1996}. The case \(N=0\) is Theorem~3.6.5 of the same book. Aldrovandi and Gunjal give an associativity cocycle with values in the Picard groupoid of automorphisms of the unit and describe the alternating biextension in the symmetric case \cite[Theorems~3.9 and~6.1]{AldrovandiGunjal2024}. For \(M=N=\Z/2\) and \(P=k^\times\) with an algebraically closed field \(k\) of characteristic \(\ne2\), Reutter and Schommer-Pries prove that there is only one Picard \(2\)-category with \(s\ne0\) and \(t\ne0\) \cite[Lemma~5.26]{ReutterSchommerPries2025}. For \(M=\Z/8\), \(N=P=\Z/2\) and \(s,t\ne0\), Gaiotto and Johnson-Freyd state uniqueness in \S6.4 and explain the change of invariant by an automorphism for complex superalgebras in \S5.4 \cite{GaiottoJohnsonFreyd2019}. Compare Step~3 below. Debray, Ye and Yu prove uniqueness for modules over connective real \(K\)-theory with these groups and \(\eta^2\ne0\) \cite[Lemma~3.47, version~1]{DebrayYeYu2026}. Our proof uses just the underlying spectra. For the different problem of three groups in arbitrary degrees see M{\o}ller and Scherer \cite[Introduction and \S3]{MollerScherer2010}. They explain the dependence on the cohomology of the intermediate Postnikov section.}

For the proof we need the maps from \(HM\) to \(\Sigma^3HP\). Let \(C_1\) be the cofiber of \(\tilde\eta\colon\Sigma^2\mathbb S\to\mathbb S/2\), and let \(C_2\) be the cofiber of \(\omega\colon\Sigma^2\mathbb S\to\mathbb S/\eta\). So \(C_1\) has cells in the degrees \(0\), \(1\), \(3\), and \(C_2\) has cells in the degrees \(0\), \(2\), \(3\). Because \([C_1,HM]=H^0(C_1;M)={}_2M\) and \([C_2,HM]=M\), each \(x\in{}_2M\) is a map \(x_1\colon C_1\to HM\), and each \(x\in M\) is a map \(x_2\colon C_2\to HM\). Moreover \([C_1,\Sigma^3HP]=P\) and \([C_2,\Sigma^3HP]=P/2P\).

\begin{lemma}\label{lem:vi3-hm-to-s3hp}
Let \(M\) and \(P\) be abelian groups. For a map \(e\colon HM\to\Sigma^3HP\) let \(u_e(x)=ex_1\in P\) for \(x\in{}_2M\), and \(v_e(x)=ex_2\in P/2P\) for \(x\in M\). This gives an isomorphism
\[
  [HM,\Sigma^3HP]\;\cong\;\Hom({}_2M,P)\oplus\Hom(M/2M,P/2P),\qquad e\mapsto(u_e,v_e).
\]
\end{lemma}
\sourcecredit{This splitting goes back to Eilenberg and Mac~Lane; see \cite[Proof of Theorem~3.6.5]{Baues1996}.}

\begin{proof}
The first integral homology groups of \(H\Z\) are \(\Z\), \(0\), \(\Z/2\), \(0\). Indeed the first three cells can be taken to be \(C_2\). Killing \(\eta\) leaves \(\pi_2\) generated by \(\omega\), and killing this generator has cellular boundary~\(2\). All further cells needed to kill positive homotopy have dimension at least four. Now realize a free resolution of \(M\) of length one by sums of \(H\Z\). The cofiber is \(HM\). The homology exact sequence gives the cokernel and kernel of the differential modulo two in degrees two and three, hence \(M/2M\) and \({}_2M\), naturally in \(M\). Thus the first groups of \(HM\) are \(M\), \(0\), \(M/2M\), \({}_2M\), and there is an exact sequence
\[
  0\longrightarrow\Ext^1(M/2M,P)\longrightarrow[HM,\Sigma^3HP]\longrightarrow\Hom({}_2M,P)\longrightarrow0.
\]
We compare it with the same sequences for \(C_1\) and~\(C_2\). We have \(H_2(C_1)=0\), \(H_3(C_1)=\Z\), \(H_2(C_2)=\Z/2\) and \(H_3(C_2)=0\). Taking the image of the generator under \(x_1\) and under \(x_2\) we obtain natural homomorphisms \({}_2M\to{}_2M\) and \(M\to M/2M\). A natural homomorphism of this kind is determined by its value for \(x=1\) in \(M=\Z/2\), and in \(M=\Z\). So the first one is either the identity or zero, and the second one is either the projection or zero. They are not zero. Indeed, \(\mathrm{Sq}^1\) is not zero on \(\mathbb S/2\), and \(\mathrm{Sq}^2\) is not zero on \(C_1/\mathbb S=\Sigma(\mathbb S/\eta)\). Here \(\mathrm{Sq}^1\) detects the attaching degree two by the Bockstein, and \(\mathrm{Sq}^2\) detects the Hopf map by the square of the degree-two class on \(\mathbf{CP}^2\) and stability \cite[\S4.L, pp.~489--490]{Hatcher2002}. Thus \(\mathrm{Sq}^2\mathrm{Sq}^1\) takes the bottom class of \(C_1\) to its top class, since the quotient induces isomorphisms in degrees one and three modulo two. For \(C_2\), \(\mathrm{Sq}^2\) on the reduction of its integral bottom class is detected on the two-skeleton. In the first case \(H_2(C_1)=0\), so the nonzero class of degree three evaluates nontrivially on integral homology. In the second \(H_1(C_2)=0\), and the same holds in degree two. By naturality these evaluations factor through the two homology maps in question.

It follows that \(u_e\) is the image of \(e\) in the exact sequence. On the subgroup \(\Ext^1(M/2M,P)\) the map \(e\mapsto v_e\) is the homomorphism to \(\Hom(M/2M,\Ext^1(\Z/2,P))\) that takes \(e\) to \(x\mapsto x^*(e)\). It is an isomorphism, because \(M/2M\) is a direct sum of groups of order~\(2\). This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi3-picard-two-categories}]
We use spectra. By Theorem~\ref{thm:vi3-picard-twist}\textup{(b)} the homomorphism \(s\) is the same as a spectrum \(Y_1\) with the homotopy groups \(M\) and~\(N\) and with a fiber sequence
\[
  \Sigma HN\xrightarrow{\,i\,}Y_1\xrightarrow{\,q\,}HM\xrightarrow{\,\kappa\,}\Sigma^2HN .
\]
A spectrum \(Y\) with the invariants \(M\), \(N\), \(P\), \(s\), \(t\) is the fiber of a map \(k\colon Y_1\to\Sigma^3HP\) for which \(ki\) is the map \(\tau\colon\Sigma HN\to\Sigma^3HP\) that belongs to~\(t\).

\emph{Step 1: \(u\) and \(v\) as values of \(k\).} Since \(Y_1\) has no homotopy groups in the degrees \(2\) and~\(3\), every map from \(\mathbb S/2\) to \(Y_1\) extends in exactly one way to~\(C_1\), and every map from \(\mathbb S/\eta\) to \(Y_1\) extends uniquely to~\(C_2\), in both cases up to homotopy. Let \(2x=0\), and let \(\bar x\colon\mathbb S/2\to Y\) be an extension of~\(x\). Let \(\bar x_1\colon C_1\to Y_1\) be the extension of the composite \(\mathbb S/2\to Y\to Y_1\). By the axioms of a triangulated category there is a morphism from the triangle \(\Sigma^2\mathbb S\to\mathbb S/2\to C_1\to\Sigma^3\mathbb S\) to the triangle \(\Sigma^2HP\to Y\to Y_1\to\Sigma^3HP\) that contains \(\bar x\) and \(\bar x_1\). Its first component is an element of~\(P\). This element is \(\bar x(\tilde\eta)\), and it is also \(k\bar x_1\in[C_1,\Sigma^3HP]=P\). In the same way, if \(s(x)=0\) and \(\hat x_2\colon C_2\to Y_1\) comes from an extension \(\hat x\) of~\(x\), then \(k\hat x_2\in P/2P\) is the class of~\(\hat x(\omega)\). (Here the identification of \(\pi_2(Y)\) with \(P\) is fixed up to a sign that is the same for all~\(Y\).) Every map from \(\mathbb S/2\) or \(\mathbb S/\eta\) to \(Y_1\) comes from~\(Y\), because these spectra have no cells in degree~\(3\). So \(u(x)\) is the class of \(k\bar x_1\) for every extension \(\bar x_1\) of \(x\) to~\(C_1\), and \(v(x)=k\hat x_2\). For a map \(e\colon HM\to\Sigma^3HP\) we have \(q\bar x_1=x_1\) and \(q\hat x_2=x_2\). Hence, if we replace \(k\) by \(k+eq\), then \(s\) and \(t\) remain the same, \(u\) changes by \(u_e\) modulo \(t(N)\), and \(v\) changes by the restriction of~\(v_e\).

\emph{Step 2: two kinds of maps \(HM\to\Sigma^3HP\).} In this step \(\tau\) belongs to an arbitrary \(t\colon N/2N\to P\) and \(\kappa\) to an arbitrary \(s\colon M/2M\to N\). For \(a\in[HM,\Sigma HN]=\Ext^1(M,N)\) and \(b\in[\Sigma^2HN,\Sigma^3HP]=\Ext^1(N,P)\) we have
\begin{equation}\label{eq:vi3-two-kinds}
  u_{\tau a}(x)=t(x^*(a)),\quad v_{\tau a}=0,\qquad u_{b\kappa}=0,\quad v_{b\kappa}(x)=s(x)^*(b).
\end{equation}
Here an element \(x\) of \({}_2M\) is a homomorphism \(\Z/2\to M\), so that \(x^*(a)\) is in \(\Ext^1(\Z/2,N)=N/2N\), and \(s(x)\in{}_2N\) is a homomorphism \(\Z/2\to N\), so that \(s(x)^*(b)\) is in \(\Ext^1(\Z/2,P)=P/2P\). Two of the equations hold because \(C_1\) has no cell in degree \(2\) and \(C_2\) has no cell in degree~\(1\). The integral chains of \(C_1\) are \(\Z/2\oplus\Z[3]\), and those of \(C_2\) are \(\Z\oplus(\Z/2)[2]\). So \(ax_1\in[C_1,\Sigma HN]\) is the element \(x^*(a)\) of~\(N/2N\). If it is the class of \(n\in N\), then \(ax_1\) is the composite of \(C_1\to C_1/\mathbb S=\Sigma(\mathbb S/\eta)\) with the map \(\Sigma(\mathbb S/\eta)\to\Sigma HN\) that is \(n\) on the lowest cell. The composite with \(\tau\) is \(t(n)\), because \(\mathbb S/\eta\to HN\) takes the generator of \(H_2(\mathbb S/\eta)\) to the class of \(n\) in \(N/2N=H_2(HN)\). Similarly \(\kappa x_2\in[C_2,\Sigma^2HN]={}_2N\) is \(s(x)\), and the composite with \(b\) is \(s(x)^*(b)\).

For vector spaces over \(\F_2\) all extensions and liftings of linear maps exist. The restriction \(\Ext^1(M,N)\to\Ext^1({}_2M,N)=\Hom({}_2M,N/2N)\) is surjective, since \(\Ext^2(M/{}_2M,N)=0\) over~\(\Z\). So every homomorphism \({}_2M\to t(N)\) is \(u_{\tau a}\) for some~\(a\). Every homomorphism \(M/2M\to P/2P\) that is zero on \(\Ker(s)\) factors through \(s(M)\). Extend it to \({}_2N\) by linearity and then lift the resulting extension class along \(\Ext^1(N,P)\to\Ext^1({}_2N,P)\). This gives \(b\) with the prescribed \(v_{b\kappa}\).

\emph{Step 3: proof of \textup{(b)} and \textup{(c)}.} The condition is necessary, because the construction of \(s\), \(t\), \(u\), \(v\) is compatible with maps. Let \(m\), \(n\), \(p\) be compatible with the four homomorphisms. By Theorem~\ref{thm:vi3-picard-twist}\textup{(b)} there is a map \(\varphi\colon Y_1\to Y_1'\) that induces \(m\) and~\(n\). Let \(\delta=k'\varphi-pk\), a map from \(Y_1\) to \(\Sigma^3HP'\). On \(\Sigma HN\) it is \(\tau'n-p\tau=0\). So \(\delta=eq\) for a map \(e\colon HM\to\Sigma^3HP'\). For \(x\in{}_2M\) we have \(u_e(x)=\delta\bar x_1=k'(\varphi\bar x_1)-p(k\bar x_1)\), and \(\varphi\bar x_1\) is an extension of \(m(x)\) to~\(C_1\). So the class of \(u_e(x)\) modulo \(t'(N')\) is \(u'(m(x))-p(u(x))=0\). For \(x\in\Ker(s)\) we find in the same way \(v_e(x)=v'(m(x))-p(v(x))=0\). By Step~2 and Lemma~\ref{lem:vi3-hm-to-s3hp} there are \(a\in\Ext^1(M,N')\) and \(b\in\Ext^1(N,P')\) with \(e=\tau'a+b\kappa\). Now \(\kappa q=0\), and hence \(\delta=\tau'aq=k'(i'aq)\). We replace \(\varphi\) by \(\varphi-i'aq\). This map induces \(m\) and \(n\), too, and \(k'\varphi=pk\). Therefore it can be lifted to a map \(Y\to Y'\) that induces~\(p\) on~\(\pi_2\). This proves~(b), and (c) follows.

\emph{Step 4: proof of \textup{(a)} and \textup{(d)}.} The condition in~(d) is necessary, since \(t(s(x))=2u(x)\). Let it be satisfied. We first construct one spectrum with \(M\), \(N\), \(P\), \(s\), \(t\). Let \(\mathbb SM\) be a Moore spectrum, that is, a connective spectrum whose only integral homology group is \(M\) in degree~\(0\). We have \(\pi_1(\mathbb SM)=M/2M\), and there is an exact sequence
\[
  0\longrightarrow M/2M\xrightarrow{\ \eta^2\ }\pi_2(\mathbb SM)\longrightarrow{}_2M\longrightarrow0 .
\]
To obtain these statements, realize a free presentation with injective differential \(F_1\to F_0\) with cokernel \(M\) by a map of wedges of spheres and take its cofiber. The two groups on the ends of the displayed sequence are the cokernel and kernel of \(F_1/2F_1\to F_0/2F_0\). For \(x\in{}_2M\), lift \(x\) to \(z\in F_0\) and take the element of \(F_1\) mapping to \(2z\). This gives a map of presentations from multiplication by two on \(\Z\), and the element of \(F_1\) represents \(x\) in the kernel modulo two. Hence for an extension \(\bar x\colon\mathbb S/2\to\mathbb SM\) of \(x\in{}_2M\) the element \(\bar x(\tilde\eta)\) goes to~\(x\), and \(2\bar x(\tilde\eta)=\eta^2x\). Any change of extension adds an element of the left term. The lifts of a basis of the right term, together with the left term, present the middle group with just these doubling relations. Indeed a relation must have even coefficients on the lifts, so it reduces to a relation in the left term. We choose a basis \((x_j)\) of the vector space \({}_2M\) and elements \(p_j\in P\) with \(2p_j=t(s(x_j))\). Then there is a homomorphism \(w\colon\pi_2(\mathbb SM)\to P\) with \(w(\eta^2x)=t(s(x))\) for \(x\in M\) and \(w(\bar x_j(\tilde\eta))=p_j\).

Let \(T\) be a direct sum of copies of \(\mathbb S/2\) with \(\pi_0(T)=M/2M\). Because \(2\eta=0\), there is a map \(\Sigma T\to\mathbb SM\) that is the identity of \(M/2M\) on~\(\pi_1\). There is also a map \(\Sigma T\to\Sigma\mathbb SN\) that is \(-s\) on~\(\pi_1\). Let \(Z\) be the cofiber of the map \(\Sigma T\to\mathbb SM\oplus\Sigma\mathbb SN\) with these two components. The long exact sequence gives
\(\pi_0(Z)=M\) and
\[
  \pi_1(Z)=\bigl(M/2M\oplus N\bigr)\big/\{(x,-s(x))\}=N,\qquad
  \pi_2(Z)=\bigl(\pi_2(\mathbb SM)\oplus N/2N\bigr)\big/\{(\eta^2x,-s(x))\}.
\]
The multiplication by \(\eta\) from \(\pi_0(Z)\) to \(\pi_1(Z)\) is~\(s\), and \((w,t)\) defines a homomorphism \(\pi_2(Z)\to P\). Let \(Z_1\) be the truncation of \(Z\) with the homotopy groups \(M\) and~\(N\). We take the next Postnikov invariant \(Z_1\to\Sigma^3H\pi_2(Z)\), compose it with \((w,t)\), and let \(Y\) be the fiber. There is a map \(Z\to Y\) that is the identity on \(\pi_0\) and \(\pi_1\) and \((w,t)\) on~\(\pi_2\). So \(Y\) has the homotopy groups \(M\), \(N\), \(P\) and the homomorphisms \(s\) and~\(t\).

Let \((u_0,v_0)\) be the other two homomorphisms of~\(Y\), and let \((u,v)\) be a pair that satisfies~\eqref{eq:vi3-two-brackets}. Then \(u-u_0\) has values in \({}_2P/t(N)\), and \(v-v_0\) is zero on~\(2M\). So \(u-u_0\) can be lifted to a homomorphism \({}_2M\to{}_2P\), and \(v-v_0\) can be extended to a homomorphism \(M/2M\to P/2P\). By Lemma~\ref{lem:vi3-hm-to-s3hp} these two come from a map \(e\colon HM\to\Sigma^3HP\). By Step~1 the fiber of \(k+eq\) has the invariants \(s\), \(t\), \(u\),~\(v\). This proves (a). The last assertion of~(d) follows, since the differences of two solutions of~\eqref{eq:vi3-two-brackets} are the elements of the group in~(d).
\end{proof}

\emph{The second invariant and the choice of identification.}
One can now see the two identifications needed in applying Baues's Remark~10.5.5 \cite{Baues1996}. First keep \(Y_1\) fixed, including its identification with the first Postnikov section. By applying \([-,\Sigma^3HP]\) to its triangle we get
\[
\begin{aligned}
0 &\longrightarrow
 \Hom({}_2M,P)\oplus\Hom(\Ker(s)/2M,P/2P)\\
 &\longrightarrow [Y_1,\Sigma^3HP]\xrightarrow{i^*}\Hom(N/2N,P)
 \xrightarrow{\partial}\Hom({}_2M,P/2P),
\end{aligned}
\]
exact up to the last group, where \(\partial(t)(x)=t(s(x))\bmod 2P\) \cite[Corollary~4.1]{OpusPicardTwo2026}. Indeed passing from \(HM\) to \(Y_1\) kills precisely the \(b\kappa\) of Step~2. Their second coordinates are the maps vanishing on \(\Ker(s)\), and the image of \(i^*\) is given by part~\textup{(d)}. Now allow a change of identification acting trivially on \(M,N\). By Theorem~\ref{thm:vi3-picard-twist} these changes are \(1+iaq\), and their inverses are \(1-iaq\) since \(qi=0\). They add \(\tau aq\) to \(k\), changing the first coordinate of the difference by an arbitrary map into \(t(N)\). This is why \(P\) in the first summand is replaced by \(P/t(N)\) when one evaluates \(u\). Only then does one take account of changes of the three groups themselves.

\emph{Functors with prescribed action on homotopy groups.}
Compatibility with the four maps ensures existence but need not specify an isomorphism class of functors. For instance from \(HM\) to \(\Sigma^2HP'\) every map is zero on homotopy groups, yet the classes form \(\Hom(M/2M,P')\). In general, let \(K\) be the kernel on classes of maps \(Y\to Y'\), and \(V'\) the fiber of \(Y'\to HM'\). There is a unique factorization in the homotopy category of each element of \(K\) as
\[
 Y\longrightarrow Y_1\xrightarrow{f}V'\longrightarrow Y'.
\]
The lift to \(V'\) exists by vanishing on \(\pi_0\) and is unique since \([Y,\Sigma^{-1}HM']=0\). It vanishes on \(\Sigma^2HP\) by vanishing on \(\pi_2\), and \([\Sigma^3HP,V']=0\). Conversely \(f\) need only vanish on \(\pi_1\). Write \(j\colon\Sigma^2HP'\to V'\) for the fiber of \(V'\to\Sigma HN'\). Let \(K_1\) consist of those \(f\) with \(fi=0\), and \(K_2\) of those of the form \(jdq\). Then \cite[Theorem~1.3 and \S5]{OpusPicardTwo2026}
\[
\begin{aligned}
 K/K_1&\simeq\{b\in\Ext^1(N,P')\mid s(x)^*b=0\text{ for all }x\in M\},\\
 K_1/K_2&\simeq\{a\in\Ext^1(M,N')\mid t'(x^*a)=0\text{ for all }x\in{}_2M\},\\
 K_2&\simeq\Hom(M/2M,P')/
 \bigl(t'\circ\Hom(M,N')+\Hom(N,P')\circ s\bigr).
\end{aligned}
\]
Indeed \(fi=jb\) for a unique \(b\), since \([\Sigma HN,HN']=0\). Extending \(jb\) to \(Y_1\) is equivalent by exactness to \(b\kappa=\tau'a\) for some \(a\), with suspensions understood. The two sides have disjoint coordinates by~\eqref{eq:vi3-two-kinds}, so both must vanish. This gives the first line. When \(fi=0\), write \(f=gq\). Two choices of \(g\) differ by a map through \(\kappa\) and hence through \(j\), since \([\Sigma^2HN,\Sigma HN']=0\). The image of \(g\) in \(\Ext^1(M,N')\) runs through the kernel of composition with \(\tau'\), giving the second line. Finally \(jdq=0\) precisely if \(jd\) factors through \(\kappa\). Subtracting the corresponding composite with \(s\) leaves a \(d\) with \(jd=0\), that is, a composite with \(t'\). This gives the third line.

Two successive maps inducing zero on homotopy groups compose to zero. Indeed their middle factor \(V'\to Y'_1\) factors through \(\Sigma HN'\), so the composite factors through
\(HM\to\Sigma HN'\to\Sigma^2HP''\).
Both arrows come from extensions of abelian groups, and \(\Ext^2(M,P'')=0\). This last argument depends on working over a point.

Over a point one can now recognize which of these spectra come from complexes of abelian groups. This happens precisely when all four maps vanish. Indeed every such complex splits in the derived category as the sum of its homology groups placed in their degrees. The connecting maps for successive truncations are extensions of degree at least two and hence vanish. On each summand all four maps are zero for lack of a source or a target. Conversely, part~\textup{(c)} identifies any spectrum with vanishing maps with that sum. This assertion concerns the objects. For instance there are maps \(H\F_2\to\Sigma^2 H\F_2\) of spectra detected by \(\mathrm{Sq}^2\), although the corresponding group of maps of complexes is zero.

\begin{example}\label{ex:vi3-small-picard-two-categories}
For the free Picard \(2\)-category on one generator, \(M=\Z\), both \(N\) and \(P\) have order~\(2\), and \(s\) and \(t\) are not zero. So \(u=0\), and \(v\) is determined by \(v(2)=\eta^2\ne0\). There is no model both strict and skeletal in the sense of Gurski, Johnson, Osorno and Stephan \cite[Definitions~2.19--2.21, Theorem~3.14 and Corollary~3.17]{GurskiJohnsonOsornoStephan2017}. In a permutative Gray-monoid in which equivalent objects are equal, surjectivity of \(s\) forces \(t=0\). Indeed one can take the inverse-object comparison to be the identity, and the Gray interchange for a translated symmetry with itself is then the identity by their Lemma~3.13. The objects of even degree in the free Picard \(2\)-category form a Picard \(2\)-category with \(M=2\Z\), \(s=0\) and the same~\(t\). Here \(v\) is not zero on the generator~\(2\). So this \(2\)-category is not equivalent to the product of the group \(\Z\) with a Picard \(2\)-category that has only the homotopy groups \(N\) and~\(P\), although \(M\), \(N\), \(P\), \(s\) and \(t\) are the same for both.

Freely specifying a trivialization of twice the generator gives \(\tau_{\le2}(\mathbb S/2)\). Indeed maps out of this cofiber into a spectrum in degrees \(0,1,2\) specify a point and a path from its double to zero. The groups are \(\Z/2,\Z/2,\Z/4\). Here both \(s\) and \(t\) are injective, and \(u\) sends the generator to the class of \(\tilde\eta\) modulo \(2\).

If all three groups are equal to \(\Z/2\), there are exactly eight Picard \(2\)-categories up to equivalence. For \(s=t=0\) the homomorphisms \(u\) and \(v\) are arbitrary, which gives four. For \(s\ne0\), \(t=0\) only \(u\) can be chosen, and for \(s=0\), \(t\ne0\) only~\(v\); this gives two each. For \(s\ne0\) and \(t\ne0\) there is none, by Theorem~\ref{thm:vi3-picard-two-categories}\textup{(d)}. The same count applies to \(\Z/6,\Z/2,\Z/2\). The odd summand of \(\Z/6\) contributes only \(H(\Z/3)\), since it contributes nothing to the source of \(s\) or \(u\) and maps trivially under \(v\). Automorphisms act trivially on the remaining data.

Here is the comparison with the seven products in Baues \cite[Remark~10.5.4, p.~324]{Baues1996}, following \cite[\S8]{OpusPicardTwo2026}. Suppress the odd summand. In the first product all four maps vanish. In the next two just \(t\), respectively just \(s\), is nonzero. For the third product read the last factor as \(K(\Z/2,d+2)\), since the Chang type \(K(\Z/2,\Z/2,d)\) already supplies degrees \(d,d+1\) \cite[Definition~10.4.9]{Baues1996}. The next three products split off the middle group, leaving the three nonzero pairs \((u,v)\). The last product uses the word \({}_2\varepsilon\), which attaches a top cell by \(\eta^2\) to the Moore spectrum. This leaves \(s\ne0\), kills \(t\), and leaves the image of \(\tilde\eta\) nonzero. Thus \(u\ne0\).

For the eighth type take the fiber of the stable map
\[
  H\F_2\oplus\Sigma H\F_2
   \xrightarrow{\ (\mathrm{Sq}^3,\ \mathrm{Sq}^2)\ }\Sigma^3 H\F_2 .
\]
It has \(s=0\), \(t\ne0\). To evaluate \(v\), use \(C_2\) and the lift with zero second coordinate. The Steenrod operation \(\mathrm{Sq}^2\) on the bottom class gives the class in degree two. Its Bockstein is the top class, since the cellular boundary has degree two. Thus \(\mathrm{Sq}^3=\mathrm{Sq}^1\mathrm{Sq}^2\) gives \(v\ne0\) \cite[\S4.L, pp.~489, 496--497]{Hatcher2002}. This also shows directly why the middle and upper groups cannot split off together.

\emph{The cyclic cases.} More generally take \(M,N,P\) cyclic of orders \(r,a,b\), all powers of two greater than one. For \((s,t)\) respectively zero in both places, nonzero only in the first, and nonzero only in the second, the counts remain \(4,2,2\). Indeed \(t\ne0\) fills \({}_2P\), so leaves no choice of \(u\), and \(s\ne0\) gives \(\Ker(s)=2M\), so leaves no choice of \(v\). In the remaining case \(s,t\ne0\) the condition of part~\textup{(d)} excludes just \(r=a=b=2\). If \(r>2\) its element of order two is a double. If \(a>2\), the image of \(s\) consists of doubles. If \(b>2\), the same holds for \(t\). Hence there are nine types except for the eight above \cite[Proposition~8.1]{OpusPicardTwo2026}.

Since each group is indecomposable, a nontrivial product must split off a group. This happens for \(M\) just when \(s=u=v=0\), for \(N\) when \(s=t=0\), and for \(P\) when \(t=u=v=0\). Thus among the eight or nine types the indecomposable ones are given by
\[
 (s\ne0,\ t=0,\ u\ne0),\qquad (s=0,\ t\ne0,\ v\ne0),
 \qquad (s\ne0,\ t\ne0)
\]
with the last omitted for three groups of order two. With \(M=\Z\) and \(N,P\) as above, \({}_2M=0\), so just the last two occur. If \(P=\Z\), then \(u=t=0\), and either \(N\) or \(P\) splits off. If \(N=\Z\) and \(P\) is finite, then \(s=0\), and indecomposability is equivalent to \(t\ne0,\ v\ne0\), with \(u=0\) \cite[Proposition~8.2]{OpusPicardTwo2026}.

\emph{Where the additional types enter the list.}
Baues's decomposition by words \cite[Theorem~10.2.9]{Baues1996} accommodates them. The specialization to cyclic groups in Theorem~10.5.3 needs further central words in the second and third cases on p.~325 \cite[after Proposition~8.2]{OpusPicardTwo2026}. We check the attaching maps, using \cite[Definitions~10.2.1, 10.2.5--6]{Baues1996}. Write \(X=\mathbb S\) or \(\mathbb S/r\) according as \(M=\Z\) or \(\Z/r\), and let \(x\) be its bottom class. Include a summand \(\Sigma\mathbb S\) with generator \(y\).

In the second case the words \(a\xi^b\eta\) and \(a\xi^b\eta_r\xi\) allow \(H_1=\Z/a\) with cyclic \(H_0\) and nonzero boundary \(b_2\). Attach a cell by \(ay\) and one by \(\eta x\). For finite \(r\) also kill a lift of \(\eta\) under \(X\to\Sigma\mathbb S\) by a three-cell. The remaining three-cell has degree \(b\) on the cell attached by \(\eta x\) and component \(\eta y\) on the middle sphere. Its attachment exists since \(b\) is even. To compute it, before this last attachment the images of \(\pi_2 X\) have vanished. Indeed \(\eta^2 x\) dies with \(\eta x\), and in the finite case the lift accounts for the quotient. The group in degree two is generated by \(\eta y\) of order two and the image \(z\) of \(\omega\) under the extension of \(x\) across the cell attached by \(\eta x\). This follows from the cofiber sequence, since the kernel on the two attaching degrees is generated by twice the second cell. The top attachment therefore imposes \((b/2)z=\eta y\), up to signs. The resulting group is cyclic of order \(b\), and \(s=0,\ t(y)\ne0,\ v(x)\ne0\).

In the third case, for finite \(r\), \(a\ge4\), \(b=2\), use \({}_r\eta(a/2)\xi\), where the central letter is \(a/2\). Attach by \(\eta x+(a/2)y\) and by \(\eta y\). The first map is injective on the degree-one group of the attaching sphere. It gives \(N=\Z/a\) with \(\eta x\) of order two. In degree two it kills \(\eta^2 x\), since \(a/2\) is even. The other map kills \(\eta y\). Thus \(P=\Z/2\) is generated by the lift projecting to \(\eta\). The order-two class in \(M\) is represented by the map of Moore spectra from \(\mathbb S/2\) with degrees \(r/2\) on the bottom and one on the top cell. It takes \(\tilde\eta\) to such a lift, so \(u\ne0\) while \(t=0\). This supplies the additional type in that row.
\end{example}

\begin{example}\label{ex:vi3-brauer-wall}
Let \(k\) be a field of characteristic \(\ne2\). We consider the Picard \(2\)-category of the central simple algebras over \(k\) with a grading by \(\Z/2\) \cite{Wall1964}. The \(1\)-morphisms are the invertible graded bimodules, the \(2\)-morphisms are the isomorphisms of degree~\(0\), and the symmetry of \(A\mathbin{\hat\otimes}B\) is \(a\otimes b\mapsto(-1)^{|a||b|}\,b\otimes a\). The group \(M\) is the Brauer--Wall group \(\operatorname{BW}(k)\). The group \(N=\Z/2\) consists of the graded lines, and \(P=k^\times\). On the odd line the symmetry is~\(-1\), so that \(t(1)=-1\). The other homomorphisms are well-known invariants of graded algebras:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(s\) is the type of the algebra, even or odd;
\item \(v\colon\Ker(s)\to k^\times/k^{\times2}\) is the signed discriminant, and its kernel is the Brauer group \(\operatorname{Br}(k)\);
\item \(u\) is determined by~\(s\), because \(u(x)\in k^\times/\{\pm1\}\) and \(u(x)^2=(-1)^{s(x)}\).
\end{enumerate}
So this Picard \(2\)-category is determined up to equivalence by the groups \(\operatorname{BW}(k)\) and \(k^\times\) with the type and the discriminant. The condition in Theorem~\ref{thm:vi3-picard-two-categories}\textup{(d)} says that an algebra of odd type can have order~\(2\) in \(\operatorname{BW}(k)\) only if \(-1\) is a square in~\(k\).
\end{example}

\begin{proof}
Let \(D=A\mathbin{\hat\otimes}A\) and let \(\sigma\) be its symmetry. As a \(1\)-morphism the symmetry is the bimodule \(D_\sigma\), that is \(D\) with one of the two actions composed with~\(\sigma\). It is isomorphic to \(D\) if and only if there is an invertible element \(g\in D\) of degree~\(0\) with \(\sigma(d)=gdg^{-1}\) for all \(d\in D\). Then the multiplication by \(g\) is an isomorphism~\(\theta\). Because \(\sigma(g)=g\), the isomorphism from \(D_\sigma\otimes_DD_\sigma=D\) to \(D\) that belongs to \(\theta\) is the multiplication by \(g^2\in k^\times\). So \(v(A)\) is the class of~\(g^2\).

If \(A\) has no grading, then \(\sigma\) is the exchange of the factors. For a matrix algebra it is the conjugation by \(g=\sum e_{ij}\otimes e_{ji}\), and \(g^2=1\). This element does not change under the automorphisms of the matrix algebra. So it exists for every central simple algebra~\(A\), and \(s(A)=0\), \(v(A)=1\). Now let \(A\) be the Clifford algebra of the quadratic form \(a_1x_1^2+\dots+a_rx_r^2\), with the odd generators \(e_i\), \(e_i^2=a_i\). Then the elements \(f_i=e_i\otimes1-1\otimes e_i\) anticommute, \(f_i^2=2a_i\), and for \(g=f_1\cdots f_r\) one calculates \(g(e_i\otimes1)g^{-1}=(-1)^r(1\otimes e_i)\). If \(r\) is odd, then \(g\) has the degree~\(1\), and \(D_\sigma\) is the tensor product of \(D\) with the odd line. So \(s(A)=1\). If \(r\) is even, then \(\sigma\) is the conjugation by~\(g\), and
\[
  g^2=(-1)^{r(r-1)/2}\,2^r\,a_1\cdots a_r\equiv(-1)^{r/2}a_1\cdots a_r\pmod{k^{\times2}}.
\]
This is the signed discriminant. By a theorem of Wall the type is a homomorphism on \(\operatorname{BW}(k)\), and the signed discriminant is a homomorphism on the subgroup of even type, whose kernel consists of the classes of the algebras without grading \cite[Theorem~3]{Wall1964}. The group \(\operatorname{BW}(k)\) is generated by the algebras without grading and the Clifford algebras with \(r\le2\) \cite[Lemma~7]{Wall1964}. So \(s\) is the type, and \(v\) is the signed discriminant. In~(iii) an element of \(k^\times\) modulo \(\pm1\) is determined by its square.
\end{proof}

For the field \(\R\) of the real numbers one can identify two \(2\)-morphisms if they differ by a positive factor. Then \(M=\operatorname{BW}(\R)=\Z/8\), and \(N\) and \(P\) have order~\(2\). The homomorphisms \(s\) and \(t\) are not zero. Here \(P/t(N)=0\), so that \(u=0\), and \(v\) is determined by \(v(2y)=t(s(y))\). So by Theorem~\ref{thm:vi3-picard-two-categories} there is only one Picard \(2\)-category with these groups and with \(s,t\ne0\). The invertible modules over the real \(K\)-theory spectrum \(\mathrm{KO}\) give the same one, if one keeps only the first three homotopy groups. Beardsley, Luecke and Morava find two possibilities for its second Postnikov invariant and leave open which one is right \cite[Proposition~4.16, Remark~4.17]{BeardsleyLueckeMorava2026}. By the theorem both give the same spectrum.

\emph{The first three \(K\)-groups of a ring.}
Return to the projectives in Example~\ref{ex:vi3-stack-of-projective-modules}, now over a point, and keep one more homotopy group. In \(\tau_{\le2}K(R)\) the two symmetries are
\[
  s([Q])=[-1_Q],\qquad t(a)=\{-1,a\}\in K_2(R)
\]
for a finite projective module \(Q\) and \(a\in K_1(R)\) \cite[Proposition~11.1]{OpusPicardTwo2026}. Indeed on \(Q\oplus Q\) the signed exchange is a product of elementary transformations, so the exchange has the class of \(-1_Q\). In particular the unit of \(K(\Z)\) sends \(\eta\) to \([-1]\). Tensoring with free abelian groups makes \(K(R)\) a module over \(K(\Z)\), with the rank-one module acting as the identity. Thus the action of \(\eta\) on \(a\) is the external product of \([-1]\) with \(a\). This is the meaning of the braces here. For units of a commutative ring the product is the Steinberg symbol by Loday's comparison \cite[III, \S5.12 and IV, Theorem~1.10 and Example~1.10.1]{Weibel2013Kbook}.

Suppose \(R\) is commutative with \(K_0(R)=\Z\), generated by \([R]\). Then \(u=0\). If \(2\ne0\) in \(R\), the determinant detects \(-1\), so \(\Ker(s)=2\Z\) and~\eqref{eq:vi3-two-brackets} gives \(v(2)=\{-1,-1\}\bmod 2K_2(R)\). In characteristic two \(s=t=0\). The formula on doubles alone says nothing about \(v(1)\). But \([R]\) comes from \([\F_2]\) by extension of scalars and \(K_2(\F_2)=0\), since the units generating the symbols are trivial \cite[III, Theorem~6.1 and Corollary~6.1.1]{Weibel2013Kbook}. Thus \(v=0\) as well.

The other bracket detects a relation between ideals and units \cite[Proposition~11.2 and Example~11.3]{OpusPicardTwo2026}. Let \(A\) be a Dedekind domain with fraction field \(F\), and \(I\) a nonzero ideal with \(I^2=cA\). Rank and determinant identify \(K_0(A)\) with \(\Z\oplus\operatorname{Pic}(A)\) \cite[I, \S3 and II, Corollary~2.6.3]{Weibel2013Kbook}. Indeed a projective module of positive rank is a sum of ideals, by splitting off the image of a nonzero coordinate over \(F\). Two ideals \(I_1,I_2\) can be replaced by \(A,I_1I_2\), since after scaling them to be relatively prime the addition map onto \(A\) has kernel isomorphic to their product. To arrange this, choose a generator of \(I_1^{-1}\) locally at all primes dividing \(I_2\) by the Chinese remainder theorem and multiply \(I_1\) by it. Thus the elements killed by two are just the classes \(x=[I]-[A]\) as above. We claim that
\[
 K_2(A)/t(K_1(A))\longrightarrow K_2(F)/\{-1,A^\times\},
 \qquad u(x)\longmapsto \{-1,c\}.
\]
The arrow exists because \(K_1(F)=F^\times\) by the determinant and the image of \(K_1(A)\) is precisely \(A^\times\) \cite[III, Examples~1.1.2 and~1.3.5]{Weibel2013Kbook}.

Choose a path from \(2x\) to zero. This supplies \(\bar x\colon\mathbb S/2\to K(A)\). Over \(F\) the inclusion of \(I\) in \(F\) trivializes \(x\), so \(\bar x_F\) factors through \(\Sigma\mathbb S\) by a loop in \(K(F)\). The loop compares the given path with twice this trivialization. The graded determinant \cite[pp.~20--21]{KnudsenMumford1976} takes \(x\) to the line \(I\) in degree zero, and it computes the loop exactly since it detects \(K_1(F)\). The path identifies \(I\otimes_A I\) with \(A\) by multiplication followed by scaling by \(\varepsilon/c\) for some unit \(\varepsilon\) of \(A\). The other identification over \(F\) is multiplication alone. Evaluating at \(\tilde\eta\), which projects to \(\eta\), gives the symbol with this ratio or its inverse. Either gives \(\{-1,c\}\) in the indicated quotient, by bilinearity and \((-1)^2=1\). This also explains why scaling \(I\) by a field element does not change the answer.

Take \(h=\sqrt{34}\), \(A=\Z[h]\), \(I=(3,1+h)\). This is the full ring of integers, since an algebraic integer \((m+nh)/2\) with integral \(m,n\) has \(m^2\equiv34n^2\bmod4\), forcing both even. The form with denominator two follows from integral trace and norm and squarefreeness of \(34\). Here \(A/I=\F_3\) and
\[
  c=5-h=(1+h)^2-3(1+h)-3\cdot9\in I^2 .
\]
Both \(cA\) and \(I^2\) have index nine, hence they coincide. All units have norm one. Indeed \(e=35+6h\) has norm one. Multiplying any unit by a sign and a power of \(e\) puts it in the interval \([1,e)\). If \(1<x+yh<e\) is a unit, its conjugate has absolute value less than one, hence \(0<y<(e+1)/(2h)<7\). For \(y=1,\ldots,6\) the only square among \(34y^2\pm1\) is \(35^2\) at \(y=6\), giving the excluded endpoint.

At each real embedding send a symbol \(\{a,b\}\) to \(-1\) if both arguments are negative and to \(1\) otherwise. This is bilinear and sends \(\{a,1-a\}\) to \(1\), hence defines a homomorphism by Matsumoto's presentation \cite[III, Theorem~6.1 and Example~6.2.1]{Weibel2013Kbook}. The signs of a unit agree at the two embeddings, whereas those of \(5-h\) differ. Consequently \(u([I]-[A])\ne0\). Although the class of the ideal disappears over \(F\), the choice of trivialization of its square can still be detected there modulo the symbols coming from units of~\(A\).

\emph{The effect of the base topos.}
Over a topos the homotopy sheaves \(M\), \(N\), \(P\) of a Picard \(2\)-stack and the four homomorphisms are defined by the same construction, because the extensions \(\bar x\) and \(\hat x\) exist locally and the values do not depend on them. But they do not determine the Picard \(2\)-stack. Already for Picard stacks there are the additional classes in \(\Ext^2(M,N)\) (Theorem~\ref{thm:vi3-picard-stacks}). For two nonzero sheaves in degrees zero and two, a complex supplies a class in \(\Ext^3(M,P)\) \cite[\S12]{OpusPicardTwo2026}. One must still check that the class can be seen after forgetting linearity.

For example, take the classifying topos of the group of order two with generator \(g\), and take the constant groups \(M=\Z\) and \(P=\F_2\). Resolve \(\Z\) over the integral group ring by the augmentation and the alternating maps \(1-g,1+g\). This is exact because the kernel of either multiplication is the image of the other. Applying \(\Hom(-,\F_2)\) gives zero differentials, so \(\Ext^3(\Z,\F_2)=\F_2\). The nonzero class gives a map \(H\Z\to\Sigma^3 H\F_2\) of sheaves of \(H\Z\)-modules. Its underlying map of spectra is still nonzero. Indeed precomposing with the unit \(\mathbb S\to H\Z\) recovers its adjoint under extension of scalars. The fiber and the fiber of the zero map are therefore inequivalent. They have the same homotopy sheaves and the same four maps, all zero, since on forgetting the group action the extension class vanishes over \(\Z\). This explains why the classification over a point does not answer the full question on scan~30.

\subsection*{Homotopy cartesian squares}

On several pages there are large diagrams of fiber sequences \cite[cote~135, scans~32, 36, 38]{GrothCote135}. At the foot of scan~36 he notes two ways to an axiomatic treatment. One can start with the functor \(\Omega\) and a notion of distinguished sequences \(\Omega S\to F\to X\to S\), or with a notion of homotopy cartesian squares. The first way is Quillen's treatment of the homotopy category of a pointed model category, and the axioms of triangulated categories are of the same type. The second way leads to the derivators; see Chapter~\ref{ch:vi5-derivator-beginnings}.

On the same page there are four conditions on a square of pointed spaces
\[
\begin{tikzcd}[column sep=2.4em,row sep=1.8em]
  Z \arrow[r,"p"] \arrow[d,"q"'] & X \arrow[d,"f"] \\
  Y \arrow[r,"g"'] & S
\end{tikzcd}
\]
that commutes up to a given homotopy. Let \(\Gamma(u)\) be the homotopy fiber of a map \(u\) over the base point, and let \(r\) be the diagonal \(Z\to S\). The conditions are:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the map \(\Gamma(q)\to\Gamma(f)\) is an equivalence;
\item the map \(\Gamma(p)\to\Gamma(g)\) is an equivalence;
\item the map \(\Gamma(r)\to\Gamma(f)\times\Gamma(g)\) is an equivalence;
\item every pair of maps \(p'\colon T\to X\) and \(q'\colon T\to Y\) with \(fp'=gq'\) in the homotopy category comes from a map \(u\colon T\to Z\), and every endomorphism \(v\) of \(Z\) in the homotopy category with \(pv=p\) and \(qv=q\) is an automorphism.
\end{enumerate}
On the page the equations in~(d) are \(pv=v\) and \(qv=v\), which must be a slip of the pen. He writes that the four conditions are equivalent if \(S\) is connected. If we read the faint end of the line correctly, he takes the first three to be equivalent without this condition.

\begin{proposition}\label{prop:vi3-hcartesian-grid}
Let \(w\colon Z\to X\times^h_SY\) be the map to the homotopy fiber product.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(w\) is an equivalence, \textup{(a)}, \textup{(b)} and \textup{(c)} hold. Condition \textup{(c)} implies \textup{(a)} and~\textup{(b)}.
\item If \(Y\) is connected, \textup{(a)} implies that \(w\) is an equivalence. The same is true of \textup{(b)} if \(X\) is connected, and of \textup{(c)} if \(S\), \(X\) or \(Y\) is connected.
\item In general neither of the conditions \textup{(a)} and \textup{(b)} implies the other, both together do not imply~\textup{(c)}, not even if \(S\) is a point, and \textup{(c)} does not imply that \(w\) is an equivalence.
\end{enumerate}
\end{proposition}

\begin{proof}
We may suppose that \(f\) and \(g\) are fibrations, and that \(w\) is a fibration from \(Z\) to \(P=X\times_SY\). Then \(\Gamma(q)\), \(\Gamma(p)\) and \(\Gamma(r)\) are the inverse images under \(w\) of the subspaces
\[
  \Gamma(f)\times\{*\},\qquad\{*\}\times\Gamma(g),\qquad\Gamma(f)\times\Gamma(g)
\]
of~\(P\), which are the fibers of \(P\to Y\), \(P\to X\) and \(P\to S\) over the base points. The map \(w^{-1}(A)\to A\) is an equivalence if and only if the fibers of \(w\) over the points of \(A\) are contractible, and this depends only on the components of \(P\) that meet~\(A\). This proves~(i). If \(Y\) is connected, every component of \(P\) meets the first subspace, because \(P\to Y\) is a fibration. In the same way every component meets the second one if \(X\) is connected, and the third one if \(S\) is connected. The third subspace contains the other two. This proves~(ii).

For~(iii) we take discrete spaces. Let \(S\) be a point and \(Y=\{y_0,y_1\}\) with the base point~\(y_0\). If \(X\) is a point and \(Z=\{y_0\}\), then \(\Gamma(q)\to\Gamma(f)\) is bijective and \(\Gamma(p)\to\Gamma(g)\) is not. If \(X=\{x_0,x_1\}\) and \(Z\) is \(X\times Y\) without the point \((x_1,y_1)\), then (a) and (b) hold and (c) does not. For the last assertion let \(X=Y=S=\{s_0,s_1\}\) with the identity maps, and \(Z=\{s_0\}\).
\end{proof}

So the first three conditions are not equivalent in general, and it does not help to suppose that \(S\) is connected. They are equivalent if \(X\) and \(Y\) are connected.

\begin{correction}\label{corr:vi3-hcartesian-condition-d}
Condition \textup{(d)} is neither necessary nor sufficient for the square to be homotopy cartesian, even if \(S\), \(X\) and \(Y\) are connected.
\end{correction}

\begin{proof}
Let \(X\) and \(Y\) be points, and let \(S\) be a connected space for which \(\Omega S\) is not contractible, for example the circle. For \(Z=\Omega S\) the square is homotopy cartesian. But the constant map \(v\colon Z\to Z\) satisfies \(pv=p\) and \(qv=q\), and it is not an automorphism. If \(Z\) is a point, (d) holds, and the square is not homotopy cartesian.
\end{proof}

Two notes at the foot of the page belong to another subject. Let \(\varphi\) and \(\psi\) be functors from a category \(D\) to the sheaves of sets on a site \(C\). He takes left exact functors, but this plays no role. Let \(\Hom(\varphi,\psi)\) be the presheaf whose value on \(S\) is the set of natural transformations between the functors \(d\mapsto\varphi(d)\times S\) and \(d\mapsto\psi(d)\times S\) over~\(S\). Then \(\Hom(\varphi,\psi)\) is a sheaf, and for every presheaf \(F\) the maps \(F\to\Hom(\varphi,\psi)\) are the natural transformations over~\(F\). Both statements are true. Indeed, \(\Hom(\varphi,\psi)\) is the subpresheaf of the product of all \(\uHom(\varphi(d),\psi(d))\) that is defined by the equations of naturality, and \(\uHom(P,Q)\) is a sheaf as soon as \(Q\) is one. So it is enough that \(\psi\) has its values in sheaves.

\Needspace{9\baselineskip}
\section{The questions and their answers}
\label{sec:vi3-answers}

The table contains the questions of the manuscripts, and the statements that are made without proof or with doubt. The numbers are those of the scans. The scans~40 to~45 of cote~135 are a second typescript of the \emph{Esquisse} in cote~103, and the first four pages of the letter to Deligne are also in cote~134-1.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Cote, scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Cote, scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
103, 3 & The bitorsors under the units of a ring \(\mathcal O_X\) are the invertible \(\mathcal O_X\)-bimodules. & Not in general, and in a restricted form if the ring is locally generated by its units: Correction~\ref{corr:vi3-bitorsor-bimodules}. \\ \addlinespace[0.35em]
103, 4 & The Gr-category of the bitorsors under a group gives Mac~Lane's obstruction to the existence of an extension. What is the direct relation between extensions and splittings of Gr-categories? & Proposition~\ref{prop:vi3-bitorsor-kernel} identifies the two groupoids. For the \(2\)-category in cote~135, scan~11, see the \hyperref[vi3-extension-arrows]{second arrows}. \\ \addlinespace[0.35em]
103, 4 & The invariant in \(H^3\) of the invertible bimodules over a ring seems to be new. & For a group of outer automorphisms of the ring it is Teichm\"uller's cocycle of 1940: end of Section~\ref{sec:vi3-gr-categories}. \\ \addlinespace[0.35em]
103, 4 & The group law of \(H^3\) has a geometric interpretation like that of Baer, by operations on Gr-categories. & True: Section~\ref{sec:vi3-gr-categories}, after Theorem~\ref{thm:vi3-sinh-gr-classification}. \\ \addlinespace[0.35em]
103, 4 & In the Gr-category of loops one must find the first Postnikov invariant of the space again, with a new ``geometric'' interpretation. & True. Gr-categories are the same as the pointed connected spaces without homotopy groups above degree~\(2\): Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(c)} and the text after the proof. \\ \addlinespace[0.35em]
103, 5 & Is there a description of the \(2\)-category of all Picard categories, and of all Gr-categories, like Deligne's for the strict Picard categories? & Yes, by spectra and by pointed connected spaces: Section~\ref{sec:vi3-picard-categories}. \\ \addlinespace[0.35em]
103, 6; 135, 57 & \(S^{-1}\mathcal C\) is a Picard category if \(S\) consists of all objects. & For the Picard envelope take the isomorphisms as on scan~57. Inverting the objects alone can leave noninvertible arrows. See Section~\ref{sec:vi3-picard-envelope}. \\ \addlinespace[0.35em]
103, 6 & The enveloping Picard category of an additive category has the invariants \(K_0\) and~\(K_1\), no doubt. & Take the isomorphisms and split \(K\)-theory. See Proposition~\ref{prop:vi3-enveloping-picard} and the example of \(\Z/4\) before it. \\ \addlinespace[0.35em]
103, 6 & It seems unlikely that there is a canonical complex with the homology groups \(K_0(A)\) and \(K_1(A)\). & The zero differential gives the groups. One can recover the Picard category up to equivalence exactly when \(s=0\). See Remark~\ref{rem:vi3-envelope-groupoid-complex}. \\ \addlinespace[0.35em]
103, 6--7 and 135, 44--45, 29 & Can one interpret the higher \(K^i\) by an enveloping Picard \(n\)-category, and \(\underline K_i\) by a Picard \(n\)-stack? & Through degree \(n\), group completion and truncation give the universal object. Take the isomorphisms for split \(K\)-theory and sheafify for stacks. For finitely generated projective modules this gives Quillen's groups. See Section~\ref{sec:vi3-picard-envelope}. \\ \addlinespace[0.35em]
103, 7; 135, 45 & What invariants determine a Picard category with a second operation \(\otimes\) that is distributive over the first? & A commutative ring \(R\), a module \(B\), and one class in a third cohomology group: Remark~\ref{rem:vi3-suspension-and-rings}. \\ \addlinespace[0.35em]
103, 9--11; 135, 14--16, 18 & The Picard stacks with the invariants \((M,N)\) form a strict Picard \(2\)-stack. There are a triangle and an exact sequence for it. & The \(2\)-stack is strict. The last term of the triangle uses the subsheaf \(Q\) of locally realizable maps. Even a global section of \(Q\) can have nonzero obstruction. See Theorem~\ref{thm:vi3-picard-stacks} and the projective line example after Proposition~\ref{prop:vi3-symmetry-and-frobenius}. \\ \addlinespace[0.35em]
135, 16 & If \(M\) is free, every \(\sigma\colon M\to{}_2N\) has the form \(x\mapsto\varphi(x,x)\) with an antisymmetric bilinear map~\(\varphi\). & True for a sum of sheaves \(\Z_U\) with open sets \(U\), by Proposition~\ref{prop:vi3-step-one-decidable}. See the \hyperref[ce:vi3-free-sheaf-twist]{representable example} and Correction~\ref{corr:vi3-free-antisym} for the limitation. For every free \(M\) the symmetry itself is realizable. \\ \addlinespace[0.35em]
135, 17 & On the topos that classifies the triples \((M,N,\sigma)\) one has \(\Ext^i(M,N)=0\) for \(i>0\). So every \(\sigma\) is the symmetry of a Picard stack. & In 1975 he withdrew the argument for vanishing. The obstruction generates the \hyperref[vi3-universal-target]{group of order two} in degree three and restricts to \((1,1)\) on three vector spaces. See Correction~\ref{corr:vi3-universal-ext3} and its calculation, Counterexample~\ref{ce:vi3-obstruction-over-a-space} and Proposition~\ref{prop:vi3-symmetry-and-frobenius}. \\ \addlinespace[0.35em]
103, 12 & Are there higher variants of the sequence, and do they come from Picard \(n\)-stacks? & Yes: Section~\ref{sec:vi3-picard-stacks}, after Theorem~\ref{thm:vi3-picard-stacks}, and Proposition~\ref{prop:vi4-picard-two-sheaves}. \\ \addlinespace[0.35em]
103, 12 and 134-1, 7 & The projective modules over a sheaf of rings give an invariant connecting the sheaves \(K^0\) and \(K^1\). & For finitely generated projectives take the Postnikov map of the Picard stack. See Example~\ref{ex:vi3-stack-of-projective-modules} for the qualification and the determinant. \\ \addlinespace[0.35em]
103, 13--14 & Is \(R\Gamma(Y\bmod X,F)\) a functor on the derived category? & Yes, by a construction of Illusie. The formulas that he gives in two special cases are right: Proposition~\ref{prop:vi3-relative-cohomology}. \\ \addlinespace[0.35em]
103, 14 & Can one shorten Illusie's theory of the deformations of group schemes by means of Gr-stacks and Picard stacks? & The Picard stack gives the lifting test for a homomorphism between given deformations in the affine commutative case. For smooth affine groups over the dual numbers there is a description by extensions. See \hyperref[vi3-question-illusie]{A question to Illusie} in Section~\ref{sec:vi3-relative-cohom-gerbes}. \\ \addlinespace[0.35em]
103, 15--16; 135, 10 & The Gr-stacks with the invariants \((G,N)\) are the \(2\)-gerbes on \(B_G\) with a trivialization over~\(X\). He suggests placing these in the same sequence as the extensions of \(G\) by~\(N\). & Theorem~\ref{thm:vi3-gr-stacks-relative-2gerbes} gives the relative complex. See also the \hyperref[vi3-sheaf-extensions]{nonabelian kernel}. \\ \addlinespace[0.35em]
135, 5, 13 & Every Picard category becomes strict if one changes its symmetry. & True: Theorem~\ref{thm:vi3-picard-twist}\textup{(c)}. Over a topos it is false: after Correction~\ref{corr:vi3-free-antisym}. \\ \addlinespace[0.35em]
135, 9 & The Gr-categories and the \(2\)-gerbes on \(B_G\) form equivalent \(3\)-categories. & For fixed invariants with the extra arrows, see Remark~\ref{rem:vi3-three-category}. \\ \addlinespace[0.35em]
135, 11 & Every element of \(H^3(G,M)\) is the obstruction for a group with the center~\(M\). Does this come from a general fact? & The \hyperref[vi3-kernel-realization]{realization by an abstract kernel} covers all groups. The classification is that of Gr-categories. \\ \addlinespace[0.35em]
135, 14 & Two functors between Picard categories are isomorphic if and only if they induce the same homomorphisms of the invariants. & Only if a group \(\Ext^1\) is zero, as follows from the next lines of the page: Remark~\ref{rem:vi3-functors-and-invariants}. \\ \addlinespace[0.35em]
135, 20 & The self-equivalences of the split Gr-category fixing the two invariants have groups \(H^2(G,M)\) and \(Z^1(G,M)\). & True: Theorem~\ref{thm:vi3-sinh-gr-classification}\textup{(b)} and Remark~\ref{rem:vi3-three-category}. \\ \addlinespace[0.35em]
135, 21--24 & Extensions of a category by a group and \(2\)-extensions by an abelian group. & They are the maps from the nerve of the category to the classifying spaces of two Gr-categories: Section~\ref{sec:vi3-relative-cohom-gerbes}. \\ \addlinespace[0.35em]
135, 24 & \(\mu_u=\lambda_u+(m(y)-\alpha(u)m(x))\)\,(?) & With the usual composition, take \(m\) a \(0\)-cochain. See after Proposition~\ref{prop:vi3-simplicial-rep-2gerbe}. \\ \addlinespace[0.35em]
135, 26--27 & It is likely that \(n\)-categories can be reduced to strict ones. & False for \(n\ge3\): Section~\ref{sec:vi3-higher-program}. \\ \addlinespace[0.35em]
135, 28 & A morphism of topoi is an \(n\)-homotopy equivalence if and only if it induces equivalences of the sections of all locally constant \(n\)-stacks. & For topoi locally of constant shape one also needs surjectivity on \(\pi_{n+1}\). See \hyperref[vi3-local-systems]{point~7} and the \hyperref[vi4-finite-tests]{profinite version}. \\ \addlinespace[0.35em]
135, 29 & What are the Gr-\(n\)-stacks for \(n\ge2\)? & Theorem~\ref{thm:vi3-gr-stacks-relative-2gerbes} and the text after it. \\ \addlinespace[0.35em]
135, 30 & What can one say about the Picard \(n\)-stacks that are not strict for \(n\ge2\)? & Use hypercomplete sheaves of spectra in degrees \(0,\ldots,n\). For \(n=2\) over a point they are classified by three groups and four homomorphisms: Theorem~\ref{thm:vi3-picard-two-categories}. \\ \addlinespace[0.35em]
135, 36 & Four conditions for a square to be homotopy cartesian. & Proposition~\ref{prop:vi3-hcartesian-grid} and Correction~\ref{corr:vi3-hcartesian-condition-d}. \\ \addlinespace[0.35em]
135, 36 & For functors \(\varphi\), \(\psi\) from a category to the sheaves on a site \(\Hom(\varphi,\psi)\) is a sheaf. & True: end of Section~\ref{sec:vi3-higher-program}. \\ \addlinespace[0.35em]
135, 53 & Determine \(H^2(\Hom({}'L(M),N))\). & It is \(\Hom(M/2M,N)\): Proposition~\ref{prop:vi3-sinh-complexes}. \\ \addlinespace[0.35em]
135, 56 & Are there examples for the construction that makes objects into unit objects? & Relative \(K\)-groups: Section~\ref{sec:vi3-picard-envelope}. \\ \addlinespace[0.35em]
135, 58 & If \(G\) is unfaithful there is no compatible symmetric monoidal structure inverting \(Z\). Is \(S^1\) an example? & The implication holds. For \(S^1\) the comparison is an equivalence. The two-factor interchange has sign \(-1\), the three-cycle sign \(+1\). See Correction~\ref{corr:vi3-suspension-s1}. \\ \addlinespace[0.35em]
161-1, 10 & Functors from \(A\) to \(C\) extend uniquely to \(\Phi(A)\); no proof is given. & Right if \(\Phi(A)\) is formed with all morphisms of \(A\): Theorem~\ref{thm:vi3-free-symmetric}. \\ \addlinespace[0.35em]
161-1, 11 & A symmetric monoidal structure is the same as a functor \(\Pi\colon\Phi(C)\to C\). & One more datum is needed: Correction~\ref{corr:vi3-unordered-products}. \\ \addlinespace[0.35em]
161-1, 12 & Contraction is a morphism of tensor functors. & Right: Proposition~\ref{prop:vi3-contraction}. \\ \addlinespace[0.35em]
161-1, 13 & Permutations of the factors of \(L^{\otimes n}\); how are \(\varphi_{L',L}\) and \(\psi_{L',L}\) related? & \(\varphi_{L',L}=\varepsilon(L)\,\psi_{L',L}\): Proposition~\ref{prop:vi3-sign-of-invertible}. \\ \addlinespace[0.35em]
161-3, 31, 33 & Compare pairs \((G,E)\) and quadruples \((A,E,F,\varphi)\) with \(\varphi\colon A\otimes\uEnd(E)\cong\uEnd(F)\). & The groupoids are equivalent on a locally ringed topos for locally free modules of finite positive rank. Theorem~\ref{thm:vi3-matrix-gerbe} requires no splitting hypothesis on \(A\). \\ \addlinespace[0.35em]
161-3, 33 & The module \(G\) with \(A\cong\uEnd(G)\) is unique up to a unique isomorphism. & One has to add the isomorphism \(G\otimes E\cong F\): Correction~\ref{corr:vi3-unique-module}. \\ \addlinespace[0.35em]
161-3, 32 & How do higher torsors compare with cocycles? & Proposition~\ref{prop:vi3-cocycle-categories} treats a fixed cover in degree one. The \hyperref[vi3-torsor-comparison]{comparison by hypercoverings} gives \(H^n(X,\Pi)\) on connected components. \\
\end{longtable}
}

%% file: 04_0_manuscript.tex
\chapter*{The manuscript and its plan}
\label{ch:vi4-manuscript}
\markboth{The manuscript and its plan}{The manuscript and its plan}
\addcontentsline{toc}{chapter}{The manuscript and its plan}

\emph{Pursuing Stacks} is a diary. The letter to Quillen was finished on 23~February 1983. Four days later Grothendieck went on for himself, under the title ``Reflections on homotopical algebra'', and until the middle of November he wrote down what he had thought about since the last entry, with the date. When he finds a mistake he does not rewrite the page. He corrects it in the entry of that day, in the margin, or in one of the notes that he added later to the first two chapters. So one has to read to the end to know what he holds to be true, and in this book a subject is sometimes treated far from the place where it comes up first.

\section*{The plan}

The text was meant to be printed. Cote~134-2 begins with a plan of the volume and with a table of contents (scans~2--13). The volume was to be called \emph{The Modelizing Story}, the first installment of \emph{Pursuing Stacks}, and to have ten chapters. He wrote seven of them, with \(140\) numbered sections. The editions have kept these numbers. The table shows where the chapters are, when they were written, and which chapters of this book are about them.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}@{}}
\toprule
His chapter & Sections & Cote and scans & 1983 & Here \\
\midrule
\endhead
\bottomrule
\endfoot
I. Take-off (the letter to Quillen) & 1--13 & 134-2, 15--37 & 19--23~February & Chapter~\ref{ch:vi4-letter-to-quillen} \\ \addlinespace[0.35em]
Appendix: three letters to Breen & App.~1--18 & 134-2, 38--78 & (1975) & Chapter~\ref{ch:vi4-letters-to-breen} \\ \addlinespace[0.35em]
II. Test categories & 14--44 & 134-3, 2--89 & 27~February to 26~March & Chapter~\ref{ch:vi4-test-categories} \\ \addlinespace[0.35em]
III. Homotopy structures & 45--66 & 134-4, 2--101 & 27~March to 11~April & Chapters~\ref{ch:vi4-contractibility}, \ref{ch:vi4-localizers} \\ \addlinespace[0.35em]
IV. Asphericity structures & 67--91 & 134-5, 2--133 & 11~April to 4~July & Chapters~\ref{ch:vi4-asphericity}, \ref{ch:vi4-contractibility}, \ref{ch:vi4-finite-models} \\ \addlinespace[0.35em]
 & 95--98 & 134-6, 25--43 & 7--16~July &  \\ \addlinespace[0.35em]
V. Abelianization (I) & 92--94 & 134-6, 2--24 & 5--6~July & Chapter~\ref{ch:vi4-abelianization} \\ \addlinespace[0.35em]
 & 99--109 & 134-6, 43--125 & 16~July to 23~August &  \\ \addlinespace[0.35em]
VI. Schematization & 110--132 & 134-7, 2--113 & 24~August to 16~October & Chapter~\ref{ch:vi4-schematization} \\ \addlinespace[0.35em]
VII. Abelianization (II), or Linearization & 133--140 & 134-8, 2--40 & 22~October to 12~November & Chapters~\ref{ch:vi4-abelianization}, \ref{ch:vi4-linearization} \\
\end{longtable}

Two chapters of his do not correspond to one of ours. In the third one he studies two things, homotopies that are defined by an interval, and the axioms for a class of weak equivalences of \(\Cat\). We have separated them. The fourth one contains several digressions. Before Section~68 there is a pause of six weeks. He had thought about what he calls the integration of homotopy types, that is, about homotopy limits and colimits, and Sections~68--71 report on this. There the word ``derivator'' appears for the first time, and the question whether every topos has a dual one. We come back to these sections in Part Three, beside the notes in which he worked the things out. Sections~87--91 and~95--98 begin with the model structure of Thomason on \(\Cat\) \cite{Thomason1980} and go through the open questions: the existence of test functors, homotopy types of finite type, and an especially good kind of test categories, the ``contractors''.

Three chapters of the plan were not written: ``VIII.\ Homotopy properties of (Cat) and \(A^{\wedge}\) (closed model structures)'', ``IX.\ Derivators'' and ``X.\ Back to topoi''. For the first two we have his notes. Cotes~104 to~109 are about closed model structures and are the subject of Chapter~\ref{ch:vi5-lifting}; that such structures exist for all local test categories was proved by Cisinski (Section~\ref{sec:vi4-tc-models}). In November and December 1983 he wrote down the first axioms for derivators (Chapter~\ref{ch:vi5-derivator-beginnings}), and in 1990 and 1991 the long manuscript \emph{Les Dérivateurs}, to which Tome~VI.B is devoted \cite{TomeVIB}. About the chapter on topoi we only have what Sections~35, 70, 96 and~97 say about them.

In his table of contents the fifth chapter begins with Section~87, and Sections~95--98 are put in brackets. In our table both groups belong to the fourth chapter, as in the edition by Maltsiniotis \cite{GrothendieckPursuingStacks2022}. This is also how Grothendieck speaks of them in the text: with Section~95 he returns to Part~IV, remarking on its length \cite[scan~25]{GrothCote134-6}. The first volume of that edition contains the chapters I to~IV. A second one is announced for the rest and for the letters to Breen.

\section*{Stacks}\phantomsection\label{sec:vi4-stacks-today}

The reader who opens the manuscript because of its title will be surprised. Stacks are the subject of the letter to Quillen and of a few sections after it. On 28~February Grothendieck begins a list of the features he then regards as central to a theory of stacks \cite[scan~13]{GrothCote134-3}. The first point is the definition of the coherators, the second one the relation between \(\infty\)-groupoids and topological spaces. There the list breaks off. The day before he had asked which other categories can serve as models for homotopy types. He returns to this question, and the rest of the manuscript grows out of it.

What the pursuit was to lead to is said more clearly in the letters of 1975. The first of them describes a theory that studies four kinds of objects side by side: spaces and topoi, simplicial sets and simplicial sheaves, \(n\)-categories and \(n\)-stacks, and complexes of abelian groups and of abelian sheaves \cite[scans~47--48]{GrothCote134-2}. He would like to call it ``topological algebra''. The theory exists now, in the language of \(\infty\)-categories and \(\infty\)-topoi \cite{LurieHTT}. The part of it that concerns \(\infty\)-groupoids in his sense, over a point and over a topos, is the subject of Chapter~\ref{ch:vi4-letter-to-quillen}, and Chapter~\ref{ch:vi4-letters-to-breen} follows the letters through the other parts. At one point the theory has gone where he did not want it to go. A groupoid has a classifying topos. For an \(n\)-groupoid with \(n\ge2\) he fears that topoi may not be enough and that one would need \(n\)-topoi, though he hopes that such objects do not exist (scan~47). They do exist. If one only wants a topos with the homotopy type of the given \(n\)-groupoid, topoi are enough. For the universal property of a classifying topos they are not, and this already for \(n=2\) (Proposition~\ref{prop:vi4-no-1-topos}).

He was not the first to compare higher categories with spaces. On the day on which he begins his list he looks into Bénabou's lecture on bicategories \cite{Benabou1967} and recognizes in them the \(2\)-categories without strict associativity that he calls \(2\)-stacks. It strikes him that Bénabou speaks of \(0\)-cells, \(1\)-cells and \(2\)-cells, and that in the last section of the lecture bicategories are treated formally as if they were topological spaces. The little that he had heard about this at the time may have had its part, he thinks, in the program of 1975 \cite[scan~12]{GrothCote134-3}.

\section*{The foundations of topology}\phantomsection\label{sec:vi4-tame}

Twice, on the first page of the letter and on the first page of the ``Reflections'', Grothendieck says that something else is more urgent than all this. What is missing most is not a foundation of homotopical algebra but one of topology: a ``tame'' topology, and with it a theory of the structure of stratified spaces. He expects that it would change geometric topology as much as schemes have changed algebraic geometry \cite[scans~15--16]{GrothCote134-2}.

His reasons are these \cite[scans~2--3]{GrothCote134-3}. The notion of a topological space is good enough for homotopy theory, where one studies continuous maps up to homotopy. It is not good enough where homeomorphisms take the place of maps and isotopies the place of homotopies, in the study of the spaces of homeomorphisms, immersions and embeddings, or where one has to say what a tubular neighborhood of a stratum is. For stratified structures he finds even topoi and pretopoi better suited. In all these questions wild phenomena appear that have nothing to do with the problem. The piecewise linear structures, which were introduced to avoid them, admit too few maps. The product of two piecewise linear functions is not piecewise linear in general, and if one contracts a compact piecewise linear subspace to a point, the quotient has no natural piecewise linear structure. For tame topology he refers in his notes to the \emph{Esquisse d'un Programme} \cite[Sections~5 and~6]{GrothendieckEsquisse}.

Wilkie describes one way of pursuing this programme \cite[Section~1, pp.~131--132]{Wilkie2009}. He traces the real field case to van den Dries's work on the exponential function and the theory for more general ordered structures to Pillay and Steinhorn. Fix an \emph{o-minimal expansion of the ordered field of real numbers}. In each \(\R^n\) we have certain subsets, the definable sets. They include the algebraic sets and are closed under finite unions, complements, products and coordinate projections. On the line we get precisely the finite unions of points and open intervals, possibly unbounded. A function is definable if its graph is definable \cite[Definitions~1.4 and~1.5]{Coste1999}. The first example is given by the semialgebraic sets.

\noindent\phantomsection\label{vi4-tame-square}\emph{Multiplication and contraction.}
The product of two copies of the coordinate on \([0,1]\) is linear on no interval of positive length. Here is how multiplication helps with the second objection. On the unit square the map
\[
             (x,y)\longmapsto (y,xy)
\]
collapses the bottom edge and gives a triangle \(0\le v\le u\le1\). Away from the vertex one recovers \(x=v/u\) and \(y=u\). Could a piecewise linear map to some polyhedron do the same? In a triangulation on which the map is linear on each simplex, take a triangle having a side on the bottom edge. The segments in the triangle parallel to that side also go to points. So the map cannot be one-to-one off the edge.

Sums and products of definable functions are definable, by taking the graph of the operation on their values and projecting. Let \(Y\) be a nonempty compact definable subset of a compact definable set \(X\subset\R^n\). Write \(d(x)\) for the distance to \(Y\) \cite[Exercise~1.15]{Coste1999}. The triangle inequality gives \(|d(x)-d(x')|\le\|x-x'\|\). Also \(d(x)=s\) if \(s\ge0\), some point of \(Y\) is at distance \(s\), and none is closer. This describes the graph exactly since the minimum is attained. The two conditions on points of \(Y\) use only projection and complement, besides polynomial equalities and inequalities. Thus
\[
   X\longrightarrow\R\times\R^n,\qquad x\longmapsto\bigl(d(x),d(x)\,x\bigr)
\]
is continuous and definable. Its zero fiber is \(Y\). Elsewhere divide by the first coordinate. The induced bijection from \(X/Y\) to the image is a homeomorphism by compactness and the Hausdorff property. A continuous definable map constant on \(Y\) factors uniquely and continuously through the image. Its factor is definable too, since its graph is obtained by mapping \(x\) to the pair consisting of the displayed value and the value of the given map.

\emph{What can be triangulated at once?}\hypertarget{via-pair-triangulation}{}
For a compact definable set \(X\) and \emph{any prescribed finite collection} of definable subsets \(B_1,\ldots,B_k\) there is a definable homeomorphism \(|K|\to X\) from a finite complex under which each \(B_i\) is a union of images of open simplices \cite[Theorem~4.4, pp.~42--44]{Coste1999}. The subsets need not be closed. Split each into finitely many locally closed pieces. For each piece \(C\), mark both \(\overline C\) and \(\overline C\setminus C\), which are closed. Triangulating with those marks suffices by subtraction. In Coste's proof a change of coordinates makes the projection onto one fewer coordinate have finite fibers on the union of the boundaries of the closed sets, including \(X\). Triangulate the base by induction, respecting where the boundary sheets meet. Above a simplex the sheets are ordered graphs. Triangulating the graphs and the regions between them by coning from interior points extends the triangulations over the faces.

Even the single family of subsets \(\{t\}\subset[0,1]\), \(0<t<1\), would require infinitely many vertices in a fixed triangulation. What one can do is let the homeomorphism vary. Send \(0,\frac12,1\) respectively to \(0,t,1\) and interpolate linearly. The slopes \(2t\) and \(2(1-t)\) are positive. Both this map and its inverse are definable in the point and the parameter together. This illustrates Hardt's triviality theorem in its definable form \cite[Theorem~5.22, pp.~62--63]{Coste1999}. For a definable family with finitely many definable subsets of its total space, a finite definable partition of the parameter space suffices. Over each part there is a definable homeomorphism over the base to a product, carrying each marked subset to a product too.

\noindent\phantomsection\label{vi4-tame-milnor}\emph{Two readings of the Hauptvermutung.}
Grothendieck draws attention to the failure of the assertion that homeomorphic finite polyhedra are piecewise linearly isomorphic \cite[scan~3]{GrothCote134-3}. Here is the distinction in Milnor's example \cite[Theorems~1 and~2, pp.~575--578, 580--587]{Milnor1961}, in the dimension used by Shiota \cite[Section~3]{Shiota1988tri}. Take the lens spaces \(L_q=L(7,q)\), for \(q=1,2\), and attach a cone to the entire boundary of \(L_q\times\Delta^4\). Deleting the cone vertex leaves \(L_q\times\R^4\), since the open collar extends the ball to \(\R^4\). The lens spaces are homotopy equivalent since \(2\equiv3^2\bmod 7\). They are parallelizable closed three-manifolds. By Mazur's stabilization theorem in the form of Milnor's Lemma~1 the two products with \(\R^4\) are diffeomorphic. Pass to their one-point compactifications to get the required homeomorphism.

Why can no subdivision work? The cone vertex is the unique nonmanifold point. Its link \(L_q\times S^3\) has first homology \(\Z/7\), giving nonzero local homology in degree two. A piecewise linear isomorphism would lift off the vertex to the universal covers, and extend over their one-point compactifications, respecting the deck groups up to isomorphism. Use Milnor's subdivision invariant for these compactified covers relative to the added point \cite[Theorem~A and pp.~583--584]{Milnor1961}. The cells off the point are the lifts of the four lens space cells crossed with \(\R^4\), so the relative cellular complex is shifted up four degrees. Send the generator to \(\zeta^a\), where \(\zeta=\exp(2\pi i/7)\) and \(1\le a\le6\). In order of increasing degree the three boundary coefficients are
\[
     \zeta^a-1,\qquad \sum_{j=0}^6\zeta^{aj}=0,\qquad
     \zeta^{ar}-1,\qquad qr\equiv1\bmod 7 .
\]
The two nonzero maps each give a two-term acyclic complex. In Milnor's convention the absolute torsion is \(1/(|\zeta^a-1|\,|\zeta^{ar}-1|)\), unchanged by the even shift. Changing the generator merely permutes the characters. For \(q=1\) the maximum is \((2\sin(\pi/7))^{-2}\), since both factors in the denominator take their least value at \(a=\pm1\) modulo~\(7\). For \(q=2\) it is strictly smaller. Indeed \(r=4\), and \(a\) and \(4a\) cannot both be congruent to \(\pm1\). Thus the compactifications cannot be piecewise linearly isomorphic.

On the next page Grothendieck passes to homotopy categories \cite[scans~3--4]{GrothCote134-3}. His note to the passage takes another direction \cite[scan~90, note~1]{GrothCote134-3}. In the \emph{Esquisse} \cite[note~6]{GrothendieckEsquisse} he compares \emph{isomorphism classes} of compact tame spaces with those of compact piecewise linear spaces.

For our fixed expansion of the real field, this comparison is exact. Every compact definable set admits a finite polyhedral model by triangulation. Two such models are definably homeomorphic by composing the two identifications. A definable homeomorphism between compact polyhedra implies the existence of a piecewise linear homeomorphism, by Shiota and Yokoi in the semialgebraic case \cite[Section~4, especially 4.1 and~4.3]{ShiotaYokoi1984} and by Shiota in general \cite[Theorem~2.1, pp.~5 and 17--20]{Shiota2010PL}. The latter theorem even permits a finite list of corresponding compact subpolyhedra. One step in its proof is to match the faces of a simplex first. Pulling back a piecewise linear function measuring distance along the rays from its center and triangulating the function reduces the extension to a collar and a cone. Conversely, every piecewise linear homeomorphism of finite polyhedra is semialgebraic. In particular Milnor's two polyhedra cannot be definably homeomorphic in any such expansion. Even on the interval the given definable homeomorphism need not itself be piecewise linear, as \(x\mapsto x^2\) shows.

The stratified spaces of the letters to Breen are the subject of Section~\ref{sec:vi4-two-strata}, and tame topology is that of Book~V of this series \cite[Plan of the tome, p.~vi]{TomeV}.

%% file: 04_letter_to_quillen.tex
\chapter{The letter to Quillen and the homotopy hypothesis}\label{ch:vi4-letter-to-quillen}

\section{The question of February 1983}\label{sec:vi4-question}

On 19~February 1983 Grothendieck began a letter to Daniel Quillen, and he continued it until the 23rd. The letter was the start of the manuscript \emph{Pursuing Stacks}, of which it forms the first thirteen sections
\cite[cote~134-2, scans~15--37]{GrothCote134-2}; the text is printed in \cite{GrothendieckPursuingStacks2022}. It describes a program that goes back to letters of 1975 to Larry Breen (Chapter~\ref{ch:vi4-letters-to-breen}): homotopy types should be the same
thing as \(\infty\)-groupoids, and the \(\infty\)-groupoids over a topos should be the coefficients of a non-commutative cohomology. This chapter develops the part of the program that concerns \(\infty\)-groupoids, and it proves
the main statements of the letter.

\subsection*{The problem}

The fundamental groupoid of a space \(X\) determines the homotopy type of \(X\) if the homotopy groups of \(X\) vanish in degrees greater than~\(1\). For general spaces one would like to have a fundamental \(\infty\)-groupoid: its \(0\)-cells are the points of
\(X\), its \(1\)-cells the paths, its \(2\)-cells the homotopies between paths with the same ends, and so on. The cells can be composed, but the composition of paths is associative only up to a homotopy, these homotopies satisfy the pentagon relation only up to a
homotopy of higher order, and so on. In the letter each successive level raises the prospect of more complicated coherence data with no last stage (scan~19). If one insists on strict associativity, then too few homotopy types are obtained (scan~18). So one needs a definition that
contains all the homotopies of all orders without listing them.

The second part of the letter, of 20 and 21~February, gives such a definition. Only the source and target maps are taken as primitive structure. They define the finite families of cells to which an operation can be applied, the standard amalgams. All
operations and all relations between them are then produced by one principle: if two operations with the same arguments have the same source and the same target, there is a further operation that gives a homotopy from the first to the second. This is condition~(A) of
scan~29. Condition~(B) says that nothing else is imposed. A category of operations that satisfies the two conditions is called a \emph{coherator}, and the \(\infty\)-groupoids are its models.

The definition leaves much freedom, because the homotopies that condition~(A) asks for can be added in many ways. The letter stresses that different choices give non-equivalent categories of \(\infty\)-groupoids, and that the difference should be irrelevant
(scans~30 and~31). It leaves the following questions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If one localizes the category of \(\infty\)-groupoids by the weak equivalences, does one obtain the homotopy category of spaces? (scan~34)
\item In what sense are the theories defined by two coherators equivalent? The letter tells a story of seven mathematicians who compare the choices, then the comparisons, then the comparisons of the comparisons, and it asks how to express the entire hierarchy in a finite statement (scan~31).
\item The fundamental \(\infty\)-groupoid of a space, or of an object of a model category, depends on choices as well. In what sense is it unique? (scans~21 and~34, note~(17))
\item Are infinitely many orders of operations really needed? (scan~25, note~(10))
\item Does the category of operations alone determine the globes, the arities and the stages of the construction? (scans~36 and~37, notes~(20) and~(21))
\item Does the theory extend to an arbitrary topos? What is the \(\infty\)-groupoid that it associates with a simplicial sheaf? (scans~34, 35 and~37)
\end{enumerate}

\subsection*{The results}

We fix one of two classes of arities: the standard amalgams of the letter, or the smaller class of pasting schemes that is used in the later literature. Let \(C\) be a coherator over it, that is, any category of operations that satisfies (A) and (B). The main results are the
following.

\begin{itemize}
\item \emph{The homotopy hypothesis} (Theorem~\ref{thm:vi4-homotopy-hypothesis}). The functor \(\Pi_{\infty}\) from spaces to \(C\)-models induces an equivalence between the homotopy category of spaces and the localization of the category of \(C\)-models by the weak
equivalences.
\item \emph{Independence of the choices} (Theorems~\ref{thm:vi4-uniqueness} and~\ref{thm:vi4-independence}). Every map between two coherators induces an equivalence between the localized categories. The equivalences defined by two maps are canonically
isomorphic, and the isomorphisms are compatible with composition. All choices, for two coherators or for the fundamental \(\infty\)-groupoid, are the vertices of a contractible semi-simplicial set. This is the statement in finite terms.
\item \emph{The order of the operations} (Theorem~\ref{thm:vi4-order}). For every coherator and every tower that defines it, the Godement composition \(*_{\ell}\) has order at least \(\ell\). So no coherator is generated by operations of bounded order.
\item \emph{The structure of a coherator} (Proposition~\ref{prop:vi4-category-determines}, Corollary~\ref{cor:vi4-largest-tower}). The category \(C\) determines the globes, the arities and the operations that are added in the construction. Only the names of source and target cannot be read off from it.
\item \emph{Homology} (Proposition~\ref{prop:vi4-nerve}, Theorem~\ref{thm:vi4-cellular-homology}). Every \(C\)-model has a nerve, which is a Kan complex of the same homotopy type. If the model is built from a basis of cells, its homology is that of a complex with one generator for each element of the basis.
\item \emph{The category of elements} (Theorems~\ref{thm:vi4-elements-homotopy}, \ref{thm:vi4-contractible-test} and~\ref{thm:vi4-canonical-topology}). A \(C\)-model \(X\) is a presheaf on \(C\), and its category of elements \(C/X\) has the homotopy type of \(X\). Every coherator is a strict test category. The canonical topology on the category of \(C\)-models gives the right homotopy types.
\item \emph{The model category} (Theorem~\ref{thm:vi4-model-category}). The \(C\)-models form a closed model category for the homotopy category of spaces, as the letter presumes.
\item \emph{Stacks over a topos} (Theorem~\ref{thm:vi4-stacks-topos}). The \(C\)-models in a topos, localized by the local weak equivalences, form the homotopy category of simplicial sheaves on the topos. With the model category of simplicial sheaves, the functor of
scan~34 is the derived functor of global sections (Proposition~\ref{prop:vi4-sections}). The two comparisons here use \hyperlink{viaboundedinput}{bounded expansion}.
\end{itemize}

\hypertarget{viaboundedinput}{The common input} is OpenAI's elementary expansion theorem \cite[Theorem~1.1]{OpenAI2026HH}. It applies when every generating operation adjoining a \(j\)-cell has arity of dimension at most \(j\). We give its proof in Theorem~\ref{thm:vi4-bounded-expansion}. Theorem~\ref{thm:vi4-transfer} passes from one such coherator to all coherators for either class of arities. This is how the bounded theorem enters the homotopy hypothesis, the comparison between coherators and the last four results above. The arguments about the order of operations and the recovery of the structure of a coherator are independent of it. The table in Section~\ref{sec:vi4-answers} gives the answers to the other statements of the letter.

\subsection*{What was known}

Maltsiniotis put the definition of the letter into the form in which it is used today, and stated the precise form of the conjecture \cite{Maltsiniotis2010}. The dissertation of Alexandre is an exposition \cite{Alexandre2022}. For the weak \(\infty\)-groupoids of Batanin, which are defined by operads, Cisinski proved that the functor from spaces is faithful and conservative on the homotopy categories \cite[Corollary~4.6]{Cisinski2007}. Ara developed the homotopy theory of the models, with a bound on the dimension of the arities in
condition~(A) \cite{Ara2013Homotopy}. Henry showed that the conjecture follows from a statement on the attachment of cells, called the pushout conjecture, and that this statement gives a semi-model structure \cite{Henry2016}. Lanari constructed such a structure on the
\(3\)-groupoids obtained by adding weak inverses to weak \(3\)-categories \cite[Theorem~4.10]{Lanari2018}, and Henry and Lanari deduced the homotopy hypothesis for them \cite{HenryLanari2023}. Bourke proved that the functors between the stages of a coherator are faithful \cite{Bourke2020}. Taylor constructed a coherator one dimension at a time, and deduced the homotopy hypothesis for its models from a condition on the attachment of cells in each dimension \cite[Definitions~5.18 and~9.8, Corollary~11.6]{Taylor2026Inductive}. A second paper of Taylor treats models with a further algebraic structure, such as symmetric monoidal \(\infty\)-groupoids \cite{Taylor2026Coherators}. In September~2026 a preprint of OpenAI proved the pushout conjecture for the coherators with Ara's bound \cite{OpenAI2026HH}. With Henry's theorem
this gives the homotopy hypothesis for them, and Yao Xu gives a Lean proof of this bounded case \cite{Xu2026HH}. His repository credits Claude Code, Codex and other coding agents and uses the Lean proof of elementary expansion from the OpenAI repository. Xu's statement imposes the dimension bound on the generating operations. We use the expansion theorem of the preprint and give the passage beyond that bound separately. Riposo's survey explains the proof of the preprint and compares the different notions of \(\infty\)-groupoid \cite{Riposo2026}. In a draft of September~2026 Roytman states that the models of every coherator form a model category Quillen equivalent to spaces. The draft announces this in Theorem~1 and outlines the topics of Sections~6 and~7 without giving the proof \cite{Roytman2026}.

A different road was proposed by Maltsiniotis in 2007. The homotopy hypothesis follows from four conjectures, of which the first says that every coherator is a test category \cite{Maltsiniotis2007Infini}. Ara proved the corresponding statement for the theory of strict \(\infty\)-groupoids \cite{Ara2012}. We come to these conjectures in Section~\ref{sec:vi4-elements-groupoid}.

The letter has no bound in condition~(A): on scan~29 the two operations \(f,g\) may have arguments of any dimension. For all coherators in this sense we know of two written proofs, the one given here and a shorter one by Claude Opus~5.6 \cite[Theorems~5.1 and~8.2(c)]{Coherators2026}, which is described in Section~\ref{sec:vi4-elements-groupoid}. The one given here uses the main ideas of the preprint, which we present in full in Section~\ref{sec:vi4-expansions}
for the bounded case. Section~\ref{sec:vi4-transfer} deduces the general case. For the comparison with spaces we do not use Henry's theorem. We use the algebraic Kan complexes of Nikolaus \cite{Nikolaus2011}, in which all objects are fibrant, so that the construction of scan~34 applies to them.

\subsection*{Outline}

Section~\ref{sec:vi4-standard} treats globular sets and standard amalgams. Section~\ref{sec:vi4-coherators} defines theories, coherators and their models, and proves the normal form of an operation and the theorem on the order. Section~\ref{sec:vi4-weak-equivalences} is about
weak equivalences, and it states the expansion property, which is the main technical point: if one attaches to a cellular model a new cell together with a homotopy from a given cell to it, then the inclusion is a weak equivalence. Sections~\ref{sec:vi4-expansions}
and~\ref{sec:vi4-transfer} prove it. Section~\ref{sec:vi4-semimodel} draws the consequences for the category of models. Section~\ref{sec:vi4-fundamental} constructs the fundamental \(\infty\)-groupoid of an object of a model category and proves its uniqueness. Sections~\ref{sec:vi4-independence}
and~\ref{sec:vi4-homotopy-hypothesis} contain the theorems on independence and on homotopy types. Section~\ref{sec:vi4-homology-groupoid} constructs the nerve of an \(\infty\)-groupoid and computes its homology. Section~\ref{sec:vi4-elements-groupoid} shows that the homotopy type can be read off from the category of elements, and deduces the closed model structure. Section~\ref{sec:vi4-consequences} treats \(n\)-types, strict groupoids and topoi. Section~\ref{sec:vi4-other-models} is a survey of the other definitions of \(\infty\)-groupoids that are known today.

We assume that the reader knows model categories and the small object argument, for instance from \cite[Chapters~1 and~2]{Hovey1999}, and locally presentable categories. All presheaves are presheaves of sets unless the contrary is said. The final object of a category is denoted by~\(1\).

\subsection*{His notation and ours}

The letter works with the opposite categories, so that arrows go from the objects of arguments to the values. The following list may help a reader of the manuscript.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}@{}}
\toprule
The letter & This chapter & Meaning \\
\midrule
\endhead
\bottomrule
\endfoot
\(F_i\), \(\underline{F}_i\) & \(X_i\); \(\gl{i}\) & the set of \(i\)-cells of an \(\infty\)-groupoid; the globe that represents it \\
\(\underline{s}^i_1\), \(\underline{t}^i_1\) & \(s,t\); \(\sigma,\tau\) & source and target maps; the arrows of globes that represent them \\
\(D_i\), \(S^{\pm}_j\) & \(|\gl{i}|=D^i\) & the disk and its closed cells \\
\(\underline{C}_0\) & \(\ThetaSt^{\op}\), \(\ThetaZero^{\op}\) & the category of arities \\
\(\underline{C}_n\), \(\underline{C}_{\infty}\) & \(C_n^{\op}\), \(C^{\op}\) & the stages of a coherator, and the coherator \\
\(k^i_1\), \(\mathrm{inv}_i\), \(\overset{i}{\underset{\ell}{*}}\) & \(1_x\), \(x^{-1}\), \(*_{\ell}\) & units, inverses and compositions \\
stack, \(\infty\)-groupoid & \(C\)-model & a functor on \(\underline{C}_{\infty}\) that commutes with the standard fiber products \\
\end{longtable}
}
\section{Globular sets and the standard amalgams}\label{sec:vi4-standard}

\subsection*{Globular sets}

The primitive structure of the letter is the family of source and target maps (cote~134-2, scan~21).
Let \(\GG\) be the category with objects \(\gl{0},\gl{1},\gl{2},\ldots\) generated by arrows
\(\sigma,\tau\colon\gl{j}\rightrightarrows\gl{j+1}\) for \(j\ge0\), subject to
\(\sigma\sigma=\tau\sigma\) and \(\sigma\tau=\tau\tau\) as arrows \(\gl{j}\to\gl{j+2}\). There are exactly two
arrows \(\gl{i}\to\gl{j}\) when \(i<j\), one when \(i=j\), and none when \(i>j\).

A \emph{globular set} is a presheaf \(X\) of sets on \(\GG\). Its set of \emph{\(j\)-cells} is
\(X_j=X(\gl{j})\), and \(\sigma,\tau\) induce the source and target maps \(s,t\colon X_{j+1}\rightrightarrows X_j\), so
that \(ss=st\) and \(ts=tt\). A \emph{vertex} is a \(0\)-cell. Two \(j\)-cells \(x,y\) are \emph{parallel} if \(j=0\),
or if \(j\ge1\), \(sx=sy\) and \(tx=ty\). A \emph{filler} of the ordered pair \((x,y)\) of parallel \(j\)-cells is a
\((j+1)\)-cell \(z\) with \(sz=x\) and \(tz=y\); we write \(z\colon x\to y\). We also write \(\gl{j}\) for the globular
set represented by \(\gl{j}\), and \(\bd\gl{j}\subset\gl{j}\) for the globular subset that omits the unique
\(j\)-cell; \(\bd\gl{0}=\varnothing\). A map \(\bd\gl{j+1}\to X\) is the same thing as a pair of parallel \(j\)-cells
of \(X\), and we call any map \(\bd\gl{j}\to X\) a \emph{boundary} of dimension \(j\) in \(X\).

Let \(D^j\) be the closed unit ball of \(\R^j\), and let \(\sigma,\tau\colon D^j\rightrightarrows D^{j+1}\) be the
inclusions of the lower and of the upper hemisphere, \(u\mapsto\bigl(u,\mp\sqrt{1-|u|^2}\bigr)\). They satisfy the
relations of \(\GG\). The \emph{realization} of a globular set \(X\) is
\(|X|=\colim_{(\gl{j}\to X)}D^j\), the colimit over the category of cells of \(X\); it is a CW~complex with one open
\(j\)-cell for each element of \(X_j\).

\subsection*{Standard amalgams}

On scans~26 to~28 Grothendieck looks for the class of amalgamated sums of disks that an \(\infty\)-groupoid needs. The
first idea is to ask that the space obtained be contractible, which excludes a triangle or two parallel arcs. He
then gives a combinatorial condition, which he suspects is equivalent
\cite[cote~134-2, scan~27]{GrothCote134-2}. We state the combinatorial condition in the form that the proofs use,
compare it with his, and prove the equivalence.

\begin{definition}\label{def:vi4-expansion}
Let \(K\) be a globular set and \(x\in K_j\). The two \emph{elementary expansions} of \(K\) at \(x\) are the inclusions
\[
  K\longrightarrow K\amalg_{\gl{j}}\gl{j+1}
\]
obtained by pushing out \(\sigma\), or \(\tau\), \(\gl{j}\to\gl{j+1}\) along \(x\colon\gl{j}\to K\). The first adds a
\(j\)-cell \(y\) parallel to \(x\) and a \((j+1)\)-cell \(x\to y\); the second adds a \(j\)-cell \(y\) parallel to
\(x\) and a \((j+1)\)-cell \(y\to x\). The integer \(j\) is the \emph{index} of the expansion. A \emph{standard
amalgam} is a globular set obtained from \(\gl{0}\) by a finite sequence of elementary expansions. We write
\(\ThetaSt\) for a small skeleton of the full subcategory of globular sets formed by the standard amalgams.
\end{definition}

\sourcecredit{The class of amalgams is that of scans~26 to~28. The name ``elementary expansion'' is taken from \cite{OpenAI2026HH}.}

\begin{proposition}\label{prop:vi4-his-amalgams}
A globular set \(K\) is a standard amalgam if and only if it can be built from globes as follows: there are integers
\(n_1,\ldots,n_N\ge0\) and globular sets \(K_1=\gl{n_1}\subset K_2\subset\cdots\subset K_N=K\) such that, for
\(2\le i\le N\),
\[
  K_i=K_{i-1}\amalg_{\gl{j}}\gl{n_i},\qquad j=j(i)<n_i,
\]
where \(\gl{j}\to\gl{n_i}\) is an arrow of \(\GG\), and where \(\gl{j}\to K_{i-1}\) is the composite of an arrow
\(\gl{j}\to\gl{n_{i'}}\) of \(\GG\), with \(i'<i\) and \(j<n_{i'}\), and of the canonical map \(\gl{n_{i'}}\to K_{i-1}\).
\end{proposition}

\sourcecredit{This compares Grothendieck's condition with Definition~\ref{def:vi4-expansion}; the proof is ours.}

This is the condition of scan~28: the cells \(D_{n(i)}\) are attached one after the other, each along one of its
subcells \(S^{\varepsilon}_j\), which is identified by the standard isomorphism with one of the two \(j\)-dimensional
subcells \(S^{+}_j,S^{-}_j\) of an earlier disk. In the dual language of fiber products it is a sequence of relations
\(f(u_i)=g(u_{i'})\) with \(i'<i\), in which \(f\) and \(g\) are iterated source or target maps.

\begin{proof}
Let \(K\) be built in this way. An arrow \(\gl{j}\to\gl{n}\) of \(\GG\) is a composite
\(\gl{j}\to\gl{j+1}\to\cdots\to\gl{n}\) of arrows \(\sigma\) or \(\tau\), and \(\gl{i}\to\gl{i+1}\) is an elementary
expansion of \(\gl{i}\) at its cell of highest dimension. Hence \(\gl{n_1}\) is obtained from \(\gl{0}\), and \(K_i\)
from \(K_{i-1}\), by a finite sequence of elementary expansions, and \(K\) is a standard amalgam.

Conversely \(\gl{0}\) is of the form described, with \(N=1\). Let \(K\) be of this form, let \(x\in K_j\), and let
\(K'\) be the expansion of \(K\) at \(x\) of type \(\sigma\); the type \(\tau\) is treated in the same way. The cell
\(x\) is the image of a cell of some \(\gl{n_i}\), that is, it is the composite of an arrow \(\gl{j}\to\gl{n_i}\) of
\(\GG\) and of \(\gl{n_i}\to K\). If \(j<n_i\), then \(K'\) is obtained from \(K\) by the further step
\(n_{N+1}=j+1\). If \(j=n_i\), replace the globe \(\gl{n_i}\) by \(\gl{n_i+1}\), in which it is embedded by
\(\sigma\). The arrows \(\gl{k}\to\gl{n_i}\) with \(k<n_i\) that occur in the gluings become arrows
\(\gl{k}\to\gl{n_i+1}\) of \(\GG\), and the amalgam obtained is \(K'\).
\end{proof}

\begin{example}\label{ex:vi4-amalgams}
Two composable arrows \(0\to1\to2\) form the standard amalgam \(\gl{1}\amalg_{\gl{0}}\gl{1}\), which carries the
composition of \(1\)-cells. Two arrows \(1\leftarrow0\to2\) with the same source form a standard amalgam as well. It
is allowed by the condition of scan~28, although it is not one of the pasting schemes of the later literature
(Definition~\ref{def:vi4-pasting}). The boundary \(\bd\gl{2}\), which consists of two parallel arrows, and the
triangle with arrows \(0\to1\to2\) and \(0\to2\) are not standard: their realizations are circles.
\end{example}

\subsection*{Standard means contractible}

\begin{theorem}\label{thm:vi4-standard-contractible}
For a finite globular set \(K\) the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(K\) is a standard amalgam;
\item the space \(|K|\) is contractible;
\item \(K\) is not empty and \(\widetilde H_n(|K|;\Z)=0\) for all \(n\ge0\).
\end{enumerate}
More precisely, a standard amalgam can be obtained from one of its vertices by elementary expansions arranged in
order of increasing index.
\end{theorem}

\begin{proof}
The realization of an elementary expansion glues a ball \(D^{j+1}\) to \(|K|\) along a hemisphere of its boundary, so
\(|K|\) is a strong deformation retract of the new space. This proves that (a) implies (b), and (b) implies (c).

To prove that (c) implies (a) we argue by induction on the dimension of \(K\), and we prove the last assertion at the
same time. If \(\dim K=0\), then (c) says that \(K\) is a point. Let \(\dim K\ge1\). For vertices \(x,y\) of \(K\), let
\(K(x,y)\) be the globular set whose \(j\)-cells are the \((j+1)\)-cells of \(K\) with \(0\)-dimensional source \(x\)
and \(0\)-dimensional target \(y\). For a globular set \(L\), let \(\Sigma L\) be the globular set with two vertices
\(-\) and \(+\), with \((\Sigma L)_{j+1}=L_j\), and with source \(-\) and target \(+\) for every element of
\((\Sigma L)_1=L_0\). Then \(K\) is obtained from the discrete globular set \(K_0\) by gluing \(\Sigma K(x,y)\), for
all \((x,y)\) with \(K(x,y)\ne\varnothing\), along \(-\mapsto x\), \(+\mapsto y\).

Slicing \(D^{j+1}\) by the hyperplanes on which the first coordinate is constant gives a homeomorphism of \(D^{j+1}\)
with the quotient of \([-1,1]\times D^j\) in which each of the two ends \(\{\pm1\}\times D^j\) is collapsed to a point,
and these homeomorphisms are compatible with \(\sigma\) and \(\tau\). Therefore \(|\Sigma L|\) is, for \(L\ne\varnothing\), the
quotient of \([-1,1]\times|L|\) in which each end is collapsed to a point. Let \(\Gamma\) be the graph with vertex
set \(K_0\) and with one edge from \(x\) to \(y\) for each ordered pair \((x,y)\) with \(K(x,y)\neq\varnothing\).
Projecting \([-1,1]\times|K(x,y)|\) to \([-1,1]\) defines a map \(p\colon|K|\to|\Gamma|\), which has a section \(i\)
given by the choice of a point in each \(|K(x,y)|\). Both \(p\) and \(i\) are the identity on \(K_0\). One has
\[
  H_n(|K|,K_0)=\bigoplus_{(x,y)}H_{n-1}(|K(x,y)|),\qquad
  H_n(|\Gamma|,K_0)=\bigoplus_{(x,y)}H_{n-1}(\mathrm{pt}),
\]
and \(p_*\) is the evident map. The kernels of the split surjections \(p_*\) form an exact sequence, because the
splittings \(i_*\) are compatible with the long exact sequences of the two pairs. As \(p_*\) is the identity on
\(H_*(K_0)\), it follows that
\[
  \widetilde H_n(|K|)\cong\widetilde H_n(|\Gamma|)\oplus\bigoplus_{(x,y)}\widetilde H_{n-1}(|K(x,y)|).
\]
Assume (c). Then \(\Gamma\) is a finite connected graph without cycles, that is, a tree, and each non-empty
\(K(x,y)\) satisfies (c). By induction each non-empty \(K(x,y)\) is obtained from one of its vertices \(e_{x,y}\) by
elementary expansions with increasing indices. Now build \(K\). Start with a vertex of \(K\) and go through the tree
\(\Gamma\): each new edge of \(\Gamma\), between \(x\) and \(y\), has one end already present, and adding the other end
together with the \(1\)-cell \(e_{x,y}\colon x\to y\) of \(K\) is an elementary expansion of index~\(0\). When all of
\(\Gamma\) has been treated, perform the expansions that produce the globular sets \(K(x,y)\) from the \(e_{x,y}\). An
elementary expansion of index \(j\) of \(L\) becomes, in \(\Sigma L\), one of index \(j+1\). Expansions in different
\(K(x,y)\) do not interact, so they can be arranged by increasing index. This gives \(K\).
\end{proof}

\sourcecredit{On scan~27 Grothendieck calls the equivalence of (a) and~(b) presumable. The proof is ours.}

The theorem justifies his remark that the maps of \(D_n\) into a standard amalgam which are given on the
boundary always extend: this is the property on which condition~(A) below rests.

\subsection*{Pasting schemes}

The later literature uses a smaller class of amalgams, in which the target of one globe is glued to the source of the
next.

\begin{definition}\label{def:vi4-pasting}
Let \(S_1,\ldots,S_p\) be globular sets, \(p\ge0\). We write \([S_1,\ldots,S_p]\) for the globular set with vertices
\(0,1,\ldots,p\) in which the cells from \(i-1\) to \(i\) form \(\Sigma S_i\), and with no other cells of positive
dimension; \([\,]=\gl{0}\). The \emph{pasting schemes} are the globular sets obtained from \([\,]\) by finitely many
applications of this operation. We write \(\ThetaZero\) for the category of pasting schemes and maps of globular
sets.
\end{definition}

\sourcecredit{These are the globular sets that Batanin attaches to plane trees \cite{Batanin1998}; see also \cite{Berger2002,MakkaiZawadowski2001}. A finite globular set that is not empty is a pasting scheme if and only if a certain relation between its cells is a total order \cite[Theorem~26]{FinsterMimram2017}, \cite[Theorem~40]{BenjaminFinsterMimram2024}.}

One has \(\gl{j+1}=[\gl{j}]\). The pasting schemes are the iterated amalgams
\[
  \gl{i_1}\amalg_{\gl{i'_1}}\gl{i_2}\amalg_{\gl{i'_2}}\cdots\amalg_{\gl{i'_{p-1}}}\gl{i_p},
  \qquad i'_k<i_k,\ i'_k<i_{k+1},
\]
in which \(\gl{i'_k}\) is glued to \(\gl{i_k}\) by the iterated target and to \(\gl{i_{k+1}}\) by the iterated source;
these are the ``standard iterated amalgamated sums'' of \cite[1.2]{Maltsiniotis2010}. By
Proposition~\ref{prop:vi4-his-amalgams} every pasting scheme is a standard amalgam, so \(\ThetaZero\subset\ThetaSt\).

\begin{lemma}\label{lem:vi4-spine}
Let \(S\) be a pasting scheme and \(m\ge0\). There is a pasting scheme \(T_m(S)\subset S\) of dimension at most
\(m+1\) that contains all cells of \(S\) of dimension at most \(m\), and from which \(S\) is obtained by finitely many
elementary expansions of type \(\sigma\) and of index greater than \(m\).
\end{lemma}

\begin{proof}
We first show that \(S\) is obtained from its first vertex by finitely many expansions of type \(\sigma\). For
\(S=[S_1,\ldots,S_p]\), attach successively, for \(i=1,\ldots,p\), the vertex \(i\) together with the \(1\)-cell
\(i-1\to i\) given by the first vertex of \(S_i\). Then perform the expansions that produce the \(S_i\) from their
first vertices, which exist by induction on the dimension; they are of type \(\sigma\), and their indices are raised
by one. Now let \(T_{-1}(S)\) be the first vertex of \(S\), and put
\[
  T_m([S_1,\ldots,S_p])=[T_{m-1}(S_1),\ldots,T_{m-1}(S_p)]\qquad(m\ge0).
\]
The three properties hold for \(m=-1\), by what was just proved. If they hold for \(m-1\), they hold for \(m\),
because passing from \(S_i\) to \([S_1,\ldots,S_p]\) raises dimensions and indices by one.
\end{proof}

\sourcecredit{This is \cite[Lemma~3.3]{OpenAI2026HH}.}
\section{Theories and coherators}\label{sec:vi4-coherators}

\subsection*{Theories and their models}

From now on \(\Ar\) is one of the two categories \(\ThetaZero\subset\ThetaSt\). Its objects are called
\emph{arities}. An arity \(S\) is a finite, non-empty globular set, and it is the colimit of its cells:
\(S=\colim_{(\gl{j}\to S)}\gl{j}\).

\begin{definition}\label{def:vi4-theory}
An \emph{\(\Ar\)-theory} is a category \(T\) with the same objects as \(\Ar\), together with a functor \(\Ar\to T\)
that is the identity on objects, such that for all arities \(S,L\) the map
\[
  T(S,L)\longrightarrow\lim_{(\gl{j}\to S)}T(\gl{j},L)
\]
is bijective. A map of \(\Ar\)-theories is a functor under \(\Ar\). A \emph{model} of \(T\), or a \(T\)-model, is a
presheaf of sets \(X\) on \(T\) such that \(X(S)\to\lim_{(\gl{j}\to S)}X(\gl{j})\) is bijective for every arity \(S\).
The models of \(T\), with the natural transformations, form the category \(\Mod(T)\).
\end{definition}

\sourcecredit{For \(\Ar=\ThetaZero\) these are the globular theories of Berger \cite{Berger2002} and the globular extensions under \(\ThetaZero\) of \cite[1.8--1.12]{Ara2013Homotopy}, without the condition that \(\ThetaZero\to T\) is faithful. The theories \(\cE_X\) and \(\cE_h\) are used in the same way in \cite[Section~2]{Bourke2020}.}

We use the underlying globular set \(X\) and take \(X(S)=\Glob(S,X)\) for the other arities. Indeed, transport along the defining bijections replaces any model by one of this form, naturally isomorphic to it by a map that is the identity on the globes. We use this convention throughout.
An arrow \(f\colon\gl{j}\to S\) of \(T\) acts as an operation \(X(S)\to X_j\), written \(y\mapsto f(y)\). In the
notation of the letter, \(\underline{C}_{\infty}\) is the opposite category of \(T\), and a model is a functor from
\(\underline{C}_{\infty}\) to sets that commutes with the standard fiber products (cote~134-2, scan~24).

The category \(\Mod(T)\) is the category of models of a sketch with finite limits. It is therefore locally finitely
presentable, the forgetful functor to globular sets has a left adjoint \(F_T\), and filtered colimits of models are
formed on the underlying globular sets. If \(S\) is an arity, then \(F_T(S)=T(-,S)\), because
\(\Mod(T)(T(-,S),X)=X(S)\). So the \(j\)-cells of \(F_T(S)\) are the arrows \(\gl{j}\to S\) of \(T\), and
\(T(S,L)=\Mod(T)(F_T(S),F_T(L))\). A map of theories \(\varphi\colon T\to T'\) induces a restriction functor
\(\varphi^*\colon\Mod(T')\to\Mod(T)\), which does not change the underlying globular set. It has a left adjoint
\(\varphi_!\), and \(\varphi_!F_T=F_{T'}\). The empty globular set is a model of every theory, in exactly one way,
because arities are not empty; it is the initial model.

Let \(X\) be a globular set. The category \(\cE_X\) with \(\cE_X(S,L)=\Set(X(L),X(S))\), in which composition is the
composition of maps in the opposite order, is an \(\Ar\)-theory, and a structure of \(T\)-model on \(X\) is the same
thing as a map of theories \(T\to\cE_X\). Let \(h\colon X\to Y\) be a map of globular sets, and let
\(\cE_h(S,L)\subset\cE_X(S,L)\times\cE_Y(S,L)\) be the set of pairs \((a,b)\) for which the square formed by \(a\),
\(b\) and the maps induced by \(h\) commutes. This is again an \(\Ar\)-theory, and a map \(T\to\cE_h\) is the same
thing as a pair of structures of \(T\)-model on \(X\) and \(Y\) for which \(h\) is a map of models.

\subsection*{Conditions (A) and (B)}

A globular set \(X\) is called \emph{contractible} if \(X_0\neq\varnothing\) and if every ordered pair of parallel
cells of \(X\) has a filler.

\begin{definition}\label{def:vi4-contractible-theory}
An \(\Ar\)-theory \(T\) is \emph{contractible} if \(F_T(S)\) is contractible for every arity \(S\). In other words:
for every arity \(S\) and every pair of parallel arrows \(f^-,f^+\colon\gl{j}\rightrightarrows S\) of \(T\), with
\(j\ge0\), there is an arrow \(h\colon\gl{j+1}\to S\) of \(T\) with \(h\sigma=f^-\) and \(h\tau=f^+\).
\end{definition}

\sourcecredit{For \(\Ar=\ThetaZero\) such a theory is a pseudo-coherator in the sense of \cite[3.15]{Maltsiniotis2010}.}

This is condition~(A) of the letter (cote~134-2, scan~29). Condition~(B) says that the operations are added in stages,
and that at each stage they are added freely. We allow two kinds of steps, because the second is needed for the
comparison of two coherators.

\begin{definition}\label{def:vi4-generators}
Let \(T\) be an \(\Ar\)-theory. A \emph{generator} over \(T\) is a triple \(g=(S_g,\,A_g\subset B_g,\,\varphi_g)\), where
\(S_g\) is an arity, \(A_g\subset B_g\) is, for some \(j\ge1\), one of the inclusions
\[
  \text{(I)}\quad\bd\gl{j}\subset\gl{j},\qquad\qquad
  \text{(J)}\quad\sigma\colon\gl{j}\subset\gl{j+1},
\]
and \(\varphi_g\colon A_g\to F_T(S_g)\) is a map of globular sets. For a set \(G\) of generators, \(T[G]\) denotes the
theory obtained from \(T\) by adding freely, for each \(g\in G\), an extension of \(\varphi_g\) to \(B_g\): a map of
theories \(T[G]\to T'\) is a map \(T\to T'\) together with, for each \(g\in G\), a map of globular sets
\(B_g\to F_{T'}(S_g)\) that extends the composite \(A_g\to F_T(S_g)\to F_{T'}(S_g)\).
\end{definition}

\sourcecredit{Generators of type~(I) are those of scan~29, in the form of \cite[1.4, 3.11]{Maltsiniotis2010} and \cite[2.9]{Ara2013Homotopy}. Type~(J) is introduced here for the comparison in Section~\ref{sec:vi4-transfer}.}

The theory \(T[G]\) exists: \(\Ar\)-theories are the models of a sketch with finite limits, so they form a locally
presentable category, and the functor that \(T[G]\) has to represent on theories under \(T\) is accessible and preserves
limits. For a generator of type~(I), \(\varphi_g\) is a pair of
parallel arrows \(f_g^-,f_g^+\colon\gl{j-1}\rightrightarrows S_g\) of \(T\), and \(T[G]\) contains a new arrow
\(\gamma_g\colon\gl{j}\to S_g\) with \(\gamma_g\sigma=f_g^-\) and \(\gamma_g\tau=f_g^+\). This is the arrow \(h\) of
scan~29. For a generator of type~(J), \(\varphi_g\) is an arrow \(\theta\colon\gl{j}\to S_g\), and \(T[G]\) contains a
new arrow \(\theta'\) parallel to \(\theta\) and a filler \(\theta\to\theta'\). The same theory is obtained in two steps
of type~(I): add first \(\theta'\) and then the filler.

\begin{lemma}\label{lem:vi4-structures}
Let \(X\) be a globular set. A structure of \(T[G]\)-model on \(X\) is the same thing as a structure of \(T\)-model on
\(X\) together with, for every \(g\in G\) and every \(y\in X(S_g)\), a map of globular sets \(\Gamma_g(y)\colon B_g\to X\)
whose restriction to \(A_g\) is the composite \(\varphi_g(y)\colon A_g\to F_T(S_g)\to X\) of \(\varphi_g\) and of the map
of models defined by \(y\). A map of \(T[G]\)-models is a map of \(T\)-models that commutes with the \(\Gamma_g\).
\end{lemma}

\begin{proof}
The \(j\)-cells of \(F_{\cE_X}(S)\) are the maps \(X(S)\to X_j\), so a map of globular sets \(B\to F_{\cE_X}(S)\) is a
family, indexed by \(X(S)\), of maps \(B\to X\). The first assertion is thus the universal property of \(T[G]\) for
\(T'=\cE_X\), and the second is the universal property for \(T'=\cE_h\).
\end{proof}

\sourcecredit{For \(\Ar=\ThetaZero\) and generators of type~(I) this is \cite[Proposition~2.5]{Bourke2020}, with the same proof.}

\begin{definition}\label{def:vi4-coherator}
An \(\Ar\)-theory \(T\) is \emph{cellular} if it is the colimit of a sequence
\[
  \Ar=T_0\longrightarrow T_1\longrightarrow T_2\longrightarrow\cdots,\qquad T_{r+1}=T_r[G_r],
\]
in which each \(G_r\) is a set of generators of type~(I). The sequence is a \emph{tower} for \(T\), and the elements of
\(G=\coprod_rG_r\) are its generators. A \emph{coherator} over \(\Ar\) is an \(\Ar\)-theory that is contractible and
cellular. A model of a coherator \(C\) is called a weak \(\infty\)-groupoid of type \(C\).
\end{definition}

For \(\Ar=\ThetaSt\) this is the definition of the letter: conditions (A) and~(B) of scan~29, with the name proposed on
scan~35. The arrows deduced from the new ones are described on scan~30 by a universal property. Its first wording asked
that all the categories \(\underline{C}_n\) have fiber products; the postscript of 23~February (scan~37) replaces this by
the condition that the fiber products of \(\underline{C}_0\) are preserved. For Definition~\ref{def:vi4-theory} we use the standard fiber products, taking account of his further correction below.
For \(\Ar=\ThetaZero\) the definition is that of Maltsiniotis
\cite[1.4, 1.5]{Maltsiniotis2010}. Ara \cite[Section~2]{Ara2013Homotopy} imposes in addition a bound on the
dimension of the arities.

\begin{remark}[Amalgamated sums of standard amalgams]\label{rem:vi4-amalgamated-sums}
On scan~29 Grothendieck believes that the category of the standard amalgams is stable under amalgamated sums. On 28~February he takes this back, because he had overlooked the maps that are not injective \cite[cote~134-3, scan~11]{GrothCote134-3}. For injective maps \(L\to K\) and \(L\to M\) of standard amalgams the statement is true. The realization of the globular set \(K\amalg_LM\) is contractible, so \(K\amalg_LM\) is a standard amalgam by Theorem~\ref{thm:vi4-standard-contractible}, and every theory preserves this sum. One can therefore define the \(\ThetaSt\)-theories by the condition that these sums are preserved, without mentioning the globes, as he wishes on scan~29.

For maps that are not injective the sum need not exist. Let \(Y\) consist of three consecutive \(2\)-cells \(f\to g\to h\to k\) between the same two vertices, and let \(Z=\gl{2}\amalg_{\gl{0}}\gl{2}\) consist of two \(2\)-cells with the same first vertex. Let \(Z\to Y\) send them to the first and to the third cell of \(Y\), and let \(Z\to\gl{2}\) be the codiagonal. If two maps \(Y\to T\) and \(\gl{2}\to T\) agree on \(Z\), then \(f\) and \(h\) have the same image in~\(T\). So \(T\) contains a \(2\)-cell from the image of \(f\) to that of \(g\) and one in the opposite direction. This is impossible if \(T\) is a standard amalgam: by induction on the elementary expansions one sees that the two ends of a cell are different, and that no two cells have the same ends in opposite order.

The first and the third cell of \(Y\) meet in two points. On scan~28 it is said that the condition of contractibility excludes such an intersection of two maximal cells; note~(12) corrects this by the same example.
\end{remark}

\begin{definition}\label{def:vi4-bounded}
A generator \(g\) of type~(I), which adds an arrow \(\gl{j}\to S_g\), is \emph{bounded} if \(\dim S_g\le j\). A
\emph{bounded coherator} is a \(\ThetaZero\)-theory that has a tower with bounded generators and in which every pair of
parallel arrows \(\gl{j-1}\rightrightarrows S\) with \(j\ge1\) and \(\dim S\le j\) has a filler.
\end{definition}

\sourcecredit{The bound is that of \cite[2.3, 2.11]{Ara2013Homotopy}.}

A bounded coherator is a coherator over \(\ThetaZero\); this will be proved in Lemma~\ref{lem:vi4-bounded-is-coherator}.
Neither the letter nor \cite{Maltsiniotis2010} has the bound, and without it an operation may use a cell of high dimension
to produce one of low dimension. This is the reason why Sections~\ref{sec:vi4-expansions} and~\ref{sec:vi4-transfer} are
separate.

\begin{proposition}\label{prop:vi4-weakly-initial}
Let \(T\) be a cellular theory with tower \((T_r)\), and let \(T'\) be a contractible theory. Every map of theories
\(T_r\to T'\) extends to a map \(T\to T'\). In particular there is a map \(T\to T'\).
\end{proposition}

\begin{proof}
A map \(T_r\to T'\) sends the pair \((f_g^-,f_g^+)\) of a generator \(g\in G_r\) to a pair of parallel arrows of \(T'\).
Choose a filler of it for every \(g\in G_r\). This extends the map to \(T_{r+1}\), and one passes to the colimit.
\end{proof}

\sourcecredit{For \(\Ar=\ThetaZero\) this is \cite[Proposition~3.16]{Maltsiniotis2010} and, with the bound on the arities, \cite[Proposition~2.14]{Ara2013Homotopy}.}

\begin{proposition}\label{prop:vi4-recipes}
Let \(C_0=\Ar\), and define \(C_{r+1}=C_r[G_r]\) by one of the following rules of scan~31.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \(G_r\) contains one generator for each pair of parallel arrows \(\gl{j}\rightrightarrows S\) of \(C_r\).
\item \(G_r\) contains one generator for each pair of parallel arrows \(\gl{j}\rightrightarrows S\) of \(C_r\) that has
no filler in \(C_r\).
\end{enumerate}
Then \(C=\colim_rC_r\) is a coherator over \(\Ar\).
\end{proposition}

\begin{proof}
A pair of parallel arrows of \(C\) comes from a pair of parallel arrows of some \(C_r\), and this pair has a filler in
\(C_{r+1}\).
\end{proof}

\sourcecredit{Rule~(1) gives the canonical coherator and rule~(2) the reduced canonical coherator of \cite[1.6]{Maltsiniotis2010}.}

Grothendieck considers one more rule (scan~32). Both rules produce many copies of the same operation: a composition of two \(1\)-cells \(u\) and \(v\) is added once more for every longer sequence \(u,v,u_3,\ldots,u_n\), as an operation in which \(u_3,\ldots,u_n\) are forgotten. To avoid this, one admits only those pairs of parallel arrows \(\gl{j}\rightrightarrows S\) that do not come from a pair \(\gl{j}\rightrightarrows S'\) with an arity \(S'\subset S\), \(S'\ne S\). This restriction can be combined with (1) and with~(2), and one still obtains a coherator. For an arity is finite, so every pair of parallel arrows comes from one that satisfies the restriction, and a filler of the latter, composed with \(S'\to S\), is a filler of the former. He still finds considerable redundancy in this smaller family. For every \(n\ge2\) the category \(C_1\) contains a composition of \(n\) successive \(1\)-cells, besides the iterated compositions of two.

\begin{example}\label{ex:vi4-theories}
Three contractible theories will be used, for both choices of \(\Ar\).

(a) Let \(\thI(S,L)=\Set(S_0,L_0)\). Two parallel \(j\)-cells of \(F_{\thI}(S)\) with \(j\ge1\) are equal, and
\(\thI\) is contractible. Every groupoid \(\mathcal{G}\) is a model of \(\thI\). For a set \(E\), let \(\Codisc(E)\) be the
groupoid with set of objects \(E\) and with exactly one arrow from each object to each other. The colimit of the
groupoids \(\Codisc((\gl{j})_0)\) over the cells \(\gl{j}\to S\) is the fundamental groupoid of \(|S|\) on the set of
vertices \(S_0\), which is \(\Codisc(S_0)\) because \(|S|\) is contractible. Hence
\(S\mapsto\Gpd(\Codisc(S_0),\mathcal{G})\) is a model of \(\thI\). Its vertices are the objects of \(\mathcal{G}\), and its
\(j\)-cells for \(j\ge1\) are the arrows of \(\mathcal{G}\).

(b) For a globular set \(K\), let \(\Ch_*(K)\) be the complex with \(\Ch_j(K)=\Z^{(K_j)}\) and \(\partial x=tx-sx\),
augmented to \(\Z\) by sending each vertex to \(1\). It computes the homology of \(|K|\), and the functor \(\Ch_*\)
preserves colimits. Let \(\thCh(S,L)\) be the set of maps of augmented complexes \(\Ch_*(S)\to\Ch_*(L)\). A pair of
parallel arrows \(f^-,f^+\colon\gl{j}\rightrightarrows L\) of \(\thCh\) is determined by the common restriction to
\(\Ch_*(\bd\gl{j})\) and by two chains \(x^-,x^+\in\Ch_j(L)\) whose difference is a cycle, of augmentation \(0\) if
\(j=0\). As \(|L|\) is contractible, there is a chain \(c\) with \(\partial c=x^+-x^-\), and this is a filler. So
\(\thCh\) is contractible. Every complex of abelian groups \(A\) gives a model
\(S\mapsto\Hom(\Ch_*(S),A)\) of \(\thCh\), and every globular set \(K\) gives the model
\(\thCh(-,K)\colon S\mapsto\Hom_{\mathrm{aug}}(\Ch_*(S),\Ch_*(K))\).

(c) Let \(\mathsf{D}(S,L)=\Top(|S|,|L|)\). A pair of parallel arrows \(\gl{j}\rightrightarrows L\) of \(\mathsf{D}\) is a
continuous map from the boundary sphere of \(D^{j+1}\) to \(|L|\). It extends to \(D^{j+1}\) because \(|L|\) is
contractible, so \(\mathsf{D}\) is contractible. For every space \(Y\), the functor \(S\mapsto\Top(|S|,Y)\) is a model of
\(\mathsf{D}\).

In (b) and~(c) the contractibility of the standard amalgams is used, by Theorem~\ref{thm:vi4-standard-contractible}. By
Proposition~\ref{prop:vi4-weakly-initial} a coherator \(C\) maps to each of the three theories. After choosing such maps,
groupoids, complexes and spaces define weak \(\infty\)-groupoids of type \(C\). For spaces this is the fundamental
\(\infty\)-groupoid of the letter, and Section~\ref{sec:vi4-fundamental} treats the dependence on the choice.
\end{example}

\sourcecredit{Part~(c) is \cite[2.6, 3.17]{Maltsiniotis2010}. The complex \(\Ch_*(K)\) is the one that is used for strict \(\infty\)-categories, see \cite{Steiner2004}.}

\subsection*{Units, composites and inverses}

Let \(T\) be a contractible theory and \(X\) a \(T\)-model. For \(j\ge0\), a filler \(\gl{j+1}\to\gl{j}\) of the pair
\((\id,\id)\) gives for each \(j\)-cell \(x\) a \emph{unit} \(1_x\colon x\to x\). For \(j\ge1\), a filler
\(\gl{j}\to\gl{j}\) of the pair \((\tau,\sigma)\) gives for each \(j\)-cell \(x\colon a\to b\) an \emph{inverse}
\(x^{-1}\colon b\to a\). Let \(P_j=\gl{j}\amalg_{\gl{j-1}}\gl{j}\) be the arity formed by two \(j\)-cells
\(u_1\colon a\to b\) and \(u_2\colon b\to c\). A filler \(\gl{j}\to P_j\) of the pair \((a,c)\) gives a
\emph{composite} \(y\circ x\colon a\to c\) for all \(j\)-cells \(x\colon a\to b\) and \(y\colon b\to c\) of \(X\). We fix
such fillers; nothing below depends on the choice. In the words of scan~22 these operations are ``primary''
structure, while associativity, for instance, is a further operation: the two ways of composing three \(j\)-cells are
parallel arrows \(\gl{j}\rightrightarrows\gl{j}\amalg_{\gl{j-1}}\gl{j}\amalg_{\gl{j-1}}\gl{j}\), and they have a filler.

\subsection*{Attaching cells}

Let \(T\) be a theory. Put
\[
  I_T=\{F_T(\bd\gl{j})\to F_T(\gl{j})\mid j\ge0\},\qquad
  J_T=\{F_T(\sigma)\colon F_T(\gl{j})\to F_T(\gl{j+1})\mid j\ge0\}.
\]
A map of \(T\)-models is \emph{relative cellular} if it is a transfinite composite of pushouts of maps in \(I_T\), and a
model \(X\) is \emph{cellular} if \(\varnothing\to X\) is relative cellular. The images of the \(j\)-cells of the
globes \(\gl{j}\) that are attached form the \emph{basis} of the relative cellular map. For a globular set \(K\) the
model \(F_T(K)\) is cellular, with the cells of \(K\) as its basis. The maps in \(J_T\) are relative cellular: attach first a
\(j\)-cell parallel to the given one, and then a \((j+1)\)-cell.

\begin{lemma}\label{lem:vi4-injective}
Let \(T\) be a cellular theory with tower \((T_r)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every \(T\)-model is a submodel of a \(T\)-model whose underlying globular set is contractible.
\item Relative cellular maps of \(T\)-models are injective on cells.
\item The functors \(T_r\to T_{r+1}\) and \(T_r\to T\) are faithful.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(X\) be a \(T\)-model. Let \(Z\) be the union of a sequence of globular sets \(X=Z_{(0)}\subset Z_{(1)}\subset\cdots\),
where \(Z_{(k+1)}\) is obtained from \(Z_{(k)}\) by adding a filler for every ordered pair of parallel cells; if \(X\) is
empty, we start with a point instead of \(X\). Then \(Z\) is contractible. We construct, by induction on \(r\), compatible
structures of \(T_r\)-model on \(Z\) for which the inclusion of \(X\) is a map of \(T_r\)-models. There is nothing to do for
\(r=0\). If the structure is constructed for \(r\), then Lemma~\ref{lem:vi4-structures} says that we have to choose, for
\(g\in G_r\) and \(y\in Z(S_g)\), a filler of the pair \((f^-_g(y),f^+_g(y))\). For \(y\in X(S_g)\) we take the filler
given by the structure of \(X\), and for the other \(y\) we take any filler in \(Z\).

(b) Let \(X\) be a \(T\)-model and let \(X'\) be obtained by attaching a \(j\)-cell along \(b\colon\bd\gl{j}\to X\). With
\(X\subset Z\) as in~(a), \(b\) extends to a map \(\gl{j}\to Z\). So the inclusion \(X\to Z\) factors through
\(X\to X'\), which is therefore injective. The general case follows by transfinite composition, because filtered colimits
are formed on cells.

(c) It suffices to show that \(F_{T_r}(S)\to F_{T_{r+1}}(S)\) is injective for every arity \(S\). By~(a), \(X=F_{T_r}(S)\)
is a submodel of a contractible \(T_r\)-model \(Z\). Choosing fillers for the generators in \(G_r\) makes \(Z\) a
\(T_{r+1}\)-model. The inclusion \(S\to Z\) then extends to a map \(F_{T_{r+1}}(S)\to Z\) of \(T_{r+1}\)-models, and its
composite with \(F_{T_r}(S)\to F_{T_{r+1}}(S)\) is the injection \(X\to Z\).
\end{proof}

\sourcecredit{For \(\Ar=\ThetaZero\), assertion~(c) was conjectured by Maltsiniotis \cite[1.4]{Maltsiniotis2010} and proved by Bourke \cite[Theorem~5.2]{Bourke2020}; assertion~(b) is contained in \cite[Theorem~5.1(3)]{Bourke2020}. The argument given here is different and applies to \(\ThetaSt\) as well.}

We view \(T_r\) as a subcategory of \(T\).

\begin{lemma}\label{lem:vi4-cellular-stable}
Let \(V_0\) be a cellular theory and let \(V_0\to V_1\to V_2\to\cdots\) be a sequence with \(V_{s+1}=V_s[G^{(s)}]\), where
the \(G^{(s)}\) are sets of generators of types \textup{(I)} and~\textup{(J)}. Then all \(V_s\) and \(\colim_sV_s\) are
cellular.
\end{lemma}

\begin{proof}
A step of type~(J) can be replaced by two steps of type~(I), so we may assume that all generators have type~(I). Let
\(G^{(-1)}\) be the set of generators of a tower for \(V_0\). We give each generator \(g\) a stage \(r(g)\in\Z_{\ge0}\),
such that the generators of stage less than \(r\) define a theory \(V^{(r)}\), \(V^{(0)}=\Ar\), and
\(V^{(r+1)}=V^{(r)}[\{g\mid r(g)=r\}]\). For \(G^{(-1)}\) take the stages of the given tower. Suppose that the stages of
the generators in \(G^{(-1)},\ldots,G^{(s-1)}\) are fixed. The map \(\varphi_g\), for \(g\in G^{(s)}\), has a finite source
and lands in \(F_{V_s}(S_g)\), which is the union of the images of the theories defined by the stages. So it lands in one
of these stages, and we let \(r(g)\) be the first one. The theories \(V_s\) and \(\colim_sV_s\) are the colimits of the
towers obtained, because they have the same universal property.
\end{proof}

\sourcecredit{This is the usual rearrangement of cells with finite boundaries; compare \cite[Lemma~3.7]{Maltsiniotis2010}.}

The next lemma describes what a pushout of models over the larger theory looks
like over the smaller one.

\begin{lemma}\label{lem:vi4-restriction-step}
Let \(T\) be a cellular theory, \(G\) a set of generators over \(T\), \(T'=T[G]\), and \(b\colon T\to T'\) the canonical
map. Let \(Y\) be a \(T'\)-model, \(A\to B\) a relative cellular map of \(T\)-models, and \(A\to b^*Y\) a map of
\(T\)-models. Define a sequence of \(T\)-models \(W_{-1}=b^*Y\to W_0\to W_1\to\cdots\) as follows. Let
\(W_0=b^*Y\amalg_AB\). For \(n\ge0\), let \(W_{n+1}\) be obtained from \(W_n\) by attaching, for every \(g\in G\) and
every \(y\in W_n(S_g)\) that does not come from \(W_{n-1}(S_g)\), one copy of \(F_T(A_g)\to F_T(B_g)\) along
\(\varphi_g(y)\colon F_T(A_g)\to W_n\). Then
\[
  b^*\bigl(Y\amalg_{b_!A}b_!B\bigr)=\colim_nW_n .
\]
\end{lemma}

\begin{proof}
All maps in the sequence are relative cellular, hence injective on cells by Lemma~\ref{lem:vi4-injective}, and
injective on diagrams of any shape \(S_g\). Let \(W=\bigcup_nW_n\). As \(S_g\) is finite, \(W(S_g)=\bigcup_nW_n(S_g)\).
For each \(g\in G\), every \(y\in W(S_g)\) has a distinguished map \(\Gamma_g(y)\colon B_g\to W\) that extends
\(\varphi_g(y)\): if \(y\in Y(S_g)\), it is the one given by the structure of \(Y\), and otherwise there is exactly one
\(n\ge0\) for which \(y\) is in \(W_n(S_g)\) and not in \(W_{n-1}(S_g)\), and we take the copy of \(B_g\) attached to
\(W_n\) for \(y\). By Lemma~\ref{lem:vi4-structures}, \(W\) is a \(T'\)-model and \(Y\to W\) is a map of \(T'\)-models.

Let \(Z\) be a \(T'\)-model, and let \(Y\to Z\), a map of \(T'\)-models, and \(B\to b^*Z\), a map of \(T\)-models, agree on
\(A\). They define a map of \(T\)-models \(W_0\to b^*Z\). A map \(h_n\colon W_n\to b^*Z\) extends in exactly one way to
\(W_{n+1}\) so that the copy of \(B_g\) attached for \(y\) is sent to \(Z\) by \(\Gamma_g(h_ny)\). The union of these maps
is the unique map of \(T'\)-models \(W\to Z\) that restricts to the given ones. So \(W\) has the universal property of the
pushout.
\end{proof}

\sourcecredit{Compare \cite[Corollary~4.2]{Bourke2020}, and \cite[Proposition~2.15]{Nikolaus2011} for objects with chosen fillers in a model category.}

\begin{proposition}\label{prop:vi4-restriction-tower}
Let \(V_0\) be a cellular theory and let \(V\) be the colimit of a sequence \(V_0\to V_1\to\cdots\) with
\(V_{r+1}=V_r[G_r]\), where the \(G_r\) are sets of generators of types \textup{(I)} and~\textup{(J)}. Let
\(c\colon V_0\to V\) be the canonical map.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(X\) be a \(V\)-model, \(A\to B\) a relative cellular map of \(V_0\)-models, \(A\to c^*X\) a map of
\(V_0\)-models, and \(X'=X\amalg_{c_!A}c_!B\). Then \(c^*X\to c^*X'\) is the composite of
\(c^*X\to c^*X\amalg_AB\) and of a transfinite composite of pushouts of the maps \(F_{V_0}(A_g)\to F_{V_0}(B_g)\), where
\(g\) runs through the generators in the sets \(G_r\).
\item The functor \(c^*\) sends relative cellular maps to relative cellular maps, and cellular models to cellular models.
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(c_r\colon V_0\to V_r\) be the canonical map. We first prove (a) for \(c_r\) in place of \(c\), by induction on \(r\);
the case \(r=0\) is trivial. Let \(X\) be a \(V_{r+1}\)-model, let \(b\colon V_r\to V_{r+1}\), and let \(X'\) be the pushout
in \(\Mod(V_{r+1})\). By Lemma~\ref{lem:vi4-restriction-step}, applied to \(T=V_r\) and to the relative cellular map
\((c_r)_!A\to(c_r)_!B\), the model \(b^*X'\) is obtained from \(Y'=b^*X\amalg_{(c_r)_!A}(c_r)_!B\) by attaching copies of
the maps \(F_{V_r}(A_g)\to F_{V_r}(B_g)\) with \(g\in G_r\). By the induction hypothesis \(c_r^*Y'\) is obtained from
\(c_{r+1}^*X\amalg_AB\) by attachments of the types allowed, and so is, for each of the further attachments, its
restriction along \(c_r\), because \(F_{V_r}(A_g)=(c_r)_!F_{V_0}(A_g)\) and likewise for \(B_g\). As \(c_r^*\)
preserves filtered colimits, (a) holds for \(c_{r+1}\).

Now let \(X\) be a \(V\)-model, and let \(X'_r\) be the pushout, in \(\Mod(V_r)\), of the restriction of \(X\) to \(V_r\)
and \((c_r)_!B\) over \((c_r)_!A\). By Lemma~\ref{lem:vi4-restriction-step} the \(V_r\)-model underlying \(X'_{r+1}\) is
obtained from \(X'_r\) by attaching copies of \(F_{V_r}(A_g)\to F_{V_r}(B_g)\) with \(g\in G_r\), so that
\(c_r^*X'_r\to c_{r+1}^*X'_{r+1}\) is a composite of attachments of the types allowed, by the case already proved. The
colimit of the \(X'_r\) carries compatible structures of \(V_r\)-model for all \(r\), so it is a \(V\)-model, and it has the
universal property of \(X'\). This proves~(a) for \(c\). Assertion~(b) follows from~(a) and from the fact that \(c^*\)
preserves filtered colimits and the initial model.
\end{proof}

\sourcecredit{For \(\Ar=\ThetaZero\) and generators of type~(I), assertion~(b) is \cite[Theorem~5.1(1)]{Bourke2020}.}

\subsection*{The normal form of a cell}

Every operation of a coherator can be written in exactly one way as an iterated application of generators. This makes
the freeness in condition~(B) usable.

\begin{theorem}\label{thm:vi4-normal-form}
Let \(C\) be a cellular theory with a tower \((C_r)\) and generators \(G=\coprod_rG_r\), and let \(Y\) be a cellular
\(C\)-model with basis \(B\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every cell of \(Y\) is either an element of \(B\), or of the form \(\gamma_g(y)\) with \(g\in G\) and
\(y\in Y(S_g)\). These two cases exclude each other, and in the second case \(g\) and \(y\) are unique.
\item Call the cells \(y(z)\), for the cells \(z\) of \(S_g\), the \emph{arguments} of \(\gamma_g(y)\). There is no
infinite sequence \(x_0,x_1,x_2,\ldots\) of cells of \(Y\) in which each \(x_{i+1}\) is an argument of \(x_i\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We prove the following statement for \(C_r\), by induction on \(r\): \emph{if \(P\to Q\) is a relative cellular map of
\(C_r\)-models with basis \(B\), then the elements of \(B\) and the cells \(\gamma_g(y)\), with
\(g\in G_0\sqcup\cdots\sqcup G_{r-1}\) and \(y\in Q(S_g)\) not in \(P(S_g)\), are pairwise distinct, and they are
exactly the cells of \(Q\) that are not in \(P\).} For \(r=0\), \(C_0=\Ar\) and models are globular sets, so the
statement is clear. Assume it for \(r\) and let \(P\to Q\) be a relative cellular map of \(C_{r+1}\)-models with basis
\(B\). By Lemma~\ref{lem:vi4-restriction-step}, applied to each attachment of a cell, it is a relative cellular map of
\(C_r\)-models whose basis consists of \(B\) and of one element \(\gamma_g(y)\) for each \(g\in G_r\) and each
\(y\in Q(S_g)\) not in \(P(S_g)\). The statement for \(r+1\) follows.

Let now \(P\to Q\) be the attachment of one cell \(\beta\) in \(\Mod(C)\). By the proof of
Proposition~\ref{prop:vi4-restriction-tower}, \(Q\) is the union of the \(C_r\)-models \(X'_r\) obtained from \(P\) by
attaching \(\beta\) in \(\Mod(C_r)\). The statement for \(C_r\) and the maps \(P\to X'_r\), for all \(r\), gives the same
statement for \(P\to Q\) and the generators in \(G\). By transfinite composition it holds for all relative cellular maps in
\(\Mod(C)\), and (a) is the case \(P=\varnothing\).

(b) Let \(Y'\) be the set of cells \(x\) of \(Y\) such that no infinite sequence of the kind excluded in~(b) starts at \(x\)
or at an iterated source or target of \(x\). It is a globular subset of \(Y\). We show by induction on \(r\) that it is
stable under the operations of \(C_r\). This is clear for \(r=0\). Assume it for \(r\), and let \(g\in G_r\) and
\(y\in Y'(S_g)\). An infinite sequence that starts at \(\gamma_g(y)\) continues with an argument of \(\gamma_g(y)\), which
is in \(Y'\); so there is none. The source and the target of \(\gamma_g(y)\) are \(f^-_g(y)\) and \(f^+_g(y)\), which are in
\(Y'\) by the induction hypothesis. Hence \(\gamma_g(y)\in Y'\), and \(Y'\) is stable under the operations of
\(C_{r+1}\) by Lemma~\ref{lem:vi4-structures}. So \(Y'\) is a submodel of \(Y\). Finally \(Y'\) contains the basis: if it
contains the part \(P\) of \(Y\) that is constructed before a basis element \(\beta\) is attached, then the faces of
\(\beta\) are in \(Y'\), and so is \(\beta\), which has no arguments; then \(Y'\) contains the model obtained by attaching
\(\beta\), which is generated by \(P\) and \(\beta\). Therefore \(Y'=Y\).
\end{proof}

\sourcecredit{For the weak \(\omega\)-categories of Leinster compare \cite[v3, Proposition~7.34]{DeanFinsterMarkakisReutter2024}. For \(n>0\) a map from the \(n\)-disk into the free computad on a globular set either preserves generators or factors uniquely through a coherence with a substitution of smaller depth. Finster and Mimram describe operations by terms and conjecture the comparison with the weak \(\omega\)-categories of Maltsiniotis \cite[v1, \S IV and Conjecture~49]{FinsterMimram2017}. Benjamin, Finster and Mimram prove the equivalence of categories of models \cite[v2, Theorem~88]{BenjaminFinsterMimram2024}.}

By (b) and because the arities are finite, each cell \(x\) of \(Y\) has a finite \emph{size} \(|x|\), defined by
\(|\beta|=1\) for \(\beta\in B\) and \(|\gamma_g(y)|=1+\sum_z|y(z)|\), where \(z\) runs through the cells of \(S_g\). The
elements of \(B\) that are reached from \(x\) by taking arguments repeatedly are said to \emph{occur} in \(x\), and so
are the generators met on the way. If a subset \(B'\) of \(B\) contains all basis elements that occur in the faces of its
elements, then the cells of \(Y\) in which only elements of \(B'\) occur form a submodel, namely the submodel generated by
\(B'\). The arrows of \(C_r\subset C\) are those in which only generators in \(G_0\sqcup\cdots\sqcup G_{r-1}\) occur. If
\(h\colon Y\to Y'\) is a map of cellular models, then \(h(\gamma_g(y))=\gamma_g(hy)\), so \(|h(x)|\ge|h(\beta)|\) for each
\(\beta\in B\) that occurs in \(x\), with equality only if \(x=\beta\).

\subsection*{The order of an operation}

Let \(T\) be a cellular theory with a tower \((T_r)\). The \emph{order} of an arrow of \(T\), with respect to this tower, is
the least \(r\) for which the arrow belongs to \(T_r\). Grothendieck is convinced that the transition \(\underline{C}_n\to\underline{C}_{n+1}\) fails to be an equivalence at every stage and that the maps in \(\underline{C}_{\infty}\) cannot be
generated by a finite number of them (cote~134-2, scans~24--25). He refers to the compositions
\(\overset{i}{\underset{\ell}{*}}\) of scan~18, which are to have order \(\ell\) (scans~22 and~27), and he adds in
note~(10) that the intuitive argument still needs a proof (scan~79). Compare the marginal note in the other copy \cite[cote~134-2, scans~102--103]{GrothCote134-2}.

For a cell \(x\) of a globular set write \(s^kx\) and \(t^kx\) for its iterated source and target in codimension \(k\).
For \(i\ge\ell\ge1\) let \(S^i_{\ell}=\gl{i}\amalg_{\gl{i-\ell}}\gl{i}\), which consists of two \(i\)-cells \(u,v\) with
\(t^{\ell}u=s^{\ell}v\) and of their faces. Let \(T\) be a contractible theory. Choose arrows \(\gl{i}\to S^i_{\ell}\) of
\(T\), written as operations \((u,v)\mapsto v*_{\ell}u\), by induction on \(\ell\):
\[
  v*_1u=v\circ u\colon su\to tv,\qquad\qquad
  v*_{\ell}u\colon\ sv*_{\ell-1}su\ \longrightarrow\ tv*_{\ell-1}tu\quad(\ell\ge2).
\]
The two \((i-1)\)-cells that \(v*_{\ell}u\) has to join are parallel: for \(\ell=2\) both go from \(s^2u\) to \(t^2v\), and for
\(\ell\ge3\) this follows from \(ss=st\) and \(ts=tt\). So the arrows exist, and
\begin{equation}\label{eq:vi4-godement-faces}
  s^{\ell}(v*_{\ell}u)=s^{\ell}u,\qquad t^{\ell}(v*_{\ell}u)=t^{\ell}v .
\end{equation}
These are the Godement compositions of scan~18, where \(tv*_{\ell-1}su\) is written, by a slip, for
\(tv*_{\ell-1}tu\).

\begin{theorem}\label{thm:vi4-order}
Let \(C\) be a coherator over \(\Ar\), with any tower \((C_n)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The operation \(*_{\ell}\) on \(i\)-cells, for \(i\ge\ell\ge1\), has order at least \(\ell\), whatever fillers are
chosen in its construction.
\item No \(C_n\) is contractible. In particular \(C_n\ne C\) for all \(n\), and no set of arrows of bounded order generates the theory \(C\).
\item If the tower is given by one of the recipes of Proposition~\ref{prop:vi4-recipes}, then \(*_{\ell}\) can be chosen of
order exactly \(\ell\), and for every \(n\ge0\) the functor \(C_n\to C_{n+1}\) is faithful but not full. In particular it is
not an equivalence.
\end{enumerate}
\end{theorem}

\sourcecredit{Grothendieck asks for this on scan~25 and in note~(10). The two rules used in part~(c) occur on scan~31 and in the other copy on scan~109. The proof is ours.}

The proof uses the theory \(\thCh\) of Example~\ref{ex:vi4-theories}. A map of theories \(T\to\thCh\) assigns to an arrow
\(f\colon\gl{i}\to S\) the image \(\mathrm{ch}(f)\in\Ch_i(S)\) of the \(i\)-cell of \(\gl{i}\). For a cellular theory \(T\)
such a map is given by the chains \(x_g=\mathrm{ch}(\gamma_g)\in\Ch_j(S_g)\) of the generators, where \(j\) is the
dimension of \(\gamma_g\), and the only condition on them is
\begin{equation}\label{eq:vi4-chain-generator}
  \partial x_g=\mathrm{ch}(f_g^+)-\mathrm{ch}(f_g^-).
\end{equation}
Let \(Y\) be a cellular \(T\)-model with basis \(B\), and let \(B_i\) be the set of its basis elements of dimension \(i\).
Define \(c\colon Y_i\to\Z^{(B_i)}\) by recursion on the size of a cell,
\[
  c(\beta)=\beta,\qquad c(\gamma_g(y))=\sum_z\langle x_g,z\rangle\,c(y(z)),
\]
where \(z\) runs through the \(i\)-cells of \(S_g\) and \(\langle x_g,z\rangle\) is the coefficient of \(z\) in \(x_g\). For
\(Y=F_T(S)\) this is the map \(\mathrm{ch}\).

Say that two \(i\)-cells \(a,b\) \emph{agree in codimension \(k\)}, and write \(a\equiv_kb\), if \(k>i\), or if
\(s^ka=s^kb\) and \(t^ka=t^kb\). If \(a\equiv_kb\), then \(a\equiv_{k'}b\) for all \(k'\ge k\).

\begin{lemma}\label{lem:vi4-local}
Let \(T\) be a cellular theory with tower \((T_r)\). There is a map of theories \(T\to\thCh\) with the following property
for every \(r\ge0\). Let \(Y\) be a cellular \(T_r\)-model with basis \(B\), let \(x\in Y_i\) and \(\beta\in B_i\). If the
coefficient of \(\beta\) in \(c(x)\) is not zero, then \(x\equiv_{r+1}\beta\).
\end{lemma}

\begin{proof}
For \(r=0\) a model is a globular set, all its cells are basis elements, and \(c(x)=x\). Suppose that the chains \(x_g\) are
chosen for the generators in \(G_0,\ldots,G_{r-1}\) and that the property holds for \(r\).

\emph{Choice of \(x_g\) for \(g\in G_r\).} Let \(j\) be the dimension of \(\gamma_g\). As \(f_g^-\) and \(f_g^+\) are parallel
and \(|S_g|\) is contractible, there is \(x\in\Ch_j(S_g)\) with \(\partial x=\mathrm{ch}(f_g^+)-\mathrm{ch}(f_g^-)\). By the
property for \(r\) and \(Y=F_{T_r}(S_g)\), every \((j-1)\)-cell \(z'\) of \(S_g\) that has a non-zero coefficient in
\(\mathrm{ch}(f_g^+)\) or \(\mathrm{ch}(f_g^-)\) satisfies \(z'\equiv_{r+1}f_g^{\pm}\). Put \(p=s^{r+1}f_g^{\pm}\) and
\(q=t^{r+1}f_g^{\pm}\) if \(r+1\le j-1\); this does not depend on the sign, because \(f_g^-\) and \(f_g^+\) are parallel. The
faces \(sz\) and \(tz\) of a \(j\)-cell \(z\) satisfy \(s^{r+1}(sz)=s^{r+1}(tz)=s^{r+2}z\) and
\(t^{r+1}(sz)=t^{r+1}(tz)=t^{r+2}z\). So \(\partial\) respects the decomposition of \(\Ch_j(S_g)\) by the pairs
\((s^{r+2}z,t^{r+2}z)\) and that of \(\Ch_{j-1}(S_g)\) by the pairs \((s^{r+1}z',t^{r+1}z')\). Let \(x_g\) be the component of
\(x\) that belongs to the pair \((p,q)\). As \(\partial x\) belongs to \((p,q)\), we have \(\partial x_g=\partial x\), so
\eqref{eq:vi4-chain-generator} holds. By construction
\begin{equation}\label{eq:vi4-local-generator}
  \langle x_g,z\rangle\ne0\ \Longrightarrow\ z\equiv_{r+2}\gamma_g .
\end{equation}
If \(r+1>j-1\), put \(x_g=x\); then \eqref{eq:vi4-local-generator} is an empty condition.

\emph{The property for \(r+1\).} Let \(Y\) be a cellular \(T_{r+1}\)-model with basis \(B\), \(x\in Y_i\) and \(\beta\in B_i\)
with non-zero coefficient \(c_{\beta}(x)\) in \(c(x)\). We argue by induction on the size of \(x\). As a \(T_r\)-model, \(Y\) is
cellular with basis \(B'=B\cup\{\gamma_g(y)\mid g\in G_r,\ y\in Y(S_g)\}\), as we saw in the proof of
Theorem~\ref{thm:vi4-normal-form}. Let \(c'_{\beta'}\) be the corresponding coefficients. By recursion on the size of \(x\) one has
\[
  c_{\beta}(x)=c'_{\beta}(x)+\sum_{\beta'=\gamma_g(y)}c'_{\beta'}(x)\,c_{\beta}(\gamma_g(y)),
\]
where \(\beta'\) runs through the elements of \(B'\smallsetminus B\) of dimension \(i\). If \(c'_{\beta}(x)\ne0\), then
\(x\equiv_{r+1}\beta\) by the property for \(r\), and so \(x\equiv_{r+2}\beta\). Otherwise there is
\(\beta'=\gamma_g(y)\) with \(c'_{\beta'}(x)\ne0\) and \(c_{\beta}(\gamma_g(y))\ne0\). By the property for \(r\),
\(x\equiv_{r+1}\gamma_g(y)\). By the definition of \(c\) there is an \(i\)-cell \(z\) of \(S_g\) with
\(\langle x_g,z\rangle\ne0\) and \(c_{\beta}(y(z))\ne0\). Applying the map \(F_{T_{r+1}}(S_g)\to Y\) defined by \(y\) to
\eqref{eq:vi4-local-generator} gives \(y(z)\equiv_{r+2}\gamma_g(y)\). Since \(\gamma_g(y)\) occurs in \(x\) and \(y(z)\) is one
of its arguments, \(|y(z)|<|\gamma_g(y)|\le|x|\), and the induction hypothesis gives \(y(z)\equiv_{r+2}\beta\). Hence
\(x\equiv_{r+2}\beta\).
\end{proof}

\sourcecredit{The lemma is a step in the proof of Theorem~\ref{thm:vi4-order}, and it is ours.}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-order}]
Choose \(C\to\thCh\) as in Lemma~\ref{lem:vi4-local}. We claim that \(\mathrm{ch}(v*_{\ell}u)=u+v\) in
\(\Ch_i(S^i_{\ell})\). Since \(S^i_{\ell}\) has no \((i+1)\)-cells and \(|S^i_{\ell}|\) is contractible, an \(i\)-chain is
determined by its boundary. The boundary of \(\mathrm{ch}(v*_{\ell}u)\) is \(tv-su\) for \(\ell=1\), where \(tu=sv\), and it is
\((tu+tv)-(su+sv)\) for \(\ell\ge2\), by induction on \(\ell\). In both cases it is \(\partial(u+v)\).

(a) Suppose that \(v*_{\ell}u\) belongs to \(C_r\) with \(r<\ell\). The coefficient of the basis element \(u\) of
\(F_{C_r}(S^i_{\ell})\) in \(\mathrm{ch}(v*_{\ell}u)\) is \(1\). By the lemma \(v*_{\ell}u\equiv_{r+1}u\), hence
\(v*_{\ell}u\equiv_{\ell}u\), and \(t^{\ell}v=t^{\ell}u\) by \eqref{eq:vi4-godement-faces}. But
\(t^{\ell}u=s^{\ell}v\), and \(s^{\ell}v\ne t^{\ell}v\) in \(S^i_{\ell}\).

(b) If \(C_n\) were contractible, all the operations \(*_{\ell}\) could be chosen in \(C_n\), in contradiction to~(a) for
\(\ell=n+1\). A set of arrows of order at most \(n\) is contained in \(C_n\), which is a theory different from \(C\).

(c) By induction on \(\ell\), the pair filled by \(*_{\ell}\) is in \(C_{\ell-1}\), so it has a filler in \(C_{\ell}\). By (b)
there is a pair of parallel arrows of \(C_n\) without filler in \(C_n\). It has a filler in \(C_{n+1}\), which does not belong to
\(C_n\). The functor \(C_n\to C_{n+1}\) is faithful by Lemma~\ref{lem:vi4-injective}.
\end{proof}

For an arbitrary tower, \(C_n\to C_{n+1}\) is an equivalence if and only if \(G_n\) is empty, because a new generator is
not an arrow of \(C_n\). For example, repeat \(C_0\) once at the beginning of either tower in Proposition~\ref{prop:vi4-recipes}.
The first transition is now the identity. The same composition that first appeared at stage \(\ell\) now first appears at stage \(\ell+1\).
What holds for every tower, by~(b), is that the orders are unbounded. In particular a coherator is generated neither by a finite number of arrows nor by a finite number of the infinite series that scan~25 has in mind, such as the
units, the inverses or the \(*_{\ell}\) for a fixed \(\ell\), as long as each series has bounded order.

On scan~17 he notices that the inversion of \(i\)-arrows must be completed by \(i-1\) similar operations. In a contractible theory they can be constructed like the operations \(*_{\ell}\). Put \(\mathrm{inv}_1(x)=x^{-1}\), and for \(2\le\ell\le i\) choose \(\mathrm{inv}_{\ell}(x)\colon\mathrm{inv}_{\ell-1}(sx)\to\mathrm{inv}_{\ell-1}(tx)\). In a coherator \(\mathrm{inv}_{\ell}\) has order at least \(\ell\), too, by the proof of Theorem~\ref{thm:vi4-order}(a): one has \(\mathrm{ch}(\mathrm{inv}_{\ell}(x))=-x\), and \(s^{\ell}(\mathrm{inv}_{\ell}(x))=t^{\ell}x\) is different from \(s^{\ell}x\) in~\(\gl{i}\).

\subsection*{Rigidity, and what the topological realization forgets}

\begin{proposition}\label{prop:vi4-rigidity}
Let \(C\) be a coherator over \(\Ar\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(C(\gl{0},S)=S_0\) for every arity \(S\).
\item Every automorphism of an arity \(S\) in \(C\) is an automorphism of the globular set \(S\). In particular the
identity is the only automorphism of \(\gl{i}\) in \(C\).
\item The set \(C(\gl{1},\gl{0})\) is infinite. For every \(i\ge1\) there are infinitely many arrows
\(h\colon\gl{i}\to\gl{i}\) of \(C\) with \(h\sigma=\sigma\) and \(h\tau=\tau\).
\end{enumerate}
\end{proposition}

\begin{proof}
The model \(F_C(S)\) is cellular, and its basis is the set of cells of \(S\). Generators have dimension at least~\(1\), so
(a) follows from Theorem~\ref{thm:vi4-normal-form}. An automorphism of \(F_C(S)\) maps the set of cells of the form
\(\gamma_g(y)\) onto itself. Hence it maps the basis onto itself, and this proves~(b).

For (c), let \(i\ge1\) and consider the composition \(c\colon\gl{i}\to P_i\) as a cell of \(F_C(P_i)\). We claim that both
\(i\)-cells \(u_1\colon a\to b\) and \(u_2\colon b\to c'\) of \(P_i\) occur in it. If \(u_1\) does not occur, then \(c\)
belongs to \(F_C(K')\), where \(K'\subset P_i\) omits only \(u_1\). A map of theories \(C\to\thCh\) defines a map
\(F_C(K')\to\thCh(-,K')\), and the image of \(c\) gives a chain \(x\in\Ch_i(K')=\Z u_2\) with \(\partial x=c'-a\). This is
impossible, because \(\partial u_2=c'-b\) and \(a,b,c'\) are three different basis elements. The argument for \(u_2\) is
the same. In particular \(c\) is not a basis element. Consequently, for all \(i\)-cells \(x\colon a\to b\) and
\(y\colon b\to c'\) of a cellular model, \(|y\circ x|>|x|\) and \(|y\circ x|>|y|\).

Let \(e\colon\gl{1}\to\gl{0}\) be a unit. The arrows \(e_1=e\) and \(e_{k+1}=e\circ e_k\) in \(C(\gl{1},\gl{0})\) have
strictly increasing size, so they are pairwise different. Let \(z\) be the \(i\)-cell of \(\gl{i}\), and put \(h_0=z\) and
\(h_{k+1}=h_k\circ1_{sz}\) in \(F_C(\gl{i})\). These are \(i\)-cells with the same boundary as \(z\), and their sizes are
strictly increasing.
\end{proof}

\sourcecredit{For the globular sets themselves~(b) is \cite[Lemma~44]{BenjaminFinsterMimram2024}, and in the weak \(\omega\)-categories of Leinster an isomorphism between free objects comes from an isomorphism of generators \cite[Remark~5.3]{DeanFinsterMarkakisReutter2024}.}

\begin{correction}\label{corr:vi4-automorphisms}
On scan~36 it is first stated that the automorphisms of \(\gl{i}\) in a coherator form a group isomorphic to
\((\pm1)^i\), generated by the duality involutions; note~(19) withdraws this. The group is trivial, by
Proposition~\ref{prop:vi4-rigidity}(b): an inverse \(\gl{i}\to\gl{i}\) is not an involution, nor even invertible. The same
scan asserts that, if no homotopy \(f\to g\) is added when there is already one, then an arrow \(h\colon\gl{i}\to\gl{i}\)
with \(h\sigma=\sigma\) and \(h\tau=\tau\) is the identity. This is not so: \(z\mapsto z\circ1_{sz}\) is such an arrow,
and it exists in every coherator. The conclusion drawn from it, that the system of the objects \(\gl{i}\) and of the arrows
\(\sigma,\tau\) has only the trivial automorphism, is correct by Proposition~\ref{prop:vi4-rigidity}(b).
\end{correction}

\begin{remark}\label{rem:vi4-intrinsic}
Scan~36 also proposes an intrinsic description of \(C_{n+1}\) inside \(C\): add to \(C_n\) all arrows
\(h\colon\gl{i}\to S\) of \(C\) for which \(h\sigma\) and \(h\tau\) are in \(C_n\). Note~(20) doubts it, with reason. Take the
tower of recipe~(1). Let \(z\) be the \(1\)-cell of \(\gl{1}\), and let \(\rho\colon z\to z\circ1_{sz}\) be the generator in
\(G_1\) for this pair of arrows of \(C_1\). The \(2\)-cell \(\rho^{-1}\circ\rho\colon z\to z\) has its source and target in
\(C_0\). But the generator \(\rho\) occurs in it, so it is not in \(C_1\). The description gives too large a category already
for \(n=0\).
\end{remark}

We now show that nevertheless the category \(C\) determines the globes, the subcategory \(\Ar\) and the generators.

\begin{proposition}[What the category of a coherator determines]\label{prop:vi4-category-determines}
Let \(C\) be a coherator over \(\Ar\) with the generators \(G\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item An arrow \(K\to S\) of \(C\) is a split monomorphism if and only if it belongs to \(\Ar\) and is injective on cells.
\item An object \(S\) is isomorphic to a globe if and only if the split monomorphisms \(K\to S\) that are not isomorphisms are not jointly epimorphic.
\item An arrow \(f\colon L\to S\) belongs to \(\Ar\) if and only if \(fv\) is a split monomorphism for every globe \(\gl{j}\) and every split monomorphism \(v\colon\gl{j}\to L\).
\item Let \(h\colon\gl{j}\to S\) be an arrow that does not belong to \(\Ar\). It is of the form \(e\gamma_g\), with \(g\in G\) and an isomorphism \(e\), if and only if for every factorization \(h=yf\) with \(f\notin\Ar\) there is an arrow \(y'\) with \(y'h=f\) and \(yy'=\id\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(rf=\id_K\), and let \(z\) be a cell of \(K\). If \(fz\) were of the form \(\gamma_g(y)\), then \(z=rfz=\gamma_g(ry)\), but \(z\) is a basis element of \(F_C(K)\). By Theorem~\ref{thm:vi4-normal-form} \(fz\) is a cell of \(S\) for every \(z\). So \(f\) belongs to \(\Ar\), and it is injective. Conversely let \(K\subset S\). Since \(F_C(K)\) is contractible, the inclusion \(K\to F_C(K)\) can be extended to the cells of \(S\), one after the other. This gives an arrow \(r\colon S\to K\) whose restriction to \(K\) is the identity.

(b) In an arity the source and the target of a cell of positive dimension are different. So every cell \(z\colon\gl{j}\to S\) is an injective map, and by~(a) it is a split monomorphism. The cells of \(S\) are jointly epimorphic, by the definition of a theory. If \(S\) is not isomorphic to a globe, none of them is an isomorphism. Now let \(S=\gl{j}\). By~(a) a split monomorphism \(K\to\gl{j}\) that is not an isomorphism factors through \(\bd\gl{j}\). But there are two different arrows with the source \(\gl{j}\) that agree on \(\bd\gl{j}\): for \(j\ge1\) by Proposition~\ref{prop:vi4-rigidity}(c), and for \(j=0\) the arrows \(\sigma,\tau\colon\gl{0}\rightrightarrows\gl{1}\).

(c) If \(f\in\Ar\), then by~(a) \(fv\) is a cell of \(S\), and we saw that cells are split monomorphisms. For the converse take for \(v\) the cells of \(L\). By~(a) \(fv\) is a cell of \(S\) for each of them, so \(f\in\Ar\).

(d) Let \(h=e\gamma_g\) and \(h=yf\) with \(f\notin\Ar\). The normal form of \(f\) is \(w\gamma_{g'}\), and \(e\gamma_g=yw\gamma_{g'}\) gives \(g'=g\) and \(yw=e\). Then \(y'=we^{-1}\) has the two properties. Conversely let \(h=y\gamma_g\) be the normal form of \(h\), and take \(f=\gamma_g\). Then \(y'y\gamma_g=\gamma_g\), so \(y'y=\id\) by the uniqueness of the normal form, and \(y\) is an isomorphism.
\end{proof}

\begin{corollary}\label{cor:vi4-largest-tower}
The category \(C\) determines the globes, the pairs \(\{\sigma,\tau\}\), the subcategory \(\Ar\), and the arrows \(\gamma_g\) up to isomorphisms of their targets. In particular the generators do not depend on the tower. Let \(C'_0=\Ar\), and let \(C'_{n+1}\) consist of the arrows in which only generators \(g\) with \(f_g^-\) and \(f_g^+\) in \(C'_n\) occur. Then \((C'_n)\) is a tower for \(C\), and \(C_n\subset C'_n\) for every tower \((C_n)\) of \(C\). For recipe~\textup{(2)} of Proposition~\textup{\ref{prop:vi4-recipes}} one has \(C_n=C'_n\) for all~\(n\).
\end{corollary}

\begin{proof}
There are exactly two split monomorphisms \(\gl{j}\rightrightarrows\gl{j+1}\), by~(a), and this gives the pairs. The faces of a generator contain finitely many generators, which belong to earlier stages of a given tower. By induction on the stage every generator has its faces in some \(C'_n\). By the normal form \(C'_{n+1}\) is obtained from \(C'_n\) by adding freely the generators that have their faces in \(C'_n\) and do not belong to it. So \((C'_n)\) is a tower, and \(C_n\subset C'_n\) follows by induction on~\(n\). In recipe~(2) a generator of \(G_n\) with \(n\ge1\) has a face that is not in \(C_{n-1}\), since otherwise its pair would have had a filler in \(C_n\) already. By induction on \(n\) this gives \(C'_n=C_n\).
\end{proof}

\sourcecredit{Answers scans~36 and~37 with the notes~(13), (20) and~(21). The proof is ours.}

So it is true, as scan~37 says, that the underlying category of a coherator recovers the requisite structure, with one exception that is mentioned on scan~36: the category does not show which arrow of a pair \(\{\sigma,\tau\}\) is the source. In fact the coherators of Proposition~\ref{prop:vi4-recipes} have automorphisms that exchange \(\sigma\) and \(\tau\) in any given dimension. The margin of scan~37 and note~(21) doubt the statement. The rule of scan~36 for \(\underline{C}_{n+1}\) becomes correct if one adds only the arrows \(\gamma_g\). Grothendieck proposes this himself on 28~February: the definition should specify the set \(A\) of all the arrows adjoined \cite[cote~134-3, scan~11]{GrothCote134-3}. By~(d) the category determines this set.

\begin{counterexample}\label{ce:vi4-not-faithful}
Let \(C\) be a coherator over \(\Ar\) and let \(E\colon C\to\Top\) be a functor that extends
\(S\mapsto|S|\) on \(\Ar\). Then \(E\) is not faithful, and the category of the arrows \(E(f)\) between the spaces \(|S|\)
is not isomorphic to \(C\) under \(\Ar\).
\end{counterexample}

\begin{proof}
There is only one map \(D^1\to D^0\), and \(C(\gl{1},\gl{0})\) is infinite. An isomorphism under \(\Ar\) would be a
bijection between these two sets.
\end{proof}

\sourcecredit{This answers the question in \cite[2.6]{Maltsiniotis2010}; the proof is ours.}

The letter first expects that the category \(B_{\infty}\) formed by the disks, their standard sums and the maps introduced
step by step is universal (scan~26); note~(11), of 23~February, withdraws this, and scan~33 leaves open whether
\(K\mapsto|K|\) is faithful. The counterexample shows that it never is, whatever choices are made. It also answers a
question in \cite[2.6]{Maltsiniotis2010}, whether the functors \(C_n\to\Top\) can be chosen faithful: this fails as soon
as \(C_n\) contains a unit of \(0\)-cells and a composition of \(1\)-cells, since then \(e\) and \(e\circ e\) are two
different arrows \(\gl{1}\to\gl{0}\) of \(C_n\). For the recipes above this is the case for all \(n\ge1\).
\section{Homotopy groups and weak equivalences}\label{sec:vi4-weak-equivalences}

In this section \(T\) is a contractible \(\Ar\)-theory.

\subsection*{Homotopy groups}

The letter regards the definition of the homotopy groups of an \(\infty\)-groupoid as straightforward (cote~134-2, scan~34). Let \(X\) be a \(T\)-model. Two parallel \(j\)-cells \(x,y\) of \(X\) are \emph{homotopic}, written
\(x\sim y\), if \(X\) contains a \((j+1)\)-cell \(x\to y\). Units, inverses and composites show that this is an equivalence
relation on the set of \(j\)-cells with a given boundary. For \(n\ge1\) let \(\vpi_n(X)\) be the following groupoid. Its
objects are the \((n-1)\)-cells of \(X\), its arrows \(a\to b\) are the homotopy classes of the \(n\)-cells \(a\to b\), and
its composition is induced by~\(\circ\). To see that this is well defined, and that it is a groupoid, one has to show that
certain expressions formed with composites, units and inverses are homotopic: \(y\circ x\) and \(y\circ x'\) when
\(x\sim x'\), \(z\circ(y\circ x)\) and \((z\circ y)\circ x\), \(x^{-1}\circ x\) and \(1_{sx}\), and so on. In each case the two
expressions are the values of two parallel arrows \(\gl{n}\rightrightarrows S\) of \(T\), where for instance
\(S=\gl{n+1}\amalg_{\gl{n-1}}\gl{n}\) in the first case, and these arrows have a filler \(\gl{n+1}\to S\).

Let \(\pi_0(X)\) be the quotient of \(X_0\) by \(\sim\). For \(n\ge1\) and an \((n-1)\)-cell \(u\), let \(\pi_n(X,u)\) be the
group of automorphisms of \(u\) in \(\vpi_n(X)\). For a vertex \(x\) let \(1^{(0)}_x=x\) and
\(1^{(k+1)}_x=1_{1^{(k)}_x}\), and put \(\pi_n(X,x)=\pi_n(X,1^{(n-1)}_x)\).

\subsection*{Weak equivalences}

\begin{definition}\label{def:vi4-weak-equivalence}
A map \(f\colon X\to Y\) of globular sets belongs to the class \(\cW\) if the following holds for every \(j\ge0\): for every
map \(b\colon\bd\gl{j}\to X\) and every \(j\)-cell \(y\) of \(Y\) with boundary \(fb\), there are a \(j\)-cell \(x\) of
\(X\) with boundary \(b\) and a \((j+1)\)-cell \(f(x)\to y\) of \(Y\). A map of \(T\)-models that belongs to \(\cW\) is called a
\emph{weak equivalence}.
\end{definition}

\sourcecredit{This is condition~(4) of \cite[Theorem~4.18]{Ara2013Homotopy}. For strict \(n\)-groupoids it is condition~(c) in part~III of \cite[Theorem~2.1]{Simpson1998}.}

\begin{theorem}[Ara]\label{thm:vi4-ara}
Let \(f\colon X\to Y\) be a map of \(T\)-models.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map \(f\) is a weak equivalence if and only if \(\pi_0(X)\to\pi_0(Y)\) is bijective and
\(\pi_n(X,x)\to\pi_n(Y,f(x))\) is bijective for all \(n\ge1\) and all \(x\in X_0\).
\item Let \(n\ge1\), and let \(u\colon x\to x'\) be a \(1\)-cell of \(X\). The map \(\pi_n(X,x)\to\pi_n(Y,f(x))\) is
bijective if and only if \(\pi_n(X,x')\to\pi_n(Y,f(x'))\) is.
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(\Ar=\ThetaZero\). Then (a) is \cite[Theorem~4.18]{Ara2013Homotopy}: condition~(4) there is the condition of
Definition~\ref{def:vi4-weak-equivalence}. For (b), the isomorphism \(\pi_n(X,x)\cong\pi_n(X,x')\) of
\cite[Corollary~4.14]{Ara2013Homotopy} is constructed with the operations of \(T\), so it is compatible with~\(f\). These
results are stated for the \(\infty\)-groupoids of an arbitrary contractible theory; that the theory is cellular is not
used. Both rest on \cite[Lemma~4.12]{Ara2013Homotopy}. In its proof the correcting operations \(C_j\) and \(D_j\) have to be
chosen so that they depend only on the faces of dimension \(j-1\) of their arguments. For an arbitrary choice \(D_j(u',u)\)
and \(D_j(v',v)\) can be different, and then the cells in step~3 cannot be composed. The choice by faces is made in
\cite[Lemma~2.2]{OpenAI2026HH}. If \(\Ar=\ThetaSt\), the full subcategory of \(T\) formed by the pasting schemes is a contractible
\(\ThetaZero\)-theory, and \(X\) and \(Y\) are models of it, with the same cells and the same units, inverses and composites.
\end{proof}

The definition of \(\cW\) uses only the underlying globular sets. So if \(\varphi\colon T\to T'\) is a map of contractible
theories, a map \(f\) of \(T'\)-models is a weak equivalence if and only if \(\varphi^*f\) is one.

\begin{proposition}\label{prop:vi4-W}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the category of maps of globular sets, \(\cW\) is stable under retracts and under filtered colimits.
\item Let \(f\colon X\to Y\) and \(g\colon Y\to Z\) be maps of \(T\)-models. If two of the maps \(f,g,gf\) are weak
equivalences, so is the third. A transfinite composite of weak equivalences of \(T\)-models is a weak equivalence.
\item Let \(1\) be the final \(T\)-model. A \(T\)-model \(X\) is contractible if and only if \(X\to1\) is a weak
equivalence. A map between contractible \(T\)-models is a weak equivalence. If \(X\to Y\) is a weak equivalence, then
\(X\) is contractible if and only if \(Y\) is.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(f\colon X\to Y\) be a retract of \(f'\colon X'\to Y'\in\cW\), by \(X\xrightarrow{i}X'\xrightarrow{p}X\) and
\(Y\xrightarrow{i}Y'\xrightarrow{p}Y\). Given \(b\) and \(y\) as in the definition, there are \(x'\) in \(X'\) with boundary
\(ib\) and a cell \(c\colon f'(x')\to i(y)\). Then \(p(x')\) has boundary \(b\), and \(p(c)\) is a cell \(f(p(x'))\to y\).
The assertion on filtered colimits holds because the globular sets \(\bd\gl{j}\) and \(\gl{j}\) are finite.

(b) Suppose that \(f\) and \(g\) are weak equivalences. Let \(b\colon\bd\gl{j}\to X\), and let \(z\) be a \(j\)-cell of \(Z\)
with boundary \(gfb\). There are \(y\) with boundary \(fb\) and \(d\colon g(y)\to z\), and then \(x\) with boundary \(b\) and
\(c\colon f(x)\to y\). The composite \(d\circ g(c)\) is a cell \(gf(x)\to z\). So \(gf\) is a weak equivalence.

Suppose that \(g\) and \(gf\) are weak equivalences. Let \(b\colon\bd\gl{j}\to X\), and let \(y\) be a \(j\)-cell of \(Y\) with
boundary \(fb\). There are \(x\) with boundary \(b\) and \(c\colon gf(x)\to g(y)\). The cells \(f(x)\) and \(y\) are
parallel, so they form a boundary of dimension \(j+1\) in \(Y\). Its image under \(g\) is the boundary of \(c\), so there is a
cell \(f(x)\to y\) in \(Y\).

Suppose that \(f\) and \(gf\) are weak equivalences. By Theorem~\ref{thm:vi4-ara}(a), \(g\) induces bijections on \(\pi_0\)
and on \(\pi_n\) at all vertices of the form \(f(x)\). Every vertex of \(Y\) is the end of a \(1\)-cell that starts at a
vertex \(f(x)\), so \(g\) is a weak equivalence by Theorem~\ref{thm:vi4-ara}(b) and~(a).

A transfinite composite of weak equivalences is a weak equivalence, by transfinite induction: at a limit step one
applies~(a) to the filtered system of the maps from the first model to the later ones, since filtered colimits of models are
formed on cells.

(c) The model \(1\) has one cell in each dimension. So \(X\to1\) belongs to \(\cW\) if and only if every boundary in
\(X\) has a filler, the empty boundary included, and this is the definition of a contractible globular set. The other
assertions follow from~(b).
\end{proof}

\sourcecredit{For \(\Ar=\ThetaZero\) see \cite[Lemma~2.5]{OpenAI2026HH} and \cite[Section~4]{Ara2013Homotopy}.}

\subsection*{Lifting properties}

A map \(p\colon X\to Y\) of \(T\)-models has the right lifting property with respect to \(I_T\) if and only if, for every
\(j\ge0\), every \(b\colon\bd\gl{j}\to X\) and every \(j\)-cell \(y\) of \(Y\) with boundary \(pb\), there is a \(j\)-cell
\(x\) of \(X\) with boundary \(b\) and \(p(x)=y\). We then call \(p\) \emph{\(I\)-injective}. It has the right lifting
property with respect to \(J_T\) if and only if, for every \(j\)-cell \(x\) of \(X\) and every \((j+1)\)-cell
\(c\colon p(x)\to y\) of \(Y\), there is a \((j+1)\)-cell \(c'\colon x\to x'\) of \(X\) with \(p(c')=c\). We then call \(p\)
\emph{\(J\)-injective}. For every \(T\)-model \(X\) the map \(X\to1\) is \(J\)-injective, because of the units.

\begin{lemma}\label{lem:vi4-I-J-injective}
A map of \(T\)-models is \(I\)-injective if and only if it is \(J\)-injective and a weak equivalence.
\end{lemma}

\begin{proof}
Let \(p\colon X\to Y\) be \(I\)-injective. It is \(J\)-injective, because the maps in \(J_T\) are relative cellular. Given
\(b\) and \(y\) as in Definition~\ref{def:vi4-weak-equivalence}, there is \(x\) with boundary \(b\) and \(p(x)=y\), and
\(1_y\) is a cell \(p(x)\to y\). Conversely let \(p\) be \(J\)-injective and a weak equivalence. For \(b\) and \(y\) there
are \(x\) with boundary \(b\) and \(c\colon p(x)\to y\). Lift \(c\) to a cell \(c'\colon x\to x'\) with \(p(c')=c\). Then
\(x'\) has boundary \(b\) and \(p(x')=y\).
\end{proof}

\sourcecredit{See \cite[Lemma~2.7]{OpenAI2026HH}.}

A \emph{relative \(J\)-cellular} map is a transfinite composite of pushouts of maps in \(J_T\). As the globular sets
\(\bd\gl{j}\) and \(\gl{j}\) are finite, the small object argument \cite[Theorem~2.1.14]{Hovey1999} applies to \(I_T\), to
\(J_T\), and to every subset of them. So every map of \(T\)-models is the composite of a relative cellular map and of an
\(I\)-injective map, and also the composite of a relative \(J\)-cellular map and of a \(J\)-injective map.

\subsection*{The expansion property}

Let \(X\) be a \(T\)-model and let \(x\) be a \(j\)-cell of \(X\). The \emph{elementary expansion} of \(X\) at \(x\) is the
map
\[
  X\longrightarrow X^+=X\amalg_{F_T(\gl{j})}F_T(\gl{j+1})
\]
obtained by pushing out \(F_T(\sigma)\) along \(x\colon F_T(\gl{j})\to X\). It adds freely a \(j\)-cell \(x'\) parallel to
\(x\) and a \((j+1)\)-cell \(c\colon x\to x'\). It has a retraction \(X^+\to X\), which sends \(x'\) to \(x\) and \(c\) to
\(1_x\), the \emph{unit retraction}. Hence every relative \(J\)-cellular map has a retraction.

\begin{definition}\label{def:vi4-expansion-property}
The contractible theory \(T\) has the \emph{expansion property} if for every cellular \(T\)-model \(X\) and every cell
\(x\) of \(X\) the elementary expansion \(X\to X^+\) is a weak equivalence.
\end{definition}

For globular sets, the corresponding statement on realizations is evident, because \(|K|\) is a deformation retract of the
realization of an expansion of~\(K\). In \(\Mod(T)\) the new cells can be composed with all the others, and one has to show
that this creates no new homotopy class and no new homotopy. Henry isolated the statement, for finite cellular models of a
coherator, as the point on which the homotopy hypothesis depends \cite[5.3.3]{Henry2016}.

\begin{lemma}\label{lem:vi4-expansion-consequences}
Let \(T\) have the expansion property.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A relative \(J\)-cellular map with cellular source is a weak equivalence.
\item Let \(i\colon U\to V\) be a relative cellular map with \(U\) cellular, and let \(i\) be a weak equivalence. Then
\(i\) has a retraction. For every map \(U\to U'\) with \(U'\) cellular, \(U'\to U'\amalg_UV\) is a weak equivalence.
\item Pushouts of \(F_T(\tau)\colon F_T(\gl{j})\to F_T(\gl{j+1})\) along maps to cellular models are weak equivalences.
\item For every standard amalgam \(K\), pasting scheme or not, \(F_T(K)\) is contractible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) All the models that occur are cellular, because the maps in \(J_T\) are relative cellular. So the assertion follows from
Proposition~\ref{prop:vi4-W}(b).

(b) Write \(i=pa\), where \(a\colon U\to Z\) is relative \(J\)-cellular and \(p\colon Z\to V\) is \(J\)-injective. By (a),
\(a\) is a weak equivalence, so \(p\) is a weak equivalence, and \(p\) is \(I\)-injective by
Lemma~\ref{lem:vi4-I-J-injective}. Since \(i\) is relative cellular, there is \(s\colon V\to Z\) with \(si=a\) and
\(ps=\id_V\). So \(i\) is a retract of \(a\) in the category of models under \(U\). As \(a\) has a retraction, so has \(i\).
The pushout of \(i\) along \(U\to U'\) is a retract of the pushout of \(a\), which is relative \(J\)-cellular with source
\(U'\). It is a weak equivalence by~(a) and Proposition~\ref{prop:vi4-W}(a).

(c) The models \(F_T(\gl{j})\) and \(F_T(\gl{j+1})\) are contractible, so \(F_T(\tau)\) is a weak equivalence. It is relative
cellular, and (b) applies.

(d) By definition \(K\) is obtained from \(\gl{0}\) by finitely many elementary expansions. By (a) and (c),
\(F_T(\gl{0})\to F_T(K)\) is a weak equivalence, and \(F_T(\gl{0})\) is contractible.
\end{proof}

\sourcecredit{Part~(a) is a step in the proof of \cite[Theorem~5.3.5]{Henry2016}, and part~(b) is the argument of \cite[Lemma~3.6]{OpenAI2026HH}.}
\section{Elementary expansions: bounded coherators}\label{sec:vi4-expansions}

\begin{theorem}\label{thm:vi4-bounded-expansion}
Every bounded coherator has the expansion property.
\end{theorem}

\sourcecredit{The theorem is \cite[Theorem~1.1]{OpenAI2026HH}, a preprint of September 2026, which proves in this way the
statement isolated by Henry \cite[5.3.3]{Henry2016}. In the accompanying Lean proof see \texttt{elementary\_expansion} in the module \texttt{OAI.CategoryTheory.\allowbreak Globular.\allowbreak ElementaryExpansion}.}

The transfer to all coherators in Theorem~\ref{thm:vi4-transfer} starts here. We give the proof of the bounded theorem in full. It follows the preprint, except that
Lemma~\ref{lem:vi4-tree} is proved directly, without homotopy groups. As the preprint says, the idea to represent paths by maps out of a cylinder is that of Lanari \cite[Definitions~5.2, 5.3 and~6.1]{Lanari2020}, and the free models on pasting schemes are contractible by Proposition~3.8 there. In the numbering of the preprint, Lemma~\ref{lem:vi4-cutoff} is Lemmas~3.1 and~3.2,
Lemma~\ref{lem:vi4-bounded-is-coherator} is Proposition~3.4, Lemmas~\ref{lem:vi4-cutoff-base} and~\ref{lem:vi4-upper} are Lemmas~3.5 and~3.6, Lemmas~\ref{lem:vi4-tree}
and~\ref{lem:vi4-whisker} are Propositions~3.7 and~3.8, Lemma~\ref{lem:vi4-cylinder-gluing} is Lemma~4.1, and Lemmas~\ref{lem:vi4-cylinder-contractible} and~\ref{lem:vi4-path} are
Propositions~4.2 and~4.3. Let \(X\to X^+\)
be the expansion of a cellular model at an \(n\)-cell. One would like to deform the identity of \(X^+\) into the composite
\(X^+\to X\to X^+\), but a cylinder that is defined on all cellular models is not available: that it is contractible on arities is
essentially the theorem itself. The proof uses instead, for each \(n\), a partial cylinder that is constant in dimensions less
than~\(n\), and whose construction needs the theorem only for expansions at cells of dimension greater than~\(n\). A cutoff in
high dimensions allows this descending induction to start.

In this section \(C\) is a bounded coherator, with a tower \((C_r)\), \(C_{r+1}=C_r[G_r]\), with bounded generators, and
\(F=F_C\).

\subsection*{Cutoffs}

For \(q\ge0\) let \(\cA_q\) be the full subcategory of \(\Mod(C)\) formed by the models in which every boundary of dimension
greater than \(q\) has exactly one filler. One has \(\cA_k\subset\cA_q\) for \(k\le q\).

\begin{lemma}\label{lem:vi4-cutoff}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The inclusion \(\cA_q\subset\Mod(C)\) has a left adjoint \(R_q\), and the map \(X\to R_qX\) is bijective on the
cells of dimension at most \(q\).
\item Let \(X\to X'\) be a relative cellular map of \(C\)-models in which only cells of dimension greater than \(k\) are
attached. Then \(X\to X'\) is bijective on the cells of dimension at most \(k\). For \(k<q\) the same holds in \(\cA_q\) for
the maps built in the same way from the maps \(R_qF(\bd\gl{j})\to R_qF(\gl{j})\), \(j>k\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(Z\) be the globular set that has the same cells as \(X\) in dimensions at most \(q\), and that has, for \(j>q\),
exactly one \(j\)-cell for each pair of parallel \((j-1)\)-cells. There is an evident map \(\eta\colon X\to Z\). By induction on
\(r\) we define a structure of \(C_r\)-model on \(Z\) for which \(\eta\) is a map of \(C_r\)-models. Let \(g\in G_r\) be a generator, with
\(\gamma_g\colon\gl{j}\to S_g\) and \(\dim S_g\le j\). If \(j\le q\), then \(Z(S_g)=X(S_g)\), and \(\gamma_g\) acts on \(Z\) as
it does on \(X\); its faces are the prescribed ones, because \(\eta\) is a map of \(C_r\)-models. If \(j>q\), let
\(\gamma_g(y)\) be the unique filler of the pair \((f^-_g(y),f^+_g(y))\). By uniqueness \(\eta\) commutes with \(\gamma_g\).
This defines the structure of \(C_{r+1}\)-model, by Lemma~\ref{lem:vi4-structures}. Now let \(Y\in\cA_q\) and let \(f\colon X\to Y\) be a map of
models. There is exactly one map of globular sets \(f'\colon Z\to Y\) with \(f'\eta=f\), because the fillers in \(Y\) are
unique above dimension \(q\). It commutes with the generators: for \(j\le q\) all diagrams of shape \(S_g\) in \(Z\) come
from \(X\), and for \(j>q\) one uses the uniqueness of fillers in \(Y\). Thus \(Z=R_qX\).

(b) For \(j>k\) the functor \(R_k\) sends \(F(\bd\gl{j})\to F(\gl{j})\) to an isomorphism, because every boundary of
dimension \(j\) in a model \(Y\in\cA_k\) has exactly one filler. Since \(R_k\) preserves colimits, \(R_kX\to R_kX'\) is an
isomorphism, and the assertion follows from~(a). In \(\cA_q\) one argues in the same way with the restriction of \(R_k\)
to~\(\cA_q\), which is left adjoint to the inclusion \(\cA_k\subset\cA_q\).
\end{proof}

\begin{lemma}\label{lem:vi4-bounded-is-coherator}
Let \(S\) be a pasting scheme. The models \(F(S)\) and \(R_qF(S)\) are contractible. In particular a bounded coherator is a
coherator over \(\ThetaZero\).
\end{lemma}

\begin{proof}
Let \(x,y\) be parallel \((j-1)\)-cells of \(F(S)\), with \(j\ge1\), and let \(S'=T_{j-1}(S)\) as in
Lemma~\ref{lem:vi4-spine}. The model \(F(S)\) is obtained from \(F(S')\) by expansions at cells of dimension greater than
\(j-1\). By Lemma~\ref{lem:vi4-cutoff}(b), \(x\) and \(y\) come from parallel cells of \(F(S')\), that is, from a pair of
parallel arrows \(\gl{j-1}\rightrightarrows S'\) of \(C\). As \(\dim S'\le j\), this pair has a filler by the definition of a
bounded coherator. So \(F(S)\) is contractible. In \(R_qF(S)\), a pair of parallel \((j-1)\)-cells has a filler that comes
from \(F(S)\) if \(j\le q\), and it has a filler by the definition of \(\cA_q\) if \(j>q\).
\end{proof}

So the results of Section~\ref{sec:vi4-weak-equivalences} apply to the \(C\)-models.

\subsection*{The induction}

Let \(q\ge0\), and put \(F_q(K)=R_qF(K)\) for every globular set \(K\). Colimits in \(\cA_q\) are obtained by applying
\(R_q\) to colimits in \(\Mod(C)\). Filtered colimits are the same in both categories, since the models in \(\cA_q\) are characterized by finite boundaries. The
initial object of \(\cA_q\) is empty. We call an object of \(\cA_q\) cellular, and a map relative cellular, if it is built in
\(\cA_q\) from the maps \(F_q(\bd\gl{j})\to F_q(\gl{j})\). These maps are isomorphisms for \(j>q\). The functor \(R_q\) sends
relative cellular maps to relative cellular maps. The small object argument applies in \(\cA_q\). For \(0\le n\le q\) consider the following statement.

\par\smallskip\noindent \(\mathsf{E}(q,n)\): \emph{for every cellular object \(X\) of \(\cA_q\) and every \(n\)-cell \(x\) of \(X\), the map
\(X\to X^+=X\amalg_{F_q(\gl{n})}F_q(\gl{n+1})\), formed in \(\cA_q\) with \(\sigma\) and \(x\), is a weak equivalence.}\par\smallskip

\begin{lemma}\label{lem:vi4-cutoff-reduction}
If \(\mathsf{E}(q,n)\) holds for all \(q\ge n\ge0\), then \(C\) has the expansion property.
\end{lemma}

\begin{proof}
Let \(i\colon X\to X^+\) be the expansion, in \(\Mod(C)\), of a cellular model at an \(n\)-cell. Let
\(b\colon\bd\gl{j}\to X\), and let \(y\) be a \(j\)-cell of \(X^+\) with boundary \(ib\). Choose \(q\ge\max(n,j+1)\). Then
\(R_q(i)\) is the expansion of the cellular object \(R_qX\) of \(\cA_q\) at \(x\), and \(X\), \(X^+\) have the same cells of
dimension at most \(q\) as \(R_qX\), \(R_qX^+\). So \(\mathsf{E}(q,n)\) gives a \(j\)-cell of \(X\) with boundary \(b\) and a
\((j+1)\)-cell of \(X^+\) from its image to \(y\).
\end{proof}

\begin{lemma}\label{lem:vi4-cutoff-base}
\(\mathsf{E}(q,q)\) holds for all \(q\ge0\).
\end{lemma}

\begin{proof}
Let \(i\colon X\to X^+\) be the expansion at a \(q\)-cell and \(\rho\) its unit retraction. By
Lemma~\ref{lem:vi4-cutoff}(b), \(i\) is bijective on cells of dimension less than \(q\). Let \(b\colon\bd\gl{j}\to X\), and let \(y\) be a
\(j\)-cell of \(X^+\) with boundary \(ib\). If \(j<q\), then \(y=i(x)\) for a unique cell \(x\), the boundary of \(x\) is \(b\),
and there is the unit \(i(x)\to y\). If \(j=q\), the cell \(\rho(y)\) has boundary \(b\), the cells \(i\rho(y)\) and \(y\) are
parallel \(q\)-cells, and they have a filler in \(X^+\in\cA_q\). If \(j>q\), let \(x\) be the filler of \(b\) in \(X\); then
\(i(x)=y\) by uniqueness.
\end{proof}

We now fix \(0\le n<q\) and assume that \(\mathsf{E}(q,j)\) holds for all \(j\) with \(n<j\le q\). Until the end of the
section we work in \(\cA_q\) and write \(F\) for~\(F_q\). A relative cellular map is called \emph{upper} if it is a transfinite composite of pushouts of maps
\(F(\bd\gl{j})\to F(\gl{j})\) with \(j>n\), and \emph{upper \(J\)-cellular} if it is one of pushouts of maps
\(F(\sigma)\colon F(\gl{j})\to F(\gl{j+1})\) with \(j>n\). For \(j>q\) the latter are isomorphisms. So the induction hypothesis implies that
an upper \(J\)-cellular map with cellular source is a weak equivalence.

\begin{lemma}\label{lem:vi4-upper}
Let \(i\colon U\to V\) be an upper relative cellular map with \(U\) cellular, and let \(i\) be a weak equivalence. Then \(i\)
has a retraction, and for every map \(U\to U'\) with \(U'\) cellular, \(U'\to U'\amalg_UV\) is a weak equivalence.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:vi4-expansion-consequences}(b) applies, with the maps \(F(\sigma)\) and
\(F(\bd\gl{j})\to F(\gl{j})\) for \(j>n\) only. We factor \(i=pa\), where \(a\) is upper \(J\)-cellular and \(p\) has the
right lifting property with respect to the maps \(F(\sigma)\colon F(\gl{j})\to F(\gl{j+1})\), \(j>n\). As in
Lemma~\ref{lem:vi4-I-J-injective}, \(p\) has the right lifting property with respect to \(F(\bd\gl{j})\to F(\gl{j})\) for
\(j>n\), because the lifting of a \(j\)-cell uses only the lifting of a \((j+1)\)-cell with given source.
\end{proof}

\subsection*{Trees and whiskers}

We need the contractibility of some globular sets that are not pasting schemes. A \emph{tree diagram} of depth \(0\) is a finite globular
set of dimension at most \(1\) whose realization is a tree. A tree diagram of depth \(n\ge1\) is a globular set
\([K_1,\ldots,K_p]\), \(p\ge0\), in which the \(K_i\) are tree diagrams of depth \(n-1\). So a tree diagram \(K\) of depth
\(n\) has dimension at most \(n+1\). For every \(n\)-cell of \(K\), the \(n\)-cells with the same boundary, together with the
\((n+1)\)-cells between them, form a tree, in which the edges may have any direction; we call these the trees of \(K\). The
pasting schemes of dimension at most \(n+1\) are the tree diagrams of depth \(n\) whose trees are strings
\(v_0\to v_1\to\cdots\to v_p\).

\begin{lemma}\label{lem:vi4-tree}
For every tree diagram \(K\) of depth \(n\), \(F(K)\) is contractible.
\end{lemma}

\begin{proof}
Choose a total ordering of the vertices of each tree of \(K\), and let \(K^{\lin}\) be the pasting scheme obtained by replacing
each tree by the string on the same vertices. Then \(K\) and \(K^{\lin}\) have the same cells in dimensions at most \(n\). Let
\(f\colon F(K)\to F(K^{\lin})\) be the map that is the identity on these cells and sends an \((n+1)\)-cell \(e\colon v\to v'\) of
\(K\) to a composite, from \(v\) to \(v'\), of cells of the corresponding string and of their inverses. Define
\(g\colon F(K^{\lin})\to F(K)\) in the same way, with paths in the trees of \(K\).

Let \(e\colon v\to v'\) be an \((n+1)\)-cell of \(K\), and consider the groupoid \(\vpi_{n+1}(F(K))\). The classes of \(e\) and of
\(gf(e)\) are the images of two arrows \(v\to v'\) of the free groupoid on a tree. In the free groupoid on a tree there is only
one arrow between two given vertices. So there is an \((n+2)\)-cell \(\alpha_e\colon e\to gf(e)\) in \(F(K)\).

Let \(Q\) be obtained from \(F(K)\) by an expansion at each \((n+1)\)-cell \(e\) of \(K\), which adds a cell \(e'\) parallel to
\(e\) and a cell \(\delta_e\colon e\to e'\). Let \(a_0\colon F(K)\to Q\) be the canonical map. It is a weak equivalence, by
\(\mathsf{E}(q,n+1)\). Let \(a_1\colon F(K)\to Q\) be the map that is the identity on the cells of \(K\) of dimension at most \(n\) and that sends
\(e\) to \(e'\). The unit retraction \(\rho\colon Q\to F(K)\) sends \(e'\) to \(e\) and \(\delta_e\) to \(1_e\), and it
satisfies \(\rho a_0=\rho a_1=\id\). So \(\rho\) is a weak equivalence, and so is \(a_1\). Let \(h\colon Q\to F(K)\) be the map with
\(ha_0=\id\), \(h(e')=gf(e)\) and \(h(\delta_e)=\alpha_e\). It is a weak equivalence, and so is \(ha_1=gf\).

Let \(b\colon\bd\gl{j}\to F(K)\). By Lemma~\ref{lem:vi4-bounded-is-coherator}, \(fb\) has a filler \(y'\) in
\(F(K^{\lin})\), and \(g(y')\) is a \(j\)-cell of \(F(K)\) with boundary \(gfb\). As \(gf\) is a weak equivalence, there is a
\(j\)-cell of \(F(K)\) with boundary \(b\). So \(F(K)\) is contractible.
\end{proof}

Let \(S\) be a finite globular set. Let \(H^0(S)\), respectively \(H^1(S)\), be the globular set obtained from \(S\) by adding, for each \(n\)-cell \(x\) of
\(S\), an \(n\)-cell \(x'\) parallel to \(x\) and an \((n+1)\)-cell \(x\to x'\), respectively \(x'\to x\).

\begin{lemma}\label{lem:vi4-whisker}
For every pasting scheme \(S\) and \(\varepsilon\in\{0,1\}\), \(F(H^{\varepsilon}(S))\) is contractible.
\end{lemma}

\begin{proof}
Let \(S'=T_n(S)\) as in Lemma~\ref{lem:vi4-spine}. It has the same \(n\)-cells as \(S\) and is a pasting scheme of dimension at most \(n+1\). In
\(H^{\varepsilon}(S')\) a new edge with a new end is attached at each vertex of each of the strings of \(S'\). So
\(H^{\varepsilon}(S')\) is a tree diagram of depth \(n\), and \(F(H^{\varepsilon}(S'))\) is contractible by
Lemma~\ref{lem:vi4-tree}. As \(S\) is obtained from \(S'\) by expansions of type \(\sigma\) at cells of dimension greater
than \(n\), so is \(H^{\varepsilon}(S)\) from \(H^{\varepsilon}(S')\). Hence \(F(H^{\varepsilon}(S'))\to F(H^{\varepsilon}(S))\) is upper
\(J\)-cellular with cellular source, and it is a weak equivalence.
\end{proof}

\subsection*{Partial cylinders}

We construct for \(0\le j\le q\) cellular objects \(\Cyl_j\) of \(\cA_q\), maps
\(\sigma,\tau\colon\Cyl_j\rightrightarrows\Cyl_{j+1}\) that satisfy the relations of \(\GG\), and two families of maps
\(e_0,e_1\colon F(\gl{j})\to\Cyl_j\), the \emph{ends}, compatible with \(\sigma\) and \(\tau\). For a globular set \(S\) of dimension at most \(q\) we put
\[
  \Cyl(S)=\colim_{(\gl{j}\to S)}\Cyl_j,\qquad e_{\varepsilon}\colon F(S)\longrightarrow\Cyl(S).
\]
This only involves the \(\Cyl_j\) with \(j\le\dim S\). For \(j<n\) let \(\Cyl_j=F(\gl{j})\), with \(e_0=e_1=\id\). Let
\(\Cyl_n=F(\gl{n+1})\), with \(e_0=F(\sigma)\), \(e_1=F(\tau)\), and, for \(n>0\), with the maps
\(\Cyl_{n-1}\rightrightarrows\Cyl_n\) given by the two arrows \(\gl{n-1}\rightrightarrows\gl{n+1}\) of \(\GG\). For \(n=0\) the boundary is empty and we take \(\sk_{-1}S=\varnothing\). For \(n<j\le q\), if the objects
\(\Cyl_i\) are constructed for \(i<j\), put
\begin{align*}
  A^{\varepsilon}_j&=\Cyl(\bd\gl{j})\amalg_{F(\bd\gl{j}),\,e_{\varepsilon}}F(\gl{j})\qquad(\varepsilon=0,1),\\
  A^{01}_j&=\Cyl(\bd\gl{j})\amalg_{F(\bd\gl{j})\amalg F(\bd\gl{j})}\bigl(F(\gl{j})\amalg F(\gl{j})\bigr),
\end{align*}
where the second amalgam is formed with \((e_0,e_1)\). By the small object argument there is an upper relative cellular map
\(A^{01}_j\to\Cyl_j\) such that \(\Cyl_j\to1\) has the right lifting property with respect to \(F(\bd\gl{i})\to F(\gl{i})\)
for all \(i>n\). The maps \(\Cyl_{j-1}\rightrightarrows\Cyl(\bd\gl{j})\to A^{01}_j\) and
\(F(\gl{j})\rightrightarrows A^{01}_j\) define \(\sigma,\tau\) and the ends of~\(\Cyl_j\).

The same formulas give \(A^{\varepsilon}_n=F(\gl{n})\) and \(A^{01}_n=F(\bd\gl{n+1})\). All the maps \(\Cyl(\bd\gl{j})\to\Cyl_j\) are relative cellular: for \(j<n\) the map is
\(F(\bd\gl{j})\to F(\gl{j})\), for \(j=n\) it is \(F(\bd\gl{n})\to F(\gl{n+1})\), and for \(j>n\) it is the attachment of two
\(j\)-cells followed by the upper relative cellular map \(A_j^{01}\to\Cyl_j\). Attaching the cells of \(S\) in the order of
their dimensions, one sees that \(\Cyl(S)\) is cellular for every finite globular set \(S\) of dimension at most \(q\). So
\(A_j^{\varepsilon}\) and \(A_j^{01}\) are cellular. Moreover \(A^{\varepsilon}_j\to\Cyl_j\) is an upper relative cellular map for \(j>n\), because
\(A^{01}_j\) is obtained from \(A^{\varepsilon}_j\) by attaching one \(j\)-cell, the other end.

\begin{lemma}\label{lem:vi4-cylinder-gluing}
Let \(S\) be a finite globular set of dimension at most \(q\). For \(\ell\ge n\) put
\(C^{\varepsilon}_{\ell}(S)=F(S)\amalg_{F(\sk_{\ell}S),e_{\varepsilon}}\Cyl(\sk_{\ell}S)\). Then
\(C^{\varepsilon}_n(S)=F(H^{\varepsilon}(S))\), and for \(\ell>n\)
\[
  C^{\varepsilon}_{\ell}(S)=C^{\varepsilon}_{\ell-1}(S)\amalg_{\coprod A^{\varepsilon}_{\ell}}\coprod\Cyl_{\ell},
\]
where the coproducts are indexed by the \(\ell\)-cells of \(S\). Moreover \(C^{\varepsilon}_{j-1}(\gl{j})=A^{\varepsilon}_j\) for
\(j>n\), and \(C^{\varepsilon}_{\ell}(S)=\Cyl(S)\) if \(\ell\ge\dim S\).
\end{lemma}

\begin{proof}
The functors \(F\) and \(\Cyl\) commute with colimits of globular sets of dimension at most \(q\), and \(\sk_{\ell}S\) is obtained
from \(\sk_{\ell-1}S\) by gluing one globe \(\gl{\ell}\) along \(\bd\gl{\ell}\) for each \(\ell\)-cell. For \(\ell=n\) this
says that \(\Cyl(\sk_nS)\) is obtained from \(F(\sk_{n-1}S)\) by gluing, for each \(n\)-cell, a copy of \(F(\gl{n+1})\) along
\(F(\bd\gl{n})\), of which \(e_{\varepsilon}\) identifies one face with the given \(n\)-cell of \(S\). This is \(F(H^{\varepsilon}(S))\) after amalgamation with
\(F(S)\). For \(\ell>n\), a map from \(C^{\varepsilon}_{\ell}(S)\) to an object \(Y\) consists of a map from
\(C^{\varepsilon}_{\ell-1}(S)\) to \(Y\) and, for each \(\ell\)-cell of \(S\), of a map \(\Cyl_{\ell}\to Y\) that is prescribed on
\(\Cyl(\bd\gl{\ell})\) and on the end \(e_{\varepsilon}\), that is, on \(A^{\varepsilon}_{\ell}\). The last two assertions are clear,
since \(\sk_{j-1}\gl{j}=\bd\gl{j}\) and \(\sk_{\ell}S=S\) for \(\ell\ge\dim S\).
\end{proof}

\begin{lemma}\label{lem:vi4-cylinder-contractible}
For \(n<j\le q\) and \(\varepsilon\in\{0,1\}\) the map \(A^{\varepsilon}_j\to\Cyl_j\) is a weak equivalence between contractible
objects. For every pasting scheme \(S\) of dimension at most \(q\) the object \(\Cyl(S)\) is contractible.
\end{lemma}

\begin{proof}
Let \(n<j\le q+1\), and suppose that \(A^{\varepsilon}_{\ell}\to\Cyl_{\ell}\) is a weak equivalence for \(n<\ell<j\). Let \(S\) be
a pasting scheme of dimension at most \(q\). By Lemma~\ref{lem:vi4-whisker}, \(C^{\varepsilon}_n(S)\) is contractible. By
Lemma~\ref{lem:vi4-cylinder-gluing}, \(C^{\varepsilon}_{\ell}(S)\) is obtained from \(C^{\varepsilon}_{\ell-1}(S)\) by finitely many pushouts of the
upper relative cellular map \(A^{\varepsilon}_{\ell}\to\Cyl_{\ell}\), and all objects are cellular. So
\(C^{\varepsilon}_{\ell}(S)\) is contractible for \(n\le\ell<j\), by Lemma~\ref{lem:vi4-upper}. If \(j\le q\), this applies to
\(S=\gl{j}\) and \(\ell=j-1\), and \(A^{\varepsilon}_j\) is contractible. As \(A^{\varepsilon}_j\to\Cyl_j\) is upper relative
cellular, it is bijective on cells of dimension at most \(n\), by Lemma~\ref{lem:vi4-cutoff}(b). So \(\Cyl_j\) is not empty and every
boundary of dimension at most \(n\) in it has a filler. Boundaries of dimension greater than \(n\) have fillers by the choice of
\(\Cyl_j\). So \(\Cyl_j\) is contractible, and \(A^{\varepsilon}_j\to\Cyl_j\) is a weak equivalence. This proves the first assertion
by induction on \(j\). Then we may take \(j=q+1\). It follows that \(\Cyl(S)=C^{\varepsilon}_{q}(S)\) is contractible.
\end{proof}

\subsection*{The path object}

For \(Y\in\cA_q\) let \(\cP Y\) be the globular set with \((\cP Y)_j=\Hom(\Cyl_j,Y)\) for \(j\le q\), and in which every
boundary of dimension greater than \(q\) has exactly one filler. For a globular set \(S\) of dimension at most \(q\) one has
\(\Glob(S,\cP Y)=\Hom(\Cyl(S),Y)\). Composition with \(e_0\) and \(e_1\) defines maps of globular sets \(p_0,p_1\colon\cP Y\to Y\).

\begin{lemma}\label{lem:vi4-path}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The globular sets \(\cP Y\) have structures of \(C\)-model such that \(p_0\) and \(p_1\) are maps of models, and such that
\(\cP Y\to\cP Y'\) is a map of models for every map \(Y\to Y'\) in \(\cA_q\).
\item The maps \(p_0\) and \(p_1\) are \(I\)-injective.
\item The map \((p_0,p_1)\colon\cP Y\to Y\times Y\) has the right lifting property with respect to
\(F(\sigma)\colon F(\gl{n})\to F(\gl{n+1})\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on \(r\) we construct structures of \(C_r\)-model with these properties. Let \(g\in G_r\) be a generator, let
\(\gamma=\gamma_g\colon\gl{j}\to S\) be the corresponding arrow, and let \(f^-,f^+\colon\gl{j-1}\rightrightarrows S\) be its
faces, which belong to \(C_r\). One has \(\dim S\le j\).

If \(j>q\), then \(\gamma\) acts on \(\cP Y\) by the unique fillers. If \(j<n\), then \(\Cyl(S)=F(S)\), so
\(\Glob(S,\cP Y)=\Glob(S,Y)\) and \((\cP Y)_j=Y_j\), and we let \(\gamma\) act as on \(Y\). In both cases the required properties are clear.

Let \(n\le j\le q\). The operations \(f^{\pm}\) on the globular sets \(\cP Y\) are maps
\(\Hom(\Cyl(S),Y)\to\Hom(\Cyl_{j-1},Y)\) that are natural in \(Y\). By Yoneda's lemma they are given by maps
\(\varphi^{\pm}\colon\Cyl_{j-1}\to\Cyl(S)\). As \(f^-\) and \(f^+\) are parallel, \(\varphi^-\) and \(\varphi^+\) define a map
\(\varphi\colon\Cyl(\bd\gl{j})\to\Cyl(S)\). On the other hand \(\gamma\) is a \(j\)-cell of \(F(S)\), that is, a map
\(\gamma\colon F(\gl{j})\to F(S)\). As \(p_0\) and \(p_1\) are maps of \(C_r\)-models, \(\varphi e_{\varepsilon}\) and
\(e_{\varepsilon}\gamma\) agree on \(F(\bd\gl{j})\), for \(\varepsilon=0,1\). So \(\varphi\), \(e_0\gamma\) and
\(e_1\gamma\) define a map \(A^{01}_j\to\Cyl(S)\). Since \(A^{01}_j\to\Cyl_j\) is relative cellular and \(\Cyl(S)\) is
contractible, this map extends to a map \(\Gamma\colon\Cyl_j\to\Cyl(S)\). We choose \(\Gamma\) and let \(\gamma\) act on
\(\cP Y\) by \(h\mapsto h\Gamma\), for \(h\in\Hom(\Cyl(S),Y)\). The faces are the prescribed ones, the operation is natural in \(Y\), and
\(p_{\varepsilon}(h\Gamma)=h\Gamma e_{\varepsilon}=(he_{\varepsilon})\gamma\), so \(p_{\varepsilon}\) commutes with it.

(b) For \(j>q\) all boundaries have unique fillers. For \(j\le q\), a map \(\bd\gl{j}\to\cP Y\) together with a \(j\)-cell of \(Y\) that fills its image under
\(p_{\varepsilon}\) is a map \(A^{\varepsilon}_j\to Y\), if we put \(A^{\varepsilon}_j=F(\gl{j})\) for \(j<n\). We have to extend it to
\(\Cyl_j\). This is possible because \(A^{\varepsilon}_j\to\Cyl_j\) has a retraction: for \(j<n\) it is the identity, for \(j=n\)
it is \(F(\sigma)\) or \(F(\tau)\) from \(F(\gl{n})\) to \(F(\gl{n+1})\), which has a retraction given by a unit, and for \(j>n\) one applies
Lemma~\ref{lem:vi4-upper}.

(c) We are given a map \(h\colon\Cyl_n=F(\gl{n+1})\to Y\), that is, an \((n+1)\)-cell \(h\colon x_0\to x_1\) of \(Y\), and two
\((n+1)\)-cells \(a_0\colon x_0\to y_0\) and \(a_1\colon x_1\to y_1\). We look for a map \(\Cyl_{n+1}\to Y\) that restricts to
\(h\) on the source \(\Cyl_n\) and to \(a_0,a_1\) on the ends. The cells \(h,a_0,a_1\) define a map \(F(B)\to Y\), where
\(B\) is the tree diagram of depth \(n\) with the single tree \(y_0\leftarrow x_0\to x_1\to y_1\). In
\(A^{01}_{n+1}\) there are the cells \(h\) and \(h'\colon y_0\to y_1\) of the cylinder on \(\bd\gl{n+1}\) and the two ends
\(a_0,a_1\). So \(A^{01}_{n+1}\) is obtained from \(F(B)\) by attaching the \((n+1)\)-cell \(h'\), and the composite \(F(B)\to A^{01}_{n+1}\to\Cyl_{n+1}\) is upper relative
cellular. Its source and its target are contractible by Lemmas~\ref{lem:vi4-tree} and~\ref{lem:vi4-cylinder-contractible}. So it has a retraction
by Lemma~\ref{lem:vi4-upper}, and \(F(B)\to Y\) extends to \(\Cyl_{n+1}\).
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:vi4-bounded-expansion}]
Let \(X\) be a cellular object of \(\cA_q\), let \(i\colon X\to X^+\) be the expansion at an \(n\)-cell of \(X\), and let
\(\rho\colon X^+\to X\) be the unit retraction. By Lemma~\ref{lem:vi4-path}(b) there is a map \(h\colon X\to\cP X\) with
\(p_0h=\id_X\). Put \(u=p_1h\colon X\to X\). The maps \(p_0,p_1\) are weak equivalences by Lemma~\ref{lem:vi4-I-J-injective}, so \(h\) and \(u\) are weak
equivalences. Consider the square
\[
\begin{tikzcd}[column sep=large]
X \arrow[r,"\cP(i)h"] \arrow[d,"i"'] & \cP X^+ \arrow[d,"{(p_0,p_1)}"]\\
X^+ \arrow[r,"{(\id,\,iu\rho)}"'] & X^+\times X^+ .
\end{tikzcd}
\]
It commutes, because \((p_0,p_1)\cP(i)h=(i,iu)\) and \(\rho i=\id\). As \(i\) is a pushout of
\(F(\gl{n})\to F(\gl{n+1})\), Lemma~\ref{lem:vi4-path}(c) gives a map \(k\colon X^+\to\cP X^+\) with \(p_0k=\id\) and
\(p_1k=iu\rho\). Hence \(k\) is a weak equivalence, and so is \(iu\rho\). The map \(iu\colon X\to X^+\) is a retract of
\(iu\rho\colon X^+\to X^+\), by means of \(i\colon X\to X^+\) and \(\rho\colon X^+\to X\) on the sources and of the identity on the
targets. So \(iu\) is a weak equivalence. As \(u\) is a weak equivalence, \(i\) is one. This proves
\(\mathsf{E}(q,n)\). By descending induction on \(n\), starting from Lemma~\ref{lem:vi4-cutoff-base}, \(\mathsf{E}(q,n)\) holds
for all \(0\le n\le q\), and Lemma~\ref{lem:vi4-cutoff-reduction} gives the theorem.
\end{proof}
\section{Elementary expansions: all coherators}\label{sec:vi4-transfer}

The proof of the last section used the bound on the arities in an essential way. If a coherator has, for instance, a
generator \(\gl{1}\to\gl{5}\), then attaching a \(5\)-cell to a model creates new \(1\)-cells, and Lemma~\ref{lem:vi4-cutoff}
fails. Neither the letter nor \cite{Maltsiniotis2010} excludes such generators. We now deduce the general case from the bounded
one, by comparing an arbitrary coherator with an enlargement of a bounded one.

\subsection*{From pasting schemes to all standard amalgams}

Let \(T\) be a \(\ThetaZero\)-theory. For standard amalgams \(K,L\) put
\[
  T^{\st}(K,L)=\Mod(T)\bigl(F_T(K),F_T(L)\bigr).
\]
Since \(T^{\st}(K,L)=\Glob(K,F_T(L))\), this is a \(\ThetaSt\)-theory. It contains \(T\) as the full subcategory formed by
the pasting schemes.

\begin{proposition}\label{prop:vi4-two-arities}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Restriction to \(T\) gives an equivalence over \(\Glob\). With the convention \(X(S)=\Glob(S,X)\) it is an isomorphism of categories \(\Mod(T^{\st})\cong\Mod(T)\).
\item If \(C\) is a coherator over \(\ThetaZero\) with the expansion property, then \(C^{\st}\) is a coherator over
\(\ThetaSt\) with the expansion property.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(X\) be a \(T\)-model. Then \(K\mapsto\Mod(T)(F_T(K),X)=\Glob(K,X)\) is a \(T^{\st}\)-model whose restriction to
\(T\) is \(X\). Conversely let \(Y\) be a \(T^{\st}\)-model and \(X\) its restriction to \(T\), so that
\(Y(K)=\Glob(K,X)\) for every \(K\). An element \(y\in Y(K)\) is a map of \(T^{\st}\)-models \(T^{\st}(-,K)\to Y\), and its
restriction to \(T\) is a map of \(T\)-models \(F_T(K)\to X\) that extends \(y\colon K\to X\). There is only one such map.
Evaluating it at an arrow \(f\colon\gl{j}\to K\) of \(T^{\st}\), which is a \(j\)-cell of \(F_T(K)\), one sees that the action
of \(f\) on \(Y\) is the one defined by \(X\). So \(Y\) is determined by \(X\), and the same argument applies to maps.

(b) By (a), \(F_{C^{\st}}(K)\) corresponds to \(F_C(K)\) for every globular set \(K\). It is contractible for every standard
amalgam \(K\) by Lemma~\ref{lem:vi4-expansion-consequences}(d), so \(C^{\st}\) is a contractible theory. The two categories of
models have the same cellular models and the same weak equivalences, so \(C^{\st}\) has the expansion property.

It remains to see that \(C^{\st}\) is cellular. A theory \(T'\) is determined by its category of models over \(\Glob\), because
\(T'(K,L)=\Mod(T')(F_{T'}(K),F_{T'}(L))\). Let \((C_r)\) be a tower for \(C\), \(C_{r+1}=C_r[G_r]\). By~(a),
\((\ThetaZero)^{\st}=\ThetaSt\). The generators in \(G_r\) are also generators over \((C_r)^{\st}\), because their arities are
standard amalgams and \(F_{(C_r)^{\st}}(S_g)=F_{C_r}(S_g)\). By Lemma~\ref{lem:vi4-structures} a structure of model of
\((C_r)^{\st}[G_r]\) on a globular set is the same thing as a structure of \(C_r[G_r]\)-model, so
\((C_r)^{\st}[G_r]=(C_{r+1})^{\st}\). Likewise a structure of model of \(\colim_r(C_r)^{\st}\) is a compatible family of
structures of \(C_r\)-model, that is, a structure of \(C\)-model. So \(C^{\st}\) is the colimit of the tower
\(((C_r)^{\st})\).
\end{proof}

\sourcecredit{The construction \(T\mapsto T^{\st}\) is that of a theory with more arities for the same models; compare \cite[Section~2]{Bourke2020}. The statement on the amalgams of the letter is ours.}

\subsection*{The transfer}

\begin{theorem}\label{thm:vi4-transfer}
Every coherator over \(\ThetaZero\), and every coherator over \(\ThetaSt\), has the expansion property.
\end{theorem}

\begin{proof}
There is a coherator \(V_0\) over \(\Ar\) with the expansion property. For \(\Ar=\ThetaZero\) we take a bounded coherator. It exists:
modify recipe~(1) of Proposition~\ref{prop:vi4-recipes} by using only the pairs of parallel arrows
\(\gl{j-1}\rightrightarrows S\) with \(\dim S\le j\). It has the expansion property by Theorem~\ref{thm:vi4-bounded-expansion}.
For \(\Ar=\ThetaSt\) we take the theory \((V_0)^{\st}\) of Proposition~\ref{prop:vi4-two-arities}. Let \(C\) be any coherator over
\(\Ar\), with tower \((C_r)\) and \(C_{r+1}=C_r[G_r]\).

\emph{Step 1: a coherator \(V\) under \(V_0\) and a map \(a\colon C\to V\).} We construct a sequence of theories \(V_0\to V_1\to\cdots\) and
compatible maps of theories \(a_r\colon C_r\to V_r\). Let \(a_0\) be the canonical map \(\Ar\to V_0\). Suppose that \(V_r\) and \(a_r\)
are constructed and that \(V_r\) is contractible. Let \(g\in G_r\), and let \(j\) be the dimension of
\(\gamma_g\colon\gl{j}\to S_g\). The pair \((a_r(f_g^-),a_r(f_g^+))\) has a filler
\(\theta^0_g\colon\gl{j}\to S_g\) in \(V_r\). We choose one, and let \(V_{r+1}\) be obtained from \(V_r\) by adding, for every
\(g\in G_r\), a generator of type~(J) at \(\theta^0_g\). So \(V_{r+1}\) contains a new arrow
\(\theta_g\colon\gl{j}\to S_g\) parallel to \(\theta^0_g\) and a new filler \(H_g\) of the pair \((\theta^0_g,\theta_g)\). As \(\theta_g\)
fills the pair \((a_r(f_g^-),a_r(f_g^+))\), the map \(C_r\to V_r\to V_{r+1}\) extends to \(a_{r+1}\colon C_{r+1}\to V_{r+1}\) with
\(a_{r+1}(\gamma_g)=\theta_g\).

We have to show that \(V_{r+1}\) is contractible. Let \(S\) be an arity. By
Proposition~\ref{prop:vi4-restriction-tower}(a), applied to the initial model and to \(\varnothing\to F_{V_0}(S)\), the
\(V_0\)-model underlying \(F_{V_{r+1}}(S)\) is obtained from \(F_{V_0}(S)\) by a relative \(J\)-cellular map. This map is a weak equivalence by
Lemma~\ref{lem:vi4-expansion-consequences}(a), and \(F_{V_0}(S)\) is contractible. So \(F_{V_{r+1}}(S)\) is contractible.

Let \(V=\colim_rV_r\) and \(a=\colim_ra_r\colon C\to V\). By the same argument \(V\) is contractible, and it is cellular by
Lemma~\ref{lem:vi4-cellular-stable}. So \(V\) is a coherator.

\emph{Step 2: \(V\) has the expansion property.} Let \(c\colon V_0\to V\) be the canonical map, let \(X\) be a cellular
\(V\)-model, and let \(X\to X^+\) be its expansion at a cell \(x\). By Proposition~\ref{prop:vi4-restriction-tower}(a), the map
\(c^*X\to c^*X^+\) is the composite of the expansion of \(c^*X\) at \(x\) and of a relative \(J\)-cellular map. By
Proposition~\ref{prop:vi4-restriction-tower}(b), \(c^*X\) is cellular. So \(c^*X\to c^*X^+\) is a weak equivalence by
Lemma~\ref{lem:vi4-expansion-consequences}(a) for \(V_0\), and \(X\to X^+\) is a weak equivalence, since \(c^*\) does not change the
underlying globular sets.

\emph{Step 3: a map \(\rho\colon V\to C\) with \(\rho a=\id_C\).} Let \(\rho_0\colon V_0\to C\) be any map of theories; it exists by
Proposition~\ref{prop:vi4-weakly-initial}. Suppose that \(\rho_r\colon V_r\to C\) is constructed, and that \(\rho_ra_r\) is the
canonical map \(C_r\to C\). For \(g\in G_r\) the arrows \(\rho_r(\theta^0_g)\) and \(\gamma_g\) of \(C\) both fill the pair
\((f_g^-,f_g^+)\), so they are parallel, and they have a filler \(H'_g\) in \(C\). We extend \(\rho_r\) to \(V_{r+1}\) by
\(\theta_g\mapsto\gamma_g\) and \(H_g\mapsto H'_g\). Then \(\rho_{r+1}a_{r+1}(\gamma_g)=\gamma_g\), as required. Let
\(\rho=\colim_r\rho_r\).

\emph{Step 4: conclusion.} Let \(X\) be a cellular \(C\)-model and \(X\to X^+\) its expansion at a cell \(x\). As \(a_!\)
preserves colimits and \(a_!F_C=F_V\), the model \(a_!X\) is cellular, and \(a_!X\to a_!X^+\) is its expansion at the image of
\(x\). It is a weak equivalence by Step~2. For every \(C\)-model \(Y\) one has \(a^*\rho^*Y=Y\). Let
\(\varepsilon_Y\colon a_!Y\to\rho^*Y\) be the map that is adjoint to the identity of \(Y=a^*\rho^*Y\). The composite of the unit
\(Y\to a^*a_!Y\) and of \(a^*(\varepsilon_Y)\colon a^*a_!Y\to Y\) is the identity, and both maps are natural in \(Y\). So
\(X\to X^+\) is a retract of \(a^*a_!X\to a^*a_!X^+\), and it is a weak equivalence by Proposition~\ref{prop:vi4-W}(a).
\end{proof}

\sourcecredit{We use OpenAI's theorem \cite[Theorem~1.1]{OpenAI2026HH}, Theorem~\ref{thm:vi4-bounded-expansion} above, for \(V_0\) over \(\ThetaZero\). The passage to standard amalgams and the retract argument for arbitrary \(C\) are ours.}

From now on Lemma~\ref{lem:vi4-expansion-consequences} can be applied to every coherator. In particular \(F_C(K)\) is
contractible for every coherator \(C\) over \(\ThetaZero\) and every standard amalgam \(K\) in the sense of the letter. So an
\(\infty\)-groupoid whose operations are indexed by pasting schemes has all the operations of the letter as well.
\section{The homotopy theory of weak \texorpdfstring{\(\infty\)}{infinity}-groupoids}\label{sec:vi4-semimodel}

In the letter (cote~134-2, scan~19) Grothendieck expects \(\infty\)-groupoids to model the ordinary homotopy category even as he leaves their definition open. This section gives what is proved in this direction.

Let \(C\) be a coherator over \(\Ar\). In \(\Mod(C)\) a \emph{fibration} is a \(J\)-injective map, a \emph{trivial fibration} is an
\(I\)-injective map, and a \emph{cofibration} is a retract of a relative cellular map. By the small object argument the
cofibrations are the maps that have the left lifting property with respect to the trivial fibrations. A model \(X\) is
\emph{cofibrant} if \(\varnothing\to X\) is a cofibration. A \emph{trivial cofibration} is a cofibration that is a weak
equivalence.

\begin{theorem}\label{thm:vi4-semimodel}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Weak equivalences satisfy the two-out-of-three property, and the classes of weak equivalences, fibrations, trivial fibrations and
cofibrations are stable under retracts. Every object of \(\Mod(C)\) is fibrant.
\item The trivial fibrations are the fibrations that are weak equivalences.
\item Every map is the composite of a cofibration and of a trivial fibration. Every map with cofibrant source is the composite of a trivial
cofibration and of a fibration. Both factorizations can be chosen functorially.
\item Cofibrations have the left lifting property with respect to trivial fibrations. Trivial cofibrations with cofibrant source have
the left lifting property with respect to fibrations.
\item If \(X\to Z\) is a trivial cofibration with cofibrant source and \(X\to X'\) is a map with cofibrant target, then
\(X'\to X'\amalg_XZ\) is a trivial cofibration.
\end{enumerate}
In other words, \(\Mod(C)\) is a cofibrantly generated left semi-model category all of whose objects are fibrant.
\end{theorem}

\sourcecredit{Henry deduced this structure from the expansion property \cite[5.3.5]{Henry2016}, for the coherators of
\cite{Ara2013Homotopy}. Semi-model categories are defined in \cite[1.3.1]{Henry2016}, after Spitzweck. Henry calls a cofibration which is a weak equivalence an \emph{acyclic} cofibration. His trivial cofibrations are defined by lifting against all fibrations. The two conditions agree for a cofibration with cofibrant source. For~(c) we use Theorem~\ref{thm:vi4-transfer} to apply Lemma~\ref{lem:vi4-expansion-consequences} without an arity bound.}

\begin{proof}
(a) follows from Proposition~\ref{prop:vi4-W} and from the definitions, and the last assertion holds because of the units. (b) is
Lemma~\ref{lem:vi4-I-J-injective}.

(c) The small object argument gives the first factorization, and it gives a factorization of every map \(X\to Y\) into a
relative \(J\)-cellular map \(j\colon X\to Z\) and a fibration. We have to show that \(j\) is a weak equivalence if \(X\) is
cofibrant. Let \(p\colon\widetilde X\to X\) be a trivial fibration with \(\widetilde X\) cellular. As \(X\) is cofibrant, \(p\) has a section
\(s\). The pushout \(\widetilde\jmath\colon\widetilde X\to\widetilde X\amalg_{s,X}Z\) of \(j\) is relative \(J\)-cellular with cellular source,
so it is a weak equivalence by Lemma~\ref{lem:vi4-expansion-consequences}(a). The maps \(X\xrightarrow{s}\widetilde X\xrightarrow{p}X\) and
\(Z\to\widetilde X\amalg_{s,X}Z\xrightarrow{(jp,\id)}Z\) show that \(j\) is a retract of \(\widetilde\jmath\). So \(j\) is a weak
equivalence.

(d) The first assertion is clear. Let \(f\colon X\to Y\) be a trivial cofibration with \(X\) cofibrant, and write \(f=pj\) with \(j\) relative
\(J\)-cellular and \(p\) a fibration. By (c) and two-out-of-three \(p\) is a trivial fibration. So \(f\) has the left lifting property
with respect to \(p\), hence it is a retract of \(j\) under \(X\), and it has the left lifting property with respect to
fibrations.

(e) By (d), \(X'\to X'\amalg_XZ\) is a cofibration that has the left lifting property with respect to fibrations. Factor it as in~(c),
\(X'\to Z'\to X'\amalg_XZ\). It is a retract of \(X'\to Z'\), so it is a weak equivalence.
\end{proof}

In fact \(\Mod(C)\) is a closed model category: relative \(J\)-cellular maps are weak equivalences also when their source is not cofibrant. This will be proved in Theorem~\ref{thm:vi4-model-category}, with the help of the results that come before it. Until then Theorem~\ref{thm:vi4-semimodel} is enough. In order to treat
\(\infty\)-groupoids and spaces at the same time we use the following terminology. A \emph{semi-model category with fibrant
objects} is a category \(\cM\) with small limits and colimits and with three classes of maps, the weak equivalences, the fibrations
and the cofibrations, for which the assertions of Theorem~\ref{thm:vi4-semimodel} hold, where a fibration or a cofibration is called trivial if it is
a weak equivalence. Every model category with functorial factorizations in which all objects are fibrant is an example. We shall
use the category \(\Top\) of topological spaces with the model structure of Quillen, and the category \(\AlgKan\) of algebraic
Kan complexes \cite[Theorem~3.2]{Nikolaus2011}. We write \(\Ho(\cM)\) for the localization of \(\cM\) by its weak
equivalences. A trivial fibration \(QX\to X\) with \(QX\) cofibrant, chosen functorially, is called a \emph{cofibrant
replacement} of~\(X\).

\begin{lemma}\label{lem:vi4-ken-brown}
Let \(\cM\) be a semi-model category with fibrant objects, and let \(R\colon\cM\to\mathcal{N}\) be a functor to a category with a
class \(\cW_{\mathcal{N}}\) of maps that satisfies two-out-of-three, contains the identities and is stable under retracts. If \(R\) sends trivial
fibrations into \(\cW_{\mathcal{N}}\), then it sends all weak equivalences into \(\cW_{\mathcal{N}}\).
\end{lemma}

\begin{proof}
Let \(f\colon X\to Y\) be a weak equivalence. Choose a trivial fibration \(u\colon X'\to X\) with \(X'\) cofibrant, and write
\(fu=pj\) with \(j\colon X'\to Z\) a trivial cofibration and \(p\) a fibration. Then \(p\) is a trivial fibration. As
\(R(f)R(u)=R(p)R(j)\), it is enough to show that \(R(j)\in\cW_{\mathcal{N}}\).

First observe that the cofibrations are exactly the maps with the left lifting property against trivial fibrations. For the converse use the first factorization in~(c) and take a retract. Thus cofibrations are closed under composition and pushout. In particular \(Z\) is cofibrant.

The object \(X'\) is fibrant, so \(j\) has a retraction \(r\colon Z\to X'\). Factor the diagonal as a trivial cofibration \(c\colon Z\to PZ\) followed by a fibration \((p_0,p_1)\colon PZ\to Z\times Z\). To lift against \(p_i\) a trivial cofibration with cofibrant source, first extend the other coordinate using fibrancy of \(Z\), then lift against the pair. Since \(PZ\) is cofibrant, we can factor \(p_i\) itself by the second factorization in~(c). The lifting just proved exhibits \(p_i\) as a retract of that fibration. Thus both projections are fibrations, and they are weak equivalences because \(p_0c=p_1c=\id\). In the square
\[
\begin{tikzcd}
X' \arrow[r,"cj"] \arrow[d,"j"'] & PZ \arrow[d,"{(p_0,p_1)}"]\\
Z \arrow[r,"{(jr,\,\id)}"'] & Z\times Z
\end{tikzcd}
\]
there is a map \(h\colon Z\to PZ\) with \(p_0h=jr\) and \(p_1h=\id\). Since \(R(p_0),R(p_1)\in\cW_{\mathcal{N}}\), we get first
\(R(h)\in\cW_{\mathcal{N}}\) and then \(R(jr)\in\cW_{\mathcal{N}}\). Finally \(j\) is a retract of \(jr\), by the maps \(j\colon X'\to Z\)
and \(r\colon Z\to X'\) on the sources and the identity of \(Z\) on the targets. So \(R(j)\in\cW_{\mathcal{N}}\).
\end{proof}

\sourcecredit{For model categories this is K.~S. Brown's lemma \cite[Lemma~1.1.12]{Hovey1999}, \cite{KBrown1973}.}

\begin{lemma}\label{lem:vi4-derived-adjunction}
Let \(\cM\) and \(\cM'\) be semi-model categories with fibrant objects, and let \(L\colon\cM\to\cM'\) be left adjoint to
\(R\colon\cM'\to\cM\). Suppose that \(L\) sends cofibrations to cofibrations, and trivial cofibrations with cofibrant source to
weak equivalences. Then \(R\) preserves trivial fibrations and weak equivalences, and \(L\) preserves weak equivalences between
cofibrant objects. The functor \(\Ho(\cM)\to\Ho(\cM')\) induced by \(X\mapsto L(QX)\) is left adjoint to the functor
\(\Ho(\cM')\to\Ho(\cM)\) induced by \(R\).
\end{lemma}

\begin{proof}
A map with the right lifting property with respect to cofibrations is a retract of the trivial fibration in its first factorization, so the
trivial fibrations are characterized by this lifting property, and \(R\) preserves them. By Lemma~\ref{lem:vi4-ken-brown} it preserves weak
equivalences. Let \(f\colon X\to Y\) be a weak equivalence between cofibrant objects. Factor
\((f,\id)\colon X\amalg Y\to Y\) into a cofibration \((i_0,i_1)\colon X\amalg Y\to Z\) and a trivial fibration \(p\). Then \(i_0\) and \(i_1\) are
trivial cofibrations with cofibrant source. So \(L(i_0)\) and \(L(i_1)\) are weak equivalences, and by two-out-of-three so are \(L(p)\) and
\(L(f)=L(p)L(i_0)\).

Let \(q_X\colon QX\to X\) be the cofibrant replacement, and let \(\eta\) and \(\varepsilon\) be the unit and the counit of the given
adjunction. Let \(\cM_c\) be the category of cofibrant objects of \(\cM\). Its inclusion into \(\cM\) and \(Q\) induce inverse equivalences between
\(\cM_c[\cW^{-1}]\) and \(\Ho(\cM)\). So it suffices to show that the functor from \(\cM_c[\cW^{-1}]\) to \(\Ho(\cM')\) induced by \(L\) is left
adjoint to the functor induced by \(QR\). For \(X\in\cM_c\) and \(Y\in\cM'\) put
\[
  \bar\eta_X=Q(\eta_X)\,q_X^{-1}\colon X\to QRLX,\qquad \bar\varepsilon_Y=\varepsilon_Y\,L(q_{RY})\colon LQRY\to Y .
\]
Since \(q\) is natural, \(L(q_{RLX})\,LQ(\eta_X)=L(\eta_X)\,L(q_X)\), and therefore
\(\bar\varepsilon_{LX}L(\bar\eta_X)=\varepsilon_{LX}L(\eta_X)L(q_X)L(q_X)^{-1}=\id\). In the same way
\(R(\bar\varepsilon_Y)\eta_{QRY}=R(\varepsilon_Y)\eta_{RY}q_{RY}=q_{RY}\), so
\(QR(\bar\varepsilon_Y)\bar\eta_{QRY}=Q(q_{RY})\,q_{QRY}^{-1}\). This is the identity, because \(q_{RY}Q(q_{RY})=q_{RY}q_{QRY}\) and \(q_{RY}\) is
invertible in \(\Ho(\cM)\).
\end{proof}

\sourcecredit{For model categories this is the derived adjunction of a Quillen adjunction \cite[Lemma~1.3.10]{Hovey1999}, \cite{Quillen1967}.}

\subsection*{Could the cofibrations be the monomorphisms?}

In March 1983 Grothendieck proposes to take the maps that become weak equivalences under topological realization as weak equivalences, and the monomorphisms as cofibrations. He expects a closed model structure on the category of \(\infty\)-groupoids and hopes for the same for \(n\)-groupoids, \(n\ge1\) \cite[scan~14]{GrothCote134-3}. He also mentions a further notion of \(n\)-stack still to be defined. For the models of a coherator there is an obstruction independent of the choice of weak equivalences.

\begin{proposition}\label{prop:vi4-mono-cofibrations}
Let \(C\) be a coherator, and let \(\cM\) be the category \(\Mod(C)\) or, for some \(n\ge1\), its full subcategory of the \(n\)-groupoids of type \(C\) (Definition~\textup{\ref{def:vi4-n-groupoid}}). There is no closed model structure on \(\cM\) in which the cofibrations are the monomorphisms.
\end{proposition}

\begin{proof}
In a closed model category cofibrations are stable under amalgamated sums. So it is enough to find a monomorphism \(A\to B\) and a morphism \(A\to A'\) in \(\cM\) such that \(A'\to A'\amalg_AB\) is not a monomorphism. The monomorphisms of \(\cM\) are the morphisms that are injective on cells. Indeed, pullbacks are computed on cells, also in the truncated case since the condition on fillers is preserved by limits. A map is a monomorphism precisely when its diagonal into its pullback along itself is an isomorphism.

The \(1\)-groupoids of type \(C\) are the groupoids. For \(n=1\) let \(B\) be the alternating group of degree~\(5\), let \(A\) be the alternating group of degree~\(4\), and let \(A'\) be the quotient of \(A\) by its normal subgroup \(V\) with four elements. We consider these groups as groupoids with one object. In \(A'\amalg_AB\) the image of \(V\) is trivial. So the image of \(B\) is trivial, because \(B\) is a simple group, and the image of \(A'\) is trivial, because \(A\to A'\) is surjective. But \(A'\) has three elements.

In the other cases we use models with one \(0\)-cell in which the operations on the \(1\)-cells are as arbitrary as possible. Let \(G\) be the set of the generators \(g\) of \(C\) that add an arrow \(\gl{1}\to S_g\), and for \(g\in G\) let \(E_g\) be the set of the \(1\)-cells of \(S_g\). Let \(M\) be a set, and for every \(g\in G\) let \(\omega_g\) be a map that assigns an element of \(M\) to every map \(E_g\to M\). Consider the globular set with one \(0\)-cell, with the elements of \(M\) as \(1\)-cells, and with exactly one \((j+1)\)-cell from \(x\) to \(y\) for all \(j\ge1\) and all parallel \(j\)-cells \(x\) and \(y\). In it a diagram of shape \(S_g\) is the same thing as a map \(E_g\to M\). By Lemma~\ref{lem:vi4-structures}, applied to the steps of a tower for \(C\), there is exactly one structure of \(C\)-model on it in which every \(g\in G\) operates by \(\omega_g\), because all other generators have only one possible value. We denote this model by \([M,\omega]\). It is an \(n\)-groupoid for all \(n\ge2\). A map \(M\to M'\) that commutes with the operations \(\omega_g\) and \(\omega'_g\) defines a morphism from \([M,\omega]\) to \([M',\omega']\).

There is a generator \(g_0\in G\) for which \(E_{g_0}\) has at least two elements. To see this, consider the globular set with the \(0\)-cells \(0\), \(1\) and \(2\), with one \(1\)-cell from \(i\) to \(j\) if \(|i-j|\le1\), and with exactly one \((j+1)\)-cell between two parallel \(j\)-cells for \(j\ge1\). An arity is connected. If all sets \(E_g\) had at most one element, then the \(0\)-cells of a diagram of shape \(S_g\) with \(g\in G\) would all belong to \(\{0,1\}\) or all to \(\{1,2\}\), and any two of them would be joined by a \(1\)-cell. The two ends of a new \(1\)-cell are \(0\)-cells of the diagram, so one could again choose values for all generators and would obtain a \(C\)-model. But in a \(C\)-model the \(1\)-cells from \(0\) to \(1\) and from \(1\) to \(2\) have a composite.

Let \(u\) be an element of \(E_{g_0}\). Let \(M=\{a,a',c,c'\}\) be a set with four elements, and let all operations on \(M\) be constant with the value \(c\). They are compatible with the map from \(M\) to \(M'=\{a,c,c'\}\) that sends \(a'\) to \(a\). On \(N=M\cup\{b\}\) let all operations be constant with the value \(c\), with one exception: we let \(\omega_{g_0}(y)=c'\) for the map \(y\) with \(y(u)=b\) and \(y(w)=a'\) for all \(w\ne u\). Let \(A\), \(A'\) and \(B\) be the models that are defined by \(M\), \(M'\) and \(N\). Then \(A\) is a submodel of \(B\). Let \(y_1\) be the map with \(y_1(u)=b\) and \(y_1(w)=a\) for \(w\ne u\).

Let \(f\colon B\to Y\) be the map into the amalgamated sum. Then \(f(a)=f(a')\). To compare the images of the two \emph{diagrams}, write \([x,z]\) for the unique \(2\)-cell of \(B\) from \(x\) to \(z\). All four \([x,z]\) for \(x,z\in\{a,a'\}\) have the same image, since they belong to \(A\) and coincide in \(A'\). For the mixed pairs use the vertical composites in \(B\)
\[
 [b,a']=[a,a']\circ[b,a],\qquad
 [a',b]=[a,b]\circ[a',a].
\]
Both equations hold by uniqueness, also with \(a\) in place of \(a'\). Applying \(f\) gives the same two images in either case. All higher cells in \(B\) are iterated units on \(2\)-cells. Hence \(f(y)=f(y_1)\) on every cell of \(S_{g_0}\). This uses no uniqueness of fillers in \(Y\).

It follows that \(c'=\omega_{g_0}(y)\) and \(c=\omega_{g_0}(y_1)\) have the same image. But in \(A'\) the \(1\)-cells \(c\) and \(c'\) are different.
\end{proof}

\sourcecredit{Claude Opus 5.6 (max) gave the two examples. Codex (OpenAI GPT-6.3 Astra, Ultra) supplied the comparison on mixed \(2\)-cells.}

For a different example see Theorem~\ref{thm:vi4-no-transfer}(a) below and \cite[Theorem~10.1(a), pp.~23--24]{Coherators2026}. The four models in that pushout are already \(2\)-groupoids. Since the subcategory of \(n\)-groupoids is full, the same pushout works there for every \(n\ge2\).

One could ask for less, namely for a closed model structure on \(\Mod(C)\) in which the monomorphisms are among the cofibrations. Maltsiniotis conjectured that there is one whose weak equivalences and fibrations are those of the presheaves on \(C\). Theorem~\ref{thm:vi4-no-transfer}(b) excludes that transfer, using \hyperlink{viaboundedinput}{bounded expansion}.

For groupoids there is a well-known closed model structure in which the weak equivalences are the equivalences of categories. Its cofibrations are the functors that are injective on objects; they need not be injective on arrows \cite[Theorem~2.1]{Hollander2008}. The quotient \(A\to A'\) above is an example of such a cofibration.
\section{The fundamental \texorpdfstring{\(\infty\)}{infinity}-groupoid}\label{sec:vi4-fundamental}

\subsection*{Disks in a semi-model category}

The letter remarks that the construction of the fundamental \(\infty\)-groupoid of a space should work in an arbitrary model category (cote~134-2, scan~19), and scans~33--34 describe how: one replaces the disks by a sequence of objects \(D_i\) that
are fibrant and trivial, and such that the maps of the spheres \(S_i\) to \(D_{i+1}\) are cofibrant. Let \(\cM\) be a semi-model category with fibrant objects.

\begin{definition}\label{def:vi4-disks}
A \emph{system of disks} in \(\cM\) is a functor \(E\colon\GG\to\cM\), \(\gl{j}\mapsto E_j\), with the following two
properties. For a finite globular set \(K\) put \(E(K)=\colim_{(\gl{j}\to K)}E_j\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The maps \(E(\bd\gl{j})\to E_j\) are cofibrations for all \(j\ge0\).
\item For all \(j\ge0\) the map from \(E_j\) to the final object is a weak equivalence.
\end{enumerate}
Let \(C\) be an \(\Ar\)-theory. An \emph{extension} of \(E\) to \(C\) is a functor \(C\to\cM\), again denoted by \(E\), whose restriction to
\(\Ar\) is \(S\mapsto E(S)\).
\end{definition}

\sourcecredit{Scan~34 allows \(D_0\) to be the final object or any fibrant weakly contractible object. We require in addition that \(\varnothing\to E_0\) be a cofibration. For the class \(\ThetaZero\) it is the notion of a cofibrant and weakly contractible functor of \cite[5.8]{Ara2013Homotopy}.}

An object for which the map to the final object is a weak equivalence is called \emph{weakly contractible}. Since all objects
of \(\cM\) are fibrant, this map is then a trivial fibration. In \(\Top\) the disks \(D^j\) of
Section~\ref{sec:vi4-standard} form a system of disks, with \(E(K)=|K|\).

The extra condition matters even when all objects are fibrant. In algebraic Kan complexes the point is not cofibrant, as Nikolaus observes after \cite[Theorem~3.2]{Nikolaus2011}. Indeed, take the nerve of the groupoid with two objects and exactly one arrow between each ordered pair. For each horn of dimension one choose the edge to or from the other vertex. Higher horns have unique fillers. The map to the point is a trivial fibration, since the nerve is Kan and contractible. A section would have to preserve the chosen edges, yet the chosen edge of the point is degenerate. This explains the choice of the free algebraic Kan complex on a vertex below.

\begin{lemma}\label{lem:vi4-disks}
Let \(E\) be a system of disks in \(\cM\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(K\subset L\) are finite globular sets, then \(E(K)\to E(L)\) is a cofibration. In particular \(E(K)\) is cofibrant.
\item For every arity \(S\) the object \(E(S)\) is weakly contractible.
\item The category \(\cE\) with the arities as objects and \(\cE(S,L)=\cM(E(S),E(L))\) is a contractible \(\Ar\)-theory. So
\(E\) has an extension to every cellular \(\Ar\)-theory.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One obtains \(L\) from \(K\) by attaching globes along their boundaries, and \(E\) preserves these pushouts.

(b) Each of the two maps \(E_j\rightrightarrows E_{j+1}\) is the composite of
\(E_j\to E(\bd\gl{j+1})=E_j\amalg_{E(\bd\gl{j})}E_j\) and of \(E(\bd\gl{j+1})\to E_{j+1}\). So it is a cofibration between cofibrant weakly contractible
objects, and it is a trivial cofibration. An arity is obtained from \(\gl{0}\) by elementary expansions, so \(E_0\to E(S)\) is a composite of
pushouts of such maps. It is a trivial cofibration by Theorem~\ref{thm:vi4-semimodel}(e), and \(E(S)\) is weakly contractible.

(c) As \(E(S)\) is a colimit, \(\cE\) is a theory. A pair of parallel arrows \(\gl{j}\rightrightarrows S\) of \(\cE\) is a map
\(E(\bd\gl{j+1})\to E(S)\). It extends to \(E_{j+1}\), because \(E(\bd\gl{j+1})\to E_{j+1}\) is a cofibration and \(E(S)\) is weakly
contractible. The last assertion follows from Proposition~\ref{prop:vi4-weakly-initial}.
\end{proof}

\sourcecredit{For cofibrant and weakly contractible disks in a model category in which all objects are fibrant, (b) and~(c) are
\cite[5.11, 5.12]{Ara2013Homotopy}.}

Let now \(C\) be a coherator over \(\Ar\), and let \(E\colon C\to\cM\) be an extension of a system of disks; we say for short that \(E\) is
an \emph{extension of \(C\) in \(\cM\)}. For an object \(Y\) of \(\cM\) the functor
\[
  N_E(Y)\colon S\longmapsto\cM(E(S),Y)
\]
is a \(C\)-model, because \(E(S)\) is the colimit of the \(E_j\) over the cells of \(S\). It is the \emph{fundamental
\(\infty\)-groupoid} of \(Y\) with respect to \(E\); its \(j\)-cells are the maps \(E_j\to Y\). In the case of the disks in \(\Top\) we
write \(\Pi_{\infty}(Y)\). The functor \(N_E\colon\cM\to\Mod(C)\) has the left adjoint
\[
  X\longmapsto|X|_E=\colim_{(F_C(S)\to X)}E(S),
\]
which satisfies \(|F_C(K)|_E=E(K)\) for every finite globular set \(K\).

\begin{proposition}\label{prop:vi4-fundamental}
Let \(E\) be an extension of \(C\) in \(\cM\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(N_E\) preserves fibrations, trivial fibrations and weak equivalences.
\item The functor \(|\cdot|_E\) preserves cofibrations, trivial cofibrations with cofibrant source, and weak equivalences between cofibrant
models.
\item \(\Ho(N_E)\colon\Ho(\cM)\to\Ho(\Mod(C))\) is right adjoint to the functor induced by \(X\mapsto|QX|_E\).
\end{enumerate}
\end{proposition}

\begin{proof}
By adjunction, \(|\cdot|_E\) sends the maps \(F_C(\bd\gl{j})\to F_C(\gl{j})\) to the cofibrations \(E(\bd\gl{j})\to E_j\), so it
preserves cofibrations. It sends the maps in \(J_C\) to the trivial cofibrations \(E_j\to E_{j+1}\), whose source is cofibrant. These
have the left lifting property with respect to fibrations, so \(N_E\) preserves fibrations. A trivial cofibration with cofibrant source in \(\Mod(C)\) has the left lifting
property with respect to fibrations, hence its image has the same property, and it is a trivial cofibration, as in the proof of
Theorem~\ref{thm:vi4-semimodel}(e). The rest is Lemma~\ref{lem:vi4-derived-adjunction}.
\end{proof}

\sourcecredit{That \(N_E\) preserves weak equivalences is \cite[Corollary~8.10]{Ara2013Homotopy} for \(\Ar=\ThetaZero\) and a model category. The proof of the derived adjunction here uses \hyperlink{viaboundedinput}{bounded expansion} through the semi-model structure on \(\Mod(C)\).}

For a space \(Y\) the homotopy groups of \(\Pi_{\infty}(Y)\) are those of \(Y\). Two parallel \(j\)-cells are maps \(x,y\colon D^j\rightrightarrows Y\) that agree on the
boundary sphere, and a cell \(x\to y\) is a homotopy from \(x\) to \(y\) relative to the boundary. The iterated units of a point \(y\) are constant maps. The composition of
\(n\)-cells is given by a map \(D^n\to|P_n|=D^n\amalg_{D^{n-1}}D^n\) that is prescribed on the boundary. As \(|P_n|\) is contractible, any two such maps are homotopic
relative to the boundary, so one obtains the usual composition of homotopy classes, and \(\pi_n(\Pi_{\infty}(Y),y)=\pi_n(Y,y)\). In particular a continuous map \(f\) is a weak
equivalence if and only if \(\Pi_{\infty}(f)\) is one. These statements are due to Ara, who proves the first one for all model categories in which every object is fibrant \cite[Theorem~8.7, Corollary~8.11]{Ara2013Homotopy}.

\subsection*{Uniqueness}

The functor \(N_E\) depends on the disks and on the choices made for the generators of \(C\), and the letter anticipates many nonisomorphic functors and asks in what sense they could still be equivalent (scan~21). Maltsiniotis conjectures that the dependence is inessential \cite[2.6]{Maltsiniotis2010}. Note~(17) of the letter asks, for a
general category in place of \(\Top\), for a uniqueness statement that makes the functors to the homotopy category canonically isomorphic. Two choices can be compared,
two comparisons can be compared, and so on. The theorem below treats all these levels at the same time: the choices form a contractible space.

In this subsection \(C\) and \(\cM\) are fixed, and ``extension'' means an extension of \(C\) in \(\cM\). A map of extensions is a natural transformation of functors on \(C\).

\begin{definition}\label{def:vi4-simplex-of-extensions}
Let \(n\ge0\), and let \(P\) be a set of non-empty subsets of \(\{0,\ldots,n\}\) that contains with a set all its non-empty subsets. A
\emph{\(P\)-family} is a functor \(A\mapsto E^A\) from the ordered set \(P\) to the category of extensions, such that for every
\(A\in P\) and every \(j\ge0\) the map
\begin{equation}\label{eq:vi4-latching}
  E^A(\bd\gl{j})\amalg_{L^A(\bd\gl{j})}L^A(\gl{j})\longrightarrow E^A_j,\qquad L^A(K)=\colim_{\varnothing\ne B\subsetneq A}E^B(K),
\end{equation}
is a cofibration. If \(P\) consists of all non-empty subsets, the family is called an \emph{\(n\)-simplex of extensions}. A \(1\)-simplex is
called a \emph{correspondence} between \(E^{\{0\}}\) and \(E^{\{1\}}\).
\end{definition}

A \(0\)-simplex is an extension. A correspondence between \(E\) and \(E'\) consists of an extension \(W\) and of maps
\(E\to W\leftarrow E'\) for which \(W(\bd\gl{j})\amalg_{E(\bd\gl{j})\amalg E'(\bd\gl{j})}(E_j\amalg E'_j)\to W_j\) is a cofibration for every
\(j\).

\begin{theorem}\label{thm:vi4-uniqueness}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(P\) be the set of all non-empty subsets of \(\{0,\ldots,n\}\) different from \(\{0,\ldots,n\}\), where \(n\ge0\). Every
\(P\)-family is contained in an \(n\)-simplex of extensions.
\item For every \(n\)-simplex of extensions, all non-empty subsets \(B\subset A\) of \(\{0,\ldots,n\}\) and every object \(Y\) of \(\cM\), the map of \(C\)-models
\(N_{E^A}(Y)\to N_{E^B}(Y)\) is a trivial fibration.
\item For two extensions \(E,E'\) there is a correspondence \(W\), and the isomorphism
\(\kappa_{E,E'}\colon N_E(Y)\to N_{E'}(Y)\) in \(\Ho(\Mod(C))\) defined by the trivial fibrations
\[
  N_E(Y)\longleftarrow N_W(Y)\longrightarrow N_{E'}(Y)
\]
does not depend on \(W\). It is natural in \(Y\), and one has \(\kappa_{E,E}=\id\) and
\(\kappa_{E',E''}\,\kappa_{E,E'}=\kappa_{E,E''}\).
\end{enumerate}
\end{theorem}

\sourcecredit{Maltsiniotis conjectured that the functor does not depend on the extension after localization. For spaces this is Conjecture~2 of \cite{Maltsiniotis2007Infini}, where it is attributed to Grothendieck; see also \cite[2.6, 2.8]{Maltsiniotis2010}. For model categories it is a conjecture in the thesis of Ara \cite[Conjecture~4.4.6]{Ara2010Thesis}. For independence up to isomorphism after localization see also \cite[Corollaries~8.3 and~8.7, pp.~20--22]{Coherators2026}. In the model category comparison there every object is fibrant. For systems of disks alone the uniqueness is that of cofibrant replacements in a category of diagrams, as Ara remarks \cite[Remark~5.9]{Ara2013Homotopy}; Ara also expects that the fundamental groupoids attached to two extensions are related by a weak morphism \cite[Remark~5.6]{Ara2013Homotopy}. For cylinder coherators Henry proves that the fundamental \(\infty\)-groupoid of a space is unique as a functor on the homotopy category \cite[Theorem~5.1.2(5)]{Henry2016}; by \cite[Corollary~5.3.12]{Henry2016} and Theorem~\ref{thm:vi4-bounded-expansion} on \hyperlink{viaboundedinput}{bounded expansion} this covers the coherators with Ara's bound. The statement on all levels and the proof are ours; the method is that of the uniqueness of cosimplicial resolutions \cite{DwyerKan1980Function}, \cite[Section~5.5]{Hovey1999}.}

Let \(\mathcal{K}\) be the semi-simplicial set (in a sufficiently large universe) whose \(n\)-simplices are the \(n\)-simplices of extensions. By~(a) every map from the boundary of a
simplex to \(\mathcal{K}\) extends to the simplex. One can therefore extend the identity of \(\mathcal{K}\), simplex by simplex, to a map from the cone
over \(\mathcal{K}\) to \(\mathcal{K}\), and the realization of \(\mathcal{K}\) is contractible. This is the precise sense that we give to the
word ``equivalent'' of scan~21. By~(c) the functors \(\Ho(N_E)\colon\Ho(\cM)\to\Ho(\Mod(C))\), for all systems of disks and all extensions, are
canonically isomorphic, and so are their left adjoints, the derived realizations.

If \(\cM\) is pointed, that is, if the final object is also the initial one, then these functors are trivial. For the objects \(E_j=1\) form a system of disks, for which \(N_E(Y)\) is a point, and by~(c) \(N_E(Y)\) is contractible for all other choices. Thus, as scan~19 suggests, a nontrivial example requires a model category that is not pointed.

\begin{proof}
For a \(P\)-family and a finite globular set \(K\) put \(L^P(K)=\colim_{B\in P}E^B(K)\).

\emph{Step 1.} \emph{Let \(P'\subset P\) contain with a set all its non-empty subsets. Then}
\begin{equation}\label{eq:vi4-latching-general}
  L^P(\bd\gl{j})\amalg_{L^{P'}(\bd\gl{j})}L^{P'}(\gl{j})\longrightarrow L^P(\gl{j})
\end{equation}
\emph{is a cofibration.} If \(P=P'\cup\{A\}\), then \(L^P(K)=L^{P'}(K)\amalg_{L^A(K)}E^A(K)\), and \eqref{eq:vi4-latching-general} is a pushout
of~\eqref{eq:vi4-latching}. In general one adds the elements of \(P\smallsetminus P'\) one after the other, in order of increasing cardinality. If
\(P'\subset P''\subset P\), the map~\eqref{eq:vi4-latching-general} for \(P'\subset P\) is the composite of a pushout of the one for \(P'\subset P''\) and of the one for
\(P''\subset P\).

For \(P'=\varnothing\) this says that \(L^P(\bd\gl{j})\to L^P(\gl{j})\) is a cofibration. If \(P\) is the set of non-empty subsets of \(A\) and \(P'\) that of the
non-empty subsets of \(B\subset A\), it says that
\begin{equation}\label{eq:vi4-face-cofibration}
  E^A(\bd\gl{j})\amalg_{E^B(\bd\gl{j})}E^B_j\longrightarrow E^A_j
\end{equation}
is a cofibration.

\emph{Step 2: proof of \textup{(a)}.} Let \(P\) be as in~(a). We construct the extension \(W=E^{\{0,\ldots,n\}}\) with its maps
\(E^A\to W\). Suppose that \(W_i\) is constructed for \(i<j\). Put
\[
  M_j=W(\bd\gl{j})\amalg_{L^P(\bd\gl{j})}L^P(\gl{j}),
\]
and factor the map from \(M_j\) to the final object into a cofibration \(M_j\to W_j\) and a trivial fibration. By Step~1,
\(W(\bd\gl{j})\to M_j\) is a cofibration. So \(W(\bd\gl{j})\to W_j\) is a cofibration, and \(W\) is a system of disks. The condition on~\eqref{eq:vi4-latching} for
\(\{0,\ldots,n\}\) holds by construction.

We extend \(W\) to \(C\) in such a way that the maps \(E^A\to W\) are natural for the arrows of \(C\). Let \((C_r)\) be a tower for \(C\) with
\(C_{r+1}=C_r[G_r]\), and suppose that this is done for \(C_r\). Let \(g\in G_r\) be a generator, \(\gamma_g\colon\gl{j}\to S_g\), with faces
\(f_g^-,f_g^+\). The map \(W(\gamma_g)\colon W_j\to W(S_g)\) is prescribed on \(W(\bd\gl{j})\), by \(W(f_g^-)\) and \(W(f_g^+)\), and on
\(L^P(\gl{j})=\colim_AE^A_j\), by the composites of \(E^A(\gamma_g)\) and \(E^A(S_g)\to W(S_g)\). The two prescriptions agree on \(L^P(\bd\gl{j})\), because
the maps \(E^A\to W\) are natural on \(C_r\). So they define a map \(M_j\to W(S_g)\). It extends to \(W_j\), because \(M_j\to W_j\) is a cofibration and
\(W(S_g)\) is weakly contractible by Lemma~\ref{lem:vi4-disks}(b). These choices define \(W\) on \(C_{r+1}\). The maps \(E^A\to W\) are
natural on \(C_{r+1}\), because the arrows for which they are natural form a theory under \(C_r\) that contains the \(\gamma_g\).

\emph{Step 3: proof of \textup{(b)}.} Put \(E=E^B\), \(W=E^A\), and let \(Q_j\) be the source of~\eqref{eq:vi4-face-cofibration}. By adjunction,
\(N_W(Y)\to N_E(Y)\) is a trivial fibration if every map \(Q_j\to Y\) extends to \(W_j\), for all \(j\). As \(Y\) is fibrant and \(Q_j\) is cofibrant, it is enough
to show that the cofibration \(Q_j\to W_j\) is a weak equivalence. We prove by induction on \(j\) that this is so, and that \(E(K)\to W(K)\) is a
trivial cofibration for every finite globular set \(K\) of dimension at most \(j\). Assume this for smaller values of \(j\). Then
\(E(\bd\gl{j})\to W(\bd\gl{j})\) is a trivial cofibration, and so is its pushout \(E_j\to Q_j\). Hence \(Q_j\) is weakly contractible, like \(W_j\), and \(Q_j\to W_j\) is a weak equivalence. Let \(K\) have
dimension at most \(j\). The objects \(E(K)\amalg_{E(\sk_iK)}W(\sk_iK)\), for \(-1\le i\le j\) and with \(\sk_{-1}K=\varnothing\), form a sequence from
\(E(K)\) to \(W(K)\), in which the \(i\)-th object is obtained from the preceding one by pushing out one copy of \(Q_i\to W_i\) for every
\(i\)-cell of \(K\). So \(E(K)\to W(K)\) is a trivial cofibration.

\emph{Step 4: proof of \textup{(c)}.} A correspondence between \(E\) and \(E'\) exists by~(a) for \(n=1\). For a correspondence \(W\) write \(\kappa_W\) for the
isomorphism that it defines; it is natural in \(Y\). Let \(W^{01},W^{12},W^{02}\) be correspondences between \(E^0\) and \(E^1\), \(E^1\) and \(E^2\), \(E^0\) and \(E^2\). By~(a) for \(n=2\) they are the edges of a \(2\)-simplex, with an extension \(T\). All the maps from
\(N_T(Y)\) to the other six models are weak equivalences by~(b), and the diagram that they form is commutative. So
\(\kappa_{W^{12}}\kappa_{W^{01}}=\kappa_{W^{02}}\). Take \(E^1=E^2\) and \(W^{02}=W^{01}\); then \(\kappa_{W^{12}}=\id\) for every correspondence \(W^{12}\) between \(E^1\) and \(E^1\). Therefore,
taking \(E^1=E^2\) again and arbitrary \(W^{01}\) and \(W^{02}\), we get \(\kappa_{W^{01}}=\kappa_{W^{02}}\). So \(\kappa_{E,E'}\) is well defined, and it has the properties stated.
\end{proof}

The isomorphisms \(\kappa\) are compatible with changes of the theory and of the category.

\begin{proposition}\label{prop:vi4-kappa-functorial}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\chi\colon C_1\to C\) be a map between coherators over \(\Ar\). If \(E\) is an extension of \(C\) in \(\cM\), then
\(E\chi\) is an extension of \(C_1\), \(N_{E\chi}=\chi^*N_E\), and \(\kappa_{E\chi,E'\chi}=\chi^*(\kappa_{E,E'})\).
\item Let \(L\colon\cM\to\cM'\) be a functor between semi-model categories with fibrant objects that satisfies the conditions of
Lemma~\ref{lem:vi4-derived-adjunction}, with right adjoint \(R\). Let \(E\) and \(E'\) be extensions of \(C\) in \(\cM\) for which
\(L(E_0)\) and \(L(E'_0)\) are weakly contractible. Then \(LE\) and \(LE'\) are extensions of \(C\) in \(\cM'\), \(N_{LE}=N_ER\), and
\(\kappa_{LE,LE'}\) is \(\kappa_{E,E'}\) evaluated at \(R(Y)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If \(W\) is a correspondence between \(E\) and \(E'\), then \(W\chi\) is one between \(E\chi\) and \(E'\chi\). (b) The functor \(L\) preserves
colimits and cofibrations, and it sends the trivial cofibrations \(E_0\to E_j\) to weak equivalences. So \(LE\) is an extension of \(C\), and
\(\cM'(LE(S),Y)=\cM(E(S),RY)\). If \(W\) is a correspondence between \(E\) and \(E'\), then \(E_0\to W_0\) is a trivial cofibration, so \(L(W_0)\) is weakly
contractible, and \(LW\) is a correspondence between \(LE\) and \(LE'\).
\end{proof}

\subsection*{Why all objects have to be fibrant}

On scan~34 Grothendieck hopes that the amalgam \(X\amalg_ZY\) of fibrant and trivial objects along cofibrant maps is again fibrant and
trivial, in every model category. Note~(17) on scan~80 doubts this unless all objects are fibrant. The doubt is justified.

\begin{counterexample}\label{ce:vi4-simplicial-disks}
Let \(s,t\colon D_0\rightrightarrows D_1\) be maps of simplicial sets such that \(D_0\ne\varnothing\), \((s,t)\colon D_0\amalg D_0\to D_1\) is
injective and \(D_1\) is a connected Kan complex. Let \(P=D_1\amalg_{D_0}D_1\) be the amalgam in which the end \(t\) of the first copy is glued to the
end \(s\) of the second, with canonical maps \(i_1,i_2\colon D_1\rightrightarrows P\). There is no map \(m\colon D_1\to P\) with \(ms=i_1s\) and \(mt=i_2t\). In
particular \(P\) is not a Kan complex if \(D_0\) and \(D_1\) are contractible Kan complexes.
\end{counterexample}

\begin{proof}
Let \(v\) be a vertex of \(D_0\). As \(D_1\) is a connected Kan complex, it has an edge \(e\) from \(s(v)\) to \(t(v)\). Its image
\(m(e)\) would be an edge of \(P\) from \(i_1s(v)\) to \(i_2t(v)\). Every simplex of \(P\) lies in one of the two copies of \(D_1\). But
\(i_1s(v)\) is not in the second copy, because \(s(v)\) is not in the image of \(t\), and \(i_2t(v)\) is not in the first. If \(P\) were a Kan
complex and \(D_0,D_1\) contractible, then \(P\) would be contractible, and \(m\) would exist, because \(D_0\amalg D_0\to D_1\) is injective.
\end{proof}

\sourcecredit{Note~(17) of the letter raises the doubt; the example is ours.}

So the disks cannot be composed in the category of simplicial sets, whatever contractible Kan complexes are chosen for \(D_0\) and \(D_1\). The construction of the letter applies after
passing to algebraic Kan complexes, that is, to Kan complexes with a chosen filler for every horn. They form a model
category in which every object is fibrant and which has the same homotopy category \cite{Nikolaus2011}. We shall use it in
Section~\ref{sec:vi4-homotopy-hypothesis}.
\section{Independence of the coherator}\label{sec:vi4-independence}

\subsection*{The infinite story of scan~31}

Grothendieck expects that two mathematicians who construct coherators will almost certainly obtain different ones and that their categories of
\(\infty\)-groupoids will not be equivalent (cote~134-2, scan~30). On scan~31 Grothendieck argues that this ambiguity should have no effect. A third mathematician would compare the two categories by a functor, or more precisely a pair of functors. To a structure \(T\) of the first kind the comparison would assign a structure \(T'\) of the second kind together with a canonical \(\infty\)-equivalence. A fourth one finds another
pair, a fifth shows that the two pairs are related by a canonical \(\infty\)-equivalence, and so on. Grothendieck asks for a finite formulation of this infinite sequence of comparisons.

\begin{theorem}\label{thm:vi4-independence}
Let \(\varphi\colon C\to C'\) be a map between coherators over \(\Ar\). Such maps exist for all \(C\) and \(C'\), by
Proposition~\ref{prop:vi4-weakly-initial}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(\varphi^*\colon\Ho(\Mod(C'))\to\Ho(\Mod(C))\) is an equivalence of categories. Its quasi-inverse is induced by
\(X\mapsto\varphi_!(QX)\).
\item If \(\psi\colon C\to C'\) is another map, there is a canonical isomorphism \(\kappa_{\varphi,\psi}\colon\varphi^*\to\psi^*\) of
functors \(\Ho(\Mod(C'))\to\Ho(\Mod(C))\). It comes from a \(C\)-model \(W(X)\), functorial in the \(C'\)-model \(X\), and natural trivial fibrations
\[
  \varphi^*X\longleftarrow W(X)\longrightarrow\psi^*X .
\]
\item For all \(\varphi,\psi,\omega\colon C\to C'\) one has \(\kappa_{\varphi,\varphi}=\id\) and
\(\kappa_{\psi,\omega}\kappa_{\varphi,\psi}=\kappa_{\varphi,\omega}\). For \(\chi\colon C_1\to C\) and \(\chi'\colon C'\to C'_1\) one has
\(\kappa_{\chi'\varphi\chi,\,\chi'\psi\chi}=\chi^*\kappa_{\varphi,\psi}\chi'^*\).
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:vi4-semimodel}, \(\Mod(C')\) is a semi-model category with fibrant objects. The functor
\(F_{C'}\colon C'\to\Mod(C')\), \(S\mapsto F_{C'}(S)=C'(-,S)\), is an extension of \(C'\) in \(\Mod(C')\) in the sense of
Section~\ref{sec:vi4-fundamental}: the maps \(F_{C'}(\bd\gl{j})\to F_{C'}(\gl{j})\) are cofibrations, and the models
\(F_{C'}(\gl{j})\) are contractible. By Yoneda's lemma \(N_{F_{C'}}(X)=X\). So \(F_{C'}\varphi\) is an extension of \(C\) in \(\Mod(C')\),
and \(N_{F_{C'}\varphi}=\varphi^*\) by Proposition~\ref{prop:vi4-kappa-functorial}(a). Put
\(\kappa_{\varphi,\psi}=\kappa_{F_{C'}\varphi,F_{C'}\psi}\). Then (b) and the first part of~(c) are
Theorem~\ref{thm:vi4-uniqueness}. For the last part, the functor \(\chi'_!\colon\Mod(C')\to\Mod(C'_1)\) sends
\(F_{C'}(S)\) to \(F_{C'_1}(S)\). It satisfies the conditions of Lemma~\ref{lem:vi4-derived-adjunction}, because it preserves colimits and maps \(I_{C'}\) and
\(J_{C'}\) to \(I_{C'_1}\) and \(J_{C'_1}\). So the formula follows from Proposition~\ref{prop:vi4-kappa-functorial}.

(a) Let \(\varphi'\colon C'\to C\) be a map of theories. The maps \(\varphi'\varphi\) and \(\id_C\) are two maps \(C\to C\), so
\(\varphi^*\varphi'^*=(\varphi'\varphi)^*\cong\id\) by~(b), and likewise \(\varphi'^*\varphi^*\cong\id\). So \(\varphi^*\) is an equivalence, and its
quasi-inverse is its left adjoint, described in Lemma~\ref{lem:vi4-derived-adjunction}.
\end{proof}

\sourcecredit{For cylinder coherators Henry proves that the categories of models are connected by Quillen equivalences, and that their homotopy categories are identified in a canonical way \cite[Theorem~5.1.2(3), (4)]{Henry2016}. By \cite[Corollary~5.3.12]{Henry2016} and Theorem~\ref{thm:vi4-bounded-expansion} this covers the coherators with Ara's bound; that the homotopy categories are equivalent follows for them also from the homotopy hypothesis \cite[Remark~2.13]{Ara2013Homotopy}, and this conclusion is drawn in \cite[Section~1 and Corollary~5.2]{OpenAI2026HH}. The theorem given here holds for all coherators and describes the equivalences by the maps of scan~31. The proof is ours. It uses \hyperlink{viaboundedinput}{bounded expansion} through the semi-model structure on \(\Mod(C')\).}

Choose for every pair of coherators over \(\Ar\) a map \(\varphi_{C,C'}\colon C\to C'\), and let \(\Phi_{C,C'}\) be the equivalence \(\varphi_{C,C'}^*\) of homotopy categories. The
isomorphisms \(\kappa\) give isomorphisms \(\Phi_{C,C'}\Phi_{C',C''}\cong\Phi_{C,C''}\) and \(\Phi_{C,C}\cong\id\), and every diagram formed with
such isomorphisms commutes, by~(c). So the homotopy categories of all coherators over \(\Ar\) can be identified with a single category, and the identifications
are unique up to a unique isomorphism of the given kind.

At the level of models, let \(\mathcal{K}(C,C')\) be the semi-simplicial set of Section~\ref{sec:vi4-fundamental} for the extensions of \(C\) in
\(\Mod(C')\). Its vertices include all maps \(\varphi\colon C\to C'\), by \(\varphi\mapsto F_{C'}\varphi\). In the terms of scan~31, the pairs of functors of the third and of the fourth
mathematician are \((\varphi^*,\varphi'^*)\) and \((\psi^*,\psi'^*)\). The canonical \(\infty\)-equivalence between \(\varphi^*X\) and \(\psi^*X\) found
by the fifth is an edge \(W\) of \(\mathcal{K}(C,C')\), and the sixth has found another edge \(W'\) with the same ends. The \(\infty\)-equivalence of the seventh between
these equivalences is a \(2\)-simplex with the edges \(W\), \(W'\) and an edge from \(\psi\) to itself. The story goes on with the simplices of higher dimension, and
the statement that resumes it in finite terms is Theorem~\ref{thm:vi4-uniqueness}(a): every boundary of a simplex in \(\mathcal{K}(C,C')\) is
the boundary of a simplex.

\begin{corollary}\label{cor:vi4-two-arities}
Let \(C\) be a coherator over \(\ThetaZero\) and \(D\) a coherator over \(\ThetaSt\). The homotopy categories \(\Ho(\Mod(C))\) and
\(\Ho(\Mod(D))\) are equivalent.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:vi4-transfer} and Proposition~\ref{prop:vi4-two-arities}, \(C^{\st}\) is a coherator over
\(\ThetaSt\) with \(\Mod(C^{\st})=\Mod(C)\). Apply Theorem~\ref{thm:vi4-independence} to \(C^{\st}\) and \(D\).
\end{proof}

\sourcecredit{The two classes of arities are those of the letter and of \cite{Maltsiniotis2010}; the comparison is ours. Here we use the transfer of \hyperlink{viaboundedinput}{bounded expansion} both to pass to \(C^{\st}\) and to compare the resulting coherators.}

So the class of \(\infty\)-groupoids defined in the letter, with amalgams of globes in any direction, and the class of the later literature
give the same homotopy theory. No space occurs in this comparison. That the common homotopy category is that of spaces is the subject of the
next section.

\subsection*{Products of two and of \texorpdfstring{\(n\)}{n} factors}

On scan~32 Grothendieck compares the choice of a coherator with a more familiar choice. A category with an ``associative \(\otimes\)-operation'' can be defined by a product of two factors, or by products of \(n\) factors for all~\(n\), and in both cases the isomorphisms of associativity are a part of the structure. He believes that the two categories of structures are not equivalent even for groupoids with the given structures, the Gr-categories (note~(15)). This is true.

\begin{proposition}\label{prop:vi4-binary-nary}
Let \(\mathcal{A}\) be the category of the categories with a product \(\otimes\) and an isomorphism of associativity that satisfies the pentagon axiom. Let \(\mathcal{B}\) be the category of the categories with products \(\otimes_k\) of \(k\) factors, for all \(k\ge2\), and with coherent isomorphisms of associativity. The morphisms are the functors that commute with the products and with these isomorphisms. The categories \(\mathcal{A}\) and \(\mathcal{B}\) are not equivalent. The same is true for the groupoids with such structures, and for those groupoids in which every object is invertible for the product.
\end{proposition}

\begin{proof}
In all these categories products and filtered colimits are formed on the sets of objects and of arrows. (An object \(x\) is invertible if \(x\otimes-\) and \(-\otimes x\) are equivalences, and products and filtered colimits preserve this condition.) An equivalence \(\Phi\colon\mathcal{B}\to\mathcal{A}\) commutes with them. So it commutes with ultraproducts, because \(\bigl(\prod_mB_m\bigr)/\mathcal{U}\) is the filtered colimit of the products \(\prod_{m\in J}B_m\) over the sets \(J\) of the ultrafilter \(\mathcal{U}\). Let \(\mathcal{U}\) be an ultrafilter on the set of the integers \(m\ge2\) that is not principal. A structure has finitely many arrows if and only if the diagonal map to its ultrapower is an isomorphism. So \(\Phi\) sends finite structures to finite ones.

Let \(E\) be the groupoid with the objects \(0\) and \(1\) and with exactly one arrow from each object to each other. All diagrams in \(E\) commute. So an object of \(\mathcal{B}\) with the underlying groupoid \(E\) is given by arbitrary maps \(\otimes_k\colon\{0,1\}^k\to\{0,1\}\), and every object is invertible. Let \(B\) be the one for which all \(\otimes_k\) have the constant value~\(0\). For \(m\ge2\) let \(B_m\) be the one for which \(\otimes_k\) has the constant value \(0\) if \(k\le m\) and \(1\) if \(k>m\). For each \(k\) the operation \(\otimes_k\) is the same in \(B\) and in \(B_m\) for \(m\ge k\). So \(B\) is the ultraproduct of the \(B_m\), and \(\Phi(B)\) is that of the \(\Phi(B_m)\). Represent each of the finitely many arrows of \(\Phi(B)\) by a sequence of arrows of the \(\Phi(B_m)\). The structures in \(\mathcal{A}\) have only finitely many operations. So for all \(m\) in a set that belongs to \(\mathcal{U}\) the terms with the index \(m\) of these sequences define an isomorphism \(\Phi(B)\to\Phi(B_m)\). Hence \(B\simeq B_m\) for some~\(m\). But an isomorphism commutes with \(\otimes_2\), so it fixes the object~\(0\), and then \(\otimes_{m+1}\) would have the same value in both.
\end{proof}

\sourcecredit{Answers note~(15) \cite[cote~134-2, scan~80]{GrothCote134-2}. For monoidal categories with a unit, and for the functors that commute with the products up to coherent isomorphisms, the two notions are equivalent \cite[Theorem~3.2.4 and Corollary~3.2.5]{Leinster2004}; Leinster remarks there that the argument does not apply to strict functors. The proof is ours.}
\section{The homotopy hypothesis}\label{sec:vi4-homotopy-hypothesis}

Grothendieck asks whether inverting the anticipated weak equivalences of \(\infty\)-groupoids recovers the ordinary homotopy category (cote~134-2, scan~34).

\begin{theorem}[The homotopy hypothesis]\label{thm:vi4-homotopy-hypothesis}
Let \(C\) be a coherator over \(\ThetaZero\) or over \(\ThetaSt\), and let \(E\colon C\to\Top\) be an extension of a system of
disks in \(\Top\), for instance of the disks \(D^j\) with their hemispheres. The functor
\[
  \Pi_{\infty}\colon\Top\longrightarrow\Mod(C),\qquad \Pi_{\infty}(Y)(S)=\Top(E(S),Y),
\]
preserves weak equivalences, and it induces an equivalence of categories
\[
  \Ho(\Top)\xrightarrow{\ \sim\ }\Ho(\Mod(C)).
\]
Its quasi-inverse is the derived realization \(X\mapsto|QX|_E\). For another choice \(E'\) of the disks and of the extension, the two equivalences
are canonically isomorphic, by~\(\kappa_{E,E'}\).
\end{theorem}

\sourcecredit{For \(\ThetaZero\) this is Conjecture~1 of \cite{Maltsiniotis2007Infini} and Conjecture~2.8 of \cite{Maltsiniotis2010}, the latter with derived functors (see Counterexample~\ref{ce:vi4-realization}), and, for the coherators with Ara's bound on the arities, Conjecture~8.14 of \cite{Ara2013Homotopy}. For the latter coherators it was proved in 2026: Henry had deduced it from the expansion property \cite[Corollary~5.3.13]{Henry2016}, and \cite{OpenAI2026HH} proves this property. For this bounded case see also Xu's formal proof of the localization statement in Lean \cite{Xu2026HH}, theorem \texttt{main} in \texttt{HomotopyHypothesis.\allowbreak Blueprint.Main}. Roytman's Theorem~1 announces a Quillen equivalence for any coherator \cite{Roytman2026}. The September draft gives no proof. The proof below covers this case by using Theorem~\ref{thm:vi4-transfer} in the construction of the semi-model structure. It does not use Henry's comparison theorem.}

The left adjoint of \(\Pi_{\infty}\) is not good on all models, and this is the reason for the word ``derived''. For the proof we use a second functor from
\(\Mod(C)\) to spaces, a right adjoint, which is defined by means of simplices instead of globes. We first replace \(\Top\) by the category of algebraic
Kan complexes.

\subsection*{Algebraic Kan complexes}

An \emph{algebraic Kan complex} is a simplicial set \(K\) together with, for every map \(\Lambda^n_k\to K\) with \(n\ge1\) and \(0\le k\le n\), a chosen extension
\(\Delta^n\to K\). The maps in \(\AlgKan\) preserve the chosen extensions. Let \(U\colon\AlgKan\to\sSet\) be the forgetful functor. It has a left adjoint
\(F\).

\begin{theorem}[Nikolaus {\cite[3.2, 3.4--3.6]{Nikolaus2011}}]\label{thm:vi4-nikolaus}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(\AlgKan\) has a cofibrantly generated model structure in which a map \(f\) is a weak equivalence, respectively a fibration, if
and only if \(U(f)\) is one. Generating cofibrations are the maps \(F(\bd\Delta^n)\to F(\Delta^n)\), generating trivial cofibrations are the maps
\(F(\Lambda^n_k)\to F(\Delta^n)\), and every object is fibrant. The functor \(\Ho(U)\colon\Ho(\AlgKan)\to\Ho(\sSet)\) is an equivalence.
\item There is a functor \(\Sing_{\mathrm{alg}}\colon\Top\to\AlgKan\) such that \(U\Sing_{\mathrm{alg}}(Y)\) is the singular simplicial set of \(Y\). It
has a left adjoint \(R\), with \(RF(K)\cong|K|\), and the two functors form a Quillen equivalence.
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:vi4-algkan}
Let \(E\) be an extension of \(C\) in \(\AlgKan\). The functor \(N_E\colon\AlgKan\to\Mod(C)\) induces an equivalence of homotopy categories.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-homotopy-hypothesis} from Proposition~\ref{prop:vi4-algkan}]
The object \(F(\Delta^0)\) of \(\AlgKan\) is cofibrant, and it is weakly contractible, because
\(\Delta^0\to UF(\Delta^0)\) is a weak equivalence by Theorem~\ref{thm:vi4-nikolaus}(a). Starting from \(E_0=F(\Delta^0)\), and factoring successively the maps from
\(E(\bd\gl{j})\) to the final object into a cofibration and a trivial fibration, we obtain a system of disks in \(\AlgKan\). It has an extension \(E\) to \(C\) by
Lemma~\ref{lem:vi4-disks}(c). The left Quillen functor \(R\) sends \(E_0\) to a point. So \(RE\) is an extension of \(C\) in \(\Top\) and
\(N_{RE}=N_E\Sing_{\mathrm{alg}}\), by Proposition~\ref{prop:vi4-kappa-functorial}(b). The functor \(\Sing_{\mathrm{alg}}\) preserves weak equivalences and induces an equivalence of
homotopy categories, by Theorem~\ref{thm:vi4-nikolaus}. By Proposition~\ref{prop:vi4-algkan}, \(N_{RE}\) induces an equivalence. By
Theorem~\ref{thm:vi4-uniqueness}, so does \(N_{E'}\) for every extension \(E'\) of \(C\) in \(\Top\). The statement on the quasi-inverse is
Proposition~\ref{prop:vi4-fundamental}(c).
\end{proof}

\sourcecredit{The method, to compare two functors by the uniqueness of resolutions, is that of \cite[Section~5.5]{Hovey1999}; the statement is ours.}

\subsection*{Simplices in an \texorpdfstring{\(\infty\)}{infinity}-groupoid}

Let \(\cM\) be a semi-model category with fibrant objects. For a cosimplicial object \(P^{\bullet}\) of \(\cM\) and a simplicial set \(K\) put
\(K\otimes P=\colim_{(\Delta^n\to K)}P^n\). The functor \(K\mapsto K\otimes P\) is left adjoint to
\(Y\mapsto\cM(P^{\bullet},Y)\). We call \(P^{\bullet}\) a \emph{system of simplices} if the maps \(\bd\Delta^n\otimes P\to P^n\) are cofibrations
for all \(n\ge0\) and the objects \(P^n\) are weakly contractible. Then \(K\otimes P\to L\otimes P\) is a cofibration for every inclusion
\(K\subset L\) of simplicial sets.

\begin{lemma}\label{lem:vi4-simplices}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(P\) is a system of simplices in \(\cM\), the maps \(\Lambda^n_k\otimes P\to P^n\) are trivial cofibrations.
\item There is a system of simplices in \(\cM\). For two systems of simplices \(P\) and \(P'\) there are maps
\(P\to W\leftarrow P'\) of systems of simplices such that, for every object \(Y\), the maps of simplicial sets
\[
  \cM(P^{\bullet},Y)\longleftarrow\cM(W^{\bullet},Y)\longrightarrow\cM(P'^{\bullet},Y)
\]
are trivial fibrations.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It suffices to show that \(\Lambda^n_k\otimes P\) is weakly contractible. We argue by induction on \(n\); for \(n=1\) it is \(P^0\). One obtains \(\Lambda^n_k\) from the vertex \(k\) as follows. Go through the non-empty
subsets \(A\) of \(\{0,\ldots,n\}\smallsetminus\{k\}\) with at most \(n-1\) elements, in order of increasing cardinality, and attach the
simplex with the set of vertices \(A\cup\{k\}\). Of its faces those that contain \(k\) are already present, and the face \(A\) is not. So it is attached along a horn of
dimension \(|A|<n\). Therefore \(P^0\to\Lambda^n_k\otimes P\) is a composite of pushouts of maps that are trivial cofibrations by the induction
hypothesis.

(b) We construct a cosimplicial object \(P\) by induction on \(n\). If \(P\) is constructed in degrees less than \(n\), then \(\bd\Delta^n\otimes P\) and the matching object
\(M^nP=\lim_{[n]\to[i]}P^i\), where the limit is over the surjections with \(i<n\), are defined, together with a map between them. To extend \(P\) to degree \(n\) is
to factor this map through an object \(P^n\). We choose a factorization into a cofibration and a trivial fibration. The map
\(M^nP\to1\) is a composite of pullbacks of the trivial fibrations \(P^i\to M^iP\) with \(i<n\), so \(P^n\) is weakly contractible.

Let \(P\) and \(P'\) be given. We construct \(W\) in the same way, by factoring
\[
  M=(\bd\Delta^n\otimes W)\amalg_{\bd\Delta^n\otimes P\,\amalg\,\bd\Delta^n\otimes P'}(P^n\amalg P'^n)\longrightarrow M^nW
\]
into a cofibration \(M\to W^n\) and a trivial fibration. As \(\bd\Delta^n\otimes W\to M\) is a cofibration, \(W\) is a system of simplices. The map
\(\cM(W^{\bullet},Y)\to\cM(P^{\bullet},Y)\) is a trivial fibration if every map from \(Q^n=(\bd\Delta^n\otimes W)\amalg_{\bd\Delta^n\otimes P}P^n\) to
\(Y\) extends to \(W^n\). As in Step~3 of the proof of Theorem~\ref{thm:vi4-uniqueness}, with finite simplicial sets of dimension at most \(n\) instead of globular
sets, one sees by induction on \(n\) that \(\bd\Delta^n\otimes P\to\bd\Delta^n\otimes W\) is a trivial cofibration, that \(Q^n\) is weakly
contractible, and that the cofibration \(Q^n\to W^n\) is trivial. The extension exists because \(Y\) is fibrant.
\end{proof}

\sourcecredit{For model categories, systems of simplices are the cosimplicial frames on a cofibrant replacement of the final object, or its cosimplicial resolutions: see \cite{DwyerKan1980Function} and, for~(a) and~(b), \cite[Theorem~5.2.8, Corollary~5.4.4, Proposition~5.4.5 and Lemma~5.5.1]{Hovey1999}.}

\begin{proof}[Proof of Proposition~\ref{prop:vi4-algkan}]
We use \hyperlink{viaboundedinput}{bounded expansion} through the semi-model structure on \(\Mod(C)\).
Let \(\Delta_C^{\bullet}\) be a system of simplices in \(\Mod(C)\). By Lemma~\ref{lem:vi4-simplices}(a) and because all models are fibrant, each of the
maps \(\Lambda^n_k\otimes\Delta_C\to\Delta_C^n\) has a retraction. We choose one for all \(n\) and \(k\). Let \(X\) be a \(C\)-model. A map from
\(\Lambda^n_k\) to the simplicial set \(\Mod(C)(\Delta_C^{\bullet},X)\) is a map \(\Lambda^n_k\otimes\Delta_C\to X\), and its composite with the
retraction is an extension to \(\Delta^n\). So we obtain a functor
\[
  \cS\colon\Mod(C)\longrightarrow\AlgKan,\qquad U\cS(X)=\Mod(C)(\Delta_C^{\bullet},X).
\]
It preserves limits, and it preserves \(\lambda\)-filtered colimits if \(\lambda\) is a regular cardinal for which all \(\Delta_C^n\) are \(\lambda\)-presentable. As the two categories are
locally presentable, \(\cS\) has a left adjoint \(L\), and \(LF(K)=K\otimes\Delta_C\) for every simplicial set \(K\). So \(L\) sends the generating cofibrations of
\(\AlgKan\) to cofibrations and the generating trivial cofibrations to trivial cofibrations with cofibrant source. Hence it preserves
cofibrations, and it sends every trivial cofibration to a map with the left lifting property with respect to fibrations. As in the proof of Theorem~\ref{thm:vi4-semimodel}(e),
the image of a trivial cofibration with cofibrant source is a trivial cofibration. So \(L\) and \(\cS\) satisfy the conditions of
Lemma~\ref{lem:vi4-derived-adjunction}. In particular \(\cS\) preserves weak equivalences.

\emph{The composite \(N_E\cS\).} The object \(L(F(\Delta^0))=\Delta_C^0\) is weakly contractible. The object \(E_0\) is cofibrant and weakly contractible, and there is a map
\(F(\Delta^0)\to E_0\), which is a weak equivalence between cofibrant objects. So \(L(E_0)\) is weakly contractible. By Proposition~\ref{prop:vi4-kappa-functorial}(b), \(LE\)
is an extension of \(C\) in \(\Mod(C)\), and \(N_E\cS=N_{LE}\). Another extension of \(C\) in \(\Mod(C)\) is \(F_C\), and \(N_{F_C}\) is the identity
functor. By Theorem~\ref{thm:vi4-uniqueness} there is an isomorphism \(\Ho(N_E)\Ho(\cS)\cong\id\).

\emph{The composite \(\cS N_E\).} For an algebraic Kan complex \(K\) one has
\[
  U\cS N_E(K)=\Mod(C)(\Delta_C^{\bullet},N_E(K))=\AlgKan(|\Delta_C^{\bullet}|_E,K).
\]
By Proposition~\ref{prop:vi4-fundamental}(b), \(|\Delta_C^{\bullet}|_E\) is a system of simplices in \(\AlgKan\): the object \(|\Delta_C^0|_E\) is weakly contractible, because a vertex
\(F_C(\gl{0})\to\Delta_C^0\) is a weak equivalence between cofibrant models and \(|F_C(\gl{0})|_E=E_0\), and the maps \(|\Delta_C^0|_E\to|\Delta_C^n|_E\) are weak equivalences for the same
reason. Another system of simplices in \(\AlgKan\) is \(F(\Delta^{\bullet})\), and \(\AlgKan(F(\Delta^{\bullet}),K)=U(K)\). By
Lemma~\ref{lem:vi4-simplices}(b) there are trivial fibrations between \(U\cS N_E(K)\), a third simplicial set and \(U(K)\), and they are natural in \(K\). So
\(\Ho(U)\Ho(\cS)\Ho(N_E)\cong\Ho(U)\). As \(\Ho(U)\) is an equivalence, \(\Ho(\cS)\Ho(N_E)\cong\id\).
\end{proof}

\subsection*{The realization is not homotopical}

Maltsiniotis states the conjecture in the form that \(|\cdot|\) and \(\Pi_{\infty}\) are compatible with the weak equivalences and induce mutually quasi-inverse
equivalences of the localized categories \cite[2.8]{Maltsiniotis2010}. For \(|\cdot|\) one has to restrict to cofibrant models, or to pass to the derived functor.

\begin{counterexample}\label{ce:vi4-realization}
Let \(C\) be a coherator over \(\Ar\), let \(E\) be an extension of the standard disks \(D^j\) to \(C\), and let \(\pi\neq1\) be a group. There is a \(C\)-model
\(B\pi\) with one vertex, with \(\pi_1(B\pi)\cong\pi\) and \(\pi_n(B\pi)=1\) for \(n\ge2\), for which \(|B\pi|_E\) is a point. In particular
\(|\cdot|_E\) does not send all weak equivalences to weak equivalences, and \(B\pi\) and \(\Pi_{\infty}(|B\pi|_E)\) are not isomorphic in \(\Ho(\Mod(C))\).
\end{counterexample}

\begin{proof}
Choose a map \(C\to\thI\) to the theory of Example~\ref{ex:vi4-theories}(a), and let \(B\pi\) be the model defined by the group \(\pi\), considered
as a groupoid with one object \(*\). So \((B\pi)_0=\{*\}\), and \((B\pi)_j=\pi\) for \(j\ge1\). For \(j\ge2\) the source and the target maps \((B\pi)_j\to(B\pi)_{j-1}\) are the
identity of \(\pi\). Two different \(1\)-cells are not homotopic, so \(\pi_1(B\pi)=\pi\), and \(\pi_n(B\pi)=1\) for \(n\ge2\).

The space \(|B\pi|_E\) is a quotient of the disjoint union of the sets \((B\pi)_j\times D^j\). For an arrow \(f\colon\gl{j}\to S\) of \(C\), \(y\in B\pi(S)\) and \(u\in D^j\),
the point \((f(y),u)\) is identified with the point of the cell of \(y\) in which \(E(f)(u)\in|S|\) lies.

For \(j\ge2\) every \(j\)-cell of \(B\pi\) is the unit of a \((j-1)\)-cell. So its points are identified with points of cells of dimension less than~\(j\), and
\(|B\pi|_E\) is a quotient of the disjoint union of the point \(*\) and of the intervals \(\{a\}\times D^1\), \(a\in\pi\). The \(1\)-cell \(1\in\pi\) is the unit of \(*\), so its interval is
identified with~\(*\). Let \(a\in\pi\), and let \(m\colon\gl{1}\to P_1\) be the composition. Then \(a=m(1,a)=m(a,1)\), where \((x,y)\in B\pi(P_1)\) denotes the diagram with first arrow \(x\) and second arrow \(y\). Identify \(|P_1|\)
with \([0,2]\), such that the first arrow is \([0,1]\), and let \(w=E(m)\colon D^1\to[0,2]\). Let \(u\in D^1\). If \(w(u)\le1\), the relation for \(m(1,a)\) identifies
\((a,u)\) with a point of the interval of \(1\), that is, with \(*\). If \(w(u)\ge1\), the relation for \(m(a,1)\) does the same. So \(|B\pi|_E\) is a point.

All cells of \(\Pi_{\infty}(\mathrm{pt})\) with a given boundary are equal, so its homotopy groups are trivial, and \(B\pi\) and \(\Pi_{\infty}(|B\pi|_E)\) are not
isomorphic in \(\Ho(\Mod(C))\). Indeed, by Theorem~\ref{thm:vi4-ara}(a), \(\vpi_1\) sends weak equivalences to equivalences of groupoids, since they induce bijections on components and isomorphisms on vertex groups. Thus \(\vpi_1\) with values in groupoids and functors modulo natural isomorphism factors through the localization. The two images have nonisomorphic vertex groups.

Let \(QB\pi\to B\pi\) be a cofibrant replacement. By Theorem~\ref{thm:vi4-homotopy-hypothesis},
\(B\pi\) is isomorphic to \(\Pi_{\infty}(|QB\pi|_E)\) in \(\Ho(\Mod(C))\). So \(|QB\pi|_E\) is not weakly equivalent to a point, and the realization of the weak
equivalence \(QB\pi\to B\pi\) is not a weak equivalence.
\end{proof}

\sourcecredit{The form of the conjecture with underived functors is \cite[2.8]{Maltsiniotis2010}; the example is ours. Only the conclusion about the realization of \(QB\pi\to B\pi\) uses \hyperlink{viaboundedinput}{bounded expansion}, through the homotopy hypothesis.}

More generally, suppose that in a model \(X\) the chosen vertical compositions in every positive dimension have strict two-sided units. Then \(|X|_E\) for the standard disks is the discrete space \(\pi_0(X)\). Indeed, for a \(j\)-cell \(a\) and a point \(u\in D^j\), the composition map sends \(u\) into one of the two disks of \(|P_j|\). Put the unit on that side and \(a\) on the other. The point \((a,u)\) is therefore represented one dimension lower. In dimension one the map traverses the common endpoint, since it joins the two outer endpoints. There the two choices identify the vertices of each edge. Thus each component gives a single point. Conversely every arity is connected, so the component of a diagram gives a well-defined map from the realization to the discrete set \(\pi_0(X)\). Its inverse selects vertex representatives.

In a cellular model the proof of Proposition~\ref{prop:vi4-rigidity}(c) shows from the normal form (Theorem~\ref{thm:vi4-normal-form}) that a composite has greater size than either factor. In particular a composite with a unit cannot equal the other factor. This remains true in a cofibrant model by embedding it as a retract of a cellular one.
\section{The homology of an \texorpdfstring{\(\infty\)}{infinity}-groupoid}\label{sec:vi4-homology-groupoid}

The homotopy groups of an \(\infty\)-groupoid can be read off from its cells. How does one find its homology and its cohomology? In the letter to Breen of 5~February 1975 Grothendieck looks for a way to compute cohomology directly from an \(n\)-groupoid with coefficients in a local system, and he asks whether one can attach to the \(n\)-groupoid a simplicial set, its ``nerve'' \cite[scan~47]{GrothCote134-2}. In March 1983 he writes that there is no immediate way to describe these groups in terms of the structure, and he proposes a nerve again \cite[scan~5]{GrothCote134-3}. In the margin of scan~5 he revises this judgment. The statement was mistaken, says note~(4) on scan~90: one can take a complex that is formed with the cells, and he expects this complex to be simpler than the simplicial one. In each positive dimension there are just two faces, so he proposes their difference as boundary.

The first idea was the right one. There is a nerve with the properties for which he asks (Proposition~\ref{prop:vi4-nerve}), and the complex of all cells has in general the wrong homology (Example~\ref{ex:vi4-order-two}). But the note contains something that is true. If one takes the cells of a basis instead of all cells, one obtains a complex that is as simple as the one of the note, and it has the right homology (Theorem~\ref{thm:vi4-cellular-homology}). Guetta and Maltsiniotis say the same about the note: Grothendieck's intuition is right if one takes the cells modulo suitable relations and replaces the \(\infty\)-groupoid by a cofibrant resolution \cite[Introduction]{GuettaMaltsiniotis2024}. One can also keep all cells and add further generators, one for each value of each operation; this is done in the next section (Corollary~\ref{cor:vi4-complex-of-all-cells}).

\subsection*{The nerve}

Let \(C\) be a coherator. We choose a system of simplices \(\Delta_C^{\bullet}\) in \(\Mod(C)\), see Lemma~\ref{lem:vi4-simplices}. The \emph{nerve} of a \(C\)-model \(X\) is the simplicial set
\[
  N(X)=\Mod(C)(\Delta_C^{\bullet},X).
\]
For strict \(\infty\)-groupoids R.~Brown gives the same definition in the comments of November 1982 on the letters to Breen: an \(n\)-simplex of the nerve is a map from the strict \(\infty\)-groupoid of the simplex \(\Delta^n\) (cote~134-2, scan~120). Brown adds that for strict \(\infty\)-categories a nerve is still unknown; Street constructs it using the orientals \cite[\S5, pp.~327--328]{Street1987}.

\begin{proposition}\label{prop:vi4-nerve}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The simplicial set \(N(X)\) is a Kan complex, and the functor \(N\) preserves weak equivalences. If \(N'\) is the nerve that belongs to another system of simplices, there are a functor \(N''\) of the same kind and natural trivial fibrations \(N(X)\leftarrow N''(X)\to N'(X)\).
\item The functor \(\Ho(\Mod(C))\to\Ho(\sSet)\) induced by \(N\) is an equivalence, and \(|N(X)|\) is isomorphic in \(\Ho(\Top)\) to the homotopy type \(|QX|_E\) of \(X\), naturally in \(X\).
\item Let \(\mathcal{G}\) be a groupoid, considered as a \(C\)-model as in Example~\textup{\ref{ex:vi4-theories}(a)}. Then \(N(\mathcal{G})\) is connected with the usual nerve of \(\mathcal{G}\) by trivial fibrations \(N(\mathcal{G})\leftarrow\cdot\to\Gpd(\Codisc([\bullet]),\mathcal{G})\) that are natural in \(\mathcal{G}\).
\end{enumerate}
\end{proposition}

\sourcecredit{The nerve is asked for in \cite[scan~47]{GrothCote134-2} and \cite[scan~5]{GrothCote134-3}. The construction of the simplices uses \hyperlink{viaboundedinput}{bounded expansion} through the semi-model structure. In~(b) we also use the comparison with algebraic Kan complexes.}

\begin{proof}
In the proof of Proposition~\ref{prop:vi4-algkan} we had \(N(X)=U\cS(X)\), where the functor \(\cS\) from \(\Mod(C)\) to \(\AlgKan\) preserves weak equivalences and induces an equivalence of the homotopy categories. By Theorem~\ref{thm:vi4-nikolaus} the same is true of the forgetful functor \(U\). So \(N\) preserves weak equivalences and induces an equivalence, and \(N(X)\) is a Kan complex because it underlies an algebraic one. The last assertion of~(a) is Lemma~\ref{lem:vi4-simplices}(b).

For the last assertion of~(b) let \(E\) be the extension of \(C\) in \(\AlgKan\) that is used in the proof of Theorem~\ref{thm:vi4-homotopy-hypothesis}. The functor \(\Pi_{\infty}\) that belongs to \(RE\) is \(N_E\Sing_{\mathrm{alg}}\), and by the proof of Proposition~\ref{prop:vi4-algkan} \(\Ho(U)\Ho(\cS)\Ho(N_E)\cong\Ho(U)\). Hence for a space \(Y\) the simplicial set \(N(\Pi_{\infty}(Y))\) is naturally isomorphic in \(\Ho(\sSet)\) to the singular simplicial set \(U\Sing_{\mathrm{alg}}(Y)\), and \(|N(\Pi_{\infty}(Y))|\cong Y\) in \(\Ho(\Top)\). For \(Y=|QX|_{RE}\) we have \(\Pi_{\infty}(Y)\cong X\) in \(\Ho(\Mod(C))\), and \(|QX|_{RE}\) is canonically isomorphic to \(|QX|_{E'}\) for every other choice \(E'\) of the disks.

(c) The functor that sends \(\mathcal{G}\) to the \(C\)-model \(S\mapsto\Gpd(\Codisc(S_0),\mathcal{G})\) preserves limits and filtered colimits, so it has a left adjoint \(\lambda\). Let \(K\) be a globular set. A map from \(K\) to the globular set of \(\mathcal{G}\) consists of an object for every vertex and an arrow for every \(1\)-cell, such that the two arrows that belong to the source and to the target of a \(2\)-cell are equal. So \(\lambda(F_C(K))\) is the fundamental groupoid of \(|K|\) on the set of vertices \(K_0\). We use the closed model structure on \(\Gpd\) in which the weak equivalences are the equivalences of categories and the cofibrations are the functors that are injective on objects \cite[Theorem~2.1]{Hollander2008}; all groupoids are fibrant. The functor \(\lambda\) sends the maps \(F_C(\bd\gl{j})\to F_C(\gl{j})\) to cofibrations and the maps \(F_C(\gl{j})\to F_C(\gl{j+1})\) to trivial cofibrations. As in the proof of Proposition~\ref{prop:vi4-fundamental} it follows that \(\lambda\) satisfies the conditions of Lemma~\ref{lem:vi4-derived-adjunction}. So \(\lambda(\Delta_C^{\bullet})\) is a system of simplices in \(\Gpd\), and by adjunction \(N(\mathcal{G})=\Gpd(\lambda(\Delta_C^{\bullet}),\mathcal{G})\). The groupoids \(\Codisc([n])\) form another system of simplices in \(\Gpd\), because \(\bd\Delta^n\otimes\Codisc([\bullet])\to\Codisc([n])\) is injective on objects. Now apply Lemma~\ref{lem:vi4-simplices}(b).
\end{proof}

So the homology groups of \(X\), and its cohomology groups with coefficients in a local system, which is a functor from the groupoid \(\vpi_1(X)\) to the category of abelian groups, are those of the simplicial set \(N(X)\). Let \(K\) be a simplicial set with \(\pi_i=0\) for \(i>n\), and let \(X\) be an \(n\)-groupoid that corresponds to \(|K|\) by Theorem~\ref{thm:vi4-n-types}. Then one finds the cohomology groups of \(K\), as the letter demands. The presheaves on the category \(\Delta/N(X)\) of the simplices of \(N(X)\) form a topos that depends functorially on \(X\) and has the homotopy type of \(X\). For the classifying topos of an \(n\)-groupoid, of which scan~47 speaks as well, see Section~\ref{sec:vi4-fiber-functors}.

\subsection*{The complex of a basis}

We choose a map of theories \(C\to\thCh\) as in Example~\ref{ex:vi4-theories}(b). It attaches a chain \(\mathrm{ch}(f)\in\Ch_j(S)\) to every arrow \(f\colon\gl{j}\to S\) of \(C\), and a \(C\)-model
\[
  A^{\sharp}\colon S\longmapsto\Hom(\Ch_*(S),A)
\]
to every complex \(A\) of abelian groups in degrees \(\ge0\). The functor \(A\mapsto A^{\sharp}\) preserves limits and filtered colimits, so it has a left adjoint, which we denote by \(X\mapsto\Z\langle X\rangle\). A map of \(C\)-models \(X\to A^{\sharp}\) is a map of complexes \(\Ch_*(X)\to A\) that is compatible with the operations of \(C\). So \(\Z\langle X\rangle\) is the quotient of the complex \(\Ch_*(X)\) of all cells of \(X\) by the relations
\begin{equation}\label{eq:vi4-linear-relations}
  f(y)=\sum_z\langle\mathrm{ch}(f),z\rangle\,y(z),
\end{equation}
where \(f\colon\gl{j}\to S\) is an arrow of \(C\) and \(y\in X(S)\), and where \(z\) runs through the \(j\)-cells of \(S\). For example \(1_x=0\), \(y\circ x=x+y\) and \(x^{-1}=-x\) in \(\Z\langle X\rangle\). Let \(\Ch_*(N(X))\) be the normalized chain complex of the simplicial set \(N(X)\).

\begin{theorem}\label{thm:vi4-cellular-homology}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(X\) be a cellular \(C\)-model with basis \(B\), and let \(B_j\) be the set of the basis elements of dimension \(j\). Then \(\Z\langle X\rangle_j\) is the free abelian group with the basis \(B_j\), and for \(\beta\in B_j\) with \(j\ge1\)
\[
  \partial\beta=c(t\beta)-c(s\beta),
\]
where \(c\colon X_{j-1}\to\Z^{(B_{j-1})}\) is the map that was defined by recursion after~\eqref{eq:vi4-chain-generator}.
\item For every \(C\)-model \(X\) the complexes \(\Z\langle QX\rangle\) and \(\Ch_*(N(X))\) are isomorphic in the derived category of abelian groups, naturally in \(X\in\Ho(\Mod(C))\). If \(X\) is cofibrant, for instance cellular, then \(\Z\langle QX\rangle\to\Z\langle X\rangle\) is a quasi-isomorphism.
\end{enumerate}
\end{theorem}

\sourcecredit{For strict \(\infty\)-categories the complex of a basis was studied by \citet{Metayer2003}; see the end of this section. For weak \(\infty\)-categories Guetta and Maltsiniotis define homology groups by the complex of a resolution, and they conjecture that these are the right ones \cite[Introduction and Appendix~C]{GuettaMaltsiniotis2024}. Part~(b) gives the comparison for models of a groupoid coherator with constant coefficients. Their Appendix~C uses strictification of a weak polygraph for a category coherator. We return to that distinction below. The proof is ours. Part~(b) uses \hyperlink{viaboundedinput}{bounded expansion} through the semi-model structure and the nerve. The basis calculation in~(a) is algebraic.}

\begin{proof}
(a) For a globular set \(K\) one has \(\Z\langle F_C(K)\rangle=\Ch_*(K)\), because the maps of globular sets from \(K\) to \(A^{\sharp}\) are the maps of complexes from \(\Ch_*(K)\) to \(A\). For a \(j\)-cell \(x\) of a \(C\)-model \(X\) let \(c(x)\in\Z\langle X\rangle_j\) be the class of \(x\). If \(X'\) is obtained from \(X\) by attaching a \(j\)-cell \(\beta\) along a map \(F_C(\bd\gl{j})\to X\), then \(\Z\langle X'\rangle\) is the amalgamated sum of \(\Z\langle X\rangle\) and \(\Ch_*(\gl{j})\) along \(\Ch_*(\bd\gl{j})\). So it is obtained from \(\Z\langle X\rangle\) by adding a free generator \(c(\beta)\) in degree \(j\) with the boundary \(c(t\beta)-c(s\beta)\). By transfinite induction the elements \(c(\beta)\) form a basis of \(\Z\langle X\rangle\) if \(X\) is cellular. We write \(\beta\) for \(c(\beta)\). By~\eqref{eq:vi4-linear-relations} the map \(c\) then satisfies the recursion after~\eqref{eq:vi4-chain-generator}, which determines it.

(b) The maps \(\Ch_*(\bd\gl{j})\to\Ch_*(\gl{j})\) are injective with a free cokernel, and so are the maps \(\Ch_*(\gl{j})\to\Ch_*(\gl{j+1})\), which are moreover quasi-isomorphisms. We consider the complexes in degrees \(\ge0\) with the closed model structure in which the weak equivalences are the quasi-isomorphisms, the cofibrations are the injective maps with a free cokernel, and the fibrations are the maps that are surjective in positive degrees. As in the proof of Proposition~\ref{prop:vi4-fundamental} we see that \(X\mapsto\Z\langle X\rangle\) satisfies the conditions of Lemma~\ref{lem:vi4-derived-adjunction}. So it sends weak equivalences between cofibrant models to quasi-isomorphisms, and \(X\mapsto\Z\langle QX\rangle\) induces a left adjoint of the functor \(\Ho(\sharp)\) induced by \(A\mapsto A^{\sharp}\).

Let \(\mathcal{A}\) be the category of the complexes \(A\) in degrees \(\ge0\) that are endowed with a map \(A\to\Z\), where \(\Z\) is placed in degree~\(0\). It has the induced closed model structure. Every map \(A\to\Z\) is surjective in positive degrees, so all objects of \(\mathcal{A}\) are fibrant, and an object is weakly contractible if \(A\to\Z\) is a quasi-isomorphism. The normalized chain complexes \(\Ch_*(\Delta^n)\) form a system of simplices \(P\) in \(\mathcal{A}\), with \(K\otimes P=\Ch_*(K)\). The complexes \(P'^n=\Z\langle\Delta_C^n\rangle\) form a second one. Here the map to \(\Z\) sends all vertices to~\(1\). It is a quasi-isomorphism, since a vertex \(F_C(\gl{0})\to\Delta_C^n\) is a weak equivalence between cofibrant models and \(\Z\langle F_C(\gl{0})\rangle=\Z\).

Let \(A\) be a complex. The maps in \(\mathcal{A}\) from \(P^n\) or \(P'^n\) to \(A\oplus\Z\) are the maps of complexes to~\(A\). Therefore
\[
  \mathcal{A}(P^{\bullet},A\oplus\Z)=\Hom(\Ch_*(\Delta^{\bullet}),A)=:\Gamma(A),\qquad
  \mathcal{A}(P'^{\bullet},A\oplus\Z)=\Mod(C)(\Delta_C^{\bullet},A^{\sharp})=N(A^{\sharp}).
\]
By Lemma~\ref{lem:vi4-simplices}(b) these two simplicial sets are connected by trivial fibrations that are natural in \(A\). So the functors \(\Ho(\Gamma)\) and \(\Ho(N)\Ho(\sharp)\) are isomorphic. The left adjoint of \(\Ho(\Gamma)\) is induced by \(K\mapsto\Ch_*(K)\), and \(\Ho(N)\) is an equivalence by Proposition~\ref{prop:vi4-nerve}(b). For every \(C\)-model \(X\) and every complex \(A\) we obtain, with homomorphisms in the respective homotopy categories,
\begin{align*}
  \Hom(\Ch_*(N(X)),A)&\cong\Hom(N(X),\Gamma(A))\cong\Hom(N(X),N(A^{\sharp}))\\
  &\cong\Hom(X,A^{\sharp})\cong\Hom(\Z\langle QX\rangle,A).
\end{align*}
These bijections are natural in \(X\) and \(A\), and the first assertion follows from Yoneda's lemma. The second one has been proved above.
\end{proof}

So the homology groups of a cellular \(\infty\)-groupoid \(X\) with coefficients in an abelian group \(M\) are those of the complex \(\Z\langle X\rangle\otimes M\), and the cohomology groups are those of \(\Hom(\Z\langle X\rangle,M)\). For example, let \(X\) have one vertex \(v\), one \(1\)-cell \(a\colon v\to v\) and one \(2\)-cell \(b\colon a\circ a\to1_v\) as its basis. Then \(\partial a=0\) and \(\partial b=-2a\), so \(H_1(X)=\Z/2\) and \(H_2(X)=0\). This is right. The space \(|X|_E\) is obtained from a circle by attaching a disk along a map of degree~\(-2\) in these orientations, so \(X\) has the homotopy type of the real projective plane.

\subsection*{Local coefficients}

In the letter to Breen Grothendieck asks for the cohomology with coefficients in a local system. Let \(X\) be a \(C\)-model, and let \(M\colon\vpi_1(X)\to\Ab\) be a functor. We denote by \(x_0\) the iterated source of dimension \(0\) of a cell \(x\). Let \(f\colon\gl{j}\to S\) be an arrow of \(C\), and let \(z\) be a \(j\)-cell of \(S\). As \(F_C(S)\) is contractible, there is exactly one arrow \(f_0\to z_0\) in \(\vpi_1(F_C(S))\). For \(y\in X(S)\) let \(y_{f,z}\colon f(y)_0\to y(z)_0\) be its image in \(\vpi_1(X)\). Let \(C_j(X,M)\) be the quotient of the direct sum of the groups \(M(x_0)\), \(x\in X_j\), by the relations
\begin{equation}\label{eq:vi4-local-relations}
  (f(y),m)=\sum_z\langle\mathrm{ch}(f),z\rangle\,(y(z),y_{f,z}m),
\end{equation}
where \((x,m)\) stands for the element \(m\) of the summand \(M(x_0)\) with the index \(x\). For \(M=\Z\) these are the relations~\eqref{eq:vi4-linear-relations}. For two \(1\)-cells \(x\colon p\to q\) and \(y\colon q\to r\) one obtains
\[
  (y\circ x,m)=(x,m)+(y,x\cdot m),
\]
the rule of Fox's differential calculus. The boundary operator is compatible with the relations, because \(\mathrm{ch}\) is, and it is given by
\[
  \partial(x,m)=(tx,m)-(sx,m)\quad(j\ge2),\qquad\partial(x,m)=(tx,x\cdot m)-(sx,m)\quad(j=1).
\]

\begin{proposition}\label{prop:vi4-local-coefficients}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(X\) be a cellular \(C\)-model with basis \(B\). Then \(C_j(X,M)\) is the direct sum of the groups \(M(\beta_0)\) for \(\beta\in B_j\), and the homology groups of the complex \(C_*(X,M)\) are those of the homotopy type of \(X\) with coefficients in \(M\).
\item A map \(X\to Y\) of \(C\)-models is a weak equivalence if and only if it induces an equivalence \(\vpi_1(X)\to\vpi_1(Y)\) and isomorphisms of the homology groups with coefficients in all local systems on \(Y\).
\end{enumerate}
\end{proposition}

\sourcecredit{The complex is the analogue for weak \(\infty\)-groupoids of the one that Guetta and Maltsiniotis attach to a strict \(\infty\)-category \cite{GuettaMaltsiniotis2024}. That their polygraphic equivalences are the weak equivalences in the case of weak \(\infty\)-groupoids is conjectured there in the introduction. They use contravariant local systems. Our convention corresponds to theirs by inversion of paths. The comparison with spaces uses \hyperlink{viaboundedinput}{bounded expansion} through the homotopy hypothesis.}

\begin{proof}
(a) For the map \(C\to\thCh\) we use the following one. Let \(E\) be an extension of \(C\) in \(\Top\) with \(E(S)=|S|\) for which \(E(f)\) maps the ball \(D^j\) to the \(j\)-skeleton of \(|S|\), for every arrow \(f\colon\gl{j}\to S\). By cellular approximation one can choose the maps \(D^j\to|S_g|\) that belong to the generators of \(C\) in this way. Let \(\mathrm{ch}(f)\) be the cellular chain of \(E(f)\). Conversely this construction realizes every map of theories \(C\to\thCh\). Work by induction on the stages of the tower. Once the boundary for a generator is prescribed, extend over the disk by contractibility and use cellular approximation relative to the boundary. In the \(j\)-skeleton the difference between the prescribed chain and the chain of this extension is a cycle. There are no \((j+1)\)-cells there. Since the skeleton is \((j-1)\)-connected, this cycle is represented by a sphere, also for \(j=1\) by surjectivity of abelianization. Pinching off that sphere inside the disk corrects the chain without moving its boundary \cite[Theorems~4.8, 4.32 and~2A.1]{Hatcher2002}.

The space \(|X|_E\) is a CW complex with one ball of dimension \(j\) for each \(\beta\in B_j\), and it has the homotopy type of \(X\). Each attaching map lands in the lower skeleton. Indeed, a cell of a cellular model is either a basis cell or the value of an operation, and on a cell of dimension \(i\) the operation uses only the \(i\)-skeleton of its arity in the realization. Induction on the normal form gives the assertion, so the balls can be attached in order of dimension. The unit \(X\to\Pi_\infty(|X|_E)\) induces an equivalence on fundamental groupoids by the derived adjunction and the homotopy hypothesis, since \(X\) is cofibrant. It identifies the objects of \(\vpi_1(X)\) with the vertices and sends each edge to its characteristic path. We consider the cellular chains of \(|X|_E\) with coefficients in \(M\). In degree \(j\) they form the direct sum of the groups \(M(\beta_0)\), \(\beta\in B_j\). A \(j\)-cell \(x\) of \(X\) defines a map \(D^j\to|X|_E\) that sends the boundary to the \((j-1)\)-skeleton, so it defines for every \(m\in M(x_0)\) a chain \(c(x,m)\). If \(x=f(y)\) with \(y\in X(S)\), then this map is the composite of \(E(f)\) and \(|S|\to|X|_E\). The inverse image of \(M\) on \(|S|\) is a constant local system, because \(|S|\) is contractible. So the chains \(c(x,m)\) satisfy~\eqref{eq:vi4-local-relations}, and their boundaries are given by the formulas above. We obtain a map of complexes from \(C_*(X,M)\) to the complex of the cellular chains. By Theorem~\ref{thm:vi4-normal-form} the elements \((\beta,m)\) with \(\beta\in B_j\) generate \(C_j(X,M)\), and their images form the given decomposition of the group of cellular chains. So the map is bijective.

(b) The homology groups in question are those of \(C_*(QX,M)\), where \(QX\to X\) is a trivial fibration and \(QX\) is cellular. The map \(X\to Y\) is a weak equivalence if and only if \(|QX|_E\to|QY|_E\) is a homotopy equivalence, by Theorem~\ref{thm:vi4-homotopy-hypothesis} and Lemma~\ref{lem:vi4-homotopy-classes}(b). For the converse work one component at a time, with the regular local system on that component of the target and zero on the others. The isomorphism on fundamental groups identifies its pullback with the regular system on the corresponding component of the source. These homology groups are the integral homology groups of the universal covers. The lifted map is therefore a homotopy equivalence of simply connected CW complexes. The original map induces isomorphisms on the higher homotopy groups as well, so Whitehead's theorem applies \cite[Example~3H.2, Corollary~4.33 and Theorem~4.5]{Hatcher2002}.
\end{proof}

For the cohomology asked for on scan~47, take
\[
  C^j(X,M)=\prod_{\beta\in B_j} M(\beta_0)
\]
on a cellular model, pulling back \(M\) to \(QX\) first if a resolution is needed. For each incidence of a basis cell \(\alpha\) in the cellular boundary of \(\beta\), write \(d\) for its integer coefficient and \(p\colon\beta_0\to\alpha_0\) for its path. Keep contributions with different paths separate. A chain at \(\beta\) contributes \(d\,M(p)m\) at \(\alpha\), whereas a cochain \(u\) at \(\alpha\) contributes \(d\,M(p)^{-1}u_\alpha\) to \((\delta u)_\beta\). Indeed, lift the characteristic disk of \(\beta\) to the universal cover of its component. Each lifted face carries the value of \(u\) transported back to the chosen lift. Taking equivariant homomorphisms from the cellular chains of the cover gives precisely this product and coboundary \cite[\S3.H]{Hatcher2002}. Thus for an edge \(a\colon v\to w\) one has \((\delta u)_a=M(a)^{-1}u_w-u_v\).

For the projective plane above, \(\vpi_1(X)\) is a group \(\pi\) with two elements, and \(\partial(b,m)=-(a,m)-(a,a\cdot m)\). For \(M=\Z[\pi]\) one obtains the chains of the universal covering, a sphere of dimension~\(2\). With the chosen orientations the cochain maps for this example are \(M(a)^{-1}-1\) and \(-1-M(a)^{-1}\). Their composite vanishes since \(a^2=1\) in \(\vpi_1(X)\).

\leavevmode\phantomsection\label{vi4-action-on-the-fiber}\emph{The action on the fiber.}
A local system can enter even for constant coefficients on the total space. In a note headed \emph{Leray--Cartan}, Grothendieck describes the system on the base in terms of the action of the group of components \cite[cote~98, scan~24]{GrothCote98}. In the cohomology spectral sequence of a Serre fibration \(F\to X\to Y\) over a connected CW complex, the term
\[
 E_2^{p,q}=H^p(Y,\mathcal H^q(F,\Z))
\]
uses transport along paths. A loop acts by transport of the fiber and inverse pullback on its cohomology. In Serre's filtration of cubical cochains by base dimension, the first differential after taking fiber cohomology is precisely the coboundary with this transport \cite[Chapitre~II, nos.~3 and~8, especially Proposition~6, pp.~453--454]{Serre1951}.

Take the mapping torus of a reflection of the circle. The fiber is connected, but the coefficient in degree one has monodromy \(-1\). On the circle a coefficient group \(M\) with monodromy \(t\) gives the two-term cochain complex \(M\xrightarrow{t^{-1}-1}M\), from one vertex and one edge. Multiplying the degree-one coordinate by \(-t\) gives the equivalent differential \(t-1\). The two rows for this fibration thus have differentials \(0\) and \(-2\). There are only two columns. The total space, the Klein bottle, has \(H^1=\Z\) and \(H^2=\Z/2\), in agreement with the cellular calculation using the relation \(aba^{-1}b=1\), whose exponent sums are \(0,2\).

The next diagrams on the page explain which group acts. Write \(BG\) here for a classifying \emph{space}. Work with discrete groups or compact Lie groups and closed subgroups, and with locally trivial numerable principal bundles over CW complexes. The two associated bundle constructions of Borel \cite[\S2, pp.~123--124, (a) and (b)]{Borel1953Fiber} give the following homotopy fibrations.
\begin{itemize}
\item For a principal right \(F\)-bundle \(P\to Y\), one has \(P\to Y\to BF\). Indeed \((EF\times P)/F\), for the diagonal action and \(EF\) a contractible free universal space, fibers over \(BF\) with fiber \(P\), and over \(Y\) with contractible fiber \(EF\).
\item For \(F\subset G\), one has \(G/F\to BF\to BG\). The associated bundle \(EG\times^G(G/F)\) is \(EG/F\) by \([e,gF]\mapsto egF\), and \(EG\) serves also as \(EF\). A loop in \(BG\) acts on \(G/F\) by left translation by the endpoint element of a lift. Only its class in \(\pi_0(G)=\pi_1(BG)\) matters up to homotopy.
\item If \(F\) is normal, \(EG/F\to BG\) is itself a principal \(G/F\)-bundle. The first construction gives \(BF\to BG\to B(G/F)\).
\end{itemize}
In the second case the action on \(H^q(G/F,\Z)\) can do more than permute the components. Put \(G=O(2)\) and let \(F\) be the stabilizer of the first unit vector. The orbit map identifies \(G/F\) with the circle. The reflection \(\operatorname{diag}(1,-1)\) fixes its only component and acts by \(-1\) on \(H^1\). In general, besides the permutation, one needs the action of the stabilizer on the cohomology of a component. Indeed the cohomology of a disjoint union is the product over the components, and translation transports one factor to another. Two choices of translation differ by an element of the stabilizer.

When \(G\) is discrete, only row zero survives for the fiber \(G/F\). Its coefficient \(\operatorname{Map}(G/F,\Z)\) is the \emph{coinduced} module. This is the meaning of the induced coefficient in the line marked \emph{Shapiro}. For infinite index the direct sum used in induction is smaller than the product used here. More generally, for a left \(F\)-module \(A\) use the functions \(u\colon G\to A\) satisfying \(u(fg)=fu(g)\), with \(G\) acting by right translations of the argument. Evaluation at \(1\) is the adjunction with restriction. This functor of \(A\) is exact by choosing coset representatives, and takes injectives to injectives because restriction is exact. Its \(G\)-invariants are the constant functions with values in \(A^F\). Taking an injective resolution gives Shapiro's isomorphism in every degree \cite[Chapter~I, \S3, Corollary, p.~114]{HochschildSerre1953Groups}. For the third fibration compare the calculation in Section~\ref{sec:vi4-answers}.

\sourcecredit{Grothendieck, cote~98, scan~24. The group letters vary between \(X\) and \(G\). The note uses a local system. The cancelled word before \emph{d\'efini} and the comparison with the permutation of components are difficult to read. The examples of GPT-6 Astra \cite[scan~24]{Astra98Notes2026} test the interpretations with constant coefficients or with the permutation alone.}

\subsection*{The complex of all cells}

In note~(4) Grothendieck forgets the operations of an \(\infty\)-groupoid \(X\) and keeps the source and target maps and, if possible, also the degeneracies or units. Thus \(X\) becomes a presheaf on the category \(\bigcirc\) of hemispheres, and he takes the complex \(\Ch_*(X)\) of all cells, divided by the units. This complex computes the homology of the presheaf, because it is an exact functor of the abelian presheaf \(\Z^{(X)}\), and for a representable presheaf it is a resolution of \(\Z\). But every connected component of a presheaf on \(\bigcirc\) has the homotopy type of a wedge of spheres (Theorem~\ref{thm:vi4-hemispheres}). So all homology groups of the complex are free, and they cannot be those of \(X\) if \(X\) has torsion in its homology.

\begin{example}\label{ex:vi4-order-two}
Let \(G\) be a group, considered as a groupoid with one object. The \(C\)-model \(BG\) of Counterexample~\ref{ce:vi4-realization} has one vertex, and in every dimension \(j\ge1\) its cells are the elements of \(G\). All cells of dimension \(j\ge2\) are units. If one divides \(\Ch_*(BG)\) by the units, there remain \(\Z\) in degree \(0\) and the free abelian group on the set \(G\smallsetminus\{1\}\) in degree~\(1\), and the boundary operator is zero. For a group with two elements this gives \(H_1=\Z\) instead of \(\Z/2\), and the groups \(H_i\) with \(i\ge2\) are zero, whereas \(H_3\) should be \(\Z/2\).

The composition of cells must not be forgotten. If one adds the relations~\eqref{eq:vi4-linear-relations}, one obtains the complex \(\Z\langle BG\rangle\), with \(\Z\) in degree \(0\), the abelianized group \(G^{\mathrm{ab}}\) in degree~\(1\) and nothing else. Now \(H_1\) is right, but the higher homology groups of \(G\) are still missing. One has to replace \(BG\) by a cellular model before one passes to the complex, or one has to add generators for the values of the operations, as in Corollary~\ref{cor:vi4-complex-of-all-cells}.
\end{example}

\subsection*{Strict \texorpdfstring{\(\infty\)}{infinity}-categories}

For strict \(\infty\)-categories there is an extensive theory of such complexes. Métayer replaces a strict \(\infty\)-category by a free one, that is, by one with a basis, and shows that the homology of the complex of the basis does not depend on the choice \cite[Theorem~6.1]{Metayer2003}. For a monoid this is the homology of the monoid, by a theorem of Lafont and Métayer \cite[Theorem~2 and Corollary~4]{LafontMetayer2009}, and Guetta proves that for every ordinary category one obtains the homology of its nerve \cite[Theorem~5.3.14]{Guetta2021}. For an ordinary groupoid Guetta and Métayer obtain the same homology using a resolution by strict \(\infty\)-groupoids with a basis \cite[Theorem~8.2.1 and Corollary~8.2.2]{GuettaMetayer2026}. For strict \(\infty\)-categories in general the homology of a polygraphic resolution can differ from that of the Street nerve. Ara and Maltsiniotis consider the strict \(2\)-category with one object that is freely generated by one \(2\)-cell. Its homotopy type is \(K(\Z,2)\), but the complex of the basis has the homology of the sphere \(S^2\) \cite[4.5.2]{Guetta2021}. By Theorem~\ref{thm:vi4-cellular-homology} this cannot happen for weak \(\infty\)-groupoids. The cellular \(C\)-model with one vertex \(v\) and one \(2\)-cell \(1_v\to1_v\) has the homotopy type of \(S^2\), with all its homotopy groups, while the strict composition leaves only the group~\(\pi_2\).
\section{The category of elements of an \texorpdfstring{\(\infty\)}{infinity}-groupoid}\label{sec:vi4-elements-groupoid}

A model of a coherator \(C\) is a presheaf on \(C\). So an \(\infty\)-groupoid \(X\) has a category of elements \(C/X\). Its objects are the pairs \((S,x)\) with an arity \(S\) and \(x\in X(S)\), and its arrows \((L,y)\to(S,x)\) are the arrows \(f\colon L\to S\) of \(C\) with \(f(x)=y\). Does \(C/X\) have the homotopy type of \(X\)? Grothendieck expects a statement of this kind. In March 1983 he writes that for an arbitrary coherator the category of \(\infty\)-groupoids should carry a topology for which the homotopy type of an \(\infty\)-groupoid \(X\) is that of the site of the \(\infty\)-groupoids over \(X\) \cite[scan~16]{GrothCote134-3}. Presumably it is the canonical topology, he adds, and he expects the same for \(n\)-groupoids and for stacks whose arrows need not be invertible. Later he says in note~(15) on scan~92 that the construction may need a topology other than the canonical one.

In 2007 Maltsiniotis proposed to prove the homotopy hypothesis in this way, by means of four conjectures \cite[pp.~16--17]{Maltsiniotis2007Infini}; see also \cite[Section~4.5]{Ara2010Thesis}.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item A coherator \(C\) is a test category, in the sense of Chapter~\ref{ch:vi4-test-categories}. In particular the presheaves on \(C\) are models for homotopy types, if one attaches to a presheaf the homotopy type of its category of elements.
\item A map \(X\to Y\) of \(C\)-models is a weak equivalence if and only if \(C/X\to C/Y\) is a weak equivalence of categories.
\item If \(C\) is a test category, \(\PSh(C)\) has a closed model structure in which the cofibrations are the monomorphisms (Theorem~\ref{thm:vi4-model-structures}). This structure can be transferred to \(\Mod(C)\) along the inclusion \(\Mod(C)\to\PSh(C)\) and its left adjoint. So there is a closed model structure on \(\Mod(C)\) in which a map is a weak equivalence, or a fibration, if and only if it is one in \(\PSh(C)\).
\item The two functors then form a Quillen equivalence.
\end{enumerate}
We prove (A) and~(B) for all coherators, and we show that (C) is false for all coherators. The construction that gives (A) and~(B) also shows that \(\Mod(C)\) is a closed model category, if one takes the cofibrations of Section~\ref{sec:vi4-semimodel}. This is what Grothendieck presumes on scan~19 of the letter. And it shows that for the \(\infty\)-groupoids of every coherator the canonical topology is the right one.

\subsection*{Free functors}

Let \(A\) be a small category. For a presheaf \(F\) on \(A\) and a functor \(R\colon A\to\Top\) put
\[
  F\otimes_AR=\colim_{(a\to F)}R(a),
\]
where \((a\to F)\) runs through the category of elements \(A/F\). This is compatible with colimits in \(F\) and in \(R\), and \(A(-,a)\otimes_AR=R(a)\). We call \(R\) \emph{free} if it is obtained from the empty functor by attaching functors of the form \(A(a,-)\times D^n\), with \(a\in A\) and \(n\ge0\), one after the other in a transfinite sequence. Here \(A(a,-)\times D^n\) is attached along a map \(A(a,-)\times S^{n-1}\to R'\), where \(R'\) is the part of \(R\) that is already constructed. By Yoneda's lemma this map is given by a map \(S^{n-1}\to R'(a)\). We call \(A(a,-)\times D^n\) a \emph{free ball} of \(R\) of dimension \(n\). Since \(F\otimes_A(A(a,-)\times D^n)=F(a)\times D^n\), the space \(F\otimes_AR\) is then a cell complex, and a free ball \(A(a,-)\times D^n\) of \(R\) contributes to it one ball \(D^n\) for each element of \(F(a)\).

\begin{lemma}\label{lem:vi4-free-functor}
Let \(R\colon A\to\Top\) be a free functor for which all spaces \(R(a)\) are contractible. For the presheaves \(F\) on \(A\) there are homotopy equivalences \(|A/F|\to F\otimes_AR\) that are natural in \(F\).
\end{lemma}

\begin{proof}
The classifying spaces \(B(a)=|A/a|\) form a functor \(B\colon A\to\Top\). It is free: its free balls correspond to the sequences \(a_0\to\cdots\to a_n\) of arrows that are not identities, and the ball of such a sequence is \(A(a_n,-)\times D^n\). The spaces \(B(a)\) are contractible, because \(A/a\) has a final object. The space \(F\otimes_AB\) is the classifying space of \(A/F\).

If \(R'\) is a free functor and \(R\) has contractible values, then there is a natural transformation \(R'\to R\), and any two are connected by a natural homotopy. One constructs them on one free ball after the other. This is possible because every map \(S^{n-1}\to R(a)\) extends to \(D^n\). So \(B\) and \(R\) are homotopy equivalent by means of natural transformations and natural homotopies. They induce homotopy equivalences between \(F\otimes_AB\) and \(F\otimes_AR\), and these are natural in \(F\).
\end{proof}

\sourcecredit{Free functors are the free complexes over a category of Dror Farjoun and of \cite[Section~3]{DavisLueck1998}, where the uniqueness and its consequences are proved. If the free balls are attached in the order of their dimension, the chain complexes of the spaces \(R(a)\) form an integrator for \(A\) in the sense of Definition~\ref{def:vi4-ab-integrator}.}

\subsection*{A resolution for a cellular theory}

Let \(T\) be a cellular theory over \(\Ar\) with a tower \((T_r)\), \(T_{r+1}=T_r[G_r]\), and let \(G=\coprod_rG_r\). It need not be contractible. For \(g\in G\) let \(j(g)\ge1\) be the dimension of the new arrow \(\gamma_g\colon\gl{j(g)}\to S_g\), and let \(f_g^-\) and \(f_g^+\) be its faces. We construct free functors \(R_r\colon T_r\to\Top\) with contractible values, together with maps \(|S|\to R_r(S)\) that are natural in \(S\in\Ar\). For a presheaf \(F\) on \(T_r\) write \(R_r(F)=F\otimes_{T_r}R_r\). So \(R_r(S)=R_r(T_r(-,S))\) for every arity \(S\). An element \(x\in F(\gl{j})\) defines a map
\[
  c_x\colon D^j=|\gl{j}|\longrightarrow R_r(\gl{j})\longrightarrow R_r(F),
\]
and \(c_{sx}\) and \(c_{tx}\) are the restrictions of \(c_x\) to the two hemispheres of the boundary of \(D^j\). So two parallel elements \(x,x'\in F(\gl{j})\) define a map \(c_x\cup c_{x'}\colon S^j\to R_r(F)\).

Let \(R_0(S)=|S|\). This functor on \(T_0=\Ar\) is free, with one free ball \(\Ar(\gl{j},-)\times D^j\) for each \(j\ge0\), and its values are contractible. Suppose that \(R_r\) is constructed. Let \(g\in G_r\) and \(j=j(g)\). The faces \(f_g^-\) and \(f_g^+\) are parallel elements of \(T_r(\gl{j-1},S_g)\). As \(R_r(S_g)\) is contractible, there is a map
\begin{equation}\label{eq:vi4-xi}
  \xi_g\colon D^j\longrightarrow R_r(S_g)\qquad\text{whose restriction to }S^{j-1}\text{ is }c_{f_g^-}\cup c_{f_g^+}.
\end{equation}
Let \(R_r'\colon T_{r+1}\to\Top\) be the left Kan extension of \(R_r\). It is free, with the same free balls, and \(F\otimes_{T_{r+1}}R_r'=R_r(F)\) for every presheaf \(F\) on \(T_{r+1}\). The new arrow \(\gamma_g\) defines a second map \(c_{\gamma_g}\colon D^j\to R_r'(S_g)\) with the same restriction to \(S^{j-1}\). The two maps together are a map \(S^j\to R_r'(S_g)\). Let \(R_{r+1}\) be obtained from \(R_r'\) by attaching, for every \(g\in G_r\), a free ball \(T_{r+1}(S_g,-)\times D^{j+1}\) along this map.

So for a presheaf \(F\) on \(T_{r+1}\) the complex \(R_{r+1}(F)\) consists of \(R_r(F)\) and of one ball \([g,y]\) of dimension \(j(g)+1\) for each \(g\in G_r\) and each \(y\in F(S_g)\). One half of the boundary of \([g,y]\) is mapped by \(c_{\gamma_g(y)}\), and the other half by \(y_*\xi_g\), where \(y_*\colon R_r(S_g)\to R_r(F)\) is induced by \(y\). In words, \([g,y]\) is a homotopy from the value \(\gamma_g(y)\) of the new operation to something that is formed with the cells of the diagram \(y\) by the operations of \(T_r\).

Altogether the complex \(R_r(F)\) has the following balls: one ball \([x]\) of dimension \(j\) for each \(j\ge0\) and each \(x\in F(\gl{j})\), with the characteristic map \(c_x\), and one ball \([g,y]\) of dimension \(j(g)+1\) for each \(g\in G_0\sqcup\cdots\sqcup G_{r-1}\) and each \(y\in F(S_g)\). If \(F\) is a subpresheaf of \(F'\), then \(R_r(F)\) is a subcomplex of \(R_r(F')\).

The values of \(R_{r+1}\) are contractible; this is shown in the proof of the next proposition. Finally let \(R\colon T\to\Top\) be the union of the left Kan extensions of the functors \(R_r\), and put \(R(F)=F\otimes_TR\) for a presheaf \(F\) on \(T\). This is the union of the complexes \(R_r(F)\).

\begin{proposition}\label{prop:vi4-attach-cell}
Let \(Y\) be a \(T_r\)-model, cellular or not, and let \(Y'\) be obtained from \(Y\) by attaching an \(n\)-cell~\(\beta\). Then \(R_r(Y)\cup[\beta]\) is a subcomplex of \(R_r(Y')\), and its inclusion in \(R_r(Y')\) is a homotopy equivalence. The same holds for \(T\) and \(R\) in place of \(T_r\) and~\(R_r\). Moreover the map
\begin{equation}\label{eq:vi4-resolution-free}
  |K|\longrightarrow R(F_T(K))
\end{equation}
is a homotopy equivalence for every globular set \(K\). In particular \(R(S)\) is contractible for every arity \(S\).
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:vi4-injective} \(Y\) is a submodel of \(Y'\). The faces of \(\beta\) belong to \(Y\), so the boundary of \([\beta]\) is mapped to \(R_r(Y)\), and \(R_r(Y)\cup[\beta]\) is a subcomplex. We prove the second assertion by induction on~\(r\), together with the contractibility of the spaces \(R_r(S)\), which is needed for the construction of \(R_{r+1}\). For \(r=0\) the models are globular sets, \(Y'=Y\cup\{\beta\}\), and \(R_0(Y)\cup[\beta]=R_0(Y')\).

\emph{From \(r\) to \(r+1\).} Let \(Y\) be a \(T_{r+1}\)-model. By Lemma~\ref{lem:vi4-restriction-step} the \(T_r\)-model \(Y'\) is the union of a sequence \(Y=W_{-1}\subset W_0\subset W_1\subset\cdots\). Here \(W_0\) is obtained from \(Y\) by attaching \(\beta\), and \(W_{k+1}\) is obtained from \(W_k\) by attaching one cell \(\gamma_g(y)\) for every \(g\in G_r\) and every \(y\in W_k(S_g)\) that is not in \(W_{k-1}(S_g)\). For \(k\ge0\) let \(K_k\) be the union of \(R_r(W_k)\) and of the balls \([g,y]\) with \(g\in G_r\) and \(y\in W_{k-1}(S_g)\). This is a subcomplex of \(R_{r+1}(Y')\), because \(\gamma_g(y)\) is a cell of \(W_k\) and \(y_*\xi_g\) has its values in \(R_r(W_{k-1})\). We have
\[
  R_{r+1}(Y)\cup[\beta]\ \subset\ K_0\ \subset\ K_1\ \subset\ \cdots,\qquad\bigcup_kK_k=R_{r+1}(Y').
\]
We show that all these inclusions are homotopy equivalences.

The complex \(K_0\) is the union of \(R_{r+1}(Y)\cup[\beta]\) and \(R_r(W_0)\), and the intersection of these two subcomplexes is \(R_r(Y)\cup[\beta]\). By the induction hypothesis \(R_r(Y)\cup[\beta]\to R_r(W_0)\) is a homotopy equivalence. So \(R_{r+1}(Y)\cup[\beta]\to K_0\) is one.

One obtains \(W_{k+1}\) from \(W_k\) by attaching the cells one after the other: \(W_k=V_0\subset V_1\subset\cdots\subset V_{\lambda}=W_{k+1}\), where \(V_{\alpha+1}\) is obtained from \(V_{\alpha}\) by attaching the cell \(x_{\alpha}=\gamma_{g_{\alpha}}(y_{\alpha})\), and where one takes unions at limit ordinals. Let \(L_{\alpha}\) be the union of \(K_k\), of \(R_r(V_{\alpha})\) and of the balls \([g_{\alpha'},y_{\alpha'}]\) with \(\alpha'<\alpha\). Then \(L_0=K_k\) and \(L_{\lambda}=K_{k+1}\). The complex \(L_{\alpha}\cup[x_{\alpha}]\cup[g_{\alpha},y_{\alpha}]\) arises from \(L_{\alpha}\) if one glues the ball \([g_{\alpha},y_{\alpha}]\) along the half of its boundary that is mapped by \((y_{\alpha})_*\xi_{g_{\alpha}}\) to \(R_r(W_k)\); the other half is the new ball \([x_{\alpha}]\). So \(L_{\alpha}\) is a deformation retract of \(L_{\alpha}\cup[x_{\alpha}]\cup[g_{\alpha},y_{\alpha}]\). Moreover \(L_{\alpha+1}\) is the union of the latter complex and of \(R_r(V_{\alpha+1})\), and the intersection of the two is \(R_r(V_{\alpha})\cup[x_{\alpha}]\). By the induction hypothesis \(R_r(V_{\alpha})\cup[x_{\alpha}]\to R_r(V_{\alpha+1})\) is a homotopy equivalence. So \(L_{\alpha}\to L_{\alpha+1}\) is one, and by transfinite composition \(K_k\to K_{k+1}\) is one. This proves the assertion for \(r+1\).

\emph{Contractibility.} Let the second assertion be true for some~\(r\). One obtains a globular set \(K\) from the empty one by attaching cells one after the other. Let \(K'=K\cup\{\beta\}\), and suppose that \(|K|\to R_r(F_{T_r}(K))\) is a homotopy equivalence. As \([\beta]\) is attached to \(R_r(F_{T_r}(K))\) in the same way as to \(|K|\), the map \(|K'|\to R_r(F_{T_r}(K))\cup[\beta]\) is a homotopy equivalence, and so is \(|K'|\to R_r(F_{T_r}(K'))\). By transfinite induction \(|K|\to R_r(F_{T_r}(K))\) is a homotopy equivalence for every \(K\). If \(K=S\) is an arity, then \(|S|\) is contractible, and \(R_r(F_{T_r}(S))=R_r(S)\).

\emph{The theory \(T\).} Let \(Y\) be a \(T\)-model, and let \(Y^{(r)}\) be the \(T_r\)-model that is obtained from \(Y\) by attaching \(\beta\) in \(\Mod(T_r)\). By the proof of Proposition~\ref{prop:vi4-restriction-tower} \(Y'\) is the union of the \(Y^{(r)}\). So \(R(Y')\) is the union of the complexes \(R_r(Y^{(r)})\), and \(R(Y)\cup[\beta]\) is the union of the complexes \(R_r(Y)\cup[\beta]\). The inclusions \(R_r(Y)\cup[\beta]\to R_r(Y^{(r)})\) are homotopy equivalences, and so is the inclusion of the unions. The statement on \(|K|\) follows as before.
\end{proof}

\begin{theorem}\label{thm:vi4-cellular-elements}
Let \(T\) be a cellular theory over \(\Ar\) with the set \(G\) of generators.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every presheaf \(F\) on \(T\) the category \(T/F\) has the homotopy type of the cell complex \(R(F)\), naturally in~\(F\). It has one ball of dimension \(j\) for each element of \(F(\gl{j})\), \(j\ge0\), and one ball of dimension \(j(g)+1\) for each \(g\in G\) and each element of \(F(S_g)\).
\item Let \(B\) be a full subcategory of \(T\) that contains the globes \(\gl{j}\), \(j\ge0\), and the arities \(S_g\), \(g\in G\). For every presheaf \(F\) on \(T\) the functor \(B/F\to T/F\) is a weak equivalence.
\item Let \(Y'\) be obtained from a \(T\)-model \(Y\) by attaching an \(n\)-cell. Then \(|T/Y'|\) is obtained from \(|T/Y|\), up to homotopy, by attaching an \(n\)-ball. In other words, \(|T/Y'|\) is the homotopy pushout of \(|T/Y|\) and \(|T/F_T(\gl{n})|\simeq\mathrm{pt}\) over \(|T/F_T(\bd\gl{n})|\simeq S^{n-1}\).
\item Let \(E\colon T\to\Top\) be a functor that extends \(S\mapsto|S|\). For the cellular \(T\)-models \(P\) there are homotopy equivalences \(|T/P|\to|P|_E=P\otimes_TE\) that are natural in~\(P\).
\end{enumerate}
\end{theorem}

\sourcecredit{The functor \(R\) and the theorem are ours.}

\begin{proof}
(a) The functor \(R\) is free and has contractible values, so Lemma~\ref{lem:vi4-free-functor} applies.

(b) The restriction of \(R\) to \(B\) is a free functor on \(B\), because all free balls of \(R\) have the form \(T(b,-)\times D^n\) with \(b\in B\). For the same reason \(F\otimes_BR=F\otimes_TR\) for every presheaf \(F\) on~\(T\). Let \((S,x)\) be an object of \(T/F\). The category of the objects of \(B/F\) over it is \(B/T(-,S)\). By Lemma~\ref{lem:vi4-free-functor} it has the homotopy type of \(T(-,S)\otimes_BR=R(S)\), which is contractible. So the functor is aspheric.

(c) follows from~(a) and from Proposition~\ref{prop:vi4-attach-cell}.

(d) Such a functor \(E\) exists, because \(T\) is cellular and the spaces \(|S|\) are contractible. There is a natural transformation \(R\to E\) that is the identity of \(|S|\) on \(R_0\). One constructs it on the free balls that belong to the generators, one after the other, because \(E(S_g)=|S_g|\) is contractible. It induces a map \(R(X)\to|X|_E\) for every \(T\)-model \(X\), natural in \(X\). The functor \(X\mapsto|X|_E\) from \(\Mod(T)\) to \(\Top\) preserves colimits. So if \(Y'\) is obtained from \(Y\) by attaching a cell \(\beta\), then \(|Y'|_E\) is obtained from \(|Y|_E\) by attaching a ball. If \(R(Y)\to|Y|_E\) is a homotopy equivalence, then so are \(R(Y)\cup[\beta]\to|Y'|_E\) and, by Proposition~\ref{prop:vi4-attach-cell}, \(R(Y')\to|Y'|_E\). The assertion follows by transfinite induction.
\end{proof}

In~(c) the cell is attached in \(\Mod(T)\). The model \(Y'\) is much larger than the amalgamated sum of presheaves, since the new cell can be composed with all the cells of \(Y\). The theorem says that this has no effect on the homotopy type. The reason is that the operations of \(T\) are free: every new value of an operation comes with a ball that contracts it. We have not used the expansion property, and the theory \(T\) need not be contractible.

By cellular approximation one can choose the maps \(\xi_g\) in such a way that the image of \(\xi_g\) lies in the union of the balls of dimension at most \(j(g)\). Then \(R(F)\) is a CW complex, and one obtains a complex for the homology of \(T/F\).

\begin{corollary}\label{cor:vi4-complex-of-all-cells}
Let \(F\) be a presheaf on \(T\). Let \(L_n(F)\) be the free abelian group whose basis consists of the elements of \(F(\gl{n})\) and of the pairs \((g,y)\) with \(g\in G\), \(j(g)=n-1\) and \(y\in F(S_g)\). With the boundary operators
\begin{equation}\label{eq:vi4-complex-of-all-cells}
  \bd x=tx-sx,\qquad \bd(g,y)=\gamma_g(y)-y_*(\xi_g)
\end{equation}
these groups form a complex, and its homology groups are those of \(|T/F|\). Here \(\xi_g\in L_{j(g)}(T_r(-,S_g))\), for \(g\in G_r\), is any chain with \(\bd\xi_g=f_g^+-f_g^-\).
\end{corollary}

To see that the choice of chain is immaterial, suppose inductively that an isomorphism \(\Phi\) from the first complex to the second has been constructed at stage \(r\), fixing the globular cells. In the second complex of \(T_r(-,S_g)\) choose \(b_g\) with \(\bd b_g=\xi'_g-\Phi(\xi_g)\). This is possible since the difference is a cycle of positive degree and the representable has contractible category of elements. Send \((g,y)\) to \((g,y)+y_*b_g\). Its boundary is \(\gamma_g(y)-y_*\Phi(\xi_g)\), as required. The change is invertible since the correction uses only the preceding stage, and it is natural in \(F\).

If the generators include a composition \(c\colon\gl{1}\to P_1\) and a unit \(e\colon\gl{1}\to\gl{0}\), one can take \(\xi_c=u_1+u_2\) and \(\xi_e=0\). So \(\bd(c,(x,y))=y\circ x-x-y\) and \(\bd(e,x)=1_x\). In \(H_1\) one obtains the relations~\eqref{eq:vi4-linear-relations} for these two operations; in higher dimensions the pairs \((g,y)\) contribute homology groups of their own.

\subsection*{The homotopy type}

\begin{theorem}\label{thm:vi4-elements-homotopy}
Let \(C\) be a coherator over \(\Ar\), and let \(N\) be the nerve of Section~\ref{sec:vi4-homology-groupoid}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(C\)-model \(X\) the category \(C/X\) has the homotopy type of \(X\): \(|C/X|\), \(|N(X)|\) and \(|QX|_E\) are isomorphic in \(\Hot\), naturally in \(X\).
\item A map \(X\to Y\) of \(C\)-models is a weak equivalence if and only if \(C/X\to C/Y\) is a weak equivalence of categories.
\end{enumerate}
\end{theorem}

\sourcecredit{Part~(b) is Conjecture~B of \cite{Maltsiniotis2007Infini}. The proof is ours. It uses the expansion property (Theorem~\ref{thm:vi4-transfer}), which rests on \cite{OpenAI2026HH}. For the weak \(\omega\)-groupoids of Batanin, which are defined by operads, Cisinski recovers the homotopy type of a space from the category of elements of its \(\omega\)-groupoid \cite[3.13 and Theorem~4.4]{Cisinski2007}.}

\begin{proof}
(a) Let \(E\) be an extension of \(C\) in \(\Top\) with \(E(S)=|S|\). Let \(A\) be a contractible cofibrant \(C\)-model. We claim that \(|C/A|\) is contractible. By the proof of Theorem~\ref{thm:vi4-cellular-elements}(d) the map \(R(P)\to|P|_E\) is a homotopy equivalence if \(P\) is cellular. The same is then true for the retracts of cellular models, hence for \(A\). A vertex \(F_C(\gl{0})\to A\) is a weak equivalence between cofibrant models. So \(|A|_E\) is weakly equivalent to \(|F_C(\gl{0})|_E=|\gl{0}|\) by Proposition~\ref{prop:vi4-fundamental}(b), and the claim is proved.

Let \(\cA\) be a small full subcategory of \(\Mod(C)\) whose objects are contractible and cofibrant, and which contains the models \(F_C(S)\) for all arities \(S\) and the models \(\Delta_C^n\) for all \(n\ge0\). For a \(C\)-model \(X\) let \(\cA/X\) be the category of the maps \(A\to X\) with \(A\in\cA\). There are two functors
\begin{equation}\label{eq:vi4-two-functors}
  C/X\longrightarrow\cA/X\longleftarrow\Delta/N(X),
\end{equation}
which send \(x\in X(S)\) to the corresponding map \(F_C(S)\to X\), and a simplex of \(N(X)\) to itself, considered as a map \(\Delta_C^n\to X\). The category of the objects of \(C/X\) over an object \(A\to X\) of \(\cA/X\) is \(C/A\). So the first functor is aspheric, by the claim. The category of the objects of \(\Delta/N(X)\) over \(A\to X\) is \(\Delta/N(A)\), and it has the homotopy type of \(N(A)\). By Proposition~\ref{prop:vi4-nerve}(a) \(N\) preserves weak equivalences, and it sends the final model to a point. So \(N(A)\) is contractible, and the second functor is aspheric as well. Hence both functors are weak equivalences. They are natural in \(X\), and \(|\Delta/N(X)|\simeq|N(X)|\). The rest is Proposition~\ref{prop:vi4-nerve}(b).

(b) By~\eqref{eq:vi4-two-functors} we have to show that \(X\to Y\) is a weak equivalence if and only if \(N(X)\to N(Y)\) is one. If \(X\to Y\) is one, then so is \(N(X)\to N(Y)\). Conversely, let \(N(X)\to N(Y)\) be a weak equivalence. As \(N\) induces an equivalence of the homotopy categories, \(X\to Y\) becomes an isomorphism in \(\Ho(\Mod(C))\). By Lemma~\ref{lem:vi4-homotopy-classes}(b), whose proof does not depend on this section, \(X\to Y\) is a weak equivalence.
\end{proof}

So the homology of an \(\infty\)-groupoid \(X\) is the homology of the complex \(L_*(X)\) of Corollary~\ref{cor:vi4-complex-of-all-cells}, without any condition on \(X\). In note~(4) on scan~90 of cote~134-3 Grothendieck takes the complex of all cells of \(X\) with the boundary operator \(tx-sx\). It has the wrong homology, as we saw in Example~\ref{ex:vi4-order-two}. It becomes right if one adds one generator for each value of each operation \(\gamma_g\), in one dimension higher. This is the direct description, in terms of the structure of \(X\), for which he looks in the letter to Breen \cite[scan~47]{GrothCote134-2}. There he wants to admit local coefficients. This is possible, too.

\begin{corollary}\label{cor:vi4-local-coefficients}
Let \(X\) be a \(C\)-model, and let \(M\colon\vpi_1(X)\to\Ab\) be a local system. For an arity \(S\) and \(y\in X(S)\) let \(M(y)\) be the limit of the groups \(M(y(v))\) over the vertices \(v\) of \(S\) and over the arrows of \(\vpi_1(F_C(S))\) between them. The homology groups of \(X\) with coefficients in \(M\) are those of the complex
\[
  L_n(X,M)=\bigoplus_{x\in X_n}M(x)\ \oplus\bigoplus_{j(g)=n-1,\ y\in X(S_g)}M(y),
\]
with the boundary operators~\eqref{eq:vi4-complex-of-all-cells}, in which an element of \(M(y)\) is transported to the groups \(M(f(y))\) for the arrows \(f\colon L\to S\) of \(C\) by the maps that are induced by \(\vpi_1(F_C(L))\to\vpi_1(F_C(S))\). The cohomology groups are those of the corresponding complex of products.
\end{corollary}

\begin{proof}
The model \(F_C(S)\) is contractible, so there is exactly one arrow of \(\vpi_1(F_C(S))\) between two vertices of \(S\). Hence \(M(y)\to M(y(v))\) is an isomorphism for every \(v\), and all maps \(M(y)\to M(f(y))\) are isomorphisms. So \((S,y)\mapsto M(y)\) is a local system on \(|C/X|\). In the same way \(M\) defines local systems on the other two categories of~\eqref{eq:vi4-two-functors}, and on \(|N(X)|\) one obtains the usual one. The complex \(L_*(X,M)\) is that of the cellular chains of \(R(X)\) with coefficients in this local system.

Here is the identification of the paths in this description. For each object \(a\colon A\to X\) of \(\cA/X\) choose a vertex \(v_A\) of \(A\). An arrow \(h\) from \(a\) to \(b\colon B\to X\) gives the image under \(b\) of the unique arrow \(h(v_A)\to v_B\) in \(\vpi_1(B)\). Uniqueness gives compatibility with composition. Conversely, represent each vertex of \(X\) by its map from \(F_C(\gl{0})\), and each edge by the path through its map from \(F_C(\gl{1})\) along the two face inclusions, traversing the second backwards. Parallel edges joined by a \(2\)-cell give the same path class, by mapping both diagrams to the object represented by that \(2\)-cell. Likewise the path of a composite equals the concatenation, by mapping to the object represented by its diagram of shape \(P_1\). These functors between the fundamental groupoid of \(|\cA/X|\) on its vertices and \(\vpi_1(X)\) are inverse up to natural isomorphism. Indeed the chosen vertex maps \(F_C(\gl{0})\to A\) give the comparison, natural since an edge in \(B\) from \(h(v_A)\) to \(v_B\) supplies the required path over \(b\).

On cochains take the product, transpose the incidence coefficients and invert each transport before summing, as for the complex of a basis. Each boundary has finite support. In the change of chains above the same argument works with coefficients, since over each \(F_C(S_g)\) the system is constant up to the unique transports. The identification with the homotopy type of \(X\) uses \hyperlink{viaboundedinput}{bounded expansion} through Theorem~\ref{thm:vi4-elements-homotopy}.
\end{proof}

The next theorem concerns all contractible theories, cellular or not. In a theory of this kind the operations may satisfy equations.

\begin{theorem}\label{thm:vi4-contractible-test}
Let \(T\) be a contractible \(\Ar\)-theory.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(T\)-model \(X\) the category \(T/X\) has the homotopy type of \(X\). More precisely, for every map of theories \(\chi\colon C\to T\) from a coherator the functor \(C/\chi^*X\to T/X\) is aspheric. A map \(X\to Y\) of \(T\)-models is a weak equivalence if and only if \(T/X\to T/Y\) is one.
\item \(T\) is totally aspheric. If there is a \(T\)-model \(X\) with \(\pi_n(X,x)\ne1\) for some \(n\ge1\) and some \(x\in X_0\), then \(T\) is a strict test category.
\item Every coherator \(C\) is a strict test category, and the inclusion of \(\Mod(C)\) in \(\PSh(C)\) induces an equivalence of \(\Ho(\Mod(C))\) with the localization of \(\PSh(C)\) by its weak equivalences.
\end{enumerate}
\end{theorem}

\sourcecredit{That every coherator is a test category is Conjecture~A of \cite{Maltsiniotis2007Infini}; it is repeated in the introduction of \cite{Ara2012}. For the theory \(\ThetaTilde\) of strict \(\infty\)-groupoids (b) is the theorem of \citet[Theorem~8.3 of the arXiv version]{Ara2012}, who hoped to deduce from it the statement on coherators. Here the deduction goes in the opposite direction. The proof is ours. Part~(a) uses \hyperlink{viaboundedinput}{bounded expansion} through Theorem~\ref{thm:vi4-elements-homotopy}, and both test category assertions follow from~(a).}

\begin{proof}
(a) A map \(\chi\) exists by Proposition~\ref{prop:vi4-weakly-initial}. Let \((S,x)\) be an object of \(T/X\). An object of \(C/\chi^*X\) over \((S,x)\) is an arity \(L\) with an arrow \(f\colon L\to S\) of \(T\); the element of \(X(L)\) is \(f(x)\). So the category of these objects is \(C/\chi^*F_T(S)\). As \(T\) is contractible, \(F_T(S)\) is contractible, and by Theorem~\ref{thm:vi4-elements-homotopy}(a) this category is aspheric. The last assertion follows from Theorem~\ref{thm:vi4-elements-homotopy}(b), because \(\chi^*\) does not change the underlying globular sets.

(b) The final model is contractible, so \(T=T/1\) is aspheric by~(a). Let \(S\) and \(S'\) be arities. The product of the presheaves \(T(-,S)\) and \(T(-,S')\) is a \(T\)-model. Its underlying globular set is the product of two contractible globular sets, and it is contractible. So the product is aspheric, by~(a). If \(X\) is as in the second assertion, then \(|T/X|\) is not discrete, and \(T\) is a strict test category by Corollary~\ref{cor:vi4-strict-theorem}.

(c) A group \(\pi\ne1\), considered as a groupoid with one object, is a \(C\)-model with \(\pi_1=\pi\) (Example~\ref{ex:vi4-theories}(a)). So~(b) applies to \(C\). By Theorem~\ref{thm:vi4-weak-test} the functor \(F\mapsto|C/F|\) induces an equivalence of the localization of \(\PSh(C)\) with \(\Hot\). Its composite with the functor from \(\Ho(\Mod(C))\) is isomorphic to \(X\mapsto|N(X)|\), by Theorem~\ref{thm:vi4-elements-homotopy}(a), and this is an equivalence by Proposition~\ref{prop:vi4-nerve}(b).
\end{proof}

\begin{example}\label{ex:vi4-contractible-theories}
(a) Let \(C\) be a bounded coherator and \(n\ge1\). The sets \(C_{\le n}(S,L)=\Mod(C)(\tau_nF_C(S),\tau_nF_C(L))\) form a theory, which is contractible because the models \(\tau_nF_C(S)\) are contractible (Theorem~\ref{thm:vi4-n-types}). The adjunction identifies \(C_{\le n}(S,L)\) with the diagrams of shape \(S\) in \(\tau_n F_C(L)\). In particular the arity colimits have the required universal property. Every such diagram lifts to \(F_C(L)\), as in the proof of that theorem, so \(C\to C_{\le n}\) is full. An \(n\)-groupoid evaluates a diagram through the truncation by adjunction, hence factors through this theory. Conversely, for \(j\ge n\) the arrows \(\sigma\) and \(\tau\) from \(\gl{j}\) to \(\gl{j+1}\) become equal and invertible in \(C_{\le n}\), so its models restrict to \(n\)-groupoids of type \(C\) (Definition~\ref{def:vi4-n-groupoid}). An ordinary nontrivial group is among these models. Hence \(C_{\le n}\) is a strict test category, and \(C_{\le n}/X\) has the homotopy type of \(X\) for every \(n\)-groupoid \(X\). For \(n=1\) it is equivalent to the category of the finite non-empty sets.

(b) Take the theory \(\mathsf{D}\) of Example~\ref{ex:vi4-theories}(c), and let \(Y\) be a space. The objects of \(\mathsf{D}/\Pi_{\infty}(Y)\) are the continuous maps \(|S|\to Y\), and the arrows are all continuous maps over \(Y\). This category has the homotopy type of \(Y\).
\end{example}

By Theorem~\ref{thm:vi4-cellular-elements}(b) the same is true of the full subcategories \(B\) of a coherator \(C\) that contain the globes and the arities \(S_g\): they are strict test categories, and \(B/X\) has the homotopy type of \(X\) for every \(C\)-model~\(X\).

\subsection*{A shorter way}

The proofs above use the homotopy hypothesis. One can also deduce the homotopy hypothesis for coherators from bounded expansion by beginning with the category of elements. This is shorter, and one needs neither the comparison of different coherators nor algebraic Kan complexes. Claude Opus~5.6 gives this proof in \cite[Sections~5--8]{Coherators2026}, using the same \hyperlink{viaboundedinput}{bounded expansion} for one coherator. The steps are the following.

Let \(C_0\) be a bounded coherator. Because of the expansion property (Theorem~\ref{thm:vi4-bounded-expansion}) a contractible cellular \(C_0\)-model \(A\) is a retract of a model that is obtained from \(F_{C_0}(\gl{0})\) by elementary expansions. By Theorem~\ref{thm:vi4-cellular-elements}(c) such an expansion does not change the homotopy type of the category of elements. So \(C_0/A\) is aspheric. For a contractible \(C_0\)-model \(Z\) choose a vertex \(z\). Over \(Z\) factor the map from \(A\amalg F_{C_0}(\gl{0})\) given by \(A\to Z\) and \(z\), functorially, into a relative cellular map followed by a trivial fibration. Write \(\Phi(A)\) for the middle object. Close the free arities over \(Z\) under finite iterations of \(\Phi\). This small full subcategory over \(Z\) is contractible by \(\id\to\Phi\leftarrow\mathrm{const}_z\), and its objects are cellular and contractible. The category of objects of \(C_0/Z\) over such an \(A\) is \(C_0/A\), so Theorem~A gives the assertion for \(Z\) \cite[Proposition~5.4]{Coherators2026}. Now let \(T\) be a contractible theory, and let \(\chi\) be a map from \(C_0\) to the theory over \(\ThetaZero\) that is contained in~\(T\). Again by Theorem~A the functor \(C_0/\chi^*X\to T/X\) is a weak equivalence for every \(T\)-model \(X\). In particular \(T/X\) is aspheric for \(X\) contractible \cite[Theorem~5.5]{Coherators2026}. Taking the final model and products of representables gives total asphericity. To obtain Conjecture~A for a coherator \(C\) before proving the homotopy hypothesis, consider the two faces \(\gl{0}\rightrightarrows\gl{1}\). No arrow \(S\to\gl{0}\) equalizes them. Indeed, take the arrow from \(0\) to \(1\) in the \(C\)-model \(\Codisc(\{0,1\})\) of Example~\ref{ex:vi4-theories}(a). Its two ends remain distinct after restriction to \(S\), as one sees at any vertex of \(S\). Now apply Corollary~\ref{cor:vi4-strict-criterion}. Compare the separating interval of \cite[Theorem~6.1]{Coherators2026}.

For Conjecture~B the key step is the converse. Suppose that \(C_0/Z\) is aspheric. Then \(Z\) has a vertex since \(C_0/Z\) is nonempty. We show by induction on \(n\) that for every such \(Z\) each boundary of dimension at most \(n\) can be filled. Factor a vertex of \(Z\) into a relative \(J\)-cellular map followed by a fibration \(P\to Z\). Then \(P\) is contractible by bounded expansion. The functor \(C_0/P\to C_0/Z\) is thus a weak equivalence. For Theorem~B of Quillen one needs invariance of the comma categories under arrows of \(C_0/Z\). Indeed, a map between free arities is a weak equivalence, and remains one after pullback along a fibration by the lifting argument in \cite[Lemma~3.5]{Coherators2026}. Such weak equivalences induce weak equivalences of categories of elements by the factorization argument below, which uses bounded expansion and Theorem~A and does not presuppose the converse. Thus by Theorem~B the models \(P\times_ZF_{C_0}(S)\), for the maps \(F_{C_0}(S)\to Z\), have aspheric categories of elements, too. The induction hypothesis applied over a cell \(w\) of dimension \(j\le n\) lifts \(w\) with prescribed boundary up to replacing the generating cell of \(F_{C_0}(\gl{j})\) by a parallel one. Join the latter to the generator by a filler in the free globe and lift its image along the fibration. This gives an exact lift. Lifting each face in order of dimension gives a lift of a boundary of dimension \(n+1\) to \(P\), where it can be filled \cite[Lemma~7.4 and Proposition~7.5]{Coherators2026}. \par To pass to maps, first observe that weak equivalences induce weak equivalences of categories of elements. Indeed, for a trivial fibration the comma categories come from contractible pullbacks over free arities. For a general weak equivalence take a cellular replacement of its source and factor the composite as a relative \(J\)-cellular map followed by a fibration. The first factor induces a weak equivalence on categories of elements by the calculation for expansions. It is also a weak equivalence by bounded expansion, so the fibration is trivial. Conversely, if the functor on categories of elements is a weak equivalence, the same factorization reduces the question to a fibration. Pull it back over each free globe in the target. By Theorem~B the pullbacks have aspheric categories of elements, so are contractible by the preceding argument. Their projections to the free globes are thus trivial fibrations, which gives the required lifts of boundaries over each target cell \cite[Theorem~7.1]{Coherators2026}. The homotopy hypothesis comes at the end. For a space \(Y\) one compares \(C/\Pi_{\infty}(Y)\) with~\(Y\), by means of the path fibration and by induction on the degree of the homotopy groups \cite[Proposition~8.1 and Theorem~8.2]{Coherators2026}.

In the other direction Conjecture~B for a coherator implies the expansion property for it, by Theorem~\ref{thm:vi4-cellular-elements}(c). So a theorem of this kind cannot be avoided.

\subsection*{The canonical topology}

We return to the expectation of March 1983. Let \(B\) be a full subcategory of \(C\). By means of the functor \(b\mapsto F_C(b)\) we consider it as a subcategory of \(\Mod(C)\). As in Section~\ref{sec:vi4-topologies} let \(T_B\) be the topology on \(\Mod(C)\) for which a sieve of \(X\) is covering if it contains all maps \(F_C(b)\to X\) with \(b\in B\). In other words, a family \(X_i\to X\) is covering if every diagram of a shape \(b\in B\) in \(X\) can be lifted to one of the~\(X_i\).

\begin{theorem}\label{thm:vi4-canonical-topology}
Let \(C\) be a coherator over \(\Ar\) with the set \(G\) of generators, and let \(B\) be a full subcategory of \(C\) that contains the globes \(\gl{j}\), \(j\ge0\), and the arities \(S_g\), \(g\in G\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(\infty\)-groupoid \(X\) of type \(C\) the homotopy type of the site \(\Mod(C)_{/X}\), with the topology \(T_B\), is that of~\(X\).
\item If \(B\) has no other objects than these, then \(T_B\) is the canonical topology of \(\Mod(C)\).
\end{enumerate}
\end{theorem}

\sourcecredit{For the canonical topology and for every coherator this is what Grothendieck expects on scan~16 of cote~134-3. The proof is ours. The identification of homotopy types in~(a) uses \hyperlink{viaboundedinput}{bounded expansion} through the category of elements. The determination of the topology in~(b) uses the normal form.}

\begin{proof}
(a) By~\eqref{eq:vi4-top-subcategory} the homotopy type of the site is \(|B/X|\). It is that of \(C/X\) by Theorem~\ref{thm:vi4-cellular-elements}(b), and one concludes with Theorem~\ref{thm:vi4-elements-homotopy}(a).

(b) Let \(Y\) and \(X\) be \(C\)-models. A morphism from \(Y\) to \(X\), as presheaves on \(B\), is a map of globular sets that commutes with the operations \(\gamma_g\), because these are arrows of \(B\). By Lemma~\ref{lem:vi4-structures} it is a map of \(C\)-models. So the functor \(\Mod(C)\to\PSh(B)\) is fully faithful, and the representable presheaves on \(\Mod(C)\) are sheaves for \(T_B\). Therefore the canonical topology is finer than~\(T_B\).

Conversely, let a sieve of \(X\) be covering for the canonical topology, and let \(F_C(b)\to X\) be a map with \(b\in B\). The inverse image of the sieve is a covering sieve of \(F_C(b)\), and we have to show that it contains the identity. Suppose that it does not. Then no map in it has a section. So the sieve \(\mathcal R\) of all maps \(V\to F_C(b)\) that have no section is covering for the canonical topology, and \(F_C(b)\) is the direct limit of the models \(V\) in \(\mathcal R\). We show that this is impossible. By Theorem~\ref{thm:vi4-normal-form}(a) a cell of a cellular model is either an element of the basis or of the form \(\gamma_g(y)\), but not both.

Let \(b=\gl{j}\), and let \(e\) be the cell \(\id_b\) of \(F_C(b)\), which forms the basis together with its iterated sources and targets. Let \(U\) be the set of the cells of \(F_C(b)\) that are different from \(e\) and do not have \(e\) as an iterated source or target. If \(y\) is a diagram of shape \(S_g\) in \(U\), then \(\gamma_g(y)\) and its iterated sources and targets have the form \(\gamma_{g'}(y')\) or the form \(y(z)\) with a cell \(z\) of \(S_g\). None of them is \(e\), so \(U\) is a submodel. The images of all maps in \(\mathcal R\) are contained in \(U\), because a cell of \(V\) that is mapped to \(e\) defines a section. So \(F_C(b)\) would be equal to \(U\), but \(e\) is not in \(U\).

Let \(b=S_{g_0}\) be an arity that is not a globe. A map \(F_C(\gl{i})\to F_C(b)\) has no section. For by Proposition~\ref{prop:vi4-category-determines}(a) a section would be an injective map \(b\to\gl{i}\) of globular sets, and the only arities among the globular subsets of \(\gl{i}\) are globes. As in the proof of Lemma~\ref{lem:vi4-injective}(a) \(F_C(b)\) is contained in a contractible globular set \(W\), and we can choose \(W\) in such a way that all pairs of parallel cells have at least two fillers. By Lemma~\ref{lem:vi4-structures} a structure of \(C\)-model on \(W\) is obtained by choosing a filler \(\gamma_g(y)\) for every \(g\in G\) and every \(y\in W(S_g)\), for one stage of the tower after the other. If \(y\) is a diagram in \(F_C(b)\) for which \(F_C(S_g)\to F_C(b)\) has no section, we choose for \(\gamma_g(y)\) the value in \(F_C(b)\). This is possible, and with these choices all arrows \(\gl{i}\to S\) of \(C\) act on the diagrams \(y\colon S\to F_C(b)\) without a section as they do in \(F_C(b)\). One sees this by induction on the stages, because with \(y\) all diagrams that are composites \(S'\to F_C(S)\to F_C(b)\) have no section. In the other cases we choose any filler. But for \(g=g_0\) and \(y=\id_b\) we choose one that is different from the cell \(\gamma_{g_0}\) of \(F_C(b)\). Then for every \(V\) in \(\mathcal R\) the composite \(V\to F_C(b)\subset W\) is a map of \(C\)-models. If \(F_C(b)\) were the direct limit of the \(V\), these maps would define a map of \(C\)-models \(\psi\colon F_C(b)\to W\). It would be the inclusion, because all maps \(F_C(\gl{i})\to F_C(b)\) belong to \(\mathcal R\). But \(\psi(\gamma_{g_0})\) is the value of \(\gamma_{g_0}\) at the diagram \(\id_b\) in \(W\), and this is another cell.
\end{proof}

So the topos of the sheaves on \(\Mod(C)\) for the canonical topology is \(\PSh(B)\), with the smallest possible \(B\). By Corollary~\ref{cor:vi4-largest-tower} this category depends only on \(C\), and not on the choice of a tower. To an \(\infty\)-groupoid \(X\) one can attach the topos \(\PSh(B)/X\), which is functorial in \(X\) and has the homotopy type of~\(X\).

For the category \(\Cat\) the canonical topology does not work, as note~(19) on scan~92 says. It sees only the \(2\)-skeleton of the nerve (scans~22 and~23, Section~\ref{sec:vi4-topologies}). On scan~16 the marginal objection is crossed out. Note~(15) on scan~92 qualifies the expectation.

\emph{The canonical topology on ordinary groupoids.} Here take for \(B\) the full subcategory of \(\Gpd\) on the groupoids \(\Codisc(E)\) with one, two or three objects, up to isomorphism. The restriction of the Yoneda functor to these tests is fully faithful. The three tests give objects, arrows and composable pairs with their composites. The maps of tests give the sources, targets, units, inverses and the three sides of each triangle. So \(T_B\) is subcanonical.

As above, it suffices to rule out the sieve of maps without a section on each test. A functor \(V\to\Codisc(E)\) has a section precisely when a single component of \(V\) meets every label in \(E\). Indeed, choose one lift of each label there and arrows from a fixed lift to the others. Their quotients give a section. For one label the sieve therefore sees only the empty groupoid and cannot distinguish the two maps to \(\Codisc(\{0,1\})\). For two labels it cannot distinguish two functors to the one-object groupoid \(\Z\) assigning different integers to the arrow between the labels.

For three labels \(0,1,2\), assign zero to the edges \(01,12\) and one to \(02\), changing signs on reversal and assigning zero to loops. On every component of every \(V\) in the sieve this defines a functor to \(\Z\), since at most two labels occur there. These functors are compatible under restriction, but on the triangle they violate composition. Thus none of the three sieves is covering for the canonical topology, which proves that this topology is \(T_B\).

For a group \(\pi\), viewed as a one-object groupoid, an object of \(B/\pi\) is given by labels \(a_i\in\pi\) on \(E\), up to simultaneous right translation. The arrow \(i\to j\) has value \(a_j a_i^{-1}\). Keep the labels themselves, with maps of finite sets preserving them. The category so obtained gives a covering of \(|B/\pi|\) on realization. Indeed an arrow lifts uniquely once a lift of either end is chosen. For the target end one simply restricts the labels. For the source end the label of any one vertex fixes the common translation at the target. Thus each simplex lifts uniquely at any chosen vertex.

Taking the image of a labelling gives a homotopy equivalence with the poset of nonempty subsets of \(\pi\) of size at most three. Choose one enumeration of each subset. These enumerations give a section and each labelling maps naturally to the enumeration of its image. The nerve of the poset subdivides the \(2\)-skeleton of the simplex on \(\pi\). This skeleton is simply connected. Collapsing the cone from a fixed vertex on the graph of the other vertices gives a bouquet with one \(2\)-sphere for each triple missing that vertex. Thus for \(|\pi|>3\) the universal cover has nonzero second homology. It is the \emph{homotopy type} of this cover that the skeleton describes. For example, an involution fixes the midpoint of the edge joining it to the identity in the simplex.

In the models of a coherator the higher operations are independent, and the canonical topology has to take account of them. For the \(n\)-groupoids mentioned on scan~16, take a \emph{bounded} coherator \(C\) and \(n\ge1\). The topology defined by \(C_{\le n}\) in Example~\ref{ex:vi4-contractible-theories}(a) gives the right homotopy types. This application uses \hyperlink{viaboundedinput}{bounded expansion} through truncation and the comparison with categories of elements.

The stacks whose arrows need not be invertible are treated at the end of this section.

\subsection*{The model category of \texorpdfstring{\(\infty\)}{infinity}-groupoids}

\begin{theorem}\label{thm:vi4-model-category}
Let \(C\) be a coherator over \(\Ar\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item With the weak equivalences, the fibrations and the cofibrations of Section~\ref{sec:vi4-semimodel}, \(\Mod(C)\) is a closed model category. It is cofibrantly generated by \(I_C\) and \(J_C\), all its objects are fibrant, and it is proper.
\item For every extension \(E\) of \(C\) in \(\Top\) the functors \(|\cdot|_E\) and \(\Pi_{\infty}\) form a Quillen equivalence between \(\Mod(C)\) and \(\Top\). The functors \(K\mapsto K\otimes\Delta_C\) and \(N\) form a Quillen equivalence between \(\sSet\) and \(\Mod(C)\).
\item Let \(C\) be bounded and \(n\ge0\). The \(n\)-groupoids of type \(C\) form a closed model category as well, with the weak equivalences and the fibrations of \(\Mod(C)\).
\end{enumerate}
\end{theorem}

\sourcecredit{That the \(\infty\)-groupoids form a model category is presumed on scan~19 of the letter. Henry obtained a semi-model category, under the condition that the expansion property holds \cite[5.3.5]{Henry2016}, and \cite{OpenAI2026HH} proved this condition for the coherators with Ara's bound. Roytman's draft announces a closed model structure for every coherator, without a proof \cite{Roytman2026}. For \(n\)-groupoids the existence of the semi-model structure was known for \(n=3\) for the coherators with weak inverses adjoined \cite[Theorem~4.10]{Lanari2018}. The proof is ours. We use the transfer of \hyperlink{viaboundedinput}{bounded expansion} through the category of elements in~(a) and the homotopy hypothesis and nerve in~(b). Part~(c) uses~(a) and boundedness of \(C\) for truncation.}

\begin{proof}
(a) Let \(X\) be a \(C\)-model, which need not be cofibrant, let \(x\) be a cell of \(X\), and let \(X\to X^+\) be the elementary expansion at \(x\). It is obtained by attaching first a cell \(x'\) parallel to \(x\) and then a cell \(c\colon x\to x'\). The complex \(R(X)\cup[x']\cup[c]\) arises from \(R(X)\) if one glues the ball \([c]\) along the half \([x]\) of its boundary. So \(R(X)\) is a deformation retract of it. By Proposition~\ref{prop:vi4-attach-cell}, applied to the two cells, the inclusion of \(R(X)\cup[x']\cup[c]\) in \(R(X^+)\) is a homotopy equivalence. Hence \(C/X\to C/X^+\) is a weak equivalence, and \(X\to X^+\) is a weak equivalence of models by Theorem~\ref{thm:vi4-elements-homotopy}(b).

So every relative \(J\)-cellular map is a weak equivalence, by Proposition~\ref{prop:vi4-W}(b). Every map is the composite of a relative \(J\)-cellular map and a fibration. Therefore every map is the composite of a trivial cofibration and a fibration. If \(f\) is a trivial cofibration and \(f=pj\) such a factorization, then \(p\) is a trivial fibration. So \(f\) is a retract of \(j\), and it has the left lifting property with respect to all fibrations. The other axioms of a closed model category are contained in Theorem~\ref{thm:vi4-semimodel}.

Let \(p\colon Y\to Z\) be a fibration and \(w\colon Z'\to Z\) a weak equivalence. We show that \(Y\times_ZZ'\to Y\) is a weak equivalence. Let \(b\) be a boundary of dimension \(j\) in \(Y\times_ZZ'\), and let \(y\) be a \(j\)-cell of \(Y\) whose boundary is the image of \(b\). There are a \(j\)-cell \(z'\) of \(Z'\) whose boundary is the image of \(b\) and a cell \(w(z')\to p(y)\) of \(Z\). Its inverse \(p(y)\to w(z')\) can be lifted to a cell \(d\colon y\to y'\) of \(Y\), because \(p\) is a fibration. Then \((y',z')\) is a cell of \(Y\times_ZZ'\) with the boundary \(b\), and \(d^{-1}\) is a cell \(y'\to y\). So \(\Mod(C)\) is right proper.

Let \(X\to Y\) be a weak equivalence, let \(X'\) be obtained from \(X\) by attaching a cell \(\beta\), and let \(Y'=Y\amalg_XX'\). Then \(R(X)\cup[\beta]\to R(Y)\cup[\beta]\) is a homotopy equivalence, and so is \(R(X')\to R(Y')\), by Proposition~\ref{prop:vi4-attach-cell}. So \(X'\to Y'\) is a weak equivalence. By transfinite induction and passage to retracts the same follows for every cofibration \(X\to X'\). So \(\Mod(C)\) is left proper.

(b) By Proposition~\ref{prop:vi4-fundamental} and its proof \(|\cdot|_E\) sends the maps in \(I_C\) and \(J_C\) to cofibrations and trivial cofibrations, and by Theorem~\ref{thm:vi4-homotopy-hypothesis} the derived functors are equivalences. For the other pair of functors one uses Lemma~\ref{lem:vi4-simplices}(a) and Proposition~\ref{prop:vi4-nerve}(b).

(c) The \(n\)-groupoids form a full subcategory of \(\Mod(C)\) that is stable under limits and filtered colimits, with the reflection \(\tau_n\) of Theorem~\ref{thm:vi4-n-types}(a). We take the maps \(\tau_n(i)\) with \(i\in I_C\) and \(\tau_n(j)\) with \(j\in J_C\) as generating cofibrations and generating trivial cofibrations. By the usual argument \cite[Theorem~2.1.19]{Hovey1999} it remains to show that the pushout of \(\tau_n(j)\) along a map to an \(n\)-groupoid \(X\) is a weak equivalence. This pushout is \(X=\tau_nX\to\tau_n(X^+)\), where \(X\to X^+\) is an elementary expansion in \(\Mod(C)\). It is a weak equivalence, because \(X\to X^+\) is one and \(\tau_n\) preserves weak equivalences.
\end{proof}

\subsection*{The monomorphisms as cofibrations: Conjecture C}

By Proposition~\ref{prop:vi4-mono-cofibrations} the monomorphisms are not stable under amalgamated sums in \(\Mod(C)\). For Conjecture~C this would be no objection, since there the cofibrations are only required to contain the monomorphisms. But the monomorphisms that are weak equivalences are not stable either, not even up to weak equivalence.

\begin{theorem}\label{thm:vi4-no-transfer}
Let \(C\) be a coherator over \(\Ar\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are contractible \(C\)-models \(A\subset B\) and a map of \(C\)-models \(A\to A'\) such that \(A'\) is not contractible, but \(A'\amalg_AB\) is the final model.
\item There is no closed model structure on \(\Mod(C)\) whose weak equivalences and fibrations are the maps of \(C\)-models that are weak equivalences, respectively fibrations, in the closed model category \(\PSh(C)\).
\end{enumerate}
\end{theorem}

\sourcecredit{Part~(b) disproves Conjecture~C of \cite{Maltsiniotis2007Infini}, and Conjecture~D, which presupposes it, loses its meaning. The counterexample is ours. It is the inference from~(a) to~(b) that uses \hyperlink{viaboundedinput}{bounded expansion}, through the criterion for weak equivalences of categories of elements.}

\begin{proof}
(b) follows from~(a). The map \(A\to B\) is a monomorphism, and it is a weak equivalence of \(\PSh(C)\) by Theorem~\ref{thm:vi4-elements-homotopy}. So it is a trivial cofibration of \(\PSh(C)\), and it has the left lifting property with respect to all maps of \(C\)-models that are fibrations in \(\PSh(C)\). In a structure as in~(b) it would be a trivial cofibration, and so would be \(A'\to A'\amalg_AB\). But \(A'\) is not weakly equivalent to the final model.

(a) \emph{A theory.} For an arity \(S\) let \(\mathrm{Fr}(S)\) be the free groupoid on the graph \(S_1\rightrightarrows S_0\). The functor \(S\mapsto\mathrm{Fr}(S)\) preserves the colimits \(S=\colim_{(\gl{j}\to S)}\gl{j}\), so the sets \(\mathsf{P}(S,L)=\Gpd(\mathrm{Fr}(S),\mathrm{Fr}(L))\) form an \(\Ar\)-theory. Every groupoid \(\mathcal{G}\) gives a \(\mathsf{P}\)-model
\[
  \mathcal{G}^{\flat}\colon S\longmapsto\Gpd(\mathrm{Fr}(S),\mathcal{G}).
\]
Its vertices are the objects and its \(1\)-cells the arrows of \(\mathcal{G}\). For \(j\ge2\) its \(j\)-cells are the pairs \((u,v)\) of parallel arrows of \(\mathcal{G}\). For \(j=2\) the source of \((u,v)\) is \(u\) and the target is \(v\), and for \(j\ge3\) both are \((u,v)\). So two parallel \(1\)-cells have exactly one filler, and parallel cells of dimension at least~\(2\) are equal. Hence \(\mathcal{G}^{\flat}\) is contractible if \(\mathcal{G}\) is connected and not empty. As \(F_{\mathsf{P}}(S)=\mathrm{Fr}(S)^{\flat}\) and the graph of an arity is connected, \(\mathsf{P}\) is a contractible theory. We choose a map of theories \(C\to\mathsf{P}\). So the \(\mathsf{P}\)-models are \(C\)-models. (The \(\mathsf{P}\)-models are the strict \(2\)-groupoids, but we do not need this.)

\emph{The models.} Let \(Z\) be an abelian group, considered as a groupoid with one object. Then \(Z^{\flat}(S)=Z^{S_1}\) is an abelian group. The functors \(\mathrm{Fr}(S)\to Z\) of the form \((u\colon p\to q)\mapsto b(q)b(p)^{-1}\), with \(b\in Z^{S_0}\), form a subgroup of it, and this subgroup is functorial in \(S\in\mathsf{P}\). Let \(K_Z(S)\) be the quotient. The rule \(z\mapsto(e\mapsto z(te)z(se)^{-1})\) identifies \(K_Z(S)\) with the group of the functions \(\zeta\colon S_2\to Z\) for which \(\zeta(se)=\zeta(te)\) for all \(3\)-cells \(e\), that is, with the group of the \(2\)-cocycles of \(S\), because \(H^1(|S|;Z)=H^2(|S|;Z)=0\). Such a function is determined by its restrictions to the cells of \(S\), and these are arbitrary compatible elements. So \(K_Z\) is a \(\mathsf{P}\)-model. It has one vertex and one \(1\)-cell, and for \(j\ge2\) its \(j\)-cells are the elements of \(Z\), with identity maps as source and target for \(j\ge3\). Two different \(2\)-cells of \(K_Z\) are parallel and have no filler. So \(K_Z\) is not contractible if \(Z\ne1\); one has \(\pi_2(K_Z)=Z\).

Let \(G\) be a non-abelian simple group and \(Z\ne1\) an abelian subgroup of \(G\). Put \(A=Z^{\flat}\subset B=G^{\flat}\) and \(A'=K_Z\), and let \(A\to A'\) be the quotient map. The models \(A\) and \(B\) are contractible, and \(A(S)\to A'(S)\) is surjective for every arity \(S\).

\emph{The amalgamated sum.} Let \(f\colon B\to Y\) and \(f'\colon A'\to Y\) be maps of \(C\)-models that agree on \(A\). We show that \(f\) is constant on \(B_j\) for every~\(j\).

Let \(Q=\gl{2}\amalg_{\gl{0}}\gl{2}\), where the last vertex of the first globe is glued to the first vertex of the second. Let \(m\colon\gl{1}\to P_1\) be a composition in \(C\). The composites of \(m\) with the two maps \(P_1\rightrightarrows Q\) that are given by the sources and by the targets of the two \(2\)-cells are parallel arrows of \(C\). Let \(h\colon\gl{2}\to Q\) be a filler. In \(\mathrm{Fr}(P_1)\) there is only one arrow between two vertices. So \(m\) acts on \(B\) by the multiplication of \(G\), and \(h\) acts by \(h((u,v),(u',v'))=(u'u,v'v)\). This is the multiplication of the group \(B_2=G\times G\), with the factors in the opposite order. As \(f\) commutes with \(h\), the element \(f(\alpha'\alpha)\) depends only on \(f(\alpha)\) and \(f(\alpha')\), for \(\alpha,\alpha'\in B_2\). It follows that the elements \(\alpha\) with \(f(\alpha)=f(1)\) form a normal subgroup \(N\) of \(G\times G\).

Let \(1\ne z\in Z\). The \(2\)-cells \((z,z)\) and \((1,1)\) of \(A\) have the same image in \(A'\), so \((z,z)\in N\). As the center of \(G\) is trivial, there is \(k\in G\) with \(kzk^{-1}z^{-1}\ne1\). Then
\[
  (kzk^{-1}z^{-1},1)=(k,1)(z,z)(k,1)^{-1}(z,z)^{-1}\in N .
\]
Since \(G\) is simple, \(G\times1\subset N\), and in the same way \(1\times G\subset N\). So \(N=G\times G\), and \(f\) is constant on \(B_2\). A \(1\)-cell \(u\) of \(B\) is the source of \((u,1)\), so \(f\) is constant on \(B_1\). Let \(j\ge3\), and let \(e\colon\gl{j}\to\gl{j-1}\) be a unit of \(C\). The map \(\mathrm{Fr}(\gl{j-1})\to\mathrm{Fr}(\gl{j})\) defined by \(\sigma\) is the identity, so \(e\) acts on \(B\) by the identity of \(G\times G\). Hence every \(j\)-cell of \(B\) is the unit of a \((j-1)\)-cell, and \(f\) is constant on \(B_j\) by induction.

So \(f\) is constant on \(B(S)\) for every arity \(S\), and it factors through a map \(1\to Y\) of \(C\)-models. As \(A(S)\to A'(S)\) is surjective, \(f'\) factors through the same map. Therefore \(A'\amalg_AB=1\).
\end{proof}

So a \(C\)-model need not be a fibrant object of \(\PSh(C)\). If \(A'\) in the proof were one, then \(A\to A'\) could be extended to \(B\), and \(A'\to A'\amalg_AB\) would be injective. What Conjectures C and~D were to provide is true nevertheless, by Theorems~\ref{thm:vi4-contractible-test}(c) and~\ref{thm:vi4-model-category}: the inclusion of \(\Mod(C)\) in \(\PSh(C)\) induces an equivalence of homotopy categories, and \(\Mod(C)\) is a closed model category with the right weak equivalences. Only its cofibrations are fewer.

\subsection*{Weak \texorpdfstring{\(\infty\)}{infinity}-categories}

Theorem~\ref{thm:vi4-cellular-elements} does not suppose that \(T\) is contractible. So it applies to the coherators \(D\) for \(\infty\)-categories that Maltsiniotis has defined \cite[Section~4]{Maltsiniotis2010}. They are cellular \(\ThetaZero\)-theories in which only certain pairs of parallel arrows have a filler. Their models are weak \(\infty\)-categories, and a cellular \(D\)-model \(P\) is a weak polygraph. By the theorem the homotopy type of \(D/P\) is that of the CW complex \(|P|_E\), which has one ball for each element of the basis of \(P\). The proof of Theorem~\ref{thm:vi4-canonical-topology}(b) is valid for all cellular theories, since the part of Proposition~\ref{prop:vi4-category-determines}(a) that it uses follows from the normal form. So the canonical topology of \(\Mod(D)\) attaches to every \(\infty\)-category \(X\) the homotopy type of \(D/X\).

Guetta and Maltsiniotis define the homology of a weak \(\infty\)-category \(X\) with coefficients in a local system by means of a polygraphic resolution. This is a map \(P\to X\) from a weak polygraph that has the right lifting property for the maps \(F_D(\bd\gl{j})\to F_D(\gl{j})\). They conjecture that the homology does not depend on the resolution, that \(D\) is a test category, and that the following two conditions on a map \(X\to Y\) are equivalent \cite[Appendix~C]{GuettaMaltsiniotis2024}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item it induces an equivalence of the fundamental groupoids and isomorphisms of the homology groups with coefficients in all local systems;
\item \(D/X\to D/Y\) is a weak equivalence.
\end{enumerate}
For maps between weak polygraphs, each taken as its own resolution, (i) and~(ii) are equivalent \cite[Theorem~12.4]{Coherators2026}. Guetta and Maltsiniotis take the chains of the strictification of \(P\). Use the action on chains through the canonical map from \(D\) to the theory of strict \(\infty\)-categories. The functor \(E\) can be chosen to induce this action, so that their complex is the cellular chain complex of \(|P|_E\) with the given coefficients and the fundamental groupoid is the one on its vertices \cite[Lemma~12.2, Proposition~12.3]{Coherators2026}. Now use Theorem~\ref{thm:vi4-cellular-elements}(d) and the theorem of Whitehead, taking the local systems on the target and their pullbacks on the source. In the general case it would be enough to know that \(D/P\to D/X\) is a weak equivalence for every polygraphic resolution, and we do not know this.

For the \(\infty\)-groupoids of a coherator \(C\) it is true, by Theorem~\ref{thm:vi4-elements-homotopy}(b), because a map with the lifting property is a weak equivalence. So for a map \(X\to Y\) of \(C\)-models the conditions (i) and~(ii), with \(C\) in place of \(D\), are equivalent to each other, and equivalent to the condition that the map is a weak equivalence (Proposition~\ref{prop:vi4-local-coefficients}(b)). This is what Guetta and Maltsiniotis conjecture in their introduction for weak \(\infty\)-groupoids. Here the use of the elements criterion again depends on \hyperlink{viaboundedinput}{bounded expansion}.
\section{\texorpdfstring{\(n\)}{n}-types, strict groupoids, and stacks over a topos}\label{sec:vi4-consequences}

We return to four points of the letter on which the homotopy hypothesis throws light: the relation between \(n\)-groupoids and \(n\)-types, the reason
why strict associativity is not enough, the extension of the theory to an arbitrary topos, and the meaning of the functor from a general model category to
homotopy types.

\subsection*{Weak functors}

The maps in \(\Mod(C)\) are the ``strict'' functors, which commute with all chosen operations. The maps in the homotopy category are obtained from them as
follows.

\begin{lemma}\label{lem:vi4-homotopy-classes}
Let \(\cM\) be a semi-model category with fibrant objects.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\) be a cofibrant object, and let
\(A\amalg A\xrightarrow{(i_0,i_1)}A'\xrightarrow{\,p\,}A\) be a factorization of the codiagonal into a cofibration and a trivial fibration. Call two maps
\(f,g\colon A\rightrightarrows B\) homotopic if \((f,g)\colon A\amalg A\to B\) extends to \(A'\). This is an equivalence relation, and \(\Ho(\cM)(A,B)\) is the set of homotopy
classes of maps \(A\to B\).
\item A map of \(\cM\) that becomes an isomorphism in \(\Ho(\cM)\) is a weak equivalence.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map \(fp\) is a homotopy from \(f\) to \(f\). Since \((i_1,i_0)\colon A\amalg A\to A'\) can be extended along \((i_0,i_1)\) to a map \(A'\to A'\) over \(A\), the
relation is symmetric. Let \(h,k\colon A'\rightrightarrows B\) be homotopies from \(f\) to \(g\) and from \(g\) to \(l\). They define a map \((h,k)\) on
\(A'\amalg_{i_1,A,i_0}A'\). The map \(i_0\) is a cofibration, because \(A\) is cofibrant, and a weak equivalence, because \(pi_0=\id\); the same holds for \(i_1\). So
\(A'\to A'\amalg_AA'\) is a trivial cofibration, and \(A'\amalg_AA'\to A\) is a weak equivalence. Factor the latter into a trivial cofibration
\(u\colon A'\amalg_AA'\to A''\) and a fibration, which is then trivial. The two outer ends \(A\amalg A\to A'\amalg_AA'\to A''\) extend to a map \(A'\to A''\) over \(A\), and
\((h,k)\) extends along \(u\) to \(A''\), because \(B\) is fibrant. The composite \(A'\to A''\to B\) is a homotopy from \(f\) to \(l\).

Let \(R(B)\) be the set of homotopy classes of maps \(A\to B\). It is a functor of \(B\). Let \(v\colon B'\to B\) be a trivial fibration. As \(A\) is cofibrant, \(R(v)\) is
surjective. If \(h\colon A'\to B\) is a homotopy from \(vf\) to \(vg\), then the square formed by \((f,g)\colon A\amalg A\to B'\) and \(h\) has a diagonal
\(A'\to B'\), so \(f\) and \(g\) are homotopic. Hence \(R(v)\) is bijective. By Lemma~\ref{lem:vi4-ken-brown} \(R\) sends all weak equivalences to bijections, and it factors
through \(\Ho(\cM)\). By Yoneda's lemma the class of \(\id_A\) defines a natural map \(\theta\colon\Ho(\cM)(A,-)\to R\). Conversely \(i_0\) and \(i_1\) become equal in \(\Ho(\cM)\), so the
localization functor defines a natural map \(\rho\colon R\to\Ho(\cM)(A,-)\). One has \(\theta\rho=\id\) by the definition of \(\theta\), and \(\rho\theta=\id\) by Yoneda's lemma.

(b) Let \(g\) be such a map. Replacing its source and target by cofibrant replacements, and then writing it as a trivial cofibration followed by a fibration, we may assume that
\(g\colon A\to B\) is a fibration between cofibrant objects. By~(a) there is a map \(h\colon B\to A\) for which \(gh\) is homotopic to \(\id_B\), by a homotopy \(H\colon B'\to B\) with
\(Hi_0=gh\) and \(Hi_1=\id_B\). As \(i_0\colon B\to B'\) is a trivial cofibration with cofibrant source, there is \(H'\colon B'\to A\) with \(H'i_0=h\) and \(gH'=H\). Put
\(h'=H'i_1\). Then \(gh'=\id_B\), so \(h'\) is the inverse of \(g\) in \(\Ho(\cM)\), and by~(a) there is a homotopy \(K\colon A'\to A\) from \(h'g\) to \(\id_A\). As \(Ki_1=\id_A\),
\(K\) is a weak equivalence, and so is \(h'g=Ki_0\). Since \(gh'=\id_B\), the maps \((\id_A,h')\) and \((\id_A,g)\) show that \(g\) is a retract of \(h'g\). So \(g\) is a weak equivalence.
\end{proof}

\sourcecredit{For model categories this is due to Quillen \cite{Quillen1967}; see \cite[Theorem~1.2.10]{Hovey1999}.}

So for two spaces \(X,Y\) the maps \(X\to Y\) in the homotopy category are the homotopy classes of maps of \(C\)-models
\(Q\Pi_{\infty}(X)\to\Pi_{\infty}(Y)\). A map \(QA\to B\) of \(C\)-models can be viewed as a weak functor from \(A\) to \(B\): it does not commute with the
operations of \(A\) on the nose, but up to coherent homotopies, which are provided by the cells of~\(QA\).

\subsection*{\texorpdfstring{\(n\)}{n}-groupoids and \texorpdfstring{\(n\)}{n}-types}

The letter starts from the idea that \(n\)-groupoids should describe exactly the homotopy types truncated in degree \(n\) (scan~16). Let \(n\ge0\).

\begin{definition}\label{def:vi4-n-groupoid}
Let \(C\) be a coherator. An \emph{\(n\)-groupoid of type \(C\)} is a \(C\)-model \(X\) such that, for all \(j\ge n\), a pair of parallel \(j\)-cells of \(X\) has a filler only
if the two cells are equal, and then it has exactly one.
\end{definition}

\sourcecredit{Compare the \(n\)-truncated models of \cite[Section~2]{HenryLanari2023} and, for strict \(n\)-groupoids, \cite[Theorem~2.1, part~II]{Simpson1998}.}

So the cells of dimension greater than \(n\) of an \(n\)-groupoid are iterated units, and two parallel arrows \(\gl{j}\rightrightarrows S\) of \(C\) with \(j\ge n\) act on it in the same way,
because they have a filler in \(C\). A \(0\)-groupoid is a set. The \(1\)-groupoids of type \(C\) are the ordinary groupoids of Example~\ref{ex:vi4-theories}(a): the
composition is strictly associative, units and inverses are strict, and an arrow \(\gl{1}\to S\) of \(C\) with the ends \(a,b\in S_0\) acts by the composition of the
\(1\)-cells and of their inverses along any path from \(a\) to \(b\) in \(S\).

\begin{theorem}\label{thm:vi4-n-types}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(C\) be a bounded coherator. The inclusion of the category of \(n\)-groupoids of type \(C\) into \(\Mod(C)\) has a left adjoint \(\tau_n\). The map \(X\to\tau_nX\) is bijective
on \(\pi_0\), and on \(\pi_i(X,x)\) for all \(1\le i\le n\) and all \(x\in X_0\). The localization of the category of \(n\)-groupoids of type \(C\) by the weak
equivalences is the full subcategory of \(\Ho(\Mod(C))\) formed by the models \(X\) with \(\pi_i(X,x)=0\) for all \(i>n\) and \(x\in X_0\).
\item Let \(C\) be any coherator over \(\ThetaZero\) or \(\ThetaSt\). The equivalence of Theorem~\ref{thm:vi4-homotopy-hypothesis} restricts to an equivalence between the full subcategory of
\(\Ho(\Top)\) formed by the spaces \(Y\) with \(\pi_i(Y,y)=0\) for all \(i>n\) and \(y\in Y\), and the full subcategory of \(\Ho(\Mod(C))\) formed by the \(n\)-groupoids of type~\(C\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let \(X\) be a \(C\)-model. We write \(\sim\) for the relation on parallel cells of having a filler. Let \(Z\) be the globular set with \(Z_j=X_j\) for \(j<n\), with
\(Z_j=X_n/{\sim}\) for \(j\ge n\), and with identities as source and target maps
\(Z_{j+1}\rightrightarrows Z_j\) for \(j\ge n\). Let \(q\colon X\to Z\) be the identity in dimensions less than \(n\), and let it send a \(j\)-cell with \(j\ge n\) to the class of its iterated source of
dimension \(n\). This is a map of globular sets, because the \(n\)-dimensional source and target of a cell of dimension greater than \(n\) have a filler.

Let \(S\) be an arity. Every \(y\in Z(S)\) comes from a diagram \(\tilde y\in X(S)\): choose a representative of each element of \(X_n/{\sim}\), and send an \(n\)-cell \(z\) of \(S\) to the representative of
\(y(z)\); the cells of \(S\) of higher dimension have equal iterated sources and targets in \(Z\), and we send them to iterated units.

Let \(f\colon\gl{j}\to S\) be an arrow of \(C\), and let \(\tilde y,\tilde y'\in X(S)\) be two diagrams with the same image \(y\) in \(Z(S)\). We claim that \(q(f(\tilde y))=q(f(\tilde y'))\). Replacing \(f\) by its
iterated source we may assume that \(j\le n\). As \(C\) is bounded, Lemma~\ref{lem:vi4-cutoff}(b) shows that the \(j\)-cell \(f\) of \(F_C(S)\) belongs to \(F_C(\sk_jS)\). If \(j<n\), the claim holds because
\(\tilde y\) and \(\tilde y'\) agree on the cells of dimension less than~\(n\). Let \(j=n\). Let \(H^0(S)\) be the globular set obtained from \(S\) by adding, for each \(n\)-cell \(z\) of \(S\), an \(n\)-cell \(z'\) parallel to
\(z\) and an \((n+1)\)-cell \(z\to z'\). Choose \((n+1)\)-cells \(\tilde y(z)\to\tilde y'(z)\) of \(X\). Together with \(\tilde y\) they define a map \(h\colon H^0(S)\to X\) with
\(h(z')=\tilde y'(z)\). Let \(i_0,i_1\colon\sk_nS\rightrightarrows H^0(S)\) be the two maps that are the identity in dimensions less than \(n\) and send an \(n\)-cell \(z\) to \(z\) and to \(z'\). The faces of
\(f\) belong to \(F_C(\sk_{n-1}S)\), on which \(i_0\) and \(i_1\) agree, so the \(n\)-cells \(i_0(f)\) and \(i_1(f)\) of \(F_C(H^0(S))\) are parallel. Now \(H^0(S)\) is a standard amalgam. By
Theorem~\ref{thm:vi4-bounded-expansion} and Lemma~\ref{lem:vi4-expansion-consequences}(d), \(F_C(H^0(S))\) is contractible, and there is an \((n+1)\)-cell \(i_0(f)\to i_1(f)\). Its image under \(h\) is a cell
\(f(\tilde y)\to f(\tilde y')\). This proves the claim.

For an arrow \(f\colon L\to S\) between arities let \(f(y)\in Z(L)\) be the diagram \(q(f(\tilde y))\). A diagram is determined by its cells, so by the claim it does not depend on
\(\tilde y\). As \(f(\tilde y)\) is a lift of \(f(y)\), one has \(g(f(y))=(fg)(y)\) for \(g\colon K\to L\). So \(Z\) is a \(C\)-model and \(q\) is a map of \(C\)-models. By construction \(Z\) is an
\(n\)-groupoid. A map from \(X\) to an \(n\)-groupoid \(Y\) sends \(n\)-cells that have a filler to equal cells, and a \(j\)-cell of \(Y\) with \(j>n\) is determined by its iterated source of dimension \(n\). So the map
factors in exactly one way through \(q\) as a map of globular sets, and the factorization is a map of models because \(X(S)\to Z(S)\) is surjective for every arity \(S\). Thus \(Z=\tau_nX\).

The assertion on \(\pi_i\) for \(i\le n\) is clear from the construction. In an \(n\)-groupoid two parallel \(i\)-cells with \(i>n\) are equal, so its homotopy groups in degrees greater than \(n\) are trivial. Hence
\(\tau_n\) preserves weak equivalences, by Theorem~\ref{thm:vi4-ara}(a), and \(\tau_n\) and the inclusion induce adjoint functors between the localized categories. As \(\tau_nX=X\) for an \(n\)-groupoid \(X\), the
right adjoint is fully faithful. By Lemma~\ref{lem:vi4-homotopy-classes}(b) its essential image consists of the models \(X\) for which \(X\to\tau_nX\) is a weak equivalence, and these are the models with
\(\pi_i(X,x)=0\) for \(i>n\).

(b) As we saw in Section~\ref{sec:vi4-fundamental}, \(\Pi_{\infty}\) preserves homotopy groups. So we have to show that a \(C\)-model \(X\) with
\(\pi_i(X,x)=0\) for \(i>n\) is isomorphic in \(\Ho(\Mod(C))\) to an \(n\)-groupoid of type \(C\). Let \(B\) be a bounded coherator, and let \(\varphi\) be a map of theories from \(C\) to \(B\), or to \(B^{\st}\) if
\(C\) is a coherator over \(\ThetaSt\). As \(\Mod(B^{\st})=\Mod(B)\), Theorem~\ref{thm:vi4-independence} gives a \(B\)-model \(X'\) such that \(\varphi^*X'\) is isomorphic to \(X\) in \(\Ho(\Mod(C))\). Then
\(\pi_i(X',x)=0\) for \(i>n\), so \(X'\to\tau_nX'\) is a weak equivalence by~(a), and \(\varphi^*\tau_nX'\) is an \(n\)-groupoid of type \(C\) isomorphic to \(X\) in \(\Ho(\Mod(C))\).
\end{proof}

\sourcecredit{For a truncated coherator Henry and Lanari deduce the comparison with \(n\)-types from the existence of the canonical semi-model structure. They first pass to \((n+1)\)-coskeletal models \cite[printed Theorems~2.20 and~4.8, pp.~748--749 and~765--766]{HenryLanari2023}. The latter theorem is numbered~4.7 in the first arXiv version. In dimension three Lanari constructs the semi-model structure for the coherators obtained by adjoining weak inverses to a coherator for weak \(3\)-categories \cite[Theorem~4.10]{Lanari2018}, \cite[printed p.~741]{HenryLanari2023}. Our proof assumes no semi-model structure on \(n\)-groupoids. In~(a) we use \hyperlink{viaboundedinput}{bounded expansion} for the amalgam \(H^0(S)\) and the semi-model structure on the untruncated models. In~(b) we also use the homotopy hypothesis and the comparison between coherators.}

For a bounded coherator put \(\Pi_n(Y)=\tau_n\Pi_{\infty}(Y)\). Its cells of dimension less than \(n\) are the points of \(Y\), the paths, the homotopies between paths, and so on, and its \(n\)-cells are homotopy classes relative to the boundary, as in the letter to Breen below. If
\(\pi_i(Y,y)=0\) for \(i>n\), the theorem and Lemma~\ref{lem:vi4-homotopy-classes} give
\[
  \Ho(\Top)(X,Y)\cong\Ho(\Mod(C))\bigl(\Pi_n(X),\Pi_n(Y)\bigr)=\Mod(C)\bigl(Q\Pi_n(X),\Pi_n(Y)\bigr)/\text{homotopy}
\]
for every space \(X\). Indeed, under the homotopy hypothesis we may replace \(X,Y\) by their fundamental \(\infty\)-groupoids. The unit of truncation is an equivalence on the target, so the adjunction allows us to truncate the source too. This gives the correspondence of scan~16 with weak \(n\)-functors, provided the target is an \(n\)-type. For general \(Y\) the right-hand side computes maps into the \(n\)-type of \(Y\). For instance, take \(X=Y=S^{n+1}\). The identity and a constant map have different degrees but become equal after truncation. Moreover every \(n\)-groupoid
\(X\) is equivalent to \(\Pi_n(|QX|_E)\).

In the first letter to Breen Grothendieck sketches an \(n\)-groupoid \(C_n(K)\) for a simplicial set \(K\), suggesting that one take \(K\) Kan \cite[scans~43--45]{GrothCote134-2}. He uses paths and higher homotopies, taking classes in dimension \(n\). Our model for this description is \(\Pi_n(|K|)\). As he anticipates, a map \(K\to K'\) gives an \(n\)-equivalence precisely when it induces a bijection on \(\pi_0\) and isomorphisms on \(\pi_i\) for \(1\le i\le n\) at all base points. He wonders whether surjectivity on \(\pi_{n+1}\) is needed for the comparison of localizations. It need not hold for the map itself, as the inclusion of a point in \(S^{n+1}\) shows. Yet inverting either class of maps gives the same category. Indeed, the natural map \(K\to\tau_{\le n}K\) to a Postnikov truncation belongs even to the smaller class, since its target has zero \(\pi_{n+1}\). Truncation sends every map in the larger class to a weak equivalence, and is naturally equivalent to the identity on \(n\)-types. Thus either localization is equivalent to the full subcategory of \(n\)-types, hence to the localization of \(n\)-groupoids by the theorem.

If \(C\) is not bounded, an operation with values in dimension at most \(n\) may use cells of dimension greater than \(n\), so the argument with the \(n\)-skeleton no longer applies. To represent the \(n\)-type in~(b), take \(\Pi_n\) for the bounded coherator \(B\) and restrict along \(\varphi\).

\subsection*{Strict groupoids}

A strict \(\infty\)-groupoid is a globular set with units, compositions \(*_{\ell}\) and inverses satisfying the associativity, unit, inverse and interchange laws strictly. We use the target \(tv*_{\ell-1}tu\) for \(\ell\ge2\) as explained after~\eqref{eq:vi4-godement-faces} (scans~17--18). Of the strict
structures studied at Bangor scan~18 says that in the simply connected case they give only products of Eilenberg--Mac Lane spaces. He returns to this restriction when he describes the role of the correspondence with Brown in \S7 of the \emph{Esquisse d'un programme} \cite[p.~44, scans~47 and~123]{GrothCote119}. The emphasis on simple connectivity matters. We first examine this case, using Theorem~\ref{thm:vi4-homotopy-hypothesis} for the realization of the preceding sections.

There are two questions here. Can a strict groupoid realize the space? Does a particular map out of the space give an equivalence? In his letter to Brown of \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/LettersGrothendieckRBrown.pdf\#page=72}{8~September 1983, p.~70}, Grothendieck repeats the product restriction of \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s18}{scan~18} and proposes as an equivalent condition that the canonical map to the abelianization be an equivalence. On \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/LettersGrothendieckRBrown.pdf\#page=79}{28~September, p.~77}, in the second letter on the page, he withdraws this last identification and asks in parentheses whether only contractible spaces satisfy the condition \cite{GrothBrownSeptember}. We return to the \hyperlink{viabrownexamples}{two questions} after the proof.

The free strict \(\infty\)-groupoids on pasting schemes form a \(\ThetaZero\)-theory \(\ThetaTilde\), whose models are the strict \(\infty\)-groupoids \cite[Proposition~3.3]{Ara2013Strict}. It is contractible, because the free
strict \(\infty\)-groupoid on a pasting scheme is contractible \cite[Theorem~6.1, Proposition~1.10]{Ara2013Strict}. For a coherator \(C\) over \(\ThetaZero\) we choose a map \(C\to\ThetaTilde\). For a coherator \(C\) over \(\ThetaSt\) we take a coherator \(B\) over \(\ThetaZero\) and a map \(\varphi\colon B\to\ThetaTilde\). As \(\varphi_!F_B=F_{\ThetaTilde}\), it induces a map \(B^{\st}\to\ThetaTilde^{\st}\). The theory \(B^{\st}\) is contractible, by Theorem~\ref{thm:vi4-transfer} and Proposition~\ref{prop:vi4-two-arities}(b). So there is a map \(C\to B^{\st}\), and we choose the composite \(C\to\ThetaTilde^{\st}\). In this way strict \(\infty\)-groupoids are \(C\)-models. The weak equivalences are the same.

\begin{proposition}\label{prop:vi4-strict}
A simply connected space \(Y\) is isomorphic in \(\Ho(\Top)\) to the derived realization of a strict \(\infty\)-groupoid if and only if it is weakly equivalent to a product of Eilenberg--MacLane spaces
\(\prod_{i\ge2}K(\pi_i(Y),i)\). Neither the sphere \(S^2\) nor its \(3\)-type is of this form.
\end{proposition}

\sourcecredit{Brown and Higgins credit Loday for the restriction on homotopy types in their discussion of the fiber of the Postnikov projection \cite[Example~6.7, p.~114]{BrownHiggins1991}. For the precise splitting and its consequences see Ara \cite[Theorems~4.17 and~5.4, Proposition~5.5 and the end of \S6]{Ara2013}. We give the splitting with free resolutions. It is the passage to the derived realization in this chapter that uses \hyperlink{viaboundedinput}{bounded expansion}, through the homotopy hypothesis. For \(\ThetaSt\) the choice of a map into the strict theory above also uses that input.}

\begin{proof}
For an abelian group \(A\) and \(i\ge2\) let \(\mathbf{K}(A,i)\) be the strict \(\infty\)-groupoid with one cell in each dimension less than \(i\), with \(A\) as its set of \(i\)-cells, and with only units above. Choose an object of a connected strict \(\infty\)-groupoid \(X\) and retain only this object, its identity arrow and the higher cells with this arrow as both \(1\)-boundaries. The resulting subgroupoid \(X'\) is simply connected. The inclusion \(X'\to X\) induces isomorphisms on the homotopy groups in all degrees \(i\ge2\), since it retains all the based \(i\)-loops and all the cells identifying them. Thus for \(X\) simply connected we can work with \(X'\).

Here is the algebra of the reduction \cite[Propositions~4.2, 4.5, 4.7 and~4.8]{Ara2013}. In dimensions \(i\ge2\) both compositions along \(0\)- and \(1\)-cells are everywhere defined. Interchange and the common unit make them one abelian group law. Sources, targets, units and the remaining compositions respect addition, by the same interchange law for the compositions. Put \(D_i=\ker(s_i\colon X'_i\to X'_{i-1})\) and \(d_i=t_i|_{D_i}\), with \(D_1=D_0=0\). The globular identities give \(d_i(D_i)\subset D_{i-1}\) and \(d_{i-1}d_i=0\). In the splitting \(X'_i=D_i\oplus X'_{i-1}\) by identities the target is \((u,v)\mapsto d_i u+v\). Composition adds the cells and subtracts the iterated identity of the common boundary, by additivity and the two unit laws. These formulas reconstruct the groupoid from the complex. Its \(i\)-loops are the cycles and a cell between two such loops is a witness that they differ by a boundary.

For each \(i\ge2\) choose a free presentation \(0\to R_i\to F_i\to H_iD\to0\) with \(R_i\) free, as a subgroup of a free abelian group. Lift \(F_i\) to cycles in \(D_i\). Its restriction to \(R_i\) lands in boundaries, so lifts to \(D_{i+1}\). Thus the two-term complex \(R_i\to F_i\) in degrees \(i+1,i\) maps to \(D\) and to \(H_iD[i]\), inducing the same identification on \(H_i\). Summing over \(i\) gives two quasi-isomorphisms. The sum of the \(H_iD[i]\) is also their product degree by degree. Passing back to strict groupoids gives the zigzag from \(X'\) to \(\prod_{i\ge2}\mathbf{K}(\pi_i(X),i)\) of \cite[Theorem~4.17]{Ara2013}. The splitting need not be natural.

Let \(Y_i\) be a space with \(\Pi_{\infty}(Y_i)\cong\mathbf{K}(\pi_i(X),i)\) in \(\Ho(\Mod(C))\). It has \(\pi_i(X)\) as its only
non-trivial homotopy group, in degree \(i\). By Lemma~\ref{lem:vi4-homotopy-classes} there are weak equivalences \(\mathbf{K}(\pi_i(X),i)\leftarrow Q\mathbf{K}(\pi_i(X),i)\to\Pi_{\infty}(Y_i)\). Products of weak equivalences of
\(C\)-models are weak equivalences, and \(\Pi_{\infty}\) commutes with products. So \(X\) is isomorphic to \(\Pi_{\infty}(\prod_iY_i)\) in \(\Ho(\Mod(C))\), and the derived realization of \(X\) is \(\prod_iY_i\). The same argument shows that all such products are
obtained.

Let \(P\) be the \(3\)-type of \(S^2\). The map \(S^2\to P\) induces isomorphisms on \(\pi_i\) for \(i\le3\) and a surjection on \(\pi_4\), so \(H^4(P;\Z)\to H^4(S^2;\Z)=0\) is injective. Indeed, relative Hurewicz for the mapping cylinder gives vanishing relative homology through degree four, and the universal coefficient theorem gives the same vanishing in cohomology. If \(P\), or \(S^2\), were weakly equivalent to a product as in the
proposition, \(K(\Z,2)\) would be a retract of it in \(\Ho(\Top)\), and \(H^4(K(\Z,2);\Z)=\Z\) would be zero.
\end{proof}

So the coherence data that scan~17 asks for cannot be avoided. In the language of Section~\ref{sec:vi4-coherators}, \(\ThetaTilde\) is contractible but not cellular: condition~(A) alone does not give the correct homotopy types, and the
freeness in condition~(B) is essential. It does not suffice either to keep the strict compositions and to weaken only the inverses, as Simpson showed; see \cite[Section~6]{Ara2013} and Section~\ref{sec:vi4-other-models}.

What, then, makes strict structures useful in the first place? Brown \cite[p.~7 of the author's version]{Brown2021Idle} stresses the use of filtered spaces in cellular calculations. Here the filtration is part of the input. The fundamental crossed complex records the relative groups of successive skeleta with their boundary maps and actions. Its classifying space receives a particular map from the original space. We can now ask what that map preserves, even for a type that admits some strict realization.

\smallskip
\noindent\hypertarget{viabrownexamples}{\emph{The canonical maps.}}
Brown's letter of \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/LettersGrothendieckRBrown.pdf\#page=77}{15~September, p.~75} \cite{GrothBrownSeptember} considers the map to the classifying space of the fundamental crossed complex. For a connected CW complex \(X\) with skeletal filtration \(X_*\), Brown and Higgins give a homotopy fibration
\[
 F\longrightarrow X\longrightarrow B\Pi X_* .
\]
Its exact sequence is Whitehead's. In degree \(i\geq2\) the second arrow induces the Hurewicz map of the universal cover, with target \(H_i(\widetilde X;\Z)\). In the cubical proof for a one-vertex CW complex the fiber group \(\pi_i F\) is the image of \(\pi_i(X_{i-1})\to\pi_i(X_i)\) \cite[Theorem~8.5 and the remark after Corollary~8.6]{BrownHiggins1981Colimit}. See \cite[Proposition~4.5]{BrownHiggins1991} for the classifying space formulation.

For a concrete interpretation of Grothendieck's question take a pointed simply connected space \(X\) and the unit
\[
 \operatorname{Sing}X\longrightarrow
 \widetilde{\Z}[\operatorname{Sing}X]
\]
of the degreewise reduced free abelian group functor. The letter does not specify this model. Here too the map on homotopy groups is Hurewicz. Indeed the Moore complex on the right computes its homotopy groups \cite[Proposition~5.4]{Kan1958}. By normalization \cite[Corollary~1.12]{Dold1958} this is the singular chain complex modulo the base point and degeneracies. A simplex with boundary at the base point goes to the cycle representing the image of the fundamental class of \(\Delta^i/\partial\Delta^i\).

Codex suggested \(X=\mathbf{CP}^{\infty}\) as a test. The circle bundle with contractible total space gives \(X\simeq K(\Z,2)\). The cells, one in each even dimension, give \(H_4(X;\Z)=\Z\) \cite[Examples~0.6 and~4.50]{Hatcher2002}. Thus a single factor in Proposition~\ref{prop:vi4-strict} already separates the questions. Its fourth homotopy group is zero, whereas that of the target of the unit is infinite cyclic.

The parenthetical question also has a negative answer for this unit. Take the mapping telescope \(T\) of the maps \(q\mapsto q^m\) of the unit quaternions \(S^3\), successively for \(m=2,3,4,\ldots\) (compare \cite[Example~3F.3]{Hatcher2002}). On every \(\pi_i\), \(i\geq1\), the map acts by multiplication by \(m\). Indeed the group multiplication induces addition since it is a homomorphism on homotopy groups and restricts to the identity on each factor. In degree three it acts by the same integer on homology by naturality of the Hurewicz isomorphism \cite[Theorem~4.37]{Hatcher2002}.

Each finite telescope retracts by deformation to its last sphere. Use the ray of identity elements for changes of base point. Maps from spheres, homotopies and finite singular chains have bounded height, so both homotopy and homology pass to the direct limit. In degree three the system on each side and its direct limit are
\[
 \Z\xrightarrow{2}\Z\xrightarrow{3}\Z\xrightarrow{4}\cdots
 \qquad\text{with limit }\ \bigcup_{m\geq1}\frac{1}{m!}\Z=\mathbf Q
\]
where the first copy has index one. Above degree three Serre's finiteness theorem \cite[Chapter~V, no.~3, Proposition~3, p.~494]{Serre1951} applies to \(S^3\). Every element dies since some later multiplier is divisible by its order. Thus \(T\) has just one nonzero positive homotopy group and one nonzero reduced integral homology group. The Hurewicz map identifies them. The unit is a weak equivalence and \(T\) is not contractible.

\subsection*{Stacks over a topos}

On scan~35 Grothendieck chooses the name \emph{stack} for his \(\infty\)-groupoids, because his eventual aim is to carry the theory over to any topos. The
postscript on scan~37 asks that a functor \(\underline{C}_{\infty}\to\mathcal{T}\) preserve fiber products on \(\underline{C}_0\). We read this with the correction of 28~February (Remark~\ref{rem:vi4-amalgamated-sums}). For the standard amalgams we use the fiber products dual to gluing along embeddings. A functor preserving these products is determined on each amalgam by the compatible families on its disks, by induction on the gluings. Conversely such families glue uniquely along a common subobject. The analogous condition for globular sums uses their defining gluings. With these conventions we prove the homotopy hypothesis over any Grothendieck topos.

Let \(C\) be a coherator over \(\Ar\), let \(\mathcal{C}\) be a small site, and let \(\mathcal{T}\) be the topos of sheaves of sets on \(\mathcal{C}\). A \emph{\(C\)-model in \(\mathcal{T}\)} is a functor
\(X\colon C^{\op}\to\mathcal{T}\) for which \(X(S)\to\lim_{(\gl{j}\to S)}X(\gl{j})\) is an isomorphism for every arity \(S\). It is the same thing as a presheaf \(U\mapsto X(U)\) of \(C\)-models on \(\mathcal{C}\) whose presheaves of cells
\(U\mapsto X(U)_j\) are sheaves. A map \(X\to Y\) of presheaves of \(C\)-models is called a \emph{local weak equivalence} if it induces an isomorphism between the sheaves associated with the presheaves \(\pi_0(X)\) and \(\pi_0(Y)\), and, for every
object \(U\) of \(\mathcal{C}\), every \(x\in X(U)_0\) and every \(n\ge1\), an isomorphism between the sheaves on \(\mathcal{C}/U\) associated with \(V\mapsto\pi_n(X(V),x|_V)\) and \(V\mapsto\pi_n(Y(V),f(x)|_V)\). This is the definition that
Jardine uses for simplicial presheaves, with the homotopy groups of the realizations \cite[Section~2]{Jardine1987}. With it, simplicial presheaves and simplicial sheaves on \(\mathcal{C}\) form model categories with the monomorphisms as cofibrations, and they have the same homotopy category
\cite[Theorem~2.3, Corollary~2.7, Proposition~2.8]{Jardine1987}. We denote it by \(\Ho(\mathcal{T})\). It is the homotopy category of the hypercomplete \(\infty\)-topos defined by \(\mathcal{C}\) \cite[6.5.2.14]{LurieHTT}.

\begin{theorem}\label{thm:vi4-stacks-topos}
Let \(E\) be an extension of the standard disks to \(C\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor that sends a simplicial presheaf \(Z\) to the presheaf of \(C\)-models \(U\mapsto\Pi_{\infty}(|Z(U)|)\) induces an equivalence of \(\Ho(\mathcal{T})\) with the localization of the category of presheaves of
\(C\)-models on \(\mathcal{C}\) by the local weak equivalences.
\item The localization of the category of \(C\)-models in \(\mathcal{T}\) by the local weak equivalences is equivalent to \(\Ho(\mathcal{T})\). The equivalence sends \(Z\) to the \(C\)-model in \(\mathcal{T}\) associated with \(U\mapsto\Pi_{\infty}(|Z(U)|)\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For a simplicial presheaf \(Z\) and a presheaf of \(C\)-models \(X\) put
\[
  P(Z)(U)=\Pi_{\infty}(|Z(U)|),\qquad G(X)(U)=\Sing\bigl(|QX(U)|_E\bigr),
\]
where \(Q\) is the functorial cofibrant replacement in \(\Mod(C)\). By Theorem~\ref{thm:vi4-homotopy-hypothesis} and Lemma~\ref{lem:vi4-homotopy-classes}(b) the maps
\begin{equation}\label{eq:vi4-unit-topos}
  X(U)\longleftarrow QX(U)\longrightarrow\Pi_{\infty}\bigl(|QX(U)|_E\bigr),\qquad \bigl|Q\Pi_{\infty}(Y)\bigr|_E\longrightarrow Y
\end{equation}
are weak equivalences for all \(X\), \(U\) and all spaces \(Y\). They are natural, so they are weak equivalences of presheaves on each object of~\(\mathcal{C}\), and in particular local weak equivalences.

We claim that a map \(g\) of simplicial presheaves is a local weak equivalence if and only if \(P(g)\) is one, and that a map \(f\) of presheaves of \(C\)-models is a local weak equivalence if and only if \(G(f)\) is one. The first
assertion holds because \(\pi_n(\Pi_{\infty}(Y),y)=\pi_n(Y,y)\) for every space \(Y\), and because every point of \(|Z(U)|\) is joined to a vertex by a path, whose restrictions to the objects over \(U\) identify the homotopy groups at the two base points. For the second, let \(x\in X(U)_0\) and let \(x'\in QX(U)_0\) be a lift of \(x\). By \eqref{eq:vi4-unit-topos} the presheaves on
\(\mathcal{C}/U\) formed by the homotopy groups of \(X\), of \(QX\) and of \(|QX|_E\) at \(x\), at \(x'\) and at the point defined by \(x'\) are isomorphic. An arbitrary point of \(|QX(U)|_E\) is joined to a point of this kind by a path. The
restrictions of the path to the objects \(V\) over \(U\) identify the homotopy groups at the two base points. This proves the claim.

In particular \(P\) and \(G\) preserve local weak equivalences. By \eqref{eq:vi4-unit-topos} and the weak equivalences \(|\Sing(Y)|\to Y\) and \(K\to\Sing|K|\), there are natural local weak equivalences between \(X\) and \(PG(X)\), and between
\(Z\) and \(GP(Z)\). So \(P\) and \(G\) induce quasi-inverse equivalences between the localizations.

(b) Let \(a\) be the functor of associated sheaves. It preserves finite limits, and arities are finite. So, for a presheaf \(X\) of \(C\)-models, the sheaves \(aX(S)\) form a \(C\)-model \(aX\) in \(\mathcal{T}\), and \(X\mapsto aX\) is left adjoint
to the inclusion of the \(C\)-models in \(\mathcal{T}\) into the presheaves of \(C\)-models. We show that \(X\to aX\) is a local weak equivalence. The presheaf \(\pi_0(X)\) is the quotient of \(X_0\) by the image of \(X_1\) in \(X_0\times X_0\). For
\(x\in X(U)_0\) the presheaf \(V\mapsto\pi_n(X(V),x|_V)\) is the quotient of the presheaf of the \(n\)-cells whose faces are the iterated units of~\(x\), by the image of a presheaf of \((n+1)\)-cells, and both presheaves are defined by finite
limits. As \(a\) commutes with finite limits, images and quotients, the associated sheaves depend only on the sheaves \(aX_j\), and they do not change if \(X\) is replaced by \(aX\). For the based calculation we use sheafification on the slice. It commutes with restriction from \(\mathcal{C}\), since a covering sieve of \(V\to U\) is just a covering sieve of \(V\) with all its arrows composed to \(U\). Thus the matching families in the construction of the associated sheaf are the same. No hypothesis on points of the topos is needed.

By the claim in~(a) and \cite[Lemma~2.1]{Jardine1987}, local weak equivalences of presheaves of \(C\)-models satisfy two-out-of-three. So \(a\) preserves local weak equivalences, and \(a\) and the inclusion induce quasi-inverse equivalences between
the localizations.
\end{proof}

\sourcecredit{The definition of stacks in a topos is that of scan~37, and the homotopy theory of simplicial sheaves is due to Joyal and Jardine \cite{Jardine1987}. The comparison is ours. The objectwise equivalences used before sheafification come from the homotopy hypothesis and so depend on \hyperlink{viaboundedinput}{bounded expansion}.}

So a homotopy type over the topos \(\mathcal{T}\), in the sense of simplicial sheaves, is the same thing as a stack in \(\mathcal{T}\), in the sense of the letter, up to local weak equivalence. For the punctual topos this is Theorem~\ref{thm:vi4-homotopy-hypothesis}. For a map \(\varphi\colon C\to C'\), restriction preserves local weak equivalences, since it preserves the cells and the resulting homotopy groups. If \(E'\) extends the disks to \(C'\), then \(\varphi^*N_{E'}=N_{E'\varphi}\). Use a single correspondence between \(E'\varphi\) and \(E\) as in Theorem~\ref{thm:vi4-uniqueness}. Its two trivial fibrations of nerves are natural in the space, so they give maps of presheaves before localization. They induce the comparison \(\kappa\) there and after sheafification, which commutes with restriction in the theory variable.

\subsection*{Sections}

At the end of scan~34 the letter obtains, for a model category \(\cM\), a functor \(\cM\to(\infty\text{-groupoids})\to(\mathrm{Ho})\), and says what it should mean when \(\cM\) is the category of simplicial sheaves on a topos: it should be the
operation of ``integration'' or ``sections'' for \(n\)-gerbs, the operation he regards as fundamental to noncommutative homological algebra because it supplies the nonabelian cohomology objects. The functor can be computed as follows.

\begin{proposition}\label{prop:vi4-sections}
Let \(C\) be a coherator over \(\Ar\), let \(\cM\) be a semi-model category with fibrant objects, and let \(E\) be an extension of \(C\) in \(\cM\). Let \(\Delta_C\) and \(P\) be systems of simplices in \(\Mod(C)\) and in \(\cM\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(X\mapsto\Mod(C)(\Delta_C^{\bullet},X)\) induces an equivalence \(\Ho(\Mod(C))\to\Ho(\sSet)\). For a space \(Y\) it sends \(\Pi_{\infty}(Y)\) to a simplicial set that is isomorphic to \(\Sing(Y)\) in \(\Ho(\sSet)\), naturally in~\(Y\).
\item The composite of \(\Ho(N_E)\) with this equivalence is isomorphic to the functor \(Y\mapsto\cM(P^{\bullet},Y)\).
\end{enumerate}
\end{proposition}

\begin{proof}
The equivalence in~(a) is \(\Ho(U)\Ho(\cS)\), in the notation of the proof of Proposition~\ref{prop:vi4-algkan}. For~(b), one has \(\Mod(C)(\Delta_C^{\bullet},N_E(Y))=\cM(|\Delta_C^{\bullet}|_E,Y)\), and \(|\Delta_C^{\bullet}|_E\) is a system
of simplices in \(\cM\), as in the same proof. So the assertion follows from Lemma~\ref{lem:vi4-simplices}(b). The second part of~(a) is the case \(\cM=\Top\), with the topological simplices as the system~\(P\).
\end{proof}

\sourcecredit{For a model category the functor \(Y\mapsto\cM(P^{\bullet},Y)\) is the mapping space from the final object to \(Y\), see \cite[Remark~5.2.9 and Corollary~5.4.4]{Hovey1999}. So~\textup{(b)} is Conjecture~3 of \cite{Maltsiniotis2007Infini}. A proof that does not use systems of simplices is in \cite[Corollary~8.7]{Coherators2026}. The identification with the functor of the letter is ours. The equivalence in~(a), used in~(b), depends on \hyperlink{viaboundedinput}{bounded expansion} through the comparison with algebraic Kan complexes.}

\begin{example}\label{ex:vi4-sections-topos}
Let \(\mathcal{C}\) be a small site. Jardine's model category of simplicial presheaves is combinatorial. Indeed it is a presheaf category, and we have generating sets for both classes of cofibrations. The trivial cofibrations are generated by those with bounded target in \cite[Lemma~2.4]{Jardine1987}, taking one representative of each isomorphism class. For cofibrations use all subobject inclusions into the products of a representable with a standard simplex \cite[proof of Theorem~2.3, p.~68]{Jardine1987}.
\par The objects need not be fibrant. Following Nikolaus \cite[Section~2, Theorem~2.20 and Corollary~2.21]{Nikolaus2011}, take \(\cM\) to consist of fibrant objects equipped with choices as follows. For each generating trivial cofibration \(A\to B\) and map from \(A\) to the object choose an extension to \(B\). The morphisms preserve these choices. To allow arbitrary small sites we use Bourke's theorem for combinatorial model categories \cite[Theorem~19(1) of the preprint]{Bourke2020Equipping}. No finite presentability of the domains is needed. The forgetful functor \(U\) creates fibrations and weak equivalences, all objects of \(\cM\) are fibrant and the left adjoint \(F\) gives a Quillen equivalence.
\par Every simplicial presheaf \(Z\) is cofibrant. Applying the criterion for a Quillen equivalence to the identity of \(F(Z)\) shows that the unit \(Z\to UF(Z)\) is a local weak equivalence. The images \(F(\Delta^n)\) of the constant simplicial presheaves form a system of simplices. Indeed \(F\) preserves the colimits defining the boundaries and the boundary cofibrations, and each \(UF(\Delta^n)\) is weakly contractible. Thus the functor of the letter is
\[
  Y\longmapsto\cM(F(\Delta^{\bullet}),Y)=\lim_{\mathcal{C}^{\op}}U(Y),
\]
the simplicial set of global sections of the fibrant simplicial presheaf \(U(Y)\). The constant presheaf functor preserves monomorphisms and takes weak equivalences of simplicial sets to objectwise weak equivalences. Its right adjoint, the limit, is therefore right Quillen. For a simplicial presheaf \(Z\) and \(Y=F(Z)\) this is the derived functor of global sections \(\mathbf{R}\Gamma(\mathcal{C},Z)\).

If \(A\) is a sheaf of abelian groups and \(Z=K(A,n)\), then \(\pi_0\mathbf{R}\Gamma(\mathcal{C},Z)\) consists of the maps from the final object to \(K(A,n)\) in the homotopy category. This gives \(H^n(\mathcal{C},A)\) by \cite[Corollary~11(2) of the preprint]{Jardine2009}. For the étale case see also \cite[p.~71]{Jardine1987}.
\par For a stack of groupoids take a presheaf of groupoids presenting it and write \(Z\) for its nerve. Descent says that \(Z\) is a sheaf of spaces. As a sheaf of spaces it is \(1\)-truncated, since it is so on each object. It is therefore hypercomplete \cite[6.5.2.9, 6.5.2.14]{LurieHTT}. Thus \(Z\to UF(Z)\) is already an objectwise weak equivalence. Since \(UF(Z)\) is fibrant also for the injective model structure with objectwise weak equivalences, its limit computes the homotopy limit of \(Z\) over \(\mathcal{C}^{\op}\). This is the nerve, up to weak equivalence, of the groupoid of global sections. Indeed a section gives one object over each \(U\) and compatible isomorphisms along the restriction maps. These are precisely the data of a coherent cone from a point, since in a groupoid all arrows are invertible and the nerve is determined by the arrows and their compositions. Morphisms of sections are the isomorphisms of such cones. For descent by homotopy limits see \cite[Sections~2 and~3]{Hollander2008}.
\end{example}

This confirms his intuition. With the model category of a topos the functor to \((\mathrm{Ho})\) is the derived functor of sections, and the \(\infty\)-groupoid \(N_E(Y)\) is a globular model for the space of sections of the
\(\infty\)-stack~\(Y\).
\section{Other definitions}\label{sec:vi4-other-models}

The definition of the letter is one of many, and Grothendieck expected this. We compare several of these definitions and the homotopy types they describe.

\subsection*{Existence and uniqueness}

In July 1975 Breen had sent him a first definition of non-strict \(n\)-categories. Grothendieck answers that he would rather begin with a list of the notions and relations that one wants to have, a list of desiderata. Perhaps such a list would amount to a system of axioms for which one could prove that such a theory exists and is unique \cite[scan~57]{GrothCote134-2}. In 1983 he thinks that there should be many algebraic structures capable of modeling the ordinary homotopy category \cite[scan~10]{GrothCote134-3}, and note~(25) adds to the old letter that the uniqueness has to be understood in a wider sense, because a coherator has to be chosen.

There is now a theorem of this kind for the theory of \((\infty,n)\)-categories, in which all cells of dimension greater than~\(n\) are invertible. For \(n=1\) Toën gave axioms, and showed that every theory which satisfies them is equivalent to that of Rezk's complete Segal spaces, and that the equivalences of this theory with itself form the group \(\Z/2\), generated by the passage to the opposite category \cite[Théorèmes~5.1 and~6.3]{Toen2005}. For all \(n\) the axioms are due to Barwick and Schommer-Pries. According to them the space of all theories of \((\infty,n)\)-categories is the classifying space of the group \((\Z/2)^n\), whose elements reverse the directions of the cells of the dimensions \(1,\dots,n\) \cite[Theorem~1.1]{BarwickSchommerPries2021}. For \(n=0\), the case of the \(\infty\)-groupoids, this space is contractible, and no choice is left. That the \(\infty\)-category of spaces has no self-equivalence except the identity also follows from the fact that it is generated by the point under colimits. Theorem~\ref{thm:vi4-inspiring} will show that this remains true for the homotopy category of spaces.

\subsection*{The known definitions}

On scan~18 the letter gives the first test for a definition. Strict \(\infty\)-groupoids fail it: the \(3\)-type of the sphere \(S^2\) does not come from one of them (Proposition~\ref{prop:vi4-strict}). The second column lists the types obtained, except that for strict groupoids we give a necessary condition. Even when the objects are known, one must still ask which maps the structure supplies after localization.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
Structure & Homotopy types & Reference \\
\midrule
\endfirsthead
\toprule
Structure & Homotopy types & Reference \\
\midrule
\endhead
\bottomrule
\endfoot
Models of a coherator & all & Theorem~\ref{thm:vi4-homotopy-hypothesis} \\ \addlinespace[0.35em]
Strict \(\infty\)-groupoids, or crossed complexes & each component must have a product of Eilenberg--MacLane spaces as universal cover & Brown, scan~119, no.~5. See \cite{BrownHiggins1981,BrownHiggins1991} and \cite[Proposition~5.7]{Ara2013} \\ \addlinespace[0.35em]
\(n\)-fold categories in the category of groups, or crossed \(n\)-cubes of groups & pointed connected \((n+1)\)-types & \cite{Loday1982}, \cite{EllisSteiner1987}, \cite{BullejosCegarraDuskin1993} \\ \addlinespace[0.35em]
Simplicial groups, or hypercrossed complexes of groups & pointed connected types & Section~\ref{sec:vi4-noncommutative-complexes} \\ \addlinespace[0.35em]
Groupoids enriched in \(2\)-groupoids with the tensor product of Gray & \(3\)-types & Leroy; Joyal and Tierney (both unpublished); see \cite[Theorem~3.3]{Berger1999}, \cite[Theorem~5.4]{Lack2011} \\ \addlinespace[0.35em]
Tamsamani's \(n\)-groupoids (\(n\)-simplicial sets with Segal, globularity and invertibility conditions) & \(n\)-types & \cite[Théorème~3.0]{Tamsamani1996}, \cite{Tamsamani1999} \\ \addlinespace[0.35em]
Weakly globular pseudo \(n\)-fold groupoids & \(n\)-types & \cite[Theorem~B]{BlancPaoli2014} \\ \addlinespace[0.35em]
Rezk's groupoidal complete Segal spaces on Joyal's \(\Theta_n\) & all, or \((n+k)\)-types with \(k\)-truncated spaces of \(n\)-cells between parallel cells & \cite[Propositions~11.20, 11.26 and~11.27]{Rezk2010} \\ \pagebreak[4]
Brittes's \(n\)-quasi-groupoids, presheaves of sets on \(\Theta_n\) & all, or \((n+k)\)-types with the corresponding truncation & \cite[Definitions~4.7 and~5.4, Theorems~5.6, 6.10 and~6.17]{Brittes2024} \\ \addlinespace[0.35em]
Presheaves of sets on the category \(\ThetaTilde\) of strict \(\infty\)-groupoids on pasting schemes & all & \cite{Ara2012} \\ \addlinespace[0.35em]
Diagrammatic sets, that is, presheaves on a category of shapes of pasting diagrams & all & \cite[Corollary~5.8]{ChanavatHadzihasanovic2024} \\
\end{longtable}
}

In the two rows on \(\Theta_n\) take \(n\ge1\) and \(k\ge0\). For Rezk the truncation applies after fixing the boundary of an \(n\)-cell. In fact the groupoidal object is homotopically constant by Proposition~11.26. For \(n=1\) and \(k=0\), take the classifying space of a nontrivial discrete group. Its path spaces are \(0\)-types, but the space of objects still has the group as fundamental group. In the model by sets one takes mapping objects successively, starting with pairs of objects. After \(n-1\) steps one has Kan complexes and requires them to be \((1+k)\)-types.

Ronald Brown's comment~5 of November 1982 \cite[scan~119]{GrothCote134-2} gives a restriction. In the notation of the proof of Proposition~\ref{prop:vi4-strict}, let \(Y'\to Y\) realize \(X'\to X\) for \(X\) connected. This use of our derived realization again relies on \hyperlink{viaboundedinput}{bounded expansion}. After CW replacement the map lifts to the universal cover \(\widetilde Y\), since \(Y'\) is simply connected. The lift induces isomorphisms on all higher homotopy groups and hence is a weak equivalence. So the fiber of \(Y\to K(\pi_1Y,1)\) has the indicated product type. The argument gives no converse for arbitrary monodromy \cite[Proposition~5.7 and Question~7.1]{Ara2013}.

For crossed complexes the same test follows directly from \cite[Proposition~2.6, Corollary~6.3 and Example~6.7]{BrownHiggins1991}. In a connected component take the full crossed complex at one object. This preserves the fundamental group and higher homology, hence the homotopy type of the classifying space. Project onto its fundamental group in degree one. The projection is surjective in degree one and the target vanishes higher up, so it is a fibration. Its kernel is simply connected. The subcomplex obtained by replacing degree one in the kernel by the trivial group and degree two by the cycles induces the same homotopy groups. Now the groups from degree two on are abelian, since the crossed module identity makes the kernel of the degree-two boundary central, and the preceding free resolutions apply. The nerve preserves products and the map to the product of the realized factors induces isomorphisms on all homotopy groups.

Even on simply connected objects the strict theory loses maps. By \cite[Corollary~4.11 and Remark~4.12]{Ara2013} the homotopy category of simply connected strict \(\infty\)-groupoids is equivalent to the derived category of abelian groups in homological degrees at least two. The complex \(\Z[2]\) is already a free resolution. Thus a map from it to \(\Z[4]\) in the derived category is represented by a chain map, necessarily zero. But maps from \(K(\Z,2)\) to \(K(\Z,4)\) up to homotopy form \(H^4(\mathbf{CP}^{\infty},\Z)=\Z\), generated by the square of the degree-two class.

Brown's comment~4 concerns the algebraic structures themselves. For the equivalence with crossed complexes see \cite[Theorem~4.1]{BrownHiggins1981}. The same structures can be described as crossed complexes, as cubical \(\omega\)-groupoids, or as simplicial, cubical or polyhedral \(T\)-complexes (scans~118--119).

On scan~19 Grothendieck remembers vaguely a description of \(n\)-categories by \(n\)-simplicial sets subject to exactness conditions generalizing the nerve description of ordinary categories among simplicial sets. Note~(6) says that this was only for strict associativity. The description is in his notes of 1968 on conversations with Quillen, and it is right (Proposition~\ref{prop:vi2-multiple-categories}(b)). Tamsamani's definition is the weak form of the same idea. For the weak \(\infty\)-groupoids of Batanin, which are algebras over an operad, less is known: a homotopy type can be recovered from its \(\infty\)-groupoid \cite[Corollary~4.6]{Cisinski2007}.

Another source of \(\infty\)-groupoids was found later, in type theory. The terms of a type, the proofs of their equalities, the proofs of equality of such proofs, and so on, are the cells of a weak \(\infty\)-groupoid, in the sense of Batanin and Leinster \cite{vandenBergGarner2011}, \cite{Lumsdaine2010} and in the sense of the letter \cite[Theorem~5.1]{Bourke2016}.

\subsection*{How much can be strict?}

Which of the laws have to be weakened? In~1991 Kapranov and Voevodsky proposed to model all homotopy types by strict composition and units with weak inverses \cite[Theorem~3.7 and Corollary~3.8]{KapranovVoevodsky1991}. For any realization satisfying his axioms, Simpson excludes the \(3\)-type of \(S^2\) in dimension three \cite[Definition~3.1 and Proposition~5.1]{Simpson1998}. He suggested weakening the units. Joyal and Kock realize connected, simply connected \(3\)-types using one object with a weak identity arrow \cite[Main Corollary and \S3.13]{JoyalKock2007}. The distinction already appears in the proof above. The two compositions with the same strict unit forced commutativity. With a weak unit its endomorphisms can instead form an arbitrary braided categorical group.\par Henry proves the equivalence with spaces for regular compositions \cite[Theorems~6.2.5 and~6.3.8]{Henry2018}. The units are required to exist without being specified operations. In \cite[\S6.4.1]{Henry2018} he asks for the equivalence for all positive polygraphs, allowing all compositions including whiskering. The regular case leaves that question open. In a variant of the diagrammatic model in the table, Chanavat and Hadzihasanovic freely adjoin composites of \emph{round} diagrams. A cell between two round diagrams from the original model is represented by a subdivided diagram. A weak composite of that diagram gives an equivalent cell in the image. Their embedding is an equivalence, natural also for functors \cite[Theorems~4.37 and~4.43]{ChanavatHadzihasanovic2025}. For \(n=0\) this gives a model of \(\infty\)-groupoids with algebraic units as well. The resulting functors preserve round composition strictly and need only preserve the units weakly.

\emph{What to keep with a strict groupoid.}
Let \(L\) be strictification and \(R\) its right adjoint, considered on the underlying \(\infty\)-categories. The object \(LX\) has a coaction \(LX\to LR(LX)\) given by the unit at \(X\). Strong's reconstruction \cite[Theorem~5.1, pp.~295--299]{Strong2025} gives
\[
 X\simeq\operatorname{Tot}\bigl(RLX\rightrightarrows RLRLX
       \mathrel{\cdots}\bigr).
\]
Here the cosimplicial terms are \((RL)^{n+1}X\), so the coaction enters even in forming the two arrows. To see the reduction, take one component and its universal cover over the first Postnikov section. By Lemmas~5.5--5.9 there, \(RL\) preserves this fiber sequence and fixes the base up to equivalence. Indeed it preserves the fundamental group and computes higher homotopy by integral homology upstairs. This applies at every iteration. On the simply connected fiber the comparison with reduced free simplicial abelian groups in Lemma~5.4 gives the integral completion resolution, whose limit is the fiber itself by Bousfield and Kan \cite[III.5.4]{BousfieldKan1972}. Taking limits of the fiber sequences proves the assertion. Components are unchanged throughout, so the same argument applies over the discrete set of components.

This also gives full faithfulness into coalgebras for \(LR\). Resolve the target \(LY\) by cofree coalgebras. The resolution splits after forgetting the coaction, so its limit is created there. Indeed the split limit is preserved by every iterate of \(LR\), hence the coaction and its coherences pass to the limit. Mapping out of \(LX\) and using the cofree adjunction gives in degree \(n\) the space of maps \(LX\to (LR)^n LY\), or equivalently \(X\to(RL)^{n+1}Y\). Its totalization is the space of maps \(X\to Y\).

Strong states the equivalence with \emph{all} coalgebras \cite[Theorem~6.1 and Remark~6.8]{Strong2025}. For this further conclusion one needs a descent argument. In the criterion used in Lemma~6.7 there, the proof in \cite[Proposition~6.1.4, pp.~55--56]{HolmbergPeroux2020} starts with a coaugmentation \(X^{-1}\to X^\bullet\) already in the source. Barr--Beck requires existence and preservation of the limit whenever \(LX^\bullet\) admits a split coaugmentation in the \emph{target} \cite[dual of Theorem~4.7.3.5]{LurieHA}. The splitting object there need not have been lifted.

One can see the distinction in the dual formulation. Take the forgetful functor from torsion-free abelian groups to sets \cite[Example~5.20(d), p.~55, notes by Mehrle]{JohnstoneMehrle2015}. It reflects isomorphisms. For each torsion-free abelian group its free abelian resolution realizes to that group. Already the first two faces impose the relations identifying each formal sum with its value, and the resulting quotient is torsion-free. Yet the induced monad is the ordinary free abelian group monad. The bar resolution of \(\Z/2\) by free abelian groups splits over sets by the insertion of generators. Its colimit in torsion-free groups is zero, since every homomorphism from \(\Z/2\) to such a group is zero. The forgetful functor does not preserve this colimit. This tests the general criterion and leaves the essential image for strictification a separate matter. Only reconstruction and full faithfulness are used here.

For a related result with \emph{pointed} simply connected spaces, Blomquist and Harper use reduced integral chains, that is, the reduced free simplicial abelian group functor \(\widetilde\Z\) with forgetful right adjoint \(U\). They obtain a Dwyer--Kan equivalence with \(1\)-connected cofibrant coalgebras for \(\widetilde\Z U\), using derived coalgebra maps \cite[Theorem~1.4]{BlomquistHarper2019}. This specifies both the base point and the mapping spaces in the chain comparison.

In all these structures cells are composed. One can also give up composition and only ask for a combinatorial description of spaces by cells, as in simplicial and cubical sets. This is the road that Grothendieck takes after the letter, and it is the subject of Chapter~\ref{ch:vi4-test-categories}.
\section{The questions of the letter and their answers}\label{sec:vi4-answers}

The following table collects the statements and the questions of the letter that were taken up in this chapter. The scans are those of cote~134-2; the numbered notes are on scans~79 and~80. The model structure, the comparison of coherators, the homotopy hypothesis and the applications to sheaves and sections use \hyperlink{viaboundedinput}{bounded expansion}.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
15 & More urgent than the foundations of homotopical algebra are those of topology: a ``tame'' topology and a structure theory of stratified spaces. & See p.~\pageref{sec:vi4-tame} for the programme, p.~\pageref{vi4-tame-square} for contraction and Book~V for stratifications \cite[Chs.~1--3]{TomeV}. \\ \addlinespace[0.35em]
16 & Homotopy \(n\)-types and \(n\)-groupoids are the same thing, and every \(n\)-groupoid is \(n\)-equivalent to some \(\Pi_n(X)\). & Theorem~\ref{thm:vi4-n-types}, via \hyperlink{viaboundedinput}{bounded expansion}. Use weak functors and truncate the target. For arbitrary \(C\) restrict from a bounded coherator. \\ \addlinespace[0.35em]
17 & The inversion of \(i\)-arrows must be completed by \(i-1\) further involutions. & Such operations exist in every coherator, and the \(\ell\)-th one has order at least~\(\ell\): after Theorem~\ref{thm:vi4-order}. None of them is an involution (Correction~\ref{corr:vi4-automorphisms}). \\ \addlinespace[0.35em]
18 & The simply connected types given by strict structures are products of Eilenberg--MacLane spaces. & Proposition~\ref{prop:vi4-strict}. Our realization uses \hyperlink{viaboundedinput}{bounded expansion}. See also the \hyperlink{viabrownexamples}{September letters} on the map to the abelianization. \\ \addlinespace[0.35em]
19 & The \(\infty\)-groupoids form a model category for the usual homotopy category. & True: Theorem~\ref{thm:vi4-model-category}. \\ \addlinespace[0.35em]
19 & For a pointed model category the functor to \((\mathrm{Ho})\) is trivial. & True: after Theorem~\ref{thm:vi4-uniqueness}. \\ \addlinespace[0.35em]
19, note~6 & A description of \(n\)-categories by \(n\)-simplicial sets that satisfy exactness conditions. & For weak \(n\)-groupoids it is Tamsamani's, with conditions up to equivalence: Section~\ref{sec:vi4-other-models}. \\ \addlinespace[0.35em]
21, 34, note~17 & The functors \(\Pi_{\infty}\) depend on arbitrary choices, and are equivalent in a sense to be made precise. & The choices form a contractible semi-simplicial set, and any two of the functors are canonically isomorphic in the homotopy category: Theorem~\ref{thm:vi4-uniqueness}. \\ \addlinespace[0.35em]
23 & The cohomology of the classifying topos of a kind of structure is its ``classifying cohomology''. & For torsors under a discrete group \(G\) this is group cohomology. For structures given by finite projective limits it vanishes in positive degrees. See the calculation following the table. \\ \addlinespace[0.35em]
25, note~10 & The structures of order \(n\) form a strictly increasing sequence, and \(*_{\ell}\) has order \(\ell\). & True for the constructions of the letter. For every coherator and every tower \(*_{\ell}\) has order at least \(\ell\), and the sequence does not become stationary: Theorem~\ref{thm:vi4-order}. \\ \addlinespace[0.35em]
26, 33, note~11 & Is the functor \(K\mapsto|K|\) on a coherator faithful, and is the category formed by the disks universal? & Never: Counterexample~\ref{ce:vi4-not-faithful}. \\ \addlinespace[0.35em]
27 & The topological and the combinatorial definition of a standard amalgam agree. & True: Theorem~\ref{thm:vi4-standard-contractible}. \\ \addlinespace[0.35em]
29, 37; 134-3, scan~11 & Is the category of the standard amalgams stable under amalgamated sums? & For injective maps, but not for all maps, as he notices on 28~February: Remark~\ref{rem:vi4-amalgamated-sums}. \\ \addlinespace[0.35em]
31 & Two coherators give structures that are equivalent, the equivalences are equivalent, and so on. Is there a statement in finite terms? & A map between two coherators induces an equivalence of homotopy categories, and any two maps induce canonically isomorphic ones: Theorem~\ref{thm:vi4-independence}. \\ \addlinespace[0.35em]
32 & Which arrows should be added, and should one use binary or \(n\)-ary compositions? & All choices that satisfy (A) and (B), with either class of arities, give the same homotopy theory: Theorem~\ref{thm:vi4-independence}, Corollary~\ref{cor:vi4-two-arities}. \\ \addlinespace[0.35em]
32, note~15 & Are the categories with an associative \(\otimes\), defined by binary or by \(n\)-ary products, equivalent? & Not with the functors that commute with the products: Proposition~\ref{prop:vi4-binary-nary}. \\ \addlinespace[0.35em]
34 & The localization of the category of \(\infty\)-groupoids by the weak equivalences is \((\mathrm{Ho})\). & For every coherator, using \hyperlink{viaboundedinput}{bounded expansion}. See Theorem~\ref{thm:vi4-homotopy-hypothesis}. \\ \addlinespace[0.35em]
34 & For simplicial sheaves on a topos the functor to \((\mathrm{Ho})\) is the operation of sections. & Derived sections, using \hyperlink{viaboundedinput}{bounded expansion}. See Proposition~\ref{prop:vi4-sections}, Example~\ref{ex:vi4-sections-topos}. \\ \addlinespace[0.35em]
34, note~17 & Is an amalgam of fibrant and trivial objects along cofibrant maps fibrant and trivial? & It is trivial, but not always fibrant: Counterexample~\ref{ce:vi4-simplicial-disks}. \\ \addlinespace[0.35em]
35, 37 & Stacks over an arbitrary topos. & With the standard fiber products, localization gives the homotopy category of simplicial sheaves via \hyperlink{viaboundedinput}{bounded expansion}. See Theorem~\ref{thm:vi4-stacks-topos}. \\ \addlinespace[0.35em]
36, note~19 & The automorphisms of the globes in a coherator. & There are none except the identity: Proposition~\ref{prop:vi4-rigidity}, Correction~\ref{corr:vi4-automorphisms}. \\ \addlinespace[0.35em]
36, 37, notes 13, 20, 21 & Does the category \(\underline{C}_{\infty}\) determine the objects \(\underline{F}_i\), the subcategory \(\underline{C}_0\) and the subcategories \(\underline{C}_n\)? & Yes, except for the names of source and target: Proposition~\ref{prop:vi4-category-determines}, Corollary~\ref{cor:vi4-largest-tower}. The rule for the \(\underline{C}_n\) has to be changed: Remark~\ref{rem:vi4-intrinsic}. \\
\end{longtable}
}

\emph{Classifying cohomology.}
On scan~23 Grothendieck mentions torsors in a cancelled marginal example. It is useful to compare the two cases. Let \(C\) be a small category with finite projective limits. For a structure given by a left exact functor out of \(C\), such as the structure of a group or of an \(\infty\)-groupoid of a fixed theory given by such limits, the classifying topos is \(\widehat C\) by Proposition~\ref{prop:vi1-classifying-topos}(a). Global sections are evaluation at the final object of \(C\), since that object represents the terminal presheaf. Evaluation on abelian presheaves is exact. This explains the vanishing for all abelian coefficients.

Equivalently this topos consists of covariant functors on the category of finitely presented models. Indeed the models in sets are filtered inductive limits of the functors \(\Hom_C(c,-)\), by the category of elements and left exactness. These representables are finitely presented by evaluation. A finitely presented model is a retract of one of them, hence itself representable since finite limits split idempotents. Thus their category is equivalent to \(C^{\mathrm{op}}\), with an initial object.

For right torsors under a fixed discrete group \(G\), the classifying topos \(B_G\) of Section~\ref{sec:vi1-classifying-topoi} has the left \(G\)-modules as abelian objects. Global sections are invariants, so their derived functors are \(H^q(G,-)\). In cote~98, scans~18 and~20, Grothendieck gives two spectral sequences (A) and (B) for a cover of the point and a cover of an arbitrary \(G\)-set \cite{GrothCote98}. For a left \(G\)-module \(A\), the presheaf in those formulas is
\[
  \mathcal H^q(A)(S)=\Ext^q_{\Z[G]}(\Z[S],A).
\]
Its value on \(G/F\) is \(H^q(F,A)\), since \(\Z[G/F]\) is induced from the trivial \(F\)-module and induction is exact and preserves projectives. On scan~18 the notation \(F\backslash G\) gives the same answer with \(g\cdot Fx=Fxg^{-1}\), by inversion. For \(q>0\) the presheaf vanishes on the regular set \(G\). Its associated sheaf is zero since every \(S\) is covered by copies of \(G\). This explains the emphasis on the prefix \emph{pr\'e} on scan~18.

Let \(T\to S\) be a surjection of left \(G\)-sets. Form \(T_p=T\times_S\cdots\times_S T\) with \(p+1\) factors in all \(G\)-sets, since these products can leave \(C_G\). The free abelian groups on \(T_p\), with alternating deletion of coordinates and augmentation to \(\Z[S]\), form an exact augmented complex of \(G\)-modules. On each fiber, insertion of a chosen element at the beginning contracts the underlying complex. The term deleting that element is the identity and the remaining terms cancel in pairs. No equivariant choice is needed.

For an injective resolution \(A\to I^\bullet\), take the double complex \(\Hom_{\Z[G]}(\Z[T_p],I^q)\). In the horizontal direction only degree zero survives and gives \(\Hom_{\Z[G]}(\Z[S],I^q)\). In the other order one obtains
\[
 E_1^{p,q}=\mathcal H^q(A)(T_p),\qquad
 E_2^{p,q}=\check H^p(T/S,\mathcal H^q(A))
 \ \Longrightarrow\ \Ext^{p+q}_{\Z[G]}(\Z[S],A).
\]
This is (B), with convergence by the finite filtration in every total degree. Taking \(S\) to be a point gives (A). The argument on scan~18 uses the function group \(\operatorname{Map}(G,M)\), with \((gf)(h)=f(hg)\), written there as \(M^G\). Evaluation at the identity identifies equivariant maps into it with arbitrary maps into \(M\), so the same contraction applies. Every injective \(G\)-module \(I\) is a retract of such a module, by the inclusion \(a\mapsto(g\mapsto ga)\) with \(M\) the underlying group of \(I\). Indeed the identity of \(I\) extends over this inclusion. For arbitrary \(M\) the function module need not be injective, as one sees with \(G=1\) and \(M=\Z\).

For \(F'\subseteq F\subseteq G\), the cover \(G/F'\to G/F\) becomes \(F/F'\to e\) in the slice \(B_F\). If \(F'\) is normal in \(F\), put \(Q=F/F'\). The orbit representatives
\((1,x_1,x_1x_2,\ldots,x_1\cdots x_p)\) on \(Q^{p+1}\) identify the row in degree \(q\) with the group cochains of \(Q\) on \(H^q(F',A)\). Deleting the first entry requires translation by \(x_1^{-1}\) to restore the initial \(1\), giving the action of \(x_1\) on coefficients. A lift \(f\) acts by conjugating the arguments by \(f^{-1}\) and acting on the values by \(f\). The action factors through \(Q\), as is also seen by computing with the complex \((I^\bullet)^{F'}\) of restricted injectives. The other deletions multiply adjacent entries or drop the last one. This gives
\[
 H^p(Q,H^q(F',A))\Longrightarrow H^{p+q}(F,A)
\]
as in \cite[Chapter~I, \S\S3 and~7, pp.~113--114 and~117--118]{HochschildSerre1953Groups}. For the marginal question on scan~20, the same spectral sequence of a cover holds for an epimorphism \(T\to S\) in a Grothendieck topos and an abelian sheaf \(A\), with terms \(H^q(T_p,A)\) and abutment \(H^{p+q}(S,A)\) in the respective slices \cite[Tags~03AZ and~079Z]{StacksProject}. Indeed the augmented nerve becomes split over \(T\), by inserting the tautological lift. Exactness of its augmented free abelian sheaves can be tested after this covering, so the double complex argument applies. The question concerns ordinary abelian cohomology. For the other diagrams of scan~24 see the \hyperref[vi4-action-on-the-fiber]{calculation with local coefficients} in Section~\ref{sec:vi4-homology-groupoid}. For the low degrees on scan~22 see the \hyperref[vi4-fixed-cover]{example of the conic} in Section~\ref{sec:vi4-duality-program}.

\sourcecredit{Grothendieck, cote~134-2, scan~23, and cote~98, scans~16, 18, 20 and~24. We follow GPT-6 Astra on the presheaf and the two action conventions. For the contraction and the subgroup calculation see \cite[scans~16--20]{Astra98Notes2026}.}

In the letter to Quillen (cote~134-2, scan~32) Grothendieck prefers to leave some latitude in the notion of an \(\infty\)-groupoid, fixing only what is required by the conditions~(A) and~(B) and by the arities. The theorems justify this: the homotopy theory does not depend on the other choices.

\subsection*{What remains open}

(1) The proof of the homotopy hypothesis given here passes through simplicial sets. The letter itself wants to build the homotopy theory on the globular structure alone (scans~19 and~34). For this one would like to have a path object, defined by globular
means, for an arbitrary model. Lanari \cite{Lanari2020} studies the globular set that should underlie it, and constructs a part of its operations.

(2) The definitions of the letter concern \(\infty\)-groupoids. The \(n\)-categories, in which the arrows need not have inverses, are mentioned on scan~16 and are then left aside. Maltsiniotis has extended the definition to them \cite[Section~4]{Maltsiniotis2010}. Theorem~\ref{thm:vi4-cellular-elements} is valid for these theories \(D\) too, and it gives the homotopy type of \(D/P\) for a weak polygraph \(P\). For an arbitrary weak \(\infty\)-category \(X\) one would have to know that \(D/P\to D/X\) is a weak equivalence for a polygraphic resolution \(P\to X\). The proofs for \(\infty\)-groupoids do not apply, because they use contractible theories.

\par\Needspace{12\baselineskip}\subsection*{The continuation}

The notes that follow the letter in the manuscript take another road. Note~(17) says that in the following months the study of asphericity and of contractibility gradually replaced Quillen's approach to homotopy models. Instead of one
privileged algebraic structure, Grothendieck asks which small categories \(A\) have the property that presheaves on \(A\) are models for homotopy types. These are the test categories of Chapter~\ref{ch:vi4-test-categories}. Before we turn to them, Chapter~\ref{ch:vi4-letters-to-breen} treats the
three letters to Breen of 1975, in which the program was first described.

%% file: 05_letters_to_breen.tex
\chapter{The letters to Breen}\label{ch:vi4-letters-to-breen}

\section{Three letters}\label{sec:vi4-breen-letters}

In February and July 1975 Grothendieck wrote three long letters to Lawrence Breen. He included them in 1983 as the appendix to Chapter~I of \emph{Pursuing Stacks} \cite[cote~134-2, scans~38--78, notes on scans~79--82]{GrothCote134-2}. The letter of
5~February explains, on examples, why one needs \(n\)-stacks, and it formulates the principle that \(n\)-groupoids are the same thing as homotopy \(n\)-types. The letter of 17~February describes the homotopy type of a topos through its locally constant
stacks, and cohomology as the integration of stacks. The letter of 17--19~July answers questions of Breen. Much of it is a program: groups with higher homotopy, duality for curves and for local fields, stratified spaces, and the question how much of a homotopy type can be seen by
linear means.

How many letters did he intend to print? In \S7 of the \emph{Esquisse d'un programme}, Grothendieck recalls, with some hesitation, the occasion on which he had come to think of \(n\)-groupoids as models of \(n\)-types. Both copies refer to the correspondence with Breen. On p.~44 one announces two letters, while in the other a handwritten change takes the count from two to three \cite[scans~47 and~123]{GrothCote119}. The appendix itself names all three and gives their dates. The reading with two can be found in the \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseFr.pdf#page=34}{French text} and in the \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf#page=32}{English version} at the Grothendieck Circle. The English translation in \emph{Geometric Galois Actions} is by Leila Schneps and Pierre Lochak \cite[\S7 and editors' preface, p.~3]{GrothendieckEsquisse}.

The copies differ in language and extent. Grothendieck describes them on scan~38. He gives the first two in French, omitting the beginning of the first and using a typescript by Breen for the second. The July letter, on scans~57--78, is in Ronald Brown's English translation, made with the help of Lawrence Breen and Jean-Louis Loday. Grothendieck says that he corrected the translation, added the subtitles and supplied notes. Compare the introduction to the \href{https://arxiv.org/pdf/2111.01000v2#page=31}{appendix in the edition by Carmona and Buchholtz} \cite{Grothendieck2021PursuingStacks}.

Brown's own note is on scan~116. His comments of November 1982 are on scans~118--121, his English translation of the letter of 17~February on scans~123--127 and his translation of an extract from the July letter on scans~129--144. Brown records sending the translation of the second letter at the end of his \href{https://webusers.imj-prg.fr/~georges.maltsiniotis/ps/agrb_web.pdf#page=15}{letter to Grothendieck of 24~May 1982} \cite[p.~13]{GrothBrownLetters}. Between the question about candidates for a noncommutative complex and Breen's question~7, the extract marks an omission (scans~132--133). This is just where the appendix develops the program of duality (scans~59--68, App.~10--14). We use the appendix for Section~\ref{sec:vi4-duality-program}. The two copies leave open who supplied the English of this particular passage.

For the \hyperlink{viabreenlastquestion}{closing question} all three copies can be compared. The French letter begins on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s146}{scan~146}. On its last page, \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s185}{scan~185}, the transcription hesitates between \emph{Bloch} and \emph{Blod}. Both Brown's \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s144}{English extract} and the \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s78}{version revised by Grothendieck} read Bloch. See also \href{https://arxiv.org/pdf/2111.01000v2#page=57}{the end of the letter} in the edition by Mateo Carmona with the collaboration of Ulrik Buchholtz, extending the 2015 edition by \href{https://github.com/thescrivener/PursuingStacks}{the scrivener} \cite[PDF p.~57]{Grothendieck2021PursuingStacks}. The separate \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s185}{English text of scan~185}, AI-translated by GPT-6.2 Sol (OpenAI, maximum reasoning effort, 26~November 2026), preserves the hesitation of the French transcription.

The question of coefficients goes back further. In the \emph{Esquisse thématique} of 1972, \S2, Grothendieck had set Giraud's nonabelian cohomology beside Verdier's derived categories and envisaged a meeting of the two in homotopical algebra or in higher categories \cite[scans~198 and~216--217]{GrothCote119}. The \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/ThematicSketch.pdf#page=1}{English \emph{Thematic Sketch}}, pp.~1--2, made available through G.~Aiello, rearranges the material and presents the two possibilities together. Both French copies give alternatives. One can see what connects the two theories in Section~\ref{sec:vi4-stacks-sections}. A complex in degrees \(-1,0\) gives a strictly commutative Picard stack, while a general gerbe need have no addition at all. The problem in \S7 of the later \emph{Esquisse} is to find coefficients beyond stacks in groupoids. There Grothendieck also recalls his work on a de Rham complex with divided powers and relates it to the idea of schematization. This last question \cite[scans~47--48 and~123--124]{GrothCote119} is the subject of Chapter~\ref{ch:vi4-schematization}.

The letters contain more questions than theorems. Of the statements that they make about \(n\)-stacks, most were out of reach in 1975 because there was no definition of an \(n\)-stack. Chapter~\ref{ch:vi4-letter-to-quillen} gives one. By Theorem~\ref{thm:vi4-stacks-topos}, which uses OpenAI's \hyperlink{viaboundedinput}{bounded expansion} theorem \cite[Theorem~1.1]{OpenAI2026HH}, the
stacks over a topos, in the sense of the letter to Quillen, have the same homotopy theory as the simplicial sheaves. So the statements of 1975 can now be examined. Most of them are true and some have to be corrected.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Constructions of cohomology} (Section~\ref{sec:vi4-three-constructions}). The letter of 17~February compares the construction of cohomology by stacks with injective resolutions and with hypercoverings, and has the impression that it is close to calculations with coverings. We make this precise. One obtains the stack \(K(A,n)\) from a presheaf by passing to coverings \(n+2\) times, and in general not earlier (Proposition~\ref{prop:vi4-plus-steps}). What a hypercovering of type~\(r\) gives is there after \(r+1\) steps, and it follows that the bounds in Verdier's theorem on hypercoverings of bounded type are the best possible (Proposition~\ref{prop:vi4-hypercoverings-steps}). For the direct image of stacks the letter of 5~February hesitates between \(Lf_*\) and \(Rf_*\). It is \(Rf_*\) (Proposition~\ref{prop:vi4-direct-image-stacks}).
\item \emph{Locally constant stacks} (Section~\ref{sec:vi4-locally-constant}). The letter of 17~February gives three conditions for a morphism of topoi to be an equivalence in dimension~\(\le n\), and asserts that they are equivalent. For spaces we compare the three tests in Theorem~\ref{thm:vi4-criteria}. For \(n\ge3\) they are pairwise different. With finite coefficients on arbitrary topoi we explain the \hyperref[vi4-finite-tests]{extra condition in degree \(n+1\)}.
\item \emph{The fundamental \(n\)-groupoid} (Section~\ref{sec:vi4-fiber-functors}). It is recovered from the \(n\)-category of locally constant \((n-1)\)-stacks as the \(n\)-category of its fiber functors, as the letter tentatively suggests (Theorem~\ref{thm:vi4-fiber-functors}). For the whole homotopy type this is a theorem of Toën, and of Toën and Vezzosi, who had the letter in mind. The letter of July calls the \(n\)-categories that occur here \(n\)-Galois. We characterize them by axioms like those of SGA~1 (Theorem~\ref{thm:vi4-n-galois}). For the étale topos of a scheme the letter expects an analogous description with a pro-\(n\)-groupoid. For \(n=2\) this is true only with a condition of finiteness (Counterexample~\ref{ce:vi4-not-ind-galois}). For \(n=2\) there is also no
classifying topos with the universal property that the letter considers and doubts (Proposition~\ref{prop:vi4-no-1-topos}). The next question has two answers. A \hyperref[vi4-topos-sum]{sum of ordinary topoi} can lose \(\pi_2\). For two subcomplexes covering a CW complex the van Kampen formula holds in every degree (Corollary~\ref{cor:vi4-van-kampen}). Theorem~\ref{thm:vi4-closed-gluing} explains what can be glued over two closed sets.
\item For \emph{theorems of Lefschetz type} with coefficients in an \(n\)-stack, Theorem~\ref{thm:vi4-devissage-range} gives the range in terms of comparisons for the \(1\)-truncation and the abelian bands. In Corollary~\ref{cor:vi4-lefschetz-stacks} we use Michèle Raynaud's geometric extension theorem for the first stage and her duality argument for the higher ones. For proper base change we use Chough and the reduction of Haine, Holzschuh and Wolf. For generic base change we combine Orgogozo's theorem on \(1\)-stacks with Deligne's finiteness theorem to obtain \hyperref[vi4-common-open]{one open for all the stages} of a fixed \(n\)-stack under constructibility and prime-to-characteristic hypotheses.
\item \emph{Linearization} (Section~\ref{sec:vi4-linearization-letter}). The letter of July asks whether a homotopy type can be recovered from the derived category of complexes with locally constant cohomology, with its tensor product. The answer is no, already for finite simply connected
complexes (Theorem~\ref{thm:vi4-linear-counterexample}). A page of another letter, in cote~97, asks what the triangulated category of these complexes knows. For connected CW complexes with finitely many cells in each dimension, a map \(X\to Y\) induces an equivalence on bounded complexes with locally constant cohomology of finite type over \(\Z\) if and only if it induces an equivalence on profinite completions (Theorem~\ref{thm:vi4-detection-by-category}). Exact functors between these categories do not correspond to maps, even if they are compatible with the tensor product (Proposition~\ref{prop:vi4-functors-and-maps}).
\item \emph{Two strata} (Section~\ref{sec:vi4-two-strata}). The constructible stacks on a space with two strata and an equisingular neighborhood depend only on a diagram of three homotopy types. We write the six operations in terms of this diagram, the exercise proposed in the letter
(Theorem~\ref{thm:vi4-two-strata}, Proposition~\ref{prop:vi4-six-operations}). The finiteness theorem that he hopes for is true for algebraic varieties in characteristic zero, by a theorem of Haine, Porta and Teyssier. In characteristic~\(p\) it is false, by an example of Hu and Zhang (Theorem~\ref{thm:vi4-no-finite-type}). In characteristic~\(p\) there are also not enough equisingular partitions, because of wild ramification (Proposition~\ref{prop:vi4-no-equisingular-partition}).
\item \emph{Duality} (Section~\ref{sec:vi4-duality-program}). The formulas that the letter proposes for curves and for local fields, with coefficients of \(p\)-torsion in characteristic~\(p\), are theorems of Artin, Milne, Bégueri, Bester, Bertapelle, Suzuki and Pépin. We say where each of them is proved. Milne obtained the universal coefficient formula in 1976 (Theorem~\ref{thm:vi4-milne-flat-homology}). For a separated scheme of finite type of dimension \(n\) over an algebraically closed field, the complex in the derived category splits above \(n\) into groups of dimension zero and stops by \(2n\) (Proposition~\ref{prop:vi4-flat-homology-length} and the discussion that follows).
\end{enumerate}

\subsection*{Conventions}

From now on we use the language of \(\infty\)-categories \cite{LurieHTT}, \cite{LurieHA}. A \emph{space} is an object of the \(\infty\)-category \(\cS\) of homotopy types. By Theorem~\ref{thm:vi4-homotopy-hypothesis} a space is the same thing as a weak \(\infty\)-groupoid up to weak equivalence. This comparison and its restriction to \(n\)-types use the transfer of \hyperlink{viaboundedinput}{bounded expansion}. A space is
\emph{\(n\)-truncated}, or an \emph{\(n\)-type}, if its homotopy groups in degrees greater than \(n\) are trivial for all base points; it is \emph{\(n\)-connected} if it is not empty and its homotopy groups in degrees at most \(n\) are trivial. We also say that a contractible space is \((-2)\)-truncated, and that a space
which is empty or contractible is \((-1)\)-truncated. An \emph{\(n\)-groupoid} is an \(n\)-truncated space; this agrees with Definition~\ref{def:vi4-n-groupoid}, by Theorem~\ref{thm:vi4-n-types}. We write \(\Pi(X)\in\cS\) for the homotopy type of a topological space \(X\), and
\(\Pi_n(X)\) for its truncation \(\tau_{\le n}\Pi(X)\).

Let \(X\) be a topos, which we suppose to be the topos of sheaves of sets on a small site. A \emph{stack} on \(X\) is a sheaf of spaces on this site, and an \emph{\(n\)-stack} is a stack whose values are \(n\)-truncated. In the letters these are the \(n\)-stacks in groupoids. A \(0\)-stack is a sheaf of sets. The \(n\)-stacks are hypercomplete
\cite[6.5.2.9]{LurieHTT}, so by Theorem~\ref{thm:vi4-stacks-topos} they are represented by the stacks of the letter to Quillen. For a stack \(F\) we write \(\Gamma(X,F)\) for the space of its global sections. It has homotopy sheaves \(\pi_0(F)\) and \(\pi_i(F,s)\) for a section \(s\) and \(i\ge1\).
A stack \(F\) with a section \(s\) has the loop stack \(\Omega_sF\) of automorphisms of \(s\). A \emph{\((\mathrm{Gr})\)-\(n\)-stack} is an \(n\)-stack with a group structure up to coherent homotopy, that is, of the form \(\Omega BF\) for a pointed connected \((n+1)\)-stack \(BF\), which is determined by it
\cite[7.2.2.11]{LurieHTT}. For an abelian sheaf \(A\) let \(K(A,n)\) be the \(n\)-stack with \(\pi_i\Gamma(U,K(A,n))=H^{n-i}(U,A)\) for all~\(U\).
\section{Cohomology as the integration of stacks}\label{sec:vi4-stacks-sections}

\subsection*{Strict Picard stacks and complexes}

For strictly commutative Picard stacks Deligne obtains the category of complexes of abelian sheaves with cohomology in degrees \(-1\) and \(0\), up to quasi-isomorphism \cite[Exposé~XVIII, 1.4.15]{DeligneSGA4XVIII}. Here one takes additive functors up to isomorphism. To retain the transformations as well he uses two-term complexes with injective term in degree \(-1\), chain maps and homotopies \cite[Exposé~XVIII, 1.4.16--1.4.17]{DeligneSGA4XVIII}. In note~22 to the first letter to Breen, Grothendieck recalls the condition that the symmetry of an object with itself be the identity. He expects an extension to higher dimensions but leaves that condition unspecified \cite[cote~134-2, scans~81 and~88]{GrothCote134-2}. We use the description by complexes asked for on scans~41 and~52, in the letters of 5 and 17~February. In July this is all that Grothendieck asks of them (scan~57). With simplicial sheaves this is the theorem of Dold and Kan: simplicial abelian sheaves with trivial homotopy sheaves in degrees greater than \(n\) correspond to complexes
\begin{equation}\label{eq:vi4-picard-complex}
  L=\bigl(0\to L^0\to L^1\to\cdots\to L^n\to0\bigr)
\end{equation}
of abelian sheaves, up to quasi-isomorphism. The stack \(\operatorname{ch}(L)\) associated with \(L\) has the sections
\[
  \pi_i\Gamma\bigl(U,\operatorname{ch}(L)\bigr)=H^{n-i}(U,L)\qquad(0\le i\le n),
\]
where the right side is hypercohomology. This is the formula \(H^i(X,L)=\pi_{n-i}\Gamma_X(F)\) of scan~52. If \(L\) is regarded as a complex in degrees \(0,\dots,N\), with \(N\ge n\), one obtains the \((N-n)\)-fold classifying stack \(B^{N-n}\operatorname{ch}(L)\), and so all cohomology groups of \(L\) are obtained from
sections of stacks.

\subsection*{The Postnikov dévissage}

On scan~46 Grothendieck looks for the analogue of the Postnikov decomposition: an \(n\)-stack should be an \((n-1)\)-stack together with an \(n\)-gerbe on it. He hesitates only because he wants to express this with classifying topoi. With stacks there is no difficulty.

Let \(n\ge2\), and let \(A\) be an abelian sheaf on \(X\). An \emph{\(n\)-gerbe} on \(X\) is an \(n\)-stack \(G\) which has sections locally and for which \(\pi_i(G,s)\) is trivial for \(i\ne n\) and all local sections \(s\). Local paths between sections transport \(\pi_n(G,s)\). The transport is independent of the path because the sheaf of components of the loop space is trivial. Concatenation gives the descent identity. Thus we obtain an abelian sheaf on \(X\) with canonical comparison maps to the local sheaves \cite[7.2.2.20]{LurieHTT}. If an isomorphism of this sheaf with \(A\) is given, one says that \(G\) is \emph{banded} by \(A\). The \(n\)-gerbes banded by \(A\) are classified by \(H^{n+1}(X,A)\), and \(G\) has a section if and only if its class is zero
\cite[7.2.2.26--7.2.2.28]{LurieHTT}. If \(G\) has a section, then \(G\simeq K(A,n)\). For \(n=1\) the same is true of gerbes banded by an abelian sheaf \cite[IV, 3.4.2]{Giraud1971}.

\begin{proposition}\label{prop:vi4-postnikov-sections}
Let \(n\ge2\), let \(F\) be an \(n\)-stack on \(X\), and let \(s\) be a section of \(\tau_{\le n-1}F\). The stack \(F_s\) of the lifts of \(s\) to \(F\) is an \(n\)-gerbe banded by an abelian sheaf \(A_s\). The fiber of \(\Gamma(X,F)\to\Gamma(X,\tau_{\le n-1}F)\) at \(s\) is the space \(\Gamma(X,F_s)\). It is empty if the class
of \(F_s\) in \(H^{n+1}(X,A_s)\) is not zero. Otherwise a choice of lift gives \(\pi_i\Gamma(X,F_s)\cong H^{n-i}(X,A_s)\) for \(0\le i\le n\).
\end{proposition}

\begin{proof}
The map to the truncation is an isomorphism on homotopy sheaves below \(n\), and its target has none above \(n-1\). Its fiber over \(s\) is locally nonempty and connected and has only \(\pi_n\) possibly nonzero, by the homotopy exact sequence. The preceding transport gives \(A_s\). Taking sections preserves the pullback defining \(F_s\). A lift identifies \(F_s\) with the pointed \(K(A_s,n)\), whose sections have the indicated homotopy groups. Before choosing a lift the set of components, if nonempty, is a torsor under \(H^n(X,A_s)\).
\end{proof}

\sourcecredit{This is obstruction theory for the tower of truncations. For \(n=1\) and a sheaf of groups it is the theory of Giraud \cite[Chapitre~IV]{Giraud1971}, and for higher gerbes that of \cite[7.2.2.26--7.2.2.28]{LurieHTT}.}

\subsection*{In which degrees does cohomology exist?}

At the beginning of \S16 of \emph{Pursuing Stacks} Grothendieck recalls Giraud's noncommutative \(H^i\) for \(i=0,1,2\). The typescript has \(H^i\) \cite[cote~134-3, scan~5, typescript p.~4]{GrothCote134-3} where the \href{https://arxiv.org/pdf/2111.01000v2#page=61}{edition by Carmona with Buchholtz} \cite{Grothendieck2021PursuingStacks} has \(K^i\). On the next page he calls taking sections the integration of a stack. His note~5 on scan~91 refers back to App.~7 of the letters \cite[cote~134-2, scan~52]{GrothCote134-2}. The shift in dimension there is the one in the preceding calculation. For instance \(\Gamma(X,K(A,n))\) has components \(H^n(X,A)\) and its \(n\)-th homotopy group at zero is \(H^0(X,A)\). The comparison of these spaces of sections for a variety and its hyperplane section leads him back to the first letter to Breen. We take up the comparison in Section~\ref{sec:vi4-lefschetz}.

For an \(n\)-stack \(F\) with a base section one can put \(H^i(X,F)=\pi_{n-i}\Gamma(X,F)\) for \(0\le i\le n\). If \(F\) is a \((\mathrm{Gr})\)-stack, the \((n+1)\)-stack \(BF\) gives one more group, or pointed set:
\[
  H^i(X,F)=\pi_{n+1-i}\,\Gamma(X,BF)\qquad(0\le i\le n+1),
\]
so that \(H^{n+1}(X,F)\) is the set of equivalence classes of torsors under \(F\). (The map \(B\Gamma(X,F)\to\Gamma(X,BF)\) of scan~53 is the inclusion of the component of the trivial torsor.) The letter adds that one can form \(B^2F\), and define \(H^{n+2}(X,F)\), only if \(BF\) is itself a \((\mathrm{Gr})\)-stack. He expects this to require a strict Picard \(n\)-stack \(\mathcal F\) (scan~54). This is correct for \(n=0\), where \(F\) is a sheaf of groups that has to be abelian. For \(n\ge1\) a weaker structure is enough.

\begin{proposition}\label{prop:vi4-deloopings}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(F\) be a \((\mathrm{Gr})\)-\(n\)-stack and \(k\ge1\). To give a pointed stack \(G\) with \(\pi_i(G)=0\) for \(i<k\), and an equivalence \(\Omega^{k}G\simeq F\) of \((\mathrm{Gr})\)-stacks, is the same thing as to extend the group structure of \(F\) to an \(\mathbb{E}_k\)-structure. The sets
\(H^i(X,F)=\pi_{n+k-i}\Gamma(X,G)\) are then defined for \(0\le i\le n+k\).
\item For \(n=1\) and \(k=2\) this structure is a braiding. There is a \((\mathrm{Gr})\)-groupoid \(F\) with a braiding, for which \(H^3(X,F)\) is therefore defined for every topos \(X\), but whose tensor product has no symmetric commutativity constraint. So \(F\) is not a Picard groupoid, strict or not.
\end{enumerate}
\end{proposition}

\sourcecredit{Assertion~(a) is the recognition theorem for iterated loop spaces, in the form \cite[5.2.6.15]{LurieHA}. The successive conditions on \(F\), first a group structure, then a braiding, then a symmetric one, are described by Breen for stacks in groupoids \cite[Section~8, p.~144]{Breen1994}. Braided groupoids with given \(\pi_0,\pi_1\) were classified by Joyal and Street in terms of quadratic maps \cite[Section~7]{JoyalStreet1986}, \cite{JoyalStreet1993}; the example in~(b) belongs to the quadratic map \(x\mapsto\sqrt{-1}^{\,x^2}\) from \(\Z/2\) to \(\C^{\times}\).}

\begin{proof}
(a) is the theorem quoted. For (b), let \(F\) be the category with two objects \(0,1\), with \(\Hom(x,x)=\C^{\times}\) and no other morphisms, with the tensor product \(x\otimes y=x+y\) modulo~\(2\), with strict units, and with the associativity constraint
\[
  a_{x,y,z}=(-1)^{xyz}\colon(x\otimes y)\otimes z\to x\otimes(y\otimes z).
\]
The pentagon relation holds because \((x,y,z)\mapsto xyz\) is a \(3\)-cocycle on \(\Z/2\) with values in \(\Z/2\). Put \(c_{x,y}=\sqrt{-1}^{\,xy}\) for \(x,y\in\{0,1\}\). The two hexagon relations are
\[
  a_{x,y,z}\,c_{x,y+z}\,a_{y,z,x}=c_{x,y}\,a_{y,x,z}\,c_{x,z},\qquad
  a^{-1}_{x,y,z}\,c_{x+y,z}\,a^{-1}_{z,x,y}=c_{y,z}\,a^{-1}_{x,z,y}\,c_{x,z}.
\]
If one of \(x,y,z\) is \(0\), both sides agree. For \(x=y=z=1\) one has \(1+1=0\) and \(c_{1,0}=c_{0,1}=1\), so the left sides are \((-1)(-1)=1\), and the right sides are \(\sqrt{-1}\cdot(-1)\cdot\sqrt{-1}=1\). So \(c\) is a braiding.

Let \(c'\) be any braiding of the monoidal category \(F\), and put \(t=c'_{1,1}\). Naturality puts no condition on \(t\), and \(c'_{1,0}=c'_{0,1}=1\). The first hexagon relation for \(x=y=z=1\) gives \(1=-t^2\). If \(c'\) were symmetric, one would have \(t^2=c'_{1,1}c'_{1,1}=1\). So no braiding of \(F\) is symmetric.
\end{proof}

As one lets \(k\) grow, one sees that all groups \(H^i(X,F)\) are defined, in a compatible way, if and only if \(F\) has a commutative group structure up to coherent homotopy. These are the Picard \(n\)-stacks in the wide sense, whose commutativity constraints are not assumed to be strict. They correspond to
sheaves of spectra, and the strict ones to complexes of abelian sheaves.

\subsection*{Three constructions of cohomology}\label{sec:vi4-three-constructions}

At the end of the letter of 17~February Grothendieck compares three ways to construct the cohomology of a topos (scans~55 and~56). An injective resolution of a complex of sheaves resolves the coefficients. With hypercoverings we resolve the base space, or topos. He observes that neither resolution seems necessary with stacks. He has the impression that this third way is close to calculations in the style of \v{C}ech, with hypercoverings. He does not know whether a theory of stacks can be written without recourse to the algebra of semisimplicial objects. In the letter of 5~February he had proposed the name ``topological algebra'' for the study of all these objects side by side (scan~47).

Let \(U\) be an object of a small site, let \(F_0\) be a presheaf of Kan complexes on the site without homotopy groups in degrees greater than~\(n\), and let \(F\) be the associated \(n\)-stack. We want to compute \(\pi_0\Gamma(U,F)\). This is the set of the arrows from \(U\) to \(F_0\) in the category that one obtains from the simplicial presheaves by making the local weak equivalences invertible. In such a category of fractions one computes arrows by replacing the target or the source by a better object.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The coefficients.} There is a local weak equivalence \(F_0\to I\) such that \(I\) is fibrant for the model structure in which the cofibrations are the monomorphisms \cite[Theorem~2.3]{Jardine1987}. Then \(\Gamma(U,F)=I(U)\). If \(F_0\) comes from a complex of abelian sheaves, an injective resolution of the complex gives such an~\(I\).
\item \emph{The base.} The set \(\pi_0\Gamma(U,F)\) is the direct limit, over the hypercoverings \(K_\bullet\) of~\(U\), of the sets of simplicial homotopy classes of maps \(K_\bullet\to F_0\). For the presheaves \(V\mapsto K(A(V),n)\) that belong to an abelian sheaf \(A\) this is Verdier's theorem \cite[Expos\'e~V, 7.4.1]{SGA4}. K.~Brown proved it for the simplicial sheaves on a topological space whose stalks are Kan complexes \cite[Theorem~1 and Section~3, (5)]{KBrown1973}. For an arbitrary site see \cite[Theorem~8.6]{DuggerHollanderIsaksen2004}.
\item \emph{Stacks.} In the \(\infty\)-category of stacks the local weak equivalences are already invertible. So \(\Gamma(U,F)\) is a space of maps, and there is nothing to resolve. A class in \(H^n(U,A)\) is given by a map from \(U\) to the stack \(K(A,n)\), that is, by a torsor for \(n=1\), a gerbe for \(n=2\), and an \((n-1)\)-gerbe in general.
\end{enumerate}

In the third way one still has to pass from the presheaf \(F_0\) to the stack \(F\). For this one needs only coverings. For a presheaf \(G\) with values in \(\cS\) let
\[
  G^+(U)=\colim_R\ \lim_{(V\to U)\in R}G(V),
\]
where \(R\) runs through the covering sieves of \(U\) and the limits are those of the \(\infty\)-category~\(\cS\). If \(G\) is a stack, then \(G^+=G\). For a presheaf of sets one has to apply this construction twice in order to obtain the associated sheaf. How often does one have to apply it to a presheaf of spaces?

\begin{proposition}\label{prop:vi4-plus-steps}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(G\) be a presheaf of spaces for which the map from \(G\) to the associated stack is \(m\)-truncated, where \(m\ge-2\). Then \(m+2\) steps \(G\mapsto G^+\) lead from \(G\) to the associated stack. In particular \(n+2\) steps are enough if the values of \(G\) are \(n\)-truncated.
\item Let \(A\) be an abelian presheaf, let \(aA\) be the associated sheaf, and let \(n\ge1\). From the presheaf \(V\mapsto K(A(V),n)\) one obtains the stack \(K(aA,n)\) in \(n+2\) steps. If \(A\) is separated, then \(n+1\) steps are enough, and if \(A\) is a sheaf, then \(n\) steps are enough.
\item None of the three numbers in~\textup{(b)} can be lowered, for any \(n\ge1\).
\end{enumerate}
\end{proposition}

\sourcecredit{That \(n+2\) steps are enough for \(n\)-truncated presheaves is stated in \cite[Section~6.5.3]{LurieHTT}. Anel and Leena Subramaniam prove it \cite[Proposition~3.4.22]{AnelLeena2020}, and the proof of~\textup{(a)} follows theirs. For the cohomology groups the numbers in~\textup{(b)} are those of Verdier's theorem on hypercoverings of bounded type \cite[Expos\'e~V, 7.4.1]{SGA4}; for sheaves see also \cite[p.~2]{Beke2004}. The example in~\textup{(c)} is Beke's if \(A\) is a sheaf and \(n=2\) \cite[p.~23]{Beke2004}. We did not find~\textup{(c)} for all~\(n\) in the literature.}

\begin{proof}
(a) For a map \(f\) of presheaves let \(\Delta^0f=f\), and let \(\Delta^{i+1}f\) be the diagonal of \(\Delta^if\). The map \(f\) is \(k\)-truncated if and only if \(\Delta^{k+2}f\) is an equivalence, and for \(k\ge-1\) also if and only if \(\Delta^{k+1}f\) is a monomorphism. Any two covering sieves of an object contain a third one, so the direct limit in the definition of \(G^+\) is filtered. Therefore \(G\mapsto G^+\) commutes with finite limits, and \(\Delta^i(f^+)=(\Delta^if)^+\).

We say that a map \(j\colon M\to N\) is locally surjective if for every point of \(N(U)\) the arrows \(V\to U\) over which it comes from \(M(V)\), up to homotopy, form a covering sieve. The map \(N\to N^+\) is locally surjective. So if \(j\) is locally surjective, then so is~\(j^+\). Suppose that \(j\) is moreover a monomorphism. Then \(j^+\) is an equivalence. It is a monomorphism, because the construction commutes with finite limits. A point of \(N^+(U)\) is given by a compatible family over a covering sieve~\(R\). As \(j\) is locally surjective, the arrows \(V\to U\) in \(R\) over which the family belongs to \(M(V)\) form a covering sieve \(R'\subset R\), and the restriction of the family to \(R'\) defines a point of~\(M^+(U)\).

Now let \(f\colon G\to F\) be the map to the associated stack, and suppose that it is \(m\)-truncated with \(m\ge-1\). The functor that associates a stack with a presheaf commutes with finite limits, and it makes \(f\) invertible. So it makes all maps \(\Delta^if\) invertible, and hence they are locally surjective. As \(\Delta^{m+1}f\) is a monomorphism, \(\Delta^{m+1}(f^+)\) is an equivalence. So the map \(f^+\colon G^+\to F^+=F\) is \((m-1)\)-truncated. The maps \(\Delta^i(f^+)=(\Delta^if)^+\) are again locally surjective, so we can repeat the argument with \(f^+\) in the place of~\(f\). After \(m+2\) steps we have an equivalence. If the values of \(G\) are \(n\)-truncated, then so are those of~\(F\), and \(f\) is \(n\)-truncated.

(b) Let \(f\) be the map from \(V\mapsto K(A(V),n)\) to \(K(aA,n)\). The spaces \(K(A(V),n)\) are connected. So the fibers of \(f\) are empty, except over the component of the base point of \(\Gamma(V,K(aA,n))\). For the fiber \(P\) over the base point the exact sequence of homotopy groups gives
\[
  \pi_n(P)=\operatorname{Ker}\bigl(A(V)\to aA(V)\bigr),\qquad
  \pi_{n-1}(P)=\operatorname{Coker}\bigl(A(V)\to aA(V)\bigr),
\]
and \(\pi_j(P)=H^{n-1-j}(V,aA)\) for \(0\le j\le n-2\). So \(f\) is \(n\)-truncated. If \(A\) is separated, then the kernel is zero and \(f\) is \((n-1)\)-truncated. If \(A\) is a sheaf, then the cokernel is zero too, and \(f\) is \((n-2)\)-truncated. Now (b) follows from~(a).

(c) For a topological space \(Y\) let \(SY=Y\cup\{+,-\}\) be the space whose open sets are the open sets of \(Y\), the two sets \(Y_\pm=Y\cup\{\pm\}\), and \(SY\) itself. McCord calls it the non-Hausdorff suspension of~\(Y\) \cite[Section~8]{McCord1966}. The only open sets that contain \(+\) are \(Y_+\) and \(SY\), and similarly for~\(-\). So the only covering sieve of \(Y_\pm\) is the largest one, and the smallest covering sieve of \(SY\) consists of the open sets that are contained in \(Y_+\) or in~\(Y_-\). We write \(G^{+s}\) for the result of \(s\) steps. As \(Y_+\cap Y_-=Y\), we have for every presheaf \(G\) of spaces on \(SY\) and all \(s\ge1\)
\begin{equation}\label{eq:vi4-plus-suspension}
  G^{+s}(SY)=G(Y_+)\times_{G^{+(s-1)}(Y)}G(Y_-).
\end{equation}

Let \(X_0\) be the discrete space with two points, and let \(X_n=S(X_{n-1})\) for \(n\ge1\). This space has \(2n+2\) points and the weak homotopy type of the sphere~\(S^n\) \cite[Section~8]{McCord1966}. Let \(A\ne0\) be an abelian group. We consider three presheaves \(B\) on the spaces~\(X_n\): the constant presheaf with the value~\(A\), the separated presheaf with the value \(A\) on the non-empty open sets and \(0\) on the empty one, and the constant sheaf~\(A\). In all three cases the associated sheaf is the constant sheaf~\(A\), and \(B(Y_\pm)=A\) for \(Y=X_{n-1}\). Let \(G_n\) be the presheaf \(V\mapsto K(B(V),n)\) on these spaces.

For \(n\ge2\) the spaces \(G_n(Y_\pm)=K(A,n)\) are simply connected, and \(\Omega G_n=G_{n-1}\). So \eqref{eq:vi4-plus-suspension} gives
\[
  \pi_0G_n^{+s}(X_n)=\pi_1G_n^{+(s-1)}(X_{n-1})=\pi_0G_{n-1}^{+(s-1)}(X_{n-1})\qquad(s\ge1).
\]
For \(n=1\) it gives \(\pi_0G_1^{+s}(X_1)=B^{+(s-1)}(X_0)/A\), where \(A\) is embedded diagonally. By induction \(\pi_0G_n^{+s}(X_n)=B^{+(s-n)}(X_0)/A\) for \(s\ge n\), and for \(s<n\) this set has only one element.

It remains to determine the groups \(B^{+r}(X_0)\). The smallest covering sieve of \(X_0\) consists of the two points and the empty set, and the empty set is covered by the empty sieve. So \(B^{+r}(X_0)\) is the group \(A\times A\) if \(r\ge0\) for the constant sheaf, if \(r\ge1\) for the separated presheaf, and if \(r\ge2\) for the constant presheaf. For smaller \(r\ge0\) it is equal to its subgroup~\(A\). Hence \(\pi_0G_n^{+s}(X_n)\) is isomorphic to \(A\) for \(s\ge n\), for \(s\ge n+1\) and for \(s\ge n+2\), respectively, and it has only one element for smaller~\(s\). By~(b) the value for large \(s\) is \(H^n(X_n,A)\). So fewer steps do not give the stack \(K(A,n)\).
\end{proof}

This confirms the impression that Grothendieck notes on scan~55. One step is one choice of coverings. After the first step one has \v{C}ech cohomology: for \(G=K(A(-),n)\) the set \(\pi_0G^+(U)\) is the direct limit of the groups \(H^n(R,A)\) over the covering sieves \(R\) of \(U\) \cite[Expos\'e~V, 2.4.5]{SGA4}. A hypercovering of type~\(r\) consists of \(r+1\) choices of coverings, one after the other. What one can construct with it is there after \(r+1\) steps:

\begin{proposition}\label{prop:vi4-hypercoverings-steps}
Let \(K_\bullet\) be a hypercovering of type~\(r\) of an object \(U\) in a site with fiber products.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(G\) be a presheaf of spaces, and let \(F\) be the associated stack. The map from the space of maps \(K_\bullet\to G\) to \(\Gamma(U,F)\) factors through \(G^{+(r+1)}(U)\).
\item Let \(U\) be the space \(X_n\) with \(2n+2\) points in the proof of Proposition~\ref{prop:vi4-plus-steps}, where \(n\ge1\), and let \(B\) be one of the three presheaves considered there. The map \(H^n(B(K_\bullet))\to H^n(X_n,A)\) is zero if \(n\ge r+2\) for the constant sheaf, if \(n\ge r+1\) for the separated presheaf, and if \(n\ge r\) for the constant presheaf.
\end{enumerate}
\end{proposition}

\sourcecredit{For the constant sheaf, \(r=0\) and \(n=2\), part~(b) is Beke's example \cite[p.~23]{Beke2004}. Schr\"oer mentions that hypercoverings of type~\(r\) do not give the cohomology of a sheaf in degree \(r+2\) in general \cite[after Theorem~3.2]{Schroer2022}. We found neither~(a) nor the other cases of~(b) in the literature.}

\begin{proof}
(a) For \(0\le i\le r\) let \(K^{(i)}\) be the \(i\)-coskeleton of \(K_\bullet\), formed over~\(U\), and let \(K^{(-1)}=U\). So \(K^{(r)}=K_\bullet\). For a simplicial presheaf \(E\) let \(|E|\) be the presheaf of spaces that it represents. It is the direct limit of the presheaves of sets \(E_m\) over~\(\Delta^{\op}\). We construct maps \(|K^{(i-1)}|\to|K^{(i)}|^+\) for \(0\le i\le r\).

Let \(E\subset K^{(i-1)}\) be the image of~\(K^{(i)}\). For every object \(V\) the map \(K^{(i)}(V)\to E(V)\) is a trivial fibration of simplicial sets. In dimensions less than~\(i\) it is bijective. An \(i\)-simplex of \(E(V)\) comes from an \(i\)-simplex of \(K^{(i)}(V)\) by definition, and this has the same boundary. For \(k>i\) every map \(\partial\Delta^k\to K^{(i)}(V)\) over \(U\) extends to \(\Delta^k\) in exactly one way, and the simplices of dimension \(k\) of \(K^{(i-1)}(V)\) are determined by their boundaries. So \(|K^{(i)}|=|E|\).

An \(m\)-simplex of \(K^{(i-1)}(V)\) belongs to \(E(V)\) if its finitely many faces of dimension~\(i\) come from \(K_i(V)\). By the definition of a hypercovering this is true locally. So the monomorphism \(E_m\to K^{(i-1)}_m\) is locally surjective, and by the proof of Proposition~\ref{prop:vi4-plus-steps}(a) it becomes an equivalence after one step. We obtain the maps
\[
  K^{(i-1)}_m\to\bigl(K^{(i-1)}_m\bigr)^+=(E_m)^+\to|E|^+=|K^{(i)}|^+ .
\]
They are compatible with the maps of~\(\Delta\), and in the direct limit over \(m\) they give the map \(|K^{(i-1)}|\to|K^{(i)}|^+\).

These maps for \(i=0,\dots,r\) give a map \(U\to|K_\bullet|^{+(r+1)}\). With a map \(K_\bullet\to G\) we obtain a map \(U\to G^{+(r+1)}\), that is, a point of \(G^{+(r+1)}(U)\). In the associated stacks the maps \(E_m\to K^{(i-1)}_m\) become invertible, hence also the maps \(|K^{(i)}|\to|K^{(i-1)}|\), and the maps that we have constructed become their inverses. So the image of our point in \(\Gamma(U,F)\) is the one that belongs to \(K_\bullet\to G\).

(b) Let \(G_n\) be the presheaf \(V\mapsto K(B(V),n)\). Then \(H^n(B(K_\bullet))\) is the group of connected components of the space of maps \(K_\bullet\to G_n\). By~(a) the map to \(H^n(X_n,A)\) factors through \(\pi_0G_n^{+(r+1)}(X_n)\). In the proof of Proposition~\ref{prop:vi4-plus-steps} we have seen that this set has only one element if \(r+1<n\), if \(r+1<n+1\) and if \(r+1<n+2\), respectively.
\end{proof}

By Verdier's theorem the hypercoverings of type~\(r\) give the cohomology groups of a sheaf in the degrees \(\le r+1\), those of the sheaf associated with a separated presheaf in the degrees \(\le r\), and those of the sheaf associated with an arbitrary presheaf in the degrees \(\le r-1\) \cite[Expos\'e~V, 7.4.1]{SGA4}. As \(H^n(X_n,A)\) is isomorphic to \(A\) for \(n\ge1\), part~(b) shows that none of these bounds can be improved. (For \(r=0\) and arbitrary presheaves one takes the space \(X_0\) and the degree~\(0\).) For \(r=0\) and sheaves this means that \v{C}ech cocycles describe the torsors under an abelian sheaf, but not all gerbes.

The converse of~(a) is not true: with \(r+1\) steps one can reach more than with the hypercoverings of type~\(r\). For example, let \(U\) be a space with three open sets \(V_1\), \(V_2\), \(V_3\) that cover it, such that \(V_1\cap V_2\cap V_3\) is the space \(X_1\) and each \(V_i\) and each \(V_i\cap V_j\) with \(i\ne j\) is the smallest neighborhood of a point. (There is such a space with ten points. It has the weak homotopy type of~\(S^3\). Beke mentions spaces with a similar property, for which the hypercoverings of type \(r\) are not cofinal among those of type \(r+1\) \cite[p.~24]{Beke2004}.) For the constant sheaf \(A\) we have \(H^3(U,A)=H^1(X_1,A)=A\). The nerve of the covering maps to every hypercovering of type~\(1\), because every covering of one of the sets \(V_i\) and \(V_i\cap V_j\) contains this set itself, and the cohomology of the nerve with values in \(A\) vanishes in degree~\(3\). So the hypercoverings of type~\(1\) give the group~\(0\). But two steps are enough for the stack \(K(A,3)\) on~\(U\): by \eqref{eq:vi4-plus-suspension} the first step already gives the right sections over \(X_1\), and there is nothing to do for the other intersections. The difference is that the second step may refine the triple intersections as well, whereas a hypercovering of type~\(1\) is determined by its choices for the double intersections.

One can also go halfway from the second construction to the third. Schr\"oer describes the elements of \(H^n(U,A)\) by hypercoverings of type \(n-2\) together with a torsor under \(A\) on \(K_{n-1}\) and a trivialization, on \(K_n\), of the alternating sum of its inverse images, which satisfies a cocycle condition \cite[Theorem~6.2]{Schroer2022}. For \(n=2\) these are the bundle gerbes. With torsors instead of sections one choice of coverings fewer is enough.

\subsection*{Inverse and direct images}

In the letter of 5~February Grothendieck considers a morphism of topoi \(f\) (scan~46). The inverse image of a semi-simplicial sheaf is obvious, and he hopes that it corresponds to the inverse image of \(n\)-stacks. The direct image of \(n\)-stacks is obvious too, and it should correspond to a direct image of semi-simplicial sheaves understood as a derived functor. He leaves the choice between \(Lf_*\) and \(Rf_*\) open.

\begin{proposition}\label{prop:vi4-direct-image-stacks}
Let \(f\colon X\to Y\) be a morphism of topoi. We consider hypercomplete stacks, for instance \(n\)-stacks, and simplicial sheaves that represent them.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the simplicial sheaf \(K'\) on \(Y\) represents the stack \(F'\), then \(f^*K'\) represents the inverse image of~\(F'\).
\item If the simplicial sheaf \(K\) on \(X\) represents the stack \(F\), then \(Rf_*K\) represents the direct image of~\(F\). Here \(Rf_*K=f_*I\) for a local weak equivalence \(K\to I\) with a fibrant simplicial sheaf~\(I\).
\item For a complex \(L\) as in \eqref{eq:vi4-picard-complex} we have \(f_*\operatorname{ch}(L)=\operatorname{ch}(\tau_{\le n}Rf_*L)\).
\end{enumerate}
\end{proposition}

\sourcecredit{This is well known. For the adjoint functors \(f^*\) and \(f_*\) between the \(\infty\)-topoi of the hypercomplete stacks see \cite[Section~6.4.5 and Proposition~6.5.2.13]{LurieHTT}. Grothendieck returns to the subject in \emph{Pursuing Stacks}; see the end of Section~\ref{sec:vi4-as-topoi}.}

\begin{proof}
The functor \(f^*\) on simplicial sheaves commutes with finite limits and with all direct limits. So it commutes with the formation of the homotopy sheaves, and it respects monomorphisms and local weak equivalences. Hence \(f^*\) and \(f_*\) form a Quillen pair for the model structures in which the cofibrations are the monomorphisms.

Let \(K\to I\) be as in~(b). For an object \(V\) of \(Y\) we have \((f_*I)(V)=I(f^*V)=\Gamma(f^*V,F)\), and this is the space of the sections of \(f_*F\) over~\(V\). This proves~(b). The inverse image of stacks is left adjoint to the direct image, and the derived functor of \(f^*\) is left adjoint to~\(Rf_*\). All objects are cofibrant, so this derived functor is \(f^*\) itself. This proves~(a). The inverse image of an \(n\)-stack is again \(n\)-truncated \cite[Proposition~5.5.6.16]{LurieHTT}, so for \(n\)-stacks it does not matter whether one forms it in the \(\infty\)-category of all stacks or in that of the hypercomplete ones.

(c) The space \(\Gamma(U,\operatorname{ch}(L))\) corresponds by the theorem of Dold and Kan to the complex \(\tau_{\le0}\bigl(R\Gamma(U,L)[n]\bigr)\), and this correspondence is functorial in~\(U\). For \(U=f^*V\) we have \(R\Gamma(f^*V,L)=R\Gamma(V,Rf_*L)\). The morphism \(\tau_{\le n}Rf_*L\to Rf_*L\) induces isomorphisms of the groups \(H^i(V,-)\) for \(i\le n\). So the two stacks in~(c) have the same sections, functorially in~\(V\).
\end{proof}

So \(Rf_*\) is the right notation. As for complexes, one applies \(f_*\) to a fibrant replacement, which takes the place of an injective resolution.

\subsection*{Stacks without semi-simplicial algebra}

The construction \(G\mapsto G^+\) and the functors \(f^*\) and \(f_*\) use only coverings and limits. But they presuppose the homotopy types, and one usually defines these by simplicial sets. There is now a language in which they are not constructed from other objects. The basic objects of homotopy type theory are types, and a type behaves like an \(\infty\)-groupoid because of the proofs of equality between its terms (Section~\ref{sec:vi4-other-models}). In this language one can construct the types \(K(A,n)\) \cite{LicataFinster2014}, and the cohomology of a type \(U\) is the set of the connected components of the type of maps \(U\to K(A,n)\) \cite{LjungstromMortberg2025}. This is the third construction. Shulman proved that the language can be interpreted in every \(\infty\)-topos \cite{Shulman2019}, so one can use it to argue about the stacks on an arbitrary topos. The proof uses model categories of simplicial presheaves, but the arguments in the language do not.

Cherubini, Coquand and Hutzler write a part of algebraic geometry in this way. They define the cohomology of a sheaf of modules \(M\) on a scheme by the sections of \(K(M,n)\), and prove that it vanishes in degree~\(1\) if \(M\) is quasi-coherent and the scheme is affine \cite[Definition~7.3.3 and Theorem~7.3.6]{CherubiniCoquandHutzler2024}. A draft of Blechschmidt, Cherubini and W\"arn has the proof for all positive degrees \cite[Theorem~3.4]{BlechschmidtCherubiniWarn2024}. In this sense the third construction can be carried out without using semisimplicial algebra, and this gives, as Grothendieck says, essentially three distinct approaches.
\section{Examples of Picard 2-categories}\label{sec:vi4-picard-2-examples}

Breen had asked for examples that would make the case for the theory of Picard \(2\)-categories. The letter of 5~February gives four (cote~134-2, scans~40 and~41). The second one, the Picard stacks with given homotopy sheaves, belongs to the subject of Chapter~\ref{ch:gr-categories-sinh}; here we only answer the question about all \(n\) that the letter adds to it. We treat the others in full.

\subsection*{Gerbes with a given band}

In the first example the passage from \(X\) to variable objects of \(X\) is essential. On \cite[cote~134-2, scan~40]{GrothCote134-2} Grothendieck calls the global \(2\)-groupoid a \emph{pseudo}-torsor. It can be empty. In note~22 he gives \emph{tie} for the French \emph{lien} and refers to Giraud's book. We use \emph{band}.

Let \(L\) be a band on the topos \(X\) in the sense of Giraud \cite[IV, \S1]{Giraud1971}, an object which is given locally by a sheaf of groups, where the sheaves of groups are glued along isomorphisms that are defined up to inner automorphisms. The centers of the local groups are glued to an abelian sheaf \(Z\), the center of
\(L\). An \emph{\(L\)-gerbe} on \(U\) is a \(1\)-stack \(G\) on \(U\) that has sections locally, whose local sections are locally isomorphic, together with an isomorphism between \(L|_U\) and the band formed by the automorphism groups of the local sections. Equivalences of \(L\)-gerbes are required to be compatible
with the bands. The \(L\)-gerbes on variable objects \(U\) of \(X\) form a \(2\)-stack \(\mathcal{G}_L\).

\begin{proposition}\label{prop:vi4-band-gerbes}
Let \(G\) and \(G'\) be two \(L\)-gerbes on \(U\). The stack \(\mathrm{Eq}_L(G,G')\) of their equivalences is a gerbe banded by \(Z\). The \(2\)-stack \(\mathcal{G}_L\) is a torsor under the strict Picard \(2\)-stack \(K(Z,2)\) of the gerbes banded by \(Z\). Its class in \(H^3(X,Z)\) is zero if and only if there is an \(L\)-gerbe on \(X\). In that case the choice of one \(L\)-gerbe on \(X\) identifies the global \(2\)-groupoid with that of \(Z\)-gerbes. Its homotopy groups at the chosen object in degrees \(0,1,2\) are \(H^2(X,Z)\), \(H^1(X,Z)\), \(H^0(X,Z)\), respectively.
\end{proposition}

\sourcecredit{For the difference gerbe, the contracted product and the action on classes see Giraud \cite[IV, 2.3.2, 2.4.1--2.4.5 and 3.3.3]{Giraud1971}. He proves the obstruction criterion in \cite[VI, 2.3]{Giraud1971}. Breen \cite[Proposition~6.4 and Corollary~6.5]{Breen1994} computes the class of the \(2\)-gerbe of realizations of the band.}

\begin{proof}
Locally \(G\) and \(G'\) are the stacks of torsors under two sheaves of groups \(H\) and \(H'\), and the bands give an isomorphism \(H\to H'\) up to inner automorphisms. After localization it is represented by an isomorphism of groups. So \(\mathrm{Eq}_L(G,G')\) has sections locally. Two sections differ by an equivalence of
\(BH\) that induces the identity on the band. It comes locally from an automorphism of \(H\) that is locally inner, hence it is locally isomorphic to the identity. The automorphisms of a section are the sections of the center of \(H\), that is, of \(Z\). This proves the first assertion.

Here is the action. For a \(Z\)-gerbe \(D\) form \(D\wedge G\) from pairs of objects by dividing the sheaves of isomorphisms by the central action of \((z,z^{-1})\) and then stackifying. The two central actions on the result agree. Locally its group of automorphisms is
\((Z\times H)/\{(z,z^{-1})\}\cong H\) by multiplication. Thus its band is \(L\). The construction respects restriction and equivalences. For two successive products both bracketings give the stack associated to triples with the three central actions identified. The identifications agree on quadruples, giving the associativity coherence. The neutral \(Z\)-gerbe acts by the identity, as is seen by taking the trivial torsor in the first factor. This is compatible with the same identifications.

For fixed \(G\) the inverse to \(D\mapsto D\wedge G\) is \(G'\mapsto\mathrm{Eq}_L(G,G')\). Indeed evaluation factors through
\[
 \mathrm{Eq}_L(G,G')\wedge G\longrightarrow G',
\]
because the value of the central transformation \(z\) is precisely the image of \(z\) acting on the argument. In the other direction \(d\mapsto (x\mapsto (d,x))\) gives
\(D\to\mathrm{Eq}_L(G,D\wedge G)\). These maps induce the identity on the respective bands, so they are equivalences. Locally after choosing objects this just says that a functor of torsor gerbes inducing an isomorphism of their groups is an equivalence. Both maps are natural, also on transformations. This proves the torsor identity. Local existence follows by using \(BH\) wherever \(H\) represents \(L\).

The classifying stack of \(K(Z,2)\) is \(K(Z,3)\), so the torsor has a class in \(H^3(X,Z)\), zero exactly when it has a section. A section trivializes it by the action just constructed. Taking global sections of the trivialization gives the three groups in the statement.
\end{proof}

\phantomsection\label{vi4-band-cocycle}\noindent\textit{The obstruction on overlaps.}
Breen's formula \cite[(6.2.2)--(6.2.6), pp.~113--114]{Breen1994} exhibits the link with the abstract kernel of Chapter~\ref{ch:gr-categories-sinh}. Represent \(L\) locally by \(H_i\). Lift the transition maps of the band to isomorphisms \(\phi_{ij}\colon H_j\to H_i\), and choose \(\gamma_{ijk}\in H_i\) such that
\[
 \phi_{ij}\phi_{jk}=\operatorname{Inn}(\gamma_{ijk})\phi_{ik}.
\]
All choices are local. We suppress further covers of the double and triple intersections and pull everything to common refinements when comparing faces. In particular we need no assertion that one fixed cover computes sheaf cohomology. The two ways of composing three maps give the same inner automorphism, whence
\[
 \phi_{ij}(\gamma_{jkl})\gamma_{ijl}
       =v_{ijkl}\gamma_{ijk}\gamma_{ikl},\qquad v_{ijkl}\in Z(H_i).
\]
This is the defect in descent of the local torsor gerbes. Indeed the isomorphism between the two composites on a triple is given by the conjugating element, and on a quadruple the two composites of these isomorphisms differ by the indicated central transformation. To see the cocycle identity, expand
\(\phi_{ij}\bigl(\phi_{jk}(\gamma_{klm})\gamma_{jkm}\bigr)\gamma_{ijm}\)
first inside the parentheses, then instead by composing \(\phi_{ij}\phi_{jk}\). Removing the common right factor \(\gamma_{ijk}\gamma_{ikl}\gamma_{ilm}\) gives
\[
 \phi_{ij}(v_{jklm})v_{ijlm}v_{ijkl}=v_{ijkm}v_{iklm}.
\]
Multiplying the \(\gamma\)'s by central sections multiplies \(v\) by their coboundary. Replacing \(\phi_{ij}\) by \(\operatorname{Inn}(a_{ij})\phi_{ij}\) allows the choice
\(a_{ij}\phi_{ij}(a_{jk})\gamma_{ijk}a_{ik}^{-1}\) on triples. Substitution cancels the changes on both sides, leaving \(v\) unchanged. Thus the formula takes account of the twisting of the center. For the nerve of a group it is precisely~\eqref{eq:vi3-mac-lane-cocycle}. The \hyperref[vi3-extension-arrows]{arrows between realizations} there explain why the last two groups are \(H^1\) and \(H^0\).

Giraud obtains the existence test by shifting dimension \cite[VI, 1.1, 2.1--2.3]{Giraud1971}. Embed \(Z\) in an injective abelian sheaf \(I\) with quotient \(Q\). Enlarge \(L\) by replacing \(H_i\) by \((H_i\times I)/Z\), with the same anti-diagonal convention. The resulting band has center \(I\) and quotient \(Q\) by \(L\). Giraud's Theorem~1.1 gives a gerbe for this band because its center is injective. Its class is unique by the action of \(H^2(X,I)=0\). Its image is a \(Q\)-gerbe, whose class maps by the connecting isomorphism \(H^2(X,Q)\to H^3(X,Z)\) to Giraud's obstruction. If \(L\) is realizable, extending a realization to the enlarged band gives a neutral image in \(Q\), since the composite on bands is trivial. Conversely if the obstruction vanishes, choose an object of the \(Q\)-gerbe. The gerbe of its lifts has band \(L\). Indeed locally the kernel is \(H_i\), and changes of trivialization in \(Q\) act on this kernel by inner automorphisms since they lift locally to the central \(I\). This proves the same vanishing criterion.

One degree lower a \(Z\)-gerbe is a torsor under the stack of \(Z\)-torsors, with class in \(H^2(X,Z)\). One degree higher the \(2\)-gerbes banded by \(Z\) form \(K(Z,3)\) over variable objects. Taking sections gives the strict Picard \(3\)-category of the letter, represented in the convention of~\eqref{eq:vi4-picard-complex} by \(\tau_{\le3}R\Gamma(X,Z)\). Thus \(\pi_j=H^{3-j}(X,Z)\) for \(0\le j\le3\). On the site one uses an injective resolution of \(Z\) with the kernel of the outgoing differential in the last degree, as on scan~40.

\smallskip
\noindent\emph{When one can use a single field extension.}
In the formula for \(v\), when can the choices on the intersections all be made on the nerve of a single cover? Take the fppf site of a field \(k\) and a band represented after a finite extension by an affine group \(H\) of finite type. The extension may be inseparable and \(H\) need not be smooth. In this case one can use finite extensions, allowing further finite extensions throughout. For the comparison with gerbes see {\DJ}onlagi\'c \cite[Example~2.2.3, Definitions~2.4.3 and 2.4.6, Corollary~2.4.12]{DonlagicBandsV2}. His corollary allows more general bands with locally algebraic center and a representative for which the outer isomorphism lifts on the double intersection. Here is a direct proof in the affine case.

Write \(\Omega\) for an algebraic closure of \(k\). The point of the argument is the vanishing
\[
  H^1_{\mathrm{fppf}}(R_m,J)=1,\qquad
  R_m=\underbrace{\Omega\otimes_k\cdots\otimes_k\Omega}_{m},
\]
for \(m\ge1\) and every affine group \(J\) of finite type over \(\Omega\), viewed over \(R_m\) through one factor. For two factors this is \cite[Lemma~B.2.1]{DonlagicBandsV2}. The following form of the proof also works for the higher intersections.

The ring \(R_m\) is a filtered union of finite-dimensional \(\Omega\)-algebras, by allowing finite subextensions in the other factors. Thus each prime is maximal with residue field \(\Omega\), and clopen sets form a basis, since this holds at each finite stage. It suffices to find a section of a torsor over each local ring \(R\). A section then exists in a neighborhood by finite presentation, and a finite cover by clopen sets admits a disjoint refinement. The maximal ideal of \(R\) consists of nilpotents. A smooth torsor has a point over the residue field and this point lifts. Indeed in an affine smooth presentation any lifts of its coordinates satisfy the equations modulo a finitely generated nilpotent ideal, across which smoothness gives a lift.

In characteristic zero this suffices by Cartier's theorem. In characteristic \(p>0\) the image of a sufficiently high relative Frobenius of \(J\) is smooth \cite[3.23, 3.29--30 and 3.34]{MilneAG2017}. Indeed the corresponding Hopf subalgebra consists of \(p^a\)-th powers, and is reduced once \(p^a\) kills all nilpotents by powering. The map onto the image is faithfully flat. Its kernel is finite and infinitesimal, since Frobenius is finite here and injective on geometric points. Passing successively to the images of Frobenius on this kernel reduces the remaining assertion to groups of height one. At each step take a section of the quotient torsor and then a section of its fiber, which is a torsor under the kernel.

For a nontrivial finite group of height one with augmentation ideal \(I\) the coordinate algebra is
\[
             \Omega[x_1,\ldots,x_r]/(x_1^p,\ldots,x_r^p)
\]
where the \(x_i\) lift a basis of \(I/I^2\). In the proof of \cite[11.27--28, pp.~218--219]{MilneAG2017} take the bound \(p-1\) on \emph{each} exponent in Proposition~11.28. A total degree bound of \(p-1\) there would miss \(x_1x_2\) for \(\alpha_2\times\alpha_2\) in characteristic two. Here is the full argument. The lifts generate since \(I\) is nilpotent, and their \(p\)-th powers vanish by height one. Each dual basis vector gives a derivation at the identity \(d_i\), hence the derivation \(D_i=(1\otimes d_i)\Delta\) of the coordinate algebra. We have
\(D_i(x_j)\equiv\delta_{ij}\pmod I\).
Take a relation and its least total degree \(n\) with nonzero coefficient. For a monomial of that degree with exponents \(a_i<p\), apply \(D_r^{a_r}\cdots D_1^{a_1}\) and evaluate at the identity. Higher degrees disappear. In degree \(n\) each factor must be differentiated once, so only this monomial contributes, with multiplier \(\prod_i a_i!\), a unit. This proves independence for all the required degrees, even when \(n!\) vanishes.

Now let \(B\) be the algebra of the torsor over \(R\). It is free of rank \(p^r\) by flat descent and locality. Every \(b\in B\) has \(b^p\in R\), since this holds after trivializing the torsor and membership in the submodule \(R\) descends faithfully flatly. The special fiber has a point since \(\Omega\) is algebraically closed. Lift the \(x_i\) of the resulting trivialization to \(b_i\in B\). Frobenius is onto on \(R_m\) by taking roots in every factor, hence also on \(R\). Subtract from each \(b_i\) a \(p\)-th root in \(R\) of \(b_i^p\). These roots reduce to zero. The adjusted elements thus give a map from the truncated polynomial algebra over \(R\) to \(B\) which is an isomorphism on the special fiber. Both sides are free of the same finite rank, so it is an isomorphism. Sending all the variables to zero supplies the section.

Return to \(L\). Choose its representative over a finite extension \(K\subset\Omega\). On the double intersection the lifts of the band identification form a torsor under the inner automorphism group \(H/Z(H)\) on one factor. This is again affine of finite type. Indeed take in the coordinate algebra an invariant finite-dimensional space for the conjugation action containing algebra generators \cite[4.7]{MilneAG2017}. The kernel of the resulting representation is the center, so the image gives the quotient by the homomorphism theorem. On the triple intersection the choices of conjugating element form a torsor under the center. Apply the vanishing first with \(m=2\), then with \(m=3\). All these torsors are of finite presentation, so a section after extension to \(R_m\) already exists over a tensor power of a finite enlargement of \(K\). Indeed \(R_m\) is the union of \(K'^{\otimes_k m}\) for finite \(K'/k\) inside \(\Omega\) containing \(K\). Only the representing schemes of the torsors have been pulled back to these limit rings.

Consequently the formula above gives an ordinary central \v{C}ech \(3\)-cocycle. Its class vanishes after refinement precisely when one can choose the \(\gamma_{ijk}\) to satisfy
\[
        \phi_{ij}(\gamma_{jkl})\gamma_{ijl}=\gamma_{ijk}\gamma_{ikl}.
\]
In fact one absorbs the central coboundary on the triples. The resulting data glue the local stacks of torsors to an \(L\)-gerbe, since this equality is exactly coherence of the transformations on triples \cite[\S2.6]{Breen1994}. In the notation \((f,g)\) of \cite[2.4.3, 2.4.6 and proof of 2.4.11]{DonlagicBandsV2} one has \(\phi_{ij}=f_{ij}^{-1}\), \(\gamma_{ijk}=g_{ijk}\), so \(v=dg\). Read the nonemptiness condition just before Corollary~2.4.12 on p.~28 as \(H^2(k,L)\ne\varnothing\), the condition in \cite[VI, 2.3]{Giraud1971}. Degree three there is the degree of the obstruction with coefficients in the center.

Conversely an \(L\)-gerbe has an object after a finite extension, by taking a closed point of a trivializing cover of finite type. Its automorphism group can be identified with the representative of the band after another such extension. The isomorphisms between the two pullbacks of the object form a torsor on the double intersection. By the same vanishing one can choose isomorphisms \(u_{ij}\) from the \(j\)-th object to the \(i\)-th after a finite enlargement. Conjugation by \(u_{ij}\) gives \(\phi_{ij}\) and \(u_{ij}u_{jk}u_{ik}^{-1}\) gives \(\gamma_{ijk}\). Associativity gives the displayed equality. Two sets of lifts of the same outer maps differ, after enlargement, by conjugations by \(a_{ij}\), since lifting an inner automorphism to an element is a torsor under the center. The change formula above therefore gives the same central obstruction class. Finally, a band-preserving equivalence identifies the two chosen objects after finite extension. Its identification can be adjusted to respect the chosen automorphism groups exactly, by lifting the inner difference after further extension. Comparing the two systems of \(u_{ij}\) now gives precisely the change by \(a_{ij}\), and conversely that change identifies the glued gerbes. This proves the bijection on classes as well as the existence test.

Enlarging \emph{all} factors matters. Consider the example given by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 26~November 2026) for cote~46, scan~69, also treated in Tome~I.B \cite[v8, §6.22.2, p.~225]{WittAdditiveIB}. Take \(k=\F_p(s)\), \(K=k(t)\) with \(t^p=s\). The \(\alpha_p\)-torsor \(z^p=t\) over \(K\), with action by translation, has no point over \(K\otimes_k A\) for any nonzero \(k\)-algebra \(A\). Every \(p\)-th power has zero coefficient of \(t\) in the basis \(1,t,\ldots,t^{p-1}\), even when \(A\) has nilpotents. In particular this holds on the double intersection with \(A=K\). But over \(K'\otimes_k K'\) with \(K'=K(t^{1/p})\) it has a section through the first factor. Thus the vanishing used on the overlaps leaves intact the obstruction to obtaining that torsor from a torsor under the restricted group. The latter would trivialize over a cover of \(k\), and hence give a section over \(K\otimes_k A\) for some such \(A\).

\subsection*{Picard stacks with two homotopy sheaves}

Let \(M\) and \(N\) be abelian sheaves on \(X\). In the second example of scan~40 the objects are the Picard stacks \(P\) with \(\pi_0(P)\cong M\) and \(\pi_1(P)\cong N\). The strict ones form the strict Picard \(2\)-category that corresponds to \(R\Hom(M,N)\), truncated in degree~\(2\). For all of them the letter replaces \(M\) by a complex \(X(M)\). Grothendieck adds that he has not thought about a good geometric interpretation of the Picard \(n\)-category that belongs to \(R\Hom(M,N)\), truncated in degree \(n\), and still less, of course, of the one that belongs to \(R\Hom(X(M),N)\). He nevertheless suggests looking at Picard \(n\)-stacks.

For an abelian group \(A\) let \(\Z^{\mathrm{st}}(A)\) be the complex of its stable chains. It is the colimit over \(m\) of the complexes of reduced chains of the spaces \(K(A,m)\), shifted by \(m\), so that \(A\) becomes the homology group in degree~\(0\). For the sheaf \(M\) let \(\Z^{\mathrm{st}}(M)\) be the associated complex of sheaves. Its first homology sheaves are \(H_0=M\), \(H_1=0\), \(H_2=M/2M\) and \(H_3={}_2M\) \cite[Chapitre~VI, 9.5.12]{Illusie1972CCDII}.

\begin{proposition}\label{prop:vi4-picard-two-sheaves}
Let \(n\ge2\). Consider the Picard \((n-1)\)-stacks \(P\) on \(X\) with isomorphisms \(\pi_0(P)\cong M\) and \(\pi_{n-1}(P)\cong N\) and with \(\pi_i(P)=0\) for all other~\(i\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The strict ones form the strict Picard \(n\)-category that corresponds to \(\tau_{\le n}R\Hom(M,N)\). Its homotopy groups are \(\pi_i=\Ext^{n-i}(M,N)\) for \(0\le i\le n\).
\item All of them, in the wide sense, form the strict Picard \(n\)-category that corresponds to \(\tau_{\le n}R\Hom(\Z^{\mathrm{st}}(M),N)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A strict Picard \((n-1)\)-stack is a complex \(K\) of abelian sheaves with homology in the degrees \(0,\dots,n-1\), up to quasi-isomorphism, and \(\pi_i\) is the homology sheaf in degree~\(i\). For the stacks \(P\) in question truncation gives a fiber sequence \(N[n-1]\to K\to M\), and every such fiber sequence comes from one of them. A fiber sequence with given ends is the same thing as its boundary map \(M\to N[n]\), whose fiber is \(K\). So the stacks \(P\) form the \(n\)-groupoid \(\Map(M,N[n])\), and \(\pi_i\Map(M,N[n])=\Ext^{n-i}(M,N)\). The addition of maps corresponds to the Baer sum.

(b) Picard stacks in the wide sense correspond to sheaves of spectra (Section~\ref{sec:vi4-stacks-sections}). Let \(HM\) and \(HN\) be the sheaves of Eilenberg--MacLane spectra of \(M\) and \(N\). The argument of~(a) gives the \(n\)-groupoid \(\Map(HM,\Sigma^nHN)\). A map of spectra is a compatible family of maps of the spaces of which they consist, so this \(n\)-groupoid is the limit over \(m\) of the spaces of pointed maps \(K(M,m)\to K(N,m+n)\). Such maps correspond to the maps, in the derived \(\infty\)-category of abelian sheaves, from the complex of reduced chains of \(K(M,m)\) to \(N[m+n]\). So the limit is \(\Map(\Z^{\mathrm{st}}(M),N[n])\).
\end{proof}

\sourcecredit{The question is asked on cote~134-2, scan~40. For \(n=2\) part~(a) is contained in Deligne's theorem \cite[Exposé~XVIII, 1.4.15]{DeligneSGA4XVIII}, and part~(b) for a point is Sinh's classification \cite{Sinh1975Thesis}. The proof uses only standard facts on complexes and spectra.}

For \(n=1\) the two sheaves are in the same degree, and both complexes describe the extensions of \(M\) by \(N\). For \(n=2\) the homology of \(\Z^{\mathrm{st}}(M)\) gives back the exact sequence~\eqref{eq:vi3-picard-obstruction-seq}, because \(\Hom(M/2M,N)=\Hom(M,{}_2N)\).

In note~(23), of 1983, Grothendieck says that \(X(M)\) is a resolution of \(M\), the ``Mac-Lane resolution'' (scan~81). With a resolution one would find \(R\Hom(M,N)\) again, and so only the strict Picard stacks. What the letter needs is the complex of stable chains. Breen writes \(X(G)\) for both, for the chains of a space \(K(G,n)\) and for Mac~Lane's resolution \cite[Introduction]{Breen1978}. The resolution is obtained from the stable chains by a change of rings, \(M\simeq\Z\otimes^{\mathbb{L}}_{\Z^{\mathrm{st}}(\Z)}\Z^{\mathrm{st}}(M)\) \cite[Chapitre~VI, Théorème~11.4.3]{Illusie1972CCDII}.

\subsection*{\texorpdfstring{\((\mathrm{Gr})\)}{Gr}-stacks with given homotopy sheaves}

Let \(G\) be a sheaf of groups on \(X\) that acts on an abelian sheaf \(N\). Consider the \((\mathrm{Gr})\)-stacks \(P\) in groupoids, together with isomorphisms \(\pi_0(P)\cong G\) and \(\pi_1(P)\cong N\) that are compatible with the action. Scan~41 leaves the choice of a truncated complex to the reader. Let \(B_G\) be the classifying topos of \(G\) over \(X\), and let \(R\Gamma(B_G\bmod X,N)\) be the relative cohomology of Proposition~\ref{prop:vi3-relative-cohomology}, for the canonical morphism \(X\to B_G\).

\begin{proposition}\label{prop:vi4-gr-stacks-given}
These \((\mathrm{Gr})\)-stacks form the strict Picard \(2\)-category that corresponds to the complex
\[
  \tau_{\le2}\bigl(R\Gamma(B_G\bmod X,N)[1]\bigr).
\]
Its homotopy groups \(\pi_0,\pi_1,\pi_2\) are \(H^3(B_G\bmod X,N)\), \(H^2(B_G\bmod X,N)\) and the group \(Z^1(G,N)\) of crossed homomorphisms.
\end{proposition}

\begin{proof}
To give \(P\) is to give the pointed connected \(2\)-stack \(BP\) with \(\tau_{\le1}BP=BG\). In other words, it is to give a \(2\)-gerbe on the topos \(B_G\), banded by \(N\), together with a section over \(X\to B_G\). So the \(2\)-category in question is the fiber over the base point of
\(\Gamma(B_G,K(N,3))\to\Gamma(X,K(N,3))\). Its homotopy group in degree \(i\) is \(H^{3-i}(B_G\bmod X,N)\). The group \(H^0(B_G\bmod X,N)\) is zero because \(\Gamma(B_G,N)\to\Gamma(X,N)\) is injective. An element of \(H^1(B_G\bmod X,N)\) is an \(N\)-torsor on \(B_G\) with a trivialization on \(X\). On the trivialized torsor the action is
\[
  x\longmapsto g x+a(g),\qquad a(gh)=a(g)+g a(h).
\]
Here \(a\colon G\to N\) is a map of sheaves. Every such crossed homomorphism works, and an isomorphism preserving the trivialization is the identity on the underlying torsor. Thus one keeps \(a\) itself. The quotient by the principal crossed homomorphisms would forget the chosen origin. Theorem~\ref{thm:vi3-gr-stacks-relative-2gerbes} gives the equivalence on all arrows and the localized complex.
\end{proof}

\sourcecredit{For a point the classification by \(H^3(G,N)\) is due to Sinh \cite{Sinh1975Thesis}. The three invariants are in Grothendieck's letter to Breen \cite[pp.~2--3]{Groth1975LetterBreenIHES}, \cite[cote~134-2, scans~40--41]{GrothCote134-2}. The letter to Deligne supplies the complex \cite[cote~103, scans~15--16]{GrothCote103}. Breen discusses classification in degree three in \cite[Introduction, p.~466]{Breen1992}. His Example~3.1.6 on p.~499 asks for a section of the underlying gerbe over \(G\), without a product constraint. Its class lies in \(H^2(G,N)\) on the \emph{object} \(G\) of \(X\). See \cite[(7.6.5)]{Breen1994} for the forgetful map. Over a point this last group is zero, even when the associator has nonzero class.}

\subsection*{Azumaya algebras}

Let \((X,\mathcal{O})\) be a locally ringed topos. For an Azumaya algebra \(A\) on an object \(U\) let \(\mathcal{T}(A)\) be the stack of its trivializations \((E,\varphi)\), where \(E\) is a locally free module of finite positive rank and \(\varphi\colon\uEnd(E)\cong A\). It is a gerbe banded by \(\Gm\). In the letter of 5~February 1975, example~4 \cite[p.~3]{Groth1975LetterBreenIHES}, reproduced on \cite[cote~134-2, scan~41]{GrothCote134-2}, Grothendieck takes the Azumaya algebras as objects of a Picard \(2\)-category. He takes for \(\uHom(A,B)\) the category of trivializations of \(A^{\op}\otimes B\) and for the tensor product that of algebras. He asks for the composition law and suggests that over variable objects the resulting \(2\)-category may fail descent for objects. His reason is the subscript \(\operatorname{Br}\) on \(H^2\).

Here is the composition. Via the inverse of its trivializing isomorphism, \(E\colon A\to B\) is a left \(B\)-module and a right \(A\)-module with commuting actions. For \(D\colon B\to C\) take \(D\otimes_B E\), with the unit at \(A\) given by \(A\) itself. Indeed, locally write \(A=\uEnd(P)\), \(B=\uEnd(Q)\), \(C=\uEnd(R)\). By Corollary~\ref{cor:vi3-locally-inner}, after further localization \(E\) and \(D\) identify with \(Q\otimes P^\vee\) and \(R\otimes Q^\vee\) with their usual actions. Evaluation identifies \(Q^\vee\otimes_B Q\) with \(\mathcal O\), as one sees with matrix units. The resulting map
\[
           A^{\op}\otimes C\longrightarrow\uEnd(D\otimes_B E)
\]
is therefore an isomorphism. Its inverse is the required trivialization. The tensor associativity and unit maps respect the actions, and all their coherence diagrams agree on pure tensors. The inverse arrow is represented by \(E^\vee\), as the same evaluation shows. Under tensor product of algebras the inverse object is \(A^{\op}\), since \(A^{\op}\otimes A\cong\uEnd(A)\).

\begin{proposition}\label{prop:vi4-azumaya}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(A\mapsto\mathcal{T}(A)\) induces equivalences \(\uHom(A,B)\to\mathrm{Eq}_{\Gm}(\mathcal{T}(A),\mathcal{T}(B))\), where the equivalences induce the identity on the specified band. The Azumaya algebras on variable objects of \(X\) form a \(2\)-stack if and only if, for every \(U\), every element of \(H^2(U,\Gm)\) is the class of an Azumaya algebra on~\(U\).
\item Let \(X\) be the topos of sets with an action of \(\Z^2\), with \(\mathcal{O}\) the constant ring \(\C\). Then \(H^2(X,\Gm)=\C^{\times}\), and the classes of Azumaya algebras are the roots of unity. So in this case the Azumaya algebras do not form a \(2\)-stack.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The rule \(F\mapsto E\otimes_A F\) takes trivializations of \(A\) to trivializations of \(B\) by the composition just proved. It preserves scalar automorphisms and has inverse up to isomorphism given by \(E^\vee\). We obtain a functor of stacks
\[
 \mathcal T(A^{\op}\otimes B)\longrightarrow
        \mathrm{Eq}_{\Gm}(\mathcal T(A),\mathcal T(B)).
\]
The right hand side is a gerbe banded by \(\Gm\) by Proposition~\ref{prop:vi4-band-gerbes}. Multiplication by a unit on \(E\) induces multiplication by that unit on \(E\otimes_A F\), so the map of gerbes is an equivalence. The tensor product of trivializations multiplies scalars. It therefore factors through the contracted product of the gerbes, giving an equivalence with \(\mathcal T(A\otimes B)\) by the same argument. The compatibility with composition is the interchange isomorphism for tensor products of bimodules.

Consequently arrows and their isomorphisms already satisfy descent. Every gerbe banded by \(\Gm\) is locally equivalent to the gerbe of lines \(\mathcal T(\mathcal O)\). Hence the associated \(2\)-stack is \(K(\Gm,2)\). The original functor is an equivalence precisely when it is essentially surjective over every \(U\), which is the stated test on classes. It also gives the three invariants in the letter. At the unit object the arrows are lines and the automorphisms of the unit arrow are units, so the groups in degrees \(0,1,2\) are
\[
     H^2(X,\Gm)_{\operatorname{Br}},\qquad H^1(X,\Gm),\qquad H^0(X,\Gm).
\]

(b) Put \(\Gamma=\Z^2\), acting on the left. The cover \(\Gamma\to *\) computes cohomology by the group cochain complex. Indeed each term of its \v Cech nerve is a free \(\Gamma\)-set, with slice a product of categories of sets, so has no higher cohomology. For the trivial module \(\C^\times\), a normalized \(2\)-cocycle \(c\) defines a central extension by the product
\[
      (z,g)(w,h)=(zwc(g,h),g+h).
\]
Changing the section changes \(c\) by a coboundary. For the ordered standard basis \(e_1,e_2\) the commutator of lifts \(u,v\) is
\(\theta=c(e_1,e_2)/c(e_2,e_1)\). Conversely take the section \(s(a,b)=v^bu^a\). Commuting \(u\) past \(v\) gives
\[
     s(a,b)s(r,d)=\theta^{ad}s(a+r,b+d).
\]
Every \(\theta\in\C^\times\) gives such a cocycle by bilinearity. This proves the asserted identification with \(\C^\times\), with the orientation of the torus \(S^1\times S^1\) specified by the ordered basis.

On forgetting the action, an Azumaya algebra splits over \(\C\). Its action is thus determined by two commuting elements of \(\PGL_n(\C)\). Lift them to matrices \(u,v\) and use the same section \(s\). The algebra gives the gerbe of lifts of the projective action by \cite[V, 4.5, pp.~342--343]{Giraud1971}. Indeed over \(x\in\Gamma\) take \(\C^n\) with trivialization \(\operatorname{Ad}(s(x))\). The arrow from \(x+g\) to \(x\) is given by \(s(g)\), since the projective action is multiplicative. On triples the defect of composition is \(s(g)s(h)s(g+h)^{-1}\). Thus the class corresponds to the scalar in \(uv=\theta vu\).

Taking determinants gives \(\theta^n=1\). Conversely, let \(\theta\) have order \(n\). On the basis \(e_i\) indexed modulo \(n\) put \(u(e_i)=\theta^i e_i\) and \(v(e_i)=e_{i+1}\). Then \(uv=\theta vu\) and the projective action on the matrix algebra realizes \(\theta\).
\end{proof}

\sourcecredit{Giraud \cite[V, 4.2--4.4, pp.~341--342]{Giraud1971}, after Grothendieck \cite[1.2--1.4 and §2]{GrothendieckBrauerI}, constructs the gerbe of trivializations, proves additivity and obtains the Brauer injection. In V, 4.6, p.~343, the determinant sends a rank \(n\) trivialization to a line, raising scalars to the \(n\)-th power. The gerbe of lines is neutral, so \(n\) kills the class. This argument needs no surjectivity of the \(n\)-th power map. Giraud assumes that extra condition for the subsequent lifting through \(\mu_n\). For schemes compare \cite[Tag~0A2J]{StacksProject}. Part~(b) uses the classical projective representations of~\(\Z^2\).}

One can now exhibit the failure of descent anticipated in the letter. On \(U=\Gamma\) take the algebra \(\C\) and on double overlaps the identity bimodule \(T_{ij}\). At \((x,x+g,x+g+h)\), with \(g=(a,b)\), \(h=(r,d)\), use the isomorphism
\[
  T_{02}\xrightarrow{\ c(g,h)\ }T_{01}\otimes T_{12},
       \qquad c(g,h)=\theta^{ad}.
\]
On quadruples the two scalars agree by the cocycle identity. If the datum came from \(A\), the equivalences \(E_i\colon\C\to A\) would have identifications \(h_{ij}\colon E_j\to E_i\otimes T_{ij}\). Compatibility, with the displayed direction of the isomorphism, would give \(h_{01}h_{12}=c(g,h)h_{02}\) on identifying the unit factors. Hence the gerbe of trivializations of \(A\) would have class \(\theta\). Choosing \(\theta\) of infinite order makes this impossible.

For comparison, over a local ring \(R\) a class in \(H^2_{\textnormal{ét}}(\operatorname{Spec}R,\Gm)\) comes from an Azumaya algebra precisely when it vanishes on a finite étale surjective cover. This is Grothendieck's Theorem~5.6(a) on cote~15, scan~176, and \cite[Proposition~2.4, p.~298]{GrothendieckBrauerII}. The crossed product in \cite[§E.4i]{AstraSA06cross} illustrates the role of the order of the arrows. We use the convention of Codex (OpenAI GPT-6.3 Astra, Ultra) in treating finite étale splitting over a local ring for Tome~II.B.

Indeed, order the \(d\) sheets of such a cover in all possible ways. The resulting \(\mathfrak S_d\)-torsor maps to the cover by taking the first sheet. We may thus use a finite étale torsor \(\operatorname{Spec} B\) under a finite group \(G\). The semilocal ring \(B\) has trivial Picard group. In the Hochschild--Serre spectral sequence the row in degree one vanishes, so the kernel of restriction in degree two identifies with \(H^2(G,B^\times)\). For a normalized cocycle \(c\) representing the class take
\[
 D=\bigoplus_{g\in G}Bu_g,\qquad
 u_g b=g(b)u_g,\qquad u_gu_h=c(g,h)u_{gh}.
\]
The cocycle identity is precisely associativity. On the left \(B\)-module \(D\) the semilinear operators \(T_g\) of left multiplication by \(u_g\) satisfy \(T_gT_hT_{gh}^{-1}=c(g,h)\). Conjugation therefore gives descent on \(\operatorname{End}_B(D)\) with this boundary. A fixed endomorphism commutes with multiplication on the left by \(B\) and by each \(u_g\), so is right multiplication by its value at \(1\). Thus the descended algebra of class \([c]\) is \(D^{\op}\). Its degree is \(|G|\). For the infinite group of part~(b) the analogous sum would no longer have finite rank.

For a quasi-compact and quasi-separated scheme \(S\), Toën \cite[arXiv v3, Corollaries~2.12 and~3.8, Theorem~3.7]{Toen2012} realizes every class of \(H^2_{\mathrm{fppf}}(S,\Gm)\) by a derived Azumaya algebra. The classification up to derived Morita equivalence has also an \(H^1_{\mathrm{fppf}}(S,\Z)\) factor, accounting for shifts of lines. For a class with zero shift, the corresponding twisted category is locally a module category. Theorem~3.7 supplies a global compact generator which remains a generator locally, and its derived endomorphisms give the algebra, with the choice of opposite dictated by the module convention. This conclusion concerns schemes. The example above concerns a classifying topos and ordinary matrix algebras.
\section{Locally constant stacks and equivalences in low dimensions}\label{sec:vi4-locally-constant}

\subsection*{Locally constant stacks}

For a space \(Y\in\cS\) a \emph{local system of \(n\)-types} on \(Y\) is a functor \(F\colon Y\to\tau_{\le n}\cS\). We write \(\mathrm{Loc}_n(Y)\) for the \(\infty\)-category of these functors, and \(\Gamma(Y,F)=\lim_YF\). A local system can be viewed as a space over \(Y\) with \(n\)-truncated fibers, and then \(\Gamma(Y,F)\) is the space of
its sections. As the \(\infty\)-category of \(n\)-types is an \((n+1)\)-category, a local system of \(n\)-types on \(Y\) is the same thing as one on \(\tau_{\le n+1}Y\).

An \(n\)-stack on a topos is \emph{locally constant} if it is locally isomorphic to the constant stack defined by an \(n\)-type. Let \(X\) be locally of constant shape in the sense of \cite[Definition~A.1.5 and Proposition~A.1.8]{LurieHA}. Thus the constant object functor \(\Delta_X\) from spaces to the \(\infty\)-topos of sheaves of spaces has a left adjoint \(p_!\). Write \(\Pi(X)=p_!1\). This includes topological spaces locally of singular shape, with \(\Pi(X)\) given by the singular complex \cite[A.4.15--A.4.19]{LurieHA}. Then the \(\infty\)-category of locally constant
\(n\)-stacks on \(X\) is equivalent to \(\mathrm{Loc}_n(\Pi(X))\), compatibly with inverse images and sections \cite[A.1.15, A.4.19]{LurieHA}. Indeed, given \(E\to\Pi(X)\), pull back \(\Delta_X E\) along the unit \(1\to\Delta_X\Pi(X)\). This construction commutes with inverse images if on the side of spaces one pulls back along the map of shapes. The relative adjoint takes \(U\) to \(p_!U\to p_!1\). The formula \(p_!(\Delta_X A\times_{\Delta_X B}U)\simeq A\times_B p_!U\) gives the counit isomorphism. The construction contains constant objects in its image and the same argument applies in every slice, so descent gives all locally constant objects \cite[A.1.9--A.1.15]{LurieHA}, \cite[§E.5]{AstraMarcheGalois}. Apply full faithfulness with source \(1\) to get the section formula.

For a CW complex \(X\), Toën \cite[Théorème~2.13]{Toen2002Galois} identifies the Segal category of locally homotopy constant simplicial presheaves with that of fibrations over the singular complex of \(X\). The functor from fibrations takes sections over the singular complexes of the open subsets. Over a contractible open set this recovers the fiber. For a locally compact CW complex, Shulman \cite[Theorem~5.11, Definition~5.14 and Theorem~6.4]{Shulman2008} identifies the essential image of parametrized spaces on homotopy categories. A locally constant object admits a representative by a Hurewicz fibration, using local trivializations up to fiber homotopy on a numerable cover.

For diagrams on a small category, local constancy means sending every arrow to a weak equivalence. If a change of index induces a weak equivalence on nerves, restriction gives an equivalence on the categories of locally constant diagrams after localization at objectwise weak equivalences, for any model category of values. The converse holds if one tests all model categories \cite[Theorem~1.3 and Corollary~1.17]{Cisinski2009Locally}.

For \(n\) replaced by \(n-1\) this is statement~(C) of the letter of 17~February (scan~50). It proposes to describe locally constant \((n-1)\)-stacks on \(X\) by the \(n\)-functors on \(\mathcal C_n=\Pi_n(X)\) with values in the \(n\)-category of \((n-1)\)-categories. The words ``locally constant'' are an insertion in the French text. They are absent from (C) in Ronald Brown's English translation on scan~123, but occur in (B) on that page and in the explanation on scan~124. The letter allows noninvertible arrows in the values of these functors. We first treat groupoid values. We explain below why the section test on spaces also works with category values.

For a general topos one works with a pro-object in place of \(\Pi(X)\), as the letter says. We come back to this case after Theorem~\ref{thm:vi4-n-galois}; see also \cite[Appendix~A.1]{LurieHA} and Section~\ref{sec:vi4-two-strata}.

\subsection*{Three criteria}

Let \(f\colon X\to Y\) be a morphism of topoi, and let \(n\ge1\). The letter attributes to Artin and Mazur a cohomological criterion for \(f\) to be an equivalence of homotopy types through degree \(n\) (scan~49): \(f\) should induce isomorphisms \(H^i(Y,F)\to H^i(X,f^*F)\) for \(i\le n\) and for all locally constant sheaves of groups \(F\) on
\(Y\), where one takes only \(i\le1\) if \(F\) is not commutative. It then states two conditions that should be equivalent to this one:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item for every locally constant \(n\)-stack \(F\) on \(Y\) the functor \(F(Y)\to(f^*F)(X)\) is an equivalence;
\item the functor \(f^*\) from the locally constant \((n-1)\)-stacks on \(Y\) to those on \(X\) is an equivalence.
\end{enumerate}
In the case of topoi locally of constant shape we can now work with a map of spaces. Brown's English translation has (A) and (B) on scan~123. In the reformulation on scans~54--55 (translation on scan~127), the order changes. The test on the category of local systems is (A\('\)), the test on sections is (B\('\)). Without a bound on the dimension, the cohomological criterion and a third form of it, in terms of the derived category of the local systems, are in his notes of 1968 (Theorem~\ref{thm:vi2-criterion}).

\begin{theorem}\label{thm:vi4-criteria}
Let \(f\colon X\to Y\) be a map of spaces and \(n\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Condition \textup{(A)} holds if and only if \(f\) induces a bijection on \(\pi_0\), isomorphisms on \(\pi_i\) for \(1\le i\le n\) and a surjection on \(\pi_{n+1}\), for all base points of \(X\). It is enough that sections of \(1\)-stacks and of \(i\)-gerbes, \(2\le i\le n\), satisfy the condition.
\item Condition \textup{(B)} holds if and only if \(f\) induces a bijection on \(\pi_0\) and isomorphisms on \(\pi_i\) for \(1\le i\le n\), that is, if and only if \(\Pi_n(X)\to\Pi_n(Y)\) is an equivalence.
\item Condition \textup{(A)} implies \textup{(B)}, and \textup{(B)} implies the cohomological criterion. For \(n\le2\) the cohomological criterion implies \textup{(B)}.
\item Condition \textup{(B)} does not imply \textup{(A)}: consider the inclusion of a point in \(S^{n+1}\). For \(n\ge3\) the cohomological criterion does not imply \textup{(B)}: consider the canonical map \(S^{n-1}\to K(\Z,n-1)\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose that \(f\) has the stated property. Then the homotopy fibers of \(f\) are \(n\)-connected, so every map from \(X\) to a space over \(Y\) with \(n\)-truncated fibers extends uniquely to \(Y\), that is, \(\Gamma(Y,F)\to\Gamma(X,f^*F)\) is an equivalence for \(F\in\mathrm{Loc}_n(Y)\).

Conversely assume (A). Let \(p\colon T\to Y\) be obtained from \(X\to Y\) by \(n\)-truncation of the fibers, with the canonical map \(u\colon X\to T\) over \(Y\). By (A), applied to \(T\), there is a section \(s\) of \(p\) with \(sf\simeq u\) over \(Y\). The fibers of \(u\) are \(n\)-connected, so a map over \(Y\) from \(T\) to \(T\) is determined by its
composite with \(u\). As \(spu=sf=u\), it follows that \(sp\simeq\id_T\). So \(p\) is an equivalence, and the fibers of \(f\) are \(n\)-connected.

For the last assertion of~(a), suppose that (A) holds for the \(1\)-stacks and for the gerbes mentioned. We show by induction on \(m\le n\) that it holds for a locally constant \(m\)-stack \(F\). For \(m\ge2\) compare the maps \(\Gamma(Y,F)\to\Gamma(Y,\tau_{\le m-1}F)\) and \(\Gamma(X,f^*F)\to\Gamma(X,f^*\tau_{\le m-1}F)\). On the bases one has an equivalence by
the induction hypothesis, and on the fibers because these are the spaces of sections of locally constant \(m\)-gerbes (Proposition~\ref{prop:vi4-postnikov-sections}).

(b) If \(\Pi_n(f)\) is an equivalence, then (B) holds because \(\mathrm{Loc}_{n-1}(Y)=\mathrm{Loc}_{n-1}(\Pi_n(Y))\). Conversely assume~(B). For \(F\in\mathrm{Loc}_{n-1}(Y)\) the space \(\Gamma(Y,F)\) is the space of maps from the constant local system \(1\) to \(F\). So \(f\) satisfies condition (A) with \(n-1\) in place of \(n\), and by~(a), whose proof is
valid for \(n=0\) too, \(f\) induces bijections on \(\pi_i\) for \(i<n\) and a surjection on \(\pi_n\), for all base points. It remains to show that \(\pi_n(X,x)\to\pi_n(Y,f(x))\) is injective.

Let \(T\in\mathrm{Loc}_{n-1}(X)\) be the local system \(x'\mapsto\tau_{\le n-1}\Map_X(x,x')\), where \(\Map_X(x,x')\) is the space of paths. As a space over \(X\) it has a base point over \(x\), and the boundary map
\[
  \partial\colon\pi_n(X,x)\to\pi_{n-1}(T_x)=\pi_{n-1}(\Omega_xX)=\pi_n(X,x)
\]
of the fibration is bijective. By (B) there is \(T'\in\mathrm{Loc}_{n-1}(Y)\) with \(T\simeq f^*T'\). So \(\partial\) is the composite of \(\pi_n(X,x)\to\pi_n(Y,f(x))\) and of the boundary map of \(T'\), and \(\pi_n(f)\) is injective.

(c) The first implication follows from (a) and~(b). Assume (B). A locally constant sheaf of groups \(F\) on \(Y\) comes from \(\Pi_1(Y)\). The map \(Y\to\Pi_n(Y)\) has \(n\)-connected fibers. So \(H^i(\Pi_n(Y),F)\to H^i(Y,F)\) is bijective for \(i\le n\), by (a) applied to \(K(F,n)\), or to the stack of \(F\)-torsors if \(F\) is not commutative; the same holds for \(X\).
The cohomological criterion follows.

Let \(n\le2\) and assume the criterion. For \(\pi_0\) use \(H^0\) with the constant group \(\Z/2\). The inverse image map on subsets of the set of components is bijective, so the map on components is bijective. Work on one component at a time. For every group \(G\), \(H^1\) with constant coefficients \(G\) classifies homomorphisms from the fundamental group to \(G\) up to conjugacy. Thus precomposition by \(\pi_1(f)\) induces bijections on all these sets. Taking \(G=\pi_1(X)\) gives a left inverse up to conjugacy. Taking \(G=\pi_1(Y)\) makes it a right inverse up to conjugacy. Hence \(\pi_1(f)\) is an isomorphism. This is~(B) for \(n=1\). Let \(n=2\). We may suppose that \(X\) and \(Y\) are connected. Let \(\widetilde Y\) be the universal covering of \(Y\); then \(\widetilde X=X\times_Y\widetilde Y\) is the universal covering of \(X\). For an abelian group \(M\) the group \(H^2(\widetilde Y,M)\) is the cohomology of \(Y\) with coefficients in the local system of
functions on the fibers of \(\widetilde Y\to Y\) with values in \(M\). So \(H^2(\widetilde Y,M)\to H^2(\widetilde X,M)\) is bijective. As \(\widetilde X\) and \(\widetilde Y\) are simply connected, this is the map \(\Hom(H_2(\widetilde Y),M)\to\Hom(H_2(\widetilde X),M)\). Since it is bijective for all \(M\), \(H_2(\widetilde X)\to H_2(\widetilde Y)\) is an isomorphism, and by the theorem of
Hurewicz so is \(\pi_2(X)\to\pi_2(Y)\).

(d) The inclusion of a point in \(S^{n+1}\) satisfies the condition in~(b), but it is not surjective on \(\pi_{n+1}\). Let \(n\ge3\). The two spaces \(S^{n-1}\) and \(K(\Z,n-1)\) are simply connected, so all locally constant sheaves on them are constant. The first non-trivial reduced homology group is \(\Z\), in degree \(n-1\), for both of them, and the map is an isomorphism
there. In degree \(n\) the homology groups are zero; for \(K(\Z,n-1)\) this follows from the theorem of Hurewicz, since the cofiber of \(S^{n-1}\to K(\Z,n-1)\) is \(n\)-connected. So the map induces isomorphisms on \(H^i(-,M)\) for \(i\le n\) and all \(M\). But \(\pi_n(S^{n-1})\ne0\) for \(n\ge3\), and \(\pi_n(K(\Z,n-1))=0\).
\end{proof}

\sourcecredit{Artin and Mazur \cite[3.1, 4.2--4.4]{ArtinMazur1969} consider pointed connected pro-homotopy types. For a complete class of groups they compare the Postnikov systems after completion. Their Theorem~4.3(ii) asks for an isomorphism of the completed fundamental pro-groups and isomorphisms in \emph{all} degrees for twisted abelian coefficients in the class, with action through a group of the class. In the proof on pp.~40--43 the target of a lifting problem has finite homotopy dimension, which varies with the target. Grothendieck uses the all-degree test for ordinary types in \cite[scan~10, §17]{GrothCote134-3}. The bound in the letter is a separate proposal. Part~(a) says that maps with \(n\)-connected fibers are those which are left orthogonal to the maps with \(n\)-truncated fibers \cite[Example~5.2.8.16, Section~6.5.1]{LurieHTT}. For \(n=1\) part~(b) is contained in the theory of the fundamental group \cite[Exposé~V]{SGA1}. The comparison of the three conditions and the examples in~(d) are ours.}

In concrete terms, let \(n=1\). On \(S^2\) there is a gerbe banded by \(\Z/2\) whose class in \(H^2(S^2,\Z/2)\) is not zero. It is locally constant, it has no global section, and it has sections over every point. So the inclusion of a point does not satisfy~(A) for \(n=1\), although \(S^2\) is simply connected. The gerbe is obtained by gluing the trivial
gerbes on two disks along an annulus by means of the non-trivial double covering of the annulus.

\begin{correction}\label{corr:vi4-letter-criteria}
On cote~134-2, scan~49, the three conditions are said to be equivalent. For spaces the implications are those of Theorem~\ref{thm:vi4-criteria}. The exact cohomological form of \textup{(A)} is obtained by requiring in addition that \(H^{n+1}(Y,F)\to H^{n+1}(X,f^*F)\) be injective for all locally constant sheaves of abelian groups. It detects whether an abelian \(n\)-gerbe which acquires a section over \(X\) already has a section on \(Y\). On scan~55 the letter states a version of~\textup{(A)} for groupoids: \(f_n\colon\mathcal{C}_n\to\mathcal{D}_n\) is an equivalence if and only if \(f_{n+1}\) induces equivalences on sections of all local systems of
\(n\)-types on \(\mathcal{D}_{n+1}\). This is true if one considers only the local systems that come from \(\mathcal{D}_n\), or if one replaces the first condition by that of~\textup{(a)}.
\end{correction}

\begin{proof}
Assume~(A). The condition for the \(n\)-gerbes banded by \(F\) says that \(H^{n+1}(Y,F)\to H^{n+1}(X,f^*F)\) is injective and that \(H^i(Y,F)\to H^i(X,f^*F)\) is bijective for \(i\le n\), by Proposition~\ref{prop:vi4-postnikov-sections} and its analogue for \(n=1\). Conversely, let the cohomological criterion be satisfied, and let the maps in degree
\(n+1\) be injective. By the same proposition the condition for \(i\)-gerbes holds for \(2\le i\le n\). It remains to treat the \(1\)-stacks. By~(a), for \(n=1\), we have to see that \(f\) is bijective on \(\pi_0\) and \(\pi_1\) and surjective on \(\pi_2\). If \(n\ge2\) this follows from~(c). If \(n=1\), then \(f\) is bijective on \(\pi_0\) and \(\pi_1\), and
\(H^2(\widetilde Y,M)\to H^2(\widetilde X,M)\) is injective for all abelian groups \(M\), in the notation of the proof of~(c). So \(H_2(\widetilde X)\to H_2(\widetilde Y)\) is surjective, and \(\pi_2(X)\to\pi_2(Y)\) is surjective.

The two statements on scan~55: let \(F\) be a local system of \(n\)-types on \(\mathcal{D}_n\) and \(q\colon\mathcal{D}_{n+1}\to\mathcal{D}_n\) the truncation. The fibers of \(q\) are \(n\)-connected, so \(\Gamma(\mathcal{D}_{n+1},q^*F)=\Gamma(\mathcal{D}_n,F)\), and similarly for \(\mathcal{C}\). If \(f_n\) is an equivalence, the condition holds for these systems. Conversely, if it holds for all constant systems, then
\(\Map(\mathcal{D}_n,E)\to\Map(\mathcal{C}_n,E)\) is an equivalence for all \(n\)-types \(E\), and \(f_n\) is an equivalence by Yoneda's lemma. The second statement is~(a).
\end{proof}

\emph{The coefficient in (B\('\)).}
Take \(n\ge1\), \(M=\Z/2\), \(\mathcal C_{n+1}=*\) and \(\mathcal D_{n+1}=K(M,n+1)\), with \(f_{n+1}\) the base point. Both \(n\)-truncations are points. On \(\mathcal D_{n+1}\) take the family of paths from the base point. Its fibers are \(K(M,n)\), and a section would contract the base. Its restriction to the point has a section. This is the obstruction of the sphere example above in the language of scan~55. For comparison, GPT-6 Astra (OpenAI, ChatGPT Pro) used maps \(S^{n+1}\to K(M,n+1)\) in reading scan~127 of cote~134-2. A constant \(K(M,n+1)\) as coefficient would exceed the degree allowed in (B\('\)). Here the class in degree \(n+1\) obstructs a section of a family of \(n\)-types.

For category values on spaces one can use the iterated complete Segal spaces of \cite[Definition~14.1]{BarwickSchommerPries2021}, with discrete spaces of top cells between fixed parallel boundaries. In this interpretation each space of the nerve of an \(r\)-category is an \(r\)-type. Indeed, by induction the spaces in a mapping \((r-1)\)-category are \((r-1)\)-types. The paths in the space of objects are the equivalences between the two objects by completeness. They form a union of components in the space of objects of the mapping category. This gives the bound on objects. It gives the same bound on arrows by taking fibers over pairs of objects, and on strings by the Segal pullbacks. These limit conditions persist under limits, computed in each degree. Thus for an \(n\)-category valued local system the comparison on sections follows in every degree from (A). The converse follows by taking groupoid values.

Likewise, a local system of \((n-1)\)-categories is a diagram of local systems of \((n-1)\)-types satisfying the corresponding conditions at each point. An equivalence on \(n\)-truncations gives an equivalence on these diagrams by (b), preserving and reflecting the conditions since every component of the base is met. This applies also to diagrams of arrows and their iterates. Conversely, an equivalence on the category-valued systems gives a bijection on components of the bases by testing maps from the terminal system to a constant two-element set. Being groupoid-valued is then reflected by pullback, since invertibility of all arrows can be checked at one point of each component. Restricting to these systems gives (B). This concerns coherent functors and their ordinary limits in the higher category, with equivalences for the coherence maps.

\phantomsection\label{vi4-finite-tests}\emph{The profinite version in a fixed degree.}
We return to groupoid values and to the question on \cite[scan~28, point~7]{GrothCote135}. For any topos \(Y\) the shape represents, as a pro-space, the functor
\[
 K\longmapsto\Gamma(Y,\Delta_Y K)
\]
\cite[Definition~7.1.6.3]{LurieHTT}, \cite[§2]{Hoyois2018}. Restricting the tests \(K\) to truncated spaces gives the protruncated shape. Restricting them to \(\pi\)-finite spaces gives the profinite shape \cite[§E.2.2]{LurieSAG}. Here a \(\pi\)-finite space is truncated, has finitely many components and has finite homotopy groups at every point.

In (A) and (B) take the locally constant constructible objects of Lurie \cite[Definition~E.2.5.1 and Warning~E.2.5.4]{LurieSAG} in the indicated degrees. They become constant with \(\pi\)-finite values on a finite covering family of objects of the topos. Equivalently one can allow any covering family with just finitely many different values up to equivalence, by grouping its members by value. For example, on an infinite discrete space a family of sets of sizes \(1,2,3,\ldots\) is locally constant with finite fibers. It needs infinitely many values.

For \(f\colon X\to Y\) write
\[
 c_K\colon\Gamma(Y,\Delta_Y K)\longrightarrow\Gamma(X,\Delta_X K).
\]
For \(n\ge1\) we have the following tests, with no local connectedness hypothesis.
\begin{itemize}
\item In this version (B) holds if and only if \(c_K\) is an equivalence for every \(\pi\)-finite \(n\)-type \(K\).
\item In this version (A) holds if and only if the same equivalences hold and \(c_L\) is fully faithful for every \(\pi\)-finite \((n+1)\)-type \(L\). This last condition means that for any two sections over \(Y\) the map on their spaces of paths is an equivalence.
\end{itemize}

Here is the argument. Lurie's proof of \cite[Proposition~E.2.7.7]{LurieSAG} classifies the objects whose local values belong to a fixed finite list. Write \(U\) for the groupoid of the types in the list and the equivalences between them, and \(V\to U\) for the family with fiber \(K\) over \(K\). An object is obtained from a section of \(\Delta_Y U\) by pulling back \(\Delta_Y V\). Indeed, locally one can choose its type. Equivalences between two constant objects are classified by the constant space of equivalences, so the local choices glue with their identifications.

The corresponding assertion for maps is \cite[Lemma~E.2.6.3 and Remarks~E.2.6.4--5]{LurieSAG}. For \(\pi\)-finite \(K,K'\), the internal space of maps from \(\Delta_Y K\) to \(\Delta_Y K'\) is \(\Delta_Y\Map(K,K')\). For the proof choose a point of each component of \(K\). In positive truncation degree the terms of the \v Cech nerve of this cover have lower truncation degree, reducing inductively to maps out of finite sets. Truncation of \(K'\) makes a finite stage of totalization suffice. In particular \(\Map(K,K')\) is again \(\pi\)-finite.

For values of degree at most \(n-1\), \(U\) is therefore a \(\pi\)-finite \(n\)-type. This proves essential surjectivity in (B) from the stated equivalences. For full faithfulness, given two objects on \(Y\), take a common finite list for them. The family of spaces of maps over \(U\times U\) also has \(\pi\)-finite \(n\)-truncated total space, by the fiber sequence. Apply the comparison to this space and to \(U\times U\), then take fibers at the two classifying sections.

Conversely, one recovers the sections of a constant \(n\)-type \(K\) from its torsors \cite[Definition~2.5 and Proposition~2.6]{Hoyois2018}. For connected \(K\) choose a point and put \(G=\Omega K\). Pullback of the point along a section gives a \(G\)-torsor \(P\), locally a copy of \(\Delta_Y G\). The inverse construction takes the quotient by \(G\) of the map \(P\to1\), giving \(1\to\Delta_Y K\). These are inverse by descent along \(*\to K\). The action diagram lies in the category in (B) since \(G\) is a \(\pi\)-finite \((n-1)\)-type. Its torsor conditions are
\[
 P\times\Delta_Y G\simeq P\times P,\qquad P\longrightarrow1\ \text{an effective epimorphism},
\]
the first by projection and action. Both conditions are preserved and reflected under (B). For the second, the support \(\tau_{\le-1}P\) belongs to that same category, commutes with pullback, and must be terminal. Thus the equivalence in (B) carries the entire space of torsors equivalently to the corresponding space on \(X\). For disconnected \(K\) first compare sections of the finite set \(\pi_0K\). Each gives a partition into open and closed pieces. On each piece the argument applies in the slice over the corresponding summand of \(1\), since objects there extend by the empty object on its complement. This proves the first test.

For (A), constant systems give the equivalences \(c_K\) in degrees through \(n\). The paths between two sections of \(\Delta_Y L\) form a locally constant constructible \(n\)-stack. Indeed, locally the two sections come from points of \(L\), and their path spaces have only finitely many types. Its space of sections is exactly the space of paths in \(\Gamma(Y,\Delta_Y L)\). This proves necessity.

For sufficiency, let \(F\) have degree at most \(n\). First compare the sections of \(\pi_0 F\) using (B) and maps from the terminal object. Take the fiber of \(F\to\pi_0F\) over each such section. This reduces us to connected local values. In the description above, \(U\) is now an \((n+1)\)-type but \(V\) is an \(n\)-type. To see the drop in degree, the loop space of \(V\) at \((K,k)\) is the space of pointed self-equivalences of \(K\). The map
\[
 \pi_n(\Aut(K),\mathrm{id})\longrightarrow \pi_n(K,k)
\]
given by evaluation is injective. An \(n\)-fold loop at the identity is a section over \(K\) of the family \(x\mapsto\Omega_x^n K\) of sets. On connected \(K\) its value at one point determines it. Since \(\pi_{n+1}(K,k)=0\), the fiber of evaluation at \(k\) has zero \(\pi_n\). This proves the assertion, including \(n=1\).

Write \(u\) for the classifying section. Then \(\Gamma(Y,F)\) is the space of sections \(v\) of \(\Delta_Y V\) with a path from the image of \(v\) to \(u\). The comparison is an equivalence on the choices of \(v\) by the degree bound on \(V\), and on the paths by full faithfulness of \(c_U\). This proves the second test.

In all degrees together one recovers \cite[Corollary~E.2.3.3]{LurieSAG}. The extra condition in one degree is genuine even here. In the example of (B\('\)) take the base point of \(K(\Z/2,n+1)\). The path family has a single local type, and all its homotopy groups are finite.

There is also a version without finiteness. Suppose both topoi are locally \(n\)-connected in the sense of Hoyois \cite[Definition~3.2]{Hoyois2018}. For (B) local \((n-1)\)-connectedness suffices. The two tests apply with all types in the indicated degrees. Indeed Hoyois's Theorem~3.13 identifies the categories of locally constant objects in each of these degrees with the corresponding categories of functors from the pro-shape. An equivalence on maps into all \(n\)-types identifies the pro-\(n\)-types, hence their functors to \((n-1)\)-types. The converse again uses torsors, allowing any set of components. For (A), a given system on \(Y\) comes from a functor on one space in a presentation of the pro-shape. Its values give a small list, so it has the description by \(V\to U\) used above, now with no finiteness assertion. The proof with paths and evaluation is unchanged. For an arbitrary topos the limitations on such a description are illustrated in Counterexample~\ref{ce:vi4-not-ind-galois}.

The profinite statement uses \emph{all} finite groups. Restricting the orders to powers of one prime would require a further condition on the action. For example the two-element set has an automorphism group of order two, even when the chosen prime is odd. The classifying space used in the proof can thus leave the prescribed class. The action condition in Artin and Mazur is pertinent already at this step.

\emph{Comparison over the complex numbers.} Consider one of the comparisons suggested by problem~15 of cote~66 \cite[scan~3]{GrothCote66}, as discussed by GPT-6 Astra \cite[Theorem~8.45]{Astra66First}. For \(X\) a scheme of finite type over \(\mathbf C\), the profinite shape of its \'etale topos agrees with the profinite completion of the singular homotopy type of \(X^{\mathrm{an}}\). Here is the argument of Carchedi \cite[Theorem~5.8, Lemmas~5.9--10 and Propositions~5.11--12, pp.~159--163]{Carchedi2021}. We use the comparison morphism from the analytic to the \'etale topos. On an affine chart the analytic space is a closed real algebraic subset of a Euclidean space. By \L{}ojasiewicz's triangulation theorem \cite[Theorem~1, pp.~463--464]{Lojasiewicz1964} it is a subcomplex in a locally finite triangulation, since it is closed and is a union of open simplices. Open stars in subdivisions give a basis of contractible neighborhoods. Consequently, for every truncated space \(V\),
\[
 \Gamma(X^{\mathrm{an}},\Delta V)\simeq
 \operatorname{Map}(\operatorname{Sing} X^{\mathrm{an}},V).
\]
Indeed the mapping spaces on the right, taken on the various opens, satisfy descent and agree with the constant presheaf on the contractible basis \cite[Proposition~2.2.7 and p.~154]{Carchedi2021}. We need to compare sections with the \'etale side for all \(\pi\)-finite \(V\).

For a finite set the assertion follows from comparison of finite covers, by taking sections of trivial covers. For \(BG\) with \(G\) a finite group use the \emph{groupoid} of \(G\)-torsors. By M.~Raynaud's Riemann existence theorem \cite[Expos\'e~XII, Th\'eor\`eme~5.1, pp.~332--337]{SGA1}, analytification is an equivalence on finite \'etale covers. In the proof, full faithfulness follows by recognizing graphs among the components of a fiber product. For existence one descends along the normalization, reduces to the regular locus, and extends the finite cover across a normal crossings boundary before algebraizing it. The equivalence preserves products and covering families. Hence it identifies the actions, the torsor condition \(G\times P\simeq P\times_X P\) with \(P\) covering \(X\), and the equivariant maps. This is the degree-one input. Connected components correspond as well. A finite disjoint union of connected targets is treated by first fixing the component on each connected component of the source.

Now fix a section at the \((n-1)\)-st Postnikov stage of a connected \(\pi\)-finite target, with \(n\ge2\). Its \(n\)-th group, transported along this section, gives a finite locally constant abelian sheaf \(M\). The lifts to the next stage form the path space between the pulled-back Postnikov invariant and zero in
\[
 \Gamma\bigl(X_{\textnormal{ét}},K(M,n+1)\bigr).
\]
Indeed the stage is the fiberwise pullback of the zero section along the invariant, and sections preserve pullbacks. On the analytic side the same description holds with \(M^{\mathrm{an}}\). At zero the homotopy groups of the displayed space are \(H^{n+1-j}(X_{\textnormal{ét}},M)\) in degrees \(0\le j\le n+1\). Translation gives the calculation at every other section. Artin's comparison \cite[Expos\'e~XVI, Th\'eor\`eme~4.1, pp.~232--245]{SGA4} applies to the structure morphism since \(M\) is constructible and torsion. In particular no properness of \(X\) is needed. It gives these isomorphisms in every degree. Thus the comparison is an equivalence on the two spaces of sections and on the indicated path spaces, including when both are empty. This proves the assertion by finite induction.

The targets used here are truncated, so the argument gives the same answer for the hypercomplete \'etale topos. A comparison of the uncompleted shapes would require more. See \cite[Example~7.1.6.9]{LurieHTT} for the distinction from the pro-object in the homotopy category of Artin and Mazur \cite{ArtinMazur1969}. For the internal homotopy sheaves in the same manuscript question see Section~\ref{sec:vi4-sch-stacks}.
\section{The fundamental \texorpdfstring{\(n\)}{n}-groupoid and its fiber functors}\label{sec:vi4-fiber-functors}

\subsection*{Fiber functors}

For \(n=1\) the fundamental groupoid of a space is recovered from the category of its coverings as the category of fiber functors. The letter of 17~February asks for the analogue for all \(n\): how is the \(n\)-groupoid \(\mathcal{C}_n\) recovered from the \(n\)-category \(\mathcal{T}_n\) of the \((n-1)\)-local systems on it? Grothendieck suggests taking \(n\)-fiber functors on \(\mathcal{T}_n\), with exactness properties like those of inverse images of topoi. This would lead him to \(n\)-topoi (scan~51, where he ends the paragraph with an exclamation). Compare Ronald Brown's translation on scan~124 and the July proposal on scans~69--70. The letter takes values in all \((n-1)\)-categories. The theorem below gives a reconstruction for groupoid values.

\begin{theorem}\label{thm:vi4-fiber-functors}
Let \(n\ge1\), let \(G\) be an \(n\)-groupoid, and put \(\mathcal{T}=\Fun(G,\tau_{\le n-1}\cS)\). A \emph{fiber functor} is a functor \(\mathcal{T}\to\tau_{\le n-1}\cS\) that commutes with small colimits and with finite limits. The functor that sends \(g\in G\) to the evaluation \(\mathrm{ev}_g\) is an equivalence between \(G\) and the
\(\infty\)-category of fiber functors.
\end{theorem}

\begin{proof}
The evaluations are fiber functors, since limits and colimits in \(\mathcal{T}\) are computed objectwise. For \(g\in G\) let \(h^g=\Map_G(g,-)\in\mathcal{T}\); its values are \((n-1)\)-truncated because \(G\) is \(n\)-truncated. As \(\mathcal{T}\) is the \(\infty\)-category of presheaves of \((n-1)\)-types on the opposite of \(G\), a functor \(\omega\colon\mathcal{T}\to\tau_{\le n-1}\cS\) that commutes with colimits
is determined by the functor \(P(g)=\omega(h^g)\), contravariant in \(g\), and every \(P\) occurs. Natural transformations correspond to each other. Indeed, first allow arbitrary spaces as presheaf values and use \cite[Theorem~5.1.5.6]{LurieHTT}. The right adjoint of the colimit-preserving extension of \(P\) takes \(A\) to \(g\mapsto\Map(P(g),A)\) \cite[Corollary~5.2.6.5]{LurieHTT}. This is already objectwise \((n-1)\)-truncated. Thus the extension factors through objectwise truncation and the factorization is unique since the truncation is a localization \cite[Proposition~5.5.6.18]{LurieHTT}. As \(\mathrm{ev}_{g}(h^{g'})=\Map_G(g',g)\), the functor \(\mathrm{ev}_g\) corresponds to the functor represented by \(g\), and Yoneda's lemma shows that \(g\mapsto\mathrm{ev}_g\) is fully faithful. We have to show that \(P\) is representable if
\(\omega\) is a fiber functor.

We view an object \(F\) of \(\mathcal{T}\) as a space \(|F|\to G\) with \((n-1)\)-truncated fibers, and likewise \(P\) as a space \(E\to G\), using that \(G\) is equivalent to its opposite. The formula
\[
  \omega(F)=\tau_{\le n-1}\bigl(|F|\times_GE\bigr)
\]
holds naturally for \(F=h^g\). Indeed, \(|h^g|\) is the contractible space of arrows with source \(g\), so the pullback is equivalent to \(P(g)\), with transport contravariant in \(g\). For general \(F\) the right side is the colimit of \(e\mapsto F(\bar e)\) in \((n-1)\)-types, where \(\bar e\) is the image of \(e\in E\) in \(G\). Its colimit in spaces is the total space of the pullback, and one then truncates. Thus the right side commutes with colimits in \(F\). The formula follows by the same universal property. For the final object of \(\mathcal{T}\) one gets that \(\tau_{\le n-1}E\) is contractible. In particular \(E\) is not empty and connected. Choose a point of \(E\), and let \(g\) be its image in \(G\) and \(p\in P(g)\) the
corresponding point.

The functor \(\omega\) commutes with the product \(h^g\times h^g\). The space \(|h^g\times h^g|\) is \(|h^g|\times_G|h^g|=\Omega_gG\), with the constant map to \(G\) at \(g\). So
\[
  \Omega_gG\times P(g)=\omega(h^g\times h^g)\longrightarrow\omega(h^g)\times\omega(h^g)=P(g)\times P(g)
\]
is an equivalence. It sends \((\gamma,q)\) to \((q,\gamma q)\) up to the order of the factors, where \(\gamma q\) is the action of the loop \(\gamma\) on \(P(g)\). Taking the fibers over \(q=p\) we see that \(\Omega_gG\to P(g)\), \(\gamma\mapsto\gamma p\), is an equivalence. So the transformation \(\Map_G(-,g)\to P\) defined by \(p\) is an equivalence at \(g\), hence on the component of \(g\). As \(E\) is connected, \(P\) is
empty on the other components of \(G\). So \(P\) is represented by \(g\).
\end{proof}

\sourcecredit{For \(n=1\) compare Galois theory \cite[Exposé~V]{SGA1}. Polesello and Waschkies \cite[Corollary~1.2.10]{Polesello2005} recover the fundamental groupoid by the \(2\)-Yoneda lemma, varying the category of coefficients. For a pointed connected CW complex Toën \cite[Theorem~3.1 and Corollary~3.2]{Toen2002Galois} recovers the loop space as the derived endomorphisms of the fiber functor. Toën and Vezzosi \cite[Theorem~5.2.1 and Corollary~5.2.2]{ToenVezzosi2002} sketch the unpointed reconstruction for CW complexes by geometric morphisms of Segal topoi. In the language of \(\infty\)-topoi, \(\cS_{/G}\) classifies sections of the constant object with value \(G\) \cite[Proposition~6.3.5.5 and Corollary~6.3.5.6]{LurieHTT}. Compare also the section and Yoneda formulas \cite[(F.3.1)--(F.3.2)]{AstraGaloisVI} with unrestricted space values. For small categories \(A,B\), Cisinski \cite[Corollary~4.7]{Cisinski2009Locally} recovers the fundamental groupoid of the derived space of maps of nerves from \(A\) to \(B\). He uses cocontinuous morphisms preserving finite homotopy limits between the derivators of locally constant simplicial presheaves, from the one for \(B\) to the one for \(A\).}

With \(G=\Pi_n(X)\) and Section~\ref{sec:vi4-locally-constant} this gives the following answer to the question of scan~51.

\begin{corollary}\label{cor:vi4-recover-fundamental}
Let \(X\) be a locally contractible space, or a topos locally of constant shape. Then \(\Pi_n(X)\) is equivalent to the \(n\)-groupoid of fiber functors on the \(n\)-category of locally constant \((n-1)\)-stacks of groupoids on \(X\). The tower of these categories determines the homotopy type of \(X\).
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:vi4-fiber-functors} to each truncation. Evaluation on \((n-1)\)-stacks is the restriction of evaluation on \(n\)-stacks. Every fiber functor at the higher level is an evaluation up to equivalence, so restriction with the corresponding change of target gives precisely the transition \(\Pi_{n+1}(X)\to\Pi_n(X)\). Finally a space is the limit of its Postnikov tower.
\end{proof}

\sourcecredit{For topological spaces Polesello and Waschkies \cite[Theorems~1.2.9 and~2.2.5]{Polesello2005} prove the monodromy equivalences with category and \(2\)-category coefficients under local relative \(1\)- and \(2\)-connectedness, respectively. For locally \((n-1)\)-connected topoi Hoyois \cite[Introduction and Theorem~3.13]{Hoyois2018} treats locally constant \((n-1)\)-types using the pro-shape. He refers explicitly to (C) of the letter to Breen. The hypothesis on the shape in our corollary lets us use an ordinary \(n\)-groupoid.}

The \(n\)-topoi that the letter hoped to avoid have since been studied by Lurie \cite[Section~6.4]{LurieHTT}. The category \(\mathcal{T}\) of the theorem is an example, and the theorem says that \(G\) is the \(n\)-groupoid of its points.

\subsection*{\texorpdfstring{\(n\)}{n}-Galois categories}

The letter of July has a name for the \(n\)-categories that occur here (scan~69). An \(n\)-category is ``special'', or \emph{\(n\)-Galois}, if it is equivalent to the \(n\)-category of the locally constant \((n-1)\)-stacks on a suitable topological space or topos, or, equivalently in his view, to that of the \(n\)-functors from an \(n\)-groupoid \(G_n\) to the \((n-1)\)-categories. The witnesses differ over the index. The French manuscript has \(G_n\to(n\text{-}\mathrm{Cat})\) and calls the objects local \(n\)-systems \cite[scan~170]{GrothCote134-2}. The English extract on scan~134 has both readings too. The copy on scan~69 keeps the same target but changes the name to local \((n-1)\)-systems. We take the degree from the opening description by \((n-1)\)-stacks and from the explicit \((n-1)\text{-}\mathrm{Cat}\) on scans~50 and~55. At \(n=1\) these are sets. Three kinds of objects then determine each other: spaces up to \(n\)-homotopy, \(n\)-groupoids, and \(n\)-Galois categories. We consider stacks of groupoids, as before. So an \(n\)-Galois category is an \(\infty\)-category of the form \(\Fun(G,\tau_{\le n-1}\cS)\) for an \(n\)-groupoid \(G\). By Section~\ref{sec:vi4-locally-constant} these are the \(\infty\)-categories of the locally constant \((n-1)\)-stacks on locally contractible spaces, since every \(n\)-groupoid is of the form \(\Pi_n(X)\) for a CW complex \(X\).

\begin{corollary}\label{cor:vi4-galois-duality}
Let \(G\) and \(H\) be \(n\)-groupoids. The functors from \(\Fun(G,\tau_{\le n-1}\cS)\) to \(\Fun(H,\tau_{\le n-1}\cS)\) that commute with small colimits and with finite limits form an \(\infty\)-category that is equivalent to \(\Map(H,G)\).
\end{corollary}

\begin{proof}
Limits and colimits in \(\Fun(H,\tau_{\le n-1}\cS)\) are computed objectwise. So a functor of this kind is the same thing as a functor from \(H\) to the \(\infty\)-category of the fiber functors on \(\Fun(G,\tau_{\le n-1}\cS)\), which is \(G\) by Theorem~\ref{thm:vi4-fiber-functors}.
\end{proof}

\sourcecredit{For all homotopy types, with the \(\infty\)-topoi \(\cS_{/G}\) in the place of the \(n\)-Galois categories, see \cite[Remark~6.3.5.10]{LurieHTT}.}

How can one recognize an \(n\)-Galois category? For comparison, in SGA~1 \cite[Exposé~V, §4, Theorem~4.1]{SGA1} the axioms (G~1)--(G~6) include a fiber functor to finite sets and yield the finite continuous actions of a profinite group. Here we allow arbitrary sets at height one and arbitrary \((n-1)\)-types in general. Our test uses a set of generators in place of a chosen fiber functor. An arrow \(X'\to X\) of an \(\infty\)-category is a monomorphism if for every object \(Z\) the map \(\Map(Z,X')\to\Map(Z,X)\) is the inclusion of a union of connected components.

\begin{theorem}\label{thm:vi4-n-galois}
Let \(n\ge1\), and let \(\mathcal{T}\) be a locally small \(\infty\)-category whose spaces of maps are \((n-1)\)-truncated. Then \(\mathcal{T}\) is \(n\)-Galois if and only if it has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\mathcal{T}\) has small colimits.
\item There is a set of objects \(P\) of \(\mathcal{T}\) such that the functors \(\Map(P,-)\colon\mathcal{T}\to\tau_{\le n-1}\cS\) commute with small colimits, and such that an arrow of \(\mathcal{T}\) is an equivalence if all these functors transform it into an equivalence.
\item Every monomorphism of \(\mathcal{T}\) is the inclusion of a direct summand.
\end{enumerate}
If this is so, then the fiber functors of \(\mathcal{T}\) are the functors \(\Map(P,-)\) that commute with small colimits, and \(\mathcal{T}\simeq\Fun(G,\tau_{\le n-1}\cS)\), where \(G\) is the opposite of the full subcategory of these objects \(P\).
\end{theorem}

\begin{proof}
Let \(\mathcal{T}=\Fun(G,\tau_{\le n-1}\cS)\). For the \(P\) one can take the functors \(h^g=\Map_G(g,-)\), because \(\Map(h^g,-)=\mathrm{ev}_g\). Let \(F'\to F\) be a monomorphism. Then \(F'(g)\) consists of some of the connected components of \(F(g)\), for every \(g\). As the arrows of \(G\) are invertible, the other components also form a functor \(F''\), and \(F=F'\sqcup F''\). If \(\Map(P,-)\) commutes with small colimits, it is a fiber functor. By Theorem~\ref{thm:vi4-fiber-functors} it is isomorphic to \(\mathrm{ev}_g=\Map(h^g,-)\) for some \(g\), and so \(P\simeq h^g\). This proves the last assertion, since \(g\mapsto h^g\) is contravariant and fully faithful.

Conversely, suppose that \(\mathcal{T}\) has the three properties, and let \(\mathcal{C}\subset\mathcal{T}\) be the full subcategory of the objects \(P\) in (ii). The functor
\[
  \Phi\colon\mathcal{T}\longrightarrow\Fun(\mathcal{C}^{\op},\tau_{\le n-1}\cS),\qquad X\longmapsto\Map(-,X),
\]
commutes with small colimits, and it detects equivalences. Extend \(\mathcal C\hookrightarrow\mathcal T\) to arbitrary space-valued presheaves by colimits using (i). Its right adjoint is \(\Phi\) followed by inclusion, since all the mapping spaces in \(\mathcal T\) are \((n-1)\)-types \cite[5.1.5.6, 5.2.6.5]{LurieHTT}. Restriction of the extension to presheaves of \((n-1)\)-types thus gives a left adjoint \(\Psi\) to \(\Phi\), sending \(h_P=\Map(-,P)\) to \(P\). The arrow \(\id\to\Phi\Psi\) is an equivalence on the presheaves \(h_P\), and both sides commute with colimits. So it is an equivalence. Hence \(\Phi\) transforms \(\Psi\Phi\to\id\) into an equivalence, and then \(\Psi\Phi\to\id\) is an equivalence itself. So \(\Phi\) is an equivalence.

It remains to show that every arrow \(u\colon P'\to P\) of \(\mathcal{C}\) is an equivalence. The arrows with target \(P\) that factor through \(u\) form a subobject \(R\) of \(h_P\). By (iii) there is a subobject \(R'\) with \(h_P=R\sqcup R'\). The identity of \(P\) belongs to \(R(P)\) or to \(R'(P)\). In the second case we would have \(R'=h_P\), and \(R\) would be empty, but \(R(P')\) contains \(u\). So the identity of \(P\) factors through \(u\), which means that \(u\) has a right inverse \(v\). This is true for all arrows of \(\mathcal{C}\). In particular \(v\) has a right inverse \(w\), and \(w\simeq uvw\simeq u\). So \(u\) is an equivalence.
\end{proof}

\sourcecredit{Condition (iii) is a part of the axiom (G~3) for Galois categories \cite[Exposé~V, 4]{SGA1}. Compare (i) and (ii) with the criterion for presheaves of spaces in \cite[Corollary~5.1.6.11]{LurieHTT}. Here the functors represented by the generators have to preserve colimits with values in \((n-1)\)-types, where colimits include a truncation. For locally constant constructible stacks, allowing all finite degrees and requiring a finite list of \(\pi\)-finite local values for each object as in the \hyperref[vi4-finite-tests]{profinite comparison}, there is an analogous theorem of Lurie \cite[E.2.3.2, E.3.2.8]{LurieSAG}. The \(\infty\)-categories of such stacks are the bounded \(\infty\)-pretopoi in which (iii) holds and every arrow has finite breadth. For an arrow of spaces the last condition says that the number of components of its fibers is bounded. A different recognition problem asks when the whole \(\infty\)-topos comes from a pro-\(n\)-groupoid. In the \(n\)-localic case Hoyois \cite[Corollary~3.20]{Hoyois2018} requires local \((n-1)\)-connectedness and generation under colimits by locally constant objects. The pro-groupoid then admits a presentation whose transition maps have \((n-1)\)-connected fibers. Compare the discussion of the \emph{Longue Marche} in \cite[§§A.15--A.16, E.5]{AstraMarcheGalois}.}

\subsection*{Topoi that are not locally contractible}

The two definitions of scan~69 agree only for a topos that is good enough. On the next page he recommends assuming local homotopical triviality of \(X\). The following example shows what can happen without such a hypothesis.

\begin{remark}\label{rem:vi4-boolean-topos}
Let \(B\ne0\) be a complete Boolean algebra without atoms, for instance that of the regular open subsets of the real line, and let \(X\) be the topos of sheaves on \(B\), for the topology in which every family covers its supremum. Every sheaf of sets on \(X\) is locally constant. So the category of the locally constant sheaves is the topos \(X\) itself. It is not of the form \(\Fun(G,\Set)\), because \(X\) has no points: a point would be an atom of \(B\).

To prove that a sheaf \(F\) is locally constant, choose a maximal family of sections of \(F\) over elements \(b_i\) of \(B\) that generate disjoint subsheaves. As every subsheaf has a complement, \(F\) is the sum of these subsheaves, and so \(F\) is a subsheaf of a constant sheaf. Let \(b\ne0\). Among the elements \(b'\le b\) with \(b'\ne0\) and the cardinal numbers \(\kappa\) for which \(F|_{b'}\) can be embedded into the constant sheaf \(\kappa_{b'}\), take a pair with \(\kappa\) as small as possible. By transfinite recursion we find sections \(s_\beta\in F(b')\), for \(\beta<\kappa\), no two of which agree over any \(c\le b'\) with \(c\ne0\). Suppose that \(s_\gamma\) is given for \(\gamma<\beta\). These sections generate a subsheaf isomorphic to \(\beta_{b'}\). If its complement \(F'\) is empty over \(c\le b'\), then \(F|_c\simeq\beta_c\), so \(c=0\) by the choice of \(\kappa\). Therefore \(F'\) has sections over disjoint elements with supremum \(b'\), and they give a section \(s_\beta\) of \(F'\) over \(b'\). The \(s_\beta\) define a monomorphism \(\kappa_{b'}\to F|_{b'}\). By the theorem of Cantor and Bernstein, which holds in \(X\) because subobjects have complements, \(F|_{b'}\) is isomorphic to \(\kappa_{b'}\). As \(b\) was arbitrary, \(F\) is locally constant.
\end{remark}

When the shape of a topos \(X\) need not be an ordinary space, the letter replaces \(\Pi_n(X)\) by a pro-\(n\)-groupoid and the \(n\)-category of the locally constant \((n-1)\)-stacks by an ``(ind)-n-category'', where the ind-structure should encode the local triviality requirement (scan~70, compare scans~134 and~171). GPT-6 Astra noted a qualification to the étale example on scans~170--171. Over a separably closed field the small étale topos is the topos of sets. Its shape is a point. See Proposition~\ref{prop:vi2-zariski-etale} for the opposite behavior. For an \(n\)-groupoid \(G\) let \(G_X\) be the constant stack. A section \(x\) of \(G_X\) is the same thing as a morphism from the \(\infty\)-topos of stacks on \(X\) to \(\cS_{/G}\) \cite[6.3.5.6]{LurieHTT}. It defines an inverse image functor \(x^*\) from \(\Fun(G,\tau_{\le n-1}\cS)\) to the locally constant \((n-1)\)-stacks on \(X\). The pairs \((G,x)\) form the fundamental pro-\(n\)-groupoid of \(X\), and one expects that every locally constant \((n-1)\)-stack is of the form \(x^*M\) for such a pair and a functor \(M\colon G\to\tau_{\le n-1}\cS\). This is true in the following two cases, and in both of them the \(\infty\)-category of these stacks is the filtered colimit of the \(\infty\)-categories of the functors \(M\):
\begin{enumerate}[label=\textup{(\alph*)}]
\item if the functor that associates with an \((n-1)\)-type the constant stack on \(X\) commutes with infinite products \cite[Theorem~3.13]{Hoyois2018}. For \(n=1\) this means that \(X\) is locally connected.
\item for every topos \(X\) if the local values have finitely many components and finite homotopy groups \cite[Definition~4.1 and Theorem~4.3]{Hoyois2018}. The functors on the right then take values in these finite types. Here the list of possible values need not be finite. For Lurie's version with that additional condition see \cite[§§E.2.3, E.2.5]{LurieSAG}.
\end{enumerate}
At height one, compare \cite[Exposé~IV, 2.7.1--2, Exercise~2.7.5]{SGA4}. The exercise treats a connected locally connected topos with a base morphism from a simply connected topos. For a strict pro-group \((G_i)\), with surjective transition maps, the actions in 2.7.1 need only factor through some \(G_i\) on each orbit. For a locally constant set the whole action factors through one stage \cite[Theorem~3.13]{Hoyois2018}, \cite[§A.16]{AstraMarcheGalois}. Indeed in \(B_{(G_i)}\) choose an element of a nonempty member of a trivializing cover. Its orbit receives a map from some regular \(G_i\), so the set becomes constant over \(G_i\). For any element of the set, choose \(j\ge i\) through which its orbit action factors. In the fiber over \(1\in G_i\) the kernel of \(G_j\to G_i\) must fix this element, by the trivialization. Every orbit action therefore factors through the same \(G_i\). Conversely that orbit trivializes every \(G_i\)-set. Thus \(\coprod_i G_i\) with the regular actions is an object of the classifying topos and is locally constant only if the pro-group is essentially constant. If stage \(i\) works, for each \(j\ge i\) the kernel of \(G_j\to G_i\) acts trivially on \(G_j\), so is trivial. In the essentially constant case all actions are locally constant.

The étale topos of a noetherian scheme is locally connected. So (a) applies to it for \(n=1\), but for \(n=2\) the noetherian hypothesis alone no longer suffices. In passing to constructible sheaves on scan~70, the letter suggests that imposing a further finiteness condition on locally constant sheaves of sets should do little harm.

\begin{counterexample}\label{ce:vi4-not-ind-galois}
On the étale topos \(X\) of the field \(\Q\) there is a locally constant \(1\)-stack that is not of the form \(x^*M\), with a \(2\)-groupoid \(G\), a section \(x\) of \(G_X\), and a functor \(M\colon G\to\tau_{\le1}\cS\).
\end{counterexample}

\begin{proof}
For a prime number \(p\equiv3\) modulo \(4\) let \(b_p\in H^2(\Q,\Z/2)\) be the class of the quaternion algebra \((-1,p)\), and let \(F_p\) be the gerbe with band \(\Z/2\) and class \(b_p\). Since \(-1\) is not a square modulo \(p\), this algebra is ramified at \(p\), and \(2\) is the only other place where it is ramified. So the classes \(b_p\) are pairwise different. All these algebras are split by the field \(\Q(i)\). Therefore the sum \(F\) of all \(F_p\) becomes isomorphic to the constant stack \(\coprod_pB(\Z/2)\) over \(\Q(i)\), and \(F\) is locally constant.

Suppose that \(F\simeq x^*M\). The section \(x\) is given by descent from a finite Galois extension \(L\) of \(\Q\). If \(L\) is large enough, all the data of descent are constant over \(L\). Then \(x\) comes from a functor to \(G\) from the group \(\Gamma=\mathrm{Gal}(L/\Q)\), considered as a groupoid with one object. So \(F\) comes from a groupoid \(N\) with an action of \(\Gamma\). The sheaf of the connected components of \(F\) is constant. Hence \(\Gamma\) acts trivially on the set of components of \(N\), and \(N\) is the sum of groupoids \(N_p\) with an action of \(\Gamma\) that give the stacks \(F_p\). As \(F_p\) is a gerbe with band \(\Z/2\), so is \(N_p\), and its class in \(H^2(\Gamma,\Z/2)\) has the image \(b_p\) in \(H^2(\Q,\Z/2)\). But the group \(H^2(\Gamma,\Z/2)\) is finite, and there are infinitely many different \(b_p\).
\end{proof}

This stack becomes constant over a single quadratic extension, so it is not a finer covering that is missing. The data of descent consist of the characters that belong to the fields \(\Q(i,\sqrt p)\), and no finite extension of \(\Q\) contains all these fields.

\sourcecredit{Remark~\ref{rem:vi4-boolean-topos} and Counterexample~\ref{ce:vi4-not-ind-galois} are ours. For \(n=1\) and topoi that are not locally connected Dubuc \cite{Dubuc2008} obtains a fundamental pro-groupoid by restricting the notion of a covering, because not every locally constant sheaf comes from it. Kennison gives an example that shows that for \(n=1\) the assumption in~\textup{(a)} cannot be omitted \cite[Example~4.16]{Kennison1992}; see \cite[Remark~3.16]{Hoyois2018}.}

\subsection*{Classifying topoi}

A groupoid \(\mathcal{C}_1\) has a classifying topos: the morphisms from a topos \(T\) to the topos of functors \(\mathcal{C}_1\to\Set\) are the same thing as the functors from \(\Pi_1(T)\) to \(\mathcal{C}_1\), if \(T\) is locally connected and locally simply connected. For an \(n\)-groupoid \(\mathcal{C}_n\) the letter considers the following universal problem (scan~51): to represent, by a topos
\(\mathcal{B}\), the functor that associates with a topos \(T\) the category \(\tau_{\le1}\Map(\Pi_n(T),\mathcal{C}_n)\), the \(1\)-truncation being necessary because morphisms of topoi form only a \(1\)-category. Grothendieck already doubts representability when \(n=2\).

\begin{proposition}\label{prop:vi4-no-1-topos}
Let \(\mathcal{C}\) be a \(2\)-groupoid and \(x\in\mathcal{C}\) an object with \(\pi_2(\mathcal{C},x)\ne0\). There is no topos \(\mathcal{B}\) such that, functorially in the open subsets \(T\) of the circle, the category of morphisms of topoi \(T\to\mathcal{B}\) is equivalent to \(\tau_{\le1}\Map(\Pi_2(T),\mathcal{C})\).
\end{proposition}

\begin{proof}
Cover the circle \(S^1\) by two open arcs \(U\) and \(V\) whose intersection \(W\) consists of two arcs. Morphisms of topoi can be glued along open coverings, so that for every topos \(\mathcal{B}\)
\[
  \Hom(S^1,\mathcal{B})\longrightarrow\Hom(U,\mathcal{B})\times_{\Hom(W,\mathcal{B})}\Hom(V,\mathcal{B})
\]
is an equivalence, where the right side is the \(2\)-fiber product of categories. We show that the functor \(M(T)=\tau_{\le1}\Map(\Pi_2(T),\mathcal{C})\) does not have this property. Consider the constant map \(c\) at \(x\). Its automorphism group in \(M(U)\) and in \(M(V)\) is \(\pi=\pi_1(\mathcal{C},x)\). In \(M(W)\) it is \(\pi\times\pi\), and the two restriction maps
are the diagonal. So the automorphism group of \(c\) in the fiber product is \(\pi\). In \(M(S^1)\) it is the fundamental group at \(c\) of the free loop space of \(\mathcal{C}\), which is an extension of \(\pi\) by \(\pi_1(\Omega_x\mathcal{C})=\pi_2(\mathcal{C},x)\). The restriction to \(U\) sends this subgroup to the identity. So the map from \(M(S^1)\) to the fiber product is not faithful.
\end{proof}

\sourcecredit{The doubt is Grothendieck's (scan~51). The proof is ours.}

What fails is the truncation: the \(2\)-automorphisms over \(W\), which are thrown away, are needed for the gluing over the circle. Without truncation there is no such obstruction. Every \(n\)-groupoid \(\mathcal{C}\) has a classifying \(\infty\)-topos \(\cS_{/\mathcal{C}}\), and for a topos \(T\) that is locally of constant shape the space of morphisms from the \(\infty\)-topos of
stacks on \(T\) to \(\cS_{/\mathcal{C}}\) is \(\Map(\Pi(T),\mathcal{C})\) \cite[6.3.5.6, 6.3.5.7]{LurieHTT}.

On scan~47 the letter also asks for less: a topos, functorial in the commutative group \(\pi\), that has the homotopy type of \(K(\pi,n)\). This is easy. For a simplicial set \(K\) let \(\Delta/K\) be the category of its simplices. The topos of presheaves on \(\Delta/K\) has the homotopy type of the nerve of \(\Delta/K\), which is that of \(K\); see Section~\ref{sec:carpet} for the last assertion and
Chapter~\ref{ch:vi4-test-categories} for the first. One takes for \(K\) the simplicial abelian group that corresponds to the complex \(\pi[n]\). If \(X\) is an \(\infty\)-groupoid of type \(C\), one does not even need the nerve: the presheaves on the category of elements \(C/X\) form a topos that is functorial in \(X\) and has the homotopy type of \(X\) (Theorem~\ref{thm:vi4-elements-homotopy}, via \hyperlink{viaboundedinput}{bounded expansion}). The point of view of the later chapters of \emph{Pursuing Stacks} is already present in these examples: a homotopy type is represented by a topos of presheaves, without any universal property.

For \(n=1\) this is not the topos \(B_{\pi}\) of the sets with an action of \(\pi\), which the letter wants to generalize; it is a topos over \(B_{\pi}\) with the same homotopy type. One obtains \(B_{\pi}\) itself for \(n=1\) if one proceeds step by step, as scan~47 suggests. The nerve of \(\pi\) is a simplicial abelian group, \([m]\mapsto\pi^m\). Let \(\mathcal{K}_1(\pi)\) be the group \(\pi\), regarded as a category with one object. For \(n\ge2\) let \(\mathcal{K}_n(\pi)\) be the category of the pairs \(([m],x)\) with \([m]\in\Delta\) and \(x\in\mathcal{K}_{n-1}(\pi^m)\). An arrow \(([m],x)\to([m'],x')\) consists of a map \(\varphi\colon[m']\to[m]\) of \(\Delta\) and of an arrow \(\varphi^*x\to x'\) of \(\mathcal{K}_{n-1}(\pi^{m'})\). By Thomason's theorem \cite{Thomason1979} the nerve of \(\mathcal{K}_n(\pi)\) is the homotopy colimit of the spaces \(K(\pi^m,n-1)=K(\pi,n-1)^m\). This is the classifying space of \(K(\pi,n-1)\), hence \(K(\pi,n)\). So the topos of presheaves on \(\mathcal{K}_n(\pi)\) is functorial in \(\pi\), it has the homotopy type of \(K(\pi,n)\), and for \(n=1\) it is \(B_{\pi}\). For \(n=2\) it is the total topos \cite[Exposé~VI, 7.4]{SGA4} of the simplicial topos \([m]\mapsto B_{\pi^m}\). Its objects are the families of \(\pi^m\)-sets \(E_m\), \(m\ge0\), with maps \(E_{m'}\to E_m\) for the maps \([m']\to[m]\) of \(\Delta\), compatible with the homomorphisms \(\pi^m\to\pi^{m'}\).

\subsection*{The van Kampen theorem}

In the letter of 17~February 1975, Grothendieck passes from the problem of a classifying topos to that of amalgamated sums. He starts with the \(2\)-functor \(\Pi_1\) on locally \(1\)-connected topoi. He doubts that \(\Pi_2\) has the same behavior on sums and suggests testing the question on a space covered by two closed sets. Can one give a locally constant \(1\)-stack by giving one on each set and an equivalence on the intersection? He takes this for granted for coverings \cite[scans~51--52, and Ronald Brown's English translation on scans~124--125]{GrothCote134-2}. We consider stacks in groupoids as in Section~\ref{sec:vi4-breen-letters}.

\paragraph{Amalgamated sums of ordinary topoi.}\leavevmode\phantomsection\label{vi4-topos-sum}%
At height one the argument works for every bicategorical colimit for which the terms and the colimit have fundamental groupoids representing their shapes in degree \(\le1\). Indeed, test the colimit by maps into the classifying topos of any groupoid \(C\). For \(C=BG\), a geometric morphism to \(\Set^G\) gives a right \(G\)-torsor by inverse image of the left regular \(G\)-set with its right translations \cite[IV, 2.3 and Exercise~5.9]{SGA4}. Conversely a torsor \(P\) gives the inverse image \(S\mapsto P\times^G S\). Locally upon trivializing \(P\) this is the underlying set made constant, so it preserves colimits and finite limits. Its right adjoint takes \(Y\) to \(\Hom(P,Y)\) with the left action by precomposition. The constructions are inverse since every \(G\)-set is the corresponding quotient of copies of the regular \(G\)-set. Transformations correspond to equivariant maps of torsors, necessarily invertible. For arbitrary \(C\) one first partitions the terminal object according to the components of \(C\), then applies this description on each part. Thus the groupoid of morphisms is the groupoid of sections of the constant \(1\)-stack \(C\), namely \(\Map(\Pi_1(T),C)\). The universal property now gives the assertion.

For a related descent theorem see Bunge and Lack \cite[Lemmas~5.3--5.4 and Theorem~5.6]{BungeLack2003}. For a pushout of topoi over the base topos, they assume the map from the sum of the two pieces to be a locally connected surjection. A splitting object for a locally constant sheaf upstairs goes by the left adjoint of inverse image to a splitting object downstairs, by Frobenius reciprocity. Surjectivity ensures that it still covers. They thus obtain a pullback of categories of locally constant objects. Theorem~6.3 gives the comparison of fundamental groupoid topoi under the additional local connectedness and simple connectedness assumptions there.

At height two take the diagram of ordinary topoi
\[
           \Set \longleftarrow \Set^{\Z} \longrightarrow \Set .
\]
This is the case \(H=\Z\), \(G=K=1\) of the calculation by GPT-6 Astra in \cite[Chapter~8, ``Ordinary group topoi and the homotopy pushout'', Theorem~8.68, pp.~468--469]{TomeIA}. For any discrete group \(H\), the regular \(H\)-set covers the terminal object of \(\Set^H\), and the slice over it is equivalent to \(\Set\) by taking the fiber over \(1\). Its shape is \(BH\), since sections of a constant space \(E\) are the limit of \(E\) over \(BH\), or \(\Map(BH,E)\).

The bicategorical pushout is \(\Set\). In fact a cocone into a topos \(X\) is a pair of points of \(X\) together with an isomorphism between their inverse images equipped with trivial \(\Z\)-actions. This amounts to a single point, also on arrows, since a map on one side determines the map on the other by transport. But the pushout of the \(2\)-types is
\[
          \tau_{\le2}(*\cup^h_{B\Z}*)\simeq
          \tau_{\le2}S^2\simeq B^2\Z .
\]
Here the homotopy pushout suspends the circle and the \(2\)-truncation is left adjoint to inclusion. Thus the comparison to the \(2\)-type of the ordinary pushout kills a copy of \(\Z\) in degree two.

One can see the missing gluing data with \(1\)-stacks. Take \(B\Z\) on each point. Over \(\Set^{\Z}\) both restrictions are the constant diagram at \(B\Z\) indexed by \(B\Z\). An equivalence between these diagrams can have the identity functor as its value at the sole object, with the generator acting on that functor by the natural automorphism \(m\in\Z\). For the \(k\)-th power take \(km\), which gives precisely the composition law. A change of trivialization on either point can only carry a nonzero automorphism to a nonzero one. A modification at the object acts by conjugation and leaves \(m\) unchanged. Hence \(m\ne0\) cannot be obtained by restriction from the pushout, where the comparison is constant.

\paragraph{A closed covering of a space.}
Here the intersection comes with its actual inclusions. First drop local constancy and retain the whole category of stacks.

\begin{theorem}\label{thm:vi4-closed-gluing}
Let \(T\) be a topological space, the union of two closed subspaces \(T_1\) and \(T_2\), and let \(T_{12}=T_1\cap T_2\). For every \(n\ge0\) the restrictions define an equivalence between the \(\infty\)-category of \(n\)-stacks on \(T\) and the fiber product of those on \(T_1\) and on \(T_2\) over that on \(T_{12}\). If \(T_{12}\) is locally contractible, then an \(n\)-stack on \(T\) is locally constant if and only if its restrictions to
\(T_1\) and \(T_2\) are locally constant.
\end{theorem}

\begin{proof}
Let \(i_1,i_2,i_{12}\) be the inclusions. To \(n\)-stacks \(F_1\) on \(T_1\) and \(F_2\) on \(T_2\) with an equivalence \(F_1|_{T_{12}}\simeq F_2|_{T_{12}}=:F_{12}\) associate the \(n\)-stack
\[
  F=i_{1*}F_1\times_{i_{12*}F_{12}}i_{2*}F_2 .
\]
This functor is right adjoint to the restriction. Equivalences of \(n\)-stacks can be checked on the stalks, and the stalks commute with finite limits. For a closed inclusion \(i\) the stalk of \(i_*G\) at \(t\) is \(G_t\) if \(t\) belongs to the closed subspace, and a point if it does not. Therefore \(F_t=F_{1,t}\) for \(t\in T_1\smallsetminus T_2\), \(F_t=F_{2,t}\) for \(t\in T_2\smallsetminus T_1\), and
\(F_t=F_{1,t}\times_{F_{12,t}}F_{2,t}\simeq F_{1,t}\simeq F_{2,t}\) for \(t\in T_{12}\). It follows that the unit and the counit of the adjunction are equivalences.

For local constancy it suffices to consider \(t\in T_{12}\). Trivialize the two restrictions on \(U\cap T_i\), for one open neighborhood \(U\) of \(t\) in \(T\), with values \(E_i\). Put \(W=U\cap T_{12}\). We need only the following form of local contractibility. Some open neighborhood \(V\) of \(t\) in \(W\) has inclusion in \(W\) homotopic to a constant map. The equivalence on \(W\) between the constant stacks with values \(E_i\) then restricts on \(V\) to a constant equivalence up to homotopy. Indeed, pull it back along the homotopy. Both objects come from \(V\) and pullback along \(V\times[0,1]\to V\) is fully faithful \cite[Lemma~A.2.9 and Variant~A.2.10]{LurieHA}. Thus the two ends give homotopic equivalences. At the constant end the equivalence comes from one between \(E_1\) and \(E_2\).

Shrink \(U\) so that its trace on \(T_{12}\) lies in \(V\). The gluing data now agree, up to equivalence, with those of the constant stack of value \(E_1\). The first part identifies the glued stack with it. For \(n=0\) and finite fibers, no condition on the intersection is needed. The image of each element of \(E_1\) is constant on some neighborhood of \(t\) in \(W\). Intersect these finitely many neighborhoods and finish as before.
\end{proof}

\sourcecredit{The stalk argument for sheaves of sets is classical. The extension to \(n\)-stacks, the local criterion and the permutation example below are due here to Claude Opus 5.6. The proof using a homotopy of the inclusion allows the smaller neighborhood to be contractible in the larger one.}

\begin{remark}\label{rem:vi4-earring}
For an infinite fiber the neighborhoods need not have an open intersection. Take the Hawaiian earring \(T\), the union of the circles \(C_k\) in the plane with centers \((1/(2k),0)\) and radii \(1/(2k)\), \(k\ge1\). Put \(T_1=T\cap\{y\ge0\}\) and \(T_2=T\cap\{y\le0\}\). Trivialize a sheaf of \emph{sets} with fiber \(\Z\) on each half. Glue by the identity at the origin and by the transposition of \(k\) and \(-k\) at \((1/k,0)\), fixing the other integers. This gives an isomorphism of sheaves on the intersection. Each fixed integer has a locally constant image since it moves at most once, and the same holds for the inverse. The sets carry no group structure in this argument.

On \(C_k\) transport around the two arcs gives exactly that transposition. Every neighborhood of the origin contains some whole \(C_k\), so the glued sheaf is never constant near the origin. This also answers the question for \(1\)-stacks on arbitrary closed covers, since sets are discrete groupoids and taking components preserves local constancy.

The singular homotopy types also fail to give the expected pushout. Both halves contract by moving along each arc to the origin at constant angular speed for that arc. Continuity at the common endpoint follows because the diameters tend to zero. The intersection is a convergent sequence with its limit. Each singular simplex there is constant. The homotopy pushout is therefore a graph with two vertices and countably many edges between them. Its fundamental group is countable. In \(T\), run around \(C_k\) either once or zero times during \([1-2^{1-k},1-2^{-k}]\), ending at the origin at time one. The shrinking diameters give continuity, and retracting onto any one circle recovers the corresponding choice by its winding number. This gives uncountably many classes, as in \cite[Example~1.25]{Hatcher2002}. See also Morgan and Morrison \cite[pp.~562--563]{MorganMorrison1986} for the distinction between the two topologies on the union of circles.
\end{remark}

\begin{corollary}\label{cor:vi4-van-kampen}
Let \(T\) be a CW complex and \(T_1,T_2\) subcomplexes with union \(T\). For every \(n\) the \(n\)-groupoid \(\Pi_n(T)\) is the amalgamated sum of \(\Pi_n(T_1)\) and \(\Pi_n(T_2)\) along \(\Pi_n(T_1\cap T_2)\) in the \((n+1)\)-category of \(n\)-groupoids.
\end{corollary}

\begin{proof}
For an \(n\)-groupoid \(E\) the space \(\Map(\Pi_n(T),E)\) is the space of sections of the constant \(n\)-stack with value \(E\), by Section~\ref{sec:vi4-locally-constant}. This applies also to both pieces and their intersection, since subcomplexes are CW complexes. Theorem~\ref{thm:vi4-closed-gluing} identifies the section space with the fiber product of the three corresponding spaces, by taking maps from the terminal stack. This is the universal property of the sum.
\end{proof}

\sourcecredit{For the fundamental groupoid see Brown \cite[Theorem~3.4 and \S5]{Brown1967}. His proof subdivides paths and homotopies when the interiors cover. For two open sets see Simpson \cite[\S9, Theorem~9.1]{SimpsonSVK}, who works with Tamsamani's groupoids. Simpson forms the pushout of the \(n\)-precategories, then shows that the passage to the associated \(n\)-category preserves its realization through degree \(n\) and gives an \(n\)-groupoid.}

More generally Lurie \cite[Theorem~A.3.1]{LurieHA} takes a diagram of open sets for which, at every point, the full subcategory of indices of opens containing that point has weakly contractible nerve. The singular complex of the space is the homotopy colimit of those of the opens. Truncation then gives the corresponding colimit of \(n\)-types. To apply this to the closed subcomplexes use the double mapping cylinder
\[
  D=T_1\cup_{T_{12}\times\{0\}}(T_{12}\times[0,1])
       \cup_{T_{12}\times\{1\}}T_2 .
\]
Cut off the part at height \(\ge2/3\) for one open set and the part at height \(\le1/3\) for the other, giving the end spaces heights zero and one. The pieces retract to \(T_1,T_2\) and the overlap to \(T_{12}\). The collapse \(D\to T\) is a homotopy equivalence. Move the two ends of each cylinder segment to its midpoint, extending the motion on each \(T_i\) by the homotopy extension property of the subcomplex \(T_{12}\). Together with linear contraction on each segment this gives a homotopy on \(D\) ending at a map factoring through \(T\). After collapse it factors through \(T\) throughout, giving the other inverse homotopy.

For the two hemispheres of \(S^2\) the sum of the \(2\)-types is thus \(B^2\Z\), as in the \hyperref[vi4-topos-sum]{calculation with group topoi}. The ordinary pushout of two points over \(B\Z\) in strict \(2\)-groupoids with strict functors would give just a point. Passing to the homotopy category before forming the sum would also give a point. The homotopy relating the two restrictions is part of the gluing.

\paragraph{The higher van Kampen theorems at Bangor.}
In \S7 of the \emph{Esquisse}, Grothendieck relates his renewed interest in this problem to the stratifications of modular multiplicities and to work at Bangor \cite[scans~48 and~124, p.~45]{GrothCote119}. See the \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf#page=33}{translation by Schneps and Lochak, p.~269}. Ronald Brown's comments of November 1982 distinguish the colimit theorem of Brown and Higgins from their equivalence between \(\infty\)-groupoids and crossed complexes \cite[scan~119, items (b) and (d)]{GrothCote134-2}. Compare \cite{BrownHiggins1981} with \cite[Theorems~B and C, Corollary~5.2]{BrownHiggins1981Colimit}.

In the latter work the fundamental crossed complex uses a filtration. For a cover by subcomplexes with the skeletal filtrations the crossed complexes of the pieces are glued along those of the intersections by an ordinary coequalizer. In the proof for covers by interiors one must bring the subdivided cubes back into the filtration. The connectivity hypotheses allow the adjustments dimension by dimension. To see the effect of keeping the filtration, give the equator one vertex and one edge and attach the two disks. For each disk the boundary map
\(\pi_2(D^2,S^1)\to\pi_1(S^1)\) is an isomorphism. For the union, the exact sequence of the pair gives
\[
       0\longrightarrow\Z\longrightarrow\pi_2(S^2,S^1)
               \xrightarrow{\partial}\Z\longrightarrow 0 ,
\]
since \(\pi_2(S^1)=0\) and \(\pi_1(S^2)=0\). The kernel records the sphere. The disk with its equatorial skeleton carries more information here than its absolute homotopy type.

A marginal note on scan~121 mentions Brown and Loday for \(2\)-cat-groups. In their published theorem \cite[\S\S5.1--5.4]{BrownLoday1987} one starts with a cube of based spaces. Open sets covering the terminal vertex and containing the base point give cubes by inverse image. For each nonempty finite family of these opens the cube over their intersection must be connected, including the spaces obtained by taking successive homotopy fibers. The conclusion computes the fundamental \(\mathrm{cat}^n\)-group by a colimit in those groups. Here \(n\) counts the directions of the cube. One direction gives crossed modules, two give crossed squares. See Section~\ref{sec:vi5-cubical} for the application to \(\pi_3\) of a suspension.
\section{Base change and theorems of Lefschetz type}\label{sec:vi4-lefschetz}

Why should one want a theory of \(n\)-stacks in algebraic geometry? The first letter answers with the theorems of Lefschetz type in étale cohomology (scans~41 to~43). In Michèle Raynaud's theorems on the fundamental group of a hyperplane section the most natural statements concern \(1\)-stacks, and the proofs use the base change theorems for them. Grothendieck proposes to treat base change in étale cohomology, Lefschetz theorems and depth in a common setting of \(n\)-stacks. He would test the theory on theorems that are difficult even for sheaves of abelian groups.

For a fixed comparison we can pass from \(1\)-stacks and abelian sheaves to \(n\)-stacks by induction on the tower of truncations. This gives bounds in terms of depth. For generic base change we must also control how the open set varies with the coefficients. We do this below for a fixed stack with constructible homotopy sheaves.

\begin{definition}\label{def:vi4-coefficient-class}
Let \(X\) be a topos and let \(\mathcal{A}\) be a class of abelian sheaves on \(X\). We say that an \(n\)-stack \(F\) on \(X\) has \emph{higher homotopy in \(\mathcal{A}\)} if, for \(2\le i\le n\) and every section \(s\) of \(\tau_{\le i-1}F\), the abelian sheaf \(\pi_i(F)_s\) belongs to \(\mathcal{A}\).
\end{definition}

\begin{theorem}\label{thm:vi4-devissage-range}
Let \(g\colon X_0\to X\) be a morphism of topoi, \(\mathcal{A}\) a class of abelian sheaves on \(X\), and \(d\ge0\) an integer or \(d=\infty\). Suppose that for every \(A\in\mathcal{A}\) the maps
\[
  H^i(X,A)\longrightarrow H^i(X_0,g^*A)
\]
are bijective for \(i<d\) and injective for \(i=d\). Let \(n\ge1\), and let \(F\) be an \(n\)-stack with higher homotopy in \(\mathcal{A}\). Suppose that \(\Gamma(X,\tau_{\le1}F)\to\Gamma(X_0,g^*\tau_{\le1}F)\) is faithful if \(d=0\), fully faithful if \(d=1\), and an equivalence if \(d\ge2\). Then the homotopy fibers of
\[
  \Gamma(X,F)\longrightarrow\Gamma(X_0,g^*F)
\]
are \((n-d-1)\)-truncated. In particular, the map is an equivalence if \(n<d\), and it is fully faithful if \(n=d\).
\end{theorem}

\sourcecredit{For \(d=\infty\) and étale sheaves on schemes the reduction to \(1\)-stacks and to abelian sheaves is \cite[Proposition~2.15, Corollary~2.22]{HaineHolzschuhWolf2024}; Chough's proof of the proper base change theorem uses an induction of the same kind \cite[Section~4]{Chough2022}. For \(n=1\) compare the restrictions of torsors in \cite[Exposé~XIV, 1.1--1.4]{SGA2}. The form with a range of degrees is ours.}

Here a map of spaces is called faithful if its fibers are \(0\)-truncated, and fully faithful if its fibers are \((-1)\)-truncated; for \(1\)-groupoids these are the usual notions. For \(m\le-2\) an \(m\)-truncated space is a contractible space.

\begin{proof}
We argue by induction on \(n\). For \(n=1\) the assertion is the hypothesis on \(\tau_{\le1}F=F\). Let \(n\ge2\), and assume the assertion for \(F'=\tau_{\le n-1}F\). So the fibers of \(\Gamma(X,F')\to\Gamma(X_0,g^*F')\) are \((n-d-2)\)-truncated. Let \(s\) be a section of \(F'\) on \(X\), let \(A\in\mathcal{A}\) be the band of the gerbe \(F_s\) of
Proposition~\ref{prop:vi4-postnikov-sections}, and consider
\[
  \rho_s\colon\Gamma(X,F_s)\longrightarrow\Gamma(X_0,g^*F_s).
\]
We show that the fibers of \(\rho_s\) are \((n-d-1)\)-truncated. If \(\Gamma(X,F_s)\) is empty, then \(F_s\) has a non-zero class in \(H^{n+1}(X,A)\). In the case \(n<d\) its image in \(H^{n+1}(X_0,g^*A)\) is not zero, because \(n+1\le d\). So \(\Gamma(X_0,g^*F_s)\) is empty too, and \(\rho_s\) is an equivalence. In the case \(n\ge d\) the fibers of \(\rho_s\) are empty,
hence \((n-d-1)\)-truncated, because \(n-d-1\ge-1\).

If \(\Gamma(X,F_s)\) is not empty, choose a section and identify \(\rho_s\) with the map of commutative group objects \(\Gamma(X,K(A,n))\to\Gamma(X_0,K(g^*A,n))\). Every fiber of \(\rho_s\) is empty or equivalent to the fiber \(\Phi\) over the zero section. The exact sequence
\[
  H^{n-j-1}(X,A)\to H^{n-j-1}(X_0,g^*A)\to\pi_j(\Phi)\to H^{n-j}(X,A)\to H^{n-j}(X_0,g^*A)
\]
shows that \(\pi_j(\Phi)=0\) if \(n-j\le d\), that is, for \(j\ge n-d\). So \(\Phi\) is \((n-d-1)\)-truncated. If \(n<d\), then \(\Phi\) is contractible, and no fiber is empty, because \(H^n(X,A)\to H^n(X_0,g^*A)\) is surjective.

The fiber of \(\Gamma(X,F)\to\Gamma(X_0,g^*F)\) over a point maps to the fiber of \(\Gamma(X,F')\to\Gamma(X_0,g^*F')\) over its image. The base is \((n-d-2)\)-truncated, and the fibers of this map are fibers of maps \(\rho_s\), hence \((n-d-1)\)-truncated. So the total space is \((n-d-1)\)-truncated. If \(n<d\) the base and the fibers are contractible, and so is the total space.
\end{proof}

\phantomsection\label{vi4-depth-range}For an open immersion with closed complement \(Y\), the theorem compares global sections for one map. Depth along \(Y\) asks for the comparison after \emph{every} étale base change on \(X\). For the stack of torsors under a sheaf of groups the three tests at \(d=0,1,2\) then give precisely the conditions of depth at least \(1,2,3\) in \cite[Exposé~XIV, 1.1--1.4]{SGA2}. Restriction on torsors is respectively faithful, fully faithful or an equivalence. Michèle Raynaud gives the same tests for a stack of groupoids \cite[Chapitre~V, 2.1--2.4]{MRaynaud1975}.

Compare point~4 on scan~28 of cote~135 \cite{GrothCote135} and the reference to Artin and Mazur in \cite[Exposé~XIV, 1.6\,f)]{SGA2}. At depth zero there is no condition. The fibers of any map between \(n\)-truncated section spaces are already \(n\)-truncated. For depth \(i=d+1\), apply the theorem on each étale \(X'\to X\), with its own sections of the lower truncations and their bands. The fibers are then \((n-i)\)-truncated. At \(i=n+1\) this gives full faithfulness, and at \(i=n+2\) equivalence. The additional degree enters because the obstruction to lifting the last section lies in \(H^{n+1}\). These are sufficient tests for the comparison.

\begin{corollary}\label{cor:vi4-proper-base-change}
Let \(S\) be the spectrum of a strictly henselian local ring, \(X\) a proper \(S\)-scheme and \(X_0\) its closed fiber. Let \(F\) be an \(n\)-stack on the étale site of \(X\) for which \(\tau_{\le1}F\) is a filtered colimit of coherent \(1\)-stacks and the sheaves \(\pi_i(F)_s\), \(i\ge2\), are torsion sheaves. Then
\(\Gamma(X,F)\to\Gamma(X_0,F|_{X_0})\) is an equivalence.
\end{corollary}

\begin{proof}
For abelian torsion sheaves \(A\) and all \(i\) the maps \(H^i(X,A)\to H^i(X_0,A)\) are bijective by the proper base change theorem \cite[Exposé~XII, 5.5]{SGA4XII}. For \(\tau_{\le1}F\) we use the non-commutative form of the theorem \cite[Theorem~1.2, Remark~1.6]{Chough2022}. So Theorem~\ref{thm:vi4-devissage-range} applies with \(d=\infty\).
\end{proof}

\sourcecredit{For the \(1\)-truncation we used Chough's theorem for a filtered colimit of coherent objects with a fixed truncation bound \cite[Theorem~1.2 and Remark~1.6]{Chough2022}. For the rest we used the torsion hypothesis on the bands at the successive sections. This proof requires no presentation of \(F\) itself as such a colimit.}

The distinction between coefficients in this proof has consequences. In Definition~\ref{def:vi4-coefficient-class} the sections \(s\) are global. To see the effect of this convention, take \(X=S\) the spectrum of a strictly henselian discrete valuation ring and let \(V\) be its generic open. Use the identity for the proper map and put
\[
           F=1\amalg\bigl(V\times K(\underline{\Z},2)\bigr).
\]
Its \(1\)-truncation is represented by \(S\amalg V\), a quasi-compact quasi-separated étale scheme over \(S\), hence is coherent. Indeed the slice is the étale topos of that scheme \cite[Definition~3.3.1 and Proposition~3.7.3]{BGH2020}. Since \(S\) is connected and \(V\ne S\), a global section must choose the first summand. Its band is zero. But the second component at a geometric generic point has second homotopy group \(\Z\). This precludes a filtered presentation by truncated coherent objects. Pullback to the point preserves coherence and truncated coherent spaces have finite homotopy groups \cite[Example~3.7.5 and Corollary~8.4.9\textup{(3)}]{BGH2020}. Each based class in a filtered colimit of these spaces comes from a finite stage, hence has finite order. Both section spaces in the corollary are nevertheless contractible.

\sourcecredit{The example over a discrete valuation ring is due to Codex (OpenAI GPT-6.3 Astra, Ultra).}

\smallskip
\noindent\emph{The two base change theorems in Giraud.}
Consider an étale \(1\)-stack \(C\) on \(X\), a morphism \(f\colon X\to S\) and a change of base \(g\colon S'\to S\). Write \(f'\) and \(g'\) for the projections of \(X'=X\times_S S'\) to \(S'\) and \(X\), respectively. The comparison in question is
\[
             g^* f_* C \longrightarrow f'_* (g')^* C .
\]
Giraud attributes the two non-commutative theorems in \cite[VII, \S~2, pp.~377--391]{Giraud1971} to Artin and Grothendieck. For \(f\) proper and \(S\) locally noetherian the comparison is an equivalence for every \(g\) if the automorphism sheaves are ind-finite. For \(f\) quasi-compact and quasi-separated and \(g\) smooth it is an equivalence if these groups are ind-\(L\)-finite, where \(L\) consists of the primes invertible on \(S\). This means that each geometric stalk is the directed union of finite subgroups whose orders have prime divisors in \(L\). The smooth theorem allows more generally a prosmooth map on the strict localizations \cite[VII, 2.1.1--2.1.2 and 2.2.1--2.2.2]{Giraud1971}.

Both arguments pass to strict localizations. In the smooth case one uses universal \(1\)-asphericity there. In the proper case one compares sections over a henselian pair. The comparison for finite constant groups on finite covers and that for sheaves of sets enter separately. In the reduction for a gerbe on an integral scheme, one passes to an integral surjection. Over a dense open, the gerbe upstairs becomes a stack of torsors. The argument combines descent with noetherian induction \cite[VII, 2.1.3--2.1.5, 2.2.3--2.2.4 and 2.2.11--2.2.15]{Giraud1971}.

Laszlo and Moreau remove the noetherian hypothesis for the proper comparison \cite[Exposé~XX, Proposition~6.3.2 and Théorème~7.1, pp.~519--520, 524]{LaszloMoreau2014}. Over a henselian local base the comparison with the closed fiber for sheaves of sets gives full faithfulness by applying it to the sheaves of isomorphisms. Their criterion reduces essential surjectivity to torsors under finite constant groups on schemes finite over \(X\). These are still proper over the base, so \cite[Exposé~XII, 5.5\,\textup{(ii)}]{SGA4XII} applies. Theorem~2.1.2 in the same exposé of Laszlo and Moreau concerns a different comparison, with the completion of a henselian pair.

For a cartesian square of quasi-compact quasi-separated schemes Haine, Holzschuh and Wolf prove both comparisons for higher stacks \cite[Definitions~1.6, 1.8--1.9 and Corollaries~2.30--2.31]{HaineHolzschuhWolf2024}. Take all primes in the proper case and \(L\) as above in the smooth case. They allow \(g\) in the latter case to be a cofiltered limit of smooth maps to \(S\) with affine transition maps. In both results their coefficients are truncated sheaves of spaces which are filtered colimits of constructible ones for the indicated primes. On each stratum of a finite stratification by quasi-compact quasi-separated locally closed subschemes, such a constructible sheaf becomes constant on the members of a cover by finitely many étale maps. The values have finitely many components and finite homotopy groups, zero in high degrees, with orders divisible only by the indicated primes. The proof passes from the comparisons for stacks of groupoids and for abelian sheaves to the higher ones by the obstruction calculation above \cite[Proposition~2.15 and Corollary~2.25]{HaineHolzschuhWolf2024}.

For comparison over a henselian pair \((A,I)\), take \(X\) proper over \(A\) and \(i\colon Z=X\times_{\Spec A}\Spec(A/I)\hookrightarrow X\). For every torsion sheaf of spaces \(F\) in the sense just described, restriction gives an equivalence
\[
 \Gamma_{\textnormal{ét}}(X,F)\longrightarrow
 \Gamma_{\textnormal{ét}}(Z,i^*F).
\]
This is \cite[Corollary~2.34]{HaineHolzschuhWolf2024}. Both schemes are quasi-compact and quasi-separated. By their Corollary~2.22 it suffices to compare sections for \(1\)-truncated coefficients and all cohomology groups for abelian torsion coefficients. These are the inputs they take from Gabber \cite[\S5, Corollary~1]{Gabber1994Affine}. No finite generation of \(I\) is needed here.

Take for \(F\) the constant sheaf associated to a space \(K\) with finitely many components and finite homotopy groups, vanishing in high degrees. The displayed map compares the mapping spaces from the two profinite \'etale homotopy types into \(K\), naturally in \(K\). Such targets determine a pro-object in finite homotopy types, so \(Z\to X\) induces an equivalence on profinite \'etale homotopy types. This is the second assertion of the same corollary. GPT-6 Astra \cite[Theorem~8.65]{Astra66Homotopy} relates this comparison to Grothendieck's problem~15 \cite[scan~3]{GrothCote66}. The problem also asks for homotopy groups with infinitesimal parts. The profinite assertion by itself says nothing about such parts. See Section~\ref{sec:vi4-sch-stacks} for the separate question about coefficients over a field.

\smallskip
\noindent\phantomsection\label{vi4-generic-base}\emph{The third theorem.}
On scan~42 Grothendieck asks, with some hesitation, whether Giraud also treated generic cohomological properness. The quantifiers here are different. Given \(f\colon X\to S\) of finite type with \(S\) integral and a coefficient stack on \(X\), find \emph{one} non-empty open \(U\subset S\) over which the comparison holds for \emph{every} change of base \(S'\to U\).

For constructible sheaves of sets Michèle Raynaud proves this in \cite[Exposé~XIII, Théorème~3.1, 1\,b)]{SGA1} for schemes of finite presentation over an irreducible base. Her assertion 2\,b) for \(1\)-stacks assumes also local noetherianity of the base, strong resolution of singularities over an algebraic closure of its function field through the dimension of the generic fiber, and constructibility conditions on the stack and its sheaves of morphisms, with the restriction to \(L\) on automorphisms.

For \(S\) noetherian, Orgogozo proves the following without the resolution hypothesis \cite[pp.~125--128, Théorème~2.2\,b)]{Orgogozo2003}. Let both \(X\) and \(Y\) be of finite type over \(S\) and let \(f\colon X\to Y\) be an \(S\)-morphism. Suppose that \(\pi_0 C\), the sheaf of isomorphism classes, and the automorphism sheaves of local objects are constructible and that the latter are ind-\(L\)-finite. On some dense open \(U\subset S\), \(f_{U*}(C|_{X_U})\) is constructible and its formation commutes with every change of base on \(U\). Part~a) gives a common open for constant finite sets and for stacks of torsors under constant finite groups of order invertible on \(U\). Orgogozo refers to Raynaud for the reduction of part~b) to part~a). In his proof of part~a) for separated maps with \(Y\) separated, Gabber's descent theorem for a proper hypercover uses objects, isomorphisms and the cocycle condition, hence just levels \(0,1,2\). After shrinking and a universal homeomorphism of the base, de Jong's alterations give a compactification with a truncated proper hypercover, smooth over the new base, with relative normal crossings boundary \cite[Proposition~2.5, Lemme~2.6 and proof of Théorème~2.2]{Orgogozo2003}.

Here it matters when one invokes proper base change. Follow Orgogozo's correction \cite[\S~1]{Orgogozo2007Erratum} to \cite[pp.~131--132]{Orgogozo2003}. Write \(f=pj\) with \(j\colon X\hookrightarrow Z\) open and \(p\colon Z\to Y\) proper. Denote the truncated hypercovers by \(\epsilon_X\) and \(\epsilon_Z\) and the open immersions between them by \(j_\bullet\). Descent first replaces the coefficient by \(\epsilon_{X*}\epsilon_X^*C\). Pass the change of base through \(p_*\) by properness. Now use
\[
                   j_*\epsilon_{X*}=\epsilon_{Z*}j_{\bullet*}
\]
and proper base change for the compactified hypercover. This leaves the comparison for \(j_\bullet\) level by level. It holds by relative normal crossings and tameness \cite[Exposé~XIII, Théorème~2.4]{SGA1}. Recompose and apply descent after base change.

\smallskip
\noindent\emph{Why the components matter.}
In VII, 2.2.1 Giraud expressly leaves the sheaf of isomorphism classes out of the finiteness conditions for the proper comparison. The letter mentions constructibility of the automorphism sheaves in the generic case. If one imposes only this last condition and the restriction on primes, even a sheaf of sets with at most two elements in every stalk can fail the generic comparison.

Indeed, take the projection \(f\colon X=\mathbb A^1_S\to S=\mathbb A^1_k\) over an algebraically closed field \(k\) of characteristic zero, with coordinate \(t\) on \(S\) and \(z\) in the fiber. On the small étale site take the sheaf of abelian groups
\[
       F=\bigoplus_{a\in k}i_{a*}\underline{\mathbf F}_2,
       \qquad i_a\colon Z_a=V\big((t-a)z-1\big)\hookrightarrow X ,
\]
regarded as a discrete stack. All its automorphism groups are trivial. The curves are closed and pairwise disjoint, and the projection identifies \(Z_a\) with \(D(t-a)\). Thus at any geometric point at most one summand has a non-zero stalk, since stalks commute with direct sums. The generic stalk is zero but the non-zero locus contains every closed point with \(z\ne0\). Hence \(\pi_0F=F\) is not constructible \cite[Exposé~IX, 2.3--2.4]{SGA4}.

The constant section \(1\) on \(Z_a\) gives a section of \(F\) on \(X\). Its germ in \((f_*F)_{\bar a}\) is non-zero. Indeed every pointed étale neighborhood of \(a\) has open image meeting \(D(t-a)\), so even after restricting to this neighborhood and projecting to the \(a\)-summand we still see \(1\). Yet \(Z_a\) misses the whole fiber \(X_{\bar a}\). The map
\[
            (f_*F)_{\bar a}\longrightarrow
               \Gamma(X_{\bar a},F|_{X_{\bar a}})
\]
therefore fails to be injective. Every non-empty open of \(S\) contains such a point \(a\).

\smallskip
\noindent\phantomsection\label{vi4-common-open}\emph{One open for a fixed \(n\)-stack.}
We give the deduction for the morphism in the letter. Let \(S\) be integral noetherian and let \(f\colon X\to S\) be of finite type. Fix \(n\ge1\) and an étale \(n\)-stack \(F\) on \(X\). Suppose \(\pi_0 F\) constructible. For every étale \(V\to X\) of finite type and \(x\in F(V)\), suppose the sheaves \(\pi_j(F,x)\) on \(V\), \(1\le j\le n\), constructible with finite stalks of orders invertible on \(S\). Then, after restriction to one non-empty open \(U\subset S\),
\[
                g^* f_* F \longrightarrow f'_* (g')^* F
\]
is an equivalence for every \(g\colon S'\to U\), with the projections as above.

The difficulty with applying Theorem~\ref{thm:vi4-devissage-range} separately to the fibers is that the band changes with the section. We shall keep track of just enough finiteness to apply the generic theorem for abelian sheaves only finitely often. We prove at the same time that after shrinking there are finitely many étale maps \(T_i\to U\) of finite type and sections \(s_i\) of \(f_*F\) on \(T_i\) such that
\[
                        \coprod_i T_i\longrightarrow f_*F
\]
is surjective on the sheaves of components. Thus every local section is locally equivalent to one of these after pullback. This assertion persists under inverse image. The family can be empty if there are no components.

For \(n=1\) both claims follow from Orgogozo's theorem with \(Y=S\). Indeed \(\pi_0(f_*F)\) becomes finite locally constant after shrinking \cite[Exposé~IX, 2.4\,\textup{(v)}]{SGA4}. On an étale cover we can list its elements and then lift them locally to objects of the stack. We can take all the neighborhoods of finite type, and finite subcovers suffice by quasi-compactness.

Let \(n\ge2\) and put \(B=\tau_{\le n-1}F\). A local section of \(B\) lifts étale locally to \(F\). Hence \(B\) satisfies the same hypotheses in its degrees. Here and below constructibility can be tested on an étale cover. Indeed on each irreducible closed subset one can take a neighborhood of its generic point upstairs where the sheaf is finite locally constant, and use the open image of this neighborhood and \cite[Exposé~IX, 2.4\,\textup{(v)}]{SGA4}. By induction we have base change for \(f_*B\) and finitely many representatives \(s_i\) over \(T_i\). View \(s_i\) as a section of \(B\) on \(X_i=X\times_S T_i\) and write \(f_i\colon X_i\to T_i\). The lifts form an \(n\)-gerbe \(G_i\) there. Its band \(A_i\) is constructible and killed by an integer invertible on \(S\). Indeed locally it is the top homotopy sheaf at a lift. A cover by finitely many étale maps and finite stratifications give a common multiple of the stalk orders.

The fiber of \(f_*F\) over \(s_i\), taken on \(T_i\), is \(f_{i*}G_i\), since restriction to an étale object commutes with direct image and direct image preserves limits. By the classification of banded gerbes \cite[Theorem~7.2.2.26]{LurieHTT}, \cite[Theorem~1.15]{HaineHolzschuhWolf2024}, we have a homotopy pullback
\[
          f_{i*}G_i \simeq
          *\mathbin{\times}_{\,f_{i*}K(A_i,n+1)} * .
\]
The two maps correspond to the class of \(G_i\) and to zero. This description is preserved by inverse image, which preserves finite limits and Eilenberg--Mac Lane objects. At zero the homotopy sheaves of the middle object, including its sheaf of components, are
\[
           \pi_j f_{i*}K(A_i,n+1)=R^{n+1-j}f_{i*}A_i
                \qquad(0\le j\le n+1).
\]
Indeed on an étale \(V\to T_i\) the homotopy groups at zero of the section space are the cohomology groups of \(X_i\times_{T_i} V\) in these degrees. Sheafifying gives the formula, compatibly with the comparison maps. Translation takes care of all other base points.

Apply Deligne's generic finiteness and base change theorem \cite[\emph{Théorèmes de finitude}, 1.9 and 2.1--2.8]{SGA4half} to each \(f_i,A_i\), with coefficients in the integers modulo the chosen annihilator. On a dense open of each \(T_i\) the displayed higher direct images are constructible and commute with every change of base. We may make them finite locally constant there by shrinking about the generic points. All these restrictions can be achieved by shrinking \(S\) once. We may suppose \(S\) affine. Indeed each point of \(T_i\) over the generic point of \(S\) is generic in \(T_i\), since \(T_i\to S\) is étale. Thus each discarded closed set has empty generic fiber. On each of finitely many affine charts its ring becomes zero after tensoring with the fraction field, so some non-zero element of the base ring annihilates \(1\). Invert the product of these elements.

It follows that the comparison for each \(f_{i*}K(A_i,n+1)\) is an equivalence, since the objects are truncated and we have compared all their homotopy sheaves. Taking the pullbacks compares the fibers over the \(s_i\) after any change of base. By induction the bases \(g^*f_*B\) and \(f'_*(g')^*B\) agree. The pullbacks of the \(T_i\) still cover their components, so the comparisons of the fibers prove the assertion for \(F\) by descent.

It remains to pass the finiteness assertion to this stage. On \(T_i\) the component of the class of \(G_i\) is a section of \(R^{n+1}f_{i*}A_i\). Its zero locus is open and closed. Away from this locus there are no lifts, and on it lifts exist étale locally, since equality in the sheaf of components means local existence of a path. Choosing one such path identifies the sheaf of components of the lifts with \(R^n f_{i*}A_i\) by concatenation with loops. This sheaf is finite locally constant. The same finite-cover argument as for \(n=1\) now gives finitely many representatives above each \(s_i\). Their images in \(f_*F\) suffice, since a section can first be carried locally over an \(s_i\) by a path in \(f_*B\). This finishes the induction.

The open can depend on \(F\). The argument concerns the direct image on the base in the letter. It does not provide a single open for all \(n\)-stacks or a finite polyhedron realizing a homotopy type as in the question on scan~76.

\smallskip
\noindent\emph{Every hyperplane section.}
In the first case on scan~42 of the letter \(X\) is projective and \(Y\) is cut out by any hyperplane. Its complement is closed in affine space and hence affine. Here is the calculation for a proper \(X\), allowing also a cover of the complement by several affines.

\begin{corollary}\label{cor:vi4-lefschetz-stacks}
Let \(X\) be a proper scheme over a field of characteristic zero, \(Y\subset X\) a closed subscheme and \(U=X\smallsetminus Y\) the union of \(c+1\) affine open subschemes, \(c\ge0\). Let \(m\) be a prime power, \(d\ge2\) and \(F\) an \(n\)-stack, \(n\ge1\), on the étale site of \(X\). Write \(e(u)=\dim\overline{\{u\}}\) and \(\Phi=\tau_{\le1}F\). Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\Gamma(X,\Phi)\to\Gamma(Y,\Phi|_Y)\) is an equivalence,
\item for \(2\le i\le n\) and every section \(s\) of \(\tau_{\le i-1}F\) on \(X\), the sheaf \(A=\pi_i(F)_s\) is a constructible sheaf of \(\Z/m\Z\)-modules and
\[
           \operatorname{prof}_u(A)\ \ge\ d+c+1-e(u)
           \qquad(u\in U).
\]
\end{enumerate}
Then \(\Gamma(X,F)\to\Gamma(Y,F|_Y)\) is an equivalence if \(n<d\), and is fully faithful if \(n=d\).
\end{corollary}

\begin{proof}
Put \(N=d+c+1\). By depth at least \(r\) at \(u\) we mean vanishing of the groups with support in the closed point of the strict localization in degrees \(<r\). We use the non-strict inequality for depth on the strict localization, as in the pointwise criterion \cite[Exposé~XIV, 1.7--1.8]{SGA2}.

Apply the global Lefschetz theorem \cite[Exposé~XIV, 4.2--4.6]{SGA2} to \(A\) in degree zero with depth parameter \(N\). To see the two losses in the bound, first work on \(U\). The affine vanishing obtained by duality gives the bound \(N\) for cohomology with proper supports on each affine intersection. The intersections are affine since \(X\) is separated. In the complex of extensions by zero for the cover, an intersection of \(j+1\) opens occurs in degree \(-j\), with \(0\le j\le c\). This complex resolves \(A|_U\), as one sees on a stalk from the simplex of opens containing the point. In this calculation \(H_c^q\) means cohomology with proper supports over the given field. Thus \(H^q_c(U,A)=0\) for \(q<N-c\). Now \(X\) is proper, so the exact sequence
\[
 H_c^q(U,A)\longrightarrow H^q(X,A)\longrightarrow H^q(Y,A|_Y)
                  \longrightarrow H_c^{q+1}(U,A)
\]
gives bijectivity for \(q<N-c-1=d\) and injectivity for \(q=d\). Apply Theorem~\ref{thm:vi4-devissage-range}.
\end{proof}

\sourcecredit{Michèle Raynaud wrote Exposé~XIV of \cite{SGA2} in 1967 from unpublished notes of Grothendieck. See the introduction and the note to the title of the exposé. The abelian comparison is her Corollaire~4.6. The deduction for \(n\)-stacks is ours.}

\noindent\emph{The first stage.}
If \(F\) is locally connected and locally simply connected, so that \(\Phi\) is final, (i) is automatic. In general Raynaud gives the following sufficient conditions for (i) over a field of \emph{any} characteristic \cite[Chapitre~V, Théorème~3.1 and Corollaire~3.2, pp.~143--144]{MRaynaud1975}. Require \(\Phi\) to be ind-finite. Thus at every geometric point of the domain of every local object, each finite subset of its automorphism group generates a finite subgroup \cite[Exposé~XIII, \S0]{SGA1}, \cite[Exposé~IX, 1.5--1.6]{SGA4}. Write \(Z_u=\overline{\{u\}}\) in \(X\). Require
\[
  \operatorname{prof}_u(\Phi)\ \ge\
  \begin{cases}
     \min\{2,c+3-e(u)\} & \text{if }Z_u\cap Y\ne\varnothing,\\
     3                  & \text{if }Z_u\cap Y=\varnothing
  \end{cases}
  \qquad(u\in U).
\]
Here one tests the restriction from the strict localization at \(u\) to its punctured spectrum. Depth at least \(1,2,3\) requires faithfulness, full faithfulness, equivalence, respectively. A nonpositive bound imposes no condition.

The first line gives the equivalence
\[
    \colim_{V\supset Y}\Gamma(V,\Phi)
                    \ \longrightarrow\ \Gamma(Y,\Phi|_Y)
\]
for the filtered system of open neighborhoods. In the affine case see also \cite[III, Théorème~1.2, pp.~46--48]{MRaynaud1974}. To extend an object, Raynaud first lifts it on étale neighborhoods and lifts the isomorphisms on covers of their pairwise intersections. The two difficulties are to glue the isomorphisms and to obtain the cocycle identity on triple intersections. In the low-depth cases her proof uses the connectedness of inverse images of \(Y\) in normalizations of \(Z_u\) in finite extensions of \(k(u)\), and, where needed, extension of torsors under finite constant groups on those normalizations. One refines the covers before descending the object \cite[Chapitre~V, 4.1.1, 4.2.6 and \S5]{MRaynaud1975}.

For each \(V\) the second line applies at every point of the closed set \(X\smallsetminus V\). The pointwise criterion for stacks \cite[Chapitre~V, 2.4 and 4.0]{MRaynaud1975} makes \(\Gamma(X,\Phi)\to\Gamma(V,\Phi)\) an equivalence. Passing to the colimit proves (i). For \(c=0\) a closed subset of \(X\) contained in \(U\) is both proper and affine, hence finite over the field. Thus the points in the second line are closed, and in the first line \(e(u)\ge1\). The two bounds together reduce to
\(\operatorname{prof}_u(\Phi)\ge3-e(u)\).

Raynaud obtains the cases of sheaves of sets and sheaves of groups by taking respectively the discrete stack and the stack of torsors \cite[III, Corollaire~1.3]{MRaynaud1974}, \cite[Chapitre~V, 2.3 and 3.5]{MRaynaud1975}. For the first, depth \(2\) and \(3\) on the stack correspond to depth \(1\) and \(2\) on the sheaf. For the second, the three bounds agree with those on the group sheaf. The qualification about constructible coefficients in the editorial note to \cite[Exposé~XIV, 6.2]{SGA2} concerns the additional requests in (a) and (c) to replace a colimit by the value on a sufficiently small neighborhood. An individual extension to some \(V\) makes no such assertion.

\noindent\emph{The fundamental group.}
Suppose \(X\) is connected and nonempty. Apply (i) to \(\Phi=BG\) for \emph{every} finite constant group \(G\), assuming the indicated depths. The automorphisms of the trivial torsor for \(G=\Z/2\) give the locally constant functions to a two-element set. Their comparison shows that \(Y\) is connected and nonempty. Fix a geometric point \(\bar y\) of \(Y\). The equivalences respect fibers at \(\bar y\), so they give bijections on isomorphism classes of pointed torsors. These classes are the continuous homomorphisms from the fundamental group to \(G\) \cite[Exposé~V, end of \S5 and \S7]{SGA1}. Indeed, a marked point identifies the fiber of a right torsor with \(G\), and the commuting monodromy acts by left translations. Thus
\[
           \pi_1(Y,\bar y)\longrightarrow\pi_1(X,\bar y)
\]
is an isomorphism. The bijections recover an inverse by taking the compatible maps to all finite quotients of \(\pi_1(Y,\bar y)\). Injectivity of the comparisons for the finite quotients of \(\pi_1(X,\bar y)\) gives the other composite.

\smallskip
\noindent\phantomsection\label{vi4-general-hyperplane}\emph{A sufficiently general hyperplane.}
The second case on scan~42 explains why the letter brings in base change. Take \(X\) nonempty, connected and locally closed in \(\mathbf P^r\), \(r\ge1\), over an algebraically closed field of characteristic zero. Assume at every point \(x\) of \(X\) homotopical depth at least \(3-\dim\overline{\{x\}}\), that is, the depth bound above for all \(BG\) with \(G\) finite constant \cite[Exposé~XIV, 1.4 and 1.7]{SGA2}. Then the same conclusions on connectedness and \(\pi_1\) hold for hyperplanes in a nonempty open of the dual projective space. Here is Raynaud's argument \cite[III, Théorème~2.1, pp.~49--51]{MRaynaud1974}, \cite[Chapitre~V, 7.1--7.4]{MRaynaud1975}.

Let \(j\colon X\hookrightarrow Q\) be the inclusion in the projective closure. A hyperplane cuts out \(Z\) on \(Q\) and \(Y\) on \(X\). Write \(i\colon Z\to Q\) and \(j_Z\colon Y\to Z\). Apply the proper comparison for hyperplane sections to \(j_*BG\) on \(Q\). This stack is ind-finite. On a quasi-compact étale neighborhood of \(Q\) an automorphism is a section over the inverse image of \(X\) of a finite locally constant group sheaf. There are finitely many components there, and on each component evaluation at a geometric point determines a section. Pass to the filtered colimit of the resulting finite groups. At a boundary point let \(T\) be the strict localization and let \(T^\circ\) be its punctured spectrum. Pullback to \(T\) commutes with \(j_*\) here. Indeed, \(j\) is quasi-compact and separated, and the map from \(T\) is locally a cofiltered limit of étale maps with affine transitions. Apply \cite[VII, 2.1.2 and 2.1.5]{Giraud1971}, or compute the comparison on geometric stalks by the strict localizations, which are unchanged by this base change. Now \(X\times_Q T^\circ=X\times_Q T\), so the depth test gives an equivalence. On \(X\) the given depth bounds apply. It follows that
\[
   \Gamma(X,BG)=\Gamma(Q,j_*BG)
                  \ \simeq\ \Gamma(Z,i^*j_*BG).
\]
To finish we need \(i^*j_*BG\simeq j_{Z*}(BG|_Y)\) for all finite \(G\) on the same open of hyperplanes.

Let \(I_Q\) be the incidence variety of points of \(Q\) and hyperplanes containing them, and \(I_X\) its inverse image over \(X\). The map \(I_Q\to Q\) is a projective space bundle. Smooth base change \cite[VII, 2.1.2]{Giraud1971} therefore gives the comparison for \(I_X\hookrightarrow I_Q\) over \(j\). Now specialize over the dual projective space. The generic theorem for \emph{constant finite groups} applied to \(I_X\hookrightarrow I_Q\) gives the required single open \cite[Exposé~XIII, 3.1, 2\,a)]{SGA1}. One can also use \cite[Théorème~2.2\,a)]{Orgogozo2003} with \cite{Orgogozo2007Erratum}. Composition gives the desired comparison on each fiber. A separate open for each group would not justify this step.

In \emph{Pursuing Stacks}, \S16, Grothendieck asks how far the result, perhaps also the method, extends if the only condition on the coefficients besides the depth bounds is a suitable ind-finiteness \cite[cote~134-3, scans~6--7]{GrothCote134-3}. His note~6 on scan~91 refers back to App.~2 of the first letter \cite[cote~134-2, scans~41--43]{GrothCote134-2}. Compare the \href{https://arxiv.org/pdf/2111.01000v2#page=62}{corresponding footnote} in \cite[Chapter~II, \S16]{Grothendieck2021PursuingStacks}. The groupoid comparison for a proper \(X\) above has this feature. For the higher stages in Corollary~\ref{cor:vi4-lefschetz-stacks} we used constructibility and a prime power bound on the abelian bands. The proof of the \hyperref[vi4-common-open]{generic comparison} also uses finiteness to choose the family of local representatives. Neither deduction settles the full suggestion of \S16.
\section{Loops, suspensions, and noncommutative chain complexes}\label{sec:vi4-noncommutative-complexes}

\subsection*{The suspension of an \texorpdfstring{\(\infty\)}{infinity}-groupoid}

In order to gain confidence in the principle that \(n\)-groupoids are homotopy \(n\)-types, the first letter translates familiar constructions of homotopy theory (scans~45 and~46). The loop space corresponds to the \((n-1)\)-groupoid \(\Hom(x,x)\), formed by the cells whose \(0\)-dimensional source and target are \(x\), with
their dimension lowered by one. Grothendieck leaves open how to describe suspension in \(n\)-categorical terms. With the \(\infty\)-groupoids of Chapter~\ref{ch:vi4-letter-to-quillen} the candidate is easy to find: one raises the dimension of all cells by one.

Let \(C\) be a coherator. For an arity \(S\) let \(\Sigma S\) be the globular set with two vertices \(-,+\) and with \((\Sigma S)_{j+1}=S_j\), where the elements of \(S_0\) are \(1\)-cells from \(-\) to \(+\). It is again an arity.

\begin{proposition}\label{prop:vi4-suspension}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(S\mapsto\Sigma S\) on arities extends to a functor \(\Sigma\colon C\to C\) that is compatible with the vertices \(\pm\).
\item Let \(Y\) be a \(C\)-model and \(y,y'\in Y_0\). The cells of \(Y\) of dimension \(j+1\) with \(0\)-dimensional source \(y\) and target \(y'\), for \(j\ge0\), form a \(C\)-model \(\Hom_Y(y,y')\). The functor \((Y,y,y')\mapsto\Hom_Y(y,y')\) from \(C\)-models with two chosen vertices to \(C\)-models has a left adjoint \(X\mapsto\Sigma X\), and \(\Sigma F_C(K)=F_C(\Sigma K)\) for every
globular set \(K\). If \(X\) is cellular with basis \(B\), then \(\Sigma X\) is cellular, and its basis consists of \(-\), of \(+\) and of one \((j+1)\)-cell for each \(j\)-cell in \(B\).
\item For a topological space \(Z\) and points \(z,z'\) the \(C\)-model \(\Hom_{\Pi_{\infty}(Z)}(z,z')\) is isomorphic in \(\Ho(\Mod(C))\) to \(\Pi_{\infty}\) of the space of paths from \(z\) to \(z'\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For arities \(S,L\) let \(T(S,L)\) be the set of arrows \(\Sigma S\to\Sigma L\) of \(C\) whose composites with the two arrows \(\gl{0}\rightrightarrows\Sigma S\) given by \(-\) and \(+\) are \(-\) and \(+\). An arrow with source \(\Sigma S\) is a compatible family of arrows indexed by the cells of \(\Sigma S\), so \(T\) is a theory; the map from the category of arities to \(T\) is \(f\mapsto\Sigma f\). It is
contractible: a pair of parallel arrows \(\gl{j}\rightrightarrows L\) of \(T\) is a pair of arrows \(\gl{j+1}\rightrightarrows\Sigma L\) of \(C\), which are parallel, for \(j=0\) because they have the source \(-\) and the target \(+\); a filler in \(C\) belongs to \(T\). There is also an arrow \(\gl{0}\to L\) in \(T\) for each vertex of \(L\). By Proposition~\ref{prop:vi4-weakly-initial}
there is a map of theories \(C\to T\).

(b) The set \(\Hom_Y(y,y')(S)\) of the elements of \(Y(\Sigma S)\) with the vertices \(y\) and \(y'\) is functorial in \(S\in C\) by~(a), and its elements are the compatible families of cells indexed by the cells of \(S\). So \(\Hom_Y(y,y')\) is a \(C\)-model. For a globular set \(K\), maps \(F_C(K)\to\Hom_Y(y,y')\) are the same thing as maps of globular sets \(\Sigma K\to Y\) that send \(-\)
to \(y\) and \(+\) to \(y'\). This gives the left adjoint on the models \(F_C(K)\). Since every model is a colimit of models \(F_C(S)\), it exists in general. It preserves colimits, taken in the category of models with two chosen vertices, and it sends \(F_C(\bd\gl{j})\to F_C(\gl{j})\) to \(F_C(\bd\gl{j+1})\to F_C(\gl{j+1})\). The assertion on the basis follows.

(c) Let \(\Top_{**}\) be the category of spaces with two chosen points. With the maps of \(\Top\) that are weak equivalences, fibrations and cofibrations it is a model category in which all objects are fibrant. The functor \(P\colon\Top_{**}\to\Top\) that sends \((Z,z,z')\) to the space of paths has the left adjoint \(L\), the unreduced suspension, and \(L\) satisfies the conditions of
Lemma~\ref{lem:vi4-derived-adjunction}. Let \(E\colon C\to\Top\) be the extension of the standard disks that defines \(\Pi_{\infty}\). The functor \(E'(S)=(E(\Sigma S),-,+)\) is a functor \(C\to\Top_{**}\) by~(a). Since \(|\Sigma S|=L(|S|)\), it is an extension of the system of disks \(L(D^j)\cong D^{j+1}\), and \(N_{E'}(Z,z,z')=\Hom_{\Pi_{\infty}(Z)}(z,z')\) by construction. On the other hand \(LE\) is an extension of the same
system of disks, and \(N_{LE}=\Pi_{\infty}\circ P\) by Proposition~\ref{prop:vi4-kappa-functorial}(b). Theorem~\ref{thm:vi4-uniqueness}(c) gives the isomorphism.
\end{proof}

\sourcecredit{Lanari constructs the suspension and its right adjoint by induction on a tower for a coherator with the arity bound \cite[Definitions~2.8, 2.10 and Section~4]{Lanari2020}. In \cite[Section~5.2]{Lanari2018} he starts with suspension for strict \(\infty\)-categories, lifts it along a tower for weak categories and treats the addition of weak inverses. The argument in~(a) uses the contractibility of the theory of maps preserving the two vertices. It works for all the coherators considered here. Part~(c) is ours.}

The comparisons of suspension and mapping spaces with operations on \(C\)-models use \hyperlink{viaboundedinput}{bounded expansion} through the homotopy hypothesis. Under the equivalence of Theorem~\ref{thm:vi4-homotopy-hypothesis} the functor \(\Sigma\), applied to cellular models, corresponds to the unreduced suspension of spaces. For the reduced suspension of a space with a base point one has to contract the path between the two vertices that belongs to the base point. If \(X\) is cellular and \(x\) is a vertex in its basis, this is the pushout of \(\Sigma X\) along a map \(F_C(\gl{1})\to F_C(\gl{0})\), where \(F_C(\gl{1})=\Sigma F_C(\gl{0})\to\Sigma X\) is defined by~\(x\). If one only identifies the two vertices, by a pushout along \(F_C(\{-,+\})\to F_C(\gl{0})\), one obtains the reduced suspension of the disjoint union of \(X\) and a point.

The other two constructions on scan~46 are the homotopy fiber of a map, which should correspond to a fibered product of \(n\)-groupoids, and the space of maps. The functor \(\Pi_{\infty}\) commutes with inverse limits and takes fibrations to fibrations (Proposition~\ref{prop:vi4-fundamental}\textup{(a)}). So if a map of spaces is replaced by a fibration, as he proposes, its fiber goes to the fiber of a fibration of \(\infty\)-groupoids. The space of maps \(\Map(X,Y)\) is characterized in \(\Hot\) by the bijections \([K,\Map(X,Y)]\cong[K\times X,Y]\), which are natural in~\(K\). An equivalence of categories respects products. Hence the equivalence of Theorem~\ref{thm:vi4-homotopy-hypothesis} takes \(\Map(X,Y)\) to the object that has the same property in the homotopy category of the \(\infty\)-groupoids.

On scan~45 the letter also describes the truncation of \(n\)-groupoids and hesitates about the class of maps that one has to invert in order to obtain \(n\)-groupoids from simplicial sets. The maps that induce isomorphisms on \(\pi_i\) for \(i\le n\) suffice. The difficulty he mentions does not arise. If one inverts only those maps for which in addition \(\pi_{n+1}\)
is surjective, one obtains the same localization. Indeed the maps \(X\to\tau_{\le n}X\) are of this kind, and if they are inverted, then so is every map \(f\) for which \(\tau_{\le n}(f)\) is an equivalence.

\subsection*{Groups in groupoids}

The July letter returns to a question that interests Grothendieck as a generalization of the theorem of Dold and Kan. Complexes of abelian groups in degrees \(0,\dots,n\) are the abelian groups in strict \(n\)-categories. What are the groups, not necessarily abelian? For \(n=1\) he describes the answer (scan~58): a homomorphism \(d\colon L_1\to L_0\) with an operation \(\theta\) of \(L_0\) on \(L_1\)
such that
\begin{equation}\label{eq:vi4-crossed-module}
  d(\theta(x)y)=x\,d(y)\,x^{-1},\qquad\theta(d(y))\,y'=y\,y'\,y^{-1}\qquad(x\in L_0;\ y,y'\in L_1).
\end{equation}
These are the \emph{crossed modules} of J.~H.~C.~Whitehead, as note~(27) acknowledges. The equivalence with groups in categories is due to Verdier and to Brown and Spencer, according to Brown's comments (scan~118). The groups \(\pi_0=\Coker(d)\) and \(\pi_1=\Ker(d)\) determine, with the class in \(H^3(\pi_0,\pi_1)\) that Chapter~\ref{ch:gr-categories-sinh}
studies, the associated \((\mathrm{Gr})\)-groupoid up to equivalence.

For general \(n\) the letter expects a nonabelian complex \(L_n\to L_{n-1}\to\dots\to L_1\to L_0\to1\) and asks what extra data analogous to \(\theta\) it should carry (scan~59). The structures should describe the \((n+1)\)-types of pointed connected spaces. The following propositions answer the question. Recall that by a theorem of Kan pointed connected spaces and simplicial
groups have the same homotopy theory.

Let \(G\) be a simplicial group, with faces \(d_i\) and degeneracies \(s_i\). Its \emph{Moore complex} is given by the groups \(L_n=\bigcap_{i=1}^n\Ker(d_i\colon G_n\to G_{n-1})\) and the maps \(\partial=d_0\colon L_n\to L_{n-1}\).

\begin{proposition}\label{prop:vi4-moore-complex}
\begin{enumerate}[label=\textup{(\alph*)}]
\item One has \(\partial\partial=1\), the image of \(\partial\colon L_{n+1}\to L_n\) is a normal subgroup of \(G_n\), and the homology group of \(L\) in degree \(n\) is \(\pi_n(G)\).
\item Every element of \(G_n\) can be written in exactly one way as a product, in a fixed order, of elements \(s_{\alpha}(x_{\alpha})\), where \(\alpha\) runs through the monotone surjections \([n]\to[k]\), \(0\le k\le n\), and \(x_{\alpha}\in L_k\).
\item The group \(L_0\) acts on \(L_1\) by \(\theta(x)y=s_0(x)\,y\,s_0(x)^{-1}\). For \(x,y\in L_1\) put
\[
  \{x,y\}=[s_0x,s_1y]\cdot s_0([x,y])^{-1}.
\]
Then \(\{x,y\}\in L_2\) and \(\partial\{x,y\}=x\,(\theta(\partial y)x)^{-1}\,(y\,x\,y^{-1})\,x^{-1}\). So \(L_1/\partial L_2\to L_0\) is a crossed module.
\end{enumerate}
\end{proposition}

\sourcecredit{The decomposition in~(b) is due to Conduché, and the systematic use of the pairings that generalize \(\{x,y\}\) to Carrasco and Cegarra; see \cite[1.3--1.6]{MutluPorter1998}, where the other order of the faces is used.}

\begin{proof}
(a) For \(y\in L_n\) one has \(d_i\partial y=d_id_0y=d_0d_{i+1}y=1\) for all \(i\ge0\) if \(n\ge2\), and in particular \(\partial\partial=1\) and \(\partial y\in L_{n-1}\). Let \(y\in L_{n+1}\) and \(g\in G_n\). Then \(z=s_0(g)\,y\,s_0(g)^{-1}\) satisfies \(d_0z=g\,\partial(y)\,g^{-1}\), and \(d_iz=1\) for \(i\ge1\). So \(g\,\partial(y)\,g^{-1}\in\partial L_{n+1}\). As \(G\) is a Kan complex, \(\pi_n(G)\) is the quotient of
\(\bigcap_{i=0}^n\Ker(d_i)\) by the subgroup of the elements \(d_0z\), where \(z\in G_{n+1}\) and \(d_iz=1\) for \(i\ge1\).

(b) For \(g\in G_n\) one has \(g=g'\cdot s_{n-1}d_n(g)\) with \(d_n(g')=1\), and this decomposition of \(g\) into an element of \(\Ker(d_n)\) and an element of \(s_{n-1}G_{n-1}\) is unique. The groups \(\Ker(d_n\colon G_n\to G_{n-1})\), \(n\ge1\), with the remaining faces and degeneracies, form a simplicial group whose Moore complex consists of the groups \(L_n\), \(n\ge1\). The assertion follows by induction on~\(n\).

(c) One has \(d_1s_0=d_1s_1=\id\) and \(d_2s_1=\id\) on \(G_1\), and \(d_2s_0x=s_0d_1x=1\) for \(x\in L_1\). So \(d_1\{x,y\}=[x,y][x,y]^{-1}=1\) and \(d_2\{x,y\}=[1,y]\cdot1=1\). As \(d_0s_0=\id\) and \(d_0s_1y=s_0d_0y=s_0(\partial y)\),
\[
  \partial\{x,y\}=[x,s_0(\partial y)]\cdot[x,y]^{-1}=x\,(\theta(\partial y)x)^{-1}\cdot y\,x\,y^{-1}\,x^{-1}.
\]
Modulo the normal subgroup \(\partial L_2\) one gets \(\theta(\partial y)x=y\,x\,y^{-1}\), the second relation in \eqref{eq:vi4-crossed-module}. The first one is clear, since \(d_0(s_0(x)\,y\,s_0(x)^{-1})=x\,\partial(y)\,x^{-1}\).
\end{proof}

The map \(\{\ ,\ \}\) measures the failure of the second relation in \eqref{eq:vi4-crossed-module}. It is the first of the structures that the letter asks for. In general let \(\alpha\colon[n]\to[p]\) and \(\beta\colon[n]\to[q]\) be monotone surjections such that \((\alpha,\beta)\colon[n]\to[p]\times[q]\) is injective. For \(x\in L_p\) and \(y\in L_q\) let
\(C_{\alpha,\beta}(x,y)\in L_n\) be the component in \(L_n\), with respect to the decomposition~(b), of the commutator \([s_{\alpha}x,s_{\beta}y]\). If \(\beta\) is the identity, this map describes the operation of \(s_{\alpha}(L_p)\) on \(L_n\); for \(p=0\) one finds the operations of \(L_0\), which are analogous to \(\theta\). The other maps
\[
  C_{\alpha,\beta}\colon L_p\times L_q\longrightarrow L_n,\qquad p,q<n\le p+q,
\]
are new. A chain complex of groups with structures of this kind, subject to the relations that hold in a simplicial group, is called a hypercrossed complex by Carrasco and Cegarra, and they showed that a simplicial group can be rebuilt from it; see \cite[1.2, 1.3]{MutluPorter1998}. The complexes with \(L_i=1\) for \(i>n\) correspond to the
pointed connected \((n+1)\)-types. So the ``supplementary structures'' are the operations and the maps \(C_{\alpha,\beta}\). For \(n=1\) only the operation of \(L_0\) on \(L_1\) is left. For \(n=2\) one has in addition the one map \(\{\ ,\ \}\colon L_1\times L_1\to L_2\), and one finds the crossed modules of length~\(2\) of Conduché, which note~(27) mentions as work in preparation.

If one starts from groups in \emph{strict} \(n\)-categories, one obtains the crossed complexes of Brown and Higgins, in which there is no room for such pairings. This is another form of the remark that strict structures give too few homotopy types: by Brown's comment on scan~119, crossed complexes describe only the types of the spaces that are fibered over a space \(K(\pi,1)\) with a product of
Eilenberg--MacLane spaces as fiber.
\section{Can homotopy types be seen by linear means?}\label{sec:vi4-linearization-letter}

Near the end of the July letter Grothendieck returns to a longstanding interest of his, the linearization of an ordinary homotopy type (scan~76). He asks how much cohomological information one needs in order to recover a homotopy type \(X\). A first candidate is the functor \(M\mapsto H^*(X,M)\) for variable local coefficients \(M\), with its exact sequences
and its products. A better candidate (scan~77) is the full subcategory \(D_{\mathrm{lc}}(X)\) of the derived category of abelian sheaves on \(X\) formed by the complexes whose cohomology sheaves are locally constant, retaining the triangulated structure, the derived tensor product and perhaps also \(\mathbb R\mathrm{Hom}\). He is unsure whether these data suffice.

There are two readings of note~(31) \cite[scans~82 and~90]{GrothCote134-2}. Both appeal to simply connected rational homotopy types with the same rational cohomology ring. On scan~90 Grothendieck is unsure whether the ring contains all the information he had in mind. On scan~82 he affirms this under the assumption of finite dimension in each degree over \(\Q\), and asks whether there is still a counterexample of finite type.

To answer the question one must say which operations one keeps. Our first example treats the exact sequences and cup products of scan~76. A Steenrod square separates the spaces. For the second candidate we give ourselves even the stalk functor, with its tensor structure. This time one can recover the Hopf algebra of the loop space under a freeness hypothesis. A different pair of finite simply connected complexes shows the limit of that recovery.

\subsection*{The first candidate}

\begin{example}\label{ex:vi4-cp2-suspension}
The finite complexes \(\Sigma\C P^2\) and \(S^3\vee S^5\) are simply connected, so all local coefficients on them are constant. Their homology groups are isomorphic, and a choice of isomorphisms on homology gives isomorphisms \(H^*(\Sigma\C P^2,M)\cong H^*(S^3\vee S^5,M)\) for all abelian groups \(M\), natural in \(M\) and compatible with exact sequences. The products of two classes of positive degree are zero, because both
spaces are suspensions. But \(\Sigma\C P^2=S^3\cup_{\Sigma\eta}e^5\) is not homotopy equivalent to \(S^3\vee S^5\): the operation \(Sq^2\colon H^3(-,\Z/2)\to H^5(-,\Z/2)\) is the suspension of the square of the generator of \(H^2(\C P^2,\Z/2)\), and it is not zero.
\end{example}

\sourcecredit{A standard example; for the operation \(Sq^2\) and its behavior under suspension see \cite[Section~4.L]{Hatcher2002}.}

\subsection*{What the derived category knows}

Let \(X\) be a connected finite CW complex with a base point. We use the unbounded derived category. In this case \(D_{\mathrm{lc}}(X)\) is the homotopy category of
\[
  \mathcal L(X)=\Fun\bigl(\Pi(X),\mathcal D(\Z)\bigr),
\]
with tensor product computed pointwise. Here are details of the passage from cohomology sheaves to local systems of complexes. Compare Haine, Porta and Teyssier \cite[Observations~3.9 and~3.11, Corollary~3.31 in the \href{https://math.berkeley.edu/~phaine/files/Homotopy_invariance_constructible_sheaves.pdf}{text of 15 August 2022}]{HainePortaTeyssier2023} for monodromy of locally hyperconstant hypersheaves and comparison with singular cohomology.

Take a basis of nonempty contractible opens \(U\). All the cohomology sheaves of \(K\in D_{\mathrm{lc}}(X)\) are constant on each \(U\), hence acyclic for sections there. We claim that
\[
 H^i R\Gamma(U,K)\longrightarrow \Gamma(U,\mathcal H^i K)
\]
is an isomorphism for every \(i\). Indeed, there is a uniform bound on the cohomological dimensions of these opens. The finite CW complex is metrizable and is a countable union of closed balls embedded in its open cells, allowing points. Apply the countable sum theorem and the argument at the start of the proof of Proposition~\ref{prop:vi4-manifolds} \cite[Theorem~7.2.3.6 and Corollary~7.2.2.30]{LurieHTT}. Choose an injectively fibrant complex \(I\) representing \(K\) \cite[Propositions~1.3.5.3 and~1.3.5.6]{LurieHA}. Write \(Z^i,B^i\) for its cycles and boundaries. For \(p>0\) the exact sequences for these sheaves give
\[
 H^p(U,B^i)\cong H^{p+1}(U,Z^{i-1}),\qquad
 H^p(U,B^i)\twoheadrightarrow H^p(U,Z^i).
\]
Iteration up to the bound gives vanishing on both sides. Taking sections of the same sequences proves the claim without a convergence assumption.

On complexes of presheaves on the basis, sheafification is exact. Its derived right adjoint sends \(K\) to \(U\mapsto R\Gamma(U,K)\), computed by \(I\). The counit is an equivalence on stalks, by exactness of filtered colimits. By the claim all restrictions in this diagram are equivalences for \(K\in D_{\mathrm{lc}}(X)\). Conversely a diagram with this property has locally constant cohomology after sheafification. On the basis inside \(U\) the value at \(U\) maps by equivalences to all the other values. The unit of the adjunction is then an equivalence too, as one sees at any point of \(U\) by the claim. Sheafification preserves derived tensor products, as can again be checked on stalks.

By \cite[Proposition~1.3.4.25]{LurieHA} the presheaf diagrams here can be taken in \(\mathcal D(\Z)\). Inverting all arrows in the basis gives \(\Pi(X)\). Indeed the opens containing a given point form a cofiltered poset, so by \cite[Theorem~A.3.1]{LurieHA} the diagram of all basis opens has homotopy colimit \(X\). Each basis open is contractible. This proves the description, with evaluation at a point given by the stalk. Equivalently a functor on \(\Pi(X)\) gives on \(U\) the limit of its restriction to \(\Pi(U)\). This also identifies pullback with precomposition.

For the comparison with loop spaces see Holstein \cite[Theorems~24 and~26, Lemma~25]{Holstein2015Morita}. He passes through the linearized simplicial loop groupoid and treats both perfect and unrestricted coefficients. Here we need to follow the tensor product as well. Evaluation \(\omega\) at the base point has left adjoint given by left Kan extension from that point. On \(M\in\mathcal D(\Z)\) its value at \(x\) is the tensor product of \(M\) with the chains of the space of paths from the base point to \(x\). Thus the monad is \(A_X\otimes-\), where \(A_X=C_*(\Omega X,\Z)\) has multiplication given by composition. Since \(X\) is connected, \(\omega\) is conservative, and it preserves colimits. Monadicity \cite[Theorem~4.7.3.5]{LurieHA} gives \(\mathcal L(X)\simeq\mathrm{LMod}(A_X)\) with \(\omega\) the forgetful functor. Write \(P_X\) for the free object on \(\Z\).

\begin{proposition}\label{prop:vi4-hopf-from-derived}
Let \(X\) be a connected finite CW complex for which \(H_*(\Omega X,\Z)\) is free. The Hopf algebra \(H_*(\Omega X,\Z)\) is determined by the triangulated category \(D_{\mathrm{lc}}(X)\) with its tensor product and the exact tensor functor \(\omega\). In particular \(D_{\mathrm{lc}}(\Sigma\C P^2)\) and \(D_{\mathrm{lc}}(S^3\vee S^5)\) are not equivalent as tensor triangulated categories
with fiber functors.
\end{proposition}

\begin{proof}
The object \(P_X\) represents \(H^0\omega\), so is determined up to unique isomorphism together with the universal element \(1\in H^0\omega(P_X)\). Put \(H_i=H^{-i}\omega(P_X)\). An element \(a\in H_i\) corresponds by translation to a map \(r_a\colon P_X\to P_X[-i]\). In the free left module it acts by graded right multiplication. Thus for \(b\in H_j\), \(r_b[-i]\,r_a\) represents \((-1)^{ij}ab\). This recovers the Pontryagin product.

The element \(1\otimes1\) of \(H^0\omega(P_X\otimes P_X)\) gives a map \(P_X\to P_X\otimes P_X\). A loop acts on the two factors together, so on the stalk this map is induced by the diagonal. Freeness identifies its target on homology with \(H_*\otimes H_*\) by K\"unneth. The map to the tensor unit corresponding to \(1\in\Z\) gives the counit. The antipode is unique as the convolution inverse of the identity.

For a connected space \(Y\) of finite type with free homology the ring \(H_*(\Omega\Sigma Y,\Z)\) is the tensor algebra on \(\widetilde H_*(Y,\Z)\), and the comultiplication restricts on \(\widetilde H_*(Y,\Z)\) to that of \(Y\) (Bott and Samelson). For \(Y=\C P^2\) we get generators \(u,v\) of degrees \(2,4\) with
\[
  \Delta(u)=u\otimes1+1\otimes u,\qquad\Delta(v)=v\otimes1+u\otimes u+1\otimes v .
\]
The primitive elements of degree \(4\) are the multiples of \(2v-u^2\). This generator is congruent modulo \(2\) to the square of an element of degree~\(2\). For \(Y=S^2\vee S^4\) the element \(v\) can be chosen primitive. It generates the group of primitive elements of degree~\(4\), and it is not congruent modulo~\(2\) to a square. So the two Hopf algebras are not isomorphic.
\end{proof}

\sourcecredit{For the Bott--Samelson calculation use the inclusion of words of length one and \cite[Proposition~3C.8 and Theorem~4J.1]{Hatcher2002}. The proposition is ours.}

\subsection*{The counterexample}

Let \(\eta_2\colon S^3\to S^2\) be the Hopf map and \(\eta_k\colon S^{k+1}\to S^k\) its suspensions. We use Hatcher's proof that \(\eta_3\eta_4\colon S^5\to S^3\) is essential \cite[Proposition~4L.11, pp.~498--499]{Hatcher2002}. A nullhomotopy would give a map from \(S^6\) to \(S^3\cup_{\eta_3}e^5\). On one cone on \(S^5\) take the nullhomotopy, on the other the cone on \(\eta_4\) followed by the characteristic map of the \(5\)-cell. Collapsing \(S^3\) gives \(\eta_5\) up to sign. Thus on attaching a \(7\)-cell by this map, \(Sq^2\) is nonzero both from degree three to five, by restriction, and from degree five to seven, by passage to the quotient. This contradicts \(Sq^2Sq^2=Sq^3Sq^1\), since there is no cohomology in degree four. Put
\[
  X=S^3\cup_{\eta_3\eta_4}e^6,\qquad X'=S^3\vee S^6 .
\]

\begin{theorem}\label{thm:vi4-linear-counterexample}
The spaces \(X\) and \(X'\) are finite simply connected CW complexes, and they are not homotopy equivalent. There is an equivalence of triangulated categories \(D_{\mathrm{lc}}(X')\simeq D_{\mathrm{lc}}(X)\) that is compatible with the tensor product and with its unit and its associativity and commutativity constraints, and that commutes with the fiber functors \(\omega\). It is therefore compatible with
\(\mathbb{R}\mathrm{Hom}\) and with cohomology sheaves, and it preserves the subcategories of bounded complexes and of complexes with finitely generated cohomology.
\end{theorem}

\begin{proof}
The group \(\pi_5(X)\) is the quotient of \(\pi_5(S^3)\) by the class of the attaching map, because the pair \((X,S^3)\) is \(5\)-connected and \(\pi_6(X,S^3)\) is generated by the characteristic map of the cell. On the other hand \(\pi_5(X')=\pi_5(S^3)\). Serre computes \(\pi_5(S^3)=\Z/2\) \cite[Chapter~IV, \S6, Proposition~10, p.~284]{Serre1953}. Thus \(\pi_5(X)=0\) while \(\pi_5(X')=\Z/2\).

\emph{Step 1: the algebras.} We have \(X=\Sigma Y\) and \(X'=\Sigma Y'\) with \(Y=S^2\cup_{\eta_2\eta_3}e^5\) and \(Y'=S^2\vee S^5\). For a pointed connected space \(Y\) the space \(\Omega\Sigma Y\) is the free group-like monoid (up to coherent homotopy) on the pointed space \(Y\), by suspension and the equivalence of pointed connected spaces with group-like monoids \cite[Theorem~5.2.6.15]{LurieHA}. So for every algebra \(B\) in \(\mathcal{D}(\Z)\) maps of algebras \(A_{\Sigma Y}\to B\) are the same thing as pointed maps from \(Y\) to the space of units of \(B\), and hence, by subtracting the unit, as pointed maps from
\(Y\) to the space underlying the complex \(B\), and hence as maps of complexes from the reduced chains \(\widetilde C_*(Y)\) to \(B\). Indeed a pointed map from connected \(Y\) to the space underlying \(B\), based at zero, lands after adding the unit in the component of the unit. This works for families of maps as well. In other words \(A_{\Sigma Y}\) is the free algebra on \(\widetilde C_*(Y)\). In our case \(\widetilde C_*(Y)\) and \(\widetilde C_*(Y')\) are both isomorphic in \(\mathcal{D}(\Z)\) to \(V=\Z[2]\oplus\Z[5]\). We choose an equivalence, and we get an equivalence of algebras
\(\varphi\colon A_X\to A_{X'}\). Write \(A=A_{X'}\). Its homology is the free ring on generators \(u\) of degree \(2\) and \(v\) of degree \(5\).

For an algebra \(B\) the space of maps of algebras \(A_X\to B\) is thus the space underlying the complex of maps \(V\to B\). Its set of components is \(H_2(B)\oplus H_5(B)\). The homotopy classes of homotopies between two maps \(a,a'\) in the same component are permuted simply transitively by the group \(H_3(B)\oplus H_6(B)\).

Here and below an equality induced by maps of spaces carries its specified comparison homotopy. More explicitly, on the powers of \(X\) take the maps that select, repeat and forget coordinates. Apply loops and then chains to the whole diagram. Loops preserve products and chains take products to tensor products by the coherent cross product \(C_*(U)\otimes C_*(V)\simeq C_*(U\times V)\). Thus two factorizations of a coordinate map have comparison paths through its image. For three successive maps the two ways of composing these comparisons are homotopic relative to the endpoints, by the simplex of the diagram for the composable triple. The same holds for \(X'\). We use these paths to identify endpoints before comparing homotopies. Permutations of arbitrary factors also commute with \(\varphi^{\otimes k}\) by naturality of the symmetry.

It suffices throughout to work in the fundamental groupoids of the spaces of algebra maps. A path gives a natural isomorphism of restriction functors on passage to homotopy categories, and concatenation gives composition. Tensoring a path with a fixed map corresponds to taking the external product of the restrictions. These facts follow by applying restriction of scalars to the path and to the homotopies between paths. In particular swapping twice acts as the identity on path classes, and changing endpoints by the specified comparisons commutes with composing the diagrams.

\emph{Step 2: tensor products.} For \(k\ge1\) we have \(A_{X^k}=A_X^{\otimes k}\), and the external tensor products \(\mathcal{L}(X)^k\to\mathcal{L}(X^k)\) are given by the tensor products of modules. The tensor product of \(\mathcal{L}(X)\) is the external tensor product followed by the restriction along the map of algebras \(\delta\colon A_X\to A_X\otimes A_X\) that is induced by the diagonal of \(X\). The equalities
\((\delta\otimes1)\delta=(1\otimes\delta)\delta\) and \(\tau\delta=\delta\), where \(\tau\) is the exchange of the factors, and \((\varepsilon\otimes1)\delta=1\), where \(\varepsilon\colon A_X\to\Z\) is induced by \(X\to\mathrm{pt}\), are understood with the comparisons just specified and give the associativity, commutativity and unit constraints. Let \(\delta',\varepsilon'\) be the corresponding maps for \(X'\).

The functor \(\varphi^*\colon\mathrm{LMod}(A)\to\mathrm{LMod}(A_X)\) is an equivalence and commutes with the functors \(\omega\). A homotopy
\[
  h\colon(\varphi\otimes\varphi)\delta\simeq\delta'\varphi
\]
of maps of algebras \(A_X\to A\otimes A\) defines an isomorphism of functors \(\varphi^*(M\otimes N)\cong\varphi^*M\otimes\varphi^*N\) on the homotopy categories. It depends only on the homotopy class of \(h\). It is compatible with the constraints if the following conditions hold for homotopy classes of homotopies.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \((\varepsilon'\otimes1)h\) is the identity homotopy of \(\varphi\).
\item \(\tau h=h\).
\item The two homotopies from \(\varphi^{\otimes3}(\delta\otimes1)\delta\) to \((\delta'\otimes1)\delta'\varphi\),
\[
  h_1=(\delta'\otimes1)h\circ(h\otimes\varphi)\delta,\qquad h_2=(1\otimes\delta')h\circ(\varphi\otimes h)\delta,
\]
are equal.
\end{enumerate}
For the unit objects there is nothing to check, because the space of maps of algebras \(A_X\to\Z\) is contractible. The compatibility with \(\omega\) is automatic, since the restriction of \(h\) to the unit algebra \(\Z\) is a homotopy in a contractible space.

\emph{Step 3: the homotopies.} The homology of \(A^{\otimes k}\) is the tensor product of \(k\) copies of the free ring on \(u,v\). It is zero in degree \(3\). In degree \(6\) it consists of the products of powers of the elements \(u\) in the \(k\) factors, with three factors in all. So
\begin{equation}\label{eq:vi4-degree-six}
  H_3(A^{\otimes k})=0,\qquad H_6(A^{\otimes k})=\Z[x_1,\dots,x_k]_3,
\end{equation}
the group of homogeneous polynomials of degree \(3\), where \(x_i\) stands for the element \(u\) in the \(i\)-th factor. The elements of degree \(2\) and \(5\) in \(H_*(A\otimes A)\) are the combinations of \(u\otimes1\) and \(1\otimes u\), respectively of \(v\otimes1\) and \(1\otimes v\). Since \((\varepsilon'\otimes1)\) and \((1\otimes\varepsilon')\) of both maps \((\varphi\otimes\varphi)\delta\) and \(\delta'\varphi\) are equal to
\(\varphi\), these two maps have the same class in \(H_2(A\otimes A)\oplus H_5(A\otimes A)\). By Step~1 there are homotopies \(h\) between them, and the set \(\mathcal{H}\) of their classes is permuted simply transitively by \(\Z[x,y]_3\).

We have \(\delta'(u)=u\otimes1+1\otimes u\) and \(\delta(v_X)=v_X\otimes1+1\otimes v_X\) on homology, where \(v_X\) is the generator of degree \(5\) for \(X\). It follows that, if \(h\) is replaced by \(h+q\) with \(q\in\Z[x,y]_3\), then \((\varepsilon'\otimes1)h\) changes by \(q(0,y)\), \(\tau h\) changes by \(q(y,x)\), and
\begin{equation}\label{eq:vi4-change-h}
  h_1\text{ changes by }q(x,y)+q(x+y,z),\qquad h_2\text{ changes by }q(y,z)+q(x,y+z).
\end{equation}
For \(\tau h\) and for \((\delta'\otimes1)h\) this is functoriality in the target in Step~1. For the other term represent the change by a loop of algebra maps based at \((\varphi\otimes\varphi)\delta\). Evaluate it on homology against the fundamental class of \(S^1\). This gives a degree-one derivation along the base map, since multiplication uses the diagonal of the parameter circle, whose fundamental class is primitive. On the free generators this is just the identification of the loop group in Step~1. The derivation kills the generator of degree~\(2\) and sends \(v_X\) to \(q\). In \((h\otimes\varphi)\delta\) it acts on the first tensor factor of \(\delta(v_X)\), giving \(q\otimes1\). Acting instead in the second factor gives \(1\otimes q\). Changes add under concatenation because the mapping spaces in Step~1 have abelian fundamental group and translations identify these groups independently of the path.

\emph{Step 4: conditions \textup{(i)} and \textup{(ii)}.} Choose \(h\in\mathcal{H}\), and let \(\tau h=h+c\) with \(c\in\Z[x,y]_3\). Applying \(\tau\) again gives \(c(y,x)=-c(x,y)\), so \(c=c_1(x^3-y^3)+c_2(x^2y-xy^2)\). For \(q=c_1x^3+c_2x^2y\) we have \(q(x,y)-q(y,x)=c(x,y)\), so \(h+q\) is invariant under \(\tau\). We replace \(h\) by \(h+q\). Let \((\varepsilon'\otimes1)h\) differ from the identity homotopy by \(ey^3\), \(e\in\Z\). By
symmetry \((1\otimes\varepsilon')h\) differs from it by \(ex^3\). Replacing \(h\) by \(h-e(x^3+y^3)\) we obtain \(h\) with the properties (i) and~(ii).

\emph{Step 5: condition \textup{(iii)}.} Let \(a=h_1-h_2\in\Z[x,y,z]_3\). If one applies \(\varepsilon'\) to one of the three factors, then \(h_1\) and \(h_2\) both become \(h\), by~(i). So \(a\) vanishes if one of the variables is replaced by \(0\), and therefore \(a=\lambda xyz\) with \(\lambda\in\Z\). Let \(\rho\) be the automorphism of \(A^{\otimes3}\) that reverses the order of the factors. From \(\tau h=h\) and \(\tau\delta=\delta\), \(\tau\delta'=\delta'\)
we get \(\rho h_1=h_2\) and \(\rho h_2=h_1\). Hence \(a(z,y,x)=-a(x,y,z)\), so \(2\lambda=0\) and \(a=0\). This proves~(iii).

Under the equivalence the internal derived \(\Hom\) corresponds to the internal \(\Hom\), by adjunction. To see that this includes the sheaf operation for unbounded complexes, restrict to a contractible basis open where the two complexes are constant with values \(M,N\). On each smaller basis open \(U\), the derived sections of their sheaf \(\Hom\) are
\(\mathbb R\mathrm{Hom}_{\Z}(M,R\Gamma(U,N_U))\simeq\mathbb R\mathrm{Hom}_{\Z}(M,N)\)
by the constant sheaf adjunction and the calculation above. The restrictions are equivalences. The global derived \(\Hom\) is preserved too, since restriction of scalars commutes with tensoring by complexes over \(\Z\). Finally all cohomology sheaves here are constant by simple connectivity, so their identification follows from that of the stalks. This gives both assertions about subcategories.
\end{proof}

\sourcecredit{The question is Grothendieck's (scan~77). The counterexample and the Hopf algebra comparison are from the account by Claude Opus~5.6 (Anthropic, effort max). Codex (OpenAI GPT-6.3 Astra, Ultra) supplied details on unbounded complexes and the comparison of paths.}

So the answer to the question of scan~77 is negative for the derived category in the sense of Verdier. The letter regards the very concept of a triangulated category as still unsettled (scan~77). For the tensor comparison just constructed, equality of paths up to homotopy relative to the endpoints suffices. We have no such comparison with all higher coherences. In fact the two symmetric monoidal \(\infty\)-categories cannot be equivalent, by the cochain criterion below. Even the primary Steenrod operations on the two spaces agree. The only possible positive jump between nonzero reduced groups is three. At \(2\) the square \(Sq^3\) on a class of degree three is its cup square, zero on a suspension, and any composite with smaller positive steps vanishes. At an odd prime the first positive reduced power raises degree by at least four and the Bockstein vanishes.

With the full symmetric monoidal \(\infty\)-category \(\mathcal L(X)\) the answer is positive for connected nilpotent spaces of finite type. The endomorphism spectrum of its unit is the limit over \(\Pi(X)\) of the constant commutative ring spectrum \(H\Z\), hence the integral cochains. Even the base map from \(H\Z\) is intrinsic. For connected \(X\) it induces an isomorphism on \(\pi_0\) and both sides have zero positive homotopy groups. Thus it is the connective cover, unique with that source since the only unital endomorphism of \(\Z\) is the identity \cite[Remark~7.1.0.3 and Proposition~7.1.3.13]{LurieHA}. Passing to complexes by \cite[Theorem~7.1.2.13]{LurieHA} gives the \(E_\infty\)-algebra \(C^*(X,\Z)\) of Remark~\ref{rem:vi4-ab-divided-powers}. By a theorem of Mandell two nilpotent spaces of finite type are weakly equivalent if and only if their \(\mathbb{E}_\infty\)-algebras of integral cochains are quasi-isomorphic
\cite{Mandell2006}. Toën proved the analogue for cosimplicial commutative rings, for simply connected spaces of finite type \cite[Introduction]{Toen2020}. The functor that sends a space to its cochains is faithful in these cases but it is not full. For cochains with values in cosimplicial \emph{binomial} rings Horel obtained a functor that is fully faithful on connected nilpotent spaces of finite type
\cite{Horel2024}. We come back to this in Chapter~\ref{ch:vi4-schematization}.

The non-linear answer of the letter is correct as well: the \(n\)-categories of locally constant \(n\)-stacks for all \(n\) by themselves determine the homotopy type (scan~77). This is Corollary~\ref{cor:vi4-recover-fundamental}.

\subsection*{The categories \texorpdfstring{\(C(X,A)\)}{C(X,A)}}

Among the papers of cote~97 there is a typed page of another letter, in French, crossed out and without a date \cite[cote~97, scan~17]{GrothCote97}. It is about the same question. To a space \(X\) and a commutative ring \(A\) Grothendieck attaches a triangulated category \(C(X,A)\). The definition is missing from this fragment. The references to twisted coefficients of finite type and to the option of imposing finiteness suggest considering complexes with locally constant cohomology, with and without a condition on the stalks. The boundedness in both of our interpretations is a convention. The fragment breaks off in the middle of a sentence about finiteness. He makes two statements about these categories and asks two questions. He expects these invariants to approximate the homotopy type of \(X\) closely.

Let \(X\) be a CW complex and \(A\) a commutative noetherian ring. In the derived category of the sheaves of \(A\)-modules on \(X\) let \(C(X,A)\) be the full subcategory of the bounded complexes whose cohomology sheaves are locally constant with stalks of finite type. If the condition on the stalks is left out, we write \(C'(X,A)\). For a finite complex \(X\) both are subcategories of the category \(D_{\mathrm{lc}}(X)\) considered above, if \(A=\Z\).

The first statement is that \(C(X,A)\) determines the set of the connected components of \(X\), the fundamental group of each of them, and their cohomology with twisted coefficients.

\begin{correction}[97, scan~17]\label{corr:vi4-category-and-group}
  The following examples show two limits of the triangulated category alone. For integral coefficients we shall see how the tensor product recovers finite coverings. If \(X\) is a space \(K(G,1)\), then \(C(X,A)\) is equivalent to the full subcategory of the derived category of the \(A[G]\)-modules that is formed by the bounded complexes with cohomology of finite type over \(A\). So it depends only on the \(A\)-algebra \(A[G]\).
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(A\) is a field of characteristic different from \(2\), then the algebra \(A[\Z/2]\) is isomorphic to \(A\times A\). So the infinite real projective space and a space with two points have equivalent categories.
    \item There are two finite groups \(G\) and \(H\) that are not isomorphic, although the rings \(\Z[G]\) and \(\Z[H]\) are isomorphic (Hertweck \cite[Theorem~B]{Hertweck2001}, as described by Margolis and del R\'io \cite[Theorem~3.5, arXiv v2, p.~9]{MargolisDelRio2019}). So \(C(K(G,1),\Z)\) and \(C(K(H,1),\Z)\) are equivalent.
  \end{enumerate}
\end{correction}

Here is the derived comparison used in the two examples. The functor from \(A[G]\)-modules to sheaves that associates the local system to a module is exact. Let \(p\colon\widetilde X\to X\) be the universal covering. The regular module gives \(p_!A\), the direct sum over the sheets. Since \(p_!\) is exact and left adjoint to \(p^*\), for a local system \(L\) one has
\[
  \operatorname{Ext}^j_X(p_!A,L)=H^j(\widetilde X,p^*L).
\]
These groups vanish for \(j>0\) by contractibility. The same vanishing holds for sums of regular modules, by taking products of the complexes of maps into an injective resolution. A free resolution in the module category now computes the same Ext groups on both sides. By the truncation triangles the functor on bounded derived categories is fully faithful and its image consists of all bounded objects with locally constant cohomology. Only now do we impose finite generation over \(A\) on the cohomology. The free modules used in the proof need not satisfy this condition.

The spaces in the two examples can be chosen to have finitely many cells in each dimension. For \(A=\Z\) the triangulated category at least determines the number of the components.

\begin{proposition}\label{prop:vi4-components-and-coverings}
  Let \(X\) be a connected CW complex.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item The triangulated category \(C(X,\Z)\) is not the direct sum of two non-zero triangulated subcategories.
    \item The category of finite coverings of \(X\), including the empty one, is determined by \(C(X,\Z)\) with its tensor product. It is the opposite of the category of those commutative algebras \(B\) in \(C(X,\Z)\) for which the trace form \(B\otimes^{\mathbf L}B\to\Z\) is a perfect pairing.
  \end{enumerate}
\end{proposition}
\sourcecredit{Compare Mathew \cite[Theorem~6.17, Example~6.19 and Propositions~7.1--7.2, pp.~481--482 and 494--498]{Mathew2016}. For the \(\infty\)-category of all local systems of \(H\Z\)-modules his weak finite covers recover the profinite fundamental group. For a finite CW complex the unit is compact and finite covers give the same answer. In~(b) we work with commutative algebra objects in the triangulated category itself and test the trace pairing there.}

For finitely many components the product decomposition by components is therefore determined up to permutation. Indeed the projectors of one decomposition preserve the summands of the other, since these are closed under direct summands. By~(b) we may choose a fiber functor on finite coverings of each component. Its automorphism group is the profinite fundamental group, as the calculation with regular coverings below shows. To compare two fiber functors, take the connected regular coverings pointed for the first one. Their images under the second form an inverse system of nonempty finite sets with surjective transitions. A compatible family of points exists by compactness. By mapping the regular coverings into arbitrary coverings it gives an isomorphism of fiber functors. Indeed each regular covering is a torsor under its deck group and every transitive finite set is a quotient of a regular one. Thus the group is determined up to inner automorphism. For a specified local system \(L\) of finite type the unit gives
\[
  H^i(X,L)=\Hom_{C(X,\Z)}(\Z,L[i]).
\]
This formula requires the coefficient object. It does not by itself recognize the local systems among all the objects.

\begin{proof}
  Let \(\pi\) be the fundamental group of \(X\) for a base point \(x\). The locally constant sheaves with stalks of finite type are the \(\Z[\pi]\)-modules that are of finite type over~\(\Z\).

  (a) Suppose that \(C(X,\Z)\) is the direct sum of the non-zero subcategories \(C_1\) and \(C_2\). We show that \(C_1\) contains a finite \(\pi\)-module \(V_1\ne0\). Let \(L\ne0\) be an object of \(C_1\). Since its cohomology is of finite type, there is a prime number \(p\) such that the cone \(M\) of the multiplication by \(p\) on \(L\) is not zero. Let \(V\) be the highest cohomology sheaf of \(M\) that is not zero, in degree \(i\), and let \(V=V'\oplus V''\) be its decomposition in \(C_1\) and \(C_2\). Both summands are concentrated in degree zero by additivity of cohomology. The canonical morphism \(M\to V[-i]\) induces an isomorphism on the cohomology in degree~\(i\). As \(M\) belongs to \(C_1\), its component \(M\to V''[-i]\) is zero. So \(V''=0\), and \(V\) is a finite module in \(C_1\). In the same way \(C_2\) contains a finite \(\pi\)-module \(V_2\ne0\).

  There is a finite quotient \(G\) of \(\pi\) that operates on both \(V_1\) and \(V_2\). Let \(R\) be the \(\pi\)-module \(\Z[G]\). The groups \(\Hom(R,V_1)=V_1\) and \(\Hom(R,V_2)=V_2\) are not zero. So both components of \(R\) are not zero, and the ring of endomorphisms of \(R\), that is \(\Z[G]\) or its opposite, contains an idempotent \(e\) different from \(0\) and~\(1\). This is impossible: if \(m\) is the coefficient of the unit element in \(e\), then the trace of the multiplication by \(e\) on \(\Q[G]\) is \(m|G|\), and it is the dimension of \(e\Q[G]\). So the integer \(m\) is \(0\) or \(1\), and \(e\) is \(0\) or~\(1\).

  (b) Every object \(L\) of \(C(X,\Z)\) is locally perfect. Indeed a locally constant sheaf with finitely generated stalks has locally a finite free resolution of length at most one, and we can use the truncation triangles. Thus \(L\) has dual \(R\uHom(L,\Z)\). The trace of multiplication on \(B\), and hence its trace pairing, commute with taking stalks and with derived extension of scalars. Suppose the pairing is perfect. For each prime \(p\) put \(H=H^*(B_x\otimes^{\mathbf L}\F_p)\). Over a field the trace becomes the graded trace on this finite dimensional graded commutative algebra.

  Take \(a\in H^i\) with \(i\ne0\). Its pairing with \(H^j\) vanishes by degree unless \(j=-i\). For \(b\in H^{-i}\) one has \((ab)^n=\pm a^nb^n=0\) for large \(n\), since the degrees are bounded. Multiplication by \(ab\) is nilpotent in each degree, so its graded trace is zero as well. Perfection gives \(a=0\). Now \(H^i(B_x)/p\) injects into \(H^i\) for every \(p\). Finite generation gives \(H^i(B_x)=0\) for \(i\ne0\), and \(H^{-1}=0\) also kills the \(p\)-torsion of \(H^0(B_x)\). Thus \(B\) is a local system of finite free abelian groups in degree zero.

  Its algebra structure is now an ordinary ring structure, since all its tensor powers are still in degree zero. The trace matrix of \(B_x\) has determinant \(\pm1\). Over \(\Q\) every nilpotent pairs to zero with every element, so the rational algebra is a product of number fields. In the product of their integer rings the order \(B_x\) has finite index. By change of basis its discriminant is the square of this index times the product of the field discriminants. The index is therefore one and every field is \(\Q\), by Minkowski's discriminant bound \cite[Theorem~4.9 and Proposition~4.27]{MilneANT308}. Thus \(B_x\simeq\Z^n\).

  Therefore \(B\) is the sheaf of the functions with values in \(\Z\) on the fibers of a finite covering, the covering whose fiber at \(x\) is the set of the ring homomorphisms from \(B_x\) to \(\Z\). Conversely the sheaf of functions on the fibers of a finite covering is an algebra with a perfect trace form. The homomorphisms of rings \(\Z^S\to\Z^{S'}\), for finite sets \(S\) and \(S'\), correspond to the maps \(S'\to S\). So the homomorphisms of algebras correspond to the morphisms of coverings.
\end{proof}

To recover the discrete fundamental group, allow arbitrary stalks and retain the stalk functor \(\omega\) at \(x\). Assume \(X\) connected and put \(\pi=\pi_1(X,x)\). The derived tensor product stays in \(C'(X,\Z)\). By truncation it suffices to tensor two local systems. Locally they are constant, so a free resolution over \(\Z\) of length at most one computes the tensor product there. The stalk functor detects the standard \(t\)-structure, since all cohomology sheaves are locally constant. Its heart is the category of all left \(\Z[\pi]\)-modules. Two copies of the constant sheaf \(\Z/2\) in the heart have derived tensor product with a copy of \(\Z/2\) also in degree \(-1\). The tensor product on the heart is
\[
          (M,N)\longmapsto \mathcal H^0(M\otimes^{\mathbf L}N).
\]
It is the ordinary tensor product with diagonal action. Its associativity follows from the derived associativity since tensoring a complex in degrees at most \(-1\) with a module leaves it in degrees at most \(-1\). The symmetry and unit descend as well. The induced functor on hearts is the ordinary forgetful tensor functor.

Evaluate a natural endomorphism of this functor at \(1\) in the regular module. Its value \(a\in\Z[\pi]\) acts on every \(m\in M\) by naturality for the module map \(1\mapsto m\). Compatibility with tensor products, tested on \(1\otimes1\) in two regular modules, and compatibility with the unit say that for \(a=\sum_g a_g g\),
\[
  \sum_g a_g(g\otimes g)=a\otimes a,\qquad \sum_g a_g=1.
\]
Thus \(a_g^2=a_g\) and \(a_ga_h=0\) for \(g\ne h\). Exactly one coefficient is \(1\) and all others are zero. Conversely any such element acts by a tensor automorphism. This recovers \(\pi\) as the group of tensor automorphisms on the heart.

Finite generation over \(\Z\) makes a difference here. Grothendieck \cite[Th\'eor\`eme~1.2 and Remarques~1.3]{Grothendieck1970} proves that if \(u\colon\pi\to\pi'\) is a homomorphism of finitely generated groups inducing an isomorphism of profinite completions, restriction gives an equivalence on representations in finitely presented \(A\)-modules for every commutative ring \(A\). A positive answer to his question in \cite[3.1]{Grothendieck1970} would imply that such a \(u\) is an isomorphism when the groups are finitely presented and residually finite. In \cite[3.3]{Grothendieck1970} he asks how far the group can be recovered by tensor automorphisms of the forgetful functor.

Bridson and Grunewald \cite[Theorems~1.1 and~10.1]{BridsonGrunewald2004} give an inclusion \(P\hookrightarrow\Gamma\) of infinite index between nonisomorphic finitely presented residually finite groups inducing an isomorphism of profinite completions. To see the consequence here take \(A=\Z\). Via the equivalence, every element of \(\Gamma\) acts by a tensor automorphism of the forgetful functor for \(P\), extending the action of \(P\). This action of \(\Gamma\) is faithful, since the regular modules of its finite quotients separate its elements. Thus \(P\) has infinite index in the tensor automorphism group. This argument concerns the heart. The next test on a map also uses the higher cohomology.

On the cancelled page \cite[scan~17]{GrothCote97} Grothendieck also suggests that a map \(f\colon X\to Y\) is an isomorphism in the homotopy category if and only if the functor \(C(Y,\Z)\to C(X,\Z)\) is an equivalence. Grothendieck refers to the theorem of Hurewicz and to a variant of it by Artin and Mazur. The following theorem says what one obtains in this way.

\begin{theorem}\label{thm:vi4-detection-by-category}
  Let \(f\colon X\to Y\) be a map between connected CW complexes.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item If \(f^*\colon C'(Y,\Z)\to C'(X,\Z)\) is an equivalence, then \(f\) is a homotopy equivalence.
    \item Let \(X\) and \(Y\) have finitely many cells in each dimension. The functor \(f^*\colon C(Y,\Z)\to C(X,\Z)\) is an equivalence if and only if \(f\) induces a weak equivalence on the profinite completions of \(X\) and \(Y\), that is, an isomorphism between the profinite completions of the fundamental groups and isomorphisms \(H^i(Y,L)\to H^i(X,f^*L)\) for all \(i\) and all locally constant sheaves \(L\) of finite abelian groups on~\(Y\).
    \item If in addition \(X\) and \(Y\) are simply connected, then \(f\) is a homotopy equivalence if the condition in \textup{(b)} is satisfied.
  \end{enumerate}
\end{theorem}
\sourcecredit{For profinite completion see Artin and Mazur \cite{ArtinMazur1969}. We use Quick's weak equivalences of simplicial profinite sets \cite[Proposition~2.1, Definitions~2.4 and~2.6, Proposition~2.34]{Quick2008}. On connected spaces the fundamental group of the completion is the profinite completion of the group. For cohomology take a reduced simplicial model. A local system with finite fiber \(M\) has finite monodromy group \(F\), hence is classified over \(BF\). Both \(BF\) and the twisted Eilenberg--Mac~Lane object \(EF\times_F K(M,i)\) are finite in each degree in the usual models. Maps over \(BF\) into the latter and their simplicial homotopies extend uniquely and continuously along degreewise profinite completion, since the simplicial interval too is degreewise finite. This explains the cohomology test in~(b).}

\begin{proof}
  (a) The functor \(f^*\) commutes with the stalks at \(x\) and \(f(x)\), which detect the respective hearts. So it induces an equivalence from the category of the \(\pi_1(Y)\)-modules to that of the \(\pi_1(X)\)-modules that commutes with the forgetful functors. These functors are represented by the group rings. More explicitly, on a \(\pi_1(Y)\)-module \(M\), evaluation at \(1\) identifies the map
  \[
    \Hom_{\Z[\pi_1(Y)]}(\Z[\pi_1(Y)],M)
      \longrightarrow
    \Hom_{\Z[\pi_1(X)]}(\Z[\pi_1(X)],f^*M)
  \]
  with the identity on the underlying group of \(M\). This map is restriction followed by precomposition with the group ring map. Restriction is bijective on these Hom groups by full faithfulness, so precomposition is bijective for every target \(f^*M\), hence for every \(\pi_1(X)\)-module by essential surjectivity. Thus \(\Z[\pi_1(X)]\to f^*\Z[\pi_1(Y)]\) is an isomorphism. Since it sends each basis element to the basis element given by \(f_*\), the homomorphism \(\pi_1(X)\to\pi_1(Y)\) is bijective. Moreover \(H^i(Y,L)\to H^i(X,f^*L)\) is bijective for every local system \(L\) of abelian groups. Let \(\widetilde X\) and \(\widetilde Y\) be the universal coverings and \(I\) an abelian group. We apply this to the local system of the functions on the fibers of \(\widetilde Y\to Y\) with values in \(I\), and we see that \(H^i(\widetilde Y,I)\to H^i(\widetilde X,I)\) is bijective. Indeed the lifted cellular chains are free over the group ring, and pairing them with the indicated module of functions amounts by adjunction to pairing the underlying chains with \(I\). Take \(I=\Q/\Z\). This group is an injective cogenerator, so the resulting cohomology is the dual of integral homology and detects isomorphisms. Hence \(\widetilde X\to\widetilde Y\) induces isomorphisms on the homology groups. By the theorem of Whitehead \(f\) is a homotopy equivalence.

  (b) Let \(f^*\) be an equivalence. It is compatible with the tensor product. The construction in Proposition~\ref{prop:vi4-components-and-coverings}(b) commutes with pullback, so inverse image gives an equivalence on finite coverings preserving the fibers at \(x\) and \(f(x)\). The automorphisms of the fiber functor are the inverse limit of the finite quotients of the fundamental group. Indeed on a regular quotient set naturality for right translations forces left translation. The translating elements are compatible under quotient maps and determine the action on every finite set by the orbit maps. The finite actions give the inverse limit topology. The isomorphism induced by pullback is therefore precisely \(\widehat{f_*}\). The second condition follows from \(H^i(Y,L)=\Hom(\Z,L[i])\).

  Conversely, suppose that the two conditions are satisfied. We show first that \(f^*\) is fully faithful. For two objects \(K\) and \(L\) of \(C(Y,\Z)\) let \(N=R\uHom(K,L)\). By local perfection of \(K\) this is an object of \(C(Y,\Z)\), and its inverse image is \(R\uHom(f^*K,f^*L)\). So we have to show that the cone \(Q\) of \(R\Gamma(Y,N)\to R\Gamma(X,f^*N)\) is zero. For a local system with finitely generated stalks the cellular cochains in each degree are a finite product of finitely generated groups, since there are finitely many cells in that degree. The truncation triangles of the bounded complex \(N\) thus give finite generation of every \(H^i(Q)\). For each prime \(p\), tensoring with \(\F_p\) in the derived category amounts to taking the cone of multiplication by \(p\), so commutes with derived sections. The cohomology sheaves of \(N\otimes^{\mathbf L}\F_p\) are finite local systems. Applying the hypothesis to them and using the truncation triangles again gives \(Q\otimes^{\mathbf L}\F_p=0\). Consequently \(pH^i(Q)=H^i(Q)\) for every \(p\), which by finite generation implies \(H^i(Q)=0\).

  For essential surjectivity put \(\pi=\pi_1(X,x)\) and \(\pi'=\pi_1(Y,f(x))\). Both are finitely generated by the hypothesis on the \(1\)-skeleta. Every finitely generated abelian group \(M\) is finitely presented over \(\Z\), so Grothendieck's theorem applies \cite[Th\'eor\`eme~1.2(b), pp.~376--380]{Grothendieck1970}. Here is the descent argument in this case. Given an action of \(\pi\) on \(M\), its actions on the finite groups \(M/p^n M\) extend uniquely to \(\pi'\) by the isomorphism of profinite completions. They are compatible by density in the profinite completion. They give an action on
  \[
      M\otimes R=\prod_p\varprojlim_n M/p^nM,\qquad R=\prod_p\Z_p.
  \]
  The equality follows by decomposing \(M\) into cyclic groups. The ring \(R\) is faithfully flat over \(\Z\), since it is torsion-free and \(R/pR\ne0\) for each prime \(p\). Over \(R\otimes_{\Z}R\) the two induced actions agree on \(\pi\). By full faithfulness in part~(a) of Grothendieck's theorem, valid over this commutative ring too, the identity intertwines them on \(\pi'\). Thus each operator descends to \(M\) by the faithfully flat equalizer, and the group law holds by faithfulness.

  This puts every local system with finitely generated stalks in the image. By full faithfulness the essential image of \(f^*\) is triangulated. The bounded truncation triangles now give all of \(C(X,\Z)\).

  (c) If the condition in (b) is satisfied, then \(f\) induces isomorphisms on the cohomology, and so on the homology, with coefficients in \(\F_p\) for every \(p\). The reduced homology of the mapping cone of \(f\) with \(\F_p\)-coefficients therefore vanishes. By the universal coefficient theorem, each reduced integral homology group of the cone has zero quotient by \(p\) for every prime \(p\). It is finitely generated by the exact sequence of the cone and the hypothesis on the cells. Hence it vanishes. Thus \(f\) induces an isomorphism on integral homology, and the simply connected case of Whitehead's theorem applies.
\end{proof}

\begin{correction}[97, scan~17]\label{corr:vi4-category-and-equivalences}
  With our finite type interpretation the second suggestion fails even for finite polyhedra. Let \(X\) be the finite complex of dimension \(2\) that belongs to the presentation of Higman's group
  \[
    \Gamma=\bigl\langle a_1,a_2,a_3,a_4\bigm|a_ia_{i+1}a_i^{-1}=a_{i+1}^2\ \ (i\in\Z/4)\bigr\rangle.
  \]
  There is one vertex, and the four relators give a signed permutation matrix for the cellular boundary in degree two. Thus \(X\) is integrally acyclic. The group \(\Gamma\) is infinite and has no nontrivial finite quotient. We give both group arguments in Section~\ref{sec:vi4-sch-stacks}. Consequently every finite local system is constant and \(X\to\mathrm{pt}\) passes both tests in Theorem~\ref{thm:vi4-detection-by-category}(b), by the universal coefficient theorem. Pullback gives a tensor equivalence \(C(\mathrm{pt},\Z)\to C(X,\Z)\), although \(X\) is not contractible. One can also see the assertion on the heart directly. The action on a finitely generated abelian group \(N\) is trivial modulo every \(n\), and \(\bigcap_{n\ge1}nN=0\).
\end{correction}
\sourcecredit{For the properties of the group \(\Gamma\) see \cite{Higman1951} and \cite[Introduction]{Monod2017}. Grothendieck uses this group as an example in \cite[3.1, p.~384]{Grothendieck1970}.}

Now the two questions. Is \(X\) determined by \(C(X,\Z)\), for example if \(X\) is a polyhedron with finitely many cells in each dimension? For the triangulated category a counterexample is given by the spaces \(\Sigma\C P^2\) and \(S^3\vee S^5\) of Example~\ref{ex:vi4-cp2-suspension}. By Step~1 of the proof of Theorem~\ref{thm:vi4-linear-counterexample} the algebras \(A_X\) of these two spaces are both the free algebra on \(\Z[2]\oplus\Z[4]\), so the categories are equivalent. In the unbounded category the tensor product with the stalk distinguishes this pair by Proposition~\ref{prop:vi4-hopf-from-derived}. For the bounded question use instead the pair in Theorem~\ref{thm:vi4-linear-counterexample}.

The second question is whether every exact functor \(C(Y,\Z)\to C(X,\Z)\) comes from a morphism \(X\to Y\), and from only one. For the interpretation of \(C\) used here, the shift \(K\mapsto K[1]\) already gives a counterexample on a point, as Gemini~4 Neon observed. The only map of the point to itself preserves the constant sheaf \(\Z\), whereas \(\Z[1]\) has its nonzero cohomology in degree \(-1\). Even for tensor functors, existence and uniqueness can each fail.

\begin{proposition}\label{prop:vi4-functors-and-maps}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
    \item There are finite simply connected complexes \(X\) and \(X'\) and an equivalence from \(C(X',\Z)\) to \(C(X,\Z)\), compatible with the tensor product and with \(\omega\), that does not come from a map \(X\to X'\).
    \item There are two maps \(S^5\to S^3\) that are not homotopic, but for which the two functors from \(C(S^3,\Z)\) to \(C(S^5,\Z)\) are isomorphic, by an isomorphism that is compatible with the tensor product and with \(\omega\).
  \end{enumerate}
\end{proposition}

\begin{proof}
  (a) Restrict the equivalence of Theorem~\ref{thm:vi4-linear-counterexample}. If a map induced it, the map would give isomorphisms on integral cohomology by testing on the unit and its shifts. For finite complexes this implies an integral homology isomorphism by duality of perfect chain complexes, hence a homotopy equivalence by simple connectivity, as in Theorem~\ref{thm:vi4-detection-by-category}(c). But \(\pi_5(X)\ne\pi_5(X')\).

  (b) Let \(f\) be the composite \(\eta_3\eta_4\) and \(c\) the constant map. We have seen above that they are not homotopic. Let \(A=A_{S^3}\). Its homology is \(\Z[u]\) with \(u\) of degree~\(2\). The algebra \(A_{S^5}\) is the free algebra on one generator \(v\) of degree~\(4\). By Step~1 of the proof of Theorem~\ref{thm:vi4-linear-counterexample} the homotopy classes of the maps of algebras from \(A_{S^5}\) to an algebra \(B\) are the elements of \(H_4(B)\), and the homotopy classes of the homotopies between two maps in the same class are permuted simply transitively by \(H_5(B)\).

  The map \(f_*\colon A_{S^5}\to A\) sends \(v\) to a primitive element \(nu^2\) of \(H_4(A)\). As the comultiplication sends \(u^2\) to \(u^2\otimes1+2u\otimes u+1\otimes u^2\), this is possible only for \(n=0\). So \(f_*\) and \(c_*\) are homotopic. A homotopy \(k\) from \(f_*\) to \(c_*\) defines an isomorphism from the functor \(f^*\) to the functor \(c^*\) that is compatible with \(\omega\). It is compatible with the tensor product if two homotopies between maps from \(A_{S^5}\) to \(A\otimes A\) are in the same class: the one that \(k\otimes k\) defines by composition with the diagonal of \(A_{S^5}\), and the one that \(k\) defines by composition with the diagonal of~\(A\). They are in the same class because \(H_5(A\otimes A)=0\).
\end{proof}
\sourcecredit{The question occurs on the cancelled page \cite[scan~17]{GrothCote97}. The examples are ours. For comparison Holstein \cite[Example~8, p.~30]{Holstein2015Morita} treats the unsuspended Hopf map \(S^3\to S^2\). Its loop map sends the generator in degree two to the square of a generator in degree one, up to sign. That square is primitive, since the two middle terms cancel in odd degree.}

At the end of the page Grothendieck names constructions that one should interpret in terms of these categories: loop spaces, classifying spaces, suspensions, products, skeletons, and the killing of homotopy groups. For some of them the answer is contained in this section, if one replaces the triangulated category by the \(\infty\)-category \(\mathcal L(X)\), or by the algebra \(A_X\). For connected \(X\), \(A_X\) is the algebra of the \(\mathcal D(\Z)\)-linear endomorphisms of \(\omega\). Indeed \(\omega\) is represented by the free left module, so one takes the opposite of its endomorphism algebra. For the classifying space \(BG\) of a topological group \(G\) it is the algebra of the chains on~\(G\). For the suspension of a connected space \(Y\) it is the free algebra on the reduced chains of \(Y\), and for a product \(X\times Y\) it is \(A_X\otimes A_Y\). The algebra \(A_X\) alone does not determine \(X\), as the two suspensions above show. The diagonal of \(X\) gives it in addition a comultiplication.
\section{Two strata}\label{sec:vi4-two-strata}

\subsection*{Constructible stacks}

The homotopy type of a topos sees only its locally constant sheaves. In the second half of the July letter (scans~70 to~76) Grothendieck looks for a finer invariant that sees all constructible sheaves. For a finite partition \(P\) of \(X\) into locally closed strata he considers the stacks whose restrictions to the strata are locally constant. If the partition is ``equisingular'', these stacks should be described by a
finite diagram of ordinary homotopy types, attached to the strata and to the boundaries of tubular neighborhoods. The ``fine homotopy type'' of \(X\) should then be the limit over all \(P\). He explains the case of two strata. We give the proof in this case.

Let \(X\) be a topological space, \(i\colon X_0\to X\) a closed subspace and \(j\colon X_1\to X\) its complement. We suppose that \(X_0\) is \emph{equisingular} in \(X\), in the following sense (scan~72): there are a locally trivial fibration \(p\colon\Delta\to X_0\) and a homeomorphism, equal to the identity on \(X_0\), from an open neighborhood of \(X_0\) in \(X\) to the open
mapping cylinder
\[
  T=(\Delta\times[0,1))\cup_{\Delta\times\{0\}}X_0,
\]
in which \((\delta,0)\) is identified with \(p(\delta)\). In \(T\) a basis of neighborhoods of a point \(x\in X_0\) is given by the sets \(V\cup(p^{-1}(V)\times(0,\varepsilon))\), where \(V\) runs through the neighborhoods of \(x\) in \(X_0\) and \(\varepsilon>0\). (If the fibers of \(p\) are compact, this is the quotient topology.) Let \(q\colon\Delta\to X_1\) be the inclusion \(\delta\mapsto(\delta,\tfrac12)\). We suppose that \(X_0\), \(X_1\) and the
fibers of \(p\) are locally contractible. We have a diagram of spaces
\begin{equation}\label{eq:vi4-link-diagram}
  X_0\xleftarrow{\ p\ }\Delta\xrightarrow{\ q\ }X_1 .
\end{equation}
Up to homotopy \(\Delta\) is the ``deleted tubular neighborhood'' \(T\smallsetminus X_0\), and \(X\) is the amalgamated sum of \(X_0\) and \(X_1\) along \(\Delta\).

Let \(\mathcal{V}\) be the \(\infty\)-category of \(n\)-types for some \(n\), or \(\mathcal{D}(\Lambda)\) for a commutative ring \(\Lambda\). A sheaf \(F\) on \(X\) with values in \(\mathcal{V}\) is called \emph{\(P\)-constructible} if \(F_0=i^*F\) and \(F_1=j^*F\) are locally constant. We write \(\mathrm{Loc}(Z)\) for the \(\infty\)-category of locally constant sheaves with values in \(\mathcal{V}\) on a locally contractible
space \(Z\); it is \(\Fun(\Pi(Z),\mathcal{V})\). For \(\mathcal{V}=\mathcal{D}(\Lambda)\) we suppose that \(X\) has finite dimension.

\begin{theorem}\label{thm:vi4-two-strata}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(F_1\in\mathrm{Loc}(X_1)\) one has \(i^*j_*F_1=p_*q^*F_1\). This is a locally constant sheaf \(\phi(F_1)\), whose stalk at \(x\) is \(\Gamma(p^{-1}(x),q^*F_1)\).
\item The \(\infty\)-category of \(P\)-constructible sheaves on \(X\) is equivalent to that of the triples \((F_0,F_1,u)\) with \(F_0\in\mathrm{Loc}(X_0)\), \(F_1\in\mathrm{Loc}(X_1)\) and \(u\colon F_0\to\phi(F_1)\), or equivalently \(\tilde u\colon p^*F_0\to q^*F_1\).
\item Let \(\mathcal{E}\) be the \(\infty\)-category obtained from \(\Pi(X_0)\) and \(\Pi(X_1)\) by adding universally a natural transformation from \(\Pi(p)\) to \(\Pi(q)\):
\[
  \mathcal{E}=\Pi(X_0)\amalg_{\Pi(\Delta)\times\{0\}}\bigl(\Pi(\Delta)\times[1]\bigr)\amalg_{\Pi(\Delta)\times\{1\}}\Pi(X_1).
\]
The \(P\)-constructible sheaves with values in \(\mathcal{V}\) are the functors \(\mathcal{E}\to\mathcal{V}\). So they depend only on the homotopy type of the diagram \eqref{eq:vi4-link-diagram}.
\end{enumerate}
\end{theorem}

\sourcecredit{The case of two strata is stated in the letter, cote~134-2, scans~71--75. Descriptions of constructible sheaves by an exit path category go back to MacPherson, and for stacks to Treumann; see the introduction of \cite{BGH2020}. In the generality of conically stratified spaces they are due to Lurie
\cite[Appendix~A, Sections~A.5--A.9]{LurieHA}.}

\begin{proof}
(a) Let \(\pi\colon T\to X_0\) be the projection, and let \(F_1\in\mathrm{Loc}(X_1)\). As \(\pi i=\id\), there is a natural map \(\pi_*K\to\pi_*i_*i^*K=i^*K\) for every sheaf \(K\) on \(T\). For \(K=j_*F_1|_T\) it is a map from the direct image of \(F_1|_{\Delta\times(0,1)}\) under \(\Delta\times(0,1)\to\Delta\to X_0\) to \(i^*j_*F_1\). By the homotopy invariance of the sections of
locally constant sheaves, the restriction to \(\Delta\times\{\tfrac12\}\) identifies this direct image with \(p_*q^*F_1\). We compute the map \(p_*q^*F_1\to i^*j_*F_1\) on the stalks at \(x\). For a neighborhood \(V\) of \(x\) in \(X_0\) and for \(W=V\cup(p^{-1}(V)\times(0,\varepsilon))\) it is the restriction
\(\Gamma(p^{-1}(V)\times(0,1),F_1)\to\Gamma(p^{-1}(V)\times(0,\varepsilon),F_1)\), which is an equivalence, again by homotopy invariance. Since these \(W\) form a basis of neighborhoods of \(x\), the map is an equivalence on the stalks. If \(V\) is contractible and \(p\) is trivial over \(V\), then \(\Gamma(V,p_*q^*F_1)=\Gamma(p^{-1}(x),q^*F_1)\). So \(p_*q^*F_1\) is locally constant.

(b) The sheaves on \(X\) are equivalent to the triples \((F_0,F_1,F_0\to i^*j_*F_1)\), where \(F_0\) and \(F_1\) are arbitrary sheaves on \(X_0\) and on \(X_1\) \cite[Section~A.8]{LurieHA}. With~(a) this gives the first description of the \(P\)-constructible sheaves, and the second one follows by adjunction.

(c) By the definition of \(\mathcal{E}\) a functor \(\mathcal{E}\to\mathcal{V}\) consists of functors \(F_0\) on \(\Pi(X_0)\) and \(F_1\) on \(\Pi(X_1)\) and of a natural transformation \(p^*F_0\to q^*F_1\) of functors on \(\Pi(\Delta)\).
\end{proof}

The objects of \(\mathcal{E}\) are the points of \(X_0\) and of \(X_1\). The space of arrows from \(x_0\in X_0\) to \(x_1\in X_1\) is the space of pairs formed by a point \(\delta\) of \(\Delta\) and by paths from \(x_0\) to \(p(\delta)\) and from \(q(\delta)\) to \(x_1\). These are the paths that leave the closed stratum immediately, the exit paths. Inverting all arrows of \(\mathcal{E}\) one obtains the amalgamated sum in \(\cS\), that is, \(\Pi(X)\).

Conversely the \((n+1)\)-categories of \(P\)-constructible \(n\)-stacks, for all \(n\), determine \(\mathcal{E}\), as the letter expects (scan~77). Let \(\mathcal{V}\) be the \(\infty\)-category of \(n\)-types, and call an object \(c\) of \(\Fun(\mathcal{E},\mathcal{V})\) completely compact if the functor \(\Map(c,-)\), with values in \(\mathcal{V}\), commutes with all small colimits. By Yoneda's lemma the functors \(h^e=\tau_{\le n}\Map_{\mathcal{E}}(e,-)\) have this property. Every object is a colimit of functors \(h^e\); so the identity of a completely compact object \(c\) factors through some \(h^e\), and \(c\) is a retract of~\(h^e\). The corresponding idempotent is an endomorphism of \(e\) in \(\tau_{\le n}\mathcal{E}\), the category in which the spaces of arrows are replaced by their \(n\)-truncations. In \(\mathcal{E}\) all endomorphisms are invertible, so the idempotent is the identity and \(c\simeq h^e\). Therefore the completely compact objects form the opposite of \(\tau_{\le n}\mathcal{E}\). From \(\mathcal{E}\) and its functor to \(\{0<1\}\) one gets back the diagram~\eqref{eq:vi4-link-diagram}: \(\Pi(X_0)\) and \(\Pi(X_1)\) are the fibers, and \(\Pi(\Delta)\) is the space of the arrows that go from an object over \(0\) to an object over~\(1\).

\begin{remark}\label{rem:vi4-diagrams-of-types}
On scan~74 the letter observes that one should not work with a diagram in the homotopy category, but with the homotopy category of diagrams. With two strata this makes no difference for the isomorphism classes of diagrams \eqref{eq:vi4-link-diagram}, because a diagram of this shape in \(\Ho(\Top)\) lifts to a diagram of spaces, uniquely up to a (not unique) equivalence. It makes a difference for their morphisms, and so for the
functoriality in \(X\). An automorphism of the lifted diagram is given by automorphisms of the three spaces together with two homotopies, and different homotopies can act differently on constructible sheaves although they induce the same automorphism in the homotopy category. Note~(29) says that this behavior is typical of the derivator of homotopy types.
\end{remark}

\subsection*{The six operations}

On scan~74 Grothendieck leaves the six operations on sheaves as an exercise. We work out their description in these terms. Now \(\mathcal{V}=\mathcal{D}(\Lambda)\). We write a \(P\)-constructible complex as \(F=(F_0,F_1,u)\), with \(u\colon F_0\to\phi F_1\) and \(\phi=p_*q^*\). As \(p\) and \(q\) are maps of homotopy types, \(\phi\) is a functor between
categories of local systems, and it commutes with finite limits. There are natural maps \(\phi F_1\otimes\phi G_1\to\phi(F_1\otimes G_1)\) and \(\phi\,\uHom(F_1,G_1)\to\uHom(\phi F_1,\phi G_1)\), where \(\uHom\) and \(\otimes\) for local systems are computed on the stalks.

\begin{proposition}\label{prop:vi4-six-operations}
Let \(F=(F_0,F_1,u)\) and \(G=(G_0,G_1,v)\) be \(P\)-constructible complexes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(i^*F=F_0\), \(j^*F=F_1\), and \(i^!F\) is the fiber of \(u\).
\item \(i_*M=(M,0,0)\), \(j_!N=(0,N,0)\), \(j_*N=(\phi N,N,\id)\) for \(M\in\mathrm{Loc}(X_0)\) and \(N\in\mathrm{Loc}(X_1)\).
\item \(F\otimes G=(F_0\otimes G_0,F_1\otimes G_1)\), with the composite of \(u\otimes v\) and of \(\phi F_1\otimes\phi G_1\to\phi(F_1\otimes G_1)\).
\item \(\uHom(F,G)\) is \(P\)-constructible. Its restriction to \(X_1\) is \(\uHom(F_1,G_1)\), and its restriction to \(X_0\) is the fiber product
\[
  \uHom(F_0,G_0)\times_{\uHom(F_0,\phi G_1)}\phi\,\uHom(F_1,G_1),
\]
where the maps to \(\uHom(F_0,\phi G_1)\) are given by \(v\), and by \(\phi\,\uHom(F_1,G_1)\to\uHom(\phi F_1,\phi G_1)\) and \(u\). The gluing map is the second projection.
\item \(\Gamma(X,F)=\Gamma(X_0,F_0)\times_{\Gamma(\Delta,q^*F_1)}\Gamma(X_1,F_1)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a), (b) and (c) follow from the description of sheaves on \(X\) by triples, from the fiber sequence \(i^!F\to i^*F\to i^*j_*j^*F\), and from the fact that \(i^*\) and \(j^*\) commute with tensor products. For~(e) note that \(\Gamma(X_0,\phi F_1)=\Gamma(\Delta,q^*F_1)\).

(d) On a contractible open subset of \(X_1\) the sheaf \(\uHom(F_1,G_1)\) has the sections \(\Hom(M,N)\), where \(M,N\) are the values of \(F_1,G_1\). So it is the local system of the internal \(\Hom\) of the stalks. Let \(H\) be the triple described in~(d), and let \(K=(K_0,K_1,w)\) be any sheaf on \(X\), where \(K_0,K_1\) are arbitrary and \(w\colon K_0\to i^*j_*K_1\). Maps \(K\otimes F\to G\) are pairs of maps
\(a_1\colon K_1\otimes F_1\to G_1\) and \(a_0\colon K_0\otimes F_0\to G_0\) with a homotopy between the two maps \(K_0\otimes F_0\to\phi G_1\) that they define. They are the same thing as pairs of maps \(b_1\colon K_1\to\uHom(F_1,G_1)\) and \(b\colon K_0\to\uHom(F_0,G_0)\) with a homotopy between the two maps \(K_0\to\uHom(F_0,\phi G_1)\). As the second of these maps factors through \(\phi\,\uHom(F_1,G_1)\) by means of \(b_1\) and
\(w\), such data are the same thing as a map \(K_1\to H_1\) and a map \(K_0\to H_0\) that are compatible with \(w\) and with the second projection, that is, a map \(K\to H\). So \(H=\uHom(F,G)\).
\end{proof}

\sourcecredit{Parts (a) and~(b) are the general description of sheaves on \(X\) by gluing \cite[Section~A.8]{LurieHA}. The formula for \(\uHom(F,G)\) in~(d) is ours.}

\begin{remark}\label{rem:vi4-maps-of-stratified-spaces}
Scan~75 asks the same for a map \(f\colon X\to Y\) that sends strata into strata. Let \(\mathcal{E}_X\) and \(\mathcal{E}_Y\) be the categories of Theorem~\ref{thm:vi4-two-strata}. The stalk of \(f^*F\) at a point \(x\) is the stalk of \(F\) at \(f(x)\). So \(f\) induces a functor \(\Pi(f)\colon\mathcal{E}_X\to\mathcal{E}_Y\) such that \(f^*\), on constructible sheaves, is the composition with \(\Pi(f)\). For arbitrary stratifications of a large class of spaces this is a theorem of Haine, Porta and Teyssier \cite[Theorem~0.3.1(2)]{HainePortaTeyssier2026}. Suppose that \(f_*\) transforms constructible sheaves into constructible ones. This is so if \(f\) is proper and if, over each stratum of \(Y\), it is locally trivial as a map of stratified spaces, which is the situation of the letter. Then \(f_*\) is right adjoint to \(f^*\) on constructible sheaves, that is, it is the right Kan extension along \(\Pi(f)\). So \(f^*\) and \(f_*\) can be expressed by the homotopy types and the maps between them. For complexes with perfect stalks one obtains \(f^!\) and \(f_!\) from them by means of the duality of Proposition~\ref{prop:vi4-two-strata-duality}, if its hypotheses are satisfied for \(X\) and~\(Y\).
\end{remark}

The duality needs hypotheses on the strata. The letter supposes them to be non-singular, since he wants the dualizing complexes to belong to the same category and anticipates difficulties in the singular case.

\begin{proposition}\label{prop:vi4-two-strata-duality}
Suppose that \(X_0\) and \(X_1\) are topological manifolds of dimensions \(d_0\) and \(d_1\) and that \(p\colon\Delta\to X_0\) is a locally trivial fibration whose fibers are closed manifolds of dimension \(d_1-d_0-1\). Let \(\omega_X=a^!\Lambda\), for \(a\colon X\to\mathrm{pt}\), and let \(D=\uHom(-,\omega_X)\), \(D_0=\uHom(-,\omega_{X_0})\), \(D_1=\uHom(-,\omega_{X_1})\).
Then \(\omega_X\) is \(P\)-constructible, there is a natural equivalence \(\phi D_1(N)\simeq D_0(\phi N)[1]\) for \(N\in\mathrm{Loc}(X_1)\), and for a \(P\)-constructible complex \(F=(F_0,F_1,u)\)
\[
  D(F)=\bigl(D_0(i^!F),\ D_1(F_1),\ \partial\bigr),\qquad\partial\colon D_0(i^!F)\to D_0(\phi F_1)[1]\simeq\phi D_1(F_1),
\]
where \(\partial\) comes from the fiber sequence \(i^!F\to F_0\xrightarrow{u}\phi F_1\). If the stalks of \(F\) are perfect complexes, then \(F\to DD(F)\) is an equivalence.
\end{proposition}

\begin{proof}
One has \(j^*\omega_X=\omega_{X_1}\) and \(i^!\omega_X=\omega_{X_0}\). These are locally constant, and so is \(\phi\omega_{X_1}\). By the fiber sequence \(i^!\omega_X\to i^*\omega_X\to\phi\omega_{X_1}\) the sheaf \(i^*\omega_X\) is locally constant.

For every complex \(F\) one has \(j^*D(F)=D_1(F_1)\) and \(i^!D(F)=D_0(i^*F)\). From \(i^*D(F)\otimes i^!F\to i^!(D(F)\otimes F)\to i^!\omega_X\) we get a natural map
\begin{equation}\label{eq:vi4-i-star-duality}
  i^*D(F)\longrightarrow D_0(i^!F).
\end{equation}
We show that it is an equivalence if \(F\) is \(P\)-constructible. Because of the fiber sequence \(j_!F_1\to F\to i_*F_0\) it is enough to consider \(F=i_*M\) and \(F=j_!N\) with locally constant \(M,N\). In the first case both sides are \(D_0(M)\). In the second case \(D(F)=j_*D_1(N)\) and \(i^!F=\phi(N)[-1]\), by Proposition~\ref{prop:vi4-six-operations}(a),(b), and
\eqref{eq:vi4-i-star-duality} is the map \(\phi D_1(N)\to D_0(\phi N)[1]\) that is adjoint to
\[
  \phi D_1(N)\otimes\phi(N)\to\phi(\omega_{X_1})\xrightarrow{\ b\ }\omega_{X_0}[1],
\]
where \(b\) is the boundary map of \(i^!\omega_X\to i^*\omega_X\to\phi\omega_{X_1}\). The map \(q\) is the inclusion of a hypersurface in the open subset \(\Delta\times(0,1)\) of \(X_1\), with a normal direction, so \(q^*N=q^!N[1]\) and \(q^*\omega_{X_1}=\omega_{\Delta}[1]\). Thus \(\phi\omega_{X_1}=p_*\omega_{\Delta}[1]\), and \(b\) is, up to sign, the trace map
\(p_*\omega_{\Delta}\to\omega_{X_0}\), shifted by~\(1\). Indeed, as \(p\) is proper and \(\omega_{\Delta}=p^!\omega_{X_0}\) is invertible, the maps \(p_*\omega_{\Delta}\to\omega_{X_0}\) correspond to the locally constant functions \(\Delta\to\Lambda\), and the trace to the function~\(1\). Such a function is determined by its restrictions to the fibers of \(p\). Over a point \(x\) of \(X_0\) one replaces \(X\) by the open cone on the closed manifold \(p^{-1}(x)\), and \(b\) by the augmentation of its chains. Moreover \(q^*D_1(N)=\uHom(q^*N,q^*\omega_{X_1})=D_{\Delta}(q^*N)[1]\). So the pairing is the one of the duality theorem for the proper map \(p\), \(p_*D_{\Delta}(q^*N)\simeq D_0(p_*q^*N)\),
and \eqref{eq:vi4-i-star-duality} is an equivalence. This proves the formula for \(\phi D_1(N)\).

The gluing map of \(D(F)\) is the map \(i^*D(F)\to i^*D(j_!F_1)=\phi D_1(F_1)\) defined by \(j_!F_1\to F\). By naturality it corresponds to the map \(D_0(i^!F)\to D_0(i^!j_!F_1)\) defined by \(i^!j_!F_1=\phi(F_1)[-1]\to i^!F\), and this is \(\partial\).

If the stalks of \(F\) are perfect complexes, then so are those of \(\phi F_1\), because the fibers of \(p\) are compact manifolds, and those of \(i^!F\). The map \(F\to DD(F)\) induces on \(j^*\) the map \(F_1\to D_1D_1(F_1)\), and on \(i^!\) the map \(i^!F\to D_0D_0(i^!F)\). Both are equivalences, so \(F\to DD(F)\) is an equivalence.
\end{proof}

\sourcecredit{That duality exchanges \(i^*\) and \(i^!\) is standard \cite[Propositions~3.1.13 and~3.4.3]{KashiwaraSchapira1990}. The formula for the dual of a triple is ours.}

\begin{example}\label{ex:vi4-cone-duality}
Let \(X\) be the open cone on a closed manifold \(\Delta\) of dimension \(d-1\), with \(X_0\) the vertex. Here \(\phi(N)=\Gamma(\Delta,N)\). For \(F=\Lambda_X\) one has \(i^!F=\widetilde{C}^*(\Delta,\Lambda)[-1]\), the reduced cochains, and the proposition says that the stalk of \(\omega_X\) at the vertex is the dual of this complex, \(\widetilde{C}_*(\Delta,\Lambda)[1]\). If \(\Delta\) is a homology sphere, then this is \(\Lambda[d]\), and \(\omega_X\) is locally constant. In general the
cohomology sheaves of \(\omega_X\) at the vertex are spread over the degrees between \(-d\) and \(-1\). So the constructible complexes on \(X\) can be dualized in terms of the homotopy type \(\Delta\) and of its fundamental class.
\end{example}

\sourcecredit{The computation of the dualizing complex at the vertex of a cone is standard; compare \cite[Proposition~3.4.3]{KashiwaraSchapira1990}.}

\subsection*{Are there enough equisingular partitions?}

For a finite partition \(P\) of a scheme \(X\) into regular connected strata the letter wants the \(P\)-constructible torsion sheaves, of torsion prime to the characteristics, to be stable under the usual operations, including \(R\,\mathit{Hom}\) and \(Rj_*j^*\), where \(j\) is the inclusion of a stratum. This is a strong condition on the singularities of \(X\) along the strata. Grothendieck expects that an excellent scheme nevertheless has arbitrarily fine partitions of this kind (scan~71).

For complex varieties he is right. Let \(X\) be a complex algebraic variety and let \(Y_1,\dots,Y_r\) be locally closed subvarieties. There is a Whitney stratification of \(X\) with smooth connected algebraic strata such that every \(Y_i\) is a union of strata \cite[Théorème~2.2]{Verdier1976}. By Thom and Mather every point of \(X(\C)\) has a neighborhood that is, together with its strata, the product of a space \(\R^i\) and of the open cone over a compact stratified space \cite[Theorem~3.6]{NoceraVolpe2023}. So if a sheaf is locally constant along the strata, then the usual operations transform it into sheaves with the same property.

The letter adds that a compact tame space with an equisingular partition into smooth strata is glued in a canonical way from a finite diagram of manifolds with boundary, whose arrows are locally trivial fibrations and inclusions of parts of the boundaries (scans~74--75). This is now known in the following form. A Whitney stratified space is conically smooth in the sense of Ayala, Francis and Tanaka \cite[Theorem~2.25]{NoceraVolpe2023}. These authors replace the singular strata of such a space \(X\) by their links, one after another, and they obtain a manifold with corners that is mapped onto \(X\). The parts of its boundary are bundles over the strata, the fibers of which are compact manifolds with corners, and \(X\) is recovered from them by gluing \cite[Corollary~7.3.7 and Theorem~7.3.8]{AyalaFrancisTanaka2017}.

In characteristic \(p\) the expectation is false, already for the affine plane. We use the étale topology.

\begin{proposition}\label{prop:vi4-no-equisingular-partition}
Let \(k\) be an algebraically closed field of characteristic \(p>0\), and let \(\Lambda\ne0\) be a finite ring in which \(p\) is invertible. Let \(P\) be a finite partition of the affine plane \(\mathbb A^2\) over \(k\) into locally closed subsets, and let \(j\colon U\to\mathbb A^2\) be the inclusion of its open stratum. If the complement of \(U\) is not finite, there is a locally constant constructible sheaf \(F\) of \(\Lambda\)-modules on \(U\) such that the restriction of \(j_*F\) to some stratum is not locally constant.
\end{proposition}

\begin{proof}
Let \(\pi\colon\mathbb A^2\to\mathbb A^2\) be the morphism \((t,y)\mapsto(x,y)\) with \(x=t^{p-1}(t-y)^p\). It is finite. The derivative of \(x\) with respect to \(t\) is \(-t^{p-2}(t-y)^p\), and it vanishes only at points with \(x=0\). So \(\pi\) is étale over the open set \(V\) defined by \(x\ne0\), and \(G=\pi_*\Lambda\) is locally constant on~\(V\). As the source of \(\pi\) is normal, \(G\) is the direct image of its restriction to~\(V\). The fiber of \(\pi\) over a point \((0,y)\) consists of the points with \(t=0\) and \(t=y\). So the stalk of \(G\) at \((0,y)\) is \(\Lambda^2\) for \(y\ne0\), but it is \(\Lambda\) at the point \((0,0)\).

Let \(f=0\) be the reduced equation of the union of all curves in the complement of \(U\). One of the strata, \(D\), contains a non-empty open subset of such a curve. Let \(q\in D\) be a smooth point of the curve \(f=0\) such that \(D\) contains a neighborhood of \(q\) in this curve, and let \(l\) be a polynomial of degree one such that \(l(q)=0\) and such that \(df\) and \(dl\) are linearly independent at~\(q\). The morphism \(h=(f,l)\) from the plane to itself is étale at \(q\), and \(h(q)=(0,0)\). It sends \(U\) into \(V\), so \(F=(h^*G)|_U\) is locally constant. As the formation of direct images commutes with étale base change, \(j_*F\) is equal to \(h^*G\) in a neighborhood of~\(q\). The restriction of \(l\) to \(D\) is étale at \(q\), so \(l(q')\ne0\) for the points \(q'\ne q\) of \(D\) that are close to~\(q\). Hence the stalk of \(j_*F\) is \(\Lambda^2\) at these points and \(\Lambda\) at~\(q\).
\end{proof}

\sourcecredit{The expectation is on scan~71 of the letter. That wild ramification excludes uniform stratifications is well known for proper morphisms; see the example with Artin--Schreier sheaves in \cite[0.3]{Orgogozo2019}. The proposition is ours.}

So the only partitions of the plane that satisfy the condition of the letter are those whose open stratum has a finite complement. The sheaf \(F\) is wildly ramified along \(D\). If one admits only the sheaves \(F\) that are tamely ramified, in a suitable sense, along a given stratification, then for every \(i\) there is one stratification of \(X\) along which all sheaves \(R^ij_*j^*F\) are constructible. Orgogozo proves this for quasi-excellent schemes, with a notion of tameness that is due to Gabber \cite[Proposition~1.5.4 and Théorème~4.1.1]{Orgogozo2019}.

\subsection*{The fine homotopy type of a scheme}

For schemes the letter asks for an étale counterpart of the boundary \(\Delta\) of a tubular neighborhood. On scan~72 the ambient space for \(X_0\) is typed as \(X_1\). We read \(X\), as on scan~174 of the French letter. Suppose \(X\) quasi-compact and quasi-separated and \(X_1\) quasi-compact. The two strata are disjoint, so one must still say what connects them. In Deligne's oriented fiber product
\[
             (X_0)_{\text{\normalfont \'et}}
             \overset{\leftarrow}{\times}_{X_{\text{\normalfont \'et}}}
             (X_1)_{\text{\normalfont \'et}}
\]
one keeps the specialization between the images of the two geometric points. Its profinite shape is the deleted tubular neighborhood of Barwick, Glasman and Haine. For \(i\colon X_0\hookrightarrow X\) closed and \(j\colon X_1\hookrightarrow X\) the complementary open immersion, the link is tested on a \(\pi\)-finite space \(T\) by
\[
           \Map(\widehat\Delta,T)
              \simeq \Gamma(X_0,i^*j_*\underline T).
\]
Here \(\underline T\) is the constant étale sheaf of spaces on \(X_1\), and \(\pi\)-finite means truncated, with finitely many components and finite homotopy groups at every base point. Indeed the direct image from the oriented product to the closed stratum of the pullback from the open stratum is \(i^*j_*\) by oriented base change for truncated objects. The étale topoi here are bounded coherent and the morphisms coherent by the quasi-compactness assumptions. Take global sections \cite[Theorem~7.1.7, §§10.4 and 12.7]{BGH2020}.

The pushout of the resulting span in profinite spaces is the profinite étale homotopy type of \(X\). To see the gluing on tests, apply the open and closed recollement, as in the description by triples in the proof of Theorem~\ref{thm:vi4-two-strata}, to maps from the terminal sheaf into the constant sheaf on \(X\). A section on each stratum and a path between the induced sections on the link give just the required homotopy pullback. See \cite[Proposition~12.7.3 and 12.7.4]{BGH2020} for this van Kampen theorem and the comparison with the earlier formulation of Friedlander using Cox's construction, to which note~(28) of the letter refers.

What survives the passage to finer stratifications? Let \(\mathrm{Gal}(X)\) be the profinite category of geometric points with their étale specializations. The exodromy theorem of Barwick, Glasman and Haine \cite[0.5.2, 0.6.1--2, §13]{BGH2020} identifies constructible étale sheaves of spaces with continuous functors from \(\mathrm{Gal}(X)\) to \(\pi\)-finite spaces. For constructible complexes in their sense the targets are perfect complexes over a finite ring, or over a noetherian \(I\)-adically complete ring \(\Lambda\) with all \(\Lambda/I^m\) finite, using continuity in the latter case. This realizes the proposal on scan~76 with these finiteness conditions. Inverting the arrows level by level recovers the étale shape \emph{up to protruncation}. The comparison induces an equivalence on tests by every truncated space and gives all the homotopy progroups \cite[Theorem~12.5.1]{BGH2020}.

\subsection*{The finiteness theorem}

The last paragraph of App.~17 asks for much more. For a scheme of finite type over an algebraically closed field \(k\), should the ordinary homotopy types entering the diagram for a good stratification come from finite polyhedra, even from compact manifolds with boundary? Grothendieck specifies the comparison he has in mind. Take the profinite completions of Artin and Mazur away from the characteristic, using all primes in characteristic zero. In positive characteristic he singles out the difficulty of varieties that resist lifting even up to birational equivalence.

\sourcecredit{Grothendieck's July letter to Breen \cite[scans~181--182]{GrothCote134-2}. Compare Ronald Brown's English extract on scan~142 and the version on scans~75--76, translated by Brown with the help of Lawrence Breen and Jean-Louis Loday and revised by Grothendieck (scan~38). See also \href{https://arxiv.org/pdf/2111.01000v2\#page=56}{p.~45, just before App.~18}, in the edition by Mateo Carmona with Ulrik Buchholtz \cite{Grothendieck2021PursuingStacks}.}

There are two different finiteness conditions here. A circle is a finite polyhedron, though its fundamental group is infinite. The \(\pi\)-finite spaces above are the \emph{tests} for the completion. The question concerns the space we complete.

\smallskip
\noindent\emph{Over the complex numbers.}
For a finite stratification by Zariski locally closed sets the exit path \(\infty\)-category of \(X(\C)\) is finite. In the terminology of Haine, Porta and Teyssier this means that it can be built from \(\varnothing\), the point and the arrow \([1]\) by finitely many pushouts in \(\infty\)-categories \cite[5.1.7, 5.3.13 and A.3.1]{HainePortaTeyssier2026}. On an affine chart take real and imaginary parts of the coordinates and equations. The resulting real algebraic set has the given stratification by real Zariski locally closed sets. In the proof of their theorem one takes the closure in real projective space and triangulates compatibly with the strata and the part at infinity. Restriction to the affine part and localization of the finite face category at the arrows inside the strata give the assertion. Finite open covers suffice to pass to \(X\). For a separated scheme the intersections of the affine charts are affine. In general an intersection is a quasi-compact open of an affine, so the separated case applies to the intersections. Use 5.1.7(5) on the cover.

For two strata we can read off the three \emph{spaces}. An \(\infty\)-category conservative over \([1]\) is specified by a span of spaces as in \eqref{eq:vi4-link-diagram}. Its middle term is the space of arrows over \(0\to1\), with source and target giving the two maps. There is no longer strictly increasing chain on which to impose a composition condition \cite[A.1.5]{HainePortaTeyssier2026}. Give every piece in the finite pushout presentation its map to \([1]\) by composition. Now invert the arrows over identities in each piece. This preserves pushouts into the category of conservative objects, being left adjoint to the inclusion \cite[A.2.2 and A.3.2]{HainePortaTeyssier2026}. It leaves the final exit category unchanged. Each generator now has only points or empty spaces in its span, since an arrow over an identity contracts to a point. Pushouts of spans are formed term by term. Hence all three spaces have the homotopy type of finite polyhedra. Indeed a homotopy pushout of finite polyhedra is modeled by a double mapping cylinder after simplicial approximation.

By stratified Riemann existence \cite[12.6.3--7]{BGH2020}, the profinite completion of this exit category over the indexing poset is the étale stratified homotopy type. Here one can use the description by constructible sheaves even for a coarsening of a conical stratification. The analytic exit category for the coarsening is the localization just described \cite[Theorem~5.1.7(2)]{HainePortaTeyssier2026}. In the two-stratum case completion too is term by term, since the composition condition is vacuous \cite[10.4.3, 12.7]{BGH2020}. This proves the assertion for the two strata and their link, including the two maps. For a single stratum one simply inverts all arrows. With more strata, categorical finiteness alone gives no such termwise argument for arbitrary chains. There one has to form homotopy fiber products, and even the homotopy fiber product of two points over a circle has infinitely many components.

\smallskip
\noindent\emph{Changing the algebraically closed field of characteristic zero.}
For the diagram we must compare the sections on the link as well as those on the strata. Descend \(X\) and its closed and open pieces to a finitely generated subfield of \(k\), take its algebraic closure inside \(k\), and embed that closure in \(\C\). It suffices to compare along an extension \(k\subset K\) of algebraically closed fields of characteristic zero. The map \(\Spec K\to\Spec k\) is prosmooth. Each finitely generated \(k\)-subalgebra of \(K\) becomes smooth after inverting a nonzero element, so the smooth ones are cofinal. Nonabelian smooth base change \cite[1.9 and Corollary~2.30]{HaineHolzschuhWolf2024} compares sections of constructible sheaves of spaces along this extension by application to the structure morphism. Indeed the étale topoi of the two fields are both the topos of spaces. Applied to \(j\) it identifies the pullback of \(j_*\underline T\) with \(j_{K*}\underline T\).

For the second application, to the structure morphism of \(X_0\), we need finiteness of \(i^*j_*\underline T\). Here is the verification. For a finite set or a finite groupoid, \(j_*\underline T\) is constructible by Orgogozo's theorem over a point \cite[Théorème~2.2]{Orgogozo2003}, \cite[§1]{Orgogozo2007Erratum}. See the proof on p.~\pageref{vi4-generic-base}. Suppose \(T\) is an \(n\)-type, \(n\ge2\), and write
\[
    F=j_*\underline T,\qquad B=j_*\underline{\tau_{\le n-1}T}.
\]
Assume \(B\) constructible. Over a section \(b\) of \(B\) on an étale neighborhood \(V\to X\) of finite type the fiber \(F_b\) is the direct image of an \(n\)-gerbe on \(V\times_X X_1\), with finite locally constant abelian band \(M\) pulled back from the Postnikov system. As in the argument on p.~\pageref{vi4-common-open}, write \(j_V\) for the open immersion into \(V\). Then \(F_b\) is the space of paths from the class of this gerbe to zero in
\[
                    j_{V*} K(M,n+1).
\]
This follows from the classification of banded gerbes and preservation of pullbacks by \(j_{V*}\) \cite[Theorem~1.15]{HaineHolzschuhWolf2024}. The homotopy sheaves in degrees \(0\le a\le n+1\) at zero, including the sheaf of components, are \(R^{n+1-a}j_{V*}M\). They are constructible by Deligne's finiteness theorem \cite[Théorèmes de finitude, 1.1]{SGA4half}, since the base is a field of characteristic zero and \(M\) is killed by an invertible integer.

To spell out the local constancy argument, a \(\pi\)-finite space admits a Kan model finite in each degree. For example in a minimal Kan complex the vertices represent the components, and for each fixed fillable boundary the fillers up to homotopy relative to the boundary form a torsor under a finite homotopy group. Thus maps from a constant such space to an \(m\)-truncated sheaf commute with taking stalks. Only the finite \((m+1)\)-skeleton is needed, and stalks preserve finite limits. Consequently a truncated sheaf of abelian group spaces with finite locally constant homotopy sheaves is locally constant. At a geometric point extend the identity of its stalk to a map from that constant space on a neighborhood. Compare on components and at one section per component. The finitely many maps of finite local systems are isomorphisms after shrinking, using translations to identify homotopy sheaves at other sections. Apply this on a common stratification to the displayed object. Its two sections and the path space between them then vary locally constantly with \(\pi\)-finite fibers, after local trivialization. This proves constructibility of \(F_b\).

Finally take a geometric generic point of any irreducible closed subset of \(X\). On an étale neighborhood in \(X\) choose a section \(b\) for each of the finitely many components of the stalk of \(B\). On the closed subset near this point, pass to an étale neighborhood on which \(B\) is constant and the chosen sections correspond to fixed representatives, shrinking along the subset. Each of the finitely many \(F_b\) becomes locally constant there by the preceding argument. The stalk of \(F\) is therefore \(\pi\)-finite. Extend its identity as above, this time over the constant base \(B\), keeping the homotopy to the projection. This is possible by the same finite-skeleton argument applied to the fiber of the mapping space over that projection. On pulling back to each representative the map is an equivalence near the point, since it is a map between local systems and an equivalence at the point. These representatives cover \(B\) on components. Thus \(F\) is locally constant on a dense open of the closed subset, by étale descent. Noetherian induction proves constructibility on \(X\). This verifies the second use of smooth base change. All comparisons are natural in \(T\) and commute with the restriction and unit maps giving the span.

\smallskip
\noindent\emph{A finite diagram of classifying spaces.}
How much of App.~17 follows by covering a scheme with affines? Fix an algebraically closed field \(k\) of characteristic \(p>0\). Write \(\pi_1\) for the full profinite étale fundamental group. Achinger proves that for every connected affine \(\mathbf F_p\)-scheme \(V\), geometric point \(v\) and finite locally constant abelian sheaf \(M\),
\[
 H^i_{\mathrm{cont}}(\pi_1(V,v),M_v)
                  \ \xrightarrow{\ \sim\ }\ H^i_{\text{\normalfont \'et}}(V,M)
 \qquad (i\geq 0).
\]
Thus \(V\) is a \(K(\pi,1)\) even when the order of the coefficients is divisible by \(p\) \cite[preprint, Theorem~1.1.1 and §4.1]{Achinger2017Wild}. For finite étale torsors the comparison already holds by the definition of \(\pi_1\). Passing up the Postnikov tower gives the comparison on all \(\pi\)-finite tests. Indeed, after a map to the preceding stage has been chosen, its obstruction and the space of lifts are computed with the pulled-back finite local system, by the same gerbe description as above. The comparison identifies the obstruction, and, when there is a lift, the homotopy groups of the space of lifts at that lift and the action on the components. Thus the profinite shape is \(B\pi_1(V,v)\), understood as the system of classifying spaces of finite quotients.

Here is how the affine hypothesis enters Achinger's proof \cite[preprint, §§2--5]{Achinger2017Wild}. One has to kill each positive-degree class on some finite étale cover. It suffices to do so for local systems of finite-dimensional \(\mathbf F_\ell\)-vector spaces, for all primes \(\ell\), by a filtration and the long exact sequence. In degree one pull the torsor back along itself. For \(\ell=p\) trivialize the system by a finite étale cover. The cover is affine, so the Artin--Schreier sequence and vanishing for the structure sheaf give the assertion in higher degrees.

For \(\ell\ne p\) the heart of the argument is on affine space. For the step from \(n\) to \(n+1\), \(n\geq 1\), choose the projection
\[
  (x_1,\ldots,x_n,t)\longmapsto(x_1-t^2,x_2,\ldots,x_n)
\]
after a general affine change fixing \(x_1\), chosen for the sheaf. Over a finite field one may first make a finite extension. Why the square? At infinity on the fiber above \(y\) put \(s=1/t\). In the chart with denominator \(x_1\), adjoin \(w\) with \(w^2=1/x_1\). On the lifted germ take
\[
 w=\frac{s}{\sqrt{1+y_1s^2}},\qquad
 \frac{x_i}{x_1}=\frac{y_i s^2}{1+y_1s^2}\ (2\leq i\leq n),\qquad
 \frac{t}{x_1}=\frac{s}{1+y_1s^2}.
\]
The root has constant term one. In characteristic two it is \(1+\sqrt{y_1}s\) over the geometric point. Thus even in characteristic two the chosen germ has parameter \(s\). Its tangent vector is \((1,0,\ldots,0,1)\) for every \(y\). In the last \(n\) coordinates these changes induce translations of the point and invertible linear changes of the nonzero tangent component. They leave the \(w\)-component fixed at one. Thus they move the pair into a dense open set where point and direction determine the Swan conductor. This is Achinger's use of T.~Saito's characteristic cycle formula \cite[preprint, Corollary~2.3.4 and Theorem~3.2.1]{Achinger2017Wild}. Constancy of that conductor gives locally constant direct images with base change by the Deligne--Laumon criterion applied also to the dual, followed by duality \cite[preprint, Corollary~2.2.2]{Achinger2017Wild}. Only degrees zero and one occur, by the affine curve theorem. In total degree \(i>1\) first kill the image in degree \(i-1\) with coefficients in \(R^1\) by a finite étale cover of the base. Leray leaves a class from degree \(i\) with coefficients in \(R^0\). Kill that on a further such cover. The induction applies again because the \(K(\pi,1)\) property passes to finite étale covers.

On a finite type affine scheme étale over affine space one can make the map finite by adding \(p\)-th powers to the coordinates in Noether normalization. They leave the differentials unchanged. Achinger attributes the device to Abhyankar, citing also Kedlaya and Katz \cite[preprint, Proposition~5.2.1 and Remark~5.2.2]{Achinger2017Wild}. For a closed subscheme of affine space, pass to the henselization along it. This is a limit of such affine étale neighborhoods. Finite étale covers and cohomology with finite locally constant coefficients pass to this limit. Restriction to the closed subscheme preserves the covers by henselianity and the cohomology by Gabber's theorem \cite[Theorem~1]{Gabber1994Affine}. Finally any connected affine \(\mathbf F_p\)-scheme is the limit obtained from its finitely generated \(\mathbf F_p\)-subalgebras.

Thus for a smooth connected quasi-projective \(X/k\) a finite affine open cover gives a finite diagram of classifying spaces computing the profinite type \cite[preprint, Corollary~1.7.1]{Achinger2017Wild}. Indeed \(X\) is irreducible. Choose a common geometric generic point. For each nonempty set of indices take the intersection of the corresponding opens, affine by separatedness, and use the inclusions from smaller opens to larger ones. The homotopy colimit has the asserted property since sections of every constant \(\pi\)-finite test sheaf on \(X\) are the limit of its sections on this diagram, by repeated gluing for two opens. The index set is finite. We still have to understand each classifying space after completion away from \(p\).

\smallskip
\noindent\emph{The affine line.}
Over \(k\), every connected finite étale cover of \(\mathbb A^1\) tame at infinity has degree one. Indeed, normalize \(\mathbb P^1\) in its function field. If \(d\) is the degree and \(r\) the number of points above infinity, Riemann--Hurwitz gives
\[
  2g-2=-2d+\sum_{x\mid\infty}(e_x-1)=-d-r .
\]
Tameness gives the indicated different exponents by writing a parameter downstairs as \(u s^{e_x}\), with \(s\) a parameter upstairs and \(u\) a unit. The derivative has order \(e_x-1\) since \(p\nmid e_x\) \cite[Tag~\href{https://stacks.math.columbia.edu/tag/0C1B}{0C1B}]{StacksProject}. Thus \(d+r\leq 2\). This applies in particular to every Galois cover of order prime to \(p\).

Here one must distinguish two group assertions in using Haine, Holzschuh and Wolf \cite[Corollary~4.20, p.~40]{HaineHolzschuhWolf2024}. The maximal prime-to-\(p\) quotient is trivial. The assertion in the proof that the full group is pro-\(p\) would force every connected finite étale cover to have \(p\)-power degree, since each is a transitive finite set for that group. For every prime \(\ell\ne p\) the polynomial
\[
                    t\longmapsto t^{p\ell}-t
\]
gives a connected cover of degree \(p\ell\), étale since the derivative is \(-1\). The group of its Galois closure has order divisible by \(\ell\), since it acts transitively on the sheets. It has no quotient of order \(\ell\).

To prove the corollary, test the line on a connected \(\pi\)-finite space whose homotopy groups have order prime to \(p\). For the first stage every such torsor is trivial, with constant automorphisms, by the calculation at infinity. All the coefficient systems in the successive lifting problems are now constant, since the actions factor through the fundamental group of the test space. In positive degrees their cohomology vanishes. In degree one this follows again from the torsor calculation, and in higher degrees from Artin's affine curve theorem \cite[IX, Corollaire~5.7]{SGA4}. See also \cite[Tag~\href{https://stacks.math.columbia.edu/tag/03RR}{03RR}]{StacksProject} with \(g=0\) and \(r=1\). Consequently evaluation at zero gives an equivalence on tests, by the same Postnikov argument. Disconnected tests follow by connectedness of the line. This proves that its completed type is a point. Purely inseparable extension to the algebraic closure does not change the étale site \cite[VIII, Théorème~1.1]{SGA4}, so the argument applies over a separably closed field as well. The Künneth formula of Haine, Holzschuh and Wolf \cite[Example~4.11]{HaineHolzschuhWolf2024}, with one factor smooth, now gives their affine-line invariance for every quasi-compact quasi-separated scheme over this field.

\smallskip
\noindent\emph{The two-sphere and a class that needs wild ramification.}
Consider the complement
\[
             U=(\mathbb P^1_k\times\mathbb P^1_k)\setminus\Delta
\]
of the diagonal. Two distinct lines in \(k^2\) give the projection onto the first along the second. Its rows have the form \((a,b),(c,1-a)\) with \(bc=a(1-a)\). Conversely such a matrix is idempotent by its characteristic polynomial and has rank one everywhere. Image and kernel are complementary line subbundles, so the constructions are inverse also in families. In particular \(U\) is affine. For \(p\ne 2\), putting \(x=-2b,\ y=2c,\ z=2a-1\) gives \(xy=(z+1)(z-1)\), Achinger's example \cite[preprint, Remark~7.2.3]{Achinger2017Wild}.

Over the chart \([1:t]\) of the first factor the second line has unique coordinates \([s:1+st]\). Interchanging the two coordinates gives the other trivialization. The projection is thus an affine-line bundle. The preceding invariance on both charts and their intersection, followed by gluing, identifies its prime-to-\(p\) type with that of \(\mathbb P^1_k\). This is the completion of the two-sphere away from \(p\), by lifting the projective line as in the specialization argument below.

We can see the degree-two class directly. The two affine planes have trivial Picard groups and only constant units. The units of their intersection are \(k^\times t^{\mathbf Z}\). Hence \(\operatorname{Pic}(U)=\mathbf Z\), generated by the pullback \(L\) of \(\mathcal O(1)\). For every prime \(\ell\ne p\) the Kummer sequence \cite[Tag~\href{https://stacks.math.columbia.edu/tag/03PK}{03PK}]{StacksProject} gives
\[
   \operatorname{Pic}(U)/\ell \ \hookrightarrow\ H^2_{\text{\normalfont \'et}}(U,\mu_\ell),
    \qquad [L]\longmapsto c_1(L)\ne0.
\]

Compare the tame site of Hübner and Schmidt \cite[preprint, Definitions~2.1 and 2.3, §§5 and 8]{HubnerSchmidt2021Tame}. Its objects are étale over \(U\). For each point of the object covered and each valuation of its residue field trivial on \(k\), some member of a covering family must admit a point over it with a tamely ramified extension of that valuation. This includes valuations with center only at infinity. For a finite étale Galois torsor the lifts are conjugate, so tameness holds at every lift. This condition is preserved by pullback. With \(\alpha\) the map from the étale to the tame site, the comparison
\[
 H^2_t(U/k,\alpha_*\mu_\ell)\ \xrightarrow{\ \sim\ }\
                      H^2_{\text{\normalfont \'et}}(U,\mu_\ell)
\]
is their Proposition~8.1. At their conservative family of tame points the higher direct images are computed on henselian local rings with residue fields having pro-\(p\) absolute Galois group. On these fields averaging over finite quotients applies because \(\ell\ne p\). This gives the vanishing needed for Leray.

Every finite tame Galois torsor on \(U\) splits. On either plane project to \(t\). After extending to the algebraic closure of \(k(t)\), the torsor on the \(s\)-line splits by the calculation at infinity, applied to each component. Its restriction to \(s=0\) already splits over the entire \(t\)-line for the same reason. Fix a labeling there. The resulting labeling of the geometric generic fiber descends to \(k(t)\). Indeed, over the tensor square of the algebraic closure over \(k(t)\) the two labelings agree at zero. They agree everywhere since their difference is a permutation constant on each geometric line. Faithfully flat descent now applies. The cover therefore splits at the generic point of the plane. Each connected component is normal since it is étale over the plane, hence integral. It is finite and birational over a normal plane and so is a copy of that plane. On the connected intersection the two trivializations differ by one constant permutation. Relabeling glues them.

Every prime-to-\(p\) Galois cover is tame, since the inertia groups have order prime to \(p\). Hence the maximal prime-to-\(p\) quotient of \(\pi_1(U)\) is trivial. Taking this quotient before forming the classifying space loses \(c_1(L)\). On the other hand, since \(U\) is affine, Achinger's theorem kills the class on some connected finite étale cover and hence on its Galois closure. The order of any such Galois group is divisible by \(p\) by the splitting argument, and by \(\ell\) by the trace, since summing over the sheets after pullback multiplies by the degree. This concerns finite Galois covers. The open cover by the two planes already trivializes \(L\). Thus a finite diagram of classifying spaces and a finite polyhedron answer different questions, even in an example where both descriptions are available.

\smallskip
\noindent\emph{What a lift supplies.}
Let \(k\) now have characteristic \(p>0\). Suppose a smooth proper \(X/k\) has a proper flat lift over a discrete valuation ring of mixed characteristic with residue field \(k\). The family is smooth. Its nonsmooth locus is closed with closed image missing the closed point of the base \cite[Lemma~1.1]{HuZhang2026}. A specialization from a geometric generic point to the closed point then identifies the two geometric fibers' étale homotopy types after prime-to-\(p\) completion. Artin and Mazur \cite[Corollary~12.13]{ArtinMazur1969} give the pointed comparison for connected geometric fibers with base points coming from a section. For the unpointed assertion see Haine, Holzschuh and Wolf \cite[Proposition~2.49]{HaineHolzschuhWolf2024}. They reduce to a valuation ring with strictly local localizations and use proper and smooth base change. Apply the characteristic zero result to the geometric generic fiber. This gives a finite polyhedron for the single homotopy type of \(X\). The argument supplies no comparison of a prescribed link in \(X\) without further hypotheses.

Lifting just to the Witt vectors \(W_2(k)\) of length two plays a different role. Write \(F\colon X\to X^{(p)}\) for relative Frobenius. For a smooth scheme over a perfect field a smooth lift to \(W_2(k)\) gives the isomorphism of Deligne and Illusie
\[
  \bigoplus_{a<p}\Omega^a_{X^{(p)}/k}[-a]
           \simeq \tau_{<p} F_*\Omega^\bullet_{X/k}
\]
in the derived category on \(X^{(p)}\) \cite[Theorem~2.1 and Corollaries~2.3--4]{DeligneIllusie1987}. Local lifts of Frobenius give the degree-one map by dividing their differentials by \(p\) before reducing. Their differences divided by \(p\) give the homotopies on overlaps. Antisymmetrization uses \(1/a!\), which explains the bound. In dimension \(p\) duality splits the truncation in degrees at least one as well. The remaining extension from the top degree to degree zero lies in coherent cohomology in degree \(p+1\), hence vanishes. Thus in dimension at most \(p\) one gets the whole complex and, for \(X\) proper, degeneration at \(E_1\) of the Hodge to de Rham spectral sequence. The base \(\Spec W_2(k)\) has no characteristic zero fiber to which the preceding specialization argument could apply.

Sullivan \cite[p.~88]{Sullivan2005} points to a different obstruction. Could one fill in the rational part of the homotopy data given away from \(p\)? In the following example even the graded cohomology algebra for a single prescribed prime obstructs this. Hu and Zhang explicitly relate their construction to App.~17 \cite[pp.~1--3]{HuZhang2026}.

\begin{theorem}[Hu and Zhang]\label{thm:vi4-no-finite-type}
Let \(p\) and \(\ell\) be two different prime numbers. There is a simply connected smooth projective variety \(X\) over \(\overline{\F}_p\) for which the graded ring \(H^*(X,\Q_{\ell})\) is not of the form \(R\otimes_{\Q}\Q_{\ell}\) with a graded \(\Q\)-algebra~\(R\). The profinite completion prime to \(p\) of the étale homotopy type of \(X\) is not that of a finite polyhedron.
\end{theorem}

\begin{proof}
We follow Hu and Zhang \cite[Theorem~0.1 and §§1.2--3.2]{HuZhang2026}. First they make endomorphisms visible in a cohomology ring. Then they arrange simple connectivity while keeping enough products to reconstruct that ring.

\smallskip
\noindent\emph{The two operations on exceptional classes.}
Use étale cohomology with coefficients in \(\Q_\ell\) and fix a basis of the Tate twist over the algebraically closed field, using its tensor powers throughout. Blow up a smooth variety \(W\) in a smooth closed subvariety \(C\) of pure codimension \(c\ge2\). Write \(f\) for the blow-up map, \(j\) for the exceptional divisor, \(g\) for its projection to \(C\), and \(e=j_*1\) for its class. The additive decomposition is
\[
 H^m(\widetilde W)= f^*H^m(W)\oplus
          \bigoplus_{a=1}^{c-1}\iota_a H^{m-2a}(C),
 \qquad
 \iota_a(u)=j_*\bigl(g^*u\,(j^*e)^{a-1}\bigr).
\]
Indeed restriction to the exceptional divisor modulo classes pulled back from \(C\) identifies the quotient by \(f^*H^m(W)\) with the corresponding quotient on the projective normal bundle. The classes displayed above restrict to \(g^*u\,(j^*e)^a\) by self-intersection, and \(j^*e=-c_1(\mathcal O(1))\). Thus they give all the required summands by the projective bundle formula. See Katz, after notes of Grothendieck \cite[(1.2.2), (2.2.2) and (2.2.20)--(2.2.23)]{KatzSGA7XVIII}. By projection and self-intersection,
\[
 f^*v\,\iota_a(u)=\iota_a(v|_C\,u),\qquad
 \iota_a(u)\,\iota_b(w)=\iota_{a+b}(uw)\quad(a+b<c).
\]
The bound on the right will matter in the second blow-up.

\smallskip
\noindent\emph{Five subspaces of degree one.}
Choose a supersingular elliptic curve \(E\) over \(\overline{\F}_p\). Its rational endomorphism algebra \(D=\End(E)\otimes\Q\) is a quaternion division algebra. See \cite[V, Theorems~3.1 and 4.1]{SilvermanAEC2009} for the endomorphism criterion and existence in odd characteristic. In characteristic two take \(y^2+y=x^3\). Negation sends \(y\) to \(y+1\), so there is no nonzero geometric point of order two. Choose endomorphisms \(\alpha,\beta\) generating \(D\) over \(\Q\), for instance by clearing denominators of two quaternion generators. In \(E\times E\) take the five curves
\[
  C_\infty=\{0\}\times E,\qquad
  C_\gamma=\{(x,\gamma x):x\in E\}\quad
                (\gamma=0,1,\alpha,\beta).
\]
For each index take a different positive number of copies of its curve in \(E\times E\times\mathbb P^1\), all at distinct points of the last factor. Blow up their disjoint union to get a threefold \(Z\).

Put \(V=H^1(E)\). Then \(S=H^1(Z)=V\oplus V\). Restriction to \(C_\infty\) before blowing up is the second projection. For \(C_\gamma\) with \(\gamma\) finite it sends \((u,v)\) to \(u+\gamma^*v\). Denote the respective kernels by \(K_\gamma\). They are planes in a four-dimensional space, any two meeting only at zero. Indeed every nonzero difference of two of the endomorphisms is invertible up to isogeny, and the assertion for \(K_\infty=V\oplus0\) follows directly.

\smallskip
\noindent\emph{Reading the labels from the ring.}
Write \(S^r\) for the span of products of \(r\) elements of \(S\). By Künneth and \(\bigwedge^2 V\simeq H^2(E)\) these are the classes from \(H^r(E\times E)\). Let \(B_\gamma\) be the span, modulo \(S^2\), of the exceptional classes for copies of \(C_\gamma\). Besides the direct sum of these five spaces, \(H^2(Z)/S^2\) has just the line from \(\mathbb P^1\). Every element \(x\) of this quotient gives a map
\[
               S\longrightarrow H^3(Z)/S^3,\qquad s\longmapsto xs.
\]
A nonzero component on the projective line gives an injection into the corresponding summand upon projection. Each nonzero exceptional coordinate gives, up to its scalar, the restriction to the corresponding curve, landing in a separate summand. Thus the locus of noninjectivity is precisely \(\bigcup_\gamma B_\gamma\), and for \(0\ne x\in B_\gamma\) the kernel is \(K_\gamma\).

This calculation holds after any field extension. If the graded ring had a \(\Q\)-form, the minors of the map would define this locus over \(\Q\). Over \(\overline{\Q}\), embedded in \(\overline{\Q}_\ell\), its reduced irreducible components remain irreducible after extension. They are linear spaces, since linearity can be tested after extension by taking the span and comparing dimensions. Their dimensions are the five distinct multiplicities. Hence Galois fixes each component separately. Each is defined over \(\Q\), as one sees by taking the unique reduced row echelon basis in rational coordinates. The kernels, too, are then defined over \(\Q\).

Relative to \(S=K_\infty\oplus K_0\), the three remaining planes are graphs of maps \(L_\gamma\colon K_0\to K_\infty\) with \(L_\gamma=-\gamma^*\). Thus \(L_1^{-1}L_\alpha\) and \(L_1^{-1}L_\beta\) recover the two pullbacks on the same plane. All their rational algebra relations would hold on its rational form, since one can test them after extending scalars. Pullback reverses composition. We would obtain a unital action of \(D^{\mathrm{op}}\) on a two-dimensional rational space. Evaluation at a nonzero vector would embed this four-dimensional division algebra into the plane, a contradiction.

\smallskip
\noindent\emph{Recovering the ring after killing the fundamental group.}
Embed \(Z\) in \(\mathbb P^9\). From a higher projective space one can project successively from points outside the closure of the secant and tangent lines. The secant lines sweep out dimension at most \(2\cdot3+1=7\), and the tangent spaces at most \(3+3=6\). Such projections separate points and tangent directions. From a smaller space use a linear inclusion. The blow-up \(X\) along \(Z\) is smooth, projective and rational, hence étale simply connected \cite[Exposé~X, Corollary~3.4 and Exposé~XI, 1.1--2]{SGA1}.

Here \(c=6\). Denote the hyperplane pullback by \(h\) and again use \(e\) for the exceptional class. We have
\[
 H^2(X)=\Q_\ell h\oplus\Q_\ell e,\qquad H^3(X)=\iota_1 S .
\]
The condition \(x^3 H^3(X)=0\) singles out the line of \(h\). Indeed \(h^3\iota_1(u)=0\) by dimension on \(Z\), whereas for \(x=ah+be\) the fourth exceptional component of \(x^3\iota_1(u)\) is \(b^3\iota_4(u)\). This line descends in any rational form by the same argument with the reduced locus. The kernel of \(h^4\) on \(H^2(X)\) then gives the line of \(e\), since \(h^4e=0\) and \(h^5\ne0\).

For \(0\le m\le8\) let \(K^m\) be the kernel of multiplication by \(h^4\) in degree \(m\). It is exactly the sum of the exceptional summands. Indeed \(h^4\) kills them all and is injective on the part from \(\mathbb P^9\) in these degrees. For \(0\le r\le6\) form
\[
        C^r=K^{r+2}/eK^r,\qquad
        D^r=eK^{r+2}/e^2K^r .
\]
These quotients retain precisely the first and the second copies of \(H^r(Z)\), respectively. Multiplication by \(e\) identifies them. For \(r+s\le6\) multiplication induces \(C^r\otimes C^s\to D^{r+s}\). Indeed the sum of the two exceptional indices is at most \(\lfloor(r+s+4)/2\rfloor\le5\). Changing a representative by a term of index at least two changes the product only in indices at least three, all in \(e^2K^{r+s}\). The inverse of \(e\colon C^{r+s}\to D^{r+s}\) takes the product back to \(C^{r+s}\), sending the product of \([\iota_1(u)]\) and \([\iota_1(v)]\) to \([\iota_1(uv)]\). In higher total degrees put the product equal to zero.

Replacing \(e\) by \(t e\) rescales this product by \(t^{-1}\), giving an isomorphic algebra by multiplication by \(t\) from the old to the new. Thus rational generators of the two lines in any rational form of \(H^*(X)\) would recover a rational form of \(H^*(Z)\), already excluded.

\smallskip
\noindent\emph{What completion remembers.}
Suppose the completion of a finite polyhedron \(P\) away from \(p\) were equivalent to that of \(X\). The targets \(K(\Z/\ell^m,i)\) and their finite products are \(\pi\)-finite of order prime to \(p\) in every positive homotopy degree. Mapping into them and taking components compares cohomology with \(\Z/\ell^m\) coefficients. The coefficient reductions and the maps of these spaces representing addition and cup product show that the comparisons preserve all three operations. The inverse systems of cohomology groups are finite at each level, so the images stabilize at each fixed level and there is no derived inverse limit term. On \(P\) one can moreover compute by a finite free cellular complex and extend coefficients. Passing to the limit and inverting \(\ell\) gives
\[
           H^*(X,\Q_\ell)\simeq
                    H^*(P,\Q)\otimes_\Q\Q_\ell
\]
as graded algebras. This is impossible. The same tests already suffice for the \(\ell\)-completion alone.
\end{proof}

\sourcecredit{Hu and Zhang \cite[pp.~2--3, Propositions~2.2, 2.5 and 3.3]{HuZhang2026} recover the labelled configuration and then the whole graded algebra of the center. For the use of graphs compare Voisin \cite[pp.~6--7]{VoisinHomotopy2004} and Charles \cite[Lemma~7]{CharlesConjugate2009}. Voisin describes Deligne's use of distinct dimensions to distinguish the components \cite[pp.~11--12, Theorem~5]{VoisinHomotopy2004}. For the recovery of the even cohomology of a center in a different construction see Schreieder \cite[Theorem~32 and Lemma~33]{SchreiederConjugate2014}. Page and result numbers here refer to the indicated preprints.}

The example separates two difficulties in the letter. This \(X\) is birational to a variety lifting to characteristic zero, namely projective space. Thus even a rational variety can fail the finite polyhedron test. For a different obstruction, van Dobben de Bruyn \cite[preprint, Construction~6.1 and Theorem~6.3]{vanDobbendeBruyn2021} constructs, for each \(p\), a smooth projective surface over \(\overline{\F}_p\) which no smooth proper variety admitting a lift to characteristic zero can dominate rationally. He takes a suitably chosen divisor in a product of three supersingular curves. The maps to the curves, after Stein factorization and allowance for Frobenius, force a lift of a divisor class carrying the forbidden endomorphisms. That obstruction concerns domination. It does not by itself rule out a finite polyhedron.

There is also a distinction already for fundamental groups. For \(Y\) smooth, connected and projective over an algebraically closed field of positive characteristic, \(\pi=\pi_1^{\text{\normalfont \'et}}(Y)\) is finitely presented \emph{as a profinite group}, by Esnault, Shusterman and Srinivas \cite[Theorem~1.1]{EsnaultShustermanSrinivas2022}. Their proof bounds the dimension of second group cohomology with finite field coefficients linearly in the dimension of the representation. A lift would give something more. There would be a finitely generated discrete group \(\Gamma\to\pi\) with dense image inducing an isomorphism on prime-to-\(p\) completions for \emph{every} pair \(\Gamma_U\to U\), where \(U\) is open in \(\pi\) and \(\Gamma_U\) is its inverse image.

Esnault, Srinivas and Stix \cite[§1.1, Theorem~C, Propositions~2.7, 3.7, 4.6 and proof of Theorem~5.1]{EsnaultSrinivasStix2023} explain the earlier obstruction of Serre by group actions and give an obstruction to this discrete description. For \(U\) normal, the action of \(\pi/U\) on the rationalized \(\ell\)-adic abelianization of \(U\) would come from \(\Gamma_U^{\mathrm{ab}}\otimes\Q\). Indeed \(\Gamma_U\) has finite index and is finitely generated, and the assumed comparison identifies the two pro-\(\ell\) abelianizations equivariantly. In their example the corresponding action on the rational Tate module of a Jacobian has Schur index two. The rational group algebra maps onto a matrix algebra \(M_g(D)\) over a quaternion division algebra, whose nonzero modules have rational dimension at least \(4g\), whereas the Tate module has dimension \(2g\) over \(\Q_\ell\). Here the obstruction is visible on a finite cover. For the simply connected \(X\) of the theorem it is multiplication on \(X\) itself that carries the information.

\smallskip
\noindent\emph{The same étale site, with and without a lift.}
Could the existence of a finite polyhedron in turn imply liftability? Achinger and Zdanowicz give a pair for which even the whole small étale site cannot distinguish the two lifting behaviors \cite[preprint, Theorem~2.1]{AchingerZdanowicz2017}. Here is the case of flags in the plane. We use their graph construction and finish with the incidence argument from their \emph{second} example.

Work over \(k=\overline{\F}_p\). A flag consists of a point on a line. Write
\[
  Y=\{(x,y)\in\mathbb P^2\times(\mathbb P^2)^\vee:
                     x_0y_0+x_1y_1+x_2y_2=0\}.
\]
Each projection is a projective line bundle. The equations come from \(\F_p\), so we can regard relative Frobenius as the \(k\)-morphism \(F\colon Y\to Y\) taking the \(p\)-th powers of the coordinates. Put \(M=Y\times Y\). Compare
\[
 B=\operatorname{Bl}_{\Gamma_F} M,\qquad
 B'=\operatorname{Bl}_{\Delta} M,\qquad
 \Gamma_F=\{(z,Fz):z\in Y\}.
\]
With this order of the factors, \(\Gamma_F\) is the inverse image of the diagonal under \(F\times 1\), scheme-theoretically. On the charts \(x_i y_j\ne0\), \(i\ne j\), one solves for a coordinate after scaling \(x_i=y_j=1\). These charts cover \(Y\) and on each affine three-space \(F\) is finite free of rank \(p^3\), surjective and radicial. Flat base change commutes with the powers of the ideal of the diagonal, hence with the blow-up. Thus \(B\to B'\) too is finite, surjective and radicial.

By Grothendieck's topological invariance theorem, pullback gives an equivalence of the small étale sites \cite[Exposé~IX, 4.10]{SGA1}, \cite[Exposé~VIII, 1.1]{SGA4}. Indeed the diagonal of this finite flat cover is a surjective closed immersion, so the two pullbacks of an étale object have a unique identification extending the identity on the diagonal, by invariance under nilpotent thickenings. The same uniqueness gives the cocycle on the triple product. Effective descent for affine étale objects and gluing give the equivalence.

The same incidence equation over \(W(k)\) gives a smooth projective lift of \(Y\). Blow up the relative diagonal in the product of two copies. This gives a smooth projective lift of \(B'\), as one sees in local coordinates where the diagonal is cut out by three coordinate differences. Consequently \(B\) has the required finite polyhedron away from \(p\). We show that \(B\) does not lift even to \(W_2(k)\), or to any discrete valuation ring of mixed characteristic with residue field \(k\).

\smallskip
\noindent\emph{Recovering the map from a lift of the blow-up.}
Let \(A\) be an Artinian local ring with residue field \(k\) and \(p\ne0\) in \(A\). Write \(Y_A\) for the incidence variety over \(A\) and \(M_A=Y_A\times_A Y_A\). Suppose we have a flat lift \(\widetilde B\) of \(B\) to \(A\). We need to recover a morphism \(Y_A\to Y_A\) lifting \(F\). Compare \cite[preprint, Propositions~2.2 and 4.2--4.4]{AchingerZdanowicz2017} and the blow-down argument of Liedtke and Satriano \cite[preprint, Propositions~2.1--2.2]{LiedtkeSatriano2014}, who trace it to Burns and Wahl and to Cynk and van Straten. In this example we can lift the map \(f\colon B\to M\) with the target fixed.

First \(H^1(Y,T_Y)=0\). On the product of the two planes tensor the ideal sequence of \(Y\) by \(\mathcal O(a,b)\), for \((a,b)=(0,0),(1,0),(0,1),(1,1)\). The left term is \(\mathcal O(a-1,b-1)\). By the cohomology of projective space and Künneth, all four restrictions have vanishing higher cohomology. The two Euler sequences restricted to \(Y\) therefore give vanishing of the first cohomology of the restricted ambient tangent bundle. The map from its sections to the sections of the normal bundle \(\mathcal O_Y(1,1)\) is surjective. Moving the first coordinate vector by \(x\mapsto x+\epsilon Cx\), \(\epsilon^2=0\), gives every bilinear form \(y^{\mathsf t}Cx\) modulo the incidence equation. This works also in characteristic three. The normal sequence gives the assertion, and Künneth gives \(H^1(M,T_M)=0\).

Let \(E\) be the exceptional divisor. We have \(Rf_*\mathcal O_B=\mathcal O_M\). In degree zero use normality and the isomorphism off the center of codimension three. For positive degrees start with \(\mathcal O_B(-mE)\) for \(m\) large, using relative Serre vanishing. Descend to \(m=0\) by the exact sequences with quotients \(\mathcal O_E(m)\), which have no higher images on the projective plane bundle \(E\to\Gamma_F\) for \(m\ge0\). Hence by projection
\[
 H^1(B,f^*T_M)=0,\qquad H^1(E,N_{E/B})=0,
\]
the second equality coming from \(N_{E/B}=\mathcal O_E(-1)\), with zero cohomology on each fiber.

These two vanishings lift \(f\) and \(E\) to \(\widetilde B\). Indeed, work successively over \(A/\mathfrak m^a\), where \(\mathfrak m\) is the maximal ideal. Local lifts of the map exist by smoothness of \(M_A\). Their differences on overlaps are derivations with values in the next kernel, hence form a cocycle in \(f^*T_M\otimes_k(\mathfrak m^a/\mathfrak m^{a+1})\). Subtract a coboundary to glue them. For the divisor lift its local equations. They still cut out a flat Cartier divisor by the local flatness criterion, since their reductions are nonzerodivisors. Comparing equations after lifting the transition units and restricting the differences to \(E\) gives the analogous cocycle in the normal bundle tensored with the same kernel. Killing it makes the ideals agree, since a remaining multiple of the local equation is absorbed by changing the unit.

Restrict the lifted map to the lifted divisor and denote its two projections to \(Y_A\) by \(g,h\). On reduction, \(g_0\) is the bundle \(E\to Y\) and \(h_0=Fg_0\). We have \(g_*\mathcal O_{\widetilde E}=\mathcal O_{Y_A}\). Indeed this holds on reduction, and at each successive step the kernel on the source is the structure sheaf of \(E\) tensored with \(\mathfrak m^a/\mathfrak m^{a+1}\) by flatness. Its first direct image vanishes and its direct image agrees with the corresponding kernel on the target. Induction gives the equality. The underlying map of \(h\) factors through \(g\) since nilpotent thickenings leave the topological spaces unchanged. The equality of sheaves now gives a factorization \(h=\widetilde Fg\) on schemes. On each open set the pullbacks of functions by \(h\) descend uniquely, and the maps on stalks are local as can be checked on reduction.

\smallskip
\noindent\emph{The fixed flags.}
Compose \(\widetilde F\) with each projection of \(Y_A\). On reduction the composite factors through that same projection. Since the projections are projective line bundles, their direct images of the structure sheaf are the structure sheaves. The preceding factorization argument therefore gives endomorphisms of the two planes reducing to coordinate \(p\)-th powers. They preserve incidence.

Each point of \(\mathbb P^2(\F_p)\) has a unique fixed lift in \(\mathbb P^2(A)\), and likewise for each line and each incident pair. To see this, start with any lift, which exists by smoothness, and iterate the corresponding endomorphism. Two lifts agreeing modulo \(\mathfrak m^a\) have images agreeing modulo \(\mathfrak m^{a+1}\) for \(a\ge1\). The difference at this step is carried by the differential on the special fiber, which is zero. Successive iterates thus stabilize and the limit is independent of the starting lift. By uniqueness the projections of a fixed flag are exactly the fixed lifts of its point and line. We have obtained all incidences of the finite plane over \(A\).

Now apply the construction in \cite[preprint, Proposition~3.5]{AchingerZdanowicz2017}. Two points distinct on reduction determine a unique joining line over \(A\) since a two-row minor is a unit. Dually two such lines have a unique intersection. Normalize the fixed lifts of
\[
 (1:0:0),\quad (0:1:0),\quad (0:0:1),\quad (1:1:1)
\]
to have these same coordinates. The first three form a basis up to scaling, and the last has three unit coordinates in that basis. The direction \((1:1:0)\) is now fixed by intersecting the diagonal through the last two affine points with the line at infinity. Starting at \((0,0)\), repeat the two intersections
\[
 (n,0)\ \xrightarrow{\ \text{slope one to }y=1\ }\ (n+1,1)
       \ \xrightarrow{\ \text{vertical to }y=0\ }\ (n+1,0).
\]
Here the horizontal lines use the first point at infinity and the vertical lines the second. Incidence forces the indicated coordinates at every step. After \(p\) steps the point of the finite plane is again the origin. Its single assigned lift would have to be both \((p,0)\) and \((0,0)\), contradicting \(p\ne0\) in \(A\).

This applies to \(W_2(k)\). For a discrete valuation ring take the quotient by the \((e+1)\)-st power of its maximal ideal, where \(e\) is the normalized valuation of \(p\). This rules out ramified lifts as well.

\smallskip
\noindent\emph{Lifting the variety and lifting Frobenius.}
The variety \(Y\) itself lifts. Why is lifting its Frobenius to \(W_2(k)\) a stronger assumption than the one in the decomposition of Deligne and Illusie? Buch, Thomsen, Lauritzen and Mehta give a cohomological answer \cite[Theorems~2--3, §4.2 and Theorem~6]{BuchThomsenLauritzenMehta1997}. For a global lift of \(F\) the divided differential gives a global map \(\sigma_1\) into closed forms. In a coordinate \(t\) lifted so that the coordinate pulls back to \(t^p+p u\), the map takes \(dt\) to \(t^{p-1}dt+du\) on reduction. Take exterior powers. Cartier takes \(\sigma_i\) back to the identity, and there is a retraction even on the whole \(F_*\Omega^i_Y\). For \(i=2\) it sends \(\omega\) to the unique two-form \(\theta\) such that
\[
        \eta\wedge\theta=C\bigl(\sigma_1(\eta)\wedge\omega\bigr)
        \qquad(\eta\in\Omega^1_Y),
\]
where \(C\) is Cartier on top forms. The pairing is perfect and every top form is closed. For \(\omega=\sigma_2(\theta)\) the formula follows by multiplicativity. As before we identify the Frobenius twist using the model over \(\F_p\).

Tensoring the split injection by \(L=\mathcal O_Y(1,1)\) and using projection gives an injection of \(H^1(Y,\Omega_Y^2\otimes L)\) into the same group with \(L^p\) in place of \(L\). Iteration and Serre vanishing would force the first group to vanish. Yet it is \(k\). Indeed \(\omega_Y=L^{-2}\) by adjunction, so \(\Omega_Y^2\otimes L=T_Y\otimes L^{-1}\). In the normal sequence twisted by \(L^{-1}\) the last term is \(\mathcal O_Y\) and the middle term is acyclic in all degrees. To see the latter, restrict the ambient tangent bundle twisted by \((-1,-1)\) using the ideal sequence. In each summand the other plane contributes either \(\mathcal O(-1)\) or \(\mathcal O(-2)\), both acyclic. The connecting homomorphism gives the asserted isomorphism, even when \(p=2\). Thus the graph records a lifting obstruction which disappears entirely from the small étale site.

\smallskip
\noindent\emph{Pulling back a whole sequence.}
Does the distinction between \(B\) and \(B'\) appear if one keeps vector bundles with all their Frobenius antecedents? Here too the two varieties agree, by Esnault and Srinivas \cite[preprint, Definition~3.1 and Proposition~3.3(ii)]{EsnaultSrinivas2016}. On smooth varieties they use Katz's description of stratified bundles by \(F\)-divided bundles. This use of \emph{stratified} refers to the differential structure, quite distinct from constructibility along a partition of the space.

Here is the calculation for \(f\colon B\to B'\). For a scheme \(Z\) in characteristic \(p\), write \(F_Z\) for its \emph{absolute} Frobenius. The data are vector bundles \(E_i\) for \(i\geq0\) with isomorphisms \(E_i\simeq F_Z^* E_{i+1}\) and maps of such sequences must respect the isomorphisms. Termwise \(F_Z^*\) is an equivalence with inverse the shift \(E_i\mapsto E_{i+1}\). The structure isomorphisms identify both composites with the identity.

For the map \(F\times1\) on the product of flag varieties, every function upstairs has its \(p\)-th power in the ring downstairs on the indicated affine charts. The same holds after the base change to \(B'\), since the \(p\)-th power of a sum of tensors is the sum of their \(p\)-th powers. Since \(f\) is faithfully flat, this defines a unique ring map in the reverse direction, sending each function to the antecedent of its \(p\)-th power. Uniqueness gives gluing. The resulting scheme morphism \(g\colon B'\to B\) satisfies
\[
           fg=F_{B'},\qquad gf=F_B.
\]
Pullback along \(f\) therefore has inverse given by pullback along \(g\) followed by the shift. Here \(g\) acts by Frobenius on scalars. In the absolute description, multiplication by a scalar \(a\in k\) on a morphism acts at level \(i\) by \(a^{1/p^i}\), so the shift compensates for the Frobenius on scalars. This is the convention realized by the successive twists in Definition~3.1. It is the entire sequence that makes the inverse possible.

\smallskip
\noindent\emph{What happens if the characteristic is allowed?}
Return to the qualification on the primes in App.~17. In a family of Esnault and Srinivas even the first cohomology with coefficients in \(\mathbf F_p\) changes under specialization \cite[preprint, §4, Lemmas~4.1--2 and Remark~4.3]{EsnaultSrinivas2016}. Their calculation gives vanishing at the geometric generic point and nonvanishing at every geometric closed point. Keeping track of pole orders gives an infinite independent family of torsor classes at each of the latter points.

Over \(k=\overline{\F}_p\) fix a smooth plane cubic \(C\) and eight distinct points on it. Let a ninth point vary on the complement of the eight in \(C\). Blow up the constant family of planes along the nine disjoint sections. On a geometric fiber write \(X\) for the resulting surface, \(D\) for the strict transform of \(C\), \(U=X\setminus D\), and \(K\) for the algebraically closed field of that fiber. The family of surfaces is smooth and proper and the boundary is a smooth relative divisor. Indeed locally at a section the flag of the section in the cubic in the plane has equations \((x,y)\supset(x)\) in relative parameters. In the chart \(x=uy\) the strict transform is \(u=0\) and maps isomorphically to the original cubic. In particular \(D\simeq C_K\) and
\[
 N=\mathcal O_D(D)\simeq
   \mathcal O_{C_K}(3)(-x_1-\cdots-x_9)\in\operatorname{Pic}^0(C_K).
\]
Here \(x_i\) denote the nine points. The degree is \(9-9=0\). As the ninth point varies the map to the degree-zero Picard variety is a translate of the negative of the elliptic curve identification. At the geometric generic point \(N\) thus has infinite order, since the kernel of each multiplication by a positive integer is finite. At every closed point \(N\) has finite order, since the curve and the point of its Picard variety are defined over a finite field.

We have \(H^1(X,\mathcal O_X)=0\), as on the plane. To check this for a blow-up at a point take the two charts with rings \(K[x,v]\) and \(K[xv,v^{-1}]\) inside \(K[x,v,v^{-1}]\), where \(y=xv\). Their intersection as rings is \(K[x,y]\). Their sum as vector spaces is the whole overlap ring, by separating nonnegative and negative powers of \(v\). The calculation localizes on the plane, giving the direct image of the structure sheaf and the vanishing of the first higher direct image. It applies at the nine disjoint centers.

Use the pole filtration, with successive quotients given by
\[
  0\longrightarrow\mathcal O_X((m-1)D)
     \longrightarrow\mathcal O_X(mD)
     \longrightarrow N^{\otimes m}\longrightarrow0
             \qquad(m\geq1),
\]
where the last sheaf is supported on \(D\). The direct limit computes cohomology on \(U\), as one sees by choosing a finite affine open cover on which \(D\) is principal. On every intersection the limit just inverts its local equation, and filtered colimits commute with cohomology of the resulting Čech complexes. A nontrivial degree-zero line bundle on the elliptic curve has no sections, since the divisor of a nonzero section would have degree zero and be effective. Its first cohomology also vanishes by duality, since the canonical bundle of \(D\) is trivial. On the geometric generic fiber this gives
\[
       \Gamma(U,\mathcal O)=K,\qquad H^1(U,\mathcal O)=0.
\]
By Artin--Schreier, \(H^1_{\text{\normalfont \'et}}(U,\mathbf F_p)=0\), since \(a\mapsto a^p-a\) is onto on \(K\). Here and below we use the comparison for quasi-coherent cohomology \cite[Tags~\href{https://stacks.math.columbia.edu/tag/03P2}{03P2} and \href{https://stacks.math.columbia.edu/tag/0A3J}{0A3J}]{StacksProject}.

On a geometric closed fiber let \(r\) be the order of \(N\). The first cohomology still vanishes for \(\mathcal O_X((r-1)D)\). A generator of \(H^0(D,N^{\otimes r})\) therefore lifts to a function \(t\) with pole of order exactly \(r\). At most one dimension can enter at each multiple of \(r\) and none between multiples. The powers of \(t\) have distinct pole orders and realize this bound. Thus
\[
 \Gamma(U,\mathcal O)=K[t],\qquad
 h^0(X,\mathcal O_X(nrD))=n+1,\qquad
 h^0(nrD,\mathcal O_{nrD}(nrD))=n .
\]
In the dimension count of the proof of Lemma~4.1 in the preprint, the \(n+1\) counts sections on the surface. Restriction to the thickening removes the constants, since its kernel sheaf is \(\mathcal O_X\) and \(H^1(X,\mathcal O_X)=0\).

Now take the classes
\[
                  z^p-z=t^j\qquad(j\geq1,\ p\nmid j).
\]
Every nonzero finite \(\mathbf F_p\)-linear combination of the right sides has positive degree prime to \(p\). Every nonconstant \(b^p-b\) in \(K[t]\) has degree divisible by \(p\). The injection of the Artin--Schreier cokernel into \(H^1_{\text{\normalfont \'et}}(U,\mathbf F_p)\) proves independence. A transcendental function alone would not ensure a nonzero class, as \(t^p-t\) shows. This also explains why no assumption on the divisibility of \(r\) by \(p\) was needed.

A finite polyhedron has finite-dimensional first cohomology over \(\mathbf F_p\). The complements in the geometric closed fibers therefore cannot have the type of a finite polyhedron after completion at \(p\). For a finite group of order prime to \(p\), Michèle Raynaud's specialization argument from Grothendieck's notes \cite[XIII, 2.8--2.10]{SGA1} applies to this smooth proper family with relative normal crossings boundary. The first direct image for the constant group on the open is locally constant and commutes with base change. Hence specialization identifies torsor classes for these groups. It induces an isomorphism of the prime-to-\(p\) fundamental groups up to inner automorphism. Indeed the induced map on homomorphisms to every such finite group, modulo conjugacy, is bijective. Lifting all finite quotients of the source proves injectivity of the group map. In each finite quotient of the target the image of the source must be the whole quotient. Otherwise lift the map from the source to that proper image and compose with its inclusion. The resulting map on the target has to be conjugate to the quotient map, which is impossible. Compactness gives surjectivity. The calculation on the geometric generic fiber only excludes a quotient of order \(p\). It does not decide triviality of its full fundamental group, the further question in Remark~4.3.
\section{The duality program}\label{sec:vi4-duality-program}

The central part of the July letter in the appendix (scans~59 to~68), omitted in the separate English extract on scan~132, sketches a program that goes back to the end of the fifties: a duality for the cohomology of schemes over a field \(k\), with values in algebraic groups over \(k\), which contains geometric class field theory and which gives arithmetic class field theory when \(k\) is finite. Grothendieck says in the introduction to the
letters that he believes this to be its first publication (scan~38). Today most of it is proved, and a part of it was proved within a year of the letter. We go through the statements in the order of the letter. In this section \(k\) is a perfect field of characteristic \(p>0\), unless the contrary is said, and all groups and group schemes are commutative.

\subsection*{The six operations and the Jacobian of a curve}

Part~(A) of the letter recalls that the formalism of the six operations contains a homology theory (scans~59 to~61). Let \(f\colon X\to S\) be a separated morphism of finite presentation, and let the coefficients \(\Lambda\) be torsion, prime to the residue characteristics. Then \(f^!\Lambda\) plays the role of the complex of singular chains on \(X\), and \(Rf_!f^!\Lambda\) that of the homology of \(X\) over \(S\). Over a base \(S\) the letter reports that this works, if \(f\) has the property of ``cohomological local triviality'', for example if \(f\) is smooth. If \(f\) is universally locally acyclic, then the formation of \(f^!\Lambda\) commutes indeed with every base change \(S'\to S\) \cite[Proposition~3.4]{HansenScholze2023}, and so does that of \(Rf_!f^!\Lambda\). The biduality theorem without resolution of singularities, of which Grothendieck had heard from Deligne, was published in 1977 \cite[Théorèmes de finitude, 4.3]{SGA4half}.

Grothendieck expects the six operations in a very wide range of settings, perhaps wherever there is a cohomology theory. He gives three cases in which the construction was still missing. They exist now in all three: for \(\mathcal{D}\)-modules with Hodge structures by the work of Saito \cite{Saito1990}, for motives by that of Ayoub and of Cisinski and Déglise \cite{Ayoub2007,CisinskiDeglise2019}, and in the crystalline context, with Berthelot's arithmetic \(\mathcal{D}\)-modules, by that of Caro and Tsuzuki \cite{CaroTsuzuki2012}.

Part~(B) says that Artin and Mazur have studied, in a spirit that Grothendieck compares with his correspondent's, the autoduality of the Jacobian of a relative curve \(X/S\) whose special fiber may be very badly behaved. On scan~61 the reference is to SGA~7. In Exposé~IX Grothendieck reports an unpublished proof by Artin and Mazur for Jacobians \cite[1.3.1, pp.~323--324]{SGA7I}. One must qualify the range of this report. Even with a rational point on the curve, geometric multiplicities can intervene over an imperfect residue field. We give the example of Bosch and Lorenzini in part~(E) below \cite[6.2]{BoschLorenzini2002}. For the compactified Jacobian of a family of integral curves there is an autoduality theorem of Esteves, Gagné and Kleiman, if the singularities are double points \cite{EstevesGagneKleiman2002}, and one of Arinkin for all planar singularities over a field of characteristic zero \cite{Arinkin2013}.

For a smooth projective curve \(f\colon X\to S\) over an arbitrary base there is a statement in exactly the form of Breen's question, with a homology and a universal coefficient formula: a theorem of Deligne \cite[Théorème~1.5.2]{DeligneSGA4XVIII}. Let \(\mathrm{PIC}(X/S)\) be the Picard stack of \(X\) over \(S\), on the fppf site of \(S\); as a complex it is \(\tau_{\le0}Rf_*(\Gm[1])\). Let \(C\) be a Picard stack on \(S\) that is given locally by a complex \(G_{-1}\to G_0\) of sheaves of the following kinds: smooth groups of finite presentation, torsion sheaves that come from the small étale site of \(S\), affine groups that are kernels of epimorphisms of smooth groups, and flat quasi-coherent sheaves \cite[1.3.1.2]{DeligneSGA4XVIII}. Then the functor
\[
  \underline{\mathrm{HOM}}(\mathrm{PIC}(X/S),C)\longrightarrow f_*f^*C
\]
is an equivalence. Deligne remarks that the theorem makes \(\tau_{\le0}Rf_*(\Gm[1])\) play the role that homology plays in the classical universal coefficient formula. For the stack \(C\) of the \(\Gm\)-torsors it says that the Picard stack is its own dual. For the stack of the torsors under a finite group \(G\), which may be \(\mu_p\) or \(\alpha_p\), it says that the \(G\)-torsors on \(X\) are the additive functors from the Picard stack to the stack of \(G\)-torsors; this is geometric class field theory in the form in which the letter states it on scan~65, by extending a generalized Jacobian by \(G\).

\subsection*{Generalized Jacobians}

In part~(C) (scans~61 and~62) the letter recalls the construction, for a scheme \(X\) of finite type over \(k\), of a complex \(J_*(X)\) of pro-algebraic groups of length \(\dim X\), which should play the role of a complex of homology:
\begin{equation}\label{eq:vi4-jacobian-complex}
  H^i(X,G)\cong\mathbb{E}\mathrm{xt}^i(J_*(X),G)
\end{equation}
for algebraic groups \(G\). Its terms are generalized Jacobians of the local rings of \(X\), and the model is the residual complex. The group \(H_0(J_*)\) is the generalized Jacobian of \(X\). According to the French original (scan~156) there was a morphism \(X\to H_0\) which is universal for the morphisms of \(X\) into locally pro-algebraic groups, and for connected \(X\) the group \(H_0\) is an extension of \(\Z\) by a connected pro-algebraic group. (In the English text of 1983 the morphism has become a ``homeomorphism''.) Grothendieck had sketched the construction in a letter to Serre of 1960 (see \cite[Introduction]{Toen2023}); he recalls that he then worked with the Zariski topology. In 1975 he thinks that it should be possible to develop the theory for the fppf topology and obtain (*) in every cohomological degree. He expects that \(J_*\) would then extend to degree \(2n\) for \(n=\dim X\), but wonders whether the terms \(J_i\) for \(i>n\) might all be zero-dimensional. The same question about the terms appears on scan~157 of the French text. He expects compatibility with base change only in the derived category. We shall test this first on extensions of the base field.

There are two choices to make in reading the formula. In which category does one take extensions? At which stage does one pass to a pro-object? The account of Grothendieck’s 1966 lectures recorded by I.~Coates and O.~Jussila \cite[1.8, p.~316]{Grothendieck1968Crystals} and published in 1968 considers a proper \(X\) and a fixed \(\nu\). Grothendieck asks for a complex \(L^\nu_*\) of fppf sheaves of \(\Z/p^\nu\Z\)-modules over \(k\), with homology in the category \(C_\nu\) of \emph{finite} group schemes killed by \(p^\nu\), and a universal coefficient formula for complexes of coefficients. The system of the \(H_i(L^\nu_*)\) as \(\nu\) varies would give the profinite homology. For the first homology of a smooth projective curve he expects the Tate module of the Jacobian. He also records Artin's observation on vanishing above \(\dim X+1\).

The printed notation distinguishes \(C_\nu\) from the category of sheaves imperfectly. Milne asked Grothendieck about the ambiguity. In his reply, reproduced by Milne \cite[p.~1]{MilneFlatAddendum}, Grothendieck recalls having suspected that the two extension groups agreed and having probably preferred fppf extensions. In the next theorem we use Yoneda extensions of pro-objects in the category of algebraic groups. The distinction matters even when one wants to calculate the same fppf cohomology on the left.

\begin{theorem}[Milne]\label{thm:vi4-milne-flat-homology}
Let \(k\) be a field, \(X\) a scheme of finite type over \(k\), and \(\mathcal{A}\) the category of the commutative group schemes of finite type over \(k\). There is a complex \(L_*(X)\) of projective objects of the category \(\mathrm{Pro}(\mathcal{A})\), in degrees \(\ge0\) determined up to homotopy equivalence by the construction below, with isomorphisms
\[
  H^i(X_{\mathrm{fppf}},G)\cong H^i\bigl(\Hom(L_*(X),G)\bigr)=\Ext^i(L_*(X),G)
\]
that are natural in the object \(G\) of \(\mathcal{A}\). Consequently there is a spectral sequence
\[
  E_2^{r,s}=\Ext^r\bigl(H_s(L_*(X)),G\bigr)\Longrightarrow H^{r+s}(X_{\mathrm{fppf}},G).
\]
One can also work with the finite groups, the unipotent groups, the finite unipotent groups, or the Serre subcategory generated by the finite and the unipotent groups, using the corresponding complex in each case.
\end{theorem}

\sourcecredit{\cite[Theorem~1, Corollary~2 and Remark~4]{Milne1976Flat}, communicated on 7~October 1975. Milne calls \(L_*(X)\) the flat homology complex. We use the assertion about cohomology groups supplied by the proof and Corollary~2. We read the mixed class on p.~118 as closed under extensions. The literal union would omit even \(\mathbb G_a\times\mu_\ell\) for a prime \(\ell\) invertible in \(k\), and the finite unipotent groups are the intersection of the other two classes. Only the category of all commutative algebraic groups enters the proposition below.}

\begin{proof}
Choose a conservative family of points of the fppf topos of \(X\) and use the Godement resolution \(C^*(F)\) as in \cite[Exposé~XVII, 4.2]{SGA4}. The functor from \(G\) to \(G_X\) is exact for this topology. The functor taking a sheaf to the product of the direct images of its stalks is exact even on taking sections over any object. Indeed, one obtains a product of stalk groups indexed by the points and their lifts to that object. The terms of the resolution are acyclic for sections, since the inverse image to the family of points is exact, its right adjoint preserves injectives, and products of abelian groups are exact. Thus \(G\mapsto \Gamma(X,C^s(G_X))\) is exact in each degree.

Here is the pro-representability argument. For a left exact additive functor \(F\) on the essentially small abelian category \(\mathcal A\), take the system of pairs \((G,x)\) with \(x\in F(G)\), and arrows preserving the elements. Products and equalizers make it cofiltered. Yoneda identifies the functor of its pro-object with \(F\), since a map out of \(G\) sends \(x\) to the element it represents. A common refinement is obtained by a fiber product. Moreover, \(\mathcal A\) is artinian by the descending chain condition on closed subgroup schemes. Every pro-object can therefore be written with surjective transition maps, by replacing each stage by the eventual image in it.

Exactness of \(F\) makes the representing object projective. Dually, in \(\mathrm{Ind}(\mathcal A^{\mathrm{op}})\) every object is a union of noetherian subobjects from \(\mathcal A^{\mathrm{op}}\). To extend a morphism into the representing object from a subobject, take a maximal extension by unions of chains. If its domain misses a noetherian subobject, extend first from the intersection with that subobject by exactness on \(\mathcal A^{\mathrm{op}}\), then glue on the sum.

Apply this to each term. The differentials give a complex \(L_*\) by contravariance. A change of points gives the same homotopy type. Indeed the family obtained by joining two families projects on the factors of either Godement resolution, compatibly with augmentation. These maps induce quasi-isomorphisms on the complexes of sections for every \(G\). A bounded below chain complex of projectives with acyclic Hom into every \(G\) of \(\mathcal A\) is acyclic. A nonzero homology subobject of the cokernel of an incoming differential would survive in some algebraic quotient of that cokernel, giving a cocycle which cannot be a coboundary. Apply this to the cones, which are then contractible by splitting successively from the bottom degree. Finally, the filtration by homological truncations gives the displayed first quadrant spectral sequence.
\end{proof}

So for the fppf topology the complex exists for every scheme of finite type, smooth or not, and formula \eqref{eq:vi4-jacobian-complex} holds for every commutative group scheme of finite type and every degree. This gives the cohomological property of the proposed complex. The terms in this construction come from points of the topos. For proper \(X\) over an algebraically closed field Milne relates the homology groups for unipotent coefficients to connected formal groups which, as he says, represent the sheaves \(R^sf_*\Gm\) infinitesimally \cite[Theorems~8 and~9, Remark~11]{Milne1976Flat}. Over a perfect field there is a second construction, which follows the letter to Serre. It is due to Toën \cite{Toen2023}. For every scheme \(X\) over \(k\) he defines the algebraic homology of \(X\) as the pro-object in commutative algebraic group stacks that represents the functor
\(E\mapsto\Map(X,E)\). For smooth \(X\) of dimension \(n\) he recovers from it, with a filtration by the dimension of supports, a complex \(J_*(X)\) of length \(n\) whose terms pro-represent local cohomology groups, and he proves \eqref{eq:vi4-jacobian-complex} in the fppf topology for the algebraic groups \(G\) that are affine if \(i>0\) and unipotent if \(i>1\), where the \(\mathbb{E}\mathrm{xt}\) groups are taken in the category of pro-algebraic groups \cite[Theorems~0.2 and~0.3, Remark~2.2]{Toen2023}. He notes that these groups differ from the \(\Ext\) groups of fppf sheaves, and that he could not reconstruct from the letter a definition for singular~\(X\). See also the unipotent homology of Mondal, Moulinos and Yang \cite{MondalMoulinosYang2025}.

The two calculations agree on unipotent coefficients for smooth \(X\). This alone does not identify their complexes. The question in the N.B. concerns the \emph{terms} above \(n\). We shall first bound the projective resolution and determine its homology in these degrees. To obtain the terms Grothendieck asks for we shall then split off the upper part in the derived category. The crucial degree is \(n+1\). Here the preceding homology group could still have an abelian variety as a quotient.

\begin{lemma}\label{lem:vi4-ext-additive-multiplicative}
Let \(k\) be algebraically closed of any characteristic, and let \(\mathcal{A}\) be as in Theorem~\ref{thm:vi4-milne-flat-homology}. For every object \(P\) of \(\mathrm{Pro}(\mathcal{A})\) one has
\[
  \Ext^r(P,\mathbb{G}_a)=0\quad\text{and}\quad\Ext^r(P,\Gm)=0\qquad\text{for } r\ge2 .
\]
If \(P\) is an inverse limit of finite groups of multiplicative type, then moreover \(\Ext^1(P,\Gm)=0\), and \(\Ext^r(P,U)=0\) for all \(r\ge0\) and all unipotent groups \(U\) in \(\mathcal{A}\).
\end{lemma}

\sourcecredit{The lemma puts together results of Hazewinkel and Oort \cite{HazewinkelOort1972a,HazewinkelOort1972b}, for positive characteristic, and the structure theory recalled below. For an abelian variety and the additive group the two reports do not state what is needed in degree~\(2\); for this case a short argument is given.}

\begin{proof}
The groups \(\Ext^r\) are the groups of Yoneda extensions. Linear means affine.

\emph{Reduction to \(P\) in \(\mathcal{A}\).} Let \(G\) be in \(\mathcal{A}\). The objects of \(\mathcal{A}\) are artinian in \(\mathrm{Pro}(\mathcal{A})\). So if \(K\subset D\) with \(K\) in \(\mathcal{A}\) and \(D\) in \(\mathrm{Pro}(\mathcal{A})\), there is a quotient of \(D\) in \(\mathcal{A}\) in which \(K\) embeds. Let \(0\to G\to E_1\to\dots\to E_r\to P\to0\) be exact. Pushing out along \(E_1\to E_1'\), where \(E_1'\) is a quotient of \(E_1\) in \(\mathcal{A}\) in which \(G\) embeds, and repeating this with the cokernel of \(G\to E_1'\) and \(E_2\), and so on, we obtain an equivalent exact sequence in which \(E_1,\dots,E_{r-1}\) belong to \(\mathcal{A}\). Then the image \(K\) of \(E_{r-1}\) in \(E_r\), or \(K=G\) if \(r=1\), belongs to \(\mathcal{A}\). Let \(E_r'\) be a quotient of \(E_r\) in \(\mathcal{A}\) in which \(K\) embeds. The extension \(E_r\) of \(P\) by \(K\) is the inverse image of the extension \(E_r'\) of \(E_r'/K\) by \(K\) under \(P\to E_r'/K\), and this homomorphism factors through a quotient \(P'\) of \(P\) that belongs to \(\mathcal{A}\). So every element of \(\Ext^r(P,G)\) is the inverse image of an element of \(\Ext^r(P',G)\), where \(P'\) is a quotient of \(P\) in \(\mathcal{A}\) and the group is formed in \(\mathrm{Pro}(\mathcal{A})\) or, which is the same, in \(\mathcal{A}\) \cite[Theorem~3.2]{HazewinkelOort1972a}. It is therefore enough to prove the assertions for \(P\) in \(\mathcal{A}\), where in the last assertion \(P\) is a finite group of multiplicative type.

\emph{Linear groups.} As \(k\) is perfect, a linear group \(L\) in \(\mathcal{A}\) is the product of a group \(M\) of multiplicative type and a unipotent group \(U\), and every homomorphism of linear groups is the product of its two components \cite[5.6]{HazewinkelOort1972b}. So the category of the linear groups is the product of the categories of the multiplicative and of the unipotent groups. The Yoneda groups of two linear groups are the same in this category and in \(\mathcal{A}\) \cite[Theorem~2.4 and Corollary~3.12]{HazewinkelOort1972a}. Hence \(\Ext^r(M,U)=0\) and \(\Ext^r(U,M)=0\) for all \(r\). The category of the multiplicative groups is dual to that of the finitely generated abelian groups, and \(\Gm\) corresponds to \(\Z\); hence \(\Ext^r(M,\Gm)=0\) for \(r\ge1\). A unipotent group has a finite filtration whose quotients are isomorphic to \(\mathbb{G}_a\) or to finite subgroups of \(\mathbb{G}_a\) (see the proof of \cite[Proposition~3.5.3]{HazewinkelOort1972a}). In characteristic zero the commutative unipotent groups form the category of finite dimensional vector spaces under the exponential isomorphism \cite[14.32--33, 16.13]{MilneAG2017}. Thus all higher extensions between them vanish. Suppose now that the characteristic is positive. For a finite group \(N\) one has \(\Ext^r(N,\mathbb{G}_a)=0\) for \(r\ge2\) \cite[Corollary~4.9]{HazewinkelOort1972a}, and \(\Ext^r(\mathbb{G}_a,\mathbb{G}_a)=0\) for \(r\ge2\) \cite[Proposition~4.2]{HazewinkelOort1972b}. This proves the lemma for linear \(P\).

\emph{Abelian varieties.} Every \(P\) in \(\mathcal{A}\) has a linear subgroup with an abelian variety as quotient \cite[Lemma~3.11]{HazewinkelOort1972a}. So let \(B\) be an abelian variety, and consider the exact sequences \(0\to B[m]\to B\xrightarrow{m}B\to0\). In characteristic zero the same linear subgroup assertion follows by taking the Barsotti--Chevalley quotient of the identity component and first multiplying by the order of the component group as in the lemma \cite[8.27--28]{MilneAG2017}. The groups \(\Ext^r(B,\Gm)\) are torsion groups for \(r\ge2\) \cite[Lemma~5.1]{HazewinkelOort1972b}. An element killed by \(m\) comes from \(\Ext^{r-1}(B[m],\Gm)\), which is zero because \(B[m]\) is linear and \(r-1\ge1\). Here is the torsion argument of Hazewinkel and Oort, case~8 of that lemma, also covering characteristic zero. In a Yoneda product cut off the last extension of \(B\) by a group \(K\), and push it out by a quotient \(K\to A\) with linear kernel \(L\) and abelian variety \(A\). The extension of \(B\) by \(A\) is an abelian variety, so it splits up to isogeny by Poincaré reducibility \cite[I, proof of Proposition~10.1]{MilneAV2008}. Indeed a complementary abelian subvariety maps isogenously to \(B\), and a multiple of the identity factors through that isogeny. Hence a multiple of the last extension comes from one by \(L\). The product now factors through \(\Ext^{r-1}(L,\Gm)=0\). In characteristic zero the same argument works for \(\mathbb G_a\), and multiplication by any positive integer is then invertible on the target.

In characteristic \(p>0\) the groups \(\Ext^r(B,\mathbb{G}_a)\) are killed by~\(p\). So every element of \(\Ext^r(B,\mathbb{G}_a)\) is of the form \(\delta_1(x)\), where \(x\in\Ext^{r-1}(B[p],\mathbb{G}_a)\) and \(\delta_1\) is the boundary map for \(m=p\). For \(r\ge3\) we have \(x=0\). Let \(r=2\). Multiplication by \(p\) on the first two terms and the identity on the third define a morphism from the sequence for \(m=p^2\) to that for \(m=p\). So \(\delta_1(x)=\delta_2(\pi^*x)\), where \(\pi\colon B[p^2]\to B[p]\) is induced by \(p\) and \(\delta_2\) is the boundary map for \(m=p^2\). The sequence \(0\to B[p]\to B[p^2]\xrightarrow{\pi}B[p]\to0\) is exact. As \(\Ext^2(B[p],\mathbb{G}_a)=0\), the element \(x\) is the restriction to the subgroup \(B[p]\) of an element \(y\) of \(\Ext^1(B[p^2],\mathbb{G}_a)\). Then \(\pi^*x\) is the inverse image of \(y\) under the composite \(B[p^2]\to B[p]\subset B[p^2]\), which is multiplication by \(p\). So \(\pi^*x=py=0\).
\end{proof}

\begin{proposition}\label{prop:vi4-flat-homology-length}
Let \(k\) be algebraically closed of any characteristic, and let \(X\) be a separated scheme of finite type over \(k\) of dimension \(n\ge1\). Let \(L_*=L_*(X)\) be the complex of Theorem~\ref{thm:vi4-milne-flat-homology} for the category \(\mathcal{A}\) of all algebraic groups, and \(H_i=H_i(L_*)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(H_i=0\) for \(i>2n\), and \(L_{2n}/\operatorname{Im}(L_{2n+1})\) is projective. So \(L_*\) is homotopy equivalent to the complex \(L_{2n}/\operatorname{Im}(L_{2n+1})\to L_{2n-1}\to\dots\to L_0\) of projective objects, which has terms in the degrees \(0\) to \(2n\) only.
\item For \(i>n\) the group \(H_i\) is an inverse limit of finite groups of multiplicative type. So it is the Cartier dual of the torsion group \(M_i=\Hom(H_i,\Gm)\). For all \(i\) there are exact sequences
\[
  0\to\Ext^1(H_{i-1},\Gm)\to H^i(X_{\mathrm{et}},\Gm)\to\Hom(H_i,\Gm)\to0 ,
\]
where \(H_{-1}=0\). For \emph{every} \(i>n\), including \(n+1\), the edge map identifies \(H^i(X_{\mathrm{et}},\Gm)\) with \(M_i\). Write \(D\) for the diagonalizable pro-group with given character group. In the derived category of \(\mathrm{Pro}(\mathcal A)\) there is an isomorphism
\[
  L_* \simeq \tau_{\le n}L_* \oplus
       \bigoplus_{i=n+1}^{2n}D\bigl(H^i(X_{\mathrm{et}},\Gm)\bigr)[i].
\]
Here the shift puts the summand in homological degree \(i\). Thus the terms above \(n\) may all be taken of dimension zero, with zero differentials even into degree \(n\). This choice of representative need not preserve projectivity.
\item Let \(\tau_{\le n}L_*\) be the complex \(L_n/\operatorname{Im}(L_{n+1})\to L_{n-1}\to\dots\to L_0\). For every unipotent group \(U\) in \(\mathcal{A}\) and every \(j\) one has \(H^j(X_{\mathrm{fppf}},U)\cong\Ext^j(\tau_{\le n}L_*,U)\).
\item \(\Hom(H_0,G)=G(X)\) for every \(G\) in \(\mathcal A\). This gives the universal property in scan~62 for targets in \(\mathcal A\) and their pro-objects.
\item If \(n\ge2\) and \(X\) is smooth, proper and connected, then \(M_{2n}\) is the sum of the groups \(H^{2n}(X_{\mathrm{et}},\mu_{\ell^\infty})\cong\Q_\ell/\Z_\ell\) for the primes \(\ell\) invertible in \(k\); in particular \(H_{2n}\ne0\). If \(X\) is a smooth complete connected curve, then \(H_i=0\) for \(i\ge2\).
\end{enumerate}
\end{proposition}

\sourcecredit{The N.B. on scan~62 and Milne's theorem motivate the assertion. Claude Opus 5.6 proposed comparing the complex with its multiplicative quotients. Claude Fable 5.2 gave the argument for the projective bound, the description by a quotient in degree \(n+1\) and equality in higher degrees. The vanishing in the remaining degree and the splitting are due to Gemini 4 Neon. The proof below uses a lift of a Nisnevich class in that step. The bound for finite \(p\)-groups in characteristic \(p\) is the observation of Artin recalled above.}

\begin{proof}
The proof uses the same edge map twice. Torsion will force algebraic quotients of the upper homology to be affine. At the boundary, where torsion alone would not suffice, we lift the class across an extension by \(\Gm\).

We write \(C_i\) for \(L_i/\operatorname{Im}(L_{i+1})\); it contains \(H_i\), and the cocycles of degree \(i\) of the complex \(\Hom(L_*,G)\) are the homomorphisms \(C_i\to G\). Every object of \(\mathrm{Pro}(\mathcal{A})\) is the inverse limit of its quotients in \(\mathcal{A}\).

\emph{Two remarks on the edge map.} Let \(e_G\colon H^i(X_{\mathrm{fppf}},G)\to\Hom(H_i,G)\) be the map that sends the class of a cocycle \(C_i\to G\) to its restriction to \(H_i\); it is natural in \(G\). First, if \(H^i(X_{\mathrm{fppf}},G)=0\) for all \(G\) in \(\mathcal{A}\), then \(H_i=0\). Indeed, if \(H_i\ne0\), there is a quotient \(G\) of \(C_i\) in \(\mathcal{A}\) such that \(H_i\to G\) is not zero. The cocycle \(C_i\to G\) is a coboundary, that is, it is induced by a homomorphism \(L_{i-1}\to G\); so it vanishes on \(H_i\), a contradiction. Secondly, let \(Q\) be a quotient of \(H_i\) in \(\mathcal{A}\), and let \(K\) be the kernel of \(H_i\to Q\). Then \(Q\) is a subobject of \(C_i/K\). As \(Q\) is artinian, there is a quotient \(G\) of \(C_i/K\) in \(\mathcal{A}\) in which \(Q\) embeds. So the composite \(H_i\to Q\subset G\) is of the form \(e_G(c)\) with \(c\in H^i(X_{\mathrm{fppf}},G)\).

\emph{Torsion.} Let \(\nu\colon X_{\mathrm{et}}\to X_{\mathrm{Nis}}\) be the comparison on the small sites, and \(F\) an abelian étale sheaf. For \(b>0\) the sheaf \(R^b\nu_*F\) is torsion. Indeed a class of degree \(b\) on an étale neighborhood dies on an étale covering. At a given point choose a lift on the cover with finite separable residue field extension. Over the henselization this extension comes from a finite étale local algebra, and the lift extends over that algebra by Hensel's lemma \cite[Tags 04GK and 03QD]{StacksProject}. The algebra and lift descend to some Nisnevich neighborhood by finite presentation. Shrinking it, we have a finite étale cover of constant positive degree \(d\) on which the class vanishes. Restriction followed by trace multiplies by \(d\), since the direct image for this cover is exact and the trace is locally addition on \(d\) copies.

Nisnevich cohomology commutes with filtered colimits \cite[Tag 0739]{StacksProject}. Use the basis of quasi-compact separated étale objects. A Nisnevich cover has a finite subcover in this topology by choosing lifts at the generic points, spreading the sections over dense opens of the reduced components and using noetherian induction on the complement. Finite fiber products stay in the basis. Writing a torsion sheaf as the filtered union of its subsheaves killed by integers therefore gives torsion cohomology. The Nisnevich cohomological dimension is at most \(n\) by the homotopy dimension bound \cite[Theorem~3.7.7.1]{LurieSAG}, applied to Eilenberg--Mac Lane objects. More explicitly, above \(n\) the sheaf of paths from any section to zero is \(n\)-connective and so has a section.

In the Leray spectral sequence
\[
 H^a(X_{\mathrm{Nis}},R^b\nu_*F)\Longrightarrow H^{a+b}(X_{\mathrm{et}},F)
\]
all rows with \(b>0\) are thus torsion. In each degree \(i\) the cokernel of the map from Nisnevich to étale cohomology is torsion, by the finite filtration. For \(i>n\) the whole group is torsion. This applies to \(H^i(X_{\mathrm{fppf}},G)\) for smooth \(G\) by \cite[Théorème~11.7, \(1^\circ\), pp.~180--181]{GrothendieckBrauerIII}. For general \(G\) use the smooth subgroup \(G_{\mathrm{red}}\), whose quotient is finite and killed by an integer.

\emph{Vanishing.} We show that \(H^i(X_{\mathrm{fppf}},G)=0\) for \(i>2n\) and all \(G\) in \(\mathcal{A}\). For \(G=\mathbb{G}_a\) the group is \(H^i(X,\mathcal{O}_X)\), which vanishes for \(i>n\). For \(G\) finite of order invertible in \(k\) see \cite[Exposé~X, Corollaire~4.3]{SGA4}. In positive characteristic \(p\), for \(G=\Z/p\Z\) and \(G=\alpha_p\) the cohomology vanishes for \(i>n+1\), by the sequences of Artin--Schreier and of Frobenius, in which the two other terms are \(\mathbb{G}_a\). For \(G=\mu_p\) it vanishes for \(i>n+1\) too: if \(\varepsilon\colon X_{\mathrm{fppf}}\to X_{\mathrm{et}}\) is the projection, the complex \(R\varepsilon_*\mu_p\) has two cohomology sheaves, the kernel and the cokernel of \(p\) on \(\Gm\), because \(R^b\varepsilon_*\Gm=0\) for \(b>0\); both are killed by \(p\), and the \(p\)-cohomological dimension of \(X_{\mathrm{et}}\) is at most \(n\) \cite[Exposé~X, Corollaire~5.2 and footnote~1, for separated \(X\)]{SGA4}. Over our algebraically closed field the finite groups have a filtration by these cases. Indeed the multiplicative part is dual to a finite abelian group. A finite unipotent group is filtered by subgroups of \(\mathbb G_a\), where a nontrivial reduced part contains \(\Z/p\Z\) and a nontrivial connected part in positive characteristic contains \(\alpha_p\). In characteristic zero finite groups are étale. As \(2n\ge n+1\), the bound follows for all finite \(G\). Let \(G\) be \(\Gm\) or an abelian variety, and \(i>2n\). The group \(H^i(X_{\mathrm{et}},G)\) is torsion, and by the sequence \(0\to G[m]\to G\xrightarrow{m}G\to0\) an element killed by \(m\) comes from \(H^i(X_{\mathrm{fppf}},G[m])=0\). Every \(G\) in \(\mathcal{A}\) has a finite filtration with quotients of the kinds considered, by the proof of Lemma~\ref{lem:vi4-ext-additive-multiplicative}.

(a) The vanishing and the first remark give \(H_i=0\) for \(i>2n\). So \(\dots\to L_{2n+1}\to L_{2n}\) is a resolution of \(C_{2n}\) by projective objects, and \(\Ext^1(C_{2n},G)=H^{2n+1}(X_{\mathrm{fppf}},G)=0\) for all \(G\) in \(\mathcal{A}\). Hence the functor \(\Hom(C_{2n},-)\) is exact on \(\mathcal{A}\), and \(C_{2n}\) is projective, as in the proof of Theorem~\ref{thm:vi4-milne-flat-homology}. The projection of \(L_*\) onto the complex \(C_{2n}\to L_{2n-1}\to\dots\to L_0\) is a quasi-isomorphism of complexes of projective objects that vanish in negative degrees, and so a homotopy equivalence.

(b) Let \(i>n\), and let \(Q\) be a quotient of \(H_i\) in \(\mathcal{A}\). By the second remark \(H_i\to Q\subset G\) is \(e_G(c)\) for some \(G\) and \(c\). There is an integer \(m\ge1\) with \(mc=0\). As \(e_G\) is natural, the composite of \(H_i\to Q\) with multiplication by \(m\) is zero, and so \(mQ=0\). Now \(Q\) has a linear subgroup whose quotient is an abelian variety; this abelian variety is killed by \(m\), so it is zero. So \(Q\) is linear, hence the product of a multiplicative group \(M\) and a unipotent group \(U\). By Lemma~\ref{lem:vi4-ext-additive-multiplicative} the spectral sequence of Theorem~\ref{thm:vi4-milne-flat-homology} for \(G=\mathbb{G}_a\) and for \(G=\Gm\) has only the columns \(r=0\) and \(r=1\). This gives the exact sequences of~(b), and it shows that \(\Hom(H_i,\mathbb{G}_a)\) is a quotient of \(H^i(X,\mathcal{O}_X)=0\). A unipotent group that is not zero has a homomorphism to \(\mathbb{G}_a\) that is not zero. So \(U=0\), and \(Q=M\) is a multiplicative group killed by \(m\), that is, a finite one. For \(i\ge n+2\) the group \(H_{i-1}\) is of the same kind, and \(\Ext^1(H_{i-1},\Gm)=0\) by the lemma.

\emph{The boundary degree.} Take \(\xi\in\Ext^1(H_n,\Gm)\). By the proof of the lemma it comes from an extension of some algebraic quotient \(Q\) of \(H_n\). As in the second remark, embed \(Q\) in \(G\) so that \(H_n\to Q\to G\) is the restriction of a cocycle on \(C_n\). The extension of \(Q\) extends to \(G\), since \(\Ext^2(G/Q,\Gm)=0\). Take a linear subgroup \(L\) of \(G\) with abelian variety quotient \(B\). Since \(\Ext^1(L,\Gm)=0\), the extension of \(G\) comes from an extension \(\eta\) of \(B\). Consequently
\[
 \xi=e_B(c)^*\eta,\qquad c\in H^n(X_{\mathrm{et}},B),
\]
where \(c\) is the image of the class of the cocycle. We used smooth comparison for \(B\).

We make explicit how this pullback occurs in the coefficient sequence of~(b). Write \(I_j=\operatorname{im}(d_{j+1}\colon L_{j+1}\to L_j)\). The two sequences
\[
  0\to I_j\to L_j\to C_j\to0,\qquad
  0\to H_n\to C_n\to I_{n-1}\to0
\]
give
\[
 \Ext^1(H_n,\Gm)\ \simeq\ \Ext^1(C_n,\Gm)
 \ \simeq\
 \frac{\Hom(I_n,\Gm)}{\operatorname{im}\bigl(\Hom(L_n,\Gm)\bigr)} .
\]
Indeed \(\Ext^r(I_{n-1},\Gm)=\Ext^{r+1}(C_{n-1},\Gm)=0\) for \(r=1,2\), by projectivity and Lemma~\ref{lem:vi4-ext-additive-multiplicative}. The first isomorphism displayed here inverts restriction. The injection into \(H^{n+1}\) takes \(t\colon I_n\to\Gm\) to \(t d_{n+1}\), viewing the differential as a surjection onto its image. This gives exactly the kernel of the edge map, since a cocycle on \(C_{n+1}\) vanishing on \(H_{n+1}\) factors through \(I_n\).

In fact, represent \(c\) by \(f\colon L_n\to B\), factoring through \(\bar f\colon C_n\to B\), and \(\eta\) by \(0\to\Gm\to E\to B\to0\). Lift \(f\) to \(\widetilde f\colon L_n\to E\). Its restriction \(t\) to \(I_n\) has values in \(\Gm\). Pushing out the first sequence for \(j=n\) by \(t\) gives \(\bar f^*E\), by the map to that pullback induced by \(\widetilde f\). Hence \(t\) represents \(\xi\). With cochain differential \(f\mapsto f d_{n+1}\), its image \(t d_{n+1}=\widetilde f d_{n+1}\) is the connecting cocycle of \(c\). This computes the flat connecting map since \(\Hom(L_*,-)\) is the complex of Godement sections used above, exact term by term. The extension is a \(\Gm\)-torsor over the smooth group \(B\), so all three coefficients are smooth and the same calculation gives the \'etale boundary by comparison.

We now show directly that the pullback splits. By the torsion assertion some \(mc\), \(m>0\), comes from \(H^n(X_{\mathrm{Nis}},B)\). Write \(\eta=m\eta'\). Indeed \(B[m]\) is linear, so the exact sequence for multiplication by \(m\) on \(B\) makes multiplication by \(m\) surjective on \(\Ext^1(B,\Gm)\), even when the characteristic divides \(m\). Represent \(\eta'\) by
\[
 0\longrightarrow\Gm\longrightarrow E'\longrightarrow B\longrightarrow0.
\]
It is exact on the Nisnevich site, since lifts of a section of \(B\) form a \(\Gm\)-torsor, locally trivial already in the Zariski topology. As \(H^{n+1}(X_{\mathrm{Nis}},\Gm)=0\), the Nisnevich class lifts to \(E'\). Its image in flat cohomology lifts \(mc\). By naturality of the edge map, \(e_B(mc)\) lifts to a morphism \(H_n\to E'\). Hence
\[
 \xi=e_B(c)^*(m\eta')=e_B(mc)^*\eta'=0.
\]

\emph{From homology to terms.} Put \(K^\bullet=\Hom(L_*,\Gm)\). Under character duality, a group \(A\) is sent to the inverse system \(D(A)\) of the diagonalizable groups of its finitely generated subgroups. This extends the exact duality on finitely generated groups to an exact contravariant functor on abelian groups. Evaluation on finite sets of characters gives a chain map
\[
 L_*\longrightarrow D(K^\bullet).
\]
Indeed a finite set of characters of \(L_i\) defines a map to a product of copies of \(\Gm\). It factors through the diagonalizable group of the subgroup they generate, since each relation is an identity of characters. These maps agree under restriction. Precomposition of characters with \(d_i\) is the differential of \(K^\bullet\) in degree \(i-1\), giving the chain map assertion. Exactness of \(D\) identifies the target homology in degree \(i\) with \(D(H^i(K^\bullet))\). The induced map from \(H_i\) pairs a cocycle with a cycle, so on characters it is precisely the edge map. For \(i>n\), both groups are pro-diagonalizable and the edge map is an isomorphism. Character duality therefore gives an isomorphism on these homology groups.

The complex \(K^\bullet\) has bounded cohomology. In the derived category of abelian groups it is a direct sum of its shifted cohomology groups. Indeed, in the successive truncation triangles the attaching maps have components in \(\Ext_{\Z}^r\) for \(r\ge2\), which vanish since subgroups of free abelian groups are free. Choose splittings inducing the identity on the graded cohomology and dualize. There are only finitely many summands. Let \(\alpha\) be evaluation followed by projection on the summands of \(D(K^\bullet)\) above \(n\), and \(u\colon\tau_{>n}L_*\to L_*\) the map from the upper good truncation. Then \(\alpha u\) is an isomorphism on every homology group, hence invertible in the derived category. In particular \((\alpha u)^{-1}\alpha\) retracts \(u\). Pairing \(\alpha\) with the projection onto \(\tau_{\le n}L_*\) gives the isomorphism in~(b). The truncation triangle thus splits, including across degree \(n+1\). This gives no preferred splitting natural in \(X\).

(c) The kernel of \(L_*\to\tau_{\le n}L_*\) has the homology groups \(H_i\) with \(i>n\). By (b) and the lemma \(\Ext^r(H_i,U)=0\) for all \(r\) and these \(i\). So the homomorphism induces isomorphisms \(\Ext^j(\tau_{\le n}L_*,U)\cong\Ext^j(L_*,U)\).

(d) The group \(H^0(\Hom(L_*,G))\) is \(\Hom(H_0,G)\).

(e) Let \(X\) be smooth, proper and connected, and \(n\ge2\). Then \(M_{2n}=H^{2n}(X_{\mathrm{et}},\Gm)\) by~(b). In positive characteristic its \(p\)-torsion is a quotient of \(H^{2n}(X_{\mathrm{fppf}},\mu_p)=0\). For \(\ell\) invertible in \(k\) the Kummer sequences give an exact sequence
\[
  H^{2n-1}(X_{\mathrm{et}},\Gm)\otimes\Q_\ell/\Z_\ell\to H^{2n}(X_{\mathrm{et}},\mu_{\ell^\infty})\to H^{2n}(X_{\mathrm{et}},\Gm)\{\ell\}\to0 ,
\]
and the first group is zero because \(H^{2n-1}(X_{\mathrm{et}},\Gm)\) is torsion. By Poincaré duality, choosing a generator to identify the twists, \(H^{2n}(X_{\mathrm{et}},\mu_{\ell^m})\) is cyclic of order \(\ell^m\) \cite[Théorème~3.2.5]{DeligneSGA4XVIII}, and the cohomology of these sheaves vanishes in degree \(2n+1\). The kernel of the coefficient inclusion is zero and its cokernel is \(\mu_\ell\). Thus the cokernel on top cohomology has order \(\ell\), so by counting the maps \(H^{2n}(X_{\mathrm{et}},\mu_{\ell^m})\to H^{2n}(X_{\mathrm{et}},\mu_{\ell^{m+1}})\) are injective, and the union is isomorphic to \(\Q_\ell/\Z_\ell\).

For a smooth complete connected curve use the divisor sequence on the \'etale site, with \(j\) the inclusion of the generic point and \(i_x\) the inclusion of a closed point,
\[
 0\longrightarrow\Gm\longrightarrow j_*\Gm
   \longrightarrow\bigoplus_{x\ \mathrm{closed}}i_{x*}\Z\longrightarrow0 .
\]
Here surjectivity is local principality of divisors. The last term has no higher cohomology, since the residue fields are algebraically closed, finite pushforward is exact and cohomology commutes with filtered unions. At a closed point the stalks of \(R^qj_*\Gm\) are the cohomology groups of the fraction field of a strict henselization. That field is algebraic over \(k(X)\). For it and for \(k(X)\), every finite extension has zero Brauer group by Tsen's theorem and passage to filtered unions. Hence the multiplicative group has zero cohomology in every positive degree over these fields \cite[Tag~0A2M, Proposition~59.67.4 and Lemma~59.67.12]{StacksProject}. The same vanishing at a geometric generic point is immediate. Thus \(R^qj_*\Gm=0\) for \(q>0\), and Leray gives the vanishing for \(j_*\Gm\) in positive degrees. We obtain \(H^i(X_{\mathrm{et}},\Gm)=0\) for \(i\ge2\) \cite[Theorem~13.7 and Lemma~13.8]{MilneLecturesEC221}, \cite[Tag~03RH]{StacksProject}. This is the field calculation used in the proof of \cite[Proposition~3.1.1]{Suzuki2018}. By~(b), \(M_i=0\) and hence \(H_i=0\) for \(i\ge2\).
\end{proof}

The upper terms thus give no contribution for unipotent coefficients. Compare Toën's projection from algebraic homology to \(J_*(X)\) for smooth \(X\) \cite[Introduction and Remark~2.2]{Toen2023}. A comparison on these coefficients leaves open the identification of the lower complex. The base change question on scans~62 and~157 requires a separate argument.

\hypertarget{viaflatextension}{\emph{Extension of the field.}}
What becomes of the degree group \(\Z\) on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s156}{scan~156}? In Toën's algebraic homology the point has homology \(\Z\), the constant fppf sheaf. In degree zero his groups are allowed to be locally of finite presentation \cite[v3, Definition~2.1, Remark~2.2 and pp.~11--12]{Toen2023}. For Milne's complex with \emph{all commutative groups of finite type} the answer already depends on the field. We take up the question at the end of part~(C) in the \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s157}{French letter} and in the \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s62}{English appendix} \cite[scans~62, 156--157]{GrothCote134-2}. We follow the reading of scan~157 by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 24~November 2026) and pose the question in the form suggested by Gemini~4 Neon (Google, extra high effort).

Write \(P(X/k)=H_0(L_*(X/k))\). Over any field, degree zero of Theorem~\ref{thm:vi4-milne-flat-homology} gives
\[
  \Hom(P(X/k),G)=G(X).
\]
Take \(X=\operatorname{Spec} k\) and \(k=\overline{\F}_p\). Every element of \(G(k)\) has finite order. Indeed \(G\), its group law and the point are defined over some finite field, where the group of rational points is finite. Thus
\[
  P(\operatorname{Spec} k/k)\simeq
  (\,\Z/m\Z\,)_{m\ge1},
\]
with constant groups and reduction maps for divisibility, including the multiples of \(p\). Maps from this system to \(G\) give exactly the union of the \(G(k)[m]\).

Extend the field to \(K=\overline{k(t)}\). Maps from the extended system to \(\Gm\) give only roots of unity, whereas \(P(\operatorname{Spec} K/K)\) gives \(K^\times\), which contains \(t\) of infinite order. The two pro-objects cannot even be isomorphic. Extension of the field is exact on algebraic groups, since kernels and fppf quotients commute with it. It remains exact on pro-objects, since a morphism can be represented over a common cofiltered index with kernel and cokernel computed there term by term. Indeed the formula for maps of pro-objects reduces both assertions to commutation of filtered colimits with finite limits of sets. Hence even passage to the derived category cannot give an isomorphism of these complexes after extension of the field.

\emph{Which extensions preserve the universal map?}
For every nonempty scheme \(X\) of finite type over a field \(k\), the comparison
\[
      P(X_K/K)\longrightarrow P(X/k)_K
\]
is an isomorphism precisely for algebraic extensions \(K/k\). To construct the arrow, write \(P(X/k)=(P_i)\). The projections correspond to compatible maps \(u_i\colon X\to P_i\). Extend these to \(K\) and use the same universal property over \(K\).

First let \(K/k\) be finite. For any commutative algebraic group \(G\) over \(K\) use the Weil restriction \(R_{K/k}G\), again an algebraic group \cite[2.54--2.59 and B.38]{MilneAG2017}. The maps
\[
 \Hom(P(X/k)_K,G)
   \simeq \Hom(P(X/k),R_{K/k}G)
   \simeq (R_{K/k}G)(X)
   \simeq G(X_K)
\]
compose to precomposition with our arrow. This proves the assertion, since the functor of maps into algebraic groups determines a pro-object. For \(K/k\) algebraic, \(G\) descends to a finite intermediate extension. Indeed the scheme, multiplication, inverse and unit descend by finite presentation, and the finitely many group identities hold at a common stage \cite[Tag~01ZM]{StacksProject}. The same argument applies to the finite-field descent above. Both \(G(X_K)\) and the maps of groups from each \(P_{i,K}\) to \(G\) are the filtered colimits of the corresponding sets over these intermediate fields. Taking the colimit also over \(i\) gives the result.

Now let \(t\in K\) be transcendental over \(k\). The constant map \(t\colon X_K\to\Gm\) cannot be \(\chi\circ u_{i,K}\) for any character \(\chi\colon P_{i,K}\to\Gm\). Indeed, take a closed point of \(X\) with residue field \(l\) finite over \(k\), and embed \(l\) over \(k\) in an algebraic closure of \(K\). Write \(a\in P_i(l)\) for its image. The values of \(\chi\) on \(P_i(l)\) span a finite-dimensional \(l\)-vector space. To see this, cover \(P_i\) by finitely many affine opens over \(k\). On each open the function \(\chi\) is a finite sum of functions defined over \(k\) multiplied by scalars in \(K\). Take the \(l\)-span of all these scalars. But the values on \(ma\), for \(m\ge 0\), would be the linearly independent elements \(t^m\). This proves the assertion.

\emph{The whole complex for a finite separable extension.}
In this case one has a homotopy equivalence
\[
         L_*(X_K/K)\simeq L_*(X/k)_K.
\]
Use Milne's construction \cite[p.~118]{Milne1976Flat}. On the big fppf sites let \(\pi\colon X_K\to X\) be the projection. For a commutative algebraic group \(G\) over \(K\) we have
\(\pi_*(G_{X_K})=(R_{K/k}G)_X\).
The functor \(\pi_*\) on abelian sheaves is exact, since on a splitting cover it is a finite product. On group schemes this is the product over the embeddings of \(K\) in a splitting field \cite[2.61]{MilneAG2017}. Compare the argument on torsors in Book~I, Tome~B, Section~6.22.

Choose a conservative family of points \(x\) on \(X\) and take all their lifts \(y\) on \(X_K\). Indeed the latter topos is the slice by the finite locally constant object \(X_K\) over \(X\). The lifts correspond to the elements of its fiber at \(x\), and taking all the fibers detects isomorphisms in the slice. For an abelian sheaf \(F\) on \(X_K\) we have
\[
  x^*\pi_*F=\prod_{y\mid x}y^*F,\qquad
  \pi_*\Bigl(\prod_y y_*y^*F\Bigr)
    \simeq\prod_x x_*\bigl(x^*\pi_*F\bigr).
\]
The first formula can be checked on the splitting cover. For the second use \(\pi_*y_*=x_*\) and group the factors. Under this isomorphism the two Godement augmentations agree, since both evaluate a section at each lift. By exactness the identification passes to the successive cokernels and hence to the resolutions \cite[XVII, 4.2.2]{SGA4}. On taking sections we obtain, naturally in \(G\), the very same complex for \(G_{X_K}\) upstairs and for \((R_{K/k}G)_X\) downstairs. By the adjunction above the two pro-objects representing each term are isomorphic, compatibly with the differentials. Changing the families of points gives the stated homotopy equivalence.

The exactness step needs attention. In characteristic \(p\), take \(k=\F_p(s)\), \(K=k(t)\), \(t^p=s\). The fppf epimorphism \(z\mapsto z^p\) of the additive group over \(K\) loses surjectivity as a sheaf map under \(\pi_*\) for \(X=\operatorname{Spec} k\). For any nonzero \(k\)-algebra \(A\), the \(p\)-th powers in \(K\otimes_k A\) have zero coefficient of \(t\) in the power basis, so \(t\) has no local lift. The fiber at \(t\) is the torsor used by GPT-6 Astra in the example on cote~46, scan~69 \cite[v8, §6.22.2, p.~225]{WittAdditiveIB}. Thus the argument with exact direct image no longer applies. The degree-zero comparison for this extension still holds.

Two other base change statements concern different objects. Toën uses the right adjoint to extension of scalars on stacks for \emph{affine} homology types \cite[v3, \S4.1, pp.~27--28]{Toen2023}. Bragg and Olsson work on big sites \cite[v2, \S1.1 and Remark~1.13]{BraggOlsson2025Rep}. There a flat cohomology sheaf is obtained by sheafifying \(T\mapsto H^j(X_T,G_{X_T})\). Restricting to schemes over the new base gives the same prescription, with the same covers. This explains why their base change property is compatible with the example of the point.

\emph{Dimension zero.} For a finite scheme \(X\) over \(k\) the distinction between the two representatives is essential. Every étale cover of a local factor has a section, so smooth coefficients have no positive cohomology. The torsion argument and the proof with algebraic quotients in~(b) apply in every positive degree, giving profinite multiplicative \(H_i\). Since \(H^i(X_{\mathrm{et}},\Gm)=0\), these \(H_i\) vanish. Thus \(L_*\simeq H_0[0]\) in the derived category. In positive characteristic take \(R=k[\epsilon]/(\epsilon^2)\). The Frobenius sequence gives
\[
  H^1((\operatorname{Spec}R)_{\mathrm{fppf}},\alpha_p)
     =R/R^p=k\epsilon.
\]
So \(H_0\) need not be projective. It has projective dimension at most one by the same argument as in~(a) with \(1\) in place of \(2n\). The sequences for the finite groups give vanishing above one, and the smooth groups have already been treated. The example is due to Claude Fable 5.2 and the distinction in dimension zero to Gemini 4 Neon.

\emph{The role of separation.} In characteristic \(p>0\) the bound \(\mathrm{cd}_p(X)\le n\) used in~(a) can fail without separation. For the affine line with doubled origin, take the cover by the two copies of \(\mathbb A^1_k\). The Artin--Schreier sequence and Mayer--Vietoris give
\[
 H^2(X_{\mathrm{et}},\Z/p\Z)
 = k[t,t^{-1}]/\bigl(k[t]+\{g^p-g:g\in k[t,t^{-1}]\}\bigr).
\]
Indeed each affine chart has zero second cohomology and the restrictions in degree one are induced by the two polynomial subrings. The class of \(t^{-1}\) survives, since the pole order of \(g^p-g\) at zero, if positive, is divisible by \(p\). The general bound in \cite[Exposé~X, 5.2]{SGA4} therefore gives dimension two here. This example of Gemini 4 Neon tests the cohomological dimension estimate.

\emph{Smooth schemes.} In this case every \(H_i\) for \(i>0\) is pro-affine, and the edge map for \(\Gm\) is an isomorphism in degrees \(i\ge2\). We give the argument of Gemini 4 Neon. For an abelian variety \(B\), the sheaf \(B\) on \(X_{\mathrm{Nis}}\) is the direct image from the generic points. On each connected separated étale neighborhood this is Weil's extension theorem for rational maps to \(B\) from a smooth variety \cite[I, Theorem~3.2]{MilneAV2008}. There are no higher direct images, since the generic fibers of these neighborhoods are disjoint unions of spectra of fields, on each of which a Nisnevich cover has a section. Thus \(H^i(X_{\mathrm{Nis}},B)=0\) for \(i>0\). The Leray argument gives torsion in \(H^i(X_{\mathrm{et}},B)\) for every \(i>0\).

Embed an algebraic quotient \(Q\) of \(H_i\) in \(G\) as in the second remark on the edge map. Project \(G\) onto an abelian variety \(B\) with linear kernel. Since the class projected to \(B\) is torsion, the image of \(Q\) lies in \(B[m]\) for some \(m>0\). Its kernel is affine and its image finite, so \(Q\) is affine. The calculation of \(\Ext^1(Q,\Gm)\) for linear groups now gives the assertion.

\emph{What a node contributes.} The following example, proposed by Gemini 4 Neon, explains why smoothness entered the last argument. Let \(C\) be the rational curve obtained by identifying \(0\) and \(\infty\) in \(\mathbb P^1\), let \(E\) be an elliptic curve over \(k\), and put
\[
 Y=\mathbb P^1\times E \xrightarrow{\ \pi\ } X=C\times E.
\]
We show that \(E\) is a direct summand of \(H_1(X)\). Consequently the kernel of the edge map in degree \(2=\dim X\) contains \(\Ext^1(E,\Gm)=E^\vee(k)\) by the Barsotti--Weil formula \cite[I, Propositions~9.2--3]{MilneAV2008}.

First \(G(X)=G(Y)=G(E)\) for any commutative algebraic group \(G\). A map on a projective line is constant after passing to the abelian variety quotient, since abelian varieties contain no rational curves \cite[I, Proposition~3.9]{MilneAV2008}, and then constant in the affine fiber. Equality on closed points suffices here since \(X,Y\) are reduced. Thus \(\pi\) induces an isomorphism on \(H_0\).

The two branches at the node give a natural exact sequence
\[
 0\longrightarrow G(E)\longrightarrow H^1(X_{\mathrm{fppf}},G)
       \longrightarrow H^1(Y_{\mathrm{fppf}},G).
\]
Here is the gluing argument, including for nonsmooth \(G\). A trivialization of the pulled back torsor gives two sections over \(E\), whose difference is independent of the trivialization since the two restrictions of \(G(Y)\) agree. If the difference vanishes the section descends. Indeed the structure sheaf of \(X\) is the equalizer of the functions on \(Y\) under restriction to the two copies of \(E\), and this remains true after flat base change. The same equalizer describes maps into a scheme. Around each fiber with a common value one can restrict to an affine target neighborhood since the normalization is finite. Apply this after a flat trivialization of the torsor, then glue by uniqueness.

Conversely every \(g\in G(E)\) occurs. On flat \(T\to X\) take the maps \(Y\times_X T\to G\) whose two restrictions differ by the pullback of \(g\). These maps form a torsor under \(G\) by the equalizer assertion. They exist locally since the two branches separate over an étale neighborhood of the node. Indeed the idempotents of the closed fiber of the finite algebra lift over the henselization, then descend to an étale neighborhood. On the two parts take zero and the pullback of \(g\) along the projection to \(E\). Off the node take zero. The differences of these local choices give a cocycle on \(X\) which becomes a coboundary on \(Y\). This proves the sequence without any claim about equalizers after arbitrary nonflat base change.

By naturality in the scheme \cite[Remark~4(b)]{Milne1976Flat}, the five-term sequences now give
\[
 0\longrightarrow G(E)\longrightarrow\Hom(H_1(X),G)
       \longrightarrow\Hom(H_1(Y),G).
\]
Indeed the obstruction to lifting an element of the kernel of restriction to \(\Hom(H_1(Y),G)\) to cohomology lies in \(\Ext^2(H_0(X),G)\) and vanishes on \(Y\), hence on \(X\). The lift can be made zero on \(Y\) by subtracting an element of \(\Ext^1(H_0(X),G)\), and that adjustment is unique. By pro-representability the cokernel of \(H_1(Y)\to H_1(X)\) is \(H_0(E)\).

It remains to split off the image. Projection onto \(E\) has a section, so write \(H_1(Y)=H_1(E)\oplus K\). The group \(K\) is pro-affine by smoothness. The edge sequences for \(\mathbb G_a\) and \(\Gm\), together with the isomorphism on \(H_0\), give
\[
 \Hom(K,\mathbb G_a)=0,\qquad \Hom(K,\Gm)=\Z.
\]
For the first equality use \(H^1(Y,\mathcal O_Y)=H^1(E,\mathcal O_E)\), by the two standard affine charts on \(\mathbb P^1\). For the second, degree on a projective line gives \(\operatorname{Pic}(Y)/\operatorname{Pic}(E)=\Z\). After removing the degree, the restriction to the generic fiber is trivial, leaving a divisor supported on fibers, hence pulled back from \(E\). As in~(b), the absence of additive characters excludes every unipotent factor. Character duality now identifies \(K\) with \(\Gm\). A line bundle from a smooth point of \(C\) pulls back to degree one, so its edge character on \(H_1(X)\) restricts to a generator on \(K\). Together with projection onto \(H_1(E)\) this gives a map \(H_1(X)\to H_1(E)\oplus\Gm\) whose composite with \(H_1(Y)\to H_1(X)\) is an isomorphism. The cokernel \(H_0(E)\) therefore splits off. Finally
\[
 G(E)=G(k)\oplus\Hom(E,G)
\]
by evaluation at the origin and rigidity \cite[I, Theorem~1.1]{MilneAV2008}, applied to the difference \(f(x+y)-f(x)-f(y)\) for a pointed map. Thus \(E\) itself splits off, as claimed.

\leavevmode\phantomsection\label{vi4-fixed-cover}\emph{Descent of the degree-one class.}
In the last calculation we had a projective line and a line bundle of degree one. What if only a covering gives the projective line? Here we leave the algebraically closed ground field of Proposition~\ref{prop:vi4-flat-homology-length}. An undated note of Grothendieck \cite[cote~98, scan~22]{GrothCote98} displays two differentials \(d_3\) for the multiplicative group. The terms written there concern one fixed cover.

For an \'etale or fppf cover \(T\to S\), take the spectral sequence of Section~\ref{sec:vi4-answers} with \(A=\Gm\). Thus, writing \(T_p\) for the \((p+1)\)-fold fiber product over \(S\),
\[
 E_1^{p,q}=H^q(T_p,\Gm),\qquad
 E_2^{p,q}=\check H^p(T/S,\mathcal H^q(\Gm)),\qquad
 H^i=H^i(S,\Gm).
\]
Here is a reading of the diagram under the hypothesis \(E_2^{p,1}=0\) for \(0\le p\le3\). Put \(H^{3\prime}=\ker(H^3\to H^3(T,\Gm))\). There is an exact sequence
\[
\begin{aligned}
 0\longrightarrow E_2^{2,0}\longrightarrow H^2\longrightarrow E_2^{0,2}
    &\xrightarrow{d_3} E_2^{3,0}\longrightarrow H^{3\prime}\\
    &\longrightarrow E_2^{1,2}\xrightarrow{d_3} E_2^{4,0}
        \longrightarrow E_4^{4,0}\longrightarrow0 .
\end{aligned}
\]
Indeed \(d_r\) has bidegree \((r,1-r)\). The four displayed \(E_2\) terms incident with \(d_3\) survive unchanged to \(E_3\), since the relevant \(d_2\)'s go to or come from the vanishing entries. Both sources of \(d_3\) have no incoming differential and no later outgoing one. Their kernels are therefore \(E_\infty^{0,2}\) and \(E_\infty^{1,2}\). The first cokernel is \(E_\infty^{3,0}\). In the second cokernel one must still allow for \(d_4\colon E_4^{0,3}\to E_4^{4,0}\). This accounts for the last term. The edge in degree three is restriction, with image \(E_\infty^{0,3}\subset H^3(T,\Gm)\). The filtration gives
\[
\begin{gathered}
 0\longrightarrow E_2^{2,0}\longrightarrow H^2\longrightarrow E_\infty^{0,2}\longrightarrow0,\\
 0\longrightarrow E_\infty^{3,0}\longrightarrow H^{3\prime}
    \longrightarrow E_\infty^{1,2}\longrightarrow0.
\end{gathered}
\]
Splicing gives the sequence.

The field diagram on the same page suggests a case where the hypothesis holds. For a finite extension \(L/k\), take \(T=\Spec L\) over \(S=\Spec k\), in the flat topology if the extension is inseparable. Each tensor power of \(L\) is a product of local Artin rings. An invertible module is free on each factor, hence free. Thus \(E_1^{p,1}=\operatorname{Pic}(T_p)=0\) \cite[Tags~03P8 and~02M9]{StacksProject}. The same ring calculation holds for an infinite algebraic extension. The invertible module, its inverse and the pairing descend to a finite stage by finite presentation \cite[Tag~0B8W]{StacksProject}. To use such an extension as a cover one must choose a topology admitting it.

For the initial injection alone the exact condition is
\[
 d_2\colon E_2^{0,1}\longrightarrow E_2^{2,0}\quad\text{is zero}.
\]
It is the only possible differential entering \((2,0)\), and \(E_\infty^{2,0}\) embeds in \(H^2\). Thus \(\operatorname{Pic}(T)=0\) suffices \cite[Tag~0CJZ, proof of Lemma~21.11.1]{StacksProject}. In general \(E_2^{0,1}\) consists of line bundle classes on \(T\) whose two pullbacks to \(T_1\) agree. Choose an isomorphism of the pullbacks. Its failure to satisfy the cocycle condition on \(T_2\) represents the differential.

To see this last assertion, embed \(\Gm\) in an injective sheaf \(I\) and put \(J=I/\Gm\). Use additive notation and write \(\delta\) for the alternating \v{C}ech differential. A class in \(H^1(T,\Gm)\) is represented by \(u\in J(T)\), with torsor the lifts of \(u\) to \(I\). Equality on \(T_1\) gives \(v\in I(T_1)\) lifting \(\delta u\). Translation by \(v\) identifies the torsors there. On \(T_2\) the composite along two edges differs from the identification along the third by \(\delta v\in\Gm(T_2)\). In the double complex, with total differential \(\delta+(-1)^p d\), the component \(u\) in bidegree \((0,1)\) is corrected by \(v\) in bidegree \((1,0)\), leaving exactly \(\delta v\). Changing the identification changes it by a coboundary.

For example, take the conic \(S\colon x^2+y^2+z^2=0\) over \(\mathbb R\) and the finite \'etale cover \(T=S_{\mathbb C}\). The Veronese map followed by an invertible linear change of coordinates gives
\[
 \mathbb P^1_{\mathbb C}\xrightarrow{\sim}T,\qquad
 [u:v]\longmapsto[u^2-v^2:i(u^2+v^2):2uv].
\]
Complex conjugation becomes \([u:v]\mapsto[-\bar v:\bar u]\), by substitution. The tautological line is invariant up to isomorphism. Its semilinear lift \(w\mapsto J_0\bar w\), with
\(J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\), squares to \(-1\). Every other lift differs by a global unit \(c\in\mathbb C^\times\), so its square is \(-c\bar c\).

Each \(T_p\) is a sum of copies of \(T\) indexed by \(C_2^p\). The units row is the group cochain complex for conjugation. A normalized two-cocycle has just one value to specify, on the pair of nonidentity elements. The cocycle condition makes it real, and a coboundary multiplies it by a norm. Consequently
\[
 d_2[\mathcal O(1)]=[-1]\quad\text{in}\quad
 \check H^2(T/S,\Gm)=\mathbb R^\times/N_{\mathbb C/\mathbb R}(\mathbb C^\times)=\Z/2 .
\]
Dualizing the tautological line leaves this class unchanged. Compare Lichtenbaum's theorem on the hyperplane class of a Severi--Brauer variety \cite[Theorem~5.4.10, pp.~129--131]{GilleSzamuely2006}, also recalled in \cite[Theorem~4.1]{BadrBarsLorenzo2018}. The edge map for this cover kills its entire source. On refining by the two affine charts of the projective line, the line bundle becomes trivial. More generally, any class in this kernel disappears on a refinement trivializing a line bundle that maps to it under \(d_2\), by naturality. This explains the distinction between the fixed cover and the direct limit over all refinements.

\sourcecredit{Grothendieck, cote~98, scan~22. For the Picard differential and the conic we follow GPT-6 Astra \cite[scan~22]{Astra98Notes2026}. The initial mark in the diagram is uncertain. The hypothesis on the row, the reading of the prime and the test over a scheme are interpretations of the sequence.}

\subsection*{Curves}

Part~(D) (scans~63 to~66) begins with a question about the coefficient of the trace. Write \(f\colon X\to\Spec k\) for the structural morphism of a smooth separated scheme of finite type of pure dimension \(d\). For \(\Lambda=\Z/n\Z\) with \(n\) prime to \(p\), Deligne's Poincaré duality \cite[Théorème~3.2.5]{DeligneSGA4XVIII} gives, for an étale sheaf \(F\) of \(\Lambda\)-modules,
\[
 R\uHom_\Lambda(Rf_!F,\Lambda)
   \simeq Rf_* R\uHom_\Lambda(F,\mu_n^{\otimes d})[2d].
\]
Indeed \(f^!\Lambda=\mu_n^{\otimes d}[2d]\), and the adjunction holds after étale localization on the base. Taking \(F=\Lambda\) or \(F=\mu_n^{\otimes d}\) gives the two examples of scan~63. The second twist, incomplete in the English text, is explicit on French scan~158.

Here is a qualification to the word ``perfect'' on scan~63. Over an algebraically closed field the formula identifies the group in ordinary degree \(2d-i\) with the full \(\Lambda\)-dual of \(H^i_c(X,F)\), since \(\Lambda\) is injective over itself. The converse follows for finite groups, in particular for constructible \(F\) by Artin's finiteness theorem applied to extension by zero on a compactification \cite[Exposé~XIV, Corollaire~1.2]{SGA4}. Injectivity alone does not give the converse. Already on a point with \(n\) prime, the direct sum of countably many copies of \(\Lambda\) has dual the product. A nonzero linear form on the product modulo the sum is in the bidual and cannot be evaluation at a vector of the original sum.

\smallskip
\noindent\emph{The twist in characteristic \(p\).}
When \(n=p^m\) the question is what can play the part of \(\mu_n^{\otimes d}\) in dimension \(d>1\). On the small étale site even \(\mu_p\) vanishes, since schemes étale over \(X\) are reduced. In the introduction to his paper on surfaces Milne asks whether taking ordinary tensor powers on the flat site will give the required duality. He constructs the following étale coefficient for \(m=1\) \cite[pp.~171--174, Lemma~1.3 and Remark~1.4]{Milne1976Surface}. With \(Z\Omega^r_X\) the closed forms and \(C\) the Cartier operator, put
\[
  \nu_1(r)=\ker(1-C\colon Z\Omega^r_X\longrightarrow\Omega^r_X).
\]
The arrow is surjective as a map of étale sheaves. In local coordinates made invertible by translation near a given geometric point, write a form in the exterior basis of logarithmic differentials. If \(b^p-b=a\), then \(b^p\) times a basis element is closed and \(1-C\) sends it to \(a\) times that element. The equations for the \(b\)'s are étale. Bloch proved the logarithmic description of the kernel proposed by Milne for general \(r\) (letter to Illusie, July 1976, proof in \cite[0, Théorème~2.4.2]{Illusie1979}).

For \(m\ge1\) take the additive subsheaf \(\nu_m(r)=W_m\Omega^r_{X,\log}\) of the de Rham--Witt sheaf generated étale locally by products of \(r\) forms \(d\log[u]\), with \([u]\) the Teichmüller lift of a unit. Milne's convention \cite[§1, pp.~306--309]{Milne1986} is
\[
  \Z/p^m(r)=\nu_m(r)[-r],
  \qquad H^i(X,\Z/p^m(r))=H^{i-r}(X,\nu_m(r)).
\]
For \(r=0\) the empty product generates the constant \(\Z/p^m\Z\). For \(r=1\), \(d\log\) identifies \(\nu_m(1)\) with \(\Gm/(\Gm)^{p^m}\) \cite[I, Proposition~3.23.2]{Illusie1979}. Indeed, if \(u=v^{p^a}\) with \(a<m\) and \(d\log[u]=0\), then \(p^a d\log[v]=0\) at length \(m\). By the filtration formula of \cite[I, (3.4.1)]{Illusie1979} this forces \(d\log v=0\) at length one. Thus \(v\) is locally a \(p\)-th power by Cartier in degree zero. Starting at \(a=0\) gives the kernel, and the reverse inclusion follows from \(p^m W_m\Omega^1_X=0\).

Consequently \(\Z/p^m(1)\simeq R\varepsilon_*\mu_{p^m}\) for the projection from the flat to the étale site. Apply \(R\varepsilon_*\) to the flat Kummer sequence. Grothendieck's comparison for the smooth group \(\Gm\) \cite[Théorème~11.7, \(1^\circ\)]{GrothendieckBrauerIII} leaves the \(p^m\)-power map between two copies of \(\Gm\) in degrees zero and one. It is injective on the étale site. This explains the degree of the twist without assuming any tensor-power formula for higher weights.

\smallskip
\noindent\emph{The two traces.}
Suppose \(X\) proper and geometrically connected. For \(0\le r\le d\) write \(A_m(r)\) for the derived direct image of \(\nu_m(r)\) on the étale site of perfect affine \(k\)-schemes, with \(X\) pulled back to the varying base. Thus its cohomology sheaves are obtained from \(T\mapsto H^j(X_T,\nu_m(r))\) by sheafification. Milne's pairing by multiplication and trace gives
\[
 A_m(r)\simeq R\uHom\bigl(A_m(d-r),\Q_p/\Z_p\bigr)[-d]
\]
\cite[Theorems~1.4 and~1.11]{Milne1986}. Here the dual is internal in abelian sheaves. The trace takes the class of a geometric point of degree one to \(1\) modulo \(p^m\), embedded as \(1/p^m\) modulo \(\Z_p\).

The degree \(d\) can be seen already in Milne's relative argument at length one, for a proper smooth family of relative dimension \(d\) over a perfect scheme \cite[§2, Theorem~2.4 and Lemma~2.5]{Milne1976Surface}. Use the two-term resolution above on one side and
\[
 \bigl[\Omega^{d-r}\xrightarrow{\,1-C^{-1}\,}
             \Omega^{d-r}/d\Omega^{d-r-1}\bigr]
\]
on the other, in degrees zero and one. In this formula \(C^{-1}\) takes values in closed forms modulo exact forms, and the \(1\) denotes passage to the quotient. Applying \(C\) on closed forms identifies the kernels. The second differential is onto since one may first lift modulo closed forms and then solve the remaining equation by \(1-C\). The two cross pairings on the terms are wedge product and negative Cartier of the wedge product. For closed \(\alpha\) and arbitrary \(\beta\) their compatibility reads
\[
 (1-C)(\alpha\wedge\beta)
  =(\alpha-C\alpha)\wedge\beta
       -C\bigl(\alpha\wedge(\beta-C^{-1}\beta)\bigr).
\]
Ordinary exterior duality and Cartier duality for closed forms against forms modulo exact forms \cite[§1, Lemmas~1.6--1.8]{Milne1976Surface} give perfect pairings of vector bundles, using Frobenius pushforward for the latter. Coherent duality pairs their direct images in degrees summing to \(d\). Passing to the two-term complexes adds one, and the dual of an additive group with values in \(\mathbf F_p\) is in degree one, as explained below. The two ones cancel. Equivalently, on top forms the coherent trace in degree \(d\) leads to the complex \([\mathcal O\xrightarrow{1-C}\mathcal O]\) on the perfect base, with only \(\mathbf F_p\) in degree zero.

Thus the trace in the display of \cite[p.~182, Theorem~2.4]{Milne1976Surface} has target \(\mathbf F_p[-d]\) in our convention. The shift, implicit there, is explicit on p.~305 of \cite{Milne1986}. See also Mondal, Moulinos and Yang \cite[v1, p.~53, Theorem~5.5.5, note~1 and Remark~5.5.6]{MondalMoulinosYang2025}, who point out the shift and give the pairing for the twists. Indeed, putting the two forms in degrees \(r\) and \(d-r\) changes the trace degree to \(2d\). This agrees with Milne's Corollaries~2.6 and~2.7 in the following concrete sense. For a surface and \(r=1\), the component groups of flat cohomology with coefficients in \(\mu_p\) pair in degrees summing to four, the connected vector groups in degrees summing to five. This is the distinction conjectured by Artin \cite[pp.~171--172, 183--184]{Milne1976Surface}.

The passage to higher length uses
\[
 0\longrightarrow\nu_s(r)\xrightarrow{p^m}\nu_{m+s}(r)
    \xrightarrow{R^s}\nu_m(r)\longrightarrow0
\]
\cite[Lemma~1.7]{Milne1986}, \cite[I, Corollary~5.7.5]{Illusie1979}. The first arrow multiplies a lift by \(p^m\). In a product with such a lift the other factor can be restricted to length \(s\), since a change by a multiple of \(p^s\) contributes zero. The normalized traces agree under this inclusion, as is seen on the point class. Thus the triangles for the two complementary weights, with \(s,m\) interchanged on the dual side, compare under the pairing. Induction gives the displayed duality.

Over a finite field the trace on cohomology has one further degree. The pairings of finite groups are
\[
 H^i(X,\nu_m(r))\times H^{d+1-i}(X,\nu_m(d-r))
    \longrightarrow\Z/p^m\Z
\]
and are perfect \cite[Theorem~1.9]{Milne1976Surface}, \cite[Corollary~1.12 and Theorem~1.14(a)]{Milne1986}. At length one, apply coherent duality to the same two resolutions and compose the coherent trace with \(\operatorname{Tr}_{k/\mathbf F_p}\). The field trace identifies the \(k\)-linear dual with the \(\mathbf F_p\)-linear dual. Now both cross pairings take values in an ordinary field in degree zero, so the extra degree of the resolutions remains. The two long exact sequences are dual, and the length sequence gives the rest. In terms of the twists the two indices sum to \(2d+1\). Already for \(X=\Spec k\) the last trace is the identification \(k/(F-1)k\simeq\mathbf F_p\) at length one, where \(F(a)=a^p\).

\smallskip
\noindent\emph{Removing a divisor.}
What takes the place of compact supports for these twists? Keep \(k\) finite and remove from \(X\) the support of an effective divisor \(D\) with simple normal crossings after reduction. Write \(j\colon U\hookrightarrow X\) for the open immersion. For \(a>0\) the relative sheaf \(W_m\Omega^a_{X|D,\log}\) of Jannsen, Saito and Zhao \cite[Definition~1.1.1]{JannsenSaitoZhao2018} is generated in \(j_*\nu_m(a)\) by the same symbols as above, with the first unit congruent to \(1\) along \(D\) and the other units taken on \(U\). Their Theorem~4.1.4 gives, for \(0\le r<d\),
\[
 \varprojlim_b H^{d+1-i}(X,W_m\Omega^{d-r}_{X|bD,\log})
      \simeq H^i(U,\nu_m(r))^\vee .
\]
Here the right side is the Pontryagin dual of a discrete group. Multiples of \(D\) are cofinal among divisors with this support.

Two qualifications matter in using the formula. Gupta and Krishna \cite[v1, Definition~8.1 and Remark~8.7]{GuptaKrishna2021Ramified} distinguish the comparison on the systems from topological duality on their limits. Also the relative sheaf above, the kernel of restriction to the thickened divisor in \cite[v1, §5.2]{GuptaKrishna2021Ramified} and the sheaf of zeros in Ren and Rülling \cite[v1, Remarks~11.5 and~11.7]{RenRulling2024Modulus} are compared as pro-systems. We do not identify their individual terms. Here is how to obtain the topological assertion from the finite dualities of Ren and Rülling.

In their notation use the complexes \(\Z/p^m(r)_{(X,bD)}\) and \(\Z/p^m(d-r)_{(X,-bD)}\) of Definition~11.4. The first is a two-term complex with poles, with differential \(1-C\), in degrees \(r,r+1\). Its colimit computes \(Rj_*\Z/p^m(r)\) on \(X\). The second, with zeros, has differential \(C^{-1}-1\) and has just one cohomology sheaf, their \(W_m\Omega^{d-r}_{(X,-bD),\log}\) in degree \(d-r\). The distinction matters since solving an Artin--Schreier equation with a pole can require ramification \cite[v1, 11.5(3), Lemma~11.6 and Remark~11.7(2)]{RenRulling2024Modulus}.

For each \(b\) their cohomology groups are finite and pair perfectly in degrees summing to \(2d+1\) \cite[v1, Theorem~11.15 and Corollary~11.16]{RenRulling2024Modulus}. In the proof, multiplication pairs one pair of terms and Cartier applied to the product pairs the other (Theorem~9.3 and Proposition~11.9). Comparing the triangles of the two complexes gives duality on Kato's site of flat relatively perfect schemes over \(X\), with the étale topology. Here relative perfection means that relative Frobenius is an isomorphism. The proper trace on this site is taken on complexes \cite[Theorem~(0.2), (3.2), Proposition~(3.4) and Remark~(3.6)]{Kato1987DualityII}. A commutative square in the derived category alone would not specify the map of fibers. The logarithmic dualizing sheaf has shift \([d]\) in Kato's complex, and projecting to degree one over \(\mathbf F_p\) gives the arithmetic trace \cite[v1, 11.10 and Lemma~11.11]{RenRulling2024Modulus}.

Take degree \(i+r\) on the first side. On the other side the degree of the sheaf is \(2d+1-(i+r)-(d-r)=d+1-i\). Now pass to the colimit on the pole side and the inverse limit on the zero side, as in \cite[v1, Remark~11.17]{RenRulling2024Modulus}. A character on the colimit is exactly a compatible family of characters on the finite groups. Its topology is that of evaluation on finite subsets, each represented at a common stage, hence the inverse limit topology. The comparison of pro-systems preserves this topology since each projection of either comparison factors through a finite stage. This proves the asserted duality on the limits.

\smallskip
\noindent\emph{The pole order on the affine line.}
We can see the entire calculation for \(m=1\), \(r=0\), \(i=1\) on \(U=\mathbf A^1_k\). Put \(X=\mathbf P^1_k\), \(t=1/x\) at infinity, and take a pole bound \(n\ge0\). Write \(h=\lfloor n/p\rfloor\), \(\omega_a=\Omega^1_X(-a\infty)\), and let \(L_{n+1}\) be the relative logarithmic sheaf in weight one for \((n+1)\infty\). Then
\[
 0\longrightarrow L_{n+1}\longrightarrow\omega_n
    \xrightarrow{\,1-C\,}\omega_h\longrightarrow0
\]
is exact on the étale site. Here the \(1\) is inclusion. Indeed
\[
 C\left(\sum_j c_j t^{j-1}dt\right)
      =\sum_j c_{pj}^{1/p} t^{j-1}dt .
\]
It suffices to check at infinity, where Taylor coefficients at a geometric point belong to a perfect residue field. For the kernel, a Cartier-fixed regular form is locally \(d\log u\). Its membership in \(\omega_n\) says \(du\) vanishes to order at least \(n\). Thus only powers divisible by \(p\) occur in \(u\) through degree \(n\). Dividing by the \(p\)-th power of a lift of the root of this jet makes \(u\) congruent to \(1\) modulo \(t^{n+1}\). The converse follows by differentiating.

For surjectivity, first solve \((1-C)\eta=\gamma\) with \(\eta\) regular, as above. If \(\gamma\in\omega_h\), the coefficients of \(\eta\) satisfy \(c_{pj}=c_j^p\) for \(1\le j\le h\). Successively kill \(c_1,\ldots,c_n\) by subtracting logarithmic differentials. At \(p\nmid j\) use \(d\log(1+(c_j/j)t^j)\), lifting the residue coefficient étale locally. At \(p\mid j\) the coefficient already vanishes by the relation for \(j/p\). The corrections are Cartier-fixed. Thus the solution is in \(\omega_n\).

This also specifies the indices in \cite[(3.1.3) and proof of Theorem~4.1.4, Step~2]{JannsenSaitoZhao2018}. At length one, use the modulus \(n+1\) of Step~2 in both terms of the quotient
\[
  \omega_n\big/d\mathcal O_X(-(n+1)\infty).
\]
In (3.1.3) the denominator specializes to the derivative at modulus \(n\). For \(p\nmid n\), \(d(t^n)\) has order \(n-1\) and lies outside \(\omega_n\). With \(n+1\), Cartier identifies the quotient with \(\omega_h\). Indeed, locally the summands of a form with exponent \(j-1\) for \(p\nmid j\) are exact, with primitive of order at least \(n+1\), and the terms with \(p\mid j\) give all of \(\omega_h\). This decomposition is algebraic, using the basis \(1,t,\ldots,t^{p-1}\) over \(p\)-th powers in the étale coordinate. Under \(C\) the differential \(1-C^{-1}\) becomes \(C-1\). Negating the second term gives \(1-C\) as above. This accounts for the opposite signs of the arrows \(1-F\) and \(F-1\) in the two displays when one changes the sign of the corresponding cross pairing as well.

Since \(H^0(X,\omega_h)=0\), the group \(H^1(X,L_{n+1})\) is the kernel on \(H^1\). On the two affine charts a class in \(H^1(X,\omega_n)\) has a unique representative
\[
    \sum_{j=0}^n v_j t^{j-1}dt .
\]
Indeed polynomials in \(x\) times \(dx\) account for exponents at most \(-2\), and sections on the \(t\)-chart for exponents at least \(n\). The kernel therefore consists exactly of
\[
   v_0\in\mathbf F_p,\qquad v_{pj}=v_j^p\quad(1\le j\le h).
\]
Transition maps truncate these lists.

On the opposite side the Artin--Schreier sequence and affineness give \(H^1(U,\mathbf F_p)=k[x]/(F-1)k[x]\). The classes represented by polynomials of degree at most \(n\) form
\[
   k[x]_{\le n}\big/(F-1)k[x]_{\le h},
\]
since \(F-1\) multiplies the degree of a nonconstant polynomial by \(p\). Pair \(f=\sum a_jx^j\) with the differential by taking the field trace of the residue of their product at infinity, namely
\[
          \operatorname{Tr}_{k/\mathbf F_p}\left(\sum_{j=0}^n a_jv_j\right).
\]
This is the wedge pairing on the degree-one term of the pole complex against the degree-zero term on the other side, with the residue convention for the trace. The relations on the \(v_j\)'s say precisely that \((F-1)k[x]_{\le h}\) is annihilated, by invariance of the field trace under Frobenius and its nondegeneracy as a pairing. It follows that the finite pairing is perfect.

In the limit the constants contribute \(\mathbf F_p\) on each side. The positive powers with \(p\nmid j\) contribute a direct sum of copies of \(k\) on the open side and a product on the other. Indeed \(a x^{pj}\) reduces to \(a^{1/p}x^j\), while the dual list extends by \(v_{pj}=v_j^p\). In particular the boundary group is profinite, even though no fixed thickness accounts for all the characters. We return to the geometric version of the question.

Grothendieck singles out smooth curves (\(d=1\)) as the case where a sufficiently precise statement should retain the full comparison. In the terms just used the reason is that on a curve only \(r=0\) and \(r=1\) occur, and that the two complexes are then given by the finite flat group schemes \(\Z/p^m\Z\) and \(\mu_{p^m}\), which Cartier duality exchanges. So let \(f\colon X\to\Spec k\) be a smooth curve and \(F\) a finite flat commutative group scheme on \(X\), also of order divisible by~\(p\). Then the groups \(R^if_*F\) and \(R^if_!F\) have to be considered as groups of an algebraic nature over \(k\), because they can have continuous parts. The two witnesses differ precisely here. On the last line of the French manuscript (scan~158) the groups are described as essentially \emph{ind-pro-algébriques}. The English appendix omits the prefix and calls them essentially \emph{proalgebraic} (scan~63). On the next page the English too allows both limits. As the example of the affine line will show, the direction of the limit matters.

\smallskip
\noindent\emph{Two dualities on the base.}
Grothendieck recalls a proposal of Serre concerning connected commutative unipotent groups up to radicial isogeny. Grothendieck was unsure whether Serre had recorded it in writing. There is a short statement in print. At the end of his calculation for truncated Witt groups, Serre gives the dual of such a group \(V\) a canonical quasi-algebraic structure and states \(V^{**}=V\) \cite[§8.4, remark on p.~55]{Serre1960Pro}. Bégueri carries this out using a presentation by products of Witt groups \cite[§§1.0--1.3]{Begueri1980}. The letter asks how to combine this duality with the one for finite étale groups (scans~63--64 and~159--160). Its proposed operation on the base is
\[
  \Delta(G)=R\uHom(G,\Q/\Z),
\]
where Hom is internal. First take the étale site of perfections of finite type \(k\)-schemes and write an algebraic group also for its perfection. This is the setting of \cite[III, §0, Theorems~0.10 and~0.14 and the notes to the section]{Milne2006}. For a finite étale group \(D\) the only cohomology of \(\Delta D\) is the Pontryagin dual in degree zero. Indeed, étale locally one can resolve each cyclic summand by multiplication on \(\Z\), and multiplication by any positive integer on \(\Q/\Z\) is surjective.

For the other calculation, follow Milne \cite[Proposition~2.1 and Lemma~2.2]{Milne1976Surface}. With \(P=\mathbf F_p\), derived adjunction gives
\[
 R\uHom_{\Z}(M,\Q/\Z)\simeq R\uHom_P(M,P)
\]
for a complex of \(P\)-modules. The same cyclic resolution identifies \(R\uHom_{\Z}(P,\Q/\Z)\) with \(P\) via \(1\mapsto 1/p\). Apply \(\uHom_P(\mathbb G_a,-)\) to the Artin--Schreier resolution \( \mathbb G_a\xrightarrow{\mathrm{Fr}-1}\mathbb G_a\) of \(P\). The input of Breen is the vanishing
\[
 \uExt^q_P(\mathbb G_a,\mathbb G_a)=0\qquad(q>0)
\]
on the perfect site \cite[(4.1)]{ArtinMilne1976}. Here the category of \(P\)-modules is essential. For the passage to the perfect site and the distinction from extensions of abelian sheaves see also \cite[pp.~41--42]{Breen1978}.

On a perfect affine test scheme with ring \(R\), additive endomorphisms are finite sums \(\sum_n a_n\mathrm{Fr}^n\) with \(n\in\Z\). In fact a function on the perfected line is a polynomial in some \(T^{1/p^s}\), and additivity leaves only powers of \(p\) as exponents in that variable. For any other positive exponent the binomial expansion has an interior coefficient prime to \(p\), as one sees by expanding \((1+T)^m\) from the base \(p\) digits of \(m\). Postcomposition by \(\mathrm{Fr}-1\) sends
\[
 a\mathrm{Fr}^n\longmapsto a^p\mathrm{Fr}^{n+1}-a\mathrm{Fr}^n .
\]
This is injective by the highest exponent. The quotient map is
\(\sum a_n\mathrm{Fr}^n\mapsto\sum \mathrm{Fr}^{-n}(a_n)\), since the displayed relations bring each summand to exponent zero. This description commutes with change of \(R\), so
\[
       \Delta(\mathbb G_a)\simeq\mathbb G_a[-1].
\]
In particular a vector group has its linear dual in degree one. The linear forms represent the classes in the calculation. Filtering a connected unipotent perfect algebraic group \(V\) by additive groups shows that \(\Delta V\) likewise has just \(\uExt^1(V,\Q/\Z)\) in degree one, again connected unipotent \cite[III, Lemma~0.12 and Theorem~0.14]{Milne2006}.

On the curve we take \(DF=\uHom(F,\Gm)\), the Cartier dual of the finite flat group. The letter suggests a derived Hom into \(\mu_\infty\) or \(\Gm\) (scans~64 and~160). For the theorem the ordinary Cartier dual and its evaluation pairing suffice. With \(H^j(C[m])=H^{j+m}(C)\), the formula on scan~64 is
\begin{equation}\label{eq:vi4-curve-duality}
  \Delta(Rf_!F)\simeq Rf_*(DF[2]).
\end{equation}
Grothendieck takes the duality itself for granted and locates the main difficulty in specifying the categories of coefficients.

\begin{theorem}[Artin, Milne; Suzuki]\label{thm:vi4-curve-duality}
Let \(U\) be a dense open subscheme of a smooth complete geometrically connected curve \(X\) over \(k\), with projection \(f\colon U\to\Spec k\), and let \(F\) be a finite flat commutative group scheme on \(U\). Use flat cohomology on the curve. For the open-curve statement take the pro-étale site of ind-rational \(k\)-algebras on the base, and use the completed local fields for compact supports, as explained below. The sheaves \(R^if_*F\) are filtered direct limits, and \(R^if_!F\) filtered inverse limits, of perfect algebraic groups whose identity components are unipotent. They vanish outside degrees \(0,1,2\). For \(U=X\) they are perfect algebraic groups. The pairing
\[
 Rf_*(DF)\otimes^{\mathbb L}Rf_!F
       \longrightarrow Rf_!\Gm\longrightarrow\Z[-1]
\]
induces \eqref{eq:vi4-curve-duality}.
\end{theorem}

\sourcecredit{Artin and Milne \cite[(4.9)]{ArtinMilne1976} for \(U=X\), Milne \cite[III, Theorem~11.1]{Milne2006} for the formulation with compact supports, and Suzuki \cite[Theorem~3.1.3]{Suzuki2018} for the stated open-curve theorem. For the prime-to-\(p\) pairing see \cite[Exposé~XVIII, Théorème~3.2.5]{DeligneSGA4XVIII}.}

The second arrow passes through the cohomology of \(X\) and takes degree on its Picard group \cite[§3.1, (3.1.1)]{Suzuki2018}. The change of target follows from the sequence \(\Z\to\Q\to\Q/\Z\). Indeed, multiplication by the order of \(F\) annihilates \(Rf_!F\) and is invertible on \(\Q\). Thus
\[
 R\uHom(Rf_!F,\Z[-1])\simeq \Delta(Rf_!F)[-2].
\]
Adjunction and a shift by two give the displayed formula of the letter.

An ind-rational algebra is a filtered union of subalgebras that are finite products of perfect closures of finitely generated extension fields of \(k\). Suzuki uses finite covering families of ind-étale algebras with faithfully flat product \cite[§2.3]{Suzuki2018}. For ordinary direct image, start with the construction over all perfect \(k\)-schemes, restrict to these test algebras and sheafify for the pro-étale topology \cite[Propositions~2.7.1 and~2.7.8]{Suzuki2018}. For finite flat \(F\) the ordinary cohomology sheaves there are already obtained by étale sheafification of \(R\mapsto H^i(U_R,F)\). Here is why the qualification about direct limits matters.

\begin{example}\label{ex:vi4-curve-affine-line}
Let \(U\) be the affine line and \(F=\Z/p\Z\). For a perfect \(k\)-algebra \(R\) the Artin--Schreier sequence gives
\[
  H^1(\mathbb{A}^1_R,\Z/p\Z)=\Coker\bigl(\mathrm{Fr}-1\colon R[T]\to R[T]\bigr),
\]
because \(H^1(\mathbb A^1_R,\mathcal O)=0\). As in the specialization example in Section~\ref{sec:vi4-two-strata}, \(aT^m\) and \(a^pT^{pm}\) give the same class. The normal form of \(\sum_m a_mT^m\) is
\[
  a_0+\sum_{j>0,\ p\nmid j} b_jT^j,\qquad
  b_j=\sum_{s\geq0}\mathrm{Fr}^{-s}(a_{p^s j}).
\]
Each inner sum is finite. If \(g\) has positive degree \(i\) with leading coefficient \(b\), then \(g^p-g\) has leading term \(b^pT^{pi}\), since \(R\) is reduced. Thus the positive-degree coefficients of the normal form are unique. The constant class vanishes locally by adjoining a root of \(z^p-z=a_0\), a finite étale cover. On the étale site of all perfect \(k\)-schemes we therefore obtain
\[
  R^1f_*(\Z/p\Z)=\bigoplus_{j>0,\ p\nmid j}\mathbb{G}_a .
\]
This is a filtered direct limit of perfect algebraic groups. Over an affine test scheme every section has finite support. Indeed étale maps are open, so a cover on which the supports are finite has a finite subcover. If a perfect scheme represented this sheaf, an affine open neighborhood of zero in it would itself be a test scheme. Its inclusion would factor through a finite subsum \(P\). Pull the open back to a sum \(P'\) of \(P\) and one further factor. This gives a nonempty open subset of the irreducible scheme \(P'\) contained in its proper closed subgroup \(P\), an impossibility. Allowing an arbitrary scheme on this site would make no difference, since maps from perfect schemes factor uniquely through its perfection.

On Milne's site of perfections of finite type schemes \cite[III, §0, p.~226 and Theorem~11.1(a)]{Milne2006}, the same calculation rules out representation by an object of that site. Such an object is quasi-compact and its identity section would have finite support. Thus one needs the ind-algebraic qualification for ordinary cohomology even for the constant group of order \(p\). The argument using an arbitrary affine neighborhood was on the larger site. It makes no assertion about testing arbitrary schemes only on ind-rational algebras.
\end{example}

For coefficients such as \(\alpha_p\), Grothendieck asks how to define \(Rf_!\) on an open curve (scans~65--66 and~162--163). His triangle involves an extension to \(X\) and its ``\emph{formal completion}'' along \(X-U\). In the construction of Milne and Suzuki \cite[III, §0]{Milne2006}, \cite[§2.7]{Suzuki2018}, the definition requires no extension. With \(Z=X-U\) it is the fiber of
\[
 R\Gamma(U,F)\longrightarrow
       \bigoplus_{v\in Z} R\Gamma(\widehat K_v,F).
\]
Here \(R\Gamma\) denotes cohomology as an object over the base, and \(\widehat K_v\) is the fraction field of the completed local ring at \(v\).

If \(F\) extends to a finite flat group \(\widetilde F\) on \(X\), this fiber is also the fiber of
\[
 R\Gamma(X,\widetilde F)\longrightarrow
       \bigoplus_{v\in Z} R\Gamma(\widehat{\mathcal O}_v,\widetilde F).
\]
Indeed, restriction from \(X\) to \(U\) and from the rings to their fraction fields makes a square with these two arrows. In the other direction the fibers are cohomology with supports in \(Z\) and the sum of the local cohomologies with support at the closed points. Excision computes the first by henselization, and cohomological approximation identifies the local terms with their completed counterparts. The square is therefore homotopy cartesian \cite[Propositions~2.6.2, 2.7.2 and~2.7.4--5]{Suzuki2018}. This is the triangle of the letter for these coefficients. The approximation concerns cohomology \emph{with support}. It can fail for general sheaves \cite[Remark~2.7.9]{Suzuki2018}.

Grothendieck tentatively identifies this step as the link with local class field theory. In the finite residue field case Demarche and Harari \cite[Introduction]{DemarcheHarari2019} explain the role of completeness for local compactness of the groups in Pontryagin duality. In the geometric statement the corresponding local result is Bester duality. Suzuki pairs the local cohomology of \(DF\) at a removed point with the cohomology of \(F\) over its complete local ring \cite[Theorem~(5.2.1.2)]{Suzuki2014}. Compatibility of the valuation trace with degree and of cup products with the triangles gives the passage between the curve and a smaller open \cite[Propositions~2.7.7 and~3.1.2, Theorem~3.1.3, Step~2]{Suzuki2018}.

Here is the dévissage needed in this argument \cite[III, Lemmas~11.2--4 and Appendix~B]{Milne2006}, \cite[Theorem~3.1.3, Steps~3--4]{Suzuki2018}. The letter itself sets the prime-to-\(p\) part aside on scan~65. Split it off before using the height-one filtration, as in the local argument \cite[Proposition~(5.2.2.3)]{Suzuki2014}. Indeed a nontrivial group of order prime to \(p\) and its dual are both étale, with invertible relative Frobenius. The duality in that case is étale Poincaré duality.

Over the function field, take the kernel of relative Frobenius whenever it is nontrivial. It has height one. If the kernel is trivial the group is étale, since Frobenius is then an isomorphism between groups of equal order. For a nonzero étale \(p\)-group its Cartier dual becomes a product of groups \(\mu_{p^a}\) over a separable closure, so the Frobenius kernel of the dual is nonzero. Dualizing gives a quotient of the original group whose dual has height one. In either case induction on the order gives the filtration. On the smooth curve the schematic closures of the generic subgroups are finite flat, by torsion freeness over the local discrete valuation rings. The quotients are finite flat and the required Frobenius maps are zero on the whole curve whenever zero generically, by flatness of their sources. This applies in particular on a complete curve.

For \(U\) open one can also extend each generic height-one factor to \(X\), taking duals when needed \cite[III, Proposition~B.4 and Corollary~B.5]{Milne2006}. In terms of the corresponding commutative restricted Lie algebra, choose a rational basis and let \(M\) be the free lattice it spans. The \(p\)-linear map preserves \(M(-D)\) for an effective divisor \(D\) with \((p-1)D\) bounding the poles of its matrix entries. Indeed a local factor vanishing to order \(d\) contributes order \(pd\) before those poles are subtracted. This gives the required locally free model. The resulting models agree with the given factors on a common smaller dense open, by spreading out the generic identifications and their inverses. Apply the complete case there by localization and use the exact triangles for the filtration. Local duality then gives the assertion back on \(U\).

\smallskip
\noindent\emph{What completion preserves.}
Fix one of the removed points \(v\), a uniformizer \(t\), and an ind-rational \(k(v)\)-algebra \(R\). In the notation of \cite[§§2.5--2.6]{Suzuki2018}, the two rings to compare are
\[
  A=(R\otimes_{k(v)}\mathcal O_v^h)^h_{(t)}
       \longrightarrow A'=R[[t]] .
\]
The superscript on the tensor product means henselization along \(t=0\). The map exists since \(A'\) is complete for this ideal. In \(A\), multiplication by \(t\) is injective by flatness over the residue field in forming the tensor product and flatness of henselization. In \(A'\) it shifts the coefficients one place. Both derived reductions modulo \(t\) are therefore \(R\) in degree zero.

For a finite flat commutative model \(N\) over \(\mathcal O_v^h\), \v{C}esnavi\v{c}ius and Scholze's excision lemma \cite[Lemma~5.4.2, (5.4.2.1--2)]{CesnaviciusScholze2024} now identifies
\[
 \operatorname{fib}\bigl(R\Gamma(A,N)\to R\Gamma(A[1/t],N)\bigr)
 \ \simeq\
 \operatorname{fib}\bigl(R\Gamma(A',N)\to R\Gamma(A'[1/t],N)\bigr).
\]
This comparison is functorial in \(R\), so persists on sheafifying and taking the sum over the points after splitting the residue fields. Notice that an isomorphism of fibers suffices. For example, with \(\alpha_p\) the first cohomology of the ring involves elements modulo \(p\)-th powers, and completion can add many such classes.

Suzuki's proof of approximation \cite[Proposition~2.6.2]{Suzuki2018} also treats smooth groups. For the reduction to that case, the characters of \(DN\) form a closed subgroup \(N\) of the units in its coordinate algebra, by the equations for a character. The units are open in a vector bundle, defined by invertibility of the determinant of multiplication. The quotient by \(N\) is again smooth affine by flat descent. For a smooth separated group the local terms to compare are the quotient of field points by integral points and the higher field cohomology. Approximation applies to these terms \cite[(3.2.8--9)]{Suzuki2014}, \cite[I, Remark~3.10]{Milne2006}. See also Milne's qualification of III, Remark~0.6(b) in \cite[entries for pp.~223 and~290]{Milne2006Addendum}.

\smallskip
\noindent\emph{The prime-to-\(p\) summand.}
Suppose \(nF=0\) with \(p\nmid n\), and put \(\Lambda=\Z/n\Z\). Both \(F\) and \(DF\) are finite étale. On the small étale site,
\[
  R\uHom_{\Lambda}(F,\mu_n)=\uHom_{\Lambda}(F,\mu_n)=DF .
\]
Indeed, locally \(\mu_n\simeq\Lambda\) and \(F\) is a sum of cyclic groups \(\Lambda/d\Lambda\) with \(d\mid n\). In the free resolution of each summand the maps alternate between multiplication by \(d\) and by \(n/d\). After dualizing, the kernel of either multiplication is the image of the other. Thus no freeness assumption on \(F\) over \(\Lambda\) is needed.

Write \(j\colon U\hookrightarrow X\) and \(i\colon Z\hookrightarrow X\). The triangle on the small site is
\[
 j_!F\longrightarrow Rj_*F\longrightarrow i_*i^*Rj_*F
       \longrightarrow j_!F[1].
\]
The middle term gives ordinary cohomology, by smooth comparison \cite[Théorème~11.7]{GrothendieckBrauerIII}. Over an algebraically closed extension \(\Omega\) of \(k\), the last term before the boundary gives, at each missing point of \(X_\Omega\), the cohomology of the fraction field of the strictly henselian local ring. Indeed \(Rj_*\) there is computed on the punctured strict localization. Equivalently, on the henselian local curve the cohomology of \(j_!F\) vanishes by restriction to the closed point \cite[II, Proposition~1.1(a)]{Milne2006}. This identifies the map out of the middle term with restriction. Compare \cite[Lemma~2.10]{DemarcheHarari2019}.

Completion of this henselian discretely valued field preserves its category of finite separable extensions. A separable algebraic element of the completion belongs to the field, by Hensel's lemma applied to a sufficiently close approximation to the simple root. This gives linear disjointness with each finite Galois extension, and the same argument over finite separable extensions gives full faithfulness. Conversely one approximates a separable primitive equation closely enough for a root of the approximating polynomial to generate the given extension of the completion, by Krasner's lemma \cite[Tag~09EJ]{StacksProject}. Thus the local comparison for \(F\) holds without an extension of \(F\) across \(Z\).

Here are the base changes implicit in this computation. The small-site triangle maps to the triangle with henselian fields by restriction to the local schemes, then to the one with completed fields. For finite products of perfect extension fields one works factor by factor, splitting the residue fields étale locally. Pass to filtered unions for the henselian terms. For torsion of order invertible on the curve, formation of the ordinary direct images commutes with extension of ground field \cite[Tag~0F1C]{StacksProject}, and for extension by zero one uses proper base change on \(X\). These give the small-site comparison after étale sheafification. To check the local comparison on \(\Omega\) suffices here because the cohomology sheaves on the ind-rational étale site are locally of finite presentation. For the henselian and ordinary terms see \cite[Propositions~2.6.1 and~2.7.8]{Suzuki2018}. For the completed field the degree-zero group is finite étale, degree one is ind-algebraic for étale coefficients and the higher groups vanish \cite[§2.4 after (2.4.1), (3.4.3)(b)]{Suzuki2014}. We may now sheafify for the pro-étale topology. Finiteness of the compactly supported groups follows from \cite[Exposé~XIV, Corollaire~1.2]{SGA4}, and that of the ordinary groups follows by duality.

Restriction respects cup product. To check the trace, lift the evaluation to \(\mu_n\) and take the fiber of multiplication by \(n\) on the degree target \(\Z[-1]\), namely \(\Lambda[-2]\). Over \(\Omega\) the resulting map is
\[
 H_c^2(U_\Omega,\mu_n)\simeq H^2(X_\Omega,\mu_n)
     \simeq \operatorname{Pic}(X_\Omega)/n
       \xrightarrow{\deg}\Lambda .
\]
The first arrow is an isomorphism since \(Z_\Omega\) has no higher cohomology. The Kummer class of a geometric point has degree one. This is Deligne's normalization \cite[(1.1.3.1--3), Théorème~3.2.5]{DeligneSGA4XVIII}. A closed point \(v\) contributes \([k(v):k]\) such points, as in the sum of valuations in \cite[Proposition~3.1.2]{Suzuki2018}. Thus étale duality gives the claimed pairing with the specified trace. On the finite groups the passage from \(\Lambda\) to \(\Q/\Z\) sends \(1\) to \(1/n\).

\smallskip
\noindent\emph{Which factor carries the support?}
At a point \(x\) of the open curve put \(O=\widehat{\mathcal O}_x\), \(K=\operatorname{Frac}O\), and write
\[
 C(N)=R\Gamma(O,N),\qquad C_x(N)=\operatorname{fib}\bigl(C(N)\to R\Gamma(K,N)\bigr),
 \qquad B^{\mathrm{SD}}=R\uHom(B,\Z).
\]
Here the base is the ind-rational pro-étale site over the perfect residue field. Valuation identifies \(C_x(\Gm)\) with \(\Z[-1]\), since the units are precisely the kernel of \(K^\times\to\Z\) and this map is onto. For the vanishing of the higher direct images see \cite[(3.4.2--3), (5.2.1.1)]{Suzuki2014}. Evaluation gives two adjoints for a finite flat commutative \(O\)-group \(N\),
\[
 C_x(DN)\longrightarrow C(N)^{\mathrm{SD}}[-1],
 \qquad
 C(DN)\longrightarrow C_x(N)^{\mathrm{SD}}[-1].
\]
The first is Suzuki's Theorem~(5.2.1.2). Dualizing the first for \(DN\) gives the second by biduality, with the same evaluation by symmetry of cup product. Reflexivity applies to these bounded pro- and ind-algebraic complexes \cite[(2.4.1), (3.4.2), (3.4.6)]{Suzuki2014}. This proves the duality used here. Suzuki obtains Bester's duality from it and leaves comparison with Bester's original morphism aside \cite[(5.2.1.4--5)]{Suzuki2014}.

One can see the support in the proof itself. In height one write \(U(N)\), \(V(DN)\) for the two-term complexes in degrees \(0,1\) of \cite[(5.2.2.5--7)]{Suzuki2014}, following Artin and Milne \cite[(4.6--7)]{ArtinMilne1976}. Under \(C\) and \(C_x\) they compute \(N[1]\) and \(DN\), respectively. The terms \(V^{1-i}\) and \(U^i\) pair perfectly into \(\Omega^1_O\). In dual bases the residue pairs the principal part \(t^{-j}\), \(j\geq1\), with \(t^{j-1}dt\). For poles of order at most \(m\) this pairs \(m\) coefficients against the first \(m\) Taylor coefficients. Passing to the union on one side and the product on the other gives the additive duality of (5.2.2.4). The degree shift there comes from the principal parts in degree one and the two boundaries, Artin--Schreier and \(\Z/p\Z\to\Z[1]\). The compatibility with valuation in (5.2.2.8) uses \(\operatorname{Res}(d\log u)=v(u)\bmod p\) and the Cartier map on residues. Taking the triangles of the two-term complexes gives
\[
 C_x(V(DN))\simeq C(U(N))^{\mathrm{SD}},\qquad
 C(V(DN))\simeq C_x(U(N))^{\mathrm{SD}} .
\]
In \href{https://arxiv.org/abs/1410.3046v4}{arXiv:1410.3046v4}, (5.2.2.9--10), a subscript \(x\) is needed on the right of the second map in each pair, both for \(U(N)\) and for \(N\). The internal Hom in (5.2.2.9), the second diagram in the proof of (5.2.2.10) and the lower left corner of (5.2.2.2) all give this placement. In particular the localization argument uses the indicated support.

To see the passage back to the curve, let \(W\subset U\) be a smaller dense open. For \(F\) on \(U\) compare the two triangles whose first three terms are
\[
 \begin{aligned}
 \bigoplus_{x\in U-W} C_x(DF)&\longrightarrow R\Gamma(U,DF)
                    \longrightarrow R\Gamma(W,DF),\\
 R\Gamma_c(W,F)&\longrightarrow R\Gamma_c(U,F)
                    \longrightarrow\bigoplus_{x\in U-W} C(F).
 \end{aligned}
\]
Local terms are pushed down from \(k(x)\) to \(k\). Apply \((-)^{\mathrm{SD}}[-1]\) to the second row, reversing it. Cup product gives a map from the first row to this dual row by compatibility of the boundary maps and traces \cite[Propositions~2.7.7 and~3.1.2]{Suzuki2018}. The first vertical arrow is the first local adjoint above. Hence either of the other two is an isomorphism as soon as the other is. The local \(C_x\) has cohomology only in degree two and \(C\) only in degrees zero and one. The long exact sequences therefore propagate the bounds \(0,1,2\) in both directions. For example, \(H^2(C)=0\) rules out an extra \(H^3_c(W,F)\) when passing from \(U\) to \(W\). This proves the localization step of \cite[Theorem~3.1.3]{Suzuki2018}.

\smallskip
\noindent\emph{Reading off the degrees on a complete curve.}
For a smooth complete geometrically connected curve \(X\) and a finite flat commutative group \(F\) of \(p\)-power order, work on the perfect site as above. Write \(A^i(F)=R^if_*F\), with identity component \(V^i(F)\) and component group \(D^i(F)\).

The two degrees in the answer have different origins. In the proof of Artin and Milne for a group of height one, passage from flat to étale cohomology puts the two terms built from differentials in degrees \(1,2\). The resolution of the Cartier dual by vector groups has terms in degrees \(0,1\) \cite[(2.4), (3.2)--(3.4)]{ArtinMilne1976}. The terms pair in opposite order. On taking coherent cohomology each of the two pairings is Serre duality on the curve, in complementary degrees \(j,1-j\). The two exact triangles therefore give duality for the complexes. Lemma~(4.6) identifies this pairing with cup product. Breen's vanishing makes the calculation with linear duals a calculation of internal derived Hom, as above \cite[(3.10), (4.1)--(4.6)]{ArtinMilne1976}. One can use the same result with the roles interchanged by biduality. The height-one filtration just described and exactness of Cartier duality then give the \(p\)-primary case of (4.8)--(4.9).

Apply \eqref{eq:vi4-curve-duality} to \(DF\), using \(DDF=F\). In the spectral sequence computing \(\Delta(Rf_*DF)\), the term
\(\uExt^q(A^j(DF),\Q/\Z)\) has total degree \(q-j\). Only \(q=0,1\) occur, so there are no higher differentials. In total degree \(i-2\) the filtration gives
\[
  0\longrightarrow V^{3-i}(DF)^*
  \longrightarrow A^i(F)
  \longrightarrow D^{2-i}(DF)^*
  \longrightarrow 0 ,
\]
where the stars denote \(\uExt^1(-,\Q/\Z)\) on connected groups and \(\uHom(-,\Q/\Z)\) on finite étale groups. Indeed, applying these functors to the connected-component sequence gives precisely these two terms. The left group is connected and the right group finite étale, so the sequence identifies the identity component and the component group without a choice of splitting.

Thus the component groups pair in degrees summing to \(2\) and the connected groups in degrees summing to \(3\). In \cite[p.~112, (0.3)(b)]{ArtinMilne1976} the exponent printed on the right is \(1-i\). This is the degree in the \emph{dual complex} of a connected group originally in degree \(i\). To read off the group in the other cohomology complex one must add two, giving \(3-i\). This uses the shift in their (4.9) and leaves the cup product theorem unchanged. Compare \cite[III, Theorem~0.14]{Milne2006}.

The letter mentions initial checks with \(F=\Z/p\Z\), \(\mu_p\) and \(\alpha_p\) on a complete curve. They show how the two kinds of duality on the base occur together.

\begin{example}\label{ex:vi4-curve-three-groups}
Let \(X\) be a smooth complete connected curve over an algebraically closed field \(k\), \(H=H^1(X,\mathcal{O}_X)\), viewed as a vector group over \(k\), and \(\mathrm{Fr}\colon H\to H\) the Frobenius map. Let \(r\) be the \(p\)-rank of the Jacobian \(J\) of \(X\), and let \(a\) be the dimension of \(\Ker(\mathrm{Fr})\). As sheaves on perfect \(k\)-schemes one finds
\[
\begin{array}{l|ccc}
 & R^0f_* & R^1f_* & R^2f_*\\\hline
 \Z/p\Z & \Z/p\Z & (\Z/p\Z)^r & 0\\
 \mu_p & 0 & (\Z/p\Z)^r & \Z/p\Z\\
 \alpha_p & 0 & \mathbb{G}_a^{\,a} & \mathbb{G}_a^{\,a}
\end{array}
\]
Indeed \(R^if_*\mathbb G_a\) is given by coherent cohomology, hence by \(k,H,0,\ldots\) as vector groups. One can compute on an affine cover of \(X\) and tensor its Čech complex with the test algebra. The map \(\mathrm{Fr}-1\) on constants is surjective as an étale sheaf map. On \(H\) it has differential \(-1\), so its image is an open subgroup of the connected vector group, hence the whole group. Its kernel is étale and finite, being of dimension zero and finite type. Artin--Schreier thus leaves a finite étale group in degree one and zero in degree two.

The component-group formula now gives the row for \(\mu_p\), since it is dual to \(\Z/p\Z\). To identify the rank in the middle column, the flat Kummer sequence gives
\(R^1f_*\mu_p=\operatorname{Pic}_{X/k}[p]\) on perfect schemes. Indeed the \(p\)-power map on units of the base is invertible there, and the relative Picard sheaf is the sheafification of the line bundles on the products. Degree puts this kernel in \(J\). On reduced test schemes the finite group scheme \(J[p]\) contributes exactly its reduced subgroup, constant here with \(p^r\) points. Multiplication by \(p\) on \(J\) is surjective as a sheaf map here too. Factor the isogeny through the quotient by the connected part of its kernel. The radicial factor becomes invertible on perfection and the remaining isogeny is étale. This proves the claimed rank in both rows and uses no identification of \(p\)-rank with the rank of a single Frobenius.

For \(\alpha_p\) use the flat sequence
\(0\to\alpha_p\to\mathbb G_a\xrightarrow{\mathrm{Fr}}\mathbb G_a\to0\).
On constants Frobenius is invertible on the perfect site. On \(H\) it is a coordinatewise \(p\)-power followed by a linear map. The first is invertible after perfection, so the kernel and cokernel have the forms shown, with the same dimension \(a\). As \(\alpha_p\) is its own Cartier dual, the two nonzero degrees possible here are paired with one another. More explicitly, \(\Delta(R^1f_*\alpha_p[-1])\) is in degree zero, where \(Rf_*(\alpha_p[2])\) has \(R^2f_*\alpha_p\).

Both groups really can occur. Over \(\overline{\mathbf F}_2\) take the plane cubic in coordinates \([u:v:w]\) given by
\(P=u^3+v^2w+vw^2=0\). Its partial derivatives have no common projective zero. The sequence of the cubic identifies \(H^1(\mathcal O_X)\) with \(H^2(\mathbf P^2,\mathcal O(-3))\), spanned by the Čech class of \(1/(uvw)\) on the three coordinate charts. Under this identification Frobenius sends a class \(c\) to \(Pc^2\). Indeed, squaring a lift of a cocycle squares its coboundary \(Pc\), after which the connecting map divides by \(P\). Each monomial in \(P/(uvw)^2\) has at least one exponent nonnegative, so it comes from a double intersection. Frobenius is zero on this one-dimensional space. Thus \(R^1f_*\alpha_2\) and \(R^2f_*\alpha_2\) are both \(\mathbb G_a\), whereas \(R^0f_*\alpha_2=0\).
\end{example}

\sourcecredit{Grothendieck's examples are on scan~63 of the English appendix and scan~158 of the French letter. The distinction between the two kinds of duality is on scans~63--64 and~159--160. For the resolutions and the trace see \cite[(0.4)--(0.6), (3.4) and (4.6)]{ArtinMilne1976}.}

\subsection*{From geometry to arithmetic}

If \(k\) is finite, the letter deduces the arithmetic statement from the geometric one by what it calls Lang's trick (scan~65). Let \(\Delta_0\) be Pontryagin duality for groups.

What is the trick? For \(k=\F_q\) and a smooth connected commutative algebraic group \(J\), the map
\[
 L_J=\mathrm{Fr}_q-1\colon J\longrightarrow J
\]
is an isogeny with constant kernel \(J(k)\) \cite[§2, Theorem~1 and corollary]{Lang1956Groups}. Its differential is \(-1\), so its image is an open subgroup, hence all of \(J\) by connectedness. Its geometric kernel consists of the \(k\)-points. This makes it a torsor under that finite constant group. For the twisted orbit argument and the order of the factors in the noncommutative case see Tome~I.B \cite[v8, Lemma~6.38, p.~154]{WittAdditiveIB}.

In the isogeny interpretation of scan~65 take a connected source \(B\) and a constant finite kernel \(A\) in an isogeny \(u\colon B\to J\) of commutative groups. Then \(L_B\) kills \(A\), so descends to \(h\colon J\to B\). Since \(uL_B=L_Ju\), we have \(uh=L_J\). Two such lifts differ by a map of groups \(J\to A\), necessarily zero. Moreover \(h\) is onto because \(hu=L_B\) is onto. In particular \(h\) maps \(J(k)\) onto \(A\). Conversely each quotient of \(J(k)\) gives an isogeny by dividing the source of \(L_J\) by the kernel of that quotient. This gives the asserted \(\pi_1^{\mathrm{ar}}(J)=J(k)\) for these coverings. A disconnected trivial covering would have no such universality. The cohomological version also has to account for the component groups, as follows.

\begin{proposition}\label{prop:vi4-lang-duality}
Let \(k\) be a finite field, and let \(J\) be a bounded complex of sheaves on the étale site of perfections of finite type \(k\)-schemes whose cohomology sheaves are extensions of finite étale commutative groups by connected unipotent perfect algebraic groups. Then the groups \(H^i(k,J)\) are finite, and there is a natural isomorphism
\[
  \Delta_0\,R\Gamma(k,J)\simeq R\Gamma(k,\Delta J[1]).
\]
\end{proposition}

\begin{proof}
From \(J\otimes^{\mathbb{L}}\Delta J\to\Q/\Z\) and, by evaluation on arithmetic Frobenius, \(H^1(k,\Q/\Z)=\Q/\Z\) we get \(R\Gamma(k,J)\otimes^{\mathbb{L}}R\Gamma(k,\Delta J)\to\Q/\Z[-1]\), and so a natural map from the right side to the left side. Both sides are exact in \(J\). A connected unipotent perfect group over a perfect field has a finite filtration with quotients \(\mathbb{G}_a\). By truncation and the exact triangles of these filtrations we may suppose that \(J\) is a finite étale group or \(\mathbb{G}_a\).

For a finite étale group put \(M=J(\bar k)\) and take the arithmetic Frobenius \(\sigma\), acting on \(\bar k\) by \(x\mapsto x^{|k|}\). Then \(H^0(k,J)=\ker(\sigma-1)\) and \(H^1(k,J)=M/(\sigma-1)M\). Indeed, a cocycle is determined by its value on \(\sigma\), and any value works. Take a cyclic quotient whose order is the order of the action times the exponent of \(M\), so that the norm annihilates \(M\). Coboundaries give exactly \((\sigma-1)M\). Higher cohomology vanishes on passing to the limit over finite cyclic quotients. In the cyclic resolution with differentials \(\sigma-1\) and the norm, inflation from order \(h\) to order \(eh\) is represented in degrees \(2j,2j+1\) by multiplication by \(e^j\), since the norm acquires a factor \(e\). Take \(e\) divisible by the exponent. Evaluation at \(\sigma\) identifies the cup pairing of an invariant and a cocycle with evaluation on the class in the coinvariants. A character is invariant precisely when it kills \((\sigma-1)M\), so the two pairings are perfect.

For \(\mathbb G_a\), additive cohomology gives \(R\Gamma(k,\mathbb G_a)=k\). An element \(a\in k\) corresponds to the extension of \(\mathbb G_a\) by \(\F_p\subset\Q/\Z\) obtained by pulling the Artin--Schreier extension
\(0\to\F_p\to\mathbb{G}_a\xrightarrow{\mathrm{Fr}-1}\mathbb{G}_a\to0\) back under multiplication by \(a\), and this gives \(\Delta\mathbb{G}_a=\mathbb{G}_a[-1]\). So \(R\Gamma(k,\Delta\mathbb{G}_a[1])=k\). The pairing \(k\times k\to H^1(k,\F_p)=\F_p\) is given by the boundary maps of these extensions, \((x,a)\mapsto\operatorname{Tr}_{k/\F_p}(ax)\), and it is perfect. Indeed \(z^p-z=ax\) gives \(z^{|k|}-z=\operatorname{Tr}_{k/\F_p}(ax)\) by summing Frobenius translates. The trace form is nondegenerate by separability.
\end{proof}

\sourcecredit{The passage from a perfect field to a finite one by means of Lang's theorem is carried out, for larger categories of coefficients and with the topologies of the groups, in \cite[Section~10]{Suzuki2014} and \cite[Proposition~4.2.1]{Suzuki2018}. The letter calls it ``Lang's trick''.}

For a smooth complete curve \(f\colon X\to\Spec k\) over a finite field one applies the proposition to \(J=Rf_*F\). With \(R\Gamma(k,Rf_*F)=R\Gamma(X,F)\) and \eqref{eq:vi4-curve-duality} one gets
\begin{equation}\label{eq:vi4-arithmetic-duality}
  \Delta_0\,R\Gamma(X,F)\simeq R\Gamma(X,DF[3]),
\end{equation}
the arithmetic class field duality formula of scan~65. For \(F=\Z/p^n\Z\) the characters in \(H^1(X,\Z/p^n\Z)\) are thus dual to \(H^2(X,\mu_{p^n})\). By Kummer this is the divisor class group modulo \(p^n\), since the Brauer group of a smooth complete curve over a finite field is zero. Indeed, it identifies with the first Galois cohomology of the Jacobian, which vanishes by Lang's theorem \cite[I, Appendix~A, Proposition~A.13 and its proof]{Milne2006}.

For an open curve the precise statement is a Pontryagin duality
\[
 H_c^{3-r}(U,F)\ \times\ H^r(U,DF)\ \longrightarrow\ \Q/\Z
\]
between a profinite group and a discrete group. See Milne \cite[III, Theorem~8.2]{Milne2006} and the proof with the topologies and the compact support compatibilities by Demarche and Harari \cite[Theorem~1.1, §§3--4]{DemarcheHarari2019}, who credit Mazur with the announcement. The preceding proposition on finite groups and unipotent groups of finite type by itself does not handle arbitrary inverse limits.

In Suzuki's argument one applies cohomology over the finite field to the geometric duality, retaining the inverse systems of finite groups on the pro-Zariski site of the base \cite[(10.3)(b), (10.4--5)]{Suzuki2014}. Thus taking the dual uses continuous characters. Proposition~4.2.1 of \cite{Suzuki2018} supplies the extra degree, just as evaluation on Frobenius does in the proposition above. In applying Remark~4.2.11 there, carry the Cartier dual from Theorem~3.1.3 on the ordinary side. The two entries abbreviated there by \(N\) have coefficients \(F\) on the compact side and \(DF\) on the ordinary side. Even on the complete curve the constant group and \(\mu_{p^n}\) in the preceding example play different roles.

\smallskip
\noindent\emph{The two halves of a Laurent series.}
Take \(U=\mathbb A^1_k\), \(k\) finite, \(t=1/T\) at infinity, and the self-dual group \(F=\alpha_p\). What does the formal neighborhood in the letter contribute? Put
\[
 I=\{j>0:p\nmid j\},\qquad
 D_-=\bigoplus_{j\in I} k t^{-j},\qquad
 P_+=\prod_{j\in I} k t^j .
\]
On each of \(k[T]\), \(k[[t]]\), \(k((t))\), Frobenius is injective and additive cohomology in positive degrees vanishes. The flat exact sequence for Frobenius on \(\mathbb G_a\) therefore leaves just \(H^1\), the additive quotient by \(p\)-th powers. Since \(k\) is perfect, one deletes precisely the exponents divisible by \(p\), including zero. The three answers in order are \(D_-\), \(P_+\) and \(D_-\oplus P_+\). The restrictions are the two inclusions. The two fibers consequently give
\[
 H_c^2(U,\alpha_p)=P_+,\qquad
 H_\infty^2(k[[t]],\alpha_p)=D_- ,
\]
with zero groups in all other degrees. The compact support condition retains every positive coefficient, while support at the closed point retains the principal part.

The quotient of the Laurent series field by \(p\)-th powers has the product topology of the discrete \(D_-\) and the compact \(P_+\). Indeed, projection away from the multiples of \(p\) is continuous and gives a continuous splitting of this quotient. The integral classes form an open subgroup with neighborhoods given by vanishing of the first finitely many coefficients. Quotienting instead by the image of \(H^1(U,\alpha_p)\) gives the product topology on \(H_c^2\) \cite[III, Example~6.7(c)]{Milne2006}, \cite[§3]{DemarcheHarari2019}.

Take \(b=\sum b_jt^j\) in the compact group and \(a=\sum a_jt^{-j}\) in the discrete group. Normalize the trace on the boundary of the local Brauer group by the local invariant \cite[II, beginning of §3]{Milne2006}. The cone representative \((b,0)\) cups with \(a\) to give \((b\cup a,0)\) \cite[§4, (9) and the two cochain formulas following it]{DemarcheHarari2019}. In the order with the ordinary class first one gets \(-a\cup b\), since that class has degree one. The local formula of Shatz, as given by Milne \cite[III, proof of Theorem~6.10, case \(\alpha_p\), citing Shatz 1972, pp.~240--243]{Milne2006}, thus gives
\[
 \langle b,a\rangle
  =\frac{1}{p}\operatorname{Tr}_{k/\F_p}\operatorname{Res}(b\,da)
  =-\frac{1}{p}\operatorname{Tr}_{k/\F_p}
                \sum_{j\in I} j a_j b_j \quad\text{in }\Q/\Z .
\]
Division by \(p\) here means the inclusion \(\F_p\to\Q/\Z\). Changing \(a\) by a \(p\)-th power does not change \(da\), and adding \(c^p\) to \(b\) adds the exact differential \(d(c^pa)\), of residue zero. Two principal parts pair to zero, as do two integral series. The sum is finite for every \(a\). Each \(j\) is a unit in \(k\) and the field trace pairing is perfect. Hence every character of the direct sum comes from a unique \(b\). Conversely, every continuous character of the product with values in \(\Q/\Z\) kills an open subgroup and uses only finitely many coordinates. This proves perfectness and also shows that the integral classes in the local group are their own exact annihilator, as in \cite[III, Corollary~7.2]{Milne2006}.

The geometric calculation explains the sign. Now take an algebraically closed residue field of characteristic \(p\). In Pépin's computation \cite[§§7.6.4.7 and~7.6.5.1--5]{Pepin2014}, a class \(a\in K/K^p\), \(K=k((t))\), gives an extension of \(\Z/p\Z\) by \(\alpha_p\) with additive coordinates \(X^p=aY,\ Y^p=Y\). The fiber over \(Y=1\) is the torsor of \(p\)-th roots of \(a\). In the restricted Lie algebra of the Cartier dual the two primitive functions \(X,Y\) have \(p\)-th powers \(aY,Y\). Thus the first column of the \(p\)-power matrix is \((0,a)^t\), the second \((0,1)^t\). The height-one differential description sends \(b\) to \(db\), killed by Cartier. For the other coordinate the second row gives
\[
       (C-1)\omega=a\,db ,
\]
where \(C\) is the absolute Cartier operator. Since \(a\,db=d(ab)-b\,da\), taking residue gives the pullback along \(-\operatorname{Res}(b\,da)\) of the Artin--Schreier extension with map \(1-\mathrm{Fr}\). Indeed if \(r=\operatorname{Res}\omega\), then \(r^{1/p}-r=(1-\mathrm{Fr})(r^{1/p})\). The change of variable fixes the kernel \(\F_p\). To compare conventions, over \(\F_q\) the equation \(z-z^p=c\) gives \(z^q-z=-\operatorname{Tr}_{\F_q/\F_p}(c)\) by summation. The two minus signs cancel. This compares the formulas without requiring descent of Pépin's theorem from an algebraically closed field.

\subsection*{Local fields}

Part~(E) is the local analogue. Let \(K\) be the field of fractions of a complete discrete valuation ring \(V\) with residue field \(k\), and let \(F\) be a finite commutative group scheme over \(K\). The cohomology groups of \(K\) should be the groups of points of (ind-pro-)algebraic groups over \(k\), defined with Witt vectors and the Greenberg functor. So one should have a complex \(R\underline{\Gamma}_K(F)\) over \(k\) with
\begin{equation}\label{eq:vi4-local-duality}
  \Delta\,R\underline{\Gamma}_K(F)\simeq R\underline{\Gamma}_K(DF[1])
\end{equation}
(scan~66), and for finite \(k\) one should get the duality \(\Delta_0R\Gamma(K,F)\simeq R\Gamma(K,DF[2])\) of Tate. The letter remarks that the case of unequal characteristics is particularly delicate.

There are two fields in this formula. The condition in the letter on scan~66, also on the French sheet~163, is
\[
 R\Gamma(K,F)\simeq R\Gamma(k,R\underline{\Gamma}_K(F)).
\]
In the arithmetic formula on scan~67 the English appendix prints \(R\Gamma_k(F)\) on the left. We read \(R\Gamma_K(F)\) there as on the French sheet~164. Indeed \(F\) lives over \(K\), and the complex to which one applies cohomology over \(k\) is \(R\underline{\Gamma}_K(F)\). The geometric shift of one and the shift from Lang duality then give two. The letter allows a lift of the residue field in equal characteristic as an alternative to perfectness. The results below use the standing hypothesis that \(k\) is perfect of characteristic \(p>0\).

Here is the construction for the ind-rational pro-étale version. For a test algebra \(R\), write \(W_m(R)\) for Witt vectors of length \(m\), and \(\mathfrak m\) for the maximal ideal of \(V\). Form
\[
 V(R)=\varprojlim_m
       W_m(R)\otimes_{W_m(k)}(V/\mathfrak m^m),
 \qquad K(R)=V(R)\otimes_V K.
\]
Use the canonical \(W(k)\)-algebra structure on \(V\). In equal characteristic these rings are \(R[[t]]\) and \(R[[t]][1/t]\) after choosing a uniformizer. In mixed characteristic the tensor product retains the ramification of \(V\). This is the role of the Greenberg construction here \cite[§3.1]{Suzuki2014}. Suzuki takes the relative flat direct image over the ind-rational étale site and then sheafifies for the pro-étale topology. For finite flat coefficients the comparison in §3.3 just before (3.3.8) applies by (3.4.3)(b). The cohomology sheaves are obtained by étale sheafification of \(R\mapsto H^i(K(R),F)\), and derived sections over \(R\) recover \(R\Gamma(K(R),F)\). Taking \(R=k\) gives the condition of the letter. The distinction between the two sites matters here, since an ind-étale cover of \(R\) need not produce a flat cover of finite presentation of \(K(R)\).

\begin{theorem}[Bégueri, Suzuki, Pépin]\label{thm:vi4-local-duality}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(K\) have characteristic zero. For every finite commutative group scheme \(F\) over \(K\) the complex \(R\underline{\Gamma}_K(F)\), formed on the rational étale site of \(k\), has cohomology in the degrees \(0\) and \(1\) only, and it satisfies \eqref{eq:vi4-local-duality}.
\item Let \(K\) have characteristic \(p\). For every finite commutative group scheme \(F\) over \(K\) that has no connected unipotent part the complex \(R\underline{\Gamma}_K(F)\), formed on the ind-rational étale site of \(k\), satisfies \eqref{eq:vi4-local-duality}.
\item Let \(K\) have characteristic \(p\) and let \(k\) be algebraically closed. For every finite commutative group scheme \(F\) over \(K\) one has \(H^i(K,F)=0\) for \(i>1\); the group \(H^1(K,F)\) has a natural algebraic structure over \(k\), with an identity component \(H^1(K,F)^0\); and Cartier duality induces a Pontryagin duality between \(H^1(K,DF)/H^1(K,DF)^0\) and \(H^0(K,F)\) and a Serre duality between \(H^1(K,DF)^0\) and \(H^1(K,F)^0\).
\end{enumerate}
\end{theorem}

\sourcecredit{(a) \cite[Theorem~A]{Suzuki2013}. For algebraically closed \(k\) the duality was first proved by Bégueri \cite{Begueri1980}, with values in quasi-algebraic groups; see \cite[Introduction]{Pepin2014} and \cite[Chapter~III, Section~4]{Milne2006}. (b) \cite[Theorem~2.7.1]{Suzuki2013}. (c) Pépin \cite[Introduction, Théorème]{Pepin2014}; the structure on \(H^1\) is that of a ``groupe \(\mathcal{Q}\)-admissible''. For finite flat group schemes over \(V\) in characteristic \(p\) the duality is due to Bester; see \cite[Chapter~III, Theorem~10.5, Remark~10.6 and the notes to Section~10]{Milne2006} and, for another proof, \cite[5.2.1]{Suzuki2014}. For finite \(k\) the duality is that of Tate if \(K\) has characteristic zero and that of Shatz if it has characteristic~\(p\) \cite[Introduction]{Pepin2014}.}

For equal characteristic there is also a result covering the connected unipotent groups excluded in~(b) over every perfect residue field. In the ind-rational \emph{pro-étale} setting of \cite[(3.4.3)(b), Theorem~(5.2.2.1)]{Suzuki2014}, for every finite commutative \(K\)-group \(F\),
\[
 R\underline{\Gamma}_K(DF)\simeq
   R\underline{\Gamma}_K(F)^{\mathrm{SD}}
   \simeq\Delta(R\underline{\Gamma}_K(F))[-1].
\]
Degree zero is finite étale, degree one is ind-pro-algebraic, and the higher cohomology sheaves vanish. The last shift follows by killing the rational target as on the curve. For a finite flat model the localization triangle for \(DF\) has outer terms \(C(DF)\) and \(C_x(DF)[1]\) on either side of the field term. They are \(C_x(F)^{\mathrm{SD}}[-1]\) and \(C(F)^{\mathrm{SD}}\) by the two adjoints above. Valuation gives the map between the triangles, hence the isomorphism in the middle \cite[(5.2.2.2)]{Suzuki2014}. For the \(p\)-part one can apply this to the models of the height-one factors or their duals and use the exact triangles of the filtration. The prime-to-\(p\) case uses the ordinary tame residue pairing \cite[(5.2.2.3)]{Suzuki2014}. The affine-line calculation illustrates why both limits occur even in one local group.

For a finite residue field there is a further comparison with syntomic cohomology. For example take \(p>2\), \(K\) of characteristic \(p\), and \(H\) of \(p\)-power order. In Lazda's account using Dodd's \(F\)-gauges \cite[Corollary~6.11, Theorem~8.1 and §8.3]{Lazda2026Local}, the gauge \(M=g^{(0)}H\) computes flat cohomology and the gauge of \(DH\) is \(M^\vee(1)[1]\). The syntomic duality pairs \(M\) with \(M^\vee(1)[2]\) into \(\Z_p\) after trace. Substitution leaves one shift, and passage from derived \(\Z_p\)-duality to characters supplies the other, by the sequence \(\Z_p\to\Q_p\to\Q_p/\Z_p\). The comparison of traces uses Kato's residue on Witt differentials. Agreement of the continuous character groups on both sides of the comparison is what identifies the topologies.

If \(H\) extends over \(V\), the fiber of the map from field cohomology to the dual of the complementary integral complex is integral cohomology \cite[Theorem~9.3, (9.2) and Remark~9.6]{Lazda2026Local}. The proof uses Matlis duality on the ring side. To read off annihilators in degree one, restriction on that degree must be injective. A torsor under a finite flat group is finite over \(V\), so a generic section extends by properness. This proves the required injectivity for either coefficient and recovers the orthogonality illustrated above. Lazda discusses the removal of the restriction on \(p\) in the comparison before Theorem~6.10 and in Remark~9.6. The direct calculation for \(\alpha_p\) works also for \(p=2\).

\smallskip
\noindent\emph{The residue map for invertible torsion.}
Remark~(a) on scan~67 relates the prime-to-\(p\) assertion to duality for a closed immersion. Here is the inertia calculation of the pairing. Work over an algebraically closed extension of the residue field and let \(M\) be the geometric module of \(F\), killed by \(n\) prime to \(p\). The Galois group of the resulting complete field is inertia. Its wild subgroup \(P\) is pro-\(p\), and its tame quotient is \(\varprojlim_{(m,p)=1}\mu_m\) \cite[Tag~09EE]{StacksProject}. Indeed at each finite Galois level the tame character is the action on the uniformizer modulo its square. Every prime-to-\(p\) degree \(m\) occurs by adjoining an \(m\)-th root of a uniformizer. Conversely a totally tamely ramified extension of degree \(m\) is obtained this way, since the unit relating the two uniformizers up to an \(m\)-th power has an \(m\)-th root by Hensel's lemma.

Taking \(P\)-invariants is exact by averaging over finite quotients. It commutes with the dual into \(\mu_n\) because that averaging identifies the coinvariants with the invariants and \(P\) fixes \(\mu_n\). For a generator \(\tau\) of tame inertia, the remaining cohomology is the kernel and cokernel of \(\tau-1\) on \(M^P\), by the cyclic calculation above with prime-to-\(p\) indices. Thus, for example, the invariants of the dual are the characters of \(M^P/(\tau-1)M^P\) with values in \(\mu_n\). To remove the choice of generator, use the Kummer class of a uniformizer. Its value on \(\tau\) generates \(\mu_n\), and sending this value to \(1\in\Z/n\Z\) identifies the trace on \(H^1(K(R),\mu_n)\) with valuation modulo \(n\), for the algebraically closed \(R\) in question. Replacing the generator by a unit power multiplies the cocycle value in the coinvariants and the chosen generator of \(\mu_n\) by the same unit in additive notation. This proves perfectness in both orders. These cohomology sheaves are finite étale in the prime-to-\(p\) case by (3.4.3)(b) of \cite{Suzuki2014} applied to the étale and multiplicative descriptions, so the geometric calculation suffices.

\smallskip
\noindent\emph{A Lang torsor giving local extensions.}
In equal characteristic take \(K=\F_q((T))\) and distinguish the indeterminate \(S\) of the group of units from the element \(T\) of the field. In Suzuki's realization of the ramified part of local class field theory \cite[§4, Proposition~4.1]{Suzuki2013Units}, the equation over a separable closure is
\[
    \mathrm{Fr}_q(g)/g=S-T,\qquad
    g=\sum_{m\geq0}a_m S^m,\qquad a_0\ne0 .
\]
Frobenius acts on the coefficients alone. At each finite truncation this is the fiber of the Lang isogeny on the group of units of the truncated polynomial ring, a smooth connected group since its variety is a product of \(\Gm\) and affine space. Write \(f(X)=TX+X^q\). Equating coefficients gives \(f(a_0)=0\) and \(f(a_{m+1})=a_m\). Hence \(a_m\) has exact order \(T^{m+1}\) for the Lubin--Tate law with \([T]=f\). More explicitly, \(a_0\) satisfies \(X^{q-1}+T=0\), and inductively \(X^q+TX-a_m\) is Eisenstein over \(K(a_m)\) with uniformizer \(a_m\). Thus the degree through \(a_m\) is \((q-1)q^m\), the number of units modulo \(S^{m+1}\). The conjugates exhaust the fiber, since the ratio of two solutions is fixed by coefficient Frobenius. The action of a unit \(\sum b_iT^i\) on \(a_m\) is \(\sum_{i=0}^m b_i f^{\circ i}(a_m)=\sum_{i=0}^m b_i a_{m-i}\), precisely multiplication of the series by \(\sum b_iS^i\). This exhibits the ramified tower for the chosen parameter. The valuation factor is separate.

Grothendieck expects a partial extension to other group schemes. He offers only a tentative recollection of a formula for an abelian variety \(F\) over \(K\), if \(k\) is algebraically closed (scan~67):
\[
  H^1(K,F)\overset{?}{\cong}\Ext^1(G',\Q/\Z),
\]
where \(G'\) is the pro-algebraic group over \(k\) attached by the Greenberg construction to the Néron model of the dual abelian variety \(F'\). This is Shafarevich's duality. In the mixed characteristic case it is Bégueri's theorem \cite[8.3.6, pp.~117--118]{Begueri1980}, \cite[III, Theorem~4.15(b)]{Milne2006}. For equal positive characteristics the proofs for good reduction by Bester and for general reduction by Bertapelle are discussed in \cite[§5.2 and Remark~(6.13)(b)]{Suzuki2014}, with references to \cite[§2.7, Theorem~7.1]{Bester1978Local} and \cite[Theorems~1--3]{Bertapelle2003Local}. The extension group uses the pro-algebraic structure. Over an algebraically closed \(k\) of positive characteristic it is the character group of Serre's fundamental group of \(G'\) \cite[pp.~3--4]{Suzuki2014}.

\smallskip
\noindent\emph{Which conjecture?}
Grothendieck expects the local theory to imply the duality conjecture for Néron models mentioned earlier. The numeral after SGA on scan~67 is overtyped and transcribed as 6. The parallel marginal note on French scan~166 gives no number. Scan~61 identifies the reference. In SGA~7, Exposé~IX, Grothendieck gives the pairing in (1.2.1), asks for perfectness in Conjecture~1.3 and already relates this to local duality and Serre's class field theory in 1.3.1 \cite{SGA7I}.

For an abelian variety \(A/K\) write \(\mathcal A\) for its Néron model and \(\Phi_A\) for the group of components of its special fiber. This is a finite étale group. Write \(\mathcal A^\vee\) for the Néron model of \(A^\vee\). The pairing
\[
  \Phi_{A^\vee}\times\Phi_A\longrightarrow\Q/\Z
\]
is the obstruction to extending the Poincaré biextension by \(\Gm\) over both full models. Here is a description over a strictly henselian valuation ring. A point \(b\in A^\vee(K)\) gives an extension \(E_b\) of \(A\) by \(\Gm\). On the component groups of the Néron models, allowing models locally of finite type, we get
\[
  0\longrightarrow\Z\longrightarrow\Phi_{E_b}
     \longrightarrow\Phi_A\longrightarrow0.
\]
The copy of \(\Z\) comes from valuation. Pushing out the extension of models by valuation gives this extension pulled back from \(\Phi_A\) on the special fiber. In particular its class depends only on the component of \(b\) \cite[Exposé~VIII, 5.5, 5.9, 6.6 and §7]{SGA7I}, \cite[Lemma~3.2 and 3.5]{BoschLorenzini2002}. The unique rational character of \(\Phi_{E_b}\) extending the identity on \(\Z\) gives the pairing with \(\bar b\) by reduction modulo \(\Z\). Indeed for \(c\in\Phi_{E_b}\) choose \(h>0\) with \(hc\in\Z\) and take \((hc)/h\) in \(\Q\). A common multiple proves independence of \(h\) and additivity.

\smallskip
\noindent\emph{The two answers at invertible torsion.}
Take \(k\) algebraically closed and \(n>0\) invertible in \(k\). If the residue characteristic is zero the same inertia calculation applies with trivial wild group and all positive indices. We give the calculation of the component pairing together with that of the torsors. Compare Bertapelle's prime-to-residue-characteristic theorem \cite{Bertapelle2001Pairing}.

For \(b\in A^\vee[n](K)\) take the character \(\chi_b\colon A[n]\to\mu_n\) for which pushing out the multiplication sequence of \(A\) gives \(E_b\). It is unique since \(\Hom(A,\Gm)=0\), and every \(n\)-torsion extension arises this way by the exact sequence of \(\Ext\). This fixes the sign. With \(A^\vee\) in the first position this character is the negative, in additive notation, of the pairing \(\varphi^n(b,-)\) of \cite[Exposé~VIII, (2.3.7)--(2.3.11)]{SGA7I}. By the residue calculation, evaluation on these characters followed by \(v/n\) on Kummer classes is a perfect pairing
\[
 H^1(K,A[n])\times A^\vee[n](K)
      \longrightarrow \tfrac1n\Z/\Z .
\]
The Kummer subgroup on the left is \(A(K)/n=\Phi_A/n\). Indeed reduction onto the components is surjective by smoothness and Hensel's lemma. Multiplication by \(n\) is surjective on the identity component of the smooth special fiber, since its image is an open subgroup, and the division lifts by étaleness. For the same reason the map \(A^\vee[n](K)\to\Phi_{A^\vee}[n]\) is onto. Lift a component and subtract an \(n\)-th part of its multiple in the identity component.

For \(a\in A(K)\) the value on \(\delta a,b\) is the negative of the component pairing on \(\bar b,\bar a\) in the convention just chosen. Indeed write
\[
 E_b=(A\times\Gm)/A[n],\qquad
 t\cdot(u,z)=(u+t,z\chi_b(t)^{-1}),\qquad
 \nu([u,z])=z^n .
\]
The projection sends \([u,z]\) to \(nu\). Choose \(e\in E_b(K)\) above \(a\), possible since the fiber is a \(\Gm\)-torsor over a field. In that fiber the equation \(\nu=1\) represents the pushout of the division torsor of \(a\) by \(\chi_b\), by \(u\mapsto[u,1]\). Writing a point as \(ew\), this equation becomes \(w^n=\nu(e)^{-1}\). The value is therefore \(-v(\nu(e))/n\) modulo \(\Z\). On the other hand \(\nu\) extends to the Néron models and acts by \(n\) on the valuation subgroup. Thus \(v(\nu(e))/n\) is precisely the rational character above evaluated on the component of \(e\).

It follows that \(\Phi_A/n\) injects into the character group of \(\Phi_{A^\vee}[n]\). Interchange \(A\) and its dual. Since the kernel and cokernel of an endomorphism of a finite group have the same order, the two inequalities of orders are equalities. This proves perfectness on the primary parts for primes invertible in \(k\), by taking \(n\) a sufficiently high prime power. In particular it settles the component question in residue characteristic zero.

Quotienting by the Kummer subgroup on the left now gives
\[
 H^1(K,A)[n]\ \simeq\
 \Hom\bigl((\mathcal A^\vee)^0(V)[n],\Q/\Z\bigr).
\]
Indeed the annihilator of that subgroup is exactly the kernel of reduction to \(\Phi_{A^\vee}[n]\). For \(n\mid m\) the transition on the right is pullback along multiplication by \(m/n\) on the torsion points, by the map of multiplication sequences. Thus these are the characters of the corresponding Tate modules in the limit.

To see the extension group in the letter, put \(G'=G(A^\vee)\), the Greenberg group. Its finite component group contributes no positive \(\Ext\) into \(\Q/\Z\) over an algebraically closed field. For a finite constant cyclic group this follows from its length-one resolution by copies of \(\Z\), exactness of sections over the point and divisibility. Equivalently one can take the direct limit over finite cyclic coefficient groups. On \(G'^0\) multiplication by \(n\) is onto with constant kernel \((\mathcal A^\vee)^0(V)[n]\). Indeed it is étale on the smooth special fiber and invertible on the successive vector kernels of reduction. Each solution on the special fiber lifts uniquely through the thickenings. Apply \(\Hom(-,\Q/\Z)\) to the multiplication sequence. Since the connected group has no nonzero character to a discrete group, the character group just calculated is \(\Ext^1(G',\Q/\Z)[n]\). This gives the torsion formula for every \(n\) in residue characteristic zero. The classes in \(H^1(K,A)\) are torsion by restriction to a finite splitting field and corestriction, and the extension group here uses the direct limit over the finite coefficients.

\smallskip
\noindent\emph{The local duality that gives both statements.}
Now let \(k\) be perfect of characteristic \(p>0\), with \(K\) of either characteristic. Use Suzuki's ind-rational pro-étale site, write \(C_A=R\underline{\Gamma}_K(A)\), and put \(G_A=H^0(C_A)\), \(U_A=H^1(C_A)\). By \cite[(3.4.2)(a) and (3.4.3)(d)]{Suzuki2014}, \(G_A\) is the pro-algebraic group obtained from \(\mathcal A\), with component group \(\Phi_A\). The group \(U_A\) is ind-algebraic with unipotent identity component and there is no further cohomology. For the formula on scan~67 take \(A=F'\), so \(A^\vee=F\).

The Poincaré biextension has degree one. Compose its cup product with normalized valuation to obtain
\[
  C_{A^\vee}\otimes^L C_A\longrightarrow
     R\underline{\Gamma}_K(\Gm)[1]\longrightarrow\Z[1].
\]
Write \(M^{\mathrm{SD}}=R\uHom(M,\Z)\). Dualizing the adjoint with the varieties interchanged gives the isomorphism of Suzuki \cite[Theorem~A and (4.1.2)]{Suzuki2014}
\[
  \theta_A\colon
  C_{A^\vee}^{\mathrm{SD}\,\mathrm{SD}}
    \xrightarrow{\sim} C_A^{\mathrm{SD}}[1].
\]
We retain the shift \([1]\) from this construction also in the proof of (6.1) and the restatement in (7.2), where it drops out of displays for \(\theta\) on pp.~79--80 and~82 of the fourth preprint version. The shift is forced by the target \(\Z[1]\) above. On the other side the double dual matters even for good reduction. By \cite[(2.4.1) and (4.2.2)]{Suzuki2014} it is the cone of
\[
  \varprojlim_n G_{A^\vee}\longrightarrow C_{A^\vee}.
\]
The transition from \(mn\) to \(n\) is multiplication by \(m\), and the arrow uses projection to the first term. The limit has zero Serre dual. For good reduction of positive dimension its map to \(G_{A^\vee}\) has the full Tate module of the special fiber as kernel. Indeed compatible division points with zero first coordinate form that Tate module on the abelian quotient, while the successive unipotent kernels have zero limit under division by all integers. The cone can therefore have cohomology in degree \(-1\).

Here is where the two questions separate. In (4.2.4) Suzuki compares the triangles
\[
 \begin{aligned}
  (G_{A^\vee}^0)^{\mathrm{SD}\,\mathrm{SD}} &\longrightarrow
     C_{A^\vee}^{\mathrm{SD}\,\mathrm{SD}} \longrightarrow
     \operatorname{Cone}(G_{A^\vee}^0\to C_{A^\vee}),\\
  U_A^{\mathrm{SD}}[2] &\longrightarrow
     C_A^{\mathrm{SD}}[1] \longrightarrow G_A^{\mathrm{SD}}[1].
 \end{aligned}
\]
The second is the dual of truncation. For the first, the limit under division ignores finite components, so the two limits cancel on passing to the cone. The right-hand term in the first row is also \(R\underline{\Gamma}_x(V,(\mathcal A^\vee)^0)[1]\) by localization, as in Remark~(4.2.10). On the second row \(G_A^{\mathrm{SD}}[1]=R\uHom(G_A,\Q/\Z)\), by the vanishing with rational coefficients in \cite[§2.4 and proof of (4.2.3)]{Suzuki2014}. Thus on the right, in degrees zero and one, the maps are
\[
  \Phi_{A^\vee}\longrightarrow\underline{\Hom}(\Phi_A,\Q/\Z),
 \qquad
  U_{A^\vee}\longrightarrow\underline{\Ext}^{\,1}(G_A,\Q/\Z).
\]
The first is the obstruction pairing by the valuation description \cite[(5.1.1)]{Suzuki2014}. The second gives exactly the formula of the letter on taking points over an algebraically closed \(k\).

Why do these tests suffice? In both triangles the first term has degrees \(-1,0\) and the third has degrees \(0,1\). On \(H^0\) each row is the connected-étale sequence, by the calculation of the Serre dual of the unipotent and étale parts in \cite[(2.4.1) and (4.2.6)--(4.2.8)]{Suzuki2014}. Hence an isomorphism in the middle induces one on the right. Conversely the left map is obtained by duality from the right map for \(A^\vee\), by biduality of the abelian variety and symmetry of the two evaluations of the Poincaré bundle. Perfectness handles the finite components in both orders. The remaining test requires the degree-one map for \emph{both} varieties, over every algebraically closed extension \(k'\) on the site, with \(K\) replaced by \(K(k')\). Such points detect an isomorphism of these ind-algebraic groups \cite[(4.2.1), (4.2.9) and (7.1)]{Suzuki2014}. This explains the quantifiers in the equivalence.

\smallskip
\noindent\emph{Why descent works.}
After a finite Galois extension we have semistable reduction. Here the component result is Werner's \cite{Werner1997Semistable}, used in \cite[(7.2)]{Suzuki2014}. For the degree-one map, in mixed characteristic Suzuki compares the maps from \(\Ext_K^1(\Z/n\Z,A^\vee)\) to the extensions of \(G_A\) by \(\Z/n\Z\) before passage to torsors \cite[(5.3.1)]{Suzuki2014}, \cite[8.2.2 and 8.3.6]{Begueri1980}. In equal characteristic one must specify the finite flat input. In (5.2.3.1) Suzuki uses his duality (5.2.1.4) in Bertapelle's construction. For \(n\) killing both groups of components, the supported group \(H^2_x(V,\mathcal A^\vee[n])\) maps onto \(H^1(K,A^\vee)[n]\). This follows by multiplication from \(\mathcal A^\vee\) onto its identity component and the support sequence. Pass to the Cartier dual of the finite part of \(\mathcal A[n]\) by the map of \cite[Lemma~14]{Bertapelle2003Local} recalled in \cite[§5.2.3]{Suzuki2014}. It induces an isomorphism on this supported group. Finite flat duality now identifies the group with the character group of Bester's group for \(\mathcal A[n]\). Restriction to its subgroup for \(\mathcal A^0[n]\) gives the characters of \(\pi_1(G_A)/n\). In (5.2.3.6) the two quotient maps agree under the proposed duality, since after precomposition with the surjection from \(H^1(K,A^\vee[n])\) they agree by functoriality of finite flat duality \cite[§5.2.3]{Suzuki2014}. Remark~(5.2.1.5) leaves the comparison of the two original finite flat constructions aside. Equality with Bester's original morphism is unnecessary here.

It remains to descend the isomorphism of complexes \cite[(6.1), (6.8)--(6.12)]{Suzuki2014}. The unramified part amounts to extending the residue field and can be tested after that cover. The remaining inertia group is solvable, since the wild part is a \(p\)-group and the tame quotient is cyclic. Thus it suffices to treat a totally ramified cyclic extension \(L/K\) with group \(H\). Put \(M=R\underline{\Gamma}_L(A)\). Both \(M\) and \(R\Gamma(H,M)=C_A\) are bounded, the equality by Hochschild--Serre on the site. Consequently the Tate complex vanishes. Indeed in sufficiently high degrees its cohomology agrees with ordinary group cohomology, while the resolution alternating the norm with \(\sigma-1\) for a generator \(\sigma\) makes it two-periodic. Hence the norm from derived coinvariants to derived invariants is an isomorphism. Tensor-Hom adjunction now gives
\[
 R\Gamma(H,M^{\mathrm{SD}})\simeq
   R\uHom(\Z\otimes^L_{\Z[H]}M,\Z)
        \simeq C_A^{\mathrm{SD}}.
\]
The same argument applies to \(M^{\mathrm{SD}}\), since this complex and its derived invariants are again bounded. This descends both duals. To identify the map, use cup product with invariants in one variable and coinvariants in the other. The norm on the latter moves to the norm on the value group by equivariance, as in the sum \(\sum_{h\in H}\langle a,hb\rangle=\sum_{h\in H}h\langle a,b\rangle\) for invariant \(a\). On \(L^\times\) \(v_K(N_{L/K}u)=v_L(u)\) by total ramification. Thus the descended map is \(\theta_A\) with the normalized trace over \(K\). This proves the claimed passage to the two isomorphisms without dividing by the ramification index.

\smallskip
\noindent\emph{Where geometric multiplicities enter.}
For imperfect \(k\) the pairing can have a radical. The earlier counterexamples by Weil restriction are due to Bertapelle and Bosch \cite{BertapelleBosch2000}, \cite[p.~354]{BoschLorenzini2002}. The following Jacobian illustrates what extra condition matters for the assertion reported in SGA~7.

Take a smooth proper geometrically connected curve with a rational point over the fraction field of a strictly henselian discrete valuation ring. Let \(M\) be the intersection matrix on a proper flat regular model, \(r\) the column of multiplicities in the special fiber and \(D\) the diagonal matrix of geometric multiplicities of its irreducible components. Thus \(Mr=0\). By Bosch and Lorenzini \cite[2.2--2.3, Theorem~4.6 and Corollary~4.7]{BoschLorenzini2002} the group of components and its pairing are
\[
 \Phi_J=\ker((Dr)^t\colon\Z^v\to\Z)/D^{-1}M\Z^v,\qquad
 \langle x,y\rangle=u^t D y\bmod\Z,\quad Mu=Dx,\quad u\in\Q^v.
\]
The identification of the dual with \(J\) uses pullback along the Abel map based at the rational point. The formula is independent of \(u\) since the rational kernel is spanned by \(r\). Adding a column of \(D^{-1}M\) to either argument changes the value by an integer. Multiplication by \(D\) identifies this as the restriction of the pairing for \(D=1\). That larger pairing is perfect. Indeed if \(u\) pairs integrally with \(\ker r^t\) then on this primitive sublattice its functional extends to an integral functional on \(\Z^v\). Subtracting the latter leaves a multiple of \(r\), so \(Mu\) is an integral column combination. This proves perfectness when the components are geometrically reduced. In general the index of the subgroup has only residue characteristic factors, since the entries of \(D\) are powers of that characteristic.

In \cite[Proposition~6.1 and Example~6.2]{BoschLorenzini2002} start with \(\Z[t]_{(p)}\) and the plane curve
\[
 p z^{2p}=(x^p+t y^p)\prod_{i=0}^{p-1}(x-i y).
\]
Pass to the strict henselization, or its completion. The residue field is separably closed and \(t\) still has no \(p\)-th root. The generic binary form has distinct roots, so the generic curve is smooth and geometrically connected, with a rational point at infinity. Its closure is flat since the equation is primitive. In the special fiber all components meet at \((0,0,1)\). There \(x,y\) generate the maximal ideal since the equation eliminates \(p\). Away from this point the components are disjoint and regular, including the component with coordinate field obtained by adjoining a \(p\)-th root of \(-t\). Hence the model is regular. Here all entries of \(r\) are one, while \(D=\operatorname{diag}(p,1,\ldots,1)\). The first component meets each of the \(p\) lines with intersection number \(p\), by substitution in its equation, and two distinct lines meet with number one. The row sums vanish. Thus
\[
  M e_1=(-p^2,p,\ldots,p)^t,\qquad
  x=D^{-1}M e_1/p=(-1,1,\ldots,1)^t.
\]
The class of \(x\) has order \(p\). If it were zero, \(p w-e_1\) would be a multiple of \(r\) for some integral \(w\), impossible modulo \(p\). Yet \(u=e_1/p\) pairs integrally with every \(Dy\). In fact this is the whole radical. The larger group has the subgroup above as the kernel of reduction of the first coordinate modulo \(p\), since the first row is divisible by \(p\) and \(e_1-e_2\) has sum zero. Its index is \(p\), so by perfectness the orthogonal complement has order \(p\). This also shows precisely why separable closure of the residue field does not suffice.

\smallskip
\noindent\hypertarget{viaglobalabelian}{\emph{Abelian varieties over the curve.}}
In remark~(c) of~(E) Grothendieck also returns to~(D). Can one allow an abelian scheme with some degenerate fibers? Compare scan~67 with the insertion on \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s165}{French scan~165} \cite{GrothCote134-2}. Here the local pairing determines which groups can occur together. There is also a global term invisible at every finite level.

Let \(X\) be a smooth proper geometrically connected curve over a perfect field \(k\) of characteristic \(p>0\). Let \(A\) be an abelian variety over \(k(X)\) and now write \(\mathcal A,\mathcal A^\vee\) for the two Néron models on \(X\). For the dual take the open subgroup \(\mathcal A^\vee_0\) with connected fibers. Its component group at each point is zero, hence orthogonal to the entire component group on the first side. Thus the Poincaré biextension extends uniquely up to unique isomorphism to this pair \cite[IX, 1.4]{SGA7I}. Over the open of good reduction both models have connected fibers. At a bad place where the component groups are nontrivial, perfectness of the local pairing precludes using both full models.

Take fppf cohomology on \(X\) with values in sheaves on the ind-rational pro-étale site of \(k\) as in Suzuki \cite[Theorem~A and Proposition~3.2.1]{Suzuki2018}. In his notation put
\[
  C=R\underline{\Gamma}(X,\mathcal A),\qquad
  D=R\underline{\Gamma}(X,\mathcal A^\vee_0),\qquad
  M^{\mathrm{SD}}=R\uHom(M,\Z).
\]
Here \(D\) denotes a complex. The biextension and degree give
\[
 D\otimes^L C\longrightarrow R\underline{\Gamma}(X,\Gm)[1]
       \longrightarrow\Z.
\]
The trace now takes degree on the Picard group. This accounts for the difference of one from the target \(\Z[1]\) of the local pairing. For \(M_n=M\otimes^L\Z/n\), \(n\ge1\), the adjoint induces
\[
 D_n\xrightarrow{\sim}(C^{\mathrm{SD}})_n
        \simeq (C_n)^{\mathrm{SD}}[1].
\]
For the last identification dualize the triangle of multiplication by \(n\). Equivalently, compose the pairing modulo \(n\) with the boundary \(\Z/n\to\Z[1]\).

Indeed, choose a dense open \(U\) of good reduction. On \(U\) the flat Kummer sequence identifies \((\mathcal A^\vee)_n[-1]\) with \(\mathcal A^\vee[n]\), the Cartier dual of \(\mathcal A[n]\). Keep the dual here in the proof of Proposition~3.2.1 \cite[journal p.~98]{Suzuki2018}. The pairing obtained by reduction is the one induced by the Poincaré biextension on these two kernels. In a fiber over torsion sections the two group laws trivialize the \(n\)-th tensor power of the line, by multiplying either section by \(n\). Their ratio gives the Weil pairing. Reversing their order inverts it \cite[VIII, 2.1.10, 2.3.11 and 3.2]{SGA7I}. Thus Theorem~\ref{thm:vi4-curve-duality} identifies the ordinary term for \(\mathcal A^\vee[n]\) with the required dual of the compact term for \(\mathcal A[n]\), with the shifts just displayed.

At \(x\in X-U\) let \(R_x=\widehat{\mathcal O}_{X,x}\). The matching pair over \(k(x)\) is
\[
 R\underline{\Gamma}_x(R_x,\mathcal A^\vee_0)
       \simeq R\underline{\Gamma}(R_x,\mathcal A)^{\mathrm{SD}}.
\]
Here \(\mathrm{SD}\) is taken over \(k(x)\). This is the supported term of the local comparison above. Use \cite[(4.2.3), (4.2.7), (4.2.10)]{Suzuki2014} with \cite[Proposition~2.5.4 and Appendix~A]{Suzuki2018}. The latter comparison preserves the localization morphisms and cup products. After restriction of scalars along \(k(x)/k\) the trace sums the conjugate terms. The localization triangle with supports on the dual side maps to the dual of the triangle with compact supports on the other side. Its end maps after reduction are the local isomorphisms and the isomorphism on \(U\). This proves the assertion on \(X\). In particular one need not assume that taking the \(n\)-torsion of the full Néron model gives a finite flat group over all of \(X\).

\smallskip
\noindent\emph{What remains after all finite reductions?}
Dualize \(C\to D^{\mathrm{SD}}\). Suzuki's answer \cite[Theorem~A and Theorem~3.4.1(5)]{Suzuki2018} is a distinguished triangle
\[
 D^{\mathrm{SD}\,\mathrm{SD}}\xrightarrow{g} C^{\mathrm{SD}}
    \longrightarrow V(H^1D)_{\mathrm{div}}
    \longrightarrow D^{\mathrm{SD}\,\mathrm{SD}}[1].
\]
Here \(T\) takes the inverse limit of the torsion kernels, with transition from \(mn\) to \(n\) given by multiplication by \(m\), and \(V=T\otimes\Q\). The subscript \(\mathrm{div}\) denotes the maximal divisible subsheaf and \(V(H^1D)_{\mathrm{div}}\) is placed in degree zero. The cohomology is still taken in sheaves. In particular a conjecture on finiteness of the arithmetic Tate--Shafarevich group would not remove this geometric term.

We explain the identification of the cone, retaining Suzuki's construction of the canonical maps in \cite[Propositions~3.3.13--3.3.19]{Suzuki2018}. First consider evaluation for \(D\). By \cite[Propositions~3.2.15, 3.3.3 and 3.3.8]{Suzuki2018}, \(B=(H^0D)_0\) is an abelian variety up to perfection. The quotient in degree zero is finitely generated étale, \(H^1D\) is an extension of a torsion étale group by a connected unipotent group and \(H^2D\) is divisible torsion étale. There are no other degrees. The same holds for \(C\). In particular the cone of \(B\to D\) is Serre reflexive, by truncation and \cite[(2.4.1)(a)--(b)]{Suzuki2014}.

In the proof of Proposition~3.3.10 \cite[journal p.~117]{Suzuki2018} use the universal covering group \(\overline B=\varprojlim_{[m]}B\) in degree zero for the fiber of evaluation, in place of \(VB[1]\). Indeed, Suzuki's universal covering sequence \cite[(2.4.1)(c), compare (4.2.2)]{Suzuki2014} is
\[
 0\longrightarrow TB\longrightarrow\overline B
    \longrightarrow B\longrightarrow0.
\]
Its boundary \(B\to TB[1]\) identifies with evaluation under \(B^{\mathrm{SD}\,\mathrm{SD}}\simeq TB[1]\). Compare \(B\to D\) and its double dual. The third vertical arrow is an isomorphism by reflexivity, so the first two vertical arrows have isomorphic fibers. Consequently
\[
 \overline B\longrightarrow D\longrightarrow D^{\mathrm{SD}\,\mathrm{SD}}
\]
is distinguished. The degree matters. With \(VB[1]\) at the left one would obtain \(VB\) in degree \(-2\) of the double dual, whereas its only negative cohomology is \(TB\) in degree \(-1\). On \(\overline B\) the inverse to multiplication by \(m\) sends a compatible family \((b_n)_n\) to \((b_{mn})_n\). Hence evaluation induces an isomorphism after each finite reduction, as required for the completion in Proposition~3.3.10.

The composite of evaluation with \(g\) is the original adjoint \(D\to C^{\mathrm{SD}}\). Thus \(g_n\) is an isomorphism for every \(n\). Multiplication by every \(n\) on the cone of \(g\) is invertible, so we may compute this cone after tensoring with \(\Q\).

For clarity write \(L_C\) for the lattice \(\pi_0H^0C\) modulo torsion, and \(L_D\) likewise. Write \(\mathrm{PD}\) for Pontryagin duality as in \cite[§2.3]{Suzuki2018}. The rational comparison of \cite[Propositions~3.3.6--3.3.8 and 3.3.11--3.3.12]{Suzuki2018} works as follows.

The double dual of \(D\) has \(\pi_0H^0D\) in degree zero and agrees with \(D\) in positive degrees. For \(C^{\mathrm{SD}}\) use the spectral sequence of Proposition~3.3.8 with
\[
 E_2^{i,j}=\underline{\Ext}^{\,i}(H^{-j}C,\Z)
       \Longrightarrow H^{i+j}(C^{\mathrm{SD}}).
\]
In reading the list of positions on journal p.~116 use \(i=1\) for the characters of torsion components, including those of \(H^0C\). Indeed, \cite[(2.4.1)]{Suzuki2014} gives the dual of the component group modulo torsion in column zero, the characters of the torsion component in column one and the dual of the connected part in column two. Thus the possible positions are
\[
 (0,0),\quad (1,0),\quad (1,-1),\quad(1,-2),\quad(2,0),\quad(2,-1).
\]
The term at \((1,0)\) is finite. The term at \((2,0)\) is the torsion character group of the Tate module of \((H^0C)_0\). The differential from \((0,0)\) to \((2,-1)\) has target killed by a power of \(p\), since the connected part of \(H^1C\) is unipotent. The exact sequence stated in Proposition~3.3.8 retains these terms. After tensoring with \(\Q\), only degrees \(-1,0\) remain on both sides.

In degree \(-1\) the map before tensoring is
\[
 TB\longrightarrow (H^2C)^{\mathrm{PD}}.
\]
It is already an isomorphism. Its kernel is an image of a uniquely divisible sheaf in a profinite group and hence zero, as one sees on each finite quotient. Its cokernel is the degree \(-1\) cohomology of the cone, since this cohomology maps trivially to the finitely generated étale group \(\pi_0H^0D\). The cokernel is therefore uniquely divisible and also profinite, hence zero. Indeed a map between profinite étale groups here is a continuous homomorphism on their geometric groups, by \cite[(2.3.4)]{Suzuki2014}. Its image is closed by compactness, and the profinite quotient gives the cokernel on this site by \cite[(2.1.2)(e)]{Suzuki2014}.

In degree zero the source after tensoring is \(L_D\otimes\Q\) and the target fits in
\[
 0\longrightarrow (V(H^1C)_{\mathrm{div}})^{\mathrm{PD}}
 \longrightarrow H^0(C^{\mathrm{SD}})\otimes\Q
 \longrightarrow \uHom(L_C,\Z)\otimes\Q\longrightarrow0.
\]
The composite to the last term is the height pairing. In fact on two sections it takes the degree of the pulled back Poincaré line bundle \cite[Propositions~3.2.13--3.2.14]{Suzuki2018}, \cite[III, §3]{MoretBailly1985Height}. Over geometric constants the connected group of sections is the trace up to perfection \cite[Propositions~3.2.2--3.2.4]{Suzuki2018}. Requiring sections to meet the neutral components changes the group by finite index. Thus nondegeneracy modulo the trace \cite[Theorem~9.15 and Corollary~9.17]{Conrad2006Trace} gives an isomorphism on the rational lattices. Consequently the image of \(L_D\otimes\Q\) splits the sequence and the cokernel of the degree-zero comparison is the left term. Suzuki identifies it with \(V(H^1D)_{\mathrm{div}}\) by taking the derived completion of the finite pairings and tensoring with \(\Q\) \cite[Propositions~3.3.1--3.3.2 and 3.3.5--3.3.7]{Suzuki2018}. Indeed, in degree zero this pairs the completed lattices tensored with \(\Q\) perfectly by height, so the induced pairing on their orthogonal complements pairs the rational Tate modules perfectly. This identifies the sole cohomology sheaf of the cone and proves the asserted description.

\smallskip
\noindent\emph{The cone need not vanish, even with good reduction everywhere.}
Take for \(X\) the cubic \(v^2+v=u^3\) over \(k=\overline{\mathbf F}_2\) used above for \(\alpha_2\). Let \(E\) be the elliptic curve
\[
                 y^2+xy=x^3+1
\]
with origin at infinity, and take \(A=E_{k(X)}\). On the affine chart the two partial derivatives could vanish together only at \((0,0)\), off the curve. At infinity the derivative with respect to the homogenizing variable is nonzero. The constant scheme \(E\times X\) is the Néron model. Indeed a smooth \(X\)-scheme is smooth over \(k\), so a map from its generic fiber to \(E\) extends uniquely by Weil's extension theorem, applied on smooth affine charts \cite[I, Theorem~3.2]{MilneAV2008}. The origin identifies \(E\) with its dual by the degree-one polarization. In divisor language every degree-zero class is uniquely \([P]-[0]\), by Riemann--Roch in degree one \cite[II, §1, especially Proposition~1.5]{MilneEC2021Curves}. The inverse sends a class, after addition of \([0]\), to the unique effective divisor in the resulting linear system. In families the sections of these degree-one bundles form a line bundle by base change, so this inverse is a morphism.

To compute the sections we first exclude isogenies. On \(X\) inversion sends \(v\) to \(v+1\), whereas on \(E\) it sends \(y\) to \(y+x\), by the vertical line through a point. Hence \(X(k)\) has no element of order two and \(E(k)\) has \((0,1)\). A nonconstant map \(X\to E\) would be an isogeny after translation by rigidity \cite[I, Corollary~1.2]{MilneAV2008}. A preimage of \((0,1)\) would have finite even order since the kernel is finite. This is impossible. Consequently all sections are constant, and multiplication by any positive integer on \(E(k)\) is surjective.

Take an odd prime \(\ell\) and \(n=\ell^r\), \(r\ge1\). Kummer for \(E\) and for \(\Gm\) gives
\[
 H^1(X,E)[n]\simeq H^1(X,E[n]),\qquad
 H^1(X,\mu_n)\simeq\mathrm{Pic}(X)[n]=X[n](k).
\]
Indeed the two cokernels on sections are zero, since sections of \(\Gm\) are the constants \(k^\times\). Over \(k\), both \(E[n]\) and \(X[n]\) are constant of type \((\Z/n)^2\) \cite[I, Theorem~7.2 and its consequence for torsion]{MilneAV2008}. Choose bases and roots of unity compatibly in \(r\). Thus
\[
 H^1(X,E)[\ell^r]\simeq(\Z/\ell^r)^4.
\]
Multiplication by \(\ell\) from level \(r+1\) to level \(r\) corresponds to reduction in all four factors, by functoriality of the two Kummer sequences. The calculation works over every algebraically closed extension. By \cite[Proposition~3.2.10 and Theorem~3.4.1(2)--(4)]{Suzuki2018} these are the geometric torsion groups of \(H^1D\). The connected unipotent part has no odd torsion. Each \(\ell^r\)-kernel is therefore finite étale. The surjective transitions make the union of these kernels divisible, giving four independent towers in the divisible part. The \(\ell\)-component of the rational Tate module therefore has dimension four over \(\Q_\ell\). Compare the surface examples of \cite[Remark~3.4.2]{Suzuki2018}, which also consider the intersection of the connected and divisible parts at \(p\). This prime-to-\(p\) calculation does not determine that intersection.

\subsection*{What the flat topology sees}

\hypertarget{viaflatslopes}{Part~(F)}
of Grothendieck's July letter has the title ``Significance and limitations of the fppf topology'' in the English text of
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/134-2/\#s68}{scan~68}
(see Section~\ref{sec:vi4-breen-letters} for the history of Brown's translation).
Grothendieck recalls Serre's attempts to obtain a Weil cohomology in characteristic \(p\), using the discrete coefficients \(\Z/p^n\Z\), roots of unity and the groups \(W_n\) of Witt vectors. Could homology reveal what was hidden in cohomology?
The letter refers here to~(B), both in English and on
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s167}{the French p.~22}.
As GPT-6 Astra observed in reading scan~167 on 24~November, (B) begins with autoduality of the Jacobian. The discussion of generalized Jacobians leads into~(C), where the complex is displayed (scans~61--62 and 154--155). The separate English extract marks the omission on scan~132.

In the lectures of 1966 the hope was to recover the good \(p\)-adic cohomology of a proper smooth connected \(X\) through degree \(\dim X+1\) from the Dieudonné modules associated to the systems of \(H_i(L^\nu_*)\), and then to use Poincaré duality \cite[1.8, pp.~316--317]{Grothendieck1968Crystals}. In 1975 crystalline cohomology already provides a standard of comparison. On
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/VI/134-2/\#s168}{p.~23}
Grothendieck conjectures that \emph{all} the part of slope at most one comes from flat cohomology.

\smallskip
\noindent\emph{The two pieces.}
Let \(X\) be smooth and proper over an algebraically closed field \(k\) of characteristic \(p>0\). Put \(W=W(k)\), \(K=W[1/p]\) and write \(\sigma\) for the Witt Frobenius. Write \(D^i=H^i_{\mathrm{cris}}(X/W)\otimes_W K\), with crystalline Frobenius \(\varphi\). Subscripts on \(D^i\) specify slopes. Set
\[
  M_i=H^i(X,W\mathcal O_X),\qquad
  B_{i,n}=H^i_{\mathrm{fppf}}(X,\mu_{p^n}),\qquad
  A_i=\varprojlim_n B_{i,n}.
\]
The transition defining \(A_i\) raises roots of unity to the \(p\)-th power. The comparison is
\[
 D^i_{[0,1)}\simeq M_i\otimes_W K,\qquad
 D^i_{\{1\}}\simeq A_i\otimes_{\Z_p} K.
\]
On the first space on the right use Witt Frobenius \(F\), on the second \(1\otimes p\sigma\). In particular one needs both systems in general, even for \(H^1\).

Bloch obtains the slope calculation using typical curves in algebraic \(K\)-theory \cite[III, §§3--4, especially Theorem~4.1(ii)]{Bloch1977Crystals}. His comparison with crystalline cohomology here assumes \(p>2\) and \(\dim X<p\). Illusie's de Rham--Witt complex removes both restrictions \cite[II, Theorem~3.2 and Corollary~3.5]{Illusie1979}. The spectral sequence starts with \(H^j(X,W\Omega_X^r)\) in bidegree \((r,j)\). Modulo its bounded \(p\)-power torsion this is finite free over \(W\). The operators \(F,V\) satisfy \(FV=VF=p\) and \(V\) is topologically nilpotent there \cite[II, 2.5 and 2.13]{Illusie1979}. Thus the slopes of \(F\) lie in \([0,1)\). Crystalline Frobenius acts as \(p^rF\), so distinct columns have disjoint slopes. Every differential therefore vanishes after inverting \(p\), and the slope decomposition splits the filtration canonically. In particular
\[
 D^i_{[r,r+1)}\simeq H^{i-r}(X,W\Omega_X^r)\otimes_W K.
\]
In column zero \(M_i=\varprojlim_n H^i(X,W_n\mathcal O_X)\), by restriction \cite[II, 2.1]{Illusie1979}. The groups at finite length are also the flat cohomology groups of \(W_n\). Indeed, this holds for \(\mathbb G_a\) by flat descent for quasi-coherent modules, and one proceeds by the filtration with successive quotients \(\mathbb G_a\).

\smallskip
\noindent\emph{The endpoint.}
Kummer theory gives, for the change of sites \(\epsilon\) from flat to étale,
\[
 R\epsilon_*\mu_{p^n}\simeq
   (\mathcal O_X^\times/\mathcal O_X^{\times p^n})[-1].
\]
Indeed the higher direct images of \(\Gm\) vanish and the \(p^n\)-power map is injective on étale units since \(X\) is reduced \cite[II, (5.1.2)--(5.1.4)]{Illusie1979}. The transition on the quotient is reduction. In the exact sequence of pro-sheaves of \cite[I, Corollary~3.27]{Illusie1979} the logarithmic differential identifies these quotients with the kernel of \(1-F\) on the system of Witt one-forms.

Here the passage to inverse limits matters. The cohomology groups of the truncated Witt forms have finite length over \(W\). The images in each fixed \(B_{i,n}\) stabilize too \cite[II, proof of Theorem~5.5]{Illusie1979}. To see the latter assertion from representability, write \(f\colon X\to\operatorname{Spec}k\). Bragg and Olsson \cite[v2, Theorems~1.10(3) and~6.2]{BraggOlsson2025Rep} apply to \(\mu_p\), since \(f\) is flat and a local complete intersection and \(\mu_p\) has height one. Thus \(Rf_*\mu_p\) is stably algebraic and of finite presentation. The same holds for \(Rf_*\mu_{p^n}\) by the successive extensions with factors \(\mu_p\). Indeed, one can shift the three terms of the triangle sufficiently far to apply the finite presentation assertion to its rotation \cite[Lemmas~5.35(3), 5.41 and Definition~5.45]{BraggOlsson2025Rep}. Over a field their Corollary~5.53 applies successively from degree zero, since flatness is automatic. The resulting group algebraic spaces are of finite type. Their \(k\)-points compute \(B_{i,n}\), since every fppf cover of the algebraically closed point has a section after choosing a member. Images on \(k\)-points are the \(k\)-points of closed algebraic subgroups. Indeed a constructible subgroup contains an open set dense in its closure, and any translate of this set in the closure meets it. Descending chains of such closed sets stabilize.

Consequently, for \(N_j=H^j(X,W\Omega_X^1)\), Illusie's long exact sequence \cite[II, (5.5.1)]{Illusie1979} gives
\[
 0\longrightarrow\operatorname{coker}(1-F\mid N_{i-2})
 \longrightarrow A_i
 \longrightarrow\ker(1-F\mid N_{i-1})\longrightarrow0,
\]
with zero groups in negative degrees. On \(N_j\) modulo torsion, \(1-F\) is surjective by \cite[II, Lemma~5.3]{Illusie1979}. In fact it is invertible on the quotient by the unit subcrystal, where \(F\) is topologically nilpotent, by summing the powers of \(F\). On the unit subcrystal a basis of fixed vectors reduces the problem to solving \(x-\sigma x=a\) one Witt coordinate at a time. Thus the cokernel is killed by a fixed power of \(p\). The torsion in the kernel is bounded too, so \(A_i\) has bounded torsion. After inverting \(p\), \(A_i[1/p]\) is precisely the \(\Q_p\)-space of \(\varphi=p\) vectors. Over \(k\) algebraically closed these span the whole slope-one summand and a \(\Q_p\)-basis remains independent over \(K\). Indeed that summand has a basis in which \(\varphi=p\sigma\), and \(K^{\sigma=1}=\Q_p\) \cite[II, 3.4 and (5.5.3)--(5.5.4)]{Illusie1979}.

\smallskip
\noindent\emph{From finite coefficients to homology.}
In a note communicated on 7~October 1975 Milne gives the following comparison for \(X\) projective and smooth over \(k\) with \(p>\dim X\) \cite[Theorem~12 and Remarks~13]{Milne1976Flat}. Take the complex of Theorem~\ref{thm:vi4-milne-flat-homology} for \emph{finite} commutative groups. Let \(P_i\) be its homology and \(\mathbb D(P_i)\) the contravariant Dieudonné module of its \(p\)-primary part, formed by direct limit over finite quotients. The comparison is
\[
  \Hom_W\bigl(K/W,\mathbb D(P_i)\bigr)\otimes_W K
       \simeq D^i_{[0,1]}.
\]
Taking the Tate module on the left is essential. The direct limit itself is torsion. Milne refers to Bloch and to his Corollary~6, which uses the mixed category of unipotent and finite groups. We give the passage for finite groups directly. With Illusie's results above it works under the present smooth proper hypotheses.

Use the conventions of \cite[III, §§5--6, pp.~62--69]{Demazure1972Groups}. On a finite \(p\)-group scheme \(G\) over \(k\), the two terms of the module are
\[
 \varinjlim_{n,V}\Hom(G,W_n),\qquad
 \left(\varinjlim_n\Hom(G,\mu_{p^n})\right)\otimes_{\Z_p}W .
\]
They come from the unipotent and multiplicative factors respectively. In the first system \(V\) inserts a zero at the beginning, \(a\in W\) acts at level \(n\) by \(\sigma^{1-n}(a)\), and Frobenius acts on the Witt coordinates. In the second use inclusions and Frobenius \(1\otimes p\sigma\). By the Dieudonné anti-equivalence the functor is exact. It stays exact on pro-objects since one may represent exact sequences by levelwise exact sequences and filtered colimits are exact. Thus its value on homology is obtained by taking cohomology after applying it term by term.

For the multiplicative factor this immediately gives
\((\varinjlim_n B_{i,n})\otimes_{\Z_p}W\), since \(W\) is flat over \(\Z_p\). For the first factor, \(W_n\) itself is not finite. Every map from a profinite group scheme into \(W_n\) through a finite stage lands in a finite subgroup. These subgroups are filtered by inclusion, since sums are finite. Applying the universal coefficient formula at each finite subgroup therefore gives, at fixed \(n\),
\[
 \varinjlim_{G\subset W_n\ {\rm finite}} H^i_{\mathrm{fppf}}(X,G)
         \longrightarrow H^i_{\mathrm{fppf}}(X,W_n).
\]
We claim that this map is an isomorphism.

Use the monic Frobenius polynomial argument of \cite[proof of Proposition~5.1, pp.~1572--1573]{Bhatt2012Annihilating}. There the coefficient group is additive and the aim is to kill a class by a finite cover. Here we vary the coefficient subgroup inside \(W_n\). For \(x\) on the right, the \(W\)-submodules generated by \(x,Fx,\ldots,F^m x\) stabilize by finite length. Hence \(P(F)x=0\) for some
\[
 P(F)=F^d+\sum_{j<d}a_j F^j,\qquad d\ge1,\quad a_j\in W.
\]
This endomorphism of \(W_n\) is finite faithfully flat. In coordinate \(t_\ell\) the equation for a prescribed image is monic of degree \(p^d\), with coefficients depending only on the earlier coordinates and the prescribed image. Indeed, Witt addition is ordinary addition in the last coordinate up to earlier terms, and multiplication by a fixed vector is linear there up to earlier terms. Successive monic equations give freeness of rank \(p^{dn}\). The class lifts to the kernel by the cohomology sequence.

Every finite subgroup is contained in such a kernel. A high Frobenius power kills its infinitesimal part and the finitely many remaining points can be killed successively by the same argument in degree zero over \(k\). Composites remain monic since \(Fa=\sigma(a)F\). If a class from a finite subgroup goes to zero, enlarge the subgroup to \(\ker P\). Its image there comes from an element of \(H^{i-1}(X,W_n)\) by the boundary for \(P\). Choose a second such endomorphism \(Q\) killing that element. The map of short exact sequences from \(P\) to \(QP\), with identity on the source and \(Q\) on the target, kills the boundary in \(H^i(X,\ker QP)\). In degree zero injectivity already follows from the inclusion of sheaves. This proves the claim.

\smallskip
\noindent\emph{The two direct limits.}
Write \(T(C)=\Hom_W(K/W,C)\) for this calculation. A map with kernel and cokernel of bounded \(p\)-power exponent induces an isomorphism on \(T(-)[1/p]\). Indeed, multiplication by a power killing the cokernel lands in the image. Lift there and multiply by a power killing the kernel. This gives a well-defined reverse map whose composites in both orders are the same power of \(p\). For any finite free \(W\)-module \(L\),
\[
 T\bigl(L[1/p]/L\bigr)=\varprojlim_n L/p^nL=L,
\]
by evaluating at \(p^{-n}\bmod W\). The formula respects Frobenius, acting on a homomorphism by \(h\mapsto F\circ h\circ\sigma^{-1}\).

First set \(L=M_i/(p\text{-power torsion})\). From the exact sequence with first arrow \(V^n\) on \(W\mathcal O_X\) and quotient \(W_n\mathcal O_X\) one gets
\[
 0\longrightarrow M_i/V^n M_i
 \longrightarrow H^i(X,W_n\mathcal O_X)
 \longrightarrow M_{i+1}[V^n]\longrightarrow0.
\]
To increase \(n\), use the identity on the source of \(V^n\) and \(V\) on its target. The last terms are killed by a common power of \(p\), since \(F^nV^n=p^n\) and \(M_{i+1}\) has bounded torsion. Replacing \(M_i\) by \(L\) on the left also changes the limit by bounded torsion only. With Demazure's scalar action the map
\[
  L/V^nL\longrightarrow L[1/p]/VL,\qquad
  x\longmapsto V^{1-n}x\bmod VL
\]
is \(W\)-linear, commutes with \(F\), and is injective. Its images exhaust the target since \(V\) is invertible over \(K\) and topologically nilpotent on \(L\). Thus the first rational Tate module is \(M_i\otimes_W K\).

Next keep \(n\) fixed and take the inverse limit in \(m\) of the cohomology sequences for
\[
 0\longrightarrow\mu_{p^m}\longrightarrow\mu_{p^{m+n}}
   \xrightarrow{p^m}\mu_{p^n}\longrightarrow0.
\]
The transitions are \(p,p,1\), in that order. The images stabilize in each term as above, and the maps come from the finite type groups over \(k\). Kernels and images in the exact sequences have the same stabilization property. The limit of the first map on cohomology is multiplication by \(p^n\), giving
\[
 0\longrightarrow A_i/p^nA_i\longrightarrow B_{i,n}
   \longrightarrow A_{i+1}[p^n]\longrightarrow0.
\]
Now increase \(n\) by inclusion of the roots of unity. This uses the identity on \(\mu_{p^m}\) and inclusion on the two other sheaves. Hence the transition on the left is multiplication by \(p\) and that on the right is inclusion. The right terms have bounded exponent. With \(A_i^{\mathrm{tf}}\) the quotient by torsion, the direct limit on the left is \(A_i^{\mathrm{tf}}[1/p]/A_i^{\mathrm{tf}}\). The module \(A_i^{\mathrm{tf}}\) is finite free over \(\Z_p\). Indeed, the sequence for \(1-F\) above embeds it into the fixed points on \(N_{i-1}\) modulo torsion, which are finite free by \cite[II, Lemma~5.11]{Illusie1979}. Tensoring with \(W\) and taking the rational Tate module now gives \(A_i\otimes_{\Z_p} K\). Together the two calculations prove the comparison.

\smallskip
\noindent\emph{A surface where the distinction is visible.}
For an abelian surface of \(p\)-rank one, Illusie's polygons \cite[II, 7.1, pp.~651--652]{Illusie1979} can be read directly from the exterior square. The slopes on \(H^1\) are \(0,\frac12,\frac12,1\). There is one slope zero and its dual one, and the remaining two must agree since a nonintegral slope in lowest terms occurs with multiplicity divisible by its denominator. The pairwise sums on \(H^2\) are
\[
 \tfrac12,\quad\tfrac12,\quad 1,\quad 1,\quad\tfrac32,\quad\tfrac32.
\]
Witt vectors recover the first two dimensions and roots of unity the next two. The last two lie in \(H^1(X,W\Omega_X^1)\otimes_W K\), alongside the slope-one part. Thus the loss already occurs within the column of one-forms, before one reaches the higher forms whose logarithmic parts enter~(D). For an abelian surface of \(p\)-rank zero all four slopes on \(H^1\) are \(\frac12\) and all six on \(H^2\) are one. There is then no rational loss in degree two.

For a smooth proper surface over a discrete valuation ring with perfect residue field of characteristic \(p>2\), smooth relative Picard scheme and formal Brauer group of finite height, Artin and Mazur \cite[IV, Propositions~1.8--1.9, pp.~121--122]{ArtinMazur1977Groups} realize this distinction in their enlarged \(p\)-divisible group. Its connected part is the formal Brauer group. Its étale part comes from the divisible part of the geometric flat cohomology in degree two with coefficients \(\mu_{p^\infty}\). The heights of the connected part and of the whole group count respectively the slopes below one and the slopes at most one on the special fiber. The hypothesis on the height matters here.

The limit on the information obtained in Milne's comparison concerns \emph{finite coefficients from the base field}, in degree \(i\) and up to isogeny. It places no such restriction on arbitrary sheaves on the flat site, or on what products of classes of lower degree may determine.
\section{The questions of the letters and their answers}\label{sec:vi4-breen-answers}

The scans in the following table are those of cote~134-2. The rows with the number 97 are about scan~17 of cote~97.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
40 & The gerbes with a given band form a \(2\)-torsor, with an obstruction in \(H^3\). & The \(2\)-stack is a torsor. Its global \(2\)-groupoid is a pseudo-torsor, nonempty precisely when the \hyperref[vi4-band-cocycle]{obstruction} vanishes. See Proposition~\ref{prop:vi4-band-gerbes}. For a band given over a finite extension by an affine group of finite type, the argument there also gives the test on finite extensions of the ground field in the fppf topology. \\ \addlinespace[0.35em]
40 & Which Picard \(n\)-category belongs to \(R\Hom(M,N)\), or to \(R\Hom(X(M),N)\), truncated in degree \(n\)? & That of the strict Picard \((n-1)\)-stacks, or of all Picard \((n-1)\)-stacks, with the two homotopy sheaves \(\pi_0=M\) and \(\pi_{n-1}=N\): Proposition~\ref{prop:vi4-picard-two-sheaves}. \\ \addlinespace[0.35em]
40--41 & Which truncated complex describes the \((\mathrm{Gr})\)-stacks with given homotopy sheaves? & \(\tau_{\le2}\bigl(R\Gamma(B_G\bmod X,N)[1]\bigr)\): Proposition~\ref{prop:vi4-gr-stacks-given}. \\ \addlinespace[0.35em]
41 & Do Azumaya algebras with Morita arrows satisfy \(2\)-descent? & Precisely when every class in \(H^2(U,\Gm)\) comes from an Azumaya algebra for every \(U\). Proposition~\ref{prop:vi4-azumaya} gives the three invariants and the obstruction for \(\Z^2\). \\ \addlinespace[0.35em]
42 & Are the three base change theorems for \(1\)-stacks in Giraud's book? & Giraud gives the proper and smooth comparisons. For \hyperref[vi4-generic-base]{generic base change} see Raynaud and Orgogozo. Constructibility of the automorphism sheaves alone does not suffice. \\ \addlinespace[0.35em]
42--43 & The natural context of the theorems of Lefschetz type and of base change is that of \(n\)-stacks. & See Theorem~\ref{thm:vi4-devissage-range} for depth and Corollary~\ref{cor:vi4-lefschetz-stacks} for a hyperplane section. The \hyperref[vi4-common-open]{generic comparison} treats a fixed constructible stack with the indicated orders. Raynaud uses \hyperref[vi4-general-hyperplane]{one open for all finite groups} in characteristic zero. \\ \addlinespace[0.35em]
43--45 & The \(n\)-groupoid \(C_n(K)\) of a simplicial set \(K\), its homotopy groups, and the comparison of the localizations. & True by Theorem~\ref{thm:vi4-n-types} (via \hyperlink{viaboundedinput}{bounded expansion}) and the remarks that follow its proof. Surjectivity on \(\pi_{n+1}\) need not hold. Requiring it gives the same localization. \\ \addlinespace[0.35em]
45 & The localization of the category of \(\infty\)-groupoids by the \(\infty\)-equivalences is the homotopy category or possibly a completion of it. & It is the homotopy category by Theorem~\ref{thm:vi4-homotopy-hypothesis} (via \hyperlink{viaboundedinput}{bounded expansion}). \\ \addlinespace[0.35em]
46 & A candidate for the suspension in terms of \(n\)-groupoids. & Raise the dimension of all cells by one: Proposition~\ref{prop:vi4-suspension}. \\ \addlinespace[0.35em]
46 & Loop spaces, complexes of homomorphisms and homotopy fibers of semi-simplicial sets correspond to \(\operatorname{Hom}(x,x)\), to \(\operatorname{Hom}(C,C')\) and to fibered products of \(n\)-groupoids. & True up to homotopy: Proposition~\ref{prop:vi4-suspension}(c) and the text after its proof. \\ \addlinespace[0.35em]
46 & The inverse image of semi-simplicial sheaves should correspond to that of \(n\)-stacks, and the direct image of \(n\)-stacks to a derived functor. Is it \(Lf_*\) or \(Rf_*\)? & It is \(Rf_*\), and both statements are true: Proposition~\ref{prop:vi4-direct-image-stacks}. \\ \addlinespace[0.35em]
47 & A direct description of the cohomology of an \(n\)-groupoid with coefficients in a local system, by means of a simplicial set, its nerve. & Proposition~\ref{prop:vi4-nerve} compares the nerve with realization via \hyperlink{viaboundedinput}{bounded expansion}. In terms of the cells of a basis see Proposition~\ref{prop:vi4-local-coefficients}, in terms of all cells Corollary~\ref{cor:vi4-local-coefficients}. \\ \addlinespace[0.35em]
47 & A topos with the homotopy type of \(K(\pi,n)\), functorial in \(\pi\), which for \(n=1\) is the topos of \(\pi\)-sets. & Presheaves on the category of simplices of \(K(\pi,n)\), or on the category \(\mathcal{K}_n(\pi)\) if one wants \(\pi\)-sets for \(n=1\): Section~\ref{sec:vi4-fiber-functors}. \\ \addlinespace[0.35em]
47--48 & A theory that studies side by side spaces and topoi, simplicial sets and sheaves, \(n\)-categories and \(n\)-stacks, and complexes: ``topological algebra''. & It exists in the language of \(\infty\)-categories and \(\infty\)-topoi: p.~\pageref{sec:vi4-stacks-today}. \\ \addlinespace[0.35em]
49, 55 & Three equivalent criteria for a homotopy equivalence in dimension \(\le n\). & They differ already for spaces. See Theorem~\ref{thm:vi4-criteria}, Correction~\ref{corr:vi4-letter-criteria} and the \hyperref[vi4-finite-tests]{tests on topoi}. \\ \addlinespace[0.35em]
51, 69 & \(\Pi_n(X)\) is the \(n\)-category of fiber functors on the \((n-1)\)-local systems. & For groupoid values on a topos locally of constant shape see Corollary~\ref{cor:vi4-recover-fundamental}. Compare Toën and Toën--Vezzosi for CW complexes. \\ \addlinespace[0.35em]
51 & A classifying topos for a \(2\)-groupoid, with a universal property for \(1\)-truncated maps. & Does not exist if \(\pi_2\ne0\): Proposition~\ref{prop:vi4-no-1-topos}. \\ \addlinespace[0.35em]
51--52 & Does \(\Pi_2\) commute with amalgamated sums? & It can fail for \hyperref[vi4-topos-sum]{ordinary topoi}. For subcomplexes it holds in all degrees (Corollary~\ref{cor:vi4-van-kampen}). For closed covers see Theorem~\ref{thm:vi4-closed-gluing} and Remark~\ref{rem:vi4-earring}. \\ \addlinespace[0.35em]
54 & \(H^{n+2}(X,F)\) exists only if \(F\) is a strict Picard \(n\)-stack. & For \(n\ge1\) it is enough that \(F\) is braided: Proposition~\ref{prop:vi4-deloopings}. \\ \addlinespace[0.35em]
54 & Describe the canonical arrow between \(H^{n+1}(X,F)\) and \(H^{n+1}(\Pi_{n+1}(X),F)\), for a locally constant \((\mathrm{Gr})\)-\(n\)-stack \(F\). & It is the inverse image along \(X\to\Pi_{n+1}(X)\). It is bijective, because the fibers of this map are \((n+1)\)-connected and \(BF\) is an \((n+1)\)-stack. \\ \addlinespace[0.35em]
55 & The construction of cohomology by stacks is close to calculations in the style of \v{C}ech, with hypercoverings. & It is. One step in the passage from a presheaf to the stack is one choice of coverings, and what a hypercovering of type~\(r\) gives is there after \(r+1\) steps: Propositions~\ref{prop:vi4-plus-steps} and~\ref{prop:vi4-hypercoverings-steps}. \\ \addlinespace[0.35em]
55--56 & Can the theory of stacks be written without semi-simplicial algebra? Then there would be three distinct constructions of the cohomology of a topos. & Homotopy type theory is such a language. The passage from presheaves to stacks needs only coverings: Section~\ref{sec:vi4-three-constructions}, Proposition~\ref{prop:vi4-plus-steps}. \\ \addlinespace[0.35em]
57, note~25 & Axioms for \(n\)-categories, with a theorem of existence and uniqueness. & There are such theorems for the theory of \((\infty,n)\)-categories (Toën; Barwick and Schommer-Pries): Section~\ref{sec:vi4-other-models}. \\ \addlinespace[0.35em]
59 & The structures on the noncommutative chain complex of a group in \(n\)-groupoids. & Operations, and pairings \(L_p\times L_q\to L_n\) (Conduché; Carrasco and Cegarra): Section~\ref{sec:vi4-noncommutative-complexes}. \\ \addlinespace[0.35em]
59--60 & The six operations exist in the crystalline context, for modules with Hodge structures and for motives. & True: Section~\ref{sec:vi4-duality-program}. \\ \addlinespace[0.35em]
61 & Autoduality of the Jacobian of a relative curve, in the sense of derived categories (Artin and Mazur). & For smooth projective curves over any base there is the universal coefficient formula of Deligne; for compactified Jacobians the theorems of Esteves, Gagné and Kleiman and of Arinkin: Section~\ref{sec:vi4-duality-program}. For the component pairing in the report on scan~61, see the Jacobian with radical of order \(p\) in part~(E). \\ \addlinespace[0.35em]
61--62 & A complex \(J_*(X)\) of generalized Jacobians for the fppf topology, with \(H^i(X,G)=\mathbb{E}\mathrm{xt}^i(J_*(X),G)\) for all~\(i\). & Milne obtains the formula for schemes of finite type over a field (Theorem~\ref{thm:vi4-milne-flat-homology}). Toën constructs the local terms for smooth schemes over a perfect field with the coefficient restrictions of Section~\ref{sec:vi4-duality-program}. \\ \addlinespace[0.35em]
62 & For the fppf topology the complex stops in degree \(2n\), where \(n=\dim X\), and its components are perhaps of dimension \(0\) above~\(n\). & For separated \(X\) of finite type over an algebraically closed field of any characteristic, one can take a projective complex ending at \(2n\) if \(n\ge1\). In a possibly nonprojective representative the terms above \(n\) are profinite of multiplicative type with zero differentials. See Proposition~\ref{prop:vi4-flat-homology-length} and the case \(n=0\) following it. For Milne's complex see the \hyperlink{viaflatextension}{field extension test}. Finite separable extensions work, whereas a transcendental extension already changes the universal map in degree zero for nonempty \(X\). \\ \addlinespace[0.35em]
63 & For coefficients of \(p\)-torsion and \(d>1\) one does not know by what to replace \(\mu_n^{\otimes d}\). & Use \(W_m\Omega^d_{\log}[-d]\) on the étale site. Section~\ref{sec:vi4-duality-program} gives Milne's two trace degrees and computes the limit over the missing point of the affine line. \\ \addlinespace[0.35em]
63--66 & Duality for a smooth curve, with finite flat coefficients of any order; compact supports are defined with formal completions. & Theorem~\ref{thm:vi4-curve-duality} (Artin and Milne, Suzuki). Example~\ref{ex:vi4-curve-affine-line} explains the direct limit on an open curve. Example~\ref{ex:vi4-curve-three-groups} distinguishes the two degree sums \(2\) and \(3\). The calculation for \(\alpha_p\) follows \eqref{eq:vi4-arithmetic-duality}. \\ \addlinespace[0.35em]
65 & Over a finite field Lang's trick gives the duality formula of arithmetic class field theory. & Proposition~\ref{prop:vi4-lang-duality} gives the extra degree. For open curves see Milne and the proof by Demarche and Harari. The example at infinity computes the compact group and its continuous characters. \\ \addlinespace[0.35em]
66--67 & Local class field theory as a duality, also in unequal characteristics; a formula for abelian varieties; the conjecture on Néron models. & For finite commutative groups see Theorem~\ref{thm:vi4-local-duality} and Suzuki's general equal-characteristic result immediately after it. The integral duality of Bester enters the localization argument. For abelian varieties Shafarevich's formula over an algebraically closed residue field and the component pairing come from two degrees of the local theorem. See part~(E) for the calculation at invertible torsion, Suzuki's descent in positive residue characteristic and the Jacobian example of Bosch and Lorenzini over an imperfect residue field. The component pairing is perfect for perfect residue fields. For the question about degenerate fibers in~(D), see the \hyperlink{viaglobalabelian}{global triangle and the example with two elliptic curves}. \\ \addlinespace[0.35em]
68 & How much of crystalline cohomology comes from flat cohomology? & Slopes in \([0,1]\) for Milne's finite coefficients, up to isogeny, for smooth proper \(X\) over an algebraically closed field. See the \hyperlink{viaflatslopes}{comparison and the abelian surface} in Section~\ref{sec:vi4-duality-program}. \\ \addlinespace[0.35em]
69 & Spaces up to \(n\)-homotopy, \(n\)-groupoids and \(n\)-Galois categories determine each other. & For locally contractible spaces and groupoid values see Corollaries~\ref{cor:vi4-recover-fundamental} and~\ref{cor:vi4-galois-duality}. A characterization of the \(n\)-Galois categories: Theorem~\ref{thm:vi4-n-galois}. \\ \addlinespace[0.35em]
70 & For the étale topos of a scheme one has instead a pro-\(n\)-groupoid and an ind-\(n\)-category. & For \(n=1\) use local connectedness. At every height Hoyois allows finitely many components and finite homotopy groups in each fiber. See Counterexample~\ref{ce:vi4-not-ind-galois} for unrestricted values. \\ \addlinespace[0.35em]
71 & An excellent scheme has arbitrarily fine equisingular stratifications, for which the constructible sheaves are stable under the usual operations. & True for complex varieties (Whitney, Thom, Mather, Verdier). In characteristic \(p\) it is false already for the plane: Proposition~\ref{prop:vi4-no-equisingular-partition}. \\ \addlinespace[0.35em]
71--75 & Constructible stacks on a space with two strata are described by a diagram of homotopy types, and so are the six operations. & True: Theorem~\ref{thm:vi4-two-strata}, Propositions~\ref{prop:vi4-six-operations} and~\ref{prop:vi4-two-strata-duality}, and for maps between such spaces Remark~\ref{rem:vi4-maps-of-stratified-spaces}. \\ \addlinespace[0.35em]
74--75 & A compact tame space with an equisingular stratification is glued from a finite diagram of manifolds with boundary. & True, with manifolds with corners (Ayala, Francis and Tanaka; Nocera and Volpe): Section~\ref{sec:vi4-two-strata}. \\ \addlinespace[0.35em]
76 & A ``fine homotopy type'' of a scheme. & Barwick, Glasman and Haine recover constructible sheaves with \(\pi\)-finite stalks by exodromy. Inverting arrows recovers the protruncated shape. For the profinite type in characteristic \(p\), see also Achinger's affine cover and the example of the two-sphere in Section~\ref{sec:vi4-two-strata}. \\ \addlinespace[0.35em]
76 & The homotopy types of which the fine homotopy type is made up are finite polyhedra, away from the characteristic. & In characteristic zero, yes for the two strata and their link. A smooth proper lift gives the single type away from \(p\) by comparison with the characteristic zero fiber. The converse fails (Achinger and Zdanowicz). In general, no even for a simply connected rational smooth projective variety (Hu and Zhang, Theorem~\ref{thm:vi4-no-finite-type}). For the effect of allowing order \(p\) see the open surfaces at the end of Section~\ref{sec:vi4-two-strata}. \\ \addlinespace[0.35em]
77 & The constructible \(n\)-stacks, for all \(n\), determine the diagram of homotopy types. & True: Section~\ref{sec:vi4-two-strata}. \\ \addlinespace[0.35em]
77 & Does the derived category of complexes with locally constant cohomology, with \(\otimes\) and \(R\mathrm{Hom}\), determine the homotopy type? & No, not even for finite simply connected complexes: Theorem~\ref{thm:vi4-linear-counterexample}. \\ \addlinespace[0.35em]
78 & What is the Bloch--Quillen formula that Breen has mentioned? & Probably \(H^p_{\mathrm{Zar}}(X,\mathcal K_p)\simeq\mathrm{CH}^p(X)\) for \(X\) regular, separated and of finite type over a field. See the \hyperlink{viabreenlastquestion}{calculation after the table} and compare scans~144 and~185. \\ \addlinespace[0.35em]
97, 17 & Does the triangulated category \(C(X,A)\) determine the components, fundamental groups and cohomology with twisted coefficients? & For \(A=\Z\) one recovers the number of components when it is finite. With the tensor product one recovers finite coverings and hence the profinite fundamental groups, and computes \(H^i(X,L)=\Hom(\Z,L[i])\) for local systems of finite type. See Correction~\ref{corr:vi4-category-and-group} and Proposition~\ref{prop:vi4-components-and-coverings}. \\ \addlinespace[0.35em]
97, 17 & Does pullback along \(X\to Y\) detect homotopy equivalences? & For connected CW complexes, yes with all integral local systems. With stalks of finite type and finitely many cells in each dimension, it detects equivalences on profinite completions. See Theorem~\ref{thm:vi4-detection-by-category} and Correction~\ref{corr:vi4-category-and-equivalences}. \\ \addlinespace[0.35em]
97, 17 & Does \(C(X,\Z)\) determine \(X\)? Does every exact functor \(C(Y,\Z)\to C(X,\Z)\) come from a unique map \(X\to Y\)? & No, not even for finite simply connected complexes and with the tensor product: Theorem~\ref{thm:vi4-linear-counterexample}, Proposition~\ref{prop:vi4-functors-and-maps}. \\ \addlinespace[0.35em]
119 & Brown's comment. Must each component of the classifying space of a crossed complex be fibered over a space \(K(\pi,1)\) with a product of Eilenberg--MacLane spaces as fiber? & Yes, as a necessary condition on each component. For simply connected types it also suffices. See Proposition~\ref{prop:vi4-strict} and Section~\ref{sec:vi4-other-models}. \\
\end{longtable}
}

\smallskip
\noindent\hypertarget{viabreenlastquestion}{\emph{The last question of the July letter.}}
Grothendieck asks for a formula without writing it down. For the names Bloch and Quillen compare the three copies discussed in Section~\ref{sec:vi4-breen-letters} \cite[scans~78, 144, 185]{GrothCote134-2}. A \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/II/136/\#s370}{separate note} \cite[scan~370]{GrothCote136} has a formula relating the cohomology of a \(K\)-sheaf to cycles modulo rational equivalence. Neither text explicitly identifies this formula with Breen's allusion. The reading of the three rows by Codex (OpenAI GPT-6.3 Astra, Ultra) for Tome~II.A explains how the formula arises.

Let \(X\) be a regular separated scheme of finite type over a field. Separatedness is a standing convention of Quillen's \S7 \cite[p.~124]{Quillen1973}. Write \(X^{(a)}\) for the points of codimension \(a\), \(i_x\) for the map from the spectrum of the residue field \(\kappa(x)\) to \(X\), and \(\mathcal K_p\) for the Zariski sheaf associated to the \(K_p\) of vector bundles on open sets. By Quillen's proof of Gersten's conjecture in this case \cite[\S7, 5.6, 5.8 and Theorem~5.11]{Quillen1973}, \(\mathcal K_p\) has a flasque resolution with term
\[
  \bigoplus_{x\in X^{(a)}}(i_x)_*K_{p-a}(\kappa(x))
           \qquad(0\le a\le p)
\]
in degree \(a\). Indeed, over a regular local ring here every finite module has a finite free resolution. Thus at a stalk we can pass by resolution from vector bundles to coherent modules \cite[\S4, Theorem~3 and Corollary~1]{Quillen1973}. Their filtration by codimension of support gives localization sequences. The inclusions from the next step induce zero on \(K\)-groups by Theorem~5.11, so the sequences splice to an exact row. D\'evissage gives the residue fields. On each open only finitely many components of a section are nonzero since the opens are quasi-compact, and a section extends to a larger open by giving the new components value zero.

For \(p\ge1\) take the last two terms on global sections. The determinant and dimension identify the map with
\[
 \bigoplus_{y\in X^{(p-1)}}\kappa(y)^\times
     \xrightarrow{\ \operatorname{div}\ }
 \bigoplus_{x\in X^{(p)}}\Z .
\]
In fact, for \(x\) on the reduced closure of \(y\), write \(D\) for the local ring there at \(x\). Closed pushforward from the closure raises codimension by \(p-1\). By naturality of localization we can therefore compute the component at \(x\) on the one-dimensional local domain \(D\). With the sign for which a uniformizer in a discrete valuation ring has boundary \(1\), the component on \(a/b\) is
\(\ell_D(D/aD)-\ell_D(D/bD)\), where \(a,b\) are nonzero elements of \(D\). This is Quillen's boundary calculation \cite[\S7, 5.14--5.16]{Quillen1973}. It applies even when the closure is singular. The image is generated by principal divisors on the closures of the points of codimension \(p-1\). These generate rational equivalence. Taking the cokernel gives
\[
              H^p_{\mathrm{Zar}}(X,\mathcal K_p)
                     \simeq\mathrm{CH}^p(X).
\]
In degree zero both sides are free on the generic points. Quillen credits Spencer Bloch with cases of \(p=2\) immediately after \href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Quillen-Higher-I.pdf#page=53}{Theorem~5.19} \cite[p.~137]{Quillen1973}.

The dates explain why the same proceedings present exactness as a conjecture and prove it in the case used here. In his account dated December 1972 Bloch takes \(X\) Noetherian, regular and quasi-projective. His \(K_p^q(X)\) is \(H^q_{\mathrm{Zar}}(X,\mathcal K_p)\). Exactness of the row of sheaves appears as Gersten's conjecture~(1.5) \cite[pp.~259--260]{Bloch1973Seattle}. Given this resolution, there is still a question about the last map. Which equivalence relation on cycles does its image give? On \href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/bass-seattle.pdf#page=266}{p.~261} Bloch reports having checked the identification with rational equivalence for \(p=2\). He introduces smooth projective varieties over an algebraically closed field only in the following paragraph. Quillen dates his results in \S7 to January and February 1973 \cite[p.~87]{Quillen1973}. His Theorem~5.11 supplies the local exactness for the finite type schemes over a field considered above.

Codex (OpenAI GPT-6.3 Astra, Ultra) distinguishes two titles. Quillen's bibliography \cite[p.~146]{Quillen1973} places \emph{\(K_2\) and algebraic cycles} in these proceedings. Bloch lists it there as a preprint \cite[p.~265, reference~1]{Bloch1973Seattle}. His account on pp.~259--265 is \emph{Algebraic \(K\)-theory and algebraic geometry}. The \href{https://annals.math.princeton.edu/1974/99-2/p05}{article under the first title} appeared in the \emph{Annals of Mathematics} in 1974 \cite{Bloch1974Cycles}.

At the foot of scan~370 the denominator reads \(H^0(\qquad)\). To read the quotient as above, one must take the \emph{image} of the preceding group of sections. A constant other than \(0\) or \(1\) on a curve, when there is one, already gives a nontrivial element of the kernel. The sum over closed points written there applies in top codimension on each component. For instance, on a surface a curve contributes a generator for \(p=1\), whereas its rational functions supply relations among closed points for \(p=2\). For the lengths take the example of Codex for Tome~II.A. On the plane cubic \(V^2W=U^3\) consider the function \(V/U\). At the cusp in the chart \(W=1\), setting \(V=0\) leaves \(U^3=0\), while setting \(U=0\) leaves \(V^2=0\). The lengths are three and two, so the coefficient is \(3-2=1\). At infinity \(V=1\), hence \(W=U^3\) and the function is \(1/U\), with coefficient \(-1\). It is a unit elsewhere. Thus the two points give the same class in \(\mathrm{CH}^2(\mathbf P^2)\).

Two themes of the letters lead on. Chapters~\ref{ch:vi4-abelianization} to~\ref{ch:vi4-linearization} take up the linear description of homotopy types. That a homotopy type can be represented by a topos of presheaves, on simplices for instance, is the germ of the theory of test categories, to which we now turn.

%% file: 06_test_categories.tex
\chapter{Test categories}\label{ch:vi4-test-categories}

\section{The question}\label{sec:vi4-tc-question}

In March 1983 Grothendieck turned from stacks to a question that seemed to him preliminary: which algebraic structures can serve as models for homotopy types? Simplicial sets are the usual choice, cubical sets another. He looks for the common reason, and he finds it in a property of the small category
\(\Delta\) or \(\square\) on which these objects are presheaves. The second chapter of \emph{Pursuing Stacks} \cite[cote~134-3]{GrothCote134-3} is the search for this property. It ends with the definition of the \emph{test categories}. The beginning and the end of the third chapter
\cite[cote~134-4, scans~2--11 and~85--101]{GrothCote134-4} return to them. The question was meant as a digression from stacks, but, as a later note says, the whole first volume was spent on it \cite[note~(10) on scan~91]{GrothCote134-3}. The two subjects meet in Theorem~\ref{thm:vi4-contractible-test}: the coherators of the letter to Quillen are strict test categories. The proof uses OpenAI's \hyperlink{viaboundedinput}{bounded expansion} theorem \cite[Theorem~1.1]{OpenAI2026HH} through the category of elements.

The starting point is the following. For a small category \(A\) let \(\PSh(A)\) be the category of presheaves of sets on \(A\), which Grothendieck writes \(A^\wedge\). A presheaf \(F\) has a category of elements \(A/F\), whose objects are the pairs \((a,x)\) with \(a\in A\) and \(x\in F(a)\), and a small category has a homotopy type, that of its nerve. So
\begin{equation}\label{eq:vi4-iA}
  i_A\colon\PSh(A)\longrightarrow\Cat,\qquad F\longmapsto A/F,
\end{equation}
attaches a homotopy type to every presheaf on \(A\). Let \(W_A\) be the set of the morphisms of \(\PSh(A)\) that \(i_A\) transforms into weak equivalences. When is \(\PSh(A)\), with \(W_A\), a model for the homotopy types? The functor \(i_A\) has the right adjoint
\begin{equation}\label{eq:vi4-iA-star}
  i_A^*\colon\Cat\longrightarrow\PSh(A),\qquad i_A^*(C)=\bigl(a\longmapsto\Hom(A/a,C)\bigr),
\end{equation}
which he also writes \(j_A\), and the conditions that he finds say that \(i_A^*\) is a good inverse of \(i_A\) up to weak equivalence.

\subsection*{What was known}

The theory of Grothendieck was worked out and published by Maltsiniotis \cite{Malt2005Book} and Cisinski \cite{Cisinski2006}. The first of these books gives complete proofs of the results on test categories and test functors in the generality that Grothendieck had reached in his third chapter, for an arbitrary ``basic localizer'', which
is the subject of our Chapter~\ref{ch:vi4-localizers}. The second book proves his conjectures on closed model structures and on localizers. An augmented version of the first book \cite{Malt2012Augmented}, \cite{Malt2020} contains further examples, among them a monoid that is a strict test category, and an ordered set that is a weak test category, which answers a question of the second chapter. In the present chapter weak equivalences are the usual ones. We give the proofs of the main criteria, because they are short, and then we turn to the questions that the manuscript leaves open. After each statement we say where it comes from.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The inspiring assumption.} Grothendieck assumes that the homotopy category \(\Hot\) of spaces has, up to isomorphism, no equivalence with itself besides the identity, and that the identity functor has no automorphism besides the identity. He does not set out to prove this. We prove it
(Theorem~\ref{thm:vi4-inspiring}), by means of the theorem of Kan and Thurston and of a similar statement on groups, part of which is due to Szymik. So every category of models for homotopy types is related to \(\Hot\) in one way only. The question whether the identity functor of \(\Hot\) has other endomorphisms, which he asks in passing, has the answer that there is exactly one other. Later he presumes that also every functor from \(\Hot\) to itself that transforms each object into an isomorphic one is isomorphic to the identity. This is true as well (Theorem~\ref{thm:vi4-objectwise}).
\item \emph{Total asphericity} (Section~\ref{sec:vi4-dichotomy}). A small category in whose category of presheaves the products of representable presheaves are aspheric is either a strict test category or cofiltered (Theorem~\ref{thm:vi4-dichotomy}). It follows that his theorem on strict test categories is
true in the form in which he first wrote it. He later doubted it, on two occasions.
\item \emph{Topoi} (Section~\ref{sec:vi4-weak-topos}). Let a topos be generated by a small full subcategory \(A\) of aspheric objects. Then \(A\) is a weak test category if and only if all injective objects of the topos are aspheric (Theorem~\ref{thm:vi4-weak-intrinsic}). So the choice of \(A\) does not matter, and a topos with this property is a model for the homotopy types. In particular, whether \(A\) is a weak test category depends only on the topos \(\PSh(A)\). This was not clear to Grothendieck, and he expected that one would need a generating subcategory for the definition.
\item \emph{Ordered sets and topological spaces} (Section~\ref{sec:vi4-ordered}). The functions with values in \(\{0,1\}\) that are defined on finite sets of natural numbers, ordered by extension, form a test category (Corollary~\ref{cor:vi4-ordered-test}). The finite non-empty subsets of an infinite set form a weak test category (Proposition~\ref{prop:vi4-finite-subsets}); for a countable set this was proved by Maltsiniotis. These ordered sets answer two questions of Grothendieck. He also asks for which topological spaces the sheaves of sets are a model for the homotopy types. For metrizable spaces of finite covering dimension they never are, but for the Hilbert cube they are (Proposition~\ref{prop:vi4-manifolds}, Theorem~\ref{thm:vi4-infinite-dimension}).
\item \emph{Test functors} (Section~\ref{sec:vi4-test-functors}). We give a weak test functor on a test category that is not a test functor (Counterexample~\ref{ce:vi4-weak-test-functor}), and a category \(A\) for which \(i_A\) induces an equivalence between the localizations although \(A\) is not a weak test
category (Counterexample~\ref{ce:vi4-pseudo-test}). He had asked whether such things exist, and the second question is also asked by Guetta \cite{Guetta2025}.
\item \emph{Topologies, and several structures on one category} (Section~\ref{sec:vi4-topologies}). A topology on a category \(M\) attaches homotopy types to the objects of~\(M\). Grothendieck asks to what extent the topology can be recovered from this functor, and whether there is a distinguished one. We answer both questions (Theorem~\ref{thm:vi4-hot-equivalence}, Proposition~\ref{prop:vi4-finest-topology}). He also asks whether a category can be a modelizer in more than one way. The category of simplicial sets is one in infinitely many ways (Theorem~\ref{thm:vi4-many-structures}).
\item \emph{Algebraic structures} (Section~\ref{sec:vi4-algebraic-structures}). At the beginning of the manuscript he asks for a characterization, in terms of universal algebra, of the algebraic structures that can serve as models. For sets with operations that satisfy no axioms the answer is that one needs an operation with at least two arguments, or two operations with one argument (Theorem~\ref{thm:vi4-alg-operations}). We also treat finite systems of sets and maps (Theorem~\ref{thm:vi4-alg-systems}) and semigroups.
\item \emph{Hemispherical complexes.} The presheaves on the category of hemispheres, which he counts among the three most beautiful test categories, do not model all homotopy types, as Cisinski observed. For the wedge of spheres description see Henry \cite{Henry2022Globes} and the proof with degeneracies below (Theorem~\ref{thm:vi4-hemispheres}).
\end{enumerate}
Section~\ref{sec:vi4-tc-answers} contains a table of his questions with the answers.
\section{Homotopy types of small categories and of presheaves}\label{sec:vi4-tc-types}

\subsection*{Weak equivalences in \texorpdfstring{\(\Cat\)}{Cat}}

As in the preceding chapter a \emph{space} is an object of the \(\infty\)-category \(\cS\) of homotopy types, and \(\Hot\) is the homotopy category of \(\cS\). For a small category \(C\) let \(|C|\in\cS\) be the homotopy type of its nerve. We have \(|C^{\op}|=|C|\) and \(|C\times D|=|C|\times|D|\). A natural transformation between two functors
\(f,g\colon C\to D\) is a functor \([1]\times C\to D\), where \([1]\) is the ordered set \(\{0<1\}\), so \(|f|\) and \(|g|\) are homotopic. In particular a functor that has an adjoint induces an equivalence of homotopy types, and \(|C|\) is contractible if \(C\) has a final or an initial object.

A functor \(f\) is a \emph{weak equivalence} if \(|f|\) is an equivalence. The category \(C\) is \emph{aspheric} if \(|C|\) is contractible. A functor \(f\colon C\to D\) is \emph{aspheric} if for every object \(d\) of \(D\) the category \(C/d\) is aspheric, whose objects are the pairs \((c,f(c)\to d)\). The localization of \(\Cat\) at the weak equivalences is \(\Hot\):
the functors nerve and \(K\mapsto\Delta/K\) induce inverse equivalences between the localizations of \(\Cat\) and of the category of simplicial sets \cite{FritschLatch1981}, \cite{Thomason1980}. In note~(7) (cote~134-3, scan~91) Grothendieck recalls that he had introduced the nerve in his Bourbaki lecture on quotient preschemes, where it had nothing to do with topology. He shows there that the nerve is fully faithful, and he characterizes the nerves among all simplicial sets by the condition that they send certain amalgamated sums of simplices to fiber products \cite[Proposition~4.1]{GrothendieckFGA212}.

A \emph{presheaf} is a presheaf of sets unless we say otherwise. A presheaf \(F\) on \(A\) is \emph{aspheric} if the category \(A/F\) is aspheric. A morphism \(F\to G\) of presheaves on \(A\) is a \emph{weak equivalence} if \(A/F\to A/G\) is one, and it is \emph{aspheric} if \(A/F\to A/G\) is aspheric. This means that for all \(a\in A\) and \(x\in G(a)\) the presheaf \(F\times_Ga\)
is aspheric. The final presheaf is denoted by \(e_A\) or \(e\), so that \(A/e=A\). A presheaf \(F\) is therefore aspheric over \(e\) if and only if \(F\times a\) is aspheric for every \(a\in A\); here, as always, we write \(a\) for the presheaf that it represents.

\begin{proposition}\label{prop:vi4-elements}
Let \(A\) be a small category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every presheaf \(F\) on \(A\) one has \(|A/F|\simeq\colim_{A^{\op}}F\) in \(\cS\), functorially in \(F\). In particular the functor \(F\mapsto|A/F|\) commutes with sums, and it transforms an amalgamated sum \(F'\amalg_FF''\) into an amalgamated sum in \(\cS\) if \(F\to F'\) is a monomorphism.
\item An aspheric functor is a weak equivalence. More generally let \(f\colon C\to C'\) be a functor over a category \(D\) such that \(C/d\to C'/d\) is a weak equivalence for every object \(d\) of \(D\). Then \(f\) is a weak equivalence.
\item Let \(u\colon A\to B\) be an aspheric functor between small categories and \(G\) a presheaf on \(B\). Then \(A/u^*G\to B/G\) is aspheric. So \(|A/u^*G|\simeq|B/G|\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[Theorem~A]{Quillen1973}; \citet{Thomason1979}; \citet[Section~2.1.2 and Corollary~3.3.4.6]{LurieHTT}; \citet[Section~1.2]{Malt2005Book}.}

\begin{proof}
(a) The projection \((A/F)^{\op}\to A^{\op}\) is the left fibration classified by \(F\), so the colimit of \(F\) is the homotopy type of its source. The presheaves of spaces on \(A\) form an \(\infty\)-category in which colimits are computed objectwise, and the functor \(\colim_{A^{\op}}\) commutes with colimits. A sum of sets is a sum in \(\cS\), and an amalgamated sum of sets along an injective map is
an amalgamated sum in \(\cS\).

(b) The homotopy type of \(C\) is the colimit of the functor \(d\mapsto|C/d|\) from \(D\) to \(\cS\), and similarly for \(C'\). The first assertion is the case \(C'=D\), because \(D/d\) has a final object.

(c) For \((b,x)\in B/G\) the category \((A/u^*G)/(b,x)\) is isomorphic to \(A/b\).
\end{proof}

Part~(b) is the \emph{asphericity criterion} that Grothendieck uses all the time \cite[scans~37--38]{GrothCote134-3}.

\subsection*{The homotopy type of the topos}

Chapter~\ref{ch:vi4-letters-to-breen} attached homotopy types to topoi. The two points of view agree. The stacks on the topos \(\PSh(A)\) are the presheaves of spaces on \(A\), since \(\PSh(A)\) is the category of sheaves for the trivial topology of \(A\). So for a space \(K\) the space of sections of the constant stack \(K\) on this topos is
\[
  \lim_{A^{\op}}K=\Map_{\cS}(|A|,K).
\]
In this sense \(\PSh(A)\) has the homotopy type \(|A|\). For a presheaf \(F\) on \(A\) the induced topos \(\PSh(A)_{/F}\) is equivalent to \(\PSh(A/F)\), and its homotopy type is \(|A/F|\). Therefore the weak equivalences of \(\PSh(A)\) are determined by the topos: \(F\to G\) is a weak equivalence if and only if the morphism of the induced topoi is an equivalence of homotopy types. In
particular it has an intrinsic meaning in the topos that an object \(F\) is aspheric \cite[scan~52]{GrothCote134-3}. For Grothendieck this is the reason to work with small categories and topoi rather than with simplicial sets.

\subsection*{Strict \texorpdfstring{\(n\)}{n}-categories}

On scan~9 of cote~134-3 Grothendieck expects that for every \(n\ge1\) the \(n\)-categories, like the \(1\)-categories, are models for all homotopy types. For strict \(n\)-categories this is true, also for \(n=\infty\): the nerve of Street induces an equivalence between the localization of the category of strict \(n\)-categories by the weak equivalences and~\(\Hot\) \cite[Theorem~5.6]{Gagna2018}. For \(n=2\) this is due to Chiche \cite{Chiche2015}. Ara and Maltsiniotis asked whether these weak equivalences belong to a model structure like that of Thomason on \(\Cat\), and they constructed one for \(n=2\) \cite[Introduction]{AraMaltsiniotis2014}. OpenAI gives a proper combinatorial model structure for all these \(n\), including \(n=\infty\), in the preprint \cite[Theorem~1.1, p.~2]{OpenAI2026Thomason}. The Street nerve detects weak equivalences. To detect fibrations one applies \(\mathrm{Ex}^2\) to that nerve. It is essential here that the arrows need not be invertible. Among the strict \(\infty\)-groupoids most homotopy types do not occur (Proposition~\ref{prop:vi4-strict}).

\subsection*{Two mistakes that he corrects himself}

On scan~8 of cote~134-3 he states that for a simplicial set \(K\), with the category \(c(K)\) that is the left adjoint of the nerve, the morphism from \(K\) to the nerve of \(c(K)\) is a weak equivalence. The category \(c(K)\) depends only on the \(2\)-skeleton of \(K\). So for the boundary \(\partial\Delta^3\) of a simplex of
dimension~\(3\), which has the homotopy type of a sphere, \(c(\partial\Delta^3)=c(\Delta^3)=[3]\) is aspheric. He notices this on scans~22--24, see also his note~(8). It is the reason why one has to use the category of simplices \(\Delta/K\) and not \(c(K)\).

On scan~45 he supposes that finite direct and inverse limits exist in \(\Hot\). This is withdrawn in the note~(35) on scan~94, where he says that only finite products and arbitrary sums exist. One should add that infinite products exist too: a product of Kan complexes is their product in \(\Hot\). Three simple diagrams that have no direct or no inverse limit are in Proposition~\ref{prop:vi5-no-limits-in-hot}.
\section{Modelizers and the inspiring assumption}\label{sec:vi4-modelizers}

\subsection*{Modelizers}

A \emph{modelizer} is a category \(M\) with a set \(W\) of arrows, the \emph{weak equivalences}, such that \(W\) is the set of all arrows that become invertible in \(W^{-1}M\), and such that \(W^{-1}M\) is equivalent to \(\Hot\) \cite[scan~32]{GrothCote134-3}. A functor \(f\colon M\to M'\) between modelizers is
\emph{model preserving} if \(W=f^{-1}(W')\) and if the functor \(W^{-1}M\to W'^{-1}M'\) induced by \(f\) is an equivalence \cite[scan~73]{GrothCote134-3}. The category \(\Cat\) with the weak equivalences of Section~\ref{sec:vi4-tc-types} is a modelizer.

The definition contains an equivalence \(W^{-1}M\simeq\Hot\) that is not part of the data. How many are there? Two of them differ by an equivalence of \(\Hot\) with itself. Grothendieck's \emph{assumption} in \cite[scan~31]{GrothCote134-3} is that between any two autoequivalences of \(\Hot\) there is exactly one natural isomorphism. He also considers the stronger assertion that every natural transformation between them is this isomorphism.
He adds that it might be well known to the experts, that it looks plausible, and that he does not set out to prove it. Later he calls it the ``inspiring assumption''. If one replaces \(\Hot\) by a richer object, the statement is easy, since \(\cS\) is generated by the point under colimits: see \cite[Theorem~5.2.1 and Corollary~5.2.2]{ToenVezzosi2002} for Segal
categories and \cite[3.27]{Cisinski2008} for derivators. For the category \(\Hot\) itself this argument is not available, because colimits in \(\cS\) cannot be described in \(\Hot\). The nLab records the original question as open \cite{nLabHypothese}. GPT-6 Astra (ChatGPT Pro mode) proved both parts in Tome~VI.B \cite[Theorem~26.30 and Corollary~26.38]{TomeVIB}.

The question itself is older. Freyd proposed in 1964 to determine for a given category the group of its self-equivalences up to isomorphism. He found that it is trivial for the categories of sets, of groups, of abelian groups and of topological spaces. For the category of small categories it has order two, because one can pass to the opposite category \cite[Exercises~1-B to~1-G, pp.~28--33, with the foreword on Exercise~1-D]{Freyd1964}.

For a space \(X\) let \(c_X\colon X\to X\) be the composite of \(X\to\pi_0(X)\) and of a map \(\pi_0(X)\to X\) that sends each component to a point of this component. Its homotopy class does not depend on the choice of the points, and for every map \(f\colon X\to Y\) we have \(fc_X=c_Yf\) in \(\Hot\). So \(c\) is an endomorphism of the identity functor of
\(\Hot\). We have \(c^2=c\), and \(c\ne1\) because \(c_{S^1}\) is constant. Brandenburg asked in 2022 on MathOverflow what all the endomorphisms of the identity functor of the homotopy category are, that is, what its center is. Krause gave \(c\) in reply, and showed that an endomorphism has degree \(0\) or \(1\) on the circle and is then determined on all spheres; the rest was
left open \cite{MO435105}. Part~(b) of the following theorem answers the question for the homotopy types of CW complexes.

\begin{theorem}\label{thm:vi4-inspiring}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every equivalence of categories \(\Hot\to\Hot\) is isomorphic to the identity functor.
\item The endomorphisms of the identity functor of \(\Hot\) are \(1\) and \(c\). In particular the identity functor has no automorphism except the identity.
\end{enumerate}
\end{theorem}

\sourcecredit{Grothendieck proposed~(a) and the uniqueness in~(b). Szymik \cite[Proposition~8.1]{Szymik2018} gives the analogue of~(b) for finite groups and conjugacy classes of homomorphisms. We take his test on cyclic groups and explain the finite case below. Krause gave \(c\) \cite{MO435105}. We use Kan and Thurston \cite{KanThurston1976} and Raptis \cite{Raptis2019}. The proof here by faithful modules is due to Claude Opus~5.6 (max). Compare the proofs in \cite[§§1.8 and~9.1]{InspiringAssumption2026}.}

So the category of equivalences of \(\Hot\) with itself and of isomorphisms between them is equivalent to the category with one arrow, as assumed. If all natural transformations are admitted, it is equivalent to the category with one object and the two arrows \(1\) and \(c\).

The proof occupies most of the rest of this section. The idea is that \(\Hot\) knows enough about groups. The category of groups and of conjugacy classes of homomorphisms is a full subcategory of \(\Hot\), and one can recognize it. A theorem of Kan and Thurston shows that it determines \(\Hot\).

\subsection*{Groups are dense}

For a group \(G\) let \(BG\) be the classifying space. Let \(\mathcal{G}\subset\Hot\) be the full subcategory of the spaces isomorphic to some \(BG\), that is, of the connected \(1\)-types. The set \([BH,BG]\) of morphisms in \(\Hot\) is the set of homomorphisms \(H\to G\) modulo the inner automorphisms of \(G\). We call these classes \emph{outer homomorphisms}, and we write
\(\varphi\sim\psi\) if two homomorphisms define the same one.

A map \(f\colon X\to Y\) between connected spaces is \emph{acyclic} if its homotopy fiber has the integral homology of a point. The base change of an acyclic map along a map of connected spaces is acyclic, with connected source, and a composite of acyclic maps is acyclic. We use two theorems.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item For every connected space \(X\) there are a group \(G\) and an acyclic map \(BG\to X\) \cite{KanThurston1976}, \cite[Theorem~A]{Leary2013}.
\item Let \(f\colon X\to Y\) be an acyclic map between connected spaces and let \(P\) be the kernel of \(\pi_1(X)\to\pi_1(Y)\). For every connected space \(Z\) the map \(f^*\colon[Y,Z]\to[X,Z]\) is injective, and its image consists of the classes of the maps \(X\to Z\) that are trivial on \(P\) \cite[Theorem~2.1, Remark~2.3 and Lemma~3.4]{Raptis2019}.
\end{enumerate}

\begin{proposition}\label{prop:vi4-density}
For connected spaces \(X\) and \(Y\) the map
\[
  [X,Y]\longrightarrow\Hom\bigl([-,X]|_{\mathcal{G}},[-,Y]|_{\mathcal{G}}\bigr)
\]
is bijective. So the functor that attaches to \(X\) the presheaf \(G\mapsto[BG,X]\) on \(\mathcal{G}\) is fully faithful on connected spaces.
\end{proposition}

\begin{proof}
Let \(\tau\) be a morphism from the first presheaf to the second one. Choose an acyclic map \(f\colon BG\to X\), and let \(P\) be the kernel of \(G\to\pi_1(X)\). For \(p\in P\) let \(\underline p\colon S^1\to BG\) be the corresponding map. The map \(f\underline p\) is homotopic to a constant map, so it factors through the point. The point belongs to \(\mathcal{G}\). As \(\tau\) is natural,
\(\tau(f)\underline p=\tau(f\underline p)\) also factors through the point. So \(\tau(f)\) is trivial on \(P\), and by~(K2) there is a unique \(u\in[X,Y]\) with \(\tau(f)=uf\).

Let \(g\colon BH\to X\) be any map. The homotopy fiber product \(E\) of \(f\) and \(g\) is connected, and \(E\to BH\) is acyclic. By~(K1) there is an acyclic map \(BK\to E\). So we obtain maps \(k\colon BK\to BH\), which is acyclic, and \(l\colon BK\to BG\), with \(gk=fl\) in \(\Hot\). Hence
\[
  \tau(g)k=\tau(gk)=\tau(fl)=\tau(f)l=ufl=ugk,
\]
and \(\tau(g)=ug\) by~(K2). So \(\tau\) is induced by \(u\), and by no other element of \([X,Y]\).
\end{proof}

\sourcecredit{The statement is in \cite{nLabKanThurston}, without proof. The proof is ours.}

\subsection*{Recognizing groups}

The category \(\Hot\) has sums and finite products, and an object \(\Map(X,Y)\) with
\begin{equation}\label{eq:vi4-hot-closed}
  [Z\times X,Y]=[Z,\Map(X,Y)]
\end{equation}
for all \(X,Y,Z\). Every equivalence \(F\colon\Hot\to\Hot\) preserves these. An object is connected if it is not initial and not a sum of two objects that are not initial. So \(F\) preserves connected objects and the decomposition of an object into its connected components.

\begin{lemma}\label{lem:vi4-recognize-aspherical}
A connected space \(Y\) belongs to \(\mathcal{G}\) if and only if for every connected space \(X\) the morphism \(\gamma\colon Y\to\Map(X,Y)\) that corresponds to the projection \(Y\times X\to Y\) is an isomorphism of \(Y\) with a connected component of \(\Map(X,Y)\).
\end{lemma}

\begin{proof}
Let \(X\) be connected with a base point \(x\), and let \(M\) be the component of \(\Map(X,Y)\) that contains the constant maps. The composite of \(\gamma\colon Y\to M\) and of the evaluation \(M\to Y\) at \(x\) is the identity. So \(\gamma\) is an equivalence onto \(M\) if and only if the homotopy fiber of \(M\to Y\) is contractible. This fiber consists of the pointed maps \(X\to Y\) that are homotopic to a
constant map, and such a map is homotopic to the constant map as a pointed map. So the fiber is the component of the constant map in the space \(\Map_*(X,Y)\) of pointed maps.

If \(X=S^1\), this is the component of the constant loop in \(\Omega Y\), whose homotopy groups are the \(\pi_i(Y)\) for \(i\ge2\). So the condition for \(X=S^1\) implies that \(Y\) is a \(1\)-type. Conversely let \(Y=BG\). Then \(\pi_i(\Map_*(X,BG),\mathrm{const})\) is the set of homomorphisms from \(\pi_1(\Sigma^iX)\) to \(G\), which is trivial for \(i\ge1\), because the suspension of a
connected space is simply connected.
\end{proof}

Let \(F\colon\Hot\to\Hot\) be an equivalence. By the lemma \(F\) induces an equivalence of \(\mathcal{G}\) with itself. For a group \(G\) we choose a group \(G'\) with \(F(BG)\simeq BG'\), and for an outer homomorphism \(\varphi\colon H\to G\) we write \(\varphi'\colon H'\to G'\) for \(F(\varphi)\). We have to show that the functor \(G\mapsto G'\) is isomorphic to the identity of \(\mathcal{G}\).

\begin{lemma}\label{lem:vi4-autoeq-abelian}
If \(A\) is an abelian group, so is \(A'\), and there is an isomorphism \(\eta\) from the identity functor of the category \(\Ab\) of abelian groups to the functor \(A\mapsto A'\).
\end{lemma}

\begin{proof}
A group \(G\) is commutative if and only if there is a morphism \(m\colon BG\times BG\to BG\) in \(\Hot\) with a unit \(*\to BG\) on both sides. Indeed, such a morphism is given by a homomorphism \(m\colon G\times G\to G\) whose restrictions to \(G\times1\) and \(1\times G\) are inner automorphisms. As the images of the two restrictions commute with each other, \(G\) commutes with \(G\). So \(F\) induces an equivalence of the full subcategory of the spaces \(BA\) with
\(A\) abelian, that is, of \(\Ab\), with itself.

An equivalence of \(\Ab\) with itself is additive and preserves projective objects. So \(\Z'\) is a free abelian group. It is not zero, and its endomorphisms commute with each other since those of \(\Z\) do. Therefore \(\Z'\simeq\Z\). Choose such an isomorphism. Then \(A=\Hom(\Z,A)\simeq\Hom(\Z',A')\simeq\Hom(\Z,A')=A'\) is an isomorphism of functors.
\end{proof}

\sourcecredit{That every self-equivalence of the category of abelian groups is isomorphic to the identity is \cite[Exercise~1-E, p.~31]{Freyd1964}.}

We fix \(\eta\). Now let \(\Gamma\) be a group and \((A,\rho)\) a \(\Gamma\)-module, \(\rho\colon\Gamma\to\Aut(A)\). Let \(E=A\rtimes\Gamma\) be the semidirect product, with the homomorphisms \(i\colon A\to E\), \(p\colon E\to\Gamma\) and \(s\colon\Gamma\to E\). The functor \(F\) gives outer homomorphisms \(i'\colon A'\to E'\), \(p'\colon E'\to\Gamma'\) and \(s'\colon\Gamma'\to E'\).

\begin{lemma}\label{lem:vi4-autoeq-extension}
One can choose homomorphisms that represent \(i'\) and \(p'\) such that
\[
  1\longrightarrow A'\xrightarrow{\;i'\;}E'\xrightarrow{\;p'\;}\Gamma'\longrightarrow1
\]
is exact. The action of \(\Gamma'\) on \(A'\) by inner automorphisms of \(E'\),
\begin{equation}\label{eq:vi4-rho-prime}
  \rho'\colon\Gamma'\to\Aut(A'),\qquad i'\bigl(\rho'(g)a\bigr)=w\,i'(a)\,w^{-1}\quad\text{for }p'(w)=g,
\end{equation}
is well defined up to composition with an inner automorphism of \(\Gamma'\). One has \(\rho'(\Gamma')=\eta_A\rho(\Gamma)\eta_A^{-1}\). If \(\rho\) is injective, then so is \(\rho'\).
\end{lemma}

\begin{proof}
A homomorphism \(h\colon H\to G\) is injective if and only if every \(z\colon\Z\to H\) for which \(hz\) is trivial is itself trivial. Since \(F(\Z)\simeq\Z\), and since an outer homomorphism is trivial if and only if it factors through the trivial group, \(F\) preserves injective homomorphisms. So \(i'\) is injective, and \(p'i'\) is trivial. Every homomorphism \(u\colon H\to E\) with \(pu\) trivial factors through \(i\), and this
property is preserved too. Apply it to the inclusion of \(K=\Ker(p')\) in \(E'\): there is a homomorphism \(v\colon K\to A'\) and an element \(w\) of \(E'\) with \(k=w\,i'(v(k))\,w^{-1}\) for all \(k\in K\). Hence
\[
  K\subset w\,i'(A')\,w^{-1}\subset wKw^{-1}=K,
\]
so \(i'(A')=K\). Since \(ps=1\), the composite \(p's'\) is an inner automorphism of \(\Gamma'\), and \(p'\) is surjective. So the sequence is exact. As \(A'\) is commutative, \(\rho'\) is defined by~\eqref{eq:vi4-rho-prime}. If one composes \(p'\) with the inner automorphism defined by \(u\in\Gamma'\), and replaces \(i'\) by the composite with an inner automorphism of \(E'\), that is, by \(i'\rho'(h)\) for some \(h\in\Gamma'\), then \(\rho'\) is
composed with the inner automorphism defined by \((uh)^{-1}\).

An endomorphism \(f\) of \(A\) satisfies \(if\sim i\) if and only if there is \(w\in E\) with \(i(f(a))=w\,i(a)\,w^{-1}\) for all \(a\), that is, if and only if \(f\in\rho(\Gamma)\). In the same way the set of the endomorphisms \(f'\) of \(A'\) with \(i'f'\sim i'\) is \(\rho'(\Gamma')\). As \(F\) is fully faithful, it maps the first set onto the second one. On \(\End(A)\) it is given by \(f\mapsto\eta_Af\eta_A^{-1}\), because \(\eta\) is an isomorphism of functors.

Suppose that \(\rho\) is injective and that \(\rho'(g)=1\) for some \(g\ne1\). Let \(C'\) be the subgroup of \(\Gamma'\) generated by \(g\). The inclusion \(C'\to\Gamma'\) is of the form \(\kappa'\) for an injective homomorphism \(\kappa\colon C\to\Gamma\), where \(C\) is an abelian group with \(C\ne0\). The group \(C'\) acts trivially on \(A'\), so \((a,z)\mapsto i'(a)s'(z)\) is a homomorphism \(A'\times C'\to E'\), after a
choice of a representative of \(s'\) with \(p's'=1\). Since \(F\) preserves products, there is a homomorphism \(\mu\colon A\times C\to E\) with \(\mu(a,1)=i(a)\) and \(\mu(1,z)=w\,s(\kappa(z))\,w^{-1}\) for a fixed \(w\in E\). The elements \(\mu(a,1)\) and \(\mu(1,z)\) commute. Hence \(p(w)\kappa(z)p(w)^{-1}\) acts trivially on \(A\) for all \(z\in C\). So \(\kappa(z)=1\), because \(\rho\) is injective. This contradicts \(C\ne0\).
\end{proof}

If \(\rho\) is injective, there is therefore a unique isomorphism \(\beta_{(A,\rho)}\colon\Gamma\to\Gamma'\) with
\begin{equation}\label{eq:vi4-beta}
  \rho'\bigl(\beta_{(A,\rho)}(\gamma)\bigr)=\eta_A\,\rho(\gamma)\,\eta_A^{-1}\qquad(\gamma\in\Gamma).
\end{equation}
By the lemma it is well defined as an outer isomorphism.

\begin{proposition}\label{prop:vi4-autoeq-groups}
The outer isomorphism \(\beta_{(A,\rho)}\) depends only on \(\Gamma\), and the \(\beta_\Gamma\colon\Gamma\to\Gamma'\) define an isomorphism from the identity functor of \(\mathcal{G}\) to the functor \(G\mapsto G'\).
\end{proposition}

\begin{proof}
Let \(\varphi\colon\Gamma\to\Delta\) be a homomorphism, let \((A,\rho)\) be a \(\Gamma\)-module and \((B,\sigma)\) a \(\Delta\)-module, and let \(f\colon A\to B\) be a homomorphism with \(f(\rho(\gamma)a)=\sigma(\varphi(\gamma))f(a)\). We claim that there is a homomorphism \(\varphi_1\colon\Gamma'\to\Delta'\) in the class of \(\varphi'\) with
\begin{equation}\label{eq:vi4-equivariant}
  f'\rho'(g)=\sigma'(\varphi_1(g))f'\qquad(g\in\Gamma').
\end{equation}
The pair \((f,\varphi)\) defines a homomorphism \(\Phi\colon A\rtimes\Gamma\to B\rtimes\Delta\), compatible with the homomorphisms \(i\) and \(p\) on both sides. Choose representatives of all outer homomorphisms. Since \(p'\) is surjective, we can choose the representative \(\Phi'\) such that \(p'\Phi'=\varphi'p'\) holds exactly. Then \(\Phi'\) maps \(i'(A')\) into \(i'(B')\), and \(\Phi'i'=i'f_1\) with a homomorphism \(f_1\colon A'\to B'\). For
\(w\in(A\rtimes\Gamma)'\) with \(p'(w)=g\) the element \(\Phi'(w)\) lies over \(\varphi'(g)\), so \(f_1\rho'(g)=\sigma'(\varphi'(g))f_1\). On the other hand \(i'f_1=\Phi'i'\sim i'f'\), which means that \(f_1=\sigma'(d)f'\) for some \(d\in\Delta'\). So \eqref{eq:vi4-equivariant} holds with \(\varphi_1(g)=d^{-1}\varphi'(g)d\).

Assume now that \(\rho\) and \(\sigma\) are injective and that \(f\) is surjective. We have \(f'=\eta_Bf\eta_A^{-1}\), which is surjective. By \eqref{eq:vi4-beta}, for \(\gamma\in\Gamma\) and with \(\beta_A=\beta_{(A,\rho)}\), \(\beta_B=\beta_{(B,\sigma)}\),
\begin{align*}
  \sigma'\bigl(\varphi_1\beta_A(\gamma)\bigr)f'&=f'\rho'\bigl(\beta_A(\gamma)\bigr)=f'\eta_A\rho(\gamma)\eta_A^{-1}=\eta_Bf\rho(\gamma)\eta_A^{-1}\\
  &=\eta_B\,\sigma(\varphi(\gamma))\,f\eta_A^{-1}=\sigma'\bigl(\beta_B\varphi(\gamma)\bigr)f'.
\end{align*}
As \(f'\) is surjective and \(\sigma'\) is injective, \(\varphi_1\beta_A=\beta_B\varphi\). So
\begin{equation}\label{eq:vi4-beta-natural}
  \varphi'\beta_{(A,\rho)}\sim\beta_{(B,\sigma)}\varphi.
\end{equation}

Let \((A,\rho)\) and \((B,\sigma)\) be two \(\Gamma\)-modules with \(\rho\) and \(\sigma\) injective. We apply \eqref{eq:vi4-beta-natural} with \(\varphi=1\) to the projections of \(A\oplus B\) to \(A\) and to \(B\). It follows that \(\beta_A\sim\beta_{A\oplus B}\sim\beta_B\). So \(\beta_\Gamma\) is independent of the module; such modules exist, for instance \(\Z[\Gamma]\). Finally let \(\varphi\colon\Gamma\to\Delta\) be any homomorphism, \((A,\rho)\) a \(\Gamma\)-module and \((B,\sigma)\) a
\(\Delta\)-module, with \(\rho\) and \(\sigma\) injective. The projection \(A\oplus B\to B\) is surjective and compatible with \(\varphi\) if \(\Gamma\) acts on \(B\) through \(\varphi\), and \(\Gamma\) acts faithfully on \(A\oplus B\). So \eqref{eq:vi4-beta-natural} gives \(\varphi'\beta_\Gamma\sim\beta_\Delta\varphi\).
\end{proof}

\sourcecredit{For the category of groups and homomorphisms the corresponding statement is \cite[Exercise~1-F, pp.~31--32]{Freyd1964}. The proof for conjugacy classes of homomorphisms is ours.}

\subsection*{Proof of the theorem}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-inspiring}]
(a) Let \(F\) be an equivalence of \(\Hot\) with itself and let \(\beta_G\colon BG\to F(BG)\) be the isomorphisms of Proposition~\ref{prop:vi4-autoeq-groups}. For a connected space \(X\) the bijections
\[
  [BG,X]\xrightarrow{\;F\;}[F(BG),F(X)]\xrightarrow{\;\beta_G^*\;}[BG,F(X)]
\]
are natural in \(G\). By Proposition~\ref{prop:vi4-density} there is a unique \(\theta_X\in[X,F(X)]\) with \(\theta_Xg=F(g)\beta_G\) for all \(g\colon BG\to X\), and it is an isomorphism. For a map \(u\colon X\to Y\) of connected spaces and \(g\colon BG\to X\) we have
\(F(u)\theta_Xg=F(ug)\beta_G=\theta_Yug\). So \(F(u)\theta_X=\theta_Yu\), again by Proposition~\ref{prop:vi4-density}. As every space is the sum of its connected components and \(F\) preserves sums, the \(\theta_X\) extend uniquely to an isomorphism from the identity functor to \(F\).

(b) Let \(\theta\) be an endomorphism of the identity functor. Then \(\theta_{S^1}\) is a map of some degree \(n\in\Z\). For a group \(G\) let \(\theta_G\colon G\to G\) be a homomorphism that represents \(\theta_{BG}\). As \(\theta\) is natural with respect to the maps \(S^1\to BG\), the element \(\theta_G(g)\) is conjugate to \(g^n\) for every \(g\in G\). For an abelian group \(A\) it follows that \(\theta_A\) is the multiplication by \(n\).

We show that \(n\in\{0,1\}\). Suppose that \(n\ne0\), and let \(p\) be a prime number that does not divide \(n\), with \(p-1>|n-1|\). Let \(G=\F_p\rtimes\F_p^\times\) be the group of affine transformations \(x\mapsto ax+b\) of the line over \(\F_p\). As \(\theta\) is natural with respect to the inclusion of \(\F_p\) and to the projection to \(\F_p^\times\), there is \(e\in\F_p^\times\) with \(\theta_G(b,1)=(enb,1)\) for all \(b\in\F_p\), and
\(\theta_G(0,a)\) has the image \(a^n\) in \(\F_p^\times\). We apply \(\theta_G\) to the relation \((0,a)(b,1)(0,a)^{-1}=(ab,1)\) and obtain \(a^nen b=enab\). So \(a^{n-1}=1\) for all \(a\in\F_p^\times\), hence \(p-1\) divides \(n-1\), and \(n=1\).

Let \(n=1\). For a group \(\Gamma\) let \((A,\rho)\) be a \(\Gamma\)-module with \(\rho\) injective, and \(E=A\rtimes\Gamma\). As \(\theta_A=1\), we may choose the representative \(\theta_E\) such that \(\theta_E(a)=a\) for \(a\in A\). For \(w\in E\) and \(a\in A\) we have \(\theta_E(w)\,a\,\theta_E(w)^{-1}=\theta_E(waw^{-1})=waw^{-1}\). So \(w^{-1}\theta_E(w)\) commutes with \(A\), and it belongs to \(A\) because \(\rho\) is injective. Hence \(p\theta_E=p\). By naturality \(\theta_\Gamma p\sim p\), and
\(\theta_\Gamma\sim1\) because \(p\) is surjective. If \(n=0\), then \(\theta_G(g)\) is conjugate to \(1\) for all \(g\), so \(\theta_G\) is trivial for every \(G\).

Let \(X\) be a connected space and \(f\colon BG\to X\) an acyclic map. If \(n=1\), then \(\theta_Xf=f\theta_{BG}=f\), and \(\theta_X=1\) by~(K2). If \(n=0\), then \(\theta_Xf\) is constant, and \(\theta_X\) is constant, that is, \(\theta_X=c_X\). A space \(X\) is the sum of its connected components \(X_j\), and naturality with respect to the inclusions \(X_j\to X\) shows that \(\theta_X\) is the sum of the \(\theta_{X_j}\). So \(\theta=1\) or \(\theta=c\).
\end{proof}

For comparison, in Szymik's finite case the cyclic tests give an exponent \(z\in\widehat{\Z}\), so an inequality involving its absolute value would require a single integer representing all its residues. If \(z\ne0\), choose \(m\) with \(z\ne0\bmod m\). For any finite \(\Gamma\) take the additive group \(A=(\Z/m)[\Gamma]\) with its regular action and set \(E=A\rtimes\Gamma\). By naturality for \(A\hookrightarrow E\), a single conjugation makes \(\theta_E|_A\) multiplication by \(z\). Then \(w^{-1}\theta_E(w)\) centralizes \(zA\), on which \(\Gamma\) still acts faithfully by permuting the distinct multiples by \(z\) of the basis vectors. Thus again \(\theta_\Gamma\sim1\), and \(z=1\) by the cyclic tests. This also distinguishes a common conjugation from conjugacy on individual elements.

\begin{corollary}\label{cor:vi4-type-functor}
Let \((M,W)\) be a modelizer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(t_M\colon M\to\Hot\) that induces an equivalence \(W^{-1}M\to\Hot\) is unique up to a unique isomorphism.
\item Let \(f\colon M\to M'\) be a functor between modelizers with \(f(W)\subset W'\). The functor \(W^{-1}M\to W'^{-1}M'\) induced by \(f\) is an equivalence if and only if \(t_{M'}f\) is isomorphic to \(t_M\). This isomorphism is then unique.
\end{enumerate}
\end{corollary}

\begin{proof}
Let \(\bar t\) be the equivalence \(W^{-1}M\to\Hot\) induced by \(t_M\). If \(\bar t_1\) is another one, then \(\bar t_1\bar t^{-1}\) is an equivalence of \(\Hot\) with itself, and Theorem~\ref{thm:vi4-inspiring} gives~(a). If \(f\) induces an equivalence \(\bar f\), then \(\bar t_{M'}\bar f\) is an equivalence \(W^{-1}M\to\Hot\), and one applies~(a). Conversely, if \(\bar t_{M'}\bar f\simeq\bar t_M\), then \(\bar f\) is an equivalence.
\end{proof}

\sourcecredit{The corollary is Grothendieck's; he deduces it from the assumption \cite[scans~31--32]{GrothCote134-3}.}

This is the form in which Grothendieck wants to use the assumption: a functor \(M\to\Hot\) that is a localization is determined up to a unique isomorphism by its class \(W\subset\mathrm{Fl}(M)\) of weak equivalences \cite[scan~31]{GrothCote134-3}. In particular the models of homotopy types that occur below are all compared with \(\Hot\) in the same way. In his third chapter he still
avoids the assumption and uses it only for motivation \cite[scan~6]{GrothCote134-4}.

On scan~3 of cote~134-4 he writes that for a given test category \(A\) he sees only one modelizing functor from \(\PSh(A)\) to \(\Cat\), the functor~\(i_A\). There are others, for instance \(F\mapsto(A/F)^{\op}\), and \(F\mapsto K\times A/F\) for a contractible category \(K\). But by the corollary they all give the same functor \(\PSh(A)\to\Hot\), up to a unique isomorphism.

\subsection*{Other homotopy categories}

Every self-equivalence is uniquely isomorphic to the identity also in the homotopy categories of finite CW complexes, of countable CW complexes and of \(n\)-types (\(n\ge1\)), including their connected and pointed variants \cite[Theorem~C]{InspiringAssumption2026}. Require connected objects to be nonempty and base point inclusions to be cofibrations. The center changes. For pointed spaces allowing several components, \(1\), \(c\) and the constant map to the base point give three endomorphisms. For connected pointed spaces the last two coincide. For all topological spaces with unpointed homotopy classes of maps, only the identity remains, and again every self-equivalence is isomorphic to it. For a CW complex \(X\) the ordinary homotopy category of spaces over \(X\) determines its homotopy type \cite[Theorems~B(b) and~E]{InspiringAssumption2026}.

For the category of small categories and of isomorphism classes of functors Campion showed, after an argument of Schommer-Pries, that up to isomorphism there are only two equivalences with itself, the identity functor and the passage to the opposite category \cite{MO223424}. The same is true for the ordinary homotopy category of small \(\infty\)-categories \cite[Theorem~F]{InspiringAssumption2026}.

Later Grothendieck supposes that the assumption also holds for the localizations of \(\Cat\) with respect to other basic localizers \cite[scan~31]{GrothCote134-5}. This is true in many cases, but not in all; see Section~\ref{sec:vi4-bl-inspiring}.
\section{Functors that preserve every homotopy type}\label{sec:vi4-objectwise}

On scan~74 of cote~134-3 Grothendieck goes beyond the inspiring assumption. In several situations he had found that a functor \(f\) between two localizations is isomorphic to an equivalence \(F\) as soon as \(f(x)\) and \(F(x)\) are isomorphic for every object~\(x\). He asks whether an endofunctor of \(\Hot\) preserving every isomorphism class must be naturally isomorphic to the identity. Nothing is assumed about the maps, and the isomorphisms between \(X\) and its image are not supposed to be compatible with them. In this section we prove that he is right.

\begin{theorem}\label{thm:vi4-objectwise}
Let \(F\colon\Hot\to\Hot\) be a functor such that \(F(X)\) is isomorphic to \(X\) for every space \(X\). Then there is exactly one isomorphism from the identity functor to \(F\).
\end{theorem}

\sourcecredit{Grothendieck \cite[scan~74]{GrothCote134-3} gives the statement. It appears as Question~1 in \cite[§9.2]{InspiringAssumption2026}. The proof here is due to Claude Opus~5.6 (max). X.~Chen and X.-W.~Chen call an additive category objective if every equivalence of the category with itself that transforms each object into an isomorphic one is isomorphic to the identity \cite[Section~6]{ChenChen2020}. They also study this property for triangulated categories.}

The observation from which he starts is a consequence.

\begin{corollary}\label{cor:vi4-objectwise-equivalence}
Let \(\mathcal H\) and \(\mathcal H'\) be categories that are equivalent to \(\Hot\), let \(F\colon\mathcal H\to\mathcal H'\) be an equivalence, and let \(f\colon\mathcal H\to\mathcal H'\) be a functor such that \(f(x)\) is isomorphic to \(F(x)\) for every object \(x\) of~\(\mathcal H\). Then there is exactly one isomorphism from \(F\) to~\(f\).
\end{corollary}

\begin{proof}
We may assume that \(\mathcal H=\Hot\). Let \(F^{-1}\) be a quasi-inverse of \(F\). The theorem can be applied to \(F^{-1}f\).
\end{proof}

In the category of abelian groups the analogous statement is false. If \(D(A)\) is the largest divisible subgroup of \(A\), the functor \(A\mapsto D(A)\oplus A/D(A)\) transforms every abelian group into an isomorphic one, but it transforms the inclusion of \(\Z\) in \(\Q\) into zero. On the finitely generated abelian groups the torsion subgroup gives a similar example, and in the derived category of abelian groups the functor \(K\mapsto\bigoplus_nH_n(K)[n]\). The reason is that these objects split into parts. We shall see that there is no such splitting for groups that are not commutative. From there on we follow the proof of Theorem~\ref{thm:vi4-inspiring}: a functor that is the identity on groups is compared with the identity on all spaces by means of the theorem of Kan and Thurston.

The plan of the proof is as follows. First we reduce the theorem to connected spaces. Then we study the functor on groups. The main point is that a homomorphism \(\Z\to G\) that is not trivial is not transformed into a trivial one. Here we need groups that are not commutative, and we find them as amalgamated sums. By the method of Proposition~\ref{prop:vi4-autoeq-groups} it follows that the functor is the identity on free groups. From this we obtain injective homomorphisms \(\theta_G\) from every group \(G\) to its image. They are bijective, because every group is a retract of a group that has very few endomorphisms. As the groups are dense in \(\Hot\), the \(\theta_G\) extend to maps \(\theta_X\) for all connected spaces~\(X\). If \(\theta_X\) were not injective on a homotopy group \(\pi_n\) with \(n\ge2\), then a torus would be a retract of a certain space, and obstruction theory shows that it is not. To see that \(\theta_X\) is surjective on \(\pi_n\) we embed \(X\) as a retract in a space in which every element of \(\pi_n\) is linked with an element of the fundamental group.

An object \(X\) is a \emph{retract} of \(Y\) if there are maps \(X\to Y\to X\) with composite~\(1\). We use again and again that if \(\theta\) is a natural transformation, \(X\) is a retract of \(Y\), and \(\theta_Y\) is an isomorphism, then \(\theta_X\) is an isomorphism.

\subsection*{Sets and components}

\begin{lemma}\label{lem:vi4-objectwise-sets}
Let \(G\) be a functor from the category of sets to itself such that \(G(S)\) and \(S\) have the same cardinality for every set~\(S\). For \(s\in S\) let \(j_S(s)\in G(S)\) be the image of the element of \(G(*)\) under the map \(*\to S\) with the value~\(s\). Then \(j_S\colon S\to G(S)\) is bijective.
\end{lemma}

\sourcecredit{The lemma is due to Zmrzlina \cite{Zmrzlina2001}; see \cite[p.~223]{BarkhudaryanElBashirTrnkova2003}. The argument for infinite sets is that of Koubek \cite[\S 3, Lemmas~2.3 and~3.3]{Koubek1971}.}

\begin{proof}
The maps \(j_S\) are natural. We show first that \(j_S\) is injective for \(S=\{0,1\}\). It is then injective for all \(S\), because two elements can be separated by a map to \(\{0,1\}\). Suppose that \(j_{\{0,1\}}\) is constant. Then \(j_S\) is constant for all \(S\); let \(u_S\) be its value. A set \(A\) with two elements has \(G(A)=\{u_A,v_A\}\). For \(i\in\{0,1,2\}\) let \(A_i=\{0,1,2\}\setminus\{i\}\), and let \(w_i\) be the image of \(v_{A_i}\) in \(G(\{0,1,2\})\). Let \(i\ne k\), and let \(\rho\colon\{0,1,2\}\to A_i\) be the retraction that maps \(i\) to the element of \(A_i\) different from~\(k\). It is constant on \(A_k\), so \(G(\rho)(w_k)=u_{A_i}\), while \(G(\rho)(w_i)=v_{A_i}\). Hence the three elements \(w_i\) are different from each other and from \(u_{\{0,1,2\}}\), and \(G(\{0,1,2\})\) has more than three elements.

So \(j_S\) is bijective for finite \(S\). Let \(S\) have the infinite cardinality \(\kappa\), and suppose that the lemma holds for all sets of smaller cardinality. It is well known that there is a family \((A_\alpha)\) of more than \(\kappa\) subsets of \(S\) with \(\kappa\) elements such that \(A_\alpha\cap A_\beta\) has fewer than \(\kappa\) elements for \(\alpha\ne\beta\). (Let \(\lambda\) be the cofinality of \(\kappa\), and let \((P_i)_{i<\lambda}\) be disjoint sets with fewer than \(\kappa\) elements whose union has \(\kappa\) elements. By a diagonal argument one finds, one after another, more than \(\kappa\) functions \(g\colon\lambda\to\kappa\) such that any two of them have different values at all large~\(i\). Take the sets of the pairs \((x,g(i))\) with \(i<\lambda\) and \(x\in P_i\).) Choose bijections \(h_\alpha\colon S\to A_\alpha\subset S\) and maps \(p_\alpha\colon S\to S\) with \(p_\alpha h_\alpha=1\) that are constant outside \(A_\alpha\). Let \(x\in G(S)\). As \(G(S)\) has \(\kappa\) elements, there are \(\alpha\ne\beta\) with \(G(h_\alpha)(x)=G(h_\beta)(x)\). Then \(x=G(p_\alpha h_\beta)(x)\). The map \(p_\alpha h_\beta\) factors through a set \(S_0\) with fewer than \(\kappa\) elements. By induction \(x\) belongs to the image of \(G(S_0)=j(S_0)\), and so to \(j_S(S)\).
\end{proof}

Let \(\Hot^0\subset\Hot\) be the full subcategory of the connected spaces. It has the point as a final object, and up to homotopy there is exactly one map from the point to a connected space. So we can speak of trivial maps in \(\Hot^0\), those that factor through the point.

\begin{proposition}\label{prop:vi4-objectwise-connected}
Let \(\Phi\colon\Hot^0\to\Hot^0\) be a functor with \(\Phi(X)\simeq X\) for all connected spaces~\(X\). Then \(\Phi\) is isomorphic to the identity functor.
\end{proposition}

The proof of the proposition takes the rest of this section.

\begin{proof}[Proof of Theorem~\ref{thm:vi4-objectwise} from the proposition]
Let \(F\) be as in the theorem. The restriction of \(F\) to \(\Hot^0\) satisfies the hypothesis of the proposition. Let \(\theta_X\colon X\to F(X)\), for connected \(X\), be the isomorphisms that it gives. We show that \(F\) commutes with sums of connected spaces, that is, that
\[
  \textstyle\coprod_{s\in S}F(X_s)\longrightarrow F\bigl(\coprod_{s\in S}X_s\bigr)
\]
is an isomorphism for every family of connected spaces. The product \(Z\) of the \(X_s\) is connected, and every \(X_s\) is a retract of~\(Z\). So the family is a retract of the constant family, and we may assume that \(X_s=Z\) for all~\(s\). Then the sum is \(Z\times S\). The functor \(G(S)=\pi_0(F(Z\times S))\) satisfies the hypothesis of Lemma~\ref{lem:vi4-objectwise-sets}. So \(F(Z\times S)\) has one component \(\Phi_s(Z)\) for every \(s\in S\), and it is the one that receives \(F(Z)=F(Z\times\{s\})\). Since \(F(Z\times S)\simeq Z\times S\), all its components are isomorphic to \(Z\). Hence \(Z\mapsto\Phi_s(Z)\) is a functor as in the proposition, and there is an isomorphism \(\theta^s\) from the identity to~\(\Phi_s\). The maps \(F(Z)\to\Phi_s(Z)\) are natural in \(Z\), and by the projection \(Z\times S\to Z\) they have a left inverse. If one composes them with \(\theta\) and with the inverse of \(\theta^s\), one obtains an endomorphism of the identity functor of \(\Hot^0\) that consists of maps with a left inverse. By the proof of Theorem~\ref{thm:vi4-inspiring}(b), which only uses connected spaces, it is the identity. So \(F(Z)\to\Phi_s(Z)\) is an isomorphism.

Now \(\theta\) extends to all spaces by \(\coprod_sX_s\to\coprod_sF(X_s)\simeq F(\coprod_sX_s)\). This is natural, because a map from \(\coprod X_s\) to another space is given by maps from the \(X_s\) to components of that space. The isomorphism is unique by Theorem~\ref{thm:vi4-inspiring}(b).
\end{proof}

\subsection*{Elements of groups are preserved}

From now on let \(\Phi\) be a functor as in the proposition, and let \(\mathcal G\subset\Hot^0\) be the category of groups and outer homomorphisms, as in Section~\ref{sec:vi4-modelizers}. For a group \(G\) we write \(G'\) for \(\Phi(G)\), a group isomorphic to \(G\), and \(\varphi'\) for \(\Phi(\varphi)\). A trivial homomorphism is transformed into a trivial one. An element \(g\) of \(G\) defines a homomorphism \(\underline g\colon\Z\to G\) with \(\underline g(1)=g\).

\begin{lemma}\label{lem:vi4-objectwise-abelian}
On the category of finitely generated abelian groups \(\Phi\) is additive. On the category of the groups \(\Z^n\) it is isomorphic to the identity. If \(p\) is a prime number, the homomorphisms \(\varphi\colon\Z/p\to\Z/p^2\) and \(q\colon\Z/p^2\to\Z/p\) with \(\varphi(1)=p\) and \(q(1)=1\) are transformed into homomorphisms that are not trivial.
\end{lemma}

\begin{proof}
Let \(A\) and \(B\) be finitely generated abelian groups. The inclusions and the projections show that \((A\times B)'\to A'\times B'\) is surjective. Both sides are isomorphic to \(A\times B\), and a surjective endomorphism of a finitely generated abelian group is bijective. So \(\Phi\) preserves finite products of such groups, and it is additive. The ring homomorphism \(\Z=\End(\Z)\to\End(\Z')=\Z\) is the identity, and this gives the second assertion. In the same way \(\End(\Z/p^2)=\Z/p^2\) is mapped identically to \(\End((\Z/p^2)')=\Z/p^2\). Hence \(\varphi'q'\) is the multiplication by \(p\) on a cyclic group of order \(p^2\), which is not zero.
\end{proof}

We choose an isomorphism of \(\Phi\) with the identity on the category of the groups \(\Z^n\), and we write \((\Z^n)'=\Z^n\).

\begin{lemma}\label{lem:vi4-objectwise-torsion}
Let \(p\) be a prime number and let \(f\colon\Z/p\to G\) be a homomorphism that is not trivial. Then \(f'\) is not trivial.
\end{lemma}

\begin{proof}
Every group is a subgroup of a perfect group, for instance of the group of all permutations of an infinite set, which is perfect by a theorem of Ore \cite{Ore1951}. If the assertion holds for the composite of \(f\) and of \(G\to G_1\), then it holds for \(f\). So we may assume that \(G\) is perfect. Let \(E=\Z/p^2*_{\Z/p}G\) be the amalgamated sum of \(\varphi\) and \(f\), with the homomorphisms \(s\colon\Z/p^2\to E\) and \(j\colon G\to E\). Let \(\pi\colon E\to\Z/p\) be the homomorphism with \(\pi s=q\) that is trivial on \(G\).

Suppose that \(f'\) is trivial. Then \(s'\varphi'=j'f'\) is trivial, so \(s'\) factors through the quotient of \((\Z/p^2)'\) by its subgroup of order \(p\). Since \(\pi's'=q'\) is not trivial, it follows that \(\pi'\) has a section. As \(E'\simeq E\), there is a homomorphism \(\rho\colon E\to\Z/p\) and an element \(e\in E\) of order \(p\) with \(\rho(e)\ne0\). An element of finite order of an amalgamated sum is conjugate to an element of one of the two groups. The elements of order \(p\) of \(\Z/p^2\) belong to the image of \(\Z/p\). So \(e\) is conjugate to an element of \(G\), and \(\rho(e)=0\) because \(G\) is perfect. This is a contradiction.
\end{proof}

The next lemma is the point where the groups that are not commutative come in. For the functor that sends a finitely generated abelian group to the sum of its torsion subgroup and of the quotient by it, the assertion is false.

\begin{lemma}\label{lem:vi4-objectwise-cyclic}
The homomorphism \(\Z'\to(\Z/p)'\) that belongs to the projection \(\Z\to\Z/p\) is not trivial.
\end{lemma}

\begin{proof}
Let \(P\) be the group of the upper triangular matrices of order \(3\) over \(\F_p\) with \(1\) on the diagonal. The matrices \(x=1+e_{12}\) and \(y=1+e_{23}\) have order~\(p\). The element \(z=[x,y]=1+e_{13}\) generates the center, and \(P/\langle z\rangle=(\Z/p)^2\). Let \(G\) be the fiber product of \(P\) and \(\Z^2\) over \((\Z/p)^2\). It is an extension of \(\Z^2\) by a central subgroup \(C\) of order \(p\), and \(C\) is the commutator subgroup of \(G\). Let \(\rho\colon L\to G\) be the homomorphism from the free group \(L\) with two generators \(a,b\) that maps them to \((x,(1,0))\) and \((y,(0,1))\), and let \(\mu\colon G\to P\) be the projection.

The elements \(\underline a'\) and \(\underline b'\) define two elements of \(L'\), up to conjugation, whose images in \((\Z^2)'=\Z^2\) form a basis. So \(L'\to\Z^2\) is surjective. As \(L'\) is a free group of rank two, this homomorphism is the abelianization, and the two elements generate \(L'\) modulo the commutator subgroup. In the same way \(G'\to\Z^2\) is surjective, and as \(G'\simeq G\), its kernel is the commutator subgroup \(C_1\) of \(G'\), which is central. Let \(D\) be the image of \(\rho'\). Then \(DC_1=G'\), so \([D,D]=[G',G']=C_1\) and \(D=G'\). So \(\rho'\) is surjective.

Suppose that \(\Z'\to(\Z/p)'\) is trivial. As \(x\) and \(y\) have order \(p\), the composites of \(\mu\rho\) with \(\underline a\) and \(\underline b\) factor through \(\Z/p\). So \((\mu\rho)'\) is trivial on two elements that generate \(L'\) modulo commutators, and its image is a perfect subgroup of the \(p\)-group \(P'\). Hence \((\mu\rho)'=\mu'\rho'\) is trivial, and \(\mu'\) is trivial. But \(\mu\) is injective on \(C\simeq\Z/p\), which contradicts Lemma~\ref{lem:vi4-objectwise-torsion}.
\end{proof}

\begin{lemma}\label{lem:vi4-objectwise-elements}
If \(g\ne1\) is an element of a group \(G\), then \(\underline g'\) is not trivial.
\end{lemma}

\begin{proof}
As before we may assume that \(G\) is perfect. If the order \(k\) of \(g\) is finite, let \(p\) be a prime divisor of \(k\), otherwise any prime number. Let \(T\) be a cyclic group with a generator \(t\), of order \(pk\) in the first case and infinite in the second, and let \(E\) be the amalgamated sum of \(T\) and \(G\) in which \(t^p=g\). Let \(\pi\colon E\to\Z/p\) be the homomorphism with \(\pi(t)=1\) that is trivial on \(G\). Suppose that \(\underline g'\) is trivial. The composite of \(\underline t\colon\Z\to E\) with the multiplication by \(p\) is \(\underline g\), so \(\underline t'\) factors through \(\Z/p\). By Lemma~\ref{lem:vi4-objectwise-cyclic} the composite \(\pi'\underline t'\) is not trivial. So \(\pi'\) has a section, and there are \(\rho\colon E\to\Z/p\) and \(e\in E\) of order \(p\) with \(\rho(e)\ne0\). The element \(e\) is conjugate to an element of \(T\) or of \(G\). In the first case \(T\) is finite, and its elements of order \(p\) are powers of \(t^k\), so they are powers of \(t^p=g\). So in both cases \(e\) is conjugate to an element of \(G\), and \(\rho(e)=0\), a contradiction.
\end{proof}

\subsection*{All groups}

\begin{lemma}\label{lem:vi4-objectwise-free}
On the category of finitely generated free groups and outer homomorphisms \(\Phi\) is isomorphic to the identity.
\end{lemma}

\begin{proof}
We follow the proof of Proposition~\ref{prop:vi4-autoeq-groups}. Let \(\Gamma\) be a free group of finite rank \(m\ge2\), let \(A\) be a free abelian group of finite rank, and let \(\rho\colon\Gamma\to\Aut(A)\) be an injective homomorphism. Let \(E=A\rtimes\Gamma\), with \(i\colon A\to E\) and \(p\colon E\to\Gamma\). As \(E'\simeq E\), the group \(E'\) has a normal subgroup \(N\simeq A\) with \(E'/N\simeq\Gamma\) on which \(E'/N\) acts faithfully. The homomorphism \(p'\) is surjective, since \(p\) has a section. The image of \(N\) in \(\Gamma'\simeq\Gamma\) is an abelian normal subgroup, so it is trivial. The surjective homomorphism \(E'/N\to\Gamma'\) between free groups of rank \(m\) is bijective. Hence \(N=\Ker(p')\), and \(\Gamma'\) acts faithfully on \(N\) by a homomorphism \(\rho_0\colon\Gamma'\to\Aut(N)\).

The homomorphism \(i'\colon A\to E'\) has its values in \(N\). By Lemma~\ref{lem:vi4-objectwise-elements} it is injective, so it induces an isomorphism \(A\otimes\Q\simeq N\otimes\Q\). For \(\gamma\in\Gamma\) we have \(i\rho(\gamma)\sim i\), hence \(i'\rho(\gamma)\sim i'\). So there is an element \(\beta(\gamma)\in\Gamma'\) with
\begin{equation}\label{eq:vi4-objectwise-beta}
  i'\rho(\gamma)=\rho_0(\beta(\gamma))\,i',
\end{equation}
and it is unique, because \(\rho_0\) is faithful. This defines an injective homomorphism \(\beta\colon\Gamma\to\Gamma'\). If one replaces \(i'\) by a conjugate, then \(\beta\) is composed with an inner automorphism.

Let \((B,\sigma)\) be a module of the same kind for a group \(\Delta\), let \(\varphi\colon\Gamma\to\Delta\) be a homomorphism, and let \(g\colon A\to B\) be a homomorphism with \(g\rho(\gamma)=\sigma(\varphi(\gamma))g\) for which \(g\otimes\Q\) is surjective. The calculation that leads to~\eqref{eq:vi4-beta-natural}, with~\eqref{eq:vi4-objectwise-beta} in the place of~\eqref{eq:vi4-beta}, shows that \(\varphi'\beta_{(A,\rho)}\sim\beta_{(B,\sigma)}\varphi\); it only uses that \(p'\) is surjective, that \(\rho_0\) is faithful, and that \(i'\otimes\Q\) is bijective. If one applies this to the projections of \(A\oplus B\), one finds as there that \(\beta_{(A,\rho)}\) depends only on \(\Gamma\), up to an inner automorphism, and that \(\varphi'\beta_\Gamma\sim\beta_\Delta\varphi\) for all homomorphisms \(\varphi\) between free groups of finite rank \(\ge2\).

To see that \(\beta_\Gamma\) is bijective we choose for \(A\) the group \(\Z^2\) and for \(\Gamma\) a subgroup of finite index of \(\mathrm{GL}_2(\Z)\). There are free subgroups of finite index of every rank \(m\ge2\). As \(E'\simeq E\), the group \(\rho_0(\Gamma')\) has finite index in \(\Aut(N)\). By~\eqref{eq:vi4-objectwise-beta} the group \(\rho_0(\beta(\Gamma))\) has finite index in the group of automorphisms of the lattice \(i'(A)\) of \(N\otimes\Q\), and this group is commensurable with \(\Aut(N)\). So \(\beta(\Gamma)\) has finite index \(d\) in \(\Gamma'\). Both groups are free of rank~\(m\), so \(m-1=d(m-1)\) and \(d=1\).

A free group of rank \(\le1\) is a retract of a free group of rank two. So the isomorphism \(\beta\) extends to these groups.
\end{proof}

\begin{lemma}\label{lem:vi4-objectwise-groups}
There is a natural transformation \(\theta\) from the identity functor of \(\mathcal G\) to the functor \(G\mapsto G'\) such that all homomorphisms \(\theta_G\colon G\to G'\) are injective.
\end{lemma}

\begin{proof}
For a set \(S\) let \(L_S\) be the free group with the basis \(S\). We use the following fact on a free group \(H\): the centralizer of a subgroup \(U\) of \(H\) is trivial if \(U\) is not commutative, and if \(U\ne1\) is commutative, it is the largest commutative subgroup that contains~\(U\). It follows that two homomorphisms \(u,v\colon L_S\to H\) are conjugate if their restrictions to \(L_T\) are conjugate for every finite subset \(T\) of~\(S\). For let \(u\ne1\), and for a finite set \(T\) with \(u(L_T)\ne1\) let \(W_T\) be the set of the \(w\in H\) with \(v=wuw^{-1}\) on \(L_T\). It is a coset of the centralizer of \(u(L_T)\). If \(T\) increases, the sets \(W_T\) decrease, and by the fact they become constant.

Let \(S\) be infinite. For a finite subset \(T\) with at least two elements let \(u_T\) be the composite of \(\beta\colon L_T\to L_T'\) and of \(L_T'\to L_S'\). By Lemma~\ref{lem:vi4-objectwise-elements} \(u_T\) is injective, so the centralizer of its image in the free group \(L_S'\) is trivial. Fix a set \(T_0\) with two elements and a representative of \(u_{T_0}\). For every finite \(T\supset T_0\) there is exactly one representative of \(u_T\) that extends it. These representatives are compatible, and they define a homomorphism \(\beta_S\colon L_S\to L_S'\). It is natural in \(L_S\) for all homomorphisms between free groups, since the two homomorphisms that one has to compare are conjugate on \(L_T\) for every finite~\(T\).

For a group \(G\) let \(h\colon L_S\to G\) be a surjective homomorphism. If \(n\) belongs to the kernel of \(h\), then \(h'\underline n'\) is trivial, so \(h'\beta_S(n)=1\). Hence there is a homomorphism \(\theta_G\colon G\to G'\) with \(\theta_Gh=h'\beta_S\). If \(k\colon L_T\to G\) is any homomorphism from a free group, then also \(\theta_Gk\sim k'\beta_T\). To see this one applies the construction to \((h,k)\colon L_{S\sqcup T}\to G\); the result agrees with \(\theta_G\) on the image of \(h\), which is \(G\). So \(\theta_G\) does not depend on \(h\), up to conjugation, and it is natural in~\(G\). For \(g\ne1\) the composite \(\theta_G\underline g\sim\underline g'\beta\) is not trivial, by Lemma~\ref{lem:vi4-objectwise-elements}. So \(\theta_G\) is injective.
\end{proof}

To show that \(\theta_G\) is surjective we need groups with very few endomorphisms. They come from the theorem that every ring whose additive group is free is the ring of endomorphisms of an abelian group.

\begin{lemma}\label{lem:vi4-objectwise-rigid}
Let \(G\) be a group, let \(S\) be an infinite set with more elements than \(G\), and let \(\Gamma=G*L_S\). There is an abelian group \(A\), of larger cardinality than \(\Gamma\), with an action of \(\Gamma\) such that \(\Z[\Gamma]\to\End(A)\) is bijective. The group \(E=A\rtimes\Gamma\) has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a subgroup of \(\Gamma\) that is isomorphic to \(\Gamma\) normalizes an abelian subgroup \(M\) of \(\Gamma\), then \(M=1\).
\item Let \(\delta\) be an endomorphism of the group \(\Gamma\), and let \(r\ne0\) be an endomorphism of the group \(A\) such that \(r(\gamma a)=\delta(\gamma)r(a)\) for all \(\gamma\in\Gamma\) and \(a\in A\). Then there are \(n\in\Z\) and \(s\in\Gamma\) with \(r(a)=nsa\) for all \(a\), and \(\delta(\gamma)=s\gamma s^{-1}\) for all~\(\gamma\). If \(n\ne\pm1\), then \(nA\ne A\).
\item Every surjective endomorphism \(e\) of \(E\) is bijective. It maps \(A\) to \(A\), and it induces an inner automorphism of~\(\Gamma\).
\end{enumerate}
\end{lemma}

\sourcecredit{The existence of \(A\) is a theorem of Dugas and G\"obel \cite[Corollary~5.4]{DugasGobel1982}, who use an idea of Shelah; for countable rings it is due to Corner \cite{Corner1963}. See also \cite{CornerGobel1985}. The lemma is ours.}

\begin{proof}
The additive group of the ring \(\Z[\Gamma]\) is free. By the theorem of Dugas and G\"obel there are torsion-free abelian groups \(A\) of arbitrarily large cardinality with \(\End(A)\simeq\Z[\Gamma]\). The group \(\Gamma\) acts on \(A\) by this isomorphism.

By the theorem of Kurosh \cite[p.~651]{Kurosch1934} every subgroup of \(\Gamma\) is a free product of infinite cyclic groups and of subgroups of conjugates of~\(G\). The center of a free product of two groups \(\ne1\) is trivial. So a subgroup of \(\Gamma\) whose center is not trivial is infinite cyclic or contained in a conjugate of~\(G\). This applies to the abelian subgroups \(M\ne1\) and to the centralizers of the elements \(\ne1\).

(a) Suppose that \(M\ne1\). If \(M\) is contained in a conjugate \(G_1\) of \(G\), then the normalizer of \(M\) is contained in \(G_1\), too, because \(G_1\cap gG_1g^{-1}=1\) for all \(g\notin G_1\). But \(G_1\) has fewer elements than \(\Gamma\). Otherwise \(M\) is infinite cyclic, a subgroup of index at most two of the normalizer centralizes \(M\), and this subgroup is infinite cyclic. But \(\Gamma\) contains free groups of rank two.

(b) The same argument shows that no element \(\ne1\) of \(\Gamma\) commutes with all elements of a subgroup of finite index. Let \(r=\sum_{s\in R}r_ss\) in \(\Z[\Gamma]\), with a finite set \(R\ne\emptyset\) and \(r_s\ne0\). The hypothesis says that \(r\gamma=\delta(\gamma)r\) in \(\Z[\Gamma]\). So \(R\gamma=\delta(\gamma)R\), and \(s\mapsto\delta(\gamma)^{-1}s\gamma\) defines an action of \(\Gamma\) on the finite set~\(R\). A subgroup \(\Gamma_1\) of finite index acts trivially, that is, \(\delta(\gamma)=s\gamma s^{-1}\) for all \(s\in R\) and \(\gamma\in\Gamma_1\). If \(s_1,s_2\in R\), then \(s_2^{-1}s_1\) commutes with all elements of \(\Gamma_1\), so \(s_1=s_2\). Hence \(R=\{s\}\), and \(\delta(\gamma)=s\gamma s^{-1}\) for all \(\gamma\in\Gamma\). If \(nA=A\), then the multiplication by \(n\) is an automorphism of the torsion-free group \(A\), so \(n\) is a unit of \(\Z[\Gamma]\), and \(n=\pm1\).

(c) The image of \(e(A)\) in \(\Gamma\) is a normal abelian subgroup, so it is trivial by~(a), and \(e(A)\subset A\). Let \(r=e|_A\), and let \(\delta\colon\Gamma\to\Gamma\) be the homomorphism induced by~\(e\). It is surjective. If \(r=0\), then \(E\) would be a quotient of \(\Gamma\), but \(E\) has more elements than~\(\Gamma\). So (b) can be applied. The homomorphism \(\delta\) is an inner automorphism, hence \(A\subset e(E)\) implies \(A=e(A)=nA\), so \(n=\pm1\), and \(e\) is bijective.
\end{proof}

\begin{proposition}\label{prop:vi4-objectwise-groups}
For every group \(G\) the homomorphism \(\theta_G\colon G\to G'\) is bijective.
\end{proposition}

\begin{proof}
Let \(\Gamma\), \(A\) and \(E=A\rtimes\Gamma\) be as in Lemma~\ref{lem:vi4-objectwise-rigid}. Since \(G\) is a retract of \(\Gamma\) and \(\Gamma\) is a retract of~\(E\), it is enough to show that \(\theta_E\) is surjective. We choose an isomorphism of \(E'\) with \(E\) and write \(E'=A_0\rtimes\Gamma_0\) accordingly, with \(A_0\simeq A\) and \(\Gamma_0\simeq\Gamma\). Let \(p\colon E\to\Gamma\) be the projection. As \(p'\) is surjective, \(p'(A_0)\) is a normal abelian subgroup of \(\Gamma'\simeq\Gamma\), so \(p'(A_0)=1\). Therefore the image \(\Delta\) of \(\theta_E(\Gamma)\) in \(\Gamma_0=E'/A_0\) is isomorphic to \(\Gamma\), since its image under \(\Gamma_0\to\Gamma'\) is conjugate to \(\theta_\Gamma(\Gamma)\). It normalizes the image of \(\theta_E(A)\) in \(\Gamma_0\). By part~(a) of the lemma this image is trivial, that is, \(\theta_E(A)\subset A_0\).

If we identify \(A_0\) with \(A\) and \(\Gamma_0\) with \(\Gamma\), then \(\theta_E\) defines an injective endomorphism \(r\) of \(A\) and an endomorphism \(\delta\) of \(\Gamma\) as in part~(b) of the lemma. So \(\delta\) is bijective, and \(r(a)=nsa\) with \(n\in\Z\) and \(s\in\Gamma\). We have to show that \(n=\pm1\). Suppose that a prime number \(p\) divides~\(n\). Then \(pA\ne A\). Let \(\overline E=E/pA=(A/pA)\rtimes\Gamma\) and let \(\kappa\colon E\to\overline E\) be the projection. We choose the representatives such that \(\kappa'\theta_E=\theta_{\overline E}\kappa\). As above, \(\overline E'\) has a normal subgroup \(\overline A_0\simeq A/pA\) with quotient \(\overline\Gamma_0\simeq\Gamma\), and the image of \(\theta_{\overline E}(\Gamma)\) in \(\overline\Gamma_0\) is isomorphic to~\(\Gamma\). It normalizes the image of \(\kappa'(A_0)\), because \(\theta_E(\Gamma)\) normalizes \(A_0\). By part~(a) it follows that \(\kappa'(A_0)\subset\overline A_0\). So for \(a\in A\) the element
\[
  \theta_{\overline E}(\kappa(a))=\kappa'(\theta_E(a))=\kappa'\bigl(\tfrac np\,sa\bigr)^p
\]
is trivial. But \(\theta_{\overline E}\) is injective, and \(\kappa(a)\ne1\) if \(a\notin pA\).
\end{proof}

So the restriction of \(\Phi\) to groups is isomorphic to the identity.

\subsection*{From groups to spaces}

For a connected space \(X\) we write \(X'\) for \(\Phi(X)\), and \(f'\) for \(\Phi(f)\). The maps \([BG,X]\to[BG,X']\), \(h\mapsto h'\theta_G\), are natural in \(G\in\mathcal G\). By Proposition~\ref{prop:vi4-density} there is exactly one map \(\theta_X\colon X\to X'\) with \(\theta_Xh=h'\theta_G\) for all groups \(G\) and all \(h\colon BG\to X\). As in the proof of Theorem~\ref{thm:vi4-inspiring}, the \(\theta_X\) form a natural transformation. We have to show that they are isomorphisms.

\begin{lemma}\label{lem:vi4-objectwise-pi1}
For every connected space \(X\) the homomorphism \(\pi_1(X)\to\pi_1(X')\) induced by \(\theta_X\) is bijective.
\end{lemma}

\begin{proof}
Let \(\Pi=\pi_1(X)\) and let \(c\colon X\to B\Pi\) be the canonical map. Since \(c'\theta_X=\theta_\Pi c\), the composite \(\pi_1(X)\to\pi_1(X')\to\Pi'\) is bijective. The groups \(\pi_1(X')\) and \(\Pi'\) are both isomorphic to \(\Pi\). If every surjective endomorphism of \(\Pi\) is bijective, the assertion follows. In general let \(E\) be the group of Lemma~\ref{lem:vi4-objectwise-rigid} for \(G=\Pi\), and let \(X_1\) be the homotopy fiber product of \(X\) and \(BE\) over~\(B\Pi\). Then \(\pi_1(X_1)=E\), and \(X\) is a retract of \(X_1\), because \(E\to\Pi\) has a section. By part~(c) of that lemma the assertion holds for \(X_1\), so it holds for~\(X\).
\end{proof}

\begin{lemma}\label{lem:vi4-objectwise-injective}
For every connected space \(X\) and every \(n\ge2\) the homomorphism \(\pi_n(X)\to\pi_n(X')\) induced by \(\theta_X\) is injective.
\end{lemma}

\begin{proof}
Suppose that \(y\in\pi_n(X)\) is not zero, but that \(\theta_Xy\) is trivial.

\emph{We may assume that \(\pi_1(X)\) is perfect.} Let \(H=\mathfrak A_5*\mathfrak A_5\), a perfect group, and let \(h\in H\) be an element of infinite order. Let \(X_0=X\vee S^1\), and let \(u\in\pi_1(X_0)\) be the class of the circle. For every \(g\in\pi_1(X)\) the element \(gu\) has infinite order. We take a copy \(BH_g\) of \(BH\) and connect it with \(X_0\) by a cylinder \(S^1\times[0,1]\) whose ends are attached along \(gu\) and along \(h\). Let \(X_1\) be the space that we obtain. In the largest commutative quotient of \(\pi_1(X_1)\) the elements \(gu\) become trivial, so \(u\) and all \(g\) become trivial, and \(\pi_1(X_1)\) is perfect. The universal covering of \(X_1\) is a union of copies of the universal coverings of \(X_0\) and of \(BH\), which are glued along lines in the pattern of a tree. The coverings of \(BH\) and the lines are contractible. So the universal covering of \(X_0\) is a retract of that of \(X_1\) up to homotopy, and \(\pi_n(X)\to\pi_n(X_0)\to\pi_n(X_1)\) is injective. As \(\theta\) is natural, we may replace \(X\) by \(X_1\).

\emph{A map that would have a section.} Let \(T\) be the torus \((S^1)^{n+1}\) with its usual cells, \(A\) its \(n\)-skeleton, \(\varphi\colon S^n\to A\) the attaching map of the cell of dimension \(n+1\), and \(\Lambda=\pi_1(A)=\pi_1(T)\simeq\Z^{n+1}\). Let \(E\) be the homotopy amalgamated sum of \(\varphi\colon S^n\to A\) and \(y\colon S^n\to X\), with the maps \(a\colon A\to E\) and \(j\colon X\to E\), and let \(p\colon E\to T\) be the map with \(pa\) the inclusion that is trivial on~\(X\). The map \(\theta_Ea\varphi=\theta_Ejy=j'\theta_Xy\) is trivial, so \(\theta_Ea\) extends to a map \(b\colon T\to E'\). The maps \(p'b\) and \(\theta_T\) from \(T\) to \(T'\) agree on \(A\). Since \(T'\simeq T\) is aspherical and \(\pi_1(A)=\pi_1(T)\), they are equal. But \(\theta_T\) is an isomorphism. As \(E'\simeq E\) and \(T'\simeq T\), it follows that there are maps \(T\xrightarrow{s}E\xrightarrow{r}T\) with composite~\(1\).

The group \(\pi_1(E)\) is the free product of \(\Lambda\) and \(\pi_1(X)\), and \(r_*\) is trivial on the perfect group \(\pi_1(X)\). By the theorem of Kurosh the abelian group \(s_*(\Lambda)\) of rank \(n+1\ge3\) is conjugate to a subgroup of one of the two factors, and since \(r_*s_*=1\), it is the factor \(\Lambda\). So \(s_*\) is conjugate to an endomorphism \(J\) of \(\Lambda\) that has a left inverse, that is, to an automorphism. We replace \(s\) by its composite with the homotopy equivalence of \(T\) that induces \(J^{-1}\). Then \(s_*\) is conjugate to the inclusion of~\(\Lambda\) in \(\pi_1(E)\).

\emph{The obstruction.} We compare the maps \(a\) and \(s|_A\) from \(A\) to \(E\), which agree on fundamental groups. The group \(\Lambda\subset\pi_1(E)\) acts on the \(\pi_k(E)\). We shall prove two things:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(H^k(T;\pi_k(E))=0\) for \(2\le k<n\);
\item there is a homomorphism \(\sigma\colon\pi_n(E)\to\pi_n(X)\) that is invariant under \(\Lambda\) and satisfies \(\sigma(a\varphi)=y\).
\end{enumerate}
By (i) and by obstruction theory we may assume that \(a\) and \(s|_A\) agree on the \((n-1)\)-skeleton. On the cells of dimension \(n\) they differ by a cochain \(d\in C^n(T;\pi_n(E))\). The map \(s\varphi\) is trivial, because \(s\) is defined on~\(T\). So the cochain of \(C^{n+1}(T;\pi_n(E))\) with the value \(a\varphi\) on the cell of dimension \(n+1\) is the coboundary of \(d\) or of \(-d\). By Poincaré duality \(H^{n+1}(T;\pi_n(E))\) is the group of coinvariants of \(\pi_n(E)\) under \(\Lambda\), so the class of \(a\varphi\) in this group is zero. This contradicts~(ii).

Let \(E_\infty\) be the fiber product of \(E\) and \(\R^{n+1}\) over \(T\). It is the union of the \(n\)-skeleton \(A_\infty\) of \(\R^{n+1}\), divided into cubes, and of a copy \(X_v\) of \(X\) for every \(v\in\Lambda\), attached along the boundary \(\varphi_v\colon S^n\to A_\infty\) of the cube with the index~\(v\). The space \(A_\infty\) is simply connected, and we take base points in it. Then \(\pi_k(E)=\pi_k(E_\infty)\) for \(k\ge2\), and \(\Lambda\) acts by translations.

\emph{Proof of}~(ii). Let \(v\in\Lambda\). If one contracts \(X_w\) to a point for all \(w\ne v\), then \(E_\infty\) becomes the union of \(X_v\) and of the complement of the open cube \(v\) in \(\R^{n+1}\), and this space is homotopy equivalent to~\(X\). So we obtain a homomorphism \(\sigma_v\colon\pi_n(E)\to\pi_n(X)\) with \(\sigma_v(\varphi_v)=y\) and \(\sigma_v(\varphi_w)=0\) for \(w\ne v\), and \(\sigma_v(\lambda x)=\sigma_{v-\lambda}(x)\) for \(\lambda\in\Lambda\). For a given \(x\in\pi_n(E)\) almost all \(\sigma_v(x)\) are zero. For \(x\) comes from the union of \(A_\infty\) and of the \(X_w\) for \(w\) in a finite set \(V\). Let \(\bar x\) be its image in \(\pi_n\) of the union of \(A_\infty\) and of the cubes \(w\in V\). This is the free abelian group with the basis \((\varphi_v)_{v\notin V}\), and for \(v\notin V\) the element \(\sigma_v(x)\) is the multiple of \(y\) by the coefficient of \(\varphi_v\) in~\(\bar x\). So we can put \(\sigma(x)=\sum_v\sigma_v(x)\).

\emph{Proof of}~(i). Let \(Q\) be the space that one obtains from \(\R^{n+1}\) by attaching a copy \(X_v\) of \(X\) at one point of every cube, compatibly with the translations. Up to cells of dimension \(n+1\) both \(E_\infty\) and \(Q\) consist of \(A_\infty\) and of copies of \(X\) that are attached at points. So \(\pi_k(E)=\pi_k(Q)\) for \(k<n\). For a subset \(V\) of \(\Lambda\) let \(Q_V\subset Q\) be the union of \(\R^{n+1}\) and of the \(X_v\) with \(v\in V\). It is a retract of \(Q\). The corresponding idempotent endomorphisms of \(\pi_k(Q)\) commute with each other. It follows that \(\pi_k(Q)\), for \(k\ge2\), is the direct sum of subgroups \(C_V\) for the non-empty finite subsets \(V\) of \(\Lambda\); here \(C_V\) consists of the elements of \(\pi_k(Q_V)\) whose images in \(\pi_k(Q_{V\setminus\{v\}})\) are zero for all \(v\in V\). A translation \(\lambda\) transforms \(C_V\) into \(C_{V+\lambda}\), and \(V+\lambda\ne V\) for \(\lambda\ne0\). So the \(\Lambda\)-module \(\pi_k(E)\) is of the form \(\Z[\Lambda]\otimes C\) with an abelian group~\(C\). By Poincaré duality \(H^k(T;\Z[\Lambda]\otimes C)=H_{n+1-k}(T;\Z[\Lambda]\otimes C)=H_{n+1-k}(\R^{n+1};C)=0\).
\end{proof}

\subsection*{The part of a homotopy group that is not decomposable}

Let \(n\ge2\). For simply connected spaces \(A_1,A_2\) let \(C_n(A_1,A_2)\) be the kernel of \(\pi_n(A_1\vee A_2)\to\pi_n(A_1)\times\pi_n(A_2)\). Let \(X\) be a connected space with the universal covering \(\widetilde X\). We denote by \(D_n(X)\) the image of \(C_n(\widetilde X,\widetilde X)\) in \(\pi_n(X)=\pi_n(\widetilde X)\) under the map \(\widetilde X\vee\widetilde X\to\widetilde X\) that is the identity on both parts, and we put \(U_n(X)=\pi_n(X)/D_n(X)\). These are functors of~\(X\), with an action of \(\pi_1(X)\). If \(X\) is \((n-1)\)-connected, then \(D_n(X)=0\).

\begin{lemma}\label{lem:vi4-objectwise-decomposable}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a map \(f\colon X\to Y\) of connected spaces induces isomorphisms on \(\pi_k\) for all \(k<n\), then \(D_n(X)\to D_n(Y)\) is surjective.
\item For simply connected spaces \(A_i\) one has \(U_n(\bigvee_iA_i)=\bigoplus_iU_n(A_i)\).
\item Let \(Y\) be obtained from \(X\) by attaching cells of dimension \(n+1\) along elements \(y_i\in\pi_n(X)\). Then \(U_n(Y)\) is the quotient of \(U_n(X)\) by the \(\Z[\pi_1(X)]\)-submodule that is generated by the images of the~\(y_i\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By a theorem of Ganea \cite{Ganea1965} the homotopy fiber of \(A_1\vee A_2\to A_1\times A_2\) is \(\Sigma(\Omega A_1\wedge\Omega A_2)\). As \(\pi_{n+1}(A_1\vee A_2)\to\pi_{n+1}(A_1\times A_2)\) is surjective, \(C_n(A_1,A_2)=\pi_n(\Sigma(\Omega A_1\wedge\Omega A_2))\). We may assume that \(X\) and \(Y\) are simply connected. The cofiber of \(\Omega X\to\Omega Y\) is \((n-2)\)-connected, and \(\Omega X\) and \(\Omega Y\) are connected. So the cofiber of \(\Omega X\wedge\Omega X\to\Omega Y\wedge\Omega Y\) is \((n-1)\)-connected. After suspension it is \(n\)-connected, and therefore \(C_n(X,X)\to C_n(Y,Y)\) is surjective.

(b) By induction and a passage to the limit it is enough to consider two spaces. By definition \(C_n(A_1,A_2)\subset D_n(A_1\vee A_2)\). So \(U_n(A_1\vee A_2)\) is the quotient of \(\pi_n(A_1)\oplus\pi_n(A_2)\) by the image of \(D_n(A_1\vee A_2)\). By the inclusions and the projections this image is \(D_n(A_1)\oplus D_n(A_2)\).

(c) The group \(\pi_n(Y)\) is the quotient of \(\pi_n(X)\) by the submodule generated by the \(y_i\), and \(D_n(X)\to D_n(Y)\) is surjective by~(a).
\end{proof}

\subsection*{Every element is reached}

\begin{lemma}\label{lem:vi4-objectwise-surjective}
Let \(n\ge2\), and suppose that for every connected space \(X\) and every \(k<n\) the homomorphism \(\pi_k(X)\to\pi_k(X')\) is bijective. Then \(\pi_n(X)\to\pi_n(X')\) is bijective for every connected space~\(X\).
\end{lemma}

The idea is to embed \(X\) as a retract in a space \(W\) in which every element of \(\pi_n\) is linked with an element of the fundamental group, up to decomposable elements. As \(\theta_W\) is bijective on the fundamental group, it has little freedom on~\(\pi_n(W)\).

\begin{proof}
Let \(\Pi=\pi_1(X)\) and \(M=U_n(X)\), a module over \(\Z[\Pi]\). Let \(Q\) be the free group with two generators \(\tau\) and \(\tau_1\), and let \(R=M*Q\) be the free product of the additive group of \(M\), whose elements are written \(t_m\), and of~\(Q\). The group \(R\) acts on \(B=\Z\oplus M\) as follows: \(Q\) acts trivially, and \(t_m(k,x)=(k,x+km)\). Let \(\iota=(1,0)\) and \(b_m=(0,m)=(t_m-1)\iota\). As a module over \(\Z[R]\) the group \(B\) is generated by \(\iota\) with the relations
\begin{equation}\label{eq:vi4-objectwise-B}
  (q-1)\iota=0,\quad(q-1)t_m\iota=0,\quad(t_m-1)(t_{m'}-1)\iota=0\qquad(q\in\{\tau,\tau_1\},\ m,m'\in M).
\end{equation}
Indeed, in the module defined by these relations the elements \(b_m=(t_m-1)\iota\) are fixed by \(R\), they depend additively on \(m\), and together with \(\iota\) they generate the additive group.

\emph{The space \(W\).} Let \(W_0=X\vee BR\vee S^n\) and \(\pi=\pi_1(W_0)=\Pi*R\). The class of \(S^n\) in \(\pi_n(W_0)\) is also denoted by \(\iota\). We attach cells of dimension \(n+1\) to \(W_0\), along the left sides of the equations~\eqref{eq:vi4-objectwise-B} and along the elements
\[
  (\tau-1)x-(t_m-1)\iota\qquad(x\in\pi_n(X),\ m\text{ the class of }x\text{ in }M).
\]
Let \(W\) be the result. The map \(W_0\to X\) that is the identity on \(X\) and trivial on \(BR\) and \(S^n\) sends all these elements to zero. So it extends to \(W\), and \(X\) is a retract of~\(W\).

\emph{The module \(N=U_n(W)\).} The universal covering of \(W_0\) is, up to homotopy, a wedge of copies of \(\widetilde X\) with the index set \(\pi/\Pi\) and of spheres \(S^n\) with the index set \(\pi\). By Lemma~\ref{lem:vi4-objectwise-decomposable} \(N\) is the quotient of \((\Z[\pi]\otimes_{\Z[\Pi]}M)\oplus(\Z[\pi]\otimes_{\Z[R]}B)\) by the submodule generated by the elements \((\tau-1)m-b_m\) with \(m\in M\). Let \(H\subset\pi\) be the free product of \(\Pi\) and \(\langle\tau\rangle\), which acts on \(M\) through the projection \(H\to\Pi\). There is an exact sequence
\begin{equation}\label{eq:vi4-objectwise-N}
  0\longrightarrow\Z[\pi]\otimes_{\Z[R]}B\longrightarrow N\longrightarrow\Z[\pi]\otimes_{\Z[H]}M\longrightarrow0.
\end{equation}
For \(H\) acts on a tree with the set of vertices \(H/\Pi\), in which every \(h\in H\) defines an edge from \(h\Pi\) to \(h\tau\Pi\). The chain complex of the tree, with coefficients in \(M\), gives the exact sequence
\[
  0\longrightarrow\Z[H]\otimes_{\Z}M\longrightarrow\Z[H]\otimes_{\Z[\Pi]}M\longrightarrow M\longrightarrow0,\qquad h\otimes m\longmapsto h\tau\otimes m-h\otimes m,
\]
and \eqref{eq:vi4-objectwise-N} follows if one applies \(\Z[\pi]\otimes_{\Z[H]}-\) to it.

\emph{Fixed elements.} We claim that
\begin{equation}\label{eq:vi4-objectwise-fixed}
  N^Q=B\qquad\text{and}\qquad N^\tau=B .
\end{equation}
We use the following facts on the free product \(\pi=\Pi*R\). If \(g\in\pi\) does not belong to \(R\), then \(R\cap gRg^{-1}=1\). If \(R\cap gHg^{-1}\ne1\), then \(gH=\varrho H\) for some \(\varrho\in R\), and \(R\cap gHg^{-1}=\varrho\langle\tau\rangle\varrho^{-1}\). For an element of \(H\) that is conjugate in \(\pi\) to an element of \(R\) is conjugate in \(H\) to a power of \(\tau\), as one sees from its cyclically reduced form; so the second fact follows from the first one.

The group \(\Z[\pi]\otimes_{\Z[R]}B\) is the direct sum of the \(gB\) for \(gR\in\pi/R\). The groups \(Q\) and \(\langle\tau\rangle\) are infinite, and by the first fact only the coset \(R\) has a finite orbit under one of them. As \(Q\) acts trivially on \(B\), the elements that are fixed by \(Q\), or by \(\tau\), are the elements of \(B\). The group \(\Z[\pi]\otimes_{\Z[H]}M\) is the direct sum of the \(gM\) for \(gH\in\pi/H\). By the second fact the stabilizer in \(Q\) of a coset \(gH\) is cyclic, so it has infinite index in \(Q\), and no element \(\ne0\) is fixed by \(Q\). If a power \(\tau^k\) with \(k\ne0\) stabilizes \(gH=\varrho H\), then \(\tau^k\in\varrho\langle\tau\rangle\varrho^{-1}\), so \(\varrho\in\langle\tau\rangle\), because \(\langle\tau\rangle\) is a free factor of \(R\). So the elements that are fixed by \(\tau\) are those of \(M\), the summand with the index~\(H\). This proves the first equation. Let \(v\in N^\tau\). By what we have seen \(v=m+w\) with \(m\in M\) and \(w\in\Z[\pi]\otimes_{\Z[R]}B\). Then \(0=(\tau-1)v=b_m+(\tau-1)w\). The component of \((\tau-1)w\) in \(B\) is zero, because \(\tau\) acts trivially on~\(B\). So \(b_m=0\), hence \(m=0\) and \(v=w\in B\).

\emph{The map \(f\).} Let \(E=A\rtimes\Gamma\) be the group of Lemma~\ref{lem:vi4-objectwise-rigid} for \(G=\pi\), and let \(W_1\) be the homotopy fiber product of \(W\) and \(BE\) over \(B\pi\). Then \(\pi_1(W_1)=E\), and \(W\) and \(X\) are retracts of~\(W_1\). We have \(U_n(W_1)=N\), where \(E\) acts by the projection \(E\to\Gamma\to\pi\). Choose an isomorphism \(\omega\colon W_1\to W_1'\). Both \(\omega\) and \(\theta_{W_1}\) induce isomorphisms of the fundamental groups. So there is an automorphism \(\alpha\) of \(E\) such that the homomorphism \(f\colon N\to N\) induced by \(\omega^{-1}\theta_{W_1}\) satisfies \(f(gx)=\alpha(g)f(x)\) for \(g\in E\). By part~(c) of Lemma~\ref{lem:vi4-objectwise-rigid} \(\alpha\) induces an inner automorphism of \(\Gamma\), and therefore an inner automorphism \(g\mapsto sgs^{-1}\) of~\(\pi\). If we replace \(f\) by \(s^{-1}f\), then \(f\) is linear over \(\Z[\pi]\).

By~\eqref{eq:vi4-objectwise-fixed} \(f(\iota)\in B\), so \(f(\iota)=c\iota+b_{m_0}\) with \(c\in\Z\) and \(m_0\in M\). Hence \(f(b_m)=(t_m-1)f(\iota)=cb_m\). For \(m\in M\) it follows that
\[
  (\tau-1)f(m)=f(b_m)=cb_m=(\tau-1)(cm),
\]
so \(f(m)-cm\in N^\tau=B\).

\emph{We have \(c=\pm1\).} Let \(K=K(\Z,n)\), and let \(d\) be the image of \(1\) under the homomorphism \(\Z=\pi_n(K)\to\pi_n(K')\simeq\Z\) induced by~\(\theta_K\). If \(p\) is a prime number and \(K_p=K(\Z/p,n)\), then \(\pi_n(K_p)\to\pi_n(K_p')\) is injective by Lemma~\ref{lem:vi4-objectwise-injective}. So the image of \(d\) in \(\pi_n(K_p')\simeq\Z/p\) is not zero, and \(p\) does not divide~\(d\). Hence \(d=\pm1\). The map \(W_0\to S^n\to K\) extends to a map \(\varepsilon\colon W_1\to W\to K\) with \(\varepsilon_*(\iota)=1\), because the elements along which the cells are attached are sent to zero. As \(K'\) is \((n-1)\)-connected, \(\varepsilon'\omega\colon W_1\to K'\) defines a homomorphism \(\eta\colon N\to\Z\) that is invariant under~\(\pi\). From \(\varepsilon'\theta_{W_1}=\theta_K\varepsilon\) we obtain \(\eta(f(\iota))=d\). But \(\eta(f(\iota))=c\,\eta(\iota)+\eta((t_{m_0}-1)\iota)=c\,\eta(\iota)\). So \(c\) divides \(d\).

\emph{End of the proof.} The image of \(f\) contains the \(b_m\), then \(\iota\), and then all \(m\in M\), since \(f(m)-cm\in B\). These elements generate \(N\), so \(f\) is surjective. In other words, \(\pi_n(W_1')\) is generated by the image of \(\pi_n(W_1)\) and by \(D_n(W_1')\). By the hypothesis and Lemma~\ref{lem:vi4-objectwise-decomposable}(a) the group \(D_n(W_1')\) is the image of \(D_n(W_1)\). So \(\pi_n(W_1)\to\pi_n(W_1')\) is surjective, and by Lemma~\ref{lem:vi4-objectwise-injective} it is bijective. As \(X\) is a retract of \(W_1\), the lemma follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vi4-objectwise-connected}]
By Lemma~\ref{lem:vi4-objectwise-pi1} and by induction on \(n\) with Lemma~\ref{lem:vi4-objectwise-surjective} the map \(\theta_X\) induces isomorphisms of all homotopy groups, for every connected space~\(X\). So it is an isomorphism.
\end{proof}

The part of the proof that is about groups only uses the values of the functor on groups. So it also gives the following statement.

\begin{corollary}\label{cor:vi4-objectwise-groups}
Every functor from the category \(\mathcal G\) of groups and outer homomorphisms to itself that transforms every group into an isomorphic one is isomorphic to the identity functor.
\end{corollary}
\section{Test categories}\label{sec:vi4-test-conditions}

\subsection*{Weak test categories}

\begin{definition}\label{def:vi4-weak-test}
A small category \(A\) is a \emph{weak test category} if for every small category \(C\) with a final object the presheaf \(i_A^*(C)\) of \eqref{eq:vi4-iA-star} is aspheric.
\end{definition}

\sourcecredit{The definition is Grothendieck's \cite[scans~37--39 and~80--82]{GrothCote134-3}. In \cite[1.3.7]{Malt2005Book} the last assertion of Theorem~\ref{thm:vi4-weak-test} is taken as the definition.}

For an object \((a,\varphi)\) of \(A/i_A^*(C)\), with \(\varphi\colon A/a\to C\), let \(\varepsilon_C(a,\varphi)=\varphi(\id_a)\). This defines the adjunction functor
\begin{equation}\label{eq:vi4-counit}
  \varepsilon_C\colon A/i_A^*(C)\longrightarrow C.
\end{equation}

\begin{theorem}\label{thm:vi4-weak-test}
The following conditions on a small category \(A\) are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is a weak test category.
\item For every small category \(C\) the functor \(\varepsilon_C\) is a weak equivalence.
\item For every small category \(C\) the functor \(\varepsilon_C\) is aspheric.
\item \(A\) is aspheric, and \(i_A^*\) transforms weak equivalences into weak equivalences.
\end{enumerate}
If they hold, then \(W=(i_A^*)^{-1}(W_A)\), and \(i_A\) and \(i_A^*\) induce inverse equivalences between \(W_A^{-1}\PSh(A)\) and \(\Hot\).
\end{theorem}
\sourcecredit{\citet[scans~37--39 and~80--82]{GrothCote134-3}; \citet[Proposition~1.3.9]{Malt2005Book}.}

\begin{proof}
Let \(c\) be an object of \(C\). An object of \((A/i_A^*(C))/c\) is an object \((a,\varphi)\) with an arrow \(\varphi(\id_a)\to c\). As \(\id_a\) is the final object of \(A/a\), this is the same thing as a functor \(A/a\to C/c\) over \(C\). So
\begin{equation}\label{eq:vi4-slice-counit}
  \bigl(A/i_A^*(C)\bigr)/c\;\simeq\;A/i_A^*(C/c).
\end{equation}
Since \(C/c\) has a final object, (i) implies~(iii). By Proposition~\ref{prop:vi4-elements}(b), (iii) implies~(ii). Assume~(ii). For the category \(e\) with one arrow \(i_A^*(e)\) is the final presheaf, so \(A\) is aspheric, and~(iv) follows from the commutative squares formed by \(\varepsilon_C\) and \(\varepsilon_{C'}\). Assume~(iv), and let \(C\) have a final object. Then \(C\to e\) is a weak
equivalence, so is \(i_A^*(C)\to e_A\), and \(i_A^*(C)\) is aspheric because \(A\) is.

If the conditions hold, the squares show that \(W\) is the inverse image of \(W_A\). For a presheaf \(F\) let \(\eta_F\colon F\to i_A^*i_A(F)\) be the adjunction morphism. The composite of \(i_A(\eta_F)\) and \(\varepsilon_{A/F}\) is the identity. So \(\eta_F\) is a weak equivalence. Therefore the two functors induced on the localizations are inverse to each other.
\end{proof}

The following criterion does not mention the functor \(i_A^*\). It will allow us in Section~\ref{sec:vi4-weak-topos} to extend the notion to all topoi. An object \(I\) is \emph{injective} if every morphism from a subobject of an object \(G\) to \(I\) can be extended to~\(G\).

\begin{proposition}\label{prop:vi4-injective}
A small category \(A\) is a weak test category if and only if every injective presheaf on \(A\) is aspheric.
\end{proposition}

\begin{proof}
Let \(C\) be a small category with a final object \(\omega\). The presheaf \(i_A^*(C)\) is injective. For let \(F\) be a subpresheaf of \(G\). A morphism from \(F\) to \(i_A^*(C)\) is a functor from \(A/F\) to~\(C\). In \(A/G\) there are no arrows from an object outside \(A/F\) to an object of \(A/F\), so we can extend the functor to \(A/G\) by sending the other objects to~\(\omega\). Hence \(A\) is a weak test category if all injective presheaves are aspheric.

Conversely, let \(A\) be a weak test category and \(I\) an injective presheaf. Let \(C\) be the category that one obtains from \(A/I\) by adding a final object. The inclusion of \(A/I\) in \(C\) corresponds to a morphism \(I\to i_A^*(C)\). It sends \(x\in I(a)\) to a functor \(A/a\to C\) with the value \((a,x)\) at \(\id_a\), so it is a monomorphism. Since \(I\) is injective, it is a retract of \(i_A^*(C)\), which is aspheric. A retract of a contractible space is contractible.
\end{proof}
\sourcecredit{That \(i_A^*(C)\) is injective is \cite[Lemma~4.1.17]{Cisinski2006}. For local test categories there is a similar criterion \cite[Theorem~4.1.19]{Cisinski2006}: every morphism with the right lifting property for monomorphisms has to be a weak equivalence. We did not find the proposition in the literature.}

\subsection*{Intervals}

An \emph{interval} of \(\PSh(A)\) is a presheaf \(I\) with two sections \(\delta_0,\delta_1\colon e\to I\). It is \emph{separating} if there is no object \(a\) of \(A\) over which \(\delta_0\) and \(\delta_1\) are equal. We will need the interval
\begin{equation}\label{eq:vi4-lawvere}
  \begin{aligned}
  L_A&=i_A^*([1]),\\
  L_A(a)&=\{\text{functors }A/a\to[1]\}\simeq\{\text{sieves of }A/a\}=\{\text{subobjects of }a\},
  \end{aligned}
\end{equation}
the \emph{Lawvere object} of the topos. Here a functor \(\varphi\colon A/a\to[1]\) corresponds to the sieve \(\varphi^{-1}(0)\). The presheaf \(L_A\) represents the functor \(F\mapsto\{\text{subobjects of }F\}\). It has the section \(0\), which corresponds to the empty subobject, the section \(1\), which corresponds to the full one, and the composition law \(\cap\), for which \(1\) is a unit and
\(0\) is a zero element. It is separating.

\begin{lemma}\label{lem:vi4-homotopy-lemma}
Let \(I\) be an interval that is aspheric over \(e\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(F\) be a presheaf with a section \(s\colon e\to F\), and let \(h\colon I\times F\to F\) be a morphism with \(h(\delta_0,x)=x\) and \(h(\delta_1,x)=s\). Then \(F\) is aspheric over \(e\).
\item Let \(L\) be an interval with a composition law for which \(\delta_1^L\) is a left unit and \(\delta_0^L\) a left zero element. If there is a morphism of intervals \(I\to L\), then \(L\) is aspheric over \(e\).
\item If \(I\) is separating, then \(L_A\) is aspheric over \(e\).
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[scans~60--62]{GrothCote134-3}; \citet[Section~1.4]{Malt2005Book}.}

\begin{proof}
(a) The projection \(I\times F\to F\) is a weak equivalence, and \(\delta_0\times F\) and \(\delta_1\times F\) are sections of it. So they induce the same morphism in \(\Hot\), and the composites with \(h\) show that the composite \(F\to e\to F\) induces the identity of \(|A/F|\). As \(e\to F\to e\) is the identity, \(F\to e\) is a weak equivalence. The hypotheses are preserved if one replaces \(A\) by \(A/a\), so \(F\times a\to a\) is a weak
equivalence for every \(a\).

(b) If \(\varphi\colon I\to L\) is the morphism, apply (a) to \(h(t,x)=\varphi(t)\cdot x\), with the roles of \(\delta_0\) and \(\delta_1\) exchanged.

(c) Let \(\varphi\colon I\to L_A\) be the morphism that corresponds to the subobject \(\delta_1(e)\) of \(I\). Its composite with \(\delta_1\) is the section \(1\). Its composite with \(\delta_0\) corresponds to the subobject of \(e\) over which \(\delta_0=\delta_1\), which is empty. So \(\varphi\) is a morphism of intervals, and (b) applies.
\end{proof}

Part~(a) contains a criterion that Grothendieck states on scan~51. Let \(I\) be an interval such that \(a\times I\) is aspheric for all \(a\in A\), and suppose that every object \(a\) of \(A\) has a section and can be contracted to it along \(I\), as \(F\) in~(a). Then all products \(a\times b\) of two objects of \(A\) are aspheric. For the category \(\Delta\) one takes \(I=[1]\) and contracts \([n]\) to its last vertex. So the asphericity of \(\Delta^m\times\Delta^n\) follows from that of the prisms \(\Delta^m\times\Delta^1\).

\subsection*{Local test categories and test categories}

\begin{definition}\label{def:vi4-test}
Let \(A\) be a small category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(A\) is a \emph{local test category} if \(A/a\) is a weak test category for every object \(a\) of \(A\).
\item \(A\) is a \emph{test category} if it is a local test category and aspheric.
\item \(A\) is \emph{totally aspheric} if it is not empty and if the presheaf \(a\times b\) is aspheric for all objects \(a\) and \(b\) of \(A\). A \emph{strict test category} is a test category that is totally aspheric.
\end{enumerate}
\end{definition}

\sourcecredit{\citet[scans~42--47 and~82--84]{GrothCote134-3}; \citet[1.5.2, 1.6.3 and~1.6.7]{Malt2005Book}.}

\begin{theorem}\label{thm:vi4-local-test}
The following conditions on a small category \(A\) are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is a local test category.
\item The Lawvere object \(L_A\) is aspheric over the final presheaf \(e\).
\item There is a separating interval of \(\PSh(A)\) that is aspheric over \(e\).
\end{enumerate}
If they hold, then for every small category \(C\) with a final object the presheaf \(i_A^*(C)\) is aspheric over \(e\), and \(A/F\) is a local test category for every presheaf \(F\) on \(A\). A test category is a weak test category.
\end{theorem}
\sourcecredit{\citet[scans~44, 53, 61--65 and~82--84]{GrothCote134-3}; \citet[Theorem~1.5.6 and Remark~1.5.4]{Malt2005Book}; \citet[Theorem~4.1.19]{Cisinski2006}.}

\begin{proof}
The restriction of \(i_A^*(C)\) to \(A/a\) is \(i_{A/a}^*(C)\). So (i) means that \(i_A^*(C)\) is aspheric over \(e\) for every \(C\) with a final object. For \(C=[1]\) this gives~(ii), and (ii) implies~(iii). By Lemma~\ref{lem:vi4-homotopy-lemma}(c), (iii) implies~(ii). Assume~(ii), and let \(C\) have a final object \(\omega\). The arrows \(x\to\omega\) define a functor \([1]\times C\to C\) that is the identity on
\(\{0\}\times C\) and constant on \(\{1\}\times C\). The functor \(i_A^*\) commutes with products, so we obtain a homotopy \(L_A\times i_A^*(C)\to i_A^*(C)\) between the identity and a constant morphism, and \(i_A^*(C)\) is aspheric over \(e\) by Lemma~\ref{lem:vi4-homotopy-lemma}(a).

The category \((A/F)/(a,x)\) is \(A/a\). So \(A/F\) is a local test category if \(A\) is. If moreover \(A\) is aspheric, then a presheaf that is aspheric over \(e\) is aspheric.
\end{proof}

The weak test categories, the test categories and the strict test categories are three different classes, as we will see in Section~\ref{sec:vi4-tc-examples}. For the last two the conditions of the theorem can be checked in examples. For a weak test category one has to consider all categories \(C\) with a final object, or all injective presheaves.
\section{Total asphericity}\label{sec:vi4-dichotomy}

Total asphericity is the condition that the functor \(F\mapsto|A/F|\) commutes with products. It is satisfied by \(\Delta\), and for a while Grothendieck thought that it was indispensable. In his numbering the conditions are \cite[scans~40--42]{GrothCote134-3}: T~1, \(A\) is aspheric; T~2, the products \(a\times b\) are aspheric; T~3, there is a
separating interval that is aspheric. We show that T~2 alone is almost sufficient.

The condition has also been studied from another side. A small category \(D\) is \emph{homotopy sifted} if homotopy colimits over \(D\) commute with finite products. By Rosický this is the case if and only if \(D\) is not empty and its diagonal is homotopy final, that is, if and only if \(D^{\op}\) is totally aspheric
\cite[Theorem~4.4 and Remark~4.5]{Rosicky2007}; see also \cite[Section~5.5.8]{LurieHTT}. Filtered categories are homotopy sifted, and so is \(\Delta^{\op}\). In this language Theorem~\ref{thm:vi4-dichotomy} says that a homotopy sifted small category \(D\) is filtered, or \(D^{\op}\) is a strict test category.

In \emph{Les D\'erivateurs} Grothendieck uses the same words for another property. There a category \(C\) is called totally aspheric if for every functor \(f\colon C\to D\) the category of elements of the presheaf \(f_!(1)\) on \(D\) is aspheric, where \(1\) is the final presheaf on \(C\); see \cite[Definition~1(b), manuscript pp.~88--89]{GrothendieckDerivateursXII} and \cite[Sections~2.1--2.2]{TomeVIB}. Throughout this chapter we use the first meaning. For the difference on the very same diagrams, compare the diagonal of \(A\) with the actions of \(C=A^{\op}\) in Chapter~\ref{ch:vi4-linearization}, p.~\pageref{vi4-total-actions}.

Recall that a category \(A\) is \emph{cofiltered} if it is not empty, if for two objects \(a,b\) there are always arrows \(c\to a\) and \(c\to b\), and if for two arrows \(f,g\colon b\to a\) there is an arrow \(k\) with \(fk=gk\).

\begin{theorem}\label{thm:vi4-dichotomy}
Let \(A\) be a totally aspheric small category. Then exactly one of the following two cases occurs.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(A\) is a strict test category.
\item \(A\) is cofiltered. Then for every presheaf \(F\) on \(A\) the space \(|A/F|\) is discrete.
\end{enumerate}
Conversely, a strict test category and a cofiltered category are totally aspheric.
\end{theorem}

\begin{proof}
For presheaves \(F\) and \(G\) the functor \(A/(F\times G)\to A/F\times A/G\) is aspheric: its category over the object \(((a,x),(b,y))\) is \(A/(a\times b)\). So
\begin{equation}\label{eq:vi4-product-formula}
  |A/(F\times G)|\simeq|A/F|\times|A/G|.
\end{equation}
For \(F=G=e\) this says that the diagonal map \(|A|\to|A|\times|A|\) is an equivalence. The category \(A\) is connected, since \(a\times b\) is not empty for all \(a,b\). So the homotopy groups of \(|A|\) are trivial, and \(A\) is aspheric.

Write \(L=L_A\) and \(|L|=|A/L|\). By \eqref{eq:vi4-product-formula} the law \(\cap\) defines a law \(|L|\times|L|\to|L|\). The two sections of \(L\) define points \(0\) and \(1\) of \(|L|\), and the maps \(x\mapsto1\cap x\) and \(x\mapsto0\cap x\) from \(|L|\) to itself are homotopic to the identity and to the constant map \(0\).

\emph{First case: \(0\) and \(1\) belong to the same component of \(|L|\).} Then the identity of \(|L|\) is homotopic to a constant map, so \(L\) is aspheric. By \eqref{eq:vi4-product-formula} \(L\) is aspheric over \(e\), and \(A\) is a test category by Theorem~\ref{thm:vi4-local-test}.

\emph{Second case: \(0\) and \(1\) belong to different components.} Let \(U\) be a subobject of an object \(a\), and let \([U]\in\pi_0(|L|)\) be the component of the corresponding element of \(L(a)\). If \(U\) is empty, then \([U]=[0]\). If \(U\) contains some \(u\colon b\to a\), then the restriction of \(U\) along \(u\) is full, and \([U]=[1]\). For \(f\colon b\to a\) we have \([f^{-1}(U)]=[U]\). So \(f^{-1}(U)\) is not empty if \(U\) is
not empty. If \(U\) is the subobject generated by an arrow \(g\colon c\to a\), this says that there are arrows \(k\colon d\to b\) and \(l\colon d\to c\) with \(fk=gl\).

Let \(F\) be a presheaf. Say that \(x\in F(b)\) and \(y\in F(c)\) are related if there are \(k\colon d\to b\) and \(l\colon d\to c\) with \(xk=yl\). By what we have just proved this relation is transitive, so \(x\) and \(y\) are related if and only if they belong to the same connected component of \(A/F\). Now let \(f,g\colon b\to a\) be two arrows. The presheaf \(a\times a\) is connected. Its elements \((f,g)\) over \(b\) and \((1,1)\) over
\(a\) are therefore related: there are \(k\colon d\to b\) and \(l\colon d\to a\) with \(fk=l=gk\). Moreover \(a\times b\) is not empty. So \(A\) is cofiltered.

If \(A\) is cofiltered, then \(|A/F|\) is the colimit of the sets \(F(a)\) over the filtered category \(A^{\op}\), and a filtered colimit of sets in \(\cS\) is a set. So \(A\) is not a weak test category, by Theorem~\ref{thm:vi4-weak-test}. Filtered colimits commute with finite products, so \(|A/(a\times b)|\) is the product of \(|A/a|\) and \(|A/b|\), that is, a point.
\end{proof}

\sourcecredit{That for a totally aspheric category the conditions of being a weak test category, a local test category and a strict test category are equivalent, and that they hold if and only if \(L_A\) is aspheric, is in \cite[Proposition~1.6.8]{Malt2005Book}. That cofiltered categories are totally aspheric is \cite[Remark~4.5]{Rosicky2007}. The alternative in the theorem is ours.}

The existence of the arrows \(k\) and \(l\) with \(fk=gl\) is the Ore condition. A non-empty category that satisfies it is neither a weak test category nor a local test category, whether it is totally aspheric or not. Indeed, by the Ore condition the restrictions of non-empty sieves are not empty. So \(L_A\) is the sum of the subpresheaf of the empty sieves and of the subpresheaf of the non-empty sieves, and neither \(L_A\) nor any \(L_A\times a\) is connected.

\begin{corollary}\label{cor:vi4-strict-criterion}
Let \(A\) be a totally aspheric small category, for instance a non-empty small category with products of two objects. Then \(A\) is a strict test category if and only if there are two arrows \(f,g\colon b\to a\) in \(A\) such that \(fk\ne gk\) for all arrows \(k\) with target \(b\).
\end{corollary}

\begin{proof}
If there are no such arrows, then \(A\) is cofiltered, because \(a\times b\) is not empty. The converse is clear from the theorem.
\end{proof}

So for categories with products the interval disappears from the criterion. For instance, let \(k\) be an algebraically closed field. The category of non-empty algebraic varieties over \(k\) is equivalent to a small one, it has products, and two different points of a variety define arrows that no arrow equalizes. So it is a strict test category. The same is true for the full subcategories of the affine varieties, and of the smooth connected ones.

\subsection*{The theorem on strict test categories}

On scan~47 of cote~134-3 Grothendieck collects his results in a theorem. In his numbering, condition~(i) says that the functor \(\PSh(A)\to\Hot\) commutes with finite products and is a localization functor, that is, that it induces an equivalence \(W_A^{-1}\PSh(A)\to\Hot\). Condition~(ii) says that \(i_A\) and \(i_A^*\) induce inverse equivalences and that the functor
\(\PSh(A)\to\Hot\) commutes with finite products. Condition~(iii) is the conjunction of T~1, T~2 and T~3. The theorem says that they are equivalent. Two weeks later he became doubtful whether (i) implies the others. In the margin, in the note~(37), and in a remark in the next chapter he says that (i) is presumably too weak. One will have to add the assumption that \(i_A^*\) is model preserving, and he is unsure whether a condition on \(i_A\) alone can suffice \cite[scan~88, Remark~3]{GrothCote134-4}. The assumption on \(i_A\) alone is enough.

\begin{corollary}\label{cor:vi4-strict-theorem}
For a small category \(A\) the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functor \(i_A\) induces an equivalence \(W_A^{-1}\PSh(A)\to\Hot\), and \(F\mapsto|A/F|\), as a functor from \(\PSh(A)\) to \(\Hot\), commutes with finite products.
\item \(A\) is a strict test category.
\item \(A\) is totally aspheric, and there is a presheaf \(F\) on \(A\) for which \(|A/F|\) is not discrete.
\end{enumerate}
\end{corollary}

\begin{proof}
Assume~(i). The final presheaf goes to a final object, so \(A\) is aspheric, and \(|A/(a\times b)|\simeq|A/a|\times|A/b|\) is a point. So \(A\) is totally aspheric. Every space is isomorphic to some \(|A/F|\), and (iii) holds. By Theorem~\ref{thm:vi4-dichotomy}, (iii) implies~(ii). Finally (ii) implies~(i), by \eqref{eq:vi4-product-formula} and Theorem~\ref{thm:vi4-weak-test}.
\end{proof}

\sourcecredit{The equivalence of the three conditions of scan~47, with a stronger form of~(i), is Grothendieck's. The corollary answers his question whether the condition on \(i_A\) alone is enough; the proof is ours.}

Without the condition on products an assumption on \(i_A\) alone is not enough: see Counterexample~\ref{ce:vi4-pseudo-test}.

\begin{remark}\label{rem:vi4-spaces-irreducible}
For the topos of sheaves on a topological space \(X\) total asphericity means that \(X\) is irreducible. For a connected space \(X\) the Lawvere object is disconnected exactly if \(X\) is irreducible \cite[scans~53--54]{GrothCote134-3}. Therefore the topos of a topological space is never strictly modelizing, as Grothendieck remarks. Theorem~\ref{thm:vi4-dichotomy} is the analogue of this observation for the topoi \(\PSh(A)\): there the
second case is the irreducible one. For topoi in general see Proposition~\ref{prop:vi4-topos-modelizing}(c). In Section~\ref{sec:vi4-ordered} we will see topological spaces whose topos is modelizing in the weaker sense, among them the Hilbert cube.
\end{remark}
\section{Topoi as models for homotopy types}\label{sec:vi4-weak-topos}

\subsection*{The question}

A category of presheaves is a topos, and we have seen that the weak equivalences of \(\PSh(A)\) can be described by this topos alone. So one can ask of any topos whether it is a model for the homotopy types. On scan~48 of cote~134-3 Grothendieck writes that a modelizing topos would generalize an elementary modelizer, and on scans~51--55 he translates his conditions T~2 and~T~3 into the language of topoi. Two questions remain.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is such a topos really a model for homotopy types (scans~55 and~69)?
\item Can the condition that \(A\) is a weak test category be read off from the topos \(\PSh(A)\) (scan~84)? This does not look so clear to him, because the definition uses the functor \(i_A^*\). For another topos one could take a small generating subcategory in place of~\(A\), but then one has to see that the condition is independent of the generating site.
\end{enumerate}
The first question was answered by Cisinski \cite{Cisinski2003Faisceaux}. The answer to the second one is that the injective objects have to be aspheric. This condition makes sense in every topos.

\subsection*{Locally aspheric topoi}

Let \(\mathcal T\) be a topos with the final object~\(e\). We call a space \emph{truncated} if its homotopy groups vanish above some degree. For a truncated space \(K\) let \(K_{\mathcal T}\) be the constant stack on \(\mathcal T\) with the value~\(K\). The space \(K_{\mathcal T}(F)\) of its sections over an object \(F\) is described by the cohomology of the induced topos \(\mathcal T_{/F}\) with constant coefficients, and it is the space of maps to \(K\) from the homotopy type of \(\mathcal T_{/F}\) in the sense of Artin, Mazur and Verdier \cite{ArtinMazur1969}. In general this homotopy type is only a pro-object. The object \(F\) is \emph{aspheric} if \(K\to K_{\mathcal T}(F)\) is an equivalence for all truncated spaces \(K\). This means that \(\mathcal T_{/F}\) is connected and that its cohomology with constant coefficients vanishes in positive degrees, also for non-commutative groups in degree~\(1\). A morphism \(F\to G\) is a \emph{weak equivalence} if \(K_{\mathcal T}(G)\to K_{\mathcal T}(F)\) is an equivalence for all~\(K\). The set of the weak equivalences is denoted by~\(W_{\mathcal T}\). An object \(F\) is \emph{aspheric over}~\(e\) if \(F\times G\to G\) is a weak equivalence for every object~\(G\). The topos \(\mathcal T\) is \emph{aspheric} if \(e\) is, and it is \emph{locally aspheric} if it has a small generating full subcategory \(A\) whose objects are aspheric (scans~51--52). For \(\mathcal T=\PSh(A)\) we can take the representable presheaves. For the topos of the sheaves on a topological space we can take the weakly contractible open sets if they form a base (Lemma~\ref{lem:vi4-contractible-base}).

If \(A\) is such a subcategory, then \(\mathcal T\) is the category of sheaves on \(A\) for the topology induced by the canonical topology of~\(\mathcal T\) \cite[Exposé~IV, Corollaire~1.2.1]{SGA4}. We will regard the objects of \(\mathcal T\) as presheaves on~\(A\), and we denote the sheaf associated with a presheaf \(F\) by~\(\mathbf aF\).

\begin{lemma}\label{lem:vi4-topos-comparison}
Let \(A\) be a small generating full subcategory of \(\mathcal T\) whose objects are aspheric.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every presheaf \(F\) on \(A\) and every truncated space \(K\) one has \(K_{\mathcal T}(\mathbf aF)\simeq\Map(|A/F|,K)\), naturally in \(F\) and~\(K\). So \(|A/F|\) is the homotopy type of the topos \(\mathcal T_{/\mathbf aF}\).
\item A morphism of \(\mathcal T\) is a weak equivalence if and only if it belongs to \(W_A\). An object of \(\mathcal T\) is aspheric, or aspheric over~\(e\), if and only if it has this property in \(\PSh(A)\).
\item For every presheaf \(F\) on \(A\) the morphism \(F\to\mathbf aF\) belongs to \(W_A\). The inclusion of \(\mathcal T\) in \(\PSh(A)\) and the functor \(\mathbf a\) induce inverse equivalences between \(W_{\mathcal T}^{-1}\mathcal T\) and \(W_A^{-1}\PSh(A)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since the objects of \(A\) are aspheric, the restriction of \(K_{\mathcal T}\) to \(A\) is the constant presheaf~\(K\). As \(K_{\mathcal T}\) is a stack, the space \(K_{\mathcal T}(\mathbf aF)\) is the space of the morphisms from \(F\) to this constant presheaf, that is, of the maps to \(K\) from the colimit of \(F\) over~\(A^{\op}\). By Proposition~\ref{prop:vi4-elements}(a) this colimit is~\(|A/F|\).

(b) A map of spaces is an equivalence if and only if it induces equivalences on the spaces of maps to all truncated spaces. So the assertion on weak equivalences follows from~(a), applied to sheaves~\(F\). In \(\mathcal T\) and in \(\PSh(A)\) an object \(F\) is aspheric over \(e\) if and only if \(F\times a\) is aspheric for all \(a\in A\), and the products are the same.

(c) The presheaves \(F\) and \(\mathbf aF\) have the same associated sheaf. So \(F\to\mathbf aF\) belongs to \(W_A\) by~(a), and the rest follows.
\end{proof}
\sourcecredit{As a statement on morphisms of topoi (c) is contained in \cite[Proposition~4.2.3]{Cisinski2003Faisceaux}.}

In particular a locally aspheric topos \(\mathcal T\) has the homotopy type of the small category~\(A\). For such a topos the construction of Verdier, Artin and Mazur is not needed. This is what Grothendieck has in mind on scan~56, where he objects to describing a homotopy type by a large projective system of semisimplicial objects if one already knows a category that has it.

\subsection*{Weakly modelizing topoi}

\begin{theorem}\label{thm:vi4-weak-intrinsic}
Let \(\mathcal T\) be a topos and \(A\) a small generating full subcategory of \(\mathcal T\) whose objects are aspheric. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is a weak test category.
\item Every injective object of \(\mathcal T\) is aspheric.
\end{enumerate}
\end{theorem}

The second condition does not mention~\(A\). So if one of these subcategories is a weak test category, then all of them are, and this is the independence that Grothendieck was looking for. We call a topos \emph{weakly modelizing} if it is locally aspheric and if its injective objects are aspheric.

\begin{corollary}\label{cor:vi4-weak-intrinsic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\) and \(A'\) be small categories whose categories of presheaves are equivalent. Then \(A\) is a weak test category if and only if \(A'\) is one.
\item If \(\mathcal T\) is a weakly modelizing topos, then the functor that associates with \(F\) the homotopy type of \(\mathcal T_{/F}\) induces an equivalence \(W_{\mathcal T}^{-1}\mathcal T\to\Hot\).
\end{enumerate}
\end{corollary}

\begin{proof}
(a) We apply the theorem to the topos \(\PSh(A)\simeq\PSh(A')\) and to the two subcategories formed by the representable presheaves. (b) follows from the theorem, Lemma~\ref{lem:vi4-topos-comparison} and Theorem~\ref{thm:vi4-weak-test}.
\end{proof}

\begin{proof}[Proof of the theorem]
By Proposition~\ref{prop:vi4-injective}, condition~(i) means that every injective presheaf on \(A\) is aspheric. The functor \(\mathbf a\) preserves monomorphisms. So its right adjoint, the inclusion of \(\mathcal T\) in \(\PSh(A)\), preserves injective objects, and (i) implies~(ii) by Lemma~\ref{lem:vi4-topos-comparison}(b).

Assume~(ii). For an object \(X\) of \(\mathcal T\) let \(\widetilde X\) be the object that represents the partial morphisms to~\(X\): a morphism \(F\to\widetilde X\) is a pair \((U,s)\) consisting of a subobject \(U\) of \(F\) and a morphism \(s\colon U\to X\). Such pairs glue. For the construction by graphs in \(\Omega^X\), see the proof of Theorem~\ref{thm:vi1-codense-topos}. It is injective, because a partial morphism from a subobject of \(G\) to \(X\) is also a partial morphism from \(G\) to~\(X\). A morphism \(f\colon X\to Y\) induces the morphism \((U,s)\mapsto(U,fs)\) from \(\widetilde X\) to~\(\widetilde Y\). There are two morphisms to \(\widetilde X\) that are natural in~\(X\): the inclusion \(X\to\widetilde X\), which corresponds to the pair \((X,\id_X)\), and the morphism \(e\to\widetilde X\) that corresponds to the empty subobject of~\(e\).

Let \(I\) be an injective presheaf on~\(A\), and let \(\widetilde I\) be the presheaf of the partial morphisms to~\(I\), formed in \(\PSh(A)\). Since \(I\) is injective, the inclusion \(I\to\widetilde I\) has a retraction \(\rho\colon\widetilde I\to I\). Let \(X\) be an object of \(\mathcal T\) and \(\psi\colon X\to I\) a morphism of presheaves on~\(A\). For \(a\in A\) the elements of \(\widetilde X(a)\) are the pairs \((U,s)\) with a subobject \(U\) of \(a\) in \(\mathcal T\) and a morphism \(s\colon U\to X\). We define
\[
  \psi'\colon\widetilde X\longrightarrow I,\qquad\psi'(U,s)=\rho(U,\psi s).
\]
This morphism extends~\(\psi\). Its composite with \(e\to\widetilde X\) is the section \(\omega=\rho(\varnothing)\) of \(I\) that belongs to the empty partial morphism, and it does not depend on \(X\) and~\(\psi\). Here we use that the initial object of \(\mathcal T\) is the empty presheaf on~\(A\), because an aspheric object is not empty.

Let \(B\) be the smallest full subcategory of \(\mathcal T\) that contains \(A\) and \(e\) and that contains \(\widetilde X\) if it contains~\(X\). It is small. Its objects are aspheric, because \(e\) and the objects \(\widetilde X\) are injective. Let \(B/I\) be the category of the pairs \((X,\psi)\) with \(X\in B\) and \(\psi\colon X\to I\). We have found morphisms
\[
  (X,\psi)\longrightarrow(\widetilde X,\psi')\longleftarrow(e,\omega)
\]
of \(B/I\) that are natural in \((X,\psi)\). So the identity of \(B/I\) is homotopic to a constant functor, and \(B/I\) is aspheric. The inclusion of \(A/I\) in \(B/I\) is an aspheric functor, since the category \((A/I)/(X,\psi)\) is \(A/X\) and \(X\) is aspheric. So \(A/I\) is aspheric, which means that \(I\) is aspheric.
\end{proof}

\sourcecredit{The question is Grothendieck's (scan~84). The theorem and part~(a) of the corollary are ours. For connected objects in place of aspheric ones there is a similar statement of Lawvere: under a suitable hypothesis on the topos all injective objects are connected if and only if the Lawvere object is connected \cite[Proposition~4]{Lawvere2007}.}

For \(\mathcal T=\PSh(\Delta)\) the injective objects are the contractible Kan complexes. In the topos of the sheaves on a topological space they are the flabby sheaves, and we will come back to them in Section~\ref{sec:vi4-ordered}. The converse of part~(b) of the corollary is false: by Counterexample~\ref{ce:vi4-pseudo-test} the topos \(\PSh(\Delta_z)\) is a model for the homotopy types, but it is not weakly modelizing.

\subsection*{Modelizing topoi}

As in Section~\ref{sec:vi4-test-conditions} the \emph{Lawvere object} \(L_{\mathcal T}\) of a topos represents the functor that associates with \(F\) the set of its subobjects. In the notation of the preceding proof it is \(\widetilde e\), so it is injective. It has the two sections \(0\) and~\(1\) that correspond to the empty and to the full subobject of~\(e\). Grothendieck calls \(\mathcal T\) \emph{locally modelizing} if \(L_{\mathcal T}\) is aspheric over~\(e\), and \emph{modelizing} if \(\mathcal T\) is in addition aspheric (scan~69). He calls \(\mathcal T\) \emph{totally aspheric} if it is not empty, locally aspheric, and if the product of two aspheric objects is always aspheric (scan~53). A topos that is totally aspheric and locally modelizing is \emph{strictly modelizing} (scan~85).

\begin{proposition}\label{prop:vi4-topos-modelizing}
Let \(\mathcal T\) be a topos and \(A\) a small generating full subcategory of \(\mathcal T\) whose objects are aspheric.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\mathcal T\) is locally modelizing.
\item There is an object of \(\mathcal T\) that is aspheric over \(e\) and that has two sections which are equal over no object except the empty one.
\item Every injective object of \(\mathcal T\) is aspheric over~\(e\).
\item For every aspheric object \(X\) of \(\mathcal T\) the topos \(\mathcal T_{/X}\) is weakly modelizing.
\item \(A\) is a local test category.
\end{enumerate}
\item \(\mathcal T\) is modelizing if and only if \(A\) is a test category. A modelizing topos is weakly modelizing.
\item \(\mathcal T\) is totally aspheric if and only if \(A\) is totally aspheric. In this case \(\mathcal T\) is aspheric, and either \(\mathcal T\) is strictly modelizing, or the homotopy types of all topoi \(\mathcal T_{/F}\) are discrete.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The sections \(0\) and \(1\) of \(L_{\mathcal T}\) show that (i) implies~(ii). An object as in~(ii), regarded as a presheaf on~\(A\), is a separating interval, because the objects of \(A\) are not empty. So (ii) implies~(v) by Theorem~\ref{thm:vi4-local-test} and Lemma~\ref{lem:vi4-topos-comparison}(b).

Assume~(v), and let \(X\) be an aspheric object of~\(\mathcal T\). The morphisms \(a\to X\) with \(a\in A\) form a small generating full subcategory of \(\mathcal T_{/X}\) whose objects are aspheric. It is the category \(A/X\), which is a local test category by Theorem~\ref{thm:vi4-local-test}. It is aspheric because \(X\) is. So it is a test category, and (iv) follows from Theorem~\ref{thm:vi4-weak-intrinsic}.

Assume~(iv). Let \(I\) be an injective object of \(\mathcal T\) and \(a\in A\). The functor \(X\mapsto X\times a\) from \(\mathcal T\) to \(\mathcal T_{/a}\) has a left adjoint, which forgets the morphism to~\(a\) and therefore preserves monomorphisms. So \(I\times a\) is an injective object of \(\mathcal T_{/a}\), and it is aspheric. This is~(iii), and (iii) implies~(i) because \(L_{\mathcal T}\) is injective.

(b) By Lemma~\ref{lem:vi4-topos-comparison}(a) the topos \(\mathcal T\) is aspheric if and only if the category \(A\) is. So the first assertion follows from~(a). The second one follows from Theorem~\ref{thm:vi4-weak-intrinsic}, since a test category is a weak test category.

(c) If \(A\) is totally aspheric, then by~\eqref{eq:vi4-product-formula} the product of two aspheric objects of \(\mathcal T\) is aspheric. The converse is clear. The other assertions follow from Theorem~\ref{thm:vi4-dichotomy}.
\end{proof}

\sourcecredit{The equivalence of (i) and~(ii), for which one does not need that \(\mathcal T\) is locally aspheric, and the asphericity of a totally aspheric topos are Grothendieck's (scans~52--54). Cisinski shows that \(\mathcal T\) is locally modelizing if and only if it has a small generating full subcategory of aspheric objects that is a local test category \cite[Théorème~4.2.8]{Cisinski2003Faisceaux}; see also \cite[Theorem~4.4.8]{Clough2023}, where a modelizing topos is called a \emph{test topos}. We add that this subcategory can be chosen arbitrarily, the relation with the weak notion, and the alternative in~(c).}

So a modelizing topos is a model for homotopy types in the sense that Grothendieck describes on scan~55. The functor that associates with \(F\) the homotopy type of \(\mathcal T_{/F}\) induces an equivalence of \(W_{\mathcal T}^{-1}\mathcal T\) with \(\Hot\), and \(W_{\mathcal T}\) is the set of the morphisms that become isomorphisms in \(\Hot\). The functor commutes with all sums. By~\eqref{eq:vi4-product-formula} it commutes with finite products if and only if \(\mathcal T\) is strictly modelizing. On scan~69 he wonders whether one should also ask for infinite products. This would be too much, even for simplicial sets: the product of the simplicial paths of length~\(n\), for all \(n\ge1\), is not connected.

Examples come from geometry. The sheaves of sets on the category of all topological manifolds, or of all smooth or real analytic manifolds, with the coverings by open subsets, form a strictly modelizing topos \cite[Lemme~6.1.6 and Proposition~6.1.7]{Cisinski2003Faisceaux}: for \(A\) one can take the contractible manifolds, because their products are contractible manifolds again. For the smooth case see also \cite{Clough2023}. In Section~\ref{sec:vi4-ordered} we will see that the sheaves on a single topological space can be enough.

\subsection*{Morphisms to a topos of presheaves}

On scans~55--56 Grothendieck wants to understand the structure of an arbitrary morphism of topoi \(f\colon\mathcal T\to\PSh(B)\), where \(B\) is a small category. This setting includes the case of a fibred topos over the category of indices. Such a morphism is determined by the functor \(b\mapsto T_b=f^*(b)\) from \(B\) to~\(\mathcal T\), and it is known which functors occur \cite[Exposé~IV, Proposition~4.9.4]{SGA4}. If \(B\) has finite limits, they are the left exact ones. The topoi \(\mathcal T_{/T_b}\) form a diagram over~\(B\). The final object of the \(\infty\)-category of presheaves of spaces on \(B\) is the colimit of the objects \(b\in B\), and the inverse image functor for stacks commutes with colimits. So for every truncated space \(K\)
\[
  K_{\mathcal T}(e)\simeq\lim_{b\in B^{\op}}K_{\mathcal T}(T_b),
\]
which means that the homotopy type of \(\mathcal T\) is the colimit over \(B\) of the homotopy types of the topoi \(\mathcal T_{/T_b}\). If these are all aspheric, then \(\mathcal T\) has the homotopy type of~\(B\).

For a fibered topos \((\mathcal E_b)_{b\in B}\) with the total topos \(\mathcal T\) there is a fully faithful morphism \(\mathcal E_b\to\mathcal T_{/T_b}\) that has a left adjoint, so that \(\mathcal T_{/T_b}\) has the homotopy type of \(\mathcal E_b\) \cite[Proposition~4.1.13 and Lemme~4.1.18]{Cisinski2003Faisceaux}. In this sense every morphism to \(\PSh(B)\) looks like a fibered topos. The difference is that the morphisms between the topoi \(\mathcal T_{/T_b}\) are always local homeomorphisms.
\section{Examples}\label{sec:vi4-tc-examples}

\subsection*{Simplices}

Let \(\Delta\) be the category of the ordered sets \([n]=\{0<1<\dots<n\}\), \(n\ge0\), and of the non-decreasing maps, and let \(\Delta_{\mathrm{inj}}\) be the subcategory with the same objects and the strictly increasing maps. Grothendieck writes \(\Delta^f\) for it.

\begin{proposition}\label{prop:vi4-simplices-test}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\Delta\) is a strict test category.
\item \(\Delta_{\mathrm{inj}}\) is a weak test category. It is not a local test category.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~50, 56 and~78--80]{GrothCote134-3}; \citet[1.5.13, 1.6.13 and~1.7.25]{Malt2005Book}.}

\begin{proof}
(a) Let \(C\) be a small category with a final object \(\omega\). For a functor \(\sigma\colon[n]\to C\) let \(\sigma^+\colon[n+1]\to C\) be its extension with \(\sigma^+(n+1)=\omega\). For the nerve \(N(C)\) this defines a functor \(T\colon([n],\sigma)\mapsto([n+1],\sigma^+)\) from \(\Delta/N(C)\) to itself. The inclusion \([n]\subset[n+1]\) and the map \([0]\to[n+1]\), \(0\mapsto n+1\), define natural transformations from the
identity functor and from the constant functor \(([0],\omega)\) to \(T\). So \(\Delta/N(C)\) is aspheric. For \(C=[m]\times[n]\) this shows that \(\Delta^m\times\Delta^n\) is aspheric, and \(\Delta\) is totally aspheric. The two arrows \([0]\to[1]\) are not equalized by any arrow, so Corollary~\ref{cor:vi4-strict-criterion} applies.

(b) Let \(A=\Delta_{\mathrm{inj}}\). The category \(A/[n]\) is the ordered set of the non-empty subsets of \([n]\). Let \(C\) have a final object \(\omega\) and let \(F=i_A^*(C)\). For a functor \(\varphi\colon A/[n]\to C\) let \(\varphi^+\colon A/[n+1]\to C\) be the functor with \(\varphi^+(R)=\varphi(R)\) if \(n+1\notin R\) and \(\varphi^+(R)=\omega\) if \(n+1\in R\). As in~(a) the functor
\(([n],\varphi)\mapsto([n+1],\varphi^+)\) shows that \(A/F\) is aspheric. So \(A\) is a weak test category. The category \(A/[0]\) has one object and one arrow. Its presheaves are the sets, and \(i^*([1])\) is a set with two elements, which is not aspheric. So \(A/[0]\) is not a weak test category.
\end{proof}

Grothendieck first hoped that \(\Delta_{\mathrm{inj}}\) is a test category, then saw that it is not, and then convinced himself that it is a weak one. This made him keep the weak notion, which he had thought to be of little interest (scan~80).

\subsection*{Products, slices, cubes}

\begin{proposition}\label{prop:vi4-products-test}
Let \(A\) and \(B\) be small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(A\) is a local test category, so is \(A\times B\). If \(A\) is a test category and \(B\) is aspheric, then \(A\times B\) is a test category. If \(A\) is a strict test category and \(B\) is totally aspheric, then \(A\times B\) is a strict test category.
\item If \(A\) is a local test category and \(F\) is an aspheric presheaf on \(A\), then \(A/F\) is a test category. It is not strict if \(F\) contains two non-empty subpresheaves whose intersection is empty.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scan~86]{GrothCote134-3}; \citet[1.5.4, 1.5.10 and~1.6.10]{Malt2005Book}.}

\begin{proof}
(a) Let \(I\) be the inverse image of \(L_A\) under the projection to \(A\). It is a separating interval, and the category of elements of \((a,b)\times I\) is \(A/(a\times L_A)\times B/b\). So \(I\) is aspheric over \(e\). Moreover \(|A\times B|=|A|\times|B|\), and the category of elements of \((a,b)\times(a_1,b_1)\) is \(A/(a\times a_1)\times B/(b\times b_1)\).

(b) By Theorem~\ref{thm:vi4-local-test} \(A/F\) is a local test category, and it is aspheric because \(F\) is. If \(x\) and \(y\) are elements of two disjoint subpresheaves of \(F\), then the product of the corresponding objects of \(A/F\) is empty.
\end{proof}

So \(\Delta^p\) with \(p\ge1\) is a strict test category, whose presheaves are the multisimplicial sets, and \(\Delta/[1]\) is a test category that is not strict.

On scan~70 Grothendieck expects that for a strict test category \(A\) and an object \(a\) that is not final the test category \(A/a\) is practically never strict. By (b) it is not strict if \(a\) contains two disjoint non-empty subobjects. This is the usual situation, but it is not forced. For the strict test category \(A=\Delta\times[1]\) and the object \(a=([0],0)\), which is not final, one has \(A/a=\Delta\).

By Corollary~\ref{cor:vi4-strict-criterion} the category of non-empty finite sets is a strict test category. So is the category with the objects \([1]^n\), \(n\ge0\), whose arrows are the maps \([1]^m\to[1]^n\) all of whose components are constant or projections, because it has finite products. Grothendieck remarks on the abundance of arrows in this category of cubes, including the diagonals \cite[scan~50]{GrothCote134-3}.
In note~(4) on scan~90 Grothendieck refers back to Section~34, where the maps also allow symmetries \cite[scans~49--50]{GrothCote134-3}. The usual category of cubes \(\square\) has the arrows generated by the faces and the projections \([1]^{n+1}\to[1]^n\). In the list of components of such an arrow the projections occur with strictly increasing indices. These cubes too form a test category \cite[Proposition~8.4.2 and Corollaire~8.4.13, pp.~336 and~340]{Cisinski2006}. Strictness fails here. Maltsiniotis attributes the following example to Kan \cite[p.~309 and \S\S6.1--6.3, pp.~320--322]{Maltsiniotis2009}. Consider the product of the presheaf represented by \([1]\) with itself. It has four elements over \([1]^0\). Its non-degenerate elements over \([1]\) are the four edges and the diagonal; over \([1]^2\) they are \((\mathrm{pr}_1,\mathrm{pr}_2)\) and
\((\mathrm{pr}_2,\mathrm{pr}_1)\); there are no others. To compute the homotopy type, take the full subcategory of the category of elements on these eleven cells. Every pair of components factors uniquely through the projection onto the coordinates it uses, taken in order, followed by a non-degenerate pair. This factorization is initial among arrows from the pair to a non-degenerate one. Indeed, every variable of the target pair occurs in it. The original two components therefore prescribe the image of each such variable, either a constant or one of the retained coordinates. Thus the inclusion induces a homotopy equivalence of nerves by Quillen's Theorem~A \cite{Quillen1973}. The subcategory is the face poset of two squares glued along their common boundary, with one more edge joining opposite vertices. Its nerve subdivides a sphere with a chord, of homotopy type \(S^2\vee S^1\). If one adds one of the two connections \([1]^2\to[1]\), the maximum or the minimum, one obtains a strict test category \cite{Maltsiniotis2009}. For the many other possible categories of cubes see \cite{BuchholtzMorehouse2017}.

To see that a test category need not be strict, Grothendieck looks for the most economical example. He takes the powers \(I^n\) of an interval \(I\) and the products \(a_0\times I^n\) with one more object \(a_0\), and only those arrows that come from the end points of \(I\) and from the projections. He suspects that the product of \(a_0\) with itself is not aspheric \cite[scans~69--70]{GrothCote134-3}. But this category is strict. There is no arrow from \(I^n\) to \(a_0\), and only one from \(a_0\times I^n\) to \(a_0\). So \(a_0\times a_0=a_0\), and the category is the product of the ordered set \([1]\) and of the category of the powers \([1]^n\) and of the maps whose components are constant or projections. The example becomes right if one takes two objects \(a_0\) and \(a_1\) instead of one, for then \(a_0\times a_1\) is empty.

\begin{example}[One object is enough]\label{ex:vi4-monoid}
Let \(X\) be an object of a category such that the product \(X\times X\) exists and is isomorphic to \(X\), and suppose that there are two arrows \(f,g\colon X\to X\) such that \(fk\ne gk\) for all \(k\in\End(X)\). Then the monoid \(M=\End(X)\), as a category with one object, is a strict test category. Indeed, it is the full subcategory with the object \(X\), and the product of the only representable presheaf with itself is representable, so that Corollary~\ref{cor:vi4-strict-criterion} applies. An example is every infinite set \(X\),
with two different constant maps \(f\) and \(g\). So the sets with a right action of the monoid of all maps from the set of natural numbers to itself are models for all homotopy types. The first example of a monoid with this property, the monoid of the non-decreasing maps from the set of natural numbers to itself, is due to Cisinski and Maltsiniotis \cite[Exemple~3.16]{CisinskiMaltsiniotis2011}, \cite[Exemple~1.8.15]{Malt2012Augmented}. The monoid of all maps is an example of Carcacía-Campos \cite[Proposition~5.14, Corollary~5.15 and Section~5.5]{CarcaciaCampos2026}, who also gives a countable monoid with this property and asks whether there is one that is finite, finitely generated or finitely presented. A finite one does not exist (Corollary~\ref{cor:vi4-fin-no-finite-test}). But there is one that is finitely presented (Theorem~\ref{thm:vi4-fin-fp-test-monoid}).
\end{example}

\subsection*{Hemispheres}

In a note that he added to the first pages of the chapter, Grothendieck proposes as the basic objects for the study of stacks the \emph{hemispherical complexes}. They have in each dimension two boundary maps only, the source and the target, and a degeneracy map. They are the presheaves on the category \(\bigcirc\) of standard hemispheres, that is, the reflexive globular sets: sequences of sets \(X_n\) with maps
\[
  \src,\tgt\colon X_{n+1}\to X_n,\qquad k\colon X_n\to X_{n+1},\qquad \src\src=\src\tgt,\quad\tgt\src=\tgt\tgt,\quad\src k=\tgt k=1.
\]
He counts \(\bigcirc\), with \(\Delta\) and \(\square\), as one of the three most beautiful test categories, and expects the general criterion to establish even strictness \cite[note~(4) on scan~90]{GrothCote134-3}. Cisinski observes that for a presheaf \(X\) on \(\bigcirc\) the fundamental groupoid of \(\bigcirc/X\) is free, so that \(\bigcirc\) is not even a weak test category
\cite[Scholie~8.4.14, pp.~340--341]{Cisinski2006}.

In that note Grothendieck credits David~W. Jones and expresses a preference for including the degeneracies. Jones's category of globes \cite[I, Definitions~3.4, 6.5--6.6 and Proposition~4.7, pp.~I/10, I/14--16, I/23--24]{Jones1983Poly} has just the face maps of \(\GG\) in Section~\ref{sec:vi4-standard}. Indeed the boundary of each successive globe consists of two copies of the preceding one glued along their common boundary. A morphism identifies its source with a face and is determined by that face. Thus there are two maps from a smaller globe to a larger one, and none in the opposite direction. In \(\bigcirc\) there is also a retraction common to the two consecutive face maps.

Simon Henry \cite{Henry2022Globes} gives the wedge of spheres conclusion for geometric realizations of globular sets as an exercise. We give the argument for the category of elements, keeping track of the degeneracies, and compare the two conventions below.

\begin{theorem}\label{thm:vi4-hemispheres}
Let \(X\) be a presheaf on \(\bigcirc\). Every connected component of \(|{\bigcirc}/X|\) has the homotopy type of a wedge of spheres of dimensions at least~\(1\). Conversely every disjoint union of such wedges is the homotopy type of a presheaf on \(\bigcirc\).
\end{theorem}

\begin{proof}
We write \(|X|\) for \(|{\bigcirc}/X|\) and \(\mathsf{d}_n\) for the representable presheaves. For a presheaf \(Y\) let \(\Sigma Y\) be the presheaf with \((\Sigma Y)_0=\{-,+\}\) and \((\Sigma Y)_{n+1}=Y_n\sqcup\{-,+\}\), where the elements of \(Y_0\) have the source \(-\) and the target \(+\), the other operations of \(Y\) are kept, and \(-\) and \(+\) also denote the degenerate elements that they define. We have \(\Sigma\mathsf{d}_n=\mathsf{d}_{n+1}\).

\emph{Step 1. As a space under the two points \(\pm\), \(|\Sigma Y|\) is the unreduced suspension of \(|Y|\).} The functor \(\Sigma\) from presheaves of spaces on \(\bigcirc\) to presheaves of spaces under the constant presheaf \(\{-,+\}\) has in degree zero the initial object under \(\{-,+\}\). In every positive degree it adjoins these two points to the preceding degree of the input. Both operations preserve colimits in the indicated categories. As \(Y\) is the colimit of the representable presheaves over the category \(E=\bigcirc/Y\), the space \(|\Sigma Y|\) is the colimit over \(E\), in the
category of spaces under \(\{-,+\}\), of the contractible spaces \(|\mathsf{d}_{n+1}|\). This is the amalgamated sum of \(\{-,+\}\) and \(|E|\) along \(\{-,+\}\times|E|\).

\emph{Step 2.} Let \(X\) be a presheaf. For \(x,y\in X_0\) let \(X(x,y)\) be the presheaf with \(X(x,y)_n=\{c\in X_{n+1}\mid\src^{n+1}c=x,\ \tgt^{n+1}c=y\}\). We view the set \(X_0\) as a constant presheaf. Let \(P\) be the amalgamated sum of \(X_0\) and of the \(\Sigma X(x,y)\), for all pairs \((x,y)\), in which the points \(-\) and \(+\) of \(\Sigma X(x,y)\) are glued to \(x\) and \(y\). For \(x\in X_0\) the element \(k(x)\) of \(X(x,x)_0\) defines a loop in \(P\).
Let \(E_x\subset P\) be the subpresheaf that it generates. Then \(X\) is obtained from \(P\) by contracting each \(E_x\) to the point \(x\), since the element \(k^{n+1}(x)\) of \(X_{n+1}\) appears twice in \(P_{n+1}\), as an element of \(X(x,x)_n\) and as the degenerate element of the point \(x\). All these amalgamated sums are along monomorphisms, and \(|E_x|\) is a circle. By Proposition~\ref{prop:vi4-elements}(a) the space \(|X|\) is obtained from the set \(X_0\) by
attaching the unreduced suspensions of the spaces \(|X(x,y)|\) at \(x\) and \(y\), and by contracting then the loops \(k(x)\).

Let \(K_j\) be the connected components of the spaces \(|X(x,y)|\), for all \((x,y)\). In each \(K_j\) we choose a point, namely \(k(x)\) if \(K_j\) contains it. The unreduced suspension of the connected space \(K_j\) contains the arc over this point. As a space under \(\{-,+\}\) it is the wedge of the arc from \(-\) to \(+\) and of the reduced suspension of \(K_j\), attached at \(-\). So we find:
\par\smallskip\noindent \emph{Every connected component of \(|X|\) is a wedge of circles and of the reduced suspensions of connected components of the spaces \(|X(x,y)|\).}\par\smallskip
Here the circles come from the graph with the set of vertices \(X_0\) and one edge for each \(K_j\), from which the loops \(k(x)\) are removed.

\emph{Step 3.} Let \(Z\) be a connected component of \(|X|\). We apply the last result to the presheaves \(X(x,y)\), and so on. After \(n\ge1\) steps we have \(Z\simeq V_n\vee\Sigma^nM_n\), where \(V_n\) is a wedge of spheres of dimensions between \(1\) and \(n\), and \(M_n\) is a wedge of connected components of spaces \(|Y|\) for certain presheaves \(Y\) on \(\bigcirc\). In the next step \(\Sigma^nM_n\) is written as a wedge of spheres of dimension \(n+1\) and of a space \(\Sigma^{n+1}M_{n+1}\).
So \(V_n\subset V_{n+1}\), compatibly with the maps to \(Z\). Let \(V\) be the union of the \(V_n\), a wedge of spheres. As \(\Sigma^nM_n\) is \(n\)-connected and \(V_n\) is a retract of \(V_n\vee\Sigma^nM_n\), the maps \(\pi_i(V_n)\to\pi_i(Z)\) are bijective for \(i\le n\). Therefore \(V\to Z\) is an equivalence.

For the converse consider a family \((n_j)\) of integers \(n_j\ge1\). The presheaf with one element \(x\) in \(X_0\), and otherwise generated by elements \(c_j\in X_{n_j}\) with source and target \(k^{n_j-1}(x)\), is obtained from the \(\mathsf{d}_{n_j}\) by contracting their boundaries to one point. By Step~1 the boundary of \(\mathsf{d}_n\) is a sphere of dimension \(n-1\). So \(|X|\) is the wedge of the spheres \(S^{n_j}\).
\end{proof}

\sourcecredit{Cisinski \cite[Scholie~8.4.14]{Cisinski2006} gives the fundamental groupoid obstruction. See also Henry \cite{Henry2022Globes} for the observation on realizations. The proof by successive suspensions is by Claude Opus~5.6 (effort max).}

\emph{Which graph?} Step~2 specifies the graph for the free fundamental groupoid of \cite[Scholie~8.4.14, p.~341]{Cisinski2006}. Take the edges from \(x\) to \(y\) modulo the equivalence generated by the two ends of each \(2\)-cell, and omit the class of \(k(x)\) for \(x=y\). These are exactly the edges left in Step~2, since two vertices in \(X(x,y)\) are in the same component precisely when joined by a zigzag of edges. For instance the two parallel edges of \(\mathsf{d}_2\) give just one edge. Keeping both would give a loop, although \(\bigcirc/\mathsf{d}_2\) has a final object.

\emph{Without degeneracies.} Start with a globular set \(Y\) on \(\GG\). Freely adjoining degeneracies gives the reflexive globular set with \(n\)-cells \(k^{n-j}y\), \(y\in Y_j\), \(0\le j\le n\). Its category of elements retracts onto \(\GG/Y\). Indeed every arrow from \(k^{n-j}y\) to an original cell factors uniquely through the collapse to \(y\), followed by an arrow of \(\GG/Y\). To see this, cancel each face followed by a retraction in a word of operators. There are exactly \(n-j\) remaining collapses, by the formal degeneracy degree. The face map left over is unique since the collapse has a section. Thus the retraction is left adjoint to the inclusion and preserves the homotopy type.

This identifies the homotopy type in the theorem with that of the cellular realization of \(Y\) in Section~\ref{sec:vi4-standard}. Indeed the globes in the diagram over \(\GG/Y\) are contractible. Their colimit computes the homotopy colimit, since at each cell the diagram of all its proper faces glues to its boundary sphere and the boundary inclusion is a cofibration. This argument works even when faces are identified in \(Y\), since the diagram at a cell indexes the face maps into that cell. One can realize any wedge in this convention too, by joining boundaries of globes at a common vertex.

\begin{correction}\label{corr:vi4-hemispheres}
For the category of note~(4) of cote~134-3, scan~90, the conclusion is instead as follows. The category \(\bigcirc\) is not a weak test category, and its presheaves have only the homotopy types of Theorem~\ref{thm:vi4-hemispheres}. For instance no presheaf on \(\bigcirc\) has the homotopy type of \(S^1\times S^1\) or of a real projective plane.
\end{correction}

If one wants to keep the idea of a combinatorics of disks, one has to add the possibility of composing them. The result is the category \(\Theta\) of Joyal, whose objects are the composites of disks that already served as the arities of Chapter~\ref{ch:vi4-letter-to-quillen}. It is a strict test category \cite[Example~5.12]{CisinskiMaltsiniotis2011}, and so is its variant \(\ThetaTilde\), in which the cells are invertible \cite{Ara2012}. The same is true of every coherator (Theorem~\ref{thm:vi4-contractible-test}, via \hyperlink{viaboundedinput}{bounded expansion}). So the presheaves on these categories do what Grothendieck expected from the hemispherical complexes. For other categories of shapes, with and without degeneracies, see Section~\ref{subsec:vi5-regular-families-test}.

\subsection*{The known test categories}

Many more test categories are known today. The following table gives for each category a property used here, with a reference or argument. A strict test category is a test category, and a test category is a weak test category.

{\small\renewcommand{\arraystretch}{0.88}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.54\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Category & Reference \\
\midrule
\endfirsthead
\toprule
Category & Reference \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{2}{@{}l}{\emph{Strict test categories}} \\* \addlinespace[0.35em]
\(\Delta\) and \(\Delta^p\), \(p\ge1\) & Propositions~\ref{prop:vi4-simplices-test} and~\ref{prop:vi4-products-test} \\ \addlinespace[0.35em]
The non-empty finite sets; the non-empty finite ordered sets, preordered sets, or categories & Corollary~\ref{cor:vi4-strict-criterion}; \cite[1.6.10, 1.7.12]{Malt2020} \\ \addlinespace[0.35em]
Cubes with a connection; cubes with symmetries and diagonals & \cite{Maltsiniotis2009}; \cite[Theorem~3, Corollary~2]{BuchholtzMorehouse2017} \\ \addlinespace[0.35em]
Necklaces, that is, simplices strung together at their end points & \cite{Mertens2026}, and see below \\ \addlinespace[0.35em]
Joyal's categories \(\Theta\) and \(\Theta_n\), \(n\ge1\) & \cite[Examples~5.8 and~5.12]{CisinskiMaltsiniotis2011}; \cite[1.9.35]{Malt2020} \\ \addlinespace[0.35em]
The category \(\ThetaTilde\) of strict \(\infty\)-groupoids on pasting schemes & \cite{Ara2012} \\ \addlinespace[0.35em]
Every coherator, and every contractible theory with a model that has a non-trivial homotopy group & Theorem~\ref{thm:vi4-contractible-test}, via \hyperlink{viaboundedinput}{bounded expansion} \\ \addlinespace[0.35em]
The wreath product \(\Delta\wr A\), if \(A\) has an initial object & \cite[Exemple~5.9]{CisinskiMaltsiniotis2011}; \cite[1.9.32]{Malt2020} \\ \addlinespace[0.35em]
The image of \(\Delta^n\) in \(\Theta_n\) & \cite[Section~5.7]{Hubert2025} \\ \addlinespace[0.35em]
Closed trees, and closed planar trees & \cite[Remarks~4.9 and~5.8]{AraCisinskiMoerdijk2019} \\ \addlinespace[0.35em]
Some monoids, among them a finitely presented one & Example~\ref{ex:vi4-monoid}, Theorem~\ref{thm:vi4-fin-fp-test-monoid} \\ \addlinespace[0.7em]
\multicolumn{2}{@{}l}{\emph{Test categories that are not strict}} \\* \addlinespace[0.35em]
\(\square\), also with symmetries or reversals added & above; \cite[Corollary~3, Theorem~4]{BuchholtzMorehouse2017} \\ \addlinespace[0.35em]
\(\Delta/[m]\), \(m\ge1\); in general \(A/F\) as in Proposition~\ref{prop:vi4-products-test}(b) & \cite[1.7.15, 1.7.16]{Malt2020} \\ \addlinespace[0.35em]
The trees of the dendroidal sets, and the planar trees & \cite[Theorem~5.6, Remarks~5.7 and~5.8]{AraCisinskiMoerdijk2019} \\ \addlinespace[0.35em]
Boxed symmetric trees & \cite[Theorem~1.4]{Lieber2020} \\ \addlinespace[0.35em]
The functions from finite sets of natural numbers to \(\{0,1\}\), ordered by extension & Corollary~\ref{cor:vi4-ordered-test} \\ \addlinespace[0.35em]
The open balls of a normed space of infinite dimension, ordered by inclusion & Corollary~\ref{cor:vi4-balls} \\ \addlinespace[0.7em]
\multicolumn{2}{@{}l}{\emph{Test categories for which we do not know whether they are strict}} \\* \addlinespace[0.35em]
Atoms with cartesian maps (diagrammatic sets) & \cite[Proposition~3.9, arXiv v3]{ChanavatHadzihasanovic2026}, see Section~\ref{sec:vi4-fin-boundary} on strictness \\ \addlinespace[0.35em]
Positive opetopes with contractions & \cite[Theorem~4.15]{Zawadowski2017} \\ \addlinespace[0.35em]
The generalized categories of cubes of Yoshida, under a hypothesis. Among them are the cubes with a connection, which are strict, and \(\square\), which is not & \cite[Theorem~8.19]{Yoshida2015} \\ \addlinespace[0.7em]
\multicolumn{2}{@{}l}{\emph{Weak test categories that are not local test categories}} \\* \addlinespace[0.35em]
\(\Delta_{\mathrm{inj}}\), and the analogue of \(\Theta\) that is constructed from it & Proposition~\ref{prop:vi4-simplices-test}; \cite[1.9.35]{Malt2020} \\ \addlinespace[0.35em]
The regular plexes, that is, shapes of cells without degeneracies & \cite[Corollary~5.4.9]{Henry2018} \\ \addlinespace[0.35em]
The finite non-empty subsets of an infinite set & Proposition~\ref{prop:vi4-finite-subsets} \\ \addlinespace[0.7em]
\multicolumn{2}{@{}l}{\emph{Not weak test categories}} \\* \addlinespace[0.35em]
The hemispheres & Theorem~\ref{thm:vi4-hemispheres} \\ \addlinespace[0.35em]
All finite categories & Corollary~\ref{cor:vi4-fin-no-finite-test} \\ \addlinespace[0.35em]
Cubes and hemispheres without degeneracies, and all regular families of shapes except \(\Delta_{\mathrm{inj}}\) & Proposition~\ref{prop:vi5-regular-families-test} \\
\end{longtable}
}

A necklace is a simplicial set \(\Delta^{n_1}\vee\cdots\vee\Delta^{n_k}\) in which the last vertex of each simplex is glued to the first vertex of the next one, and the morphisms are the maps that preserve the first and the last vertex. Mertens shows that this is a test category. It is strict. For two necklaces \(T\) and \(T'\) the category of elements of the product of the presheaves that they represent is the category of all necklaces with a map to \(T\times T'\) that preserves the end points. By a theorem of Dugger and Spivak it has the homotopy type of the space of morphisms from the first to the last vertex in the simplicial category generated by \(T\times T'\), and this space is contractible \cite[Theorem~5.2 and Proposition~A.4]{DuggerSpivak2011}. So the category is totally aspheric.
\section{Ordered sets and topological spaces}\label{sec:vi4-ordered}

\subsection*{The question}

If \(A\) is a weak test category, then the functor \(i_Ai_A^*\) from \(\Cat\) to \(\Cat\) and the natural transformation \(\varepsilon\) of \eqref{eq:vi4-counit} show the following. Let \(M\) be a full subcategory of \(\Cat\) that contains \(A/F\) for every presheaf \(F\) on \(A\). Then \(M\), with the weak equivalences between its objects, is a modelizer, and the inclusion \(M\to\Cat\) is model preserving
\cite[scans~74--75]{GrothCote134-3}. For the inclusion \(j\) and the functor \(h=i_Ai_A^*\colon\Cat\to M\) preserve weak equivalences, and \(\varepsilon\) connects both \(jh\) and \(hj\) with the identity. Grothendieck would like to apply this to the category \((\mathrm{Ord})\) of ordered sets. For this one needs a test category, or at least a weak test category, that is an ordered set. For then
every \(A/F\) is an ordered set, with \((a,x)\le(b,y)\) if \(a\le b\) and \(y\) restricts to \(x\).

He derives the statement on \(M\) from a more general one (scan~74), in which \(h\) is any functor from a category with weak equivalences to itself that preserves the weak equivalences, induces an equivalence of the localization and has its values in the full subcategory \(M\). In this generality it is not true. One needs a relation between \(h\) and the identity, like the one that is given by \(\varepsilon\). For an example take the ordered set \(\{p,q,r,s,t\}\) with \(p,q\le r,s\le t\), call all its arrows weak equivalences, and let \(h\) be the constant functor with the value~\(p\). The localization of this category is trivial, but that of its subset \(M=\{p,q,r,s\}\) is the fundamental groupoid of a circle.

He asks whether there is an ordered set that is a test category and draws particular attention to this question. He notes that it could not be a strict one (scan~75). On scan~79 he proposes as a weak test category the set of the finite non-empty subsets of an infinite set. The answer to both questions is yes. For the finite subsets of a countable set this was proved by Maltsiniotis, who also drew the conclusion on the category of ordered sets \cite[2.4.22--2.4.24]{Malt2012Augmented}.

\subsection*{Finite subsets of an infinite set}

\begin{proposition}\label{prop:vi4-finite-subsets}
Let \(S\) be an infinite set and let \(J\) be the set of the finite non-empty subsets of \(S\), ordered by inclusion. Then \(J\) is a weak test category. It is not a local test category.
\end{proposition}

\begin{proof}
Let \(C\) be a small category with a final object \(\omega\), and \(F=i_J^*(C)\). For \(T\in J\) an element of \(F(T)\) is a functor \(\varphi\) to \(C\) from the ordered set of the non-empty subsets of \(T\). We have to show that the ordered set \(J/F\) of the pairs \((T,\varphi)\) is aspheric. It is not empty. It is the union of the finite subsets \(X\) that contain with an element all smaller elements, because each \(T\) has only finitely many subsets. The union is directed, so it is enough to show that for each
such \(X\) the inclusion \(X\to J/F\) is homotopic to a constant map.

Choose \(s\in S\) that does not belong to any \(T\) with \((T,\varphi)\in X\). For \((T,\varphi)\in X\) let \(\varphi^+\) be the functor on the non-empty subsets \(R\) of \(T\cup\{s\}\) with \(\varphi^+(R)=\varphi(R)\) if \(s\notin R\), and \(\varphi^+(R)=\omega\) if \(s\in R\). The map \((T,\varphi)\mapsto(T\cup\{s\},\varphi^+)\) from \(X\) to \(J/F\) is non-decreasing. It is larger than the inclusion, and it is larger than the constant map with the value \((\{s\},\omega)\). So
the inclusion is homotopic to this constant map.

For \(s\in S\) the ordered set \(J/\{s\}\) has one element. As in the proof of Proposition~\ref{prop:vi4-simplices-test} it is not a weak test category.
\end{proof}

\sourcecredit{The category was proposed by Grothendieck (scan~79). For a countable set the proposition is due to Maltsiniotis \cite[Proposition~2.4.22, Remarque~2.4.23]{Malt2012Augmented}, also in \cite{Malt2020}.}

\begin{corollary}\label{cor:vi4-ord-modelizer}
The category \((\mathrm{Ord})\) of ordered sets and the category \((\mathrm{Preord})\) of preordered sets, with the weak equivalences of \(\Cat\), are modelizers, and their inclusions in \(\Cat\) are model preserving.
\end{corollary}

\sourcecredit{\citet[Corollaire~2.4.24]{Malt2012Augmented}; \citet[Theorem~2.6]{Raptis2010}.}

The corollary follows from the proposition by the remark at the beginning of this section, since \(J/F\) is an ordered set for every presheaf \(F\) on \(J\). So it follows from the theory of test categories, in the way in which Grothendieck had hoped. There is also a proof by closed model structures: by a theorem of Raptis the structure of Thomason on \(\Cat\) restricts to \((\mathrm{Ord})\), and the inclusion is a Quillen equivalence \cite[Theorem~2.6]{Raptis2010}.

\subsection*{Ordered sets and stratified spaces}

An ordered set is a familiar means to describe a space that is divided into cells. On scans~17--18 Grothendieck considers spaces that are divided into compact pieces, such that every piece is the cone over the union of the smaller pieces. The pieces, ordered by inclusion, form an ordered set \(K\). The space is its realization \(|K|\), and the pieces are the subspaces \(|K_{\le x}|\). Conversely, one obtains in this way every ordered set that is finite or locally finite. He regards the correspondence as exact. For polyhedra it is older. Such decompositions are the cone complexes of Akin, and they go back to van Kampen's dissertation of 1929. McCrory proves that the locally finite ordered sets are the same thing as the cone complexes in which every piece has been identified with a cone, and such identifications are unique up to isotopy \cite[Section~2, Proposition~2.1]{McCrory1975}. The opposite ordered set belongs to the dual decomposition of the same space \cite[Theorem~2.2]{McCrory1975}. This is the homeomorphism of \(|K|\) with \(|K^\op|\) on scan~19. If the spaces \(|K_{<x}|\) are spheres, one obtains the regular cell complexes \cite[Proposition~3.1]{Bjorner1984}.

On scan~19 he also considers the set \(K\) itself as a topological space. The closed subsets are those that contain with an element all smaller elements. A sheaf of sets on this space is the same thing as a functor from \(K\) to the category of sets, so the homotopy type of the topos is that of \(K\). He questions the value of the singular homotopy type here. But it is the same: by a theorem of McCord there is a weak homotopy equivalence from \(|K|\) to this space \cite[Theorem~2]{McCord1966}.

\subsection*{Simplicial complexes}

On scans~19--20 Grothendieck goes one step further down, to the \emph{maquettes} or simplicial complexes. Such a complex is a set \(S\) of vertices with a set \(K\) of finite non-empty subsets of \(S\), the simplices. The subsets with one element are simplices, and every non-empty subset of a simplex is a simplex. Do the simplicial complexes still form a modelizer? Grothendieck expects an affirmative answer and leaves the check open \cite[note~(18) on scan~92]{GrothCote134-3}.

The usual morphisms are the simplicial maps, that is, the maps of the sets of vertices that transform simplices into simplices. Grothendieck replaces a simplicial complex by the ordered set \(K\) of its simplices. He says that this gives an equivalence with the full subcategory of \((\mathrm{Ord})\) formed by the ordered sets \(K\) in which every \(K_{\le x}\) is isomorphic to the ordered set of the non-empty subsets of a finite set. This is not quite so. A non-decreasing map can send a vertex to an edge, and in an ordered set of this kind two edges can have the same end points. On scans~78--79 he asks the question again, for the full subcategory of \((\mathrm{Ord})\). For both categories the answer is yes.

\begin{proposition}\label{prop:vi4-maquettes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M\) be the full subcategory of \((\mathrm{Ord})\) formed by the ordered sets \(K\) in which every \(K_{\le x}\) is isomorphic to the ordered set of the non-empty subsets of a finite set. With the weak equivalences of \(\Cat\) it is a modelizer, and its inclusion in \(\Cat\) is model preserving.
\item The category of simplicial complexes and simplicial maps is a modelizer, with the maps \((S,K)\to(S',K')\) for which \(K\to K'\) is a weak equivalence. The functor \((S,K)\mapsto K\) to \((\mathrm{Ord})\) is model preserving.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(J\) be the ordered set of Proposition~\ref{prop:vi4-finite-subsets} and \(F\) a presheaf on \(J\). For \((T,x)\in J/F\) the set \((J/F)_{\le(T,x)}\) is isomorphic to \(J_{\le T}\). So \(M\) contains all \(J/F\), and the remark at the beginning of this section applies.

(b) Let \(k\) be the functor \((S,K)\mapsto K\). For an ordered set \(P\) let \(s(P)\) be the simplicial complex with the set of vertices \(P\) whose simplices are the finite non-empty chains of \(P\). The map \(\max\colon ks(P)\to P\) that sends a chain to its largest element is non-decreasing and natural in \(P\). It is aspheric. For if \(p\in P\), then the chains \(c\) with \(\max(c)\le p\) form a contractible ordered set, because \(c\subset c\cup\{p\}\supset\{p\}\). So \(\max\) is a natural weak equivalence from \(ks\) to the identity, and \(s\) preserves weak equivalences.

Let \((S,K)\) be a simplicial complex. We compare it with its barycentric subdivision \(sk(S,K)\). Let \(T\) be the simplicial complex whose vertices are the pairs \((v,\sigma)\) with \(v\in\sigma\in K\), and whose simplices are the finite non-empty sets of such pairs in which the \(\sigma\) form a chain. The maps \((v,\sigma)\mapsto\sigma\) and \((v,\sigma)\mapsto v\) are simplicial maps from \(T\) to \(sk(S,K)\) and to \((S,K)\), and they are natural in \((S,K)\). We show that they induce aspheric maps of the ordered sets of simplices.

For the first map let \(c\) be a chain of \(K\). The simplices of \(T\) that are mapped into \(c\) are all non-empty subsets of the finite set of the pairs \((v,\sigma)\) with \(v\in\sigma\in c\). So they have a largest element. For the second map let \(\sigma_0\in K\), and let \(T_0\) be the ordered set of the simplices of \(T\) all of whose vertices \((v,\sigma)\) satisfy \(v\in\sigma_0\). The first map sends \(T_0\) to the ordered set of the chains of \(K_0=\{\sigma\in K\mid\sigma\cap\sigma_0\ne\varnothing\}\). This map is aspheric by the same argument, and so is the map \(\max\) from the chains of \(K_0\) to \(K_0\). Finally \(K_0\) is contractible, because \(\sigma\supset\sigma\cap\sigma_0\subset\sigma_0\) for \(\sigma\in K_0\). So \(T_0\) is aspheric.

Therefore \(sk\) and the identity are connected by natural weak equivalences, and \(k\) and \(s\) induce inverse equivalences of the localizations. With Corollary~\ref{cor:vi4-ord-modelizer} this proves~(b).
\end{proof}

\sourcecredit{The question is Grothendieck's, and so is the reduction of~(a) to Proposition~\ref{prop:vi4-finite-subsets} (scans~78--79). Part~(b) also follows from a theorem of Minichiello, who constructs a closed model structure on the category of simplicial complexes, with the same weak equivalences, that is Quillen equivalent to that of simplicial sets \cite[Theorems~3.11 and~4.5]{Minichiello2025}. The proof of~(b) given here is ours.}

\subsection*{An ordered set that is a test category}

In a local test category that is an ordered set there can be no minimal element \(a\), because \(A/a\) would have only one element. So one has to look for ordered sets with infinite descending chains. A simple one is enough. Consider the functions with values in \(\{0,1\}\) that are defined on a finite set of natural numbers, and let \(p\le q\) mean that \(p\) extends \(q\). The largest element is the function whose domain is empty. This ordered set is known from Cohen's method of forcing. That it is a test category is a special case of a theorem on products, in which the Ore condition of Section~\ref{sec:vi4-dichotomy} appears again. We recall the condition: for any two arrows \(f\) and \(g\) with the same target there are arrows \(k\) and \(l\) with \(fk=gl\).

\begin{theorem}\label{thm:vi4-restricted-product}
Let \(S_0,S_1,S_2,\dots\) be small categories, and for every \(n\) let \(S_n^\circ\) be a set of objects of \(S_n\). Let \(A\) be the full subcategory of \(\prod_nS_n\) whose objects are the sequences \(a=(a_n)\) with \(a_n\in S_n^\circ\) for almost all~\(n\). Suppose that for every object \(a\) of \(A\) there are infinitely many \(n\) for which the category \(S_n/a_n\) does not satisfy the Ore condition. Then \(A\) is a local test category.
\end{theorem}

The idea is that one can always use a coordinate that has not been used before. In this coordinate there is an interval, and with it one can contract everything that happens in the other coordinates.

\begin{proof}
For an object \(a\) of \(A\) and a finite set \(D\) of natural numbers let \(C_D(a)=\prod_{n\in D}S_n/a_n\), with the projection \(p_D\colon A/a\to C_D(a)\). Let \(F_D(a)\) be the set of the sieves of \(A/a\) that are inverse images of sieves of \(C_D(a)\). The \(F_D\) are subpresheaves of the Lawvere object \(L_A\). They contain the sections \(0\) and \(1\), and \(F_D\subset F_{D'}\) if \(D\subset D'\). Let \(F\) be the union of all \(F_D\). With the sections \(0\) and \(1\) it is a separating interval. By Theorem~\ref{thm:vi4-local-test} it is enough to show that \(a\times F\) is aspheric for every object \(a\) of \(A\).

We fix \(a\) and write \(C_D\) for \(C_D(a)\). The projection \(p_D\) is surjective on objects, so different sieves of \(C_D\) have different inverse images. The category \(A/a\) is the product of \(C_D\) and of a category with a final object, which is defined by the coordinates outside~\(D\). Therefore the category \(A/(a\times F_D)\), whose objects are the arrows \(b\to a\) with an element of \(F_D(b)\), has the homotopy type
\[
  X_D=\bigl|C_D/L_{C_D}\bigr|,
\]
and \(|A/(a\times F)|\) is the direct limit of the spaces \(X_D\). Let \(D'=D\cup\{n\}\) with \(n\notin D\), and let \(R=S_n/a_n\), with the final object~\(1\). Then \(C_{D'}=C_D\times R\), and the map \(X_D\to X_{D'}\) is given by the functor \((c,U)\mapsto((c,1),q^{-1}(U))\), where \(q\) is the projection of \(C_{D'}/(c,1)=C_D/c\times R\) to \(C_D/c\).

Suppose that \(R\) does not satisfy the Ore condition. We claim that the map \(X_D\to X_{D'}\) is then homotopic to a constant map. For \((c,U)\in C_D/L_{C_D}\) and \((r,V)\in R/L_R\) let
\[
  \Phi\bigl((c,U),(r,V)\bigr)=\bigl((c,r),\,q^{-1}(U)\cap q'^{-1}(V)\bigr),
\]
with the projections \(q\) and \(q'\) of \(C_{D'}/(c,r)=C_D/c\times R/r\). This defines a functor from \((C_D/L_{C_D})\times(R/L_R)\) to \(C_{D'}/L_{C_{D'}}\). For \((r,V)=(1,R)\), with the full sieve of \(R\), it is the functor that we have just described. For \((r,V)=(1,\varnothing)\) it is the functor \((c,U)\mapsto((c,1),\varnothing)\), which factors through \(C_D\), a category with a final object. So we have to show that \((1,\varnothing)\) and \((1,R)\) belong to the same connected component of \(R/L_R\). Let \(f\colon y\to x\) and \(g\colon z\to x\) be arrows of \(R\) with \(fk\ne gl\) for all \(k\) and~\(l\). Let \(\langle g\rangle\) be the sieve of \(R/x\) formed by the arrows that factor through \(g\). Its restriction along \(g\) is the full sieve, and its restriction along \(f\) is empty. Hence there are arrows
\[
  (1,\varnothing)\longleftarrow(y,\varnothing)\longrightarrow(x,\langle g\rangle)\longleftarrow(z,R/z)\longrightarrow(1,R)
\]
in \(R/L_R\), and the claim is proved.

By hypothesis one can choose an increasing sequence of finite sets \(D_i\) with union \(\mathbb N\) such that every map \(X_{D_i}\to X_{D_{i+1}}\) is homotopic to a constant map. So the direct limit of the \(X_D\) is contractible, and \(a\times F\) is aspheric.
\end{proof}

\begin{corollary}\label{cor:vi4-ordered-test}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(S\) be a small category with a final object \(*\), and let \(A\) be the category of the sequences in \(S\) almost all of whose terms are~\(*\). If \(S\) satisfies the Ore condition, then \(A\) is not a weak test category. If not, then \(A\) is a test category.
\item The set of the functions with values in \(\{0,1\}\) that are defined on a finite set of natural numbers, ordered by \(p\le q\) if \(p\) extends \(q\), is a test category.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If \(S\) satisfies the Ore condition, so does \(A\), because for almost all \(n\) the components of two given arrows are the identity of~\(*\). Then \(A\) is not a weak test category, as we have seen after Theorem~\ref{thm:vi4-dichotomy}. If \(S\) does not satisfy it, we apply the theorem with \(S_n=S\) and \(S_n^\circ=\{*\}\); here \(S/*=S\). So \(A\) is a local test category. It is aspheric because it has a final object.

(b) This is the case in which \(S\) is the ordered set \(\{0<*>1\}\). A function \(p\) corresponds to the sequence with the term \(p(n)\) if \(p(n)\) is defined, and with the term \(*\) otherwise.
\end{proof}

\sourcecredit{The question is Grothendieck's (scan~75). The theorem and the corollary are ours.}

So the presheaves on the countable ordered set of~(b) are a model for all homotopy types. For the homotopy types of countable complexes one can see this directly, and sieves are enough. Let \(K\) be a simplicial complex with the vertices \(v_0,v_1,\dots\) in which a finite non-empty set of vertices is a simplex if any two of its elements are joined by an edge. Every barycentric subdivision has this property. Let \(p_i\) be the function with \(p_i(i)=1\), and with \(p_i(j)=0\) for those \(j<i\) for which \(v_i\) and \(v_j\) are not joined. If \(v_i\) and \(v_j\) are not joined, then \(p_i\) and \(p_j\) have no common extension. If the vertices \(v_i\), \(i\in T\), form a simplex, then the \(p_i\), \(i\in T\), have a smallest common extension. So for a finite non-empty set \(T\) of indices the intersection of the sieves generated by the \(p_i\), \(i\in T\), is aspheric if the \(v_i\) form a simplex, and empty if not. Therefore the union of all these sieves is a sieve with the homotopy type of~\(K\).

\subsection*{Ordered sets over a category}

There are many other ordered sets that are test categories. One can construct them over a given category, by adding again and again what is missing.

\begin{theorem}\label{thm:vi4-ordered-test}
Let \(C\) be a small category and \(c\) an object of \(C\). There are an ordered set \(P\) with a largest element \(p_0\) and a functor \(u\colon P\to C\) with \(u(p_0)=c\), such that for every \(p\in P\) the functor
\[
  u_p\colon P_{\le p}\longrightarrow C/u(p)
\]
induced by \(u\) is aspheric. If \(C\) has only countably many arrows, then \(P\) can be chosen countable.
\end{theorem}

\begin{proof}
We construct ordered sets \(P_0\subset P_1\subset P_2\subset\cdots\), with functors \(u\colon P_n\to C\) that extend each other, beginning with \(P_0=\{p_0\}\) and \(u(p_0)=c\). Suppose that \(P_n\) has been constructed. For \(p\in P_n\) and an arrow \(f\colon d\to u(p)\) of \(C\) consider the ordered set
\[
  E_n(p,f)=\bigl\{(q,h)\bigm| q\in P_n,\ q\le p,\ h\colon u(q)\to d,\ fh=u(q\le p)\bigr\},
\]
where \((q,h)\le(q',h')\) means that \(q\le q'\) and \(h=h'\,u(q\le q')\). For every such pair \((p,f)\) we add to \(P_n\) an element \(y=y_{p,f}\) and an element \(z_{(q,h)}=z_{p,f,(q,h)}\) for each \((q,h)\in E_n(p,f)\), with the following relations besides those of \(P_n\):
\begin{itemize}
\item \(y\le p'\) for \(p'\in P_n\) with \(p\le p'\);
\item \(z_{(q,h)}\le q'\) for \(q'\in P_n\) with \(q\le q'\);
\item \(z_{(q,h)}\le z_{(q',h')}\) if \((q,h)\le(q',h')\), and \(z_{(q,h)}\le y\).
\end{itemize}
One checks that this is an order on the set \(P_{n+1}\) that we obtain. We extend \(u\) by \(u(y)=d\) and \(u(z_{(q,h)})=u(q)\). The arrow \(u(y\le p')\) is \(u(p\le p')f\), the arrow \(u(z_{(q,h)}\le q')\) is \(u(q\le q')\), the arrow \(u(z_{(q,h)}\le z_{(q',h')})\) is \(u(q\le q')\), and \(u(z_{(q,h)}\le y)\) is \(h\). This is a functor. The condition \(fh=u(q\le p)\) gives the compatibility for
\(z_{(q,h)}\le y\le p'\), and the condition \(h=h'u(q\le q')\) gives it for \(z_{(q,h)}\le z_{(q',h')}\le y\).

Let \(P\) be the union of the \(P_n\). Every new element is smaller than an element of the preceding set, so \(p_0\) is the largest element of \(P\). If \(C\) has countably many arrows, then all \(P_n\) are countable.

Let \(p\in P\) and \(f\colon d\to u(p)\). The category \(P_{\le p}/f\), formed with respect to \(u_p\) and to the object \(f\) of \(C/u(p)\), is the ordered set
\[
  E(p,f)=\bigl\{(q,h)\bigm| q\in P,\ q\le p,\ h\colon u(q)\to d,\ fh=u(q\le p)\bigr\}.
\]
It is the union of the \(E_n(p,f)\) for those \(n\) for which \(p\in P_n\). For such an \(n\) the set \(E_{n+1}(p,f)\) contains the element \((y_{p,f},\id_d)\), and it contains \((z_{(q,h)},h)\) for \((q,h)\in E_n(p,f)\). The map \((q,h)\mapsto(z_{(q,h)},h)\) from \(E_n(p,f)\) to \(E_{n+1}(p,f)\) is non-decreasing, and we have
\[
  (q,h)\ \ge\ (z_{(q,h)},h)\ \le\ (y_{p,f},\id_d).
\]
Hence the inclusion of \(E_n(p,f)\) in \(E_{n+1}(p,f)\) is homotopic to a constant map. So \(E(p,f)\) is not empty, and it is the union of an increasing sequence of subsets in which every inclusion is homotopic to a constant map. Therefore it is aspheric, and \(u_p\) is aspheric.
\end{proof}

\begin{corollary}\label{cor:vi4-ordered-test-over}
If \(C\) is a local test category, then the ordered set \(P\) of the theorem is a test category.
\end{corollary}

\begin{proof}
Let \(I=u^*(L_C)\). It is a separating interval of \(\PSh(P)\), because \(u^*\) commutes with finite limits and with sums. Let \(p\in P\). The category of elements of \(p\times I\) is \(P_{\le p}/u_p^*(L')\), where \(L'\) is the restriction of \(L_C\) to \(C/u(p)\). As \(u_p\) is aspheric, Proposition~\ref{prop:vi4-elements}(c) gives
\[
  |P/(p\times I)|\simeq\bigl|(C/u(p))/L'\bigr|=\bigl|C/(u(p)\times L_C)\bigr|,
\]
which is contractible because \(C\) is a local test category. So \(I\) is aspheric over the final presheaf, and \(P\) is a local test category by Theorem~\ref{thm:vi4-local-test}. It is aspheric because it has a largest element.
\end{proof}

\sourcecredit{The theorem and the corollary are ours.}

It is essential here that one controls the functors \(u_p\) for all \(p\). There are aspheric functors \(A\to\Delta\) for which \(A\) is not a weak test category: see Counterexample~\ref{ce:vi4-pseudo-test}.

\subsection*{Topological spaces}

An ordered set \(P\) is a topological space whose open sets are the subsets that contain with an element all smaller ones. The sheaves of sets on this space are the presheaves on \(P\). So Corollary~\ref{cor:vi4-ordered-test} says that there is a countable topological space, in which two different points can be distinguished by an open set, whose category of sheaves of sets, with its natural weak
equivalences, is a model for all homotopy types.

Which topological spaces \(X\) have this property? On scan~55 of cote~134-3 Grothendieck supposes that the topos \(\Sh(X)\) of the sheaves of sets on \(X\) may be locally modelizing, in the sense of Section~\ref{sec:vi4-weak-topos}, for all locally aspheric spaces that differ sufficiently from irreducible spaces, suggesting that local Hausdorffness might suffice. For the spaces that one thinks of first this is not true. But it is true for the Hilbert cube.

We recall that a sheaf of sets \(F\) on \(X\) is the sheaf of sections of a local homeomorphism \(p\colon E\to X\), its étale space, and that \(\Sh(X)_{/F}=\Sh(E)\). In general \(E\) is not a Hausdorff space, even if \(X\) is one. The injective objects of \(\Sh(X)\) are the flabby sheaves, that is, the sheaves for which all maps \(F(U)\to F(U')\) with \(U'\subset U\) are surjective. So a locally aspheric topos \(\Sh(X)\) is weakly modelizing if and only if the étale spaces of the flabby sheaves are aspheric.

\begin{lemma}\label{lem:vi4-contractible-base}
Let \(E\) be a topological space that has a base \(P\) of weakly contractible open sets. Then the elements of \(P\) are aspheric objects of \(\Sh(E)\), and the homotopy type of this topos is the weak homotopy type of~\(E\).
\end{lemma}

\begin{proof}
We regard \(P\) as an ordered set. Let \(U\in P\), and let \(R\) be a covering sieve of \(U\), that is, a set of elements \(V\in P\) with \(V\subset U\) that contains with \(V\) all smaller elements of \(P\), and whose union is~\(U\). For every point \(x\) of \(U\) any two elements of \(R\) that contain \(x\) contain a third one with \(x\) in it. So the elements of \(R\) that contain \(x\) form an aspheric ordered set, and by \cite[Theorem~A.3.1]{LurieHA} the weak homotopy type of \(U\) is the colimit over \(R\) of those of the sets \(V\in R\). As \(U\) and all \(V\) are weakly contractible, \(|R|\) is contractible. So for every truncated space \(K\) the map
\[
  K\longrightarrow\lim_{V\in R^{\op}}K=\Map(|R|,K)
\]
is an equivalence. The sheaves on \(E\) are the sheaves on \(P\), so this means that the constant presheaves with truncated values are stacks. Therefore the elements of \(P\) are aspheric objects of \(\Sh(E)\). By Lemma~\ref{lem:vi4-topos-comparison} the homotopy type of \(\Sh(E)\) is \(|P|\). By the same theorem, applied to \(P\) and \(E\) in place of \(R\) and \(U\), this is the weak homotopy type of~\(E\).
\end{proof}

We begin with the negative result. Let \(k\) be a field.

\begin{proposition}\label{prop:vi4-manifolds}
Let \(X\) be a topological space and \(n\ge0\) an integer such that \(H^i(U,k)=0\) for all open subsets \(U\) of \(X\) and all \(i>n\). For example, \(X\) can be a Hausdorff second countable \(n\)-manifold without boundary, a locally finite simplicial complex of dimension~\(n\), or any metrizable space of covering dimension at most~\(n\), or a noetherian space of dimension at most~\(n\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every sheaf of sets \(F\) on \(X\) the cohomology \(H^i(\Sh(X)_{/F},k)\) vanishes for \(i>n+1\).
\item The topos \(\Sh(X)\) is not weakly modelizing. If \(X\) is not empty, it is not locally modelizing.
\end{enumerate}
\end{proposition}

\begin{proof}
First consider the examples. An open subset of a metric space is a countable union of closed sets, by taking the points at distance at least \(1/j\) from its complement. Closed subspaces inherit a bound on covering dimension, and the countable sum theorem gives the same bound on the open subset \cite[Theorems~3.1.4 and~3.1.8]{Engelking1978Dimension}. All these metric spaces are paracompact. Hence the homotopy dimension of the topos of sheaves of spaces on each open subset is at most \(n\), and so is its cohomological dimension \cite[Remark~7.2.3.2, Theorem~7.2.3.6 and Corollary~7.2.2.30]{LurieHTT}. Here we use only the implication from homotopy dimension to cohomological dimension, valid also for \(n=0,1\). This applies to the manifolds and locally finite complexes in the statement. In a locally finite complex each connected component is a countable union of closed simplices, and the components form a disjoint open cover.

For a noetherian space the dimension counts strict inclusions in chains of irreducible closed subsets. Each open subset is noetherian and satisfies the same bound, since closure in \(X\) preserves the strict inclusions in such a chain. Grothendieck proves vanishing above this dimension for \emph{all} abelian sheaves \cite[Théorème~3.6.5, pp.~170--171]{Grothendieck1957}. For our constant coefficients one can see the induction directly. On an irreducible space the constant sheaf is flabby, since every nonempty open subset is connected. Otherwise write the space as \(Y\cup Z\), with \(Y\) one irreducible component and \(Z\) the union of the others. Both are closed. With the constant sheaves on these closed sets viewed by direct image, the sequence
\[
  0\longrightarrow k_X\longrightarrow k_Y\oplus k_Z
       \xrightarrow{\mathrm{res}_Y-\mathrm{res}_Z} k_{Y\cap Z}
       \longrightarrow0
\]
is exact on stalks. Closed direct image is exact and preserves injectives, so these terms compute cohomology on the indicated closed sets. The intersection has dimension at most \(n-1\), since it is a proper closed subset of \(Y\). It is empty for \(n=0\). Induction on dimension and then on the finite number of components proves the bound, without any separation assumption.

(a) For the local homeomorphism \(p\colon E\to X\) attached to \(F\), inverse image of sheaves of \(k\)-vector spaces has an exact left adjoint \(p_!\). On an open sheet it is extension by zero. In general its stalk at \(x\) is the direct sum of the stalks over \(p^{-1}(x)\). Indeed one takes the direct sum of extensions by zero from all sheets and identifies the copies on their common subsheets. Maps out of the resulting sheaf are exactly the compatible maps on sheets, and on stalks the identifications merge all copies at each point over \(x\). Thus \(p_!k_E=k_F\), the sheafification of the free vector spaces on \(F(U)\). Since \(p^*\) preserves injectives by this exact adjunction,
\[
  H^i(\Sh(X)_{/F},k)=H^i(E,k)=\Ext^i(k_F,k_X).
\]
In particular, when \(F=U\) is open, \(k_U\) denotes extension by zero and the right hand side is \(H^i(U,k)\).

Take an injective resolution \(k_X\to J^\bullet\) and set \(Z=\ker(J^{n+1}\to J^{n+2})\). We claim that \(Z\) is injective. By \cite[Exercise~II.10]{KashiwaraSchapira1990} it suffices to extend maps to \(Z\) from subsheaves of \(k_X\) over \(k_X\). Here is the generator argument of \cite[Lemme~1, p.~136]{Grothendieck1957} in this case. The \(k_U\) for all opens \(U\) generate, since a map out of \(k_U\) amounts to a section on \(U\). For any map to \(Z\) on a subobject of \(M\), take a maximal extension to \(B\subset M\) by Zorn's lemma, using unions of chains. If \(B\ne M\), choose \(f\colon k_U\to M\) whose image is not in \(B\). The induced map on \(f^{-1}B\subset k_U\subset k_X\) extends by the proposed test. Its restriction to \(k_U\) therefore gives, together with the map on \(B\), a map on \(B+\mathrm{im}(f)\), a contradiction.

Every subsheaf of \(k_X\) is some \(k_U\). Its stalks are \(0\) or \(k\), and a germ equal to \(1\) extends as \(1\) on a neighborhood. This makes the locus of the nonzero stalks open and identifies the subsheaf there and off it. The obstruction to extension lies in
\[
  \Ext^1(k_X/k_U,Z)=\Ext^{n+2}(k_X/k_U,k_X).
\]
This group vanishes, since it is between \(H^{n+1}(U,k)\) and \(H^{n+2}(X,k)\) in the long exact sequence obtained from \(0\to k_U\to k_X\to k_X/k_U\to0\). Thus the resolution can end with \(Z\) in degree \(n+1\), proving~(a).

(b) If \(\Sh(X)\) were weakly modelizing, Corollary~\ref{cor:vi4-weak-intrinsic}(b) would realize the sphere \(S^{n+2}\) as the homotopy type of a slice, contradicting~(a).

Now let \(X\ne\varnothing\) and suppose that the Lawvere object \(L\) is aspheric over the final object \(e\). Every projection \(L^r\to L^{r-1}\) is then a weak equivalence by definition. Thus the maps \(L^r\to e\) induce isomorphisms on cohomology with coefficients in \(k\). Put \(m=n+3\). In \(L^m\) take the union \(G\) of the \(2m\) faces obtained by fixing one coordinate at one of the sections \(0,1\). A set of faces has empty intersection if it prescribes both values of a coordinate, since the two sections are disjoint. Otherwise its intersection is a power of \(L\). The nerve \(N\) of this cover is therefore the join of \(m\) pairs of points, a triangulation of \(S^{m-1}\).

To compute the cohomology of \(G\), resolve \(k_G\) by the alternating complex of the face intersections. In degree \(a\) take the direct sum of the \(k_D\) for intersections \(D\) of \(a+1\) distinct faces, in a fixed order. Exactness follows on stalks, where each germ of \(G\) contributes the augmented chain complex of the simplex of faces containing it. Apply \(\Hom(-,J^\bullet)\). By injectivity the total complex computes \(\Ext^*(k_G,k_X)\). For every nonempty intersection \(D\), the map
\[
  \Hom(k_X,J^\bullet)\longrightarrow\Hom(k_D,J^\bullet)
\]
is a quasi-isomorphism by the calculation for powers of \(L\). These maps commute with all face restrictions. Since the horizontal complex is finite, they give a quasi-isomorphism from
\[
  C^\bullet(N,k)\otimes_k\Hom(k_X,J^\bullet)
\]
to the total complex. Over the field \(k\) this gives
\[
  H^i(\Sh(X)_{/G},k)\simeq H^i(X,k)\oplus H^{i-m+1}(X,k),
\]
where a group in negative degree is zero. In particular degree \(n+2\) contains \(H^0(X,k)\ne0\), again contradicting~(a).

These are also the groups of \(X\times S^{m-1}\), even for an arbitrary \(X\). Indeed, projection from the compact Hausdorff sphere to a point is proper on topoi of sheaves of spaces, and its pullback along \(X\to *\) is the topos of the product \cite[Definition~7.3.1.4, Proposition~7.3.1.11 and Corollary~7.3.4.11]{LurieHTT}. By base change the direct image on \(X\) of the constant stack with value \(K(k,i)\) on the product is constant with value \(\Map(S^{m-1},K(k,i))\), using Lemma~\ref{lem:vi4-contractible-base} on the sphere. Evaluation at a base point and subtraction of the constant map with that value split this mapping space into \(K(k,i)\) and its \((m-1)\)-fold loop space. Taking components of global sections gives the two summands above.
\end{proof}

The extra degree in~(a) can occur. Let \(X\) be the Cantor set with \(n=0\) and glue two copies of \(X\) along \(U=X\smallsetminus\{x\}\). The resulting space \(E\) maps to \(X\) by a local homeomorphism. Choose a strictly decreasing clopen neighborhood basis \(X=V_0\supset V_1\supset\cdots\) at \(x\). The function on \(U\) taking the values \(0,1\) alternately on \(V_j\smallsetminus V_{j+1}\) is locally constant and has no extension across \(x\). Any difference of restrictions from the two copies would extend. The Mayer--Vietoris boundary thus sends this function to a nonzero class of \(H^1(E,k)\).

For an \(n\)-manifold \(X\) the bound improves to \(n\). For the projection to a point the dualizing complex is \(\mathrm{or}_X[n]\), where \(\mathrm{or}_X\) is the orientation sheaf over \(k\). Its transition signs square to one. Applying Verdier duality to \(k_F\otimes\mathrm{or}_X\) gives
\[
  \Ext^i(k_F,k_X)
    \simeq \Hom_k\bigl(H_c^{n-i}(X,k_F\otimes\mathrm{or}_X),k\bigr)
\]
by \cite[Theorem~3.1.5, Proposition~3.3.2 and (3.3.2)]{KashiwaraSchapira1990}. The right hand side vanishes for \(i>n\). This use of duality is on \(X\), so the étale space need not be Hausdorff.

For the flabby sheaves one can sometimes say more. If \(X\) is the ordered set of the faces of a simplex of dimension \(n\), as a topological space, then the étale space of a flabby sheaf with finite values has the homotopy type of a wedge of spheres of dimension~\(n\) \cite[Theorem~5.1]{AyzenbergKhoroshavkina2026}. If one lets the dimension tend to infinity, these spheres should disappear, and this is what happens.

\begin{theorem}\label{thm:vi4-infinite-dimension}
Let \(X\) be a convex subset of infinite dimension of a locally convex real topological vector space that is a Hausdorff space.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The étale space of every flabby sheaf of sets on \(X\) is weakly contractible.
\item The topos \(\Sh(X)\) is modelizing.
\item More generally, let \(Y\) be a topological space in which every point has an open neighborhood that is homeomorphic to a convex set of this kind. Then \(\Sh(Y)\) is locally modelizing, and it is modelizing if and only if \(Y\) is weakly contractible.
\end{enumerate}
\end{theorem}

For example, \(X\) can be a normed space of infinite dimension, or the union of the spaces \(\R^n\) with the topology of the direct limit, or the Hilbert cube \([0,1]^{\mathbb N}\), which is a convex subset of \(\R^{\mathbb N}\). So every homotopy type is the homotopy type of a space that has a local homeomorphism to the Hilbert cube, and the sheaves of sets on this compact, metrizable and contractible space are a model for the homotopy types.

The idea of the proof is that in infinite dimension a map from a sphere to the étale space can be moved until its projection to \(X\) is injective. Then it is given by a section of the sheaf over a compact subset, and this section can be extended to~\(X\).

\begin{proof}
(a) Let \(p\colon E\to X\) be the étale space of a flabby sheaf \(F\). It is not empty, because \(F(X)\to F(\varnothing)\) is surjective. Let \(S\) be a sphere and \(f\colon S\to E\) a continuous map. We have to show that \(f\) is homotopic to a constant map. Let \(g=pf\).

First we replace \(f\) by a homotopic map whose projection to \(X\) is injective. The map \(f\) is a section, over the graph of~\(g\), of the inverse image of the sheaf \(F\) on \(S\times X\). The graph is a compact subset of the Hausdorff space \(S\times X\). Therefore the section can be extended to a neighborhood \(W\) of the graph; this is proved in \cite[Proposition~2.5.1]{KashiwaraSchapira1990} for abelian sheaves, and the proof is valid for sheaves of sets. In other words, there is a continuous map \(h\colon W\to E\) with \(p(h(s,x))=x\) for \((s,x)\in W\) and \(h(s,g(s))=f(s)\) for \(s\in S\). As \(S\) is compact, there is a convex symmetric neighborhood \(N\) of \(0\) in the vector space such that \(W\) contains all \((s,x)\in S\times X\) with \(x-g(s)\in N\). Choose a triangulation of \(S\) that is so fine that \(g(s)-g(s')\in\frac12N\) if \(s\) and \(s'\) are in the same simplex. For every vertex \(v\) choose a point \(g_1(v)\in X\) with \(g_1(v)-g(v)\in\frac12N\), and do this in such a way that all these points are affinely independent. This is possible because an open subset of \(X\) that is not empty generates the same affine subspace as \(X\), and so it is not contained in an affine subspace of finite dimension. Extend \(g_1\) to a map \(S\to X\) that is affine on every simplex. It is injective. For \(s\in S\) and \(0\le t\le1\) the point \(g_t(s)=(1-t)g(s)+tg_1(s)\) belongs to \(X\), and \(g_t(s)-g(s)\) belongs to \(N\). So \((s,t)\mapsto h(s,g_t(s))\) is a homotopy from \(f\) to a map \(f_1\) with \(pf_1=g_1\).

The map \(g_1\) is a homeomorphism of \(S\) onto a compact subset of \(X\), and \(f_1g_1^{-1}\) is a section of \(F\) over this subset. It can be extended to a neighborhood of the subset and then, because \(F\) is flabby, to a section \(\sigma\colon X\to E\). So \(f_1=\sigma g_1\). As \(X\) is convex, \(g_1\) is homotopic to a constant map, and so is~\(f_1\).

(b) The convex open subsets of \(X\) form a base. If \(U\) is one of them and is not empty, then \(U\) satisfies the hypothesis of the theorem. The restriction of the Lawvere object of \(\Sh(X)\) to \(U\) is the sheaf \(L_U\) that associates with \(V\) the set of the open subsets of~\(V\). It is flabby, so its étale space is weakly contractible by~(a). This étale space has a base of contractible open sets, because it is locally homeomorphic to~\(U\). By Lemma~\ref{lem:vi4-contractible-base} \(L_U\) is an aspheric object. So the Lawvere object is aspheric over the final object. By the same lemma \(\Sh(X)\) is aspheric.

(c) The open subsets of \(Y\) that are homeomorphic to a convex set of this kind form a base, and as in~(b) the Lawvere object is aspheric over the final object. By the lemma \(\Sh(Y)\) is aspheric if and only if \(Y\) is weakly contractible.
\end{proof}

So we obtain another example of an ordered set that is a test category.

\begin{corollary}\label{cor:vi4-balls}
Let \(V\) be a normed space. The set of the open balls of \(V\), ordered by inclusion, is a test category if \(V\) has infinite dimension. If \(V\) has finite dimension, it is not a weak test category.
\end{corollary}

\begin{proof}
The open balls form a base of \(V\), and they are contractible. So they form a small generating full subcategory of \(\Sh(V)\) whose objects are aspheric. If \(V\) has infinite dimension, then \(\Sh(V)\) is modelizing by the theorem, and the ordered set is a test category by Proposition~\ref{prop:vi4-topos-modelizing}(b). If \(V\) has finite dimension, then \(\Sh(V)\) is not weakly modelizing by Proposition~\ref{prop:vi4-manifolds}, and we apply Theorem~\ref{thm:vi4-weak-intrinsic}.
\end{proof}

If \(V\) is separable, one can restrict oneself to the balls with rational radii and with centers in a countable dense subset. They also form a base, so this is a countable ordered set that is a test category.

In the Hilbert cube one can take the open boxes in place of the balls. With the order given by inclusion they form the category of Corollary~\ref{cor:vi4-ordered-test}(a) for the ordered set \(S\) of the non-empty open intervals of \([0,1]\). It does not satisfy the Ore condition, because there are disjoint intervals. By Proposition~\ref{prop:vi4-topos-modelizing}(b) this is a second proof that the topos of the Hilbert cube is modelizing. The open subsets of the Hilbert cube already have the homotopy types of all countable CW complexes: in the construction after Corollary~\ref{cor:vi4-ordered-test} one replaces the function \(p_i\) by the set of the points \(x\) with \(x_i>\frac23\), and with \(x_j<\frac13\) for those \(j<i\) for which \(v_i\) and \(v_j\) are not joined.

\sourcecredit{The question for which topological spaces the topos is locally modelizing is Grothendieck's (scans~54--55, and \cite[scan~26]{GrothCote134-5} for contractible spaces with a finite triangulation). The proposition, the theorem and the corollary are ours.}
\section{Test functors}\label{sec:vi4-test-functors}

\subsection*{The key theorem}

The functor \(i_A^*\) is defined by means of the categories \(A/a\), which are large. In practice one uses other functors. For \(A=\Delta\) this is the nerve. Let \(A\) be a small category and \(i\colon A\to\Cat\) a functor. It defines the functor
\begin{equation}\label{eq:vi4-i-star}
  i^*\colon\Cat\longrightarrow\PSh(A),\qquad i^*(C)=\bigl(a\longmapsto\Hom(i(a),C)\bigr).
\end{equation}
Suppose that every category \(i(a)\) has a final object \(e_a\). For an object \((a,\varphi)\) of \(A/i^*(C)\) let \(\alpha_C(a,\varphi)=\varphi(e_a)\). For an arrow \(u\colon a\to a'\) there is a unique arrow \(i(u)(e_a)\to e_{a'}\), so this defines a functor
\begin{equation}\label{eq:vi4-alpha}
  \alpha_C\colon A/i^*(C)\longrightarrow C,
\end{equation}
natural in \(C\).

\begin{theorem}\label{thm:vi4-key}
Let \(i\colon A\to\Cat\) be a functor such that every \(i(a)\) has a final object.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the presheaf \(i^*(C)\) is aspheric for every small category \(C\) with a final object;
\item for every small category \(C\) the functor \(\alpha_C\) is aspheric;
\item \(A\) is aspheric, and \(i^*\) transforms weak equivalences into weak equivalences.
\end{enumerate}
If they hold, then \(W=(i^*)^{-1}(W_A)\), and the functor \(\Hot\to\Hot\) induced by \(i_Ai^*\) is isomorphic to the identity functor, by a unique isomorphism.
\item The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the presheaf \(i^*([1])\) is aspheric over \(e\);
\item the presheaf \(i^*(C)\) is aspheric over \(e\) for every small category \(C\) with a final object.
\end{enumerate}
If they hold and if \(A\) is aspheric, then \(A\) is a test category and the conditions of~\textup{(a)} are satisfied.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[scans~62--66]{GrothCote134-3}; \citet[1.7.6 and~1.7.13]{Malt2005Book}, where it is enough that the categories \(i(a)\) are aspheric.}

\begin{proof}
(a) As in \eqref{eq:vi4-slice-counit} we have \((A/i^*(C))/c\simeq A/i^*(C/c)\) for \(c\in C\). So (i) implies~(ii). For the category \(e\) with one arrow \(\alpha_e\) is the functor \(A\to e\). So (ii) implies that \(A\) is aspheric, and the commutative squares formed by \(\alpha_C\) and \(\alpha_{C'}\) give~(iii). If (iii) holds and \(C\) has a final object, then \(i^*(C)\to i^*(e)=e_A\) is a weak equivalence and \(i^*(C)\) is aspheric. The
last assertions follow from~(ii) and from Theorem~\ref{thm:vi4-inspiring}(b).

(b) The homotopy \([1]\times C\to C\) between the identity and the constant functor with the value \(\omega\) gives a homotopy \(i^*([1])\times i^*(C)\to i^*(C)\). If (i) holds, then (ii) follows from Lemma~\ref{lem:vi4-homotopy-lemma}(a). The interval \(i^*([1])\) is separating because the \(i(a)\) are not empty. So \(A\) is a local test category by Theorem~\ref{thm:vi4-local-test}. If \(A\) is aspheric, a presheaf that is aspheric over \(e\) is aspheric.
\end{proof}

The condition (b)(i) is the one that one can check. For example, for the inclusion \(i\) of \(\Delta\) in \(\Cat\) the presheaf \(i^*([1])\) is represented by \([1]\), and it is aspheric over \(e\) since \(\Delta\) is totally aspheric. So one finds again that the nerve is model preserving.

For other functors one can use the following criterion.

\begin{corollary}\label{cor:vi4-test-functor-criterion}
Let \(A\) be an aspheric small category, for instance one with a final object, and let \(i\colon A\to\Cat\) be a functor such that every \(i(a)\) has a final object. Let \(i_!\colon\PSh(A)\to\Cat\) be the left adjoint of \(i^*\), which extends \(i\). Suppose that there are an interval \((I,\delta_0,\delta_1)\) in \(\PSh(A)\) that is aspheric over \(e\) and a functor \(q\colon i_!(I)\to[1]\) such that \(q\,i_!(\delta_0)\) is constant with the value \(0\) and \(q\,i_!(\delta_1)\) is constant with the value~\(1\). Then \(i^*([1])\) is aspheric over \(e\), and the conditions of Theorem~\textup{\ref{thm:vi4-key}(b)} are satisfied.
\end{corollary}
\sourcecredit{\citet[scans~67 and~87--88]{GrothCote134-3}; \citet[1.7.16]{Malt2005Book}.}

\begin{proof}
By adjunction \(q\) corresponds to a morphism of intervals \(I\to i^*([1])\). The minimum \([1]\times[1]\to[1]\) defines a composition law on \(i^*([1])\) for which the end point \(1\) is a unit and the end point \(0\) is a zero element. So the assertion follows from Lemma~\ref{lem:vi4-homotopy-lemma}(b).
\end{proof}

In the examples of Grothendieck \(I\) is represented by an object of \(A\). Then \(i_!(I)=i(I)\), and only one thing has to be verified, that the products \(I\times a\) with \(a\in A\) are aspheric.

For instance, let \(A\) be the product of \(p\) copies of \(\Delta\) and of \(q\) copies of the category of cubes \(\square\), with \(p+q\ge1\), and let \(i\) send an object of \(A\) to the product of the corresponding ordered sets \([n]\) and \([1]^m\) (scans~33--34). If \(p\ge1\), one takes for \(I\) the object of \(A\) that has the component \([1]\) in the place of one of the categories \(\Delta\) and final objects in the other places. Then \(i(I)=[1]\), and \(I\) is aspheric over \(e\) because \(\Delta\) is totally aspheric. If \(p=0\), the object \([1]\) of \(\square\) cannot be used in this way, since its product with itself is not aspheric. But the functor \([1]^m\mapsto[1]\times[1]^m\), applied to one of the factors of \(A\), is a cylinder, and with its help Cisinski's criterion shows that \(i\) is a test functor \cite[Proposition~8.4.12 and Corollaire~8.4.13]{Cisinski2006}. So all functors \(\alpha_{p,q}\colon\Cat\to\PSh(A)\), \(C\mapsto i^*(C)\), are model preserving, as he expects.

Let \(i\) be a functor as in the theorem. Following Grothendieck \cite[scans~86--88]{GrothCote134-3} we say that \(i\) is a \emph{weak test functor} if \(A\) is a weak test category and \(i^*\) is model preserving, and that it is a \emph{test functor} if \(A\) is aspheric and \(i^*([1])\) is aspheric over \(e\). By the theorem a test functor is a weak test functor, and \(A\) is then a test category. If \(A\) is a strict test category, then the two
notions agree, because an aspheric presheaf is then aspheric over \(e\).

If one admits the inspiring assumption, that is, by Theorem~\ref{thm:vi4-inspiring}, the functor \(\Hot\to\Hot\) defined by a weak test functor is always isomorphic to the identity by a unique isomorphism, without any assumption about final objects. Grothendieck makes this remark on scan~87.

\begin{example}\label{ex:vi4-symmetric-nerve}
Let \(\widetilde\Delta\) be the category of the sets \(\{0,\dots,n\}\), \(n\ge0\), with all maps as arrows. It is a strict test category, as we have seen in Section~\ref{sec:vi4-tc-examples}, and its presheaves are called symmetric simplicial sets. For a non-empty finite set \(E\) let \(\xi(E)\) be the ordered set of the non-empty subsets of \(E\), which has the final object~\(E\). The functor \(\xi(\{0,1\})\to[1]\) that maps \(\{0\}\) to \(0\), and \(\{1\}\) and \(\{0,1\}\) to \(1\), shows that \(\xi\colon\widetilde\Delta\to\Cat\) is a test functor (scans~76--77). Grothendieck writes down the commutative square
\[
  \begin{tikzcd}
    \Delta\ar[r]\ar[d] & \widetilde\Delta\ar[d,"\xi"]\\
    (\mathrm{Ord})\ar[r,"\mathrm{bar}"] & (\mathrm{Ord})
  \end{tikzcd}
\]
in which \(\mathrm{bar}(K)\) is the ordered set of the non-empty finite chains of an ordered set \(K\), the barycentric subdivision. We ask what it says about the nerves that belong to the two vertical functors. For a small category \(C\) the simplicial set \([n]\mapsto\Hom(\xi([n]),C)\) is \(\operatorname{Ex}N(C)\), where \(\operatorname{Ex}\) is the functor of Kan that is right adjoint to the barycentric subdivision \(\operatorname{Sd}\) of simplicial sets \cite{Kan1957}. So the square says that \(\operatorname{Ex}N(C)\) is in a natural way a symmetric simplicial set, namely \(\xi^*(C)\). In the same way \(\operatorname{Ex}(X)\) is a symmetric simplicial set for every simplicial set~\(X\).
\end{example}
\sourcecredit{That \(\xi\) is a test functor is also in \citet[Exemple~1.7.17]{Malt2005Book}. The statement on \(\operatorname{Ex}(X)\) is contained in \citet[Remarque~8.3.10]{Cisinski2006}.}

\subsection*{A weak test functor that is not a test functor}

For \(A\) a test category, Grothendieck asks whether a weak test functor \(i\) can fail to be a test functor even if each \(i(a)\) has a final object \cite[scan~88]{GrothCote134-3}. This is the question whether the conditions~(a) of Theorem~\ref{thm:vi4-key} can be satisfied for a test category \(A\) although the conditions~(b) are not. They can.

\begin{counterexample}\label{ce:vi4-weak-test-functor}
Let \(A=\Delta/[1]\). Its objects are the non-decreasing maps \(\sigma\colon[n]\to[1]\), and it is a test category. Let \(i(\sigma)\) be the ordered set obtained from \([n]\) by identifying all elements of \(\sigma^{-1}(0)\) with each other. Then \(i\colon A\to\Cat\) is a weak test functor with values in non-empty finite totally ordered sets, but it is not a test functor.
\end{counterexample}

\begin{proof}
Clearly \(i\) is a functor. For a small category \(C\) let \(D(C)\) be the category with the objects \((x,0)\) and \((x,1)\) for \(x\in\Ob(C)\), with
\[
  \Hom((x,1),(y,1))=\Hom((x,0),(y,1))=\Hom_C(x,y),
\]
with only the identities as arrows between objects \((x,0)\), and with no arrows from \((x,1)\) to \((y,0)\). It has a functor to \([1]\). A functor \([n]\to D(C)\) consists of a map \(\sigma\colon[n]\to[1]\) and of a functor \([n]\to C\) that is constant on \(\sigma^{-1}(0)\), that is, of a functor \(i(\sigma)\to C\). So under the equivalence of \(\PSh(\Delta/[1])\) with the category of simplicial sets over \(\Delta^1\), \(i^*(C)\) is the nerve of
\(D(C)\), and
\[
  |A/i^*(C)|=|\Delta/N(D(C))|=|D(C)|.
\]
The functor \(x\mapsto(x,1)\) from \(C\) to \(D(C)\) has the left adjoint \((x,\epsilon)\mapsto x\). So \(|D(C)|\simeq|C|\), naturally in \(C\). Therefore \(i^*(C)\) is aspheric if \(C\) is, and the conditions of Theorem~\ref{thm:vi4-key}(a) hold. By Proposition~\ref{prop:vi4-products-test} \(A\) is a test category. So \(i\) is a weak test functor.

Let \(a\in A\) be the map \([0]\to[1]\) with the value \(0\). Then \(A/a\) is \(\Delta\), and the restriction of \(i^*([1])\) to \(A/a\) is the part of the nerve of \(D([1])\) that lies over the vertex \(0\) of \(\Delta^1\). This is a constant simplicial set with two elements. So \(a\times i^*([1])\) is not aspheric.
\end{proof}

\sourcecredit{The question is Grothendieck's (scan~88). For a totally aspheric category \(A\) the two notions agree \cite[1.8.19]{Malt2020}. The example is ours.}

\subsection*{The left adjoint}

If \(i\) is a test functor, then \(i^*\) is model preserving. Its left adjoint \(i_!\) need not have this property. Grothendieck writes that this appears to be a very special feature of the canonical functor \(a\mapsto A/a\), for which \(i_!\) is the functor \(i_A\) \cite[scan~89]{GrothCote134-3}. The left adjoint \(c\) of the nerve does not have it: we have seen in Section~\ref{sec:vi4-tc-types} that \(c(\partial\Delta^3)=[3]\). By Corollary~\ref{cor:vi4-test-functor-criterion} the functor \([n]\mapsto\xi([n])\) on \(\Delta\) is a test functor too, and it corresponds to \(\operatorname{Ex}N\). Its left adjoint \(c\operatorname{Sd}\) is not model preserving either, since it transforms the sphere \(\Delta^2/\partial\Delta^2\) into \([1]\) \cite[(1.2)]{FritschLatch1981}. But if one subdivides once more, the situation changes. The functor \(c\operatorname{Sd}^2\), which is left adjoint to \(\operatorname{Ex}^2N\), is model preserving. This was discovered by Thomason, and it was proved by him and by Fritsch and Latch \cite[Example~4.12]{FritschLatch1981}, \cite[pp.~305--306]{Thomason1980}. It is the basis of the closed model structure on \(\Cat\) that is described in Section~\ref{sec:vi4-tc-models}. Here \(\operatorname{Ex}^2N=i^*\) for the functor \(i\) that maps \([n]\) to the ordered set of the non-empty chains of \(\xi([n])\).

\subsection*{Hemispheres, simplices and cubes}

In the note~(4) to the first pages of the chapter Grothendieck asks for functors between the categories of presheaves on \(\bigcirc\), \(\Delta\) and \(\square\), such that corresponding complexes represent canonically isomorphic homotopy types. He proposes to do this by exhibiting a test functor from \(\Delta\) to \(\PSh(\bigcirc)\) and one for each of the other five ordered pairs \cite[scans~90--91]{GrothCote134-3}. So for two of the three categories, \(A\) and \(B\), one looks for a functor \(i\colon A\to\PSh(B)\) such that the functor
\[
  i^*\colon\PSh(B)\longrightarrow\PSh(A),\qquad i^*(F)=\bigl(a\longmapsto\Hom(i(a),F)\bigr),
\]
preserves the homotopy types. In one of the six cases there is a well-known functor of this kind. In the five other cases there is none.

\begin{proposition}\label{prop:vi4-three-categories}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(i\colon\square\to\PSh(\Delta)\) be the functor \([1]^m\mapsto(\Delta^1)^m\). For every simplicial set \(F\) the cubical set \(i^*(F)\) has the homotopy type of \(F\), naturally in \(F\). The left adjoint \(i_!\colon\PSh(\square)\to\PSh(\Delta)\) of \(i^*\) preserves the homotopy types as well.
\item Let \(A\) and \(B\) be two different ones of the categories \(\bigcirc\), \(\Delta\) and \(\square\), and let \(i\colon A\to\PSh(B)\) be a functor such that there is an isomorphism \(|A/i^*(F)|\simeq|B/F|\) in \(\cS\), natural in the presheaf \(F\) on \(B\). Then \(A=\square\) and \(B=\Delta\).
\end{enumerate}
\end{proposition}

\sourcecredit{The question is Grothendieck's. For (a) see Cisinski
\cite[Corollaire~8.4.13 and Propositions~8.4.28 and~8.4.30]{Cisinski2006}.
The obstructions in~(b) are due to Claude Opus~5.6 (Anthropic,
effort max).}

\begin{proof}
(a) By Cisinski \(i^*\) transforms weak equivalences into weak equivalences, and for a small category \(C\) the cubical set \(i^*(N(C))\) is the one that belongs to the inclusion of \(\square\) in \(\Cat\), which is a test functor. So \(|\square/i^*(N(C))|\simeq|C|\) by Theorem~\ref{thm:vi4-key}. For a simplicial set \(F\) there is a natural weak equivalence from \(N(\Delta/F)\) to \(F\). Hence \(|\square/i^*(F)|\simeq|\Delta/F|\). The morphisms \(F'\to i^*i_!(F')\) are weak equivalences for all cubical sets \(F'\), again by Cisinski, and the assertion on \(i_!\) follows.

For the test functor condition on slices
\cite[scan~59]{GrothCote134-5}, consider the simplicial sets
\(K=N(C)\) with \(C=[n]\) or \([1]^m\).
These include the representables and the values of~\(i\), all
aspheric. The cubical set \(i^*K\) is aspheric over the final object
by Theorem~\ref{thm:vi4-key}(b) applied to the inclusion
\(\square\to\Cat\), since \(C\) has a last element.
Consequently \(i\) is locally aspheric by
\cite[Proposition~4.1.35(c)]{Malt2020}. Indeed, on a slice at a cube
\(a\) the category of elements for \(K\) is
\(\square/(a\times i^*K)\). It suffices to test this on the indicated
objects by Proposition~\ref{prop:vi4-as-type}(c), using the Yoneda
inclusion of~\(\Delta\). Thus \(i\) is a test functor.

(b) If \(A=\bigcirc\), then not every homotopy type is that of a presheaf on \(A\), by Theorem~\ref{thm:vi4-hemispheres}, but every homotopy type is that of a presheaf on \(B\). So there is no such functor.

Let \(A=\Delta\), and let \(F\) be an aspheric presheaf on \(B\). Then \(i^*(F)\) is aspheric. As \(\Delta\) is totally aspheric, \(i^*(F\times F)=i^*(F)\times i^*(F)\) is aspheric too, and therefore \(F\times F\) is aspheric. But this is not true for all~\(F\). If \(B=\square\) and if \(F\) is represented by \([1]\), then \(F\times F\) has the homotopy type of \(S^2\vee S^1\), as we have seen in Section~\ref{sec:vi4-tc-examples}. Let \(B=\bigcirc\), and let \(F=D\) be represented by the hemisphere of dimension~\(1\). It has two vertices \(0\) and \(1\) and one edge \(e\) from \(0\) to \(1\), and all its other elements are degenerate. So \(P=D\times D\) is a graph with four vertices and five edges, the sides of a square and the diagonal from \((0,0)\) to \((1,1)\). It has the homotopy type of \(S^1\vee S^1\).

There remains the case \(A=\square\), \(B=\bigcirc\). Let \(D\) and \(P=D\times D\) be as before. The cubical set \(Y=i^*(D)\) is aspheric. The two vertices of \(D\) are morphisms from the final presheaf to \(D\), so they define two vertices of \(Y\), which we denote by \(0\) and \(1\) again. There is a path \(p\) from \(0\) to \(1\) in \(Y\) that is composed of elements of \(Y_1\) and of their inverses. If \(y\) and \(y'\) are elements of \(Y_1\), the element \((\mathrm{pr}_1^*(y),\mathrm{pr}_2^*(y'))\) of \((Y\times Y)_2\) is a square with two sides given by \(y\) and two sides given by~\(y'\). It follows that in the fundamental groupoid of \(Y\times Y=i^*(P)\) the two ways around a square agree:
\[
  (p,0)(1,p)=(0,p)(p,1).
\]
(We write the composition of paths from left to right.) The four paths in this equation are the images of \(p\) under the morphisms \(i^*(D)\to i^*(P)\) that are defined by the four sides \(D\to P\) of the square. By the hypothesis on \(i\) the fundamental groupoids of \(i^*(F)\) and of \(F\) are equivalent, naturally in~\(F\). In the fundamental groupoid of \(D\) there is only one arrow from \(0\) to \(1\), the class of~\(e\).
To see precisely where naturality enters, take the diagram of the
four vertices and four sides, with the two endpoint maps for each side,
and its cone to~\(P\). The homotopy colimit of the boundary diagram is
a circle, since all eight spaces are contractible. After applying
\(i^*\) we can represent its map to the product by taking the two
chosen vertices in each copy of \(Y\) and joining them by~\(p\).
The displayed equality makes this loop null. A natural equivalence
in \(\cS\) identifies the maps out of the two homotopy colimits.
In \(P\) the loop runs around the four sides of a graph and represents
a nonzero class even in \(H_1(P,\Z)\). This is a contradiction.
\end{proof}

If one does not insist on functors of the form \(i^*\), one finds a few more. The functor that attaches to every hemisphere the nerve of the ordered set of its cells can be extended to all presheaves on \(\bigcirc\) in such a way that it commutes with colimits. The inclusion of the boundary of a hemisphere is then transformed into a monomorphism, and so this functor from \(\PSh(\bigcirc)\) to the category of simplicial sets preserves the homotopy types. The proposition gives functors in both directions between simplicial and cubical sets. But a functor from simplicial or cubical sets to presheaves on \(\bigcirc\) can never preserve the homotopy types, again by Theorem~\ref{thm:vi4-hemispheres}.

\subsection*{Modelizers that do not come from weak test categories}

Suppose that \(\PSh(A)\), with \(W_A\), is a modelizer and that \(i_A\) is model preserving. At first this was Grothendieck's definition of a test category \cite[scan~34]{GrothCote134-3}. Is \(A\) then a weak test category? He asks this on scans~35--36, in the form whether \(i_A^*\) is then model preserving too, or whether condition~(ii) of Theorem~\ref{thm:vi4-weak-test} is always satisfied. A later note says that this condition is stronger, but gives no reason \cite[note~(33) on scan~94]{GrothCote134-3}, and on scans~82 and~89 he still does not know. On scan~89 he adds a more general question: suppose that there is any functor \(i\colon A\to\Cat\) for which \(i^*\) is model preserving; does it follow that \(A\) is a weak test category? He leaves this open even under the additional assumption that \(i_A\) preserves models. Maltsiniotis calls \(A\) a \emph{pseudo-test category} if it is aspheric and if \(i_A\) induces an equivalence between the localizations \cite[1.3.4]{Malt2005Book}; a weak test category is a pseudo-test category. Guetta writes in 2025 that it is an open question whether the converse holds \cite[Remark~2.12]{Guetta2025}. It does not.

\begin{counterexample}\label{ce:vi4-pseudo-test}
Let \(\Delta_z\) be the category obtained from \(\Delta\) by adding an object \(z\) with
\[
  \Hom(z,z)=\{1\},\qquad\Hom(z,[n])=\{0,\dots,n\},\qquad\Hom([n],z)=\varnothing,
\]
where the composite of \(j\colon z\to[n]\) with \(f\colon[n]\to[m]\) is \(f(j)\). Let \(\pi\colon\Delta_z\to\Delta\) be the functor that is the identity on \(\Delta\) and sends \(z\) to \([0]\), and let \(i\colon\Delta_z\to\Cat\) be the composite of \(\pi\) and of the inclusion of \(\Delta\) in \(\Cat\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(\PSh(\Delta_z)\) with its weak equivalences is a modelizer, and the functors \(i_{\Delta_z}\colon\PSh(\Delta_z)\to\Cat\) and \(i^*\colon\Cat\to\PSh(\Delta_z)\) are model preserving.
\item \(\Delta_z\) is not a weak test category.
\end{enumerate}
\end{counterexample}

\begin{proof}
Write \(A=\Delta_z\). Every arrow \(j\colon z\to[n]\) is the composite of the arrow \(z\to[0]\) and of the map \([0]\to[n]\) with the value \(j\). So a presheaf \(F\) on \(A\) is the same thing as a simplicial set \(X\) with a set \(S=F(z)\) and a map \(X_0\to S\). For a simplicial set \(Y\) we have \(\pi^*(Y)=(Y,Y_0)\) with the identity map of \(Y_0\).

For \(F=(X,S)\) let \(F_\natural=X\amalg_{X_0}S\), the simplicial set obtained from \(X\) by identifying vertices that have the same image in \(S\) and by adding the points of \(S\) that are not in the image of \(X_0\). Its set of vertices is \(S\). There is a natural morphism \(t_F\colon F\to\pi^*(F_\natural)\), and \(\pi^*(Y)_\natural=Y\). We show that \(t_F\) is a weak equivalence. The presheaf \(\pi^*(X)=(X,X_0)\) on \(A\) is the left Kan extension of \(X\), because
\(X_0\) is the colimit of the sets \(\Hom(z,[n])\) over \(\Delta/X\). So \(|A/\pi^*(X)|=|\Delta/X|\). In \(\PSh(A)\) there is a cocartesian square
\[
  \begin{tikzcd}
    (\varnothing,X_0)\ar[r]\ar[d] & (\varnothing,S)\ar[d]\\
    \pi^*(X)\ar[r] & F
  \end{tikzcd}
\]
whose left vertical arrow is a monomorphism. By Proposition~\ref{prop:vi4-elements}(a) it gives \(|A/F|=|\Delta/X|\amalg_{X_0}S\) in \(\cS\). As \(X_0\to X\) is a monomorphism, this is \(|\Delta/F_\natural|=|A/\pi^*(F_\natural)|\). Hence \(t_F\) is a weak equivalence, and
\begin{equation}\label{eq:vi4-delta-z}
  |A/F|\simeq|\Delta/F_\natural|,
\end{equation}
naturally in \(F\).

(a) By \eqref{eq:vi4-delta-z} the functor \(F\mapsto F_\natural\) and the functor \(\pi^*\) preserve and reflect weak equivalences. They induce inverse equivalences between \(W_A^{-1}\PSh(A)\) and the localization of the category of simplicial sets, which is \(\Hot\). By \eqref{eq:vi4-delta-z} again \(i_A\) induces an equivalence. The functor \(i^*\) is the composite of the nerve and of \(\pi^*\).

(b) We compute the Lawvere object \(L_A=(X,S)\). The set \(S\) consists of the two sieves of \(A/z\). The category \(A/[0]\) is \(A\), and a sieve of it that contains some \([n]\to[0]\) contains everything. So \(X_0\) has three elements: the empty sieve, the sieve \(\{z\to[0]\}\) and the full sieve. The last two have the same image in \(S\). The simplicial set \(X\) is an interval of \(\PSh(\Delta)\) with the law \(\cap\), the unit given by the full
sieves, and the zero element given by the empty ones. Unit and zero are connected by the element of \(X_1\) generated by \(0\colon[0]\to[1]\). So there is a morphism of intervals from \(\Delta^1\) to \(X\), and \(X\) is aspheric by Lemma~\ref{lem:vi4-homotopy-lemma}(b). Therefore \(|A/L_A|\) is obtained from a contractible space by identifying two different points. It is a circle. So \(i_A^*([1])=L_A\) is not aspheric, although \([1]\) has a final object.
\end{proof}

\sourcecredit{The question is Grothendieck's (scans~35--36, 82 and~89), and so is the statement that the condition on \(i_A^*\) is stronger; the question is stated again in \cite[Remark~2.12]{Guetta2025}. The example is ours.}

In this example the functor \(\pi\) is aspheric, because \(\Delta_z/[n]\), formed with respect to \(\pi\), has the final object \([n]\). So for an aspheric functor \(A\to B\) and a test category \(B\) the category \(A\) need not be a weak test category. On the other hand \(\Delta_z\) is not totally aspheric: \(z\times z\) is \(z\), but \(z\times[1]\) is a sum of two copies of \(z\). This has to be so by Corollary~\ref{cor:vi4-strict-theorem}.

\subsection*{A question about general modelizers}

In his third chapter Grothendieck observes with surprise that for a functor \(i\) as in Theorem~\ref{thm:vi4-key} it is enough that \(i^*\) transforms aspheric objects into aspheric objects; it is then model preserving. He asks whether there is a general reason. Let \(f\colon M\to M'\) be a functor between modelizers that commutes with inverse limits, or even has a left adjoint. Are there natural conditions on \(M\) and \(M'\), and mild ones on \(f\), under which
\(f\) is model preserving as soon as it preserves weak equivalences, or only aspheric objects \cite[scan~8]{GrothCote134-4}? Some condition on \(f\) is needed even in the simplest case.

\begin{example}\label{ex:vi4-squares}
Let \(M=\Cat\), \(M'=\PSh(\Delta)\) and \(f(C)=N(C)\times N(C)\). This is \(i^*(C)\) for the functor \(i\) that attaches to \([n]\) the sum of two copies of \([n]\). It has a left adjoint, it preserves weak equivalences, and it transforms aspheric categories into aspheric simplicial sets. It is not model preserving, because the functor \(X\mapsto X\times X\) from \(\Hot\) to itself is not an equivalence.
\end{example}

\sourcecredit{The question is Grothendieck's (cote~134-4, scan~8). The example is ours.}

What is missing here is that the objects \(i(a)\) are aspheric. In Chapter~\ref{ch:vi4-contractibility} we come to Grothendieck's own answer, in terms of contractible objects.
\section{Topologies on a category of models}\label{sec:vi4-topologies}

\subsection*{The question}

Before Grothendieck comes to test categories, he tries another way of attaching homotopy types to the objects of a category \(M\), for instance to small categories or to stacks \cite[scans~14--16, 20 and~25--30]{GrothCote134-3}. One chooses a topology on \(M\). Every object \(X\) of \(M\) then defines a site \(M_{/X}\), and a site has a homotopy type. Different topologies can give the same functor on \(M\), and he calls them \emph{Hot-equivalent} in this case; the precise definition is given below. This leads to three questions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Can a class of Hot-equivalent topologies be recovered from the functor that it defines, or even from the weak equivalences of this functor (scans~26 and~28)?
\item Is there on \(\Cat\) a distinguished topology that gives the usual homotopy types? He thinks that no choice has priority over the others (scans~24--25).
\item Is there at most one class of topologies on \(M\) for which the functor is a localization \(M\to\Hot\)? More generally, can a category be a modelizer in more than one way (scans~26, 29, 32 and~35)?
\end{enumerate}
Then he finds the test categories. A note explains that their usefulness removed his incentive to pursue the earlier approach \cite[note~(\(22'\)) on scan~93]{GrothCote134-3}. But the questions have definite answers, and we give them here.

\subsection*{The homotopy type defined by a topology}

Let \(T\) be a topology on \(M\). We choose a universe in which \(M\) is small. We call a space \(K\) \emph{truncated} if there is an \(n\) such that all homotopy groups of \(K\) in degrees greater than \(n\) are trivial. For such a space let \(K_T\) be the stack on the site \(M\) that is associated with the constant presheaf with the value \(K\). As in Section~\ref{sec:vi4-tc-types}, the space \(K_T(X)\) of its sections over an object \(X\) is the space of maps to \(K\) from the homotopy type of the site \(M_{/X}\). It is described by cohomology. For a set \(S\), and for a group \(G\) that is commutative if \(n\ge2\), we have
\begin{equation}\label{eq:vi4-top-cohomology}
  S_T(X)=H^0_T(X,S),\qquad\pi_i\bigl(K(G,n)_T(X)\bigr)=H^{n-i}_T(X,G)\quad(0\le i\le n).
\end{equation}

If there is a space \(h_T(X)\) with \(K_T(X)=\Map(h_T(X),K)\), naturally in \(K\), then it is unique, because every space is the limit of its truncations. This is then the homotopy type of \(X\) for the topology \(T\). In general there is only a pro-object, as in the work of Artin and Mazur \cite{ArtinMazur1969}: the functor \(K\mapsto\pi_0K_T(X)\) defines an object \(h_T(X)\) of the category \(\Pro(\Hot)\) of pro-objects of the homotopy category of truncated spaces. In this way \(T\) defines a functor \(h_T\colon M\to\Pro(\Hot)\). We say that \(X\) is \(T\)-\emph{aspheric} if \(K\to K_T(X)\) is an equivalence for every truncated space \(K\). Let \(W_T\) be the set of the arrows \(X\to Y\) of \(M\) for which all maps \(K_T(Y)\to K_T(X)\) are equivalences.

The topologies that he considers are of the following kind. Let \(B\) be a small full subcategory of \(M\). Let \(T_B\) be the topology for which a sieve of \(X\) is covering if it contains all arrows \(b\to X\) with \(b\in B\). By the comparison lemma \cite[Exposé~III, Théorème~4.1]{SGA4} the sheaves for \(T_B\) are the presheaves on \(B\). The topos induced on \(X\) is that of the presheaves on \(B/X\), and so
\begin{equation}\label{eq:vi4-top-subcategory}
  h_{T_B}(X)=|B/X|.
\end{equation}
The objects of \(B\) are \(T_B\)-aspheric.

\subsection*{Small categories}

For \(0\le N\le\infty\) let \(T_N\) be the topology on \(\Cat\) for which a family of functors \(A_i\to A\) is covering if every functor \([n]\to A\) with \(n\le N\) lifts to one of the \(A_i\). It is the topology \(T_B\) for the full subcategory \(\Delta_{\le N}\) of the ordered sets \([n]\) with \(n\le N\). The families that are covering for \(T_1\) are the universally epimorphic ones, and \(T_2\) is the canonical topology of \(\Cat\), by a result of Giraud \cite[Proposition~2.5]{Giraud1964}. On scans~14--16 Grothendieck takes \(T_2\) and \(T_\infty\) to be the same, and expects that for most categories of models the canonical topology gives the right homotopy types. He corrects this on scans~22--23. For \(\infty\)-groupoids the expectation is right (Theorem~\ref{thm:vi4-canonical-topology}, via \hyperlink{viaboundedinput}{bounded expansion}). For \(T_\infty\) we have \(h(A)=|\Delta/N(A)|=|A|\), where \(N(A)\) is the nerve. For finite \(N\) the topology only sees the \(N\)-skeleton of the nerve: for every simplicial set \(X\) one has
\begin{equation}\label{eq:vi4-top-skeleton}
  |\Delta_{\le N}/X|\simeq|\mathrm{sk}_NX|.
\end{equation}
Both sides depend only on the restriction of \(X\) to \(\Delta_{\le N}\). As functors on \(\PSh(\Delta_{\le N})\) they commute with sums and transform amalgamated sums along monomorphisms into amalgamated sums of spaces. There is a natural map from the left to the right, and both sides are contractible if \(X\) is one of the \([n]\) with \(n\le N\). So the assertion follows by induction on the skeleta. It means that for \(T_N\) one obtains the homotopy groups of \(A\) in degrees less than \(N\) only. The canonical topology attaches to a group, for instance, the homotopy type of a complex of dimension \(2\) with this fundamental group.

Instead of the ordered sets \([n]\) he also takes the cubes. Let \(T'_\infty\) be the topology on \(\Cat\) for which the family \(A_i\to A\) is covering if every functor \([1]^n\to A\) lifts to one of the \(A_i\). This is \(T_B\) for the full subcategory \(\square_{\mathrm{full}}\) of \(\Cat\) with the objects \([1]^n\). This category has finite products. So the presheaf that is represented by \([1]\) is aspheric over the final presheaf, and by Theorem~\ref{thm:vi4-key}(b), applied to the inclusion of \(\square_{\mathrm{full}}\) in \(\Cat\), the functor \(\square_{\mathrm{full}}/A\to A\) is aspheric for every \(A\). So \(T'_\infty\) also gives the usual homotopy types. It is coarser than \(T_\infty\), because \([n]\) is a retract of \([1]^n\). It is strictly coarser: the family of all functors \([n]\to[1]^2\), \(n\ge0\), is covering for \(T_\infty\) but not for \(T'_\infty\), since the image of such a functor is totally ordered. From these examples Grothendieck concludes that no topology is distinguished.

He describes the sheaves for \(T'_\infty\) as the cubical sets, that is, as the presheaves on the category \(\square\) whose arrows are composites of faces and degeneracies, because the functor from \(\Cat\) to \(\PSh(\square)\) is fully faithful (scans~24 and~28). But the comparison lemma requires in addition that the representable presheaves on \(\square\) can be covered by nerves of categories, and this is not so. Suppose that a map from the cubical nerve of a category to the presheaf \([1]\) sends an edge \(f\) to the edge \(\id_{[1]}\). The nerve also contains the square \(f\circ\max\). Its image would be a square in the presheaf \([1]\) with two adjacent sides equal to \(\id_{[1]}\) and with the other two constant, and there is no such square. So the sheaves for \(T'_\infty\) are the presheaves on \(\square_{\mathrm{full}}\), which are cubical sets with more structure.

\subsection*{Hot-equivalence}

If \(T\) is finer than \(T'\), we write \(T\ge T'\). Then there is a morphism from the topos of the sheaves for \(T\) to that of the sheaves for \(T'\), and there are natural maps \(K_{T'}(X)\to K_T(X)\). They are all equivalences if and only if this morphism, and those that it induces for the sites \(M_{/X}\), are equivalences of homotopy types. Grothendieck calls \(T\) and \(T'\) equivalent in this case. The equivalence relation that is generated in this way on the set of all topologies of \(M\) is \emph{Hot-equivalence} (scan~25). He hopes that a class can be recovered from the functor with values in homotopy types, in the way in which a topology can be recovered from the category of sheaves, and he asks whether it is enough to know the weak equivalences.

\begin{theorem}\label{thm:vi4-hot-equivalence}
Let \(T\) and \(T'\) be topologies on \(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(T\) and \(T'\) are Hot-equivalent;
\item the functors \(h_T\) and \(h_{T'}\) from \(M\) to \(\Pro(\Hot)\) are isomorphic;
\item for every set \(S\), every \(n\ge1\) and every group \(G\), commutative if \(n\ge2\), the map from the constant presheaf \(S\) to \(H^0_T(-,S)\) induces an isomorphism of the associated sheaves for \(T'\), and the sheaf for \(T'\) that is associated with \(H^n_T(-,G)\) is trivial; and the same holds with \(T\) and \(T'\) exchanged.
\end{enumerate}
If they hold, then \(K_T=K_{T\cap T'}=K_{T'}\) for every truncated space \(K\). So \(T\) and \(T'\) are both equivalent to their intersection.
\item The topologies that are Hot-equivalent to \(T\) are all those between a coarsest one and a finest one. The coarsest one is generated by the sieves
\[
  N(s)=\{V\to X\mid\text{the restriction of \(s\) to \(V\) is homotopic to a constant section}\}
\]
for the objects \(X\) of \(M\), the truncated spaces \(K\) and the sections \(s\in K_T(X)\). A sieve \(R\) of \(X\) is covering for the finest one if and only if, for every arrow \(X'\to X\) and every truncated space \(K\), the map
\[
  K_T(X')\longrightarrow\lim_{V\in R_{X'}}K_T(V)
\]
is an equivalence. Here \(R_{X'}\) is the sieve of the arrows \(V\to X'\) whose composite with \(X'\to X\) is in \(R\).
\item Suppose that \(M\) has a final object that is aspheric for \(T\) and for \(T'\), and that every object of \(M\) has a \(T\)-covering by \(T\)-aspheric objects and a \(T'\)-covering by \(T'\)-aspheric objects. Then \(T\) and \(T'\) are Hot-equivalent if and only if \(W_T=W_{T'}\), and also if and only if they have the same aspheric objects.
\end{enumerate}
\end{theorem}

\sourcecredit{The relation and the questions are Grothendieck's (scans~25--28). For a simplicial model category Lester considers the sieves of which the object is universally the homotopy colimit, and shows that they form a topology \cite[Theorem~5.5]{Lester2019}. The covering sieves of the finest topology in~(b) are the analogue of these. We did not find the theorem in the literature.}

\begin{proof}
All presheaves of spaces in this proof are presheaves of \(n\)-truncated spaces for some \(n\). We call a map \(F\to G\) of such presheaves on \(M\) a \(T\)-\emph{local equivalence} if it induces an equivalence of the associated stacks. As truncated stacks are determined by their homotopy sheaves \cite[Section~6.5]{LurieHTT}, this can be expressed by liftings \cite{DuggerIsaksen2004}: for every \(X\in M\), every \(k\ge0\) and every commutative square
\[
\begin{tikzcd}[row sep=small]
\partial\Delta^k\ar[r]\ar[d]&F(X)\ar[d]\\
\Delta^k\ar[r]&G(X)
\end{tikzcd}
\]
of spaces, the sieve of those \(V\to X\) for which the square over \(V\) has a diagonal \(\Delta^k\to F(V)\) is covering for \(T\). These sieves do not depend on \(T\). So a \(T\)-local equivalence is a local equivalence for all finer topologies, and a map that is a local equivalence for several topologies is one for their intersection. On the other hand, a stack for \(T\) is a stack for all coarser topologies. By definition \(K_T\) is a stack for \(T\) and \(K\to K_T\) is a \(T\)-local equivalence, and these two properties determine it. We conclude that
\begin{equation}\label{eq:vi4-top-two-conditions}
  K_{T'}=K_T\iff\text{\(K\to K_T\) is a \(T'\)-local equivalence and \(K_T\) is a stack for \(T'\).}
\end{equation}

(a) That (i) implies (ii) is clear, since the maps \(K_{T'}(X)\to K_T(X)\) for \(T\ge T'\) are natural in \(X\) and in \(K\).

Assume (ii). There are bijections \(\pi_0K_T(X)\simeq\pi_0K_{T'}(X)\), natural in \(X\) and in \(K\). As they are natural for the maps from a point to \(K\), they are compatible with the maps from \(\pi_0(K)\) to both sides. By~\eqref{eq:vi4-top-cohomology}, with \(K=S\) and with \(K=K(G,n)\), we may replace \(H^0_T(-,S)\) by \(H^0_{T'}(-,S)\) in~(iii), and \(H^n_T(-,G)\) by \(H^n_{T'}(-,G)\). For these the assertion is clear, because a cohomology class of positive degree is locally trivial. So (iii) holds.

Assume (iii). We show by induction on \(n\) that \(K\to K_T\) is a \(T'\)-local equivalence if \(K\) is \(n\)-truncated. For \(n=0\) this is the assertion on \(H^0\). Let \(n\ge1\) and let \(L\) be the \((n-1)\)-truncation of \(K\). Let \(F=K_T\times_{L_T}L\). The functor \(K\mapsto K_T\) commutes with finite limits. So for a point \(l\) of \(L\) the fiber of \(F\to L\) at \(l\) is \(K(G,n)_T\), where \(K(G,n)\) is the fiber of \(K\to L\). By~\eqref{eq:vi4-top-cohomology} and~(iii) the map \(K(G,n)\to K(G,n)_T\) is a \(T'\)-local equivalence. As \(L\) is constant, \(K\) and \(F\) are the colimits of their fibers over the points of \(L\). So \(K\to F\) is a \(T'\)-local equivalence. By the induction hypothesis \(L\to L_T\) is a \(T'\)-local equivalence, and so is \(F\to K_T\), which arises from it by base change. This proves the assertion for \(K\).

Hence \(K\to K_T\) is a local equivalence for \(T\) and for \(T'\), so also for \(T''=T\cap T'\). As \(K_T\) is a stack for \(T''\), we have \(K_{T''}=K_T\) by~\eqref{eq:vi4-top-two-conditions}. By symmetry \(K_{T''}=K_{T'}\). This is the last assertion of~(a), and it implies~(i).

(b) By~(a) and~\eqref{eq:vi4-top-two-conditions}, \(T'\) is Hot-equivalent to \(T\) if and only if, for all truncated \(K\), (1)~the map \(K\to K_T\) is a \(T'\)-local equivalence, and (2)~\(K_T\) is a stack for \(T'\).

Condition~(1) says that all sieves \(N(s)\) are covering for \(T'\). For \(N(s)\) is the sieve that belongs to a square with \(k=0\). For \(k\ge1\) let \(u\colon\partial\Delta^k\to K\) be a map, and let \(K^u\) be the space of its extensions to \(\Delta^k\). It is truncated, and since \(K\mapsto K_T\) commutes with finite limits, \(K^u_T(X)\) is the space of the extensions of \(u\) to a map \(\Delta^k\to K_T(X)\). So the sieve that belongs to \(u\) and to such an extension \(v\) is \(N(v)\).

Condition~(2) says that \(T'\) is coarser than the finest topology for which all presheaves \(K_T\) are stacks. The covering sieves of this topology are those described in the theorem: for presheaves of sets this is \cite[Exposé~II, Proposition~2.2]{SGA4}, and the proof is valid for presheaves of spaces.

The topology \(T\) satisfies (1) and~(2). The topology generated by the \(N(s)\) is coarser than \(T\), so it satisfies~(2), and the finest topology in~(2) is finer than \(T\), so it satisfies~(1).

(c) If \(T\) and \(T'\) are Hot-equivalent, then \(W_T=W_{T'}\) by~(a). An object is \(T\)-aspheric if and only if its arrow to the final object is in \(W_T\). So \(W_T=W_{T'}\) implies that the aspheric objects are the same. Suppose that this is the case, and let \(V_i\to X\) be a \(T'\)-covering by \(T'\)-aspheric objects. They are also \(T\)-aspheric, so \(K\to K_T(V_i)\) is an equivalence for all \(i\) and \(K\). Therefore \(K\to K_T\) is a \(T'\)-local equivalence. By symmetry \(K\to K_{T'}\) is a \(T\)-local equivalence, and we conclude as in~(a).
\end{proof}

So a class of Hot-equivalent topologies is determined by the functor \(h_T\), as Grothendieck had hoped, and even by its values in the homotopy category. For the weak equivalences one needs a hypothesis as in~(c): on the category with one arrow there are two topologies, for which \(h_T\) is a point and empty, and both have the same weak equivalences.

For \(T\ge T'\) condition~(iii) says that the morphism from the first topos to the second one is acyclic for constant coefficients, locally on~\(M\). Grothendieck compares it with the acyclic morphisms of étale cohomology, and he adds that it can be expressed by the cohomology for all sheaves of coefficients on the base (scan~25). This would be a stronger condition. It does not hold for the topologies \(T_\infty\ge T'_\infty\) on \(\Cat\). Let \(R\) be the presheaf on \(\square_{\mathrm{full}}\) of the functors \([1]^m\to[1]^2\) whose image is totally ordered. As a sheaf for \(T'_\infty\) it is different from \([1]^2\). But \([1]^2\) is the sheaf for \(T_\infty\) associated with \(R\), because for \(T_\infty\) it is covered by its totally ordered subsets. So for \(T_\infty\) this sheaf has a section over \([1]^2\) which it does not have for \(T'_\infty\).

\subsection*{Two subcategories}

When do two full subcategories \(B\) and \(B'\) of \(M\) define the same functor to homotopy types? On scan~27 Grothendieck looks for an intrinsic description of the subcategories of \(\Cat\) that give the usual homotopy types, and on scan~28 he asks for the equivalence relation between the subcategories of any~\(M\).

\begin{corollary}\label{cor:vi4-two-subcategories}
Let \(B\) and \(B'\) be small full subcategories of \(M\). The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the topologies \(T_B\) and \(T_{B'}\) are Hot-equivalent;
\item the functors \(X\mapsto|B/X|\) and \(X\mapsto|B'/X|\) from \(M\) to \(\Hot\) are isomorphic;
\item \(|B/b'|\) and \(|B'/b|\) are contractible for all \(b\in B\) and \(b'\in B'\).
\end{enumerate}
If \(M\) has a final object and if \(B\) and \(B'\) are aspheric, then they are also equivalent to the condition that the two functors have the same weak equivalences.
\end{corollary}

\begin{proof}
An object \(b\in B\) is \(T_B\)-aspheric. If (i) holds, then it is \(T_{B'}\)-aspheric, and (iii) follows. Assume~(iii). Let \(B''\) be the full subcategory of \(M\) whose objects are those of \(B\) and of \(B'\). For an object \(b''\to X\) of \(B''/X\) the category \((B/X)/(b''\to X)\) is \(B/b''\), which is aspheric. So \(B/X\to B''/X\) is aspheric, and so is \(B'/X\to B''/X\). This gives~(ii). By~\eqref{eq:vi4-top-subcategory} and Theorem~\ref{thm:vi4-hot-equivalence}(a), (ii) implies~(i). For the last assertion we apply part~(c) of the theorem.
\end{proof}

For \(M=\Cat\) and \(B'=\Delta\) condition~(iii) says that all categories \(b\in B\) are aspheric and that \(B/[n]\) is aspheric for every~\(n\). So these are the full subcategories \(B\) of \(\Cat\) for which \(|B/C|\) is the homotopy type of~\(C\), naturally in the small category~\(C\).

\subsection*{The finest topology}

There is a privileged topology on \(\Cat\) after all, namely \(T_\infty\).

\begin{proposition}\label{prop:vi4-finest-topology}
Let \(B\) be a small full subcategory of \(M\), and let \(T\) be the finest topology that is Hot-equivalent to \(T_B\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item A sieve \(R\) of an object \(X\) is covering for \(T\) if and only if for every arrow \(s\colon b\to X\) with \(b\in B\) the presheaf \(s^*R\) on \(B\) is aspheric, where \(s^*R(b')\) is the set of the arrows \(t\colon b'\to b\) with \(st\in R\).
\item If \(B\) is equivalent to \(\Delta\), then \(T=T_B\). In particular \(T_\infty\) is the finest topology on \(\Cat\) for which \(h(A)=|A|\), as functors of the small category \(A\).
\end{enumerate}
\end{proposition}

\sourcecredit{The proposition is ours. For topological spaces the covering by all singular simplices is a covering for Lester's topology \cite[Corollary~7.4]{Lester2019}.}

\begin{proof}
(a) By~\eqref{eq:vi4-top-subcategory} and Theorem~\ref{thm:vi4-hot-equivalence}(b), \(R\) is covering for \(T\) if and only if for every \(X'\to X\) the map \(\colim_{V\in R_{X'}}|B/V|\to|B/X'|\) is an equivalence. We have \(|B/V|=\colim_{b\in B^{\op}}\Hom(b,V)\) by Proposition~\ref{prop:vi4-elements}(a), so we can first form, for fixed \(b\), the colimit of the sets \(\Hom(b,V)\) over \(V\in R_{X'}\). It is the homotopy type of the category of the arrows \(b\to V\to X'\) for which \(V\to X'\) is in \(R_{X'}\). The composite \(s\colon b\to X'\) is then in \(R_{X'}\), and for a given \(s\) the category has the initial object \(b=b\to X'\). So this colimit is the set \(R_{X'}(b)\) of the arrows from \(b\) to \(X'\) that belong to \(R_{X'}\), and \(R\) is covering if and only if
\[
  B/R_{X'}\longrightarrow B/X'
\]
is a weak equivalence for all \(X'\to X\). For \(X'=b\) this says that \(s^*R\) is aspheric. Conversely, if all \(s^*R\) are aspheric, then these functors are aspheric.

(b) Let \(R\) be a covering sieve of \(X\) for \(T\). We show by induction on \(n\) that every arrow \(s\colon[n]\to X\) belongs to \(R\). By the induction hypothesis the simplicial set \(s^*R\subset\Delta^n\) contains all faces of dimension \(n-1\), so it is \(\partial\Delta^n\) or \(\Delta^n\). By~(a) it is aspheric. As \(|\partial\Delta^n|\) is a sphere of dimension \(n-1\), which is not contractible, \(s^*R=\Delta^n\), and \(s\in R\). So \(R\) is covering for \(T_B\).
\end{proof}

In the same way the canonical topology of the category of simplicial sets is the finest one for which the homotopy type of \(X\) is \(|X|\), and the same is true for the cubical sets, that is, for \(\PSh(\square)\). It is not true for every test category: the canonical topology of \(\PSh(\square_{\mathrm{full}})\) can be refined, as the comparison of \(T'_\infty\) with \(T_\infty\) shows.

For \(M=B\) the topology \(T_B\) is the trivial one, and the proposition describes the topologies on a small category \(B\) that do not change the homotopy types. They are those for which every covering sieve is an aspheric presheaf on~\(B\). The topoi of sheaves for these topologies are the locally aspheric topoi of Section~\ref{sec:vi4-weak-topos}.

By part~(b) of the theorem we also know the coarsest topology on \(\Cat\) with \(h(A)=|A|\). It is generated by the sieves of those functors \(V\to A\) for which the map from \(|V|\) to the \(n\)-truncation of \(|A|\) is homotopic to a constant map, for all \(A\) and~\(n\). The topologies that lie between this one and \(T_\infty\) are exactly those that give the usual homotopy types.

\subsection*{Several modelizing structures on one category}

Is the set of weak equivalences determined by the category, if this category is to be a modelizer? Grothendieck asks this in general on scan~32, and on scan~35 for presheaves. He asks whether an elementary modelizer \(M=\PSh(A)\) can carry two different modelizing structures. For simplicial sets there are infinitely many others.

For a simplicial set \(X\) and \(n\ge1\) let \(\mathrm{cosk}_nX\) be its \(n\)-coskeleton, whose \(m\)-simplices are the maps \(\mathrm{sk}_n\Delta^m\to X\). It depends only on the \(n\)-skeleton of \(X\).

\begin{theorem}\label{thm:vi4-many-structures}
For \(n\ge1\) let \(W_n\) be the set of the maps \(f\) of simplicial sets for which \(\mathrm{cosk}_n(f)\) is a weak equivalence. Then \((\PSh(\Delta),W_n)\) is a modelizer. The sets \(W_1,W_2,\dots\) are different from each other and from the set of the usual weak equivalences.
\end{theorem}

\sourcecredit{The question is Grothendieck's (scans~32 and~35). We did not find the answer in the literature.}

\begin{proof}
Let \(C_n\) be the category of the \(n\)-coskeletal simplicial sets, those for which \(X\to\mathrm{cosk}_nX\) is an isomorphism. It is a reflective full subcategory of \(\PSh(\Delta)\), with the reflection \(\mathrm{cosk}_n\). So \(\mathrm{cosk}_n\colon\PSh(\Delta)\to C_n\) is a localization functor, and it is enough to show that \(C_n\), with the usual weak equivalences, is a modelizer.

Let \(J\) be the ordered set of Proposition~\ref{prop:vi4-finite-subsets}. For a simplicial set \(X\) let \(P(X)=J/i_J^*(\Delta/X)\). This is an ordered set, and by Theorem~\ref{thm:vi4-weak-test} there is a natural weak equivalence \(P(X)\to\Delta/X\). The nerve of an ordered set is \(1\)-coskeletal, because a map from \([m]\) to an ordered set is non-decreasing if it is so on all pairs \(i<j\). So \(X\mapsto N(P(X))\) is a functor from \(\PSh(\Delta)\) to \(C_1\subset C_n\), and
\[
  N(P(X))\longrightarrow N(\Delta/X)\longrightarrow X
\]
is a natural weak equivalence; the second map is that of the ``last vertex'' \cite[Proposition~4.3.16]{Cisinski2006}. If \(X\) is in \(C_n\), the composite is an arrow of \(C_n\). So the functor \(X\mapsto N(P(X))\) and the inclusion \(C_n\to\PSh(\Delta)\) induce inverse equivalences after localization, and \(C_n\) is a modelizer.

The inclusion \(\partial\Delta^{n+1}\to\Delta^{n+1}\) is an isomorphism on \(n\)-skeleta, so it belongs to \(W_n\). It is not a weak equivalence. Let \(m>n\). We show that \(\partial\Delta^{n+1}\) is \(m\)-coskeletal; as \(\Delta^{n+1}\) is too, it follows that the inclusion does not belong to \(W_m\). A map \(\mathrm{sk}_m\Delta^k\to\partial\Delta^{n+1}\) is given by a non-decreasing map \(\varphi\colon[k]\to[n+1]\). If \(\varphi\) were surjective, there would be a face of \(\Delta^k\) of dimension \(n+1\) that is mapped onto \(\Delta^{n+1}\), and this face is contained in \(\mathrm{sk}_m\Delta^k\). So \(\varphi\) is not surjective, and it defines a map from \(\Delta^k\) to \(\partial\Delta^{n+1}\).
\end{proof}

For \(n=1\) the category \(C_1\) is that of the reflexive graphs, the presheaves on the category \(\Delta_{\le1}\) with two objects. So the presheaves on a finite category can form a modelizer, although no finite category is a weak test category (Corollary~\ref{cor:vi4-fin-no-finite-test}). In Theorem~\ref{thm:vi4-alg-systems} we determine the finite categories with this property among those without non-trivial endomorphisms. The homotopy type of a graph is here that of the complex of its cliques. We shall meet this example again in Proposition~\ref{prop:vi4-co-graphs}, where it is obtained in another way. For undirected graphs and for simplicial complexes there are closed model structures of the same kind \cite{Minichiello2025}; for the simplicial complexes see also Proposition~\ref{prop:vi4-maquettes}.

Several classes of topologies on \(M\) can therefore give localization functors. Grothendieck expects that there is just one natural class (scan~26), and he allows the possibility that all functors from test categories to \(M\) which give localization functors \(M\to\Hot\) define Hot-equivalent topologies (scans~29--30).

\begin{corollary}\label{cor:vi4-many-topologies}
For \(n\ge1\) the functor \([m]\mapsto\mathrm{sk}_n\Delta^m\) from \(\Delta\) to \(\PSh(\Delta)\) is fully faithful. Let \(B_n\) be its image. The topologies \(T_{B_n}\) on \(\PSh(\Delta)\) and the canonical topology all define localization functors \(\PSh(\Delta)\to\Hot\), and no two of them are Hot-equivalent.
\end{corollary}

\begin{proof}
For a simplicial set \(X\) we have \(\Hom(\mathrm{sk}_n\Delta^m,X)=(\mathrm{cosk}_nX)_m\). For \(X=\mathrm{sk}_n\Delta^k\) this is the set of the \(m\)-simplices of \(\mathrm{cosk}_n(\Delta^k)=\Delta^k\). So the functor is fully faithful, and \(|B_n/X|=|\Delta/\mathrm{cosk}_nX|=|\mathrm{cosk}_nX|\). By the theorem this is a localization functor with the weak equivalences \(W_n\).
\end{proof}

On the other hand, two localization functors from a category \(M\) to \(\Hot\) that have the same weak equivalences are isomorphic, by Corollary~\ref{cor:vi4-type-functor}. This was the question that led Grothendieck to the inspiring assumption (scans~28 and~31). In the next chapter he looks for a condition that singles out one modelizing structure on~\(M\), which he calls canonical. For simplicial sets it is the usual one (Proposition~\ref{prop:vi4-co-contractor}).

\begin{remark}\label{rem:vi4-top-sums}
On scans~21--22 he presumes that sums in \(M\) have to be disjoint and universal if a functor \(M\to\Hot\) defined by a topology is to be a localization functor. This is not necessary. Let \(M\) be the category of the pairs \((X,G)\) of a simplicial set \(X\) and a group \(G\). The pairs \((\Delta^n,1)\) form a full subcategory that is isomorphic to \(\Delta\), and the homotopy type of \((X,G)\) for the corresponding topology is \(|X|\). This is a localization functor, because \(X\mapsto(X,1)\) is a fully faithful left adjoint of the projection from \(M\) to simplicial sets. But sums in \(M\) are not universal, since those in the category of groups are not.
\end{remark}
\section{Algebraic structures that give all homotopy types}\label{sec:vi4-algebraic-structures}

\subsection*{The question}

After his first remarks on categories, \(n\)-categories and stacks as models for homotopy types, Grothendieck expects a wide range of algebraic structures with this property. The natural question, he says, is to give a criterion in universal algebra for the structures whose categories provide such models in a specified way \cite[scan~10]{GrothCote134-3}. He does not feel like pursuing it. He leaves the choice of weak equivalences open.

We answer the question for two kinds of structures: for sets with operations that are not subject to any axioms (Theorem~\ref{thm:vi4-alg-operations}), and for finite systems of sets and maps without loops (Theorem~\ref{thm:vi4-alg-systems}). In both cases very little is needed, for instance two operations with one argument, or two different maps that start from the same set. Then we show that semigroups give all homotopy types, and we give an example in which additional axioms destroy the property.

We make the question precise as follows. Let \(M\) be a category in which filtered colimits exist, for example the category of all structures of a given kind. We say that \(M\) \emph{gives all homotopy types} if there is a functor \(L\colon M\to\cS\) with the following two properties. It is a localization, that is, one obtains the \(\infty\)-category \(\cS\) from \(M\) by making those arrows invertible that \(L\) makes invertible. And there is a regular cardinal \(\lambda\) such that \(L\) commutes with \(\lambda\)-filtered colimits. By the first property \(M\) is a modelizer. The second one says that \(L(X)\) is determined by the small parts of~\(X\). Functors that are constructed with the help of nerves have it.

In this chapter categories of models are compared by functors and natural weak equivalences. Such a comparison is also valid for the \(\infty\)-categories that one obtains by making the weak equivalences invertible, and for simplicial sets this \(\infty\)-category is~\(\cS\). So the category \(\Cat\), the categories \(\PSh(A)\) for the weak test categories~\(A\), the category \((\mathrm{Ord})\) and the category of simplicial complexes give all homotopy types in this sense.

\begin{lemma}\label{lem:vi4-alg-subcategory}
Let \(N\) be a full subcategory of \(M\) whose inclusion has a left adjoint, or a right adjoint that commutes with filtered colimits. If \(N\) gives all homotopy types, then so does~\(M\).
\end{lemma}

\begin{proof}
In both cases the adjoint \(M\to N\) is a localization \cite[Proposition~5.2.7.12]{LurieHTT}. The composite of two localizations is a localization.
\end{proof}

For example, let \(M\) be the category of all structures of some algebraic kind, and \(N\) the full subcategory of those that satisfy some additional identities. Then the inclusion has a left adjoint. So the fewer axioms one requires, the easier it is to obtain all homotopy types.

\begin{lemma}\label{lem:vi4-alg-graphs}
The category of graphs, that is, of sets with a reflexive and symmetric relation, gives all homotopy types. The homotopy type of a graph is that of the simplicial complex of its cliques. The category of sets with a reflexive relation and the category \(\PSh(\Delta_{\le1})\) of directed graphs with degenerate edges also give all homotopy types.
\end{lemma}

\sourcecredit{\citet[Theorems~4.5 and~5.10]{Minichiello2025} constructs closed model structures for graphs and simplicial complexes that are Quillen equivalent to that of simplicial sets.}

\begin{proof}
A simplicial complex is the complex of the cliques of a graph if and only if every finite non-empty set of vertices is a simplex as soon as any two of its elements are the vertices of a simplex. The complexes \(s(P)\), \(sk(S,K)\) and \(T\) in the proof of Proposition~\ref{prop:vi4-maquettes}(b) have this property. So this proof shows the first assertion, if one considers only complexes of this kind. The graphs form a full subcategory of the two other categories, and the inclusions have left adjoints: one joins two vertices if there is an edge between them in one of the two directions. So we can apply Lemma~\ref{lem:vi4-alg-subcategory}.
\end{proof}

\subsection*{Operations without axioms}

Let \(\Sigma\) be a set of symbols for operations, each with a finite number of arguments. This number can be zero; then the operation is a constant. A \(\Sigma\)-\emph{structure} is a set with an operation for each symbol. No axioms are required.

\begin{theorem}\label{thm:vi4-alg-operations}
The category of \(\Sigma\)-structures gives all homotopy types if and only if \(\Sigma\) contains an operation with at least two arguments or at least two operations with one argument. If this is not the case, then no functor from the category of \(\Sigma\)-structures to \(\cS\) that commutes with \(\lambda\)-filtered colimits for some \(\lambda\) is essentially surjective.
\end{theorem}

\sourcecredit{The question is Grothendieck's. We did not find the theorem in the literature. The same condition is known in the theory of full embeddings: if it holds, then every small category is isomorphic to a full subcategory of the category of \(\Sigma\)-structures, by a theorem of Hedrl\'in and Pultr \cite{HedrlinPultr1966}. The homomorphisms between sets with one operation with one argument were determined by Novotn\'y \cite{Novotny1963}, by means of ranks as in the last step of our proof.}

\begin{proof}
\emph{The condition is sufficient.} Let \(f\) and \(g\) be two operations with one argument. For a \(\Sigma\)-structure \(X\) let
\[
  V(X)=\{x\in X\mid f(x)=g(x)=x\},\qquad E(X)=\{x\in X\mid f(x)\in V(X),\ g(x)\in V(X)\}.
\]
We consider an element \(x\) of \(E(X)\) as an edge from \(f(x)\) to \(g(x)\). The elements of \(V(X)\subset E(X)\) are the degenerate edges. So we have a functor from the category of \(\Sigma\)-structures to that of directed graphs, and it commutes with filtered colimits. It has a left adjoint \(G\). For a directed graph \((V,E)\), with \(V\subset E\) and with source and target \(s,t\colon E\to V\), the structure \(G(V,E)\) is generated by the set \(E\) with the relations \(f(e)=s(e)\) and \(g(e)=t(e)\). Its elements are the terms formed from elements of \(E\) by means of the operations, in which no expression \(f(e)\) or \(g(e)\) with \(e\in E\) occurs. For one can replace \(f(e)\) by \(s(e)\) and \(g(e)\) by \(t(e)\) as long as possible, and since these expressions do not overlap, the result does not depend on the order. If \(x\) is such a term and not an element of \(E\), then \(f(x)\) is a longer term of the same kind. So \(f(x)\ne x\) and \(f(x)\notin E\). Hence \((V,E)\) is the directed graph defined by \(G(V,E)\), the functor \(G\) is fully faithful, and the assertion follows from the two lemmas.

Now let \(\omega\) be an operation with \(n\ge2\) arguments. Here we take the set \(V(X)=\{x\in X\mid\omega(x,\dots,x)=x\}\), with the reflexive relation that holds for \((x,y)\) if \(\omega(x,y,\dots,y)=y\). The left adjoint attaches to a set \(V\) with a reflexive relation the structure that is generated by \(V\) with the relations \(\omega(x,y,\dots,y)=y\) for the pairs \((x,y)\) that are related. One sees in the same way that it is fully faithful.

\emph{The condition is necessary.} Suppose that \(\Sigma\) consists of constants and of at most one operation \(f\) with one argument. Let \(L\) be a functor with values in \(\cS\) that is essentially surjective and commutes with \(\lambda\)-filtered colimits. If there is no operation with one argument, we add one and compose \(L\) with the functor that forgets it; the composite is again essentially surjective. So we may assume that a \(\Sigma\)-structure is a set \(X\) with a map \(f\colon X\to X\) and with some constants. The proof compares large structures with large homotopy types that have very few endomorphisms. There are torsion-free abelian groups \(A\) of arbitrarily large cardinality for which every endomorphism is the multiplication by a rational number \cite{Shelah1974}, \cite{CornerGobel1985}. If such an endomorphism fixes an element \(\ne0\), then it is the identity. We shall use the homotopy type \(K(A,2)\), for which \([S^2,K(A,2)]=A\).

Let \(\nu\) be an infinite cardinal such that \(\Sigma\) has at most \(\nu\) elements and \(\nu^+\ge\lambda\). We call a \(\Sigma\)-structure small if it has at most \(\nu\) elements. Every \(X\) is the \(\nu^+\)-filtered union of its small substructures~\(X'\), so \(L(X)\) is the colimit of the \(L(X')\). There are at most \(2^\nu\) small structures up to isomorphism. Let \(\kappa\ge2^\nu\) be a cardinal such that \([S^2,L(X')]\) has at most \(\kappa\) elements for each of them. We choose a group \(A\) as above with more than \(\kappa\) elements, and a structure \(X\) with \(L(X)\simeq K(A,2)\). Then \(A\) is the colimit of the sets \([S^2,L(X')]\).

There is a small substructure \(X_0\) of \(X\) such that an element \(a_0\ne0\) of \(A\) comes from \([S^2,L(X_0)]\). Every \(a\in A\) comes from an element \(a'\) of \([S^2,L(X_a)]\) for a small substructure \(X_a\) that contains \(X_0\). Up to isomorphisms that are the identity on \(X_0\) there are at most \(\kappa\) such pairs \((X_a,a')\). Since \(A\) has more than \(\kappa\) elements, there are more than \(2^\nu\) elements \(a\) with isomorphic pairs. So there are a small structure \(X_1\) that contains \(X_0\), an element \(a_1\in[S^2,L(X_1)]\), and injective homomorphisms \(i_\xi\colon X_1\to X\) for all ordinals \(\xi<(2^\nu)^+\), such that every \(i_\xi\) is the identity on \(X_0\) and such that the images \(a_\xi\) of \(a_1\) under the maps \(L(i_\xi)\) are pairwise different.

We shall find \(\xi\ne\eta\) and an endomorphism \(e\) of \(X\) with \(ei_\xi=i_\eta\). This gives a contradiction. For \(L(e)\) induces an endomorphism of \(A\), which fixes \(a_0\) because \(e\) is the identity on \(X_0\). So it is the identity. But it sends \(a_\xi\) to \(a_\eta\).

For \(x\in X\) let the rank \(\rho(x)\) be \(\infty\) if there is an infinite sequence \(x=x_0,x_1,x_2,\dots\) with \(f(x_{n+1})=x_n\). Otherwise let it be the ordinal that is defined by recursion as the smallest one that is greater than all \(\rho(y)\) with \(f(y)=x\). There are \(\xi<\eta\) such that
\[
  \rho(i_\xi(x))\le\rho(i_\eta(x))\qquad\text{for all }x\in X_1.
\]
Otherwise we could choose for every pair \(\xi<\eta\) an element \(x\) of \(X_1\) with \(\rho(i_\xi(x))>\rho(i_\eta(x))\). By the theorem of Erd\H os and Rado \cite{ErdosRado1956} there would be an infinite set of indices such that the same \(x\) is chosen for all pairs of its elements, because \(X_1\) has at most \(\nu\) elements and there are \((2^\nu)^+\) indices. This would give an infinite descending sequence of ordinals.

For these \(\xi\) and \(\eta\) let \(Y=i_\xi(X_1)\), and let \(e\colon Y\to X\) be the homomorphism with \(e(i_\xi(x))=i_\eta(x)\). We have \(\rho(y)\le\rho(e(y))\) for \(y\in Y\). We extend \(e\) to \(X\). If no iterated image \(f^n(x)\) belongs to \(Y\), we put \(e(x)=x\). For the other elements \(x\) we define \(e(x)\) by induction on the smallest \(n\) with \(f^n(x)\in Y\), in such a way that \(\rho(x)\le\rho(e(x))\). Let \(n\ge1\), and suppose that \(e(y)\) is defined for \(y=f(x)\). Because of \(\rho(x)<\rho(y)\le\rho(e(y))\), or \(\rho(y)=\rho(e(y))=\infty\), there is an element \(x'\) with \(f(x')=e(y)\) and \(\rho(x)\le\rho(x')\). We put \(e(x)=x'\).
\end{proof}

\begin{remark}\label{rem:vi4-alg-rank}
In the second part of the theorem the condition on filtered colimits cannot be omitted. For a non-empty set \(X\) with a map \(f\colon X\to X\) let \(\rho(X)\) be the supremum of the ranks of its elements. If the rank of \(x\) is not \(\infty\), then that of \(f(x)\) is greater. So \(\rho(X)\) is a limit ordinal or~\(\infty\). Every limit ordinal \(\alpha\) occurs. For an ordinal \(\beta\) let \(X_\beta\) consist of an element \(x_\beta\) of rank \(\beta\), of the elements that are mapped to \(x_\beta\) by some \(f^n\), and of the elements \(f^n(x_\beta)\), which have the ranks \(\beta+n\). One finds it by recursion: the elements \(y\) with \(f(y)=x_\beta\) have the ranks \(\gamma<\beta\), one for each~\(\gamma\). The disjoint union of the \(X_\beta\) with \(\beta<\alpha\) has the supremum~\(\alpha\). Now let \(T_\alpha\) be pointed spaces, indexed by the limit ordinals \(\alpha\), such that every non-empty homotopy type occurs among them, and let \(T_\infty\) be a point. Homomorphisms do not diminish ranks. So \(X\mapsto T_{\rho(X)}\) is a functor, if we take the constant map from \(T_\alpha\) to \(T_\beta\) for \(\alpha<\beta\), and with \(\varnothing\mapsto\varnothing\) it is essentially surjective. It is not a localization, because then every map between these spaces would be a composite of identities and constant maps. We do not know whether \(\cS\) is a localization of the category of sets with one operation with one argument by a functor that does not commute with \(\lambda\)-filtered colimits for any~\(\lambda\).
\end{remark}

\subsection*{Finite systems of sets and maps}

A presheaf on a small category \(C\) is a system of sets \(F(c)\) with operations with one argument, and here the operations can be subject to relations. For finite categories without non-trivial endomorphisms one can decide in a simple way whether all homotopy types are obtained.

\begin{theorem}\label{thm:vi4-alg-systems}
Let \(C\) be a finite category in which the identities are the only endomorphisms. The category \(\PSh(C)\) gives all homotopy types if and only if there are two arrows \(f\colon a\to r\) and \(g\colon b\to r\) of \(C\) with the same target such that neither of them factors through the other. If this is not the case, then no functor from \(\PSh(C)\) to \(\Hot\) is essentially surjective.
\end{theorem}

\sourcecredit{We did not find the theorem in the literature. The complex that is attached in the proof to a diagram \(X\leftarrow R\to Y\) is due to Dowker \cite{Dowker1952}. The second part of the proof rests on a theorem of Nash-Williams on better-quasi-orders \cite{NashWilliams1968}.}

So two maps \(F(r)\to F(a)\) and \(F(r)\to F(b)\) that start from the same set are enough, if neither of them is determined by the other one. For instance the diagrams \(X\leftarrow R\to Y\) of sets give all homotopy types. The diagrams \(X\to Z\leftarrow Y\) do not, whatever one takes for the weak equivalences.

\begin{proof}
\emph{The condition is sufficient.} Let \(D\) be a full subcategory of \(C\). The restriction \(\PSh(C)\to\PSh(D)\) commutes with colimits and has a fully faithful left adjoint. So by Lemma~\ref{lem:vi4-alg-subcategory} it is enough to consider \(\PSh(D)\). We distinguish two cases.

Suppose first that there are two different arrows from \(a\) to \(r\); the case of two different arrows from \(b\) to \(r\) is the same. Then there is no arrow from \(r\) to \(a\), since endomorphisms are identities. Let \(D\) be the full subcategory with the objects \(a\) and \(r\), and let \(P\) be the set of arrows from \(a\) to \(r\). A presheaf on \(D\) consists of two sets \(X\) and \(R\) and of a map \(R\times P\to X\), \((\rho,p)\mapsto\rho p\). We attach to it the graph with the set of vertices \(X\) in which two different vertices \(x\) and \(x'\) are joined if there are \(\rho\in R\) and \(p,p'\in P\) with \(x=\rho p\) and \(x'=\rho p'\). This functor has a right adjoint, which attaches to a graph with the set of vertices \(V\) the set \(V\) and the set of those maps \(P\to V\) whose image is a clique. Since \(P\) has at least two elements, every edge is the image of such a map, and the right adjoint is fully faithful. So the graphs form a full subcategory of \(\PSh(D)\) whose inclusion has a left adjoint, and we can apply the two lemmas.

In the second case there is at most one arrow from \(a\) to \(r\) and from \(b\) to \(r\). Then \(a\ne b\). If there were an arrow \(h\colon a\to b\), then \(gh\) would be equal to \(f\), and \(f\) would factor through \(g\). In the same way one sees that there are no other arrows between \(a\), \(b\) and \(r\) besides \(f\), \(g\) and the identities. Let \(D\) be the full subcategory with these three objects. A presheaf \(F\) on \(D\) is a diagram \(X\leftarrow R\to Y\) of sets. For \(y\in Y\) let \(X_y\subset X\) be the image of the fiber of \(R\) over \(y\). Let \(\delta(F)\) be the simplicial complex with the set of vertices \(X\) whose simplices are the sets with one element and the finite non-empty subsets of the sets~\(X_y\). In the other direction we attach to a simplicial complex \((S,K)\) the diagram
\[
  \gamma(S,K)=\bigl(S\longleftarrow\{(v,\sigma)\mid v\in\sigma\in K\}\longrightarrow K\bigr).
\]
Then \(\delta(\gamma(S,K))=(S,K)\). For a diagram \(F\) let \(F'\) be the diagram \(X\leftarrow R'\to Y'\), in which \(Y'\) is the set of the pairs \((y,\sigma)\) of an element \(y\in Y\) and a finite non-empty subset \(\sigma\) of \(X_y\), and in which \(R'\) is the set of the pairs \((\rho,\sigma)\) of an element \(\rho\) of \(R\) with the images \(x\in X\) and \(y\in Y\) and a finite subset \(\sigma\) of \(X_y\) that contains \(x\). There are morphisms
\[
  F\longleftarrow F'\longrightarrow \gamma(\delta(F)),
\]
natural in \(F\), that are the identity on \(X\) and are given by \((y,\sigma)\mapsto y\) and \((y,\sigma)\mapsto\sigma\) on \(Y'\). The functor \(\delta\) transforms both of them into the identity of \(\delta(F)\). So \(\delta\) is a localization, with values in the category of simplicial complexes. It commutes with filtered colimits, and the assertion follows from Proposition~\ref{prop:vi4-maquettes}(b).

\emph{The condition is necessary.} Suppose that of any two arrows of \(C\) with the same target one factors through the other. For two arrows with the same source this means that they are equal, since endomorphisms are identities. So up to equivalence \(C\) is a finite ordered set, and for every \(r\in C\) the elements \(\le r\) form a chain. We add to \(C\) a smallest element \(0\), and we extend every presheaf by a set \(F(0)\) with one element. Then the elements of all sets \(F(c)\) are the vertices of a tree, whose root is the element of \(F(0)\): above an element \(x\in F(c)\) are the elements \(y\in F(d)\), \(d\ge c\), that restrict to~\(x\). They form a presheaf \(F_x\) on the ordered set \(C_{\ge c}\).

We say that \(x\in F(c)\) and \(x'\in F'(c)\) have the same type if there are morphisms \(F_x\to F'_{x'}\) and \(F'_{x'}\to F_x\). For every \(c\) there are only finitely many types. For the type of \(x\) is determined if one knows, for every immediate successor \(d\) of \(c\), which types occur among the elements of \(F(d)\) that restrict to \(x\), and so we can use induction. Let \(i\colon F\to F'\) be an injective morphism that preserves types. Then \(F\) is a retract of \(F'\). One constructs \(r\colon F'\to F\) with \(ri=1\) by going up from the root, in such a way that there is always a morphism \(F'_{x'}\to F_{r(x')}\). Suppose that \(r(x')\) is defined and that \(y'\in F'(d)\) is an element over \(x'\), where \(d\) is an immediate successor of \(c\). If \(y'=i(y)\), we put \(r(y')=y\). Otherwise we let \(r(y')\) be the image of \(y'\) under a morphism \(F'_{x'}\to F_{r(x')}\).

Now let \(F_1,F_2,\dots\) be an infinite sequence of presheaves on \(C\). We claim that there are \(m<n\) such that \(F_m\) is a retract of \(F_n\). We may assume that all roots have the same type. We label every vertex of the trees by the object \(c\) to which it belongs and by its type. So we consider trees of bounded height whose vertices have labels from a finite set, and we look for \(m<n\) and an injective map from the \(m\)-th tree to the \(n\)-th one that preserves the root, the relation of immediate successors and the labels. Such a tree is given by the label of its root and by the family of the trees over the immediate successors of the root. If the elements of a class \(Q\) are better-quasi-ordered, then so are the transfinite sequences of elements of \(Q\), where a sequence \((q_\alpha)\) is smaller than a sequence \((q'_\beta)\) if there is a strictly increasing map \(\varphi\) of the sets of indices with \(q_\alpha\le q'_{\varphi(\alpha)}\) for all \(\alpha\) \cite{NashWilliams1968}. This applies to families as well, since one can well-order the sets of indices. By induction on the height the trees with labels from a finite set are better-quasi-ordered, and in every infinite sequence of elements of a better-quasi-ordered class there are two, the \(m\)-th and the \(n\)-th with \(m<n\), such that the first one is smaller than the second one.

So under a functor \(\PSh(C)\to\Hot\) every infinite sequence of objects in the image contains two objects of which one is a retract of the other. This is not the case for the spaces \(K(\mathbb Z/p,1)\), where \(p\) is a prime number.
\end{proof}

If there are other endomorphisms, the condition of the theorem is no longer sufficient. The following example shows also that additional axioms can destroy the property to give all homotopy types.

\begin{counterexample}\label{ce:vi4-alg-zero}
Let \(Q\) be the monoid \(\{1,f,g,0\}\) in which the product of any two elements different from \(1\) is \(0\). The sets with a right action of \(Q\) do not give all homotopy types, although the sets with two operations \(f\) and \(g\) that are not subject to any relations do.
\end{counterexample}

\begin{proof}
For a set \(X\) with an action of \(Q\) the map \(\zeta_X\colon X\to X\), \(x\mapsto x0\), commutes with the action, because \((xq)0=x0=(x0)q\) for \(q\in Q\). So \(\zeta\) is an endomorphism of the identity functor of \(\PSh(Q)\). Suppose that \(L\colon\PSh(Q)\to\cS\) is a localization. Then the endomorphisms of the functor \(L\) are those of the identity functor of \(\cS\). They form a contractible space, because \(\cS\) is generated by the point under colimits. Therefore \(L(\zeta_X)\) is the identity of \(L(X)\). The map \(\zeta_X\) is the composite of the projection from \(X\) to the subset \(X0\) and of the inclusion, and the projection is the identity on \(X0\). Hence \(L(X)\simeq L(X0)\). The action of \(Q\) on \(X0\) is trivial. So every homotopy type is of the form \(L(T)\) for a set \(T\) with the trivial action. If \(T\) and \(T'\) are non-empty sets, then one of them is a retract of the other. But among the spheres \(S^1\), \(S^2\), \(S^3\) none is a retract of another one.
\end{proof}

The proof uses only that \(Q\) has a zero element. So for no monoid with a zero element do the sets with a right action give all homotopy types.

\subsection*{Semigroups}

For a semigroup \(S\) let \(R(S)\) be the set of the right ideals \(eS\) that are generated by an idempotent element~\(e\). We order this set by reverse inclusion. So \(eS\le e'S\) means that \(e'S\subset eS\), that is, that \(ee'=e'\).

\begin{proposition}\label{prop:vi4-alg-semigroups}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(R\) from the category of semigroups to \((\mathrm{Ord})\) is a localization. In particular the semigroups give all homotopy types.
\item The category of left regular bands, that is, of semigroups with the identities \(xx=x\) and \(xyx=xy\), also gives all homotopy types, and the homotopy type of \(S\) can again be taken to be that of the ordered set \(R(S)\).
\end{enumerate}
\end{proposition}

\sourcecredit{We did not find the proposition in the literature. In a left regular band one has \(eS=e'S\) only for \(e=e'\), so \(R(S)\) is the set \(S\) with the opposite of the order that is usual in the theory of these semigroups. For a finite graph \(\Gamma\) Margolis, Saliola and Steinberg construct a left regular band with unit element for which the ordered set of the elements \(\ne1\) has the homotopy type of the complex of the cliques of \(\Gamma\) \cite[proof of Theorem~4.16 of the arXiv version]{MargolisSaliolaSteinberg2015}.}

\begin{proof}
(a) Let \(P\) be a preordered set, and let \(G(P)\) be the semigroup generated by the elements of \(P\) with the relations \(pq=q\) for \(p\le q\). Every element of \(G(P)\) is represented by exactly one word \(p_1\cdots p_n\) with \(p_i\not\le p_{i+1}\) for all \(i\). For one can replace \(pq\) by \(q\) for \(p\le q\) as long as possible, and since \(p\le q\le r\) implies \(p\le r\), the result does not depend on the order. Let \(w=p_1\cdots p_n\) be such a word, and let \(k\) be the largest index with \(p_k\not\le p_1\), or \(k=0\) if there is none. Then \(ww\) is represented by the word \(p_1\cdots p_kp_1\cdots p_n\) of the same kind. So \(w\) is idempotent if and only if all \(p_i\) are \(\le p_1\). In this case \(wp_1=p_1\) and \(p_1w=w\), so \(w\) and \(p_1\) generate the same right ideal. It follows that \(R(G(P))\) is the ordered set that is associated with the preordered set~\(P\).

Let \(S\) be a semigroup and \(E(S)\) the set of its idempotent elements, with the preorder for which \(e\le e'\) means \(ee'=e'\). Its associated ordered set is \(R(S)\). There are natural homomorphisms
\[
  S\longleftarrow G(E(S))\longrightarrow G(R(S)),
\]
and \(R\) transforms them into isomorphisms, since all three semigroups give the ordered set \(R(S)\). As \(R(G(P))=P\) for ordered sets \(P\), the functors \(R\) and \(G\) induce inverse equivalences between \((\mathrm{Ord})\) and the category that one obtains from the category of semigroups by making those arrows invertible that \(R\) makes invertible. The functor \(R\) commutes with filtered colimits, and the last assertion follows from Corollary~\ref{cor:vi4-ord-modelizer}.

(b) The functor \(R\) from left regular bands to ordered sets has a left adjoint \(B\), which attaches to an ordered set \(P\) the left regular band generated by the elements of \(P\) with the relations \(pq=q\) for \(p\le q\). We show that the map \(P\to R(B(P))\) is aspheric. Then the maps \(R(B(R(S)))\to R(S)\) are weak equivalences too, and \(R\) and \(B\) induce inverse equivalences of the localizations.

In \(B(P)\) one can delete a letter \(p_i\) of a word \(p_1\cdots p_n\) if \(p_i\le p_{i+1}\). One can also delete a letter \(p_j\) if \(p_j\le p_i\) for some \(i<j\), because then \(p_iup_j=p_jp_iup_j=p_jp_iu=p_iu\) for every word \(u\). Conversely, these two rules imply the relations of \(B(P)\), since by the second one a letter can be deleted if it occurs earlier in the word. If two letters of a word can be deleted, then after the deletion of one of them the other one can still be deleted, unless the two letters are equal and adjacent. So every element of \(B(P)\) is represented by exactly one word \(w=p_1\cdots p_n\) to which none of the rules can be applied. For \(p\in P\) we have \(pw=w\) if and only if \(p\le p_1\). For suppose that \(p\not\le p_1\). In the word \(pp_1\cdots p_n\) we delete letters \(p_i\) as long as this is possible. Let \(p_k\) be the first one that remains, if there is one. Then \(p\not\le p_k\). For \(k=1\) this is our assumption. For \(k>1\) the letter \(p_{k-1}\) has been deleted. Since no rule can be applied to \(w\), and since \(p_k\) was the next letter all the time, the only possible reason is that \(p_{k-1}\le p\). So \(p\le p_k\) would imply \(p_{k-1}\le p_k\). Hence \(p\) cannot be deleted either, and the reduced word of \(pw\) begins with \(p\ne p_1\). Thus the set of the \(p\in P\) with \(p\le w\) in \(R(B(P))\) has the largest element \(p_1\), and \(P\to R(B(P))\) is aspheric.
\end{proof}

By Lemma~\ref{lem:vi4-alg-subcategory} one can omit axioms. So part~(b) shows again that the semigroups, and the sets with an operation with two arguments, give all homotopy types. If one adds the commutative law, this method fails. For a commutative semigroup \(S\) the ordered set \(R(S)\) is empty or contractible, since \(eS\) and \(e'S\) contain \(ee'S\). Moreover, something is lost in any case. The categories \(M\) that we have found to give all homotopy types also give the diagrams of homotopy types. This means that for every small category \(D\) the functor \(\Fun(D,M)\to\Fun(D,\cS)\) defined by \(L\) is a localization too. For the functors and the natural weak equivalences by which we have compared these categories can be applied to diagrams. For commutative semigroups this is not possible, whatever functor \(L\) one takes. Let \(S\) be a commutative semigroup and \(\sigma\) an automorphism of \(S\) with \(\sigma^2=1\). The map \(\nu\colon S\to S\), \(x\mapsto x\sigma(x)\), is a homomorphism, and \(\sigma\nu=\nu\). So \(L(\nu)\) maps the set \(\pi_0(L(S))\) to the elements that are fixed by~\(\sigma\). Hence \(L(S)\) cannot be a set with two elements that are interchanged by~\(\sigma\). We do not know whether the commutative semigroups give all homotopy types if one does not consider diagrams.

\subsection*{Structures with a zero object}

For groups, for monoids and for abelian groups the answer is negative for a simple reason. Suppose that \(M\) has an object \(0\) that is both initial and final. Then for every functor \(L\colon M\to\Hot\) the object \(L(0)\) is a retract of every \(L(X)\). If \(L(X)=\varnothing\) for one \(X\), then \(L(0)=\varnothing\), and \(L\) has the value \(\varnothing\) everywhere. For such structures one has to ask instead for the connected homotopy types with a base point. In two cases it is known that they are obtained. One can attach to a monoid its classifying space. McDuff has shown that every connected homotopy type occurs in this way \cite{McDuff1979}, and the category of monoids with the corresponding weak equivalences is equivalent, in the sense of homotopy theory, to that of the simplicial sets with one vertex \cite[Theorem~5.2 of the arXiv version]{ChuangHolsteinLazarev2021}. One can also consider the pairs \((G,P)\) of a group and a perfect normal subgroup, and attach to them the space \(K(G,1)^+\) of Quillen. By a theorem of Baumslag, Dyer and Heller the homotopy category of pointed connected spaces is a category of fractions of the category of these pairs \cite{BaumslagDyerHeller1980}, \cite[Theorem~1]{Deleanu1982}.
\section{Closed model structures}\label{sec:vi4-tc-models}

Grothendieck expects that for every test category \(A\) the category \(\PSh(A)\) is a closed model category in the sense of Quillen \cite{Quillen1967}, and finds it hard to believe that this is a special feature of simplicial sets (scan~38). He comes back to the question several times; it still interests him on scan~89. The
answer was given by Cisinski.

\begin{theorem}[Cisinski]\label{thm:vi4-model-structures}
Let \(A\) be a small category. There is a closed model structure on \(\PSh(A)\) whose cofibrations are the monomorphisms and whose weak equivalences are the elements of \(W_A\) if and only if \(A\) is a local test category. This structure is then cofibrantly generated and proper.
\end{theorem}
\sourcecredit{\citet[Théorème~1.4.3, Proposition~4.2.3, Corollaire~4.2.18 and Théorème~4.4.30]{Cisinski2006}.}

\begin{proof}[Proof that the condition is necessary]
Suppose that there is such a structure. The Lawvere object \(L_A\) has the property that for a monomorphism \(F\to G\) every morphism \(F\to L_A\) extends to \(G\): it corresponds to a subobject of \(F\), which is also a subobject of \(G\) whose intersection with \(F\) is the given one. So \(L_A\to e\) has the right lifting property with respect to the cofibrations, that is, it is a trivial fibration. Trivial fibrations are stable under base change. So
\(L_A\times a\to a\) belongs to \(W_A\) for every \(a\in A\), and \(A\) is a local test category by Theorem~\ref{thm:vi4-local-test}.
\end{proof}

If \(A\) is a test category, the functors \(i_A\) and \(i_A^*\) give an equivalence of the homotopy category of this structure with \(\Hot\). The category \(\PSh(\Delta_{\mathrm{inj}})\) of semisimplicial sets has no such structure, although it is a modelizer. In cote~134-5 Grothendieck leaves open whether \(\PSh(A)\) is a closed model category for every small category \(A\) \cite[scan~3]{GrothCote134-5}. Semisimplicial sets are a counterexample, whatever cofibrations one admits. That the monomorphisms cannot serve as the cofibrations is known: the morphism of two points to one point would have the right lifting property with respect to all of them \cite[Remark~5.5.7 of the arXiv version]{Henry2020}. Van den Berg showed that there is no reasonable structure in which the representable object \([0]\) is cofibrant \cite[Proposition~2.2]{vandenBerg2013}. The following proposition excludes every choice of the cofibrations.

\begin{proposition}\label{prop:vi4-no-model-structure}
There is no closed model structure on \(\PSh(\Delta_{\mathrm{inj}})\) whose weak equivalences are the elements of \(W_{\Delta_{\mathrm{inj}}}\).
\end{proposition}

\begin{proof}
Suppose that there is one. If a semisimplicial set \(F\) has a morphism to the representable one \([0]\), then it has no simplices of positive dimension. So \(F\) is a set, and \(|\Delta_{\mathrm{inj}}/F|\) is this set. Hence a trivial fibration \(F\to[0]\) is an isomorphism, and by the factorization axiom every morphism \(F\to[0]\) is a cofibration. For \(F=\varnothing\) this shows that \([0]\) is cofibrant, hence \([0]\amalg[0]\) is cofibrant too, and for \(F=[0]\amalg[0]\) it shows that \([0]\amalg[0]\to[0]\) is a cofibration. So the amalgamated sum of \([0]\) and \([0]\) along \([0]\amalg[0]\), which is \([0]\), is a homotopy amalgamated sum. The
localization of \(\PSh(\Delta_{\mathrm{inj}})\) at the weak equivalences is \(\cS\), because \(\Delta_{\mathrm{inj}}\) is a weak test category. So the homotopy type of \([0]\), a point, would be the amalgamated sum in \(\cS\) of two points along \(S^0\), which is a circle.
\end{proof}

\sourcecredit{Van den Berg proved that there is no closed model structure in which \([0]\) is cofibrant and which satisfies two conditions of non-triviality \cite[Proposition~2.2]{vandenBerg2013}. Our proof uses the same remark on the morphisms to~\([0]\); with the weak equivalences \(W_{\Delta_{\mathrm{inj}}}\) no assumption on the cofibrations is needed.}

For the category \(\Cat\) itself Grothendieck first supposes that there is a closed model structure in which the cofibrations are the functors that are injective on objects and arrows (scan~9). He withdraws this on scans~37--38, with the following argument. Suppose that the inclusions of the ordered sets \(b\leftarrow a\to c\) and \(a\to c\leftarrow b\) in \([2]\) are cofibrations. Since they are weak equivalences, every arrow of a fibrant category has a left inverse and a right inverse. So the fibrant categories are groupoids, and one only obtains sums of spaces \(K(\pi,1)\). In fact one of the two inclusions is enough. For if every arrow has a left inverse, then a left inverse of \(f\) has itself a left inverse, and this can only be \(f\), so that \(f\) is invertible. The structure that exists was found by Thomason \cite{Thomason1980}. Its fibrations and weak equivalences are the functors \(f\) for which \(\operatorname{Ex}^2N(f)\) is a fibration, or a weak equivalence, of
simplicial sets. Every cofibrant category in this structure is an ordered set \cite[Proposition~5.7]{Thomason1980}. There is no closed model structure with the same weak equivalences for which the functors \(F\mapsto\Delta/F\) or \(F\mapsto\square/F\) transform monomorphisms into cofibrations (Proposition~\ref{prop:vi4-co-no-structure}).

On scans~72--73 he asks for a proof, by his own methods, that the set \(W\) of weak equivalences of \(\Cat\) is strongly saturated, that is, that a functor that becomes invertible in \(\Hot\) is a weak equivalence. In the language that we use there is nothing to prove, once one knows that \(\Hot\) is the localization of \(\Cat\): a functor \(f\) is a weak equivalence if and only if \(|f|\) is an equivalence in \(\cS\), and this can be seen in the homotopy category. The
same holds for \(W_A\) if \(A\) is a weak test category, by Theorem~\ref{thm:vi4-weak-test}.

\subsection*{Functors that remain weak equivalences after every base change}

On scan~72 Grothendieck looks for the functors that could play the part of the trivial fibrations. He considers the functors \(f\colon B\to A\) with the property that for every functor \(A'\to A\) the projection \(B\times_AA'\to A'\) is a weak equivalence, and he remarks that it is enough to know that \(B\times_AA'\) is aspheric for all \(A'\) with a final object. One can restrict \(A'\) much more.

\begin{proposition}\label{prop:vi4-universal-equivalences}
For a functor \(f\colon B\to A\) between small categories the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every functor \(A'\to A\) the functor \(B\times_AA'\to A'\) is a weak equivalence.
\item For every small category \(A'\) with a final object and every functor \(A'\to A\) the category \(B\times_AA'\) is aspheric.
\item For every \(n\ge0\) and every functor \([n]\to A\) the category \(B\times_A[n]\) is aspheric.
\item The morphism \(N(B)\to N(A)\) of the nerves is an aspheric morphism of \(\PSh(\Delta)\).
\end{enumerate}
\end{proposition}
\sourcecredit{The equivalence of (i) and~(ii) is in \citet[scan~72]{GrothCote134-3}. For morphisms of presheaves the corresponding statement is on scan~52 and in \citet[Proposition~1.2.4]{Malt2005Book}.}

\begin{proof}
(i) implies~(ii), because a category with a final object is aspheric, and (ii) implies~(iii). The nerve commutes with fiber products, the nerve of \([n]\) is \(\Delta^n\), and a small category is aspheric if and only if its nerve is. So (iii) says that \(N(B)\times_{N(A)}\Delta^n\) is aspheric for every simplex \(\Delta^n\to N(A)\), and this is~(iv). An aspheric morphism of presheaves is a weak equivalence, by Proposition~\ref{prop:vi4-elements}(b), and it remains aspheric after a base change. Moreover a functor is a weak equivalence if and only if the morphism of the nerves is one. Hence (iv) implies~(i).
\end{proof}

He supposes that the property is tied up with being fibered or cofibered. If \(f\) is a fibered or a cofibered category with aspheric fibers, then \(f\) has the property. For then \(f^{\op}\), respectively \(f\), is aspheric, because the fiber \(B_a\) has the homotopy type of the category of the arrows \(a\to f(b)\), respectively \(f(b)\to a\), and the hypothesis is stable under base change. The same is true for proper functors \cite[Proposition~3.2.6]{Malt2005Book}, \cite[Corollaire~5.3.7]{Cisinski2006}, and by duality for smooth ones. The trivial fibrations of Thomason's closed model structure have the property as well, since they are stable under base change. But an aspheric functor need not have it: the inclusion of \(0\) in \([1]\) is aspheric, and its base change to the object \(1\) is empty.

One cannot bound the number \(n\) in condition~(iii).

\begin{example}\label{ex:vi4-universal-bound}
Let \(n\ge1\), and let \(P\) be the set of the non-empty subsets \(S\ne[n]\) of \([n]=\{0,\ldots,n\}\), ordered by inclusion. Let \(B\) be the set of the pairs \((S,k)\) with \(k\in S\in P\), with \((S,k)\le(S',k')\) if \(S\subset S'\) and \(k\le k'\), and let \(f\colon B\to[n]\) be the map \((S,k)\mapsto k\). For every \(m<n\) and every functor \(\varphi\colon[m]\to[n]\) the category \(B\times_{[n]}[m]\) is aspheric, but \(B\) has the homotopy type of the sphere \(S^{n-1}\).

Indeed, the image \(I\) of \(\varphi\) belongs to \(P\). The elements of \(B\times_{[n]}[m]\) are the pairs \((S,j)\) with \(S\in P\), \(j\in[m]\) and \(\varphi(j)\in S\), and
\[
  (S,j)\ge(S\cap I,j)\le(I,j)\le(I,m).
\]
All these terms are increasing functions of \((S,j)\), and the last one is constant. So the ordered set is contractible. For the second assertion consider the map \(B\to P\), \((S,k)\mapsto S\). For \(T\in P\) the set of the \((S,k)\) with \(S\subset T\) has the greatest element \((T,\max T)\). So the map is aspheric, and \(|B|=|P|\). The nerve of \(P\) is the barycentric subdivision of the boundary of a simplex of dimension~\(n\).
\end{example}

\subsection*{Geometric realization}

At the beginning of cote~134-4 Grothendieck compares the models in \(\PSh(A)\) with topological spaces. A functor \(r\) from \(A\) to the category \(\mathrm{Top}\) of topological spaces defines a pair of adjoint functors
\[
  r_!\colon\PSh(A)\rightleftarrows\mathrm{Top}\colon r^*,\qquad r^*(X)(a)=\Hom(r(a),X),
\]
where \(r_!\) commutes with colimits. For \(A=\Delta\) and the standard simplices these are the geometric realization and the singular complex, and both are model preserving. He supposes that such a functor \(r\) exists only for rather special test categories, and that there is no canonical choice (scans~4--5). But there is one for all weak test categories.

\begin{proposition}\label{prop:vi4-realization}
Let \(A\) be a weak test category, and for \(a\in A\) let \(r(a)\) be the geometric realization of the nerve of \(A/a\). Then \(r_!(F)\) is the geometric realization of the nerve of \(A/F\). Both functors \(r_!\) and \(r^*\) transform weak equivalences into weak equivalences and detect them, and they induce equivalences between \(\Hot_A\) and \(\Hot\) that are inverse to each other.
\end{proposition}
\sourcecredit{For test categories see \citet[Remarque~4.2.27 and Corollaire~4.3.14]{Cisinski2006}. That \(A\) is a weak test category if and only if the functor \(a\mapsto N(A/a)\) to the simplicial sets is aspheric is \citet[Corollaire~4.1.10]{Malt2020}.}

\begin{proof}
The set of the \(n\)-simplices of the nerve \(N(A/F)\) is the sum of the sets \(F(a_n)\) over all sequences \(a_0\to\cdots\to a_n\) of \(A\). So the functor \(F\mapsto N(A/F)\) from \(\PSh(A)\) to \(\PSh(\Delta)\) commutes with colimits, and since the geometric realization does so, too, the first assertion follows. By the definition of the weak equivalences of presheaves \(r_!\) respects and detects them, and it induces the equivalence \(\Hot_A\to\Hot\), \(F\mapsto|A/F|\).

For a simplicial set \(K\) let \(\nu(K)\) be the presheaf \(a\mapsto\Hom(N(A/a),K)\) on~\(A\), so that \(r^*(X)=\nu(\operatorname{Sing}X)\). Let \(C\) be the full subcategory of \(\PSh(\Delta)\) with the objects \(N(A/a)\) and \(\Delta^n\), and let \(C/K\) be the category of the pairs \((c,x)\) with \(c\in C\) and \(x\colon c\to K\). We show that the functors \(A/\nu(K)\to C/K\leftarrow\Delta/K\) are aspheric. For the first one we have to consider the categories \(A/\nu(c)\) with \(c\in C\). Here \(c\) is the nerve of a category \(D\) with a final object, \(D=A/a\) or \(D=[n]\), so \(\nu(c)=i_A^*(D)\), and this is aspheric because \(A\) is a weak test category. For the second functor we have to consider the categories \(\Delta/c\), and they have the homotopy type of~\(c\), a point. So \(|A/\nu(K)|\simeq|K|\), naturally in~\(K\). Therefore \(\nu\) and \(r^*\) respect weak equivalences and detect them. As both functors of the adjoint pair \((r_!,r^*)\) respect weak equivalences, they induce adjoint functors between the localizations. The first one is an equivalence, so the second one is its inverse.
\end{proof}

For \(A=\Delta\) the space \(r([n])\) is not the standard simplex, but the realization of a larger contractible simplicial set.

On scan~4 he asks more generally for model preserving functors from \(\Cat\) to a modelizer \(M\), and he doubts that they always exist. There is one if \(M\) is a closed model category that is connected with the simplicial sets by Quillen equivalences. For then there is a Quillen adjunction between the simplicial sets and \(M\) that sends the point to a model of the point \cite[Proposition~2.3]{Dugger2001}. It is an equivalence, all simplicial sets are cofibrant, and one composes with the nerve. In general there is none.

\begin{counterexample}\label{ce:vi4-chains}
Let \(M\) be the category whose objects are the finite chains \(X_0\to\cdots\to X_n\), \(n\ge0\), of arrows of \(\Hot\). A morphism from it to the chain \(Y_0\to\cdots\to Y_m\) is an injective order preserving map \(\varphi\colon\{0,\dots,n\}\to\{0,\dots,m\}\) such that \(X_i=Y_{\varphi(i)}\) for all \(i\), and such that \(X_{i-1}\to X_i\) is the composite of the arrows from \(Y_{\varphi(i-1)}\) to \(Y_{\varphi(i)}\). It belongs to \(W\) if the composite \(Y_{\varphi(n)}\to Y_m\) is invertible. Then \((M,W)\) is a modelizer, and every functor from \(\Cat\) to \(M\) transforms all functors between non-empty categories into identities. So none of them is model preserving.
\end{counterexample}

\begin{proof}
Let \(\lambda\colon M\to\Hot\) attach to a chain its last term, and to \(\varphi\) the arrow \(Y_{\varphi(n)}\to Y_m\). We show that \(\lambda\) is the localization of \(M\) at~\(W\). Let \(\Phi\colon M\to E\) be a functor that transforms the elements of \(W\) into isomorphisms. For an arrow \(g\colon X\to Y\) of \(\Hot\) consider the chain \(X\to Y\) and the inclusions of its two terms. That of the last term belongs to~\(W\). Let \(\Psi(g)\colon\Phi(X)\to\Phi(Y)\) be the image of the first inclusion followed by the inverse of the image of the second one. If one applies \(\Phi\) to the chain \(X\xrightarrow{g}Y\xrightarrow{f}Z\) and to its parts, one sees that \(\Psi(fg)=\Psi(f)\Psi(g)\). So \(\Psi(\id)\) is idempotent, and since it is invertible, it is the identity. Therefore \(\Psi\) is a functor on \(\Hot\). The inclusions of the last terms of all chains define an isomorphism \(\Psi\lambda\simeq\Phi\). In the same way a natural transformation \(\Psi\lambda\to\Psi'\lambda\) is given by its values on the chains with one term, and these form a natural transformation \(\Psi\to\Psi'\). So \(W^{-1}M=\Hot\), and \(W\) consists of all arrows that become invertible there.

A morphism of \(M\) that is not an identity makes the chain longer. So every morphism that has a left inverse is an identity, and so is every endomorphism. The category \(e\) is a retract of every non-empty category \(C\). So a functor \(F\colon\Cat\to M\) transforms \(e\to C\) into an identity, and \(F(C)=F(e)\). It transforms every functor between non-empty categories into an endomorphism of \(F(e)\), that is, into the identity.
\end{proof}

In the opposite direction it can also happen that there is no model preserving functor. Take \(M=\Hot\), with the isomorphisms as weak equivalences. A model preserving functor \(\Hot\to\Cat\) would be faithful, and so would be its composite with the functor that attaches to a category the set of its arrows. But by a theorem of Freyd there is no faithful functor from \(\Hot\) to the category of sets \cite{Freyd1970}. (The theorem is stated for spaces with base points. They play no role, since the spaces in the proof can be chosen to be simply connected; see p.~5 and the footnotes~8 and~12 of the reprint.)
\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-tc-answers}

The scans are those of cote~134-3, except for those that are marked by an asterisk, which belong to cote~134-4.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
2--3 & What goes wrong with multiplication and the contraction of a compact piecewise linear subspace? & On a square the quotient is a triangle, but the projection cannot be piecewise linear. Definable quotients of compact pairs, p.~\pageref{vi4-tame-square}. \\ \addlinespace[0.35em]
3, note~1 & In what sense can the Hauptvermutung be retained? & Milnor's spaces are homeomorphic. For compact polyhedra a definable homeomorphism implies a piecewise linear one (Shiota and Yokoi, Shiota), p.~\pageref{vi4-tame-milnor}. \\ \addlinespace[0.35em]
8 & A simplicial set \(K\) is weakly equivalent to the nerve of the category \(c(K)\). & No, as he notes on scans~22--24: Section~\ref{sec:vi4-tc-types}. \\ \addlinespace[0.35em]
9 & \(\Cat\) is a closed model category with the monomorphisms as cofibrations. & No, as he notes on scans~37--38. There is another structure, due to Thomason: Section~\ref{sec:vi4-tc-models}. \\ \addlinespace[0.35em]
9 & For every \(n\ge1\) the \(n\)-categories are models for all homotopy types. & True for the strict \(n\)-categories (Chiche for \(n=2\), Gagna): Section~\ref{sec:vi4-tc-types}. \\ \addlinespace[0.35em]
10 & Which algebraic structures give a category of models for homotopy types? & For sets with operations without axioms and for finite systems of sets and maps without loops see Theorems~\ref{thm:vi4-alg-operations} and~\ref{thm:vi4-alg-systems}. Semigroups do: Proposition~\ref{prop:vi4-alg-semigroups}. \\ \addlinespace[0.35em]
14 & Is the category of \((\mathrm{Gr})\)-stacks a topos? & No. On scan~15 he gives the reason: direct limits of stacks cannot be computed dimension by dimension. \\ \addlinespace[0.35em]
14 & The \((\mathrm{Gr})\)-stacks, and the \((\mathrm{Gr})\)-\(n\)-stacks for \(n\ge1\), form a closed model category with the monomorphisms as cofibrations. & No: Proposition~\ref{prop:vi4-mono-cofibrations}. For different cofibrations see Theorem~\ref{thm:vi4-model-category}(a),(c), assuming a bounded coherator for \(n\)-groupoids. These existence results use \hyperlink{viaboundedinput}{bounded expansion}. \\ \addlinespace[0.35em]
14--16 & The canonical topology of \(\Cat\) gives the homotopy types of small categories. & It gives the homotopy types of the \(2\)-skeleta of their nerves, as he notes on scans~22--23: Section~\ref{sec:vi4-topologies}. \\ \addlinespace[0.35em]
16 & For every coherator the canonical topology attaches to a \((\mathrm{Gr})\)-stack its homotopy type. The same is expected for \((\mathrm{Gr})\)-\(n\)-stacks and for stacks. & True for \((\mathrm{Gr})\)-stacks: Theorem~\ref{thm:vi4-canonical-topology}, via \hyperlink{viaboundedinput}{bounded expansion}. For ordinary groupoids it can fail. For a bounded coherator and \(n\ge1\) use the topology of Example~\ref{ex:vi4-contractible-theories}(a) for \((\mathrm{Gr})\)-\(n\)-stacks; for stacks see the end of Section~\ref{sec:vi4-elements-groupoid}. \\ \addlinespace[0.35em]
17--19 & There is a perfect dictionary between ordered sets and spaces with conical strata. & Yes, for finite and locally finite ones (van Kampen, Akin, McCrory): Section~\ref{sec:vi4-ordered}. \\ \addlinespace[0.35em]
19 & An ordered set is also a topological space, but its singular homotopy type hardly makes sense. & It is the homotopy type of the ordered set (McCord): Section~\ref{sec:vi4-ordered}. \\ \addlinespace[0.35em]
20, 78--79 & Do the simplicial complexes form a modelizer? & Yes, with the simplicial maps (Minichiello) and also with the non-decreasing maps between the ordered sets of simplices: Proposition~\ref{prop:vi4-maquettes}. \\ \addlinespace[0.35em]
21--22 & If a topology on \(M\) defines a localization functor \(M\to\Hot\), then sums in \(M\) are disjoint and universal. & Not necessarily: Remark~\ref{rem:vi4-top-sums}. \\ \addlinespace[0.35em]
24--25 & No topology on \(\Cat\) that gives the usual homotopy types is distinguished. & There is a finest one, \(T_\infty\), and a coarsest one: Proposition~\ref{prop:vi4-finest-topology}. \\ \addlinespace[0.35em]
24, 28 & The sheaves for the topology that is defined by the cubes \([1]^n\) are the cubical sets. & If one admits all functors \([1]^m\to[1]^n\) as operations, but not for cubical sets with faces and degeneracies only: Section~\ref{sec:vi4-topologies}. \\ \addlinespace[0.35em]
26 & Is a class of Hot-equivalent topologies determined by the functor to homotopy types? & Yes: Theorem~\ref{thm:vi4-hot-equivalence}(a). \\ \addlinespace[0.35em]
27--28 & Which subcategories \(B\subset M\) define the same functor? & Those for which all \(B/b'\) and \(B'/b\) are aspheric: Corollary~\ref{cor:vi4-two-subcategories}. \\ \addlinespace[0.35em]
28 & Are two topologies Hot-equivalent if they define the same weak equivalences? & Yes, if the objects of \(M\) have coverings by aspheric objects: Theorem~\ref{thm:vi4-hot-equivalence}(c). \\ \addlinespace[0.35em]
26, 29--30 & All functors from test categories to \(M\) that give localization functors define Hot-equivalent topologies. & No: Corollary~\ref{cor:vi4-many-topologies}. \\ \addlinespace[0.35em]
31 & Every equivalence of \(\Hot\) with itself is isomorphic to the identity. & True: Theorem~\ref{thm:vi4-inspiring}(a). \\ \addlinespace[0.35em]
31 & The identity functor of \(\Hot\) has no automorphisms, and possibly no endomorphisms, except the identity. & True for automorphisms. There is exactly one other endomorphism: Theorem~\ref{thm:vi4-inspiring}(b). \\ \addlinespace[0.35em]
32, 35 & Can a category, for instance \(\PSh(A)\), be a modelizer in more than one way? & Yes, for simplicial sets there are infinitely many ways: Theorem~\ref{thm:vi4-many-structures}. \\ \addlinespace[0.35em]
33, 36, 43 & Products of test categories, and the categories of multicomplexes. & They are test categories: Proposition~\ref{prop:vi4-products-test}. \\ \addlinespace[0.35em]
35--36, 82, 89 & Is \(A\) a weak test category if \(\PSh(A)\) is a modelizer and \(i_A\) is model preserving, or if \(i^*\) is model preserving for some functor \(i\)? & No, as note~(33) says: Counterexample~\ref{ce:vi4-pseudo-test}. \\ \addlinespace[0.35em]
38, 43, 73, 89 & For which \(A\) is \(\PSh(A)\) a closed model category? & With the monomorphisms as cofibrations, exactly for the local test categories (Cisinski): Theorem~\ref{thm:vi4-model-structures}. \\ \addlinespace[0.35em]
45 & Finite direct and inverse limits exist in \(\Hot\). & No, as he says in note~(35): Section~\ref{sec:vi4-tc-types}, Proposition~\ref{prop:vi5-no-limits-in-hot}. \\ \addlinespace[0.35em]
45--46 & The functor \(\Cat\to\Hot\) commutes with finite, presumably also with infinite, sums and products. & Yes for all sums and for finite products, but not for infinite products: Example~\ref{ex:vi4-bl-products}. \\ \addlinespace[0.35em]
47; 88\(^*\) & Is \(A\) a strict test category if \(i_A\) alone defines a localization \(\PSh(A)\to\Hot\) that commutes with finite products? & Yes: Corollary~\ref{cor:vi4-strict-theorem}. \\ \addlinespace[0.35em]
51 & If every object of \(A\) can be contracted to a section along an interval \(I\) for which all \(a\times I\) are aspheric, then T~2 holds. & True: Section~\ref{sec:vi4-test-conditions}, after Lemma~\ref{lem:vi4-homotopy-lemma}. \\ \addlinespace[0.35em]
51--53 & For a topos the existence of a separating interval that is aspheric over \(e\) is equivalent to the asphericity of the Lawvere object over \(e\), and a totally aspheric topos is aspheric. & True: Proposition~\ref{prop:vi4-topos-modelizing}. \\ \addlinespace[0.35em]
54--55 & Is T~3 independent of T~2? & T~2 implies T~3 except for cofiltered categories: Theorem~\ref{thm:vi4-dichotomy}. T~3 does not imply T~2: Proposition~\ref{prop:vi4-products-test}(b). \\ \addlinespace[0.35em]
55 & The topos of a topological space may be locally modelizing as soon as the space is locally aspheric and locally Hausdorff. & No for nonempty metrizable spaces of finite covering dimension, even for an interval (Proposition~\ref{prop:vi4-manifolds}). Yes for the Hilbert cube and for infinite-dimensional normed spaces (Theorem~\ref{thm:vi4-infinite-dimension}). \\ \addlinespace[0.35em]
55, 69 & Is a modelizing topos a model for homotopy types? & Yes (Cisinski): Proposition~\ref{prop:vi4-topos-modelizing} and Corollary~\ref{cor:vi4-weak-intrinsic}. \\ \addlinespace[0.35em]
55--56 & What is the structure of a morphism of topoi \(\mathcal T\to\PSh(B)\)? & Up to homotopy it is a fibered topos over \(B\): end of Section~\ref{sec:vi4-weak-topos}. \\ \addlinespace[0.35em]
63 & It is unlikely that the conditions (a) of the key theorem imply the conditions~(b). & They do not: Counterexample~\ref{ce:vi4-weak-test-functor}. \\ \addlinespace[0.35em]
67, 87--88 & A criterion for test functors that is easy to verify. & Right: Corollary~\ref{cor:vi4-test-functor-criterion}. \\ \addlinespace[0.35em]
69--70 & The powers of an interval \(I\) and their products with one more object \(a_0\) form a test category that is not strict. & This category is strict. With two more objects the statement is true: Section~\ref{sec:vi4-tc-examples}. \\ \addlinespace[0.35em]
70 & If \(A\) is a strict test category and \(a\) is not final, then \(A/a\) is practically never strict. & There are exceptions: Section~\ref{sec:vi4-tc-examples}, after Proposition~\ref{prop:vi4-products-test}. \\ \addlinespace[0.35em]
72 & Which functors remain weak equivalences after every base change? It is enough to consider base categories with a final object, and fibered categories with aspheric fibers should be examples. & Both statements are true. It is even enough to consider the ordered sets \([n]\): Proposition~\ref{prop:vi4-universal-equivalences}. \\ \addlinespace[0.35em]
72--73 & Is the set of weak equivalences strongly saturated? & Yes: Section~\ref{sec:vi4-tc-models}. \\ \addlinespace[0.35em]
74 & Is a functor \(\Hot\to\Hot\) that transforms every object into an isomorphic one isomorphic to the identity? & Yes: Theorem~\ref{thm:vi4-objectwise}. The analogous statement for abelian groups is false. \\ \addlinespace[0.35em]
74--75 & The ordered sets and the preordered sets form modelizers. & True (Maltsiniotis; Raptis): Corollary~\ref{cor:vi4-ord-modelizer}. \\ \addlinespace[0.35em]
75 & Is there an ordered set that is a test category? & Yes, for instance the functions from finite sets of natural numbers to \(\{0,1\}\), or the open balls of a normed space of infinite dimension: Corollaries~\ref{cor:vi4-ordered-test} and~\ref{cor:vi4-balls}. \\ \addlinespace[0.35em]
76--77 & Non-ordered simplices and the ordered sets of their faces. & They define a test functor. On ordered simplices it gives Kan's functor \(\operatorname{Ex}\): Example~\ref{ex:vi4-symmetric-nerve}. \\ \addlinespace[0.35em]
78 & Is \(\Delta_{\mathrm{inj}}\) a weak test category? & Yes, as he finds on scan~80: Proposition~\ref{prop:vi4-simplices-test}. \\ \addlinespace[0.35em]
79 & Do the finite non-empty subsets of an infinite set form a weak test category? & Yes (Maltsiniotis, for a countable set): Proposition~\ref{prop:vi4-finite-subsets}. \\ \addlinespace[0.35em]
84 & Can it be seen from the topos \(\PSh(A)\) whether \(A\) is a weak test category? For other topoi, is there a condition on a generating subcategory that does not depend on the choice of the subcategory? & Yes, in both cases. The condition is that the injective objects are aspheric: Theorem~\ref{thm:vi4-weak-intrinsic}. \\ \addlinespace[0.35em]
88 & Are there weak test functors on a test category that are not test functors? & Yes: Counterexample~\ref{ce:vi4-weak-test-functor}. \\ \addlinespace[0.35em]
89 & The left adjoint of \(i^*\) is model preserving for \(i=i_A\), and hardly ever for another test functor. & Indeed not for the nerve. But it is for the twofold barycentric subdivision (Thomason, Fritsch and Latch): Section~\ref{sec:vi4-test-functors}. \\ \addlinespace[0.35em]
90 & The cohomology of an \(\infty\)-groupoid is that of the complex of its cells, with the difference of the two face operators. & Not in general (Example~\ref{ex:vi4-order-two}), but for the cells of a basis: Theorem~\ref{thm:vi4-cellular-homology}, via \hyperlink{viaboundedinput}{bounded expansion}. With all cells one needs further generators: Corollary~\ref{cor:vi4-complex-of-all-cells}. \\ \addlinespace[0.35em]
90 & The category of hemispheres is a strict test category. & It is not a weak test category (Cisinski). The homotopy types of its presheaves are the disjoint unions of wedges of spheres. See Henry \cite{Henry2022Globes} and Theorem~\ref{thm:vi4-hemispheres}. \\ \addlinespace[0.35em]
90--91 & An explicit test functor between any two of the categories of hemispheres, simplices and cubes. & Only cubes to simplicial sets, by the ordinary nerve (Cisinski). See Proposition~\ref{prop:vi4-three-categories}. \\ \addlinespace[0.35em]
4\(^*\) & Is there a model preserving functor from \(\Cat\) to every modelizer? & No: Counterexample~\ref{ce:vi4-chains}. For closed model categories see Section~\ref{sec:vi4-tc-models}. \\ \addlinespace[0.35em]
4--5\(^*\) & For which test categories \(A\) is there a functor \(r\colon A\to\mathrm{Top}\) such that \(r_!\) and \(r^*\) are both model preserving? & For all weak test categories: Proposition~\ref{prop:vi4-realization}. \\ \addlinespace[0.35em]
8\(^*\) & Is a functor between modelizers model preserving if it has a left adjoint and preserves weak equivalences and aspheric objects? & Not without a further condition: Example~\ref{ex:vi4-squares}. \\
\end{longtable}
}

\par\Needspace{6\baselineskip}What makes the functors of Section~\ref{sec:vi4-test-functors} work is that the objects \(i(a)\) are contractible, and a notion of contractibility makes sense in many categories that are not categories of presheaves. In the course of his third chapter Grothendieck comes to see here the key to the whole question \cite[scan~94]{GrothCote134-4}. This is the subject of the next chapter.

%% file: 07_contractibility.tex
\chapter{Contractibility}\label{ch:vi4-contractibility}

\section{The question}\label{sec:vi4-co-question}

In April 1983 Grothendieck compares the categories in which homotopy types can be modeled by means of functors \(i\colon A\to M\) from a test category to such a category \(M\). In the examples that he knows the values \(i(a)\) are not only aspheric. They are \emph{contractible}: the identity of \(i(a)\) can be deformed into a constant map by homotopies in the category \(M\) itself. This leads him to two expectations. The
first is that the weak equivalences of a good category of models are determined by its contractible objects. The test functors with values in \(M\) should be the functors with contractible values that satisfy one further condition whose weakness surprises him \cite[scans~48--49]{GrothCote134-4}. The second is that the contractible objects are determined by the category \(M\) alone, by means of its connected objects
\cite[scans~23 and~50]{GrothCote134-4}. He calls a category of models with these properties a \emph{canonical modelizer}. An equivalence between the underlying categories of two canonical modelizers would automatically respect the weak equivalences.

In this chapter we study contractibility in this sense. The manuscripts are scans~12--64 of cote~134-4, the pages on contractors in cote~134-6 (scans~25--43), and the review of open questions in cote~134-5 (scans~105--124). Asphericity structures, for which the contractible objects are the main source, are the subject of Chapter~\ref{ch:vi4-asphericity}.

\subsection*{What was known}

In a category with finite products the homotopies defined by intervals are a special case of the homotopies that one defines by means of cylinder objects \cite[Chapter~I, \S1]{Quillen1967}. For small categories, homotopies between functors and contractible categories are considered by \citet[Section~I]{Evrard1975}. The homotopy relations that are defined by intervals, those that are defined by contractible intervals, and the homotopy types that belong to the latter, are worked out in the augmented edition of the book of Maltsiniotis \cite[Sections~1.5, 4.2 and~4.3]{Malt2020}, which follows cotes~134-4 and~134-5. Contractors are already in the first edition \cite[1.6.16--1.6.20]{Malt2005Book}, and so are functors with contractible values in \(\Cat\) \cite[Proposition~1.7.6(c), Th\'eor\`eme~1.7.13(b) and Corollaire~1.7.16]{Malt2005Book}. Cisinski considers functors with contractible values in a category of presheaves \cite[4.3.10--4.3.12]{Cisinski2006}.

The notions of Grothendieck's pages on connected components were found again, from another side, in Lawvere's theory of \emph{cohesion} \cite{Lawvere2007}. It concerns categories of spaces in which the functor ``set of connected components'' commutes with finite products, in which homotopy classes of maps are the components of the internal \(\Hom\), and in which the object of truth values is connected. Johnstone \cite{Johnstone2011} and Menni \cite{Menni2014} determined the presheaf topoi with these properties, and \citet{HemelaerRogers2021} did so for the topoi of sets with an operation of a monoid. \citet{RuizSolorzano2025} develop the homotopy relation that belongs to a functor of components on a cartesian closed category. The small categories \(A\) for which products of connected presheaves are connected are those for which \(A^{\op}\) is \emph{sifted} \cite[Theorem~1.6]{AdamekRosicky2001}.

The amalgamated sums in \(\Cat\) that respect homotopy types, the subject of Section~\ref{sec:vi4-co-functors}, were studied by Thomason, by Heggie, by Cisinski, and by Hackney, Ozornova, Riehl and Rovelli, and by Grothendieck himself in the later manuscript \emph{Les D\'erivateurs}. We say at each place what is theirs.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The homotopy type of an object.} If the homotopies of \(M\) are generated by contractible intervals, then every object of \(M\) has a homotopy type, which one can compute with any small category of contractible objects that is large enough (Theorem~\ref{thm:vi4-co-type}). For a functor \(i\colon A\to M\) with contractible values, where \(A\) is totally aspheric, one only has to check that some presheaves are \emph{connected}
(Theorem~\ref{thm:vi4-co-functor}). This is the first expectation, in full generality.
\item \emph{Existence of test functors.} There is a test functor from \(\Delta\) to \(M\) with contractible values if and only if the homotopies of \(M\) are generated by a single contractible interval. Then every strict test category has one (Theorem~\ref{thm:vi4-co-existence}). There are strict test categories \(B\) for which no test functor \(\Delta\to\PSh(B)\) exists (Theorem~\ref{thm:vi4-co-no-functor}). Grothendieck had expected the contrary.
\item \emph{Perfect test functors.} Every test functor with aspheric values from \(\Delta\) to the presheaves on a test category is perfect: its extension to all simplicial sets preserves homotopy types (Theorem~\ref{thm:vi4-co-perfect}). For test functors with values in \(\Cat\) this is not true, and barycentric subdivision does not always help (Counterexample~\ref{ce:vi4-co-subdivision}). He had supposed that it does.
\item \emph{Canonical modelizers.} For a contractor \(A\) the category \(\PSh(A)\) is a canonical modelizer. The category of cubes with diagonals is a strict test category for which this is not so, although it satisfies all the conditions that he considers (Theorem~\ref{thm:vi4-co-cubes}).
\item \emph{Connected and aspheric products.} For a topos the condition that products of connected objects are connected does not imply total asphericity, even if the topos is modelizing (Proposition~\ref{prop:vi4-co-zero-connected}). He had supposed that it does.
\item \emph{Functors up to natural transformations.} The category \(\Hot\) is obtained from the category of small categories and of functors up to natural transformations by a calculus of left fractions, but not by a calculus of right fractions (Theorem~\ref{thm:vi4-co-fractions}). This gives a direct proof that weak equivalences are strongly saturated, which is what he hoped for.
\item \emph{Gluing categories.} We determine for which inclusions of a sieve amalgamated sums in \(\Cat\) have the right homotopy type (Theorem~\ref{thm:vi4-co-sieve}). The condition that he suspected to be sufficient is not (Counterexample~\ref{ce:vi4-co-sieve}). And if \(A\) is for example the category \(\Delta\), there is no closed model structure on \(\Cat\) with the usual weak equivalences for which the functor \(F\mapsto A/F\) transforms monomorphisms of presheaves into cofibrations (Proposition~\ref{prop:vi4-co-no-structure}).
\end{enumerate}
The table in Section~\ref{sec:vi4-co-answers} contains the other questions, among them those on simplices without degeneracies and on morphisms of contractors.

The conventions of Chapter~\ref{ch:vi4-test-categories} remain in force. We write \(|C|\) for the homotopy type of a small category, \(A/F\) for the category of elements of a presheaf \(F\) on \(A\), and \([1]\) for the ordered set \(\{0<1\}\). A \emph{point} of an object \(X\) is a morphism \(e\to X\) from the final object. Grothendieck says ``section''.
\section{Homotopy structures}\label{sec:vi4-co-structures}

\subsection*{Homotopies}

Let \(M\) be a category with finite products, with the final object \(e\). An \emph{interval} of \(M\) is an object \(I\) with two points \(\delta_0,\delta_1\colon e\to I\). We describe morphisms by their effect on generalized elements. Let \(f,g\colon X\to Y\) be morphisms of \(M\). An \emph{elementary \(I\)-homotopy} from \(f\) to \(g\) is a morphism \(h\colon I\times X\to Y\) with
\[
  h(\delta_0,x)=f(x),\qquad h(\delta_1,x)=g(x).
\]

\begin{definition}\label{def:vi4-co-homotopy}
Let \(\Sigma\) be a class of intervals of \(M\). Two morphisms \(X\to Y\) are \emph{\(\Sigma\)-homotopic}, in symbols \(f\sim_\Sigma g\), if they are equivalent for the equivalence relation on \(\Hom(X,Y)\) that is generated by the elementary \(I\)-homotopies with \(I\in\Sigma\). A relation of this form on the arrows of \(M\) is called a \emph{homotopy relation} of \(M\), and we say that \(\Sigma\) generates it.
\end{definition}

If \(f\sim_\Sigma g\), then \(ufv\sim_\Sigma ugv\) for all \(u\) and \(v\) for which this is defined. So there is a quotient category \(M_\Sigma\) with the objects of \(M\) and with the classes of morphisms as arrows. A morphism of \(M\) that becomes invertible in \(M_\Sigma\) is called a \emph{homotopism}. An object is \emph{contractible} if it becomes a final object of \(M_\Sigma\), that is, if it has a point \(x\) such that its identity is homotopic to the constant morphism with the value \(x\).

\begin{lemma}\label{lem:vi4-co-elementary}
Let \(\sim\) be the homotopy relation generated by \(\Sigma\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(M\to M_\Sigma\) commutes with finite products. In particular finite products of contractible objects are contractible. A retract of a contractible object is contractible.
\item Let \(J\) be an interval with \(\delta_0\sim\delta_1\). If there is a \(J\)-homotopy from \(f\) to \(g\), then \(f\sim g\).
\item Any two morphisms to a contractible object are homotopic. In particular any two points of a contractible object are homotopic.
\item If the object \(\uHom(X,Y)\) exists, then \(f,g\colon X\to Y\) are homotopic if and only if the corresponding points of \(\uHom(X,Y)\) are homotopic.
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[scans~13--17, 29 and~35]{GrothCote134-4}. For the compatibility with composition and with products see also \citet[1.5.3]{Malt2020}.}

\begin{proof}
(a) We have to show that \((f_1,f_2)\sim(g_1,g_2)\) for morphisms to \(Y_1\times Y_2\) if \(f_1\sim g_1\) and \(f_2\sim g_2\). It is enough to change one component at a time, and a homotopy of the first component together with \(f_2\) gives a homotopy of the pair. The assertions on contractible objects follow, because a retract of a final object is a final object.

(b) If \(h\colon J\times X\to Y\) is the homotopy, then \(f=h(\delta_0,-)\sim h(\delta_1,-)=g\) by compatibility with composition.

(c) The images in \(M_\Sigma\) are arrows to a final object.

(d) A morphism \(h\colon I\times X\to Y\) is the same thing as a morphism \(I\to\uHom(X,Y)\).
\end{proof}

By (b) one may add to \(\Sigma\) all intervals whose points are homotopic, and the relation does not change. He calls the class so obtained a ``weak homotopy interval structure''.

\subsection*{Quotients and localizations}

If a functor \(F\colon M\to N\) transforms the projections \(p\colon I\times X\to X\), for \(I\in\Sigma\), into isomorphisms, then \(F\) takes the same value on homotopic morphisms, because \(\delta_0\times X\) and \(\delta_1\times X\) are both right inverses of \(p\). This is the way in which homotopies occur in localizations. Conversely:

\begin{proposition}\label{prop:vi4-co-localization}
Suppose that the object \(I\) is contractible for \(\sim_\Sigma\), for every \(I\in\Sigma\). Then \(M\to M_\Sigma\) is the localization of \(M\) at the projections \(I\times X\to X\) with \(I\in\Sigma\) and \(X\in M\). It is also the localization of \(M\) at the homotopisms.
\end{proposition}
\sourcecredit{\citet[scans~28 and~41]{GrothCote134-4}.}

\begin{proof}
By the remark that precedes the proposition a functor that inverts the projections factors in exactly one way through \(M_\Sigma\). If \(I\) is contractible, then \(I\times X\to X\) becomes a product of \(I\to e\) with \(X\) in \(M_\Sigma\), which is an isomorphism. So the projections are homotopisms, and both assertions follow.
\end{proof}

We say that a homotopy relation is a \emph{contractibility structure} if it is generated by a class of intervals whose objects are contractible for it. The class \(M_c\) of all contractible objects then determines the relation. This is the strongest of the four kinds of structures that he distinguishes on scans~24--32. The definition is that of \citet[4.2.9]{Malt2020}.

On scans~38--41 he considers arbitrary quotients and localizations of a category \(M\) that have the same objects as~\(M\). For an equivalence relation \(R\) on the arrows that is compatible with the composition let \(r(R)\) be the class of the arrows that become invertible in \(M/R\). For a strongly saturated class \(W\) of arrows let \(s(W)\) be the relation of having the same image in \(W^{-1}M\). In general \(M/R\) is not a localization of \(M\), and \(W^{-1}M\) is not a quotient. His examples are categories with one object, that is, monoids~\(G\). If \(R\) identifies all elements of \(G\), then \(r(R)=G\), but the group that one obtains if one inverts all elements need not be trivial. And the map from \(G\) to a localization need not be surjective. But if \(W\subset r(R)\) and \(R\subset s(W)\), then \(M/R\) and \(W^{-1}M\) are isomorphic. For then there are functors in both directions that are compatible with the functors from~\(M\). Their composites are the identities, because \(M\to M/R\) is surjective on arrows and because of the universal property of \(W^{-1}M\).

\begin{correction}\label{corr:vi4-co-intervals}
On scans~29--30 of cote~134-4, and again in the diagram on scan~42, Grothendieck states that for every class \(\Sigma\) of intervals the functor \(M\to M_\Sigma\) is a localization, so that the homotopy relations defined by intervals would be special cases of those defined by a class of homotopisms. This is not so if the intervals are not contractible.

Let \(\square_{\mathrm{cart}}\) be the category with finite products that is freely generated by an interval \(I\). Its objects are the powers \(I^n\) with \(n\ge0\), and a morphism \(I^m\to I^n\) is a family of \(n\) elements of the set \(\{x_1,\dots,x_m,0,1\}\), where \(x_j\) is the \(j\)-th projection and where \(0\) and \(1\) are the two constants. For \(\Sigma=\{I\}\) the homotopisms are the isomorphisms, so that the localization at the homotopisms is \(\square_{\mathrm{cart}}\) itself. But the two different points of \(I\) are homotopic.
\end{correction}

\begin{proof}
An elementary homotopy between two morphisms \(f,g\colon I^m\to I\) is an element \(t\) of \(\{x_0,x_1,\dots,x_m,0,1\}\), where \(x_0\) is the parameter. If \(t\ne x_0\), then \(f=g\). If \(t=x_0\), then \(f=0\) and \(g=1\), or conversely. So the homotopy relation identifies \(0\) with \(1\) and nothing else, and in the quotient category a morphism \(I^m\to I^n\) is a family of \(n\) elements of \(\{x_1,\dots,x_m,*\}\). It is the same thing as a pointed map from \(\{1,\dots,n,*\}\) to
\(\{1,\dots,m,*\}\). The isomorphisms are the permutations of the coordinates, and only an isomorphism of \(\square_{\mathrm{cart}}\) has such a class.
\end{proof}

The same example concerns a criterion on scan~46 of cote~134-4. For a class \(W\) of weak equivalences of \(M\) let \(\sim_W\) be the relation generated by the intervals \(I\) for which \(I\times X\to X\) belongs to \(W\) for all \(X\). Grothendieck asks whether it is the coarsest one among the homotopy relations whose homotopisms belong to \(W\). According to the criterion it is, if any two points of an object that become equal in \(W^{-1}M\) are equivalent for \(\sim_W\). For the class of the isomorphisms of \(\square_{\mathrm{cart}}\) this condition is satisfied, and \(\sim_W\) is equality, but the relation generated by \(I\), all of whose homotopisms are isomorphisms, is coarser. For presheaves the answer is
nevertheless positive in the most important case (Corollary~\ref{cor:vi4-co-widest}).

The object \(I\) of \(\square_{\mathrm{cart}}\) is not contractible: its identity is homotopic only to itself. We will meet this category again in Section~\ref{sec:vi4-co-contractors}.

For a homotopy relation defined by intervals, the contractible objects form a class \(M_c\). Can the contractibility of an object always be seen by means of intervals that are themselves contractible? On scan~31 he doubts the general assertion. The doubt is justified.

\begin{example}\label{ex:vi4-co-free}
Let \(T\) be the category with finite products that is freely generated by an interval \(I\), an object \(X\) with a point \(x_0\), and a morphism \(h\colon I\times X\to X\) such that
\[
  h(\delta_0,x)=x,\qquad h(\delta_1,x)=x_0.
\]
For the homotopy relation generated by \(I\) the object \(X\) is contractible. But every interval whose object is contractible has \(\delta_0=\delta_1\), and for the relation generated by these intervals, which is equality, \(X\) is not contractible.

The objects of \(T\) are the products \(I^m\times X^n\). None of the generating operations has values in \(I\), so a morphism \(I^m\times X^n\to I\) is a projection or a constant. As above it follows that the identity of \(I\) is homotopic only to itself, and that \(I\) is not contractible. For \(m\ge1\) the object \(I\) is a retract of \(I^m\times X^n\), which is therefore not contractible either. The points of \(X\) are the terms without variables that one can form from \(x_0\) with \(h\). They are all equal to
\(x_0\). So \(X^n\) has only one point.
\end{example}

On scan~32 Grothendieck looks for a natural retraction of the ordered set of the homotopy relations that are defined by intervals onto the subset of those that come from a contractibility structure. The first idea is to attach to such a relation the class of its contractible objects, and by Example~\ref{ex:vi4-co-free} this does not work. He leaves the question open. There is the following retraction.

\begin{proposition}\label{prop:vi4-co-retraction}
Let \(M\) be a category with finite products, and let \(\sim\) be a homotopy relation on \(M\) that is generated by intervals. Among the relations that are generated by contractibility structures and that are finer than \(\sim\) or equal to it, there is a coarsest one, \(\sim^{\mathrm c}\). The map that attaches \(\sim^{\mathrm c}\) to \(\sim\) respects the order, and \(\sim^{\mathrm c}\) equals \(\sim\) if and only if \(\sim\) is generated by a contractibility structure.
\end{proposition}

\begin{proof}
Let \(\sim^{\mathrm c}\) be the relation that is generated by all intervals that are contractible for some relation of the kind considered. It is finer than \(\sim\) or equal to it. Its generating intervals are contractible for one of the relations of which it is composed, hence also for the coarser relation \(\sim^{\mathrm c}\). So it is generated by intervals that are contractible for it, that is, by a contractibility structure. The other assertions are clear.
\end{proof}

In other words, the map is right adjoint to the inclusion of ordered sets. (If one demands that a contractibility structure is generated by a set of intervals, it is enough that \(M\) is small.)

\subsection*{Categories with a zero object}

\begin{correction}\label{corr:vi4-co-zero}
On scan~108 of cote~134-5 Grothendieck says that in a category with an object that is both initial and final any two maps are homotopic and any object is contractible, for every structure defined by intervals. The opposite is true. In such a category there is only one arrow from \(e\) to \(I\). So \(\delta_0=\delta_1\) for every interval, two morphisms are homotopic only if they are equal, and the contractible objects are the zero objects. This is what he had said on scan~46 of cote~134-4.
\end{correction}

For instance the usual homotopies of chain complexes are not defined by intervals in the present sense. We come back to this in Section~\ref{sec:vi4-co-complexes}.

\subsection*{Composition of homotopies}

The homotopy relation is generated by elementary homotopies, and one would like to compose them. Let \(I\) and \(J\) be intervals, and suppose that the amalgamated sum \(I\vee J\) of \(I\) and \(J\) along \(\delta_1^I\) and \(\delta_0^J\) exists and is preserved by the functors \(-\times X\). Then an \(I\)-homotopy from \(f\) to \(g\) and a \(J\)-homotopy from \(g\) to \(k\) define an \((I\vee J)\)-homotopy from \(f\) to \(k\). If one wants to stay within the aspheric intervals, one has to know that \(I\vee J\)
is aspheric if \(I\) and \(J\) are. For topoi this is clear. For \(\Cat\) he notes a difficulty on scan~16, because an object of a category \(C\), as a point of the topos \(\PSh(C)\), is in general not a closed subtopos. There is no difficulty:

\begin{proposition}\label{prop:vi4-co-free-product}
Let \(A\) and \(B\) be small categories and \(S\) a set with injective maps to \(\Ob(A)\) and to \(\Ob(B)\), and let \(C=A\amalg_SB\) be the amalgamated sum in \(\Cat\). Then \(|C|\) is the amalgamated sum of \(|A|\) and \(|B|\) along \(S\) in \(\cS\). In particular, if one identifies an object of an aspheric category with an object of another aspheric category, one obtains an aspheric category.
\end{proposition}

\begin{proof}
Every arrow of \(C\) that is not an identity is in exactly one way a composite of arrows that are not identities and that belong alternately to \(A\) and to \(B\). We call this its reduced word. For \(c\in\Ob(C)\) let \(A/c\) be the category of the pairs \((a,w)\) with \(a\in\Ob(A)\) and \(w\colon a\to c\) in \(C\), with the arrows of \(A\) as morphisms, and define \(B/c\) and the set \(S/c\) in the same way. The space \(|A|\) is the colimit of \(|A/c|\) over \(c\in C\), as in Proposition~\ref{prop:vi4-elements}(b), and
the same holds for \(B\), \(S\) and \(C\). So it is enough to show that for every \(c\) the space \(|A/c|\amalg_{S/c}|B/c|\) is contractible.

Write \(w\colon a\to c\) as \(w=w'\alpha\), where \(\alpha\colon a\to a'\) is an arrow of \(A\) and where the reduced word of \(w'\) does not begin with an arrow of \(A\). This is possible in exactly one way. If \(\gamma\colon a\to b\) is an arrow of \(A\) and \(w=v\gamma\), then \(w'=v'\). So \((a',w')\) is a final object of the connected component of \((a,w)\) in \(A/c\). Therefore \(|A/c|\) is the discrete set \(P_A\) of the pairs \((a',w')\) for which \(w'\) does not begin with an arrow of \(A\), and
similarly \(|B/c|=P_B\).

The amalgamated sum is the graph with the set of vertices \(P_A\amalg P_B\) and with an edge for each element \((s,w)\) of \(S/c\), between the classes of \((s,w)\) in \(P_A\) and in \(P_B\). If the reduced word of \(w\) begins with an arrow \(\alpha\) of \(A\), and \(w=w'\alpha\), then the edge joins the vertex \((s,w)\) of \(P_B\) to a vertex of \(P_A\) with a shorter word. For an arrow of \(B\) the situation is symmetric. If \(w\) is an identity, then \(c=s\), and the edge joins the vertices \((c,\id)\) of \(P_A\) and
of \(P_B\). So every vertex whose word is not an identity has exactly one edge to a vertex with a shorter word, and there is at most one further edge, between the two vertices with the word \(\id_c\). These exist if \(c\) is an object of \(A\), or of \(B\), respectively. The graph is a tree.
\end{proof}

For categories with one object this is the theorem that the classifying space of a free product of monoids is the wedge of the classifying spaces. For simplicial categories with a fixed set of objects see \cite[2.7]{DwyerKan1980Simplicial}. For amalgamated products of monoids along a common submonoid see \citet{GraySteinberg2024}, where earlier work of McDuff and of Fiedorowicz is discussed.
\section{Contractible objects and contractors}\label{sec:vi4-co-objects}

Let \(M\) be a category with finite products and \(\sim\) the homotopy relation generated by a class \(\Sigma\) of intervals. If \(X\) is an object for which \(\uHom(X,X)\) exists, then \(\uHom(X,X)\) is a monoid in \(M\) that operates on \(X\), and its points are the endomorphisms of \(X\). Contractibility can be read off from this monoid.

\begin{proposition}\label{prop:vi4-co-endomorphisms}
Suppose that \(\uHom(X,Y)\) exists for all objects \(X\) and \(Y\) of \(M\). For an object \(X\) with a point \(x\) the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(X\) is contractible.
\item In \(\uHom(X,X)\) the point \(\id_X\) is homotopic to the constant morphism with the value \(x\).
\item \(\uHom(X,X)\) is contractible.
\item \(\uHom(Y,X)\) is contractible for every object \(Y\).
\item For every object \(Y\) the morphism \(Y\to\uHom(X,Y)\) that attaches to \(y\) the constant morphism with the value \(y\) is a homotopism.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~34--35 and~56]{GrothCote134-4}. Compare \citet[Theorem~D]{RuizSolorzano2025}.}

\begin{proof}
Let \(c\) be the constant endomorphism with the value \(x\). By Lemma~\ref{lem:vi4-co-elementary}(d) conditions (i) and~(ii) say the same thing. Assume~(ii). The monoid \(\uHom(X,X)\) operates on \(\uHom(Y,X)\) by composition. The point \(\id_X\) operates as the identity, and \(c\) operates as the constant morphism whose value is the constant map \(Y\to X\) with the value \(x\). Since the two points are homotopic, so are these two morphisms, and (iv) holds. For \(Y=X\) this is~(iii). In a contractible object any two
points are homotopic, so (iii) implies~(ii). For \(Y=e\) condition~(iv) says that \(X\) is contractible.

The monoid operates also on \(\uHom(X,Y)\), by \(v\mapsto vu\), and \(c\) operates as the composite of the evaluation \(v\mapsto v(x)\) and of the morphism \(\kappa\colon Y\to\uHom(X,Y)\) in~(v). Assume~(ii). Then this composite is homotopic to the identity, and since the evaluation is a left inverse of \(\kappa\), it follows that \(\kappa\) is a homotopism. Conversely assume~(v) for \(Y=X\). The evaluation at \(x\) is a left inverse of the homotopism \(\kappa\colon X\to\uHom(X,X)\), so it is an inverse of \(\kappa\) up to
homotopy, and the endomorphism \(v\mapsto\kappa(v(x))\) of \(\uHom(X,X)\) is homotopic to the identity. At the point \(\id_X\) this says that \(c\sim\id_X\).
\end{proof}

He proves a little more (scan~35). Let \((I;e_0,e_1)\) be an interval whose two points are homotopic, and let \(h\colon I\times H\to H\) be a morphism for which \(e_0\) operates as the identity and \(e_1\) as an idempotent morphism \(p\) with the image \(H_0\). Then \(H\to H_0\) is a homotopism, because \(h\) shows that \(p\) is homotopic to the identity of~\(H\).

\subsection*{Contractors}

\begin{definition}\label{def:vi4-co-contractor}
A \emph{contractor} in \(M\) is an interval \(I\) with a morphism \(I\times I\to I\), \((t,x)\mapsto t\cdot x\), such that
\[
  \delta_1\cdot x=x,\qquad\delta_0\cdot x=\delta_0.
\]
\end{definition}

The multiplication is an elementary homotopy between the constant morphism with the value \(\delta_0\) and the identity. So \emph{a contractor is contractible if and only if its two points are homotopic}. (Grothendieck exchanges the roles of \(\delta_0\) and \(\delta_1\).) In particular the homotopy relation that is generated by a contractor is a contractibility structure. Maltsiniotis calls contractors \emph{segments multiplicatifs} \cite[1.5.9 and~4.2.12]{Malt2020}. Here are the examples that Grothendieck considers.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item In \(\Cat\) the ordered set \([1]\) with the minimum. An elementary \([1]\)-homotopy between two functors is a natural transformation.
\item In a topos the Lawvere object \(L\), which represents the functor \(X\mapsto\{\text{subobjects of }X\}\), with the intersection. The point \(1\) is the full subobject of \(e\) and \(0\) is the empty one. If \(I\) is a separating interval, that is, if \(\delta_0\) and \(\delta_1\) are disjoint, then the subobject \(\delta_1(e)\) of \(I\) defines a morphism of intervals \(I\to L\); see Lemma~\ref{lem:vi4-homotopy-lemma}(c). (It is in general not the only one, contrary to what he says on scan~34: every subobject of \(I\) that contains \(\delta_1(e)\) and is disjoint from \(\delta_0(e)\) defines one; see also \cite[Lemma~1.5.13]{Malt2020}.) So \(L\) is
contractible as soon as there is a separating interval whose points are homotopic.
\item The object \(\uHom(X,X)\) for an object \(X\) with a point \(x\), with the composition, with \(\delta_1=\id_X\), and with the constant morphism \(\delta_0\) of value \(x\). By Proposition~\ref{prop:vi4-co-endomorphisms} it is contractible if and only if \(X\) is.
\end{enumerate}

On scans~33--34 of cote~134-4 he notes that the homotopy structures that he knows are all generated by a single contractor. He doubts that the Lawvere object generates the structure whenever it is contractible.

\begin{proposition}\label{prop:vi4-co-lawvere}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the category of simplicial sets, with the homotopies defined by \(\Delta^1\), the Lawvere object \(L\) is contractible, but every morphism \(L\to\Delta^1\) is constant. So the homotopy relation generated by \(L\) is strictly finer than the usual one.
\item In the category of presheaves on the category of non-empty finite sets the Lawvere object \(L\) generates the same homotopy relation as the interval represented by the set \(\{0,1\}\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The interval \(\Delta^1\) is separating, so \(L\) is contractible. The vertices of \(L\) are the empty subobject \(0\) and the full subobject \(1\) of \(\Delta^0\). The subobject \(\{0\}\) of \(\Delta^1\) is an element of \(L([1])\) whose vertices are \(1\) and \(0\) in this order, and for the subobject \(\{1\}\) the vertices are \(0\) and \(1\). So \(L\) has edges from \(1\) to \(0\) and from \(0\) to \(1\). A morphism \(f\colon L\to\Delta^1\) is determined by its effect on vertices, and \(f(1)\le f(0)\le f(1)\). So \(f\) is
constant, and the two points of \(\Delta^1\) are not \(L\)-homotopic.

(b) Let \(J\) be the presheaf \(S\mapsto\Hom(S,\{0,1\})\). It is a separating interval, so there is a morphism of intervals \(J\to L\). In the other direction let \(K\) be a subobject of the presheaf represented by \(S\). The characteristic function of the set of all \(s\in S\) for which \(K\) contains the map \(\{*\}\to S\) with the value \(s\) is an element of \(J(S)\). This defines a morphism \(L\to J\) that sends \(1\) to \(1\) and \(0\) to \(0\). By Lemma~\ref{lem:vi4-co-elementary}(b) the two intervals generate the same relation.
\end{proof}

So the first doubt is justified. The statement that one contractor is always enough is also not true, not even for a strict test category. An example is given in Theorem~\ref{thm:vi4-co-no-functor}.
\section{Connected objects}\label{sec:vi4-co-components}

\subsection*{The canonical homotopy relation}

Let \(M\) be a category with finite products and \(\pi_0\colon M\to\mathrm{Sets}\) a functor that commutes with finite products. An object \(X\) is called \emph{connected} if \(\pi_0(X)\) has exactly one element. Following Grothendieck we call the homotopy relation generated by all intervals \(I\) with \(I\) connected the \emph{canonical} homotopy relation of \((M,\pi_0)\) \cite[scans~52--54 and~60--61]{GrothCote134-4}. Homotopic morphisms have the same image under \(\pi_0\).

In the cases of interest \(\pi_0\) is determined by \(M\). Suppose that sums exist in \(M\) and that they are disjoint and universal, and that every object is a sum of indecomposable ones. Then \(\pi_0(X)\) is the set of the indecomposable summands of \(X\), and \(\pi_0\) commutes with finite products if and only if \(e\) is connected and the product of two connected objects is connected. In this situation \(M\) is called \emph{totally \(0\)-connected}. Then the canonical homotopy relation is the coarsest one among
those that are defined by intervals and compatible with \(\pi_0\): if \(\delta_0\) and \(\delta_1\) have the same image in \(\pi_0(I)\), then they are points of a connected summand of \(I\).

\begin{proposition}\label{prop:vi4-co-points}
Suppose that every object of \(M\) is a sum of connected objects, that sums are disjoint and universal, that \(e\) is connected, and that every connected object has a point.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The product of two connected objects is connected.
\item For every object \(X\) the points of \(X\), up to homotopy for the canonical relation, are the elements of \(\pi_0(X)\).
\item If \(\uHom(X,Y)\) exists, then the homotopy classes of morphisms from \(X\) to \(Y\) are the elements of \(\pi_0(\uHom(X,Y))\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~57--58]{GrothCote134-4}; \citet[Theorem~1]{Lawvere2007}, where the category with the sets \(\pi_0(\uHom(X,Y))\) as sets of arrows is called the \emph{Hurewicz category}; \citet[Proposition~1.6]{Johnstone2011}. Compare also \citet[Theorems~A and~C]{RuizSolorzano2025}.}

\begin{proof}
(a) Let \(X\) and \(Y\) be connected. The product has a point. Every component of \(X\times Y\) has a point \((x,y)\), and \((x,y)\), \((x',y)\) and \((x',y')\) belong to the same component, because \(X\times\{y\}\) and \(\{x'\}\times Y\) are connected.

(b) Two points in the same component \(I\) of \(X\) are the points of an interval with \(I\) connected, so they are homotopic. (c) follows from (b) and from Lemma~\ref{lem:vi4-co-elementary}(d).
\end{proof}

\begin{corollary}\label{cor:vi4-co-connected}
Under the hypotheses of Proposition~\ref{prop:vi4-co-points} let \(X\) be an object for which \(\uHom(X,Y)\) exists for all \(Y\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(X\) is contractible for the canonical relation.
\item \(X\) has a point, and \(\uHom(X,X)\) is connected.
\item For every object \(Y\) the map \(\pi_0(Y)\to\pi_0(\uHom(X,Y))\) that is given by the constant morphisms is bijective.
\end{enumerate}
\end{corollary}
\sourcecredit{\citet[scans~10, 55 and~56]{GrothCote134-4}; \citet[Theorem~D]{RuizSolorzano2025}.}

\begin{proof}
By Proposition~\ref{prop:vi4-co-points}(c) the elements of \(\pi_0(\uHom(X,Y))\) are the homotopy classes of morphisms \(X\to Y\), and by~(b) those of \(\pi_0(Y)\) are the homotopy classes of morphisms \(e\to Y\). So (iii) says that \(X\to e\) becomes an isomorphism in the quotient category, which is~(i). Condition~(ii) says that there is a point \(x\) and that the identity of \(X\) is homotopic to the constant morphism with the value \(x\).
\end{proof}

For instance let \(W\) be a class of weak equivalences of \(\Cat\) that are bijective on connected components. If \(K\) is a small category such that the functor \(C\to\uHom(K,C)\) belongs to \(W\) for every small category \(C\), then \(K\) is contractible. This is the converse that he announces on scan~10 of cote~134-4. In~(ii) one has to require a point. On scan~56 he says that \(\uHom(Y,X)\) is connected for all \(Y\) if \(\uHom(X,X)\) is, and this is not so for the empty object \(X\), for which \(\uHom(X,X)\) is the final object and \(\uHom(e,X)\) is empty.

For \(M=\Cat\), with the usual connected components, two objects of a category belong to the same component if and only if they are joined by a chain of arrows. So the canonical homotopy relation is generated by the one interval \([1]\), and the homotopy classes of functors \(X\to Y\) are the connected components of the category of functors. Grothendieck remarks on the role of topological intuition in suggesting these rather unfamiliar categorical notions \cite[scan~58]{GrothCote134-4}. In
Section~\ref{sec:vi4-co-functors} we compare this quotient of \(\Cat\) with \(\Hot\).

\subsection*{Presheaves}

Let \(A\) be a small category that is connected. The category \(\PSh(A)\) has three natural homotopy relations. The first is generated by the intervals \((a;\delta_0,\delta_1)\) whose object is an object \(a\) of \(A\), the second by the intervals that are aspheric over \(e\), and the third by the connected intervals. The third is the canonical one if \(\PSh(A)\) is totally \(0\)-connected, that is, if the products \(a\times b\) are connected for \(a,b\in A\).

\begin{proposition}\label{prop:vi4-co-three}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(A\) is totally aspheric, then the first relation implies the second.
\item The second relation implies the third.
\item If every object of \(A\) has a point, then the third relation implies the first.
\item If \(A\) is totally aspheric, then the third relation implies the second.
\end{enumerate}
\end{proposition}
\sourcecredit{For (a), (b) and (c) see \citet[scans~62--63]{GrothCote134-4} and \citet[scans~32--33 and~38]{GrothCote134-6}.}

\begin{proof}
(a) If \(A\) is totally aspheric, the objects of \(A\) are aspheric over \(e\). (b) An interval that is aspheric over \(e\) has the components of \(e\), which is connected. (c) Let \(I\) be a connected presheaf with two points. An element \(\xi\in I(a)\) and a point \(p\) of \(a\) define a point \(\xi p\) of \(I\). Two points of the same \(a\) are homotopic for the first relation, and so are their images in \(I\). If \(\xi\) is the restriction of \(\xi'\in I(a')\) along \(a\to a'\), then \(\xi p\) is also a point of the form
\(\xi'p'\). Since \(I\) is connected, all points of the form \(\xi p\) are homotopic, and every point \(\delta\colon e\to I\) is of this form, for \(\xi=\delta|_a\).

(d) Let \(I\) be a connected presheaf with the points \(\delta_0\) and \(\delta_1\). We construct an interval \(J\) that is aspheric over \(e\) and a morphism \(J\to I\) that respects the points. If \(A\) is cofiltered, then \(|A/I|\) is a point by Theorem~\ref{thm:vi4-dichotomy}(b), and \(J=I\) has the property by \eqref{eq:vi4-product-formula}. Otherwise \(A\) is a strict test category by the same theorem, and \(L=L_A\) is an aspheric interval whose points \(0\) and \(1\) are disjoint. Let \(a\) be an object of \(A\). Since \(A/I\) is connected, its objects \((a,\delta_0|_a)\) and \((a,\delta_1|_a)\) are joined by a chain of arrows. We add \(a\to e\) at both ends and obtain a finite chain
\[
  e\longleftarrow a=V_1\ \text{---}\ V_2\ \text{---}\ \cdots\ \text{---}\ V_n=a\longrightarrow e
\]
of morphisms of presheaves over \(I\), in one direction or the other, where \(V_1,\dots,V_n\) are objects of \(A\) and where the two copies of \(e\) are mapped to \(I\) by \(\delta_0\) and \(\delta_1\). Let \(J\) be the presheaf obtained from the disjoint sum of the terms of the chain by attaching for every morphism \(u\colon V\to V'\) of the chain a copy of \(V\times L\), along the identity of \(V\times\{0\}=V\) and along \(u\colon V\times\{1\}=V\to V'\). The projections \(V\times L\to V\to I\) define \(J\to I\), and the two copies of \(e\) are the
points of \(J\). As \(0\) and \(1\) are disjoint, \(V\amalg V\to V\times L\) is a monomorphism. So by Proposition~\ref{prop:vi4-elements}(a) the space \(|A/J|\) is the corresponding amalgamated sum of the spaces \(|A/V|\) and \(|A/(V\times L)|\). These are points, so \(|A/J|\) has the homotopy type of a segment, and \(J\) is aspheric over \(e\) by \eqref{eq:vi4-product-formula}.
\end{proof}

So for a totally aspheric category \(A\) the homotopy relation defined by the aspheric intervals is the canonical one. It is determined by the category \(\PSh(A)\) alone. Grothendieck proves this under the additional hypothesis that every object of \(A\) has a point. In this case all three relations agree.

\begin{correction}\label{corr:vi4-co-vertical}
On scans~34--38 of cote~134-6 Grothendieck calls a topos \emph{vertical} if it is not empty and if its final object has only the two trivial subobjects. He says that a topos of the form \(\PSh(A)\) is vertical if and only if every object of \(A\) has a point, and deduces that a connected vertical category \(A\) is aspheric. This is not so. The topos \(\PSh(A)\) is vertical if and only if \(A\) is not empty and \(\Hom(a,b)\ne\varnothing\) for all \(a,b\in A\). A group \(G\), as a category with one object, has this property, but if
\(G\ne1\), then the only object of \(A\) has no point and \(|A|=BG\) is not contractible. (He mentions the classifying topos \(B_G\) in the same place, as an example of an arbitrary topos for which this can fail. But \(B_G\) is of the form \(\PSh(A)\).)

What is true, and what he uses, is this. If \(A\) is not empty and every object of \(A\) has a point, then \(\PSh(A)\) is vertical, and \(A\) is aspheric.
\end{correction}

\begin{proof}
A subobject of \(e\) is a sieve of \(A\). There are only the two trivial ones if and only if for all \(a\) and \(b\) the sieve generated by \(b\) contains \(a\). If every object has a point, then there is always an arrow \(a\to e\to b\). Moreover \(e\) is then a retract of an object \(a\), so \(|A|=|A/e|\) is a retract of the contractible space \(|A/a|\).
\end{proof}

\subsection*{Homotopic morphisms and homotopy types}

\begin{proposition}\label{prop:vi4-co-homotopic}
Let \(A\) be a totally aspheric small category. If two morphisms \(f,g\colon X\to Y\) of \(\PSh(A)\) are homotopic for the canonical relation, then \(|A/f|=|A/g|\) in \(\Hot\). In particular a presheaf that is contractible for the canonical relation is aspheric.
\end{proposition}

\begin{proof}
Let \(h\colon I\times X\to Y\) be an elementary homotopy, with \(I\) connected. Since \(|A/(I\times X)|\simeq|A/I|\times|A/X|\) by \eqref{eq:vi4-product-formula}, the maps induced by \(\delta_0\times X\) and \(\delta_1\times X\) are the products of \(|A/X|\) with two points of the space \(|A/I|\). This space is connected, so they are homotopic. If \(X\) is contractible, the identity of \(|A/X|\) is therefore homotopic to a map that factors through \(|A/e|=|A|\), which is a point by the proof of Theorem~\ref{thm:vi4-dichotomy}.
\end{proof}

An aspheric presheaf need not be contractible (scan~20). Let \(R\) be the simplicial set with the vertices \(0,1,2,\dots\) whose non-degenerate simplices of positive dimension are one edge from \(n\) to \(n+1\) for every \(n\). It is aspheric. The canonical relation of \(\PSh(\Delta)\) is generated by the intervals \(\Delta^k\) (Proposition~\ref{prop:vi4-co-three}). If there is an elementary \(\Delta^k\)-homotopy between two morphisms \(f,g\colon R\to R\), then \(f(n)\) and \(g(n)\) are joined by an edge of \(R\) for every \(n\), and \(|f(n)-g(n)|\le1\). So a morphism that is homotopic to the identity moves the vertices by a bounded amount, and the constant morphisms do not.

On scans~45--46 of cote~134-4 he asks whether the homotopy relation defined by the aspheric intervals is the largest among those that are defined by intervals and compatible with the weak equivalences.

\begin{corollary}\label{cor:vi4-co-widest}
Let \(A\) be a totally aspheric small category. Among the homotopy relations of \(\PSh(A)\) all of whose homotopisms are weak equivalences the canonical relation is the coarsest one.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:vi4-co-homotopic} the homotopisms of the canonical relation are weak equivalences. Let \(\sim\) be another such relation, generated by a class \(\Sigma\) of intervals, and let \(I\in\Sigma\). If \(\delta_0\) and \(\delta_1\) belong to different components of \(I\), then there is a morphism \(I\to e\amalg e\) that sends them to the two points. So the two points of \(e\amalg e\) are homotopic for \(\sim\). Two morphisms \(f,g\colon X\to Y\) define a morphism \((e\amalg e)\times X=X\amalg X\to Y\), so by Lemma~\ref{lem:vi4-co-elementary}(b) any two morphisms with the same source and
the same target are homotopic. Then \(e\amalg e\to e\) is a homotopism. But it is not a weak equivalence, because \(|A/(e\amalg e)|\) has two components. So \(\delta_0\) and \(\delta_1\) are always points of the same component of \(I\), and they are homotopic for the canonical relation.
\end{proof}

On scan~19 he asks whether it makes a difference if one admits only intervals with disjoint end points. It does not, as soon as there is one such interval. Let \(W\) be a class of weak equivalences of \(M\), and call an interval \(I\) aspheric over \(e\) if \(X\times I\to X\) belongs to \(W\) for every \(X\). Suppose that there is a separating interval \((J;0,1)\) that is aspheric over \(e\). For every interval \((I;\delta_0,\delta_1)\) that is aspheric over \(e\) the interval \(I\times J\) with the points \((\delta_0,0)\) and \((\delta_1,1)\) is also aspheric over \(e\). It is separating, because its two points can only coincide where those of \(J\) do. The projection \(I\times J\to I\) respects the points. So the separating intervals that are aspheric over \(e\) define the same homotopy relation as all intervals that are aspheric over \(e\).

On scan~55 he gives a general criterion for the equality of the two relations.

\begin{proposition}\label{prop:vi4-co-geometric}
Let \(M\) be a category in which every object is a sum of connected objects, sums are disjoint and universal, \(e\) is connected, and products of two connected objects are connected. Let \(W\) be a saturated class of arrows of \(M\). The homotopy relation that is generated by the intervals that are aspheric over \(e\) for \(W\) is the canonical one if and only if the following two conditions are satisfied.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Any two points of an object that is aspheric over \(e\) belong to the same component.
\item Any two points of a connected object \(I\) can be joined by a finite chain of points such that for any two consecutive ones there is a morphism \(J\to I\) from an object \(J\) that is aspheric over \(e\), and they are the images of two points of \(J\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scan~55]{GrothCote134-4}, with a stronger condition~(a).}

\begin{proof}
The functor \(\pi_0\) commutes with finite products. So two points of an object that are homotopic for the canonical relation belong to the same component, and two points of a component \(I_0\) are homotopic by means of the interval \(I_0\). Therefore~(a) says that the relation defined by the aspheric intervals is contained in the canonical one, and~(b) says, with Lemma~\ref{lem:vi4-co-elementary}(b), that it contains it.
\end{proof}

Instead of~(a) he requires that an object that is aspheric over \(e\) and has a point is connected. If every non-empty object has a point, this is the same condition. In general it is not necessary. Let \(M\) be the category of presheaves on \(\Delta\times\mathbf N\) of Proposition~\ref{prop:vi4-co-zero-connected}(c). For a presheaf \(F\) let \(F'\) be the union of the components that have a point, and let \(W\) be the class of the morphisms \(F\to G\) for which \(F'\to G'\) is a weak equivalence. If \(J\) is connected and has a point, then \((J\times F)'=J\times F'\). So the aspheric presheaves that have a point are aspheric over \(e\) for \(W\) as well, and (a) and~(b) are satisfied. But if \(K\) is a connected presheaf without points, then \(e\amalg K\) is aspheric over \(e\) for \(W\), it has a point, and it is not connected.

In a remark on scan~53 of cote~134-4 he says that a homotopy relation defined by intervals that is compatible with \(\pi_0\) should be compatible with the functors \(\Pi_n\) that attach to an object its homotopy type truncated in degree~\(n\) in the cases of geometric interest. For presheaves on a totally aspheric category this is the proposition. Total \(0\)-connectedness is not enough, as the following example shows.

\begin{example}\label{ex:vi4-co-graphs}
Let \(\Delta_{\le1}\) be the full subcategory of \(\Delta\) with the objects \([0]\) and \([1]\). Its presheaves are the \emph{reflexive graphs}. The homotopy type \(|\Delta_{\le1}/G|\) of a reflexive graph \(G\) is that of the graph in the usual sense: \(G\) is obtained from its set of vertices by attaching a copy of \([1]\) along \(\{0\}\amalg\{1\}\) for every edge that is not degenerate, so that Proposition~\ref{prop:vi4-elements}(a) applies.

Let \(S\) be the graph with one vertex and one loop \(\ell\), and let \(Y\) be the graph with two vertices \(y_0\) and \(y_1\), a loop \(m\) at \(y_0\), and an edge \(u\) from \(y_0\) to \(y_1\). Let \(f\colon S\to Y\) be the morphism with \(f(\ell)=m\), and \(g\colon S\to Y\) the constant morphism with the value \(y_1\). They are homotopic. The edges of \([1]\times S\) are the pairs of an edge of \([1]\) and an edge of \(S\), and one obtains an elementary homotopy from \(f\) to \(g\) by sending both edges from \((0,*)\) to
\((1,*)\) to \(u\). But \(f\) induces an equivalence of \(|S|\) with \(|Y|\), both of which are circles, and \(g\) does not. Here every non-empty object has a point, so that products of connected graphs are connected.
\end{example}

\begin{remark}\label{rem:vi4-co-component}
If \(M\) is not totally \(0\)-connected, he considers the intervals \(I\) such that for every connected object \(X\) the morphisms \(\delta_0\times X\) and \(\delta_1\times X\) have values in the same component of \(I\times X\). It is sufficient for this that \(\delta_0\) and \(\delta_1\) are points of a component \(I_0\) of \(I\) for which \(I_0\times X\) is connected for all connected \(X\), and he asks on scan~54 of cote~134-4 whether this is necessary. It is not, as one sees by taking \(\delta_0=\delta_1\). For
instance let \(K\) be the presheaf on \(\Delta_{\mathrm{inj}}\) that is obtained from the final presheaf by adding a vertex \(v\) and one edge from \(v\) to the vertex of \(e\). It is connected and has a point, but its product with the presheaf represented by \([0]\) consists of two vertices.
\end{remark}
\section{Connected products and aspheric products}\label{sec:vi4-co-topoi}

Grothendieck compares the condition that products of connected objects are connected with total asphericity. For a locally connected topological space both mean that the space is irreducible, and he writes on scan~37 of cote~134-4 that he suspects them to be equivalent for every topos. On scan~62 he asks a weaker question. Suppose that a topos is totally \(0\)-connected and modelizing. Is it then totally aspheric, and does every non-empty object have a point? The answer is no in every case.

\begin{proposition}\label{prop:vi4-co-zero-connected}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the category \(\PSh(\Delta_{\le1})\) of reflexive graphs every non-empty object has a point and products of connected objects are connected. But \([1]\times[1]\) has the homotopy type of \(S^1\vee S^1\), and \(\Delta_{\le1}\) is not totally aspheric.
\item The category \(\Delta\times\Delta_{\le1}\) is a test category. Every non-empty presheaf on it has a point and products of connected presheaves are connected. It is not totally aspheric.
\item Let \(\mathbf N\) be the ordered set of the natural numbers with the opposite order, as a category with one arrow \(n+1\to n\) for every \(n\). The category \(\Delta\times\mathbf N\) is a strict test category. There are non-empty presheaves on it that have no point.
\end{enumerate}
\end{proposition}
\sourcecredit{In other words the assertions on total asphericity in~(a) and~(b) say that the category \(A^{\op}\) can be sifted without being homotopy sifted; for these notions see \citet[Theorem~1.6]{AdamekRosicky2001} and \citet[Theorem~4.4 and Remark~4.5]{Rosicky2007}. The example in~(a) is in parts (e) and~(f) of that remark. The category \(\square\) of cubes has the properties in~(b), too. It is a test category and its objects have points, but the product of two intervals is not simply connected \cite[Remark~8.4.33]{Cisinski2006}.}

\begin{proof}
(a) Every object of \(\Delta_{\le1}\) has a point, and Proposition~\ref{prop:vi4-co-points}(a) applies. The graph \([1]\times[1]\) has four vertices. Its edges are the pairs of edges of \([1]\), and five of them are not degenerate. It is connected, so by Example~\ref{ex:vi4-co-graphs} it has the homotopy type of a wedge of two circles.

(b) The category \(\Delta_{\le1}\) has the final object \([0]\), so Proposition~\ref{prop:vi4-products-test}(a) shows that the product is a test category. The objects have points. For \(b=([0],[1])\) the category of elements of \(b\times b\) is the product of \(\Delta\) with that of the graph in~(a).

(c) In \(\mathbf N\) the product of \(m\) and \(n\) is their maximum. So \(\mathbf N\) is totally aspheric, and Proposition~\ref{prop:vi4-products-test}(a) applies again. A point of the presheaf represented by \(([0],1)\) would give an arrow from \(([0],0)\) to \(([0],1)\). There is none.
\end{proof}

For an ordered set \(A\) the two conditions are equivalent: if any two elements of \(A\) have a common lower bound, then the set of the common lower bounds of two elements has the same property, and is therefore contractible.

\subsection*{When is a topos with enough points modelizing?}

On scan~62 he proves that in a totally aspheric topos in which every non-empty object has a point the homotopy relations defined by aspheric and by connected intervals agree. Such a topos need not be modelizing, because one can take the topos of sets, and he suspects that this example is unique up to equivalence \cite[scan~63]{GrothCote134-4}. This is close to the truth, but there are others.

\begin{proposition}\label{prop:vi4-co-sufficient}
Let \(\mathcal A\) be a topos that is not empty, in which every object is a sum of connected objects and every non-empty object has a point. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Lawvere object \(L\) is connected.
\item There is a connected object with two different points.
\item \(L\) is contractible for the canonical homotopy relation.
\end{enumerate}
If they do not hold, then for every object \(X\) the points of \(X\) are in bijection with its connected components. An example, besides the topos of sets, is the topos of the sets \(X\) with an idempotent map \(p\colon X\to X\). It is totally aspheric.
\end{proposition}
\sourcecredit{\citet[Proposition~4]{Lawvere2007}; \citet[Propositions~4.1 and~4.5, Corollary~4.6]{Menni2014}, where the example is given; \citet[Theorem~E]{RuizSolorzano2025}.}

\begin{proof}
The object \(L\) has the two different points \(0\) and \(1\), so (iii)~\(\Rightarrow\)~(i)~\(\Rightarrow\)~(ii). Assume~(ii), and let \(x\ne y\) be points of the connected object \(X\). The subobject of \(e\) over which \(x\) and \(y\) agree is not \(e\). If it were not empty it would have a point, and it would be \(e\). So it is empty, and \((X;x,y)\) is a separating interval. By the examples in Section~\ref{sec:vi4-co-objects} the contractor \(L\) is contractible.

Every component has a point. So if (ii) does not hold, it has exactly one. The sets with an idempotent map are the presheaves on the category with one object and with the arrows \(1\) and \(p\), where \(pp=p\). This category is cofiltered, because \(p1=pp\). So it is totally aspheric and it is not a test category, by Theorem~\ref{thm:vi4-dichotomy}. The points of \(X\) are the fixed points of \(p\), and there are some if \(X\) is not empty.
\end{proof}

So a totally aspheric topos of the form \(\PSh(A)\) in which every non-empty object has a point is modelizing if and only if some connected object has two different points. In the terminology of Lawvere the topoi for which (i) holds are \emph{sufficiently cohesive}, and those in which the points of an object are in bijection with its components are \emph{quality types}.

For the topos of the sets with an operation of a monoid condition~(i) means that there are two non-empty right ideals that do not meet \cite[Theorem~2.31 and Remark~2.32]{HemelaerRogers2021}. If any two non-empty right ideals meet, then De~Morgan's law is valid in the topos, and conversely. Mielke has shown for every topos \(\mathcal E\) that De~Morgan's law is valid in \(\mathcal E\) if and only if in all topoi \(\mathcal E_{/X}\) the homotopies that are defined by intervals with a linear order are trivial \cite[Theorem~1.5]{Mielke1984}.
\section{The homotopy type of an object}\label{sec:vi4-co-type}

Let \(M\) be a category with finite products and a contractibility structure, that is, a homotopy relation that is generated by intervals whose objects are contractible. We suppose that it is generated by a \emph{set} of such intervals. Let \(M_c\) be the class of the contractible objects. The structure is called \emph{trivial} if homotopic morphisms are equal, or, what is the same, if every contractible object is a final object.

\begin{definition}\label{def:vi4-co-adapted}
A small full subcategory \(C\) of \(M\) is \emph{adapted} if its objects are contractible, if it contains \(e\) and with two objects their product, and if the intervals of \(M\) with object in \(C\) generate the homotopy relation. For an object \(X\) of \(M\) let \(C/X\) be the category of the pairs \((c,x)\) with \(c\in C\) and \(x\colon c\to X\).
\end{definition}

By Lemma~\ref{lem:vi4-co-elementary}(a) there are adapted categories, and two of them are always contained in a third one.

\begin{theorem}\label{thm:vi4-co-type}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(C\) be adapted. If \(f,g\colon X\to Y\) are homotopic, then they induce the same map \(|C/X|\to|C/Y|\) in \(\Hot\). If \(X\) is contractible, then \(|C/X|\) is a point. For all \(X\) and \(Y\) one has \(|C/(X\times Y)|\simeq|C/X|\times|C/Y|\).
\item If \(C\subset C'\) are adapted, then \(|C/X|\to|C'/X|\) is an equivalence for every \(X\).
\item If the structure is not trivial, then every adapted category \(C\) is a strict test category.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Proposition~2 on scan~62]{GrothCote134-5} and \citet[Proposition~4.3.12]{Malt2020}, in the language of asphericity structures, to which we return in Chapter~\ref{ch:vi4-asphericity}.}

\begin{proof}
For \(X\in M\) let \(X_C\) be the presheaf \(c\mapsto\Hom(c,X)\) on \(C\). Then \(C/X=C/X_C\), and \(X\mapsto X_C\) commutes with products. Since \(C\) has finite products, it is totally aspheric, and the last assertion of (a) is \eqref{eq:vi4-product-formula}.

Let \(J\) be an interval with object in \(C\) and \(h\colon J\times X\to Y\) an elementary homotopy. The functor \(C/(J\times X)\to C/X\) is aspheric, because its category over \((c,x)\) is \(C/(J\times c)\), which has a final object. The morphisms \(\delta_0\times X\) and \(\delta_1\times X\) are right inverses of the projection \(J\times X\to X\). So they induce the same map in \(\Hot\), and so do \(h(\delta_0,-)\) and \(h(\delta_1,-)\). It follows that \(X\mapsto|C/X|\) transforms homotopisms into isomorphisms of \(\Hot\). For \(X=e\)
the category \(C/e=C\) has a final object. This proves~(a).

(b) Let \(c'\) be an object of \(C'\). The category of the inclusion \(C\to C'\) over \(c'\) is \(C/c'\), and by (a) it is aspheric, since \(c'\) is contractible. The category of the functor \(C/X\to C'/X\) over \((c',x)\) is the same category \(C/c'\). So this functor is aspheric.

(c) There is an interval \((J;\delta_0,\delta_1)\) with \(J\in C\) and \(\delta_0\ne\delta_1\). If \(\delta_0k=\delta_1k\) for some \(k\colon c\to e\) with \(c\in C\), then \(\delta_0=\delta_1\), because \(c\) has a point. So Corollary~\ref{cor:vi4-strict-criterion} applies.
\end{proof}

We write \(\Pi_M(X)\), or \(\Pi(X)\), for the space \(|C/X|\), which by (b) does not depend on the choice of \(C\), and we call it the \emph{homotopy type} of the object \(X\) for the given contractibility structure. A morphism of \(M\) is a \emph{weak equivalence} if \(\Pi\) transforms it into an equivalence. The structure is \emph{modelizing} if \(\Pi\) induces an equivalence of the localization of \(M\) at these weak equivalences with \(\Hot\).

For instance let \(M=\Cat\), with the canonical homotopy relation. It is generated by \([1]\), which is contractible. The next theorem shows that \(\Pi(X)=|X|\).

\subsection*{Functors with contractible values}

Let \(A\) be a small category and \(i\colon A\to M\) a functor. For \(X\in M\) let \(i^*(X)\) be the presheaf \(a\mapsto\Hom(i(a),X)\) on \(A\).

\begin{theorem}\label{thm:vi4-co-functor}
Let \(M\) be a category with a contractibility structure and let \(A\) be a totally aspheric small category. Let \(i\colon A\to M\) be a functor whose values are contractible. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a set of contractible objects \(J\), with intervals that generate the homotopy relation, such that all presheaves \(i^*(J)\) are connected.
\item For every contractible object \(X\) the presheaf \(i^*(X)\) is aspheric.
\item For every \(X\in M\), and for every adapted category \(C\) that contains the objects \(i(a)\), the functor \(A/i^*(X)\to C/X\), \((a,x)\mapsto(i(a),x)\), is aspheric.
\end{enumerate}
If they hold, then \(|A/i^*(X)|\simeq\Pi_M(X)\), and a morphism of \(M\) is a weak equivalence if and only if \(i^*\) transforms it into one.
\end{theorem}
\sourcecredit{\citet[scans~48--49 and~91--93]{GrothCote134-4}, for \(M=\Cat\); \citet[Theorem~1 on scan~66 and Remark~3 on scan~69]{GrothCote134-5}; \citet[Proposition~4 on scans~33--34]{GrothCote134-6}, with condition~(i), if the objects of \(A\) have points. With ``aspheric'' instead of ``connected'' in~(i) the theorem is contained in \citet[Theorem~4.3.16]{Malt2020}. See also \citet[4.3.10--4.3.12]{Cisinski2006}.}

\begin{proof}
Assume~(i), and let \(X\) be contractible. The identity of \(X\) is joined to a constant morphism by a chain of elementary homotopies \(J\times X\to X\) with objects \(J\) as in~(i). The functor \(i^*\) commutes with products, so it transforms them into homotopies \(i^*(J)\times i^*(X)\to i^*(X)\) with respect to connected intervals. By Proposition~\ref{prop:vi4-co-homotopic} the presheaf \(i^*(X)\) is aspheric.

Assume~(ii), and let \(C\) be an adapted category that contains the \(i(a)\). Let \((c,x)\) be an object of \(C/X\). The category of \(A/i^*(X)\to C/X\) over \((c,x)\) is the category of the pairs \((a,i(a)\to c)\), that is, \(A/i^*(c)\), which is aspheric by~(ii). This is~(iii). Finally (iii) gives \(|A/i^*(X)|\simeq\Pi(X)\). For contractible \(X\) this space is a point, and (i) follows.
\end{proof}

This is Grothendieck's answer to the question, mentioned in Section~\ref{sec:vi4-test-functors}, which functors \(A\to M\) respect the homotopy types. Condition~(i) is easy to check. For example, let \(i\colon A\to\Cat\) be a functor such that the categories \(i(a)\) are contractible, for instance because they have a final object. If \(A\) is totally aspheric, one only has to know that the presheaf \(i^*([1])\) of the sieves of the categories \(i(a)\) is connected. For the inclusion of \(\Delta\) in \(\Cat\) this presheaf is
\(\Delta^1\), and we obtain \(\Pi(X)=|X|\) for every small category \(X\). In the category of topological spaces the homotopies defined by the unit interval form a contractibility structure. For the functor that attaches to \([n]\) the geometric simplex, \(i^*(X)\) is the singular complex of \(X\), and \(\Pi(X)\) is the usual homotopy type.

\subsection*{The homotopy type as a derived functor of \texorpdfstring{\(\pi_0\)}{pi0}}

On scan~60 of cote~134-4 he says that the functor \(M\to\Hot\) might be recoverable from \(\pi_0\) as its total left derived functor. He offers this only as a tentative analogy. With the theory of Quillen it is a precise statement. Let \(C\) be adapted. The functor \(\pi_0\) on \(\PSh(C)\) attaches to a presheaf \(F\) the colimit of the diagram of sets \(F\) over \(C^{\op}\), and \(|C/F|\) is the colimit of the same diagram in the category of spaces, by
Proposition~\ref{prop:vi4-elements}(a). In the projective model structure of the simplicial presheaves on \(C\) the functor \(\colim_{C^{\op}}\) is a left Quillen functor with values in simplicial sets, and its derived functor is the colimit in spaces. So \(F\mapsto|C/F|\) is the total left derived functor of \(\pi_0\), restricted to presheaves of sets.

One can say this without presheaves if \(M\) has sums that are disjoint and universal and if its contractible objects are connected. Let \(B_n(X)\) be the sum of the objects \(c_0\) over all chains \(c_0\to\dots\to c_n\to X\) with \(c_0,\dots,c_n\in C\). These objects form a simplicial object \(B_\bullet(X)\) over \(X\). For \(c\in C\) the simplicial set \(\Hom(c,B_\bullet(X))\) is the sum over the elements of \(\Hom(c,X)\) of nerves of categories with an initial object. In this sense \(B_\bullet(X)\) is a resolution of \(X\) by
sums of objects of \(C\). The simplicial set \(\pi_0(B_\bullet(X))\) is the nerve of \(C/X\), and
\[
  \Pi(X)=|\pi_0(B_\bullet(X))|.
\]

\subsection*{Objects over a base}

Let \(S\) be an object of \(M\) and \(M_{/S}\) the category of the objects over \(S\), and suppose that \(M\) has fiber products. On scans~109--110 of cote~134-5 Grothendieck asks for the structure that a contractibility structure on \(M\) induces on \(M_{/S}\), and expects that it corresponds to the idea of taking homotopy types fiber by fiber. The homotopies in \(M_{/S}\) are those that are defined by the intervals \(J\times S\) over \(S\).

\begin{proposition}\label{prop:vi4-co-relative}
Let \(M\) be a cartesian closed category with fiber products and with a contractibility structure, and let \(S\) be an object of \(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The intervals \(J\times S\), where \(J\) runs through the contractible intervals of \(M\), generate a contractibility structure on \(M_{/S}\).
\item Let \(X\) be an object over \(S\), and let \(\Gamma_S(X)\) be the object of its sections, which represents the functor \(T\mapsto\Hom_S(T\times S,X)\). Then \(\Pi_{M_{/S}}(X)\simeq\Pi_M(\Gamma_S(X))\).
\end{enumerate}
\end{proposition}
\sourcecredit{The homotopies in~(a) are the fiberwise homotopies of topology; see \cite[Chapter~5]{MaySigurdsson2006}.}

\begin{proof}
(a) The functor \(T\mapsto T\times S\) from \(M\) to \(M_{/S}\) commutes with finite products. So it transforms the homotopies that contract \(J\) into homotopies that contract \(J\times S\).

(b) The object \(\Gamma_S(X)\) exists: it is the fiber of \(\uHom(S,X)\to\uHom(S,S)\) over the point \(\id_S\). Let \(C\) be an adapted category of \(M\), and let \(i\colon C\to M_{/S}\) be the functor \(c\mapsto c\times S\). Its values are contractible, and
\[
  i^*(X)=\bigl(c\mapsto\Hom_S(c\times S,X)\bigr)=\Gamma_S(X)_C.
\]
For \(X=J\times S\) with \(J\in C\) this is the presheaf \(\uHom(S,J)_C\). By Proposition~\ref{prop:vi4-co-endomorphisms} the object \(\uHom(S,J)\) is contractible, so \(\uHom(S,J)_C\) is aspheric and in particular connected. Theorem~\ref{thm:vi4-co-functor} applies to \(i\) and gives \(\Pi_{M_{/S}}(X)\simeq|C/\Gamma_S(X)_C|=\Pi_M(\Gamma_S(X))\).
\end{proof}

So the induced structure exists, and it is a contractibility structure, but the homotopy type that it attaches to an object over \(S\) is the homotopy type of its sections. If one wants to have the homotopy types of the fibers, one has to consider \(\Pi_{M_{/T}}(X\times_ST)\) for all \(T\to S\). For \(M=\PSh(A)\) and \(S\in\PSh(A)\) the category \(M_{/S}\) is \(\PSh(A/S)\), and the weak equivalences of this category of presheaves are different ones: for them the homotopy type of \(X\) is \(|A/X|\), as if there were no base.
\section{Contractors as small categories}\label{sec:vi4-co-contractors}

In July 1983 Grothendieck returns to contractors, now as small categories \cite[scans~25--40]{GrothCote134-6}. For a small category \(A\) consider the homotopy relation on \(\PSh(A)\) that is generated by the intervals with object in \(A\), the first of the three relations of Proposition~\ref{prop:vi4-co-three}.

\begin{definition}\label{def:vi4-co-precontractor}
Let \(A\) be a non-empty small category. It is a \emph{precontractor} if every object of \(A\) is contractible in \(\PSh(A)\) for the homotopy relation generated by the intervals with object in \(A\). It is a \emph{contractor} if it is moreover totally aspheric.
\end{definition}
\sourcecredit{\citet[scans~26 and~29]{GrothCote134-6}; \citet[1.6.16]{Malt2005Book}.}

The objects of a precontractor have points, so \(\PSh(A)\) is totally \(0\)-connected by Proposition~\ref{prop:vi4-co-points}. Every adapted category in the sense of Definition~\ref{def:vi4-co-adapted} is a contractor. The category \(\Delta\) is a contractor. The order-preserving map \([1]\times[n]\to[n]\), \((t,j)\mapsto tj\), contracts \([n]\) to the point~\(0\). A precontractor need not be a contractor. An example is the category \(\Delta_{\le1}\) of Example~\ref{ex:vi4-co-graphs}. The same formula defines a morphism of graphs \([1]\times[1]\to[1]\), but \(\Delta_{\le1}\) is
not totally aspheric by Proposition~\ref{prop:vi4-co-zero-connected}.

We say that a category \(M\), with the canonical homotopy relation of Section~\ref{sec:vi4-co-components}, is a \emph{canonical modelizer} if this relation is a contractibility structure and if this structure is modelizing.

\begin{proposition}\label{prop:vi4-co-contractor}
Let \(A\) be a contractor that is not equivalent to the category with one arrow.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(A\) is a strict test category.
\item The canonical homotopy relation of \(\PSh(A)\) is the contractibility structure generated by the objects of \(A\), and \(\Pi(F)=|A/F|\) for every presheaf \(F\). So \(\PSh(A)\) is a canonical modelizer, and its weak equivalences are those of Chapter~\ref{ch:vi4-test-categories}.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~29--33 and~39]{GrothCote134-6}; \citet[1.6.18]{Malt2005Book}.}

\begin{proof}
If every object of \(A\) had only one point, then all intervals with object in \(A\) would have \(\delta_0=\delta_1\), homotopic morphisms would be equal, and every object of \(A\) would be a final object. So some object \(a\) has two points \(\delta_0\ne\delta_1\). Let \(b\) be any object of \(A\). No arrow \(k\) with target \(b\) equalizes the two arrows \(b\to e\rightrightarrows a\), because the source of \(k\) has a point. So (a) follows from Corollary~\ref{cor:vi4-strict-criterion}. By Proposition~\ref{prop:vi4-co-three} the canonical relation is generated by the
intervals with object in \(A\). We apply Theorem~\ref{thm:vi4-co-functor} to the inclusion \(i\colon A\to\PSh(A)\). Then \(i^*\) is the identity, and condition~(i) holds because the objects of \(A\) are connected. The structure is modelizing because \(A\) is a test category.
\end{proof}

\subsection*{Cubes with diagonals}

On scan~50 of cote~134-4 he formulates the idea that test categories might admit a characterization by a homotopy structure which is a contractibility structure and makes every object contractible. He expects such a structure to be unique. By the proposition such categories, if they are totally aspheric, are strict test categories. The converse is not true, and the counterexample is one of the usual categories of cubes.

A related question is on scans~113--114 of cote~134-5. Let \(M\) be the category of the models of an algebraic structure, and suppose that internal \(\Hom\)'s exist in all categories \(M_{/S}\), that sums are disjoint, that \(M\) is totally \(0\)-connected and that every non-empty object has a point. When is \(M\) a canonical modelizer? He asks whether a separating contractible interval suffices and proposes first to look for an example where it does not.

\begin{theorem}\label{thm:vi4-co-cubes}
Let \(\square_{\mathrm{cart}}\) be the category with finite products freely generated by an interval \(I\), as in Correction~\ref{corr:vi4-co-intervals}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\square_{\mathrm{cart}}\) is a strict test category, and each of its objects has a point.
\item Consider the canonical homotopy relation of \(\PSh(\square_{\mathrm{cart}})\). If \(J\) is a connected presheaf and \(f\colon J\to I\) is a morphism that is not constant, then \(f\) is homotopic only to itself. In particular \(I\) is not contractible.
\item Every morphism from a contractible presheaf to \(I\) is constant.
\item The Lawvere object is a separating contractible interval, but the canonical homotopy relation is not a contractibility structure.
\end{enumerate}
So \(\PSh(\square_{\mathrm{cart}})\) satisfies all the conditions of the question. It is a modelizer, since \(\square_{\mathrm{cart}}\) is a strict test category, but it is not a canonical modelizer.
\end{theorem}

\begin{proof}
(a) The category has finite products, and the two points of \(I\) are not equalized by any arrow. So Corollary~\ref{cor:vi4-strict-criterion} applies.

(b) By Proposition~\ref{prop:vi4-co-three} the canonical relation is generated by the intervals \((I^k;\delta,\delta')\). Let \(h\colon I^k\times J\to I\) be a homotopy with \(h(\delta,-)=f\). For an element \(j\in J(I^m)\) let \(h_j\colon I^k\times I^m\to I\) be the restriction of \(h\). It is one of the \(k\) coordinates \(t_1,\dots,t_k\) of the first factor, or one of the \(m\) coordinates of the second factor, or a constant. If \(j'=j\circ u\) for \(u\colon I^{m'}\to I^m\), then \(h_{j'}\) arises from \(h_j\) by substitution in the
coordinates of the second factor. So \(h_{j'}=t_r\) if and only if \(h_j=t_r\). As \(J\) is connected, either \(h_j=t_r\) for all \(j\), with the same \(r\), or \(h_j\) does not depend on the first factor for any \(j\). In the first case \(f=h(\delta,-)\) is constant. In the second case \(h(\delta',-)=f\). The identity of \(I\) is not constant.

(c) If \(J\) is contractible, then every morphism \(f\colon J\to I\) is homotopic to a constant one. So it is constant by~(b).

(d) The interval \(I\) is separating, and its points are homotopic for the canonical relation, because \(I\) is connected. So \(L\) is contractible (Section~\ref{sec:vi4-co-objects}). If the canonical relation were generated by contractible intervals, then there would be a chain of morphisms from contractible objects to \(I\) that joins the two points of \(I\). By~(c) there is none.
\end{proof}

So even the presheaves on a strict test category with finite products can form a modelizer in which the interval that one uses to define homotopies is rigid. That \(\square_{\mathrm{cart}}\) is a strict test category is well known; see \cite{BuchholtzMorehouse2017} for the many variants of categories of cubes.

\subsection*{A category of graphs that is a canonical modelizer}

In the other direction, \(\PSh(A)\) can be a canonical modelizer although \(A\) is not a test category. For a reflexive graph \(G\) let \(\mathrm{cosk}(G)\) be the simplicial set whose \(n\)-simplices are the morphisms to \(G\) from the graph \(T^n\) with the vertices \(0,\dots,n\) and with one edge from \(i\) to \(j\) for every \(i\le j\). So an \(n\)-simplex consists of vertices \(g_0,\dots,g_n\) of \(G\) and of an edge from \(g_i\) to \(g_j\) for every \(i<j\).

\begin{proposition}\label{prop:vi4-co-graphs}
The category of reflexive graphs, with its canonical homotopy relation, is a canonical modelizer, and \(\Pi(G)=|\mathrm{cosk}(G)|\).
\end{proposition}

\begin{proof}
The canonical relation is generated by the interval \([1]=T^1\), which is contractible as we have seen. The truncation \(T\) of simplicial sets, that is, the restriction from \(\Delta\) to \(\Delta_{\le1}\), commutes with products. So the homotopy \(\Delta^1\times\Delta^n\to\Delta^n\) shows that \(T^n=T(\Delta^n)\) is contractible. We apply Theorem~\ref{thm:vi4-co-functor} to the functor \(i\colon[n]\mapsto T^n\) on \(\Delta\). Here \(i^*=\mathrm{cosk}\), and this is the right adjoint of \(T\). The presheaf \(\mathrm{cosk}(T^1)=\Delta^1\) is
connected. So \(\Pi(G)=|\mathrm{cosk}(G)|\).

If \(P\) is an ordered set, then \(\mathrm{cosk}(T(N(P)))=N(P)\), because a map from \([n]\) to \(P\) is non-decreasing if it is so on every pair \(i<j\). Let \(P\) now be the ordered set of Proposition~\ref{prop:vi4-finite-subsets}, a weak test category. For a small category \(C\) let \(S(C)=P/i_P^*(C)\). Since \(P\) is an ordered set, so is \(S(C)\), and \(\varepsilon_C\colon S(C)\to C\) is a weak equivalence that is natural in \(C\), by Theorem~\ref{thm:vi4-weak-test}. Let \(\Phi(C)=T(N(S(C)))\). Then
\(\Pi(\Phi(C))=|S(C)|\simeq|C|\). So \(\Phi\) respects weak equivalences, and the composite \(\Pi\Phi\) is isomorphic to the localization functor \(\Cat\to\Hot\).

For a graph \(G\) let \(C_G=\Delta/\mathrm{cosk}(G)\). For every simplicial set \(K\) there is a natural weak equivalence \(N(\Delta/K)\to K\), the ``last vertex'' map \cite[Proposition~4.3.16]{Cisinski2006}. So we have natural weak equivalences of simplicial sets \(N(S(C_G))\to N(C_G)\to\mathrm{cosk}(G)\). By adjunction the composite defines a natural morphism \(\Phi(C_G)=T(N(S(C_G)))\to G\). Its image under \(\mathrm{cosk}\) is the composite itself, since \(S(C_G)\) is an ordered set. So it is a weak equivalence of graphs, and the functors induced by \(\Phi\) and by \(G\mapsto C_G\) are inverse to
each other.
\end{proof}

So on the category of reflexive graphs there are two natural notions of homotopy type. The homotopy type \(|\Delta_{\le1}/G|\) that comes from the topos is that of the graph as a one-dimensional complex. The homotopy type \(\Pi(G)\) that comes from contractible objects is that of its simplicial set of directed cliques. The vertices in an ordered list may repeat, and for each pair of positions \(i<j\) the choice of edge is part of the simplex. For undirected reflexive graphs model structures of the second kind are constructed in \cite{Minichiello2025}. That the graphs with these weak equivalences form a modelizer is also the case \(n=1\) of Theorem~\ref{thm:vi4-many-structures}.

\subsection*{Morphisms of contractors}

Let \(A\) and \(B\) be contractors. For a functor \(f\colon A\to B\) the restriction \(f^*\colon\PSh(B)\to\PSh(A)\) has the left adjoint \(f_!\) with \(f_!(a)=f(a)\). By Theorem~\ref{thm:vi4-co-functor}, applied to \(a\mapsto f(a)\in\PSh(B)\), the following conditions are equivalent: the presheaf \(f^*(b)\) is connected for every \(b\in B\); it is aspheric for every \(b\), that is, \(f\) is aspheric; \(f^*\) transforms contractible presheaves into contractible ones. Grothendieck then calls \(f\) a \emph{morphism of contractors}
\cite[scans~39--40]{GrothCote134-6}. A second possible notion would require that \(f_!\) too preserves contractible objects. He does not know whether this is the case for the functor \(\beta\) from \(\Delta\) to the category \(\widetilde\Delta\) of the non-empty finite sets \([n]\) and of all maps between them \cite[scan~41]{GrothCote134-6}. It is not.

\begin{counterexample}\label{ce:vi4-co-beta}
Let \(S^1=\Delta^1/\partial\Delta^1\), and let \(X\) be the simplicial set that is obtained from \(\Delta^1\times S^1\) by contracting \(\{1\}\times S^1\) to a point. Then \(X\) is contractible, but \(\beta_!(X)\) is not.
\end{counterexample}

\begin{proof}
The formula \((s,(t,y))\mapsto(\max(s,t),y)\) defines a homotopy \(\Delta^1\times X\to X\) from the identity to a constant map.

The simplicial set \(X\) has two vertices, \(v\) and \(*\). Its non-degenerate simplices of dimension \(\ge1\) are the loop \(\{0\}\times S^1\) at \(v\), two edges \(a\) and \(d\) from \(v\) to \(*\), namely \(a=\Delta^1\times\{\text{vertex}\}\) and the diagonal \(d\), and two triangles \(\sigma_1\) and \(\sigma_2\). The vertices of \(\sigma_1\) are \(v,v,*\) and those of \(\sigma_2\) are \(v,*,*\), and
\[
  \sigma_1|_{\{1,2\}}=a,\quad\sigma_1|_{\{0,2\}}=d,\qquad
  \sigma_2|_{\{0,1\}}=a,\quad\sigma_2|_{\{0,2\}}=d,
\]
while \(\sigma_2|_{\{1,2\}}\) is degenerate. Let \(K=\beta_!(X)\). It is built from the same cells: for a finite set \(R\) every element of \(K(R)\) is in exactly one way of the form \(\sigma\circ r\), where \(\sigma\) is a non-degenerate simplex of \(X\), of dimension \(n\), and \(r\colon R\to[n]\) is a surjective map.

The canonical homotopy relation of \(\PSh(\widetilde\Delta)\) is generated by the interval \(J\) that is represented by \(\{0,1\}\). Let \(h\colon J\times K\to K\) be a homotopy with \(h(0,-)=\id\). We show that \(h\) is the projection. Since \(J\) has an automorphism that exchanges its points, the identity of \(K\) is then homotopic only to itself, and \(K\) is not contractible. For \(j=1,2\) consider the restriction of \(h\) to \(J\times\sigma_j\). It is an element of \(K(\{0,1\}\times[2])\) whose restriction to \(\{0\}\times[2]\) is \(\sigma_j\). Since \(K\) has no non-degenerate elements of dimension greater
than \(2\), it is of the form \(\sigma_j\circ r_j\) with \(r_j(0,x)=x\). Let \(\varphi_j(x)=r_j(1,x)\). So \(\varphi_1\) and \(\varphi_2\) are maps from \([2]\) to itself, and we have to show that they are the identity.

The restrictions of \(h\) to \(J\times a\) that one obtains from \(\sigma_1\) and from \(\sigma_2\) agree. The first one is \(\sigma_1\circ r_1\) on \(\{0,1\}\times\{1,2\}\). If \(r_1\) took the value \(0\) there, then this element would have the non-degenerate part \(\sigma_1\), which cannot come from \(\sigma_2\). So \(\varphi_1\) maps \(\{1,2\}\) to itself, in the same way \(\varphi_2\) maps \(\{0,1\}\) to itself, and the two maps correspond to each other under the bijection \(1\mapsto0\), \(2\mapsto1\). The edge \(d\) gives that \(\varphi_1\) and \(\varphi_2\)
map \(\{0,2\}\) to itself and agree there. Therefore \(\varphi_1(2)=2\) and \(\varphi_2(0)=0\). By the edge \(a\) we get \(\varphi_1(1)=1\) and \(\varphi_2(1)=1\), and by the edge \(d\) we get \(\varphi_1(0)=0\) and \(\varphi_2(2)=2\).
\end{proof}
\section{Simplices without degeneracies}\label{sec:vi4-co-simplices}

Let \(\widetilde\Delta\) be the category of the sets \([n]=\{0,\dots,n\}\) with all maps, and let \(\Delta_{\mathrm{inj}}\) and \(\widetilde\Delta_{\mathrm{inj}}\) be the subcategories of \(\Delta\) and \(\widetilde\Delta\) with the injective maps. Grothendieck writes \(\Delta^f\) and \(\widetilde\Delta^f\). There is a commutative square of inclusions
\[
  \begin{tikzcd}
    \Delta\ar[r,"\beta"] & \widetilde\Delta\\
    \Delta_{\mathrm{inj}}\ar[u,"\alpha"]\ar[r,"\beta'"'] & \widetilde\Delta_{\mathrm{inj}}\ar[u,"\widetilde\alpha"']
  \end{tikzcd}
\]
On scans~41--43 of cote~134-6 he proves that \(\Delta_{\mathrm{inj}}\) is a weak test category, by showing that \(\alpha\) and \(\beta\) are aspheric. He expects that the same argument applies to \(\widetilde\Delta_{\mathrm{inj}}\), and that asphericity is the principal feature shared by the four functors. The first expectation is right, the second is right for three of the four functors.

\begin{proposition}\label{prop:vi4-co-simplices}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functors \(\alpha\), \(\beta\) and \(\widetilde\alpha\) are aspheric.
\item The categories \(\Delta_{\mathrm{inj}}\) and \(\widetilde\Delta_{\mathrm{inj}}\) are weak test categories. They are not local test categories.
\item The functor \(\beta'\) is a weak equivalence, but it is not aspheric. The category of \(\beta'\) over a set with \(n\) elements is the ordered set of the non-empty injective words in \(n\) letters. Its Euler characteristic is \(1+(-1)^{n-1}D_n\), where \(D_n\) is the number of permutations of \(n\) letters without fixed points.
\end{enumerate}
\end{proposition}
\sourcecredit{For \(\Delta_{\mathrm{inj}}\) see \citet[scans~41--43]{GrothCote134-6} and \citet[1.7.23--1.7.25]{Malt2005Book}; for the asphericity of \(\alpha\) also \citet[Lemma~6.5.3.7]{LurieHTT}.}

\begin{proof}
(a) The category of \(\beta\alpha\colon\Delta_{\mathrm{inj}}\to\widetilde\Delta\) over a set \(S\) has as objects the maps \(\sigma\colon[m]\to S\), and as arrows the increasing maps over \(S\). Choose \(s\in S\), and extend \(\sigma\) to \(\sigma^+\colon[m+1]\to S\) by \(\sigma^+(m+1)=s\). This is a functor of \(\sigma\), and there are natural transformations to it from the identity and from the constant functor with the value \(([0],s)\). So the category is aspheric. The same argument applies to \(\beta\), and to
\(\widetilde\alpha\), where one adds an element to the source. For \(\alpha\) and \(S=[n]\) one has to take \(s=n\).

(b) Let \(A\) be one of the two categories. In both cases \(A/[n]\) is the ordered set of the non-empty subsets of \([n]\). For a small category \(C\) with a final object \(\omega\) and a functor \(\varphi\colon A/[n]\to C\) let \(\varphi^+\colon A/[n+1]\to C\) be equal to \(\varphi\) on the subsets of \([n]\) and equal to \(\omega\) on the subsets that contain \(n+1\). As in the proof of Proposition~\ref{prop:vi4-simplices-test}(b) one sees that \(A/i_A^*(C)\) is aspheric. The category \(A/[0]\) has only one arrow, so it is not a weak test
category.

(c) The same argument, with the functor that adds an element, shows that \(\Delta_{\mathrm{inj}}\) and \(\widetilde\Delta_{\mathrm{inj}}\) are aspheric. So \(\beta'\) is a weak equivalence. Its category over \(S\) has as objects the injective maps \([m]\to S\), that is, the words without repetitions in the letters of \(S\), and there is an arrow from a word to another one if it is a subword, and then only one. The subwords of a word of length \(k\) form the ordered set of the faces of a simplex of dimension \(k-1\). So the ordered set is that of the cells of a
complex with \(n!/(n-k)!\) cells of dimension \(k-1\) for \(1\le k\le n\), and
\[
  \sum_{k=1}^n(-1)^{k-1}\frac{n!}{(n-k)!}=1-\sum_{k=0}^n(-1)^k\frac{n!}{(n-k)!}=1-(-1)^nD_n.
\]
For \(n\ge2\) we have \(D_n\ge1\), so this is not equal to \(1\).
\end{proof}

For \(n=2\) the words \(a\), \(b\), \(ab\) and \(ba\) form a circle. In general the ordered set of the injective words has the homotopy type of a wedge of \(D_n\) spheres of dimension \(n-1\). This is due to Farmer and to Björner and Wachs; for the history and for a recent proof that explains the number see \cite{Libman2023}.

On scan~43 he reduces the asphericity of \(\Delta_{\mathrm{inj}}\) to the computation of the cohomology of a semi-simplicial set by boundary operators, since he does not find a direct argument, and he suspects that he has missed an elementary proof (scan~41). The functor that adds a last vertex is such an argument. It was found by \citet[Lemma~1.7.24]{Malt2005Book}.
\section{The existence of test functors}\label{sec:vi4-co-test-functors}

\subsection*{The question}

Let \(M\) be a category with a contractibility structure, and let \(A\) be a strict test category. Is there a functor \(i\colon A\to M\) with contractible values that satisfies the equivalent conditions of Theorem~\ref{thm:vi4-co-functor}? We call such a functor \emph{aspheric}. If the structure of \(M\) is modelizing, then \(i^*\) induces an equivalence of the localizations, and \(i\) is a test functor. In cote~134-5 the values of a test functor are always aspheric, by definition (scans~45 and~59); here they are contractible. Grothendieck raises the question on scans~116--124 of cote~134-5. For the usual test categories \(\Delta\) and \(\square\) he expects a test functor to exist for most \(M\) with a modelizing contractibility structure, under mild extra hypotheses (scan~120), and he asks whether \(\Delta\) could then be replaced by any strict test category or contractor. This would strongly support his expectation that all strict test categories are equally good (scan~121).

The answer depends on a condition on \(M\) that he had met earlier. On scans~17--18 of cote~134-4 he calls an interval \emph{characteristic} if it generates all homotopies, and he writes that it is not clear to him whether one can expect such an interval in nearly every modelizer.

\begin{theorem}\label{thm:vi4-co-existence}
Let \(M\) be a category with a contractibility structure.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an aspheric functor \(\Delta\to M\) with contractible values if and only if the homotopy relation of \(M\) is generated by one interval \(I\) whose object is contractible. Then \([n]\mapsto I^n\) is such a functor.
\item Suppose that this is so and that \(M\) has small products. Then for every strict test category \(A\) there is an aspheric functor \(A\to M\) with contractible values.
\end{enumerate}
\end{theorem}

For the functor \([n]\mapsto I^n\) one identifies the \(n\) coordinates with the non-decreasing maps \(\theta\colon[n]\to[1]\) that are not constant. A map \(u\colon[m]\to[n]\) sends the family \((x_\eta)\) to the family \((y_\theta)\) with \(y_\theta=x_{\theta u}\), where \(x_\eta=\delta_0\) or \(\delta_1\) if \(\eta\) is one of the two constant maps. This cosimplicial object was used by Morel and Voevodsky \cite[p.~88]{MorelVoevodsky1999}.

\begin{proof}
Let \(i\colon\Delta\to M\) be an aspheric functor with contractible values. Let \(z\) be a point of \(i([0])\), let \(J=i([1])\), and let \(z_0\) and \(z_1\) be the images of \(z\) under the two maps \(i([0])\to J\). We show that the interval \((J;z_0,z_1)\) generates the homotopy relation. Let \(x\) and \(y\) be points of a contractible object \(c\). The simplicial set \(i^*(c)\) is aspheric, hence connected. The two constant morphisms \(i([0])\to c\) with the values \(x\) and \(y\) are vertices of \(i^*(c)\). So they are joined by a chain of edges, that is, of
morphisms \(J\to c\). By evaluation at \(z\) we obtain a chain of points of \(c\) from \(x\) to \(y\), and two consecutive points are the images of \(z_0\) and \(z_1\) in one order or the other. So \(x\) and \(y\) are homotopic for the relation generated by \(J\). By Lemma~\ref{lem:vi4-co-elementary}(b) this relation contains all homotopies with respect to intervals with contractible objects.

Conversely let \(I=(I;\delta_0,\delta_1)\) be an interval that generates the relation, with \(I\) contractible. Let \(A\) be a totally aspheric category and let \(E\) be a connected presheaf on \(A\) with two points \(0\) and \(1\) that are disjoint. For \(A=\Delta\) we take \(E=\Delta^1\). For a strict test category we take \(E=L_A\); it is connected because it is aspheric. For \(a\in A\) let
\[
  i(a)=I^{E(a)\setminus\{0,1\}}.
\]
We assume that these products exist in \(M\). In this way \(i(a)\) represents the functor
\[
  T\longmapsto\{\text{families }(x_\eta)_{\eta\in E(a)}\text{ of morphisms }T\to I\text{ with }x_0=\delta_0,\ x_1=\delta_1\},
\]
and since \(E(a)\) is contravariant in \(a\), \(i\) is a functor \(A\to M\): for \(u\colon a'\to a\) the morphism \(i(u)\) sends \((x_\eta)\) to \((x_{u^*\theta})_{\theta\in E(a)}\).

\emph{The values are contractible.} The identity of \(I\) is joined to a constant morphism by a finite chain of elementary homotopies \(h_1,\dots,h_N\colon I\times I\to I\). The morphisms \((t,(x_\eta))\mapsto(h_j(t,x_\eta))\) form such a chain for any power of \(I\).

\emph{The presheaf \(i^*(I)\) is connected.} For \(\eta\in E(a)\) let \(\mathrm{ev}_\eta\colon i(a)\to I\) be the morphism \((x_\eta)\mapsto x_\eta\). So \(\mathrm{ev}_0\) and \(\mathrm{ev}_1\) are the constant morphisms \(\delta_0\) and \(\delta_1\), and \(\mathrm{ev}_\theta\circ i(u)=\mathrm{ev}_{u^*\theta}\). Let \(g\in i^*(I)(a)\), that is, \(g\colon i(a)\to I\). For \(j=1,\dots,N\) consider the morphism of presheaves
\[
  a\times E\longrightarrow i^*(I),\qquad(u,\eta)\longmapsto h_j\circ(\mathrm{ev}_\eta,\,g\circ i(u))
\]
for \(u\colon b\to a\) and \(\eta\in E(b)\). It sends \((\id_a,0)\) and \((\id_a,1)\) to \(h_j(\delta_0,g)\) and \(h_j(\delta_1,g)\). The presheaf \(a\times E\) is connected because \(A\) is totally aspheric. So these two elements belong to the same component of \(i^*(I)\). For \(j=1,\dots,N\) they form a chain from \(g\) to the constant morphism with a value \(p\) that does not depend on \(a\) and \(g\). The constant morphisms with the value \(p\) form a point of the presheaf \(i^*(I)\), and \(A\) is connected. So \(i^*(I)\) is connected.

By Theorem~\ref{thm:vi4-co-functor} the functor \(i\) is aspheric. This proves the rest of (a), where the products are finite, and~(b).
\end{proof}

If the homotopy relation is generated by finitely many contractible intervals, then it is generated by one, their product. The hypothesis is satisfied for \(\Cat\) with \(I=[1]\), for topological spaces with the unit interval, for simplicial sets, for symmetric simplicial sets and for reflexive graphs. So for these categories \(M\) every strict test category has a test functor with values in \(M\), and his expectation is correct. If the sets \(E(a)\) are finite, one does not need infinite products. For \(M=\Cat\) and \(E=L_A\) one obtains the functor \(a\mapsto[1]^{S(a)}\), where \(S(a)\) is the set of the non-empty proper subobjects of \(a\).

\subsection*{A modelizer without test functors from \texorpdfstring{\(\Delta\)}{Delta}}

Let \(\Delta^{(\infty)}\) be the category of the sequences \(a=([n_0],[n_1],\dots)\) of objects of \(\Delta\) with \(n_k=0\) for almost all \(k\). A morphism is a sequence of morphisms of \(\Delta\). Let \(I_k\) be the object with \([1]\) in the \(k\)-th place and \([0]\) elsewhere. It is an interval of \(\PSh(\Delta^{(\infty)})\).

\begin{theorem}\label{thm:vi4-co-no-functor}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(\Delta^{(\infty)}\) is a contractor. So it is a strict test category, and \(\PSh(\Delta^{(\infty)})\) is a canonical modelizer.
\item Let \(J\) be a connected presheaf on \(\Delta^{(\infty)}\), and let \(x\) and \(y\) be points of \(J\). There is a \(k\) such that every morphism \(J\to I_k\) takes the same value at \(x\) and at \(y\). So the homotopy relation of \(\PSh(\Delta^{(\infty)})\) is not generated by an interval with a connected object. In particular there is no characteristic interval.
\item Let \(i\colon\Delta\to\PSh(\Delta^{(\infty)})\) be a functor whose values are non-empty and connected. Then \(i^*(I_k)\) is not connected for almost all \(k\). In particular \(i\) is not a test functor.
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(B=\Delta^{(\infty)}\). The sequence with \(n_k=0\) for all \(k\) is a final object, and every object has a point.

(a) Let \(a\) and \(b\) be objects of \(B\) whose components in the places \(\ge N\) are \([0]\). The category of elements of \(a\times b\) is the product of the categories \(\Delta/([m_k]\times[n_k])\) for \(k<N\) and of a category that is equivalent to \(B\) itself. So \(a\times b\) is aspheric. An object \(a\) is contractible: by \(N\) homotopies with respect to \(I_0,\dots,I_{N-1}\) one contracts one component after the other.

(b) Since \(J\) is connected and every object of \(B\) has a point, \(x\) and \(y\) are joined by a chain of morphisms \(b_1\to J,\dots,b_r\to J\) with \(b_j\in B\), such that consecutive ones have a common point. There is a \(k\) such that all the \(b_j\) have \([0]\) in the \(k\)-th place. A morphism \(b_j\to I_k\) is then constant, and for a morphism \(J\to I_k\) the constants agree along the chain. If the homotopy relation were generated by one interval \((J;x,y)\) with \(J\) connected, then the two different points of \(I_k\) would be joined by a chain of morphisms
from \(J\) to \(I_k\), and one of them would have different values at \(x\) and at \(y\). An aspheric interval is connected, so there is no characteristic one.

(c) Let \(z\) be a point of \(i([0])\), and \(z_0,z_1\) its images in \(J=i([1])\). Choose a chain from \(z_0\) to \(z_1\) as in~(b). For almost all \(k\) all objects of the chain have \([0]\) in the \(k\)-th place, and then \(g(z_0)=g(z_1)\) for every \(g\colon J\to I_k\). So the map \(\Hom(i([0]),I_k)\to\{0,1\}\) that attaches to a vertex \(v\) of \(i^*(I_k)\) its value \(v(z)\) is constant on the connected components of \(i^*(I_k)\). But the two constant morphisms \(i([0])\to I_k\) are vertices with different
values. So \(i^*(I_k)\) is not connected.
\end{proof}

Thus the answer to the question of scan~18 is no, the general expectation of scan~120 is not correct, and not all strict test categories are equally good. The multisimplicial sets with infinitely many directions cannot be tested by simplicial sets.

\subsection*{Perfect test functors}

Let \(i\colon\Delta\to M\) be a functor with values in a category with small colimits, and let \(i_!\colon\PSh(\Delta)\to M\) be the left adjoint of \(i^*\), which extends \(i\) to simplicial sets. Grothendieck calls a test functor \emph{perfect} if the morphism \(X\to i^*i_!(X)\) is a weak equivalence for every simplicial set \(X\) \cite[scan~120]{GrothCote134-5}. Then \(i_!\) too is compatible with homotopy types. The inclusion of \(\Delta\) in \(\Cat\) is not perfect, but by a theorem of Thomason its composite with the square of
barycentric subdivision is, and Grothendieck supposes that this remains so for many, or all, other test functors (scan~124). For categories of presheaves there is no difficulty at all. For \(\Cat\) see Counterexample~\ref{ce:vi4-co-subdivision}.

\begin{theorem}\label{thm:vi4-co-perfect}
Let \(B\) be a small category and \(i\colon\Delta\to\PSh(B)\) a functor such that all presheaves \(i([n])\) are aspheric.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that the two morphisms \(i([0])\rightrightarrows i([1])\) are disjoint, that is, that there is no element of \(i([0])\) on which they agree. Then \(i_!\) transforms monomorphisms into monomorphisms, and \(|B/i_!(X)|\simeq|X|\) for every simplicial set \(X\), functorially in \(X\).
\item The hypothesis of~\textup{(a)} is satisfied if there is a separating interval \(I\) of \(\PSh(B)\) such that the two points of \(i^*(I)\) belong to the same connected component.
\item Suppose either that there is a separating interval that is aspheric and that \(i^*(Y)\) is aspheric for every aspheric presheaf \(Y\) on \(B\), or that \(B\) is a contractor, not equivalent to the category with one arrow, and that \(i\) is an aspheric functor with contractible values. Then \(X\to i^*i_!(X)\) is a weak equivalence for every simplicial set \(X\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let \(b\in B\). For the cosimplicial set \(D^n=i([n])(b)\) the two maps \(D^0\rightrightarrows D^1\) do not agree on any element. As they have a common left inverse, their images are disjoint. For such a cosimplicial set the functor \(X\mapsto X\otimes_\Delta D\) from simplicial sets to sets preserves monomorphisms \cite[Section~2, Lemma~3.10]{MorelVoevodsky1999}, and \(i_!(X)(b)=X\otimes_\Delta D\). This proves the first assertion.

Consider the two functors \(X\mapsto|\Delta/X|\) and \(X\mapsto|B/i_!(X)|\) from simplicial sets to \(\cS\). Since the \(i([n])\) are aspheric, the first one can be written as \(\colim_{([n],x)\in\Delta/X}|B/i([n])|\), so there is a natural transformation from the first to the second. It is an equivalence for \(X=\Delta^n\). Both functors commute with sums and with unions of sequences of monomorphisms, and they transform amalgamated sums along monomorphisms into amalgamated sums. For the second one this follows from Proposition~\ref{prop:vi4-elements}(a),
because \(i_!\) commutes with colimits and preserves monomorphisms. A simplicial set is the union of its skeleta \(X^{(n)}\), and \(X^{(n)}\) is an amalgamated sum of \(X^{(n-1)}\) and of a sum of copies of \(\Delta^n\) along a sum of copies of \(\partial\Delta^n\). By induction on \(n\) the transformation is an equivalence for all \(X\) of dimension \(\le n\), and therefore for all \(X\).

(b) By hypothesis there is a chain \(u_0,\dots,u_N\) of morphisms \(i([0])\to I\), where \(u_0\) and \(u_N\) are the constant morphisms with the values \(\delta_0\) and \(\delta_1\), and where \(u_{j-1}\) and \(u_j\) are, in one order or the other, the composites of a morphism \(i([1])\to I\) with the two morphisms \(i([0])\rightrightarrows i([1])\). Let \(Z\subset i([0])\) be the subpresheaf on which these two morphisms agree. All the \(u_j\) agree on \(Z\). So \(\delta_0\) and \(\delta_1\) agree over \(Z\), and \(Z\) is empty.

(c) We first check that the hypothesis of~(b) is satisfied. In the first case let \(I\) be a separating interval that is aspheric; then \(i^*(I)\) is aspheric. In the second case let \(I\) be an object of \(B\) with two different points; it exists by the proof of Proposition~\ref{prop:vi4-co-contractor}. As every object of \(B\) has a point, two points of \(I\) that agree over some object of \(B\) are equal, so \(I\) is separating. Moreover \(i^*(I)\) is aspheric because \(i\) is.

Let \(C\) be a small full subcategory of \(\PSh(B)\) that contains \(B\) and the \(i([n])\), whose objects are aspheric in the first case and contractible in the second case, and which is adapted in the second case. For every presheaf \(Y\) on \(B\) the functors
\[
  B/Y\longrightarrow C/Y\longleftarrow\Delta/i^*(Y)
\]
are aspheric, because their categories over \((c,y)\) are \(B/c\) and \(\Delta/i^*(c)\). Let \(Y=i_!(X)\). We have to show that \(\Delta/X\to\Delta/i^*(Y)\) is a weak equivalence, or that its composite with the second functor, \(([n],x)\mapsto(i([n]),x)\), is one. By~(a) and~(b) the space \(|C/Y|\simeq|B/Y|\) is the colimit of the spaces \(|C/i([n])|\) over \(\Delta/X\), and each of these is a point, given by the final object \((i([n]),\id)\) of the category. So the map \(|\Delta/X|\to|C/Y|\) defined by these
final objects is an equivalence.
\end{proof}

A test category has a separating interval that is aspheric. So every test functor with aspheric values from \(\Delta\) to the presheaves on a test category, in particular on a contractor, is perfect, and no subdivision is needed. That this fails for \(\Cat\) is due to the bad properties of amalgamated sums of categories, which are the subject of the end of the next section.

On scan~122 he proposes to construct test functors by means of Quillen's theory: in a category \(\PSh(B)\) one considers a functor \(F\colon\Delta\to\PSh(B)\) that is a cofibrant object and for which \(F\to e\) is a trivial fibration. His suggestion is that at least these conditions should imply that \(F\) is a test functor. Such functors \(F\) exist for every test category \(B\), their values are aspheric, and \(F([0])\amalg F([0])\to F([1])\) is a monomorphism. So by~(a) the functor \(F_!\) is always
compatible with homotopy types. But by Theorem~\ref{thm:vi4-co-no-functor} the functor \(F^*\) need not be.

\subsection*{External \(\Hom\)'s}

There is another reason why Grothendieck looks for functors \(A\to M\) and not only for functors \(M\to\PSh(A)\) that respect homotopy types. They give ``external \(\Hom\)'s'' \cite[scans~118--119]{GrothCote134-5}. Let \(i\colon A\to M\) be a functor on a small category. For objects \(X\) and \(Y\) of \(M\) let \(\uHom_A(X,Y)\) be the presheaf \(a\mapsto\Hom(i(a)\times X,Y)\) on \(A\). Two elements \(h\in\Hom(i(a)\times X,Y)\) and \(k\in\Hom(i(a)\times Y,Z)\) have the composite \((t,x)\mapsto k(t,h(t,x))\). In this way \(M\) becomes a category that is enriched in \(\PSh(A)\) with its product. For \(A=\Delta\) these are the simplicial categories of \citet[Chapter~II]{Quillen1967}. If \(\uHom(X,Y)\) exists, then \(\uHom_A(X,Y)=i^*(\uHom(X,Y))\).

\begin{proposition}\label{prop:vi4-co-external}
Let \(M\), \(A\) and \(i\) satisfy the conditions of Theorem~\ref{thm:vi4-co-functor}, and suppose that the objects \(\uHom(X,Y)\) exist in \(M\). Then
\[
  |A/\uHom_A(X,Y)|\simeq\Pi_M(\uHom(X,Y)),
\]
and this is compatible with the composition. In particular these homotopy types do not depend on \(A\) and \(i\). The connected components of \(\uHom_A(X,Y)\) are the homotopy classes of morphisms from \(X\) to \(Y\).
\end{proposition}

\begin{proof}
The first assertion is Theorem~\ref{thm:vi4-co-functor} for the object \(\uHom(X,Y)\). The functor \(\Pi_M\) commutes with finite products by Theorem~\ref{thm:vi4-co-type}(a), and so does \(F\mapsto|A/F|\) because \(A\) is totally aspheric. This gives the compatibility with the composition. Let \(C\) be an adapted category, and let \(Z\) be an object of \(M\). As the objects of \(C\) have points, every object of \(C/Z\) belongs to the component of an object \((e,z)\). If two points of \(Z\) are homotopic, they are joined by a chain of morphisms from intervals with object in \(C\), so they belong to the same component of \(C/Z\). The converse is true because any two points of an object of \(C\) are homotopic. So \(\pi_0(\Pi_M(Z))\) is the set of the homotopy classes of points of \(Z\). For \(Z=\uHom(X,Y)\) these are the homotopy classes of morphisms \(X\to Y\) by Lemma~\ref{lem:vi4-co-elementary}(d).
\end{proof}

He would like the global sections of \(\uHom_A(X,Y)\) to be the morphisms from \(X\) to \(Y\). This is so if \(A\) has a final object whose image under \(i\) is the final object of \(M\).
\section{Functors up to natural transformations}\label{sec:vi4-co-functors}

\subsection*{A calculus of fractions}

For small categories \(X\) and \(Y\) let \([X,Y]\) be the set of the connected components of the category of functors from \(X\) to \(Y\). So two functors have the same class if they are joined by a finite chain of natural transformations, in either direction. By Section~\ref{sec:vi4-co-components} this is the canonical homotopy relation of \(\Cat\). Let \([\Cat]\) be the category of the small categories with the sets \([X,Y]\) as sets of arrows. Whether a functor is a weak equivalence depends only on its class. Let \(W\) also denote the set of the classes of weak equivalences. We have functors
\begin{equation}\label{eq:vi4-co-cat}
  \Cat\longrightarrow[\Cat]\longrightarrow\Hot=W^{-1}[\Cat].
\end{equation}

On scan~59 of cote~134-4 Grothendieck proposes to construct \(\Hot\) from \eqref{eq:vi4-co-cat} by a calculus of right fractions, perhaps also of left fractions. He hopes thereby to prove strong saturation directly, independently of Quillen's theory of closed model categories.

We recall the terms. The set \(W\) admits a \emph{calculus of left fractions} if it contains the identities and is closed under composition, if every pair of arrows \(X'\xleftarrow{s}X\xrightarrow{f}Y\) with \(s\in W\) can be completed to a commutative square \(f's=s'f\) with \(s'\in W\), and if the following holds: if \(fs=gs\) for \(f,g\colon X\rightrightarrows Y\) and \(s\in W\), then there is \(t\in W\) with \(tf=tg\). In this case the arrows \(X\to Y\) of \(W^{-1}[\Cat]\) are the fractions \(s^{-1}f\) with \(X\xrightarrow{f}Y'\xleftarrow{s}Y\) and \(s\in W\), and two arrows \(f\) and
\(g\) become equal if and only if \(tf=tg\) for some \(t\in W\) \cite[Section~4.27]{StacksProject}. For right fractions one reverses the arrows.

The proof uses a construction that will occur again. For functors \(X'\xleftarrow{s}X\xrightarrow{f}Y\) let \(X'\vee_XY\) be the category whose set of objects is \(\Ob(X')\amalg\Ob(X)\amalg\Ob(Y)\), which contains \(X'\), \(X\) and \(Y\) as full subcategories, and in which an arrow from \(x\in X\) to \(x'\in X'\) is an arrow \(s(x)\to x'\) of \(X'\), an arrow from \(x\) to \(y\in Y\) is an arrow \(f(x)\to y\) of \(Y\), and there are no other arrows between the three parts. It has a functor to the ordered set
\(\{x'\leftarrow x\to y\}\). The categories over \(x\), \(x'\) and \(y\) have the homotopy types of \(X\), \(X'\) and \(Y\), since the category over \(x'\) is retracted to \(X'\) by the functor \(s\), and similarly for \(y\). So by Proposition~\ref{prop:vi4-elements}(b)
\begin{equation}\label{eq:vi4-co-cograph}
  |X'\vee_XY|\simeq|X'|\amalg_{|X|}|Y|.
\end{equation}
This is a case of a theorem of Thomason \cite{Thomason1979}. Moreover the inclusion of \(X\) has natural transformations \(x\to s(x)\) and \(x\to f(x)\) to the functors \(X\to X'\subset X'\vee_XY\) and \(X\to Y\subset X'\vee_XY\). So these two functors have the same class.

\begin{theorem}\label{thm:vi4-co-fractions}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In \([\Cat]\) the weak equivalences admit a calculus of left fractions. So for small categories \(X\) and \(Y\)
\[
  \Hom_{\Hot}(X,Y)=\colim_{(Y\to Y')\in W}[X,Y'].
\]
\item They do not admit a calculus of right fractions. There are a small category \(Y\) and two functors \(f,g\colon\mathbf N\to Y\) on the discrete category with the objects \(0,1,2,\dots\) that become equal in \(\Hot\), but for which there is no weak equivalence \(t\colon X\to\mathbf N\) such that \(ft\) and \(gt\) have the same class in \([X,Y]\).
\end{enumerate}
\end{theorem}
\sourcecredit{For the fibrant objects of a model category, and for the homotopy relation that one has there, a theorem of this kind is due to K.~S.~Brown; see \citet[1.6]{Cisinski2010D}.}

\begin{proof}
(a) If \(s\in W\), then \(Y\to X'\vee_XY\) is in \(W\). So the first condition is satisfied, with \(Y'=X'\vee_XY\).

For the second one let \(s\colon X'\to X\) be a weak equivalence and \(f,g\colon X\to Y\) functors such that \(fs\) and \(gs\) have the same class. So there are a finite ordered set \(Z\) whose graph is a chain with two different ends \(p\) and \(q\), and a functor \(H\colon X'\times Z\to Y\) with \(H(-,p)=fs\) and \(H(-,q)=gs\); if \(fs=gs\), one can take \(Z=[1]\). Let
\[
  P=(X\times\{p,q\})\vee_{X'\times\{p,q\}}(X'\times Z).
\]
Let \(u\colon P\to X\times Z\) be the functor that is given by the inclusion of \(X\times\{p,q\}\) and by \(s\times Z\), and that is \(s\times\{p,q\}\) on the middle part \(X'\times\{p,q\}\) of \(P\). Let \(v\colon P\to Y\) be the functor given by \((f,g)\) on \(X\times\{p,q\}\), by \(H\) on \(X'\times Z\), and by \((fs,gs)\) on the middle part. By \eqref{eq:vi4-co-cograph} the inclusion \(X'\times Z\to P\) arises from \(s\times\{p,q\}\) by cobase change, so it is a weak equivalence. Its composite with \(u\) is \(s\times Z\), which is a weak equivalence too. So \(u\) belongs to \(W\). Let
\[
  Y'=(X\times Z)\vee_PY,\qquad t\colon Y\to Y'.
\]
Then \(t\in W\). In \([X,Y']\) the functor \(tf=tv(-,p)\) has the same class as \(x\mapsto u(x,p)=(x,p)\in X\times Z\), this one has the same class as \(x\mapsto(x,q)\), because \(Z\) is a chain, and this one has the same class as \(tg\).

(b) Let \(Y\) be the infinite ordered set
\[
  y_0<y_1>y_2<y_3>y_4<\cdots
\]
It is aspheric. Let \(f(n)=y_0\) and \(g(n)=y_n\). In \(\Hot\) they are equal because \(Y\to e\) is a weak equivalence. Suppose that \(t\colon X\to\mathbf N\) is a weak equivalence such that \(ft\) and \(gt\) are joined by a chain of \(N\) natural transformations. There is an object \(x\) of \(X\) with \(t(x)=N+1\), because \(t\) is surjective on connected components. The chain gives a sequence of \(N+1\) elements of \(Y\) from \(y_0\) to \(y_{N+1}\) in which consecutive ones are comparable. This is impossible.
\end{proof}

If one restricts \(X\) to finite ordered sets, the obstruction in~(b) disappears. For a finite ordered set \(X\) let \(\mathrm{sd}(X)\) be the set of its non-empty chains, ordered by inclusion, with the map \(\mathrm{sd}(X)\to X\) that sends a chain to its largest element. Then every morphism from \(X\) to \(Y\) in \(\Hot\) is represented by a functor \(\mathrm{sd}^n(X)\to Y\) for some \(n\). Indeed the simplicial set \(\mathrm{Ex}^\infty N(Y)\) is a Kan complex by a theorem of Kan \cite[Proposition~2.1.39]{Cisinski2006}, and it is weakly equivalent to \(N(Y)\). So the morphism is represented by a morphism \(N(X)\to\mathrm{Ex}^\infty N(Y)\). As \(X\) is finite, it has values in some \(\mathrm{Ex}^nN(Y)\), and it corresponds to a morphism from the \(n\)-th subdivision of \(N(X)\), which is the nerve of
\(\mathrm{sd}^n(X)\), to \(N(Y)\).

\subsection*{Weak equivalences are strongly saturated}

Grothendieck defines weak equivalences by means of cohomology: a functor \(f\colon X\to Y\) belongs to \(W\) if it induces an equivalence of the fundamental groupoids and isomorphisms \(H^n(Y,F)\to H^n(X,f^*F)\) for all \(n\ge0\) and all local systems of abelian groups \(F\) on \(Y\). The question is whether every functor that becomes invertible in \(\Hot\) belongs to \(W\).

\begin{corollary}\label{cor:vi4-co-saturated}
A functor that becomes invertible in \(\Hot\) is a weak equivalence. This follows from the calculus of left fractions and from the cohomological definition.
\end{corollary}

\begin{proof}
Let \(f\colon X\to Y\) be invertible in \(\Hot\), and write the inverse as \(s^{-1}g\) with \(g\colon Y\to X'\) and \(s\colon X\to X'\) in \(W\). Then \(gf\) and \(s\) become equal in \(\Hot\), so \(tgf=ts\) in \([\Cat]\) for some \(t\in W\). We replace \(g\) by \(tg\) and have \(gf\in W\). Now \(g\) is invertible in \(\Hot\) too, and in the same way there is a functor \(h\) with \(hg\in W\).

So let \(X\xrightarrow{f}Y\xrightarrow{g}Z\xrightarrow{h}T\) be functors with \(gf\in W\) and \(hg\in W\). For the fundamental groupoids it follows first that \(g\) induces an equivalence, and then that \(f\) and \(h\) do. Hence every local system on \(Y\) is of the form \(g^*F\) with \(F=h^*F'\). The map \(H^n(Z,F)\to H^n(Y,g^*F)\) is injective, because its composite with \(f^*\) is bijective, and it is surjective, because its composite with \(h^*\colon H^n(T,F')\to H^n(Z,F)\) is bijective. So \(g^*\) is bijective in cohomology, and \(f^*\) is bijective as well. Therefore \(f\in W\).
\end{proof}

This is the direct proof that he had hoped for. For other classes of weak equivalences see Chapter~\ref{ch:vi4-localizers}.

\subsection*{Amalgamated sums along a sieve}

After reading Thomason's paper on the closed model structure of \(\Cat\) Grothendieck discusses, on scan~105 of cote~134-5, the inclusions \(Y\to X\) for which amalgamated sums \(X\amalg_YZ\) in \(\Cat\) respect weak equivalences. Let \(Y\) be a sieve of \(X\), that is, a full subcategory such that the source of every arrow with target in \(Y\) belongs to \(Y\). For an object \(v\) of \(X\) that is not in \(Y\) let \(Y/v\) be the category of the arrows \(y\to v\) with \(y\in Y\). The inclusion is a \emph{Dwyer map} if each of the categories
\(Y/v\) is either empty or has a final object. Then for every functor \(Y\to Z\) the category \(X\amalg_YZ\) has the homotopy type of the amalgamated sum of the homotopy types \cite[Proposition~4.3]{Thomason1980}. The same is true for the retracts of Dwyer maps, which need not be Dwyer maps \cite{Cisinski1999Dwyer}. Heggie considers the Dwyer maps under the name of \emph{strong coideals} and shows that every functor becomes isomorphic to such an inclusion in \(\Hot\) \cite[Definition~3.5 and Section~6]{Heggie1992}. For such inclusions, and for some others, the amalgamated sum is even the one in the \(\infty\)-category of \(\infty\)-categories \cite[Example~3.5 and Theorem~1.6 in its general form, pp.~2179--2180]{HORR2024Dwyer}. Grothendieck suspects that it is sufficient that each \(Y/v\) is either empty or aspheric.

\begin{theorem}\label{thm:vi4-co-sieve}
Let \(Y\) be a sieve of the small category \(X\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that for every object \(v\) of \(X\) that is not in \(Y\) the connected components of \(Y/v\) are filtered categories. Then
\begin{equation}\label{eq:vi4-co-pushout}
  |X|\amalg_{|Y|}|Z|\longrightarrow|X\amalg_YZ|
\end{equation}
is an equivalence for every small category \(Z\) and every functor \(Y\to Z\).
\item Suppose that \(Y\) is an ordered set and that \(X\) is obtained from \(Y\) by adding one object \(v\) and arrows from objects of \(Y\) to \(v\). If \eqref{eq:vi4-co-pushout} is an equivalence for all functors \(Y\to Z\), then the connected components of the ordered set \(Y/v\) are directed.
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(V\) be the full subcategory of \(X\) with the objects that are not in \(Y\). We first show that
\begin{equation}\label{eq:vi4-co-collage}
  |X|\simeq|Y|\amalg_{\beta(X)}|V|,\qquad\beta(X)=\colim_{v\in V}|Y/v|.
\end{equation}
In the category of presheaves of spaces on \(X\) let \(U\) be the presheaf that is a point on \(Y\) and empty on \(V\), and let \(F\) be the left Kan extension to \(X\) of the final presheaf of \(V\). So \(F(x)=|x\backslash V|\), where \(x\backslash V\) is the category of the arrows \(x\to v\) with \(v\in V\). For \(x\in V\) this is a point. The final presheaf is the amalgamated sum of \(U\) and \(F\) along \(U\times F\), as one checks at each object. The colimits over \(X^{\op}\) of the four presheaves are \(|X|\), \(|Y|\), \(|V|\) and the colimit of
\(|y\backslash V|\) over \(y\in Y^{\op}\). The last one is the colimit of the sets \(\Hom(y,v)\) over \(Y^{\op}\times V\), which by Proposition~\ref{prop:vi4-elements}(a) is equal to \(\beta(X)\).

Let \(f\colon Y\to Z\) be a functor and \(P=X\amalg_YZ\). The category \(P\) contains \(Z\) as a sieve and \(V\) as the complementary full subcategory, and
\begin{equation}\label{eq:vi4-co-homs}
  \Hom_P(z,v)=\colim_{(y\to v)\in Y/v}\Hom_Z(z,f(y))
\end{equation}
for \(z\in Z\) and \(v\in V\), where the colimit is taken in the category of sets. Indeed this formula defines a category, and it has the universal property. By \eqref{eq:vi4-co-collage} for \(X\) and for \(P\) the map \eqref{eq:vi4-co-pushout} is
\begin{equation}\label{eq:vi4-co-compare}
  |Z|\amalg_{\beta(X)}|V|\longrightarrow|Z|\amalg_{\beta(P)}|V|,\qquad\beta(X)=\colim_{v\in V}|Y/v|\to\beta(P)=\colim_{v\in V}|Z/v|.
\end{equation}

(a) A filtered colimit of sets is also their colimit in \(\cS\). So if the components of \(Y/v\) are filtered, then \eqref{eq:vi4-co-homs} is a colimit in \(\cS\), and
\[
  |Z/v|=\colim_{z\in Z^{\op}}\Hom_P(z,v)=\colim_{(y\to v)\in Y/v}\ \colim_{z\in Z^{\op}}\Hom_Z(z,f(y))=\colim_{(y\to v)\in Y/v}|Z/f(y)|=|Y/v|,
\]
because \(Z/f(y)\) has a final object.

(b) Let \(G\) be a functor from \(Y\) to sets. Let \(Z\) be the category obtained from \(Y\) by adding an object \(w\) with \(\Hom(w,w)=\{\id\}\), \(\Hom(w,y)=G(y)\) and \(\Hom(y,w)=\varnothing\) for \(y\in Y\). Here \(V=\{v\}\). The two amalgamated sums in \eqref{eq:vi4-co-compare} are the cofibers of maps from \(|Y/v|\) and from \(|Z/v|\) to \(|Z|\). If they are equivalent, then \(|Y/v|\to|Z/v|\) is an isomorphism in homology. Now \(Z/v\) consists of \(Y/v\) and of the sieve of the elements of
\(\Hom_P(w,v)=\pi_0(S)\), where \(S\) is the colimit of \(G\) over \(Y/v\) in \(\cS\), and by \eqref{eq:vi4-co-collage}
\[
  |Z/v|=\pi_0(S)\amalg_S|Y/v|.
\]
It follows that \(S\to\pi_0(S)\) is an isomorphism in homology. So \emph{for every functor \(G\) from \(Y\) to sets the components of the category of the elements of \(G\) over \(Y/v\) are acyclic}. We show that this is not the case if a component of \(Y/v\) is not directed.

The elements of the ordered set \(E=Y/v\) are the pairs \(\eta=(y,\varphi)\) with \(\varphi\colon y\to v\), and we write \(y=p(\eta)\). For \(\eta\in E\) and \(y'\le p(\eta)\) there is exactly one element \(\eta'\le\eta\) with \(p(\eta')=y'\). If a component of \(E\) is not directed, then there are elements \(\eta_0\le\eta_1,\eta_2\) without a common upper bound, since otherwise one could find a common upper bound for any two elements of the component by going along a chain. Let \(y_j=p(\eta_j)\). For a subset \(D\subset\{y\ge y_0\}\) that contains with \(y\) all larger elements of \(Y\) let
\(G_D\) be the functor with
\[
  G_D(y)=\varnothing\ \text{ if }y\not\ge y_0,\qquad G_D(y)=\{0\}\ \text{ if }y\in D,\qquad G_D(y)=\{+,-\}\ \text{ otherwise.}
\]
An element of \(G_D\) over \(\eta\in E\) lies over exactly one element \(\eta_0'\le\eta\) with \(p(\eta_0')=y_0\). So the category of elements is a disjoint union, and its part over \(\eta_0\) is obtained from two copies of \(\{\eta\ge\eta_0\}\) by identifying the elements \(\eta\) with \(p(\eta)\in D\). As \(\{\eta\ge\eta_0\}\) has a smallest element, this part has the homotopy type of the suspension of \(E_D=\{\eta\ge\eta_0:p(\eta)\in D\}\), and if it is acyclic, then \(E_D\) is empty or connected.

Take \(D=\{y\ge y_1\}\). Then \(E_D\) is the disjoint union of the sets \(\{\eta\ge\eta_1'\}\) for the elements \(\eta_1'\ge\eta_0\) with \(p(\eta_1')=y_1\). So \(\eta_1\) is the only such element, and \(E_D=\{\eta\ge\eta_1\}\). The same holds for \(y_2\) and \(\eta_2\). For \(D=\{y\ge y_1\}\cup\{y\ge y_2\}\) we get that \(\{\eta\ge\eta_1\}\cup\{\eta\ge\eta_2\}\) is connected. But these two sets are disjoint.
\end{proof}

Formula \eqref{eq:vi4-co-collage} says that the homotopy type of \(X\) is the amalgamated sum of those of \(Y\) and of \(V\) along the category of the arrows \(y\to v\) with \(y\in Y\) and \(v\in V\). Grothendieck comes back to it several years later in \emph{Les D\'erivateurs}. He proves there that one obtains the correct fundamental groupoid in this way, and he conjectures that one obtains the correct homotopy type \cite[manuscript pages~17--18]{GrothDerXIIApp}. So the answer is yes.

\begin{counterexample}\label{ce:vi4-co-sieve}
Let \(X=[1]\times[1]\) be the category of commutative squares, let \(v\) be its final object, and let \(Y\) be the ordered set of the other three objects, \(y_1\leftarrow y_0\to y_2\). The only category \(Y/v\) is \(Y\) itself, which is aspheric. Let \(Z\) be the category obtained from \(Y\) by adding an object \(w\) with two arrows \(s,t\colon w\rightrightarrows y_0\) that have the same composite with \(y_0\to y_1\) and the same composite with \(y_0\to y_2\), and an object \(z\) with exactly one arrow from every object. Then
\(Y\to Z\) is a weak equivalence, but \(X\to X\amalg_YZ\) is not: the category \(X\) is aspheric, and \(X\amalg_YZ\) has the homotopy type of \(S^3\).
\end{counterexample}
\sourcecredit{Grothendieck found this example himself later \cite[manuscript pages~8--9, 11 and~14--15]{GrothDerXIIApp}. He says there at first that the category that we call \(Z_0\) in the proof has the homotopy type of a circle, and corrects this in a note: it is that of~\(S^2\).}

\begin{proof}
The categories \(X\), \(Y\) and \(Z\) are aspheric. Let \(Z_0\) be the full subcategory of \(Z\) without \(z\). The nerve of \(Y\) is contractible, and by \eqref{eq:vi4-co-collage}, for the sieve \(\{w\}\) of \(Z_0\), the space \(|Z_0|\) is the suspension of the homotopy type of the category of the arrows from \(w\) to objects of \(Y\). This category has the objects \(s\), \(t\), \(w\to y_1\) and \(w\to y_2\), with one arrow from each of the first two to each of the last two. It is a circle, so \(|Z_0|=S^2\). By
\eqref{eq:vi4-co-homs} there is exactly one arrow in \(X\amalg_YZ\) from each object of \(Z_0\) to \(v\), and there are no arrows between \(v\) and \(z\). So \(X\amalg_YZ\) arises from \(Z_0\) by adding two final objects that are not connected with each other, and its homotopy type is the suspension of \(S^2\).
\end{proof}

Pushing out along \(Y\to X\) means here that one completes a diagram \(y_1\leftarrow y_0\to y_2\) to a commutative square in a universal way. Even though the square is contractible, this can change the homotopy type. Here \(Y\to X\) is itself a weak equivalence, and its cobase change \(Z\to X\amalg_YZ\) is not one. This answers another question, on scan~19 of cote~134-5.

\begin{remark}\label{rem:vi4-co-isbell}
In general it is not necessary in (a) that the components of \(Y/v\) are filtered. The argument works as soon as for every functor \(G\) from \(Y\) to sets the colimit in \(\cS\) of \(G\) over \(Y/v\) is a set. Let \(Y\) be the category of the finite ordered sets \(\{1,\dots,n\}\), \(n\ge0\), with the injective non-decreasing maps, and let \(X\) be obtained by adding a final object. The category \(Y\) is not filtered, since two different arrows are never equalized. But by a theorem of Isbell the functor \(\colim_Y\) is exact on functors with values in abelian
groups \cite[Theorem~3.22]{PatztWiltshireGordon2019}. So the category \(Y_G\) of the elements of a functor \(G\) from \(Y\) to sets has no homology in positive degrees. The same is true for the connected coverings of the components of \(Y_G\), which are again of this form. So every subgroup of the fundamental group of a component has trivial homology, the fundamental group is trivial, and the components are contractible.

For a full sieve \(Y\subset X\) this condition on the set-valued functors characterizes \emph{discrete flatness} \cite[Definition~3.4, p.~2178]{HORR2024Dwyer}. Indeed the colimit in \(\cS\) is the homotopy type of the category of triples \((y,y\to v,a\in G(y))\), with morphisms over \(v\) carrying the chosen element to the chosen element. It is a set precisely when each component of that category is weakly contractible \cite[Theorem~5.1, pp.~8--9]{TotalPresheaves2026}. Such a sieve inclusion is injective on objects, so the amalgamated sum is also a pushout in the \(\infty\)-category of \(\infty\)-categories \cite[Proposition~3.6 and Theorem~1.6, pp.~2179--2180]{HORR2024Dwyer}. If we fix an index category \(I\) and consider diagrams \(I\to\Cat\), the comparison from the homotopy colimit of the homotopy types to the homotopy type of the ordinary colimit is an equivalence for every such diagram if and only if every connected component of \(I\) is filtered \cite[Theorem~6.1, pp.~11--14]{StrictColimits2026}.
\end{remark}

Scan~105 goes on with the remark that with such a notion this should lead to a simpler closed model structure on \(\Cat\) than Thomason's. Thomason had made the detour by the simplicial sets in place of a direct construction in \(\Cat\). The first idea would be to use the functors \(F\mapsto A/F\), which preserve the homotopy types without any subdivision. This is not possible, whatever the other cofibrations are.

\begin{proposition}\label{prop:vi4-co-no-structure}
Let \(a\) be an object of a small category \(A\), and suppose that the presheaf represented by \(a\) has a subpresheaf \(R\) such that \(A/R\) is connected and does not have the homology of a point. Then there is no closed model structure on \(\Cat\) with the usual weak equivalences for which the functor \(F\mapsto A/F\) transforms the monomorphisms of \(\PSh(A)\) into cofibrations.
\end{proposition}
\sourcecredit{Campion asked in 2019, for a test category \(A\), whether there is a closed model structure on \(\Cat\) from which that of \(\PSh(A)\) is induced by the functor \(F\mapsto A/F\). Cisinski's answer leaves this open; it says that one does not obtain such a structure if one transfers that of \(\PSh(A)\) by means of the right adjoint \(i_A^*\) \cite{MO325287}. Pavlov shows that a closed model structure on \(\Cat\) with the usual weak equivalences is never compatible with products \cite[Proposition~4.3]{Pavlov2024}. We use the first step of this proof \cite[Proposition~4.1]{Pavlov2024} and an amalgamated sum of the same kind.}

If \(A\) is \(\Delta\) or the category of the non-empty finite sets, one can take for \(R\) the subpresheaf of the maps to \(\{0,1,2\}\) that are not surjective, and for the cubes the boundary of a square. In these cases \(A/R\) has the homotopy type of a circle.

\begin{proof}
Suppose that there is such a structure. The final category \(*\) is cofibrant. For if one writes \(\varnothing\to*\) as the composite of a cofibration \(\varnothing\to Q\) and a weak equivalence \(Q\to*\), then \(Q\) is not empty, and \(*\) is a retract of~\(Q\). The categories \(A/R\) and \(A/a\) are cofibrant, too, and \(A/R\to A/a\) is a cofibration. So the amalgamated sum \(P\) of \(A/a\) and \(*\) along \(A/R\) is a homotopy amalgamated sum. As \(A/a\) is aspheric, \(|P|\) is the suspension of \(|A/R|\), and \(P\) does not have the homology of a point.

On the other hand let \(v\) be the final object of \(A/a\). By \eqref{eq:vi4-co-homs} the arrows from \(*\) to \(v\) in \(P\) correspond to the connected components of \(A/R\). So there is exactly one. The objects of \(A/a\) that do not belong to \(A/R\) have one arrow to~\(v\), as before. So \(v\) is a final object of \(P\), and \(P\) is aspheric, a contradiction.
\end{proof}

\subsection*{A test functor that subdivision does not make perfect}

On scan~124 of cote~134-5 Grothendieck supposes that Thomason's theorem on the inclusion of \(\Delta\) in \(\Cat\) is true for many test functors with source \(\Delta\), perhaps for all of them: the functor \([m]\mapsto i_!(\mathrm{Sd}^n(\Delta^m))\) would be a perfect test functor for every test functor \(i\) and every \(n\ge2\). For test functors with aspheric values in the presheaves on a test category this is so, already for \(n=0\), by Theorem~\ref{thm:vi4-co-perfect}. For values in \(\Cat\) it is not true in general.

\begin{counterexample}\label{ce:vi4-co-subdivision}
There is a test functor \(i\colon\Delta\to\Cat\) with contractible values such that for every \(n\ge1\) the category \(i_!(\mathrm{Sd}^n(\Delta^1))\) is not aspheric. So for \(n\ge1\) the functor \([m]\mapsto i_!(\mathrm{Sd}^n(\Delta^m))\) is not perfect.
\end{counterexample}

Let \(j_n\) be this functor. Then \(j_n^*(C)=\mathrm{Ex}^n(i^*(C))\), and since the natural morphisms \(K\to\mathrm{Ex}^n(K)\) are weak equivalences, \(j_n^*\) still induces an equivalence of the localizations. But \(j_n([1])\) is not aspheric, so \(j_n\) is not a test functor in the sense of cote~134-5. It is not perfect either, because \(j_n^*(j_n)_!(\Delta^1)=j_n^*(j_n([1]))\) has the homotopy type of \(j_n([1])\), and is not aspheric.

\begin{proof}
Let \(D=[1]\times[1]\), with the initial object \(y_0\), the final object \(z\), and the two other objects \(y_1\) and \(y_2\). For a set \(R\) let \(D_R\) be the category obtained from \(D\) by adding objects \(w_r\) and \(v_r\) for \(r\in R\) with the following arrows. There are two arrows \(w_r\rightrightarrows y_0\), which have the same composite with \(y_0\to y_1\) and the same composite with \(y_0\to y_2\), and so there is one arrow from \(w_r\) to each of \(y_1\), \(y_2\), \(z\). There is one arrow from each of \(y_0\), \(y_1\), \(y_2\) to
\(v_r\), and one arrow from \(w_r\) to \(v_{r'}\) for all \(r,r'\in R\). Then \(D_R\) is the amalgamated sum over \(D\) of the categories \(D_{\{r\}}\). To see this let \(D_R^v\) and \(D_R^w\) be the full subcategories without the objects \(w_r\) and without the objects \(v_r\). In \(D_R^v\) the category \(D\) is a sieve, in \(D_R^w\) it is a cosieve. So \(D_R^v\) and \(D_R^w\) are the amalgamated sums over \(D\) of the \(D_{\{r\}}^v\) and of the \(D_{\{r\}}^w\), by \eqref{eq:vi4-co-homs} and its dual. In the amalgamated sum of \(D_R^v\) and \(D_R^w\) over \(D\) the arrows \(w_r\to v_{r'}\) form the colimit of the sets \(\Hom(w_r,y)\) for \(y=y_0,y_1,y_2\). It is a point, so this amalgamated sum is \(D_R\). Let \(\pi\colon D_R\to D\) be the functor that is the identity on \(D\) and sends \(w_r\) to \(y_0\) and \(v_r\) to \(z\).

\emph{The homotopy type of \(D_R\).} Let \(S\) be the sieve with the objects of \(D\) and the \(w_r\). The category of the arrows from \(w_r\) to objects of \(D\) has the final object \(w_r\to z\). So \(S\) is aspheric by \eqref{eq:vi4-co-collage}, applied to the sieve \(\{w_r\}\) of \(S\). The category \(S/v_r\) has the objects \(y_0,y_1,y_2\) and all \(w_{r'}\). As in the proof of Counterexample~\ref{ce:vi4-co-sieve} it has the homotopy type of a wedge of spheres \(S^2\) indexed by \(R\). By \eqref{eq:vi4-co-collage} \(D_R\) has the homotopy
type of a wedge of spheres \(S^3\) indexed by \(R\times R\).

\emph{The functor \(i\).} Let \(B=D\amalg D_{\{1\}}\), with the functor \(\pi\colon B\to D\) that is the identity on both copies of \(D\). We put
\[
  i([0])=D,\qquad i([1])=B\vee_BD,
\]
formed with \(\id_B\) and \(\pi\). The maps \(i([0])\rightrightarrows i([1])\) that belong to the vertices \(0\) and \(1\) of \([1]\) are the inclusions of \(D\) and of \(D\subset D_{\{1\}}\) in the first part \(B\) of \(i([1])\). The map \(i([1])\to i([0])\) is \(\pi\) on both copies of \(B\) and the identity on \(D\). For \(n\ge2\) we proceed by induction. If \(i\) is defined on the full subcategory of \(\Delta\) with the objects \([k]\), \(k<n\), let \(L_n\) be the colimit of the \(i([k])\) over the injections
\([k]\to[n]\) and \(M_n\) their limit over the surjections \([n]\to[k]\), for \(k<n\), and let
\[
  i([n])=L_n\vee_{L_n}M_n
\]
for \(\id_{L_n}\) and the canonical functor \(L_n\to M_n\). It has functors \(L_n\to i([n])\to M_n\), the inclusion of the first part and the functor that is the identity on \(M_n\). By Reedy's construction this defines \(i\) on \([n]\) \cite[Chapter~5]{Hovey1999}.

\emph{The values are contractible.} Call a functor \(p\colon E\to G\) shrinkable if it has a right inverse \(s\) such that \(\id_E\) and \(sp\) are joined by a chain of natural transformations that \(p\) transforms into identities. Composites and base changes of shrinkable functors are shrinkable. For every functor \(h\colon X\to G\) the functor \(X\vee_XG\to G\) given by \(h\) and \(\id_G\) is shrinkable. Indeed let \(f\) be the endofunctor of \(X\vee_XG\) that sends both copies of \(X\) to the second one and is the identity on \(G\). Then there are natural
transformations \(f\to\id\) and \(f\to sp\), where \(s\) is the inclusion of \(G\). So \(i([n])\to M_n\) is shrinkable for \(n\ge1\), if one puts \(M_1=D\), and \(D\to e\) is shrinkable because \(D\) has a final object. The surjections \([n]\to[k]\) with \(k<n\) correspond to the non-empty subsets of \(\{1,\dots,n\}\), where a subset consists of the elements \(j\) that have the same image as \(j-1\). If one builds up the limit \(M_n\) by admitting these subsets one after the other, larger ones before smaller ones, one sees that \(M_n\to e\) is a composite of finitely many base changes of functors \(i([k])\to M_k\) with \(k<n\). So all \(i([n])\to e\) are shrinkable.

\emph{\(i\) is a test functor.} By Theorem~\ref{thm:vi4-co-functor} it is enough to show that the simplicial set \(i^*([1])\) is connected. Its vertices are the functors \(D\to[1]\). Let \(u_0\) and \(u_1\) be two of them. There is a functor \(B\to[1]\) that is \(u_0\) on the first copy of \(D\) and \(u_1\) on the second one, with \(w_1\mapsto0\) and \(v_1\mapsto1\). It extends to \(B\vee_BD\) by the value \(0\) on the second copy of \(B\) and the value \(1\) on \(D\). So \(u_0\) and \(u_1\) are joined by an edge.

\emph{Subdivisions.} Let \(K\) be a simplicial set of dimension~\(1\), with the set of vertices \(P\) and the set of non-degenerate edges \(N\), and for \(p\in P\) let \(R_p\subset N\) be the set of the edges with target \(p\). Since \(i_!\) commutes with colimits, \(i_!(K)\) is obtained from \(\coprod_{p\in P}D\) and from copies of \(i([1])\) indexed by \(N\) by an amalgamated sum along copies of \(D\amalg D\), and
\[
  i_!(K)=B_K\vee_{\coprod_NB}\coprod_ND,\qquad B_K=\coprod_{p\in P}D_{R_p}.
\]
By \eqref{eq:vi4-co-cograph} the group \(H_3(i_!(K),\Z)\) is the cokernel of the map
\[
  \bigoplus_{\nu\in N}H_3(B,\Z)=\Z^N\longrightarrow\bigoplus_{p\in P}\Z^{R_p\times R_p},
\]
which sends the basis element \(\nu\) to \((\nu,\nu)\). It is not zero if there are two different edges with the same target. In \(\mathrm{Sd}^n(\Delta^1)\), for \(n\ge1\), there are such edges, because the barycenter of an edge is the target of two edges.
\end{proof}

In a category of presheaves this cannot happen, because there amalgamated sums along monomorphisms respect homotopy types.
\section{Duality, complexes and simplicial objects}\label{sec:vi4-co-complexes}

In a review of open questions Grothendieck remarks that his notions are not symmetric: an interval structure on \(M\) does not give one on the opposite category \cite[scans~107--110]{GrothCote134-5}. For homotopy types this is natural. For complexes in an abelian category, where homotopy theory is symmetric, one would like to have a symmetric formulation.

\subsection*{Initial objects}

The usual test categories have a final object. He says that it is easy to see that a test category cannot have an initial object. Here is the argument.

\begin{proposition}\label{prop:vi4-co-initial}
A small category with an initial object is neither a weak test category nor a local test category.
\end{proposition}
\sourcecredit{\citet[scan~108]{GrothCote134-5}, without proof.}

\begin{proof}
Let \(o\) be an initial object of \(A\) and \(F\) a presheaf on \(A\). Every element of \(F\) restricts to an element of \(F(o)\). So \(F\) is the sum over \(x\in F(o)\) of the subpresheaves of the elements that restrict to \(x\), each of these is connected, and \(\pi_0(F)=F(o)\). For the Lawvere object \(L_A=i_A^*([1])\) the set \(L_A(o)\) contains the empty and the full subobject of \(o\). So \(L_A\) is not connected. Therefore \(A\) is not a weak test category, since \([1]\) has a final object. As \(A\) is connected, \(L_A\) is not aspheric over
\(e\), and \(A\) is not a local test category by Theorem~\ref{thm:vi4-local-test}.
\end{proof}

\subsection*{Complexes}

Let \(\mathcal A\) be an additive category and \(C(\mathcal A)\) the category of complexes in \(\mathcal A\). It has a zero object, so by Correction~\ref{corr:vi4-co-zero} its homotopies are not defined by intervals in the sense of Section~\ref{sec:vi4-co-structures}. One replaces the product \(I\times X\) by the tensor product of \(X\) with the normalized chain complex of \(\Delta^1\). The relation that one obtains has a symmetric description in which only the contractible complexes occur.

\begin{lemma}\label{lem:vi4-co-complexes}
Two morphisms \(f,g\colon X\to Y\) of complexes are homotopic if and only if \(f-g\) factors through a contractible complex.
\end{lemma}

\begin{proof}
If \(f-g=dh+hd\), then \(f-g\) is the composite of the inclusion of \(X\) in the cone of \(\id_X\), which is contractible, and of a morphism from this cone to \(Y\) that is defined by \(f-g\) and \(h\). Conversely, if \(\id_K=dh+hd\), then \(vu=d(vhu)+(vhu)d\) for \(X\xrightarrow{u}K\xrightarrow{v}Y\).
\end{proof}

So for complexes the homotopic morphisms, the homotopisms and the contractible objects determine each other, and one can pass to the opposite category. On scans~108--109 he asks whether the contractible objects also determine the aspheric ones, that is, the acyclic complexes, as they do in Section~\ref{sec:vi4-co-type}. They do not. The contractible complexes depend only on the additive category \(\mathcal A\), and the acyclic ones on the choice of the exact sequences. For the category of abelian groups one can admit all exact sequences, or only
those that split, and in the second case the acyclic complexes are the contractible ones. In the topological case there is no choice, because one takes the smallest class of aspheric objects that contains the contractible ones.

On scan~109 he asks for a formulation of contractibility and asphericity that applies to such autodual situations and to the other ones. He supposes that one may have to define a richer structure from the outset, in which both notions occur together. For abelian categories there is such a structure. By a theorem of Hovey a model structure on an abelian category that is compatible with the exact sequences is given by three classes of objects, the cofibrant ones \(\mathcal C\), the fibrant ones \(\mathcal F\) and the acyclic ones \(\mathcal W\). The conditions are that \(\mathcal W\) is stable under direct factors and contains with two terms of a short exact sequence also the third, and that \((\mathcal C,\mathcal F\cap\mathcal W)\) and \((\mathcal C\cap\mathcal W,\mathcal F)\) are complete cotorsion pairs \cite[Theorem~2.5]{Hovey2007}. They are selfdual: if one passes to the opposite category, \(\mathcal C\) and \(\mathcal F\) are exchanged. He also thinks of derivators in this place; see Chapter~\ref{ch:vi5-derivator-beginnings}.

\subsection*{Simplicial objects}

Let \(\mathcal A\) be any category. A homotopy between two morphisms \(X\to Y\) of simplicial objects of \(\mathcal A\) is a family of maps \(\Delta^1_n\to\Hom(X_n,Y_n)\) that is compatible with the simplicial operators. Every functor \(\mathcal A\to\mathcal B\) preserves such homotopies, whereas a functor respects the homotopies defined by intervals in general only if it commutes with products. He asks for the reason \cite[scans~110--113]{GrothCote134-5} and gives it himself: if \(\mathcal A\) has finite sums, then these are the morphisms \(\Delta^1\otimes X\to Y\), where
\((K\otimes X)_n\) is a sum of copies of \(X_n\) indexed by \(K_n\), and only sums enter in this construction.

On scans~122--123 he supposes that in the theory of simplicial sheaves on a topos, for instance in Illusie's theory, the category \(\Delta\) can be replaced by any test category. This is so, and it is enough that it is a weak test category. Let \(\mathcal T\) be a topos and \(A\) a small category. For an object \(X\) of \(\mathcal T^{A^{\op}}\) let \(|X|\) be the colimit of \(X\) over \(A^{\op}\) in the category of hypercomplete stacks (in homotopy types) on \(\mathcal T\). A morphism of \(\mathcal T^{A^{\op}}\) is a weak equivalence if \(|X|\to|Y|\) is an equivalence. For \(A=\Delta\) these are the
usual weak equivalences of simplicial sheaves.

\begin{proposition}\label{prop:vi4-co-sheaves}
Let \(\mathcal T\) be a topos and \(A\) a weak test category. The localization of \(\mathcal T^{A^{\op}}\) at the weak equivalences is equivalent to the localization of \(\mathcal T^{\Delta^{\op}}\) at the weak equivalences, compatibly with the functors \(X\mapsto|X|\).
\end{proposition}
\sourcecredit{For a test category \(A\), Cisinski gives model structures with the monomorphisms as cofibrations. His Quillen equivalence has left adjoint \(N i_A\), the nerve of the internal category of elements \cite[\S\,3.5.1, Proposition~3.5.2 and Corollary~3.5.3, pp.~71--73]{Cisinski2003Faisceaux}. Here one takes the usual weak homotopy equivalences of categories as the fundamental localizer.}

\begin{proof}
Choose a small site \(\mathcal C\) for \(\mathcal T\). For a presheaf \(X\) on \(\mathcal C\) with values in \(\PSh(A)\), first form the colimit in presheaves of spaces. At \(c\) it is \(|A/X(c)|\) by Proposition~\ref{prop:vi4-elements}(a). The functor associating a hypercomplete stack preserves colimits and on presheaves of sets is ordinary sheafification. Thus the stack associated to \(c\mapsto |A/X(c)|\) is the realization of the degreewise sheafification of \(X\). The unit of sheafification is a weak equivalence, so we may compute the localization using presheaves on \(\mathcal C\).

By Theorem~\ref{thm:vi4-weak-test} the functors \(\Phi=i_\Delta^*i_A\colon\PSh(A)\to\PSh(\Delta)\) and
\(\Psi=i_A^*i_\Delta\) respect the homotopy types, and there are natural weak equivalences
\[
  \Psi\Phi(F)=i_A^*i_\Delta i_\Delta^*i_A(F)\longrightarrow i_A^*i_A(F)\longleftarrow F,
\]
and similarly for \(\Phi\Psi\). We apply these functors to the values of the presheaves on \(\mathcal C\). The homotopy types of the values do not change, up to natural equivalence, so the functors respect weak equivalences, and they induce inverse equivalences between the localizations.
\end{proof}

To compare the two constructions, put \(C=A/F\) for a presheaf \(F\) on \(A\). An \(n\)-simplex of \(N C\) is a functor \([n]\to C\), whereas one of \(\Phi(F)\) is a functor \(\Delta/[n]\to C\). Precomposition with the last vertex functor
\[
  \Delta/[n]\longrightarrow[n],\qquad ([m]\xrightarrow{u}[n])\longmapsto u(m)
\]
gives a natural weak equivalence \(N C\to\Phi(F)\). Indeed, by full faithfulness of the nerve this is the second map of \cite[Proposition~4.3.16]{Cisinski2006} evaluated at \(N C\). For example, take \(A=\Delta\) and \(F\) terminal, so that \(C=\Delta\). The identity functor \(\Delta/[0]\cong\Delta\to\Delta\) gives a vertex outside the image, since the vertices in the image are constant functors. Apply the comparison section by section. Sheafification commutes with the nerve, since each degree uses only finite limits. Thus the two constructions agree after localization.

The proof of the proposition is valid if one admits all stacks and not only the hypercomplete ones.
\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-co-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~134-4}}\\* \addlinespace[0.35em]
10 & If \(C\to\uHom(K,C)\) is a weak equivalence for all \(C\), then \(K\) is contractible. & True: Corollary~\ref{cor:vi4-co-connected}. \\ \addlinespace[0.35em]
16 & If one glues two aspheric categories at an object, is the result aspheric? & Yes: Proposition~\ref{prop:vi4-co-free-product}. \\ \addlinespace[0.35em]
18 & Is there a characteristic interval in more or less any modelizer? & No: Theorem~\ref{thm:vi4-co-no-functor}(b). \\ \addlinespace[0.35em]
19 & Does it make a difference if one admits only intervals with disjoint end points? & No, as soon as there is one that is aspheric over \(e\): Section~\ref{sec:vi4-co-components}. \\ \addlinespace[0.35em]
20 & Aspheric objects need not be contractible. & True; for a simplicial set see Section~\ref{sec:vi4-co-components}. \\ \addlinespace[0.35em]
23, 50 & In good modelizers the weak equivalences are determined by the category. & True for the presheaves on a contractor: Proposition~\ref{prop:vi4-co-contractor}. Not true for the cubes with diagonals: Theorem~\ref{thm:vi4-co-cubes}. \\ \addlinespace[0.35em]
29--30, 42 & Every class of intervals defines a localization of \(M\). & Not if the intervals are not contractible: Correction~\ref{corr:vi4-co-intervals}. \\ \addlinespace[0.35em]
31 & Can contractibility always be seen by means of contractible intervals? & No: Example~\ref{ex:vi4-co-free}. \\ \addlinespace[0.35em]
32 & Is there a natural retraction of the relations defined by intervals onto the contractibility structures? & Yes: Proposition~\ref{prop:vi4-co-retraction}. \\ \addlinespace[0.35em]
34 & Does the Lawvere object generate the homotopies whenever it is contractible? & No: Proposition~\ref{prop:vi4-co-lawvere}. \\ \addlinespace[0.35em]
33, 42 & All homotopy structures that he knows are generated by one contractor. & Not true for all strict test categories: Theorem~\ref{thm:vi4-co-no-functor}. \\ \addlinespace[0.35em]
37 & Is a topos in which products of connected objects are connected totally aspheric? & Not in general: Proposition~\ref{prop:vi4-co-zero-connected}(a). Yes for locally connected topological spaces. \\ \addlinespace[0.35em]
38--41 & A quotient \(M/R\) and a localization \(W^{-1}M\) are isomorphic if each of the two data \(R\) and \(W\) is contained in the one that is defined by the other. Without this condition a quotient need not be a localization, nor conversely. & True: Section~\ref{sec:vi4-co-structures}. \\ \addlinespace[0.35em]
45--46 & Is the relation defined by the aspheric intervals the coarsest one that is compatible with the weak equivalences? & Yes for presheaves on a totally aspheric category: Corollary~\ref{cor:vi4-co-widest}. His general criterion is not correct: Section~\ref{sec:vi4-co-structures}. \\ \addlinespace[0.35em]
48--49 & The functors \(A\to M\) with contractible values that satisfy a weak condition are the test functors, and the weak equivalences do not depend on the choices. & True: Theorems~\ref{thm:vi4-co-type} and~\ref{thm:vi4-co-functor}. \\ \addlinespace[0.35em]
50 & Are test categories the same thing as categories with a homotopy structure in which all objects are contractible? & No: Theorem~\ref{thm:vi4-co-cubes}. \\ \addlinespace[0.35em]
53 & A homotopy relation that is compatible with \(\pi_0\) is compatible with all \(\Pi_n\). & True for totally aspheric \(A\): Proposition~\ref{prop:vi4-co-homotopic}. Not true for reflexive graphs: Example~\ref{ex:vi4-co-graphs}. \\ \addlinespace[0.35em]
54 & Is it necessary that the component is \(0\)-connected over \(e\)? & No: Remark~\ref{rem:vi4-co-component}. \\ \addlinespace[0.35em]
55 & A criterion for the equality of the relation defined by \(W\) with the canonical one. & Proposition~\ref{prop:vi4-co-geometric}. One of his two conditions is too strong. \\ \addlinespace[0.35em]
56 & \(\uHom(Y,X)\) is connected for all \(Y\) if \(\uHom(X,X)\) is connected. & True if \(X\) has a point: Proposition~\ref{prop:vi4-co-endomorphisms} and Corollary~\ref{cor:vi4-co-connected}. \\ \addlinespace[0.35em]
59 & Is \(\Hot\) obtained from \(\Cat\) modulo natural transformations by a calculus of fractions? Does this show that weak equivalences are strongly saturated? & By left fractions, not by right fractions: Theorem~\ref{thm:vi4-co-fractions}. Yes: Corollary~\ref{cor:vi4-co-saturated}. \\ \addlinespace[0.35em]
60 & The functor \(M\to\Hot\) as total left derived functor of \(\pi_0\). & This is so: Section~\ref{sec:vi4-co-type}. \\ \addlinespace[0.35em]
62 & Is a totally \(0\)-connected modelizing topos totally aspheric, and does every non-empty object have a point? & No, in both cases: Proposition~\ref{prop:vi4-co-zero-connected}. \\ \addlinespace[0.35em]
63 & Is the topos of sets the only totally aspheric topos with enough points in this sense that is not modelizing? & No. The precise condition is in Proposition~\ref{prop:vi4-co-sufficient}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~134-5}}\\* \addlinespace[0.35em]
105 & Is it sufficient for amalgamated sums along a sieve \(Y\to X\) that \(Y\) is aspheric over its closure? & No: Counterexample~\ref{ce:vi4-co-sieve}. For a sufficient condition, and a necessary one, see Theorem~\ref{thm:vi4-co-sieve}. \\ \addlinespace[0.35em]
105 & It should not be difficult to get a closed model structure on \(\Cat\) that is a lot simpler than Thomason's. & Not by means of the functors \(F\mapsto A/F\): Proposition~\ref{prop:vi4-co-no-structure}. \\ \addlinespace[0.35em]
108 & In a pointed category all objects are contractible. & The opposite is true: Correction~\ref{corr:vi4-co-zero}. \\ \addlinespace[0.35em]
108 & A test category has no initial object. & True: Proposition~\ref{prop:vi4-co-initial}. \\ \addlinespace[0.35em]
108--109 & Do contractible and acyclic complexes determine each other? & No: Section~\ref{sec:vi4-co-complexes}. \\ \addlinespace[0.35em]
109 & Is there an autodual formulation of contractibility and asphericity? & For abelian categories by a theorem of Hovey: Section~\ref{sec:vi4-co-complexes}. \\ \addlinespace[0.35em]
109--110 & What structure is induced on \(M_{/S}\)? & A contractibility structure, for which the homotopy type is that of the object of sections: Proposition~\ref{prop:vi4-co-relative}. \\ \addlinespace[0.35em]
113--114 & Is \(M\) a canonical modelizer if there is a separating contractible interval? & No: Theorem~\ref{thm:vi4-co-cubes}. \\ \addlinespace[0.35em]
114--116, 124 & Is every full subcategory that contains \(\Delta\) strictly generating, and when does \(i_!\) commute with finite limits? & See Chapter~\ref{ch:vi4-asphericity}. \\ \addlinespace[0.35em]
116--121 & Are there test functors from \(\Delta\), or from any strict test category, to a given modelizer? & Exactly if one contractible interval generates the homotopies: Theorem~\ref{thm:vi4-co-existence}. Not always: Theorem~\ref{thm:vi4-co-no-functor}. \\ \addlinespace[0.35em]
118--119 & A test functor \(A\to M\) gives external \(\Hom\)'s with values in \(\PSh(A)\). & Their homotopy types do not depend on the choices: Proposition~\ref{prop:vi4-co-external}. \\ \addlinespace[0.35em]
122 & Is a cofibrant resolution of the final object in \(\Hom(\Delta,\PSh(B))\) a test functor? & Its extension to simplicial sets is compatible with homotopy types, but it need not be a test functor: end of Section~\ref{sec:vi4-co-test-functors}. \\ \addlinespace[0.35em]
122--123 & Can \(\Delta\) be replaced by another test category in Quillen's theorems and in the theory of simplicial sheaves? & For objects of a topos yes: Proposition~\ref{prop:vi4-co-sheaves}. For abelian objects see Chapter~\ref{ch:vi4-abelianization}. \\ \addlinespace[0.35em]
123 & If there is a test functor \(j\colon B\to M\), then test functors from \(A\) to \(M\) can be obtained from those to \(\PSh(B)\). & True in the sense that \((j_!i)^*=i^*j^*\). But the values of \(j_!i\) need not be aspheric. \\ \addlinespace[0.35em]
124 & Do test functors from \(\Delta\) become perfect after two barycentric subdivisions? & For aspheric values in the presheaves on a test category they are perfect without subdivision: Theorem~\ref{thm:vi4-co-perfect}. For the inclusion of \(\Delta\) in \(\Cat\) this is Thomason's theorem. It is not true for all test functors with values in \(\Cat\): Counterexample~\ref{ce:vi4-co-subdivision}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~134-6}}\\* \addlinespace[0.35em]
35 & Is every precontractor aspheric? & Yes: Correction~\ref{corr:vi4-co-vertical}. \\ \addlinespace[0.35em]
34--38 & For presheaves, ``vertical'' means that every object of \(A\) has a point. & Not true: Correction~\ref{corr:vi4-co-vertical}. \\ \addlinespace[0.35em]
41 & Is the category of finite sets and injections a weak test category? & Yes: Proposition~\ref{prop:vi4-co-simplices}(b). \\ \addlinespace[0.35em]
41 & Are the four functors between the categories of simplices aspheric? & Three of them are: Proposition~\ref{prop:vi4-co-simplices}. \\ \addlinespace[0.35em]
41 & Does \(\beta_!\) preserve contractible objects? & No: Counterexample~\ref{ce:vi4-co-beta}. \\ \addlinespace[0.35em]
43 & Is there a direct proof that \(\Delta_{\mathrm{inj}}\) is aspheric? & Yes: Section~\ref{sec:vi4-co-simplices}. \\
\end{longtable}}

%% file: 08_localizers.tex
\chapter{Basic localizers}\label{ch:vi4-localizers}

\section{The question}\label{sec:vi4-bl-question}

Chapters~\ref{ch:vi4-test-categories} and~\ref{ch:vi4-contractibility} are about the usual weak equivalences of small categories. Grothendieck soon notices that most of the proofs use only a few formal properties of these weak equivalences, and that many other classes of functors have the same properties. For instance one can ask for isomorphisms in homology with given coefficients, or for isomorphisms of homotopy groups up to a given degree. He remarks that the theory goes well beyond the ordinary homotopy types with which he began \cite[scan~71]{GrothCote134-4}. On scans~65--83 of cote~134-4 he makes a list of the properties, and he calls a class of functors that has them a \emph{basic localizer}. He asks several questions. Are the usual weak equivalences the smallest basic localizer? Can the other ones be described as localizations of
the category \(\Hot\), by conditions that have a meaning in \(\Hot\)? Which further properties can one deduce from the first ones?

\subsection*{What was known}

The theory is developed in the books of Maltsiniotis \cite{Malt2005Book,Malt2020} and Cisinski \cite{Cisinski2006}. Cisinski proved that the usual weak equivalences are the smallest basic localizer, that every basic localizer is strongly saturated, that basic localizers correspond to certain classes of morphisms of presheaves on a test category, and that apart from two degenerate cases their elements are bijective on connected components. Both authors include in the definition a stronger localization axiom than the one with which Grothendieck begins. He came to the stronger axiom himself in cote~134-5, and he left it open there whether it follows from the first one.

The notion has been extended in several directions. Chiche shows that the basic localizers of the category of small \(2\)-categories correspond to those of \(\Cat\), compatibly with the localizations \cite{Chiche2015}. H\"ormann describes the homotopy theory of the stacks on a site by means of the smallest localizer for diagrams in the site \cite{Hormann2021}. The classes of maps of spaces that belong to generalized homology theories were studied by Bousfield \cite{Bousfield1975}, and each of them gives a basic localizer \cite[Section~9.4]{Cisinski2006}.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item We give a short proof of the theorem that the usual weak equivalences are the smallest basic localizer (Theorem~\ref{thm:vi4-bl-minimal}).
\item Basic localizers correspond to the classes of maps of spaces that satisfy the ``two out of three'' property and are stable under homotopy colimits (Theorem~\ref{thm:vi4-bl-dictionary}). This is the description in terms of \(\Hot\) that he asks for, and the further properties on his list follow from it (Corollary~\ref{cor:vi4-bl-properties} and Proposition~\ref{prop:vi4-bl-cech}).
\item The stronger localization axiom does not follow from the first one. There is a class of functors that satisfies all axioms of the first list and that is neither stable under sums or products nor strongly saturated (Counterexample~\ref{ce:vi4-bl-weak}). It does follow if one adds stability under gluing and under sums (Theorem~\ref{thm:vi4-bl-gluing}).
\item Apart from the two degenerate cases the usual weak equivalences are the only basic localizer that is stable under homotopy base change (Proposition~\ref{prop:vi4-bl-base-change}).
\item Of the three classes that he attaches to a ring of coefficients two are basic localizers and the third is not (Proposition~\ref{prop:vi4-bl-homology}). For the homology with coefficients in a ring we determine which rings give the same class (Proposition~\ref{prop:vi4-bl-rings}).
\item On scan~31 of cote~134-5 he expects the ``inspiring assumption'' to hold for the homotopy categories of all basic localizers. We show that it holds for those whose elements induce equivalences of the fundamental groupoids (Theorem~\ref{thm:vi4-bl-inspiring}). In general it does not. For example it is false for the functors that induce isomorphisms on the homology groups \(H_0\) and \(H_1\) (Correction~\ref{corr:vi4-bl-inspiring}).
\item Among the categories that are totally aspheric with respect to a basic localizer the test categories are characterized by a condition that does not depend on the basic localizer (Proposition~\ref{prop:vi4-bl-total}).
\item A local test functor on an aspheric category is a test functor, for the usual weak equivalences (Proposition~\ref{prop:vi4-bl-local-functor}).
\end{enumerate}
\section{The axioms}\label{sec:vi4-bl-axioms}

Let \(W\) be a class of arrows of \(\Cat\). Its elements are called \emph{\(W\)-equivalences}. A small category \(C\) is \emph{\(W\)-aspheric} if \(C\to e\) belongs to \(W\), and a functor \(u\colon A\to B\) is \(W\)-aspheric if \(A/b\) is \(W\)-aspheric for every \(b\in B\). Consider the following conditions, which are those of scans~77--80 of cote~134-4.

\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=3.2em]
\item \emph{Saturation.} The identities belong to \(W\). If two of the functors \(f\), \(g\), \(gf\) belong to \(W\), so does the third. If \(f\colon X\to Y\) and \(g\colon Y\to X\) are functors such that \(gf\) and \(fg\) belong to \(W\), then \(f\) and \(g\) belong to \(W\).
\item \emph{Homotopy axiom.} The projection \([1]\times C\to C\) belongs to \(W\) for every \(C\).
\item \emph{Final object axiom.} A category with a final object is \(W\)-aspheric.
\item \emph{Localization axiom.} A \(W\)-aspheric functor belongs to \(W\).
\item \emph{Fibration axiom.} Let \(X\) and \(Y\) be fibered categories over \(B\) and \(f\colon X\to Y\) a cartesian functor over \(B\). If \(f\) induces \(W\)-equivalences \(X_b\to Y_b\) of the fibers, then \(f\) belongs to \(W\).
\end{enumerate}
The strong form of the localization axiom is
\begin{enumerate}[label=\textup{(L4$'$)},leftmargin=3.2em]
\item Let \(u\colon A\to B\) be a functor over a category \(C\). If \(A/c\to B/c\) belongs to \(W\) for every \(c\in C\), then \(u\) belongs to \(W\).
\end{enumerate}
In the presence of (L1) and (L3) the axiom (L4) is the case \(C=B\) of (L4\('\)). Moreover (L1), (L3) and (L4) imply (L2), because the category of \([1]\times C\to C\) over \(c\) is \([1]\times C/c\), which has a final object.

Grothendieck calls a class with the properties (L1), (L3) and (L4) a basic localizer (scan~78). Two pages later he observes that he needs (L4\('\)) in order to show that the product of two \(W\)-equivalences is one, and he intends to assume (L5) for the later parts of the theory.

\begin{definition}\label{def:vi4-bl-localizer}
A \emph{basic localizer} is a class of arrows of \(\Cat\) that satisfies (L1), (L3) and (L4\('\)). A class that satisfies (L1), (L3) and (L4) is called a \emph{weak basic localizer}.
\end{definition}

This is the terminology of Maltsiniotis and Cisinski, and in substance it is also the definition at which Grothendieck arrives. On scans~27--28 of cote~134-5 he lists the axioms again. Now he requires (L2) and the strong form (L4\('\)) of the localization axiom, and of the last part of~(L1) he keeps only the case in which \(gf\) is an identity. After Theorem~\ref{thm:vi4-bl-dictionary} we will see that this leads to the same notion. He states without proof that (L5), the dual axiom and strong saturation follow from these axioms, and that the smallest basic localizer is the class of the usual weak equivalences \cite[scans~21, 25, 28, 33 and~75]{GrothCote134-5}.

By a theorem of Maltsiniotis a class \(W\) is a basic localizer if and only if it satisfies (L1) and (L5) and if \([1]\) is \(W\)-aspheric \cite[Theorem~2.1.11]{Malt2005Book}. So the axiom~(L5) gives the same notion. One part of this had been seen by Grothendieck, who writes on scan~78 that (L1), (L5) and the asphericity of \([1]\) imply the localization axiom if one knows that \(W\) contains with \(u\) the opposite functor \(u^{\op}\). This is always the case, by Lemma~\ref{lem:vi4-bl-elementary}(c).

\begin{example}\label{ex:vi4-bl-first}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The class \(W_\infty\) of the usual weak equivalences is a basic localizer, by Proposition~\ref{prop:vi4-elements}(b).
\item For \(n\ge0\) let \(W_n\) be the class of the functors \(u\) for which \(|u|\) induces an equivalence of the \(n\)-truncations: bijections on \(\pi_0\) and isomorphisms on \(\pi_i\) for \(1\le i\le n\). In particular \(W_0\) consists of the functors that are bijective on connected components. These classes are basic localizers, because truncation commutes with colimits.
\item The class \(\Fl(\Cat)\) of all functors is a basic localizer. So is the class \(W_{\mathrm{gr}}\) that consists of the functors between non-empty categories and of the identity of the empty category.
\end{enumerate}
\end{example}
\sourcecredit{For~(b) see \citet[Section~9.2]{Cisinski2006}, for~(c) \citet[1.1.29--1.1.31]{Malt2005Book}.}

We write \(\Hot_W\) for the localization \(W^{-1}\Cat\), as Grothendieck does.

\begin{lemma}\label{lem:vi4-bl-elementary}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(W\) be a weak basic localizer. If two functors are joined by a chain of natural transformations and one of them belongs to \(W\), so does the other. A functor \(f\) belongs to \(W\) if there is a functor \(g\) such that \(gf\) and \(fg\) are joined to the identities by such chains. In particular a contractible category is \(W\)-aspheric, and a functor that has an adjoint belongs to \(W\).
\item Let \(W\) be a basic localizer, \(I\) a small category and \(F\to G\) a morphism of functors from \(I\) to \(\Cat\) such that \(F(i)\to G(i)\) belongs to \(W\) for every \(i\in I\). Then \(\int_IF\to\int_IG\) belongs to \(W\).
\item Let \(W\) be a weak basic localizer, or a class that satisfies \textup{(L1)} and \textup{(L5)} and for which \([1]\) is \(W\)-aspheric. If \(u\) belongs to \(W\), so does \(u^{\op}\).
\end{enumerate}
\end{lemma}
\sourcecredit{\citet[1.1.22, 1.4.8, 1.4.18 and~2.1.10]{Malt2005Book}. That (c) is true for weak basic localizers is also a note of Grothendieck in the margin of scan~80.}

Here \(\int_IF\) is the category of the pairs \((i,x)\) with \(i\in I\) and \(x\in F(i)\); an arrow from \((i,x)\) to \((j,y)\) consists of an arrow \(\alpha\colon i\to j\) and an arrow \(F(\alpha)(x)\to y\).

\begin{proof}
(a) Let \(h\colon[1]\times X\to Y\) be a natural transformation from \(f_0\) to \(f_1\). The two inclusions of \(X\) in \([1]\times X\) are right inverses of the projection, so they belong to \(W\) by (L2). If \(f_0\) belongs to \(W\), so does \(h\), and hence \(f_1\). The second assertion follows by (L1).

(b) The category \((\int_IF)/i\) has as objects the triples \((j,x,\alpha\colon j\to i)\) with \(x\in F(j)\). The functor \((j,x,\alpha)\mapsto F(\alpha)(x)\) to \(F(i)\) is left adjoint to the inclusion \(y\mapsto(i,y,\id)\). So \((\int_IF)/i\to(\int_IG)/i\) belongs to \(W\), and we apply (L4\('\)).

(c) For a small category \(B\) let \(\mathrm{Tw}(B)\) be the category whose objects are the arrows \(b_0\to b_1\) of \(B\), and whose arrows from \(b_0\to b_1\) to \(b_0'\to b_1'\) are the factorizations \(b_0\to b_0'\to b_1'\to b_1\) of the first one through the second. The functors
\[
  B\longleftarrow\mathrm{Tw}(B)\longrightarrow B^{\op}
\]
that send \(b_0\to b_1\) to \(b_0\) and to \(b_1\) are natural in \(B\). Both are fibrations, and their fibers have final objects. It is enough to show that these functors, or their opposites, belong to \(W\) for all \(B\).

Suppose that (L1) and (L5) hold and that \([1]\) is \(W\)-aspheric. Then (L2) holds, because \([1]\times C\) is fibered over \(C\) with the fibers \([1]\). So the proof of~(a) is valid, a category with a final object is \(W\)-aspheric, and the two functors belong to \(W\) by~(L5).

Suppose that \(W\) is a weak basic localizer. The opposites of the two functors are cofibrations whose fibers have initial objects. If \(X\) is cofibered over \(B\), then for every \(b\in B\) the inclusion \(X_b\to X/b\) has a left adjoint. So \(X/b\) is \(W\)-aspheric if \(X_b\) is, and the opposites of the two functors belong to \(W\) by~(L4).
\end{proof}

On scan~64 Grothendieck wants to express the final object axiom in terms of the homotopies that are defined by~\([1]\). He uses the following remark, which is not quite correct.

\begin{correction}\label{corr:vi4-bl-final-object}
According to scan~64 a category \(C\) has a final object if and only if there is a natural transformation from the identity of \(C\) to a constant functor, whose value would then be a final object. The category with one object and with the arrows \(1\) and \(p\), where \(pp=p\), has such a transformation, namely~\(p\), but it has no final object. The following is true. There is a natural transformation from the identity of \(C\) to a constant functor if and only if the category \(\overline C\) that one obtains from \(C\) by adding the images of all idempotent arrows has a final object.
\end{correction}

\begin{proof}
A natural transformation from the identity to the constant functor with the value \(c\) consists of an arrow \(t_x\colon x\to c\) for every object \(x\), such that \(t_yf=t_x\) for all \(f\colon x\to y\). For \(f=t_x\) we get \(t_ct_x=t_x\). So \(p=t_c\) is idempotent. Let \(c'\) be its image, with \(c\xrightarrow{r}c'\xrightarrow{i}c\), \(ir=p\) and \(ri=\id\). For every \(x\in C\) there is the arrow \(rt_x\colon x\to c'\). If \(u\colon x\to c'\) is any arrow, then \(iu=p(iu)=t_c(iu)=t_x\), so \(u=rt_x\). Therefore \(\Hom(x,c')\) has one element for every \(x\in C\), and also for the images of idempotent arrows. Conversely let \(c'\) be a final object of \(\overline C\). It is the image of an idempotent arrow \(c\to c\) of \(C\), and the composites \(x\to c'\to c\) form a natural transformation.
\end{proof}
\section{The usual weak equivalences are the smallest choice}\label{sec:vi4-bl-minimal}

On scan~72 Grothendieck suggests that the ordinary weak equivalences \(W_{(\mathrm{Cat})}\) might form the least class satisfying the axioms, but also that there might be finer notions, for instance one that leads to Whitehead's simple homotopy types. Two months later he reports, without giving the argument, that Quillen's theory proves this minimality of the ordinary weak equivalences \cite[scan~25]{GrothCote134-5}.

\begin{theorem}[Cisinski]\label{thm:vi4-bl-minimal}
Every basic localizer contains the class \(W_\infty\) of the usual weak equivalences.
\end{theorem}
\sourcecredit{\citet[Corollary~4.2.19]{Cisinski2006}. The theorem is true for weak basic localizers too \cite[Theorem~6.1.18]{Cisinski2006}. The following proof is different.}

\begin{proof}
Let \(W\) be a basic localizer. We say that a morphism \(K\to L\) of simplicial sets is a \(W\)-equivalence if the functor \(\Delta/K\to\Delta/L\) is one. We show in five steps that this is so for all weak equivalences of simplicial sets.

\emph{Step 1. Homotopies.} The category of \(\Delta/(\Delta^1\times K)\to\Delta/K\) over \(([n],x)\) is \(\Delta/(\Delta^1\times\Delta^n)\). It is contractible by the proof of Proposition~\ref{prop:vi4-simplices-test}(a). So \(\Delta^1\times K\to K\) is a \(W\)-equivalence. As in Lemma~\ref{lem:vi4-bl-elementary}(a) it follows that a morphism that is invertible up to chains of simplicial homotopies is a \(W\)-equivalence. There are two cases that we need. First, a trivial fibration \(K\to L\), that is, a morphism with the right lifting property for the inclusions
\(\partial\Delta^n\to\Delta^n\), has a section \(s\), and there is a homotopy over \(L\) between the identity of \(K\) and the composite \(K\to L\xrightarrow{s}K\). So it is a \(W\)-equivalence. Second, let \(\Lambda^n_k\subset\Delta^n\) be a horn. It consists of the simplices whose set of vertices, together with \(k\), is not all of \([n]\). The inequalities \(j\le\max(j,k)\ge k\) define homotopies \(\Delta^1\times\Lambda^n_k\to\Lambda^n_k\) from the identity to the map \(\max(-,k)\) and from the constant map \(k\) to the same map. So
\(\Lambda^n_k\) is contractible, and \(\Lambda^n_k\to\Delta^n\) is a \(W\)-equivalence.

\emph{Step 2. Amalgamated sums.} Let \(K\to L\) be a monomorphism that is a \(W\)-equivalence, let \(K\to K'\) be a morphism and \(L'=K'\amalg_KL\). We show that \(K'\to L'\) is a \(W\)-equivalence. With the notation of Section~\ref{sec:vi4-co-functors} let
\[
  T=\Delta/K'\vee_{\Delta/K}\Delta/L.
\]
It is the category \(\int F\) for the diagram \(\Delta/K'\leftarrow\Delta/K\to\Delta/L\). By Lemma~\ref{lem:vi4-bl-elementary}(b) \(\Delta/K'\vee_{\Delta/K}\Delta/K\to T\) belongs to \(W\), and the inclusion of \(\Delta/K'\) in the first of these categories is invertible up to natural transformations. So \(\Delta/K'\to T\) belongs to \(W\), and it remains to see that \(T\to\Delta/L'\) belongs to \(W\). By (L4) it is enough that its category \(T_x\) over every simplex \(([n],x)\) of \(L'\) is contractible. We have
\[
  T_x=\Delta/P'\vee_{\Delta/P}\Delta/Q,\qquad P'=K'\times_{L'}\Delta^n,\quad P=K\times_{L'}\Delta^n,\quad Q=L\times_{L'}\Delta^n.
\]
We call these three parts the first, the middle and the last one. The map from the complement of \(K\) in \(L\) to the complement of \(K'\) in \(L'\) is bijective, and an element of \(L\) over an element of \(K'\) belongs to \(K\).

If \(x\) belongs to \(K'\), then \(P'=\Delta^n\) and \(Q=P\). The arrows from the middle part to the two others show that \(T_x\) is contractible.

If \(x\) does not belong to \(K'\), it has exactly one preimage in \(L\). This defines a section \(y\colon\Delta^n\to Q\) of the projection \(\pi\colon Q\to\Delta^n\). It maps \(P'\subset\Delta^n\) to \(P\), and every element of \(Q\) that is not in \(P\) is in the image of \(y\). We contract \(T_x\) in three steps. Consider first the functor that sends an object \(c\in P\) of the last part to the corresponding object of the middle part, and that is the identity on all other objects. It has a natural transformation to the identity. Its image is
contained in the full subcategory \(T^1\) that is obtained by omitting the objects \(c\in P\) of the last part. Second, on \(T^1\) consider the functor that sends an object \(b\) of the middle part that is not in \(y(P')\) to the object \(\pi(b)\) of the first part, and that is the identity on all other objects. This is a functor: if there is an arrow from \(b\) to an object \(c\) of the last part of \(T^1\), then \(c\) is in the image of \(y\), so \(b\in y(P')\). The identity has a natural transformation to this functor. Third, in the resulting
subcategory \(T^2\) send every object \(a\) of the first part to the object \(y(a)\) of the middle part. This has a natural transformation to the identity. The full subcategory that remains consists of the objects \(y(t)\) of the middle part with \(t\in P'\) and of the objects \(y(t)\) of the last part with \(t\notin P'\). It is isomorphic to \(\Delta/\Delta^n\), and has a final object.

\emph{Step 3. Unions.} Let \(\lambda\) be a limit ordinal and \((K_\alpha)_{\alpha<\lambda}\) an increasing family of simplicial sets with union \(K_\lambda\), such that \(K_0\to K_\alpha\) is a \(W\)-equivalence for \(\alpha<\lambda\). Then \(K_0\to K_\lambda\) is one. To see this, regard \(\lambda\) as a category and consider the functors
\[
  \lambda\times\Delta/K_0\longrightarrow\int_{\alpha<\lambda}\Delta/K_\alpha\longrightarrow\Delta/K_\lambda.
\]
The first one belongs to \(W\) by Lemma~\ref{lem:vi4-bl-elementary}(b). The category of the second one over a simplex \(([n],x)\) that belongs to \(K_{\alpha_0}\) is deformed by the natural transformation \((\alpha,t)\to(\max(\alpha,\alpha_0),t)\) into the category \([\alpha_0,\lambda)\times\Delta/\Delta^n\). This is contractible, since the first factor has a smallest and the second one a final object. The category \(\lambda\) has a smallest object too, so \(\Delta/K_0\to\lambda\times\Delta/K_0\) belongs to \(W\).

\emph{Step 4. Weak equivalences of simplicial sets.} Let \(f\colon K\to L\) be a weak equivalence. By the small object argument it is a composite \(K\to K^\sharp\to L\), where the first morphism is a transfinite composite of amalgamated sums of inclusions of horns and the second one is a Kan fibration. By the preceding steps and transfinite induction the first one is a \(W\)-equivalence. The second one is a Kan fibration and a weak equivalence. So it is a trivial fibration, and a \(W\)-equivalence by Step~1.

\emph{Step 5. Categories.} Let \(u\colon A\to B\) belong to \(W_\infty\). Then \(N(u)\) is a weak equivalence, and \(\Delta/N(A)\to\Delta/N(B)\) belongs to \(W\). The functor \(\Delta/N(A)\to A\) that sends \(a_0\to\dots\to a_n\) to \(a_n\) is \(W\)-aspheric, because its category over \(a\) is \(\Delta/N(A/a)\), which is contractible by the proof of Proposition~\ref{prop:vi4-simplices-test}(a). The same holds for \(B\). So \(u\) belongs to \(W\).
\end{proof}

So there is no theory of simple homotopy types in this framework: every category \(\Hot_W\) is a localization of \(\Hot\).
\section{Basic localizers and maps of spaces}\label{sec:vi4-bl-dictionary}

By Theorem~\ref{thm:vi4-bl-minimal} a basic localizer \(W\) is determined by the maps \(|u|\) with \(u\in W\). We can now say which classes of maps occur.

\begin{theorem}\label{thm:vi4-bl-dictionary}
For a basic localizer \(W\) let \(\overline W\) be the class of the maps of \(\cS\) that are equivalent to a map \(|u|\) with \(u\in W\). Then \(W\) consists of the functors \(u\) with \(|u|\in\overline W\), and \(W\mapsto\overline W\) is a bijection between the basic localizers and the classes \(S\) of maps of \(\cS\) with the following properties.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item \(S\) contains the equivalences, and if two of the maps \(f\), \(g\), \(gf\) belong to \(S\), so does the third.
\item If \(I\) is a small category and \(F\to G\) is a morphism of functors \(I\to\cS\) such that \(F(i)\to G(i)\) belongs to \(S\) for every \(i\in I\), then \(\colim_IF\to\colim_IG\) belongs to \(S\).
\end{enumerate}
\end{theorem}
\sourcecredit{For classes of morphisms of simplicial sets in the place of the classes \(S\) this is the case \(A=\Delta\) of \citet[Theorem~4.2.15]{Cisinski2006}.}

These are the \emph{strongly saturated} classes of morphisms of \(\cS\) in the sense of \cite[Definition~5.5.4.5]{LurieHTT}. There one considers colimits over small \(\infty\)-categories, but these can be built from sums and amalgamated sums \cite[Proposition~4.4.2.6]{LurieHTT}. Stability under cobase change, which is also required there, is a consequence: for \(f\colon X\to Y\) in \(S\) and \(X\to X'\) the map \(X'\to X'\amalg_XY\) is the colimit of a morphism from the diagram \(X'\leftarrow X\to X\) to the diagram \(X'\leftarrow X\to Y\).

\begin{proof}
We use that \(\cS\) is the localization of \(\Cat\) at \(W_\infty\), and that for a small category \(I\) every diagram \(I\to\cS\) and every morphism of diagrams is represented by functors \(I\to\Cat\) and natural transformations \cite[Proposition~4.2.4.4]{LurieHTT}. The colimit of the diagram given by \(F\colon I\to\Cat\) is \(|\int_IF|\). By Proposition~\ref{prop:vi4-elements}(b) this is so because \((\int_IF)/i\) has the homotopy type of \(F(i)\).

Let \(W\) be a basic localizer. If \(u\) is a functor such that \(|u|\) is equivalent to \(|v|\) with \(v\in W\), then \(u\) and \(v\) are joined by a chain of commutative squares whose two other sides are usual weak equivalences. By Theorem~\ref{thm:vi4-bl-minimal} and (L1) it follows that \(u\in W\). So \(W\) is determined by \(\overline W\). Two composable maps of \(\cS\) are represented by two composable functors, and we obtain~(S1). Property~(S2) follows from Lemma~\ref{lem:vi4-bl-elementary}(b).

Conversely let \(S\) satisfy (S1) and~(S2), and let \(W\) be the class of the functors \(u\) with \(|u|\in S\). It satisfies~(L3) and the first two conditions of~(L1). For the third one let \(f\colon X\to Y\) and \(g\colon Y\to X\) be maps such that \(gf\) and \(fg\) belong to \(S\), and let \(T\) be the colimit of the sequence \(X\xrightarrow{f}Y\xrightarrow{g}X\xrightarrow{f}\cdots\). It is also the colimit of the sequence \(X\to X\to\cdots\) with the maps \(gf\). By~(S1) and~(S2) the map \(X\to T\) of the first term belongs to \(S\), since it is the
colimit of the maps from the constant sequence \(X\) to this sequence. In the same way the map \(Y\to T\) of the second term belongs to \(S\). As \(X\to T\) is the composite of \(f\) with \(Y\to T\), \(f\) belongs to \(S\), and so does \(g\). For~(L4\('\)) let \(u\colon A\to B\) be a functor over \(C\). Then \(|u|\) is the colimit over \(C\) of the maps \(|A/c|\to|B/c|\), by Proposition~\ref{prop:vi4-elements}(b). So \(W\) is a basic localizer, and clearly \(\overline W=S\).
\end{proof}

The proof of Theorem~\ref{thm:vi4-bl-minimal} and the first part of the last proof use the third condition of~(L1), the one on functors \(f\) and \(g\) with \(gf,fg\in W\), only in the case where \(gf\) is an identity, and by the second part of the proof the general case follows. So the version of the axioms in cote~134-5, in which only this case is required, defines the same notion.

On scan~72 Grothendieck expects that the categories \(\Hot_W\) are obtained from \(\Hot\) by inverting a saturated class subject to further conditions. He would like to state those conditions intrinsically in \(\Hot\), if possible. The theorem gives these conditions. They refer to homotopy colimits, which are not visible in the category \(\Hot\) alone, but in the derivator, or the \(\infty\)-category, of homotopy types.

\begin{corollary}\label{cor:vi4-bl-properties}
Let \(W\) be a basic localizer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A functor \(u\) belongs to \(W\) if and only if \(u^{\op}\) does.
\item \(W\) satisfies the fibration axiom~\textup{(L5)}, and the dual axiom for cofibered categories.
\item \(W\) is stable under products of two functors, under arbitrary sums, under retracts, and under filtered colimits in \(\Cat\).
\item In the category \([\Cat]\) of Section~\ref{sec:vi4-co-functors} \(W\) admits a calculus of left fractions.
\item The functor \(\Cat\to\Hot_W\) commutes with finite products and with arbitrary sums.
\item \(W\) is strongly saturated: a functor that becomes invertible in \(\Hot_W\) belongs to \(W\).
\end{enumerate}
\end{corollary}
\sourcecredit{For (a) to (c), (e) for finite sums, and~(f) see \citet[1.1.22, 2.1.3, 2.1.4, 2.1.9, 2.1.11 and~Section~2.4]{Malt2005Book} and \citet[Proposition~4.2.4]{Cisinski2006}.}

\begin{proof}
(a) \(|u^{\op}|=|u|\). (b) If \(X\) is fibered over \(B\), then \(|X|\) is the colimit of the spaces \(|X_b|\) over \(B^{\op}\).

(c) Sums are colimits. For a space \(Z=|C|\) the map \(f\times Z\) is the colimit of the constant diagram \(f\) over \(C\), so it belongs to \(S=\overline W\) if \(f\) does, and \(f\times g\) is a composite of two such maps. If \(f\) is a retract of \(g\), and \(g\to g\) is the corresponding idempotent, then \(f\) is the colimit of the sequence \(g\to g\to g\to\cdots\), because it is the colimit of the sequence \(f\to g\to f\to g\to\cdots\). Filtered colimits of categories commute with the formation of the nerve, and they are also colimits in \(\cS\).

(d) The proof of Theorem~\ref{thm:vi4-co-fractions}(a) applies. It uses only that \(W\) contains \(W_\infty\), and that by \eqref{eq:vi4-co-cograph}, (S1) and (S2) the functor \(Y\to X'\vee_XY\) belongs to \(W\) if \(X\to X'\) does.

(e) If a category \(M\) has finite products and a class \(W\) of its arrows contains the identities and is stable under products, then \(M\to W^{-1}M\) commutes with finite products, because the localization of \(M\times M\) at \(W\times W\) is \(W^{-1}M\times W^{-1}M\) and the functors \(\times\) and \(\Delta\) and their adjunction pass to the localizations. For sums let \(X=\coprod_{i\in I}X_i\) and let \(Y\) be a category. A family of arrows \(X_i\to Y\) of \(\Hot_W\) is given by functors \(f_i\colon X_i\to Y_i\) and \(s_i\colon Y\to Y_i\) with \(s_i\in W\).
Let \(Y'\) be the category that contains \(Y\) and all \(Y_i\) and in which an arrow from \(y\in Y\) to \(y'\in Y_i\) is an arrow \(s_i(y)\to y'\). By~(S2) \(Y\to Y'\) belongs to \(W\), and it has a natural transformation to each functor \(Y\to Y_i\to Y'\). So the family comes from the arrow \(X\to Y'\leftarrow Y\). Two arrows \(X\to Y\) of \(\Hot_W\) have a common denominator, so it remains to consider functors \(f,g\colon X\to Y\) such that \(f|_{X_i}\) and \(g|_{X_i}\) are equal in \(\Hot_W\) for every \(i\). There are \(t_i\colon Y\to Y_i\) in \(W\), finite ordered sets \(Z_i\) whose graphs are chains, and functors \(H_i\colon X_i\times Z_i\to Y_i\)
that join \(t_if|_{X_i}\) to \(t_ig|_{X_i}\). In order to have chains of bounded length we replace \(Y_i\) by \((X_i\times Z_i^+)\vee_{X_i\times Z_i}Y_i\), where \(Z_i^+\) is obtained from \(Z_i\) by adding a largest element. Then \(Y_i\) is replaced by a category with the same homotopy type, and \(t_if|_{X_i}\) and \(t_ig|_{X_i}\) are joined by six natural transformations. If \(Y'\) is formed as before with the new \(Y_i\), then \(f\) and \(g\) become equal in \([X,Y']\).

(f) Let \(f\) be invertible in \(\Hot_W\). As in the proof of Corollary~\ref{cor:vi4-co-saturated} it follows from~(d) that there are functors \(X\xrightarrow{f}Y\xrightarrow{g}Z\xrightarrow{h}T\) with \(gf\in W\) and \(hg\in W\). We show that this implies \(f\in W\). We work in \(\cS\) and write \(S\) for \(\overline W\). Let \(P=Y\amalg_XZ\) for the maps \(f\) and \(gf\), with the maps \(i\colon Y\to P\) and \(j\colon Z\to P\), and let \(q\colon P\to Z\) be the map with \(qi=g\) and \(qj=\id\). By cobase change \(i\) belongs to \(S\). As \(hqi=hg\) belongs to \(S\), so does \(k=hq\). For the
map \(\varepsilon=jq\) from \(P\) to itself we have \(k\varepsilon=hqjq=hq=k\). So \(\varepsilon\) belongs to \(S\). As \(jq=\varepsilon\) and \(qj=\id\) belong to \(S\), so do \(j\) and \(q\), by the last part of~(L1). Therefore \(g=qi\) belongs to \(S\), and so does \(f\).
\end{proof}

So the properties L~b) to L~d) on scan~80 hold for all basic localizers. We come to L~a) in Section~\ref{sec:vi4-bl-components}. For~(e) he asks whether the functor also commutes with infinite products. It does not, even for \(W=W_\infty\).

\begin{example}\label{ex:vi4-bl-products}
Let \(Z_n\) be the ordered set \(y_0<y_1>y_2<\cdots y_n\). Every \(Z_n\) is contractible. In the product \(\prod_nZ_n\) two elements in the same connected component are joined by a chain of some length \(N\), and so are their components in every \(Z_n\). So the families \((y_0)_n\) and \((y_n)_n\) belong to different components, and the product is not aspheric.
\end{example}

\subsection*{Coverings by sieves}

On scan~85 he adds to the list a ``Mayer--Vietoris axiom'' L~e): if a category is the union of two sieves \(C'\) and \(C''\), and if \(C'\), \(C''\) and \(C'\cap C''\) are \(W\)-aspheric, then so is the category. He writes that it is not obvious whether it follows from the other axioms, and that it would be fun to find a set of minimal conditions from which all conditions of ``\v{C}ech type'' follow. On scans~99--100 he deduces L~e) from the fibration axiom. One does not need it. Let a small category \(C\) be the union of a family \((C_i)_{i\in I}\) of sieves, and for a finite non-empty subset \(J\) of \(I\) let \(C_J\) be the intersection of the \(C_j\) with \(j\in J\).

\begin{proposition}\label{prop:vi4-bl-cech}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(W\) be a weak basic localizer, and let \(I\) be finite. If all \(C_J\) are \(W\)-aspheric, then \(C\) is \(W\)-aspheric.
\item Let \(W\) be a basic localizer and \(u\colon D\to C\) a functor. If \(u^{-1}(C_J)\to C_J\) belongs to \(W\) for every \(J\), then \(u\) belongs to \(W\).
\end{enumerate}
\end{proposition}
\sourcecredit{For two sieves, (a) is in \citet[Proposition~1.1.27]{Malt2005Book}.}

\begin{proof}
(a) Let \(P\) be the set of the non-empty subsets of \(I\) with the order for which \(J\le J'\) means \(J\supset J'\). For an object \(c\) of \(C\) let \(p(c)\) be the set of all \(i\) with \(c\in C_i\). If there is an arrow \(c\to c'\), then \(p(c')\subset p(c)\), because the \(C_i\) are sieves. So \(p\) is a functor \(C\to P\). Its category over \(J\) is \(C_J\), so it belongs to \(W\) by~(L4). The ordered set \(P\) has a smallest element, so it is contractible, and \(C\) is \(W\)-aspheric.

(b) For every \(c\in C\) the simplicial set \([n]\mapsto p(c)^{n+1}\) is contractible. We regard these simplicial sets as a simplicial presheaf on \(C\). Its component in degree~\(n\) is the sum over all \((i_0,\dots,i_n)\in I^{n+1}\) of the subpresheaf of the final presheaf that corresponds to the sieve \(C_{\{i_0,\dots,i_n\}}\). By passing to colimits over \(C^{\op}\) we see that \(|C|\) is the colimit over \(\Delta^{\op}\) of the spaces \(\coprod_{(i_0,\dots,i_n)}|C_{\{i_0,\dots,i_n\}}|\). The same is true for \(D\) and the sieves \(u^{-1}(C_i)\), and the assertion follows from~(S2).
\end{proof}

\subsection*{Localization functors}

If \(S\) is generated by a set of maps, then the localization can be described by local objects. A space \(Z\) is \emph{\(S\)-local} if \(\Map(Y,Z)\to\Map(X,Z)\) is an equivalence for every map \(X\to Y\) in \(S\). Then the inclusion of the \(S\)-local spaces in \(\cS\) has a left adjoint \(L\), and \(S\) is the class of the maps that \(L\) transforms into equivalences \cite[Proposition~5.5.4.15]{LurieHTT}. So \(\Hot_W\) is equivalent to the full subcategory of \(\Hot\) that consists of the \(S\)-local spaces. For \(W_n\) these are the spaces without homotopy groups in degrees greater than \(n\). In particular \(\Hot_{W_0}\) is the category of sets and \(\Hot_{W_1}\) the category
of groupoids up to equivalence and of isomorphism classes of functors.

It depends on the axioms of set theory whether every basic localizer is generated by a set. With Vop\v{e}nka's principle, a large cardinal axiom, this is so \cite[4.2.17]{Cisinski2006}. If there are no measurable cardinals, it is not so: then there is an idempotent functor on homotopy types for which the class of the maps that it transforms into equivalences is not generated by a set \cite[Theorem~6.4]{CasacubertaScevenelsSmith2005}.
\section{The axioms of the first list are not sufficient}\label{sec:vi4-bl-weak}

Grothendieck's definition on scan~78 requires (L1), (L3) and (L4) only. On scan~77 he says that he would be happy if he could prove strong saturation as a consequence of other formal properties, and on scan~80 that his proof of the stability under products does not carry over if one uses the localization axiom in the form (L4), as far as he can tell. Two months later he requires the strong form, leaving open whether the weaker form implies it \cite[scan~28]{GrothCote134-5}. It does not, and neither strong saturation nor stability under products follows from the three axioms.

Let \(G\) be the group with the generators \(a,b\) and the relation \(a^2=b^3\), the group of the trefoil knot. Let \(\theta\colon G\to\Z\) be the homomorphism with \(\theta(a)=3\) and \(\theta(b)=2\). We regard groups as categories with one object.

\begin{counterexample}\label{ce:vi4-bl-weak}
Let \(W\) be the class of the functors \(u\colon A\to B\) with one of the following two properties:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(u\) induces an equivalence \(|A|^+\to|B|^+\) of the plus constructions;
\item \(u\) induces isomorphisms in integral homology, and \(A\) has exactly two connected components.
\end{enumerate}
Then \(W\) satisfies \textup{(L1)}, \textup{(L3)} and \textup{(L4)}. The functor \(v=\theta\amalg\id_e\) from \(G\amalg e\) to \(\Z\amalg e\) belongs to \(W\), but \(v\times v\), \(v\amalg v\) and \(\theta\), which is a retract of \(v\), do not. So \(W\) is not stable under products, sums or retracts, it is not strongly saturated, and it does not satisfy \textup{(L4\('\))}.
\end{counterexample}
\sourcecredit{Whether there is a class that satisfies \textup{(L1)}, \textup{(L3)} and \textup{(L4)} but not \textup{(L4\('\))} was also asked by Campion \cite{CampionMO348949}. In an answer Cisinski expects that there are such classes. For a basic localizer \(W\) the smallest weak basic localizer for which all \(W\)-aspheric categories are aspheric is itself a basic localizer \cite[Corollaire~6.1.17]{Cisinski2006}. So these weak basic localizers are no examples.}

\begin{proof}
For a space \(X\) let \(X\to X^+\) be the plus construction of Quillen on every component, with respect to the largest perfect subgroup of the fundamental group. The functor \(X\mapsto X^+\) is left adjoint to the inclusion of the spaces whose fundamental groups have no non-trivial perfect subgroups. So the class \(S^+\) of the maps \(f\) for which \(f^+\) is an equivalence has the properties (S1) and~(S2). It contains \(X\to e\) exactly if \(X\) is acyclic, that is, if \(X\) has the integral homology of a point. It is contained in the class \(S_{\Z}\) of the maps that induce
isomorphisms in integral homology, since \(X\to X^+\) does.

If \(u\colon A\to B\) belongs to \(W\), then it is bijective on connected components. So for each cardinal number the functors in \(W\) between categories with this number of components are either those with \(|u|\in S^+\) or, if the number is two, those with \(|u|\in S_{\Z}\). Both classes satisfy~(L1), and so does \(W\). A category with a final object has one component, so~(L3) holds. If all categories \(A/b\) are \(W\)-aspheric, then they have one component and are acyclic, and \(|A|\to|B|\) is the colimit over \(b\in B\) of maps \(|A/b|\to e\) in \(S^+\). So it belongs to \(S^+\), and
(L4) holds.

The homomorphism \(\theta\) induces isomorphisms in homology: the space \(BG\) is the amalgamated sum of two circles along a circle, for the maps of degrees \(2\) and \(3\), so its homology is that of a circle, and \(\theta\) is the abelianization of \(G\). But \(G\) has no non-trivial perfect subgroup. A perfect subgroup is contained in the kernel of \(\theta\), and this kernel is a free group: it acts freely on the tree of the amalgamated sum, since the conjugates of \(\langle a\rangle\) and \(\langle b\rangle\), which are the stabilizers of the vertices, meet it trivially. A non-trivial subgroup of a free
group is free and not perfect. So \(BG^+=BG\), and \(\theta\) does not belong to \(W\). As \(G\amalg e\) has two components, \(v\) belongs to \(W\).

The categories \((G\amalg e)^2\) and \((G\amalg e)\amalg(G\amalg e)\) have four components, and on one of them \(v\times v\) and \(v\amalg v\) induce a functor that is not in \(S^+\): for \(v\amalg v\) this is \(\theta\), and for \(v\times v\) it is \(\theta\) too, on the component \(G\times e\). So they are not in \(W\). Since \(v\amalg v\) is a functor over the discrete category with two objects that induces \(v\) on both fibers, (L4\('\)) is not satisfied. Let \(G\amalg e\to G\) and \(\Z\amalg e\to\Z\) be the identity on the first component. They show that \(\theta\) is a retract of \(v\). A
retract of an isomorphism is an isomorphism, so \(\theta\) becomes invertible in \(\Hot_W\).
\end{proof}

So (L4\('\)) or (L5) has to be part of the definition if one wants a theory with the properties of Corollary~\ref{cor:vi4-bl-properties}. For the theory of test categories weak basic localizers are sufficient, as Grothendieck remarks on scan~78, and as Maltsiniotis shows in detail \cite[Chapter~1]{Malt2005Book}. In 2012 Maltsiniotis wrote that no example of a weak basic localizer was known that is not a basic localizer \cite[Remark~1.3]{Maltsiniotis2012}. The examples in \cite[Theorem~A(b),(c), pp.~3--4]{WeakLocalizers2026} are even strongly saturated.

It is also known what is missing. We say that \(W\) is \emph{stable under gluing} if it has the following property: if a small category \(C\) is the union of two sieves \(C'\) and \(C''\), and if \(C'\cap C''\to C'\) belongs to \(W\), then \(C''\to C\) belongs to \(W\).

\begin{theorem}\label{thm:vi4-bl-gluing}
Let \(W\) be a weak basic localizer that is stable under gluing.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(W\) is strongly saturated.
\item \(W\) is a basic localizer if and only if it is stable under filtered colimits, and also if and only if it is stable under sums.
\end{enumerate}
Every basic localizer is stable under gluing.
\end{theorem}
\sourcecredit{\cite[Theorem~B, p.~4]{WeakLocalizers2026} for strong saturation and filtered colimits, and for sums \cite[Theorem~24.21]{TomeVIB}. The proof given here is shorter. In Chapter~XVI of \emph{Les D\'erivateurs}, Corollaire~7.7.2, Grothendieck claims (L4\('\)) and strong saturation for classes that are stable under gluing and under filtered colimits and that satisfy a condition of accessibility.}

\begin{proof}
By \cite[Theorem~6.1.18]{Cisinski2006} \(W\) contains \(W_\infty\). As in the proof of Theorem~\ref{thm:vi4-bl-dictionary} it follows that \(W\) consists of the functors \(u\) with \(|u|\in S\), where \(S\) is the class of the maps that are equivalent to a map \(|u|\) with \(u\in W\), and that \(S\) has the property~(S1). It also has the last property in~(L1), because maps \(f\colon X\to Y\) and \(g\colon Y\to X\) of spaces are represented by functors \(\Delta/K\to\Delta/L\) and \(\Delta/L\to\Delta/K\), where \(K\) and \(L\) are Kan complexes.

For functors \(X'\leftarrow X\to Y\) let \(C=X'\vee_XY\), as in \eqref{eq:vi4-co-cograph}. The objects of \(X\) and \(Y\) form a sieve \(C'\), those of \(X\) and \(X'\) form a sieve \(C''\), and \(C'\cap C''=X\). There are homotopy equivalences \(C'\to Y\) and \(C''\to X'\), and the composite \(X\to C'\to Y\) is the given functor. So stability under gluing means that with \(X\to Y\) also the map \(|X'|\to|X'|\amalg_{|X|}|Y|\) belongs to \(S\), that is, that \(S\) is stable under cobase change. By~(S2) this is so for every basic localizer.

(a) The proofs of Theorem~\ref{thm:vi4-co-fractions}(a) and of Corollary~\ref{cor:vi4-bl-properties}(f) use only these properties of~\(S\).

(b) One direction is Corollary~\ref{cor:vi4-bl-properties}(c). For the other one we first note that \(S\) is stable under finite sums, because \(f\amalg g\) is the composite of \(f\amalg\id\) and \(\id\amalg g\), which arise from \(f\) and \(g\) by cobase change. An arbitrary sum of functors is a filtered colimit of finite sums. So it is enough to consider the case where \(W\), and hence~\(S\), is stable under sums.

Let \(F\to G\) be a morphism of diagrams \(F_1\leftarrow F_0\to F_2\) and \(G_1\leftarrow G_0\to G_2\) of spaces whose three components belong to \(S\). By two cobase changes we see that
\[
  F_1\amalg_{F_0}F_2\longrightarrow G_1\amalg_{F_0}G_2
\]
belongs to \(S\). The map \(G_1\amalg_{F_0}G_2\to G_1\amalg_{G_0}G_2\) arises by cobase change from the map \(G_0\amalg_{F_0}G_0\to G_0\) that is the identity on both summands. This map is a left inverse of a map \(G_0\to G_0\amalg_{F_0}G_0\), which arises from \(F_0\to G_0\) by cobase change. So both belong to \(S\), and \(S\) is stable under amalgamated sums of diagrams. Hence, as a full subcategory of the \(\infty\)-category of maps of \(\cS\), it is stable under amalgamated sums and under arbitrary sums, and therefore under all colimits
\cite[Propositions~4.4.2.6 and~4.4.2.7]{LurieHTT}. This is~(S2), and by Theorem~\ref{thm:vi4-bl-dictionary} \(W\) is a basic localizer.
\end{proof}

Neither stability under gluing nor the second condition in~(b) can be omitted. There is a strongly saturated weak basic localizer that is stable under sums and filtered colimits and not under gluing, and there is one that is stable under gluing and not under sums \cite[Theorem~A(b),(c) and \S\S3.2--3.3]{WeakLocalizers2026}. For the first class, \(W_{\rm tor}\), the tests on the fundamental groupoid and homology commute with disjoint unions. For the second, \(W_{\rm fin}\), take the circle given by a fixed point in the mapping torus of a degree-two map of the two-sphere. Its inclusion induces isomorphisms on integral homology and on the fundamental group. It fails on \(\pi_2\), since the universal cover is a telescope with second homology \(\Z[1/2]\). A countable sum of copies has infinitely many components on which the inclusion fails to be a weak equivalence, whereas the second class allows only finitely many.
\section{Connected components, and a characterization}\label{sec:vi4-bl-components}

A further property that Grothendieck would like to have is that the functors in \(W\) are bijective on connected components, that is, \(W\subset W_0\) (property L~a) on scan~78, later L~6) and Loc~4)). He writes that he can see little use for \(\Hot_W\) unless at least \(\pi_0\) is defined on it (scan~79). This is no additional condition, except in two cases.

\begin{theorem}[Cisinski]\label{thm:vi4-bl-components}
A basic localizer is either the class \(\Fl(\Cat)\) of all functors, or the class \(W_{\mathrm{gr}}\) of Example~\ref{ex:vi4-bl-first}\textup{(c)}, or it is contained in \(W_0\).
\end{theorem}
\sourcecredit{\citet[Proposition~9.3.2]{Cisinski2006}. We give a proof with local spaces. That non-empty \(f\)-local spaces are contractible if \(\pi_0(f)\) is not bijective is a theorem of Tai \cite[Corollary~4.5]{CasacubertaScevenelsSmith2005}.}

\begin{proof}
Let \(W\) be a basic localizer that contains a functor that is not bijective on connected components, let \(f\colon X\to Y\) be the corresponding map in \(S=\overline W\), and let \(S_f\subset S\) be the smallest class with the properties (S1) and~(S2) that contains \(f\). By \cite[Proposition~5.5.4.15]{LurieHTT} \(S_f\) is the class of all maps \(X'\to Y'\) such that \(\Map(Y',Z)\to\Map(X',Z)\) is an equivalence for all \(f\)-local spaces \(Z\). We show that every non-empty \(f\)-local space \(Z\) is contractible.

\emph{First case: \(\pi_0(f)\) is not surjective.} Then \(Y=Y_1\amalg Y_2\) with \(f(X)\subset Y_1\) and \(Y_2\ne\varnothing\), and the equivalence \(\Map(Y,Z)\to\Map(X,Z)\) factors through the projection \(p\) of \(\Map(Y,Z)=\Map(Y_1,Z)\times\Map(Y_2,Z)\) to the first factor. So \(p\) has a left inverse up to homotopy. Let \(a\in\Map(Y_1,Z)\) be a constant map. The map \(b\mapsto(a,b)\) from \(\Map(Y_2,Z)\) to the product has a constant composite with \(p\). So it is homotopic to a constant map, and by projection to the second factor so is the identity of
\(\Map(Y_2,Z)\). Therefore this space is contractible, and so is \(Z\), which is a retract of it by means of the constant maps.

\emph{Second case: \(\pi_0(f)\) is not injective.} Let \(x_0\) and \(x_1\) be points in different components of \(X\) such that \(f(x_0)\) and \(f(x_1)\) are in the same component of \(Y\). The evaluations at \(f(x_0)\) and at \(f(x_1)\) are homotopic maps from \(\Map(Y,Z)\) to \(Z\). Since \(Z\) is local, the evaluations at \(x_0\) and at \(x_1\) are homotopic maps from \(\Map(X,Z)\) to \(Z\). For \((z_0,z_1)\in Z\times Z\) there is the map from \(X\) to \(Z\) that is constant with the value \(z_0\) on the component of \(x_0\) and constant with the value \(z_1\) on the
rest of \(X\). By composition with \(Z\times Z\to\Map(X,Z)\) we see that the two projections \(Z\times Z\to Z\) are homotopic. So the identity of \(Z\) is homotopic to a constant map.

Hence all \(f\)-local spaces are empty or contractible, and \(S_f\) contains all maps between non-empty spaces. So \(W\) contains \(W_{\mathrm{gr}}\). If \(W\) contains a functor \(\varnothing\to C\) with \(C\ne\varnothing\), then by (L1) it contains \(\varnothing\to C\) for all \(C\), and hence all functors. If not, then \(W=W_{\mathrm{gr}}\).
\end{proof}

\begin{correction}\label{corr:vi4-bl-final}
Let \(W\) be a class of functors with the properties (L1) and~(L2). On scan~79 Grothendieck states that the homotopy relation defined by the intervals \(C\) that are \(W\)-aspheric over \(e\), that is, for which \(C\times X\to X\) belongs to \(W\) for all \(X\), is the canonical homotopy relation of \(\Cat\), except if \(\Hot_W\) is equivalent to the category with one arrow. There is a second exception: \(\Hot_W\) can also be equivalent to the ordered set \([1]\). This is the case for \(W=W_{\mathrm{gr}}\). In all other cases the statement is true.
\end{correction}

\begin{proof}
If all categories \(C\) that are \(W\)-aspheric over \(e\) are connected, then the two relations are equal, because the canonical relation is defined by the connected intervals and generated by \([1]\). Otherwise let \(C\) be such a category that is not connected. The initial object \(\varnothing\) and the final object \(e\) of \(\Cat\) are an initial and a final object of \(\Hot_W\). If \(C\) is empty, then all functors \(\varnothing\to X\) belong to \(W\), and \(\Hot_W\) is equivalent to the category with one arrow. If \(C\) is not empty, let \(c_0\) and \(c_1\) be objects in different components.
For two functors \(f,g\colon X\rightrightarrows Y\) there is a functor \(C\times X\to Y\) that induces \(f\) on \(\{c_0\}\times X\) and \(g\) on \(\{c_1\}\times X\), so \(f\) and \(g\) are equal in \(\Hot_W\). Therefore every non-empty category \(X\) is isomorphic to \(e\) in \(\Hot_W\): the composite \(X\to e\to X\) for an object of \(X\) is equal to the identity. So \(\Hot_W\) is equivalent to \([1]\), or to the category with one arrow if there is an arrow from \(e\) to \(\varnothing\).

For \(W=W_{\mathrm{gr}}\) every category with two objects and no other arrows than the identities is such a \(C\). A functor with empty target has an empty source, so there is no arrow from \(e\) to \(\varnothing\) in \(\Hot_W\).
\end{proof}

\subsection*{The usual weak equivalences as the largest choice}

In the margin of scan~72, where Grothendieck says that the usual weak equivalences might be the smallest choice, a later note withdraws that suggestion and proposes maximality instead, subject to one more condition on \(W\). By Theorem~\ref{thm:vi4-bl-minimal} the impression was correct. But there are also requirements for which the usual choice is the largest one, and even the only one that is not degenerate. He does not say which requirement he had in mind. The following is a natural one.

\begin{proposition}\label{prop:vi4-bl-base-change}
Let \(W\) be a basic localizer that is contained in \(W_0\), and suppose that \(\overline W\) is stable under base change in \(\cS\). Then \(W=W_\infty\).
\end{proposition}

\begin{proof}
We first show that a space \(F\) is contractible if \(F\to e\) belongs to \(\overline W\). As \(W\subset W_0\), the space \(F\) is connected. Let \(x\) be a point of \(F\). By (S1) the map \(x\colon e\to F\) belongs to \(\overline W\). Its fiber over \(x\) is the loop space \(\Omega F\), so \(\Omega F\to e\) belongs to \(\overline W\) as well. By induction \(\Omega^nF\) is connected for all \(n\), and all homotopy groups of \(F\) are trivial.

If \(f\) belongs to \(\overline W\), then \(F\to e\) belongs to \(\overline W\) for every fiber \(F\) of \(f\). So all fibers of \(f\) are contractible, and \(f\) is an equivalence.
\end{proof}

In the language of \(\infty\)-topoi this says that the \(\infty\)-topos \(\cS\) of the point has no subtopoi except itself and the empty one. This is known; compare \cite[Example~4.1.4]{AnelEtAl2026}.
\section{Homology with coefficients}\label{sec:vi4-bl-homology}

Let \(k\) be a commutative ring, \(k\ne0\). On p.~158 of \emph{Pursuing Stacks} Grothendieck considers morphisms of topoi. For a functor of small categories take the induced morphism of presheaf topoi. The three tests he proposes use cohomology with the ring itself, with every constant module and with arbitrary twisted coefficients in modules \cite[scan~71, p.~158]{GrothCote134-4}. He then varies the set of primes, adds a nonabelian condition in degree one and suggests bounding the degrees. We begin with the three individual tests. A \emph{local system} on a category is a functor to \(k\)-modules that transforms all arrows into isomorphisms.

\begin{proposition}\label{prop:vi4-bl-homology}
Let \(W^1_k\) be the class of the functors \(X\to Y\) that induce isomorphisms \(H^n(Y,k)\to H^n(X,k)\) for all \(n\), and \(W^2_k\) the class of those that induce isomorphisms \(H^n(Y,E)\to H^n(X,E)\) for all \(n\) and all \(k\)-modules \(E\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(W^1_k\) and \(W^2_k\) are basic localizers, and \(W^2_k\) is the class of the functors that induce isomorphisms in the homology with coefficients in \(k\).
\item If \(k\) is a field, or the ring \(\Z\), or a ring \(\Z/n\), then \(W^1_k=W^2_k\). For the ring \(\Z_p\) of the \(p\)-adic integers \(W^1_k\ne W^2_k\).
\item The class of the functors \(u\colon X\to Y\) that induce isomorphisms \(H^n(Y,F)\to H^n(X,u^*F)\) for all \(n\) and all local systems \(F\) of \(k\)-modules on \(Y\) is not stable under the ``two out of three'' property. So it is not a basic localizer.
\item The functors in \textup{(c)} that moreover induce an equivalence of the fundamental groupoids form a basic localizer.
\end{enumerate}
\end{proposition}
\sourcecredit{That the isomorphisms in homology with coefficients in \(k\) form a basic localizer is a special case of a theorem of Bousfield on the homology theories that are defined by spectra. See \citet[Theorems~10.2 and~11.1]{Bousfield1975} for the model structure on simplicial sets and \citet[Theorem~9.4.2 and Corollary~9.4.3]{Cisinski2006} for the passage to categories. In reading typescript p.~158, GPT-6 Astra (OpenAI, ChatGPT Pro) distinguished testing with \(k\), with all constant \(k\)-modules and with all local systems. Part~\textup{(b)} shows when the first two tests agree and gives a case where they differ.}

\begin{proof}
(a) The complexes of chains \(C_*(X,k)\) define a functor from \(\cS\) to the derived category of \(k\) that commutes with colimits, and the complexes of cochains transform colimits into limits. So the classes of maps that are transformed into isomorphisms have the properties (S1) and~(S2). Let \(D\) be the cone of \(C_*(X,k)\to C_*(Y,k)\). If \(R\Hom_k(D,E)=0\) for all \(k\)-modules \(E\), then \(D=0\), as one sees with the injective cogenerator \(E=\Hom_\Z(k,\Q/\Z)\). Indeed the cohomology in degree \(j\) of the dual with these coefficients is \(\Hom_\Z(H_j(D),\Q/\Z)\). Conversely a bounded below acyclic complex of free \(k\)-modules is contractible, by splitting the surjections onto cycles from the bottom degree upwards. Thus its dual with any coefficients is acyclic.

(b) Let \(A\) run through the homology groups of the cone of \(C_*(X,\Z)\to C_*(Y,\Z)\). Up to quasi-isomorphism this cone is a direct sum of its shifted homology groups. Indeed its cycles and boundaries are free abelian. Split the surjections from the chain groups onto the boundaries in the degree below. The resulting two-term complexes are free resolutions of the homology groups. The splitting need not be natural. Thus the functor belongs to \(W^1_k\) if and only if \(R\Hom_{\Z}(A,k)=0\) for all these \(A\), and to \(W^2_k\) if and only if \(A\otimes^L_{\Z}k=0\) for all of them. We have \(R\Hom_{\Z}(A,k)=R\Hom_k(A\otimes^L_{\Z}k,k)\). If \(k\) is a field or a ring \(\Z/n\), then the functor \(\Hom_k(-,k)\) is exact and faithful, and the two conditions are equivalent.

For \(k=\Z\) assume that \(R\Hom(A,\Z)=0\). Then \(R\Hom(A,\Z/p)=0\) for every prime \(p\). So \(\Hom(A,\Z/p)=0\) and \(A=pA\), and \(\Ext^1(A,\Z/p)=0\), which implies that \(A\) has no elements of order \(p\), since a subgroup \(\Z/p\) of \(A\) gives a surjective map from \(\Ext^1(A,\Z/p)\) to \(\Ext^1(\Z/p,\Z/p)\ne0\). So \(A\) is a vector space over \(\Q\). But \(\Ext^1(\Q,\Z)\ne0\), because it is the quotient of \(\Hom(\Q,\Q/\Z)\) by the image of the countable group \(\Hom(\Q,\Q)\). The former group contains the endomorphisms of \(\Q/\Z\) by precomposition with the quotient map. Already independent choices of zero or the identity on the primary summands give uncountably many endomorphisms. So \(A=0\).

For \(k=\Z_p\) let \(A=\Q\). The complex \(R\Hom(\Z[1/p],\Z_p)\) is the derived limit of the sequence \(\cdots\xrightarrow{p}\Z_p\xrightarrow{p}\Z_p\), and this is zero. Indeed the map on the product given by \(y_i=x_i-px_{i+1}\) for \(i\ge0\) has inverse
\[
  x_i=\sum_{j\ge0}p^j y_{i+j}
\]
by completeness and separatedness. These are the two terms in the dual of the telescope resolution, with generators \(e_i\mapsto p^{-i}\) and relations \(e_i-pe_{i+1}\). Since \(\Q\) is a \(\Z[1/p]\)-module, derived adjunction gives \(R\Hom_\Z(\Q,\Z_p)=0\). But \(\Q\otimes\Z_p\ne0\). So for the group \(\Q\), whose homology is \(\Z\) in degree~\(0\) and \(\Q\) in degree~\(1\), the functor \(B\Q\to e\) belongs to \(W^1_k\) but not to \(W^2_k\). Here \(B\Q\) denotes the one-object category of the additive group. The homology assertion follows by writing \(\Q\) as the union of its infinite cyclic subgroups, since the bar complex commutes with filtered unions.

(c) Let \(Y\) be a small category that has the homotopy type of the Poincaré homology sphere without an open ball. It has the integral homology of a point, and its fundamental group \(\Gamma\) is finite of order~\(120\). Indeed the quotient of \(S^3\) by the binary icosahedral group is an oriented closed three-manifold with perfect fundamental group. The group is the inverse image of the rotation group of order \(60\) under \(S^3\to\mathrm{SO}(3)\). Its commutator subgroup maps onto the perfect rotation group \(A_5\), and also contains \(-1\), the commutator of two lifts of half turns around perpendicular axes in a Klein four subgroup. Thus \(H_1=0\) and \(H_2=0\) by duality. Removing a ball kills the top class by excision and leaves the fundamental group unchanged by van Kampen. For an acyclic two-dimensional example see \cite[Example~2.38]{Hatcher2002}. Let \(y\) be an object. In the sequence \(e\xrightarrow{y}Y\to e\) the composite is the identity, and \(Y\to e\) induces isomorphisms for all local systems on \(e\), which are the \(k\)-modules. But \(y\) does not. For the local system \(F\) that belongs to the regular representation of \(\Gamma\) on \(k^\Gamma\) we have \(H^0(Y,F)=k\) and \(H^0(e,y^*F)=k^\Gamma\). The restriction is the inclusion of the constant functions.

(d) For functors that induce equivalences of the fundamental groupoids every local system on the source is the inverse image of one on the target. So (S1) is satisfied. The fundamental groupoid commutes with colimits. If \(X_i\to Y_i\) is a morphism of diagrams with the two properties and \(X\to Y\) is its colimit, then \(X\to Y\) induces an equivalence of the fundamental groupoids. For a local system \(F\) on \(Y\) the complex of cochains of \(Y\) with values in \(F\) is the limit of the complexes for the restrictions of \(F\) to the \(Y_i\), and the same holds for \(X\). So (S2) is satisfied.
\end{proof}

To interpret~(d), fix one component on each side and identify the fundamental groups with \(\Gamma\) by the given map. On cellular chains of the universal covers, with the lifted map, form the cone \(C\) over \(k[\Gamma]\). These are free modules, one generator for each cell downstairs. For a left \(k[\Gamma]\)-module \(M\), the equivariant cochains \(\Hom_{k[\Gamma]}(C,M)\) test the map with the corresponding local coefficients. Testing every \(M\) is equivalent to acyclicity of \(C\), by the argument of~(a) over the group ring. This can be checked after forgetting the action. Thus~(d) is precisely the test of homology on universal covers together with the condition on fundamental groupoids. Compare \cite[C.7, C.9 and C.13]{AstraGaloisVI} and Tome~VI.B, Chapter~25, on derived modules and covers.

For \(k=\Z\) the class in~(d) is \(W_\infty\), by the homology form of Whitehead's theorem applied to the covers \cite[Corollary~4.33]{Hatcher2002}. For \(k=\Q\) it is the class of the functors that induce equivalences of the fundamental groupoids and isomorphisms on the groups \(\pi_i\otimes\Q\) for \(i\ge2\). See Rivera, Wierstra and Zeinalian \cite[Theorem~3, (2) and (4), pp.~3, 10--11]{RWZrational}. They use local \emph{homology}. On the covers an acyclic cone splits over the group ring, so it remains acyclic after tensoring with every right module. Conversely the regular module recovers the cone.

\begin{proposition}\label{prop:vi4-bl-rings}
Let \(P\) be the set of the prime numbers that are not invertible in \(k\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(k\) has characteristic \(0\), then \(W^2_k=W^2_{k_0}\), where \(k_0\subset\Q\) is the ring of the fractions whose denominators are products of prime numbers not in \(P\).
\item If \(k\) has characteristic \(n>0\), then \(W^2_k=W^2_{\Z/n_0}\), where \(n_0\) is the product of the prime divisors of \(n\).
\end{enumerate}
So the rings of coefficients give one basic localizer for every set of prime numbers, and a further one for every finite non-empty set of prime numbers. No two of these are equal.
\end{proposition}
\sourcecredit{This is a case of a theorem of Bousfield. Every connective homology theory on CW pairs satisfying the direct limit axiom has the same acyclic spaces as ordinary homology with coefficients in a group \(E\), where \(E=\Z[J^{-1}]\) or \(E=\bigoplus_{p\in J}\Z/p\) for a set \(J\) of prime numbers. See \cite[Theorem~1.1, Theorem~4.5(i)--(ii) and §4.6]{Bousfield1974Types}, recalled in \cite[Proposition~4.1]{Bousfield1975}. Bousfield uses connectivity to pass from the Postnikov sections to a spectrum, and then compares the tests on the rational and prime Moore spectra (§§3.3--3.4 and Lemma~4.3). For the Eilenberg--Mac~Lane spectrum of \(k\) the prime test asks whether multiplication by \(p\) on the additive group of \(k\) is bijective, that is, whether \(p\) is a unit. The rational test distinguishes characteristic zero. For the direct argument with fields compare \cite[C.9]{AstraGaloisVI}. By our proposition the groups \(E\) of the second kind for infinite \(J\) do not come from a ring of coefficients.}

\begin{proof}
As in the preceding proof the functors of \(W^2_k\) are characterized by the condition \(A\otimes^Lk=0\) for certain abelian groups \(A\). For a prime number \(p\) the complex \(k\otimes^L\mathbf F_p\) is not zero if and only if \(p\in P\). Indeed this complex is the cone of multiplication by \(p\) and its degree-zero homology is \(k/pk\). For any field \(F\) one has
\[
  (A\otimes^L_\Z k)\otimes^L_\Z F \simeq
  (A\otimes^L_\Z F)\otimes^L_F(k\otimes^L_\Z F).
\]
Two nonzero complexes over a field have nonzero tensor product, by splitting off their homology. So \(A\otimes^Lk=0\) implies \(A\otimes^L\mathbf F_p=0\) for \(p\in P\).

(b) Here \(P\) is the set of the prime divisors of \(n\). If \(A\otimes^L\mathbf F_p=0\) for \(p\in P\), then \(A\otimes^L\Z/n=0\) by a composition series of \(\Z/n\), and \(A\otimes^Lk=(A\otimes^L\Z/n)\otimes^L_{\Z/n}k=0\). So the condition for \(k\) is the same as for \(\Z/n_0\).

(a) The ring \(k\) is an algebra over \(k_0\). So \(A\otimes k_0=0\) implies \(A\otimes^Lk=0\). Conversely assume that \(A\otimes^Lk=0\). Then multiplication by \(p\) is bijective on \(A\) for \(p\in P\), and \(A\otimes k_0\) is a vector space over \(\Q\). Since \(k\otimes\Q\ne0\) and \((A\otimes k_0)\otimes_{k_0}k=A\otimes k=0\), it is zero.

The map to a point from a Moore space in degree two with group \(\Z/p\) tests whether \(p\) is invertible. With group \(\Q\) it tests whether \(k\) has positive characteristic. These tests distinguish all the listed classes.
\end{proof}

\subsection*{The ring itself as coefficient group}

We can now say exactly when the first two tests on p.~158 agree. With \(P\) as in Proposition~\ref{prop:vi4-bl-rings}, both tests require homology equivalences modulo every \(p\in P\). The extra condition in each case is rational homology equivalence, required
\begin{itemize}
\item for \(W^2_k\) if and only if \(k\) has characteristic zero,
\item for \(W^1_k\) if and only if \(\Hom_\Z(\Q,k)\) or \(\Ext^1_\Z(\Q,k)\) is nonzero.
\end{itemize}
In the terminology of Bousfield the additive group in the second case is then not Ext-complete. This is the cohomology part of his acyclicity theorem \cite[§4.4, Theorem~4.5(iii)--(iv) and Theorem~4.7]{Bousfield1974Types}. In particular for a ring of characteristic zero with Ext-complete additive group, \(W^1_k\) strictly contains \(W^2_k\), as witnessed by \(B\Q\to e\). In positive characteristic the two groups in the criterion vanish, since an integer annihilating \(k\) acts invertibly on \(\Q\).

Here is the calculation for ordinary cohomology. Write \(A\) for a homology group of the integral chain cone as before. If \(R\Hom_\Z(A,k)=0\), apply \(R\Hom_\Z(A,-)\) to the cone of \(p\colon k\to k\). For \(p\in P\) this gives
\[
  R\Hom_{\F_p}(A\otimes^L_\Z\F_p, k\otimes^L_\Z\F_p)=0.
\]
The target complex has nonzero homology. Over a field any two nonzero complexes admit a nonzero map from the first to a shift of the second, so \(A\otimes^L_\Z\F_p=0\).

Suppose conversely that these prime tests hold. Put \(B=\Z[1/q\mid q\text{ prime},\ q\notin P]\). Since the primes in \(P\) already act bijectively on \(A\), the map \(A\otimes B\to A\otimes\Q\) is an isomorphism. As \(k\) is a \(B\)-algebra, derived adjunction gives
\[
 R\Hom_\Z(A,k)\simeq R\Hom_B(A\otimes\Q,k)
 \simeq R\Hom_\Q\bigl(A\otimes\Q,R\Hom_B(\Q,k)\bigr).
\]
The last coefficient complex is \(R\Hom_\Z(\Q,k)\) by the same localization adjunction. Thus vanishing is automatic if this complex is zero, and otherwise is equivalent to \(A\otimes\Q=0\). This proves the criterion.

The core \(c k\) of \(k\) in Chapter~\ref{ch:vi1-classifying} has the same characteristic and the same invertible primes as \(k\). Indeed for each invertible prime the elements \(p^{-1}\otimes1\) and \(1\otimes p^{-1}\) both invert \(p(1\otimes1)\). Hence the core gives the same \(W^2\). The prime argument also applies on the universal covers in Proposition~\ref{prop:vi4-bl-homology}(d), retaining the fundamental groupoid condition.

For ordinary homology this is Proposition~4.1 of Bousfield and Kan \cite{BKCore1972}. In their proof by splitting, Lemma~4.4 requires the intermediate \(c k\)-module \(N\) to be finitely \emph{presented}, as they explain in \cite[p.~409]{BKCore1973Correction}, crediting Hans Storrer. To see the role of the relations, write \(N\) with finitely many generators including \(1\), and finitely many relations. A retraction onto \(c k\) amounts to solving these relations in \(c k\) with the image of \(1\) prescribed. They have a solution in \(k\), hence in \(c k\) by purity \cite[Lemma~2.3 and §2.4]{BKCore1972}. Indeed the inclusion is pure over \(\Z\) and hence over \(c k\), since for modules over a solid ring the tensor products over the ring and over \(\Z\) agree. Apply injectivity after tensoring with the cokernel of the matrix of the finite system.

First take \(k\) Noetherian. Its core is Noetherian by the bounded torsion description in Chapter~\ref{ch:vi1-classifying}, so the finitely generated intermediate modules are finitely presented. Passing to their union gives injectivity on homology for \(c k\to k\). For general \(k\) take the filtered union of its finitely generated unital subrings and pass to the colimit of these injections. Both the core and homology commute with filtered colimits. There is no need to choose compatible splittings. Applied to the chain cone this gives one implication of the homology comparison. For the other, an acyclic bounded below complex of free \(c k\)-modules is contractible and stays so after extension to \(k\).

\subsection*{Several coefficients and a bound on the degrees}

For a family of constant coefficient groups or rings, take the intersection of the tests. This retains both properties of Theorem~\ref{thm:vi4-bl-dictionary}. In particular requiring all the tests with \(\Z/m\) for \(m\ge2\) prime to a given set of primes amounts to testing homology modulo every prime outside that set. An empty list imposes no condition.

For a fixed abelian group \(M\), isomorphisms on cohomology with coefficients in \(M\) in degrees \(0,\ldots,r\) amount to an equivalence on the spaces of maps into \(K(M,r)\). Indeed their components are the cohomology classes in degree \(r\), and at zero their \(i\)-th homotopy groups for \(1\le i\le r\) are the cohomology groups in degree \(r-i\), by suspension and representability for positive degrees and directly for a discrete target \cite[Theorem~4.57]{Hatcher2002}. Higher groups vanish and translation identifies the components. Thus this condition too gives a basic localizer, since maps into a fixed space take colimits to limits. The same calculation with sections of the associated bundle of Eilenberg--Mac~Lane spaces works for a prescribed local system on the target. In this case pullback of a section is precomposition over the target, and the homotopy groups at zero of the section space are the cohomology groups with that local system, as in Proposition~\ref{prop:vi4-postnikov-sections} and Section~\ref{sec:vi4-locally-constant}. For all such systems use the fundamental groupoid condition in~(d) to descend systems along an equivalence of groupoids. Without this condition the counterexample in~(c) already occurs in degree zero.
\section{The inspiring assumption for other localizers}\label{sec:vi4-bl-inspiring}

On scan~31 of cote~134-5 Grothendieck comes back to his ``inspiring assumption'' (Theorem~\ref{thm:vi4-inspiring}). One can make it for every category \(\Hot_W\): the category of the equivalences of \(\Hot_W\) with itself, and of the isomorphisms between them, should be equivalent to the category with one object and one arrow. He finds the assumption plausible in this generality. It is true for many basic localizers, but not for all.

\begin{theorem}\label{thm:vi4-bl-inspiring}
Let \(W\) be a basic localizer that is contained in \(W_1\), so that every functor in \(W\) induces an equivalence of the fundamental groupoids. Then every equivalence of \(\Hot_W\) with itself is isomorphic to the identity functor, by exactly one isomorphism. The identity functor of \(\Hot_W\) has exactly two endomorphisms. They are \(1\) and the endomorphism \(c\) that sends every connected component to a point.
\end{theorem}
\sourcecredit{The proof for \(W\subseteq W_1\) is due to Claude Opus~5.6 (max). For \(W=W_n\), \(1\le n<\infty\), compare \cite[Theorem~C]{InspiringAssumption2026}.}

Among these localizers are the \(W_n\) with \(1\le n\le\infty\) and those of Proposition~\ref{prop:vi4-bl-homology}(d). For the ring \(k=\Q\) the latter gives the homotopy types \(X\) whose groups \(\pi_i(X)\) with \(i\ge2\) are vector spaces over \(\Q\).

\begin{proof}
We go through the proof of Theorem~\ref{thm:vi4-inspiring} in Section~\ref{sec:vi4-modelizers} and use the notation of that section. Let \(S=\overline W\) be the class of maps of Theorem~\ref{thm:vi4-bl-dictionary}. It is stable under cobase change. If \(f,g\colon X'\to Y\) are maps with \(fs=gs\) in \(\Hot\) for a map \(s\colon X\to X'\) in \(S\), then there is a map \(t\colon Y\to Y'\) in \(S\) with \(tf=tg\). One obtains it by cobase change from \(X'\amalg_XX'\to X'\), which belongs to \(S\). So \(\Hot_W\) is obtained from \(\Hot\) by a calculus of left fractions. An arrow \(X\to Y\) of \(\Hot_W\) is given by maps \(X\to Y'\xleftarrow{t}Y\) with \(t\in S\), and two maps \(X\to Y'\) give the same arrow if and only if they become equal after composition with a map \(Y'\to Y''\) in~\(S\). For a small family of maps \(Y\to Y'_j\) in \(S\) there is a map \(Y\to Y'\) in \(S\) that factors through all of them, namely the amalgamated sum.

\emph{First step: groups.} Let \(G\) be a group, and let \(t\colon BG\to Y'\) belong to \(S\). By assumption \(Y'\) is connected with the fundamental group \(G\). So \(t\) has a left inverse \(Y'\to BG\), which also belongs to \(S\). It follows that \(\Hot_W(X,BG)=[X,BG]\) for every space \(X\). In particular \(\mathcal G\) is a full subcategory of \(\Hot_W\). By Corollary~\ref{cor:vi4-bl-properties}(e) finite products and sums in \(\Hot_W\) are the same as in \(\Hot\). As the maps in \(S\) are bijective on connected components, an equivalence of \(\Hot_W\) with itself respects connected objects and the decomposition into connected components.

\emph{Second step: property \textup{(K2)}.} Let \(f\colon X\to Y\) be an acyclic map between connected spaces, \(P\) the kernel of \(\pi_1(X)\to\pi_1(Y)\), and \(Z\) a connected space. Then \(f^*\colon\Hot_W(Y,Z)\to\Hot_W(X,Z)\) is injective, and its image consists of the arrows \(u\) such that for every \(p\in P\) the composite \(S^1\xrightarrow{p}X\xrightarrow{u}Z\) factors through the point. This follows from (K2) for the spaces \(Z'\) with a map \(Z\to Z'\) in \(S\). For the last part one needs one \(Z'\) for all \(p\in P\), and we have seen that there is one.

\emph{Third step: groups are dense.} For connected spaces \(X\) and \(Y\) the map
\[
  \Hot_W(X,Y)\longrightarrow\Hom\bigl(\Hot_W(-,X)|_{\mathcal G},\Hot_W(-,Y)|_{\mathcal G}\bigr)
\]
is bijective. To see this let \(\tau\) be a morphism between the two presheaves. For a map \(s\colon X\to X'\) in \(S\) the proof of Proposition~\ref{prop:vi4-density}, with the second step in the place of (K2), gives exactly one arrow \(u'\in\Hot_W(X',Y)\) with \(\tau(s^{-1}g)=u'g\) for all maps \(g\colon BH\to X'\). Let \(u\) be this arrow for \(s=\id_X\), and let \(f\colon BG\to X\) be an acyclic map. For \(g=sf\) we find \(u'sf=\tau(f)=uf\), and therefore \(u's=u\). Every arrow \(BH\to X\) of \(\Hot_W\) is of the form \(s^{-1}g\), and \(\tau(s^{-1}g)=u'g=us^{-1}g\). So \(\tau\) is induced by \(u\). It is induced by no other arrow, because \(u\) is determined by \(uf\).

\emph{Fourth step: recognizing groups.} In \(\Hot_W\) there need not be objects \(\Map(X,Y)\), so Lemma~\ref{lem:vi4-recognize-aspherical} has to be replaced. We show that a connected object \(Y\) of \(\Hot_W\) is isomorphic to an object of \(\mathcal G\) if and only if it has the following property. \emph{For connected \(X\) and \(Z\), every arrow \(Z\times X\to Y\) whose restriction to \(\{z\}\times X\), for a point \(z\) of \(Z\), factors through the point, factors through the projection \(Z\times X\to Z\).}

If \(Y=BG\), then the arrows \(Z\times X\to Y\) are the classes of the homomorphisms \(\pi_1(Z)\times\pi_1(X)\to G\), and the property holds. Conversely let \(Y\) have the property, and let \(Y\to Y'\) belong to \(S\). Then \(Y'\) has the property, too. Let \(Z\) be the component of the constant loops in \(\Map(S^1,Y')\), let \(\varepsilon\colon Z\to Y'\) be the evaluation at a base point of \(S^1\), and let \(\mathrm{ev}\colon Z\times S^1\to Y'\) be the evaluation map. The restriction of \(\mathrm{ev}\) to a point of \(Z\) factors through the point. So \(\mathrm{ev}\) is equal to \(\varepsilon\circ\mathrm{pr}_Z\) in \(\Hot_W\), and there is a map \(t\colon Y'\to Y''\) in \(S\) for which \(t\circ\mathrm{ev}\) is homotopic to \(t\varepsilon\circ\mathrm{pr}_Z\). In other words, two maps from \(Z\) to \(\Map(S^1,Y'')\) are homotopic, the map \(\gamma\mapsto t\gamma\) and the map that sends \(\gamma\) to the constant loop at the point \(t\varepsilon(\gamma)\). For \(i\ge1\) the group \(\pi_i(Z)\) contains \(\pi_{i+1}(Y')\) as the kernel of \(\varepsilon_*\). On this subgroup the first map is the homomorphism \(t_*\) to \(\pi_{i+1}(Y'')\subset\pi_i(\Map(S^1,Y''))\), and the second map is zero. A homotopy that moves the base point changes the homomorphisms of the homotopy groups only by an isomorphism. So \(t_*\) is zero on \(\pi_j(Y')\) for all \(j\ge2\).

We apply this again and again and obtain a sequence \(Y=Y_0\to Y_1\to Y_2\to\cdots\) of maps in \(S\) that are zero on \(\pi_j\) for all \(j\ge2\). Let \(T\) be its colimit. Then \(T\) is a connected space without homotopy groups in degrees \(\ge2\), so it belongs to \(\mathcal G\). By~(S2) the map \(Y\to T\) belongs to \(S\). So \(Y\) is isomorphic to \(T\) in \(\Hot_W\).

\emph{Conclusion.} The property in the fourth step is expressed in terms of the category \(\Hot_W\) alone. So every equivalence of \(\Hot_W\) with itself induces an equivalence of \(\mathcal G\) with itself. The statements from Lemma~\ref{lem:vi4-autoeq-abelian} to Proposition~\ref{prop:vi4-autoeq-groups} are about \(\mathcal G\) only, and with them and the steps above the proof of Theorem~\ref{thm:vi4-inspiring} can be repeated word for word. The endomorphism \(c\) is not \(1\) in \(\Hot_W\), because \(c_{S^1}\) is constant and \(\Hot_W(S^1,S^1)=[S^1,S^1]\).
\end{proof}

By Theorem~\ref{thm:vi4-bl-components} the basic localizers that are not contained in \(W_0\) are \(\Fl(\Cat)\) and \(W_{\mathrm{gr}}\). For these two \(\Hot_W\) has one object or two objects up to isomorphism, and for \(W_0\) it is the category of sets. In these three cases the assumption is clearly true. There remain the basic localizers that are contained in \(W_0\) but not in \(W_1\).

\begin{correction}[134-5, scan~31]\label{corr:vi4-bl-inspiring}
The assumption is not true for all basic localizers.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(W\) be the class of the functors that induce isomorphisms on the homology groups \(H_0\) and \(H_1\) with coefficients in \(\Z\). It is a basic localizer. Every equivalence of \(\Hot_W\) with itself is isomorphic to the identity functor. But the identity functor has an automorphism \(-1\) different from the identity. The monoid of its endomorphisms is \(\Z\) with the multiplication.
\item Let \(\mathcal V\) be the class of the groups in which every commutator \([x,y]=xyx^{-1}y^{-1}\) is central and satisfies \([x,y]^5=1\), and for a group \(G\) let \(V(G)\) be the smallest normal subgroup with \(G/V(G)\in\mathcal V\). Let \(W\) be the class of the functors that are bijective on connected components and that induce isomorphisms on the quotients \(\pi_1/V(\pi_1)\) of the fundamental groups. It is a basic localizer, and there is an equivalence of \(\Hot_W\) with itself that is not isomorphic to the identity functor.
\end{enumerate}
\end{correction}
\sourcecredit{The correction and its application to localizers are ours. For the category of the finitely generated free groups of a variety B.~Plotkin asked whether it can have an automorphism that is not isomorphic to the identity. Barbosa Fernandes and Tsurkov found such a variety, which consists of groups with \(x^4=1\) \cite[Theorem~9.1]{BarbosaFernandesTsurkov2019}. The multiplications \(xy[y,x]^m\) that we use in~(b) are in \cite[Proposition~2.2]{Tsurkov2007}.}

\begin{proof}
We first consider an arbitrary class \(\mathcal V\) of groups that is defined by laws and contains a group with more than one element. Let \(S\) be the class of the maps \(X\to Y\) such that \(\Map(Y,BG)\to\Map(X,BG)\) is an equivalence for all \(G\in\mathcal V\). It satisfies (S1) and~(S2), since \(\Map(-,BG)\) transforms colimits into limits. For a connected space \(X\) the space \(\Map(X,BG)\) corresponds to the groupoid whose objects are the homomorphisms \(\pi_1(X)\to G\), with the conjugations by elements of \(G\) as arrows, and these homomorphisms are trivial on \(V(\pi_1(X))\). So \(S\) contains the maps that are bijective on connected components and induce isomorphisms on the groups \(\pi_1/V(\pi_1)\). Conversely let \(X\to Y\) belong to \(S\). For a group \(G\ne1\) in \(\mathcal V\) the automorphisms of the constant map form the group of all functions on \(\pi_0(Y)\) or on \(\pi_0(X)\) with values in \(G\). So \(\pi_0(X)\to\pi_0(Y)\) is bijective. On each component the homomorphism of the groups \(\pi_1/V(\pi_1)\) is an isomorphism up to inner automorphisms, by Yoneda's lemma, and hence an isomorphism. So the functors in question form a basic localizer \(W\) by Theorem~\ref{thm:vi4-bl-dictionary}.

A sum of spaces \(BG_i\) with \(G_i\in\mathcal V\) is \(S\)-local, because the maps in \(S\) are bijective on connected components. For a space \(X\) with the components \(X_i\) the map from \(X\) to the sum of the spaces \(B(\pi_1(X_i)/V(\pi_1(X_i)))\) belongs to \(S\). So \(\Hot_W\) is equivalent to the full subcategory of \(\Hot\) that consists of the sums of spaces \(BG_i\) with \(G_i\in\mathcal V\).

(a) This is the case where \(\mathcal V\) consists of the abelian groups. The connected objects of \(\Hot_W\) form the category \(\Ab\). An endomorphism of the identity functor is determined by its values on the connected objects, and on them it is an endomorphism of the identity functor of \(\Ab\), that is, the multiplication by an integer. Conversely every integer \(n\) defines an endomorphism, the multiplication by \(n\) on all components. An equivalence of \(\Hot_W\) with itself respects sums and connected objects. The induced equivalence of \(\Ab\) with itself is isomorphic to the identity functor (see the proof of Lemma~\ref{lem:vi4-autoeq-abelian}), and the isomorphism extends to sums.

(b) For \(G\in\mathcal V\) let \(G_*\) be the set \(G\) with the multiplication
\[
  x*y=xy\,[x,y]^3.
\]
Commutators are central, and \([x,y]\) is multiplicative in \(x\) and in \(y\). So \((x*y)*z\) and \(x*(y*z)\) are both equal to \(xyz\,[x,y]^3[x,z]^3[y,z]^3\). The unit, the inverse and the powers of an element are the same in \(G_*\) as in \(G\). Since \(xy=[x,y]\,yx\), we have \(x*y=(y*x)\,[x,y]^{7}\). So the commutator of \(x\) and \(y\) in \(G_*\) is \([x,y]^7=[x,y]^2\), and \(G_*\) belongs to \(\mathcal V\). If one multiplies \(x*y\) by this commutator, one gets back \(xy\,[x,y]^5=xy\). So one can recover \(G\) from \(G_*\) by the same kind of formula. It follows that every group in \(\mathcal V\) is of the form \(G_*\), and that a map \(G\to H\) is a homomorphism if and only if it is a homomorphism \(G_*\to H_*\). In \(H\) the conjugation by \(h\) is \(x\mapsto x[h,x]\), and in \(H_*\) it is \(x\mapsto x[h,x]^2\). So the conjugation by \(h\) in \(H\) is the conjugation by \(h^3\) in \(H_*\), and the conjugation by \(h\) in \(H_*\) is that by \(h^2\) in \(H\). It follows that \(G\mapsto G_*\) defines an automorphism of the category of the groups in \(\mathcal V\) and of the outer homomorphisms. It extends to sums, and we obtain an equivalence \(F\) of \(\Hot_W\) with itself.

Suppose that there is an isomorphism \(\theta\) from the identity functor to \(F\). For \(G\in\mathcal V\) it is given by an isomorphism \(\theta_G\colon G\to G_*\), up to conjugation. For \(G=\Z\) this is the multiplication by \(e=1\) or \(e=-1\). As \(\theta\) is natural with respect to the homomorphisms \(\Z\to G\), the element \(\theta_G(x)\) is conjugate to \(x^e\) for every \(x\in G\), so it is the product of \(x^e\) and a commutator. Hence \(\theta_G([x,y])\), which is the commutator of \(\theta_G(x)\) and \(\theta_G(y)\) in \(G_*\), is equal to \([x^e,y^e]^2=[x,y]^2\). On the other hand \(\theta_G([x,y])\) is conjugate to the central element \([x,y]^e\), hence equal to it. So \([x,y]^{2-e}=1\), where \(2-e\) is \(1\) or~\(3\), and therefore \([x,y]=1\). But not all groups in \(\mathcal V\) are commutative. An example is the group of the upper triangular matrices of order \(3\) over \(\F_5\) with diagonal elements~\(1\).
\end{proof}

The groups in \(\mathcal V\) also give a short example for Plotkin's question. The functor \(G\mapsto G_*\) is an automorphism of the category of the finitely generated free groups of~\(\mathcal V\), and it is not isomorphic to the identity. For a natural isomorphism would be \(x\mapsto x^e\) with \(e=1\) or \(e=-1\), and from \((xy)^e=x^e*y^e\) one obtains \([x,y]^3=1\) or \([x,y]^4=1\) in the free group with the generators \(x\) and~\(y\), where \([x,y]\) has the order~\(5\).

So a good deal depends on the groups \(G\) for which \(BG\) is local. We do not know whether the assumption is true for the homology with coefficients in a ring \(k\), that is, for the localizers \(W^2_k\) of Proposition~\ref{prop:vi4-bl-homology}. For \(k=\Z\) at least the automorphism of~(a) does not occur. Let \(N\) be the group of the upper triangular matrices of order \(3\) over \(\Z\) with diagonal elements \(1\), and let \(z\) be the commutator of the two obvious generators \(x\) and~\(y\). As \(N\) is a central extension of \(\Z^2\) by \(\Z\), the space \(BN\) is the homotopy fiber of a map from \(B(\Z^2)\) to an Eilenberg--Mac~Lane space, so it is local. An automorphism of the identity functor that is \(-1\) on the circle would send \(z\) to \(z^{-1}\), and also to \([x^{-1},y^{-1}]=z\).
\section{Test categories relative to a basic localizer}\label{sec:vi4-bl-test}

Let \(W\) be a weak basic localizer. In all definitions of Sections~\ref{sec:vi4-test-conditions} and~\ref{sec:vi4-test-functors} one can replace ``aspheric'' by ``\(W\)-aspheric''. One obtains the notions of a \(W\)-test category, of a local, weak or strict \(W\)-test category, and of a \(W\)-test functor. For a presheaf \(F\) on \(A\) one considers the image of \(A/F\) in \(\Hot_W\). On scans~83--93 Grothendieck goes through the whole theory again in this generality. The proofs in Section~\ref{sec:vi4-test-conditions} remain valid, since they use only (L1), (L3) and~(L4), if one argues in Lemma~\ref{lem:vi4-homotopy-lemma}(a) as in Lemma~\ref{lem:vi4-bl-elementary}(a). In particular \(A\) is a local \(W\)-test category if and only if its Lawvere object is
\(W\)-aspheric over \(e\), and if \(A\) is a weak \(W\)-test category, then \(\PSh(A)\) is a model for \(\Hot_W\).

By Theorem~\ref{thm:vi4-bl-minimal} a test category is a \(W\)-test category for every basic localizer \(W\), and the same holds for the other notions. The larger \(W\) is, the weaker is the condition.

\subsection*{Total asphericity}

A non-empty small category \(A\) is \emph{totally \(W\)-aspheric} if the presheaves \(a\times b\) are \(W\)-aspheric for all \(a,b\in A\). For \(W=W_0\) this means that products of connected presheaves are connected, the condition of Section~\ref{sec:vi4-co-topoi}. Grothendieck also requires that \(A\) is \(W\)-aspheric. He knows that this is a consequence for the usual weak equivalences, and writes that for general \(W\) one would need a condition of \v{C}ech type (scan~88, Remark~2). If every non-empty presheaf on \(A\) has a point, he finds that the homotopy relation defined by the \(W\)-aspheric intervals is the canonical one, and that the condition on the Lawvere object is independent of \(W\) (scan~87). Both restrictions are superfluous.

\begin{proposition}\label{prop:vi4-bl-total}
Let \(A\) be a non-empty small category for which all presheaves \(a\times b\) with \(a,b\in A\) are \(W\)-aspheric.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(W\) is a weak basic localizer, then \(A\) is \(W\)-aspheric.
\item If \(W\) is a basic localizer, then two morphisms of presheaves on \(A\) that are homotopic with respect to connected intervals define the same arrow of \(\Hot_W\).
\item If \(W\) is a basic localizer that is contained in \(W_0\), then the following conditions are equivalent: \(A\) is a strict \(W\)-test category; the Lawvere object \(L_A\) is connected; \(A\) is not cofiltered; there are two arrows \(f,g\colon b\to a\) of \(A\) with \(fk\ne gk\) for all arrows \(k\) with target \(b\).
\item If \(W\) is a basic localizer that is contained in \(W_0\), then the homotopy relation of \(\PSh(A)\) that is generated by the intervals that are \(W\)-aspheric over \(e\) is the canonical one.
\end{enumerate}
\end{proposition}
\sourcecredit{(a) is in \citet[Proposition~1.6.1]{Malt2005Book}. The equivalence of the first two conditions in~(c), with ``aspheric'' instead of ``connected'', is Proposition~1.6.8 there.}

\begin{proof}
Let \(F\) and \(G\) be presheaves on \(A\). The category of the functor
\begin{equation}\label{eq:vi4-bl-product}
  A/(F\times G)\longrightarrow A/F\times A/G
\end{equation}
over the object \(((a,x),(b,y))\) is \(A/(a\times b)\). So \eqref{eq:vi4-bl-product} is \(W\)-aspheric.

(a) Let \(a\) be an object of \(A\). For \(F=a\) and \(G=e\) we see that \(A/a\to A/a\times A\) belongs to \(W\). As \(A/a\) has a final object, \(A/a\) and the projection \(A/a\times A\to A\) belong to \(W\). So \(A\) is \(W\)-aspheric.

(b) Let \(I\) be a connected presheaf with two points \(\delta_0\) and \(\delta_1\). They define two functors \(A\to A/I\). For an object \(a\) of \(A\) the objects \((a,\delta_0|_a)\) and \((a,\delta_1|_a)\) of \(A/I\) belong to the same component. So the composites \(e\xrightarrow{a}A\rightrightarrows A/I\) are equal in \(\Hot\), and by~(a) the two functors \(A\rightrightarrows A/I\) are equal in \(\Hot_W\). By \eqref{eq:vi4-bl-product} and Corollary~\ref{cor:vi4-bl-properties}(e) the image of \(A/(I\times F)\) in \(\Hot_W\) is the product of those of \(A/I\) and \(A/F\). So for every presheaf \(F\) the two morphisms \(F\to I\times F\) define the same arrow of
\(\Hot_W\), and so do their composites with a homotopy \(I\times F\to G\).

(c) If \(L_A\) is connected, then the law \(\cap\colon L_A\times L_A\to L_A\) is a homotopy between the identity of \(L_A\) and the constant morphism \(0\). By~(b) they are equal in \(\Hot_W\), so \(L_A\to e\) is invertible in \(\Hot_W\), and by~(a) and Corollary~\ref{cor:vi4-bl-properties}(f) \(L_A\) is \(W\)-aspheric. By \eqref{eq:vi4-bl-product} it is \(W\)-aspheric over \(e\), and \(A\) is a strict \(W\)-test category. Conversely, if \(A\) is a strict \(W\)-test category, then \(L_A\) is \(W\)-aspheric, and hence connected because \(W\subset W_0\).

An object of \(A/L_A\) is a sieve \(U\) of some \(A/a\). If \(U\) is empty, it belongs to the component of the section \(0\), and if it contains an arrow \(u\colon b\to a\), then its restriction along \(u\) is full, and it belongs to the component of the section \(1\). So \(L_A\) is connected if and only if \(0\) and \(1\) belong to the same component. In the proof of Theorem~\ref{thm:vi4-dichotomy} we have seen that \(A\) is cofiltered if this is not the case; that argument uses only that the presheaves \(a\times b\) are connected. If \(A\) is cofiltered, then the restriction of a non-empty sieve along any arrow is not empty,
and \(L_A\) is not connected. Finally, since \(a\times b\) is never empty, \(A\) is cofiltered if and only if any two arrows \(f,g\colon b\to a\) are equalized by some arrow~\(k\).

(d) An interval that is \(W\)-aspheric over \(e\) is connected. For the converse we proceed as in the proof of Proposition~\ref{prop:vi4-co-three}(d). If \(A\) is cofiltered, then \(|A/I|\) is a point for every connected presheaf \(I\). If not, then \(L_A\) is \(W\)-aspheric by~(c). The presheaf \(J\) constructed there is obtained from presheaves \(V\) and \(V\times L_A\) that are \(W\)-aspheric by amalgamated sums along a chain, so it is \(W\)-aspheric by (S2), and \(W\)-aspheric over \(e\) by \eqref{eq:vi4-bl-product}.
\end{proof}

So among the totally \(W\)-aspheric categories the test categories are characterized by a condition in which \(W\) does not occur. But the notion of total \(W\)-asphericity depends on \(W\). On scan~133 of cote~134-5 he asks whether it does, for basic localizers contained in \(W_0\). Proposition~\ref{prop:vi4-co-zero-connected} shows this for \(W_0\) and \(W_\infty\), and Proposition~\ref{prop:vi4-bl-truncated} below gives an example for \(W_{n-1}\) and \(W_n\) for each \(n\ge1\).

\subsection*{Functors with contractible values}

The criterion for functors with contractible values, Theorem~\ref{thm:vi4-co-functor}, remains true too.

\begin{proposition}\label{prop:vi4-bl-key}
Let \(W\) be a basic localizer that is contained in \(W_0\), and let \(A\) be a totally \(W\)-aspheric small category. Let \(i\colon A\to\Cat\) be a functor whose values are contractible, for the canonical homotopy relation of \(\Cat\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The presheaf \(i^*([1])\) on \(A\) is connected.
\item For every small category \(X\) the image of \(A/i^*(X)\) in \(\Hot_W\) is isomorphic to that of \(X\), functorially in \(X\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~66--70 and~89--93]{GrothCote134-4}; \citet[Theorem~1.7.13]{Malt2005Book}. For the corresponding statement on local test functors, which is Theorem~1 on scan~90, see \citet[Theorem~1.8.17 and Corollary~1.8.18]{Malt2020}.}

\begin{proof}
Assume~(i), and let \(X\) be a contractible category. The functor \(i^*\) commutes with products. So it transforms the natural transformations \([1]\times X\to X\) that join the identity of \(X\) to a constant functor into homotopies with respect to the connected interval \(i^*([1])\). By Proposition~\ref{prop:vi4-bl-total} the morphism \(i^*(X)\to e\) is invertible in \(\Hot_W\), and \(i^*(X)\) is \(W\)-aspheric.

Let \(C\) be a small full subcategory of \(\Cat\) that consists of contractible categories and contains the values of \(i\) and the ordered sets \([n]\). For every small category \(X\) the functors
\[
  A/i^*(X)\longrightarrow C/X\longleftarrow\Delta/N(X)\longrightarrow X
\]
are \(W\)-aspheric. For the first one the category over \((c,x)\) is \(A/i^*(c)\), and for the second one it is \(\Delta/N(c)\). The third one is the functor of Step~5 of the proof of Theorem~\ref{thm:vi4-bl-minimal}. This gives~(ii). Conversely (ii), for the contractible category \([1]\), implies that \(A/i^*([1])\) is \(W\)-aspheric, and it is connected because \(W\subset W_0\).
\end{proof}

In the lemma on scans~69--70 condition~(i) is not among the hypotheses. It cannot be omitted. For \(A=e\) and \(i(e)=e\) the category \(A/i^*(X)\) is the set of the objects of~\(X\). In Theorem~1 on scan~90 Grothendieck has the condition.

\subsection*{Local test functors}

Let \(M\) be a category with a saturated class of arrows \(W_M\), and let \(i\colon A\to M\) be a functor on a small category. For an object \(a\) of \(A\) let \(i_{/a}\) be the composite \(A/a\to A\to M\). On scans~89 and~90 Grothendieck calls \(i\) a weak test functor if \(A\) is a weak test category and \(i^*\colon M\to\PSh(A)\) is model preserving, and he calls it a test functor if moreover all \(i_{/a}\) are weak test functors. If one requires this only for the functors \(i_{/a}\), then \(i\) is a \emph{local test functor} (scan~91). For \(M=\Cat\) and functors with contractible values he proves that a local test functor on an aspheric
category is a test functor. For arbitrary functors he leaves the converse open. For the usual weak equivalences it is true.

\begin{proposition}\label{prop:vi4-bl-local-functor}
Let \(i\colon A\to M\) be a local test functor, with respect to the usual weak equivalences, on an aspheric category \(A\). Then \(i\) is a test functor.
\end{proposition}

\begin{proof}
For \(a\in A\) let \(\Phi_a\) be the functor \(m\mapsto|A/(a\times i^*(m))|\) from \(M\) to \(\cS\). By assumption \(W_M\) is the class of the arrows that \(\Phi_a\) transforms into equivalences, and \(\Phi_a\) induces an equivalence \(h\Phi_a\colon W_M^{-1}M\to\Hot\). Let \(\cM\) be the \(\infty\)-category obtained from \(M\) by inverting \(W_M\). Its homotopy category is \(W_M^{-1}M\), and \(a\mapsto\Phi_a\) is a functor from \(A\) to \(\Fun(\cM,\cS)\). We show that for every arrow \(a\to b\) of \(A\) the transformation \(\Phi_a\to\Phi_b\) is an equivalence.

By Theorem~\ref{thm:vi4-inspiring}(a) there is an isomorphism \(h\Phi_b\simeq h\Phi_a\), and by Theorem~\ref{thm:vi4-inspiring}(b) the endomorphism \(h\Phi_a\to h\Phi_b\simeq h\Phi_a\) is the identity or the endomorphism \(c\), which sends every component to a point. Assume that it is \(c\). Let \(N\) be the dihedral group of order~\(10\), and let \(m\) be an object of \(M\) with \(\Phi_a(m)\simeq\Phi_b(m)\simeq BN\). Then \(\Phi_a(m)\to\Phi_b(m)\) is homotopic to a constant map. Let \(E\) be the component of \(m\) in the largest \(\infty\)-groupoid contained in \(\cM\). The restrictions of \(\Phi_a\) and
\(\Phi_b\) to \(E\) correspond to spaces \(P_a\) and \(P_b\) over \(E\) with the fibers \(\Phi_a(m)\) and \(\Phi_b(m)\), and there is a map \(P_a\to P_b\) over \(E\). The space of the maps \(\Phi_a(m)\to\Phi_b(m)\) that are homotopic to constant maps is equivalent to \(\Phi_b(m)\), because \(BN\) has no homotopy groups in degrees \(\ge2\). So the map \(P_a\to P_b\) defines a section of \(P_b\to E\).

The group \(\pi_1(E)\) consists of the automorphisms of \(m\) in \(W_M^{-1}M\). By means of \(h\Phi_b\) it is isomorphic to the group of automorphisms of \(BN\) in \(\Hot\), which is \(\mathrm{Out}(N)\). The homomorphism \(\pi_2(E)\to\pi_1(\Phi_b(m))=N\) has values in the center of \(N\), so it is trivial. Therefore \(\pi_1(P_b)\) is an extension of \(\mathrm{Out}(N)\) by \(N\) with the obvious outer action, and since the center of \(N\) is trivial, it is isomorphic to \(\Aut(N)\). The section shows that the homomorphism \(\Aut(N)\to\mathrm{Out}(N)\) has a right inverse. But \(\Aut(N)\) is
the group of the maps \(x\mapsto rx+s\) of \(\F_5\) with \(r\ne0\), and \(N\) is the subgroup of the maps with \(r=\pm1\). So \(\mathrm{Out}(N)\) has order~\(2\), and all elements of \(\Aut(N)\) that are not in \(N\) have order~\(4\). This is a contradiction.

So the functor \(a\mapsto\Phi_a\) transforms all arrows of \(A\) into equivalences. As \(|A|\) is contractible, the transformations from the functors \(\Phi_b\) to the colimit of the \(\Phi_a\) are equivalences \cite[Corollary~4.4.4.10]{LurieHTT}. On the other hand the final presheaf on \(A\) is the colimit, as a presheaf of spaces, of the representable presheaves over \(a\in A\). It follows that the colimit of the spaces \(|A/(a\times i^*(m))|\) over \(a\in A\) is \(|A/i^*(m)|\). So the functor \(m\mapsto|A/i^*(m)|\) is isomorphic to \(\Phi_b\). As \(A\) is a test category, this means that \(i^*\) is model preserving.
\end{proof}

The endomorphism \(c\) of the identity functor of \(\Hot\) is the reason why it is not sufficient to consider the localizations as ordinary categories.

In the margin of scan~92 there is a further statement marked for verification. It is about the functor \(i_A^*\colon\Cat_{/A}\to\PSh(A)\) that sends a category \(C\) over \(A\) to the presheaf \(a\mapsto\Hom_{\Cat_{/A}}(A/a,C)\). It is right adjoint to the functor \(F\mapsto A/F\) with values in \(\Cat_{/A}\).

A related statement is condition~(i\('\)) in Proposition~3 on scan~87, with a note in the margin. It says that for a local \(W\)-test category \(A\) the functor \(i_A^*\colon\Cat\to\PSh(A)\) transforms all functors of \(W\) into \(W\)-aspheric morphisms, that is, into morphisms all of whose base changes are \(W\)-equivalences. If \(W\subset W_0\), this is not so for the inclusion of \(\{0\}\) in \([1]\), since its base change along the point \(1\) is \(\varnothing\to e\). The statement is correct for the functors \(C\to e\), and Grothendieck uses it only in this case.

\begin{correction}\label{corr:vi4-bl-over-a}
Let \(W\) be a weak basic localizer and \(A\) a local \(W\)-test category. According to the note in the margin of scan~92 the functor \(i_A^*\colon\Cat_{/A}\to\PSh(A)\) is model preserving. This is false if \(A\) is \(W\)-aspheric and \(W\subset W_0\). The following is true.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(C\to D\) be a functor over \(A\) between fibered categories over \(A\). It belongs to \(W\) if and only if \(i_A^*(C)\to i_A^*(D)\) is a \(W\)-equivalence of presheaves.
\item The functor \(F\mapsto A/F\) from \(\PSh(A)\) to \(\Cat_{/A}\) induces an equivalence of the localizations with respect to the \(W\)-equivalences.
\end{enumerate}
\end{correction}

\begin{proof}
Let \(A\) be \(W\)-aspheric, \(W\subset W_0\), and let \(a\) be an object of \(A\). It defines a functor \(e\to A\), which belongs to \(W\). Suppose that the presheaf \(i_A^*(e)\) is not empty, so that there is a functor \(A/b\to e\) over \(A\) for some \(b\). Then the projection \(A/b\to A\) sends all objects to \(a\) and all arrows to the identity of \(a\). So \(b=a\), and \(a\) has no endomorphism except the identity, because an endomorphism \(u\) is also an arrow of \(A/a\) from \(u\) to \(\id_a\). Therefore \(A/a\) has only one arrow, \(L_A(a)\) has two elements, and \(a\times L_A\) is the sum of two copies of \(a\).
This is impossible, because \(L_A\) is \(W\)-aspheric over \(e\). So \(i_A^*(e)\) is empty, and \(i_A^*(e)\to i_A^*(A)=e\) is not a \(W\)-equivalence.

(a) Let \(C\) be fibered over \(A\). We show that the functor \(\varepsilon_C\colon A/i_A^*(C)\to C\) that sends \((a,s\colon A/a\to C)\) to \(s(\id_a)\) is \(W\)-aspheric. This is enough, since \(\varepsilon_C\) is natural in \(C\). Let \(c\) be an object of \(C\) over \(a_0\in A\), and \(B=A/a_0\). The category of \(\varepsilon_C\) over \(c\) is \(A/i_A^*(C/c)\). A functor from \(A/a\) to \(C/c\) over \(A\) defines a functor \(A/a\to B\) over \(A\), that is, an arrow \(a\to a_0\). So \(A/i_A^*(C/c)=B/G\) for the presheaf \(G=i_B^*(C/c)\) on \(B\). As \(C\) is fibered over \(A\), the projection
\(q\colon C/c\to B\) has a right adjoint \(t\) over \(B\), which sends \(a\to a_0\) to a cartesian arrow over it with target \(c\). The unit \(\id\to tq\) is a functor \([1]\times C/c\to C/c\) over \(B\). By applying \(i_B^*\) we obtain a homotopy \(L_B\times G\to G\) between the identity of \(G\) and the composite \(G\to e\to G\). As \(B\) is a local \(W\)-test category, \(G\) is \(W\)-aspheric over \(e\) by Lemma~\ref{lem:vi4-homotopy-lemma}(a), and since \(B\) has a final object, \(B/G\) is \(W\)-aspheric.

(b) Let \(C\) be a category over \(A\), with the projection \(p\), and let \(C^+\) be the category of the triples \((a,c,u\colon a\to p(c))\). It is fibered over \(A\), and \(c\mapsto(p(c),c,\id)\) is a functor \(C\to C^+\) over \(A\) with the left adjoint \((a,c,u)\mapsto c\). So it belongs to \(W\). By~(a) there are natural \(W\)-equivalences \(A/i_A^*(C^+)\to C^+\leftarrow C\) over \(A\). For a presheaf \(F\) the category \(A/F\) is fibered over \(A\), and the composite \(A/F\to A/i_A^*(A/F)\to A/F\) is the identity. By~(a) the morphism \(F\to i_A^*(A/F)\) is a
\(W\)-equivalence. The same holds for \(i_A^*(A/F)\to i_A^*((A/F)^+)\). So \(C\mapsto i_A^*(C^+)\) defines a quasi-inverse.
\end{proof}

\subsection*{Truncated homotopy types}

For \(n\ge1\) let \(\Delta_{\le n}\) be the full subcategory of \(\Delta\) with the objects \([0],\dots,[n]\). For \(n=1\) its presheaves are the reflexive graphs.

\begin{proposition}\label{prop:vi4-bl-truncated}
Let \(n\ge1\). The category \(\Delta_{\le n}\) is a strict \(W_{n-1}\)-test category. So its presheaves are models for the homotopy types without homotopy groups in degrees \(\ge n\). It is neither a weak \(W_n\)-test category nor totally \(W_n\)-aspheric.
\end{proposition}
\sourcecredit{\citet[1.7.27]{Malt2005Book}; \citet[Proposition~9.2.17]{Cisinski2006}, where it is also shown that \(\Delta_{\le n}\) is a \(W\)-test category for a basic localizer \(W\) if and only if \(W\) contains \(W_{n-1}\).}

\begin{proof}
Let \(F\) be a presheaf on \(\Delta_{\le n}\) and \(X_F\) the simplicial set of dimension \(\le n\) that it generates. As \(F\) is obtained by attaching the presheaves \([m]\), \(m\le n\), along their boundaries, \(|\Delta_{\le n}/F|=|X_F|\) by Proposition~\ref{prop:vi4-elements}(a). If \(F\) is the restriction of a simplicial set \(Y\), then \(X_F\) is the \(n\)-skeleton of \(Y\), and \(|X_F|\to|Y|\) induces isomorphisms on \(\pi_i\) for \(i<n\). For the presheaves \([a]\times[b]\) and \(Y=\Delta^a\times\Delta^b\) this shows that \(\Delta_{\le n}\) is totally \(W_{n-1}\)-aspheric. The two arrows \([0]\to[1]\) are not equalized
by any arrow, so \(\Delta_{\le n}\) is a strict \(W_{n-1}\)-test category by Proposition~\ref{prop:vi4-bl-total}(c). For the same reason it would be a strict \(W_n\)-test category if it were totally \(W_n\)-aspheric.

If it were a weak \(W_n\)-test category, then every homotopy type without homotopy groups in degrees \(>n\) would be the \(n\)-truncation of \(|X_F|\) for some \(F\). Let \(K\) be an Eilenberg--Mac~Lane space with \(\pi_n(K)=\Z/2\), and suppose that it is the truncation of \(|X|\) for a simplicial set \(X\) of dimension \(\le n\). For \(n\ge2\) the space \(|X|\) is \((n-1)\)-connected, and \(\pi_n(|X|)=H_n(X,\Z)\) is a subgroup of the group of \(n\)-chains, hence free. For \(n=1\) the fundamental group of a graph is free. This is a contradiction.
\end{proof}
\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-bl-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~134-4}}\\* \addlinespace[0.35em]
64 & A category has a final object if and only if its identity is joined to a constant functor by a natural transformation. & Only up to images of idempotents: Correction~\ref{corr:vi4-bl-final-object}. \\ \addlinespace[0.35em]
69--70 & For functors \(i\) with contractible values one has \(W=(i_Ai^*)^{-1}(W)\) if \(i^*([1])\) satisfies a weak condition. & True: Proposition~\ref{prop:vi4-bl-key}. \\ \addlinespace[0.35em]
71 & A ring of coefficients gives three candidates for a basic localizer. & The first two give basic localizers. They can differ over a ring of characteristic zero. The twisted test needs a further condition on the fundamental groupoid. See Proposition~\ref{prop:vi4-bl-homology} and Section~\ref{sec:vi4-bl-homology}. \\ \addlinespace[0.35em]
72 & Are the usual weak equivalences the smallest basic localizer? & Yes (Cisinski): Theorem~\ref{thm:vi4-bl-minimal}. \\ \addlinespace[0.35em]
72 & Do Whitehead's simple homotopy types fit into this theory? & No, because of the same theorem. \\ \addlinespace[0.35em]
72 & Can one describe the categories \(\Hot_W\) as localizations of \(\Hot\) by conditions that have a meaning in \(\Hot\)? & Yes, if one admits homotopy colimits: Theorem~\ref{thm:vi4-bl-dictionary}. \\ \addlinespace[0.35em]
72, margin & The usual weak equivalences would be the largest choice, if one adds a requirement. & Stability under homotopy base change is such a requirement: Proposition~\ref{prop:vi4-bl-base-change}. \\ \addlinespace[0.35em]
76--77 & Is strong saturation a consequence of the other formal properties? & Yes for basic localizers in our sense: Corollary~\ref{cor:vi4-bl-properties}(f). Not from the axioms on scan~78: Counterexample~\ref{ce:vi4-bl-weak}. \\ \addlinespace[0.35em]
78 & Does the fibration axiom, with saturation and the interval axiom, imply the others? & Yes (Maltsiniotis): Section~\ref{sec:vi4-bl-axioms}. \\ \addlinespace[0.35em]
78--79, 100 & Property L~a): the functors in \(W\) are bijective on connected components. & It follows from the axioms, except in two cases (Cisinski): Theorem~\ref{thm:vi4-bl-components}. \\ \addlinespace[0.35em]
79 & The homotopy relation defined by \(W\) is the canonical one, except if \(\Hot_W\) is trivial. & There is one more exception: Correction~\ref{corr:vi4-bl-final}. \\ \addlinespace[0.35em]
79--80 & Properties L~b) and~L~c): does \(\Cat\to\Hot_W\) commute with sums and products? & Yes for arbitrary sums and for finite products: Corollary~\ref{cor:vi4-bl-properties}(e). Not for infinite products: Example~\ref{ex:vi4-bl-products}. \\ \addlinespace[0.35em]
80 & Property L~d): duality. & True, also for weak basic localizers: Lemma~\ref{lem:vi4-bl-elementary}(c). \\ \addlinespace[0.35em]
80 & Is the product of two \(W\)-equivalences a \(W\)-equivalence? & Yes for basic localizers in our sense. Not from the axioms on scan~78: Counterexample~\ref{ce:vi4-bl-weak}. \\ \addlinespace[0.35em]
85, 99--100 & Does the Mayer--Vietoris axiom L~e) follow from the other axioms? Which conditions imply all conditions of \v{C}ech type? & It follows from the axioms on scan~78, and for basic localizers all such conditions hold: Proposition~\ref{prop:vi4-bl-cech}. \\ \addlinespace[0.35em]
87 & In the totally aspheric case the homotopy relation and the condition on the Lawvere object do not depend on \(W\). & True, even without his assumption on points: Proposition~\ref{prop:vi4-bl-total}(c) and~(d). \\ \addlinespace[0.35em]
87 & \(i_A^*\) transforms the functors of \(W\) into \(W\)-aspheric morphisms. & Only for functors to the final category: Section~\ref{sec:vi4-bl-test}. \\ \addlinespace[0.35em]
88 & Does total \(W\)-asphericity imply that \(A\) is \(W\)-aspheric? & Yes: Proposition~\ref{prop:vi4-bl-total}(a). \\ \addlinespace[0.35em]
90 & A criterion for local test functors with contractible values. & True: \citet[Theorem~1.8.17 and Corollary~1.8.18]{Malt2020}. \\ \addlinespace[0.35em]
91 & Is a local test functor on an aspheric category a test functor, if its values are not contractible? & Yes, for the usual weak equivalences: Proposition~\ref{prop:vi4-bl-local-functor}. \\ \addlinespace[0.35em]
92, margin & For a local test category \(A\) the functor \(\Cat_{/A}\to\PSh(A)\) is model preserving. & Not in general, but for fibered categories over \(A\): Correction~\ref{corr:vi4-bl-over-a}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~134-5}}\\* \addlinespace[0.35em]
28 & Does the weaker form of the localization axiom imply the stronger one? & No: Counterexample~\ref{ce:vi4-bl-weak}. Yes together with stability under gluing and under sums: Theorem~\ref{thm:vi4-bl-gluing}. \\ \addlinespace[0.35em]
28, 33, 75 & The new axioms imply strong saturation, the fibration axiom and its dual, and the smallest basic localizer is the usual one. & True: Corollary~\ref{cor:vi4-bl-properties} and Theorem~\ref{thm:vi4-bl-minimal}. \\ \addlinespace[0.35em]
31 & The inspiring assumption holds for the categories \(\Hot_W\) of all basic localizers \(W\). & It holds for \(W\subset W_1\): Theorem~\ref{thm:vi4-bl-inspiring}. In general it is false: Correction~\ref{corr:vi4-bl-inspiring}. \\ \addlinespace[0.35em]
133 & Is total \(W\)-asphericity independent of \(W\)? & No: Proposition~\ref{prop:vi4-bl-truncated}. \\
\end{longtable}}

%% file: 09_asphericity.tex
\chapter{Asphericity structures}\label{ch:vi4-asphericity}

\section{The question}\label{sec:vi4-as-question}

In Chapter~\ref{ch:vi4-contractibility} the homotopy type of an object \(X\) of a category \(M\) was defined by means of contractible objects. What one needs for this construction is less. Grothendieck now suggests approaching modelizers through aspheric objects, which require less structure than contractible ones \cite[scan~2]{GrothCote134-5}. An \emph{asphericity structure} on \(M\) is a class of objects, called aspheric, that can be recognized by means of the morphisms from a small category of such objects. It is enough to define weak equivalences in \(M\) and a functor from \(M\) to homotopy types. After six weeks of other work Grothendieck develops this notion in June 1983, on scans~27--104 of cote~134-5. The basic tool are the aspheric functors
between small categories. In the end he thinks that the contractible objects are the more important notion after all (scan~104), but the theory of asphericity structures clarifies what they do.

On scans~10--26 he reviews his notes of the preceding weeks and makes a plan for the continuation. This review contains many questions. Those on derivators belong to Chapter~\ref{ch:vi5-derivator-beginnings}, those on abelian group objects to Chapters~\ref{ch:vi4-abelianization} and~\ref{ch:vi4-linearization}. We treat the others here, or indicate where the answer is found.

\subsection*{What was known}

A functor \(i\) is aspheric if and only if \(i^{\op}\) is cofinal in the sense of the theory of \(\infty\)-categories, and the main criterion is Quillen's Theorem~A. The smooth and proper functors that Grothendieck introduces on scan~17 were studied by Maltsiniotis \cite{Malt2005Book,Malt2005Asphericite}. Anel and Weinberger attach notions of smooth and proper maps to every fibration of categories, and find those of Grothendieck and those of geometry among the examples \cite{AnelWeinberger2024}. Cisinski extended the theory of test categories to topoi \cite{Cisinski2003Faisceaux}.

The asphericity structures of cote~134-5 were worked out by Maltsiniotis. The augmented edition of his book, of March 2020, contains a new chapter on them \cite[Chapitre~4]{Malt2020}. For an arbitrary weak basic localizer it treats the definition and the weak equivalences of an asphericity structure, the functor to homotopy types, the modelizing, aspheric and totally aspheric structures, the test functors with values in a category with such a structure, the aspherators, the asphericity structure that is generated by a contractibility structure, and the change of the localizer. The larger part of Section~\ref{sec:vi4-as-structures} is therefore known. We give the proofs because they become short if one uses homotopy types instead of categories. Four of Grothendieck's questions are not discussed there: whether there is essentially only one way to compare two test categories by aspheric functors (scans~39--40), which asphericity structures are generated by contractible objects (scans~63--64 and~86--87), how the contractible objects are determined by the aspheric ones (scans~70--85), and what a morphism of asphericity structures should be (scans~88--104). These questions are the main subject of this chapter.

Total asphericity is a well-known condition on the opposite category. A small category \(A\) is totally aspheric if and only if colimits over \(A^{\op}\) in the \(\infty\)-category of spaces commute with finite products, that is, if \(A^{\op}\) is \emph{sifted} in the sense of \cite[Section~5.5.8]{LurieHTT}. The corresponding notion for homotopy colimits of simplicial sets was introduced by Rosický, who also has the criterion by means of the diagonal functor \cite[Theorem~4.4]{Rosicky2007}.

The word ``structure d'asphéricité'' has a different meaning in \cite{Malt2005Asphericite}, where it denotes a class of functors.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Comparison of test categories.} An aspheric functor \(A\to B\) between test categories gives a comparison of the presheaves on \(B\) with those on \(A\). Grothendieck hopes that the category of these functors is simply connected if it is not empty. This is true for \(B=\Delta\) and totally aspheric \(A\). But the aspheric functors from the category \(\square\) of cubes to itself form a discrete category with four objects, and there are no aspheric functors from \(\Delta\) to \(\square\) (Theorem~\ref{thm:vi4-as-asph}). For strict test categories, of which he was thinking, it is true for further categories \(B\), but it is false in general (Theorem~\ref{thm:vi4-as-asph-strict}).
\item \emph{Contractible objects.} He determines when an asphericity structure is generated by contractible objects by two conditions. The second one is sufficient, and the first one is not (Proposition~\ref{prop:vi4-as-generated}). The presheaves on the category of cubes with diagonals form an asphericity structure that satisfies all other conditions but is not generated by contractible objects (Counterexample~\ref{ce:vi4-as-cart}).
\item \emph{Morphisms.} He does not find a satisfactory notion of morphism between asphericity structures. We propose one that does not require an adjoint functor (Definition~\ref{def:vi4-as-morphism}). It contains his results as special cases (Theorem~\ref{thm:vi4-as-morphism}).
\item \emph{Extension of functors to presheaves.} For an aspheric functor \(i\colon A\to B\) the functor \(i_!\) on presheaves need not transform aspheric presheaves into aspheric ones, not even for the projection \(\Delta\times\Delta\to\Delta\). It does so if \(i\) is fully faithful or if \(A=\Delta\) (Proposition~\ref{prop:vi4-as-shriek}).
\item \emph{Algebraic structures.} For every strict test category \(A\) the presheaves of groups on \(A\) are models for the pointed connected homotopy types, as he suspects. The same is true for all other algebraic structures that are defined by operations and identities (Theorem~\ref{thm:vi4-as-algebras}).
\item \emph{Topological spaces.} The topos of a space that has a finite triangulation is never modelizing, but the topos of the Hilbert cube is (Section~\ref{sec:vi4-as-topoi}).
\end{enumerate}
\section{Aspheric functors}\label{sec:vi4-as-functors}

Recall that a functor \(i\colon A\to B\) between small categories is aspheric if the category \(A/b\) is aspheric for every \(b\in B\). For a presheaf \(F\) on \(B\) let \(i^*F=F\circ i^{\op}\).

\begin{proposition}\label{prop:vi4-as-cofinal}
The following conditions on a functor \(i\colon A\to B\) between small categories are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(i\) is aspheric.
\item For every presheaf of spaces \(F\) on \(B\) the map \(\colim_{A^{\op}}i^*F\to\colim_{B^{\op}}F\) is an equivalence.
\item For every presheaf of sets \(F\) on \(B\) the functor \(A/i^*F\to B/F\) is a weak equivalence.
\item If a presheaf of sets \(F\) on \(B\) is aspheric, then so is \(i^*F\).
\end{enumerate}
If \(A\) and \(B\) are aspheric, they are also equivalent to:
\begin{enumerate}[label=\textup{(\roman*)},start=5]
\item \(i^*\) transforms weak equivalences of presheaves into weak equivalences.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~28--30]{GrothCote134-5}; \citet[Proposition~4.1.1.8 and Theorem~4.1.3.1]{LurieHTT}. For presheaves of sets and weak basic localizers see \citet[Proposition~1.2.9]{Malt2005Book}.}

\begin{proof}
Both sides of~(ii) commute with colimits in \(F\), and for \(F=b\) the map is \(|A/b|\to|B/b|\), whose target is a point. So (i) implies~(ii). By Proposition~\ref{prop:vi4-elements}(a), (iii) is the case of a presheaf of sets in~(ii). Clearly (iii) implies~(iv), and (iv) implies~(i), because \(b\) is an aspheric presheaf. Finally (iii) implies~(v). If (v) holds and \(A\) and \(B\) are aspheric, then an aspheric presheaf \(F\) has a weak equivalence \(F\to e_B\), so \(i^*F\to e_A\) is one, and (iv) follows.
\end{proof}

If \(A\) and \(B\) are not aspheric, (v) is a weaker condition. On scan~30 he gives the example of a discrete category \(B\), for which it is always satisfied.

\begin{remark}\label{rem:vi4-as-localizers}
Grothendieck states these propositions for an arbitrary basic localizer \(W\) (Chapter~\ref{ch:vi4-localizers}), and he calls a category aspheric if its functor to the final category belongs to \(W\). The equivalence of the conditions \textup{(i)}, \textup{(iii)} and~\textup{(iv)}, and of~\textup{(v)} if \(A\) and \(B\) are aspheric, holds in this generality. Over an object \((b,x)\) of \(B/F\) the category of the functor \(A/i^*F\to B/F\) is \(A/b\), so \textup{(i)} implies~\textup{(iii)} by the axiom that corresponds to Quillen's Theorem~A, and the other steps of the proof remain the same.

Two of his examples require that the functors in \(W\) are bijective on connected components. Let \(W\) be the class of the functors \(A\to B\) for which \(A\) and \(B\) are both empty or both non-empty. It is a basic localizer, and every non-empty category is aspheric for it. Let \(B\) be the discrete category with the objects \(b_0\) and \(b_1\), and \(A\) the subcategory with the object \(b_1\). The inclusion of the presheaf represented by \(b_0\) in the final presheaf is a weak equivalence on \(B\), and its restriction to \(A\) is not. So condition~\textup{(v)} is not empty for a discrete category \(B\), as it is on scan~30. On scan~34 he remarks that a functor from the final category to \(B\) is aspheric if and only if its value is an initial object. For the present \(W\) it is enough that this object has an arrow to every object of \(B\).
\end{remark}

\begin{proposition}\label{prop:vi4-as-stability}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Composites of aspheric functors are aspheric. If \(i\) and \(ji\) are aspheric, then \(j\) is aspheric. A functor that has a right adjoint is aspheric; in particular equivalences of categories are aspheric.
\item If \(i\colon A\to B\) is aspheric and \(B'\to B\) is a fibration, then \(A\times_BB'\to B'\) is aspheric. If \(i\) and \(i'\) are aspheric, so is \(i\times i'\).
\item Let \(A\) be a non-empty small category. The diagonal functor \(A\to A\times A\) is aspheric if and only if \(A\) is totally aspheric. If \(A\) is totally aspheric and \(i\colon A\to B\) and \(i'\colon A\to B'\) are aspheric, then \((i,i')\colon A\to B\times B'\) is aspheric.
\item If \(A\) is totally aspheric and there is an aspheric functor \(A\to B\), then \(B\) is totally aspheric.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~31--41]{GrothCote134-5}. For the first assertion of (c) see also \citet[Theorem~4.4]{Rosicky2007} and \citet[Section~5.5.8]{LurieHTT}.}

\begin{proof}
(a) follows from condition~(iii) of the preceding proposition. If \(i\) has the right adjoint \(g\), then \(A/b=A/g(b)\) has a final object.

(b) Let \(b'\) be an object of \(B'\) with the image \(b\). The functor \((A\times_BB')/b'\to A/b\) is a fibration whose fibers have final objects, because \(B'/b'\to B/b\) has this property. So it is a weak equivalence. The second assertion is clear since \((A\times A')/(b,b')=A/b\times A'/b'\).

(c) The category of the diagonal functor over \((a,b)\) is \(A/(a\times b)\). The second assertion follows by composition with \(i\times i'\).

(d) For \(b,b'\in B\) the presheaf \(i^*(b\times b')=i^*(b)\times i^*(b')\) is aspheric by \eqref{eq:vi4-product-formula}. So \(b\times b'\) is aspheric by condition~(iii) of Proposition~\ref{prop:vi4-as-cofinal}.
\end{proof}

So if \(A\) is totally aspheric and \(B\) is a local test category, an aspheric functor \(i\colon A\to B\) can only exist if both are strict test categories: \(i^*(L_B)\) is a separating interval of \(\PSh(A)\) that is aspheric, and one applies Theorem~\ref{thm:vi4-local-test}.

He calls a functor \(i\) \emph{coaspheric} if \(i^{\op}\) is aspheric. In the preceding review, on scan~17, he had introduced \emph{smooth} and \emph{proper} functors. They are defined by the base change property that holds in étale cohomology for smooth and for proper morphisms, and he had found, to his surprise, that fibrations are smooth, that cofibrations are proper, and that \(f\) is proper if and only if \(f^{\op}\) is smooth. The proofs are in \cite[Theorem~1.2 and Section~4]{Malt2005Asphericite} and \cite[Chapter~3]{Malt2005Book}.

\subsection*{The category of aspheric functors}

For a small category \(A\) let \(\Hot_A\) be the localization of \(\PSh(A)\) at the weak equivalences. An aspheric functor \(i\colon A\to B\) induces a functor \(i^*\colon\Hot_B\to\Hot_A\). If \(A\) and \(B\) are test categories, this is an equivalence, and in this way one can compare the models of homotopy types in \(\PSh(B)\) with those in \(\PSh(A)\). Let \(\mathrm{Asph}(A,B)\) be the category of aspheric functors, with all natural transformations. A natural transformation \(i\to i'\) induces an isomorphism between the functors \(i'^*\) and \(i^*\) on the localizations. So if \(\mathrm{Asph}(A,B)\) is
simply connected, one obtains a comparison that is unique up to a unique isomorphism, without speaking of \(\Hot\). On scan~39 Grothendieck hopes that for test categories \(\mathrm{Asph}(A,B)\) will be simply connected if nonempty, and on scan~40 that \(\mathrm{Asph}(\Delta,\square)\) may well be empty.

Here \(\square\) is the category of cubes in its simplest form. Its objects are the sets \([1]^n\), \(n\ge0\). An arrow \([1]^p\to[1]^q\) is a map each of whose \(q\) coordinates is one of the coordinates \(x_1,\dots,x_p\) or one of the constants \(0\) and \(1\), where every \(x_i\) occurs at most once and those that occur are in increasing order. This category has three automorphisms different from the identity: \(\kappa\) exchanges \(0\) and \(1\) in all coordinates, \(\rho\) reverses the order of the coordinates, and there is \(\kappa\rho\).

\begin{theorem}\label{thm:vi4-as-asph}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\) be totally aspheric. If \(\mathrm{Asph}(A,\Delta)\) is not empty, then it is aspheric.
\item Let \(A\) be totally aspheric, and let \(B\) have products of two objects. Suppose that for \(b,y\in B\) the presheaf \(\uHom(b,y)\colon b'\mapsto\Hom(b'\times b,y)\) on \(B\) is aspheric. If \(\mathrm{Asph}(A,B)\) is not empty, then it is aspheric.
\item The only aspheric functors from \(\square\) to \(\square\) are the four automorphisms \(1,\kappa,\rho,\kappa\rho\), and the only natural transformations between them are the identities. So \(\mathrm{Asph}(\square,\square)\) is a discrete category with four objects.
\item Every functor from \(\Delta\) to \(\square\) is constant. In particular \(\mathrm{Asph}(\Delta,\square)\) is empty.
\end{enumerate}
\end{theorem}
\sourcecredit{For (b) see \citet[scans~42--44 and~85--86]{GrothCote134-5} and \citet[4.1.44 and~4.1.45]{Malt2020}.}

\begin{proof}
Let \(C\) be a non-empty category with a functor \(*\colon C\times C\to C\) and natural transformations \(x\to x*y\leftarrow y\), or natural transformations in the opposite direction. For a fixed object \(c\) the identity of \(C\) is then joined to the constant functor \(c\) through \(x\mapsto x*c\). So \(C\) is aspheric.

(a) Let \([m]*[n]=[m+n+1]\) be the concatenation. We show that the functor \(*\colon\Delta\times\Delta\to\Delta\) is aspheric. The category \((\Delta\times\Delta)/[p]\) consists of the elements of the bisimplicial set whose elements in degree \((m,n)\) are the pairs of \(\alpha\colon[m]\to[p]\) and \(\beta\colon[n]\to[p]\) with \(\alpha(m)\le\beta(0)\). For fixed \(\beta\) the \(\alpha\) form the simplex \(\Delta^{\beta(0)}\). So for fixed \(n\) the colimit over \(m\) in \(\cS\) is the set of all \(\beta\), and the colimit over \(n\) of these sets is \(|\Delta^p|\), a point. For \(i,i'\in\mathrm{Asph}(A,\Delta)\) the functor
\(i*i'\) is aspheric by Proposition~\ref{prop:vi4-as-stability}(c), and the inclusions \([m]\to[m]*[n]\leftarrow[n]\) give \(i\to i*i'\leftarrow i'\).

(b) Let \(i,i'\colon A\to B\) be functors, with \(i\) aspheric. For \(y\in B\) consider the presheaf \(P(a,a')=\Hom(i(a)\times i'(a'),y)\) on \(A\times A\). For fixed \(a'\) it is the presheaf \(i^*\uHom(i'(a'),y)\), which is aspheric. So the colimit of \(P\) over \((A\times A)^{\op}\) is \(|A|\), which is a point. The diagonal functor of \(A\) is aspheric, so the presheaf \(P(a,a)=\Hom(i(a)\times i'(a),y)\) is aspheric. This means that \(i\times i'\) is aspheric. The projections are natural transformations \(i\leftarrow i\times i'\to i'\).

(c) Let \(F\colon\square\to\square\) be aspheric, and \(I=[1]\in\square\). We write \(F([1]^n)=[1]^{S_n}\), where \(S_n\) is the finite ordered set of the coordinates. Consider the cubical set \(T=F^*(I)\). By the definition of \(\square\) we have \(T_n=S_n\amalg\{0,1\}\), and for every arrow \(f\colon[1]^m\to[1]^n\) the map \(T(f)\colon S_n\amalg\{0,1\}\to S_m\amalg\{0,1\}\) preserves \(0\) and \(1\), is injective on the inverse image of \(S_m\), and preserves the order there. The elements \(0\) and \(1\) of \(T_n\) are the
degenerate cubes at the two vertices \(0,1\in T_0\).

Let \(s\in S_n\), \(n\ge1\), and suppose that \(s\) has a face \(e=T(\delta)(s)\) that belongs to \(S_{n-1}\), for a face map \(\delta\colon[1]^{n-1}\to[1]^n\). Let \(\sigma\colon[1]^n\to[1]^{n-1}\) be the projection with \(\sigma\delta=1\). Then \(T(\sigma)(e)\) has the same image \(e\) under \(T(\delta)\). As \(T(\delta)\) is injective on the inverse image of \(S_{n-1}\), we get \(s=T(\sigma)(e)\). So a cube of \(T\) that is not degenerate only has faces in \(\{0,1\}\). In particular the elements of \(S_0\) are isolated vertices, and since \(T\) is
aspheric, \(S_0\) is empty and \(T_0=\{0,1\}\). The faces of a non-degenerate cube of dimension \(n\ge2\) meet, so they are all equal to \(0\) or all equal to \(1\). It follows that \(T\) is obtained from a graph with the vertices \(0\) and \(1\) by attaching spheres of dimensions \(\ge2\) at the vertices. As \(T\) is aspheric, there are no spheres, and the graph has exactly one edge, which joins \(0\) and \(1\). So \(S_1\) has one element \(t\), and \(S_n\) consists of the \(n\) elements \(t_i=T(\sigma_i)(t)\), where
\(\sigma_i\) is the \(i\)-th projection \([1]^n\to[1]\).

The edge \(t\) goes from \(0\) to \(1\) or from \(1\) to \(0\). On \(S_2\) there are the two orders \(t_1<t_2\) and \(t_2<t_1\). For \(i<j\) there is an arrow \([1]^2\to[1]^n\) whose coordinates with the numbers \(i\) and \(j\) are \(x_1\) and \(x_2\) and whose other coordinates are \(0\). It shows that \(t_i<t_j\) in \(S_n\) if and only if \(t_1<t_2\) in \(S_2\). So there are four possibilities for \(F\), and they are realized by the four automorphisms.

Let \(\eta\colon F\to G\) be a natural transformation between two of them. If exactly one of them involves \(\kappa\), then \(\eta_1\colon[1]\to[1]\) exchanges the end points, and this is not an arrow of \(\square\). So \(\eta_1\) fixes the end points, and it is the identity. The coordinates of \(\eta_n\) are determined by \(\eta_1\) and the projections. If exactly one of the functors involves \(\rho\), then \(\eta_2\) is the exchange of the two coordinates, which is not an arrow of \(\square\). So \(F=G\) and \(\eta\) is the identity.

(d) Let \(F\colon\Delta\to\square\) be a functor and \(F([n])=[1]^{S_n}\). As before the simplicial set \(T=F^*(I)\) is given by \(T_n=S_n\amalg\{0,1\}\), and the operators are injective on the inverse images of the sets \(S_m\). Let \(s\in S_n\) with \(n\ge1\). Then \(d_1s_0s=s=d_1s_1s\), so \(s_0s=s_1s\), and by applying \(d_0\) we get \(s=s_0d_0s\). So all simplices of positive dimension are degenerate, and \(T\) is a constant simplicial set. Therefore all arrows of \(\Delta\) induce bijections of the \(S_n\) that preserve the order, and \(F\) is constant. For a constant functor \(F\) the
simplicial set \(F^*(I)\) has more than one component.
\end{proof}

The equivalences of \(\Hot_\square\) with itself that are defined by \(\kappa\), \(\rho\) and \(\kappa\rho\) are canonically isomorphic to the identity. This follows from Proposition~\ref{prop:vi4-as-cofinal}(iii), which compares both sides with \(\Hot\). But one does not see it if one only uses natural transformations between aspheric functors.

\subsection*{Strict test categories}

The category \(\square\) is a test category but not a strict one (Section~\ref{sec:vi4-tc-examples}), although Grothendieck believes it to be one when he writes these pages (scan~37). For strict test categories there are more cases in which his hope is fulfilled, but in general it is not.

We use two further categories of cubes. In \(\square_{\mathrm{conn}}\) the coordinates of an arrow \([1]^p\to[1]^q\) are the constants \(0\) and \(1\) and the maxima \(\max_{i\in J}x_i\) for non-empty sets \(J\subset\{1,\dots,p\}\), where the sets \(J\) that belong to different coordinates are disjoint and follow each other in the order of the coordinates: if \(J\) belongs to an earlier coordinate than \(J'\), then all elements of \(J\) are smaller than those of \(J'\). The category \(\square_{\mathrm{cart}}\) of cubes with diagonals is that of Theorem~\ref{thm:vi4-co-cubes}: the coordinates are arbitrary elements of \(\{x_1,\dots,x_p,0,1\}\).

\begin{theorem}\label{thm:vi4-as-asph-strict}
Let \(A\) be a totally aspheric category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(B\) be a small category with a functor \(\otimes\colon B\times B\to B\) and natural transformations \(b\leftarrow b\otimes b'\to b'\). Suppose that for all \(b',y\in B\) the presheaf \(b\mapsto\Hom(b\otimes b',y)\) is aspheric. If \(\mathrm{Asph}(A,B)\) is not empty, then it is aspheric. This applies to \(B=\square_{\mathrm{conn}}\).
\item The category \(\mathrm{Asph}(A,\square_{\mathrm{cart}})\) is dual to the category of the separating intervals of \(\PSh(A)\) that are aspheric and have finite sets as values. If it is not empty, then it is aspheric. It is not empty for \(A=\Delta\).
\item There are strict test categories \(A\) and \(B\) for which \(\mathrm{Asph}(A,B)\) is not connected.
\item There is a strict test category \(B\) for which \(\mathrm{Asph}(\Delta,B)\) is empty.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let \(i,i'\colon A\to B\) be functors, with \(i\) aspheric, and let \(y\in B\). For a fixed \(a'\) the presheaf \(P(a,a')=\Hom(i(a)\otimes i'(a'),y)\) on \(A\) is the image under \(i^*\) of an aspheric presheaf on \(B\), so it is aspheric. Therefore the colimit of \(P\) in \(\cS\) over \((A\times A)^{\op}\) is \(|A|\), a point, and as the diagonal functor of \(A\) is aspheric, the presheaf \(a\mapsto P(a,a)\) is aspheric. So \(i\otimes i'\colon a\mapsto i(a)\otimes i'(a)\) is aspheric. With the natural transformations \(i\leftarrow i\otimes i'\to i'\) the assertion follows as in the proof of Theorem~\ref{thm:vi4-as-asph}.

For \(B=\square_{\mathrm{conn}}\) let \([1]^m\otimes[1]^n=[1]^{m+n}\), with the two projections. Let \(Q\) be the presheaf \(b\mapsto\Hom(b\otimes[1]^n,[1]^p)\). Its elements are sequences \(q=(q_1,\dots,q_p)\). For \(0\le i\le p\) let \(c_i\) be the endomorphism of \(Q\) that replaces \(q_1,\dots,q_i\) by \(1\). For \(i\ge1\) and \(q\in Q(b)\) let
\[
  h_i(q)=(1,\dots,1,\max(t,q_i),q_{i+1},\dots,q_p)\in Q([1]\otimes b),
\]
where \(t\) is the coordinate of the new factor \([1]\). This is an element of \(Q\), because \(t\) precedes all other coordinates and the first \(i-1\) terms are constant. The functors \((b,q)\mapsto(b,c_{i-1}(q))\), \((b,q)\mapsto([1]\otimes b,h_i(q))\) and \((b,q)\mapsto(b,c_i(q))\) from \(B/Q\) to itself are joined by the natural transformations that are given by the inclusions of \(b\) in \([1]\otimes b\) for \(t=0\) and for \(t=1\). So the identity of \(B/Q\) is homotopic to the functor \((b,q)\mapsto(b,(1,\dots,1))\). This one factors through the category \(B\), which has the final object \([1]^0\). Therefore \(Q\) is aspheric.

(b) A functor \(F\colon A\to\square_{\mathrm{cart}}\) is determined by the presheaf \(T=F^*(I)\), \(I=[1]\), with its two points: if \(F(a)=[1]^S\), then \(T(a)=S\amalg\{0,1\}\). So the functors \(F\) correspond to the presheaves with finite values and with two points that are different on every object, and the natural transformations \(F\to F'\) to the morphisms \(T'\to T\) that respect the points. One has \(F^*(I^p)=T^p\). As \(A\) is totally aspheric, \(F\) is aspheric if and only if \(T\) is. The product of two such intervals is again one, and its projections respect the points, so the category is empty or aspheric. For \(A=\Delta\) one can take \(T=\Delta^1\).

(c) Let \(\mathbf M\) be the monoid of the injective maps of \(\mathbf N=\{0,1,2,\dots\}\) to itself, as a category with one object \(*\).

\emph{The category \(\mathbf M\) is totally aspheric.} Let \(s(n)=2n\) and \(t(n)=2n+1\). For \(m\in\mathbf M\) let \(\varphi(m)\) be the map with \(\varphi(m)s=sm\) and \(\varphi(m)t=t\). Then \(\varphi\) is an endomorphism of \(\mathbf M\), \(s\) is a natural transformation from the identity to \(\varphi\), and \(t\) is one from the constant functor to \(\varphi\). So \(|\mathbf M|\) is a point; this is known, see \cite[Lemma~5.2]{Schwede2008}. For the monoid of all maps \(\mathbf N\to\mathbf N\) compare \cite[Proposition~5.14]{CarcaciaCampos2026}. The objects of \(\mathbf M/(*\times*)\) are the pairs \((f,g)\) of injective maps, and an arrow \((f,g)\to(f',g')\) is a map \(c\in\mathbf M\) with \(f'c=f\) and \(g'c=g\). There is at most one, because \(f'\) is injective, and there is one if and only if the set \(\Gamma=\{(f(n),g(n))\}\) is contained in \(\Gamma'\). So the category is equivalent to the ordered set \(E\) of the infinite subsets \(\Gamma\subset\mathbf N\times\mathbf N\) on which both projections to \(\mathbf N\) are injective. We show that \(|E|\) is a point. Let \(P\) be a finite subset of \(E\). There is an element \(\Theta\) of \(E\) with the following property: for every \(\Gamma\in P\) the set \(\Gamma^-\) of the elements of \(\Gamma\) that have no coordinate in common with an element of \(\Theta\) is infinite. One obtains it by choosing in turn for every \(\Gamma\in P\) a further element that has no coordinate in common with the elements of \(\Theta\) chosen so far, and then a further element of \(\Theta\) that has no coordinate in common with all elements chosen before. Now
\[
  \Gamma\supset\Gamma^-\subset\Gamma^-\cup\Theta\supset\Theta
\]
are elements of \(E\) that depend on \(\Gamma\in P\) in an order preserving way. So the inclusion \(P\to E\) is homotopic to a constant map. Every compact subset of the realization of \(E\) is contained in that of a finite subset \(P\), so \(E\) is aspheric.

\emph{The categories \(A\) and \(B\).} The maps \(s\) and \(t\) have disjoint images, so no arrow equalizes them, and \(\mathbf M\) is not cofiltered. Let \(A\) be the category that arises from \(\mathbf M\) by the addition of a final object \(e\), and let \(B\) arise from \(\mathbf M\) by the addition of two objects \(e_0\) and \(e_1\), with one arrow from \(*\) to each of them and no other new arrows except the identities. The category \(B\) is the union of two cones over \(\mathbf M\), so it is aspheric. In both categories the elements of the presheaf \(*\times*\) form the category \(\mathbf M/(*\times*)\). Those of \(e_0\times e_1\) in \(\PSh(B)\) form the category \(\mathbf M\), and all other products of two representable presheaves are representable. So \(A\) and \(B\) are totally aspheric. They are not cofiltered, and by Theorem~\ref{thm:vi4-dichotomy} they are strict test categories.

\emph{Aspheric functors from \(A\) to \(B\).} For \(j=0,1\) let \(i_j\) be the functor that is the identity on \(\mathbf M\) and maps \(e\) to \(e_j\). It is aspheric: \(A/*=\mathbf M/*\) and \(A/e_j=A\) have final objects, and for \(k\ne j\) one has \(A/e_k=\mathbf M\). Now let \(F\colon A\to B\) be any aspheric functor. We show that \(F(e)\ne*\). Suppose that \(F(e)=*\). Then \(F(*)=*\), since there is an arrow \(F(*)\to F(e)\). Let \(x\in\mathbf M\) be the image of the arrow \(*\to e\). For \(m\in\mathbf M\) one has \(xF(m)=x\), so \(F(m)=1\), because \(x\) is injective. The objects of \(A/*\) are the pairs \((*,y)\) and \((e,z)\) with \(y,z\in\mathbf M\). There is an arrow from \((*,y)\) to \((*,y')\) only for \(y=y'\), and one from \((*,y)\) to \((e,z)\) only for \(y=zx\). So the components of \(A/*\) correspond to the elements \(y\) of \(\mathbf M\), and \(F\) is not aspheric. Therefore \(F(e)\) is \(e_0\) or \(e_1\). A natural transformation \(F\to F'\) between aspheric functors contains an arrow \(F(e)\to F'(e)\), which exists only for \(F(e)=F'(e)\). So \(i_0\) and \(i_1\) belong to different components of \(\mathrm{Asph}(A,B)\).

(d) Let \(G\) be a group, and let \(\square_G\) be the category with the objects \([1]^S\) for the finite sets \(S=\{1,\dots,p\}\) in which an arrow \([1]^S\to[1]^{S'}\) is a map from \(S'\) to \(\{0,1\}\amalg G\times S\). The composition is given by substitution, where \(G\) fixes \(0\) and \(1\). This is the free category with finite products on an interval \(I\) with an operation of \(G\) that fixes the two points. It has finite products, and no arrow equalizes the two points of \(I\). So it is a strict test category by Corollary~\ref{cor:vi4-strict-criterion}.

A functor \(F\colon\Delta\to\square_G\) corresponds to the simplicial set \(X=F^*(I)\) with its operation of \(G\). The two points are fixed, \(G\) operates freely on the other elements, and these consist of finitely many orbits in every degree. As in~(b), \(F\) is aspheric if and only if \(X\) is. Suppose that this is the case. The chains of \(X\) modulo those of the two points form a complex \(C_\bullet\) of free \(\Z[G]\)-modules of finite rank. Since \(X\) is contractible, its only homology group is \(H_1(C_\bullet)=\Z\), with the trivial operation of \(G\). So \(C_1\to C_0\) is surjective, its kernel \(Z_1\) is a direct factor of \(C_1\), and \(\cdots\to C_3\to C_2\to Z_1\to\Z\to0\) is a resolution of \(\Z\) by finitely generated projective \(\Z[G]\)-modules. So \(G\) is of type \(\mathrm{FP}_1\), and it is well known that then \(G\) is finitely generated: by Schanuel's lemma the augmentation ideal is generated by finitely many elements \(g_1-1,\dots,g_n-1\), and if \(H\) is the subgroup generated by the \(g_i\), then \(\Z[G/H]=\Z\). So \(\mathrm{Asph}(\Delta,\square_G)\) is empty if \(G\) is not finitely generated, for instance for an infinite direct sum of groups of order~\(2\).
\end{proof}

So for strict test categories, too, one cannot always compare the models by aspheric functors alone. Grothendieck compares them by means of the projections \(A\leftarrow A\times B\to B\), which are aspheric for any two test categories (scan~40). For \(A=B\) totally aspheric the diagonal functor gives the usual comparison of multisimplicial sets with simplicial sets.
\section{Asphericity structures}\label{sec:vi4-as-structures}

Let \(M\) be a category. For a functor \(i\colon A\to M\) from a small category and an object \(X\) of \(M\) let \(A/X\) be the category of the pairs \((a,x)\) with \(a\in A\) and \(x\colon i(a)\to X\). It is the category of elements of the presheaf \(i^*(X)\colon a\mapsto\Hom(i(a),X)\).

\begin{definition}\label{def:vi4-as-structure}
An \emph{asphericity structure} on \(M\) is a class \(M_a\) of objects of \(M\) for which there are a small category \(A\) and a functor \(i\colon A\to M\) with values in \(M_a\) such that
\[
  M_a=\{X\in M:\ A/X\text{ is aspheric}\}.
\]
Such a functor \(i\) is called \emph{aspheric} (with respect to \(M_a\)). The elements of \(M_a\) are the \emph{aspheric} objects.
\end{definition}

This is the definition on scan~45; see also \cite[4.1.1]{Malt2020}. The case of a small category \(M\) with \(M_a=\Ob(M)\) gives back the aspheric functors of the preceding section. In general an aspheric functor to \(M\) is an aspheric functor to the category \(M_a\), which need not be small.

\begin{proposition}\label{prop:vi4-as-type}
Let \(M_a\) be an asphericity structure on \(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(i\colon A\to M\) be aspheric, and let \(C\) be a small full subcategory of \(M_a\) that contains the objects \(i(a)\). Then \(A\to C\) and the inclusion \(C\to M\) are aspheric.
\item The space \(\Pi_M(X)=|A/X|\) does not depend on the aspheric functor \(i\colon A\to M\), up to a canonical equivalence, and it is functorial in \(X\). An object \(X\) is aspheric if and only if \(\Pi_M(X)\) is a point.
\item A functor \(i\colon A\to M\) with values in \(M_a\) is aspheric if and only if \(A/c\) is aspheric for all \(c\) in a full subcategory \(C\) as in~\textup{(a)}.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~46--54]{GrothCote134-5}; \citet[4.1.4--4.1.17]{Malt2020}.}

\begin{proof}
(a) The categories \(A/c\) with \(c\in C\) are aspheric, so \(A\to C\) is aspheric. For \(X\in M\) the category of the functor \(A/X\to C/X\) over an object \((c,x)\) is \(A/c\). So
\begin{equation}\label{eq:vi4-as-compare}
  |A/X|\simeq|C/X|,
\end{equation}
and \(C\to M\) is aspheric. (b) Two aspheric functors have values in a common small full subcategory \(C\) of \(M_a\), and two such subcategories are contained in a third one. (c) If the \(A/c\) are aspheric, then \eqref{eq:vi4-as-compare} holds for all \(X\).
\end{proof}

We call \(\Pi_M(X)\) the \emph{homotopy type} of \(X\) with respect to the asphericity structure. A morphism of \(M\) is a \emph{weak equivalence} if \(\Pi_M\) transforms it into an equivalence. The class of these morphisms is denoted by \(W_M\). The structure is \emph{modelizing} if \(\Pi_M\) induces an equivalence \(W_M^{-1}M\to\Hot\). It is \emph{totally aspheric} if \(M\) has finite products and if finite products of aspheric objects are aspheric; the empty product is the final object. In this case one can choose an aspheric full subcategory \(C\subset M_a\) with finite products, and since \(C\) is totally aspheric, \(\Pi_M\) commutes with finite products.

Let \(W\subset W'\) be basic localizers. If \(i\colon A\to M\) defines an asphericity structure for \(W\) in the place of \(W_\infty\), then the objects \(X\) for which \(A/X\) is \(W'\)-aspheric form an asphericity structure for \(W'\) (scan~74). It does not depend on the choice of \(i\), because the functors \(A/X\to C/X\) in the last proof are \(W\)-aspheric and therefore belong to \(W'\). See also \cite[4.4.1--4.4.4]{Malt2020}.

\begin{correction}\label{corr:vi4-as-conservative}
Let \(\Hot_M=W_M^{-1}M\). On scan~54 of cote~134-5 Grothendieck writes that the functor \(\Hot_M\to\Hot\) defined by \(\Pi_M\) is conservative, because the class of the weak equivalences is strongly saturated. Strong saturation gives this for the morphisms of \(M\): if \(\Pi_M(f)\) is invertible, then \(f\in W_M\). An arrow of \(\Hot_M\) that does not come from \(M\) can have an invertible image in \(\Hot\) without being invertible.

Let \(M\) be the category with five objects \(e,a,b,c,d\) that is described as follows. The arrows between \(a\), \(b\), \(c\) and~\(d\), apart from the identities, are
\[
  a\xrightarrow{\ f\ }b\xleftarrow{\ w\ }c\xrightarrow{\ g\ }d .
\]
The only arrow with the target \(e\) is the identity, and \(\Hom(e,X)=S(X)\) for the functor \(S\) with \(S(a)=S(d)=\{0,1\}\) and \(S(b)=S(c)=\{0,1,2\}\) for which \(S(f)\) is the inclusion, \(S(w)\) is the identity, and \(S(g)\) maps \(0,1,2\) to \(0,1,0\). For \(A=\{e\}\) the category \(A/X\) is the set \(\Hom(e,X)\). So \(\{e\}\) is an asphericity structure on \(M\), the space \(\Pi_M(X)\) is discrete, with the points \(\Hom(e,X)\), and \(W_M\) consists of \(w\) and of the identities. The arrow \(h=gw^{-1}f\colon a\to d\) of \(\Hot_M\) is transformed into a bijection. It is not invertible, because in \(\Hot_M\) there is no arrow from \(d\) to \(a\): no arrow of \(M\) except the identity starts in \(d\), and the only new arrow is \(w^{-1}\colon b\to c\).

The functor \(\Hot_M\to\Hot\) is conservative if all arrows of \(\Hot_M\) are of the form \(gw^{-1}\), or if all are of the form \(w^{-1}g\), with \(g\) in \(M\) and \(w\in W_M\). For if the image of such an arrow is invertible, then so is \(\Pi_M(g)\), and \(g\in W_M\).
\end{correction}

\begin{example}\label{ex:vi4-as-examples}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\) be a small category. The aspheric presheaves form an asphericity structure on \(\PSh(A)\), and the inclusion of \(A\) is aspheric. The homotopy type of \(F\) is \(|A/F|\). The structure is modelizing if and only if \(A\) is a pseudo-test category in the sense of Section~\ref{sec:vi4-test-functors}.
\item The aspheric categories form an asphericity structure on \(\Cat\), for which the inclusion of \(\Delta\) is aspheric. So do the weakly contractible topological spaces.
\item Let \(M_c\) be the class of the contractible objects of a contractibility structure on \(M\) that is generated by a set of intervals. By Theorem~\ref{thm:vi4-co-type} the objects \(X\) whose homotopy type in the sense of Section~\ref{sec:vi4-co-type} is a point form an asphericity structure \(M_a\supset M_c\). Every adapted category \(C\) is aspheric for it, and the two notions of homotopy type agree. We say that \(M_a\) is \emph{generated} by \(M_c\). It is totally aspheric.
\end{enumerate}
\end{example}

For (a) see also \cite[4.1.20]{Malt2020}, for (c) \cite[4.3.12]{Malt2020}. Totally aspheric structures, also on categories without products, are characterized in \cite[4.1.29]{Malt2020}.

\subsection*{Locally aspheric functors}

On scan~59 Grothendieck calls a functor \(i\colon A\to M\) \emph{locally aspheric} if for every \(a\in A\) the composite \(A/a\to A\to M\) is aspheric. This is what one requires of a test functor in addition to its asphericity: \(i\) is a \emph{test functor} if \(A\) is a test category, the structure of \(M\) is modelizing, and \(i\) is aspheric and locally aspheric.

\begin{proposition}\label{prop:vi4-as-locally}
Let \(M_a\) be an asphericity structure on \(M\), and let \(i\colon A\to M\) be a functor on a small category with values in \(M_a\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(i\) is locally aspheric if and only if the presheaf \(i^*(X)\) is aspheric over \(e\) for every \(X\in M_a\).
\item Suppose that \(M_a\) is generated by a contractibility structure and that the objects \(i(a)\) are contractible. Then \(i\) is locally aspheric if and only if \(i^*\) transforms homotopic morphisms into morphisms that are homotopic with respect to intervals of \(\PSh(A)\) that are aspheric over \(e\). If this is the case and if the contractibility structure is not trivial, then \(A\) is a local test category.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scan~59, Theorem~1 on scan~66 and Corollary~3 on scan~67]{GrothCote134-5}; \citet[4.1.35, 4.3.15 and~4.3.16]{Malt2020}.}

\begin{proof}
(a) For the composite functor \(A/a\to M\) and for \(X\in M\) the category \((A/a)/X\) is \(A/(a\times i^*(X))\). By Proposition~\ref{prop:vi4-as-type}(c) the composite is aspheric if and only if these categories are aspheric for all \(X\in M_a\).

(b) Suppose that \(i\) is locally aspheric. The homotopy relation of \(M\) is generated by intervals \(I\) with contractible objects. By~(a) the presheaves \(i^*(I)\) are aspheric over \(e\), and \(i^*\) commutes with products. So \(i^*\) transforms the elementary homotopies with respect to \(I\) into elementary homotopies with respect to \(i^*(I)\).

Conversely suppose that \(i^*\) respects the homotopy relations. Let \(C\) be an adapted category that contains the objects \(i(a)\), and let \(c\in C\). The identity of \(i^*(c)\) is homotopic to a constant morphism. So \(i^*(c)\) is aspheric over \(e\), as in the proof of Lemma~\ref{lem:vi4-homotopy-lemma}(a). Hence the categories \((A/a)/c\) are aspheric for all \(a\in A\) and \(c\in C\), and \(i\) is locally aspheric by Proposition~\ref{prop:vi4-as-type}(c).

If the contractibility structure is not trivial, there is a contractible object \(I\) with two different points. Their composites with \(i(a)\to e\) are different for every \(a\in A\), because \(i(a)\) has a point. So \(i^*(I)\) is a separating interval that is aspheric over \(e\), and \(A\) is a local test category by Theorem~\ref{thm:vi4-local-test}.
\end{proof}

If \(A\) is totally aspheric, then a presheaf on \(A\) is aspheric over \(e\) if and only if it is aspheric. So for a functor \(i\) with values in \(M_a\) the two conditions ``aspheric'' and ``locally aspheric'' agree, and we are in the situation of Theorem~\ref{thm:vi4-co-functor}.

\subsection*{Aspherators}

On scan~61 Grothendieck asks which categories \(N\) can occur as categories of aspheric objects. This means that the class of all objects of \(N\) is an asphericity structure on \(N\), and he then calls \(N\) an \emph{aspherator}. Every small category has this property. For large categories he expects exceptions and suggests the category of sets as a possible example without checking it. The category of sets is an aspherator, but there are indeed others that are not.

\begin{example}\label{ex:vi4-as-aspherators}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A category with an initial object \(o\) is an aspherator, because \(\{o\}/X\) is a point for every \(X\). This applies to the category of sets.
\item The category of non-empty sets is an aspherator. Let \(A\) be the category of the non-empty finite subsets of \(\{0,1,2,\dots\}\) and of all maps between them. It is totally aspheric, since it has finite products up to isomorphism. For a non-empty set \(X\) with an element \(x_0\) let \(h\colon\{0,1\}\times X\to X\) be the map with \(h(0,x)=x\) and \(h(1,x)=x_0\). It gives a homotopy of the presheaf \(a\mapsto\Hom(a,X)\) on \(A\) with respect to the interval represented by \(\{0,1\}\), and this presheaf is aspheric by Proposition~\ref{prop:vi4-co-homotopic}.
\item The ordered class of all ordinal numbers with the opposite order is not an aspherator. For a functor \(i\colon A\to N\) from a small category there is an ordinal number \(X\) that is larger than all \(i(a)\). Then there is no arrow from an \(i(a)\) to \(X\), and \(A/X\) is empty.
\end{enumerate}
\end{example}

Part~(a) and an example like~(c) are also in \cite[4.3.5 and~4.3.6]{Malt2020}. Part~(b) is a special case of the fact that the contractible objects of a contractibility structure form an aspherator \cite[4.3.12]{Malt2020}: every non-empty set is contractible for the interval \(\{0,1\}\).
\section{Aspheric objects and contractible objects}\label{sec:vi4-as-contractible}

\subsection*{The contractible objects are determined by the aspheric ones}

On scan~70 Grothendieck asks two questions about the relation between the two notions. The first is whether a contractibility structure can be recovered from the asphericity structure that it generates. Four days later he finds that it can (scans~73--85). Even the functor \(\pi_0\Pi_M\) with values in sets determines everything.

\begin{theorem}[Grothendieck]\label{thm:vi4-as-recover}
Let \(M\) be a category with a contractibility structure \(M_c\) that is generated by a set of intervals, and let \(M_a\) be the asphericity structure generated by \(M_c\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every object \(X\) the set of the homotopy classes of points of \(X\) is \(\pi_0(\Pi_M(X))\).
\item The homotopy relation of \(M\) is generated by the intervals \((I;\delta_0,\delta_1)\) for which \(\Pi_M(I)\) is connected. So \(M_c\) is the class of the objects that are contractible for the homotopy relation that is generated by the intervals with \(I\in M_a\).
\item An object \(X\) belongs to \(M_a\) if and only if it has a point \(p\) such that \(\Pi_M\) takes the same value in \(\Hot\) on the identity of \(X\) and on the composite \(X\to e\xrightarrow{p}X\).
\end{enumerate}
\end{theorem}
\sourcecredit{For (a) and~(b) see \citet[scans~81--85]{GrothCote134-5}.}

\begin{proof}
(a) Let \(C\) be an adapted category. It contains \(e\), and its objects are contractible, so they have points. A point \(p\) of \(X\) is an object \((e,p)\) of \(C/X\). Every object \((c,x)\) of \(C/X\) is joined to one of this form, by means of a point of \(c\). If there is a \(J\)-homotopy between two points, with \(J\in C\), then they belong to the same component of \(C/X\). Conversely let \(u\colon(c,x)\to(c',x')\) be an arrow of \(C/X\), and let \(q\) and \(q'\) be points of \(c\) and \(c'\). The points \(uq\) and \(q'\) of the contractible object \(c'\) are homotopic, so
\(xq=x'uq\) and \(x'q'\) are homotopic. Therefore all points of \(X\) that belong to one component of \(C/X\) are homotopic.

(b) By~(a) the two points of an interval with connected \(\Pi_M(I)\) are homotopic. On the other hand the homotopy relation is generated by intervals with contractible \(I\), for which \(\Pi_M(I)\) is a point.

(c) If \(X\in M_a\), then \(C/X\) is not empty, so \(X\) has a point, and any two morphisms to the point \(\Pi_M(X)\) are equal. If the condition holds, then \(\Pi_M(X)\) is a retract of \(\Pi_M(e)\), which is a point.
\end{proof}

Grothendieck deduces~(a) from a remark that is of use by itself (Lemma~3 on scan~84). Let \(C\) be an adapted category, \(Y\) an object of \(C\) and \(X\) an object of \(M\). Then the homotopy classes of morphisms \(Y\to X\) in \(M\) are the homotopy classes of morphisms from \(Y\) to the presheaf \(c\mapsto\Hom(c,X)\) on \(C\), for the relation that is generated by the intervals with object in \(C\). For \(I\in C\) the product \(I\times Y\) belongs to \(C\), so the elementary homotopies are the same.

On scan~80 he defines a relation \(R\) on the morphisms of \(M\), where \((f,g)\in R\) means that \(\Pi_M(f)=\Pi_M(g)\) in \(\Hot\), and he asks whether this equivalence relation determines \(M_c\). By~(c) it can. The same holds for the functors \(\Pi_M\) with values in \(\Hot_W\), for a basic localizer \(W\subset W_0\) (Chapter~\ref{ch:vi4-localizers}): the proof is the same.

\subsection*{Which asphericity structures are generated by contractible objects?}

This is his second question. Total asphericity is a necessary condition. He supposes that it is not sufficient, but remarks that all modelizing totally aspheric structures that he has met are generated by contractible objects (scans~63--64). His answer consists of two conditions (scans~86--87).

\begin{proposition}\label{prop:vi4-as-generated}
Let \(M_a\) be a totally aspheric asphericity structure on \(M\), and let \(M_c\) be the class of the objects that are contractible for the homotopy relation generated by the intervals with objects in \(M_a\). Then \(M_c\subset M_a\). Consider the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Any two points of an object of \(M_a\) are homotopic with respect to intervals with objects in \(M_c\).
\item There is an aspheric functor \(A\to M\) with values in \(M_c\).
\end{enumerate}
The structure \(M_a\) is generated by a contractibility structure if and only if \textup{(ii)} holds, and then this contractibility structure is \(M_c\). Condition~\textup{(ii)} implies~\textup{(i)}.
\end{proposition}

\begin{proof}
Since \(\Pi_M\) commutes with finite products, it takes the same value on morphisms that are homotopic with respect to intervals with \(I\in M_a\). So \(\Pi_M(X)\) is a point for \(X\in M_c\).

If \(M_a\) is generated by a contractibility structure, then by Theorem~\ref{thm:vi4-as-recover}(b) this is \(M_c\), and an adapted category gives~(ii). Conversely assume~(ii). There is a small full subcategory \(C\) of \(M_c\) that contains the values of the functor and is stable under finite products. It is aspheric for \(M_a\). For \(X\in M_a\) the category \(C/X\) is connected, and the proof of Theorem~\ref{thm:vi4-as-recover}(a), with the objects of \(C\) themselves as intervals, shows that any two points of \(X\) are homotopic with respect to intervals with objects in \(C\). This is~(i).
So the homotopy relation is generated by these intervals, whose objects are contractible. We have a contractibility structure, \(C\) is adapted, and the asphericity structure that it generates is \(M_a\).
\end{proof}

So the first of his two conditions is superfluous. It does not imply the second one, and total asphericity does not imply the first one, not even in cases that occur among the usual models.

\begin{counterexample}\label{ce:vi4-as-cart}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\square_{\mathrm{cart}}\) be the category of cubes with diagonals of Correction~\ref{corr:vi4-co-intervals}. It is a strict test category, and every non-empty presheaf on it has a point. But the asphericity structure of \(\PSh(\square_{\mathrm{cart}})\) is not generated by a contractibility structure. The object \(I\) is aspheric, and its two points are not homotopic with respect to intervals with contractible objects.
\item Let \(\mathbf N\) be the ordered set of Proposition~\ref{prop:vi4-co-zero-connected}(c). The asphericity structure of \(\PSh(\Delta\times\mathbf N)\) is totally aspheric and modelizing and has property \textup{(i)} of Proposition~\ref{prop:vi4-as-generated}, but it is not generated by a contractibility structure.
\end{enumerate}
\end{counterexample}

\begin{proof}
(a) The category has finite products, and the two points of \(I\) are not equalized by any arrow. So it is a strict test category by Corollary~\ref{cor:vi4-strict-criterion}. By Proposition~\ref{prop:vi4-co-three} the homotopy relation defined by the aspheric intervals is the canonical one. We show that every morphism \(f\colon c\to I\) from a contractible presheaf \(c\) is constant. Then for every small category \(C\) of contractible presheaves the category \(C/I\) is a disjoint union of two categories, one for each point of \(I\), and both assertions follow.

Let \(J\) be a connected interval, and let \(H\colon J\times c\to I\) be a homotopy from \(g\) to \(g'\). An element \(\xi\in c(I^n)\) defines a morphism from \(J\) to the presheaf
\[
  I^m\longmapsto\Hom(I^m\times I^n,I)=\{x_1,\dots,x_m,0,1\}\amalg\{y_1,\dots,y_n\}.
\]
This presheaf is the sum of \(I\) and of \(n\) copies of the final presheaf. Since \(J\) is connected, the image is contained in one summand. The elements \(g(\xi)\) and \(g'(\xi)\) of \(\{0,1\}\amalg\{y_1,\dots,y_n\}\) are the images of the two points of \(J\). So if \(g'(\xi)\) belongs to \(\{0,1\}\), so does \(g(\xi)\). As \(c\) is contractible, \(f\) is joined to a constant morphism by a chain of homotopies. So \(f(\xi)\in\{0,1\}\) for all \(\xi\), and \(f\) factors through the subpresheaf \(\{0\}\amalg\{1\}\) of \(I\). Since
\(c\) is connected, \(f\) is constant.

(b) The category is a strict test category by Proposition~\ref{prop:vi4-co-zero-connected}(c). The representable presheaf \(([0],1)\) is aspheric and has no point. A contractible presheaf has a point, so it has no morphism to \(([0],1)\). Therefore (ii) does not hold.

A presheaf \(X\) on \(\Delta\times\mathbf N\) is a sequence \(X_0\to X_1\to\cdots\) of simplicial sets, and \(|(\Delta\times\mathbf N)/X|\) is the colimit of the \(|X_n|\). The points of \(X\) are the vertices of \(X_0\). If \(X\) is aspheric, then two points of \(X\) are joined in some \(X_N\) by a path of edges. By inserting degenerate edges we may assume that the edges have alternating directions. So there is a morphism to \(X\), respecting the points, from the following interval \(J\). For \(n<N\) we have \(J_n=\{0,\ell\}\), and for \(n\ge N\) the simplicial set \(J_n\) is the nerve \(Z\) of the
ordered set \(z_0<z_1>z_2<\cdots z_\ell\). The points are \(z_0\) and \(z_\ell\). The map \((z_i,z_j)\mapsto z_{\min(i,j)}\) preserves the order, so it defines a composition law on \(Z\) and on \(J\), for which \(z_\ell\) is a unit and \(z_0\) a zero element. As \(J\) is connected, it is contractible. This proves~(i).
\end{proof}

So the answer to the question is that a condition on contractible objects is really needed. For \(\PSh(A)\) with \(A\) totally aspheric it can be put as follows: the contractible presheaves over each representable presheaf \(a\) form an aspheric category, if one restricts to a suitable small category of them. For a contractor this is clear.

\subsection*{Automorphisms of the functor \texorpdfstring{\(\Pi_M\)}{Pi}}

On scan~87 he asks whether the functor \(\Pi_M\colon M\to\Hot\) can have automorphisms other than the identity. If the structure is modelizing, then these are the automorphisms of the identity functor of \(\Hot\), and by Theorem~\ref{thm:vi4-inspiring}(b) there are none. In general there are.

\begin{example}\label{ex:vi4-as-tori}
Let \(M\) be the category of the topological spaces that have the homotopy type of a torus \((S^1)^n\) with \(n\ge0\). With the homotopies defined by the unit interval it has a contractibility structure, for which the cubes \([0,1]^n\) form an adapted category, and \(\Pi_M(X)\) is the usual homotopy type. Every map \((S^1)^n\to(S^1)^m\) is homotopic to a homomorphism. So the automorphisms \(z\mapsto z^{-1}\) of the tori define an automorphism of the functor \(\Pi_M\), which is not the identity.
\end{example}

\subsection*{Canonical modelizers}

On scans~71--72 he starts from a category \(M\) with finite products and a functor \(\pi_0\) from \(M\) to the category of sets. He supposes that the homotopy relation defined by \(\pi_0\), the canonical one of Section~\ref{sec:vi4-co-components}, is a contractibility structure. Then the asphericity structure that it generates and the functor \(\Pi_M\) depend only on \(\pi_0\), and he asks for a condition under which \(\pi_0\) is isomorphic to \(\pi_0\circ\Pi_M\).

Suppose, as in Section~\ref{sec:vi4-co-components}, that \(\pi_0\) commutes with finite products, and let \(C\) be an adapted category. The objects of \(C\) are connected. So an object \((c,x)\) of \(C/X\) defines an element of \(\pi_0(X)\), and we get a map from \(\pi_0(\Pi_M(X))=\pi_0(C/X)\) to \(\pi_0(X)\), functorial in \(X\). Every object of \(C\) has a point, and any two points of it are homotopic. Therefore \(\pi_0(C/X)\) is the set of the points of \(X\) up to homotopy. So the condition is that for every \(X\) this set
is mapped bijectively to \(\pi_0(X)\). By Proposition~\ref{prop:vi4-co-points}(b) it is satisfied if \(M\) is a category as in that proposition, for instance \(\Cat\) or \(\PSh(A)\) for a contractor \(A\). For topological spaces and the set of the arcwise connected components the homotopy relation is the usual one, and the condition is satisfied.

It is not satisfied in general. Let \(M\) be the category of the sequences \(X_0\to X_1\to\cdots\) of sets, and let \(\pi_0(X)\) be the direct limit of the \(X_n\). This functor commutes with finite products. The points of \(X\) are the elements of \(X_0\), and two points of a connected object become equal in some \(X_N\). So the homotopy relation defined by \(\pi_0\) is generated by the intervals \(I^{(N)}\) with \(I^{(N)}_n=\{0,1\}\) for \(n<N\) and one element for \(n\ge N\). They are contractible, because the minimum defines a composition law on them, and their finite products form an adapted category. Here \(\pi_0(\Pi_M(X))\) is the image of \(X_0\) in \(\pi_0(X)\). For \(X_0=\varnothing\) and \(X_n\) a point for all \(n>0\) it is empty, but \(\pi_0(X)\) is a point.
\section{Morphisms of asphericity structures}\label{sec:vi4-as-morphisms}

\subsection*{A definition}

In the first months of his notes Grothendieck had asked for conditions under which a functor between two categories of models respects the homotopy types. On scans~88--104 he looks for a notion of morphism between asphericity structures. His first proposal concerns functors that have a left adjoint, and it has a technical condition that he finds inconvenient. His second proposal is a notion for contractibility structures only. Even at the end he finds the notion of morphism of asphericity structures unsatisfactory (scan~103). The following definition does not use an adjoint functor.

Let \(M\) and \(M'\) be categories with asphericity structures \(M_a\) and \(M'_a\), and let \(u\colon M\to M'\) be a functor with \(u(M_a)\subset M'_a\). Choose small full subcategories \(C\subset M_a\) and \(C'\subset M'_a\) with \(u(C)\subset C'\) whose inclusions are aspheric. For \(X\in M\) the functor \((c,x)\mapsto(u(c),u(x))\) from \(C/X\) to \(C'/u(X)\) defines a map
\begin{equation}\label{eq:vi4-as-lambda}
  \lambda_u(X)\colon\Pi_M(X)\longrightarrow\Pi_{M'}(u(X)),
\end{equation}
which is functorial in \(X\) and does not depend on the choices, because one can enlarge \(C\) and \(C'\).

\begin{definition}\label{def:vi4-as-morphism}
The functor \(u\) is a \emph{morphism} of asphericity structures if \(u(M_a)\subset M'_a\) and \(\lambda_u(X)\) is an equivalence for every object \(X\) of \(M\).
\end{definition}

One can also say that \(u\) is a morphism if and only if the functor \(\Pi_{M'}\circ u\) is, by way of \(\lambda_u\), the left Kan extension of its restriction to the aspheric objects. Indeed \(|C/X|\) is the colimit of the constant functor with the value \(\Pi_{M'}(u(c))\), which is a point, over the category \(C/X\).

\begin{theorem}\label{thm:vi4-as-morphism}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Composites of morphisms are morphisms. If \(u\) is a morphism, then \(M_a=u^{-1}(M'_a)\) and \(W_M=u^{-1}(W_{M'})\). If moreover both structures are modelizing, then \(u\) induces an equivalence \(W_M^{-1}M\to W_{M'}^{-1}M'\).
\item If \(i\colon A\to M\) is aspheric, then \(i^*\colon M\to\PSh(A)\) is a morphism. For a functor \(i\colon A\to B\) between small categories \(i^*\colon\PSh(B)\to\PSh(A)\) is a morphism if and only if \(i\) is aspheric.
\item Suppose that \(u\) has a left adjoint \(f\), that \(u(M_a)\subset M'_a\), and that there is an aspheric functor \(i'\colon A\to M'\) such that \(fi'\) has values in \(M_a\). Then \(u\) is a morphism, and \(fi'\) is aspheric.
\item Suppose that \(M_a\) and \(M'_a\) are generated by contractibility structures \(M_c\) and \(M'_c\), and that \(u\) has a left adjoint \(f\) with \(f(M'_c)\subset M_c\). Then \(u\) is a morphism if and only if \(u(M_c)\subset M'_c\).
\end{enumerate}
\end{theorem}
\sourcecredit{For (c) see \citet[scan~89]{GrothCote134-5}, for (d) scans~101--102 there.}

\begin{proof}
(a) One has \(\lambda_{vu}(X)=\lambda_v(u(X))\circ\lambda_u(X)\). The other assertions are clear.

(b) The functor \(i^*\) transforms aspheric objects into aspheric presheaves by the definition of an aspheric functor. Let \(C\subset M_a\) be a small full subcategory that contains \(i(A)\), and let \(X\in M\). The composite of \(A/X\to C/X\) and of the functor \(C/X\to C'/i^*(X)\) is joined to the functor \(A/X\to C'/i^*(X)\), \((a,x)\mapsto(a,x)\), by the natural transformation given by the adjunction morphisms \(a\to i^*(i(a))\). The first and the last of these three functors are weak equivalences by \eqref{eq:vi4-as-compare}, so the second one is. If \(i\colon A\to B\) is a functor for which \(i^*\) is a morphism, then
\(i^*(b)\) is aspheric for all \(b\in B\), and \(i\) is aspheric.

(c) Let \(i=fi'\). For \(X\in M\) a morphism \(i(a)\to X\) is the same thing as a morphism \(i'(a)\to u(X)\). So \(A/X\), formed with \(i\), is \(A/u(X)\), formed with \(i'\), and
\begin{equation}\label{eq:vi4-as-adjoint}
  |A/X|\simeq\Pi_{M'}(u(X)).
\end{equation}
For \(X\in M_a\) this is a point, so \(i\) is aspheric by Proposition~\ref{prop:vi4-as-type}(c), and \(|A/X|=\Pi_M(X)\) for all \(X\). As in~(b), with the adjunction morphisms \(i'(a)\to uf(i'(a))\), one sees that the equivalence \eqref{eq:vi4-as-adjoint} is \(\lambda_u(X)\).

(d) Let \(A\subset M'_c\) be an adapted category and \(i'\) its inclusion. Then \(fi'\) has values in \(M_c\). Suppose that \(u(M_c)\subset M'_c\). For \(c\in M_c\) the category \(A/u(c)\) is aspheric, and by the argument in~(c) this is \(A/c\), formed with \(fi'\). By Proposition~\ref{prop:vi4-as-type}(c), applied to an adapted category of \(M\) that contains the \(f(a)\), \(fi'\) is aspheric. So for \(X\in M_a\) the category \(A/X=A/u(X)\) is aspheric, that is, \(u(X)\in M'_a\), and (c) applies. Conversely let \(u\) be a morphism. As a right adjoint it commutes with finite products and preserves points. It transforms
intervals with aspheric objects into such intervals. By Theorem~\ref{thm:vi4-as-recover}(b) it preserves the homotopy relations, and therefore contractible objects.
\end{proof}

So the notion contains his two proposals. The last assertion of~(a) is the answer to the question from which he started: if \(u\) is a morphism between categories of models, it induces an equivalence between the localizations. A further example without left adjoint is the functor \(\Pi_M\) itself, if one regards it as a functor from \(M\) to small categories, \(X\mapsto C/X\).

The first two parts of the theorem contain his main result on test functors, from scans~56--57.

\begin{corollary}[Grothendieck]\label{cor:vi4-as-test-functor}
Let \(M\) be a category with a final object and with a modelizing asphericity structure \(M_a\), let \(A\) be a pseudo-test category, and let \(i\colon A\to M\) be a functor with values in \(M_a\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functor \(i\) is aspheric.
\item If \(X\in M\) is aspheric, then so is the presheaf \(i^*(X)\).
\item The functor \(i^*\colon M\to\PSh(A)\) is a morphism of asphericity structures.
\item The functor \(i^*\) transforms weak equivalences into weak equivalences and induces an equivalence \(W_M^{-1}M\to\Hot_A\).
\item The functor \(i^*\) transforms weak equivalences into weak equivalences.
\end{enumerate}
\end{corollary}
\sourcecredit{\citet[scans~56--57]{GrothCote134-5}; for weak basic localizers \citet[4.1.43]{Malt2020}.}

\begin{proof}
Conditions (i) and~(ii) are equivalent by Proposition~\ref{prop:vi4-as-type}(c), and (i) implies~(iii) by part~(b) of the theorem. The aspheric presheaves form a modelizing structure on \(\PSh(A)\) by Example~\ref{ex:vi4-as-examples}(a), so (iii) implies~(iv) by part~(a). It remains to show that (v) implies~(ii). A localization functor transforms a final object into a final object. Since \(\Pi_M\) induces an equivalence \(W_M^{-1}M\to\Hot\), the space \(\Pi_M(e)\) is a point for the final object \(e\) of \(M\), and in the same way \(|A|\) is a point. If \(X\) is aspheric, then \(X\to e\) is a weak equivalence. If (v) holds, then \(i^*(X)\to i^*(e)\) is one, and \(i^*(e)\) is the final presheaf, which is aspheric. So \(i^*(X)\) is aspheric.
\end{proof}

\subsection*{Does \texorpdfstring{\(i_!\)}{the extension} preserve aspheric presheaves?}

Let \(i\colon A\to B\) be a functor between small categories. The functor \(i^*\) on presheaves has a left adjoint \(i_!\colon\PSh(A)\to\PSh(B)\), which extends \(i\) and commutes with colimits. His proposals for a notion of morphism would be simpler if \(i_!\) transformed aspheric presheaves into aspheric ones for every aspheric functor \(i\). He considers this question on scans~91--94. He does not expect a positive answer without further conditions, but he has no counterexample. He doubts the implication even for contractors \(A\) and \(B\) closed under binary products.

\begin{proposition}\label{prop:vi4-as-shriek}
Let \(i\colon A\to B\) be an aspheric functor between small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(i\) is fully faithful, then a presheaf \(F\) on \(A\) is aspheric if and only if \(i_!F\) is aspheric.
\item If \(A=\Delta\), then \(i_!\) transforms aspheric presheaves into aspheric ones.
\item If \(B\) has an initial object, then \(i_!\) transforms aspheric presheaves into aspheric ones. This is true for every functor \(i\), aspheric or not. If \(A\) has an initial object and \(i\) is aspheric, then \(B\) has one.
\item For the first projection \(p\colon\Delta\times\Delta\to\Delta\), which is aspheric, there is an aspheric bisimplicial set \(X\) such that \(p_!X\) is not aspheric.
\end{enumerate}
\end{proposition}
\sourcecredit{Part~(c) is a remark on scan~92.}

\begin{proof}
(a) By Proposition~\ref{prop:vi4-as-cofinal} the homotopy type of \(i_!F\) is that of \(i^*i_!F\), and this is \(F\).

(b) By Proposition~\ref{prop:vi4-as-stability}(d) \(B\) is totally aspheric. If \(B\) is a strict test category, then \(L_B\) is a separating interval that is aspheric, and \(i^*(L_B)\) is aspheric, so the assertion is Theorem~\ref{thm:vi4-co-perfect}, (a) and~(b). Otherwise \(B\) is cofiltered by Theorem~\ref{thm:vi4-dichotomy}. Then the homotopy type of \(i_!X\) is the set \(\colim_{B^{\op}}i_!X=\colim_{\Delta^{\op}}X=\pi_0(X)\), and this is a point if \(X\) is aspheric.

(c) Let \(o\) be an initial object of \(B\). The homotopy type of a presheaf \(G\) on \(B\) is \(G(o)\), because \(o\) is the final object of \(B^{\op}\). The presheaf \(i_!F\) is the colimit of the presheaves \(i(a)\) over the category \(A/F\), and \(\Hom(o,i(a))\) is a point. So \((i_!F)(o)=\pi_0(A/F)\), and this is a point if \(F\) is aspheric. If \(o'\) is an initial object of \(A\) and \(i\) is aspheric, then \(\Hom(i(o'),b)=|A/b|\) is a point for every \(b\in B\), so \(i(o')\) is an initial object of~\(B\).

(d) Let \(P\to Y\) be a Kan fibration such that \(P\) is contractible, \(Y\) is simply connected, and \(Y\) is not contractible, for instance the path fibration of an Eilenberg--Mac~Lane space \(K(\Z,2)\). Let \(X_{m,n}\) be the set of the pairs of an \(m\)-simplex \(y\) of \(Y\) and a morphism \(\Delta^m\times\Delta^n\to P\) over \(\Delta^m\times\Delta^n\to\Delta^m\xrightarrow{y}Y\). For fixed \(m\) the simplicial set \(X_{m,\bullet}\) is the sum over \(y\in Y_m\) of the Kan complexes of the liftings of \(y\) to \(P\), and these have the homotopy type of the loop space of \(Y\), which is connected. So the
simplicial set \(p_!X\), whose set of \(m\)-simplices is \(\pi_0(X_{m,\bullet})\), is \(Y\). For fixed \(n\) the simplicial set \(X_{\bullet,n}\) is the fiber product of \(P^{\Delta^n}\to Y^{\Delta^n}\leftarrow Y\). The first morphism is a Kan fibration. The second one is a homotopy equivalence, because \(\Delta^n\) can be contracted to its last vertex. So \(X_{\bullet,n}\to P^{\Delta^n}\) is a weak equivalence, and \(X_{\bullet,n}\) is contractible. Therefore \(X\) is aspheric.
\end{proof}

Both \(\Delta\times\Delta\) and \(\Delta\) are contractors, but they do not have products. The answer is the same for a contractor with products. Let \(B\) be the category of non-empty finite sets. It has a final object, so it is aspheric, and the first projection \(q\colon B\times B\to B\) is aspheric too. Let \(\beta\colon\Delta\to B\) be the functor that forgets the order. The two arrows \(\beta([0])\rightrightarrows\beta([1])\) are disjoint, and by Theorem~\ref{thm:vi4-co-perfect}(a) the functor \(\beta_!\) does not change homotopy types. The functor \((\beta\times\beta)_!\) does not change them either, since one can apply \(\beta_!\) in one variable after the other. Let \(X\) be the bisimplicial set of part~(d). Then \((\beta\times\beta)_!X\) is aspheric, but \(q_!(\beta\times\beta)_!X=\beta_!p_!X\) is not, because \(p_!X\) is not aspheric.

There are other categories \(B\) for which the answer is positive for every functor~\(i\). On scan~92 he says that he has checked this for the ordered set \(B=\{\alpha\to\gamma\leftarrow\beta\}\). As in~(c) it is enough to consider an aspheric category \(A\) and the final presheaf~\(e\) on it. Let \(A_1\) be the full subcategory of the objects of \(A\) that \(i\) does not send to~\(\beta\), let \(A_2\) be that of the objects that it does not send to~\(\alpha\), and \(A_0=A_1\cap A_2\). The nerve of \(A\) is the union of those of \(A_1\) and~\(A_2\). The homotopy type of \(i_!(e)\) is that of a graph with the edges \(\pi_0(A_0)\) and the vertices \(\pi_0(A_1)\amalg\pi_0(A_2)\). As \(A\) is connected and \(H_1(A)=0\), the Mayer--Vietoris sequence shows that this graph is connected and has no cycle.

On scan~93 he considers the category \(A=\{\alpha\leftarrow\gamma\to\beta\}\). If \(i\colon A\to B\) is aspheric, then by~(c) the amalgamated sum \(i(\alpha)\amalg_{i(\gamma)}i(\beta)\) in \(\PSh(B)\) is aspheric. He does not expect this, although it follows from his remark on the page before. But he also asks the question for arbitrary functors \(i\), that is, whether \(a\amalg_cb\) is aspheric for two arrows \(a\leftarrow c\to b\) of \(B\). He knows this if one of the arrows is a monomorphism, and he does not expect it in general even for \(B=\Delta\). Later he found a finite category with two arrows \(a\leftarrow c\to b\) for which \(a\amalg_cb\) has the homotopy type of \(S^2\) \cite[manuscript pages~9--12]{GrothDerXIIApp}.

\begin{proposition}\label{prop:vi4-as-amalgams}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For two arrows \(a\leftarrow c\to b\) of \(\Delta\) the simplicial set \(a\amalg_cb\) is aspheric.
\item There is a contractor \(B\) with two arrows \(a\leftarrow c\to b\) for which the presheaf \(a\amalg_cb\) has the homotopy type of \(S^2\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We write the two arrows as \(c\to c'\to a\) and \(c\to c''\to b\) with surjective maps \(c\to c'\), \(c\to c''\) and injective maps \(c'\to a\), \(c''\to b\). For two surjective arrows \(c'\leftarrow c\to c''\) of \(\Delta\) the amalgamated sum exists in \(\Delta\), and it is respected by every functor \cite[Section~6]{BergerMoerdijk2011}. So \(d=c'\amalg_cc''\) is a simplex, also in the category of simplicial sets, and \(a\amalg_cb=(a\amalg_{c'}d)\amalg_{c''}b\) arises from the simplices \(a\), \(d\) and \(b\) by two amalgamated sums along monomorphisms. By Proposition~\ref{prop:vi4-elements}(a) it is aspheric.

(b) Let \(c=\Delta^2\), let \(a\) arise from \(\Delta^2\) by the contraction of the union of the edges \(01\) and~\(12\) to a point, and let \(b\) arise from \(\Delta^2\) by the contraction of the edge~\(02\) to a point. Then \(a\amalg_cb\) is the simplicial set \(\Delta^2/\partial\Delta^2\), which has the homotopy type of \(S^2\). We show that \(a\) and \(b\) are contractible with respect to the interval \(\Delta^1\). On \(\Delta^2\) there are the homotopy from the identity to \(i\mapsto\max(i,1)\) and the homotopy from the identity to the constant map with the value~\(2\). The first one maps each of the edges \(01\) and~\(12\) into itself, and its end \(i\mapsto\max(i,1)\) has its values in the edge~\(12\). So it defines a homotopy on \(a\) from the identity to a constant map. The second one maps the edge~\(02\) into itself and defines a homotopy on \(b\) from the identity to a constant map.

Let \(B\) be the full subcategory of \(\PSh(\Delta)\) whose objects are the products of finitely many simplicial sets, each of which is \(a\), \(b\) or a simplex. It has finite products, and all its objects are contractible with respect to the interval \(\Delta^1\in B\). So \(B\) is a contractor. The inclusion \(j\colon\Delta\to B\) is aspheric, because the objects of \(B\) are aspheric simplicial sets. By Proposition~\ref{prop:vi4-as-cofinal} a presheaf \(F\) on \(B\) has the homotopy type of the simplicial set \(j^*F\). As \(j^*\) commutes with colimits, it transforms the amalgamated sum of \(a\) and \(b\) over \(c\) in \(\PSh(B)\) into the simplicial set \(\Delta^2/\partial\Delta^2\).
\end{proof}

The proof of~(a) uses only that \(\Delta\) is an \emph{Eilenberg--Zilber category} in the sense of \cite[Section~6]{BergerMoerdijk2011}: every arrow is the composite of a split epimorphism and a monomorphism, and two split epimorphisms with the same source have an amalgamated sum that is respected by every functor. So the assertion holds for all these categories, for instance for the cubes without diagonals, with or without connections \cite[Theorem~7.9]{Campion2023}.

He then turns to the functor \(\mathrm c=i_!\colon\PSh(\Delta)\to\Cat\) for the inclusion \(i\) of \(\Delta\) in \(\Cat\), which attaches to a simplicial set its fundamental category. He singles out this particular case as one that he wants to settle (scan~94). The answer is no here too. Let \(X\), \(Y\) and \(Z\) be the categories of Counterexample~\ref{ce:vi4-co-sieve}. They are aspheric, and \(N(Y)\to N(X)\) is a monomorphism. So the simplicial set \(N(X)\amalg_{N(Y)}N(Z)\) is weakly contractible, but its fundamental category \(X\amalg_YZ\) has the homotopy type of \(S^3\). On the other hand \(\mathrm c\) transforms contractible simplicial sets into contractible categories (scan~99). It commutes with finite products by Proposition~\ref{prop:vi4-as-dense}(b), so it transforms a homotopy \(\Delta^n\times X\to X\) into a functor \([n]\times\mathrm c(X)\to\mathrm c(X)\).

\subsection*{Finite limits}

On scans~95--99 and~114--116 he studies when functors of the form \(i_!\) commute with finite limits. A small full subcategory \(A\) of a category \(M\) is called \emph{strictly generating}, or \emph{dense}, if the functor \(M\to\PSh(A)\), \(X\mapsto\Hom(-,X)|_A\), is fully faithful. For instance \(\Delta\) is dense in \(\Cat\).

\begin{proposition}\label{prop:vi4-as-dense}
Let \(M\) be a category with small colimits, \(A\) a small dense full subcategory, and \(i_!\colon\PSh(A)\to M\) the extension of the inclusion \(i\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every small full subcategory of \(M\) that contains \(A\) is dense.
\item If \(M\) has finite products and if they commute with colimits in each variable, then \(i_!\) commutes with finite products.
\item \(i_!\) commutes with finite limits if and only if \(M\) is a topos.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~95--99, 114--116 and~126]{GrothCote134-5}; for (a) see the corollary on scan~126. For a full subcategory, density is Isbell's left adequacy. The enlargement in \textup{(a)} is stated in \cite[1.1, pp.~542--543]{Isbell1960}. In SGA~4 they are the subcategories that are ``g\'en\'eratrices par \'epimorphismes stricts'' \cite[Expos\'e~I, D\'efinition~7.1 and Proposition~7.2]{SGA4}. For (a) see also \citet[Theorem~5.13]{Kelly1982}.}

\begin{proof}
(a) Let \(A\subset B\subset M\), and let \(\varphi\) be a morphism between the presheaves on \(B\) defined by \(X\) and \(Y\). Its restriction to \(A\) is given by a unique morphism \(f\colon X\to Y\). For \(b\in B\) and \(x\colon b\to X\) the morphisms \(\varphi(x)\) and \(fx\) from \(b\) to \(Y\) have the same composite with every morphism from an object of \(A\) to \(b\). So they are equal, because \(\Hom(b,Y)\to\Hom(b|_A,Y|_A)\) is injective.

(b) Both sides of \(i_!(F\times G)\to i_!(F)\times i_!(G)\) commute with colimits in \(F\) and in \(G\), so we may assume that \(F\) and \(G\) are objects \(a\) and \(b\) of \(A\). As \(A\) is dense, \(a\times b\in M\) is the colimit of the objects of \(A\) over it, and these are also the objects of \(A\) over the presheaf \(a\times b\). In the same way \(i_!\) preserves the final object.

(c) The functor \(i_!\) is left adjoint to a fully faithful functor. If it commutes with finite limits, then \(M\) is equivalent to a category of sheaves on \(A\), by the theorem of Giraud \cite[Exposé~IV, Théorème~1.2]{SGA4}. If \(M\) is a topos, then \(A\) is a generating subcategory, \(M\) is the category of sheaves for a topology on \(A\) by the comparison lemma, and \(i_!\) is the functor ``associated sheaf''.
\end{proof}

Since \(\Cat\) is not a topos, the functor \(\mathrm c\) commutes with finite products but not with all finite limits, as he remarks. It does not even commute with those fiber products for which he believes to have a proof.

\begin{correction}\label{corr:vi4-as-fibre-products}
Let \(A\) be a small dense full subcategory of \(M\). On scan~97 of cote~134-5 he shows that \(i_!\) commutes with the fiber products \(a\times_cb\) of objects of \(A\) over an object \(c\) of \(A\), as far as they exist in \(M\): the objects of \(A\) over the presheaf \(a\times_cb\) are the same as those over the object \(a\times_cb\) of \(M\), and \(A\) is dense. On scan~98, and again on scan~116, he states for \(M=\Cat\) that \(i_!\) commutes with the fiber products \(F\times_cG\) of two arbitrary presheaves over an object \(c\) of \(A\). This is not correct for \(A=\Delta\). Let \(F\subset\Delta^2\) be the edge with the vertices \(0\) and~\(2\), and let \(G\subset\Delta^2\) be the union of the edges \(01\) and~\(12\). The simplicial set \(F\times_{\Delta^2}G=F\cap G\) consists of the two vertices \(0\) and~\(2\), and its fundamental category is discrete. But \(\mathrm c(G)\to[2]\) is an isomorphism and \(\mathrm c(F)=[1]\), so that \(\mathrm c(F)\times_{[2]}\mathrm c(G)=[1]\).

The reduction to the case of representable presheaves requires that in the category \(M_{/c}\) of the objects over \(c\) products commute with colimits in each variable. For \(M=\Cat\) this fails already in the example: the category \([2]\) is the amalgamated sum of its subcategories \(\{0<1\}\) and \(\{1<2\}\) over \(\{1\}\), and base change by the inclusion of \(\{0<2\}\) gives the two objects \(0\) and~\(2\) without the arrow between them. If \(M\) is a topos, the condition is satisfied.
\end{correction}
\section{Algebraic structures on models}\label{sec:vi4-as-algebras}

In his plan of 30~May 1983 Grothendieck asks for which modelizers \(M\) the group objects of \(M\) are models for the pointed connected homotopy types. This is a well-known fact for simplicial sets, where the group objects are the simplicial groups. Grothendieck expects the same conclusion for \(\PSh(A)\) when \(A\) is a test category, at least if it is strict \cite[scan~22]{GrothCote134-5}. He remarks that it is false for \(\Cat\): the group objects of \(\Cat\) are the crossed modules, and they only give the homotopy types without homotopy groups in degrees greater than~\(2\).

We prove this for strict test categories, and more generally for all algebraic structures that are given by operations and identities. Let \(T\) be a small category with finite products. A \emph{\(T\)-algebra} in a category or \(\infty\)-category \(E\) with finite products is a functor \(T\to E\) that commutes with finite products. If \(T\) is the opposite of the category of the free groups with finitely many generators, then the \(T\)-algebras are the group objects, and in the same way one obtains monoids, abelian groups, rings, modules, Lie algebras and so on. Let \(\mathrm{Alg}_T(E)\) be the category of the \(T\)-algebras in \(E\).

\begin{theorem}\label{thm:vi4-as-algebras}
Let \(A\) be a strict test category and \(T\) a small category with finite products. Let \(W\) be the class of the morphisms \(X\to Y\) of \(\mathrm{Alg}_T(\PSh(A))\) for which \(X(t)\to Y(t)\) is a weak equivalence of presheaves for every \(t\in T\). Then the functor
\[
  \mathrm{Alg}_T(\PSh(A))\longrightarrow\mathrm{Alg}_T(\cS),\qquad X\longmapsto\bigl(t\mapsto|A/X(t)|\bigr),
\]
is the localization, as \(\infty\)-category, of \(\mathrm{Alg}_T(\PSh(A))\) at \(W\).
\end{theorem}

The functor is well defined because \(F\mapsto|A/F|\) commutes with finite products. For \(A=\Delta\) the theorem is known. It is due to Badzioch \cite[Theorem~6.4]{Badzioch2002} for algebraic structures on one object, and to Bergner \cite[Theorem~5.1]{Bergner2006} for structures on several objects; see also \cite[Proposition~5.5.9.1 and Corollary~5.5.9.3]{LurieHTT}. We will use this case.

\begin{proof}
Let \(\mathcal A=\mathrm{Alg}_T(\PSh(A))\) and \(\mathcal B=\mathrm{Alg}_T(\PSh(A\times\Delta))\), with the corresponding class of weak equivalences. An object \(X\) of \(\mathcal B\) attaches to every \(a\in A\) a simplicial \(T\)-algebra \(X(a,\bullet)\).

\emph{First step: \(\mathcal A\) and \(\mathcal B\) have the same localization.} Let \(p\colon A\times\Delta\to A\) be the projection. The functor \(p^*\colon\mathcal A\to\mathcal B\) respects and reflects weak equivalences, because \(p\) is aspheric. We construct a functor \(R\) in the opposite direction. For \(a\in A\) let \(K_a\) be the nerve of the category \(A/a\). It is weakly contractible. The functor \(\mathrm{Ex}^\infty\) commutes with finite products, so it transforms simplicial \(T\)-algebras into simplicial \(T\)-algebras. We put
\[
  R(X)(a)=\Hom\bigl(K_a,\mathrm{Ex}^\infty X(a,\bullet)\bigr),\qquad Y(a,[m])=\Hom\bigl(K_a\times\Delta^m,\mathrm{Ex}^\infty X(a,\bullet)\bigr).
\]
These are contravariant functors of \(a\), since \(K_a\) is covariant in \(a\), and they commute with finite products in \(t\in T\). So \(R(X)\in\mathcal A\) and \(Y\in\mathcal B\). The projections of \(K_a\times\Delta^m\) define natural morphisms
\[
  X\longrightarrow\mathrm{Ex}^\infty X\longrightarrow Y\longleftarrow p^*R(X).
\]
We show that they are weak equivalences. For the first two we fix \(a\). The simplicial set \(\mathrm{Ex}^\infty X(a,\bullet)\) is a Kan complex and \(K_a\) is weakly contractible, so \(\mathrm{Ex}^\infty X(a,\bullet)\to Y(a,\bullet)\) is a weak equivalence, and the colimit over \(a\) of weak equivalences is one. For the last morphism we fix \(m\) and show that the morphism \(Y(-,[0])\to Y(-,[m])\) of presheaves on \(A\) is a weak equivalence. The vertex \(0\) of \(\Delta^m\) defines a morphism in the opposite direction, and one composite is the identity. For the other one let \(L_A\) be the Lawvere
object. Since the nerve is fully faithful, \(L_A(a)=\Hom(K_a,\Delta^1)\). For \(\lambda\colon K_a\to\Delta^1\) and \(y\colon K_a\times\Delta^m\to\mathrm{Ex}^\infty X(a,\bullet)\) let
\[
  h(\lambda,y)(k,s)=y\bigl(k,\lambda(k)\cdot s\bigr),
\]
where \(\Delta^1\times\Delta^m\to\Delta^m\) is the nerve of the map with \(0\cdot j=0\) and \(1\cdot j=j\). This is a homotopy \(L_A\times Y(-,[m])\to Y(-,[m])\) between the composite and the identity. As \(A\) is a test category, \(L_A\) is aspheric over \(e\), so the composite is a weak equivalence.

It follows that \(R\) respects weak equivalences. For \(F\in\mathcal A\) the simplicial algebra \(p^*F(a,\bullet)\) is constant, so \(\mathrm{Ex}^\infty\) does not change it, and \(R(p^*F)(a)=\Hom(K_a,F(a))=F(a)\) because \(K_a\) is connected. So \(p^*\) and \(R\) induce inverse equivalences between the localizations.

\emph{Second step: the localization of \(\mathcal B\).} We first localize at the morphisms \(X\to Y\) for which \(X(a,\bullet)\to Y(a,\bullet)\) is a weak equivalence for every \(a\). By the case \(A=\Delta\) and \cite[Proposition~4.2.4.4]{LurieHTT} we obtain the \(\infty\)-category of the functors from \(A^{\op}\) to \(\mathcal D=\mathrm{Alg}_T(\cS)\). Now \(A\) is totally aspheric. This means that the diagonal functor of \(A\) is aspheric, that is, that the \(\infty\)-category \(A^{\op}\) is sifted. So colimits over \(A^{\op}\) commute with finite products in \(\cS\) \cite[Lemma~5.5.8.11]{LurieHTT}, and they are computed in \(\mathcal D\) objectwise in \(t\). Hence the weak equivalences of
\(\mathcal B\) are the morphisms that become equivalences under
\[
  \colim_{A^{\op}}\colon\Fun(A^{\op},\mathcal D)\longrightarrow\mathcal D.
\]
This functor has a right adjoint, which attaches to an object of \(\mathcal D\) the constant functor. Since \(A\) is aspheric, the colimit of a constant functor over \(A^{\op}\) is its value. So the right adjoint is fully faithful, and \(\mathcal D\) is the localization at the weak equivalences. For \(X=p^*F\) the colimit is \(t\mapsto|A/F(t)|\).
\end{proof}

A group object of \(\cS\) is the loop space of a pointed connected space, and this is unique \cite[Lemma~7.2.2.11]{LurieHTT}. So we obtain:

\begin{corollary}\label{cor:vi4-as-groups}
Let \(A\) be a strict test category. The localization of the category of presheaves of groups on \(A\) at the morphisms that are weak equivalences of presheaves of sets is equivalent to the homotopy category of pointed connected spaces.\qed
\end{corollary}

\emph{What a module structure forces.}
Take for \(T\) a skeleton of the category of finite free modules over a commutative ring \(R\). A matrix \(R^m\to R^n\) gives \(n\) linear combinations of \(m\) inputs. Thus a strict algebra in sets is an \(R\)-module. If \(H\colon T\to\cS\) preserves products and \(H(R)\) is connected, then as a space
\[
  H(R)\simeq\prod_{j\ge1}K(\pi_j H(R),j).
\]
This is Badzioch's recognition theorem \cite[Theorem~1.1]{Badzioch2001GEM} for a diagram of simplicial sets preserving finite products up to weak equivalence. His proof in \S4 uses the sum of the coordinates on fixed submodules of permutation modules to obtain a homotopy retraction from the infinite symmetric product. Restriction from \(R\) to the integer matrices here uses only the functor \(\Z^m\mapsto R^m\) given by extension of scalars.

We can also read the conclusion off the case \(A=\Delta\) of Theorem~\ref{thm:vi4-as-algebras}. Represent \(H\) by a simplicial \(R\)-module and normalize it to a complex \(C\) in nonnegative degrees \cite[Theorem~1.9]{Dold1958}. Its homology groups \(M_j\) are \(R\)-modules. Now forget to abelian groups. Choose a free presentation \(0\to Q_j\to P_j\to M_j\to0\) with \(Q_j\) free, as a subgroup of a free abelian group. Lift \(P_j\) to the cycles in degree \(j\), then lift \(Q_j\) through \(C_{j+1}\) onto the boundaries. The sum of the resulting two-term complexes maps by quasi-isomorphisms both to \(C\) and to the complex with terms \(M_j\) and zero differential. In each degree only two summands occur, so this sum is also a product. Inverting normalization gives the displayed equivalence since \(M_0=0\). This argument splits the complex over \(\Z\) and makes no choice of an \(R\)-linear splitting. In particular the action of the fundamental group on higher homotopy groups must be trivial. The example following Proposition~\ref{prop:vi4-sch-char-zero} will distinguish this assertion from the existence of a principal refinement.

If the \(T\)-algebras are the modules over a commutative ring, then the conclusion holds for all weak test categories, by Theorem~\ref{thm:vi4-lin-test}. For general algebraic structures the proof above uses that \(A\) is totally aspheric. For presheaves of groupoids there is a similar theorem. Guetta shows that they are models for all homotopy types if \(A\) is a weak test category, and that test categories can be characterized in this way \cite{Guetta2025}.

Grothendieck adds that with \(n\)-categories in place of categories one should obtain, as group objects, the homotopy types without homotopy groups in degrees greater than \(n+1\) (scan~22). For \(n=1\) this is true. For \(n\ge2\) it is not true for strict \(n\)-categories. The group objects are then the strict \((n+1)\)-groupoids with one object, and by Proposition~\ref{prop:vi4-strict} these do not give all homotopy types.

On the same scans he asks for which modelizers the abelian group objects are equivalent to chain complexes, as they are for simplicial sets by the theorem of Dold and Puppe. For the abelian group objects see Chapters~\ref{ch:vi4-abelianization} and~\ref{ch:vi4-linearization}.
\section{Modelizing topoi}\label{sec:vi4-as-topoi}

A topos \(\mathcal T\) is \emph{modelizing} if it is locally aspheric and aspheric and if its Lawvere object is aspheric over the final object \cite[scan~26]{GrothCote134-5}. Grothendieck expects that such a topos is a model for homotopy types, with the morphisms \(F\to G\) for which \(\mathcal T_{/F}\to\mathcal T_{/G}\) is a weak equivalence of topoi. This is true, as Cisinski has shown \cite[Proposition~4.2.3 and Theorem~4.2.8]{Cisinski2003Faisceaux}. We have given a proof in Section~\ref{sec:vi4-weak-topos}.

He then asks how restrictive the condition on the Lawvere object is. In particular, is the topos of sheaves on a contractible space with a finite triangulation modelizing? It never is. A finite triangulation of dimension \(n\) gives a metrizable space of covering dimension at most \(n\). By Proposition~\ref{prop:vi4-manifolds} the cohomology with coefficients in a field of every étale space over it vanishes above \(n+1\), whereas a model for all homotopy types would have to realize \(S^{n+2}\). Contractibility alone leaves this question open. The Hilbert cube \([0,1]^{\mathbb N}\) is compact and contractible too, and its topos is modelizing by Theorem~\ref{thm:vi4-infinite-dimension}. So is the topos of the union of the spaces \(\R^n\), with the topology of the direct limit. This space is contractible, and it has a triangulation, but not a finite one.

\subsection*{Homotopy types over a topos}

On scans~24--26 he asks for a category \(D(T)\) of the homotopy types over a topos \(T\), with functors \(f^*\), \(f_!\) and \(f_*\) as for index categories. He mentions the definition in Illusie's thesis, where one localizes the category of the simplicial objects of \(T\) at the morphisms that induce isomorphisms of the homotopy sheaves. The result is the homotopy category of the \(\infty\)-topos of the hypercomplete sheaves of spaces on~\(T\) \cite[Proposition~6.5.2.14]{LurieHTT}. A morphism of topoi defines adjoint functors \(f^*\) and \(f_*\) between these \(\infty\)-topoi \cite[Section~6.4.5 and Proposition~6.5.2.13]{LurieHTT}.

He supposes that most constructions of homotopy theory with a topos \(T\) depend only on the pro-homotopy type of \(T\), and \(D(T)\) is the first example that he would look at (scans~25--26). For \(D(T)\) itself this is not so. If \(T\) is the topos of sets, then \(D(T)\) is \(\Hot\). If \(T=\PSh([1])\), then \(D(T)\) is the homotopy category of the arrows \(X_1\to X_0\) of \(\cS\), although \([1]\) is contractible. What the homotopy type of a locally aspheric topos \(T\) determines are the \emph{locally constant} objects of \(D(T)\). They are the spaces over this homotopy type \cite[Theorem~A.1.15]{LurieHA}.
\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-as-answers}

All scans are those of cote~134-5.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
2--3 & The aspheric functors are the natural morphisms between test categories, and they induce functors between the categories \(\Hot_A\). & True: Proposition~\ref{prop:vi4-as-cofinal}. \\ \addlinespace[0.35em]
3 & Is \(\PSh(A)\) a closed model category for every local test category \(A\), or even for every small category \(A\)? & For local test categories yes (Cisinski): Theorem~\ref{thm:vi4-model-structures}. Not for all \(A\): Proposition~\ref{prop:vi4-no-model-structure}. \\ \addlinespace[0.35em]
5--9 & A digression on the Teichm\"uller groupoids. & Not treated in this tome. \\ \addlinespace[0.35em]
10--16 & Integration and cointegration of homotopy types; derivators. & See Chapter~\ref{ch:vi5-derivator-beginnings}. \\ \addlinespace[0.35em]
16 & Can every functor be factored as \(X\to Z\to Y\) such that base change by \(Z\to Y\) and cobase change by \(X\to Z\) respect weak equivalences, with one of the two in \(W\)? & Yes: the closed model structure of Thomason on \(\Cat\) is proper \cite{Thomason1980,Cisinski1999Dwyer}. For an accessible basic localizer \(W\) there is such a structure with the \(W\)-equivalences. Cobase change by its cofibrations respects them, and base change by its fibrations does so if and only if \(W\) is proper \cite[Theorem~5.2.15]{Cisinski2006}. \\ \addlinespace[0.35em]
17 & Fibrations are smooth, cofibrations are proper, and \(f\) is proper if and only if \(f^{\op}\) is smooth. & True: Section~\ref{sec:vi4-as-functors}. \\ \addlinespace[0.35em]
17--18 & The duality between the topoi \(\PSh(X)\) and \(\PSh(X^{\op})\). & See Chapter~\ref{ch:vi5-presheaf-duality}. \\ \addlinespace[0.35em]
18 & Is there an \(i\) in \(\Cat\), not an isomorphism, for which cobase change respects weak equivalences? & Yes, the Dwyer maps, and more generally the sieves of Theorem~\ref{thm:vi4-co-sieve}(a). \\ \addlinespace[0.35em]
19 & If \(i\) is an open immersion and a weak equivalence, is its cobase change one? & No: Counterexample~\ref{ce:vi4-co-sieve}. \\ \addlinespace[0.35em]
21 & The homotopy amalgamated sum is characterized by the Mayer--Vietoris sequence. The case of a closed immersion and a proper map of topological spaces. & See Theorem~\ref{thm:vi4-closed-gluing}. \\ \addlinespace[0.35em]
21--22 & Are the group objects of \(\PSh(A)\) models for the pointed connected homotopy types? & Yes for strict test categories: Corollary~\ref{cor:vi4-as-groups}. \\ \addlinespace[0.35em]
22 & Group objects of \(n\)-categories give the \((n+1)\)-types. & Not for strict \(n\)-categories with \(n\ge2\): Section~\ref{sec:vi4-as-algebras}. \\ \addlinespace[0.35em]
22--23 & For which test categories does the theorem of Dold and Puppe hold? & See Chapters~\ref{ch:vi4-abelianization} and~\ref{ch:vi4-linearization}. \\ \addlinespace[0.35em]
24--26 & A category \(D(T)\) of the homotopy types over a topos \(T\). Does it depend only on the pro-homotopy type of \(T\)? & It is the homotopy category of the hypercomplete sheaves of spaces on \(T\). Only its locally constant objects are determined by the homotopy type: Section~\ref{sec:vi4-as-topoi}. \\ \addlinespace[0.35em]
26 & Is a modelizing topos a model for homotopy types? & Yes (Cisinski): Section~\ref{sec:vi4-weak-topos}. \\ \addlinespace[0.35em]
26 & Is the topos of a contractible space with a finite triangulation modelizing? & No. The finite triangulation gives the bound in Proposition~\ref{prop:vi4-manifolds}. The Hilbert cube gives a positive example without this finiteness assumption (Theorem~\ref{thm:vi4-infinite-dimension}). \\ \addlinespace[0.35em]
36 & The functor \((F,G)\mapsto F\boxtimes G\) is fully faithful. & No. For \(A=B=e\) it is the product of sets. He does not use the statement. \\ \addlinespace[0.35em]
37 & \(\Delta\), \(\square\) and \(\bigcirc\) are strict test categories. & Only \(\Delta\) is one: Section~\ref{sec:vi4-tc-examples}. \\ \addlinespace[0.35em]
39 & Is \(\mathrm{Asph}(A,B)\) simply connected if it is not empty? & Yes for \(B=\Delta\) and totally aspheric \(A\). Not for \(A=B=\square\): Theorem~\ref{thm:vi4-as-asph}. Not for all strict test categories: Theorem~\ref{thm:vi4-as-asph-strict}(c). \\ \addlinespace[0.35em]
40 & There may be no aspheric functor from \(\Delta\) to \(\square\). & True: Theorem~\ref{thm:vi4-as-asph}(d). \\ \addlinespace[0.35em]
54 & The functor \(\Hot_M\to\Hot\) is conservative. & Not in general: Correction~\ref{corr:vi4-as-conservative}. \\ \addlinespace[0.35em]
55 & A hierarchy of modelizing asphericity structures, parallel to that of the test categories. & He does not pursue it, and keeps the one notion ``modelizing''. For \(M=\PSh(A)\) it means that \(A\) is a pseudo-test category: Example~\ref{ex:vi4-as-examples}(a). \\ \addlinespace[0.35em]
56--57 & Conditions for a functor \(A\to M\) to be a test functor. & Corollary~\ref{cor:vi4-as-test-functor}. \\ \addlinespace[0.35em]
59, 66--67 & Test functors, and functors for which \(i^*\) respects the homotopy relations. & Proposition~\ref{prop:vi4-as-locally}. \\ \addlinespace[0.35em]
61 & Is there a category that is not an aspherator? & Yes. But the category of sets is one: Example~\ref{ex:vi4-as-aspherators}. \\ \addlinespace[0.35em]
63--64 & Is every modelizing totally aspheric asphericity structure generated by contractible objects? & No: Counterexample~\ref{ce:vi4-as-cart}. \\ \addlinespace[0.35em]
70 & Is a contractibility structure determined by the asphericity structure that it generates? & Yes: Theorem~\ref{thm:vi4-as-recover}, as he shows on scans~73--85. \\ \addlinespace[0.35em]
71--72 & If the structure of \(M\) is defined by a functor \(\pi_0\), when is \(\pi_0\) isomorphic to \(\pi_0\circ\Pi_M\)? & If and only if \(\pi_0(X)\) is the set of the points of \(X\) up to homotopy, for every \(X\): Section~\ref{sec:vi4-as-contractible}. \\ \addlinespace[0.35em]
74 & An asphericity structure for \(W\) defines one for every basic localizer that contains \(W\). & True: Section~\ref{sec:vi4-as-structures}. \\ \addlinespace[0.35em]
80 & Can \(M_c\) be recovered from the relation \(\Pi_M(f)=\Pi_M(g)\)? & Yes: Theorem~\ref{thm:vi4-as-recover}(c). \\ \addlinespace[0.35em]
86 & For products of aspheric functors with contractible values the existence of \(\uHom(x,y)\) is presumably superfluous. & True \cite[4.3.17]{Malt2020}: for a totally aspheric category \(A\) one can also apply Theorem~\ref{thm:vi4-as-asph}(b) to an adapted category that contains the values. \\ \addlinespace[0.35em]
86--87 & Two conditions for an asphericity structure to be generated by contractible objects. & The second one is sufficient: Proposition~\ref{prop:vi4-as-generated}. \\ \addlinespace[0.35em]
87 & Can the functor \(\Pi_M\) have non-trivial automorphisms? & Not if \(M\) is modelizing. In general yes: Example~\ref{ex:vi4-as-tori}. \\ \addlinespace[0.35em]
88--104 & What is a morphism of asphericity structures? & Definition~\ref{def:vi4-as-morphism} and Theorem~\ref{thm:vi4-as-morphism}. \\ \addlinespace[0.35em]
91--94 & Does \(i_!\) transform aspheric presheaves into aspheric ones if \(i\) is aspheric? & Not always, even for contractors: Proposition~\ref{prop:vi4-as-shriek}. \\ \addlinespace[0.35em]
93 & Is the amalgamated sum of two representable presheaves over a third one aspheric? & For \(\Delta\) yes, in general no: Proposition~\ref{prop:vi4-as-amalgams}. \\ \pagebreak[4]
94, 99 & Is the fundamental category of an aspheric simplicial set aspheric? & No: Section~\ref{sec:vi4-as-morphisms}. \\* \addlinespace[0.35em]
97--98, 116 & \(i_!\) commutes with fiber products over the objects of \(A\). & Not for \(\Delta\subset\Cat\): Correction~\ref{corr:vi4-as-fibre-products}. \\* \addlinespace[0.35em]
99 & \(\mathrm c\) transforms contractible simplicial sets into contractible categories. & True: Section~\ref{sec:vi4-as-morphisms}. \\* \addlinespace[0.35em]
95--99, 114--116, 126 & When does \(i_!\) commute with finite products and with finite limits? Is a full subcategory that contains a dense one dense? & Proposition~\ref{prop:vi4-as-dense}. \\* \addlinespace[0.35em]
125--133 & Strictly generating subcategories, finite models, boundary operators, ordered sets. & See Chapter~\ref{ch:vi4-finite-models}. \\
\end{longtable}}

%% file: 10_abelianization.tex
\chapter{Abelianization}\label{ch:vi4-abelianization}

\section{The question}\label{sec:vi4-ab-question}

Chapters~V and~VII of \emph{Pursuing Stacks} \cite{GrothCote134-6,GrothCote134-8} are about homology. Let \(A\) be a small category, for instance a test category, and let \(F\) be a presheaf of sets on~\(A\). It describes the homotopy type of the category \(A/F\) of its elements. For a commutative ring \(k\) this homotopy type has a homology complex \(C_{\bullet}(|A/F|;k)\) in \(D^-(\Mod_k)\). One can also pass to modules directly, by taking the free \(k\)-module over each set \(F(a)\). This gives a presheaf of \(k\)-modules
\[
  \Wh_A^k(F)=k[F]\in\PSh_k(A)=\Fun(A^{\op},\Mod_k).
\]
Is the homology of \(|A/F|\) determined by \(k[F]\)? And how can it be computed in the category \(\PSh_k(A)\), for which Grothendieck writes~\(A^{\wedge}_k\)?

His answer is the notion of an \emph{integrator}. This is a projective resolution of the constant presheaf with the value \(k\) on the opposite category~\(A^{\op}\). If one pairs it with \(k[F]\), one obtains the homology. There are also \emph{cointegrators}, which are resolutions of the constant presheaf on \(A\) itself, and which give the cohomology. From here he goes on to other subjects: chain complexes made of cells, sheaves and cosheaves with their pairings, the homology of a functor \(A\to B\), duality for finite ordered sets, and the \(k\)-linear category generated by~\(A\). He writes down many guesses and doubts, and on scans~35--36 of cote~134-8 he withdraws two formulas.

\subsection*{What was known}

For \(A=\Delta\) the theorem of Dold and Kan says that the simplicial abelian groups are the same as the chain complexes in degrees \(\ge0\) \cite{Dold1958,Kan1958Functors}. Bourn proved the corresponding theorem for reflexive globular abelian groups \cite[Theorem~3.3]{Bourn1990}. For cubical abelian groups the theorem holds with max connections, as Brown and Higgins showed \cite{BrownHiggins2002}. Without connections they are equivalent to the augmented semi-simplicial abelian groups \cite[Examples~3.3 and~7.3]{LackStreet2015}. The homology of a small category, as the derived functor of the direct limit, and its description by the nerve are due to Gabriel and Zisman and to Quillen \cite[Section~1]{Quillen1973}. For derived functors on unbounded complexes one uses the resolutions of Spaltenstein \cite{Spaltenstein1988}. Hubert has worked out the theory of integrators for test categories. The same works study the condition that a morphism of abelian presheaves is a weak equivalence if it induces isomorphisms in homology \cite{Hubert2025,Hubert2026}.

For ordered sets the subject is connected with constructible sheaves. In the case of a simplicial complex Lurie's description of the exit category and his theorem on constructible sheaves of spaces recover the role of the ordered set of nonempty faces \cite[Theorems~A.6.10 and~A.9.3]{LurieHA}. Volpe constructed the six operations on locally compact Hausdorff spaces for general stable coefficients \cite{Volpe2025}.

For finite spaces Navarro Gonz\'alez \cite[Theorems~2.1, 3.1 and~3.3]{NavarroGonzalez1990} represents the integral dual of derived global sections and compares the representing complex with Verdier's complex on the polyhedron. Over a field Yanagawa \cite[Theorems~3.2 and~3.4]{Yanagawa2005} works with the incidence algebra of a finite regular cell complex, including the empty cell. His comparison with sheaves uses the functor \((-)^\dagger\) and the cellular description he attributes to Shepard.

There are two questions even over \(\Z\). Does some complex give biduality? Does the one representing the dual of global sections do so? Sancho de Salas and Torres Sancho call a complex giving biduality \emph{canonical}. They give a necessary condition on the open intervals, characterize local existence and answer the second question for nonempty faces of a simplicial complex \cite[Theorem~4.15 and Corollaries~4.17 and~4.21]{SanchoTorres2025}. For the second question in general, Sancho de Salas uses properness of the finite space \cite[Theorem~3.3 and Corollary~3.14]{SanchoDeSalas2026}. Aoki's criterion for Verdier duality uses limits of diagrams supported on closed intervals \cite[Theorem~A]{Aoki2023}. We compare the two tests below.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Integrators} (Section~\ref{sec:vi4-ab-integrators}). The homology of \(|A/F|\) depends only on the presheaf \(k[F]\). It is computed by any projective resolution of the constant copresheaf, and such a resolution is what Grothendieck calls an integrator (Theorem~\ref{thm:vi4-ab-integrator}). Every abelianizator has an underlying integrator complex, but for a weak test category its comparison isomorphism is not determined by the augmentation in \(D(\Ab)\) (there are two choices), whereas it is unique in the derived \(\infty\)-category (Proposition~\ref{prop:vi4-ab-abelianizators}, Remark~\ref{rem:vi4-ab-abelianizators-coherent}). He asks whether a complex of modules that is bounded above is determined by its morphisms to complexes that are bounded below. It is, up to an isomorphism that is unique over hereditary rings but not over all rings (Proposition~\ref{prop:vi4-ab-yoneda-derived}). A morphism of abelian presheaves that induces isomorphisms in homology need not be a weak equivalence of the underlying presheaves of sets (Proposition~\ref{prop:vi4-ab-whitehead-comparison}).
\item \emph{Cellular chains} (Section~\ref{sec:vi4-ab-cellular}). Simplices, cubes, and hemispheres have faces with signs, and one obtains a chain complex from them by the rule of Stokes. It computes the homology if there are no degeneracies, and also for simplices with degeneracies. For the ordinary cubes and the hemispheres with degeneracies, the complex has spurious homology over every nonzero coefficient ring. Dividing by the degenerate cells removes it. The abelian presheaves on hemispheres are the same as complexes in non-negative degrees, whereas those on cubes are not (Theorem~\ref{thm:vi4-ab-cellular-integrator}).
\item \emph{Sheaves and cosheaves} (Section~\ref{sec:vi4-ab-pairings}). The simplest abelian topoi consist of all additive functors from a small additive category to modules. For them, sheaves and cosheaves with values in any category of coefficients are dual to each other (Proposition~\ref{prop:vi4-ab-pseudo-topoi}). We prove his formulas for the derived pairings between them and state what has to be assumed (Theorem~\ref{thm:vi4-ab-derived-pairings}).
\item \emph{Reflexive abelian topoi} (Section~\ref{sec:vi4-ab-reflexivity}). Sheaves on a topos \(\mathcal{T}\) and on \(\mathcal{T}_{\mathrm{ab}}\) with values in any complete additive category agree (Proposition~\ref{prop:vi4-ab-topos-coefficients}). His formulas for the tensor product in a pseudo-topos need an additional hypothesis (Correction~\ref{corr:vi4-ab-pseudotopos-tensor}). The duality pairing alone defines a functor from cosheaves to sheaves (Proposition~\ref{prop:vi4-ab-dual-pair-functor}). There exists such a pairing with this functor an equivalence for every complete and cocomplete additive category of coefficients if and only if the abelian topos satisfies the axioms \(\mathrm{AB6}\) and \(\mathrm{AB4}^*\) of his paper of 1957 (Theorem~\ref{thm:vi4-ab-reflexive}). Some of these topoi have no object of finite presentation except~\(0\) (Example~\ref{ex:vi4-ab-almost-modules}). The change-of-coefficients formula for \(R\Hom_k\) holds under projectivity or exactness assumptions, but fails under flatness alone (Proposition~\ref{prop:vi4-ab-change-coefficients}).
\item \emph{Relative homology} (Section~\ref{sec:vi4-ab-relative}). A functor \(f\colon A\to B\) gives three functors \(Lf_!\), \(f^*\), and \(Rf_*\) between complexes of presheaves. We study base change for them (Proposition~\ref{prop:vi4-ab-base-change}). On scans~35--36 of cote~134-8 he withdraws two formulas. They are indeed false, and we determine for which \(f\) the second one is true (Theorem~\ref{thm:vi4-ab-withdrawal}).
\item \emph{Duality on ordered sets} (Section~\ref{sec:vi4-ab-posets}). For a finite ordered set the functor of derived global sections has a right adjoint~\(p^!\), and he expects that \(p^!(k)\) is a dualizing complex. In general this is false, and there are finite ordered sets without any dualizing complex. It is true for the ordered set of the faces of a finite simplicial complex with the order opposite to inclusion. Over the integers this is due to Sancho de Salas and Torres Sancho. We prove it for every non-zero commutative ring by a computation of the double dual (Theorem~\ref{thm:vi4-ab-poset-duality}). The same computation gives a criterion for all finite ordered sets, in terms of Aoki's intervals (Proposition~\ref{prop:vi4-ab-dualizing-criterion}). Whether it is satisfied can depend on~\(k\) (Example~\ref{ex:vi4-ab-projective-space}). We also prove his criterion for the direct image of constructible sheaves to be constructible (Proposition~\ref{prop:vi4-ab-stratum-fibers}).
\item \emph{Linearized categories} (Section~\ref{sec:vi4-ab-derived-linear}). Can one recover \(A\) from the \(k\)-linear category that it generates, together with the diagonal maps? If \(A\) has two different morphisms with the same source and the same target, this can be done in the obvious way for \(k\ne0\) if and only if \(k\) has no idempotents except \(0\) and~\(1\) (Theorem~\ref{thm:vi4-ab-coalgebra-recovery}).
\end{enumerate}
The table in Section~\ref{sec:vi4-ab-answers} contains his questions and the statements of which he was not sure, with the answers.

\section{Integrators and abelianizators}\label{sec:vi4-ab-integrators}

Let \(A\) be a small category and \(k\) a commutative ring. We write \(\PSh_k(A)=\Fun(A^{\op},\Mod_k)\) for the category of the presheaves of \(k\)-modules on \(A\), and \(h_a=\Hom_A(-,a)\) for the presheaf represented by~\(a\). The forgetful functor \(U_A\colon\PSh_k(A)\to\PSh(A)\) has a left adjoint
\[
  \Wh_A^k\colon\PSh(A)\longrightarrow\PSh_k(A),\qquad F\longmapsto k[F].
\]
Here \(k[F](a)=k^{(F(a))}\) is the free module over the set \(F(a)\). Grothendieck writes \(k^{(a)}\) for~\(k[h_a]\). For \(k=\Z\) we also write \(\PSh_{\mathrm{ab}}(A)=\PSh_{\Z}(A)\).

\subsection*{Additive envelopes and projectives}

Let \(\mathrm{Add}_k(A)\) be the free \(k\)-additive category on~\(A\). Its objects are the finite families \((a_i)_{i\in I}\) of objects of \(A\), written \(\bigoplus_{i\in I}a_i\). A morphism \((a_i)_{i\in I}\to(b_j)_{j\in J}\) is a matrix \((u_{ji})\) with \(u_{ji}\in k[\Hom_A(a_i,b_j)]\), and matrices are multiplied as usual. If one admits all sets \(I\), and matrices in which every column has only finitely many entries different from zero, one obtains a category \(\mathrm{Addinf}_k(A)\). Its objects are the formal sums of objects of~\(A\). By Yoneda's lemma the functor \(a\mapsto k[h_a]\) extends to fully faithful \(k\)-linear functors
\[
  \mathrm{Add}_k(A)\hookrightarrow\mathrm{Addinf}_k(A)\hookrightarrow\PSh_k(A).
\]
An object \(P\) of \(\PSh_k(A)\) is \emph{projective} if the functor \(\Hom(P,-)\) is exact. We call it \emph{ultra-projective}, as he does, if \(\Hom(P,-)\) commutes with all direct limits. This means that \(P\) is a direct summand of a finite sum of presheaves \(k[h_a]\). The full subcategories of these objects are denoted by \(\mathrm{Proj}(\PSh_k(A))\) and \(\mathrm{UlProj}(\PSh_k(A))\). For an additive category \(\mathcal{C}\) let \(\mathrm{Kar}(\mathcal{C})\) be the category that is obtained from \(\mathcal{C}\) by splitting the idempotents.

\begin{proposition}\label{prop:vi4-ab-envelopes}
Let \(A\) be a small category and \(k\) a commutative ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(A\to\mathrm{Add}_k(A)\) is \(2\)-universal for the functors from \(A\) to \(k\)-additive categories. The functor \(A\to\mathrm{Addinf}_k(A)\) is \(2\)-universal for the functors from \(A\) to \(k\)-additive categories with small sums. Let \(\mathcal{M}\) be a cocomplete \(k\)-additive category, and let \(\uHom_!\) denote the category of the \(k\)-linear functors that commute with direct limits. The restriction to the objects \(k[h_a]\) gives equivalences
\[
  \uHom_!\bigl(\PSh_k(A),\mathcal{M}\bigr)\xrightarrow{\ \sim\ }\Fun(A,\mathcal{M})\xleftarrow{\ \sim\ }\uHom_{k\text{-}\mathrm{add}}\bigl(\mathrm{Add}_k(A),\mathcal{M}\bigr).
\]
\item There are equivalences
\[
  \mathrm{UlProj}(\PSh_k(A))\simeq\mathrm{Kar}(\mathrm{Add}_k(A)),\qquad
  \mathrm{Proj}(\PSh_k(A))\simeq\mathrm{Kar}(\mathrm{Addinf}_k(A)).
\]
\item The functor between the homotopy categories of complexes that are bounded above
\[
  K^-\bigl(\mathrm{UlProj}(\PSh_k(A))\bigr)\longrightarrow K^-\bigl(\mathrm{Proj}(\PSh_k(A))\bigr)\xrightarrow{\ \sim\ }D^-\bigl(\PSh_k(A)\bigr)
\]
is always fully faithful. Neither \(A\) nor \(k\) has to satisfy a condition of finiteness or coherence.
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-6, scans~12--14, 49, 89--91, and~105--108. Part~(c) answers the question on scan~108, formula~(108). See also \cite[Section~3]{Hubert2026}.}

\begin{proof}
(a) Let \(T\) be a functor from \(A\) to a \(k\)-additive category~\(\mathcal{M}\). Its extension to \(\mathrm{Add}_k(A)\) sends \(\bigoplus a_i\) to \(\bigoplus T(a_i)\) and a matrix to the corresponding matrix. It is unique up to a unique isomorphism. If \(\mathcal{M}\) has small sums, the same is true for \(\mathrm{Addinf}_k(A)\). Let \(\mathcal{M}\) be cocomplete. Every object \(M\) of \(\PSh_k(A)\) is the cokernel of a morphism between sums of objects \(k[h_a]\). So a functor that commutes with direct limits is determined by its values on these objects and on the morphisms between them. Conversely, the functor \(T_!^k(M)=\int^{a\in A}M(a)\otimes_kT(a)\) extends \(T\), and it commutes with direct limits because it is left adjoint to \(m\mapsto\bigl(a\mapsto\Hom_{\mathcal{M}}(T(a),m)\bigr)\).

(b) We have \(\Hom(k[h_a],M)=M(a)\). As a functor of \(M\) this is exact and commutes with all direct limits. So the objects of \(\mathrm{Add}_k(A)\) are ultra-projective and those of \(\mathrm{Addinf}_k(A)\) are projective, and this is also true of their direct summands. Conversely, for every \(M\) there is an epimorphism
\(\bigoplus_{a\in A}\bigoplus_{x\in M(a)}k[h_a]\to M\). If \(M\) is projective, it splits, and \(M\) is a direct summand of an object of \(\mathrm{Addinf}_k(A)\). If \(M\) is ultra-projective, then the section factors through a finite partial sum, so \(M\) is a direct summand of an object of \(\mathrm{Add}_k(A)\).

(c) Morphisms of complexes and homotopies between them consist of morphisms between the components. So for a full additive subcategory the functor between the homotopy categories is fully faithful. The second functor is an equivalence because \(\PSh_k(A)\) has enough projective objects.
\end{proof}

\begin{remark}\label{rem:vi4-ab-envelope-opposite}
The category \(\mathrm{Add}_k(A^{\op})\) is the opposite of \(\mathrm{Add}_k(A)\). For \(\mathrm{Addinf}_k\) this is not true, since the opposite of \(\mathrm{Addinf}_k(A)\) has products of objects of \(A\) and not sums. On scan~61 of cote~134-6 Grothendieck had written the second statement as well, and he struck it out. On scan~103 he remarks that every additive category \(\mathcal{M}\) is linear over the ring of the endomorphisms of its identity functor, which is commutative. If \(\mathcal{M}\) has a set of generators, such an endomorphism is determined by its effect on them. In general these endomorphisms do not form a set. An example is the category of the families \((V_\alpha)\) of vector spaces over~\(\F_2\), indexed by all ordinal numbers, for which \(V_\alpha=0\) outside of a set. Every family of scalars \(c_\alpha\in\F_2\) defines an endomorphism.
\end{remark}

\subsection*{Integrators}

For \(M\in\PSh_k(A)\) and \(N\in\PSh_k(A^{\op})=\Fun(A,\Mod_k)\) Grothendieck defines the tensor product over \(A\) as the \(k\)-module
\begin{equation}\label{eq:vi4-ab-coend}
\begin{aligned}
  M*_kN&=\int^{a\in A}M(a)\otimes_kN(a)\\
  &=\Coker\Bigl(\bigoplus_{u\colon a\to b}M(b)\otimes_kN(a)\xrightarrow{\ u^*\otimes\id-\id\otimes u_*\ }\bigoplus_{a\in A}M(a)\otimes_kN(a)\Bigr).
\end{aligned}
\end{equation}
It commutes with direct limits in each variable, and one has
\begin{equation}\label{eq:vi4-ab-yoneda-star}
  k[h_a]*_kN\cong N(a),\qquad M*_kk[h_{A^{\op}}(a)]\cong M(a),\qquad M*_kk_{A^{\op}}\cong\colim_{A^{\op}}M=p_{A!}^k(M).
\end{equation}
Here \(p_A\) is the functor from \(A\) to the category with one arrow, and \(p_{A!}^k\) is the left adjoint of the functor \(p_A^*\colon\Mod_k\to\PSh_k(A)\) that sends a module \(V\) to the constant presheaf~\(V_A\). The derived functor of \(p_{A!}^k\) is the homology of~\(A\):
\begin{gather*}
  LH_{\bullet}(A,-)=Lp_{A!}^k\colon D^-(\PSh_k(A))\longrightarrow D^-(\Mod_k),\\
  H_n(A,M)=L_np_{A!}^k(M)=H^{-n}\bigl(LH_{\bullet}(A,M)\bigr).
\end{gather*}
A chain complex \(C_{\bullet}\) is considered as a cochain complex with \(C^{-n}=C_n\). So the chain complexes in degrees \(\ge0\) belong to \(D^{\le0}(\Mod_k)\).

There are two complements to the pairing on scans~82--84 of cote~134-6. For a presheaf of sets \(F\) on \(A\) and a covariant functor \(G\) from \(A\) to sets let \(F*G\) be the quotient of \(\coprod_aF(a)\times G(a)\) by the relations \((u^*x,y)\sim(x,u_*y)\). Then \(k[F]*_kk[G]=k[F*G]\), because the functor \(X\mapsto k[X]\) on sets commutes with direct limits and takes products to tensor products. If the ring \(S\) of coefficients is not commutative, \(M\) is a presheaf of right modules and \(N\) a covariant functor with values in left modules. One replaces \(\otimes_k\) by \(\otimes_S\) in~\eqref{eq:vi4-ab-coend}, and the result is an abelian group. It is the quotient of \(M*_{\Z}N\) by the relations \(ms*n=m*sn\). On scan~84 he says that he has not checked that this pairing is a duality. It is one. A functor to abelian groups from the presheaves of right \(S\)-modules that commutes with direct limits is determined by its values on the presheaves \(S[h_a]\). These values are left \(S\)-modules and depend covariantly on~\(a\), as in the theorem of Eilenberg and Watts.

\begin{definition}\label{def:vi4-ab-integrator}
Let \(A\) be a small category and \(k\) a commutative ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A \emph{cointegrator} for \(A\) over \(k\) is a projective resolution \(L_{\bullet}^A\to k_A\) of the constant presheaf \(k_A\) in \(\PSh_k(A)\), with \(L_n^A=0\) for \(n<0\). It is \emph{quasi-special}, or \emph{free}, if all \(L_n^A\) belong to \(\mathrm{Addinf}_k(A)\), and \emph{special} if they belong to \(\mathrm{Add}_k(A)\).
\item An \emph{integrator} for \(A\) over \(k\) is a cointegrator for \(A^{\op}\). So it is a projective resolution \(L_{\bullet}^{A^{\op}}\to k_{A^{\op}}\) in \(\PSh_k(A^{\op})=\Fun(A,\Mod_k)\). It is quasi-special, or special, if all \(L_n^{A^{\op}}\) belong to \(\mathrm{Addinf}_k(A^{\op})\), or to \(\mathrm{Add}_k(A^{\op})\).
\end{enumerate}
\end{definition}

\sourcecredit{Cote~134-6, scans~47--53, 61--66, and~107--108; see also \cite[Section~3]{Hubert2026}.}

Every small category \(A\) has a quasi-special integrator over every ring~\(k\). One can take the bar resolution \(B_{\bullet}^{A^{\op}}\) with
\begin{equation}\label{eq:vi4-ab-bar-integrator}
  B_n^{A^{\op}}=\bigoplus_{a_0\to a_1\to\cdots\to a_n}k[h_{A^{\op}}(a_n)],
\end{equation}
where the sum is over the \(n\)-simplices of the nerve \(N(A)\). The differential is the alternating sum of the \(n+1\) face maps. For the last face \(a_0\to\cdots\to a_{n-1}\) one uses the morphism \(h_{A^{\op}}(a_n)\to h_{A^{\op}}(a_{n-1})\) that is given by \(a_{n-1}\to a_n\). The value of \(B_{\bullet}^{A^{\op}}\) at an object \(x\) is the chain complex of the nerve \(N(A/x)\), because \(B_n^{A^{\op}}(x)\) has the chains \(a_0\to\cdots\to a_n\to x\) as a basis. The category \(A/x\) has a final object. So \(B_{\bullet}^{A^{\op}}\to k_{A^{\op}}\) is a resolution. As for all projective resolutions, there is a homotopy equivalence between any two integrators, and it is unique up to homotopy.

\begin{remark}\label{rem:vi4-ab-special-groups}
A special integrator exists only if \(A\) satisfies a condition of finiteness. On scan~48 of cote~134-6 Grothendieck supposes that a group \(G\), considered as a category with one object, has no special integrator over \(\Z\) unless \(G\) is finite. This is not true. A special integrator is a resolution of \(\Z\) by free \(\Z[G]\)-modules of finite type. Such a resolution exists if and only if \(G\) is of type \(\mathrm{FP}_\infty\); see \cite[Chapter~VIII]{Brown1982}. For \(G=\Z\) one can take \(0\to\Z[t,t^{-1}]\xrightarrow{t-1}\Z[t,t^{-1}]\to\Z\to0\). The fundamental group of a finite complex whose universal covering is contractible has a special integrator, too, for instance \(\Z^d\) and the fundamental groups of the closed surfaces of genus \(\ge1\). A free group of infinite rank has none, since its first homology group is not finitely generated.
\end{remark}

In \emph{Pursuing Stacks}, \S134, Grothendieck returns to the construction for arbitrary \(A\). In (1), \(p^*\) takes an abelian group to the constant presheaf on \(A\). This is the reading of the last line of typescript page~557 \cite[cote~134-8, scan~4]{GrothCote134-8}. Compare \href{https://arxiv.org/pdf/2111.01000v2#page=498}{Carmona and Buchholtz, p.~487, (1)--(5)} \cite{Grothendieck2021PursuingStacks}, where (1) is followed by the word \emph{context}. The next page of the typescript gives the calculation of \(Lp_!\) by a resolution on the opposite category. The following theorem gives the comparison with the nerve for every small category~\(A\).

\begin{theorem}\label{thm:vi4-ab-integrator}
Let \(L_{\bullet}^{A^{\op}}\to k_{A^{\op}}\) be an integrator for the small category \(A\) over the commutative ring~\(k\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(M\in\PSh_k(A)\) there is an isomorphism in \(D^-(\Mod_k)\), natural in \(M\),
\begin{equation}\label{eq:vi4-ab-homology-formula}
  LH_{\bullet}(A,M)\simeq M*_kL_{\bullet}^{A^{\op}}.
\end{equation}
For a presheaf of sets \(F\) on \(A\) there are natural isomorphisms
\begin{equation}\label{eq:vi4-ab-af-formula}
  C_{\bullet}\bigl(N(A/F);k\bigr)\simeq LH_{\bullet}(A/F,k_{A/F})\simeq LH_{\bullet}\bigl(A,k[F]\bigr)\simeq k[F]*_kL_{\bullet}^{A^{\op}}.
\end{equation}
So the homology of \(|A/F|\) with coefficients in \(k\) depends only on the presheaf of modules \(k[F]\), and it is a functor of it.
\item Let the integrator be quasi-special, with \(L_n^{A^{\op}}=\bigoplus_{i\in I_n}k[h_{A^{\op}}(a_{n,i})]\). The functor
\[
  \Phi_L\colon\PSh_k(A)\longrightarrow\Ch_{\ge0}(\Mod_k),\qquad M\longmapsto M*_kL_{\bullet}^{A^{\op}},
\]
is exact and commutes with direct limits, and \((\Phi_LM)_n=\bigoplus_{i\in I_n}M(a_{n,i})\). It sends a morphism to a quasi-isomorphism if and only if the morphism belongs to the class \(W_A^k\) of the morphisms that induce isomorphisms of \(LH_{\bullet}(A,-)\). If \(f\) is a weak equivalence of presheaves of sets, then \(\Phi_L(k[f])\) is a quasi-isomorphism.
\item For \(M_{\bullet}\in D^-(\PSh_k(A))\) and \(K^{\bullet}\in D^+(\Mod_k)\) there is a natural isomorphism
\begin{equation}\label{eq:vi4-ab-uct}
  R\Hom_{\PSh_k(A)}\bigl(M_{\bullet},p_A^*K^{\bullet}\bigr)\simeq R\Hom_k\bigl(LH_{\bullet}(A,M_{\bullet}),K^{\bullet}\bigr).
\end{equation}
In particular \(R\Gamma_A(p_A^*K^{\bullet})\simeq R\Hom_k(LH_{\bullet}(A,k_A),K^{\bullet})\).
\end{enumerate}
\end{theorem}

\sourcecredit{Cote~134-6, scans~9, 47--53, and~61--66; cote~134-8, scans~4--14; see also \cite[Sections~2--3]{Hubert2026}.}

\begin{proof}
(a) By~\eqref{eq:vi4-ab-yoneda-star} the functor \(M\mapsto M*_kk[h_{A^{\op}}(a)]=M(a)\) is exact. A projective object \(P\) of \(\PSh_k(A^{\op})\) is a direct summand of a sum of objects \(k[h_{A^{\op}}(a)]\), so the functor \(-*_kP\) is exact, too. In the same way \(Q*_k-\) is exact if \(Q\) is a projective object of \(\PSh_k(A)\). Let \(Q_{\bullet}\to M\) be a projective resolution. In
\[
  Q_{\bullet}*_kk_{A^{\op}}\longleftarrow\operatorname{Tot}\bigl(Q_{\bullet}*_kL_{\bullet}^{A^{\op}}\bigr)\longrightarrow M*_kL_{\bullet}^{A^{\op}}
\]
both morphisms are quasi-isomorphisms, the first one because the functors \(Q_p*_k-\) are exact, the second one because the functors \(-*_kL_q^{A^{\op}}\) are exact. By~\eqref{eq:vi4-ab-yoneda-star} the complex on the left is \(p_{A!}^k(Q_{\bullet})\), and this is \(LH_{\bullet}(A,M)\).

Let \(C\) be a small category. We apply~\eqref{eq:vi4-ab-homology-formula} to \(M=k_C\) and to the bar resolution~\eqref{eq:vi4-ab-bar-integrator} of~\(C\). The component of degree \(n\) is
\[
  k_C*_kB_n^{C^{\op}}=\bigoplus_{c_0\to\cdots\to c_n}k_C(c_n)=C_n\bigl(N(C);k\bigr),
\]
and the differential is that of the chains of the nerve. So \(LH_{\bullet}(C,k_C)\simeq C_{\bullet}(N(C);k)\).

Now let \(C=A/F\), with the projection \(f_F\colon A/F\to A\). The left adjoint \((f_F)_!^k\) of the inverse image \(f_F^*\) is given by
\[
  \bigl((f_F)_!^kN\bigr)(a)=\bigoplus_{x\in F(a)}N(a,x).
\]
For a morphism from \(N\) to \(f_F^*M\) consists of homomorphisms \(N(a,x)\to M(a)\) that are compatible with the arrows of \(A/F\), and this is the same as a morphism from the presheaf on the right to~\(M\). So \((f_F)_!^k\) is exact, and it sends \(k_{A/F}\) to \(k[F]\). It takes projective objects to projective objects, because its right adjoint is exact. We have \(p_{A/F}=p_Af_F\), hence \(p_{A/F,!}^k=p_{A!}^k(f_F)_!^k\) and \(Lp_{A/F,!}^k=Lp_{A!}^k(f_F)_!^k\). The value at \(k_{A/F}\) gives \(LH_{\bullet}(A/F,k_{A/F})\simeq LH_{\bullet}(A,k[F])\).

(b) The first assertions follow from~\eqref{eq:vi4-ab-yoneda-star}, and the statement on \(W_A^k\) from~\eqref{eq:vi4-ab-homology-formula}. If \(f\colon F\to G\) is a weak equivalence, then \(A/F\to A/G\) induces isomorphisms in homology, and one uses~\eqref{eq:vi4-ab-af-formula}.

(c) Let \(Q_{\bullet}\to M_{\bullet}\) be a resolution by projective objects, bounded above, and \(K^{\bullet}\to I^{\bullet}\) one by injective modules, bounded below. Since \(p_{A!}^k\) is left adjoint to \(p_A^*\), we have
\[
  \Hom^{\bullet}\bigl(Q_{\bullet},p_A^*I^{\bullet}\bigr)\cong\Hom^{\bullet}\bigl(p_{A!}^k(Q_{\bullet}),I^{\bullet}\bigr).
\]
The functor \(p_A^*\) is exact, so \(p_A^*K^{\bullet}\to p_A^*I^{\bullet}\) is a quasi-isomorphism. Hence the left side is \(R\Hom_{\PSh_k(A)}(M_{\bullet},p_A^*K^{\bullet})\), and the right side is \(R\Hom_k(LH_{\bullet}(A,M_{\bullet}),K^{\bullet})\). For \(M_{\bullet}=k_A\) one obtains the last statement.
\end{proof}

\begin{remark}\label{rem:vi4-ab-cohomology-formula}
There is a dual statement for cohomology (scans~51 and~65 of cote~134-6). Let \(F\) be a presheaf of sets on \(A\) and \(V\) a \(k\)-module. Then
\[
  C^\bullet(|A/F|;V)\;\simeq\;R\!\lim_{a\in A}\operatorname{Map}(F(a),V).
\]
The restriction of covariant functors from \(A\) to \(A/F\) has the right adjoint \(N\mapsto\bigl(a\mapsto\prod_{x\in F(a)}N(a,x)\bigr)\), which is exact because products of modules are exact, and the derived inverse limit of the constant functor \(V\) over \(A/F\) is the cohomology of~\(|A/F|\). In the same way the cohomology \(R\Gamma_A(M)\) of a presheaf \(M\) is computed by a cointegrator. If the cointegrator is quasi-special with the terms \(\bigoplus_{i\in I_n}k[h_{a_{n,i}}]\), the resulting complex has the terms \(\prod_{i\in I_n}M(a_{n,i})\). On scan~51 a direct sum is written in this place. For infinite \(I_n\) it has to be the product.
\end{remark}

\begin{remark}\label{rem:vi4-ab-thomason}
On scans~12 and~13 of cote~134-8 Grothendieck draws a lesson from the proof of the theorem: one should describe an operation on homotopy types directly in the models with which one works. His second example are homotopy colimits. For a functor \(\Phi\) from a small category \(C\) to \(\Cat\) the homotopy colimit is represented by the total category of the cofibered category that belongs to~\(\Phi\); this is a theorem of Thomason \cite{Thomason1979}. If one defines homotopy colimits by the left adjoint of the inverse image, the theorem is almost tautological: the inverse image along \(C\to e\) of a category \(D\) is \(C\times D\) over \(C\), and a functor from the total category to \(D\) is the same as a functor from it to \(C\times D\) over~\(C\). Thomason starts from the formula of Bousfield and Kan instead. Grothendieck suspects that this formula is obtained from the construction in \(\Cat\) by passing to simplicial sets. This is what the theorem says. The simplices of the simplicial set of Bousfield and Kan are the chains \(c_0\to\dots\to c_n\) with a simplex of the nerve of~\(\Phi(c_0)\), and this simplicial set is weakly equivalent to the nerve of the total category. Grothendieck's formula~(1) on scan~14, \(LH_\bullet(A,k_A)=LH_\bullet(A,\Z_A)\otimes^{\mathbb{L}}_{\Z}k\), follows from Theorem~\ref{thm:vi4-ab-integrator}, since an integrator over \(\Z\) becomes one over \(k\) by extension of the ring.
\end{remark}

\begin{remark}\label{rem:vi4-ab-scan9-square}
On scan~9 of cote~134-6 Grothendieck compares two ways to pass from a presheaf \(G\) on \(A\) to simplicial abelian groups. One can form \(\Z[G]\) first. Or one considers the simplicial set \(N(A/G)\) over \(F_A=N(A)\) as a presheaf on \(\Delta/F_A\), and takes its free abelian group there; see also \cite[cote~109, scan~27]{GrothCote109}. He asks whether the two ways agree up to weak equivalence. In homology they do, by Theorem~\ref{thm:vi4-ab-integrator}(a): the free simplicial abelian group on \(N(A/G)\) has the homology \(LH_{\bullet}(A,\Z[G])\). More is true. The functor \(G\mapsto N(A/G)\), from presheaves on \(A\) to simplicial sets over \(N(A)\), commutes with direct and with inverse limits, because the fiber of \(N(A/G)\) over a simplex \(a_0\to\dots\to a_n\) is the set \(G(a_n)\). So it also commutes with the formation of free abelian group objects, if on the second side they are formed over \(N(A)\).
\end{remark}

\subsection*{Abelianizators}

On scans~62--66 of cote~134-6 Grothendieck introduces a second notion. Let \(C_{\bullet}(A/F)\) be the complex of chains of the nerve of \(A/F\) with integral coefficients. An \emph{abelianizator} for \(A\) is a pair \((L_{\bullet},\lambda)\), where \(L_{\bullet}\) is a complex of projective objects of \(\PSh_{\mathrm{ab}}(A^{\op})\) with \(L_n=0\) for \(n<0\), and \(\lambda\) is an isomorphism
\[
  \lambda_F\colon \mathbb{Z}[F]*_{\mathbb{Z}}L_{\bullet}\;\xrightarrow{\;\sim\;}\;C_{\bullet}(A/F)
\]
between functors from \(\PSh(A)\) to the derived category \(D(\Ab)\). A morphism from \((L_{\bullet},\lambda)\) to \((L'_{\bullet},\lambda')\) is a homotopy class of morphisms \(u\colon L_{\bullet}\to L'_{\bullet}\) with \(\lambda'\circ(\mathbb{Z}[F]*u)=\lambda\). By Theorem~\ref{thm:vi4-ab-integrator}(a) every integrator \((L_{\bullet},\varepsilon)\) over \(\mathbb{Z}\) gives an abelianizator \((L_{\bullet},\lambda_{\varepsilon})\). Grothendieck presumes that this functor from integrators to abelianizators is an equivalence of categories (scan~63). The complexes are indeed the same. But the augmentation does not determine the isomorphism \(\lambda\), not even for \(A=\Delta\).

To see this, let \(X\) be a homotopy type, and choose a point in each of its connected components. This defines a morphism \(s_X\colon\mathbb{Z}[\pi_0(X)]\to C_{\bullet}(X)\) in \(D(\Ab)\). Since \(\mathbb{Z}[\pi_0(X)]\) is free, \(s_X\) is determined by its effect on \(H_0\). So it does not depend on the chosen points, and it is natural in \(X\). Let \(r_X\colon C_{\bullet}(X)\to H_0(X)=\mathbb{Z}[\pi_0(X)]\) be the canonical morphism. Then \(e_X=s_X r_X\) is idempotent, and \(\theta_X=2e_X-1\) is an automorphism of \(C_{\bullet}(X)\) that is natural in \(X\). It is the identity on \(H_0(X)\) and multiplication by \(-1\) on \(H_i(X)\) for \(i>0\).

\begin{proposition}\label{prop:vi4-ab-abelianizators}
Let \(A\) be a small category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every abelianizator \((L_{\bullet},\lambda)\) there is exactly one morphism \(\varepsilon\colon L_{\bullet}\to\mathbb{Z}_{A^{\op}}\) such that \((L_\bullet,\varepsilon)\) is an integrator and \(\lambda_F=\lambda_{\varepsilon,F}\) for all representable presheaves \(F\).
\item Suppose that \(A\) is a weak test category. Then for every integrator \((L_{\bullet},\varepsilon)\) there are exactly two isomorphisms \(\lambda\) that induce \(\varepsilon\) as in~\textup{(a)}, namely \(\lambda_{\varepsilon}\) and \(\theta\circ\lambda_{\varepsilon}\). The abelianizator \((L_{\bullet},\theta\circ\lambda_{\varepsilon})\) is not isomorphic to one that comes from an integrator.
\end{enumerate}
\end{proposition}

\sourcecredit{Answers a question on cote~134-6, scans~63--66.}

\begin{proof}
(a) For \(a\in A\) we have \(\mathbb{Z}[h_a]*_{\mathbb{Z}}L_{\bullet}=L_{\bullet}(a)\), and \(C_{\bullet}(A/a)\to\mathbb{Z}\) is an isomorphism in \(D(\Ab)\), because \(A/a\) has a final object. So \(\lambda\) gives isomorphisms \(L_{\bullet}(a)\to\mathbb{Z}\) in \(D(\Ab)\) that are natural in \(a\). Hence \(H_i(L_{\bullet})=0\) for \(i\ne0\), and \(H_0(L_{\bullet})\) is identified with the constant presheaf \(\mathbb{Z}_{A^{\op}}\). Let \(\varepsilon\) be the composite \(L_{\bullet}\to H_0(L_{\bullet})\to\mathbb{Z}_{A^{\op}}\). Then \((L_{\bullet},\varepsilon)\) is an integrator. For representable \(F=h_a\) the isomorphism \(\lambda_{\varepsilon,F}\) is given by \(\varepsilon(a)\), so \(\varepsilon\) has the required property and is the only morphism with this property.

(b) We first determine the endomorphisms \(\varphi\) of the functor \(C_{\bullet}\colon\Hot\to D(\Ab)\). For a complex \(M\) with \(H_i(M)=0\) for \(i<0\), let \(K(M)\) be the homotopy type of the simplicial abelian group that corresponds to \(M\), so that \([X,K(M)]=\Hom_{D(\Ab)}(C_{\bullet}(X),M)\). Composition with \(\varphi_X\) is an additive endomorphism of this group, natural in \(X\) and in \(M\). So it is given by an endomorphism \(\kappa_M\) of \(K(M)\) in \(\Hot\), natural in \(M\), and \(\varphi_X\) is determined by \(\kappa_M\) for \(M=C_{\bullet}(X)\). Every \(M\) is isomorphic to the product of the complexes \(H_i(M)[i]\), and then \(\kappa_M\) is the product of the corresponding endomorphisms. For an abelian group \(B\) and \(i\ge0\) we have \(K(B[i])=K(B,i)\). Since \(\kappa_{B[i]}\) is additive, it is given by an endomorphism of \(B\). This endomorphism is natural in \(B\), so it is multiplication by an integer \(n_i\) that does not depend on \(B\).

Let \(i\ge1\), and let \(c\in\Ext^1(B,B')=\Hom_{D(\Ab)}(B[i],B'[i+1])\). By naturality \((n_{i+1}-n_i)c\) is zero in \(H^{i+1}(K(B,i),B')\). By the universal coefficient theorem this group contains \(\Ext^1(B,B')\), because \(H_i(K(B,i))=B\). We take \(B=\mathbb{Z}/m\mathbb{Z}\) and \(B'=\mathbb{Z}\), and see that \(m\) divides \(n_{i+1}-n_i\). This holds for every \(m\), so \(n_i=n_1\) for all \(i\ge1\). The endomorphism \(n_0e+n_1(1-e)\) has the same integers, and therefore \(\varphi=n_0e+n_1(1-e)\).

Now let \(A\) be a weak test category. Then \(F\mapsto A/F\) identifies \(\Hot\) with a localization of \(\PSh(A)\), so the endomorphisms of the functor \(F\mapsto C_{\bullet}(A/F)\) are those of \(C_{\bullet}\) on \(\Hot\). If \(\lambda\) induces \(\varepsilon\), then \(\lambda\circ\lambda_{\varepsilon}^{-1}\) is an automorphism \(n_0e+n_1(1-e)\) with \(n_0,n_1\in\{1,-1\}\). On representable presheaves it is the identity, and there \(e=1\). So \(n_0=1\), and \(\lambda\) is \(\lambda_{\varepsilon}\) or \(\theta\circ\lambda_{\varepsilon}\). These two are different, since \(A/F\) can have the homotopy type of a circle. Finally, let \(u\colon(L_{\bullet},\theta\circ\lambda_{\varepsilon})\to(L'_{\bullet},\lambda_{\varepsilon'})\) be an isomorphism. Since \(\lambda_{\varepsilon'}\circ(\mathbb{Z}[F]*u)=\lambda_{\varepsilon'u}\), we get \(\theta\circ\lambda_{\varepsilon}=\lambda_{\varepsilon'u}\). On representable presheaves this gives \(\varepsilon=\varepsilon'u\), and hence \(\theta\circ\lambda_{\varepsilon}=\lambda_{\varepsilon}\), a contradiction.
\end{proof}

\begin{remark}\label{rem:vi4-ab-abelianizators-coherent}
The second isomorphism disappears if one replaces \(D(\Ab)\) by the derived \(\infty\)-category of abelian groups. As functors with values in this \(\infty\)-category, both \(F\mapsto\mathbb{Z}[F]*_{\mathbb{Z}}L_{\bullet}\) and \(F\mapsto C_{\bullet}(A/F)\) are left Kan extensions of their restrictions to \(A\), because \(C_{\bullet}(A/F)\) is the homotopy colimit of the constant diagram \(\mathbb{Z}\) on \(A/F\). So an isomorphism between them is determined by its restriction to \(A\), that is, by \(\varepsilon\). In this sense Grothendieck's presumption is right for every small category \(A\).
\end{remark}

\subsection*{Is a complex determined by its morphisms to \(D^+(\Mod_k)\)?}

If one takes \(M_{\bullet}=\Z_A\) and \(k=\Z\) in~\eqref{eq:vi4-ab-uct}, the formula describes the functor \(K^{\bullet}\mapsto\Hom(LH_{\bullet}(A,\Z),K^{\bullet})\) on \(D^+(\Ab)\) by cohomology. On scan~52 of cote~134-6 Grothendieck would like to define \(LH_{\bullet}(A,\Z)\) in this way. For this a complex that is bounded above has to be determined, up to a unique isomorphism, by its morphisms to the complexes that are bounded below. He leaves open whether this is so. The answer depends on the ring.

\begin{proposition}\label{prop:vi4-ab-yoneda-derived}
Let \(k\) be a commutative ring. Consider the functor
\[
  \Phi\colon D^-(\Mod_k)^{\op}\longrightarrow\Fun\bigl(D^+(\Mod_k),\Ab\bigr),\qquad X\longmapsto\Hom_{D(\Mod_k)}(X,-).
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\Phi\) is full, and a morphism \(f\) is an isomorphism if \(\Phi(f)\) is one. So \(X\) and \(Y\) are isomorphic if and only if \(\Phi(X)\) and \(\Phi(Y)\) are isomorphic.
\item If \(k\) is hereditary, for instance \(k=\Z\) or a field, then \(\Phi\) is fully faithful. So an object \(X\) of \(D^-(\Ab)\) is determined by \(\Phi(X)\) up to a unique isomorphism.
\item In general \(\Phi\) is not faithful. For \(k=\F_2[x]/(x^2)\) there is a morphism \(f\colon X\to Y\) in \(D^-(\Mod_k)\) with \(f\ne0\) and \(\Phi(f)=0\). So the automorphism \(\bigl(\begin{smallmatrix}1&0\\f&1\end{smallmatrix}\bigr)\) of \(X\oplus Y\) is not the identity, but it induces the identity of \(\Phi(X\oplus Y)\).
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the question on cote~134-6, scan~52.}

\begin{proof}
(a) Let \(Y\in D^-(\Mod_k)\) and \(n\ge0\). The truncation \(\tau_{\ge-n}Y\) belongs to \(D^+(\Mod_k)\). A morphism from \(Y\) to a complex \(K^{\bullet}\in D^{\ge-n}(\Mod_k)\) factors in exactly one way through \(\pi_n\colon Y\to\tau_{\ge-n}Y\). So a natural transformation \(\Phi(Y)\to\Phi(X)\) is determined by the images of the elements \(\pi_n\), and one obtains a bijection
\begin{equation}\label{eq:vi4-ab-nat-lim}
  \operatorname{Nat}\bigl(\Phi(Y),\Phi(X)\bigr)\xrightarrow{\ \sim\ }\lim_{n\ge0}\Hom(X,\tau_{\ge-n}Y).
\end{equation}
In every degree the inverse system \((\tau_{\ge-n}Y)_n\) becomes constant. So \(Y\) is the homotopy limit of this system, and there is the exact sequence of Milnor
\begin{equation}\label{eq:vi4-ab-milnor-trunc}
  0\longrightarrow\lim_{n\ge0}{}^1\Hom(X[1],\tau_{\ge-n}Y)\longrightarrow\Hom(X,Y)\longrightarrow\lim_{n\ge0}\Hom(X,\tau_{\ge-n}Y)\longrightarrow0.
\end{equation}
Since the last homomorphism is surjective, \(\Phi\) is full. Let \(u\colon X\to Y\) be a morphism for which \(\Phi(u)\) is an isomorphism, and let \(v\colon Y\to X\) be a morphism with \(\Phi(v)=\Phi(u)^{-1}\). Then \(\tau_{\ge-n}(u)\) and \(\tau_{\ge-n}(v)\) are inverse to each other for all~\(n\). So \(u\) induces isomorphisms of the cohomology modules, and it is an isomorphism.

(b) If \(k\) is hereditary, \(Y\) is isomorphic to \(\bigoplus_mH^m(Y)[-m]\). So the morphisms \(\tau_{\ge-(n+1)}Y\to\tau_{\ge-n}Y\) have sections in \(D(\Mod_k)\), and the homomorphisms of the inverse system \(\Hom(X[1],\tau_{\ge-n}Y)\) are surjective. Then its \(\lim^1\) is zero, and the assertion follows from~\eqref{eq:vi4-ab-nat-lim} and~\eqref{eq:vi4-ab-milnor-trunc}.

(c) Let \(X\) be the module \(\F_2\) in degree~\(1\). It has the projective resolution \(P^{\bullet}\) with \(P^j=k\) for \(j\le1\) and \(P^j=0\) for \(j>1\), and the differential is the multiplication by~\(x\). For \(m\ge1\) let \(Y_m\) be the complex with \(Y_m^j=k\) for \(-m\le j\le0\), zero in the other degrees, with the same differential. Let \(Y=\bigoplus_{m\ge1}Y_m\). We define \(f\colon P^{\bullet}\to Y\) by \(f^{-m}(1)=x\in Y_m^{-m}\) for \(m\ge1\) and by \(f^j=0\) for \(j\ge0\). This is a morphism of complexes, because \(x^2=0\).

Suppose that \(f\) is homotopic to zero, \(f=dh+hd\) with \(h^j\colon P^j\to Y^{j-1}\). Let \(a_{j,m}+b_{j,m}x\) be the component of \(h^j(1)\) in \(Y_m^{j-1}=k\), with \(a_{j,m},b_{j,m}\in\F_2\). In degree \(-m\) we have \(Y_m^{-m-1}=0\), and the equation gives \(x=a_{-m+1,m}x\). In the degrees \(j\) with \(-m+1\le j\le0\) it gives \(a_{j,m}=a_{j+1,m}\). So \(a_{1,m}=1\) for all~\(m\). But \(h^1(1)\) is an element of \(Y^0=\bigoplus_mY_m^0\) and has only finitely many components different from zero. This is a contradiction. So \(f\ne0\) in \(D^-(\Mod_k)\).

On the other hand each component \(f_m\colon P^{\bullet}\to Y_m\) is homotopic to zero: one takes \(h_m^j(1)=1\) for \(-m+1\le j\le1\) and \(h_m^j=0\) for the other~\(j\). For \(N\ge0\) and \(m>N\) the composite of \(f_m\) with \(Y_m\to\tau_{\ge-N}Y_m\) is zero. So the composite \(P^{\bullet}\to Y\to\tau_{\ge-N}Y\) is homotopic to zero, by means of the finite sum \(\sum_{m\le N}h_m\). As every morphism from \(Y\) to an object of \(D^+(\Mod_k)\) factors through some \(\tau_{\ge-N}Y\), we have \(\Phi(f)=0\).
\end{proof}

\subsection*{Two notions of weak equivalence}

A morphism of abelian presheaves on \(A\) can be a weak equivalence in two ways. It may induce isomorphisms in homology. These morphisms form the class \(W_A^{\mathrm{ab}}=W_A^{\Z}\). Or the morphism of the underlying presheaves of sets may be a weak equivalence. These morphisms form the class \(U_A^{-1}(W_A)\). On scan~14 of cote~134-6 and scans~6--8 of cote~134-8 Grothendieck asks whether the two classes are the same, and whether \(\pi_i(|A/F|,0)\cong H_i(A,F)\) for all \(F\in\PSh_{\mathrm{ab}}(A)\).

\begin{proposition}\label{prop:vi4-ab-whitehead-comparison}
\begin{enumerate}[label=\textup{(\alph*)}]
\item In general neither of the two statements is true. Let \(A\) be the group \(\Z/2\), considered as a category with one object, and let \(F\) be the group \(\Z[\tfrac12]\), on which \(\Z/2\) operates by the sign. Then \(H_i(A,F)=0\) for all \(i\ge0\), so \(0\to F\) belongs to \(W_A^{\mathrm{ab}}\). But \(|A/F|\) has infinitely many components, and \(\pi_1(|A/F|,0)=\Z/2\). So \(0\to F\) does not belong to \(U_A^{-1}(W_A)\).
\item Call \(A\) a \emph{strong Whitehead category}, as Hubert does \cite[Definition~5.1]{Hubert2026}, if \(W_A^{\mathrm{ab}}=U_A^{-1}(W_A)\). The category \(\Delta\) has this property, because \(\pi_i(X,0)=H_i(\Delta,X)\) for simplicial abelian groups~\(X\). If \(u\colon A\to B\) is an aspheric functor and \(A\) has the property, so does \(B\) \cite[Proposition~5.3]{Hubert2026}. Therefore the products \(\Delta\times\dots\times\Delta\) and Joyal's categories \(\Theta_n\) and \(\Theta\) are strong Whitehead, and for every strong Whitehead test category \(A\), \(\PSh_{\mathrm{ab}}(A)[(W_A^{\mathrm{ab}})^{-1}] \simeq D_{\ge 0}(\Ab)\) \cite[Example~5.4, Theorem~5.14, Corollary~6.8, and Theorem~6.15]{Hubert2026}.
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the questions on cote~134-6, scan~14, and cote~134-8, scans~6--8. For~(b) see also \cite{Hubert2025}.}

\begin{proof}
(a) Let \(G\) be a group, considered as a category \(A\), and \(F\) a \(G\)-module. The category \(A/F\) is the groupoid of the operation of \(G\) on~\(F\). Its components correspond to the orbits, and the group of automorphisms of an element is its stabilizer. For \(G=\Z/2\) and \(F=\Z[\tfrac12]\) with the sign, the orbits correspond to the numbers \(\ge0\) in \(\Z[\tfrac12]\), and the stabilizer of \(0\) is~\(\Z/2\). The groups \(H_i(G,F)\) with \(i>0\) are annihilated by \(2\), which is invertible on \(F\), and \(H_0(G,F)=F/2F=0\).

(b) Let \(u\) be aspheric and \(f\) a morphism of \(\PSh_{\mathrm{ab}}(B)\). By Proposition~\ref{prop:vi4-ab-wk-asphericity} below, \(f\) belongs to \(W_B^{\mathrm{ab}}\) if and only if \(u^*f\) belongs to \(W_A^{\mathrm{ab}}\). The corresponding statement for \(U_B(f)\) and \(U_A(u^*f)=u^*U_B(f)\) is the definition of an aspheric functor. So the property is passed on from \(A\) to~\(B\). For the other statements see \cite[Sections~5--6]{Hubert2026}. Whether the localization of \(\PSh_k(A)\) with respect to \(W_A^k\) is equivalent to \(D_{\ge0}(\Mod_k)\) for all weak test categories is the subject of Chapter~\ref{ch:vi4-linearization}.
\end{proof}

\section{Chains made of cells}\label{sec:vi4-ab-cellular}

For \(\Delta\) one has a small integrator, the complex with one term for each object \([n]\) and with the alternating sum of the faces as differential. On scans~15--20 of cote~134-6 Grothendieck looks for a general construction of this kind, which should also apply to the cubes and the hemispheres. Let \(A\) be a small category with the following two properties.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item Every isomorphism in \(A\) is an identity.
\item For every object \(a\) let \(i(a)\) be the ordered set of the subobjects of~\(a\). The set \(i(a)\) is finite, its realization \(|i(a)|\) is a ball, and the subspaces \(|i(b)|\), for the monomorphisms \(b\to a\), are the closed cells of a regular cell decomposition of this ball.
\end{enumerate}
Under \textup{(C1)} each subobject of \(a\) is represented by exactly one monomorphism \(b\to a\). Let \(\dim(a)\) be the dimension of the ball \(|i(a)|\), and let \(A_n\) be the set of the objects of dimension~\(n\). For \(n\ge0\) put
\[
  L_n=\bigoplus_{a\in A_n}k[h_{A^{\op}}(a)].
\]
This is an object of \(\mathrm{Addinf}_k(A^{\op})\), and of \(\mathrm{Add}_k(A^{\op})\) if \(A_n\) is finite. Choose an orientation \(\omega_a\) of each ball \(|i(a)|\); for \(\dim(a)=0\) take the sign~\(+1\). Let \(\partial\colon b\to a\) be a monomorphism with \(\dim(b)=\dim(a)-1\). We call it a \emph{boundary map}. The orientation \(\omega_a\) induces an orientation of the boundary of \(|i(a)|\) by the rule of Stokes. Let \(\varepsilon_{\partial}^{\omega}=1\) if it agrees with \(\omega_b\) on \(|i(b)|\), and \(\varepsilon_{\partial}^{\omega}=-1\) otherwise. Define \(d_n^{\omega}\colon L_n\to L_{n-1}\) on the summand that belongs to \(a\in A_n\) by
\begin{equation}\label{eq:vi4-ab-stokes-diff}
  d_n^{\omega}\big|_a=\sum_{\substack{b\in A_{n-1}\\\partial\colon b\to a}}\varepsilon_{\partial}^{\omega}\,\partial^{\op}.
\end{equation}

\begin{proposition}\label{prop:vi4-ab-stokes-orientation}
Assume \textup{(C2)} and, in \textup{(a)} and \textup{(b)}, also \textup{(C1)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have \(d_{n-1}^{\omega}d_n^{\omega}=0\). So \(L_{\bullet}^{\omega}\) is a complex in \(\mathrm{Addinf}_k(A^{\op})\).
\item Let \(\omega\) and \(\omega'\) be two choices of the orientations. On the summand of \(a\) let \(u_{\omega,\omega'}\) be the multiplication by \(1\) if \(\omega_a=\omega'_a\), and by \(-1\) otherwise. Then \(u_{\omega,\omega'}\colon L_{\bullet}^{\omega}\to L_{\bullet}^{\omega'}\) is an isomorphism of complexes, and \(u_{\omega',\omega''}u_{\omega,\omega'}=u_{\omega,\omega''}\). So up to a well-determined isomorphism the complex depends only on~\(A\).
\item Suppose that isomorphic objects of \(A\) are equal, but that objects may have automorphisms different from the identity. To define \(d_n^{\omega}\) one has to choose one monomorphism \(b\to a\) for each subobject of codimension one of each object~\(a\). A subobject \(\gamma\) of codimension two is contained in exactly two subobjects of codimension one, and so the choice gives two monomorphisms \(c\to b\to a\) and \(c\to b'\to a\) that represent~\(\gamma\). If they are always equal, then \(d_{n-1}^{\omega}d_n^{\omega}=0\). Such a choice is not always possible. An example is the category of the ordered sets \(J_0,\dots,J_4\) of Counterexample~\ref{ce:vi5-no-pinning}, whose morphisms are the isomorphisms of \(J_k\) onto subsets \((J_n)_{\le\xi}\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-6, scans~15--19; see also \cite[cote~109, scan~27]{GrothCote109}.}

\begin{proof}
(a) Let \(a\in A_n\). Then \(d_{n-1}^{\omega}d_n^{\omega}|_a\) is the sum of the terms \(\varepsilon_{\partial'}^{\omega}\varepsilon_{\partial}^{\omega}(\partial\partial')^{\op}\) over the pairs of boundary maps \(c\xrightarrow{\partial'}b\xrightarrow{\partial}a\). Let \(w\colon c\to a\) be a monomorphism with \(\dim(c)=n-2\). The boundary of \(|i(a)|\) is a sphere of dimension \(n-1\) with a regular cell decomposition. So the cell \(|i(c)|\) lies in the boundary of exactly two cells of dimension \(n-1\). Hence there are exactly two factorizations \(w=\partial_1\partial_1'=\partial_2\partial_2'\) as above. The two orientations of \(|i(c)|\) that are induced from \(\omega_a\) through these two cells are opposite, that is,
\(\varepsilon_{\partial_1}^{\omega}\varepsilon_{\partial_1'}^{\omega}+\varepsilon_{\partial_2}^{\omega}\varepsilon_{\partial_2'}^{\omega}=0\). So the terms that belong to \(w\) cancel.

(b) If one reverses \(\omega_a\) or \(\omega_b\), the sign \(\varepsilon_{\partial}^{\omega}\) of a boundary map \(\partial\colon b\to a\) changes. So \(u_{\omega,\omega'}\) commutes with the differentials. The rest is clear.

(c) Use the chosen maps to transport the orientations. Equal composites give opposite signs as in~(a). Conversely, over a nonzero ring two distinct composites give distinct basis vectors with coefficients \(\pm1\). Thus over such a ring the two terms cancel if and only if \(\partial_1\partial_1'\) and \(\partial_2\partial_2'\) are equal as morphisms, and not only as subobjects. The proof of Counterexample~\ref{ce:vi5-no-pinning} uses the identifications only for faces of codimension~\(1\), and only the equality of the two composites for a face of codimension~\(2\).
\end{proof}

\begin{remark}[Strict inclusions]\label{rem:vi4-ab-strict-inclusions}
Grothendieck expects the delicate condition in~(c) to be hard to arrange (scan~17). On scan~19 he proposes a way to satisfy it. He takes a full subcategory \(A\) of \((\mathrm{Ord})\) as on scan~132 of cote~134-5. With an ordered set \(a\) it contains the subsets \(a_{/x}=\{y\in a\mid y\le x\}\), and the boundary maps are to be the inclusions of these subsets. They satisfy the condition. But then isomorphic objects of \(A\) are not equal, for example the two end points of the segment~\(I\), and \(L_n\) is the sum over all objects of dimension~\(n\). Here \(I\) denotes the face poset of a segment, with two incomparable vertices below its edge \cite[p.~318, scan~132]{GrothCote134-5}. The faces used in this construction are principal ideals, even though the full subcategory of ordered sets has other monomorphisms. For a nonzero ring this complex can fail to be an integrator. Let \(A\) consist of disjoint copies of the powers \(I^m\), \(m\ge0\), and of their subsets \((I^m)_{/x}\). Each object has a unique map to \(I^0\), so the generators of \(L_\bullet(I^0)\) from the \(m\)-th copy are precisely its faces. Their differentials stay in that copy. The boundary of each edge identifies its two vertices in \(H_0\), and the edge graph of each cube is connected. Thus \(H_0(L_\bullet(I^0))=\bigoplus_{m\ge0}k\), whereas a resolution would give just \(k\).

If one keeps only one object of each isomorphism class, the subsets \(a_{/x}\) have to be identified with these objects. The condition in~(c) is then that of a pinning, which he studies in cote~104 (Definition~\ref{def:vi5-pinned-datum}). For regular polytopes there are such identifications (Theorem~\ref{thm:vi5-coxeter-pinning}).
\end{remark}

On scans~15 and~18 of cote~134-6 Grothendieck says that \(L_{\bullet}\) is an abelianizator for \(\Delta\), \(\square\) and \(\bigcirc\) and for their finite products. On scans~19--20 he asks when the cellular complex computes homology. This holds when all arrows are monomorphisms and also for \(\Delta\). Over a nonzero ring the ordinary cubes \(\square\) and the hemispheres \(\bigcirc\) with degeneracies require a correction.

\begin{theorem}\label{thm:vi4-ab-cellular-integrator}
Let \(A\) satisfy \textup{(C1)} and \textup{(C2)}, and let \(L_{\bullet}\) be the complex~\eqref{eq:vi4-ab-stokes-diff}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that all arrows of \(A\) are monomorphisms. Then \(L_{\bullet}(x)\) is the complex of the cellular chains of the ball \(|i(x)|\) for every object \(x\), and \(L_{\bullet}\) is a quasi-special integrator. It is special if all \(A_n\) are finite. This applies to \(\Delta_{\mathrm{inj}}\), \(\square_{\mathrm{inj}}\) and \(\bigcirc_{\mathrm{inj}}\), the simplices, cubes and hemispheres without degeneracies, and to finite products of categories of this kind.
\item For \(\Delta\) the complex \(L_{\bullet}\) is the usual complex of simplicial chains. It is a special integrator.
\item For the cubes \(\square\) and the hemispheres \(\bigcirc\), with degeneracies, \(L_{\bullet}\) is an integrator only for the zero ring. Indeed at the final object \(e\) we have \(L_n(e)=k\) for all \(n\ge0\) and the differentials are zero, so \(H_n(L_{\bullet}(e))=k\) for all~\(n\).
\item For \(1\le j\le n\) let \(\pi_j\) be the endomorphism \((\delta_{j,0}\sigma_j)^{\op}\) of \(I^n\) in \(\mathrm{Add}_k(\square^{\op})\). The \(\pi_j\) are idempotent and commute with each other. The idempotent elements \(e_n=\prod_{j=1}^n(1-\pi_j)\) satisfy \(d_ne_n=e_{n-1}d_n\). So their images form a direct summand \(N_{\bullet}^{\square}\) of the complex \(L_{\bullet}\), whose components are ultra-projective. The complex \(N_{\bullet}^{\square}(I^m)\) is that of the cellular chains of the cube \([0,1]^m\), and \(N_{\bullet}^{\square}\) is an integrator for~\(\square\). For \(\bigcirc\) one obtains an integrator \(N_{\bullet}^{\bigcirc}\) in the same way with \(e_n=1-(\partial_0\sigma)^{\op}\) for \(n\ge1\).
\item The category \(\PSh_{\mathrm{ab}}(\bigcirc)\) is equivalent to \(\Ch_{\ge0}(\Ab)\), by the functor \(X\mapsto N_{\bullet}(X)\) with \(N_0(X)=X_0\), \(N_n(X)=\Ker(s\colon X_n\to X_{n-1})\) for \(n>0\) and differential~\(t\). For the hemispheres without degeneracies this is not true.
\item The category \(\PSh_{\mathrm{ab}}(\square)\) is not equivalent to \(\Ch_{\ge0}(\Ab)\). It is equivalent to the category of the augmented semi-simplicial abelian groups, that is, of the abelian presheaves on the category \(\Delta_{\mathrm{inj},+}\) of the ordered sets \(\{1,\dots,m\}\), \(m\ge0\), with the strictly increasing maps as arrows. It is not equivalent to \(\PSh_{\mathrm{ab}}(\Delta_{\mathrm{inj}})\). For the cubes with the connections \((u,v)\mapsto\max(u,v)\) on adjacent coordinates one has \(\PSh_{\mathrm{ab}}(\square_c)\simeq\Ch_{\ge0}(\Ab)\).
\end{enumerate}
\end{theorem}

\sourcecredit{Answers the questions on cote~134-5, scans~22--23, and cote~134-6, scans~5, 15, 18 and~20; see also \cite[cote~109, scans~13--14]{GrothCote109}. On scan~5, and before on \cite[scan~23]{GrothCote134-5}, he says that \(\PSh_{\mathrm{ab}}(A)\) is equivalent to \(\Ch_{\ge0}(\Ab)\) for the cubes and for the hemispheres. For the hemispheres this is the theorem of Bourn \cite[Theorem~3.3]{Bourn1990}; see also \cite{Hubert2025}. For ordinary cubes compare Husainov's splitting and resolution over \(\Z\) \cite[Lemma~3.2, Proposition~3 and Theorem~1, arXiv:1801.03324v3]{Husainov2019Cubes}, cited by Hubert in \cite[Proposition~5.4.28]{Hubert2025}. For the equivalence in~(f) see \cite[Examples~3.3 and~7.3, arXiv:1402.7151v5]{LackStreet2015}. Their \(\Delta_{\mathrm{inj}}\) includes the empty ordinal. Thus in comparing \cite[\S5.3.1 and Theorem~5.4.26]{Hubert2025} one must adjoin that ordinal to \(\Delta'\). The rank calculation below, due here to Claude Opus~5.6 (max), detects the difference. The argument for homological testing in Chapter~\ref{ch:vi4-linearization} does not use this equivalence. For the max connections see \cite[Theorem, p.~2]{BrownHiggins2002}. The hemispheres do not form a weak test category (Theorem~\ref{thm:vi4-hemispheres}).}

\begin{proof}
(a) The module \(L_n(x)\) is free on the set of the arrows \(a\to x\) with \(\dim(a)=n\). These arrows are monomorphisms, so they correspond to the cells of dimension \(n\) of the ball \(|i(x)|\), and the differential~\eqref{eq:vi4-ab-stokes-diff} is that of the cellular chains. A ball is contractible. So \(L_{\bullet}\to k_{A^{\op}}\) is a resolution. For a product of two categories one uses the K\"unneth formula.

(b) The complex \(L_{\bullet}([m])\) is that of the simplicial chains of the simplex \(\Delta^m\). The operator \((i_0\le\cdots\le i_n)\mapsto(0\le i_0\le\cdots\le i_n)\) is a contracting homotopy.

(c) For every \(n\) there is exactly one arrow \(p_n\colon I^n\to e\), so \(L_n(e)=k\). The two faces of \(I^n\) in the \(j\)-th direction have opposite signs in \(d_n\), and both send \(p_n\) to \(p_{n-1}\). So \(d_n(e)=0\). For the hemispheres the two faces likewise have the same composite with the unique map to the point. In either case the positive homology obstructs a resolution for \(k\ne0\). For \(k=0\) the entire augmented complex is zero.

(d) The arrow \(q_j=\delta_{j,0}\sigma_j\colon I^n\to I^n\) replaces the \(j\)-th coordinate by \(0\) and does not change the others. So the \(q_j\) are idempotent and commute with each other, and the same is true of the \(\pi_j=q_j^{\op}\). The arrow \(\delta_{i,\varepsilon}\colon I^{n-1}\to I^n\) inserts \(\varepsilon\) as the \(i\)-th coordinate. So \(q_i\delta_{i,1}=\delta_{i,0}=q_i\delta_{i,0}\), and hence \((1-q_i)(\delta_{i,1}-\delta_{i,0})=\delta_{i,1}-\delta_{i,0}\). For \(j\ne i\) we have \((1-q_j)\delta_{i,\varepsilon}=\delta_{i,\varepsilon}(1-q_{j'})\) with \(j'=j\) if \(j<i\) and \(j'=j-1\) if \(j>i\). Therefore
\[
  \prod_{j=1}^n(1-q_j)\,(\delta_{i,1}-\delta_{i,0})=(\delta_{i,1}-\delta_{i,0})\prod_{r=1}^{n-1}(1-q_r).
\]
The sum over \(i\) with the signs of \(d_n\) gives \(d_ne_n=e_{n-1}d_n\) in \(\mathrm{Add}_k(\square^{\op})\).

Let \(u\colon I^n\to I^m\) be an arrow of \(\square\). If \(u\) does not depend on the \(j\)-th coordinate, then \(uq_j=u\) and \(e_n(u)=0\). If \(u\) depends on all coordinates, it is a monomorphism, that is, a face of dimension \(n\) of the cube, and \(e_n(u)\) is the sum of \(u\) and of a combination of arrows that do not depend on all coordinates. So the elements \(e_n(u)\) for the faces \(u\) form a basis of \(N_n^{\square}(I^m)\). Modulo the degenerate arrows the differential is that of the cellular chains of the cube, which is contractible. So \(N_{\bullet}^{\square}\) is an integrator. For the hemispheres one has \((\partial_1-\partial_0)^{\op}(\partial_0\sigma)^{\op}=0\), and the argument is the same.

(e) An object of \(\PSh_{\mathrm{ab}}(\bigcirc)\) consists of abelian groups \(X_n\), \(n\ge0\), and homomorphisms \(s\), \(t\) and \(i\) with the relations of Theorem~\ref{thm:vi2-abelian-groups-in-n-cat}. The proof of part~(b) of that theorem does not use that the groups vanish from some degree on. It shows that \(X\mapsto N_{\bullet}(X)\) is an equivalence. By part~(a) of that theorem these presheaves are also the abelian groups among the strict \(\omega\)-categories.

We shall use the following observation here and in~(f). Suppose the projective generators of finite type are indexed by the nonnegative integers, have endomorphism ring \(\Z\) and have no maps other than zero in one strictly triangular half of the index pairs. A projective of finite type is a retract of a finite sum of these generators. Write the corresponding idempotent as \(p\) and its block diagonal as \(q\), grouping equal indices. Then \(q^2=q\), and \(v=pq+(1-p)(1-q)\) has identity diagonal, hence is invertible by triangularity. Since \(pv=vq\), their images are isomorphic. Each diagonal block splits over \(\Z\) into copies of the corresponding generator, since summands of finite free abelian groups are free. Thus these generators exhaust the indecomposable projectives of finite type.

In the case of complexes, evaluation in degree \(n>0\) is represented by the disk with identity differential in degrees \(n,n-1\), and evaluation in degree zero by \(\Z[0]\). The observation applies, so an indecomposable projective object of finite type in \(\Ch_{\ge0}(\Ab)\) is isomorphic to \(\Z\) in degree~\(0\) or to the complex \(\Z\xrightarrow{\id}\Z\) in two successive degrees. The homomorphisms between two of these objects form a group of rank at most~\(1\). In \(\PSh_{\mathrm{ab}}(\bigcirc_{\mathrm{inj}})\) there are two arrows from each hemisphere to the next one, and so the homomorphisms between the presheaves \(\Z[h_a]\) that belong to them form a group of rank~\(2\). So the two categories are not equivalent.

(f) In the category \(\mathrm{Kar}(\mathrm{Add}_{\Z}(\square))\) we have \(I^1=e\oplus J\), where \(J\) is the image of the idempotent \(1-\delta_0\sigma\). Put \(\partial=\delta_1-\delta_0\colon e\to J\). Since \(I^n\) is the \(n\)-th tensor power of \(I^1\), it is the sum of the objects \(J^{\otimes|S|}\) over the subsets \(S\) of \(\{1,\dots,n\}\). The object \(J^{\otimes n}\) is the image of \(\varepsilon_n=\prod_j(1-q_j)\).

The homomorphisms \(J^{\otimes m}\to J^{\otimes n}\) are the elements \(\varepsilon_nu\varepsilon_m\), where \(u\) is a linear combination of arrows \(I^m\to I^n\). Each coordinate of such an arrow is constant or a coordinate of \(I^m\), and every coordinate of \(I^m\) occurs at most once, and in the same order. If a coordinate of \(u\) is constantly \(0\), then \(\varepsilon_nu=0\). If \(u\) does not depend on all coordinates of \(I^m\), then \(u\varepsilon_m=0\). There remains one arrow \(u\) for each strictly increasing map \(\{1,\dots,m\}\to\{1,\dots,n\}\); the coordinates outside of the image are constantly~\(1\). For these arrows \(\varepsilon_nu\varepsilon_m\) is the sum of \(u\) and of a combination of arrows with a coordinate that is constantly \(0\), so they are linearly independent. The homomorphism \(\varepsilon_nu\varepsilon_m\) is the tensor product of the identity of \(J\), for the elements of the image, and of \(\partial\), for the others. So the composition is that of maps, and the objects \(J^{\otimes m}\) form a category that is isomorphic to \(\mathrm{Add}_{\Z}(\Delta_{\mathrm{inj},+})\) after adding finite sums. By Proposition~\ref{prop:vi4-ab-pseudo-topoi}(b) the abelian presheaves are the same.

By the triangular argument in~(e), the objects \(J^{\otimes m}\), \(m\ge0\), are the indecomposable projective objects of finite type, and the homomorphisms \(J^{\otimes m}\to J^{\otimes(m+1)}\) form a group of rank \(m+1\). For \(m\ge1\) this is at least \(2\), so the category is not equivalent to \(\Ch_{\ge0}(\Ab)\). For \(m=0\) it is \(1\). In \(\PSh_{\mathrm{ab}}(\Delta_{\mathrm{inj}})\) the homomorphisms between two different indecomposable projective objects of finite type form a group of rank \(0\) or \(\binom{n+1}{m+1}\ge2\). So these two categories are not equivalent either.
\end{proof}

\begin{remark}\label{rem:vi4-ab-divided-powers}
Which extra structure on the abelianization remembers the space? In \S94 of \emph{Pursuing Stacks} the diagonal in (27) is a map \(L\to L\otimes^{\mathbf L}L\). On pp.~340--342 Grothendieck recalls his attempt to go further, by giving integral cochains a de~Rham model with \emph{two} gradings \cite[scans~21--24]{GrothCote134-6}. He also considers a dual coalgebra and, in the presence of a fundamental group, its action on the universal cover. For the algebra there is an answer. Over \(\Z\) it determines the weak homotopy type of a nilpotent space whose integral homology is finitely generated in every degree \cite[Theorem~B(1)]{DividedPowers2026}. This includes the simply connected case with the finiteness hypothesis in his question on scan~12 of cote~136. Here nilpotence means that at each base point the fundamental group is nilpotent and acts nilpotently on the higher homotopy groups.

Grothendieck recalls a public lecture at the IH\'ES in 1976 and reports its manuscript lost \cite[\S7, scans~48 and~124]{GrothCote119}. A marginal note on the surviving plan also gives 1976 \cite[scan~3]{GrothCote136}. Cartan dates the lecture he heard to 12~December 1975 \cite[p.~269]{Cartan1976}. The plan and the account in the \emph{Esquisse} do not identify the surviving papers with the missing text. Cartan's note added in proof on p.~271 mentions analogous results in a preprint of E.~Y.~Miller.

\emph{The two gradings.} Take the choice of parameters on scans~8--9 of cote~136. For a commutative ring \(k\) put \(S=\Gamma_k(T)\), the divided-power algebra with basis \(T^{[w]}\), \(w\ge0\). On the \(n\)-simplex let \(\Phi_n\) be the module of \(k\)-valued functions on its vertices, \(X_i\) the characteristic functions and \(T=\sum X_i\). Put \(\Psi_n=\Phi_n/kT\) and denote the class of \(X_i\) by \(dX_i\). Use pullback of functions for all simplicial operators. In weight \(w\) the complex of forms has terms
\[
 A_{w,n}^q=\Gamma_k^{w-q}(\Phi_n)\otimes_k\bigwedge^q\Psi_n
 \quad(0\le q\le w),\qquad
 d(X_i^{[a]})=X_i^{[a-1]}dX_i\quad(a>0).
\]
The differential is a derivation with \(d(dX_i)=0\). The bidegree on scan~8 is \((w-q,q)\). Thus \(d\) preserves the weight, and the signs use \(q\). In particular \(dT=0\). For a simplicial set \(X\) take compatible forms on its simplices in each weight and then the sum
\[
 C_w(X)^q=\Hom_{\mathrm{sSet}}(X,A^q_{w,\bullet}),\qquad
 C_{\mathrm{gr}}(X)=\bigoplus_{w\ge0}C_w(X).
\]
For a space use its singular simplicial set. Even for infinite \(X\) one takes the sum \emph{after} forming the sections. This gives a strictly graded-commutative differential algebra over \(S\). Its weight grading and \(S\)-algebra structure will suffice, without specifying the divided powers on its augmentation ideal.

\emph{The cohomology in one weight.} The comparison with ordinary cochains is
\[
 C_w(X)\longrightarrow
 \lim_{(\Delta/X)^{\op}} A_{w,n}
 \longleftarrow C^*(X;k)\,T^{[w]},
\]
where the middle term is a derived limit. The arrows come from evaluation and from \(kT^{[w]}\to A_{w,n}\). On each simplex change basis to \(T,X_1,\ldots,X_n\). Over \(S\) one tensors the \(n\) complexes in which the positive powers \(X_i^{[a]}\) map bijectively to the basis \(X_i^{[a-1]}dX_i\). Only the constants remain. Thus the right arrow is an equivalence. The absence of the coefficient \(a\) in the differential is precisely the reason for using divided powers on p.~340.

For \(q<w\) the simplicial module \(A^q_{w,\bullet}\) is contractible. A simplex \(\sigma\colon[n]\to[1]\) acts on \(\Phi_n\) by multiplying functions by the function \(\sigma\). This gives a simplicial homotopy from zero to the identity. Apply \(\Gamma^{w-q}\) to these linear maps and leave the exterior factor alone. For nonzero \(k\) the zero endpoint stays zero exactly when the divided-power exponent \(w-q\) is positive. This is the \(p\ne0\) of the first calculation on scan~9, with \(p=w-q\). The next sentence has \(p=0\) in the transcription. Already \(A^0_{0,\bullet}=k\) is constant. See also the calculations in \cite[pp.~438--439]{Hua2026OpenProblems}.

Here is why this contraction suffices. Sections of a simplicial module \(M\) on \(X\) are the limit over \((\Delta/X)^{\op}\). Restriction to that category preserves injectives, since its left adjoint takes direct sums over the simplices in each degree and is exact. If \(M\) is acyclic for simplicial homotopy, embed it in an injective \(I\). By Dold--Kan an injective is acyclic too, since every map from \(k\) in chain degree \(j\) extends over the disk with boundary the identity in degrees \(j+1,j\). Hence \(I/M\) is acyclic and \(I\to I/M\) is a trivial Kan fibration. Every map from \(X\) to \(I/M\) lifts, giving vanishing of the first derived functor of sections on \(M\). Iteration with \(I/M\) gives the higher vanishing. In the complex \(A_{w,\bullet}\) the sole term left to consider is the last one, in degree \(w\). Its higher derived sections occur in degrees \(>w\). More explicitly, split off that term as a subcomplex. The sequence is split in each degree and the quotient consists of acyclic terms for sections. The two\hypertarget{via-pair-weight}{} long exact sequences give
\[
 H^i(C_w(X))\simeq H^i(X;k)\quad(i\le w),\qquad
 H^i(C_w(X))=0\quad(i>w).
\]
This gives \(H^q\) in the reindexed formula of scan~10, including in the earlier formula there where the transcription reads \(H^0\).

Cartan proves the integral formula in \cite[\S\S6--7]{Cartan1976}. For the argument above see \cite[Proposition~2.1]{DividedPowers2026}. Both comparison arrows respect products across weights. Writing \([x]_w\) for the copy of \(x\) in weight \(w\), one gets
\[
 [x]_w[y]_v=\binom{w+v}{w}[x\smile y]_{w+v}
\]
by multiplying the two basis elements of \(S\). For fixed cohomological degrees these coefficients generate the unit ideal over \(\Z\). For each prime \(\ell\) take \(w,v\) to be two distinct sufficiently large powers of \(\ell\) and expand \((1+t)^{w+v}\) modulo \(\ell\). The coefficient of \(t^w\) is \(1\) modulo \(\ell\). Hence integral linear combinations recover the cup product. A single weight may lose it. For the generator of \(H^1(\mathbf{RP}^2;\F_2)\) the square in weight \(1+1\) vanishes, while weights \(1+2\) give its nonzero cup square \cite[p.~7]{DividedPowers2026}. Cenkl and Porter construct higher products by acyclic models. Their comparison with cup-\(i\) uses the pairing of the two weights as well \cite[Theorems~1--2 and corollary, pp.~11--12]{CenklPorter1982}.

\emph{Recovering the algebra of cochains.} For each \(i\) we have the part in weights \(\ge i\) of \(H^i(X;k)\otimes_k S\). Grothendieck calls this the \(i\)-th \emph{shadow} of \(H^i(X;k)\). On scans~23--25 of cote~136 he proves full faithfulness for modules. On scan~265 he singles out a vanishing of higher extensions. On scan~273 he records full faithfulness on bounded below derived categories and compatibility with multiplication. For recovery of the complex see \cite[\S9, Theorem~9.2]{IIACompanionThree}. We give the argument for the whole \(E_\infty\)-algebra from \cite[Theorem~A and \S\S3--4]{DividedPowers2026}. The coefficient functor, localization and multiplicative comparison are due to GPT-6 Astra in ChatGPT Pro mode. The fully faithful truncation functor and the application to maps are due to Claude Opus 5.6 at effort max.

Use the derived \(\infty\)-category \(D(\mathcal G)\) of nonnegatively weight-graded \(S\)-modules, with derived tensor product over \(S\). We write \(S(-j)\) for the free module on one generator of weight \(j\). Work with commutative algebra objects in this category. A strict commutative differential graded algebra gives one functorially. Indeed, the projective model structure on complexes is symmetric monoidal, as is seen on the free generators from \(S(-j)\otimes_S S(-h)=S(-j-h)\), and passage to the derived category is lax symmetric monoidal \cite[Theorem~A.7]{NikolausScholze2018}. The functor \(F(K)=K\otimes_k S\) from \(D(k)\) is symmetric monoidal. It preserves limits since they are computed weight by weight. It is fully faithful since its right adjoint takes weight zero.

It also has a left adjoint. For an ordinary graded module \(P\), form \(L(P)\) by imposing the relations
\[
 \overline{T^{[m]}x}=\binom{n+m}{n}\overline{x}
 \qquad(x\in P_n)
\]
on \(\bigoplus_n P_n\). These express exactly the conditions on the coefficients of a graded map to \(M\otimes_k S\). To see that \(L\) is exact, localize the underlying groups at any prime \(\ell\). For \(N=\ell^r-1\) every \(\binom Nn\), \(0\le n\le N\), is a unit there, since modulo \(\ell\) it is \((-1)^n\). This is the choice of weights in the binomial lemma, compare \cite[\S73, pp.~414--415]{Hua2026OpenProblems}. Move \(x\) to \(P_N\) by
\[
 u_{n,N}(x)=\binom Nn^{-1} T^{[N-n]}x .
\]
For \(R=\ell^{r+1}-1\), the identity
\(\binom RN\binom Nn=\binom Rn\binom{R-n}{N-n}\)
gives \(u_{N,R}u_{n,N}=u_{n,R}\). And for \(N\ge n+m\),
\[
 u_{n+m,N}(T^{[m]}x)=\binom{n+m}{n}u_{n,N}(x),
\]
by the same identity with top index \(N\) and middle index \(n+m\). Thus these maps give an inverse to the map from the filtered colimit of the \(P_N\) to \(L(P)\). This proves exactness and vanishing on modules of bounded weight at every prime, hence integrally. Both functors in \(L\dashv F\) are exact, so the adjunction holds on complexes without a boundedness hypothesis. But applying \(L\) to multiplication would lose information. The natural map from \(L(P\otimes_S P')\) to \(L(P)\otimes_k L(P')\) comes from the two adjunction units. On two free generators of weight one it is multiplication by \(2\).

Instead let \(\mathcal B\) be the localizing subcategory generated by \(k(-j)\), the copies of \(k\) in one weight with trivial positive-weight action. It contains every complex of bounded weight by filtration in the weights, since \(k\) generates \(D(k)\). It is a tensor ideal. Indeed the \(S(-h)\) generate \(D(\mathcal G)\) by evaluation in each weight, and tensoring \(k(-j)\) with \(S(-h)\) just adds \(h\) to its weight. The quotient \(Q\) is therefore symmetric monoidal \cite[Example~2.2.1.7 and Proposition~2.2.1.9]{LurieHA}. Each \(F(K)\) is local, since \(L\) kills the generators of \(\mathcal B\) and preserves colimits. Hence \(QF\) is still fully faithful, also on commutative algebras. In particular removing any bounded initial set of weights from \(S(-j)\) leaves all derived maps to \(F(M)\) unchanged. The resulting derived Hom is \(M\) in degree zero for a module \(M\), giving the boxed vanishing on scan~265.

The closure under extensions matters here \cite[Remark~3.5]{DividedPowers2026}. On scan~26 Grothendieck proposes that each element be killed by all sufficiently high divided powers of \(T\). Over \(\Z\) let \(I=S_{>0}\). Both \(I/I^2\) and \(S/I\) are killed by \(I\). In their extension \(S/I^2\), however, \(T^{[\ell^r]}\cdot1\ne0\) for every \(r>0\). All products of two positive weights summing to \(\ell^r\) have coefficient divisible by \(\ell\). The condition on individual elements thus fails to describe the subcategory used for the quotient.

Now take the comparison over all weights in commutative algebras. Limits are computed on the underlying objects \cite[Corollary~3.2.2.5]{LurieHA}. The limit of the constant diagram \(k\) over the opposite simplex category of \(X\) is the cochain algebra, since the nerve has type \(X\). We obtain a natural map
\[
 C_{\mathrm{gr}}(X)\longrightarrow F(C^*(X;k)).
\]
Its cofiber has \(i\)-th cohomology supported in weights \(0\le w<i\). Thus it belongs to \(\mathcal B\), even for an infinite-dimensional \(X\). Indeed it has no cohomology in degrees \(\le0\), and is the colimit of its upper truncations, each a finite extension of shifts of modules of bounded weight. Consequently \(QC_{\mathrm{gr}}(X)\simeq QF(C^*(X;k))\). To read off the algebra, take the local representative and then weight zero. Taking weight zero before localization would give only \(H^0(X;k)\).

\emph{Which maps are recovered?} The preceding argument also computes maps before localization. In \(D(\mathcal G)\) take the full subcategory of \(P\) such that \(H^i(P_w)=0\) for \(i>w\). It is generated under colimits and extensions by \(S(-j)[-j]\), where the square brackets put the generator in cohomological degree \(j\). Indeed, form the \(t\)-structure generated by this set \cite[Proposition~1.4.4.11]{LurieHA}. In its truncation triangle the first term satisfies the stated bounds. The last has no cohomology in degrees \(\le j\) in weight \(j\), by orthogonality to the generators and their suspensions. This proves the assertion and identifies the right adjoint \(\delta\) to the inclusion with truncation to degrees \(\le w\) in each weight \(w\). The subcategory contains the unit and is closed under tensor products, since tensoring two generators adds their indices. Thus \(\delta\) is lax symmetric monoidal and the adjunction applies to commutative algebras \cite[Corollary~7.3.2.7]{LurieHA}.

In particular \(C_{\mathrm{gr}}(X)\simeq\delta F(C^*(X;k))\). Maps from \(C_{\mathrm{gr}}(Y)\) to this algebra are maps to \(F(C^*(X;k))\) by the adjunction. Since the latter is local, one can compute them after applying \(Q\). Full faithfulness of \(QF\) now identifies the mapping space with the space of \(E_\infty\)-algebra maps from \(C^*(Y;k)\) to \(C^*(X;k)\).

For \(k=\Z\) these are precisely the derived maps between the cochains in Mandell's theorem. For clarity, he uses a cofibrant \(E_\infty\)-operad in complexes \cite[p.~217]{Mandell2006}. It maps to the chains of the Barratt--Eccles operad by lifting against the surjective quasi-isomorphism to the commutative operad. It is admissible and its terms are cofibrant over the symmetric group rings, by the free cell presentation up to retract. Hinich's rectification theorem therefore applies \cite[\S\S2.3--2.4 and Theorem~4.1.1]{Hinich2015}. Under this equivalence the normalized cochains map to the limit of their values on simplices by an equivalence on underlying complexes. On each simplex the unit is an equivalence, identifying this limit with the one above \cite[Lemma~5.1]{DividedPowers2026}.

By \cite[Theorem~0.1]{Mandell2006}, for \(Y\) nilpotent of finite type and \(X\) arbitrary, the map from \([X,Y]\) to the components of this mapping space admits a natural retraction. If \(X\) is also of finite type the resulting map of spaces induces on cohomology the original algebra map. Thus for an algebra equivalence between the cochains of two nilpotent spaces of finite type we obtain a cohomology equivalence of spaces. Its mapping cone has zero reduced integral homology. Indeed, the reduced groups are finitely generated, and the universal coefficient sequences kill both their duals and their \(\operatorname{Ext}^1\) into \(\Z\). Apply Dror's theorem \cite[\S4.3]{Dror1971} on each component, since the isomorphism on \(H_0\) comes from a bijection of components. In the other direction a weak equivalence induces a quasi-isomorphism of the strict weight-graded algebras by the calculation in one weight. This proves the equivalence of the two tests for objects, allowing zigzags of quasi-isomorphisms.

For \(X=S^2,\ Y=S^3\) the set \([X,Y]\) is a singleton. Mandell's space representing the algebra maps out of the cochains of \(Y\) is
\[
 Y\times^h_{\widehat Y}\operatorname{Map}(S^1,\widehat Y),
\]
where the hat denotes finite completion and the second arrow to \(\widehat Y\) evaluates a loop. The projection to \(Y\) has the constant loops as a section. For \(Y=S^3\) its fiber \(\Omega\widehat Y\) is simply connected, and the second homotopy group of the pullback is \(\pi_3\widehat Y=\widehat{\Z}\). Thus there are uncountably many algebra maps up to homotopy \cite[Theorem~0.2 and pp.~215--216]{Mandell2006}. This concerns commutative algebra objects in \(D(\mathcal G)\). It leaves open whether every map in the localization of Grothendieck's \emph{virtual} complexes, retaining the divided powers, comes from a map of spaces. Faithfulness there follows by passage to the larger category.

\emph{A virtual complex with no realizing space.} The equivalence asked for on scan~13 of cote~136 already fails on objects \cite[Theorem~B(3) and \S5.2]{DividedPowers2026}. For \(n\ge2\) take the cohomology algebra of the weighted forms on \(S^n\) with zero differential. With \(E=\Z\oplus\Z e\), \(|e|=n,\ e^2=0\), it is
\[
 V=S\oplus\bigoplus_{w\ge n}\Z e\,T^{[w]}
 \ \subset\ E\otimes_{\Z}S .
\]
In each degree \(q\) its cohomology is a \(q\)-th shadow. The groups before taking shadows are \(\Z\) in degrees \(0,n\) and zero elsewhere, as required for connectivity and finiteness. For even \(n\), positive-weight \(s\in S\) and \(y\) in the second summand, take
\(\gamma_m(s+y)=\gamma_m(s)+\gamma_{m-1}(s)y\) for \(m\ge1\). This lies in \(V\) and satisfies the identities since over \(\Q\) it equals \((s+y)^m/m!\) and \(V\) is torsion free. For odd \(n\) the even part is just \(S\).

The quotient \(Q\) identifies the inclusion with an equivalence since only the weights \(<n\) of the second summand are missing. A realizing space would therefore have integral cochains equivalent to \(E\) as an \(E_\infty\)-algebra. Tensor with \(\F_2\) in the derived sense. This commutes with the cochain limit since \(\F_2\) is perfect over \(\Z\), and \(E\) is free over \(\Z\). On the resulting strict algebra the operation \(\operatorname{Sq}^0\) kills \(e\). Indeed it uses the positive resolution degree \(n\) on a class of degree \(n\), whereas the action here factors through the commutative operad in degree zero. On the cohomology of a space \(\operatorname{Sq}^0\) is the identity \cite[Definitions~2.2, p.~161, and Proposition~8.1, p.~200]{May1970}. Thus the actual weighted forms of the sphere cannot be replaced by their cohomology with zero differential. This gives an integral example of the distinction recalled on p.~340 in the rational setting. It makes no claim of nonformality for a rational sphere.

The other direction of Grothendieck's recollection, base extension for models by simplicial schemes, leads to Chapter~\ref{ch:vi4-schematization}. For the loss of information under linearization alone see Chapter~\ref{ch:vi4-linearization}.
\end{remark}

\subsection*{Which shapes have a theorem of Dold and Kan?}

At the beginning of the chapter on abelianization (cote~134-6, section~92) Grothendieck lists the points in which one should find out whether an arbitrary test category can serve in place of \(\Delta\). Among them are the derived category of the presheaves with values in a category~\(M\)~(c), and boundary operations or relations of the type of Dold and Puppe~(e). For modules over a ring the derived categories are the same, by Theorem~\ref{thm:vi4-lin-test}. The theorem of Dold and Kan says more: the abelian category \(\PSh_k(\Delta)\) itself is equivalent to the category of complexes in degrees \(\ge0\). We have seen that this holds for \(\bigcirc\), which is not a weak test category, and that it fails for \(\square\), which is a test category. So it has nothing to do with test categories.

What it depends on is now well understood. Pirashvili found that the functors from the category of finite pointed sets to abelian groups are the same as the functors from the category of finite sets and surjections to abelian groups \cite{Pirashvili2000}. S\l omi\'nska \cite{Slominska2004} and Lack and Street \cite{LackStreet2015,LackStreet2020} gave general conditions on a category \(A\) under which the functors from \(A\) to an additive category are the same as the functors on a smaller category that preserve zero morphisms. The theorem of Lack and Street contains those of Dold and Kan and of Pirashvili, the theorem on cubes, and theorems of representation theory on injective partial maps. Walde showed that the same equivalences hold for diagrams with values in additive \(\infty\)-categories \cite{Walde2022}. Warg constructs a normalized category for every linear category on which the simplicial operators that preserve the maximum act in a suitable way, and obtains a theorem of Dold--Kan type for all crossed simplicial groups \cite{Warg2026}. Li gives combinatorial criteria for generalized Reedy categories \cite{Li2026Normalization,Li2026Standard}.

\section{Sheaves, cosheaves, and their pairings}\label{sec:vi4-ab-pairings}

A presheaf and a covariant functor on \(A\) can be paired, as we have seen. On scans~67--125 of cote~134-6 and scans~66--71 of cote~134-8 Grothendieck studies such pairings for sheaves and cosheaves with values in an abelian category~\(\mathcal{M}\), and he asks under which conditions the derived functors exist. There are four of them, \(R\Hom_k\) and \(\overset{L}{*}_k\) with values in \(\mathcal{M}\), and \(R\uHom_k\) and \(\overset{L}{\circledast}_k\) with values in the presheaves. The working notes of cotes~113 and~115 on the same subject are treated in Chapter~\ref{ch:vi5-presheaf-duality}.

\subsection*{Pseudo-topoi and algebraic abelian topoi}

He calls a category \(\mathcal{A}\) a \emph{pseudo-topos} (scans~67--68 of cote~134-6) if it has small direct limits and a small full subcategory \(\mathcal{C}\) with the following property. A monomorphism \(X\to Y\) for which all maps \(\Hom(Z,X)\to\Hom(Z,Y)\), \(Z\in\mathcal{C}\), are bijective is an isomorphism. All topoi are pseudo-topoi. An \emph{abelian topos} is an abelian category with small direct limits, exact filtered direct limits and a generator, for instance the category of abelian groups. All abelian topoi are pseudo-topoi, too. By \cite[Exp.~I, Corollaire~8.12.7]{SGA4} a pseudo-topos also has small inverse limits, and every functor \(\mathcal{A}^{\op}\to\Set\) that takes small direct limits to inverse limits is representable. (On scan~69 he says that the functor that forgets an algebraic structure commutes with direct limits. This should be: with inverse limits, see \cite[Exp.~I, Proposition~5.8.3]{SGA4}.)

Let \(\mathcal{M}\) be a complete and cocomplete category. We write \(\uHom_!(\PSh(A),\mathcal{M})\) for the category of the functors that commute with small direct limits, the \emph{cosheaves} with values in~\(\mathcal{M}\), and \(\uHom^!(\PSh(A)^{\op},\mathcal{M})\) for the category of the functors that take small direct limits of \(\PSh(A)\) to inverse limits, the \emph{sheaves}. For a small \(k\)-additive category \(P\) let
\[
  P^{\&}=\uHom_{k\text{-}\mathrm{add}}(P^{\op},\Mod_k),\qquad P^{\&}_{\mathcal{M}}=\uHom_{k\text{-}\mathrm{add}}(P^{\op},\mathcal{M}),
\]
where \(\mathcal{M}\) is a complete and cocomplete \(k\)-additive category. He calls \(P^{\&}\) the \emph{algebraic abelian topos} of~\(P\).

\begin{proposition}\label{prop:vi4-ab-pseudo-topoi}
Let \(A\) be a small category, \(P\) a small \(k\)-additive category, and let \(\mathcal{M}\) and \(\mathcal{N}\) be complete and cocomplete \(k\)-additive categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item By restriction to the representable presheaves one obtains equivalences
\[
  \uHom^!\bigl(\PSh(A)^{\op},\mathcal{M}\bigr)\simeq\Fun(A^{\op},\mathcal{M})\simeq\uHom_!\bigl(\PSh(A^{\op}),\mathcal{M}\bigr).
\]
So the sheaves on \(\PSh(A)\) are the cosheaves on \(\PSh(A^{\op})\). Similarly \(T\mapsto T(k)\) gives equivalences \(\uHom_!(\Mod_k,\mathcal{M})\simeq\mathcal{M}\) and \(\uHom^!((\Mod_k)^{\op},\mathcal{N})\simeq\mathcal{N}\). The sheaf that belongs to \(L\in\mathcal{N}\) is \(M\mapsto\Hom_k(M,L)\).
\item If \(P=\mathrm{Add}_k(A)\), then \(P^{\&}\simeq\PSh_k(A)\) and \(P^{\&}_{\mathcal{M}}\simeq\Fun(A^{\op},\mathcal{M})=\PSh_{\mathcal{M}}(A)\). For every \(P\) one has \(P^{\&}\simeq\mathrm{Kar}(P)^{\&}\) and \(\mathrm{UlProj}(P^{\&})\simeq\mathrm{Kar}(P)\).
\item There are \(k\)-bilinear pairings
\begin{align*}
  *_k&\colon P^{\&}_{\mathcal{N}}\times(P^{\op})^{\&}\longrightarrow\mathcal{N}, & F*_kL'&=\int^{x\in P}F(x)\otimes_kL'(x),\\
  \Hom_k&\colon(P^{\&})^{\op}\times P^{\&}_{\mathcal{M}}\longrightarrow\mathcal{M}, & \Hom_k(L,F)&=\int_{x\in P}\Hom_k(L(x),F(x)).
\end{align*}
The first one commutes with direct limits in each variable. The second one takes direct limits in \(L\) and inverse limits in \(F\) to inverse limits. If one passes from \(\mathcal{M}\) to \(\mathcal{M}^{\op}\), the second one becomes the first one. For \(L\in P^{\&}_{\mathcal{M}}\), \(N'\in(P^{\op})^{\&}\) and \(M\in\mathcal{M}\) one has
\begin{equation}\label{eq:vi4-ab-star-hom-adj}
  \Hom_{\mathcal{M}}\bigl(L*_kN',M\bigr)\cong\Hom_{P^{\&}_{\mathcal{M}}}\bigl(L,\Hom_k(N',M)\bigr).
\end{equation}
\item For \(P=\mathrm{Add}_k(A)\) there are also pairings with values in presheaves,
\begin{align*}
  \circledast_k&\colon\PSh_{\mathcal{N}}(A)\times\PSh_k(A^{\op})\to\PSh_{\mathcal{N}}(A), & (F\circledast_kL')(a)&=F|_{a\backslash A}*_kL'|_{a\backslash A},\\
  \uHom_k&\colon\PSh_k(A)^{\op}\times\PSh_{\mathcal{M}}(A)\to\PSh_{\mathcal{M}}(A), & \uHom_k(L,F)(a)&=\Hom_k(L|_{A/a},F|_{A/a}).
\end{align*}
One has \(\uHom_k(L,F)(a)=\Hom_k(L\otimes_kk[h_a],F)\), \(\Gamma_A(\uHom_k(L,F))\cong\Hom_k(L,F)\) and \(p_{A!}(F\circledast_kL')\cong F*_kL'\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-6, scans~67--91 and~105--111; see also \cite[cote~109, scans~30--32]{GrothCote109}.}

\begin{proof}
(a) Every presheaf \(F\) is the direct limit of the presheaves \(h_a\) over the category \(A/F\). So a sheaf \(S\) is determined by the functor \(a\mapsto S(h_a)\), and every functor \(G\colon A^{\op}\to\mathcal{M}\) extends to the sheaf \(F\mapsto\lim_{(a,x)\in(A/F)^{\op}}G(a)\). This is the first equivalence. The second one is the same statement for \(A^{\op}\) and \(\mathcal{M}^{\op}\). Every \(k\)-module is a direct limit of modules isomorphic to~\(k\), which gives the statements on \(\Mod_k\). Here \(\Hom_k(M,L)\) is the object of \(\mathcal{N}\) with \(\Hom_{\mathcal{N}}(X,\Hom_k(M,L))=\Hom_k(M,\Hom_{\mathcal{N}}(X,L))\).

(b) This follows from Proposition~\ref{prop:vi4-ab-envelopes}(a) and~(b), since every \(k\)-additive functor from \(P^{\op}\) to a category in which the idempotents split extends to \(\mathrm{Kar}(P)^{\op}\).

(c) The objects \(X\otimes_kM\) and \(\Hom_k(M,Y)\) exist for \(M\in\Mod_k\), because the categories are cocomplete and complete. The assertions follow from the definitions of \(\int^{x}\) and \(\int_x\) as a direct and an inverse limit.

(d) Let \(j_a\colon A/a\to A\) be the projection. The left adjoint of the inverse image takes the restriction \(j_a^*L\) to \(L\otimes_kk[h_a]\). So \(\Hom_k(L\otimes_kk[h_a],F)=\Hom_k(j_a^*L,j_a^*F)\). A section of \(\uHom_k(L,F)\) over \(A\) is a compatible family of morphisms \(L|_{A/a}\to F|_{A/a}\), and this is the same as a morphism \(L\to F\). The statements on \(\circledast_k\) are the same ones for \(A^{\op}\) and~\(\mathcal{N}^{\op}\).
\end{proof}

\begin{remark}\label{rem:vi4-ab-additive-base}
If the category \(A\) itself is additive, the two internal operations agree on representable objects (scan~101 of cote~134-6). Then \(a\oplus b\) is both the product and the sum of \(a\) and~\(b\), and both \(\uHom_k(k[h_a],F)\) and \(F\circledast_kk[\Hom_A(a,-)]\) are the presheaf \(b\mapsto F(a\oplus b)\). The same is true for finite sums of representable objects, his formula~(87). For arbitrary first arguments nothing of this kind can hold, since \(\uHom_k\) takes sums to products. On scan~93 he warns that \(\Hom\) and the tensor product with a module do not commute. For instance \(\Hom_{\Z}(\Z/2,\Z)\otimes\Z/2=0\), while \(\Hom_{\Z}(\Z/2,\Z\otimes\Z/2)=\Z/2\).
\end{remark}

\subsection*{Flat and coflat objects, derived pairings}

To derive the pairings one needs objects \(L'\) for which the functor \(-*_kL'\) is exact. On scan~64 of cote~134-6 Grothendieck supposes for a moment that \(L'\) has to be projective, and on scan~93 he corrects this: if \(A\) is the category with one arrow and \(k=\Z\), then \(L'=\mathbb{Q}\) is not projective, but the functor \(-\otimes\mathbb{Q}\) is exact. For coefficients in a complete and cocomplete \(k\)-linear abelian category \(\mathcal{M}\) one needs two notions. An object \(a\) of \(\mathcal{M}\) is \emph{\(k\)-flat} if the functor \(M\mapsto a\otimes_kM\) from \(\Mod_k\) to \(\mathcal{M}\) is exact. An object \(b\) is \emph{\(k\)-coflat} if the functor \(M\mapsto\Hom_k(M,b)\) from \((\Mod_k)^{\op}\) to \(\mathcal{M}\) is exact.

\begin{proposition}\label{prop:vi4-ab-kflat-coflat}
Let \(\mathcal{M}\) be a complete and cocomplete \(k\)-linear abelian category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that \(\mathcal{M}\) has enough projective and enough injective objects. The following are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item every projective object of \(\mathcal{M}\) is \(k\)-flat;
  \item every injective object of \(\mathcal{M}\) is \(k\)-coflat;
  \item \(\Hom_{\mathcal{M}}(a,b)\) is an injective \(k\)-module if \(a\) is projective and \(b\) is injective.
  \end{enumerate}
\item These conditions are satisfied for \(\mathcal{M}=\Mod_k\) and, more generally, for the category \(\PSh_k(B)\) of the presheaves of modules on a small category~\(B\). In the category of the sheaves of \(k\)-modules on a site all injective objects are \(k\)-coflat.
\item Suppose that products in \(\mathcal{M}\) are exact, which is the axiom \(\mathrm{AB4}^*\), and that every object of \(\mathcal{M}\) can be embedded in an injective object that is \(k\)-coflat. Then \(P^{\&}_{\mathcal{M}}\) has enough injective objects for every small \(k\)-additive category~\(P\). Let \(I\) be one of them. If all \(k\)-modules \(\Hom_P(x,y)\) are flat, then all \(I(y)\) are \(k\)-coflat. If the \(\Hom_P(x,y)\) are projective, then all \(I(y)\) are injective. For this it is not sufficient that the \(\Hom_P(x,y)\) are flat.
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-6, scans~93 and~115--121; cote~134-8, scans~66--67. The two notions are also those of Artin and Zhang \cite{ArtinZhang2001}. Lowen and Van den Bergh call a category with the properties in \textup{(a)} flat over~\(k\). For modules of finite presentation over a coherent ring the equivalence of (i) and~(ii), and \textup{(b)} for presheaves, are contained in their results \cite[Propositions~3.3, 3.4 and~3.7 (arXiv version)]{LowenVandenBergh2006}.}

\begin{proof}
(a) For \(M\in\Mod_k\) we have
\[
  \Hom_{\mathcal{M}}(a\otimes_kM,b)=\Hom_k\bigl(M,\Hom_{\mathcal{M}}(a,b)\bigr)=\Hom_{\mathcal{M}}\bigl(a,\Hom_k(M,b)\bigr).
\]
A sequence in \(\mathcal{M}\) is exact if its image under \(\Hom_{\mathcal{M}}(-,b)\) is exact for all injective \(b\), and also if its image under \(\Hom_{\mathcal{M}}(a,-)\) is exact for all projective~\(a\). So by the first equality a projective object \(a\) is \(k\)-flat if and only if the modules \(\Hom_{\mathcal{M}}(a,b)\) are injective for all injective~\(b\). By the second one an injective object \(b\) is \(k\)-coflat if and only if these modules are injective for all projective~\(a\).

(b) A projective object of \(\PSh_k(B)\) is a direct summand of a sum of presheaves \(k[h_b]\), whose values are free modules. So it is \(k\)-flat. Let \(I\) be an injective sheaf of \(k\)-modules on a site and \(U\) an object of the site. Then \(\Hom_k(M,I(U))=\Hom(k[U]\otimes_kM,I)\), where \(k[U]\) is the sheaf associated with the presheaf of free modules that belongs to~\(U\). The functor \(M\mapsto k[U]\otimes_kM\) is exact, so \(M\mapsto\Hom_k(M,I(U))\) is exact for all~\(U\).

(c) For \(x\in P\) let \(e_x\colon P^{\&}_{\mathcal{M}}\to\mathcal{M}\) be the functor \(F\mapsto F(x)\). It has the right adjoint
\[
  e_{x*}(b)(y)=\Hom_k(\Hom_P(x,y),b).
\]
For a morphism \(F\to e_{x*}(b)\) is the same as a natural transformation from \(\Hom_P(x,-)\) to \(y\mapsto\Hom_{\mathcal{M}}(F(y),b)\), and by Yoneda's lemma this is an element of \(\Hom_{\mathcal{M}}(F(x),b)\). Since \(e_x\) is exact, \(e_{x*}\) takes injective objects to injective objects. Let \(F\) be an object of \(P^{\&}_{\mathcal{M}}\), and embed each \(F(x)\) in an injective \(k\)-coflat object \(I_x\). Then \(F\) is embedded in \(\prod_xe_{x*}(I_x)\), which is injective. If \(F\) is injective, it is a direct summand of this product. So it is enough to consider the objects \(b_{x,y}=e_{x*}(I_x)(y)\) and, for fixed \(y\), their product.

Let the modules \(\Hom_P(x,y)\) be flat. Then \(\Hom_k(N,b_{x,y})=\Hom_k(N\otimes_k\Hom_P(x,y),I_x)\) is exact in~\(N\). Since products in \(\mathcal{M}\) are exact, \(\prod_xb_{x,y}\) is also \(k\)-coflat. Now let the modules \(\Hom_P(x,y)\) be projective. Then \(\Hom_{\mathcal{M}}(M,b_{x,y})=\Hom_k(\Hom_P(x,y),\Hom_{\mathcal{M}}(M,I_x))\) is exact in \(M\), so \(b_{x,y}\) is injective, and so is the product.

For the last statement let \(\mathcal{M}=\Ab^{\op}\) and \(k=\Z\). Products in \(\Ab^{\op}\) are sums of abelian groups, so they are exact. The free groups are injective and \(\Z\)-coflat objects of \(\Ab^{\op}\), and there are enough of them. Let \(P\) have one object, with the ring \(\mathbb{Q}\) of endomorphisms. The value of the injective object \(e_{x*}(\Z)\) is the object \(\Hom_{\Z}(\mathbb{Q},\Z)\) of \(\Ab^{\op}\), that is, the group \(\mathbb{Q}\otimes\Z=\mathbb{Q}\). It is not projective in \(\Ab\), hence not injective in \(\Ab^{\op}\).
\end{proof}

For projective objects Grothendieck states the corresponding facts as his Proposition~4 (scans~116--118 of cote~134-6). For an object \(p\) of \(P\) and an object \(x\) of a category of coefficients \(\mathcal{N}\) we write \(h_p\otimes_kx\) for the object \(q\mapsto\Hom_P(q,p)\otimes_kx\) of \(P^{\&}_{\mathcal{N}}\).

\begin{proposition}\label{prop:vi4-ab-projective-coefficients}
Let \(P\) be a small \(k\)-additive category and \(\mathcal{N}\) a cocomplete \(k\)-linear abelian category with enough projectives.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(P^{\&}_{\mathcal{N}}\) has enough projectives. The projective objects are the direct summands of the sums \(\bigoplus_ih_{p_i}\otimes_kx_i\) with projective objects \(x_i\) of~\(\mathcal{N}\).
\item If every projective object of \(\mathcal{N}\) is \(k\)-flat, then for every projective object \(F\) of \(P^{\&}_{\mathcal{N}}\) the functor \(L'\mapsto F*_kL'\) from \((P^{\op})^{\&}\) to \(\mathcal{N}\) is exact.
\item A projective object of \(\mathcal{N}\) need not be \(k\)-flat. For \(k=\Z\) and the category of vector spaces over \(\F_p\) all objects are projective, and only \(0\) is \(k\)-flat.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~134-6, scans~116--118. On scan~118 the proof of~\textup{(b)} is reduced to a single summand. For infinite sums this needs an argument, since infinite sums in \(\mathcal{N}\) are not assumed to be exact; it is given below.}

\begin{proof}
(a) By adjunction \(\Hom(h_p\otimes_kx,F)=\Hom_{\mathcal{N}}(x,F(p))\). If \(x\) is projective, this is exact in~\(F\). For given \(F\) choose for every \(p\) an epimorphism \(x_p\to F(p)\) with \(x_p\) projective. Then \(\bigoplus_ph_p\otimes_kx_p\to F\) is an epimorphism, because its component with the index \(p\) is one at the object~\(p\).

(b) We have \((h_p\otimes_kx)*_kL'=L'(p)\otimes_kx\). So for \(F=\bigoplus_ih_{p_i}\otimes_kx_i\) one has to show that \(L'\mapsto\bigoplus_iL'(p_i)\otimes_kx_i\) is exact. Let \(x=\bigoplus_ix_i\). This object is projective, and hence \(k\)-flat. So \(L'\mapsto\bigl(\bigoplus_iL'(p_i)\bigr)\otimes_kx\) is exact. This is the sum of all \(L'(p_i)\otimes_kx_j\), and the sum of the terms with \(i=j\) is a direct summand, naturally in~\(L'\). A direct summand of an exact functor is exact.

(c) The multiplication by \(p\) on \(\Z\) is injective, and it becomes zero after tensoring with a vector space over~\(\F_p\).
\end{proof}

On scans~112--121 of cote~134-6 he finds that there is a difference between \(R\Hom_k\) and \(R\uHom_k\). For the first one can take a projective resolution of the first argument. For the second this is not possible in general, and one has to use injective resolutions of the second argument.

\begin{theorem}\label{thm:vi4-ab-derived-pairings}
Let \(P\) be a small \(k\)-additive category, and let \(\mathcal{M}\) and \(\mathcal{N}\) be complete and cocomplete \(k\)-linear abelian categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item If \(\mathcal{M}\) satisfies \(\mathrm{AB4}^*\), there is a derived functor \(R\Hom_k\colon D^-(P^{\&})^{\op}\times D^+(P^{\&}_{\mathcal{M}})\to D^+(\mathcal{M})\). It is computed by a projective resolution of the first argument.
  \item If moreover every object of \(\mathcal{M}\) can be embedded in an injective \(k\)-coflat object, \(R\Hom_k\) is also computed by an injective resolution of the second argument.
  \item If \(\mathcal{N}\) satisfies \(\mathrm{AB4}\), that is, if sums are exact, there is a derived functor \(\overset{L}{*}_k\colon D^-(P^{\&}_{\mathcal{N}})\times D^-((P^{\op})^{\&})\to D^-(\mathcal{N})\). It is computed by a projective resolution of the second argument. If every object of \(\mathcal{N}\) is a quotient of a projective \(k\)-flat object, one can also take a projective resolution of the first argument.
  \end{enumerate}
\item Let \(A\) be the ordered set with the elements \(z,x,y,a,b\) and with \(z<x,y\) and \(x,y<a,b\). The presheaf \(k[h_b]\) on \(A\) is projective, but \(H^1\bigl(R\uHom_k(k[h_b],k[h_z])\bigr)(a)\cong k\). So in general \(R\uHom_k\) is not computed by projective resolutions of the first argument.
\item Let \(P=\mathrm{Add}_k(A)\) for a small category \(A\), and let \(\mathcal{M}\) satisfy the hypotheses of~\textup{(ii)}. Then there is a derived functor \(R\uHom_k\colon D^-(\PSh_k(A))^{\op}\times D^+(\PSh_{\mathcal{M}}(A))\to D^+(\PSh_{\mathcal{M}}(A))\). It is computed by an injective resolution of the second argument. We write \(\uExt^i_k\) for its cohomology. One has
\begin{equation}\label{eq:vi4-ab-rhom-ruhom}
  R\Hom_k(L_{\bullet},F^{\bullet})\simeq R\Gamma_A\bigl(R\uHom_k(L_{\bullet},F^{\bullet})\bigr).
\end{equation}
Dually, if \(\mathcal{N}\) satisfies the hypotheses of~\textup{(iii)}, there is a derived functor
\[
  \overset{L}{\circledast}_k\colon D^-(\PSh_{\mathcal{N}}(A))\times D^-(\PSh_k(A^{\op}))\longrightarrow D^-(\PSh_{\mathcal{N}}(A)).
\]
It is computed by projective resolutions of the first argument, and one has
\begin{equation}\label{eq:vi4-ab-star-circledast}
  F_{\bullet}\overset{L}{*}_kL'_{\bullet}\simeq LH_{\bullet}\bigl(A,F_{\bullet}\overset{L}{\circledast}_kL'_{\bullet}\bigr).
\end{equation}
\end{enumerate}
For \(\mathcal{M}=\mathcal{N}=\Mod_k\) all four functors extend to unbounded complexes \cite[Corollary~3.5, p.~133, and Theorem~4.5, p.~138]{Spaltenstein1988}.
\end{theorem}

\sourcecredit{Cote~134-6, scans~111--121 and~125; see also \cite[cote~109, scan~32]{GrothCote109}.}

\begin{proof}
(a) Let \(P_x\) be the object \(\Hom_P(-,x)\) of \(P^{\&}\). Then \(\Hom_k\bigl(\bigoplus_iP_{x_i},F\bigr)=\prod_iF(x_i)\). This is exact in \(F\) by \(\mathrm{AB4}^*\). Every projective object \(L\) of \(P^{\&}\) is a direct summand of a sum of this kind, so \(\Hom_k(L,-)\) is exact. This gives~(i). For~(ii) we show that \(\Hom_k(-,I)\) is exact if \(I\) is an injective object of \(P^{\&}_{\mathcal{M}}\). By the proof of Proposition~\ref{prop:vi4-ab-kflat-coflat}(c) it is enough to consider \(I=e_{x*}(b)\) with an injective \(k\)-coflat object~\(b\). Then \(\Hom_k(M,I)=\Hom_k(M(x),b)\) is exact in~\(M\). So for a projective resolution \(L_{\bullet}\to M_{\bullet}\) and an injective resolution \(F^{\bullet}\to I^{\bullet}\) the complexes \(\Hom_k(L_{\bullet},F^{\bullet})\), \(\Hom_k(L_{\bullet},I^{\bullet})\) and \(\Hom_k(M_{\bullet},I^{\bullet})\) are quasi-isomorphic. For~(iii) one replaces \(\mathcal{N}\) and \(P\) by the opposite categories.

(b) The ordered set \(A/a\) consists of \(z\), \(x\), \(y\) and~\(a\). The restriction \(M\) of \(k[h_b]\) to it has the value \(k\) at \(z\), \(x\) and \(y\), and the value \(0\) at~\(a\). It has the projective resolution
\[
  0\longrightarrow k[h_z]\xrightarrow{\ (1,-1)\ }k[h_x]\oplus k[h_y]\longrightarrow M\longrightarrow0 .
\]
The presheaf \(F=k[h_z]\) has the value \(k\) at \(z\) and \(0\) elsewhere. So \(\Hom(k[h_x]\oplus k[h_y],F)=F(x)\oplus F(y)=0\) and \(\Hom(k[h_z],F)=F(z)=k\), and therefore \(\Ext^1(M,F)=k\) over~\(A/a\). This is the value of \(H^1(R\uHom_k(k[h_b],F))\) at~\(a\).

(c) Let \(j_a\colon A/a\to A\) be the projection. We first show that \(j_a^*I\) is injective if \(I\) is an injective object of \(\PSh_{\mathcal{M}}(A)\). We may take \(I=e_{x*}(b)\) with an injective object \(b\) of~\(\mathcal{M}\). For \(G\in\PSh_{\mathcal{M}}(A/a)\) we have by adjunction
\[
  \Hom(G,j_a^*e_{x*}(b))=\Hom_{\mathcal{M}}\bigl((j_{a!}G)(x),b\bigr)=\prod_{w\colon x\to a}\Hom_{\mathcal{M}}\bigl(G(x,w),b\bigr),
\]
because \((j_{a!}G)(x)=\bigoplus_{w\colon x\to a}G(x,w)\). This is exact in~\(G\). So by~(ii), applied to \(A/a\), the functor \(L\mapsto\uHom_k(L,I)(a)=\Hom_k(j_a^*L,j_a^*I)\) is exact for every~\(a\). Hence \(R\uHom_k(L_{\bullet},F^{\bullet})\) is represented by \(\uHom_k(L_{\bullet},I^{\bullet})\), for an injective resolution \(F^{\bullet}\to I^{\bullet}\).

For~\eqref{eq:vi4-ab-rhom-ruhom} choose in addition a projective resolution \(P_{\bullet}\to L_{\bullet}\) and a cointegrator \(L_{\bullet}^A\to k_A\). We have
\[
  \Hom_k\bigl(M,\uHom_k(P_p,I^q)\bigr)=\Hom_k(M\otimes_kP_p,I^q)
\]
for \(M\in\PSh_k(A)\). The values of \(P_p\) are projective modules, so \(L_{\bullet}^A\otimes_kP_{\bullet}\to P_{\bullet}\) is a quasi-isomorphism. As the functors \(\Hom_k(-,I^q)\) are exact, the morphism
\[
  \Hom_k(P_{\bullet},I^{\bullet})\longrightarrow\Hom_k\bigl(L_{\bullet}^A,\uHom_k(P_{\bullet},I^{\bullet})\bigr)
\]
is a quasi-isomorphism. On the left we have \(R\Hom_k(L_{\bullet},F^{\bullet})\). The right side is \(R\Gamma_A(\uHom_k(P_{\bullet},I^{\bullet}))\) by~(i), since \(R\Gamma_A=R\Hom_k(k_A,-)\). And \(\uHom_k(L_{\bullet},I^{\bullet})\to\uHom_k(P_{\bullet},I^{\bullet})\) is a quasi-isomorphism, because the functors \(\uHom_k(-,I^q)\) are exact. The formula~\eqref{eq:vi4-ab-star-circledast} is the same statement for the opposite categories.
\end{proof}

\begin{remark}\label{rem:vi4-ab-exact-products}
In part~(a) only the exactness of products in \(\mathcal{M}\) is used, and no injective objects are needed. He says this on scan~112: one takes projective resolutions of the first argument, and has to suppose that products of epimorphisms are epimorphisms. The cohomology of small categories with coefficients in such a category \(\mathcal{M}\) was also studied by Khusainov \cite{Khusainov1989}. For infinite inverse limits exact products give less than one might expect. For a sequence of epimorphisms in an abelian category with exact products the derived functor \(\lim^1\) need not vanish, as an example of Neeman shows \cite{Neeman2002}. It does vanish if the category has in addition direct sums and a generator, by a theorem of Roos \cite[Theorem~3.1]{Roos2006}; see \cite[p.~1]{CarelliIvanov2023} for both statements.
\end{remark}

\section{Reflexivity, tensor products and change of coefficients}\label{sec:vi4-ab-reflexivity}

On scans~72--125 of cote~134-6 Grothendieck leaves several questions about sheaves and cosheaves open. This section answers them. Pseudo-topoi and abelian topoi were defined in Section~\ref{sec:vi4-ab-pairings}. For a pseudo-topos \(\mathcal{A}\) let \(\mathcal{A}_{\mathrm{ab}}\) be the category of the abelian group objects of \(\mathcal{A}\), and let \(\Wh\colon\mathcal{A}\to\mathcal{A}_{\mathrm{ab}}\) be the left adjoint of the forgetful functor, if it exists. For \(\mathcal{A}=\PSh(A)\) it is \(F\mapsto\Z[F]\).

\subsection*{Coefficients in an additive category}

Let \(\mathcal{T}\) be a topos. On scans~69--71 Grothendieck shows that sheaves on \(\mathcal{T}\) with values in an additive category \(\mathcal{M}\) are the same as sheaves on \(\mathcal{T}_{\mathrm{ab}}\) with values in \(\mathcal{M}\), if \(\mathcal{M}\) is a pseudo-topos. On scan~99 he suspects that the last condition is not necessary. This is true.

\begin{proposition}\label{prop:vi4-ab-topos-coefficients}
Let \(\mathcal{T}\) be a topos, and let \(\mathcal{M}\) be an additive category with small inverse limits. Then \(\Phi\mapsto\Phi\circ\Wh\) is an equivalence of categories
\[
  \uHom^!(\mathcal{T}_{\mathrm{ab}}^{\op},\mathcal{M})\;\xrightarrow{\;\sim\;}\;\uHom^!(\mathcal{T}^{\op},\mathcal{M}).
\]
Dually, \(\uHom_!(\mathcal{T}_{\mathrm{ab}},\mathcal{M})\simeq\uHom_!(\mathcal{T},\mathcal{M})\) if \(\mathcal{M}\) is an additive category with small direct limits.
\end{proposition}

\sourcecredit{Cote~134-6, scan~99; for \(\mathcal{T}=\PSh(A)\) see also scans~88--89.}

\begin{proof}
Let \(\Phi\) be an object of the left-hand side. It is additive, since it commutes with finite products. For \(m\in\mathcal{M}\) the functor \(L\mapsto\Hom_{\mathcal{M}}(m,\Phi(L))\) transforms direct limits into inverse limits, so it is represented by an object \(G_m\) of \(\mathcal{T}_{\mathrm{ab}}\), and \(\Hom_{\mathcal{M}}(m,\Phi(\Wh(X)))=\Hom_{\mathcal{T}}(X,G_m)\) (with its abelian group structure) for \(X\in\mathcal{T}\). Since \(\mathcal{M}\) is additive, a morphism \(\Phi\circ\Wh\to\Phi'\circ\Wh\) gives homomorphisms of abelian groups \(\Hom_{\mathcal{T}}(X,G_m)\to\Hom_{\mathcal{T}}(X,G'_m)\) that are natural in \(X\) and \(m\). These are the same as a family of morphisms \(G_m\to G'_m\) of \(\mathcal{T}_{\mathrm{ab}}\) that is natural in \(m\), and such a family is the same as a morphism \(\Phi\to\Phi'\). So the functor is fully faithful.

Now let \(F\) be an object of the right-hand side. For \(m\in\mathcal{M}\) the functor \(X\mapsto\Hom_{\mathcal{M}}(m,F(X))\) with values in \(\Ab\) is represented by an object \(H_m\) of \(\mathcal{T}_{\mathrm{ab}}\). Consider the objects \(L\) of \(\mathcal{T}_{\mathrm{ab}}\) for which the functor \(m\mapsto\Hom(L,H_m)\) is representable, say by \(\Phi(L)\in\mathcal{M}\). For \(L=\Wh(X)\) this is the case, with \(\Phi(L)=F(X)\). If it is the case for the objects of a small diagram \((L_i)\), then also for its direct limit, with \(\Phi(\colim L_i)=\lim\Phi(L_i)\). Every object of \(\mathcal{T}_{\mathrm{ab}}\) is the cokernel of a morphism between objects of the form \(\Wh(X)\). So \(\Phi\) is defined on \(\mathcal{T}_{\mathrm{ab}}\), it transforms direct limits into inverse limits, and \(\Phi\circ\Wh=F\). The second statement follows by passing to \(\mathcal{M}^{\op}\).
\end{proof}

If \(\mathcal{M}\) is the category of abelian sheaves on a second topos \(\mathcal{T}'\), these categories are that of the abelian sheaves on the product of the topoi \(\mathcal{T}\) and~\(\mathcal{T}'\) (scans~68 and~69). For a sheaf on a site \(C\) with values in the sheaves on a site \(C'\) is the same as a presheaf on \(C\times C'\) that is a sheaf in each variable.

\subsection*{Tensor products}

\begin{correction}\label{corr:vi4-ab-pseudotopos-tensor}
Let \(\mathcal{A}\) be a pseudo-topos for which \(\Wh\) exists, and suppose that for all \(F\) and \(G\) in \(\mathcal{A}_{\mathrm{ab}}\) there is an object \(F\otimes G\) that represents the biadditive morphisms \(F\times G\to H\). On scan~72 of cote~134-6 Grothendieck says that this tensor product is associative, that \(\Wh(e)\) is a unit for it, and that \(\Wh(X\times Y)\cong\Wh(X)\otimes\Wh(Y)\). This is true if the functors \(X\times-\) have right adjoints, for instance if \(\mathcal{A}\) is a topos. It is not true in general. For \(\mathcal{A}=\Ab\) we have \(\mathcal{A}_{\mathrm{ab}}=\Ab\) and \(\Wh=\id\). A biadditive morphism \(b\colon F\times G\to H\) in \(\Ab\) satisfies \(b(x,y)=b(x,0)+b(0,y)=0\). So \(F\otimes G=0\) for all \(F\) and \(G\), whereas \(\Wh(X\times Y)=X\oplus Y\).
\end{correction}

\begin{proof}
Suppose that the functors \(X\times-\) have right adjoints \(H\mapsto H^X\). If \(H\) is an abelian group object, then so is \(H^X\), and for \(G,H\in\mathcal{A}_{\mathrm{ab}}\) the additive morphisms \(G\to H\) are represented by a subobject \(\uHom(G,H)\) of \(H^G\), which is again an abelian group object. We have
\[
  \Hom(X,\uHom(G,H))=\Hom(G,H^X),\qquad \Hom(F\otimes G,H)=\Hom(F,\uHom(G,H)),
\]
where all morphisms except those with source \(X\) are taken in \(\mathcal{A}_{\mathrm{ab}}\). Hence
\begin{align*}
  \Hom(\Wh(X)\otimes\Wh(Y),H)&=\Hom(X,\uHom(\Wh(Y),H))=\Hom(\Wh(Y),H^X)\\
  &=\Hom(Y,H^X)=\Hom(X\times Y,H)=\Hom(\Wh(X\times Y),H).
\end{align*}
With \(X=e\) and an arbitrary \(G\) instead of \(\Wh(Y)\) we get \(\Wh(e)\otimes G=G\). Finally, \(\uHom(G\otimes K,H)=\uHom(G,\uHom(K,H))\), since both represent the morphisms \(X\times G\times K\to H\) that are additive in \(G\) and in \(K\). So \(\Hom((F\otimes G)\otimes K,H)\) and \(\Hom(F\otimes(G\otimes K),H)\) are both the group of triadditive morphisms \(F\times G\times K\to H\).
\end{proof}

For a cosheaf \(L\) on \(\mathcal{A}\) with values in \(\Ab\) and \(F\in\mathcal{A}_{\mathrm{ab}}\), Grothendieck defines the cosheaf \(F\circledast L\) by \((F\circledast L)(G)=L(F\otimes G)\) (scan~73). If \(\mathcal{A}=\PSh(A)\) and \(A=A^{\op}\), then cosheaves with values in \(\Ab\) are again presheaves of abelian groups on \(A\), and one can compare \(F\circledast L\) with \(F\otimes L\). The condition \(A=A^{\op}\) means that \(A\) is a sum of one-object categories, given by commutative monoids. On scan~76 he says that it would be nice to check the compatibility of the two products in this case. They do not agree in general.

\begin{proposition}\label{prop:vi4-ab-commutative-monoids}
Let \(A\) be the sum of the one-object categories given by commutative monoids \(M_i\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If all \(M_i\) are groups, then \(F\circledast L\cong F^{\sigma}\otimes L\), naturally in \(F\) and \(L\). Here \(F^{\sigma}\) is \(F\) with \(g\) acting as \(g^{-1}\) did.
\item There is an isomorphism \(F\circledast L\cong F\otimes L\), natural in \(F\) and \(L\), if and only if every \(M_i\) is a group in which \(g^2=1\) for all \(g\).
\end{enumerate}
\end{proposition}

\sourcecredit{Answers a question on cote~134-6, scan~76.}

\begin{proof}
All constructions are compatible with sums of categories, so we may assume that \(A\) is given by one monoid \(M\). Let \(\Lambda=\mathbb{Z}[M]\). Then \(F\) and \(L\) are \(\Lambda\)-modules, and
\[
  F\circledast L=(F\otimes_{\mathbb{Z}}\Lambda)\otimes_{\Lambda}L,
\]
where \(m\in M\) acts on \(F\otimes_{\mathbb{Z}}\Lambda\) by \(f\otimes x\mapsto mf\otimes mx\), and \(g\in M\) acts on the result by \(f\otimes x\otimes l\mapsto f\otimes gx\otimes l\).

(a) If \(M\) is a group, then \(f\otimes x\otimes l\mapsto x^{-1}f\otimes xl\) is an isomorphism from \(F\circledast L\) to \(F\otimes_{\mathbb{Z}}L\), and it transforms the action of \(g\) into \(g^{-1}\otimes g\).

(b) If \(M\) is a group with \(g^2=1\) for all \(g\), then \(F^{\sigma}=F\), and (a) gives the isomorphism. Conversely, suppose that there is a natural isomorphism, and take for \(L\) the group \(\mathbb{Z}\) with trivial action. Then \(F\circledast\mathbb{Z}\cong F\), naturally in \(F\). For \(F=\Lambda\) the left-hand side is \(\mathbb{Z}[S]\), where \(S\) is the quotient of \(M\times M\) by the equivalence relation generated by \((x,y)\sim(mx,my)\). The endomorphism \(g\) of the module \(F=\Lambda\) acts on \(S\) by \((x,y)\mapsto(gx,y)\), and the module structure of \(F\circledast\mathbb{Z}\) is given by \((x,y)\mapsto(x,gy)\). On \(\Lambda\) both are the multiplication by \(g\). So the two actions of \(M\) on \(S\) agree. Let \(t\) be the class of \((1,1)\). Then the class of \((x,y)\) is \(xy\cdot t\), and \(g^2t\) is the class of \((g,g)\), which is \(t\). Hence \(g^2\) acts trivially on \(S\), and so on \(\Lambda\), and this means that \(g^2=1\).
\end{proof}

For instance, let \(M=\mathbb{Z}\), and let \(F=L=\mathbb{Z}[1/2]\) with the generator acting as~\(2\). Then the generator acts on \(F\otimes L\) as~\(4\), and trivially on \(F\circledast L\).

\subsection*{Reflexive abelian topoi}

On scans~83--87 of cote~134-6 a pairing \(\langle\ ,\ \rangle\colon\mathcal{P}\times\mathcal{Q}\to\Ab\) between abelian topoi, commuting with small direct limits in each variable, is called a \emph{duality} if it induces equivalences \(\mathcal{Q}\simeq\uHom_!(\mathcal{P},\Ab)\) and \(\mathcal{P}\simeq\uHom_!(\mathcal{Q},\Ab)\). An abelian topos \(\mathcal{P}\) that is part of a duality is called \emph{reflexive}. For a small additive category \(P\) the algebraic abelian topoi \(P^{\&}\) and \((P^{\op})^{\&}\) are dual to each other, and for every additive category \(\mathcal{M}\) with small direct and inverse limits there is an equivalence between cosheaves on the first and sheaves on the second,
\begin{equation}\label{eq:vi4-ab-cosheaves-sheaves}
  \uHom_!(\mathcal{P},\mathcal{M})\;\simeq\;\uHom^!(\mathcal{Q}^{\op},\mathcal{M}).
\end{equation}
On scan~87 Grothendieck asks two questions. He would not be surprised if every reflexive abelian topos were algebraic, at least if one requires~\eqref{eq:vi4-ab-cosheaves-sheaves} for all \(\mathcal{M}\). And he does not see how to define a functor between the two sides of~\eqref{eq:vi4-ab-cosheaves-sheaves} by means of the pairing alone. We begin with the second question.

\begin{proposition}\label{prop:vi4-ab-dual-pair-functor}
Let \(\mathcal{P}\) and \(\mathcal{Q}\) be abelian topoi with a pairing \(\langle\ ,\ \rangle\colon\mathcal{P}\times\mathcal{Q}\to\Ab\) that commutes with small direct limits in each variable, and let \(\mathcal{M}\) be an additive category with small inverse limits. For \(\Phi\in\uHom_!(\mathcal{P},\mathcal{M})\) and \(G\in\mathcal{Q}\) the inverse limit
\[
  D\Phi(G)\;=\;\lim_{(X,x)}\Phi(X)
\]
over the category of pairs \((X,x)\) with \(X\in\mathcal{P}\) and \(x\in\langle X,G\rangle\) exists, and
\begin{equation}\label{eq:vi4-ab-dual-pair-functor}
  \Hom_{\mathcal{M}}\bigl(m,D\Phi(G)\bigr)\;=\;\Hom\bigl(\langle -,G\rangle,\Hom_{\mathcal{M}}(m,\Phi(-))\bigr)
\end{equation}
for all \(m\in\mathcal{M}\), where the right-hand side consists of the natural morphisms between functors from \(\mathcal{P}\) to~\(\Ab\). This defines a functor \(D\colon\uHom_!(\mathcal{P},\mathcal{M})\to\uHom^!(\mathcal{Q}^{\op},\mathcal{M})\). If \(\mathcal{M}\) also has small direct limits, then for \(\mathcal{P}=P^{\&}\) and \(\mathcal{Q}=(P^{\op})^{\&}\) this is the equivalence~\eqref{eq:vi4-ab-cosheaves-sheaves}.
\end{proposition}

\sourcecredit{Answers a question on cote~134-6, scan~87.}

\begin{proof}
Let \(\kappa\) be a regular cardinal for which \(\mathcal{P}\) is locally \(\kappa\)-presentable. Every \(X\in\mathcal{P}\) is the \(\kappa\)-filtered direct limit of the \(\kappa\)-presentable objects over \(X\), and \(\langle-,G\rangle\) commutes with this limit. So for every pair \((X,x)\) the pairs over it whose first member is \(\kappa\)-presentable form a filtered, and hence connected, category. Therefore the limit may be computed on an essentially small category, and it exists. By the definition of the limit, \(\Hom_{\mathcal{M}}(m,D\Phi(G))\) is the set of natural maps from \(\langle-,G\rangle\) to \(\Hom_{\mathcal{M}}(m,\Phi(-))\). Natural maps between additive functors with values in \(\Ab\) are automatically additive, and we get~\eqref{eq:vi4-ab-dual-pair-functor}. Since \(\langle-,\colim G_i\rangle=\colim\langle-,G_i\rangle\), it follows that \(D\Phi\) transforms direct limits into inverse limits.

For \(\mathcal{P}=P^{\&}\) the functor \(\langle-,G\rangle=-*G\) is the left Kan extension of its restriction to \(P\), which is \(G\). So the right-hand side of~\eqref{eq:vi4-ab-dual-pair-functor} is the group of natural maps \(G(a)\to\Hom_{\mathcal{M}}(m,\Phi(a))\) for \(a\in P\). For \(G=\Hom_P(a,-)\) this is \(\Hom_{\mathcal{M}}(m,\Phi(a))\), so \(D\Phi(\Hom_P(a,-))=\Phi(a)\). Restricting to \(P\) on the left of~\eqref{eq:vi4-ab-cosheaves-sheaves} and to the functors \(\Hom_P(a,-)\) on the right identifies both sides with the additive functors \(P\to\mathcal{M}\). Indeed, extend across presentations by sums of representables, taking the corresponding cokernels of maps of coproducts on the left and kernels of maps of products on the right. It is for the former extension that we use small direct limits in \(\mathcal{M}\). The calculation on representables identifies \(D\) with the identity under these equivalences.
\end{proof}

The answer to the first question is negative. The two axioms that enter the answer come from \cite[\S\,1.5, p.~129]{Grothendieck1957}. The dual \(\mathrm{AB4}^*\) of \(\mathrm{AB4}\) requires small products to exist and products of epimorphisms to be epimorphisms. In our abelian topos, which already has small coproducts, \(\mathrm{AB6}\) says that for every small family of directed increasing families \((B_i^j)_{i\in I_j}\) of subobjects of one object \(A\),
\[
 \bigcap_{j\in J}\left(\sum_{i\in I_j}B_i^j\right)
  =\sum_{(i_j)\in\prod_{j\in J} I_j}
       \left(\bigcap_{j\in J}B_{i_j}^j\right).
\]
Thus one may take the intersection of the unions by first choosing one stage in each family and then taking the union of the intersections. The index of both intersections is the set \(J\) of families.

\begin{theorem}\label{thm:vi4-ab-reflexive}
For an abelian topos \(\mathcal{P}\) the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are an abelian topos \(\mathcal{Q}\) and a pairing \(\mathcal{P}\times\mathcal{Q}\to\Ab\), commuting with small direct limits in each variable, such that the functor \(D\) of Proposition~\ref{prop:vi4-ab-dual-pair-functor} is an equivalence for every additive category \(\mathcal{M}\) with small direct and inverse limits.
\item \(\mathcal{P}\) is equivalent to the quotient of the category of right modules over a ring \(\Lambda\) by the subcategory of the modules that are annihilated by \(I\), where \(I\) is an ideal of \(\Lambda\) with \(I^2=I\).
\item \(\mathcal{P}\) satisfies \(\mathrm{AB6}\) and \(\mathrm{AB4}^*\).
\end{enumerate}
In this case \(\mathcal{P}\) is reflexive, and its dual is the corresponding quotient of the category of left \(\Lambda\)-modules.
\end{theorem}

\sourcecredit{Answers a question on cote~134-6, scan~87. The equivalence of \textup{(ii)} and \textup{(iii)} is due to Roos, and the implication from \textup{(i)} to \textup{(iii)} to Kanda \cite[Theorems~1.1 and~3.5]{Kanda2024}. The corresponding theorem for additive presentable \(\infty\)-categories, with a description by almost modules over ring spectra, is in \cite[Theorem~A]{LevyLiangSosnilo2026}.}

\begin{proof}
\emph{\textup{(ii)} implies \textup{(i)}.} Let \(J=I\otimes_{\Lambda}I\). We use three facts.

(1) If \(N\) is a right module with \(NI=0\), then \(N\otimes_{\Lambda}I=N\otimes_{\Lambda/I}I/I^2=0\), and so \(N\otimes_{\Lambda}J=0\). Similarly, \(J\otimes_\Lambda N=0\) for a left module \(N\) with \(IN=0\).

(2) The kernel \(N_0\) of \(I\otimes_{\Lambda}I\to I\) satisfies \(N_0I=0\): if \(\sum a_ib_i=0\) and \(c\in I\), then \(\sum a_i\otimes b_ic=\sum a_ib_i\otimes c=0\). So the map \(a\otimes b\otimes c\mapsto ab\otimes c=a\otimes bc\) from \(I\otimes_\Lambda I\otimes_\Lambda I\) to \(I\otimes_\Lambda I\) is bijective, by~(1), and \(J\otimes_{\Lambda}J\to J\) is bijective.

(3) Let \(f\colon M\to M'\) be a morphism of right modules whose kernel and cokernel are annihilated by \(I\). Then \(f\otimes_\Lambda J\) is bijective. If \(f\) is surjective, this follows from~(1). If \(f\) is injective, then \(f\otimes J\) is surjective by~(1), and \(m'\otimes a\otimes b\otimes c\mapsto m'a\otimes b\otimes c\) defines a morphism from \(M'\otimes I\otimes I\otimes I=M'\otimes J\) to \(M\otimes J\) whose composite with \(f\otimes J\) is the identity of \(M\otimes J\). For left modules the same holds for \(J\otimes_\Lambda-\).

The kernel and the cokernel of \(M\otimes_{\Lambda}J\to M\) are annihilated by \(I\). For the cokernel this is clear. If \(\sum m_i\otimes a_i\otimes b_i\) is in the kernel, and \(c,c'\in I\), then \(\sum m_i\otimes a_i\otimes b_icc'=\sum m_i\otimes a_ib_ic\otimes c'=\sum m_ia_ib_i\otimes c\otimes c'=0\), and \(I=I^2\). By~(2) and~(3) the category \(\mathcal{P}\) is therefore equivalent to the full subcategory \(\mathcal{C}\) of the right \(\Lambda\)-modules \(M\) for which \(M\otimes_{\Lambda}J\to M\) is bijective, and \(-\otimes_{\Lambda}J\) corresponds to the canonical functor from \(\Lambda\)-modules to \(\mathcal{P}\). Let \(\mathcal{Q}\) be the corresponding quotient of the category of left modules. It is equivalent to the category \(\mathcal{C}'\) of the left modules \(N\) for which \(J\otimes_{\Lambda}N\to N\) is bijective. The pairing is \(\langle M,N\rangle=M\otimes_{\Lambda}N\).

Let \(\mathcal{M}\) be an additive category with small direct and inverse limits. By a \emph{\(\Lambda\)-module in \(\mathcal{M}\)} we mean an object \(L\) of \(\mathcal{M}\) with a homomorphism of rings \(\Lambda\to\End(L)\). For such an \(L\) we have the functors \(M\mapsto M\otimes_{\Lambda}L\) and \(N\mapsto\Hom_{\Lambda}(N,L)\) on right and left \(\Lambda\)-modules, with values in \(\mathcal{M}\). Every functor from right \(\Lambda\)-modules to \(\mathcal{M}\) that commutes with small direct limits has the form \(M\mapsto M\otimes_{\Lambda}L\) for a \(\Lambda\)-module \(L\) in \(\mathcal{M}\), its value on \(\Lambda\). It factors through \(\mathcal{P}\) if and only if \(J\otimes_{\Lambda}L\to L\) is an isomorphism. This condition is necessary because \(J\to\Lambda\) becomes an isomorphism in \(\mathcal{P}\), and it is sufficient by~(3), since \(M\otimes_\Lambda L=(M\otimes_\Lambda J)\otimes_\Lambda L\). So \(\uHom_!(\mathcal{P},\mathcal{M})\) is equivalent to the category \(\mathcal{C}'(\mathcal{M})\) of the \(\Lambda\)-modules \(L\) in \(\mathcal{M}\) for which \(J\otimes_{\Lambda}L\to L\) is an isomorphism. In the same way, \(\uHom^!(\mathcal{Q}^{\op},\mathcal{M})\) is equivalent to the category \(\mathcal{C}''(\mathcal{M})\) of the \(\Lambda\)-modules \(L\) in \(\mathcal{M}\) for which \(L\to\Hom_{\Lambda}(J,L)\) is an isomorphism. Here \(L\) corresponds to the functor \(N\mapsto\Hom_{\Lambda}(N,L)\).

If \(\Phi\) corresponds to \(L\in\mathcal{C}'(\mathcal{M})\), then the right-hand side of~\eqref{eq:vi4-ab-dual-pair-functor} for \(G=N\in\mathcal{C}'\) is the group of natural maps from \(M\otimes_{\Lambda}N\) to \(\Hom_{\mathcal{M}}(m,M\otimes_{\Lambda}L)\), for \(M\in\mathcal{C}\). Such a natural map extends uniquely to all right \(\Lambda\)-modules \(M\), since \(M\otimes_\Lambda N=(M\otimes_\Lambda J)\otimes_\Lambda N\), and the same holds for \(L\). So it is given by a homomorphism of \(\Lambda\)-modules from \(N\) to \(\Hom_{\mathcal{M}}(m,L)\), and \(D\Phi(N)=\Hom_{\Lambda}(N,L)=\Hom_\Lambda(J\otimes_\Lambda N,L)=\Hom_{\Lambda}(N,\Hom_{\Lambda}(J,L))\). This means that \(D\) corresponds to the functor \(L\mapsto\Hom_{\Lambda}(J,L)\) from \(\mathcal{C}'(\mathcal{M})\) to \(\mathcal{C}''(\mathcal{M})\).

It remains to see that this functor is an equivalence. On the category of all \(\Lambda\)-modules in \(\mathcal{M}\) let \(T=J\otimes_{\Lambda}-\) and \(H=\Hom_{\Lambda}(J,-)\). Then \(T\) is left adjoint to \(H\), and \(TT\cong T\) and \(HH\cong H\) by~(2). So \(\mathcal{C}'(\mathcal{M})\) and \(\mathcal{C}''(\mathcal{M})\) are the essential images of \(T\) and \(H\), and \(TL\to L\) and \(L\to HL\) are universal morphisms from an object of the first and to an object of the second category. For all \(N\) and \(L\) we get
\[
  \Hom(TN,THL)=\Hom(TN,HL)=\Hom(TTN,L)=\Hom(TN,L)=\Hom(TN,TL),
\]
so \(TL\to THL\) is an isomorphism, and in the same way \(HTL\to HL\) is one. Hence \(H\) and \(T\) induce inverse equivalences between \(\mathcal{C}'(\mathcal{M})\) and \(\mathcal{C}''(\mathcal{M})\).

For \(\mathcal{M}=\Ab\) we have \(\mathcal{C}'(\Ab)=\mathcal{C}'\), so the pairing identifies \(\mathcal{Q}\) with \(\uHom_!(\mathcal{P},\Ab)\), and by symmetry \(\mathcal{P}\) with \(\uHom_!(\mathcal{Q},\Ab)\). So \(\mathcal{P}\) is reflexive with dual \(\mathcal{Q}\).

\emph{\textup{(i)} implies \textup{(ii)}.}
How does the duality yield an ideal? We use the two steps in Kanda's proof \cite[Lemmas~3.3 and~3.4, Theorem~3.5]{Kanda2024}. Choose a generator \(U\) of \(\mathcal{P}\) and put \(\Lambda=\End(U)\). By Popescu and Gabriel \cite{PopescuGabriel1964}, as in the discussion of~\eqref{eq:vi1-generator-formula}, there is an exact quotient \(q\colon\Mod\Lambda\to\mathcal{P}\) with fully faithful right adjoint \(s=\Hom(U,-)\). Here the modules are right modules, \(q\Lambda=U\) and the unit at \(\Lambda\) is invertible.

We first lift the identity of \(\mathcal{P}\) to a functor \(H\colon\mathcal{P}\to\Mod\Lambda\) preserving direct limits. In the notation of Kanda's Lemma~3.3 the localizing subcategory determined by the second factor alone is \(\mathcal{Z}\), contained in the localizing subcategory \(\mathcal{Y}\) generated by the relations on either factor. Thus in the last diagram the upper quotient is by \(\mathcal{Z}\), the lower by \(\mathcal{Y}\). This direction gives the required essential surjectivity. To spell out the lift from the pairing over \(\Z\), we use the tensor adjunction in Di~Liberti and Ramos Gonz\'alez \cite[\S\S3.1.2 and 3.2.1, formula~(6)]{DiLibertiRamos2022}. In their notation \(q=g^*\), \(s=g_*\) define a flat morphism \(g\) because \(q\) is a left exact left adjoint. For the tensor product of Grothendieck categories over a commutative ring the right adjoint \((1\boxtimes g)_*\) acts on continuous functors by postcomposition with \(s\). We verify this formula here in the coordinates of the pairing. In particular we must identify its left adjoint on the side of functors out of \(\mathcal{P}\).

For an abelian topos \(\mathcal{M}\), write \(D_{\mathcal{M}}\) for the equivalence in~(i). Under this equivalence the direct limit preserving functor
\[
  E_{G,m}\colon X\longmapsto\langle X,G\rangle\otimes m
\]
represents evaluation against \(m\) at \(G\). Indeed, by~\eqref{eq:vi4-ab-dual-pair-functor},
\[
  \Hom(E_{G,m},F)=\Hom_{\mathcal{M}}(m,D_{\mathcal{M}}F(G)).
\]
These are the elementary tensors in the description of
\(\mathcal{Q}\boxtimes\mathcal{M}\) by continuous functors on \(\mathcal{Q}^{\op}\).
Compare Brandenburg, Chirvasitu and Johnson-Freyd \cite[Lemma~2.6 and Remark~2.7]{BrandenburgChirvasituJohnsonFreyd2015} over a field. In particular with \(\mathcal{M}=\Ab\) the pairing identifies \(\mathcal{Q}\) with \(\uHom_!(\mathcal{P},\Ab)\), since the displayed formula identifies \(D_{\Ab}E_{G,\Z}\) with \(\Hom_{\mathcal{Q}}(-,G)\) and every continuous \(\mathcal{Q}^{\op}\to\Ab\) is representable.

For \(\mathcal{M}=\Mod\Lambda\), let \(m\) range over finite free modules and \(G\) over a small full dense subcategory of \(\mathcal{Q}\), for example the presentable objects of a fixed sufficiently large regular rank up to isomorphism. The functor \((G,m)\mapsto E_{G,m}\) on these pairs is dense. Indeed, maps between the displayed Hom functors of the two variables are exactly maps between the corresponding \(D_{\mathcal{M}}F\). Evaluation on finite free modules recovers a module and all its maps, and the continuous functors carry presentations of \(G\) by direct limits to inverse limits. Full faithfulness of \(D_{\mathcal{M}}\) now gives density. In particular each \(F\) is the direct limit of the \(E_{G,m}\) mapping to it.

Under \(D\), postcomposition by \(s\) on the continuous functor categories gives a fully faithful functor \(R\) on the other side, defined by \(D_{\Mod\Lambda}R\Phi=sD_{\mathcal{P}}\Phi\) up to natural isomorphism. It is right adjoint to postcomposition by \(q\). In fact
\[
  \Hom(E_{G,m},R\Phi)=\Hom_{\mathcal{P}}(qm,D_{\mathcal{P}}\Phi(G))
       =\Hom(qE_{G,m},\Phi),
\]
since \(q\) preserves the tensoring by abelian groups. Both ends take direct limits in the first argument to inverse limits, so density gives the adjunction. Its counit is invertible. Take \(H=R(\id_{\mathcal{P}})\), so \(qH\simeq\id_{\mathcal{P}}\).

Now \(Hq\) is tensoring with the bimodule \(B=Hq(\Lambda)\), by evaluation on free presentations. The isomorphism \(qB\simeq q\Lambda\) gives by adjunction a map \(B\to sq\Lambda=\Lambda\), compatible with left multiplication by naturality. Its image \(I\) is an ideal. Applying \(q\) gives an isomorphism, so \(q(\Lambda/I)=0\), and hence \(qM=0\) whenever \(MI=0\). Conversely, \(qM=0\) implies \(M\otimes_\Lambda B=0\), which surjects onto \(MI\). Finally \(\Lambda/I^2\) is an extension of two modules killed by \(I\), so lies in the kernel too. This gives \(I=I^2\).

\emph{The equivalence of \textup{(ii)} and \textup{(iii)}.}
This is Roos's criterion \cite[Theorem~1]{Roos1965Quotients}, in the form given by Kanda \cite[Remarks~2.27--2.28 and Theorem~2.29]{Kanda2019Products}. Here is a proof. In~(ii) use the quotient \(q\) there and its section functor \(s\). The kernel is closed under products. Hence the product of any family of unit maps \(M\to sqM\) becomes invertible under \(q\), since products of modules are exact. As \(s\) preserves products, \(q\) preserves them too. For a family of epimorphisms apply \(s\), take their product and apply \(q\). Each cokernel after \(s\) lies in the kernel, so the resulting product is epic. This proves \(\mathrm{AB4}^*\). To obtain \(\mathrm{AB6}\), lift the subobjects by \(s\), use the formula for modules and apply \(q\). Exactness and preservation of sums and products suffice for \(q\) to preserve all the sums and intersections in the formula.

Conversely, assume~(iii) and again take \(q\) from a generator \(U\). Consider right ideals \(J\subseteq\Lambda\) such that \(qJ=U\) inside \(q\Lambda\). They are closed under arbitrary intersections. Indeed, given such \(J_j\), write \(U\) for each \(j\) as the directed union of the images of maps \(U^{n_j}\to U\) with finite rows of entries in \(J_j\). This works by applying \(q\) to finite sets of generators of subideals of \(J_j\). By \(\mathrm{AB6}\), \(U\) is the sum of the intersections \(V\) of these images for all choices of one row per \(j\). Pull each row back to \(V\). The resulting epimorphisms onto \(V\) have a common refinement \(E\to V\) which is epic, by pulling their product back along the diagonal and using \(\mathrm{AB4}^*\). For every map \(U\to E\) the composite \(U\to E\to V\to U\) belongs to every \(J_j\), since it factors through each chosen row. As \(U\) generates, \(V\) is contained in \(q(\bigcap_j J_j)\). Taking the sum proves the assertion.

Let \(I\) be the least of these right ideals. A module is killed by \(q\) precisely when all its cyclic submodules are, hence precisely when each element is annihilated by \(I\). Applying this to \(\Lambda/I\) gives \(\Lambda I\subseteq I\). The extension argument above gives \(I^2=I\), proving~(ii).
\end{proof}

The next example shows how far such an abelian topos can be from an algebraic one.

\begin{example}\label{ex:vi4-ab-almost-modules}
Let \(V\) be a valuation ring whose value group is a dense subgroup of \(\mathbb{R}\), and let \(\mathfrak{m}\) be its maximal ideal. Then \(\mathfrak{m}^2=\mathfrak{m}\), and the quotient of the category of \(V\)-modules by the modules annihilated by \(\mathfrak{m}\) satisfies the conditions of Theorem~\ref{thm:vi4-ab-reflexive}, with itself as dual. This is the category of almost \(V\)-modules. Stefanich shows that for the value group \(\mathbb{Z}[1/2]\) it has no projective objects except~\(0\) \cite[Example~3.1.24]{Stefanich2025}. We show that it does not even have objects of finite presentation except~\(0\), so that it is not algebraic.

Since \(\mathfrak{m}\) is flat and \(\mathfrak{m}^2=\mathfrak{m}\), we have \(\mathfrak{m}\otimes_V\mathfrak{m}=\mathfrak{m}\), and the quotient is equivalent to the category \(\mathcal{C}\) of the \(V\)-modules \(X\) for which \(\mathfrak{m}\otimes_VX\to X\) is bijective. This category is closed under direct limits. Choose \(\varepsilon_0,\varepsilon_1,\ldots\) in \(\mathfrak{m}\), different from zero, such that \(\mathfrak{m}\) is the increasing union of the ideals \(\varepsilon_nV\). Then \(X=\mathfrak{m}\otimes_VX\) is the direct limit of a sequence of copies of \(X\), and the canonical map from the \(n\)th copy to \(X\) is the multiplication by \(\varepsilon_n\). Suppose that \(X\) is of finite presentation in \(\mathcal{C}\), that is, that \(\Hom(X,-)\) commutes with filtered direct limits. Then \(\id_X=\varepsilon_ns\) for some \(n\) and some \(s\colon X\to X\). So \(\varepsilon_n\) is invertible on \(X\). Every element of \(V\) different from zero divides a power of \(\varepsilon_n\), so \(X\) is a vector space over the field of fractions \(K\) of \(V\). If \(X\ne0\), then \(K\) is a direct summand of \(X\), and so \(K\) is of finite presentation in \(\mathcal{C}\) too. But \(K\) is the union of the submodules \(\varepsilon_0^{-n}\mathfrak{m}\), which belong to \(\mathcal{C}\). So \(K=\varepsilon_0^{-n}\mathfrak{m}\) for some \(n\), and hence \(K=\mathfrak{m}\), a contradiction.
\end{example}

We do not know whether every reflexive abelian topos satisfies the conditions of Theorem~\ref{thm:vi4-ab-reflexive}. Brandenburg, Chirvasitu and Johnson-Freyd study a weaker notion, for which the dual \(\uHom_!(\mathcal{P},\Ab)\) need not be an abelian topos. In their sense, the comodules over every coalgebra of countable dimension over a field form a reflexive category, which in general is not dualizable \cite[Theorem~1.3 and Corollary~1.7]{BrandenburgChirvasituJohnsonFreyd2015}.

\subsection*{Change of coefficients}

Let \(P\) be a small \(k\)-additive category, and let \(u\colon\mathcal{M}\to\mathcal{M}'\) be a \(k\)-linear functor between categories of coefficients that commutes with small inverse limits. Let \(u^P\colon P^{\&}_{\mathcal{M}}\to P^{\&}_{\mathcal{M}'}\) be the composition with \(u\). On scan~125 of cote~134-6 Grothendieck states the formula
\begin{equation}\label{eq:vi4-ab-change-coefficients}
  Ru\bigl(R\Hom_k(L_{\bullet},F^{\bullet})\bigr)\;\simeq\;R\Hom_k\bigl(L_{\bullet},Ru^P(F^{\bullet})\bigr)
\end{equation}
for the case that the \(k\)-modules \(\Hom_P(x,y)\) are flat. This is not sufficient in general.

\begin{proposition}\label{prop:vi4-ab-change-coefficients}
Suppose that \(\mathcal{M}\) and \(\mathcal{M}'\) are complete and cocomplete \(k\)-linear abelian categories that satisfy \(\mathrm{AB4}^*\) and have enough \(k\)-coflat injectives. Let \(L_{\bullet}\in D^-(P^{\&})\) and \(F^{\bullet}\in D^+(P^{\&}_{\mathcal{M}})\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The formula~\eqref{eq:vi4-ab-change-coefficients} holds in each of the following cases: the modules \(\Hom_P(x,y)\) are projective; or they are flat and filtered direct limits in \(\mathcal{M}\) are exact; or the functor \(u\) is exact.
\item It does not hold for \(k=\mathbb{Z}\), \(P\) the small \(\mathbb{Z}\)-additive category of the vector spaces \(\mathbb{Q}^n\) (\(n\ge0\)), \(\mathcal{M}=\Ab^{\op}\), \(\mathcal{M}'=\Ab\), \(u=\Hom_{\mathbb{Z}}(-,\mathbb{Z})\) and \(L_{\bullet}=F^{\bullet}=\mathbb{Q}\).
\end{enumerate}
\end{proposition}

\sourcecredit{Corrects cote~134-6, scan~125. Grothendieck adds there that the natural assumption would be that the modules \(\Hom_P(x,y)\) are projective.}

\begin{proof}
(a) We may assume that \(L_{\bullet}\) consists of projective objects, and that \(F^{\bullet}\) is a complex \(I^{\bullet}\) of injective objects of \(P^{\&}_{\mathcal{M}}\). In the first two cases \(I^q(x)\) is injective in \(\mathcal{M}\) for all \(x\in P\). In the first case this is Proposition~\ref{prop:vi4-ab-kflat-coflat}(c). In the second case the left adjoint \(m\mapsto m\otimes_k\Hom_P(-,x)\) of the evaluation at \(x\) is exact, because every \(\Hom_P(y,x)\) is a filtered direct limit of free modules of finite type, and so the evaluation at \(x\) preserves injective objects. The object \(\Hom_k(L_p,I^q)\) is a direct factor of a product of objects \(I^q(x_i)\), so it is injective in \(\mathcal{M}\). Therefore
\[
  Ru\bigl(R\Hom_k(L_{\bullet},I^{\bullet})\bigr)=u\bigl(\Hom_k^{\bullet\bullet}(L_{\bullet},I^{\bullet})\bigr)=\Hom_k^{\bullet\bullet}(L_{\bullet},u^P(I^{\bullet}))=R\Hom_k\bigl(L_{\bullet},Ru^P(I^{\bullet})\bigr).
\]
If \(u\) is exact, then so is \(u^P\), and the formula follows from \(u(\Hom_k(L_p,F^q))=\Hom_k(L_p,u^P(F^q))\).

(b) The categories \(\Ab^{\op}\) and \(\Ab\) satisfy the assumptions. The \(\mathbb{Z}\)-coflat injective objects of \(\Ab^{\op}\) are the free abelian groups. The groups \(\Hom_P(x,y)\) are vector spaces over \(\mathbb{Q}\), so they are flat over \(\mathbb{Z}\). The category \(P^{\&}\) is the category of vector spaces over \(\mathbb{Q}\), and \(P^{\&}_{\mathcal{M}}\) is its opposite. (Here \(P\) also has the diagonal map \(P\to P\otimes_{\mathbb{Z}}P\) that Grothendieck assumes in this remark, since \(\mathbb{Q}\otimes_{\mathbb{Z}}\mathbb{Q}=\mathbb{Q}\).) The object \(L=\mathbb{Q}\) of \(P^{\&}\) is representable, so \(R\Hom_k(L,F)\) is the group \(\mathbb{Q}\), viewed as an object of \(\Ab^{\op}\), and
\[
  Ru\bigl(R\Hom_k(L,F)\bigr)=R\Hom_{\mathbb{Z}}(\mathbb{Q},\mathbb{Z})
\]
has the non-zero cohomology group \(\Ext^1_{\mathbb{Z}}(\mathbb{Q},\mathbb{Z})\). On the other hand, \(u^P=0\), because \(\Hom_{\mathbb{Z}}(W,\mathbb{Z})=0\) for every vector space \(W\) over \(\mathbb{Q}\). So the right-hand side of~\eqref{eq:vi4-ab-change-coefficients} is zero.
\end{proof}

\section{Relative homology and base change}\label{sec:vi4-ab-relative}

Let \(f\colon A\to B\) be a functor between small categories. The inverse image \(f^*\) of presheaves of modules has a left adjoint \(f_!\) and a right adjoint \(f_*\). On scans~14--16 and~27--37 of cote~134-8 Grothendieck studies the derived functors \(Lf_!\) and \(Rf_*\). He finds that \(Rf_*\) commutes with the localizations \(B/b\to B\), whereas \(Lf_!\) commutes with the projections \(b\backslash B\to B\), which he calls colocalizations. For this reason some formulas that he had written down on scan~60 of cote~134-6 cannot be true, and he takes them back. In this section we show what is true.

\begin{proposition}\label{prop:vi4-ab-relative-triple}
Let \(f\colon A\to B\) be a functor between small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The adjoints \(f_!\) and \(f_*\) of \(f^*\colon\PSh_k(B)\to\PSh_k(A)\) are given by
\[
  (f_!M)(b)=\colim_{(b\backslash A)^{\op}}M(a),\qquad (f_*M)(b)=\lim_{(A/b)^{\op}}M(a),
\]
where \(b\backslash A\) is the category of the pairs \((a,\,b\to f(a))\), and \(A/b\) is that of the pairs \((a,\,f(a)\to b)\). There are derived functors \(Lf_!\) on \(D^-(\PSh_k(A))\) and \(Rf_*\) on \(D^+(\PSh_k(A))\). They are left and right adjoint to \(f^*\), and both can be extended to unbounded complexes \cite{Spaltenstein1988}. One has
\begin{equation}\label{eq:vi4-ab-stalk-formulas}
  (Lf_!M)(b)\simeq LH_{\bullet}\bigl(b\backslash A,M|_{b\backslash A}\bigr),\qquad
  (Rf_*M)(b)\simeq R\Gamma_{A/b}\bigl(M|_{A/b}\bigr).
\end{equation}
\item Let \(\mathcal{O}_A\) and \(\mathcal{O}_B\) be presheaves of commutative rings on \(A\) and \(B\), and let \(f^{-1}\mathcal{O}_B\to\mathcal{O}_A\) be a homomorphism. The functor \(f^*=\mathcal{O}_A\otimes_{f^{-1}\mathcal{O}_B}f^{-1}(-)\) from the \(\mathcal{O}_B\)-modules to the \(\mathcal{O}_A\)-modules has a left adjoint \(f_!\) if and only if it commutes with small inverse limits. If \(A\) and \(B\) have only one arrow, one has a homomorphism of rings \(R\to S\). Then the condition means that \(S\) is a projective \(R\)-module of finite type.
\item Let \(R\) be a commutative \(k\)-algebra. If one forms \(Lf_!\) for presheaves of \(R\)-modules, one obtains the same as for the underlying presheaves of \(k\)-modules.
\item For other rings this is not true in general, even if \(\mathcal{O}_B\) is constant and \(f_!\) exists. Let \(A_0\) be a finite ordered set with \(|A_0|\simeq S^1\), let \(A\) be the ordered set obtained from it by adding a greatest element \(\varepsilon\), and let \(B\) have only one arrow. Let \(M\) be the presheaf on \(A\) with the value \(\Z\) on \(A_0\) and \(0\) at \(\varepsilon\), and let \(\mathcal{O}_A=\Z_A\oplus M\) with \(M^2=0\), \(\mathcal{O}_B=\Z\). Then \(\mathcal{O}_A\) is a projective \(\mathcal{O}_A\)-module, so \(L_1f_!(\mathcal{O}_A)=0\), but \(H_1(A,\mathcal{O}_A)=\Z\). It is also not true if \(A\) and \(B\) have only one arrow, \(\mathcal{O}_B\) is a field \(k\), \(\mathcal{O}_A=S=k[x,y]/(x,y)^2\) and \(N=S/(x,y)\). Then \(f_!(N)\) has dimension \(2\) over \(k\), and \(N\) has dimension~\(1\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-8, scans~14--16, 27--29 and~32--33. On scan~27 he says that \(Lf_!\) is defined for all morphisms of ringed categories; by~\textup{(b)} there is a condition. The first example in~\textup{(d)} is the one that he describes on scan~29.}

\begin{proof}
(a) The formulas for \(f_!\) and \(f_*\) are those for the Kan extensions along \(f^{\op}\). In particular \(f_!(k[h_a])=k[h_{f(a)}]\). Let \(j\colon A/b\to A\) be the projection. The left adjoint of \(j^*\) is given by \((j_!G)(a)=\bigoplus_{w\colon f(a)\to b}G(a,w)\). It is exact, so \(j^*\) takes injective presheaves to injective ones. Let \(M\to I^{\bullet}\) be an injective resolution. Then \((f_*I^{\bullet})(b)=\Gamma(A/b,j^*I^{\bullet})\) represents \(R\Gamma_{A/b}(j^*M)\). Now let \(c\colon b\backslash A\to A\) be the projection. The right adjoint of \(c^*\) is given by \((c_*G)(a)=\prod_{w\colon b\to f(a)}G(a,w)\). It is exact, so \(c^*\) takes projective presheaves to projective ones. For a projective resolution \(Q_{\bullet}\to M\) the complex \((f_!Q_{\bullet})(b)=\colim_{(b\backslash A)^{\op}}c^*Q_{\bullet}\) therefore represents \(LH_{\bullet}(b\backslash A,c^*M)\).

(b) The functor \(f^*\) commutes with direct limits, and both categories of modules are locally presentable. So the first statement is the adjoint functor theorem. The functor \(M\mapsto S\otimes_RM\) is left exact if and only if \(S\) is flat, and it commutes with products if and only if \(S\) is of finite presentation. A flat module of finite presentation is projective of finite type. If \(S\) is projective of finite type and \(S^{\vee}=\Hom_R(S,R)\), then \(S\otimes_RM=\Hom_R(S^{\vee},M)\), and the left adjoint is \(f_!(N)=S^{\vee}\otimes_SN\).

(c) It is enough to show that the presheaves \(R[h_a]\) are acyclic for the functor \(f_!\) that is formed over~\(k\). Let \(Q_{\bullet}\to R\) be a resolution by free \(k\)-modules. Then \(Q_{\bullet}\otimes_kk[h_a]\) is a projective resolution of \(R[h_a]\) over \(k\). Its image under \(f_!\) is \(Q_{\bullet}\otimes_kk[h_{f(a)}]\), and this is a resolution of \(R[h_{f(a)}]\).

(d) The groups \(\mathcal{O}_A(a)\) are free of finite rank. So \(V\mapsto\mathcal{O}_A\otimes V\) commutes with inverse limits, and \(f_!\) exists. Since \(\varepsilon\) is the final object of \(A\), we have \(\Hom(\mathcal{O}_A,N)=\Gamma(A,N)=N(\varepsilon)\) for every \(\mathcal{O}_A\)-module \(N\). This is exact in \(N\), so \(\mathcal{O}_A\) is projective. Let \(j\colon A_0\to A\) be the inclusion. Then \(M=j_!(\Z_{A_0})\). The functor \(j_!\) is exact and takes projective presheaves to projective ones, so \(LH_{\bullet}(A,M)\simeq LH_{\bullet}(A_0,\Z_{A_0})\). Since \(H_1(A,\Z_A)=0\), we get \(H_1(A,\mathcal{O}_A)=H_1(A,M)=H_1(S^1;\Z)=\Z\). In the second example \(f_!(N)=S^{\vee}\otimes_SN\) with \(S^{\vee}=\Hom_k(S,k)\). Its dual is \(\Hom_S(N,S)\), that is, the space of the elements of \(S\) that are annihilated by \(x\) and~\(y\). It has the basis \(x\),~\(y\).
\end{proof}

\begin{proposition}\label{prop:vi4-ab-base-change}
Let
\[
\begin{tikzcd}[row sep=small, column sep=normal]
  A' \ar[r, "h'"] \ar[d, "f'"'] & A \ar[d, "f"] \\
  B' \ar[r, "h"'] & B
\end{tikzcd}
\]
be a cartesian square of small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(h\) is a discrete fibration, for example a localization \(B/b\to B\), then the morphism \(h^*Rf_*\to Rf'_*h'^*\) is an isomorphism on \(D^+(\PSh_k(A))\).
\item If \(h\) is a discrete opfibration, for example a projection \(b\backslash B\to B\), then the morphism \(Lf'_!h'^*\to h^*Lf_!\) is an isomorphism on \(D^-(\PSh_k(A))\).
\item In general \(Lf_!\) does not commute with the localizations \(B/b\to B\), and \(Rf_*\) does not commute with the projections \(b\backslash B\to B\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-8, scans~30--32.}

\begin{proof}
(a) Let \(b'\in B'\) and \(b=h(b')\). Since \(h\) is a discrete fibration, every arrow \(f(a)\to b\) is the image of exactly one arrow of \(B'\) with target~\(b'\). So \(h'\) induces an isomorphism \(A'/b'\to A/b\). By~\eqref{eq:vi4-ab-stalk-formulas} both sides have the value \(R\Gamma_{A/b}(M|_{A/b})\) at~\(b'\).

(b) In the same way \(b'\backslash A'\to b\backslash A\) is an isomorphism, and both sides have the value \(LH_{\bullet}(b\backslash A,M|_{b\backslash A})\) at~\(b'\).

(c) Let \(f\colon A\to B\) be the functor of Theorem~\ref{thm:vi4-ab-withdrawal}(b) below, and let \(h\) be the inclusion of \(B/0=\{0\}\) in~\(B\). Then \(A'=A_0\), and \(Lf'_!(k_{A_0})=LH_{\bullet}(A_0,k)\) is not isomorphic to~\(k\). But \((Lf_!(k_A))(0)\simeq k\), because \(0\backslash A=A\) has a final object. For \(Rf_*\) one takes the opposite categories.
\end{proof}

\begin{theorem}\label{thm:vi4-ab-withdrawal}
Let \(f\colon A\to B\) be a functor between small categories and \(k\) a commutative ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(F'_{\bullet}\in D^-(\PSh_k(A))\) and \(K^{\bullet}\in D^+(\PSh_k(B))\) one has
\[
  R\Hom_k\bigl(Lf_!(F'_{\bullet}),K^{\bullet}\bigr)\simeq R\Hom_k\bigl(F'_{\bullet},f^*K^{\bullet}\bigr).
\]
\item The formulas
\begin{equation}\label{eq:vi4-ab-false-sheafified}
\begin{aligned}
  Rf_*\bigl(f^*K^{\bullet}\bigr)&\overset{?}{\simeq}R\uHom_k\bigl(Lf_!(k_A),K^{\bullet}\bigr),\\
  Rf_*\bigl(R\uHom_k(F'_{\bullet},f^*K^{\bullet})\bigr)&\overset{?}{\simeq}R\uHom_k\bigl(Lf_!(F'_{\bullet}),K^{\bullet}\bigr)
\end{aligned}
\end{equation}
of scan~60 of cote~134-6 are not true in general. Let \(A_0\) be a small category with \(H^i(A_0,k)\ne0\) for some \(i>0\), and let \(A\) be obtained from \(A_0\) by adding a final object~\(\varepsilon\). Let \(B\) be the ordered set \(\{0<1\}\), and let \(f\) send \(A_0\) to \(0\) and \(\varepsilon\) to~\(1\). For \(K^{\bullet}=k_B\) and \(F'_{\bullet}=k_A\) the right sides are isomorphic to \(k_B\). But at the object \(0\) the left sides have the cohomology group \(H^i(A_0,k)\) in degree~\(i\).
\item For a given functor \(f\) the second formula of~\eqref{eq:vi4-ab-false-sheafified} holds for all \(F'_{\bullet}\in D^-(\PSh_k(A))\) and \(K^{\bullet}\in D^+(\PSh_k(B))\) if and only if \(Lf_!\) commutes with all localizations \(B/b\to B\). This is so if \(f\) is a fibration, and also if \(B\) is a groupoid.
\end{enumerate}
\end{theorem}

\sourcecredit{Cote~134-6, scan~60; cote~134-8, scans~35--36, where Grothendieck takes the formulas back. The example in~\textup{(b)} is his.}

\begin{proof}
(a) Since \(f^*\) is exact, \(f_!\) takes projective presheaves to projective ones. Let \(Q_{\bullet}\to F'_{\bullet}\) be a projective resolution. Both sides are represented by \(\Hom_k(f_!Q_{\bullet},K^{\bullet})=\Hom_k(Q_{\bullet},f^*K^{\bullet})\).

(b) Since \(\varepsilon\) is a final object, \(k_A=k[h_{\varepsilon}]\) is projective, and \(Lf_!(k_A)=k[h_{f(\varepsilon)}]=k[h_1]=k_B\). So the right sides are \(R\uHom_k(k_B,k_B)\simeq k_B\). The left sides are \(Rf_*(k_A)\). As \(A/0=A_0\), we have \(H^i(Rf_*(k_A))(0)=H^i(A_0,k)\) by~\eqref{eq:vi4-ab-stalk-formulas}.

(c) Let \(b\in B\), let \(j\colon B/b\to B\) be the projection, and let \(f'\colon A/b\to B/b\) be the functor induced by~\(f\). By Proposition~\ref{prop:vi4-ab-base-change}(a), by~\eqref{eq:vi4-ab-rhom-ruhom}, and by~(a) for \(f'\), the value of the left side at \(b\) is
\begin{align*}
  R\Gamma_{A/b}\bigl(R\uHom_k(F'_{\bullet}|_{A/b},f'^*j^*K^{\bullet})\bigr)
  &\simeq R\Hom_k\bigl(F'_{\bullet}|_{A/b},f'^*j^*K^{\bullet}\bigr)\\
  &\simeq R\Hom_k\bigl(Lf'_!(F'_{\bullet}|_{A/b}),j^*K^{\bullet}\bigr).
\end{align*}
The value of the right side at \(b\) is \(R\Hom_k(j^*Lf_!(F'_{\bullet}),j^*K^{\bullet})\). Let \(C\) be the cone of the morphism \(Lf'_!(F'_{\bullet}|_{A/b})\to j^*Lf_!(F'_{\bullet})\). The left adjoint of \(j^*\) is given by \((j_!G)(x)=\bigoplus_{w\colon x\to b}G(x,w)\). It is exact, and \(j_!G=0\) only if \(G=0\). So the two values agree for all \(K^{\bullet}\) if and only if \(R\Hom_k(j_!C,K^{\bullet})=0\) for all~\(K^{\bullet}\). If \(j_!C\) had cohomology different from zero, one could take the highest degree \(m\) in which it occurs, and for \(K^{\bullet}\) the presheaf \(H^m(j_!C)\) in degree~\(m\). Then the morphism \(j_!C\to K^{\bullet}\) would not be zero. So the condition means that \(j_!C=0\), that is, \(C=0\).

If \(f\) is a fibration, the inclusion of the fiber \(A_b\) in \(b\backslash A\) has a right adjoint. So \((Lf_!M)(b)\simeq LH_{\bullet}(A_b,M|_{A_b})\). The functor \(f'\) is a fibration with the same fibers, and hence \(Lf_!\) commutes with the localizations. If \(B\) is a groupoid, the functors \(B/b\to B\) are also discrete opfibrations, and one can apply Proposition~\ref{prop:vi4-ab-base-change}(b).
\end{proof}

\section{Duality and the six operations on ordered sets}\label{sec:vi4-ab-posets}

On scans~15--27 of cote~134-8 \cite{GrothCote134-8} Grothendieck compares two notions of proper and smooth functors \(f\colon A\to B\) between small categories. The first one is cohomological. It says that certain base change morphisms for \(Rf_*\) are isomorphisms, and the functor \(A\mapsto A^{\op}\) exchanges proper and smooth; see Chapter~\ref{ch:vi5-derivator-beginnings} and \cite{Malt2005Book}. The second one belongs to a theory of duality as in the work of Verdier, with a right adjoint \(f^!\) of \(Rf_*\) for proper functors, and with a dualizing complex \(p^!(k_e)\). Grothendieck remarks that for a finite ordered set \(I\) the spaces \(|I|\) and \(|I^{\op}|\) are the same. So for ordered sets the second theory should be self-dual, and it should be the theory of the constructible sheaves on the polyhedron~\(|I|\). The case of a manifold with two strata was treated in Section~\ref{sec:vi4-two-strata} of Chapter~\ref{ch:vi4-letters-to-breen} (Propositions~\ref{prop:vi4-six-operations} and~\ref{prop:vi4-two-strata-duality}).

\subsection*{Dualizing complexes on finite ordered sets}

Let \(I\) be a finite ordered set. We call a subset \(U\) open if \(x\le y\) and \(y\in U\) imply \(x\in U\), and write \(I_{\mathrm{Alex}}\) for \(I\) with this topology. The smallest open neighborhood of \(x\) is \(I_{\le x}=\{y\in I\mid y\le x\}\). The sheaves of \(k\)-modules on \(I_{\mathrm{Alex}}\) are the presheaves on \(I\), and \(k[h_x]\) is the constant sheaf on \(I_{\le x}\), extended by zero. Let
\[
  \pi_I\colon|I|\longrightarrow I_{\mathrm{Alex}}
\]
be the map that sends the interior points of a simplex \(x_0<x_1<\cdots<x_n\) to~\(x_0\). It is continuous, because for every \(y\) the simplices with \(x_0\not\le y\) form a subcomplex.

Let \(K\) be a finite simplicial complex, let \(\operatorname{sd}(K)\) be the set of its nonempty simplices, ordered by inclusion, and let \(I=\operatorname{sd}(K)^{\op}\). So \(\sigma\le\tau\) in \(I\) means that \(\tau\) is a face of~\(\sigma\). Then \(|I|\) is the barycentric subdivision of \(|K|\), and \(\pi_I^{-1}(\sigma)\) is the interior of the simplex~\(\sigma\). The functor
\begin{equation}\label{eq:vi4-ab-exodromy-poset}
  \pi_I^*\colon D(\PSh_k(I))\longrightarrow D_{\mathrm{constr}}\bigl(|K|,\Mod_k\bigr)
\end{equation}
is an equivalence. Here the cohomology sheaves on the right are locally constant on each open simplex. For the underlying description by exit paths see Lurie \cite[Proposition~A.6.8 and Theorems~A.6.10 and~A.9.3]{LurieHA}. In particular the space of exit paths from a fixed point of an open face to a fixed point of the open simplex containing it in its closure is contractible. The exit category is the face order \(I^{\op}\). The exodromy theorem there concerns sheaves of spaces. For homotopy invariance under stratified homotopy equivalences see \cite[arXiv v5, Example~5.20 and Corollary~5.22]{HainePortaTeyssier2023}, and for passing to stable coefficients with a finite set of strata see \cite[Corollary~4.1.15]{HainePortaTeyssier2026}.

Here is also a reduction for ordinary complexes. Proposition~\ref{prop:vi4-ab-stratum-fibers}(a) below gives the bounded assertion for every finite ordered set. For the unbounded assertion check the unit and counit of \(\pi_I^*\dashv R\pi_{I*}\) in degree \(i\). Each inverse image of a smallest open neighborhood is open in the polyhedron and hence closed in an open subset of some \(\mathbb R^N\). Direct image by this closed embedding is exact and preserves injectives. Thus sections there have cohomological dimension at most \(N\) by \cite[Proposition~3.2.2]{KashiwaraSchapira1990}. Apply that proposition to abelian sheaves, as its Convention~3.0 assumes finite global dimension. Forgetting the \(k\)-action preserves a flabby resolution and computes the underlying cohomology groups for any \(k\). The stalks of \(R\pi_{I*}\) are computed by these sections. By \cite[Tag~07K7, part~(4)]{StacksProject} one can first truncate above \(i\) and then below \(i-N\) without changing the answer in degree \(i\). The inverse image is exact and both truncations preserve constructibility. Naturality therefore reduces both maps in this degree to the bounded assertion.

Let \(D^b_{\mathrm{perf}}(\PSh_k(I))\) be the category of the complexes \(F\) for which all \(F(x)\) are perfect complexes of \(k\)-modules. An object \(R^{\bullet}\) of this category is called a \emph{dualizing complex} if the morphism
\[
  F\longrightarrow R\uHom_k\bigl(R\uHom_k(F,R^{\bullet}),R^{\bullet}\bigr)
\]
is an isomorphism for all \(F\) in \(D^b_{\mathrm{perf}}(\PSh_k(I))\). On scan~25 of cote~134-8 Grothendieck asks whether there is always a dualizing complex, and whether \(p^!(k_e)\) is one, where \(p\) is the projection to the final category~\(e\). For finite ordered sets he expects that \(p^!(k_e)\) is a dualizing complex and that this is easy to show. In general the answer to both questions is no, even for finite ordered sets. But if \(I\) is the set of the simplices of a complex, with the order opposite to inclusion, then \(p^!(k_e)\) is a dualizing complex. For \(k=\Z\) this is known.

In comparing conventions put \(P=I^{\op}\). Then \(a\le b\) in \(P\) means that \(a\) lies in the closure of \(b\). The open sets are upward closed in \(P\) and the closed points are the \emph{maximal} elements of \(I\). Thus the first vertex in our formula for \(\pi_I\) is the last in the order of \(P\).

Over \(\Z\) the \emph{global dualizing complex} \(D_P\) of Sancho de Salas and Torres Sancho is \(p^!(\Z_e)\), whether or not it gives biduality. Their condition that \(D_P\) be canonical is exactly our condition that it be dualizing. Indeed, bounded complexes with finitely generated stalk cohomology are stalkwise perfect over \(\Z\). Even for their test on complexes with finitely generated cohomology in each degree it suffices to test the copies of \(\Z\) supported at single points \cite[Proposition~4.4]{SanchoTorres2025}.

The question on typescript p.~578 also mentions locally finite ordered sets of finite combinatorial dimension. We treat the finite case. The comment that follows there about intersection complexes is a separate question.

\begin{theorem}\label{thm:vi4-ab-poset-duality}
Let \(k\) be a commutative ring different from zero, let \(I\) be a finite ordered set, and let \(p\colon I\to e\) be the projection.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(Rp_*=R\Gamma_I\colon D(\PSh_k(I))\to D(\Mod_k)\) commutes with direct sums and has a right adjoint \(p^!\). For \(K\in D(\Mod_k)\) and \(x\in I\) one has
\begin{equation}\label{eq:vi4-ab-pshriek-formula}
  (p^!K)(x)\simeq R\Hom_k\bigl(R\Gamma_I(k[h_x]),K\bigr)\simeq R\Hom_k\bigl(C^{\bullet}(|I|,|I\smallsetminus I_{\le x}|;k),K\bigr).
\end{equation}
In particular the value of \(p^!(k_e)\) at \(x\) is the complex of relative chains \(C_{\bullet}(|I|,|I\smallsetminus I_{\le x}|;k)\), and \(p^!(k_e)\) belongs to \(D^b_{\mathrm{perf}}(\PSh_k(I))\). For an infinite discrete category, and for the group \(\Z/2\) and \(k=\F_2\), there is no right adjoint of this kind.
\item For \(I=\{0<1\}\) the complex \(p^!(k_e)\) is not dualizing, but \(k[h_0]\) is a dualizing complex.
\item For \(I=\{0<1<2\}\) there is no dualizing complex.
\item If \(I=\operatorname{sd}(K)^{\op}\) for a finite simplicial complex \(K\), then \(p^!(k_e)\) is a dualizing complex, and \(\pi_I^*(p^!(k_e))\) is the dualizing complex \(|p|^!(k)\) of Verdier on the polyhedron~\(|K|\).
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~134-8, scans~15--25. For the target \(\Z\) in~(a) see Navarro Gonz\'alez \cite[Theorems~2.1 and~3.3]{NavarroGonzalez1990}, who also identifies \(D_P\) with the derived direct image of the dualizing complex of \(|I|\). For~(c) over \(\Z\) apply \cite[Theorem~4.15]{SanchoTorres2025} to the interval \((0,2)\). In~(d) the ordered set \(P\) of nonempty faces is what those authors call a projective simplicial complex. Their Corollary~4.6 gives existence and Corollary~4.21 identifies the global complex as canonical. Here we compute the biduality map over any nonzero commutative ring.}

The adjoint in~(a) is a special case of the adjoint for a map of finite ringed spaces in Fernando Sancho de Salas and Juan Francisco Torres Sancho \cite[Theorem~4.1]{SanchoTorres2020Ringed}. Give \(P=I^{\op}\) the constant ring \(k\) and take all sheaves of modules. For each strict chain of length \(j\) in \(P\), the standard cochain functor takes the value at its last vertex. This is the first vertex \(x_0\) of the reversed chain in \(I\). Each such evaluation has a right adjoint, extension from the point by direct image. In degree \(-j\) one takes the sum of these adjoints, with differential dual to the cochain differential. Applied to a K-injective representative of \(K\), the total complex gives \(p^!K\). Indeed the sum is finite, all evaluations are exact, and the cochain degree is bounded. The adjunction of complexes therefore carries an acyclic first argument to an acyclic Hom complex. For the integral case compare Carmona S\'anchez, Maestro P\'erez, Sancho de Salas and J.~F. Torres Sancho \cite[Theorems~4.3.1 and~4.3.4, Remark~4.3.3]{CarmonaFinite2020}. At \(x\) the terms for \(K=k\) retain precisely the chains with \(x_0\le x\), giving the relative chains in~(a). Whether this complex gives biduality is a further condition. Reversing the vertices of a chain in degree \(j\) gives the sign \((-1)^{j(j+1)/2}\), since deletion of vertex \(i\) becomes deletion of vertex \(j-i\).

\begin{proof}
If \(S\) is a subset of \(I\) that contains with two elements all elements between them, we write \(k_S\) for the presheaf with the value \(k\) on \(S\) and \(0\) elsewhere. If \(S\) contains with an element all larger ones, then \(R\Gamma_I(k_S)=C^{\bullet}(|S|;k)\).

(a) Let \(Q_n=\bigoplus_{x_0<\cdots<x_n}k[h_{x_0}]\), with the differential of the bar resolution. The complex \(Q_{\bullet}(z)\) is that of the chains of \(|I_{\ge z}|\), which is contractible, because \(z\) is the smallest element. So \(Q_{\bullet}\to k_I\) is a finite resolution by projective presheaves of finite type. Hence \(R\Gamma_I(F)\) is represented by \(\Hom(Q_{\bullet},F)\), which is built from finitely many of the complexes \(F(x)\), and \(R\Gamma_I\) commutes with direct sums. Let \(C(x)=\Hom(Q_{\bullet},k[h_x])\). This is a bounded complex of free modules of finite type. It represents \(R\Gamma_I(k[h_x])\), and it is a covariant functor of~\(x\). There is a natural morphism \(F\overset{L}{*}_kC\to R\Gamma_I(F)\). For \(F=k[h_x]\) both sides are \(C(x)\), and it is an isomorphism. Both sides are exact functors that commute with direct sums, so it is an isomorphism for all~\(F\). Let \((p^!K)(x)=\Hom_k(C(x),K)\). By~\eqref{eq:vi4-ab-star-hom-adj} we have
\[
  R\Hom(F,p^!K)\simeq R\Hom_k\bigl(F\overset{L}{*}_kC,K\bigr)\simeq R\Hom_k\bigl(R\Gamma_I(F),K\bigr).
\]
This shows that \(p^!\) is right adjoint to \(R\Gamma_I\), and gives the first formula. The second one follows from the exact sequence \(0\to k[h_x]\to k_I\to k_{I\smallsetminus I_{\le x}}\to0\).

Let \(A\) be an infinite discrete category, and let \(F_a\) be the presheaf with the value \(k\) at \(a\) and \(0\) elsewhere. Then \(\Gamma_A(\bigoplus_aF_a)\) is the product of the modules \(\Gamma_A(F_a)=k\), and not their sum. For the group \(\Z/2\) and \(k=\F_2\) the sum of the complexes \(\F_2[n]\), \(n\ge0\), is also their product. So for this sum \(H^0\) of the derived global sections is the product of the groups \(H^n(\Z/2,\F_2)=\F_2\), and not their sum. In both cases \(R\Gamma_A\) does not commute with direct sums, and so it has no right adjoint.

(b) A presheaf \(F\) on \(\{0<1\}\) is a homomorphism \(F(1)\to F(0)\), and \(\Gamma_I(F)=F(1)\) is exact in~\(F\). So \(R\Gamma_I(k[h_0])=0\) and \(R\Gamma_I(k[h_1])=k\), and \(p^!(k_e)\) has the value \(0\) at \(0\) and \(k\) at~\(1\). We have \(k[h_0]\otimes_kk[h_y]=k[h_0]\) for \(y=0,1\), and hence \(R\uHom_k(k[h_0],p^!(k_e))(y)=R\Hom_k(R\Gamma_I(k[h_0]),k)=0\). So \(p^!(k_e)\) is not a dualizing complex. Now let \(D(F)=R\uHom_k(F,k[h_0])\). Then \(D(k[h_0])=k_I\) and \(D(k_I)=k[h_0]\), and \(F\to D(D(F))\) is an isomorphism for \(F=k[h_0]\) and for \(F=k_I\). These two presheaves generate \(D^b_{\mathrm{perf}}(\PSh_k(I))\) as a triangulated category closed under direct summands. So \(k[h_0]\) is a dualizing complex.

(c) Let \(I=\{0<1<2\}\), suppose that \(R^{\bullet}\) is a dualizing complex, and let \(D(F)=R\uHom_k(F,R^{\bullet})\). We have \(k[h_0]\otimes_kk[h_y]=k[h_0]\) for all~\(y\). So \(D(k[h_0])\) has the value \(R\Hom(k[h_0],R^{\bullet})=R^{\bullet}(0)\) everywhere, with the identities as restrictions, and
\[
  D\bigl(D(k[h_0])\bigr)(y)\simeq R\Hom_k\bigl(R^{\bullet}(0),R^{\bullet}(y)\bigr).
\]
This has to be \(k[h_0](y)\). So \(R\Hom_k(R^{\bullet}(0),R^{\bullet}(0))\simeq k\), and \(R\Hom_k(R^{\bullet}(0),R^{\bullet}(y))=0\) for \(y=1,2\). The complex \(R^{\bullet}(0)\) is perfect. By the first of these formulas its reduction to the residue field \(\kappa(\mathfrak{p})\) of a prime ideal \(\mathfrak{p}\) has the endomorphism complex \(\kappa(\mathfrak{p})\), so it is a vector space of dimension \(1\) in one degree. Hence \(R^{\bullet}(0)\) is invertible, and the second formula gives \(R^{\bullet}(1)=R^{\bullet}(2)=0\). Now let \(F\) be the presheaf with the value \(k\) at \(2\) and \(0\) elsewhere. Its restriction to \(\{0<1\}\) is zero, so \(D(F)(0)=D(F)(1)=0\). From the exact sequence \(0\to k[h_1]\to k[h_2]\to F\to0\) we see that \(D(F)(2)=R\Hom(F,R^{\bullet})\) is the fiber of \(R^{\bullet}(2)\to R^{\bullet}(1)\), and so it is zero, too. Hence \(D(F)=0\), and \(F\to D(D(F))\) is not an isomorphism. This is a contradiction.

(d) Let \(D(F)=R\uHom_k(F,p^!(k_e))\). For \(\sigma\in I\) let \(\sigma_!k\) be the presheaf with the value \(k\) at \(\sigma\) and \(0\) elsewhere. Every object \(F\) of \(D^b_{\mathrm{perf}}(\PSh_k(I))\) is obtained by finitely many extensions from complexes that are concentrated at one element \(\sigma\), with the value \(F(\sigma)\) there. As \(F(\sigma)\) is perfect, it is enough to consider the presheaves \(\sigma_!k\). By adjunction
\[
  D(F)(\tau)=R\Hom\bigl(F\otimes_kk[h_{\tau}],p^!(k_e)\bigr)\simeq R\Hom_k\bigl(R\Gamma_I(F\otimes_kk[h_{\tau}]),k\bigr),
\]
and \(F\otimes_kk[h_{\tau}]\) is \(F\) on \(I_{\le\tau}\) and \(0\) elsewhere.

For \(F=\sigma_!k\) this is \(\sigma_!k\) if \(\sigma\le\tau\), and \(0\) otherwise. So \(D(\sigma_!k)\) has the value \(V_{\sigma}=R\Hom_k(R\Gamma_I(\sigma_!k),k)\) on \(I_{\ge\sigma}\), with the identities as restrictions, and \(0\) elsewhere. From the exact sequence \(0\to\sigma_!k\to k_{I_{\ge\sigma}}\to k_{I_{>\sigma}}\to0\) we get \(R\Gamma_I(\sigma_!k)\simeq C^{\bullet}(|I_{\ge\sigma}|,|I_{>\sigma}|;k)\). The elements of \(I_{>\sigma}\) are the proper faces of \(\sigma\). So this is \(C^{\bullet}(\Delta^d,\partial\Delta^d;k)\simeq k[-d]\), where \(d=\dim\sigma\), and \(V_{\sigma}\simeq k[d]\).

It follows that \(D(D(\sigma_!k))(\tau)\simeq R\Hom_k(R\Gamma_I(k_{[\sigma,\tau]})\otimes_kV_{\sigma},k)\) if \(\sigma\le\tau\), and \(0\) otherwise. Here \([\sigma,\tau]\) is the set of the faces of \(\sigma\) that contain~\(\tau\). Let \(\tau\ne\sigma\), and let \(Z\) be the set of the faces of \(\sigma\) that do not contain~\(\tau\). Choose a vertex \(w\) of \(\sigma\) that does not belong to~\(\tau\). If \(\rho\) belongs to \(Z\), so does \(\rho\cup\{w\}\), and \(\{w\}\) belongs to \(Z\), too. So the inclusions \(\rho\subset\rho\cup\{w\}\supset\{w\}\) show that \(|Z|\) is contractible. From the exact sequence \(0\to k_{[\sigma,\tau]}\to k_{I_{\ge\sigma}}\to k_Z\to0\) we see that \(R\Gamma_I(k_{[\sigma,\tau]})=0\). Hence \(D(D(\sigma_!k))(\tau)=0\) for \(\tau\ne\sigma\). For \(\tau=\sigma\) the complex is \(R\Hom_k(V_{\sigma},V_{\sigma})\), and the morphism \(k=(\sigma_!k)(\sigma)\to R\Hom_k(V_{\sigma},V_{\sigma})\) sends \(1\) to the identity. As \(V_{\sigma}\simeq k[d]\), it is an isomorphism. So \(p^!(k_e)\) is a dualizing complex.

For the last statement write \(\omega=|p|^!(k)\). The open star of a \(d\)-simplex \(\sigma\) is the product of its interior with the open cone on its link, with a point as cone for the empty link. On the star, \(\omega\) is the exceptional inverse image of the dualizing complex of the cone under the projection. For this projection with fiber \(\mathbb R^d\), exceptional inverse image is inverse image shifted by \(d\) \cite[Proposition~6.21(i)]{Volpe2025}. Restricting to the cone vertex in the second factor proves constructibility on the open simplex. Hence \(\pi_I^*R\pi_{I*}\omega\simeq\omega\) by~\eqref{eq:vi4-ab-exodromy-poset}. Full faithfulness and the identity on constant sheaves give \(R\Gamma(|K|,\pi_I^*F)\simeq R\Gamma_I(F)\). As \(|K|\) is compact, \(|p|_!=R|p|_*\). Taking right adjoints now gives \(R\pi_{I*}|p|^!(K')\simeq p^!K'\) for every \(K'\), in particular for \(K'=k\).
\end{proof}

\paragraph{Shift and twist.}
The qualification about uniqueness on scan~25 has a precise form. Follow Sancho de Salas and Torres Sancho \cite[Theorem~4.8]{SanchoTorres2025}. If \(R\) and \(R'\) both give biduality, write \(D,D'\) for the corresponding derived internal Hom functors. These preserve stalkwise perfection. At \(x\) one computes derived Hom on \(I_{\le x}\), where the resolution by chains has finitely many terms made up of representables tensored with the values of the first argument. Put \(L=D'D(k_I)\). Since \(D'L\simeq R\), tensor--Hom adjunction gives
\[
  D'(F\otimes_k^L L)\simeq D(F),\qquad
  F\otimes_k^L L\simeq D'D(F).
\]
Taking \(F=DD'(k_I)\) gives a tensor inverse to \(L\). Taking \(F=R\) gives \(R'\simeq R\otimes_k^L L\). Conversely, twisting by a tensor invertible complex preserves biduality by the same adjunction.

Every restriction of \(L\) is an isomorphism. Indeed the restriction tensored with that of its inverse is an isomorphism, and over each residue field both maps are between shifted lines. Each must be an isomorphism there. For clarity, over a local ring split off a contractible pair whenever a differential of a bounded finite free representative has a unit entry. Reduction modulo the maximal ideal then has zero differentials. Thus the residue fields detect the zero perfect complex, and an invertible complex is locally a shift of a line, since over a field the dimensions in a tensor product multiply. The finitely many splittings at a prime hold on a neighborhood of that prime. For \(I\) connected and \(k=\Z\) this gives a single shift and a locally constant invertible sheaf, as on the manuscript page. For general \(k\) allow the shift to vary locally constantly on \(\Spec k\), even for one point of \(I\). For instance, over \(k=\Z\times\Z\) one can shift just the first factor.

The computations in the proof of~(d) also show for which finite ordered sets \(p^!(k_e)\) is a dualizing complex.

\begin{proposition}\label{prop:vi4-ab-dualizing-criterion}
Let \(k\) be a commutative ring different from zero and \(I\) a finite ordered set. Then \(p^!(k_e)\) is a dualizing complex if and only if for all \(x<y\) in \(I\) the ordered set \(\{z\in I\mid z>x,\ z\not\le y\}\) has the \(k\)-homology of a point.

If \(k=\mathbb{Z}\) or \(k\) is a field, this is the case if and only if \(|I_{>x}|\) is a generalized homology sphere over \(k\) for every \(x\in I\), that is, a homology manifold over \(k\) with the homology of a sphere. (The empty space counts as the sphere of dimension~\(-1\).)
\end{proposition}

\sourcecredit{Cote~134-8, scan~25. The equivalence of interval vanishing and the sphere test is Aoki's \cite[Theorem~A(ii)--(iii) and Remark~1.13]{Aoki2023}. His theorem treats integral coefficients and spectra. His remark explicitly includes fields and discusses other coefficients. Here we identify the interval test with the double dual of a sheaf supported at one point.}

\begin{proof}
Let \(D(F)=R\uHom_k(F,p^!(k_e))\). As in the proof of Theorem~\ref{thm:vi4-ab-poset-duality}(d), it suffices to consider biduality for the objects \(x_!k\) with \(x\in I\), and \(D(x_!k)\) is the presheaf with value \(V_x=R\Hom_k(R\Gamma_I(x_!k),k)\) on \(I_{\ge x}\) and~\(0\) elsewhere. For \(y\ge x\) let \(k_{[x,y]}\) be the presheaf with value \(k\) on \([x,y]\) and~\(0\) elsewhere. The computation in that proof gives
\[
  D(D(x_!k))(y)\simeq R\Hom_k\bigl(R\Gamma_I(k_{[x,y]})\otimes_kV_x,k\bigr)
\]
for \(y\ge x\), and \(D(D(x_!k))(y)=0\) otherwise. For \(y=x\) we have \(k_{[x,x]}=x_!k\), and the biduality morphism is the canonical morphism \(k\to R\Hom_k(V_x,V_x)\).

Suppose that \(p^!(k_e)\) is a dualizing complex. Then \(k\to R\Hom_k(V_x,V_x)\) is an isomorphism. So the perfect complex \(V_x\) is invertible, as in the proof of part~(c), and the vanishing of \(D(D(x_!k))(y)\) for \(y>x\) shows that \(R\Gamma_I(k_{[x,y]})=0\). Conversely, suppose that \(R\Gamma_I(k_{[x,y]})=0\) for all \(x<y\). Then \(D(D(x_!k))(y)=0\) for \(y\ne x\), and we have to show that \(V_x\) is invertible. If \(x\) is maximal, then \(R\Gamma_I(x_!k)=k\). Otherwise let \(y\) be a minimal element of \(I_{>x}\). Then \([x,y]=\{x,y\}\), and the exact sequence \(0\to x_!k\to k_{[x,y]}\to y_!k\to0\) shows that \(R\Gamma_I(x_!k)\simeq R\Gamma_I(y_!k)[-1]\). By induction, \(V_x\) is a shift of \(k\).

So \(p^!(k_e)\) is a dualizing complex if and only if \(R\Gamma_I(k_{[x,y]})=0\) for all \(x<y\). Let \(Z=\{z\in I\mid z>x,\ z\not\le y\}\). From the exact sequence \(0\to k_{[x,y]}\to k_{I_{\ge x}}\to k_Z\to0\) we see that \(R\Gamma_I(k_{[x,y]})=0\) if and only if \(k\to C^{\bullet}(|Z|;k)\) is an isomorphism, that is, if and only if \(|Z|\) has the \(k\)-homology of a point. Indeed the augmented chains are finite free in a bounded range. Their dual vanishes in the derived category exactly when they do.

For the second statement let \(P=I^{\op}\). Then \(R\Gamma_I(k_{[x,y]})\) is the homotopy limit over \(P\) of the functor with value \(k\) on the interval \([y,x]\) of \(P\) and~\(0\) elsewhere. By \cite[Theorem~A and Remark~1.13]{Aoki2023} these limits vanish for all \(x<y\) if and only if every \(P_{<x}=I_{>x}\) is a generalized homology sphere over~\(k\).
\end{proof}

\paragraph{Two deletions.}
The properness criterion of Sancho de Salas \cite[Corollary~2.8 and Theorem~3.3]{SanchoDeSalas2026} has a different appearance. Work over \(\Z\) and put \(J_x=I_{>x}\). Recall that a closed point \(y\) of \(P\) is maximal in \(I\). For every such \(y\) and every \(x<y\) in \(I\), properness requires
\[
  \widetilde H^\bullet(|J_x\smallsetminus\{y\}|,\Z)=0.
\]
Indeed, for the sheaf \(x_!\Z\) the map from sections with support at \(y\) to global sections has cone the sections on the complement of \(y\), all functors being derived. For \(x<y\) the exact sequence used in part~(d) identifies this cone with the reduced cochains of \(J_x\smallsetminus\{y\}\) shifted by \(-1\). For \(x=y\) the cone vanishes.

Here is the finiteness needed to pass back from the dual map in \cite[Proposition~2.7, \textup{(2)} to \textup{(4')}]{SanchoDeSalas2026}, a point raised in \cite{PithProper2026}. The resolution by chains of a sheaf supported at one point with value \(\Z\) is finite and consists of finite sums of representables. Its derived direct image has perfect stalks, computed by the same finite cochains on the inverse images of smallest open sets. Both derived Hom complexes in \textup{(4')} are consequently perfect over \(\Z\), also on the indicated open subspaces. Applying the derived integral dual twice recovers the map. This argument allows torsion in cohomology.

For the complex \(D_P\) to be canonical one needs properness \emph{and} local dualizability \cite[Proposition~3.13 and Corollary~3.14]{SanchoDeSalas2026}. The local condition says that all saturated chains between any two given endpoints have the same length and every open interval has the integral homology of a sphere of its dimension \cite[Theorems~4.15--4.16 and Corollary~4.17]{SanchoTorres2025}. One sees the need for the distinction already on \(0<1<2\). For \(x=0\) and \(y=2\) the deletion of \(y\) leaves a point, whereas the deletion of all \(z\le y\) leaves the empty set. In fact the open interval \((0,2)\) fails the local test and the pair \(1<2\) fails properness.

Neither hypothesis implies the other. On the two-element chain the local test holds and the deletion at the unique closed point leaves the empty set. Take now \(I\) with \(0<1<2\), \(1<3\) and \(2,3\) incomparable. Deleting either maximal element from \(J_0\) leaves a two-element chain and from \(J_1\) leaves a point. Hence \(P\) is proper. Yet \((0,2)\) again consists of a single point.

We give the passage between the criteria. In the terminology of Aoki \cite[Definition~3.9 and Proposition~3.11]{Aoki2023}, \(J_x\) is Gorenstein* if every open interval after adjoining a bottom and a top has the homology of a sphere, including the interval between these new elements. Suppose first that both the local condition and properness hold. If \(J_x\) is empty it counts as a sphere of dimension \(-1\). Otherwise choose a maximal \(y\) in \(J_x\). All chains lost on deleting \(y\) contain \(y\), and their remaining vertices lie in \((x,y)\). Hence
\[
  \widetilde H_i(|J_x|)\simeq
  H_i(|J_x|,|J_x\smallsetminus\{y\}|)\simeq
  \widetilde H_{i-1}(|(x,y)|).
\]
The first isomorphism uses properness and the duality of finite free chains and cochains. The second uses augmented chains, including the empty chain. Taking \(y\) at the end of a longest chain gives the sphere in the required dimension. Applying this to every \(x\) takes care of all intervals ending at the new top. The others are ordinary open intervals of \(I\), including those starting at the new bottom of \(J_x\). Thus every \(J_x\) is Gorenstein*.

Conversely, suppose every \(J_x\) is Gorenstein*. The intervals starting at the adjoined bottom and the rank property \cite[Lemma~3.10]{Aoki2023} give the local condition. Deleting any one vertex from the order complex of \(J_x\) leaves an acyclic complex. In dimension zero there are two vertices. In positive dimension the complex is a connected closed homology manifold with the homology of a sphere. A generator of top homology restricts to a generator of local homology at the vertex. To see this on chains, every ridge lies in two facets, and the facets are connected by steps across ridges. Indeed, the latter assertion follows by induction in the vertex links, starting with connected graphs, and then along an edge path. The cycle condition propagates a common absolute coefficient across all facets, hence coefficient one for a primitive cycle. Its image in the link of the vertex is again primitive. The exact sequence of the pair now gives acyclicity. In particular this proves the required properness.

One can also pass directly to the larger deletion in Proposition~\ref{prop:vi4-ab-dualizing-criterion}. Remove \(y\) first, then the remaining elements of \((x,y)\) in decreasing order, choosing a maximal one at each step. At the removal of \(z\) the upper part of its link is
\(J_z\smallsetminus I_{\le y}\). It is acyclic by induction on \(\#J_x\). The full link is its join with \((x,z)\) on taking order complexes, so is acyclic too, by the augmented chain formula for a join. Each such deletion preserves homology, by the same relative chain calculation. This explains how the test at closed points leads to the test for all pairs.

\paragraph{The local condition on its own.}
We can now check why the interval condition gives a complex on each smallest open. For necessity, write \(\delta_a\) for the integral sheaf supported at \(a\) with value \(\Z\) in the order \(P\), and \(C_a=P_{\le a}\). With any canonical complex the dual of \(\delta_a\) is constant on \(C_a\) and zero elsewhere, since \(\delta_a\otimes\Z_{P_{\ge b}}\) is \(\delta_a\) for \(b\le a\) and zero otherwise. Biduality at \(a\) forces that constant value to be a shifted line \(\Z[r_a]\). For \(a<b\) we get, as in \cite[Proposition~4.14]{SanchoTorres2025},
\[
 \widetilde C^\bullet((a,b),\Z)[-2]
 \simeq R\Hom(\delta_a,\delta_b)
 \simeq R\Hom(\Z_{C_b}[r_b],\Z_{C_a}[r_a])
 \simeq \Z[r_a-r_b].
\]
Indeed the resolution of \(\delta_a\) in degree \(j\) uses the chains \(a=a_0<\cdots<a_j\) with representable at \(a_j\). After applying Hom into \(\delta_b\) only the chains ending at \(b\) remain, and the two endpoints account for the shift. The last equality is evaluation at \(a\), since the sheaf constant on \(C_a\) and zero elsewhere is right adjoint in its value to evaluation there. An empty interval forces \(r_b=r_a+1\). This gives both catenarity and the indicated sphere dimension. The same calculation works in a smallest open containing the interval.

Conversely work in such an open \(U\), with least element \(o\). The local complex of \cite[Theorem~4.16]{SanchoTorres2025} represents the dual of \(R\Gamma_{\{o\}}(U,-)\). To construct it use the proof of part~(a) with the fiber of the cochains on \(U\) mapping to the cochains on \(U\smallsetminus\{o\}\). For \(b>o\) these sections with support on \(\delta_b\) are the reduced cochains of \((o,b)\) shifted by \(-2\), by the preceding calculation with \(a=o\). For \(b=o\) they are \(\Z\). Consequently the local dual of \(\delta_b\) is \(\Z_{C_b}\) shifted by the length of \([o,b]\), and the diagonal biduality map is the identity on the scalar endomorphisms of a shifted line.

For \(a<b\) it remains to show that \(R\Gamma_{\{o\}}(U,\Z_{[a,b]})=0\). When \(a=o\), both \(C_b\) and \(C_b\smallsetminus\{o\}\) have greatest element \(b\), so restriction induces an isomorphism. For \(a>o\) the stalk at \(o\) is zero. On \(U\smallsetminus\{o\}\) the sections in question without supports are computed by the relative cochains of
\[
 \bigl(C_b\smallsetminus\{o\},\ (o,b)\smallsetminus P_{\ge a}\bigr).
\]
The first space is a cone. The interval \((o,b)\) and all its intervals with endpoints adjoined have the homology of spheres. The second space is thus acyclic by the preceding deletion argument in the reverse order, applied to this interval and the vertex \(a\). This proves the vanishing. Testing on the \(\delta_b\) gives local biduality. The extra properness condition identifies the restriction of the global complex with the local complex at each closed point.

\paragraph{Changing coefficients.}
For any nonzero commutative \(k\), one may apply the field criterion separately to the residue fields of \(k\). The augmented chain complexes of all the deletions are bounded finite free complexes, so derived reduction gives exactly the corresponding chains over each field, and the vanishing test in the discussion of shift and twist applies. In particular the integral criterion suffices after every change of coefficients. Its converse for a single change of coefficients can fail, as the following example shows.

\begin{example}\label{ex:vi4-ab-projective-space}
Whether \(p^!(k_e)\) is a dualizing complex can depend on~\(k\). Let \(K\) be a finite simplicial complex whose polyhedron is the real projective space of dimension~\(3\), and let \(I\) be the set of its simplices with the order opposite to inclusion, together with a new smallest element~\(0\). Then \(p^!(k_e)\) is a dualizing complex if and only if \(2\) is invertible in~\(k\).
\end{example}

\begin{proof}
We use the criterion of Proposition~\ref{prop:vi4-ab-dualizing-criterion}. For two simplices \(\sigma<\tau\), that is, for a proper face \(\tau\) of~\(\sigma\), the set \(\{z>\sigma\mid z\not\le\tau\}\) consists of the faces of \(\sigma\) that do not contain~\(\tau\). It is contractible, as we saw in the proof of Theorem~\ref{thm:vi4-ab-poset-duality}(d). For \(0<\tau\) the set \(\{z>0\mid z\not\le\tau\}\) consists of all simplices of \(K\) that do not contain~\(\tau\). Their polyhedron is a deformation retract of \(|K|\) without the barycenter of~\(\tau\). Indeed, let \(a\) be the least of the barycentric coordinates at the vertices of \(\tau\), counting missing coordinates as zero. Subtract \(ta\) at each of these vertices and divide all coordinates by their new sum, for \(0\le t\le 1\). This sum can vanish only at the excluded barycenter. The deformation stays within each simplex and fixes the indicated subcomplex. In the ball model for real projective three-space take the omitted point to be the center, by a change of homogeneous coordinates. Radial retraction gives the projective plane. Its reduced cellular chains in degrees \(2,1\) have differential \(k\xrightarrow{2}k\), since the boundary of the disk covers the projective line twice. Thus the reduced homology is \(k/2k\) in degree~\(1\) and \(\{a\in k\mid 2a=0\}\) in degree~\(2\). Both vanish if and only if \(2\) is invertible in~\(k\).
\end{proof}

On scan~21 of cote~134-8 Grothendieck considers the ordered sets \(I\) for which all spaces \(|I_{>x}|\) are spheres. He says that this is enough for \(|I|\) to be a topological manifold, and he wants to regard these \(I\) as the smooth objects among the ordered sets. One side of a link does not suffice for this conclusion. The condition holds for the cells of every finite regular cell complex, with the order opposite to inclusion, because the boundary of a cell is a sphere. For example, take three edges with just one common vertex. At the common vertex the upper part of the link is empty and the lower part consists of three points, giving local homology of rank two in degree one. For a connected \(|I|\) to be a homology manifold without boundary, the join of \(|I_{<x}|\) and \(|I_{>x}|\) has to have the homology of a sphere of dimension \(\dim|I|-1\) for every~\(x\). Proposition~\ref{prop:vi4-ab-dualizing-criterion} explains why the one-sided condition is useful nevertheless. It suffices for biduality over every \(k\), and over \(\Z\) or a field the exact condition uses generalized homology spheres over that ring.

\subsection*{Direct images of constructible sheaves}

On scans~22--27 of cote~134-8 Grothendieck considers a map \(f\colon I\to J\) of finite ordered sets and the continuous map \(|f|\colon|I|\to|J|\). He asks when the direct image \(R|f|_*\) takes constructible sheaves to constructible sheaves, so that it is given by the functor \(Rf_*\) for presheaves. For \(x\in I\) let \(C_x=|I_{\ge x}|\). This is the closed subset \(\pi_I^{-1}(I_{\ge x})\) of \(|I|\), and \(|f|\) maps it to \(C_{f(x)}\). For \(y'>f(x)\) in \(J\) let
\[
  I(f,x,y')=\{x'\in I\mid x'>x\text{ and }f(x')=y'\}.
\]
This is the set~(13) on scan~27. He finds that it is not enough that these sets are not empty. He expects that they have to be acyclic, or aspheric if one considers sheaves of homotopy types, and he compares them with the fibers of the maps \(C_x\to C_{f(x)}\). The following proposition confirms the condition. For the fibers one has to be more careful, see~(d).

\begin{proposition}\label{prop:vi4-ab-stratum-fibers}
Let \(k\) be a commutative ring different from zero and \(f\colon I\to J\) a map of finite ordered sets. We call a bounded complex of sheaves of \(k\)-modules on \(|I|\) \emph{constructible} if its cohomology sheaves are constant on the strata \(\pi_I^{-1}(x)\), \(x\in I\). Let \(D^b_{\mathrm{constr}}(|I|,\Mod_k)\) be the category of these complexes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(\pi_I^*\colon D^b(\PSh_k(I))\to D^b_{\mathrm{constr}}(|I|,\Mod_k)\) is an equivalence.
\item The following conditions are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item \(R|f|_*\) takes constructible complexes on \(|I|\) to constructible complexes on \(|J|\);
  \item the sets \(I(f,x,y')\) are \(k\)-acyclic for all \(x\in I\) and all \(y'>f(x)\);
  \item for all \(x\in I\) the fibers of the map \(C_x\to C_{f(x)}\) are \(k\)-acyclic.
  \end{enumerate}
  If they are satisfied, then \(\pi_J^*Rf_*F\to R|f|_*\pi_I^*F\) is an isomorphism for all \(F\) in \(D^b(\PSh_k(I))\). They are satisfied if \(f\) comes from a simplicial map \(K\to L\), with \(I=\operatorname{sd}(K)^{\op}\) and \(J=\operatorname{sd}(L)^{\op}\).
\item It is not enough that the sets \(I(f,x,y')\) are not empty.
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item Let \(I_1\) be a finite ordered set with \(H^i(|I_1|;k)\ne0\) for some \(i>0\). Let \(I\) be obtained from \(I_1\) by adding a smallest element \(x_0\), and let \(f\colon I\to J=\{0<1\}\) send \(x_0\) to \(0\) and \(I_1\) to~\(1\). Then the sheaf \(R^i|f|_*(k)\) on the segment \(|J|=[0,1]\) has the stalk \(0\) at the point \(0\) and \(H^i(|I_1|;k)\) at all other points. So it is not constant on the stratum \(\pi_J^{-1}(0)=[0,1)\).
  \item Let \(I\) be the set of the cells of a polygon with \(2m\) sides, \(m\ge2\), that is, of the polygon \(x\) itself, its sides, and its vertices \(v_1,w_1,\dots,v_m,w_m\) in their order. Let \(J\) be the set of the cells of a segment, that is, of the segment \(y\) and its end points \(0\) and~\(1\). Both have the order opposite to inclusion. Let \(f\) send \(x\) and the sides to \(y\), the \(v_i\) to \(0\) and the \(w_i\) to~\(1\). Then \(|f|_*(k)\) has the rank \(1\) at the middle of the segment and the rank \(m\) at the other interior points. So it is not constant on the stratum~\(\pi_J^{-1}(y)\).
  \end{enumerate}
\item Let \(x\in I\) and \(y=f(x)\). The fiber of \(C_x\to C_y\) over the vertex \(y\) is contractible. Over a vertex \(y'>y\) it is \(|I(f,x,y')|\), and over an interior point of the segment from \(y\) to \(y'\) it has the homotopy type of \(|I(f,x,y')|\). Over the interior points of other simplices it can have a homotopy type that is different from those of all sets \(I(f,x,y')\). Let \(I=\{x<a_1,a_2<b_1,b_2\}\), with \(a_i<b_j\) for all \(i\) and~\(j\), let \(J=\{y<y'<y''\}\), and let \(f(x)=y\), \(f(a_i)=y'\) and \(f(b_j)=y''\). Then all sets \(I(f,z,w)\) have two elements, but the fiber of \(C_x\to C_y\) over an interior point of the segment from \(y'\) to \(y''\) has four.
\end{enumerate}
\end{proposition}

\sourcecredit{Answers the questions on cote~134-8, scans~22--27. The two examples in~\textup{(c)} are Grothendieck's (scans~25--27).}

\begin{proof}
(a) For \(z\in I\) and a \(k\)-module \(M\) let \(e_{z*}M\) be the presheaf with the value \(M\) at all \(x\ge z\) and \(0\) elsewhere. Then \(\pi_I^*(e_{z*}M)\) is the constant sheaf \(M\) on the closed set \(C_z\), extended by zero. We denote it by \(M_{C_z}\). Let \(x\in I\) and \(U_x=\pi_I^{-1}(I_{\le x})\). The points of \(U_x\) are the interior points of the simplices \(x_0<\cdots<x_n\) with \(x_0\le x\), and those of \(C_z\) are the interior points of the simplices with \(x_0\ge z\). So \(U_x\cap C_z\) is empty if \(z\not\le x\). Let \(z\le x\). For a point \(q\) of \(U_x\cap C_z\) with the coordinates \(t_w(q)\) the sum \(s(q)\) of the \(t_w(q)\) with \(w\in[z,x]\) is positive. So we can put \(r(q)=s(q)^{-1}\sum_{w\in[z,x]}t_w(q)\,w\), and \((1-\lambda)q+\lambda r(q)\) is a homotopy between the identity and a retraction of \(U_x\cap C_z\) to \(|[z,x]|\), which is contractible. Therefore
\[
  (R\pi_{I*}M_{C_z})(x)=R\Gamma(U_x,M_{C_z})=R\Gamma(U_x\cap C_z,M)
\]
is \(M\) if \(z\le x\), and \(0\) otherwise. This means that \(F\to R\pi_{I*}\pi_I^*F\) is an isomorphism for \(F=e_{z*}M\). Every presheaf \(F\) can be embedded in the finite product \(\prod_ze_{z*}F(z)\), and the cokernel is zero at the minimal elements of~\(I\). If one repeats this with the cokernel, and so on, one obtains a finite resolution of \(F\) by products of presheaves of the form \(e_{z*}M\). So \(F\to R\pi_{I*}\pi_I^*F\) is an isomorphism for all \(F\) in \(D^b(\PSh_k(I))\), and \(\pi_I^*\) is fully faithful.

It remains to show that every constructible complex \(G\) is isomorphic to some \(\pi_I^*F\). We use induction on the number of the elements \(x\) for which \(G\) is not zero on \(T_x=\pi_I^{-1}(x)\). Let \(x\) be a minimal one. Then \(T_x\) is open in the union of the closed sets \(C_{x'}\), where \(x'\) runs through these elements, and \(G\) is zero outside of this union. So there is an exact triangle \(G'\to G\to G''\to\), where \(G'\) is the restriction of \(G\) to \(T_x\), extended by zero, and \(G''\) is zero on \(T_x\). The space \(T_x\) is an open cone with the vertex \(x\). So it is contractible, and the complex \(G|_{T_x}\), whose cohomology sheaves are constant, is isomorphic to a constant complex~\(V\). Hence \(G'\simeq\pi_I^*F'\), where \(F'\) has the value \(V\) at \(x\) and \(0\) elsewhere. By induction \(G''\) is in the image of \(\pi_I^*\), too, and then so is \(G\), because \(\pi_I^*\) is fully faithful.

(d) Let \(p\) be an interior point of a simplex \(y_0<\cdots<y_n\) of \(J\) with \(y_0\ge f(x)\), and let \(s_0,\dots,s_n\) be its coordinates. Let \(q\) be a point of \(C_x\), in the interior of a simplex that is given by a chain \(c\) of elements \(\ge x\). Then \(|f|(q)=p\) if and only if \(c\) is the union of non-empty chains \(c_i\subset f^{-1}(y_i)\), and the coordinates of \(q\) that belong to \(c_i\) have the sum~\(s_i\). The elements of \(c_i\) are then smaller than those of \(c_{i+1}\). We divide the coordinates that belong to \(c_i\) by \(s_i\) and obtain a homeomorphism of the fiber \(F_p\) with the polyhedron
\[
  \bigcup_{(c_0,\dots,c_n)}|c_0|\times\cdots\times|c_n|\;\subset\;\prod_{i=0}^n\bigl|\{x'\ge x\mid f(x')=y_i\}\bigr|,
\]
where \((c_0,\dots,c_n)\) runs through the sequences of non-empty chains with \(\max c_i<\min c_{i+1}\).

Let \(y=f(x)\). The fiber over the vertex \(y\) is \(|\{x'\ge x\mid f(x')=y\}|\). It is contractible, because \(x\) is the smallest element. The fiber over a vertex \(y'>y\) is \(|I(f,x,y')|\). If \(p\) is an interior point of the segment from \(y\) to \(y'\), the cells of \(F_p\) belong to the pairs \((c_0,c_1)\). For a given \(c_1\) the \(c_0\) are the non-empty chains in \(\{a\ge x\mid f(a)=y,\ a<\min c_1\}\). This set has the smallest element~\(x\). So the projection \(F_p\to|I(f,x,y')|\) is a homotopy equivalence. In the example the fiber over an interior point of the segment from \(y'\) to \(y''\) consists of the four points that belong to the pairs \((\{a_i\},\{b_j\})\).

(b) \emph{\textup{(ii)} implies \textup{(iii)}.} We show by induction on \(n\), for all \(x\) at the same time, that the fiber \(F_p\) over an interior point \(p\) of a simplex \(y_0<\cdots<y_n\) is \(k\)-acyclic. For \(n=0\) this is clear by the proof of~(d). Let \(n\ge1\) and \(T=\{x'\ge x\mid f(x')=y_0\}\). The fiber of the projection \(F_p\to|T|\) over an interior point of a chain \(c_0\) with the largest element \(a\) is the fiber of \(C_a\to C_{f(a)}\) over an interior point of the simplex \(y_1<\cdots<y_n\). It is \(k\)-acyclic by the induction hypothesis. So \(R\Gamma(|T|,k)\simeq R\Gamma(F_p,k)\) by proper base change. The set \(T\) is \(I(f,x,y_0)\) if \(y_0>f(x)\), and it has the smallest element \(x\) if \(y_0=f(x)\). In both cases \(R\Gamma(|T|,k)\simeq k\). So the reduced cochain complex of the finite polyhedron \(F_p\) is acyclic. It is a bounded complex of free modules of finite type, so it is contractible, and the same is true of the dual complex of reduced chains. So \(F_p\) is \(k\)-acyclic.

\emph{\textup{(iii)} implies \textup{(i)}.} Let \(F=e_{x*}M\). Then \(Rf_*F=e_{f(x)*}M\), and the morphism \(\pi_J^*Rf_*F\to R|f|_*\pi_I^*F\) is \(M_{C_{f(x)}}\to R|f|_*(M_{C_x})\). By proper base change it is \(M\to R\Gamma(F_p,M)\) at a point \(p\) of \(C_{f(x)}\), where \(F_p\) is the fiber of \(C_x\to C_{f(x)}\). This is an isomorphism, because the complex of reduced chains of \(F_p\) is contractible. At the other points both sides are zero. With the resolutions from the proof of~(a) we get an isomorphism \(\pi_J^*Rf_*F\simeq R|f|_*\pi_I^*F\) for all \(F\) in \(D^b(\PSh_k(I))\). By~(a) every constructible complex on \(|I|\) has the form \(\pi_I^*F\), and so~(i) follows.

\emph{\textup{(i)} implies \textup{(ii)}.} Let \(y=f(x)\) and \(y'>y\). By~(i) the cohomology sheaves of \(R|f|_*(k_{C_x})\) are constant on the stratum \(\pi_J^{-1}(y)\), which contains the vertex \(y\) and the interior points of the segment from \(y\) to~\(y'\). By~(d) the stalks at these points are \(R\Gamma(F_y,k)\simeq k\) and \(R\Gamma(|I(f,x,y')|,k)\). So the second complex has the cohomology \(k\) in degree \(0\) and no other. As above it follows that \(I(f,x,y')\) is \(k\)-acyclic.

Now let \(f\) come from a simplicial map \(K\to L\), let \(\sigma\) be a simplex of \(K\) and \(\tau'\) a proper face of~\(f(\sigma)\). The set \(I(f,\sigma,\tau')\) consists of the faces of \(\sigma\) with the image~\(\tau'\). The largest one is spanned by all vertices of \(\sigma\) that are sent to vertices of~\(\tau'\). In the order opposite to inclusion it is the smallest element. So \(I(f,\sigma,\tau')\) is contractible, and~(ii) is satisfied.

(c) By proper base change the stalk of \(R^i|f|_*(k)\) at a point is the cohomology group \(H^i\) of the fiber. In~(i) the fiber over \(0\) is a point, and the other fibers are homeomorphic to \(|I_1|\). In~(ii) the space \(|I|\) is the barycentric subdivision of the polygon, and \(|f|\) sends the center and the midpoints of the sides to the middle of the segment. The fiber over this point consists of the \(2m\) segments from the center to the midpoints of the sides, and it is connected. The fiber over another interior point consists of \(m\) disjoint segments, one around each \(v_i\) or one around each~\(w_i\).
\end{proof}

For sheaves of homotopy types instead of complexes of modules one has the same criterion, with aspheric sets \(I(f,x,y')\). This is the form in which Grothendieck expects it (scans~23 and~27). The proof is the same, with the proper base change theorem for sheaves of homotopy types \cite[Corollary~7.3.1.18]{LurieHTT}, because a presheaf of homotopy types on a finite ordered set is a finite homotopy limit of presheaves of the form \(e_{z*}X\).

\subsection*{The functor \(p^!\) for small categories}

On scans~18 and~19 of cote~134-8 Grothendieck lists what one should require of a duality theory for small categories. For a proper functor \(f\) the functor \(Rf_*\) should have a right adjoint~\(f^!\). For a smooth functor \(f^!\) should be the inverse image, twisted by an orientation sheaf \(T_f\) and shifted by the relative dimension~\(d_f\),
\begin{equation}\label{eq:vi4-ab-smooth-shriek}
  f^!(K)\;\simeq\;f^*(K)\otimes_k T_f[d_f],
\end{equation}
and this should give the relation \(Rf_!(L)\simeq Lf_!(L\otimes T_f^{-1})[-d_f]\) between cohomology and homology, his formula~(6). He notes that a discrete category has such a functor \(p^!\) only if it is finite, that finite groups should be excluded because their cohomological dimension is infinite, and that the fundamental groups of compact surfaces should be allowed. For functors to the final category these requirements can be made explicit.

\begin{proposition}\label{prop:vi4-ab-shriek-existence}
Let \(A\) be a small category, \(k\) a commutative ring and \(p\colon A\to e\) the projection. We write \(D_A(a)=R\Gamma_A(k[h_a])\), a covariant functor of \(a\in A\) with values in complexes of \(k\)-modules.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(Rp_*=R\Gamma_A\colon D(\PSh_k(A))\to D(\Mod_k)\) has a right adjoint \(p^!\) if and only if the constant presheaf \(k_A\) has a finite resolution by finitely generated projective presheaves. In this case
\[
  p^!(K)(a)\simeq R\Hom_k(D_A(a),K),\qquad Rp_*(M)\simeq M\overset{L}{*}_kD_A .
\]
\item Suppose that \(k_A\) has such a resolution, that \(H^i(A,k[h_a])=0\) for \(i\ne d\) and all \(a\), that the \(k\)-modules \(H^d(A,k[h_a])\) are isomorphic to~\(k\), and that every morphism \(a\to b\) induces an isomorphism \(H^d(A,k[h_a])\to H^d(A,k[h_b])\). Let \(T\) be the presheaf \(a\mapsto\Hom_k(H^d(A,k[h_a]),k)\). Then
\[
  p^!(K)\simeq p^*(K)\otimes_kT[d],\qquad R\Gamma_A(M)\simeq LH_\bullet(A,M\otimes_kT^{-1})[-d]
\]
for all \(K\) in \(D(\Mod_k)\) and \(M\) in \(D(\PSh_k(A))\).
\item If \(A\) is the category with one object given by a group~\(G\), the condition in \textup{(a)} says that \(G\) is of type \(\mathrm{FP}\) over~\(k\), and the condition in \textup{(b)} that \(G\) is a Poincar\'e duality group of dimension \(d\) over~\(k\).
\end{enumerate}
\end{proposition}
\sourcecredit{Makes the requirements on cote~134-8, scans~15--19, precise. For groups \textup{(b)} is the duality theorem of Bieri and Eckmann \cite[Theorem~4.5]{BieriEckmann1973}; see also \cite[Chapter~VIII]{Brown1982}. The proof is the same for small categories.}

\begin{proof}
(a) The triangulated category \(D(\PSh_k(A))\) is generated by the compact objects \(k[h_a]\). If \(R\Gamma_A\) has a right adjoint, it commutes with direct sums, and the converse is true for every exact functor on a compactly generated category \cite[Proposition~13.38.2, Tag~0A8G]{StacksProject}. Now \(R\Gamma_A=R\Hom(k_A,-)\) commutes with direct sums if and only if \(k_A\) is a compact object. The compact objects are those that are obtained from the \(k[h_a]\) by finitely many shifts, cones and passages to direct summands, that is, the bounded complexes of finitely generated projective presheaves. If \(k_A\) is isomorphic to such a complex, it has a resolution by finitely generated projective presheaves, and the kernels in it are projective from some degree on. So it has a finite resolution of this kind.

The first formula is the adjunction, \(p^!(K)(a)=R\Hom(k[h_a],p^!(K))\). For the second one let \(L_\bullet\to k_A\) be a finite resolution as in the statement. For \(L=k[h_b]\) we have \(\Hom(L,M)=M(b)\), and this is the pairing of \(M\) with the covariant functor \(a\mapsto\Hom(L,k[h_a])=k[\Hom_A(b,a)]\). So \(\Hom(L,M)\simeq M*_k\Hom(L,k[h_-])\) for all finitely generated projective~\(L\), and the functor \(\Hom(L,k[h_-])\) is projective. We apply this to the terms of~\(L_\bullet\).

(b) Here \(D_A(a)=T^{-1}(a)[-d]\), where \(T^{-1}\) is regarded as a covariant functor. The first formula of~(a) becomes \(p^!(K)(a)\simeq K\otimes_kT(a)[d]\). In the second one, \(M\overset{L}{*}_kT^{-1}\) is the derived direct limit of \(M\otimes_kT^{-1}\) over \(A^{\op}\), because all morphisms act on \(T^{-1}\) by isomorphisms.

(c) Presheaves of \(k\)-modules on \(A\) are right modules over \(k[G]\), and \(k[h_a]\) is \(k[G]\) itself. These are the definitions of the two notions.
\end{proof}

For instance the fundamental group of a closed manifold with contractible universal covering is a Poincar\'e duality group over every~\(k\), and \(T\) is the orientation character. This contains his example of the compact surfaces, except for the sphere and the projective plane. A finite group is of type \(\mathrm{FP}\) over \(k\) only if its order is invertible in~\(k\). For a finite ordered set the condition in~(a) is always satisfied, and \(p^!\) is the functor of Theorem~\ref{thm:vi4-ab-poset-duality}. If \(I\) is the set of the faces of a finite simplicial complex~\(K\), with the order opposite to inclusion, the values of \(p^!(k)\) are the local homology groups of \(|K|\). So the condition in~(b) says that \(|K|\) is a homology manifold over \(k\) without boundary, whereas \(p^!(k)\) is a dualizing complex for every~\(K\). On scan~18 he wants to have Poincar\'e duality for the functors that are both proper and smooth. For the two kinds of examples that he has in mind, groups and ordered sets, these are the Poincar\'e duality groups and the homology manifolds.

\subsection*{The six operations since}

Grothendieck did not want to develop this theory himself (scan~17), but he says how it should be done. The requirements on proper and smooth maps almost define those classes by themselves, and one could work out an axiomatic theory in which these notions are not given in advance (scans~19 and~20). This is how the theory is set up today. A six-functor formalism is a single functor from a category of correspondences to categories. It contains the operations \(\otimes\) and \(f^*\), and \(f_!\) for a class of maps~\(f\), and the other three operations are the right adjoints. This form of the theory is due to Liu and Zheng, Mann and Scholze; see \cite[Definitions~3.1.1 and~3.2.1]{HeyerMann2024} and the introduction there. The formalism then singles out the smooth maps and the proper maps itself. A map \(f\) is called suave if a certain morphism defined by it has an adjoint in a \(2\)-category made from the formalism. In this case \(f^!\simeq f^*\otimes\omega_f\) for an object~\(\omega_f\), as in \eqref{eq:vi4-ab-smooth-shriek}, and \(f\) is smooth if \(\omega_f\) is invertible \cite[Definition~4.5.1 and Corollary~4.5.11]{HeyerMann2024}. The proper maps, for which \(f_!=f_*\), are defined by means of the dual condition and the diagonal \cite[Definition~4.6.1]{HeyerMann2024}. For truncated homotopy types and local systems on them one obtains such a formalism with the homology functor \(Lf_!\) as~\(f_!\), and then \(f^!=f^*\) \cite[Proposition~4.8.12 and Remark~4.8.13]{HeyerMann2024}. For small categories this is not possible for all functors, because \(Lf_!\) does not satisfy base change (Proposition~\ref{prop:vi4-ab-base-change}).

His suggestion on scan~20, that for ordered sets the six operations should be those of the constructible sheaves on the polyhedron, has also become a general principle. For a stratified space \(X\) the sheaves that are locally constant on the strata are the functors on a category, whose objects are the points of \(X\) and whose morphisms are the paths that pass from a stratum only to larger ones; for complexes of sheaves one needs the \(\infty\)-category of these paths. The idea is due to MacPherson. It was worked out by Treumann \cite{Treumann2009} and Lurie \cite[Theorem~A.9.3]{LurieHA}, for general coefficients by Porta and Teyssier \cite{PortaTeyssier2022}, and for stratifications that need not be conical by Haine, Porta and Teyssier \cite{HainePortaTeyssier2026}. For schemes there is an analogue with the Galois groups of the points \cite{BGH2020}. Volpe proves Verdier duality for constructible sheaves with dualizable stalks on conically smooth stratified spaces \cite{Volpe2025Conically}. For a finite ordered set \(I\) the category of paths of \(|I|\), with the strata defined by~\(\pi_I\), is the opposite of~\(I\), and this is Grothendieck's remark.

\section{Aspheric functors for homology, and linearized categories}\label{sec:vi4-ab-derived-linear}

On scans~37 and~38 of cote~134-8, and in the working sheets on scans~61--86 \cite{GrothCote134-8}, Grothendieck considers three further questions. Which functors \(A\to B\) preserve the homology of all presheaves? What remains true if one replaces the category \(\PSh_k(A)\) by an abelian category with a distinguished object that plays the role of the constant presheaf~\(k\)? And can one recover \(A\) from its additive envelope \(\mathrm{Add}_k(A)\) and the diagonal?

\subsection*{\(W_k\)-aspheric functors}

Let \(W_k\) be the class of the functors \(C\to D\) between small categories that induce an isomorphism \(LH_{\bullet}(C,k)\to LH_{\bullet}(D,k)\). A functor \(f\colon A\to B\) is called \emph{\(W_k\)-aspheric} if all categories \(A/b\), \(b\in B\), have the \(k\)-homology of a point, that is, if \(LH_{\bullet}(A/b,k)\simeq k\). It is called \emph{\(W_k\)-coaspheric} if \(f^{\op}\) is \(W_k\)-aspheric, that is, if all categories \(b\backslash A\) have the \(k\)-homology of a point. For a presheaf \(F\) on \(A\) with values in a category of coefficients \(\mathcal{M}\) that satisfies \(\mathrm{AB4}\) let \(LH_{\bullet}(A,F)=F\overset{L}{*}_kk_{A^{\op}}\), and if \(\mathcal{M}\) satisfies \(\mathrm{AB4}^*\), let \(R\Gamma_A(F)=R\Hom_k(k_A,F)\); see Theorem~\ref{thm:vi4-ab-derived-pairings}(a).

\begin{proposition}\label{prop:vi4-ab-wk-asphericity}
Let \(f\colon A\to B\) be a functor between small categories and \(k\) a commutative ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following conditions are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item \(f\) is \(W_k\)-aspheric;
  \item \(LH_{\bullet}(A,f^*k[h_b])\to LH_{\bullet}(B,k[h_b])\simeq k\) is an isomorphism for all \(b\in B\);
  \item \(LH_{\bullet}(A,f^*F)\to LH_{\bullet}(B,F)\) is an isomorphism for all \(F\in D^-(\PSh_k(B))\);
  \item the same is true for all \(F\in D^-(\PSh_{\mathcal{M}}(B))\), for every complete and cocomplete \(k\)-linear abelian category \(\mathcal{M}\) that satisfies \(\mathrm{AB4}\).
  \end{enumerate}
\item The following conditions are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)}]
  \item \(f\) is \(W_k\)-coaspheric;
  \item \(Lf_!(k_A)\to k_B\) is an isomorphism;
  \item \(R\Gamma_B(G)\to R\Gamma_A(f^*G)\) is an isomorphism for all \(G\in D^+(\PSh_k(B))\);
  \item the same is true for the presheaves \(G=e_{b*}E\), \(b\in B\), where \(E\) is an injective cogenerator of \(\Mod_k\);
  \item the same is true for all \(G\in D^+(\PSh_{\mathcal{M}}(B))\), for every complete and cocomplete \(k\)-linear abelian category \(\mathcal{M}\) that satisfies \(\mathrm{AB4}^*\).
  \end{enumerate}
  In~\textup{(iv)} one cannot replace \(E\) by~\(k\). Let \(k=\Z_p\), let \(B\) have only one arrow, and let \(A\) be a small category with the homotopy type of the telescope of \(S^1\xrightarrow{p}S^1\xrightarrow{p}\cdots\). Then \(k\to R\Gamma_A(k_A)\) is an isomorphism, but \(H_1(A,k)\cong\mathbb{Q}_p\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-8, scans~68--71. For \(k=\Z\) see also \cite[Proposition~4.6]{Hubert2026}.}

\begin{proof}
(a) We have \(A/f^*h_b=A/b\). So \(LH_{\bullet}(A,f^*k[h_b])\simeq LH_{\bullet}(A/b,k)\) by Theorem~\ref{thm:vi4-ab-integrator}(a), and (i) and~(ii) are equivalent. It is clear that (iv) implies~(iii) and (iii) implies~(ii). Now let \(f\) be \(W_k\)-aspheric, and let \(L_{\bullet}\) be an integrator for~\(A\). We have
\[
  f^*F*_kL_{\bullet}=F*_k(f^{\op})_!L_{\bullet},
\]
because both sides are \(F(f(a))\) for \(L=k[h_{A^{\op}}(a)]\). So \(LH_{\bullet}(A,f^*F)\simeq F\overset{L}{*}_kL(f^{\op})_!(k_{A^{\op}})\). By~\eqref{eq:vi4-ab-stalk-formulas}, applied to \(f^{\op}\), the value of \(L(f^{\op})_!(k_{A^{\op}})\) at \(b\) is \(LH_{\bullet}((A/b)^{\op},k)\). This is \(LH_{\bullet}(A/b,k)\simeq k\), since a category and the opposite one have the same homotopy type. So \(L(f^{\op})_!(k_{A^{\op}})\simeq k_{B^{\op}}\), and (iv) follows.

(b) By~\eqref{eq:vi4-ab-stalk-formulas} the value of \(Lf_!(k_A)\) at \(b\) is \(LH_{\bullet}(b\backslash A,k)\). So (i) and~(ii) are equivalent. Let \(L_{\bullet}\to k_A\) be a projective resolution. As above, \(\Hom_k(L_{\bullet},f^*G)=\Hom_k(f_!L_{\bullet},G)\), and hence \(R\Gamma_A(f^*G)\simeq R\Hom_k(Lf_!(k_A),G)\). So (ii) implies~(v). It is clear that (v) implies~(iii) and (iii) implies~(iv). For \(G=e_{b*}E\) we have \(R\Hom_k(Lf_!(k_A),G)=\Hom_k\bigl((Lf_!(k_A))(b),E\bigr)\) and \(R\Gamma_B(G)=\Hom_k(k,E)\). As \(E\) is an injective cogenerator, (iv) implies~(ii).

For the example, \(H_1(A,\Z_p)\) is the direct limit of \(\Z_p\xrightarrow{p}\Z_p\xrightarrow{p}\cdots\), that is, \(\mathbb{Q}_p\), and \(LH_{\bullet}(A,\Z_p)\simeq\Z_p\oplus\mathbb{Q}_p[1]\). It remains to show that
\[
  R\Hom_{\Z_p}(\mathbb{Q}_p,\Z_p)\simeq R\lim\bigl(\cdots\xrightarrow{p}\Z_p\xrightarrow{p}\Z_p\bigr)
\]
is zero. The inverse limit is \(\bigcap_np^n\Z_p=0\). And \(\lim^1\) is zero, because for every sequence \((y_n)\) in \(\Z_p\) the elements \(x_n=\sum_{i\ge0}p^iy_{n+i}\) satisfy \(x_n-px_{n+1}=y_n\).
\end{proof}

\subsection*{Linearized categories}

On scans~61--65, 73--77, 79, 81 and~86 of cote~134-8 Grothendieck replaces \(\PSh_k(A)\) by a \(k\)-linear abelian category \(\mathcal{M}\) with a distinguished object \(1_{\mathcal{M}}\) in the role of the constant presheaf~\(k_A\). In place of the inverse image from the final category one has the functor \(\kappa^*\colon\Mod_k\to\mathcal{M}\), \(V\mapsto1_{\mathcal{M}}\otimes_kV\). It has the right adjoint \(\kappa_*=\Hom_{\mathcal{M}}(1_{\mathcal{M}},-)\), which takes the place of the global sections. If it also has a left adjoint \(\kappa_!\), then \(L\kappa_!\) takes the place of homology.

\begin{proposition}\label{prop:vi4-ab-linearized-cats}
Let \(\mathcal{M}\) be a locally presentable \(k\)-linear abelian category with a distinguished object \(1_{\mathcal{M}}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(\kappa^*\) has a left adjoint \(\kappa_!\) if and only if it commutes with small inverse limits. For \(\mathcal{M}=P^{\&}\), where \(P\) is a small \(k\)-additive category, this means that the modules \(1_{\mathcal{M}}(x)\), \(x\in P\), are projective of finite type.
\item Suppose that \(\kappa_!\) exists. Then \(\kappa^*\) is fully faithful if and only if all \(V\to\kappa_*\kappa^*(V)\) are isomorphisms, and also if and only if all \(\kappa_!\kappa^*(V)\to V\) are isomorphisms. Suppose that \(\mathcal{M}\) has enough projectives and that \(L\kappa_!(1_{\mathcal{M}})\to k\) is an isomorphism. Then \(\kappa^*\) is fully faithful. For a projective object \(x\), put \(V=\kappa_!x\). The unit \(x\to\kappa^*V\) becomes an isomorphism under \(L\kappa_!\) if and only if the derived counit \(L\kappa_!(\kappa^*V)\to V[0]\) is an isomorphism. This holds if \(V\) is finitely generated, and for all such \(x\) if small direct sums in \(\mathcal M\) are exact. If \(k\to\kappa_*(1_{\mathcal{M}})\) is an isomorphism, then so is \(V\to\kappa_*\kappa^*(V)\) for every projective module \(V\) of finite type. It can happen that \(\kappa^*\) is fully faithful, but \(L_1\kappa_!(1_{\mathcal{M}})\) and \(R^1\kappa_*(1_{\mathcal{M}})\) are not zero.
\item Let \(\mathcal{M}=\Mod_k\), and let \(1_{\mathcal{M}}=X\) be a projective module of finite type. The morphism \(x\to\kappa^*\kappa_!(x)\) is an epimorphism for all \(x\) if and only if \(X\) has rank \(\le1\) at every prime ideal of \(k\), and an isomorphism for all \(x\) if and only if \(X\) has rank \(1\) everywhere. The morphism \(\kappa^*\kappa_*(x)\to x\) is an epimorphism for all \(x\) if and only if \(X\) has rank \(\ge1\) everywhere, and a monomorphism for all \(x\) if and only if \(X\) has rank \(\le1\) everywhere.
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-8, scans~61--65, 73, 74, 76, 77, 79 and~86. For the qualification of the lemma on projectives on scan~76 see \cite[Theorem~1.18 and Remark~10.1]{Linearization2026}. The arguments with the two adjunctions and the distinction between the two dual formulas on scans~79 and~81 also occur in the analysis of these sheets by GPT-6 Astra (ChatGPT Pro mode, 19~November 2026).}

\begin{proof}
(a) Apply Freyd's special adjoint functor theorem to \(\Mod_k\), the source of \(\kappa^*\) \cite[Ch.~3, \S M, p.~89]{Freyd1964}. The solution set argument is given in Section~\ref{sec:vi4-lin-setup}. Inverse limits in \(P^{\&}\) are formed value by value. So \(\kappa^*\) commutes with them if and only if all functors \(V\mapsto1_{\mathcal{M}}(x)\otimes_kV\) do, and by the proof of Proposition~\ref{prop:vi4-ab-relative-triple}(b) and \cite[Tags~059K and~058R]{StacksProject} this means that the modules \(1_{\mathcal{M}}(x)\) are projective of finite type.

(b) Apply the full faithfulness criterion to the two adjunctions \cite[Tag~0036]{StacksProject}. The functor \(\kappa^*\) is exact since it has both adjoints. Hence \(\kappa_!\) takes projectives to projectives. On scan~76 Grothendieck first calculates the ordinary counit. Write \(U=1_{\mathcal M}\). Under
\[
  \kappa_!(U\otimes_k V)\simeq\kappa_!(U)\otimes_k V
\]
the counit is \(\epsilon_k\otimes 1_V\). This follows first on sums of copies of \(k\) by naturality, then on a cokernel of a map between such sums since both sides preserve colimits. Thus for full faithfulness it suffices that \(\epsilon_k\) be invertible. The first corollary on scan~76 shows the arrow \(\alpha_k\) without an isomorphism sign. We read it with the isomorphism specified lower on the sheet. The mere existence of the map would give no restriction, as the rank-two example in~(c) shows.

In the derived calculation \(x\) is projective, so \(L\kappa_!(x)=V[0]\). The composite
\[
 V[0]\longrightarrow L\kappa_!(\kappa^*V)\longrightarrow V[0]
\]
is the identity by the triangle identity in degree zero, since an endomorphism of \(V[0]\) is determined there. This proves the equivalence. The module \(V\) is projective. If it is of finite type, its counit is a retract of a finite sum of copies of the derived counit at \(k\). If sums in \(\mathcal M\) are exact, the same argument works for an arbitrary projective \(V\). Indeed any sum of copies of a projective resolution of \(U\) then resolves the corresponding sum of copies of \(U\), and \(\kappa_!\) preserves sums. The hypothesis on sums enters in passing to this resolution. For the failure with an infinite free module see Remarks~\ref{rem:vi4-lin-projective-unit} and~\ref{rem:vi4-lin-other-E} below.

The statement on \(\kappa_*\) is clear for \(V=k^n\), and it follows for direct summands. For the last statement let \(\mathcal{M}=\PSh_k(A)\) with \(|A|\simeq S^1\). Then \(\kappa^*\) is fully faithful, since \(A\) is connected, and \(H_1(A,k)=H^1(A,k)=k\).

(c) We have \(\kappa_!(x)=\kappa_*(x)=X^{\vee}\otimes_kx\). The two morphisms are obtained from \(k\to X\otimes_kX^{\vee}\) and \(X\otimes_kX^{\vee}\to k\) by tensoring with~\(x\). At a prime ideal where \(X\) is free of rank \(r\) the first one sends \(1\) to the unit matrix with \(r\) rows, and the second one is the trace. So the first one is surjective if and only if \(r\le1\), and bijective if and only if \(r=1\). The second one is surjective if and only if \(r\ge1\), and injective if and only if \(r\le1\).
\end{proof}

The two questions about monomorphisms and epimorphisms on scan~77 are equivalent in the indicated generality. For any \(x,z\) the adjunctions identify
\[
 \Hom(\kappa^*\kappa_!x,z)\simeq
 \Hom_k(\kappa_!x,\kappa_*z)\simeq
 \Hom(x,\kappa^*\kappa_*z).
\]
Under these identifications, precomposition with the unit at \(x\) and postcomposition with the counit at \(z\) give the same map to \(\Hom(x,z)\). Indeed a map \(a:\kappa_!x\to\kappa_*z\) gives the composite of the unit, \(\kappa^*a\) and the counit. Hence all the units are epic precisely when all these counits are monic. In \(M^{\&}\) it suffices to test the units on the objects of \(M\), since the representables detect monomorphisms. In~(c) take \(x=k\) and \(X=k^2\) over a field. The unit misses the off-diagonal matrices and the counit kills them. Thus the short exact sequence drawn at the head of scan~79 requires a hypothesis on the unit.

\emph{The two duals on scans~79 and~81.}
For every \(x\), adjunction gives
\[
  (\kappa_!x)^\vee=\Hom_{\mathcal M}(x,U),\qquad U=1_{\mathcal M}.
\]
The box on scan~79 asks for the formula in the other direction. If \(x\) is a compact projective, put \(H=\Hom_{\mathcal M}(x,U)\). A presentation of \(V\) by free modules gives
\[
  \Hom_{\mathcal M}(x,U\otimes_k V)=H\otimes_k V.
\]
Indeed \(\Hom(x,-)\) preserves sums by compactness and cokernels by projectivity. If \(H\) is finite projective, the right side is \(\Hom_k(H^\vee,V)\), so \(\kappa_!x=H^\vee\) by Yoneda. This applies to \(x\in M\) in the example \(\mathcal M=M^{\&}\), the category of additive presheaves of scan~77. For general \(x\) the reverse formula via evaluation requires reflexivity of \(\kappa_!x\). The finiteness of the dual alone, suggested on scan~81, does not ensure it. For \(U=\Z\) in \(\Ab\), the two adjoints are the identity and \(x=\Z/2\) has zero dual.

There is a further question mark on scan~79. If the two units are represented by \(u,v\) in \(M\) and \(M^{\op}\) respectively, the comparison calls for a natural isomorphism
\[
  M(x,u)\simeq M(v,x)^\vee.
\]
Here we write \(v\) also for the underlying object of \(M\). By Yoneda any such map is given by a functional \(t:M(v,u)\to k\), through the pairing \((f,g)\mapsto t(fg)\). Thus one must have such a functional inducing the displayed isomorphism for every \(x\). With finite projective values this says exactly that the pairings are perfect. It need not follow even when both units come from the same object. Take the additive hull of the \(k\)-linearization of \(0\to1\), over a field, and take \(u=v\) to be the vertex \(0\). At \(x=1\) the two modules are \(0\) and \(k\).

The calculation at the foot of the sheet has a different scope. For a nonnegative chain complex \(C\), \(H^0(C^\vee)=H_0(C)^\vee\), since both sides are the functionals on \(C_0\) vanishing on \(dC_1\). Degreewise duality gives an anti-equivalence between chains and cochains with finite projective terms, by evaluation in each degree. The displayed equality of degree-zero groups needs no such hypothesis. The example \((\Z/2)[0]\) excludes an anti-equivalence by ordinary duality on all complexes.

Now let \(f\colon M\to N\) be a \(k\)-additive functor between small \(k\)-additive categories. Let \(1_N\) be an object of \(N^{\&}\) whose values are projective modules of finite type, and let \(1_M=f^*1_N\). By~(a) we have functors \(\kappa_{M!}\) and \(\kappa_{N!}\), and \(\kappa_{N!}f_!=\kappa_{M!}\). We write \(LH_{\bullet}(M,-)=L\kappa_{M!}\), and \(W_M\) for the class of the morphisms of \(M^{\&}\) that \(LH_{\bullet}(M,-)\) takes to isomorphisms, and similarly for~\(N\). An object with zero homology is called \emph{acyclic}. For \(G\in N^{\&}\) there is a morphism
\begin{equation}\label{eq:vi4-ab-linearized-comparison}
  LH_{\bullet}(M,f^*G)=LH_{\bullet}(N,Lf_!f^*G)\longrightarrow LH_{\bullet}(N,G).
\end{equation}
On scan~75 Grothendieck compares the following conditions:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(H_i(M,f^*y)=0\) for \(i>0\), and \(H_0(M,f^*y)\to H_0(N,y)\) is an isomorphism, for all \(y\in N\);
\item \eqref{eq:vi4-ab-linearized-comparison} is an isomorphism for all \(G\in N^{\&}\);\\
  \textup{(ii\('\))} \(LH_{\bullet}(N,-)\) takes \(Lf_!f^*G\to G\) to an isomorphism for all \(G\in N^{\&}\);
\item and~\textup{(iii\('\))}: the last two conditions for the objects \(G=y\) of \(N\) only;
\item if \(G\) is acyclic, so is \(f^*G\);\quad \textup{(iv\('\))} \(G\) is acyclic if and only if \(f^*G\) is;
\item \(f^*\) takes \(W_N\) to \(W_M\);\quad \textup{(v\('\))} a morphism \(u\) belongs to \(W_N\) if and only if \(f^*u\) belongs to \(W_M\);
\item \textup{(iv)} is satisfied, and \(f^*\) induces an equivalence of the localizations \(W_N^{-1}N^{\&}\) and \(W_M^{-1}M^{\&}\).
\end{enumerate}
In~(ii\('\)) he writes \(f_!\) instead of \(Lf_!\). But with \(f_!\) this condition does not imply~(ii). Let \(M=\mathrm{Add}_k(A)\) with \(|A|\simeq S^1\), and \(N=\mathrm{Add}_k(e)\). Then \(f_!f^*V=H_0(A,V)=V\) for all \(k\)-modules \(V\), but \(H_1(A,k)=k\).

\begin{proposition}\label{prop:vi4-ab-six-conditions}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The conditions \textup{(i)}, \textup{(ii)}, \textup{(ii\('\))}, \textup{(iii)} and~\textup{(iii\('\))} are equivalent, and they imply~\textup{(v\('\))}. Moreover \textup{(v\('\))} implies \textup{(v)} and~\textup{(iv\('\))}, and each of these two implies~\textup{(iv)}.
\item Suppose that \(LH_{\bullet}(M,1_M)\to k\) and \(LH_{\bullet}(N,1_N)\to k\) are isomorphisms. Then \textup{(v)} implies~\textup{(i)}. If moreover \(y\to\kappa_N^*\kappa_{N!}(y)\) is an epimorphism for all \(y\in N\), then \textup{(iv)} implies~\textup{(i)}, too.
\item Suppose that homology induces equivalences of \(W_M^{-1}M^{\&}\) and \(W_N^{-1}N^{\&}\) with \(D_{\ge0}(\Mod_k)\). Then \textup{(ii)} implies~\textup{(vi)}. By Theorem~\ref{thm:vi4-lin-test} this applies to \(M=\mathrm{Add}_k(A)\) and \(N=\mathrm{Add}_k(B)\) for weak test categories \(A\) and~\(B\).
\end{enumerate}
\end{proposition}

\sourcecredit{Cote~134-8, scans~73--76; the implications in~\textup{(a)} and~\textup{(b)} are those of the diagram on scan~75.}

\begin{proof}
(a) The objects \(y\) of \(N\) are projective in \(N^{\&}\), so (i) and~(iii) are equivalent. By~\eqref{eq:vi4-ab-linearized-comparison}, (ii) is equivalent to~(ii\('\)), and (iii) to~(iii\('\)). Every \(G\in N^{\&}\) has a resolution by sums of objects of~\(N\). The functor \(f^*\) is exact and commutes with sums, and the homology functors commute with sums. So (iii) implies~(ii). The other implications are clear, because \(G\) is acyclic if and only if \(0\to G\) belongs to~\(W_N\).

(b) Let \(y\in N\) and \(V=\kappa_{N!}(y)\), and let \(\eta\colon y\to\kappa_N^*V\)\hypertarget{via-pair-unit}{} be the adjunction morphism. As \(y\) is representable, \(V=1_N(y)^\vee\) is finite projective. Thus Proposition~\ref{prop:vi4-ab-linearized-cats}(b) gives \(\eta\in W_N\) already by the finite sum argument. By assumption~\eqref{eq:vi4-ab-linearized-comparison} is an isomorphism for \(G=1_N\), hence also for \(G=\kappa_N^*V=1_N\otimes_kV\). So it is an isomorphism for \(G=y\) if and only if \(f^*\eta\) belongs to~\(W_M\). This is the case if (v) is satisfied. Now let \(\eta\) be an epimorphism, and let \(y^{\flat}\) be its kernel. As \(\eta\) belongs to \(W_N\), the object \(y^{\flat}\) is acyclic. If (iv) is satisfied, \(f^*y^{\flat}\) is acyclic, too, and so \(f^*\eta\) belongs to~\(W_M\), because \(f^*\) is exact.

(c) By~(ii) the functors \(LH_{\bullet}(M,f^*(-))\) and \(LH_{\bullet}(N,-)\) are isomorphic. So \(f^*\) is compatible with the two equivalences.
\end{proof}

\begin{remark}\label{rem:vi4-ab-interval-algebras}
On scan~81 of cote~134-8 Grothendieck sketches the notion of a linear interval algebra in a linearized category \((\mathcal{M},1_{\mathcal{M}})\). With it he wants to compare the localization of \(\mathcal{M}\) by the morphisms that induce isomorphisms in homology with \(D_{\ge0}(\Mod_k)\). This comparison is the subject of Chapter~\ref{ch:vi4-linearization}, which develops the theorem and counterexamples of \cite{Linearization2026}. For the theorem see Theorem~\ref{thm:vi4-lin-positive}. For the endpoint calculation on scan~81 see Proposition~\ref{prop:vi4-lin-interval-transfer-failure}, and for the extension question on scan~86 see Proposition~\ref{prop:vi4-lin-raw-interval-map}.
\end{remark}

\subsection*{Can the category be recovered from its additive envelope?}

The additive envelope \(P=\mathrm{Add}_k(A)\) of a small category has more structure than an arbitrary \(k\)-additive category. It has the diagonal
\[
  \delta\colon P\longrightarrow P\otimes_kP=\mathrm{Add}_k(A\times A),\qquad a\longmapsto(a,a),
\]
and the functor \(\varepsilon\colon P\to\mathrm{Add}_k(e)\) that sends every object \(a\) of \(A\) to~\(k\). Grothendieck discusses this structure on scans~121--125 of cote~134-6 and on scans~37--38 of cote~134-8. For \(x\) and \(y\) in \(P\) let \(x\boxtimes y\) be their product in \(P\otimes_kP\). On scan~38 he asks whether \(A\) can be recovered as the category of the ``exponential'' pairs \((x,u)\), where \(x\) is an object of \(P\) and \(u\colon\delta(x)\to x\boxtimes x\) is an isomorphism. This is almost right if one takes only the obvious isomorphisms \(\delta(a)=a\boxtimes a\). If one admits all isomorphisms \(u\), one can get more objects than those of~\(A\).

\begin{theorem}\label{thm:vi4-ab-coalgebra-recovery}
Let \(A\) be a small category, \(k\) a commutative ring different from zero, and \(P=\mathrm{Add}_k(A)\) with the functors \(\delta\) and~\(\varepsilon\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The objects \(a\) of \(A\) are the objects \(x\) of \(P\) with \(\varepsilon(x)\cong k\). Call a morphism \(f\colon a\to b\) of \(P\) \emph{strictly group-like} if \(\delta(f)=f\boxtimes f\) and \(\varepsilon(f)=1\). The set of these morphisms is the set of the locally constant maps from \(\Spec(k)\) to \(\Hom_A(a,b)\). So if \(\Spec(k)\) is connected, one recovers the category~\(A\). If \(\Spec(k)\) is not connected, one obtains a larger category, unless all sets \(\Hom_A(a,b)\) have at most one element.
\item Consider the pairs \((x,u)\) with an object \(x\) of \(P\) and an isomorphism \(u\colon\delta(x)\to x\boxtimes x\). One of them is \((0,0)\), which does not come from~\(A\). Even if one requires that \(\varepsilon(x)\cong k\) and that \(u\) is coassociative and compatible with \(\varepsilon\), there can be pairs that are not isomorphic to a pair \((a,\id)\) with \(a\in A\). Let \(A\) be the group \(G=\{1,\sigma\}\) of order \(2\), with the only object~\(*\). Let \(t\in k\) be such that \(1+4t\) is invertible and not a square in \(k\), for example \(k=\F_3\) and \(t=1\), or \(k=\mathbb{Q}\) and \(t=\tfrac14\). Then
\[
  u_t=1\otimes1+t\,(1-\sigma)\otimes(1-\sigma)\in k[G]\otimes_kk[G]
\]
is an example.
\end{enumerate}
\end{theorem}

\sourcecredit{Answers the question on cote~134-8, scan~38; see also cote~134-6, scans~121--125.}

\begin{proof}
(a) An object of \(P\) is a finite sum \(x=a_1\oplus\cdots\oplus a_n\) of objects of \(A\), and \(\varepsilon(x)=k^n\). This is isomorphic to \(k\) only for \(n=1\). A morphism \(f\colon a\to b\) is a linear combination \(\sum_uc_uu\) of elements \(u\) of \(\Hom_A(a,b)\). We have \(\delta(f)=\sum_uc_u(u,u)\) and \(f\boxtimes f=\sum_{u,v}c_uc_v(u,v)\). So \(f\) is strictly group-like if and only if
\[
  c_u^2=c_u,\qquad c_uc_v=0\text{ for }u\ne v,\qquad\sum_uc_u=1 .
\]
Such a family of idempotent elements is the same as a decomposition of \(\Spec(k)\) into open and closed subsets with the indices \(u\), that is, a locally constant map \(\Spec(k)\to\Hom_A(a,b)\).

(b) Let \(\zeta=1-\sigma\). Then \(\zeta^2=2\zeta\) and \(\zeta\sigma=-\zeta\). For \(z=\zeta\otimes\zeta\) we get \(z^2=4z\), and so
\[
  (1+tz)\Bigl(1-\frac{t}{1+4t}\,z\Bigr)=1 .
\]
Hence \(u_t=1+tz\) is invertible. It is compatible with \(\varepsilon\), because \(\varepsilon(\zeta)=0\). For the coassociativity we have to compare \((u_t\boxtimes\id)\,(\delta\boxtimes\id)(u_t)\) with \((\id\boxtimes u_t)\,(\id\boxtimes\delta)(u_t)\) in \(k[G]^{\otimes3}\). The first one is
\[
  \bigl(1+t\,\zeta\otimes\zeta\otimes1\bigr)\bigl(1+t\,(1\otimes1-\sigma\otimes\sigma)\otimes\zeta\bigr).
\]
Since \((\zeta\otimes\zeta)(\sigma\otimes\sigma)=\zeta\otimes\zeta\), the term with \(t^2\) is zero. So the product is \(1+ts\) with
\[
  s=2-\sigma\otimes1\otimes1-1\otimes\sigma\otimes1-1\otimes1\otimes\sigma+\sigma\otimes\sigma\otimes\sigma .
\]
This is symmetric in the three factors. The second product is obtained from the first one by reversing the order of the factors, so the two are equal.

Suppose that \(f=a+b\sigma\) is an isomorphism from \((*,\id)\) to \((*,u_t)\), that is, \(u_t\,\delta(f)=f\otimes f\). If we apply \(\varepsilon\otimes\varepsilon\), we get \(a+b=(a+b)^2\), and so \(a+b=1\), because \(f\) is invertible. Now apply the homomorphism \(k[G]\otimes_kk[G]\to k\) that sends \(\sigma\otimes1\) and \(1\otimes\sigma\) to~\(-1\). It sends \(\delta(f)\) to \(a+b=1\), \(f\otimes f\) to \((a-b)^2\) and \(u_t\) to \(1+4t\). So \(1+4t=(a-b)^2\), which contradicts the choice of~\(t\).
\end{proof}

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-ab-answers}

The scans without an asterisk belong to cote~134-6; those marked with an asterisk belong to cote~134-8.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
5; 22--23 (134-5) & Is the category of the abelian presheaves on the cubes \(\square\), and on the hemispheres \(\bigcirc\), equivalent to \(\Ch_{\ge0}(\Ab)\), as for~\(\Delta\)? & For the hemispheres with degeneracies yes (Bourn). For the cubes no: one obtains the augmented semi-simplicial abelian groups (Lack and Street). For the cubes with connections yes (Brown and Higgins): Theorem~\ref{thm:vi4-ab-cellular-integrator}(e),~(f). \\ \addlinespace[0.35em]
9 & Do the two ways to pass from a presheaf on \(A\) to a simplicial abelian group agree up to weak equivalence? & Yes: Remark~\ref{rem:vi4-ab-scan9-square}. \\ \addlinespace[0.35em]
14; 6--8\(^*\) & Is a morphism of abelian presheaves a weak equivalence if and only if it induces isomorphisms in homology? Is \(\pi_i(|A/F|,0)\cong H_i(A,F)\)? & Not in general, for example not for the group \(\Z/2\). Yes for \(\Delta\) and its powers, for \(\Theta_n\) and for~\(\Theta\) (Hubert): Proposition~\ref{prop:vi4-ab-whitehead-comparison}. \\ \addlinespace[0.35em]
15--18 & Does the complex \(L_{\bullet}\) that is made of the cells, with the signs of Stokes, depend on the choice of the orientations? & Only up to a well-determined isomorphism: Proposition~\ref{prop:vi4-ab-stokes-orientation}. \\ \addlinespace[0.35em]
17, 19 & If not all isomorphisms are identities, one has to choose a representative for each face, and the squares~(19) have to commute. For a full subcategory of \((\mathrm{Ord})\) one can take the inclusions of subsets. & Such a choice is not always possible: Proposition~\ref{prop:vi4-ab-stokes-orientation}(c). The inclusions of subsets satisfy the condition, but over a nonzero ring \(L_\bullet\) can then fail to be an integrator. See Remark~\ref{rem:vi4-ab-strict-inclusions}. \\ \addlinespace[0.35em]
15, 18, 20 & Is this complex an integrator for \(\Delta\), \(\square\) and \(\bigcirc\)? When is it one in general? & It is one if all arrows are monomorphisms, and also for~\(\Delta\). For \(\square\) and \(\bigcirc\) with degeneracies and \(k\ne0\) one must pass to the normalized summand. See Theorem~\ref{thm:vi4-ab-cellular-integrator}(a)--(d). \\ \addlinespace[0.35em]
21--24 & Can\hypertarget{via-pair-forms}{} integral homotopy types be described by complexes like that of de~Rham, with divided powers? & For nilpotent spaces of finite type the weighted algebra determines the space. The virtual complexes include more objects. See Remark~\ref{rem:vi4-ab-divided-powers} and, for simplicial schemes, Chapter~\ref{ch:vi4-schematization}. \\ \addlinespace[0.35em]
24 & Is a finitely presented torsion-free nilpotent group in a canonical way the group of integral points of an affine nilpotent group scheme of finite type over \(\Z\)? He recalls some doubt about this. & Yes. Fix any positive upper bound on the class in Theorem~\ref{thm:vi4-sch-nilpotent}. For smooth models with unipotent generic fiber, connected fibers can be impossible (Theorem~\ref{thm:vi4-sch-class-three}). \\ \addlinespace[0.35em]
24 & Is the category of these groups, localized with respect to the monomorphisms with image of finite index, equivalent to the category of the affine nilpotent connected algebraic groups over \(\Q\)? & Yes, with ``unipotent'' in place of ``nilpotent'' (Mal'cev): Remark~\ref{rem:vi4-sch-commensurable}. \\ \addlinespace[0.35em]
47--53, 61--66; 4--14\(^*\) & Is the homology of \(|A/F|\) with coefficients in \(k\) determined by \(k[F]\)? Does every \(A\) have an integrator? & Yes, for every small category~\(A\): Theorem~\ref{thm:vi4-ab-integrator}. \\ \addlinespace[0.35em]
48 & A group has no special integrator over \(\Z\) unless it is finite. & Not true, for example not for the group~\(\Z\). A group has a special integrator if and only if it is of type \(\mathrm{FP}_\infty\): Remark~\ref{rem:vi4-ab-special-groups}. \\ \addlinespace[0.35em]
52 & Is a complex in \(D^-(\Ab)\) determined by its morphisms to the complexes in \(D^+(\Ab)\)? & Yes, up to a unique isomorphism, and the same is true over every hereditary ring. Over other rings the isomorphism need not be unique: Proposition~\ref{prop:vi4-ab-yoneda-derived}. \\ \addlinespace[0.35em]
60; 35--36\(^*\) & The formula \(Rf_*(f^*K^{\bullet})\simeq R\uHom_k(Lf_!(k_A),K^{\bullet})\), and a more general one with \(F'_{\bullet}\) in place of~\(k_A\). & Not true in general, as he found himself (scans~35--36\(^*\)). The functors \(f\) for which the second formula holds are determined in Theorem~\ref{thm:vi4-ab-withdrawal}. \\ \addlinespace[0.35em]
63--66 & Does every abelianizator come from an integrator? & Its complex does. Its isomorphism \(\lambda\) need not, already for \(A=\Delta\), but it does if one works with the derived \(\infty\)-category: Proposition~\ref{prop:vi4-ab-abelianizators} and Remark~\ref{rem:vi4-ab-abelianizators-coherent}. \\ \addlinespace[0.35em]
64, 93 & Is \(L'\) projective if the functor \(-*_kL'\) is exact? & No, as he notes on scan~93: if \(A\) has only one arrow, the functor is exact if and only if \(L'\) is flat. See Section~\ref{sec:vi4-ab-pairings}. \\ \addlinespace[0.35em]
69 & The functor that forgets an algebraic structure commutes with direct limits. & This should be: with inverse limits. See Section~\ref{sec:vi4-ab-pairings}. \\ \addlinespace[0.35em]
72 & For a pseudo-topos \(\mathcal{A}\) one has \(\Wh(X\times Y)\cong\Wh(X)\otimes\Wh(Y)\). & True if the functors \(X\times-\) have right adjoints. Not true for \(\mathcal{A}=\Ab\): Correction~\ref{corr:vi4-ab-pseudotopos-tensor}. \\ \addlinespace[0.35em]
76 & For a sum of commutative monoids, does the external product \(\circledast\) agree with the tensor product? & Only for groups in which \(g^2=1\) for all \(g\): Proposition~\ref{prop:vi4-ab-commutative-monoids}. \\ \addlinespace[0.35em]
87 & Is every reflexive abelian topos algebraic, at least if the equivalence between cosheaves and sheaves holds for all coefficients? & No. This stronger property characterizes the abelian topoi with \(\mathrm{AB6}\) and \(\mathrm{AB4}^*\): Theorem~\ref{thm:vi4-ab-reflexive}. Some of them have no objects of finite presentation except~\(0\): Example~\ref{ex:vi4-ab-almost-modules}. \\ \addlinespace[0.35em]
87 & Can one define a functor between cosheaves and sheaves by the pairing alone? & Yes: Proposition~\ref{prop:vi4-ab-dual-pair-functor}. \\ \addlinespace[0.35em]
99 & For a topos \(\mathcal{T}\), are sheaves on \(\mathcal{T}\) and on \(\mathcal{T}_{\mathrm{ab}}\) with values in an arbitrary complete additive category the same? & Yes: Proposition~\ref{prop:vi4-ab-topos-coefficients}. \\ \addlinespace[0.35em]
108 & Is \(K^-(\mathrm{UlProj}(\PSh_k(A))) \to D^-(\PSh_k(A))\) fully faithful? & Yes, without finiteness hypotheses: Proposition~\ref{prop:vi4-ab-envelopes}(c). \\ \addlinespace[0.35em]
111--121; 66--67\(^*\) & Under which conditions do the derived functors of the four pairings exist, and how can one compute them? & Conditions on the exactness of products and sums in the category of coefficients, and on its flat and coflat objects. For \(R\uHom_k\) one has to take injective resolutions of the second argument: Proposition~\ref{prop:vi4-ab-kflat-coflat} and Theorem~\ref{thm:vi4-ab-derived-pairings}. \\ \addlinespace[0.35em]
116--118 & Proposition~4: if the projective objects of \(\mathcal{N}\) are \(k\)-flat, then \(F*_k-\) is exact for projective \(F\) in \(P^{\&}_{\mathcal{N}}\). & True, with a proof for infinite sums: Proposition~\ref{prop:vi4-ab-projective-coefficients}. \\ \addlinespace[0.35em]
121--125; 37--38\(^*\) & Can \(A\) be recovered from \(\mathrm{Add}_k(A)\) with its diagonal, as the category of the pairs \((x,u)\) with an isomorphism \(u\colon\delta(x)\simeq x\otimes_kx\)? & For \(k\ne0\) with connected spectrum, use the objects of augmentation rank one with \(u=\id\) and the strictly group-like arrows. If one admits all \(u\), there can be more objects, for example for the group~\(\Z/2\): Theorem~\ref{thm:vi4-ab-coalgebra-recovery}. \\ \addlinespace[0.35em]
125 & Is it sufficient for formula~(136) that the modules \(\Hom_P(b,a)\) are flat? & Not in general. It is sufficient that they are projective: Proposition~\ref{prop:vi4-ab-change-coefficients}. \\ \addlinespace[0.35em]
15--25\(^*\) & Is there a dualizing complex for every finite ordered set \(I\), and is \(p^!(k_e)\) one? & Not in general. For \(\{0<1\}\) there is one, but \(p^!(k_e)\) is not dualizing, and for \(\{0<1<2\}\) there is none. For nonempty faces in reverse inclusion order it is dualizing \cite[Corollary~4.21 for \(\Z\)]{SanchoTorres2025}. See Theorem~\ref{thm:vi4-ab-poset-duality} and the discussion of shift and twist. \\ \addlinespace[0.35em]
18--19\(^*\) & For which small categories \(A\) does \(R\Gamma_A\) have a right adjoint \(p^!\), and when is \(p^!(K)=p^*(K)\otimes T[d]\)? & If and only if \(k_A\) has a finite resolution by finitely generated projective presheaves. The second condition is that of Poincar\'e duality: Proposition~\ref{prop:vi4-ab-shriek-existence}. \\ \addlinespace[0.35em]
21\(^*\) & \(|I|\) is a topological manifold if all \(|I_{>x}|\) are spheres. & Not true: see the text after Example~\ref{ex:vi4-ab-projective-space}. \\ \addlinespace[0.35em]
25\(^*\) & For which finite ordered sets is \(p^!(k_e)\) a dualizing complex? & For \(k=\Z\) and for a field \(k\), if and only if every \(|I_{>x}|\) is a generalized homology sphere over~\(k\). For general \(k\) test its residue fields. See Proposition~\ref{prop:vi4-ab-dualizing-criterion} and the comparison of the two deletions following it. \\ \addlinespace[0.35em]
22--27\(^*\) & For a map \(f\) of finite ordered sets, when does \(R|f|_*\) take constructible sheaves to constructible sheaves? Is it enough that the sets \(I(f,x,y')\) are not empty? & If and only if the sets \(I(f,x,y')\) are \(k\)-acyclic. It is not enough that they are not empty, as his two examples show: Proposition~\ref{prop:vi4-ab-stratum-fibers}. \\ \addlinespace[0.35em]
27--33\(^*\) & For ringed categories, when does \(f^*\) have a left adjoint \(f_!\)? Do \(Lf_!\) and \(Rf_*\) commute with base change? & If and only if \(f^*\) commutes with inverse limits. The functor \(Rf_*\) commutes with the localizations \(B/b\to B\), and \(Lf_!\) with the projections \(b\backslash B\to B\): Propositions~\ref{prop:vi4-ab-relative-triple} and~\ref{prop:vi4-ab-base-change}. \\ \addlinespace[0.35em]
61\(^*\) & Is \(Z_n(P_\bullet)\otimes_kZ_m(Q_\bullet)\to Z_{n,m}(P_\bullet\boxtimes Q_\bullet)\) bijective, for the cycles of two complexes and those of the double complex? & Yes over a field. Not over \(\Z/4\): for \(P_\bullet=Q_\bullet=(k\xrightarrow{2}k)\) both sides for \(n=m=1\) have two elements, and the map is zero. \\ \addlinespace[0.35em]
65\(^*\) & Has the functor that takes a double complex to its total complex a left adjoint? & Yes for double complexes in non-negative degrees. In each degree the total complex is a finite sum, so the functor is exact and commutes with products. \\ \addlinespace[0.35em]
65\(^*\) & Is \(\lambda_!(x\otimes y)\to\lambda_!(x)\otimes\lambda_!(y)\) a quasi-isomorphism? & For \(A=\Delta\) this is the theorem of Eilenberg and Zilber. In general it depends on the products of the objects of~\(A\): Proposition~\ref{prop:vi4-lin-tensor}. \\ \addlinespace[0.35em]
67, 69\(^*\) & Does \(\Hom_k(-,\xi)\), for an injective \(k\)-module \(\xi\), take injective modules to projective ones? & Not in general: \(\Hom_{\Z}(\Q,\Q)=\Q\). \\ \addlinespace[0.35em]
68--71\(^*\) & For which functors \(f\) does \(f^*\) preserve the homology of all presheaves, or their cohomology? & For the \(W_k\)-aspheric functors, and for the \(W_k\)-coaspheric ones: Proposition~\ref{prop:vi4-ab-wk-asphericity}. \\ \addlinespace[0.35em]
73--77\(^*\) & When does \(\kappa^*\) have a left adjoint \(\kappa_!\)? Which implications hold between the six conditions of scan~75? & Precisely for preservation of small inverse limits. For the projective unit on scan~76 see Proposition~\ref{prop:vi4-ab-linearized-cats}(b) and Remark~\ref{rem:vi4-lin-other-E}. The implications of his diagram are true if one takes \(Lf_!\) in place of~\(f_!\): Proposition~\ref{prop:vi4-ab-six-conditions}. \\* \addlinespace[0.35em]
74\(^*\) & Can every object \(F\) be written as \(f_!(1_N)\) with \(1_N\) projective? & Only projective objects \(F\), because \(f_!\) is left adjoint to an exact functor. For representable objects \(F=a\) one can take the category \(A/a\). \\* \addlinespace[0.35em]
79, 81\(^*\) & Is \(\kappa_!(x)\) the dual of \(\Hom_M(x,1_M)\), if this module is projective and finitely generated? Is \(x\to\kappa^*\kappa_!(x)\) an epimorphism? & Yes for the objects \(x\) of \(M\) (scan~79), because \(\Hom(x,1_M\otimes_kV)=\Hom_M(x,1_M)\otimes_kV\) for them. Not for all objects of \(M^{\&}\) (scan~81): for \(x=\Z/2\) in \(\Ab\) the module \(\Hom(x,\Z)\) is zero. In general the dual of \(\kappa_!(x)\) is \(\Hom(x,1_M)\). For the rank test, the two counits and the pairing with the opposite unit see Proposition~\ref{prop:vi4-ab-linearized-cats}(c) and the discussion following it. \\
\end{longtable}
}

%% file: 11_schematization.tex
\chapter{Schematization of homotopy types}\label{ch:vi4-schematization}

\section{The question}\label{sec:vi4-sch-question}

At the end of August 1983 Grothendieck interrupts his notes on linearization for a digression that occupies the whole of cote~134-7. He asks whether there are homotopy types over an arbitrary commutative ring~\(k\). The model is the passage from a free \(\Z\)-module \(M\) of finite type to the vector bundle that it defines over \(\Spec(\Z)\): a ``continuous'' structure, given by schemes, on something that one usually regards as ``discrete'' \cite[scan~2]{GrothCote134-7}. A homotopy type over \(k\) should have homology and homotopy modules over \(k\), there should be extension of the ground ring, and for \(k=\Z\) one should find the usual homotopy types again. He speaks of the
\emph{schematization} of homotopy types.

His models are simplicial objects whose components are affine spaces, with polynomial maps between them. For such an object \(X_*\) over \(\Z\) the points with integral coordinates form a simplicial set \(X_*(\Z)\). In this way polynomials with integral coefficients would describe homotopy types. Three questions are at the center.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Can the homology of \(X_*(\Z)\) be computed by the linearization of \(X_*\), in which a module \(M\) is replaced by its algebra of divided powers? For the homotopy types \(K(\pi,n)\) this would express their homology by the derived functors of the divided power algebra. He regards failure for \(k=\Z\) as a serious threat to the prospect of schematizing homotopy types (scan~12).
\item Are the homotopy groups of \(X_*(k)\) the homology groups of the simplicial module of the tangent spaces of \(X_*\) at the base point (scan~55)? This unexpected formula would describe the homotopy groups of spheres, once these are realized by such models.
\item Is there a symmetric theory with four functors between homotopy types over \(k\) and complexes of \(k\)-modules, total homology and total homotopy, and in the other direction the functors of Eilenberg--Mac~Lane and of ``spheres'' (scans~82--89)?
\end{enumerate}

Ten days after the start a telephone call to Illusie showed that the answer to the first question is negative. Grothendieck explains why (scans~59--61): there are polynomials with rational coefficients that have integral values on the integers, like \(t(t-1)/2\). He asks whether the comparison becomes true if one admits these polynomials. This is a precise question on simplicial abelian groups, on scan~62, and he expects that with such ``binomial schemes'' every simply connected homotopy type can be schematized in an essentially unique way.

\subsection*{What was known}

The cohomology of the additive group and of its classifying objects was computed by Breen \cite{Breen1978}. Over a prime field it is also contained in Priddy's computation of the cohomotopy of free cosimplicial commutative algebras \cite{Priddy1973}. Ekedahl realized the binomial variant. Polynomial maps are replaced by \emph{numerical} maps, those with rational coefficients and integral values, and the theorem says that nilpotent homotopy types of finite type have models of this kind, unique up to homotopy \cite{Ekedahl2002}. To\"en constructed a theory of homotopy types over a ring by means of affine stacks \cite{Toen2006} and determined the homotopy sheaves of the integral affinization of a simply connected space with finitely generated homotopy groups \cite{Toen2020}. Over a field his schematization also takes account of the finite-dimensional representations of the fundamental group \cite[\S3.3]{Toen2006}. Horel proved that cosimplicial binomial rings describe nilpotent homotopy types of finite type completely \cite{Horel2024}. On the original
question, whether polynomials with integral coefficients suffice, Ekedahl wrote that several people had pointed out problems, but that he was not aware of a proof that it is impossible.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item For \emph{every} \(n\ge1\) the comparison of the first question fails for \(K(\Z,n)\), already in degree~\(n\). We compute the groups (Theorem~\ref{thm:vi4-sch-linearization}). Over \(\Q\) the corresponding comparison holds for a tower starting at a point in which step \(i\) pulls back the path fibration of \(K(V_i,i+1)\) along a polynomial map, with \(\dim V_i<\infty\). It holds also for the limit (Proposition~\ref{prop:vi4-sch-char-zero}).
\item The formula for the homotopy groups fails over \(\Z\) and over every finite field, even when the maps to all horns are projections of products of affine spaces. It is true, and natural, for the classifying complexes of simplicial unipotent groups in characteristic zero (Theorem~\ref{thm:vi4-sch-lie}).
\item Let \(X_*\) be a schematic Kan complex in the sense of Definition~\ref{def:vi4-sch-kan} over an algebraically closed field \(k\) of any characteristic, with \(X_1\) of finite dimension. Then \(\pi_1(X_*(k))\) is the group of \(k\)-points of a unipotent algebraic group (Theorem~\ref{thm:vi4-sch-pi1}). Grothendieck asks on scan~28 whether it is nilpotent. Over any field the \hyperlink{vi4-sch-edge-sheaf}{fppf sheaf of edge classes} is represented by a smooth split unipotent group. The \'etale sheaf agrees with it in characteristic zero and can differ in positive characteristic. Even if every horn map is a product projection in suitable coordinates, the \hyperlink{vi4-sch-extra-projection}{map from edges to classes} need not be one.
\item For a fixed \(c\ge1\), every finitely generated torsion-free nilpotent group of class at most \(c\) is functorially the group of integral points of a smooth affine group scheme over \(\Z\) (Theorem~\ref{thm:vi4-sch-nilpotent}). We exhibit a group of class three for which no group law on affine space works (Theorem~\ref{thm:vi4-sch-class-three}).
\item The principal towers built by lifting the classes of scans~19--20 to polynomial maps do not reach any sphere \(S^n\) with \(n\ge2\) on integral points (Theorem~\ref{thm:vi4-sch-spheres}). The question on scan~57 allows more general models.
\item The binomial comparison of scan~62 is true, for all simplicial abelian groups without \(\pi_0\) whose components are free of finite type (Theorem~\ref{thm:vi4-sch-binomial}).
\item The four functors cannot have the proposed exactness and comparison with ordinary spaces if the comparison preserves a sphere of dimension at least five, its double loop multiplication and the relevant products and fibers (Theorem~\ref{thm:vi4-sch-no-total}). The obstruction is a single group of order~\(4\).
\item The infinitesimal ``spheres'' that he proposes at the end of the cote have the expected reduced homology object, but over \(\Z\) their functions differ from the cochains of ordinary spheres (Section~\ref{sec:vi4-sch-infinitesimal}).
\end{enumerate}
On scan~78 he considers the possibility that the homotopy groups of spheres could obstruct the entire proposed structure. Even that outcome, he thinks, would clarify the limits of the program. The results on spheres and on the four functors are of this kind. What exists instead is described in Sections~\ref{sec:vi4-sch-binomial} and~\ref{sec:vi4-sch-stacks}.
\section{Unipotent bundles}\label{sec:vi4-sch-bundles}

Let \(k\) be a commutative ring. For a \(k\)-module \(M\) let \(W(M)\) be the functor \(k'\mapsto M\otimes_kk'\) from \(k\)-algebras to sets. It is a sheaf for the topology of faithfully flat and quasi-compact coverings. A \emph{unipotent bundle} over \(k\) is a functor that is isomorphic to \(W(M)\) for some \(M\). The category \(U(k)\) of unipotent bundles has all morphisms of functors as arrows, so the structure of a module is forgotten. Grothendieck arrives at this definition on scans~5--7 by considering functors that are obtained from a point by successive torsors under such \(W(M)\). For projective modules of finite type the torsors are trivial, and one gets nothing else. If \(M\) is free with the basis \(e_1,\dots,e_r\),
then \(W(M)\) is the affine space \(\Spec k[t_1,\dots,t_r]\), and the arrows \(W(M)\to W(N)\) are the polynomials with coefficients in \(N\), by evaluation on the universal tuple. For \(N\) finite free these are tuples of polynomials over \(k\). If \(M\) is projective, he calls \(W(M)\) \emph{smooth}. The final object is \(e=W(0)\).

In general the arrows \(f\colon W(M)\to W(N)\) are the \emph{polynomial laws} studied by Roby. By \cite[Proposition~I.4]{Roby1963} every polynomial law is a locally finite sum of homogeneous components \(f_i\) of degree~\(i\), and the homogeneous polynomial laws of degree~\(i\) correspond to the linear maps \(\Gamma^i(M)\to N\), where \(\Gamma^i(M)\) is the component of degree~\(i\) of the divided power algebra \cite[Th\'eor\`eme~IV.1]{Roby1963}. The universal law is \(x\mapsto\gamma_i(x)\). So the ``exponential''
\begin{equation}\label{eq:vi4-sch-exp}
  \exp(x)=\sum_{i\ge0}\gamma_i(x)\ \in\ \widehat\Gamma(M)=\prod_{i\ge0}\Gamma^i(M)
\end{equation}
contains all of them. Over each test algebra take the product \emph{after} extending scalars in each degree. Give every factor and the target \(N\) the discrete topology. The diagonal on the product takes values in the completed tensor product, with component \((i,j)\) in \(\Gamma^i\otimes_k\Gamma^j\) coming from degree \(i+j\).

 On scan~43 he says that the arrows \(W(M)\to W(N)\) are the linear maps \(\widehat\Gamma(M)\to N\) that are continuous for the product topology, that is, that factor through the projection to the product of finitely many of the \(\Gamma^i(M)\). This holds for \(M\) of finite type, with \(N\) arbitrary. On scan~10 he describes the same arrows by means of \(\widehat\Gamma(N)\), as the continuous linear maps \(\widehat\Gamma(M)\to\widehat\Gamma(N)\) that are compatible with the augmentations \(\varepsilon\) and the diagonal maps~\(\Delta\). For this he needs a statement that he recalls with some hesitation: the exponential identifies \(N\) with the set of the elements \(\xi\in\widehat\Gamma(N)\) with \(\varepsilon(\xi)=1\) and \(\Delta(\xi)=\xi\otimes\xi\). This is true for flat modules, but not in general. The following proposition also answers two doubts, on scans~46 and~52, about modules that are not projective. Let \(\mathcal O\) be the sheaf of rings \(k'\mapsto k'\).

We work in a fixed universe on the fpqc site of affine \(k\)-schemes and take sheaves in a larger one. For every \(k\)-algebra \(A\),
\[
 H^0(\Spec A,W(N))=N\otimes_k A,\qquad
 H^q(\Spec A,W(N))=0\quad(q>0).
\]
Indeed, over an affine we can refine a cover by a finite family of affines, and take their disjoint union \(\Spec B\) with \(B\) faithfully flat over \(A\) (compare \cite[Tags~03NV and~03O1]{StacksProject}). For the equalizer and the higher \v Cech groups, use the augmented complex of tensor powers of \(B\) over \(A\) with coefficients in \(N\otimes_k A\). After tensoring with \(B\) the cover has a section, so the complex contracts. Faithful flatness gives exactness before tensoring. Now induct on \(q>0\). A class dies on some such cover, by local exactness of an injective resolution in positive degree. In the \v Cech spectral sequence for this cover the rows strictly between \(0\) and \(q\) vanish by induction on all its intersections. The bottom row is exact in positive degrees. Thus restriction in degree \(q\) to \(\Spec B\) is injective, as required. In particular successive torsors under finite projective bundles starting from the point are trivial at each step, since each new base is again affine.

Derived global sections therefore give the Ext comparison in~(c), even when \(W\) itself fails to preserve exact sequences.

\begin{proposition}\label{prop:vi4-sch-modules}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(M\) is of finite type, then every arrow \(W(M)\to W(N)\) has only finitely many homogeneous components. This fails for free modules of infinite rank over \(k\ne0\).
\item Let \(M\) be flat and \(0\to N\to P\to M\to0\) an exact sequence of \(k\)-modules that does not split. Then \(W(P)\to W(M)\) is a torsor under \(W(N)\) without a section. In particular \(H^1(W(M),W(N))\ne0\) if \(\Ext^1_k(M,N)\ne0\), for instance for \(k=\Z\), \(M=\Q\) and \(N=\Z\).
\item The map \(\Ext^i_{\mathcal O}(W(M),W(N))\to\Ext^i_k(M,N)\) is not always bijective. For \(k=\Z\), \(M=\Z/2\) and \(N=\Z\) the group \(\Ext^1_{\mathcal O}(W(M),W(N))\) is zero, but \(\Ext^1_{\Z}(M,N)=\Z/2\). If \(M\) is flat, the map is bijective for all \(i\). For fixed \(M\), surjectivity for all \(N\) in degree one already implies flatness of \(M\). In general the group on the left is the pure extension group \(\operatorname{Pext}^i_k(M,N)\), both here and on the big fppf site.
\item Let \(N\) be flat. Then \(\exp\) is a bijection from \(N\) to the set of the \(\xi\in\widehat\Gamma(N)\) with \(\varepsilon(\xi)=1\) and \(\Delta(\xi)=\xi\otimes\xi\). If \(M\) is of finite type, the arrows \(W(M)\to W(N)\) are the same as the continuous linear maps \(\widehat\Gamma(M)\to\widehat\Gamma(N)\) that are compatible with \(\varepsilon\) and~\(\Delta\). For \(k=\Z\) and \(N=\Z/2\) both assertions are false.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We give Roby's argument and the version of his real vector space example valid over every nonzero ring \cite[Proposition~IV.2 and pp.~276--277 after Proposition~IV.7]{Roby1963}. Let \(m_1,\dots,m_r\) generate \(M\). Every element of \(M\otimes_kk'\) is a specialization of the element \(\sum m_jt_j\) of \(M\otimes_kk[t_1,\dots,t_r]\). The value of \(f\) at this element is a polynomial with coefficients in~\(N\), and its degree bounds the degrees of the components of~\(f\). For \(k\ne0\) and \(M=k^{(\mathbf N)}\) the formula \(f(x)=\sum_{i\ge1}x_i^{\,i}\) defines an arrow \(W(M)\to W(k)\) with infinitely many components. The degree-\(i\) term is detected on the universal element of the \(i\)-th axis, even over finite fields. For a larger basis compose with a projection.

(b) As \(M\) is flat, \(0\to N\otimes k'\to P\otimes k'\to M\otimes k'\to0\) is exact for all~\(k'\). Let \(s\) be a section of \(W(P)\to W(M)\), as a morphism of sheaves of sets. By comparing the homogeneous components of degree~\(1\) one sees that \(s_1\colon M\to P\) is a linear section of \(P\to M\).

For the example present \(\Q\) by generators \(e_j\mapsto1/j!\) for \(j\ge1\) and relations \(e_j-(j+1)e_{j+1}\). The relations are independent and eliminating the first \(j-1\) generators in each finite initial segment proves exactness. The functional taking each relation to \(1\) cannot extend to the free group. The values \(a_j\) of an extension would give
\[
 a_1\equiv\sum_{j=1}^m j!\pmod{(m+1)!}
\]
for every \(m\). Both the positive residue and its distance from \((m+1)!\) tend to infinity, since the sum is at most \(2m!\). Thus \(\Ext^1_\Z(\Q,\Z)\ne0\).

(c) Let \(\mathbb G_{\mathrm a}=W(\Z)\), which is \(\mathcal O\) as a module, and let \(2\mathbb G_{\mathrm a}\) be the image of the multiplication by~\(2\). Then \(W(\Z/2)=\mathbb G_{\mathrm a}/2\mathbb G_{\mathrm a}\). We have \(\Ext^i_{\mathcal O}(\mathcal O,\mathcal O)=0\) for \(i>0\), so \(\Ext^1_{\mathcal O}(W(\Z/2),\mathcal O)\) is the cokernel of the restriction \(\Hom(\mathbb G_{\mathrm a},\mathbb G_{\mathrm a})\to\Hom(2\mathbb G_{\mathrm a},\mathbb G_{\mathrm a})\). The composite of a homomorphism \(2\mathbb G_{\mathrm a}\to\mathbb G_{\mathrm a}\) with \(2\colon\mathbb G_{\mathrm a}\to2\mathbb G_{\mathrm a}\) is
the multiplication by an integer~\(c\). It vanishes on all elements \(x\) with \(2x=0\) of all rings, for instance on \(1\in\F_2\), so \(c=2c'\), and the homomorphism is the restriction of the multiplication by~\(c'\). So the cokernel is zero.

If \(M\) is flat, take a free resolution \(B_*\to M\). It stays exact after tensoring with every algebra because all higher Tor groups of \(M\) vanish. Thus \(W(B_*)\) resolves \(W(M)\). Each term is a sum of copies of \(\mathcal O\), acyclic for \(\Hom_{\mathcal O}(-,W(N))\) in the sense that all its higher Ext groups vanish. Indeed the Hom complex into an injective resolution is the product of the corresponding complexes for \(\mathcal O\), and products of modules are exact. The resulting complex is \(\Hom_k(B_*,N)\), with identification given by global sections, proving~(c).

Here is the obstruction in degree one. A short exact sequence is pure if it stays exact on tensoring with every module. Take an extension \(\mathcal E\) of \(W(M)\) by \(W(N)\) as sheaves of \(\mathcal O\)-modules. It is exact on sections over every affine, by the vanishing of \(H^1\) for \(W(N)\). Put \(P=\mathcal E(k)\). Over each \(k\)-algebra \(R\) compare the two rows
\[
\begin{array}{ccccccc}
 N\otimes_k R &\longrightarrow&P\otimes_k R&\longrightarrow&M\otimes_k R&\longrightarrow&0\\
 \Vert &&\downarrow&&\Vert\\
 N\otimes_k R &\lhook\joinrel\longrightarrow&\mathcal E(R)&\longrightarrow&M\otimes_k R&\longrightarrow&0 .
\end{array}
\]
The middle arrow extends restriction by \(R\)-linearity. The first map in the top row is injective by composition, so the middle arrow is an isomorphism. Taking \(R=k\oplus T\) with square-zero ideal \(T\) gives purity for every module \(T\). Conversely \(W\) takes a pure sequence to an extension exact on each affine. Thus the comparison in degree one includes the pure classes in ordinary Ext. If it is onto for every \(N\), take a free presentation \(0\to N\to B\to M\to0\). Its purity gives \(\operatorname{Tor}_1^k(M,T)=0\) for every \(T\), as claimed.

In all degrees the identification with pure Ext is \cite[Tag~0709, with the conventions of Tag~06Z3]{StacksProject} for the big fppf site. To spell out the variance in its proof, resolve the second argument \(N\) by pure injectives \(N\to I^\bullet\), using pure short exact sequences. Each \(I^j\) is injective for extensions along pure inclusions. Applying \(W\) gives an injective resolution of \(W(N)\) in the category of adequate module sheaves \cite[Tags~06ZJ and~0708]{StacksProject}. Its Ext groups agree with those in all module sheaves \cite[Tags~06ZV and~06ZW]{StacksProject}. A class here maps \(W(M)\) to \(W(N)[i]\). Indeed, applying \(\Hom_{\mathcal O}(W(M),-)\) gives \(\Hom_k(M,I^\bullet)\), since the values on the base determine a linear morphism on every algebra. The cohomology is pure Ext, zero for \(i>0\) if \(M\) is finitely presented \cite[Tag~0706]{StacksProject}.

To pass to fpqc, work on the same affine basis. The inclusion of fpqc into fppf module sheaves preserves injectives, since its left adjoint is exact sheafification and the structure sheaf is unchanged. An fpqc injective resolution of \(W(N)\) augmented by \(W(N)\) is exact on every affine by the calculation above (see also \cite[Tags~03OA, 03F9 and~03FD]{StacksProject}). It therefore remains a resolution in the fppf topology. Hom from \(W(M)\) into it is unchanged term by term. This argument uses acyclicity of the particular coefficients.
\sourcecredit{Codex (OpenAI GPT-6.3 Astra, Ultra) compared the two sites and the extension classes for the series, applying the Stacks Project to Grothendieck's question on p.~493.}

(d) Let \(\xi=(\xi_i)\) have the two properties. Then \(\xi_0=1\), and the iterated diagonal \(\Gamma^i(N)\to N^{\otimes i}\) takes \(\xi_i\) to \(\xi_1\otimes\cdots\otimes\xi_1\), which is also the image of \(\gamma_i(\xi_1)\). For a free module the basis of divided monomials maps to sums of distinct tensor words, one disjoint set for each monomial. This proves injectivity. For flat \(N\) use the filtered colimit of finite free modules \cite[Tag~058G]{StacksProject}, which commutes with these divided powers \cite[Th\'eor\`emes IV.2--3]{Roby1963} and tensor powers. Hence \(\xi=\exp(\xi_1)\). Now let \(M\) be of finite type. For an arrow \(v\colon W(M)\to W(N)\) the polynomial laws \(\gamma_i\circ v\) correspond to continuous linear maps \(\widehat\Gamma(M)\to\Gamma^i(N)\), and together they form a continuous linear map \(f\) with \(f(\exp(x))=\exp(v(x))\). It is compatible with \(\varepsilon\) and \(\Delta\), since a continuous linear map is determined, by comparing polynomial coefficients in each output degree, by its values on the elements \(\exp(x)\) for all algebras~\(k'\). Conversely, let \(f\) be a continuous linear map that is compatible with \(\varepsilon\) and~\(\Delta\). For \(x\in M\otimes_kk'\) the element \(f(\exp(x))\) has the two properties over~\(k'\), and \(N\otimes_kk'\) is flat over~\(k'\). So \(f(\exp(x))=\exp(v(x))\) for exactly one \(v(x)\), and \(v\) is an arrow.

Let \(k=\Z\), and let \(x\) be the generator of \(N=\Z/2\). The group \(\Gamma^2(N)\) is generated by \(\gamma_2(x)\), killed by \(4\) since \(2x=0\). The quadratic law \(a\bmod2\mapsto a^2\bmod4\) over every \(\Z\)-algebra is well defined and sends this generator under its representing map to \(1\bmod4\). Thus the order is exactly four and \(x^2=2\gamma_2(x)\ne0\). Because of \(2x=0\) we have \(\Delta(x^2)=x^2\otimes1+1\otimes x^2\), and \(x^2\otimes x^2=4\,\gamma_2(x)\otimes\gamma_2(x)=0\). So \(\xi=1+x^2\) has the two properties, but it is not \(\exp(0)\) or \(\exp(x)\). The linear map \(\widehat\Gamma(0)=\Z\to\widehat\Gamma(N)\) that takes \(1\) to \(\xi\) is compatible with \(\varepsilon\) and \(\Delta\), and it does not come from an arrow \(W(0)\to W(N)\).
\end{proof}

In~(c), applying \(W\) to multiplication by \(2\) on \(\Z\) introduces a kernel. The underlying arrow of sets of~(b) has a different obstruction, already detected by its linear term. From scan~15 on Grothendieck uses projective terms for his smooth models.

\emph{Which inverse system represents the laws?}
Formula~(9) on p.~484 and the inverse system (13) on p.~485 are related by a degree bound. Here is the full statement using Roby's Proposition~IV.2 \cite[pp.~267--268]{Roby1963}. A linear map
\(\Gamma(M)\to N\) gives a law precisely when, for each finitely generated \(E\subset M\), the composites
\[
  \Gamma^i(E)\longrightarrow\Gamma^i(M)\longrightarrow N
\]
vanish for all sufficiently large \(i\), with a bound allowed to depend on \(E\). Necessity follows by taking coefficients at a finite list of generators as in~(a). Conversely every argument over an algebra involves only finitely many elements of \(M\), so the sum of the homogeneous laws is defined and natural. No injectivity of the first arrow is needed.

Consequently take the quotients \(\Gamma(M)/U\) by all submodules \(U\) containing these images of \(\Gamma^i(E)\) for \(i\) large enough for each \(E\). Finite intersections still qualify. The filtered colimit of the Hom groups from these quotients into \(N\) consists of precisely the maps just described, since one can take \(U\) to be the kernel. This gives the pro-representation asked for on scans~43--45. It is functorial in the bundle by precomposition of laws. Indeed a natural transformation between two such Hom functors amounts by Yoneda to compatible elements at the successive quotient targets, exactly the formula for a map of pro-modules in the opposite direction. For finite type \(M\) the ordinary truncations by degree are cofinal. Write \(P(X)\) for this pro-object and \(c\) for the constant embedding.

When can one use a single representing module? Exactly when \(U=0\) qualifies. For necessity, a representable functor preserves products. Thus the laws \(\gamma_i\) would be the projections of one law with target \(W(\prod_i\Gamma^i(M))\). On each finite list of generators this law has bounded degree. Comparing coefficients gives the required vanishing of the images themselves. Conversely, in that case \(\Gamma(M)\) represents the laws. This is also the condition for the arrow \(c\Gamma(M)\to P(X)\) of~(16) to be monic. Its kernel is the system of the \(U\)'s with inclusion maps. To be zero, even the term \(U=\Gamma(M)\) must receive a zero map from some refinement.

For a nonzero finitely generated module this cannot happen. It has a nonzero fiber at some maximal ideal and the divided powers surject onto those of a one-dimensional quotient there. Outside finite type the qualification on p.~485 matters. Take \(M=\Q/\Z\) over \(\Z\). Then \(\Gamma^i(M)=0\) for \(i\ge2\). Every finite list lies in a cyclic subgroup, so it suffices to kill \(\gamma_i(x)\) for each element \(x\) of order \(m\). Put \(d=im\) and choose \(y\) with \(dy=x\). Since \(mdy=0\),
\[
 d^2\gamma_i(y)=md\,y\gamma_{i-1}(y)=0,\qquad
 \gamma_i(x)=d^i\gamma_i(y)=0 .
\]
Thus \(\Z\oplus M\) represents the laws in this example.

The module \(M\) is determined by the functor \(W(M)\) with its base point (scan~16). For an isomorphism \(W(M)\to W(N)\) that respects the base points, the homogeneous components of degree~\(1\) of the isomorphism and of its inverse are inverse to each other. So it makes sense to call a bundle smooth or flat if \(M\) is projective or flat. One can always move the chosen point to zero by translation.

On scan~15 he corrects the unrestricted assertion about quasi-isomorphisms and suggests that flat terms suffice. Here is a verification. For a quasi-isomorphism of simplicial modules with projective terms, the normalized cone is a bounded below acyclic complex of projectives, hence split by induction. The map is a homotopy equivalence. By Dold and Puppe \cite[1.15, 3.31 and §4]{DoldPuppe1961}, chain homotopies correspond to simplicial homotopies and applying any functor degreewise preserves the latter.

Resolve a module \(A\) functorially by iterating the free module on the underlying set. In degree \(s\) take \(s+1\) iterations, with faces evaluating one free module and degeneracies sending a generator to the generator indexed by it. The augmentation is a resolution since inserting an outer generator gives an extra degeneracy on underlying sets. For free \(A\) the augmentation remains a quasi-isomorphism after \(\Gamma^i\), by the projective case. The same holds for flat \(A\) by Lazard's theorem \cite[Tag~058G]{StacksProject}. The resolution commutes with filtered colimits, as do \(\Gamma^i\) by \cite[Th\'eor\`eme~IV.3]{Roby1963} and homology by exactness.

Apply this construction to each term of a simplicial module with flat terms. On the diagonal of the resulting bisimplicial module the augmentation is a quasi-isomorphism both before and after applying \(\Gamma^i\), by the first quadrant spectral sequence and \cite[2.9]{DoldPuppe1961}. A quasi-isomorphism between the original modules gives one between the diagonals, which have free terms. The projective case and the two augmentations give the assertion for \(\Gamma^i\) and hence for their direct sum. Example~\ref{ex:vi4-sch-mod-two} below shows why a resolution can matter.

On scan~51 he also discusses size. For finite type bundles he suggests the fppf site on finitely presented algebras. We retain the universe convention above.

\begin{remark}\label{rem:vi4-sch-submersions}
A \emph{submersion} is a morphism of bundles that is isomorphic to \(W(p)\) for a surjective linear map~\(p\). On scan~34 Grothendieck asks for a simple characterization of the submersions by means of the linearizations. For the two tests together take bundles of finite type and choose a base point and its image. If \(f\colon X\to Y\) is a submersion, \(L_{\mathrm{pt}}(X)\to L_{\mathrm{pt}}(Y)\) and \(L(X)\to L(Y)\) are surjective. Indeed one can translate the coordinates so that the linear description respects the chosen points, and each divided power of a surjection is surjective by the description of its generators. The converse fails. Let \(k\) be a field, \(X=Y=W(k)\) and \(f(x)=x+x^2\). Then \(L_{\mathrm{pt}}(f)\) is bijective, since \(f\) is an isomorphism of the formal completions, and \(L(f)\) is surjective, since \(k[y]\to k[x]\) is injective. But a submersion from \(W(k)\) to itself is an isomorphism, and \(f\) is not injective.

More generally, over a field no property of the linearization that passes to retracts characterizes the submersions. For there is an affine variety \(V\) over \(k\) that is not isomorphic to an affine space, although \(V\times\mathbf A^1\) is one. In positive characteristic this is a theorem of Gupta on a threefold of Asanuma \cite[v2, Theorems~1.1 and~3.8]{Gupta2014}, and in characteristic zero one of Asok, Dubouloz, Wendt and Wittich \cite[v1, Theorem~2.4.12]{AsokDuboulozWendtWittich2026}, who generalize an example of OpenAI \cite{OpenAICancellation2026}. The projection \(f\colon V\times\mathbf A^1\to\mathbf A^1\) is a morphism of bundles, but not a submersion, because its fiber is~\(V\). Let \(p\colon V\times\mathbf A^1\times\mathbf A^1\to V\times\mathbf A^1\) be the projection that forgets the last coordinate. Then \(fp\) is a submersion, since \(V\) and the last line together form the affine space \(V\times\mathbf A^1\). As \(p\) has a section, \(f\) is a retract of~\(fp\). So \(L(f)\) is a retract of \(L(fp)\), and \(L_{\mathrm{pt}}(f)\) one of \(L_{\mathrm{pt}}(fp)\), if one takes a rational point of \(V\) for the base point.

For a submersion between affine spaces over a field \(k\), flatness and affine-space fibers are necessary. When do they give the product coordinates envisaged on scan~22? Let \(f\colon\mathbf A^n_k\to S=\mathbf A^b_k\) be flat and suppose that for every point \(s\) of \(S\), including the generic point, the fiber over \(\kappa(s)\) is isomorphic over that field to \(\mathbf A^r_{\kappa(s)}\). Then \(f\) is faithfully flat, since its fibers are nonempty, and of finite presentation. In the following two cases it is a product over \(S\). A translation in the fiber also gives pointed coordinates.

\emph{Lines.} For \(r=1\) the theorem of Kambayashi and Wright \cite[theorem on p.~672, Proposition~1.4 and §§2.1--2.3]{KambayashiWright1985} gives a Zariski locally trivial affine-line bundle, since \(S\) is noetherian and normal. In their reduction to a discrete valuation ring, take \(d=1\) in Swan's Lemma~1.1 on p.~673. In the dimension count on p.~675 the function field \(K(f_0)\) has transcendence degree one over the fraction field \(K\) of the base. Two is the height at a closed point of the special fiber. The lemma terminates the successive divisions of a generic coordinate \(f_0\) by the uniformizer after subtraction of lifts of constants.

To pass to a global coordinate, observe that each change of coordinate on an overlap has the form \(t\mapsto at+b\) with \(a\) invertible. Indeed after reduction at any prime, the degrees of the polynomial and its inverse multiply to one. The higher coefficients vanish because the base is reduced. The multipliers define a line bundle. Since \(k[S]\) is factorial, \(\operatorname{Pic}(S)=0\), so we can rescale the local coordinates to leave only translations. The latter form an additive cocycle, removed by changing the local origins since \(H^1(S,\mathcal O_S)=0\) \cite[Tags~0BCH and~01XB]{StacksProject}.

\emph{Planes over a line.} Suppose \(r=2,\ b=1\) and \(\operatorname{char} k=0\). Put \(R=k[t]\) and give \(A=k[\mathbf A^n]\) its \(R\)-algebra structure by \(f\). At each maximal ideal \(\mathfrak m\) the ring \(R_{\mathfrak m}\) is a discrete valuation ring of equal characteristic zero. The affine domain \(A_{\mathfrak m}\) has polynomial generic and special fibers in two variables. Hence it is a polynomial algebra over \(R_{\mathfrak m}\) by Sathaye \cite[Theorem~1, p.~160]{Sathaye1983}. This applies also at nonrational closed points.

Sathaye changes the two generic generators to clear the denominators of a fixed finite set of algebra generators. In Case~2 on p.~162 it is \(N(u^*,v^*)<N(u,v)\) that follows from the individual decreases. Substitution introduces no denominator into an expression already integral. When the two residual polynomials have transcendence degree one and positive degrees, one degree divides the other \cite[Theorem~2, pp.~163--165]{Sathaye1983}. Indeed work in the completed ring with uniformizer \(\pi\), and choose residual coordinates \(X,Y\). Restrict the coefficient polynomials to a line \(Y=cX\) preserving the two degrees. Such a line exists since the residue field is infinite. A lift of \(X\) is a polynomial in the generic generators after clearing a power \(\pi^m\) from its denominator. Thus a polynomial in their restricted series and \(\pi\) has initial term \(\pi^m X\), since coefficients can be truncated modulo \(\pi^{m+1}\). The comparison with the semigroup theorem \cite[Corollary~(3.3.1), pp.~156--157]{SathayeNewton1983} now uses exactly the order \((-1,m)\) in \(X^{-1},\pi\). One may extend the residue field for this numerical test. Subtracting a scalar multiple of a power of one generator from the other lowers the larger degree, or one of the two equal degrees. The leading forms are proportional after taking the power since both residual polynomials belong to \(k_0[z]\) for a common polynomial \(z\) over the residue field \(k_0\) \cite[pp.~162, 165]{Sathaye1983}.

The local coordinates need not agree. Bass, Connell and Wright \cite[Theorem~(4.4), Lemma~(4.6) and proof~(4.7), pp.~293--294]{BassConnellWright1977} give \(A\simeq\operatorname{Sym}_R M\) for a finitely presented module \(M\). They patch after changing the local identifications so that on overlaps they preserve the filtration by degree. To recover the local module one translates the augmentation to the origin and takes its ideal modulo the square. Thus \(M_{\mathfrak m}\) is free of rank two for every maximal ideal. Hence \(M\) is projective and therefore free over the principal ideal domain \(k[t]\). This gives a product over the given line.
\sourcecredit{The comparisons of these three local and global criteria for Grothendieck's submersion question are by Codex (OpenAI GPT-6.3 Astra, Ultra) for this volume and for the series.}

In relative dimension three a distinction between the two maps in OpenAI's Corollary~7.1 \cite{OpenAICancellation2026} matters. One has a fourfold that becomes affine space after taking its product with a line. The other goes from affine five-space to the affine plane. It answers the question for morphisms between affine spaces in the negative, even with smoothness and a section. In Section~\ref{sec:vi4-sch-pi1} we give the coordinates and use the \hyperlink{vi4-sch-extra-projection}{second map} as the projection (H) of the manuscript. Compare the families with nontrivial total space in \cite[v1, Theorem~2.4.12 and Corollary~2.7.1]{AsokDuboulozWendtWittich2026}.
\end{remark}

\subsection*{The cohomology of a bundle}

In section~115 (scans~40--48) Grothendieck replaces the comparison with discrete homology by a comparison with sheaves. The free \(\mathcal O\)-module on a bundle \(X\) computes the cohomology of \(X\) with quasi-coherent coefficients, and he asks whether the linearization \(L(X)\) does the same.

For \(X=W(M)\) with \(M\) of finite type, two comparisons enter. On p.~486, (18) gives an arrow from the free module sheaf to the system of \(W(T_r)\), where \(T_r=\bigoplus_{i=0}^r\Gamma^i(M)\). In (19) take Hom from this system into an injective resolution of \(W(N)\). The resulting complex is a filtered colimit over \(r\). Thus \((19')\) gives the source of \((20')\) and p.~493, (1) gives a second arrow out of the same group,
\[
\begin{gathered}
 \displaystyle\bigoplus_{i\ge0}\Ext^n_{\mathcal O}(W(\Gamma^i(M)),W(N))\\
 (20')\ \swarrow\hspace{7em}\searrow\ (1)\\
 H^n(W(M),W(N))\qquad\qquad\displaystyle\bigoplus_{i\ge0}\Ext^n_k(\Gamma^i(M),N).
\end{gathered}
\]
The left map is induced by the exponential and the right by derived global sections. Formula~(21) identifies the two lower groups. To deduce it by this route one needs both maps to be isomorphisms, as Grothendieck points out on scan~52. For flat \(M\) the right arrow is an isomorphism by (c), since each \(\Gamma^i(M)\) is flat by the filtered colimit argument in (d). Beyond finite type one must also keep the degree bounds on finite lists in forming the source.

\emph{Testing the two arrows on the same pair.}
Take \(k=\Z\) and \(M=N=\Z/2\). The left arrow is an isomorphism in every degree. Yet in degree one the lower right group has \(\Ext^1_\Z(\Z/2,\Z/2)=\Z/2\) in weight one, by the resolution with differential \(2\), while the lower left group is zero.

In fact let \(k\to B\) be any ring map and \(N\) a \(B\)-module. On the big affine site, passage to \(B\) is localization at \(\Spec B\), with morphism \(j\). Restriction \(j^*\) is exact since the structure sheaf restricts to the structure sheaf and every cover over a \(B\)-algebra inherits its \(B\)-structure. We have
\[
 j^*W_k(M)=W_B(M\otimes_k B),\qquad
 (j_*\mathcal F)(R)=\mathcal F(R\otimes_k B)
\]
by \cite[Tags~03CE and~03DH]{StacksProject}. In particular \(j_*W_B(N)=W_k(N)\). Pushing down an injective resolution of \(W_B(N)\) preserves injectives and gives a resolution, by affine acyclicity over each \(R\otimes_k B\). Thus for any module sheaf \(A\)
\[
 R\Hom_{\mathcal O_k}(A,W_k(N))
 \simeq R\Hom_{\mathcal O_B}(j^*A,W_B(N)).
\]
No flatness of \(B\) is needed.

Now take \(B\) a field and \(M\) of finite type. For \(A=\mathcal O_k[W_k(M)]\) restriction gives the free module sheaf on an affine space, since it commutes with free modules and sheafification. For \(A=W_k(T_r)\) it gives a finite free module sheaf, since the divided monomials on a finite generating set span each degree. Thus both groups on the left arrow vanish in positive degrees. In degree zero it is the isomorphism of polynomial laws proved above. This proves the assertion for \(B=\F_2\).

For \emph{finitely presented} \(M\), (21) in positive degrees for every \(N\) is equivalent to projectivity of \(M\). In fact just its degree-one assertion with \(N=\kappa(\mathfrak p)\) tests freeness of \(M_{\mathfrak p}\). The left group vanishes and weight one on the right forces \(\Ext^1_k(M,\kappa(\mathfrak p))=0\). Localize a free resolution and use adjunction to compute this Ext over \(k_{\mathfrak p}\). There choose a finite free surjection \(F\to M_{\mathfrak p}\) lifting a basis of the residue space. Its kernel \(J\) is finite and lies in \(\mathfrak p F\). Thus Ext in degree one is \(\Hom(J,\kappa(\mathfrak p))\), since every map from \(F\) restricts to zero on \(J\). Nakayama gives \(J=0\). Conversely if \(M_{\mathfrak p}\) is free then all its divided powers are free, and divided powers commute with localization by their generators and relations. Hence every positive degree passes for this residue field. Testing at the maximal ideals suffices for projectivity \cite[Tags~00DV and~00NX]{StacksProject}. For a finite projective module both sides vanish in positive degrees by retraction from a finite free module.
\sourcecredit{The test by residue fields and the finite presentation criterion are due to Codex (OpenAI GPT-6.3 Astra, Ultra) for this series.}

\emph{Passing to a resolution.} With integral coefficients even positive degrees in~(21) can disagree, as Example~\ref{ex:vi4-sch-mod-two} will show. On scan~47 he proposes to use a projective resolution of~\(M\), and leaves this open. It leads to a true formula of the same form. One has to replace \(W(M)\) by the simplicial bundle that he uses himself in the Postnikov tower, and \(\Gamma^i\) by its derived functor. The auxiliary simplicial resolution here need not have degree zero equal to the point.

\begin{proposition}\label{prop:vi4-sch-derived-gamma}
Let \(k\) be a noetherian ring and \(M\) a \(k\)-module of finite type, and let \(P_*\) be a simplicial resolution of \(M\) by free modules of finite type. Then
\[
  H^n\bigl(W(P_*),W(N)\bigr)=\bigoplus_{i\ge0}\Ext^n_k\bigl(L\Gamma^i_k(M),N\bigr)
\]
for all \(n\) and all \(k\)-modules \(N\), where \(L\Gamma^i_k\) is the derived functor of \(\Gamma^i_k\) in the sense of Dold and Puppe.
\end{proposition}

\begin{proof}
The components \(W(P_m)\) are affine spaces of finite dimension. So their higher cohomology with coefficients in the quasi-coherent sheaf \(W(N)\) vanishes, and \(H^0(W(P_m),W(N))=\bigoplus_i\Hom_k(\Gamma^i_k(P_m),N)\). Hence the cohomology of \(W(P_*)\) is that of the complex with these terms. The modules \(\Gamma^i_k(P_m)\) are free, and the simplicial module \(\Gamma^i_k(P_*)\) represents \(L\Gamma^i_k(M)\). So the \(i\)-th summand is \(R\Hom_k(L\Gamma^i_k(M),N)\). In particular this is a direct sum: the differentials preserve degree because the maps of \(P_*\) are linear, and taking cohomology commutes with these sums.
\end{proof}

The sheaf \(W(M)\) is the homotopy sheaf of degree \(0\) of \(W(P_*)\). The other homotopy sheaves are \(k'\mapsto\operatorname{Tor}^k_j(M,k')\), and they vanish only if \(M\) is flat. The derived functors of \(\Gamma^i\) are known in many cases; see \cite{DoldPuppe1961,BreenMikhailovTouze2016}.

\begin{example}\label{ex:vi4-sch-mod-two}
Let \(k=\Z\), \(M=\Z/2\) and \(N=\Z\). All groups \(\Ext^2_{\Z}\) are zero, but \(H^2(W(\Z/2),W(\Z))\) is not. So formula~(21) is not true in general. In fact, for \(n\ge2\) the sheaf \(W(\Z/2)\) has the same cohomology as the simplicial bundle in the proposition,
\[
  H^n\bigl(W(\Z/2),W(\Z)\bigr)\simeq\bigoplus_{i\ge0}\Ext^n_{\Z}\bigl(L\Gamma^i(\Z/2),\Z\bigr)\qquad(n\ge2),
\]
and the summand with \(n=i=2\) is~\(\Z/2\).
\end{example}

\begin{proof}
Let \(E^j=\Z[w,x_1,\dots,x_j]\) be the ring of the functions on the component of degree \(j\) of the simplicial bundle that belongs to the complex \(\Z\xrightarrow{2}\Z\). It is the bundle of the operation \(w\mapsto w+2x\) of \(\mathbb G_{\mathrm a}\) on itself. The sheaf \(W(\Z/2)\) is the quotient of \(\mathbb G_{\mathrm a}\) by its subgroup \(2\mathbb G_{\mathrm a}\). So its cohomology is computed by means of the sheaves \(\mathbb G_{\mathrm a}\times(2\mathbb G_{\mathrm a})^j\) for \(j\ge0\). These are the terms of the \v Cech nerve of the sheaf epimorphism to the quotient. The augmented free module complex for such an epimorphism is exact, as it contracts locally after pullback to a lift.

Such a sheaf is the quotient of \(\mathbb G_{\mathrm a}^{j+1}\) by the group scheme of the elements \((y_1,\dots,y_j)\) with \(2y_i=0\), which operates freely by translations of the last \(j\) coordinates. Again use the \v Cech nerve of the sheaf epimorphism. Its terms are affine even though the translation group need not be flat. In degree \(s\) the functions are \(E^j[y_{a,b}]/(2y_{a,b})\) for \(1\le a\le s\), \(1\le b\le j\). They contain the constant cosimplicial subgroup \(2E^j\), since \(2f(x+y)=2f(x)\) if \(2y=0\). Modulo this subcomplex one has the complex for the translations of \(\mathbb G_{\mathrm a}^j\) on \(\mathbb G_{\mathrm a}^{j+1}\) over~\(\F_2\), whose cohomology is \(\F_2[w]\) in degree~\(0\) and zero above it. Indeed this last nerve is the split \v Cech nerve of projection to the \(w\)-line, with section given by the zero tuple. So \(\mathbb G_{\mathrm a}\times(2\mathbb G_{\mathrm a})^j\) has no higher cohomology, and its functions are the polynomials in \(E^j\) that are congruent modulo \(2\) to a polynomial in~\(w\).

Hence the cohomology of \(W(\Z/2)\) is that of the subcomplex \(D^\bullet\) of \(E^\bullet\) with \(D^j=\Z[w]+2E^j\). As \(D^\bullet/2E^\bullet\) is constant cosimplicially with value \(\F_2[w]\), the groups \(H^n(D^\bullet)\) and \(H^n(2E^\bullet)\simeq H^n(E^\bullet)\) are isomorphic for \(n\ge2\), and the formula follows from the proposition. The part of degree~\(2\) in the variables of the normalized complex of \(E^\bullet\) has the bases \(w^2\), then \(wx_1,\ x_1^2\), then \(x_1x_2\), and the differential is
\[
  w^2\mapsto4(wx_1+x_1^2),\qquad wx_1\mapsto2x_1x_2,\qquad x_1^2\mapsto-2x_1x_2 .
\]
Thus the summand with \(n=i=2\) is \(\Z/2\). The isomorphism used from \(H^n(E^\bullet)\) to \(H^n(D^\bullet)\) for \(n\ge2\) is induced by multiplication by \(2\) into the subcomplex. Composing with pullback in the opposite direction acts by \(2\) on \(H^n(E^\bullet)\), hence kills this summand. In particular \(\Gamma^2\) on the resolution cannot be quasi-isomorphic to the ordinary divided square, whose second Ext into \(\Z\) vanishes.
\end{proof}

\emph{What happens in degree one?}
For a finitely generated abelian group \(M\) and \(N=\Z\), (20) is a quasi-isomorphism precisely when \(M\) is free. The source has no positive cohomology, since each \(T_r\) is finitely generated over \(\Z\), hence finitely presented and pure projective. In degree zero we have Roby's isomorphism, and the free case follows from affine acyclicity. To see the obstruction from torsion, it suffices to take a cyclic direct summand \(\Z/m\) with \(m\ge2\). The projection onto it induces a split injection in cohomology.

Replace \(2\) by \(m\) throughout the two \v Cech calculations above. The contraction over \(\Z/m\) still uses the zero section. In increments, the action nerve maps to the quotient nerve by sending \(x_i\) to \(mx_i\) in the image sheaf. Pullback by augmentation is therefore inclusion of the cochains
\[
 D^j=\Z[w]+m E^j\ \subseteq\ E^j=\Z[w,x_1,\ldots,x_j].
\]
The faces preserve total degree, so cohomology splits as a direct sum over weights. For \(d>0\) put \(P_d=(w+mx)^d-w^d\), and write \(g_d\) for the gcd of its coefficients. Then
\[
 H^1(D)_d=\Z/(g_d/m)
 \ \xrightarrow{\ \mathrm{aug}^*\ }\ H^1(E)_d=\Z/g_d,\qquad
 1\longmapsto m .
\]

Indeed a homogeneous cocycle satisfies \(f(w,x+y)=f(w,x)+f(w+mx,y)\). Over \(\Q\) start at zero and use \(w/m\) as the first increment. This gives
\(f(w,y)=F(w+my)-F(w)\) with \(F(w)=f(0,w/m)\) a multiple of \(w^d\). Thus the integral cocycles of \(E\) are generated by \(P_d/g_d\). In positive cochain degrees a normalized polynomial vanishes when any increment is zero, so the normalized terms of \(D\) are \(m\) times those of \(E\). In degree one the boundaries in both complexes are generated by \(P_d\). This proves the display. Moreover
\[
 g_d=\gcd_{1\le j\le d}\left(m^j\binom dj\right)=m\prod_{p\mid m}p^{v_p(d)}
\]
with \(p\) prime. For \(p\mid m\), use \(j\binom dj=d\binom{d-1}{j-1}\) and \(v_p(j)\le j-1\). The minimum valuation occurs at \(j=1\). For all other primes use \(j=d\). In particular weight \(p\) gives a class of order \(p\) on the quotient for each \(p\mid m\). This proves the criterion for (20). For \(m=2\) the class in weight two is represented by \(2(wx+x^2)\), although the module-sheaf extension group in (c) vanishes.

In the same weight \(d>0\) the right side of (21) in degree one is \(\Z/g_d\). Indeed \(\Gamma^d(\Z/m)\simeq\Z/g_d\). By Roby's theorem a homogeneous law into \(W(A)\) pulls back to \(aw^d\) with \(a\in A\). This descends precisely if \(aP_d=0\) in \(A[w,x]\). The universal substitution gives necessity, and any two lifts differ by \(mx\) over the test ring. The possible coefficients thus form \(A[g_d]\), naturally in \(A\). This gives the representing module and its first Ext into \(\Z\).

Even the ungraded groups in (21) can differ in degree one. Take \(m=4\). Then \(g_2=8\) and \(4(wx+2x^2)\) generates a direct summand of order two in \(H^1(D)\). Its class is not twice an element. On the right every element of order two is twice an element, since \(4\mid g_d\) for every \(d>0\) and weight zero contributes nothing. With \(m=2\) this test would miss the distinction. Both sums then have countably many summands of order \(2^e\) for each \(e\ge1\), by taking \(v_2(d)=e\) on the left and \(e-1\) on the right.
\sourcecredit{Claude Opus 5.6 (Anthropic, max) gave the example, both orders in degree one for \(m=2\) and the ungraded coincidence. Codex (OpenAI GPT-6.3 Astra, Ultra) proved the general formula and distinguished the groups for \(m=4\).}

\emph{Projectives of arbitrary rank.}
On scan~46 Grothendieck suggests a countable Mittag--Leffler argument. GPT-6 Astra (OpenAI, ChatGPT Pro) pointed out the issues of countability and finite projective submodules on scans~45--46. To avoid both restrictions, first take \(M\) free on a set \(I\). For each finite subset \(F\) let \(X_F=W(k^F)\). The union is \(W(M)\). Resolve \(\mathcal O[W(M)]\) by the sums of
\(\mathcal O[X_{F_0}]\) over chains \(F_0\subseteq\cdots\subseteq F_s\), with the alternating face maps. Here brackets mean the free sheaf of modules. This augmented resolution is exact. Before sheafification each generator of the union over an algebra has a finite support, and the poset of finite sets containing it has that support as initial object. Inserting it contracts the augmented chains for this generator.

Each \(X_F\) is affine. Applying derived Hom into \(W(N)\) therefore leaves the cochain complex with terms
\[
 \prod_{F_0\subseteq\cdots\subseteq F_s} N[t_a\mid a\in F_0].
\]
Restriction sets the omitted variables to zero. Group the monomials by their \emph{exact} support \(S\), including the empty support. There are finitely many possible supports in each \(F_0\), so this is a product over all finite \(S\) of ordinary cochain complexes of the posets \(F\supseteq S\) with constant coefficients, the sums of copies of \(N\) indexed by monomials of support \(S\). Each poset has initial object \(S\) and products of modules are exact. Thus higher cohomology vanishes. The degree-zero product permits an independent degree bound for each support. This explains why the direct sum in~(21) can already be too small in degree zero.

For these same free modules the quotients representing \(P\) can be taken free. In the divided monomial basis \cite[Th\'eor\`eme~IV.2]{Roby1963}, discard, for each support, all monomials beyond an arbitrary degree bound for that support. These kernels qualify, since a finite list involves only finitely many supports, and they refine every \(U\) above by taking \(E=k^S\) for each \(S\). Consequently the higher Ext groups from \(P\) into \(cN\) vanish too, by applying the constant injective resolution termwise and taking a filtered colimit. The same reasoning works from the system of sheaves \(W\) of these quotients into \(cW(N)\), since sums of \(\mathcal O\) are acyclic for this Hom functor. In degree zero the comparison is evaluation of laws. All three comparisons pass to retracts, giving the result for every projective \(M\). This proves the positive-degree assertion of~(21) in this case as well, since each \(\Gamma^i(M)\) is a retract of a free module.

For a simplicial bundle \(X_*\) with projective terms the same argument gives the following form of~(22),
\[
  H^n(X_*,W(N))=\Ext^n_{\operatorname{Pro}(k\text{-}\mathrm{Mod})}(P(X_*),cN).
\]
Here Ext means hyperext. On finite free terms this is exactly the complex of pro-modules \(L_*\) on scans~44 and~47, with \(\Hom(P(X_m),cN)=\bigoplus_i\Hom_k(\Gamma^i,N)\). These are the cochains used for the Postnikov invariants.

Indeed the map from the free module sheaf to the system of sheaves of the quotients induces the comparison on applying derived Hom into the constant pro-sheaf \(cW(N)\). In each simplicial degree we have proved the comparison and vanishing above degree zero. The first quadrant total complexes give the result. See the \hyperref[vi4-sch-pro-comparison]{three comparisons} below for the injectivity argument for constant terms. It works also for pro-objects in sheaves of modules.

For finite projective \(M\), the coordinate ring of \(X=W(M)\) is
\(\operatorname{Sym}_k(M^\vee)\). The dual on \(M\) is essential in reading (2)--(4) on pp.~493--494. It occurs in the sentence before (2). In each degree the identification of the dual of the symmetric power with \(\Gamma^i(M)\) follows on a basis and then by localization. GPT-6 Astra noted the dual on scans~52--54. Thus the ordinary limit of \(P(X)\) is the linear dual of the polynomial ring of functions, and \(L_{\mathrm{pt}}(X)=\Gamma(M)\) consists of the functionals vanishing on some power of the ideal of the base point. The latter is the continuous dual for the adic topology. Consequently the two cochain calculations use polynomial functions and functions on the formal completion respectively. For instance on the classifying complex of \(\mathbb G_{\mathrm a}\) over a field of characteristic \(p>0\), degree-one cocycles are additive functions and there are no degree-one coboundaries. The identity \(f(x+y)=f(x)+f(y)\) holds exactly for the polynomials \(\sum c_it^{p^i}\) in the first case and the series of that form in the second, by comparing mixed coefficients (see the binomial calculation in Theorem~\ref{thm:vi4-sch-linearization}).

\emph{The map (25) on scan~48.}
The agreement for quasi-coherent coefficients does not imply a quasi-isomorphism of pro-sheaves. This distinction persists even for reduced Kan complexes. Over \(k=\F_p\) take \(X_*=K(\mathbb G_{\mathrm a},n)\), \(n\ge1\). Consider
\[
 c\mathcal O[X_*]\ \longrightarrow\ \bigl(W(P_r(X_*))\bigr)_{r\ge0},
 \qquad P_r=\text{truncation through degree }r .
\]
In homological degree \(n\) the target has one copy of \(\mathcal O\) for each weight \(p^h\le r\), \(h\ge0\), with transition maps dropping the last weights. Indeed, the faces are linear. The computation of Theorem~\ref{thm:vi4-sch-linearization} below works over every \(k\)-algebra. Weight \(i>1\) is divided out by the interior binomial coefficients of order \(i\), all zero in characteristic \(p\) for a power of \(p\), with at least one a unit otherwise. Weight one survives too. This system cannot be constant up to pro-isomorphism. A map from it to a constant object factors through one stage, and the kernels of projection to that stage have nonzero transition maps arbitrarily far out. But the homology of the source is constant as a pro-object.

Even on replacing the target by the degreewise inverse limit of \emph{sheaves} the map fails. In degree \(n\) its homology is \(\prod_{h\ge0}\mathcal O\). Here one can compute before sheafification, since the chain complex over each algebra is a product over weights with coordinatewise differential, and then sheafify the resulting product of representable functors. The image of any local chain is locally a finite sum of vectors
\[
 a\,(b,b^p,b^{p^2},\ldots).
\]
The vector over \(k\) with entry \(1\) at the factorial indices and \(0\) elsewhere is never such a sum locally. Otherwise pass from a nonzero algebra of a cover to a residue field. For a finite list \(b_j\) over that field the vectors \(v_h=(b_j^{p^h})_j\) satisfy a first linear dependence \(v_d=\sum_{i<d} u_i v_i\). Applying iterates of Frobenius expresses every \(v_{d+t}\) by the preceding \(d\) vectors. Thus \(d\) consecutive zeros of a linear combination force all subsequent entries to vanish. The vector with ones at the factorials has arbitrarily long gaps followed by a one. Already for a single affine line the degree-zero comparison fails by the same reasoning with all powers in place of Frobenius powers and the recurrence with characteristic polynomial \(\prod_j(T-b_j)\). The derived Hom calculation above concerns the pro-object. It does not interchange derived Hom and inverse limit.

\subsection*{Models}

A \emph{simplicial unipotent bundle} is a simplicial object \(X_*\) of \(U(k)\). We assume that its components are smooth and that \(X_0=e\). For the theory of \(n\)-connected homotopy types over \(k\) he takes those with \(X_i=e\) for \(i\le n\) (scans~8 and~35). A simplicial \(k\)-module \(M_*\) with \(M_0=0\) and projective components defines such an object \(W(M_*)\). By the theorem of Dold and Kan it corresponds to a complex. Applying the same theorem in abelian sheaves to \(G\) in degree \(n\ge1\) gives, for every commutative group scheme \(G\) whose underlying scheme is an affine space the simplicial unipotent bundle \(K(G,n)\). Its component of degree~\(m\) is the product of copies of \(G\) that are indexed by the surjective
maps \([m]\to[n]\) in \(\Delta\).

The points of \(X_*\) with values in \(k\) form a pointed simplicial set \(X_*(k)\). On scan~8 the \emph{weak equivalences} are the morphisms \(X_*\to Y_*\) that induce weak equivalences \(X_*(k)\to Y_*(k)\). Later he considers two other notions. For \(X=W(M)\) let
\[
  L_{\mathrm{pt}}(X)=\Gamma(M)=\bigoplus_{i\ge0}\Gamma^i(M),\qquad L(X)=\widehat\Gamma(M).
\]
Here \(L\) denotes the ordinary limit of the truncations, as distinct from the pro-object on scan~44. For a polynomial law \(f\) use the matrix whose entry from degree \(i\) to degree \(j\) corresponds to the homogeneous part of degree \(i\) of \(\gamma_j\circ f\). If \(f\) has degree at most \(d\), the entry vanishes for \(i>dj\). Thus each output coordinate on the product uses only finitely many inputs. If \(f\) preserves the origin, the entry vanishes for \(i<j\), even without a degree bound. Thus each input on the direct sum has finite output. Both bounds follow by substituting \(tx\) and expanding divided powers. Composition follows by the same substitution. In the first case compare one output coordinate of the exponentials, in the second compare modulo \(t^{i+1}\) for each \(i\). Taking \(x\) to be the generic linear combination of each finite list of elements recovers every matrix entry.

Consequently \(L\) is functorial on bundles of finite type, and \(L_{\mathrm{pt}}\) on all pointed bundles. The product on scan~10 needs the degree bound. Over \(k\ne0\) let \(M=\bigoplus_{i\ge1} k e_i\) and \(F(x)_i=x_i^i\). This is a pointed law since each argument has finite support. Put \(\xi_0=0\) and \(\xi_i=\gamma_i(e_i)\) for \(i\ge1\). For the coordinate projections \(p_i\), both \(p_i\) and \(p_i F\) have bounded degree. Any functor on the whole category agreeing with the product formula for bounded laws would give
\[
 p_i\big((L(F)\xi)_1\big)=\big(L(p_i F)\xi\big)_1=1
 \qquad(i\ge1),
\]
impossible in \(M\). Even a change of coordinates can have unbounded degree, as in \((u,v)\mapsto(u,v+F(u))\) on two copies of \(W(M)\). In contrast the pro-representation above is intrinsic in every rank.

The tangent space at the base point gives a third functor \(\operatorname{Lie}\), with \(\operatorname{Lie}(W(M))=M\). Applying the functors where defined to the components of \(X_*\) gives simplicial modules. One can ask which morphisms become quasi-isomorphisms. We will see in Section~\ref{sec:vi4-sch-lie} that the resulting tests and the test on points are different.
\section{Linearization}\label{sec:vi4-sch-linearization}

Let \(X_*\) be a simplicial unipotent bundle over \(\Z\) with smooth components of finite type and \(X_0=e\). The finiteness ensures functoriality of the product even for nonlinear face and degeneracy maps. On scan~13 Grothendieck considers the maps of simplicial abelian groups
\begin{equation}\label{eq:vi4-sch-w}
  \Z[X_*(\Z)]\longrightarrow L(X_*)\longleftarrow L_{\mathrm{pt}}(X_*).
\end{equation}
The first map sends a point \(x\) to \(\exp(x)\), and the second includes a direct sum in a product. Grothendieck asks when they induce isomorphisms on homology in positive degrees. On scan~13 he expects the case of Eilenberg--Mac~Lane spaces to follow from familiar results of Dold--Puppe type. On scan~59 he reports Illusie's objection. After stabilization the expected comparison would conflict with Breen's calculations of extensions of \(\mathbb G_{\mathrm a}\) over prime fields. Grothendieck records no particular pair of degrees from that argument. He gives a cohomological counterexample for \(n=1\) on scan~60. Here is a direct homology calculation for every \(n\ge1\).

\begin{theorem}\label{thm:vi4-sch-linearization}
For \(i\ge1\) let \(\Lambda_1=\Z\), let \(\Lambda_i=\Z/p\) if \(i\) is a power \(p^r\) of a prime number \(p\) with \(r\ge1\), and let \(\Lambda_i=0\) otherwise. For \(X_*=K(\mathbb G_{\mathrm a},n)\) over \(\Z\) and every \(n\ge1\) the homology groups of degree~\(n\) in \eqref{eq:vi4-sch-w} are
\[
  \Z\longrightarrow\prod_{i\ge1}\Lambda_i\longleftarrow\bigoplus_{i\ge1}\Lambda_i .
\]
The first map sends \(1\) to \((1,1,1,\dots)\), and the second one is the inclusion. So neither of them is an isomorphism.
\end{theorem}

\sourcecredit{Cote~134-7, scans~13 and 58--61. In his study of formal group laws Lazard defines \(B_i=(x+y)^i-x^i-y^i\), \(i\ge2\), and takes \(C_i=B_i/p\) in prime power degree \(i=p^r\) and \(C_i=B_i\) otherwise. His lemma describes the homogeneous symmetric two-cocycles of degree \(i\) as multiples of \(C_i\) \cite[pp.~256--257, Lemme~3, and §III, pp.~261--264]{Lazard1955Formels}. Below the same coefficients occur in the boundary on divided powers.}

\begin{proof}
We have \(X_*=W(M_*)\), where \(M_*\) is the simplicial abelian group with \(M_j=0\) for \(j<n\), with \(M_n=\Z\), and with \(M_{n+1}=\Z^{n+1}\), whose summands are the images of \(M_n\) under the degeneracies \(s_0,\dots,s_n\). As the face operators vanish on \(M_n\), the operators \(d_i\colon M_{n+1}\to M_n\) are
\[
  d_i(x_0,\dots,x_n)=x_{i-1}+x_i\qquad(0\le i\le n+1,\ x_{-1}=x_{n+1}=0).
\]
Let \(T\) be a functor from free abelian groups to abelian groups with \(T(0)=0\). Then \(H_n(T(M_*))\) is the quotient of \(T(\Z)\) by the group \(I\) of the elements \(\sum(-1)^iT(d_i)z\) with \(z\in T(\Z^{n+1})\). We claim that \(I\) is equal to the group \(R\) of the elements \(T(\mu)w-T(p_1)w-T(p_2)w\) with \(w\in T(\Z^2)\), where \(p_1\) and \(p_2\) are the projections of \(\Z^2\) and \(\mu\) is the addition. Modulo \(R\) the functor \(T\) is additive on homomorphisms to~\(\Z\). So \(T(d_i)z\) is congruent to
\(T(x_{i-1})z+T(x_i)z\), and the alternating sum is congruent to zero. Conversely let \(z\) be the image of \(w\) under the inclusion of the coordinates \(0\) and~\(1\). Then \(\sum(-1)^iT(d_i)z=T(p_1)w-T(\mu)w+T(p_2)w\).

For \(T=\Gamma^i\), \(i\ge1\), we have \(T(\Z)=\Z\gamma_i(1)\). A basis of \(T(\Z^2)\) consists of the products \(\gamma_a(e_1)\gamma_b(e_2)\) with \(a+b=i\). Their contributions to \(R\) are zero for \(ab=0\) and \(\binom ia\gamma_i(1)\) for \(0<a<i\). Thus the first weight gives \(\Z\).

For \(i>1\) fix a prime \(p\) and write \(i=p^h s\), where \(p\nmid s\). Modulo \(p\) we have
\[
  (1+x)^i=(1+x^{p^h})^s .
\]
If \(s>1\) the coefficient at the interior index \(p^h\) is nonzero. If \(s=1\) all interior coefficients vanish modulo \(p\), but
\[
  (1+x)^{p^h}\equiv(1+x^{p^{h-1}})^p\pmod {p^2},
\]
since taking \(p\)-th powers lifts a congruence modulo \(p\) to one modulo \(p^2\). The coefficient at \(p^{h-1}\) is therefore \(p\) modulo \(p^2\). This gives exactly the asserted quotient \(\Lambda_i\).

The faces and degeneracies here are linear, so they respect weights. Sums and products of abelian groups are exact. Weight zero is constant and contributes nothing in degree \(n>0\). For the chains on points take
\(T(A)=\ker(\Z[A]\to\Z)\), with basis \([x]-[0]\) for \(x\ne0\). The relations \(R\) say just that \(x\mapsto[x]-[0]\) is additive. Its inverse on the quotient sends this difference to \(x\). Restoring the constant summand leaves positive homology unchanged. The generator \([1]-[0]\) maps to
\(\exp(1)-1=\sum_{i\ge1}\gamma_i(1)\).
\end{proof}

For \(X_*=K(W(M),1)\) with a projective module \(M\) over a commutative ring \(k\), Grothendieck expects the homology of \(L_{\mathrm{pt}}(X_*)\) to be the exterior algebra of \(M\) over~\(k\) (scan~17). Indeed the simplicial module in question is the two-sided bar construction of the augmented algebra \(\Gamma_k(M)\) with coefficients \(k\) on both sides. In degree \(j\) use \(\Gamma_k(M^{\oplus j})=\Gamma_k(M)^{\otimes j}\). Adding adjacent entries induces multiplication, and deleting an end induces augmentation.

If \(k\) contains \(\Q\), this algebra is \(\operatorname{Sym}_k(M)\). For finite free \(M\) the bar construction computes \(\operatorname{Tor}^{\operatorname{Sym}_k(M)}_*(k,k)\). The Koszul resolution on the variables gives \(\bigwedge_k^*M\), with zero differential after tensoring with \(k\). The identification sends \(m\) to its bar class in degree one. Indeed the Koszul generators go to the corresponding one-letter bars and exterior products to their alternating shuffle sums, a comparison of the two resolutions lifting the identity. This description is natural in \(M\), so passage to filtered unions gives the free case and passage to retracts gives the projective case. Over \(k=\Z\), already \(M=\Z\) gives the extra degree-one summands above.

\hypertarget{viaadditiveextension}{\emph{Which extensions do polynomial cochains classify?}}
On p.~501 of \S119 (cote~134-7, scan~60) Grothendieck passes from the fact that every extension of the infinite cyclic group splits to a central extension of the additive group scheme which does not split. In the first case lift the generator and take powers. In the second one needs a morphism, functorial in the algebra of points. For ordinary groups one can start with a section of sets, as in the comparison by Codex (OpenAI GPT-6.3 Astra, Ultra) for Tome~II.A of the two crossed modules on cote~133, scan~46, following GPT-6 Astra (OpenAI, ChatGPT Pro) and Claude Opus~5.5 (Anthropic, max). Here the affine line allows us to make a first choice of section by descent. Deciding whether a section can respect the group law is a second question.

Over any commutative ring \(k\), take a central extension
\[
  1\longrightarrow\mathbb G_{\mathrm a}\xrightarrow{\iota} E
  \xrightarrow{\pi}\mathbb G_{\mathrm a}\longrightarrow1
\]
of group schemes, exact for the fppf topology. Fix the two ends in comparing extensions. The map \(\pi\) is a torsor under the additive group. It has a section \emph{as a map of schemes}. Indeed, over \(A=k[x]\) lift the universal point after a faithfully flat extension \(A\to B\). One may take a finite affine fppf cover and use the product of its rings, since flat maps locally of finite presentation are open and the affine line is quasi-compact. The difference of the two lifts over \(B\otimes_A B\) is an additive \v{C}ech cocycle. By Example~\ref{ex:vi1-cech}(b) it is the difference of the two images of an element of \(B\). Subtracting that element gives a lift which descends. Translate the section \(s\) so that \(s(0)=1\). This is the argument of \cite[Example~2.72]{MilneAG2017} with the Amitsur complex over \(k[x]\).

Write
\[
 s(x)s(y)=\iota(c(x,y))s(x+y).
\]
This is Raynaud's convention \cite[XVII, Appendix~I, Proposition~3.1]{SGA3} for extensions admitting a section over a field. In Demazure's notation \cite[III, Lemma~1.2.2(a)]{SGA3}, \(D_s=-c\). Since \(c\) is a morphism, it is a polynomial in \(k[x,y]\). It vanishes on the axes. Associativity and centrality give
\[
        c(x,y)+c(x+y,z)=c(x,y+z)+c(y,z).
\]
Conversely every such polynomial gives the law
\[
 (x,u)(y,v)=(x+y,u+v+c(x,y))
\]
in the coordinates \(\iota(u)s(x)\). The inverse is \((-x,-u-c(x,-x))\), since the cocycle identity gives \(c(x,-x)=c(-x,x)\). Replacing \(s(x)\) by \(\iota(P(x))s(x)\) replaces \(c\) by \(c-\partial P\), where
\(\partial P=P(x+y)-P(x)-P(y)\). All isomorphisms fixing the ends arise by such translations, by equivariance under the kernel. Thus the group of extension classes is exactly the second cohomology of the polynomial Hochschild cochains. Indeed the Baer sum takes the two sections over the same \(x\) and adds the kernel coordinates, hence adds the cocycles. Normalization loses nothing, since every cocycle takes the same constant value on the two axes and constants are coboundaries. Compare \cite[Proposition~15.10 and Corollary~15.11]{MilneAG2017}. The section is a group homomorphism precisely when its cocycle vanishes.

Over \(\Z\) these classes form the group
\[
                   \bigoplus_{\substack{p\ \mathrm{prime}\\r\ge1}}\Z/p .
\]
In fact, for the homogeneous part of degree \(q\ge2\) put \(a=[x^{q-1}y]c\). Differentiate the cocycle identity in \(z\) at zero. Then
\[
 \partial_2 c(x,y)=a\big((x+y)^{q-1}-y^{q-1}\big).
\]
Hence \(c=(a/q)B_q\) over \(\Q\), by integration and \(c(x,0)=0\). In particular all these central extensions are commutative. The gcd calculation in Theorem~\ref{thm:vi4-sch-linearization} gives the integral lattice \(\Z C_q\) and the coboundary subgroup is \(\Z B_q\). The sum is direct because the differential preserves total degree and each polynomial has finite support. The automatic symmetry here is the assertion of Lazard's Remark~(3.14a) for \(\Z\) \cite[p.~264]{Lazard1955Formels}.

In cohomology the classes that correspond to the groups \(\Z/p\) are represented, for \(n=1\), by the cocycles
\[
  \frac{(x+y)^{p^r}-x^{p^r}-y^{p^r}}p .
\]
Write \(q=p^r\) and take the sign convention \(\partial P=P(x+y)-P(x)-P(y)\) for coboundaries. The displayed polynomial is \(\partial(x^q/p)\). It has integral coefficients by the calculation above and satisfies the cocycle identity by associativity of addition. Its class in polynomial cohomology over \(\Z\) has order exactly \(p\). Multiplication by \(p\) gives \(\partial(x^q)\). Any rational primitive differs from \(x^q/p\) by an additive polynomial, necessarily linear by comparison of the mixed terms. Hence no integral primitive exists. In the complex of integer-valued cochains a primitive is
\[
                      \frac{x^q-x}{p},
\]
since \(x^q\equiv x\bmod p\) on the integers. Thus a change of cochains already changes degree two. For \(q=2\) the cocycle is \(xy\), the example on scan~60.

\begin{example}\label{ex:vi4-sch-e}
Let \(E\) be the commutative group scheme over \(\Z\) that associates to a ring \(k\) the group of the truncated power series \(1+at+bt^2\) in \(k[t]/(t^3)\). As a scheme it is the affine plane, and the group law is
\begin{equation}\label{eq:vi4-sch-e}
  (a,b)+(a',b')=(a+a',\,b+b'+aa').
\end{equation}
Projection onto \(a\) makes \(E\) an extension of \(\mathbb G_{\mathrm a}\) by \(\mathbb G_{\mathrm a}\). A group section over a commutative ring \(k\) is a polynomial \(P\in k[x]\) with \(\partial P=xy\). Comparing the coefficient of \(xy\) gives \(2[x^2]P=1\). Conversely, if \(2\) is invertible, one can take \(P(a)=a(a-1)/2\). The section is
\[
                       a\longmapsto 1+at+P(a)t^2 .
\]
The last display on typescript p.~501 ends in \(t\) in the correction term. We use \(t^2\) as in the earlier display on the same page, since the coefficient of \(t\) must remain \(a\). GPT-6 Astra gave this reading and coefficient test for pp.~500--501 of cote~134-7.

On integral points \(P\) is available as an integer-valued function. Subtracting \(P(a)\) from \(b\) identifies \(E(\Z)\) with \(\Z^2\). In the fiber over \(\F_2\), however, doubling is \((a,b)\mapsto(0,a^2)\). It remains nonzero after any field extension. In particular \(E\) cannot even be a faithfully flat form of the vector group of rank two.

For \(n\ge1\) the connecting map of the extension has a fiber sequence
\[
 K(E,n)\longrightarrow K(\mathbb G_{\mathrm a},n)
    \longrightarrow K(\mathbb G_{\mathrm a},n+1).
\]
Indeed the projection of the extension is surjective on points over every algebra, so the sequence of simplicial abelian groups obtained by placing the terms in degree \(n\) gives a principal \(K(\mathbb G_{\mathrm a},n)\)-bundle. Its classifying map is the connecting map. On integral points the bundle splits. If the classifying map were null over \(\F_2\), its homotopy fiber there would be the product of two copies of \(K(\mathbb G_{\mathrm a},n)\). The \(n\)-th homotopy sheaf would then be killed by two, contrary to the doubling formula. Thus integral points identify two homotopy types which the homotopy sheaves distinguish.

\end{example}

\hypertarget{viaadditivebase}{\emph{Changing the base ring.}}
What becomes of this computation over \(k\)? In a fixed homogeneous degree \(q\ge2\), the symmetric classes are still represented by multiples of \(C_q\). Their coefficients are taken modulo \(p k\) if \(q=p^r\), and all such classes vanish otherwise. For \emph{central} extensions one must also allow, independently,
\[
   b\,x^{p^i}y^{p^j},
   \qquad 0\le i<j,\qquad p^i+p^j=q,\qquad b\in k,\quad pb=0,
\]
for each prime \(p\). The ordering of the exponents fixes the sign. Thus over a field of characteristic \(p\) the extra classes are products of distinct additive characters, as in Section~\ref{sec:vi4-sch-stacks}. Over \(\Z/p^2\) they have coefficients in \(p k\), so they all disappear under reduction to the residue field.

To see the extra terms, use Grothendieck's commutator \(aba^{-1}b^{-1}\) on p.~468. For lifts of \(x,y\) it gives \(c(x,y)-c(y,x)\) in the kernel. This is additive in either variable since commutators are central. For an exponent \(m>1\), additivity forces every interior binomial coefficient of order \(m\) to kill the coefficient of the monomial. By the gcd calculation, \(m\) must be a prime power if the coefficient is nonzero, and that prime kills it. Two different primes would force it to vanish. The exponent one counts as \(p^0\). Diagonal monomials cancel even in characteristic two. Conversely each indicated monomial with coefficient \(b\) is itself biadditive, hence a cocycle. Subtract the terms with first exponent smaller than the second, taking their coefficients from the commutator. This leaves a symmetric cocycle. The commutator recovers the subtracted coefficients, since coboundaries are symmetric.

For the symmetric assertion see \cite[Lemme~3, \S III]{Lazard1955Formels} and the two-variable case of \cite[p.~983 and \S3.6]{AdditiveHLP}. Here is the passage to arbitrary coefficients. First work over \(\F_p\), using the derivative argument given by Codex in Book~I, Tome~B \cite[\S7.8.4, pp.~272--273]{WittAdditiveIB}. For \(p\nmid q\) subtract \((a/q)B_q\) to kill \(a\), and for \(q=p\) subtract \(aC_p\). If \(p\mid q\) and \(q>p\), the coefficient of \(x^{q-p}y^{p-1}\) in the derivative is zero, while on the right it is \(a\), since
\(\binom{q-1}{p-1}\equiv1\bmod p\). Thus in every case the remainder has both derivatives zero by symmetry. It is a polynomial in \(x^p,y^p\), and the polynomial in these variables again satisfies the identity, by injectivity of the substitution. For \(p\nmid q\) no monomials remain, and for \(q=p\) vanishing on the axes rules out the two pure powers. Induction therefore gives dimension at most one, and \(C_q\) is nonzero modulo every prime.

Now impose the cocycle equations on symmetric normalized polynomials of degree \(q\), with one integral coordinate for each unordered pair of positive exponents. The primitive vector \(C_q\) extends to an integral basis. On the complementary basis vectors the matrix has full column rank modulo every prime, by the calculation just made. Its nonzero Smith factors are therefore all one. It is split injective on the complement, also after tensoring with \(k\). This proves the assertion, since \(B_q\) generates the coboundaries in degree \(q\).

The two kinds of coefficients can be seen in Lazard's calculation before imposing symmetry \cite[(3.10)--(3.14), pp.~263--264]{Lazard1955Formels}. In his notation \(\lambda_1\) is the largest invariant factor after removing the primitive cocycle. Its prime divisors are the \(p\) with \(q=p^i+p^j\), \(0\le i<j\), and each occurs once. Indeed modulo \(p\) there is at most one such pair by uniqueness of the base-\(p\) expansion. Modulo \(p^2\) the extra kernel still has just \(p\) elements when that pair exists, excluding a second factor of \(p\). For this calculation on cocycles we have removed the free summand \(k C_q\), before taking the quotient by coboundaries. In degree ten the pairs are \(2+8\) and \(1+9\), giving six. In degree thirty the product rule of (3.14b) gives
\[
  30=3+27=5+25=1+29,\qquad \lambda_1=3\cdot5\cdot29=435 .
\]
The printed example gives \(15\). The additional factor comes from \(xy^{29}\) over \(\F_{29}\), allowed by \(i=0\) in (3.10). Its commutator is nonzero as a polynomial, although it vanishes on pairs of prime-field points. This distinction leaves the symmetric lemma unchanged.

The distinction between two kinds of polynomials recurs on scans~20--21 and 60--61. For a finitely generated torsion-free nilpotent group \(G\), Ekedahl \cite[§5, Proposition~5.3 and Theorem~5.4(iv)]{Ekedahl2002} computes \(H^*(G,\Z)\) with trivial coefficients using numerical cochains. In degree \(j\) the linear extension of a function \(G^j\to\Z\) must vanish on some power of the augmentation ideal of \(\Z[G^j]\). Ekedahl credits this condition to Passi. For \(G=\Z\) it means finite differences of sufficiently high order vanish, giving finite integral linear combinations of products of binomial polynomials. Indeed the augmentation ideal is generated by the differences of the coordinate generators from \(1\), and the coefficients in the binomial expansion are the corresponding iterated differences at the origin. The expansion follows by binomial inversion on nonnegative arguments and the difference recurrence extends it to all integers. This gives the primitive above and leads to Section~\ref{sec:vi4-sch-binomial}.

On scan~31 Grothendieck asks how much stronger it is to require a module law than to require commutativity. He compares the question with forms of the additive group over an imperfect field. Over \(\Z\) the scheme of \(E\) is the affine plane and its law is a nonvector law. After inverting two, \((a,b)\mapsto(a,b-a^2/2)\) identifies it with vector addition.

\phantomsection\label{vi4-sch-affine-line}
For an affine line over an integral domain \(k\) there is no such example, even without assuming commutativity. Compare the degree argument for addition in a polynomial field structure over an infinite field in Hinrichs, Niven and Vanden Eynden \cite[§2, Theorem~1, pp.~537--538]{HinrichsNivenVandenEynden1964}. Here one can use the universal translation, even when the residue fields are finite. Move the identity to zero. Right translation \(x\mapsto m(x,y)\) is a polynomial automorphism over \(k[y]\), with inverse right translation by the inverse of \(y\). Degrees of nonconstant polynomials in \(x\) multiply under composition over a domain, so \(m(x,y)=u(y)x+v(y)\) with \(u\) a unit. Such a unit is constant. The identity laws now give \(m=x+y\). In particular a nontrivial form of \(\mathbb G_{\mathrm a}\) over a field cannot be an affine line as a scheme.

Nilpotents change the answer even in rank one. Ve\u{\i}sfe\u{\i}ler and Dolgachev \cite[§6.1, p.~795]{VeisfeilerDolgachev1974} use the law \(x+y+uxy\) with \(u^2=0\). Specialize \(u\) to \(2\) over \(\Z/4\). Both associations of three terms give \(x+y+z+2(xy+xz+yz)\), with identity zero and inverse \(-x+2x^2\). At an integer \(a\) the double is \(2a(1+a)=0\bmod4\), whereas the additive group of \(\Z/4\) has an element of order four. One can also see the obstruction in the coefficients. A polynomial isomorphism to addition would reduce to the identity over \(\F_2\), hence have the form \(x+2\psi(x)\). The identity for a homomorphism would give \(\partial\bar\psi=xy\) over \(\F_2\), excluded by the coefficient test.

For \(k=\Z\) there is a stronger result. Every smooth affine group scheme of finite type with connected fibers and generic fiber \(\mathbb G_{\mathrm a,\Q}\) is isomorphic to \(\mathbb G_{\mathrm a,\Z}\). Ve\u{\i}sfe\u{\i}ler and Dolgachev \cite[Proposition~3.7, pp.~788--789]{VeisfeilerDolgachev1974} give a Zariski form over a regular integral locally noetherian base of dimension at most one. The addendum \cite[Corollary~3.7.1]{Veisfeiler1974Add} discusses the dimension hypothesis. Over \(\Spec\Z\) the transition maps of such a form are linear by the degree argument, and every invertible \(\Z\)-module is free.

Here is a direct proof over \(\Z\). By flatness the coordinate ring \(A\) embeds in \(A_{\Q}=\Q[t]\), with \(t\) additive. For the augmentation ideal \(I\) of \(A\), smoothness makes \(I/I^2\) free of rank one. Among nonzero rational multiples of \(t\) lying in \(A\) choose \(u\) whose image in this lattice is a least positive multiple of a fixed generator. Such multiples exist by clearing denominators, and their images are nonzero since \(t\) has nonzero differential. Then \(u\notin pA\) for any prime \(p\).

In \(A/pA\) the image of \(u\) is transcendental over \(\F_p\). Otherwise the algebra it generates would be finite, reduced by smoothness and without nontrivial idempotents by connectedness. It would be a field and the augmentation would identify it with \(\F_p\), forcing the image of \(u\) to be zero. Now write any element of \(A\) as \(f(u)/d\) with \(f\in\Z[t]\) and \(d>0\) minimal. A prime divisor of \(d\) would give \(f(\bar u)=0\) in \(A/pA\), so every coefficient of \(f\) would be divisible by \(p\). This proves \(A=\Z[u]\). The additive coproduct on \(u\) holds integrally since \(A\otimes A\) is torsion-free.

In higher rank there is a useful conclusion about the underlying scheme. Waterhouse \cite[§3, last two corollaries, p.~256]{Waterhouse1982Polynomial} takes a Dedekind domain of generic characteristic zero with perfect residue fields. For a smooth affine group of finite type with connected unipotent fibers the coordinate algebra is the symmetric algebra of a projective module. Over \(\Z\) this gives affine space. One still has to specify the law. For instance, the group \(E\) above has connected unipotent fibers, since each is an extension of the additive group by itself. Yet over \(\Z\) its law cannot be changed into vector addition.

\subsection*{Numerical cochains on a group}

\emph{Which degrees suffice?}
Write \(F_wC^n\) for the normalized group cochains of total degree at most \(w\) in the sense of Passi, following Ekedahl \cite[\S5, before Lemma~5.1]{Ekedahl2002}. We keep trivial integral coefficients. This bound differs from taking the ring generated by functions of degree at most \(w\), as in Definition~\ref{def:vi4-sch-degree}. For a lattice, \(F_w C\) computes cohomology through degree \(w\), as we shall see in Section~\ref{sec:vi4-sch-binomial}. For the integral Heisenberg group even the two classes generating \(H^2\) first appear in degree three.

Put \(I=\ker(\Z[G]\to\Z)\). The splitting \(\Z[G]=\Z\cdot1\oplus I\) identifies normalized \(n\)-cochains with homomorphisms from \(I^{\otimes n}\) to \(\Z\). The condition is vanishing on
\[
 I^{a_1}\otimes\cdots\otimes I^{a_n},
 \qquad a_j\ge1,\quad \sum a_j>w .
\]
Indeed the augmentation ideal for \(G^n\) is the sum of those for the separate factors. An exponent zero in the expansion of a power may be replaced by one after projection onto \(I\) in that slot. In particular \(F_w C^n=0\) for \(n>w\). The nerve operators preserve the bound. On a consecutive block the linearization of multiplication takes \(I^a\otimes I^b\) into \(I^{a+b}\), and omission and insertion use the augmentation and unit. This argument also allows noncommuting elements. Products of functions add the bounds, since
\[
 \Delta(g-1)=(g-1)\otimes 1+1\otimes(g-1)+(g-1)\otimes(g-1).
\]

In cohomological degree two the inclusion gives an injection
\[
 H^2(F_w C)\longrightarrow H^2(G,\Z),\qquad w\ge1 .
\]
Indeed the coboundary of a normalized one-cochain \(u\) is \((a,b)\mapsto-u(ab)\) on \(I\otimes I\). Vanishing on \(I\otimes I^w\) forces \(u(I^{w+1})=0\). For \(w=2\) the two-cochains are exactly the bilinear forms on \(G_{\mathrm{ab}}=I/I^2\), by \(g\mapsto g-1\) with inverse \(g-1\mapsto\bar g\). They are all cocycles. For \(G\) finitely generated these forms are sums of products of integral characters, since they kill the torsion in either factor.

\emph{The Heisenberg group.}
Suppress the last coordinate of \eqref{eq:vi4-sch-filiform}. The group law left over is
\[
 (t,b,c)(t',b',c')=(t+t',b+b',c+c'+tb').
\]
Write \(x,y,z\) for the three coordinate generators. Then \(z=[x,y]\) is central, with \([x,y]=xyx^{-1}y^{-1}\). The omitted coordinate gives the first of the two cocycles
\[
 \alpha=t\smile c+\binom t2\smile b,\qquad
 \beta=c\smile b+t\smile\binom b2 .
\]
Compare the two-step calculation in \cite[Theorems~3.2, 4.2 and 4.4]{DekimpeHartlWauters2014}. Here \(dt=db=0\), \(dc=-t\smile b\) and \(d\binom u2=-u\smile u\) for either character \(u\). By the coboundary calculation above the three primitives have degree at most two. The signed Leibniz rule gives \(d\alpha=d\beta=0\), so both lie in \(F_3 C\). All products of characters are coboundaries, since \(t,b\) generate the characters and \(d(tb)=-t\smile b-b\smile t\). Thus \(H^2(F_2 C)=0\).

Evaluate a two-cocycle \(f\) on the commuting pairs by
\[
 [f]\longmapsto
 (f(x,z)-f(z,x),\,f(y,z)-f(z,y)).
\]
These integers are the commutators of the lifts in the central extension with multiplication \((g,m)(h,n)=(gh,m+n+f(g,h))\). They vanish on coboundaries. If both are zero, choose lifts \(X,Y\) and put \(Z=[X,Y]\). It is a lift of \(z\), so commutes with \(X,Y\). Hence \(y^b z^c x^t\mapsto Y^b Z^c X^t\) is a homomorphic section by the displayed law. Its last coordinate up to sign is a primitive for \(f\). The evaluation is therefore injective, and the two values \((1,0),(0,-1)\) of \(\alpha,\beta\) give
\[
 H^2(F_3 C)\simeq H^2(G,\Z)\simeq\Z^2 .
\]

\emph{Changing the central lattice.}
Why does the vanishing in degree two of the polynomial filtration depend on the lattice? In the example of non-abelian periods on scan~351 of cote~136, Dennis Sullivan writes three integrals and a triangular matrix \cite[PDF p.~9 and note~1]{SullivanTokyoTypescript}. He credits Kuo-Tsai Chen for iterated integrals. Suppose \(d\eta=\omega_1\wedge\omega_2\) for two closed one-forms \(\omega_1,\omega_2\). Write \(t,b\) for their periods on a loop \(\gamma\). The matrix entry with the multiplication law used here is
\[
 c=\int_0^1\left(\int_{\gamma|[0,u]}\omega_1\right)
                   \gamma^*\omega_2(u)-\int_\gamma\eta ,
\]
the negative of the third integral as displayed on the leaf. We follow the reading of scans~349 and~351 by GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max) and the sign calculation by GPT-6 Astra (OpenAI, ChatGPT Pro mode, 27~November 2026). Indeed on the second path the inner integral starts with \(t\), contributing \(tb'\) to the product. On the universal cover this is integration of the closed form \(t\,db-\eta\), with \(t,b\) the primitives vanishing at the chosen lift of the base point. Compare \cite[(1.1.1)--(1.1.2) and (1.6.1)]{Chen1977Paths}.

The sheet numbered~10 on scan~349 allows central entries \(\ell/k\). Its continuation of Sullivan's text is probable. The author's copy goes directly from the three periods to the passage on scan~5 of cote~137, on PDF p.~10. The two matrices transcribed on~349 end in a diagonal zero. For the group law take a one as on~351, since otherwise multiplication on the right by the matrix with vanishing off-diagonal entries erases the last column. The integral period calculation is due to GPT-6.3 Astra (OpenAI, Codex at Ultra) in the work on Tome~II.A. Here we compare the lattices directly.

Allow \(t,b\in\Z\) and \(c\in\tfrac1k\Z\), with \(k\ge1\). Write \(\Gamma_k\) for this Heisenberg lattice, \(z_k\) for the matrix of central entry \(1/k\) alone, and \(n=kc\). Thus \([x,y]=z_k^k\) and \(dn=-k\,t\smile b\). In the abelianization the additional summand \(\Z/k\Z\) is killed by every integral character. Hence, as above, total degree two gives just the multiples of \([t\smile b]\). Its order is exactly \(k\). If \(du=-m\,t\smile b\), comparison of \(xy\) and \(yx\) gives
\[
   m=u(xy)-u(yx)=k\,u(z_k)
\]
since \(u\) is additive on multiplication by a central element.

Replace \(c\) by \(n\) and the binomial terms by \(k\) times those terms in the two cocycles above. They are closed by the same calculation, have total degree at most three and have the same two evaluations with \(z_k\) in place of \(z\). If both evaluations vanish, the lift \(Z\) of \(z_k\) is central in the extension. The relation between lifts is then \([X,Y]=Z^k V^m\) with \(V\) the generator of the kernel. The discrepancy for \(t\smile b\) is one, by multiplying the standard lifts in the two orders. Subtracting \(m\,t\smile b\) cancels it, since the extra coordinate of a word in the standard lifts is additive in the cocycle. The normal form \(y^b z_k^n x^t\) now gives a section as before. Thus these three classes give the whole group \(\Z/k\Z\oplus\Z^2\), in agreement with \cite[Theorems~3.2 and~4.2]{DekimpeHartlWauters2014}.

In particular restriction along \(\Gamma_1\subset\Gamma_k\) has kernel exactly \(H^2(F_2 C(\Gamma_k))\) and image \(kH^2(\Gamma_1,\Z)\). Indeed the cup product becomes a coboundary and the two free representatives restrict to \(k\alpha,k\beta\), since \(n=kc\) on the subgroup. Thus passing to the integral lattice loses the torsion and changes the index on the free part by \(k^2\).

\emph{The class bound.}
For a finitely generated torsion-free nilpotent group \(G\) of class \(s\ge1\) the injection above is an isomorphism as soon as \(w\ge s+1\). This is a consequence of the polynomial cocycle theorem of Hartl \cite{Hartl1996Extensions}, in the form given by \citet[Theorem~3.1]{DekimpeHartlWauters2014}. In their formula a representative evaluated on \(g,h\) is a functional on the class of
\[
 (g-1)\otimes(h-1)\quad\text{in}\quad
 (I/\sqrt{I^{s+1}})\otimes_{\Z[G]}(I/\sqrt{I^{s+1}}),
\]
where the root denotes the additive isolator. For \(a,b\ge1\), move \(a-1\) factors of a product in \(I^a\) to the second slot by balancing. If \(a+b\ge s+2\), their product with \(I^b\) dies there. This is the bound on \emph{total} degree.

Here is a direct proof for the coefficients at hand. Take the central extension \(E\to G\) by \(\Z=\langle z\rangle\) of a normalized cocycle, as above. It is finitely generated, torsion-free and nilpotent of class at most \(s+1\). For \(1\le i\le s+1\) let \(E_i\) be the inverse image of the isolator of \(\gamma_i G\), the \(i\)-th term of the lower central series. Thus \(E_{s+1}=\langle z\rangle\). Put \(E_i=1\) for \(i>s+1\).

We record the details about this series. Torsion elements in a nilpotent group form a normal subgroup. Indeed any finitely generated subgroup generated by torsion elements has finite abelianization and is finite, since its successive lower central quotients are generated by multilinear commutators of the abelianization. In a torsion-free nilpotent group elements with commuting positive powers commute. In the subgroup generated by the two elements the commutator modulo the third term is killed by the product of the exponents. Thus the second quotient and, by taking further commutators, all subsequent quotients are finite. The commutator subgroup must be trivial.

Consequently the isolators are subgroups with torsion-free quotients. For \(a\in E_i,b\in E_j\), powers of \(a,b\) lie in \(\gamma_i E,\gamma_j E\) respectively up to central factors. If \(i+j\le s+1\), these powers commute modulo \(E_{i+j}\), and otherwise they commute in \(E\). Hence \([E_i,E_j]\subset E_{i+j}\). The successive quotients are free abelian of finite rank, since subgroups of a finitely generated nilpotent group are finitely generated, by the lower central quotients. Choose lifts \(a_k\) of ordered bases, in increasing order of weight \(w_k=i\) for \(E_i/E_{i+1}\), ending in \(z\). Every element is uniquely an ordered product of integral powers of the \(a_k\), by successive projection.

First the exponents are numerical functions of some finite degree. To see this, induct on the number of basis elements, quotienting by the last cyclic subgroup. All the preceding exponents are numerical by induction and pullback. Removing their ordered product leaves a numerical map to \(E\) with values in \(\langle z\rangle\). In fact multiplication and inversion are numerical by \cite[Proposition~5.3]{Ekedahl2002}. Each power map \(m\mapsto a_k^m\) is numerical too, since evaluation of a numerical function on it is a finite binomial expansion of \((1+(a_k-1))^m\) modulo a high power of the augmentation ideal. Finally a numerical function separating \(1,z\) exists by that proposition. On \(z^m\) it gives a nonconstant polynomial in \(m\). Repeated differences, using translations by \(z\), give a linear polynomial with nonzero slope. This recovers \(m\) as a numerical function, since the recovered values are integral. The same argument applies at each induction step, where the final basis element is central and its cyclic subgroup has torsion-free quotient.

Let \(q\) be the last exponent. We claim its degree is at most \(s+1\). In \(\Z[E]\) filter by the subgroups \(J_d\) spanned by products of \(g-1\) with \(g\in E_i\), of summed weights \(i\) at least \(d\). Write \(I_E\) for its augmentation ideal. Then
\[
 I_E^d\subset J_d\subset I_E^{\lceil d/(s+1)\rceil}.
\]
Modulo \(J_{d+1}\), \(J_d\) is spanned by ordered monomials in \(a_k-1\) of weight \(d\). Indeed \(g\mapsto g-1\) is additive from \(E_i/E_{i+1}\) into \(J_i/J_{i+1}\). To order the products use
\[
 (a-1)(b-1)-(b-1)(a-1)=([a,b]-1)ba .
\]
At weight \(i+j\) on the right one may drop \(ba\) and expand the commutator in the basis of that layer. The extra terms have fewer factors, so induction on length and then on inversions suffices. Compare the graded group ring calculation in \cite[\S2]{DekimpeHartlWauters2014}.

On ordered monomials the linear extension of \(q\) takes the coefficient of the single factor \(z-1\). Indeed these evaluations are the successive differences at the origin of the last coordinate in the ordered product. Thus \(q\) vanishes on \(J_{s+2}\), by descending induction from a sufficiently high \(J_d\), where it vanishes by finite degree. The section \(\sigma\) with last exponent zero now gives the cocycle
\[
 (g,h)\longmapsto q(\sigma(g)\sigma(h)).
\]
It represents the original class since changing a section changes the cocycle by a coboundary. Its pullback to \(E^2\) is \(q(ab)-q(a)-q(b)\), of total degree at most \(s+1\). The degree bound descends under a surjection since each power of the augmentation ideal maps onto the corresponding power.

\emph{Sharpness.}
In the upper unitriangular integral group of size \(s+2\), divide out the top right entry. The quotient is generated by elementary matrices and is torsion-free, since powering multiplies the first nonzero remaining superdiagonal by the exponent. Distances above the diagonal add in products of strictly upper triangular matrices. Thus the class is at most \(s\), and it is \(s\) since nested elementary commutators give \(v=1+E_{2,s+2}\) in weight \(s\). It commutes in the quotient with \(u=1+E_{12}\). Their lifts have commutator \(1+E_{1,s+2}\). The central extension therefore evaluates to one on this ordered commuting pair. But \(v-1\in I^s\), by the commutator identity above and induction, so every normalized cocycle in \(F_s C\) vanishes on both orders of the pair. This proves sharpness for every \(s\).

\subsection*{The limit and the inverse system}

Here the terms of the bundles are of finite type. This is what permits one common degree bound for each output coordinate, as required for the truncation system. The limits of the principal towers below have this property. In simplicial degree \(m\) a fiber \(K(V_i,i)\) contributes only for \(i\le m\), and then by a finite product of the finite-dimensional \(V_i\). The same applies to the two-term finite free resolutions in Section~\ref{sec:vi4-sch-spheres}.

\phantomsection\label{vi4-sch-pro-comparison}
\emph{The three comparisons on pp.~488--489.}
Grothendieck changes the meaning of \(L\) on scan~44. In each simplicial degree write \(P\) for the inverse system of truncations through weight \(r\), \(r\ge0\), of the divided powers. Write \(c\) for a constant pro-object and retain \(L\) for the degreewise inverse limit. Use chain complexes of pro-\(k\)-modules, as in his formula~(22). His three tests for the map from the pointed linearization are
\[
\begin{aligned}
 (23)\quad &\Ext^j(P,cN)\longrightarrow
              \Ext^j(cL_{\mathrm{pt}},cN) &&\text{for all modules \(N\) and degrees \(j\)},\\
 (24)\quad &cL_{\mathrm{pt}}\longrightarrow P &&\text{in pro-modules},\\
 (\mathrm V)\quad &L_{\mathrm{pt}}\longrightarrow L &&\text{in modules}.
\end{aligned}
\]
The first test asks for isomorphisms of hyperext groups. The other two ask for quasi-isomorphisms. GPT-6 Astra drew this distinction on scans~43--48 of cote~134-7.

The first two tests are equivalent. Here are the details of the argument suggested on scan~47. For pro-modules use the dual of Grothendieck and Verdier \cite[I, 8.8.5, 8.9.2 and Exercise~8.9.9(c)]{SGA4}. One can represent an arrow over a common cofiltered index and take kernels and cokernels at each level. Indeed, the index for a map \(A\to B\) may be taken to consist of \(i,j\) and a representative \(A_i\to B_j\) of its component at \(j\), with commuting squares as transitions over arrows of the two indices. Any finite pair of representatives can be refined by first refining the targets and then refining the sources until the maps agree at the old targets. Parallel arrows are equalized by the same procedure after equalizing the index arrows. Both projections are cofinal for inverse systems, since one can require any given refinements in this construction. The hom formula
\[
 \Hom(A,B)=\varprojlim_j\varinjlim_i\Hom_k(A_i,B_j)
\]
now verifies the kernel and cokernel assertions, since filtered colimits commute with finite limits. In particular coimage agrees with image.

If \(J\) is injective, so is \(cJ\). In fact \(\Hom(-,cJ)\) is a filtered colimit of the ordinary Hom groups, and applying it to an arrow and its level kernels gives exactness. These injectives detect zero objects. If \(A\ne0\), some projection \(A\to cA_i\) is nonzero by the hom formula applied to the identity. Embed \(A_i\) in an injective module. The composite is still nonzero. Thus taking \(N=J\) in (23) tests the homology of the cone of (24), since maps into \(cJ\) compute its dual cohomology exactly. Conversely a quasi-isomorphism gives (23) by applying derived Hom. One may use an ordinary injective resolution of \(N\) made constant term by term.

For finite dimensional affine spaces in every simplicial degree, (24) also implies \((\mathrm V)\). The truncations need care here. A nonlinear face need not preserve the weight bound on polynomial functions. At stage \(r\), choose the bound \(b_0(r)=r\) on functions in degree zero. Successively choose \(b_m(r)\ge r\) in degree \(m\) large enough for the coboundary of every polynomial of degree at most \(b_{m-1}(r)\) in degree \(m-1\). This is possible by polynomiality of the finitely many faces. Choose the bounds nondecreasing in \(r\). Dualizing the resulting finite free terms gives a tower of chain complexes presenting \(P\), cofinal in each degree. The transition maps are surjective in each degree.

Let \(D_r\) be the cones of the maps from \(L_{\mathrm{pt}}\) to these stages. The projections are compatible with the differential by construction. The usual product sequence \cite[Tag~07KW]{StacksProject} reads
\[
 0\longrightarrow\varprojlim_r D_r\longrightarrow
 \prod_r D_r\xrightarrow{1-S}\prod_r D_r\longrightarrow0,
\]
where \(S\) shifts by the transition maps. Surjectivity follows by lifting successively. If (24) holds, every \(H_j(D_r)\) receives the zero map from some later stage, since the system of these homology groups is zero as a pro-object. On their product \(1-S\) has inverse \(\sum_{\ell\ge0}S^\ell\), a finite sum in each coordinate. Products are exact, so the limit cone is acyclic. It is the cone of \((\mathrm V)\).

For the integral example in Theorem~\ref{thm:vi4-sch-linearization}, the homology map in degree \(n\) for (24) is
\[
 c\Bigl(\bigoplus_{i\ge1}\Lambda_i\Bigr)
       \longrightarrow
 \Bigl(\bigoplus_{1\le i\le r}\Lambda_i\Bigr)_r .
\]
Its kernel at stage \(r\) is the sum of the weights \(i>r\). No later tail maps to zero there. With \(J=\Q/\Z\) the map (23) in degree \(n\) is the inclusion
\[
 \bigoplus_{i\ge1}\Hom_{\Z}(\Lambda_i,J)
       \longrightarrow\prod_{i\ge1}\Hom_{\Z}(\Lambda_i,J).
\]
For example, take value \(1/2\bmod\Z\) on the distinguished generator in each weight \(2^h\), \(h\ge1\), and zero elsewhere. This functional on the sum does not come from any finite truncation. All three tests therefore fail, even with smooth components, the Kan condition and one vertex.

\subsection*{The rational numbers}

On scan~38 Grothendieck considers the map
\begin{equation}\label{eq:vi4-sch-kpoints}
  k[X_*(k)]\longrightarrow L(X_*),\qquad x\mapsto\exp(x),
\end{equation}
over an arbitrary ring \(k\), with finite type terms as above. He expects a quasi-isomorphism for \(k=\Z\), and he rules it out in the other cases apart from trivial examples: in the first degree in which the homotopy of \(X_*(k)\) is not zero the map is the multiplication \(H\otimes_\Z k\to H\) of a \(k\)-module~\(H\). But this multiplication is bijective if \(k\otimes_\Z k\to k\) is, for instance for \(k=\Q\). In fact the roles of \(\Z\) and \(\Q\) are exchanged: for \(k=\Z\) the map is not a quasi-isomorphism, already for \(X_*=K(\mathbb G_{\mathrm a},n)\), and for \(k=\Q\) it is one for the limit of a tower starting at a point in which step \(i\) pulls back the path fibration of \(K(V_i,i+1)\) by a polynomial map, with \(\dim V_i<\infty\). Compare the induction on scans~19--20.

\begin{proposition}\label{prop:vi4-sch-char-zero}
Let \(k\) be a field of characteristic zero, and let \(X_*\) be the limit of a tower \(\cdots\to X^{(i)}\to X^{(i-1)}\to\cdots\to X^{(0)}=e\) of simplicial unipotent bundles over~\(k\), where for \(i\ge1\) the object \(X^{(i)}\) is the inverse image of the path fibration of \(K(V_i,i+1)\) under a morphism \(X^{(i-1)}\to K(V_i,i+1)\), for a vector space \(V_i\) of finite dimension.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map \(L_{\mathrm{pt}}(X_*)\to L(X_*)\) is a quasi-isomorphism.
\item The map \eqref{eq:vi4-sch-kpoints} is a quasi-isomorphism if \(k=\Q\) or if all \(V_i\) are zero, and in no other case.
\end{enumerate}
\end{proposition}

\begin{proof}
For a finite dimensional affine space \(Y\) with origin write \(O(Y)\) for its polynomial functions, \(\widehat O(Y)\) for the completion there and \(C(Y)\) for all functions \(Y(k)\to k\). For the bundles in the proposition the three chain complexes are paired with the cochain complexes
\[
  \widehat O(X_*)\longleftarrow O(X_*)\longrightarrow C(X_*).
\]
Indeed \(L=O^\vee\), \(L_{\mathrm{pt}}^\vee=\widehat O\) and \(k[Y(k)]^\vee=C(Y)\). Under these pairings the maps of chains are the transposes of the displayed maps, restricted to the indicated subspaces of the double duals. Thus it suffices to prove that \(H^j(O(X_*))\) is finite dimensional and that the comparisons of cochains are quasi-isomorphisms, the second one for \(k=\Q\). For then the transposes induce isomorphisms between finite dimensional homology groups. Here we use exactness of linear duality and the fact that a space with finite dimensional dual is itself finite dimensional.

\emph{The fibers.} For \(G=K(V,n)\) with \(n\ge1\), the cosimplicial space of linear forms has cohomology \(V^\vee\) in degree \(n\) and zero elsewhere. By Eilenberg--Zilber and K\"unneth its \(r\)-fold tensor power has cohomology only in degree \(nr\). The symmetric power is a direct summand, by averaging. Hence polynomial and formal functions have the same cohomology. In each degree at most one weight contributes, and that weight contributes a finite dimensional space. In fact the algebra is the free graded commutative algebra on \(V^\vee\) in degree \(n\). In the tensor power a transposition acts on cohomology by the interchange with sign \((-1)^{n^2}\), as one sees by exchanging the two blocks in the shuffle map. The cup products of linear forms are the images under symmetrization of the external products \cite[IV, Theorem~2.4 and Remark~2.5]{GoerssJardine1999}.

For \(k=\Q\) and \(n=1\) the usual cohomology of \(K(V,1)\) is also the exterior algebra on \(V^\vee\). Indeed \(V\) is the union of the lattices \((1/m!)\Z^d\) in a basis. Group homology commutes with the union by the bar complex, and on each lattice it is the exterior algebra after tensoring with \(\Q\), by the torus calculation \cite[Example~3.13]{Hatcher2002}. The inclusions give rational isomorphisms. Dually the polynomial comparison is an isomorphism since it sends each linear form to the corresponding additive character.

\emph{Passage along a principal fibration.} We follow the induction on principal fibrations of Ekedahl \cite[\S1 and Lemma~2.7]{Ekedahl2002}, giving the comparison by the \v Cech nerve to include formal functions. Write \(P\to B\) for such a step with group \(G=K(V,n)\). We use the usual path object obtained by Dold--Kan from the contractible complex mapping onto \(V[n+1]\) by the identity in degree \(n+1\), with differential \(V\xrightarrow{1}V\) in degrees \(n+1,n\). Pullback gives a polynomial section in every simplicial degree by a linear splitting of the projection. These sections preserve the base points. They need not be simplicial.

In degree \(p\) of the nerve the space is \(P\times G^p\), by taking the first point and the successive differences. For any of the three cochain functors \(F\), apply \(F\) and normalize in both directions. The total complex computes \(F(B)\), since before normalization the augmented rows are contracted by inserting the chosen section as first point. With cohomology taken first in the original simplicial direction the spectral sequence is
\[
 E_1^{p,q}=\bigl(H^*F(P)\otimes
              \widetilde H^*F(G)^{\otimes p}\bigr)^q
       \quad\Longrightarrow\quad H^{p+q}F(B).
\]
The tilde means the kernel of restriction to zero. Indeed the codegeneracies set one difference equal to zero, and normalization is exact. For \(O\) the product calculation is Eilenberg--Zilber on the degreewise tensor product of polynomial rings. For \(\widehat O\) and \(C\) apply it first to chains. Distributions at the origin on a product are the tensor product of the distributions, by the monomial coefficient bases. The same product formula holds for free modules on sets. Dualizing gives the stated formula whenever the cohomology of \(G\) is finite dimensional in each degree. No finiteness of \(H^*F(P)\) is needed here. All these product identifications are induced by external products and commute with the comparisons.

First apply this calculation to \(P\to K(V,n+1)\) itself. The path object is linearly contractible by Dold's homotopy comparison \cite[Theorem~2.6]{Dold1958}, hence has the cohomology of the point for each functor. Starting with \(n=1\), comparison on the first pages therefore proves \(O\to C\) for all the fibers over \(\Q\), with the same finiteness. The spectral sequences converge since both degrees are nonnegative.

Now suppose the comparisons and finiteness hold on \(B\). For \(O\), finiteness on \(P\) follows by induction on \(q\). No differential enters column zero. The surviving term there is a quotient of \(H^q O(B)\), so is finite dimensional. Each outgoing differential from \((0,q)\) has finite dimensional target. Indeed its target is a subquotient of \(E_1^{r,q-r+1}\) and each of the \(r\) reduced factors has positive degree. Thus only degrees strictly below \(q\) on \(P\) occur, and only finitely many \(r\) are possible.

For either comparison take its mapping cone in the preceding double complexes. Write \(D(P)\) for the cone on \(P\) alone. The comparison on \(G\) is an isomorphism in cohomology. The first page for the cone consequently has the same formula with \(H^*D(P)\) in place of \(H^*F(P)\) and the common reduced cohomology on the other factors. To see this, use external products with the source cochains on \(G\), then the comparison on each \(G\) factor. This gives a map of cones inducing the asserted isomorphism by K\"unneth. The vertical degree is bounded below by \(-1\), so convergence persists. If \(H^jD(P)\) were the first nonzero group, the term \((0,j)\) could neither receive nor support a differential, again by positivity of the reduced factors. This contradicts acyclicity of the cone on \(B\).

Starting at the point gives the assertion at every finite stage. In any fixed degree \(q\) the cochains and the two adjacent differentials have stabilized by stage \(q+1\), since \(K(V_i,i)_m=0\) for \(m<i\). This proves the assertion for the limit.

\emph{The field.} When every \(V_i=0\), the limit is a point. Otherwise let \(n\) be the first index with \(V_n\ne0\). Projection onto stage \(n\) induces an isomorphism on \(H_n\) for both chains in~\eqref{eq:vi4-sch-kpoints}. Indeed each later projection is an isomorphism in degrees \(\le n\) and surjective in degree \(n+1\), by the degreewise section. At stage \(n\) the map on homology is
\[
 V_n\otimes_{\Q} k \longrightarrow V_n,\qquad v\otimes c\longmapsto cv .
\]
This follows from the Hurewicz map (abelianization for \(n=1\)) and evaluation on linear forms. For \(a\in k\setminus\Q\) and \(v\ne0\), the kernel contains \(av\otimes1-v\otimes a\), which is nonzero since \(v,av\) are independent over \(\Q\).
\end{proof}

The same proof settles (23) and (24) on scans~47--48 for the tower in this proposition. For a \(k\)-vector space \(N\) the cochains testing \(P\) against \(cN\) are \(O(X_*)\otimes_k N\), since a map to a constant object uses only finitely many weights in each degree. The cochains testing \(cL_{\mathrm{pt}}\) are \(\Hom_k(L_{\mathrm{pt}}(X_*),N)\). Every \(N\) is injective. For \(N=k\) we have just proved the comparison, and the homology of \(L_{\mathrm{pt}}(X_*)\) is finite dimensional in each degree. Hence on cohomology the comparison for arbitrary \(N\) is the one for \(k\) tensored with \(N\), by the evaluation isomorphism for a finite dimensional space. The \hyperref[vi4-sch-pro-comparison]{coefficient test} proves (24).

\emph{Two steps in the same degree.}
Why\hypertarget{via-pair-twice}{} require a path fibration with constant coefficients at every step? A section of a Postnikov fibration need not make its coefficients constant. Consider Gitler's spaces \cite{Gitler1963Local} in the form recalled by Chabertier \cite[Recall~3.4.2 and Lemma~3.4.3]{Chabertier2026Postnikov}. In his Theorem~3.4.6 the Postnikov square obtained by integrating a nonnegatively graded minimal complete \(L_\infty\)-algebra is a homotopy pullback \emph{over} the classifying space of the group in degree zero. The following calculation shows what this distinction means for the two comparisons here.

Over \(\Q\) let \(A=\mathbb G_{\mathrm a}\) act on \(A^2\) by \(a(x,y)=(x+ay,y)\). Put \(K=K(A,2)\). Form the diagonal \(X\) of the nerve of this action on \(K^2\), using the simplicial replacement of Bousfield and Kan \cite{BousfieldKan1972} as in Bullejos, Faro and Garc\'ia-Mu\~noz \cite[p.~66, (5)--(7)]{BullejosFaroGarcia2003}. Thus
\[
 X_m=A^m\times K_m^2,\qquad
 d_0(a_1,\dots,a_m,x,y)
      =(a_2,\dots,a_m,d_0x+a_1d_0y,d_0y).
\]
The other faces and all degeneracies are those of the product \(BA\times K^2\). These maps are polynomial and \(X_0=e\). The projection to \(BA\) has the zero section. On rational points its pullback to \(E\Q\) is the product with \(K(\Q^2,2)\). Indeed write \(a_i=b_i-b_{i-1}\) and use the coordinates \((x-b_0y,y)\). This also trivializes the pullback over every simplex, so the projection on points is a Kan fibration. Thus \(\pi_1=\Q\), \(\pi_2=\Q^2\), and transport around \(a\) acts by the displayed shear, as one sees from \(d_0\). All higher groups vanish.

In Proposition~\ref{prop:vi4-sch-char-zero} the first stage on points has type \(K(V_1,1)\). At the second stage the fiber accounts for all of \(\pi_2\), and its monodromy factors through the fundamental group of \(K(V_2,3)\), which is trivial. Subsequent stages preserve \(\pi_1\) and \(\pi_2\) with their action, by the homotopy sequence. The limit has the same property since the simplices through dimension three stabilize. Thus \(X\) cannot even have the homotopy type on points prescribed by such a tower.

Nevertheless both comparisons hold for \(X\). Factor its projection as
\[
 X\xrightarrow{\ (a,x,y)\mapsto(a,y)\ } BA\times K\longrightarrow BA .
\]
Each arrow is a torsor under \(K\). For the first arrow add to \(x\), since the shear fixes the first axis. Subtraction of the two \(x\)'s over the same \((a,y)\) gives the simplicial difference map. Setting \(x=0\) gives pointed polynomial sections degree by degree. The second arrow is a product projection. Starting with \(BA=K(A,1)\), apply the \v Cech nerve argument twice with the same fiber \(K\). The argument uses precisely these differences and degreewise sections. The two comparisons thus survive this action, although one step in degree two would miss it.

In this example the action is nilpotent. The first axis and the quotient by that axis are trivial modules for \(\pi_1\). This is the filtration behind the principal refinement. Compare Iriye and Kishimoto \cite[Definition~1.1 and proof of Theorem~2.5]{IriyeKishimoto2014}. For nilpotent spaces under their finite type hypotheses they use principal refinements with targets that are products of Eilenberg--Mac~Lane spaces. A topological refinement alone supplies no polynomial coordinates or sections.

There is also a way to see the action before choosing the refinement. In the rational model of G\'omez-Tato, Halperin and Tanr\'e \cite[Proposition~5.9 and Theorem~6.5(i),(ii)]{GomezTatoHalperinTanre2000} the base retains the fundamental group and the model of the universal cover recovers the higher rational homotopy groups with their action. Here the cover \(K(\Q^2,2)\) has finite rational type by the fiber calculation above. On \(H^2\) of the cover, pullback by the transport around \(a\) sends the first coordinate form to the first plus \(a\) times the second, and fixes the second. Forgetting the action would make this calculation indistinguishable from that of the cover of the product.

\emph{Which classes descend?}
On the total space just one of these two classes survives. Eilenberg and Mac~Lane, following their announcement \cite{EilenbergMacLane1943}, identify the classes annihilating the spherical cycles in degree two with those from the fundamental group \cite[Theorem~II, \S10, (10.10)]{EilenbergMacLane1945}. Their subsequent formula \cite[Theorem~2 and \S4]{EilenbergMacLane1946} takes account of the action on \(\pi_2\) and the first Postnikov invariant. Here the section makes that invariant zero. Compare Thomas \cite[Theorem~5.4, Corollary~5.5 and Example~5.7]{Thomas2010Second} for simplicial groups and crossed modules. The contribution from \(H^2(B\Q,\Q)\) is zero by the calculation with lattices. The invariant forms on the fiber are precisely the multiples of \(y\).

Here is the calculation on the simplices themselves. A rational \(2\)-cochain on the points is a function \(F_{a,b}(u)\), where \(a,b\in\Q\) and \(u\in\Q^2\). For a cocycle subtract the pullback of its restriction to the zero section. This changes it by a coboundary and gives \(F_{a,b}(0)=0\). The four faces of a \(3\)-simplex of \(K(\Q^2,2)\) are arbitrary vectors subject to \(u_0-u_1+u_2-u_3=0\), by the description by normalized \(2\)-cocycles on a simplex. Writing \(s_a(x,y)=(x+ay,y)\), we obtain
\[
 F_{b,c}(s_a u_0)-F_{a+b,c}(u_1)+F_{a,b+c}(u_2)-F_{a,b}(u_3)=0 .
\]
First put \(u_0=u_1=0\), then \(u_0=u_3=0\). The first substitution removes dependence on the second index, the second removes dependence on the first. Call the resulting function \(f\). Taking \(u_0=u_1\) and \(u_2=u_3=0\) gives \(f s_a=f\). Taking \(u_3=0\) gives additivity, hence rational linearity. Thus \(f\) is a multiple of \(y\). Conversely \(y\) satisfies the equation. No nonzero multiple is a coboundary, since all \(1\)-cochains are pulled back from the base. This representative is already polynomial. The direct product with the same fiber would have both classes.

For background on ordinary chains and Eilenberg--Mac~Lane spaces see \cite[pp.~51--64]{FelixHalperinThomas2001}, and on rational towers \cite[Chapter~VIII]{Baues1989} and \cite[pp.~69--81]{GriffithsMorgan2013}. The issue here is whether the passage from the polynomial ring to its completion or to all functions on points changes cohomology.

The pullback diagrams themselves also occur in another setting. Hess, Lavenir and Maggs \cite[Theorem~4.12 and Corollary~5.1]{HessLavenirMaggs2025} realize the skeletal filtration of a persistent minimal model. For a finite diagram of simply connected spaces of finite rational type indexed by a chain with arrows reversed, their rational tower uses products of path fibrations indexed by the interval summands. At one index these are the usual principal steps. The section and nontrivial transport above concern a single space with fundamental group \(\Q\), outside that simply connected case.

\begin{example}\label{ex:vi4-sch-no-tower}
The proposition is false without the hypothesis that \(X_*\) is the limit of such a tower.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(k\) be a field of characteristic zero, and let \(X_*\) be the classifying complex of the affine line with the multiplication as a monoid, pointed by~\(1\). Then \(L(X_*)\) has the homology of a point, but \(H_1(L_{\mathrm{pt}}(X_*))\simeq k\).
\item Let \(k=\Q\), and let \(X_*\) be the classifying complex of the affine space of dimension~\(3\) with the law
\[
  (a,x,y)(a',x',y')=(aa',\,x+ax',\,y'+a'y)
\]
and the unit \((1,0,0)\). Then the dimension of \(H_3(\Q[X_*(\Q)])\) is countable and infinite. The vector space \(H_3(L(X_*))\) is the dual of a vector space, so that its dimension is finite or uncountable. So the map \eqref{eq:vi4-sch-kpoints} is not a quasi-isomorphism.
\end{enumerate}
\end{example}

\begin{proof}
(a) The complex \(\mathcal O(X_*)\) is the cobar complex of the coalgebra \(k[x]\) with \(\Delta(x)=x\otimes x\). This coalgebra is the direct sum of the coalgebras \(kx^i\), and the cohomology is \(k\) in degree~\(0\). So \(L(X_*)\), its dual, has the homology of a point. The elements of \(L_{\mathrm{pt}}(X_1)\) are the linear forms on \(k[x]\) that vanish on a power of \(x-1\), and such a form \(\delta\) is determined by the polynomial \(t\mapsto\delta(x^t)\). In this way \(L_{\mathrm{pt}}(X_1)\) becomes the polynomial ring \(k[t]\), and \(L_{\mathrm{pt}}(X_*)\) is its bar complex for the augmentation \(f\mapsto f(0)\). So \(H_1(L_{\mathrm{pt}}(X_*))=(t)/(t^2)\).

(b) The idea is that the characters of the group \(\Q^*\) that are not polynomials enter into the cohomology of the monoid of rational points. Let \(\lambda\colon\Q^*\to\Q\) be a homomorphism to the additive group, and put \(\theta(a)=a\lambda(a)\) for \(a\ne0\) and \(\theta(0)=0\). Then \(\theta(ab)=a\theta(b)+b\theta(a)\) for all rational numbers \(a\) and~\(b\), and it follows that the function
\[
  f_\lambda(g_1,g_2,g_3)=y_1\,\theta(a_2)\,x_3,\qquad g_i=(a_i,x_i,y_i),
\]
is a cocycle of the monoid. We evaluate it on a cycle. Put \(A_p=(p,0,0)\) for a prime number~\(p\), \(X_t=(1,t,0)\), and \(Y_s=(1,0,s)\). Then
\[
  A_pX_t=X_{pt}A_p,\qquad Y_sA_p=A_pY_{ps},\qquad X_tY_s=Y_sX_t .
\]
The chain
\[
  S_p=[Y_1|A_p|X_1]-[A_p|Y_p|X_1]-[Y_1|X_p|A_p]+[A_p|X_1|Y_p]+[X_p|Y_1|A_p]-[X_p|A_p|Y_p]
\]
has the boundary \(T(X_1,Y_p)-T(X_p,Y_1)\), where \(T(u,v)=[u|v]-[v|u]\). Both terms are cycles of the group \(\Q^2\) of the elements \((1,x,y)\), and they represent the same class \(p\,(e_1\wedge e_2)\) in \(H_2(\Q^2,\Q)=\Lambda^2(\Q^2)\). So their difference is the boundary of a chain \(D_p\) of this group. Explicitly put
\[
 A(u,v,w)=[u|v|w]-[u|w|v]+[w|u|v].
\]
For commuting entries the boundary is \(T(v,w)-T(uv,w)+T(u,w)\). Take
\[
 D_p=\sum_{i=1}^{p-1}
  \bigl(A(X_1,X_i,Y_1)+A(Y_1,Y_i,X_1)\bigr).
\]
The two sums telescope and the terms in \(pT(X_1,Y_1)\) cancel. The function \(f_\lambda\) vanishes on \(D_p\), because \(\theta(1)=0\), and on all terms of \(S_p\) except the first one. Hence \(z_p=S_p-D_p\) is a cycle with
\[
  f_\lambda(z_p)=p\,\lambda(p).
\]
The values \(\lambda(p)\) at the prime numbers can be prescribed arbitrarily. So the classes of the cycles \(z_p\) are linearly independent in \(H_3(\Q[X_*(\Q)])\). The dimension of this space is countable, since the monoid is.
\end{proof}

The examples explain why one cannot drop the assumptions on the tower altogether. They leave open the comparison over \(\Q\) under a mere finiteness assumption on the homotopy groups.

\subsection*{The multiplicative monoid}

On scan~21 Grothendieck looks for conditions under which the maps \eqref{eq:vi4-sch-w} are quasi-isomorphisms. The following example leads him to the Kan condition of scan~22. Let \(X_*\) be the classifying complex of the affine line over \(\Z\) with the multiplication as a monoid, pointed by~\(1\). There is no polynomial homomorphism from the multiplication to the addition except zero. On the other hand he says that the homomorphisms from the multiplicative monoid \(\Z\) to the group \(\Z\) correspond to the families \((n_p)\) of integers indexed by the prime numbers.

\begin{correction}\label{corr:vi4-sch-monoid}
The multiplicative monoid \(\Z\) contains the element~\(0\). So its only homomorphism to a group is the trivial one. In this example the first map in \eqref{eq:vi4-sch-w} is a quasi-isomorphism: the simplicial set \(X_*(\Z)\) is contractible, and \(L(X_*)\) has the homology of a point. The second map is not a quasi-isomorphism, since \(H_1(L_{\mathrm{pt}}(X_*))\simeq\Q\).
\end{correction}

\begin{proof}
The formula with prime valuations works on the submonoid \(\Z\setminus\{0\}\). A homomorphism to \((\Z,+)\) kills \(-1\), and unique factorization gives \(a\mapsto\sum_p v_p(|a|)n_p\) with arbitrary \(n_p\). On the full monoid \(h(0)=h(0a)=h(0)+h(a)\) forces \(h(a)=0\). GPT-6 Astra observed the effect of zero on p.~462 of cote~134-7.

The absorbing element defines a natural transformation from the identity of the one-object category to the constant functor with value its object and all arrows sent to \(1\). Hence its nerve \(X_*(\Z)\) is contractible. The same argument works on polynomial cochains. In positive degrees put
\[
 (sF)(x_1,\ldots,x_{m-1})=F(0,x_1,\ldots,x_{m-1}).
\]
In the bar coboundary the first face drops the initial zero and gives \(F\). The next face multiplies \(0\) by \(x_1\) and gives the negative of the first term of \(dsF\). All remaining faces cancel in pairs, so \(sd+ds=1\) in positive degrees. Dualizing this contraction gives the assertion for \(L(X_*)\). The map from chains on points induces the identity on the common \(\Z\) in degree zero.

The group \(L_{\mathrm{pt}}(X_1)\) has a basis \((\delta_j)\) that is dual to the elements \((x-1)^j\), and \(\delta_j(x^t)=\binom tj\) for \(t\ge0\). These values determine a polynomial in \(t\) uniquely. The multiplication of the affine line induces the product with \((\delta\delta')(x^t)=\delta(x^t)\delta'(x^t)\). So \(L_{\mathrm{pt}}(X_1)\) is the ring \(\operatorname{Int}(\Z)\) of the polynomials with rational coefficients and integral values on~\(\Z\), and \(L_{\mathrm{pt}}(X_*)\) is its bar complex for the augmentation \(f\mapsto f(0)\). So \(H_1(L_{\mathrm{pt}}(X_*))=\mathfrak m/\mathfrak m^2\), where \(\mathfrak m\) is the ideal of the functions that vanish at~\(0\). Indeed, in the reduced bar complex the differential on \(\mathfrak m\) is zero and the preceding image consists of sums of products of two elements of \(\mathfrak m\). By Proposition~\ref{prop:vi4-sch-binomial-rings}(b) this group is isomorphic to~\(\Q\).
\end{proof}
\section{Homotopy groups and tangent spaces}\label{sec:vi4-sch-lie}

In the list of thesis problems dated 1964, Grothendieck asks for a theory of the homotopy type of a topos in which the homotopy groups would have infinitesimal parts \cite[scan~3, no.~15]{GrothCote66}. A marginal note mentions Artin and Mazur and work in progress by Quillen. The list specifies no construction of these parts. In \S118 of \emph{Pursuing Stacks} there is a precise question about tangent spaces. Let \(X_*\) be a pointed simplicial unipotent bundle with smooth components and \(X_0=X_1=e\). Write \(\operatorname{Lie}(X_*)\) for the simplicial module of tangent spaces at the base point. On scan~55, (9)--(10), he proposes
\begin{equation}\label{eq:vi4-sch-lie}
  \pi_i(X_*(k))\simeq\pi_i(\operatorname{Lie}(X_*)).
\end{equation}
The left side uses ordinary points. The assertion concerns the groups in each degree. It would take further information, in particular the Postnikov invariants, to recover the homotopy type. For a complex of projective modules the comparison is tautological. On scan~56 he suggests reducing to such pieces by a Postnikov tower, leaves naturality aside and asks whether one needs a Kan condition. He also considers taking the groups on the right as the definition of the schematic invariants, with weak equivalences defined by quasi-isomorphisms of tangent complexes. That proposal makes sense quite apart from the comparison with ordinary points.

We use the group \(E\) of Example~\ref{ex:vi4-sch-e}. The polynomial \(\chi(a,b)=2b-a^2\) is a homomorphism \(E\to\mathbb G_{\mathrm a}\). For \(n\ge1\) let \(P_*\to K(\mathbb G_{\mathrm a},n)\) be the path fibration. We can take for \(P_*\) the simplicial object corresponding under Dold--Kan to the identity of \(\mathbb G_{\mathrm a}\) in degrees \(n,n-1\), mapping to the term in degree \(n\). It is a surjective homomorphism of simplicial vector bundles, \(P_*\) is contractible, and the kernel is \(K(\mathbb G_{\mathrm a},n-1)\). Let
\[
  F_*=K(E,n)\times_{K(\mathbb G_{\mathrm a},n)}P_*
\]
be the homotopy fiber of the morphism \(K(E,n)\to K(\mathbb G_{\mathrm a},n)\) defined by~\(\chi\). It is a simplicial commutative group scheme. As a scheme \(F_m\) is the product of \(K(E,n)_m\) and \(K(\mathbb G_{\mathrm a},n-1)_m\), so it is an affine space, and \(F_m=e\) for \(m<n-1\).

\begin{theorem}\label{thm:vi4-sch-lie}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(k=\Z\) and \(n\ge3\). Then \(F_*(\Z)\) has the homotopy type of \(K(\Z,n)\), but \(\pi_{n-1}(\operatorname{Lie}(F_*))=\Z/2\). So \eqref{eq:vi4-sch-lie} is false.
\item Let \(k\) be an imperfect field of characteristic two. For every \(n\ge1\) (take \(n\ge3\) to have \(F_0=F_1=e\)) we have \(\pi_{n-1}(F_*(k))=k/k^2\) is not zero, although the homotopy sheaf of \(F_*\) in degree \(n-1\) is zero.
\item Let \(k\ne0\) be any ring and \(n\ge2\). There is a simplicial unipotent bundle \(X_*\) over \(k\) with \(X_m=e\) for \(m<n\) such that \(X_*(k)\) is contractible and \(\pi_n(\operatorname{Lie}(X_*))=k\).
\item Let \(k\) be a field of characteristic zero, \(G_*\) a simplicial unipotent algebraic group over \(k\) and \(X_*=\overline W(G_*)\) its classifying complex. Then the exponential map induces isomorphisms \eqref{eq:vi4-sch-lie} for all \(i\ge2\), natural in \(G_*\).
\end{enumerate}
\end{theorem}

\sourcecredit{The arguments of this theorem and Proposition~\ref{prop:vi4-sch-notions} are due to Claude Opus~5.6 (max). For the exponential map used in~(d) see Milne \cite[Proposition~14.32]{MilneAG2017}. The comparison there also applies when \(G_0\ne e\), in the indicated degrees.}

\begin{proof}
(a) The homomorphism \(\chi\colon E(\Z)\to\Z\) is surjective because \(\chi(1,0)=-1\), and its kernel consists of the pairs \((2c,2c^2)\) with \(c\in\Z\). So \(F_*(\Z)\), the homotopy fiber of \(K(E(\Z),n)\to K(\Z,n)\), is a \(K(\Z,n)\). The derivative of \(\chi\) at the origin is the map \((0,2)\colon\Z^2\to\Z\). So \(\operatorname{Lie}(F_*)\) is the homotopy fiber of the map \(K(\Z^2,n)\to K(\Z,n)\) defined by \((0,2)\), and it has the homotopy groups \(\Z\) and \(\Z/2\) in the degrees \(n\) and \(n-1\).

(b) Over \(k\) we have \(\chi(a,b)=a^2\). So the image of \(E(k)\) in \(k\) is \(k^2\), and \(\pi_{n-1}(F_*(k))=k/k^2\). The homotopy sheaf in degree \(n-1\) is the cokernel of \(\chi\colon E\to\mathbb G_{\mathrm a}\) as a morphism of sheaves. It vanishes even for the fppf topology. Indeed \(k[a,b]\) is free over \(k[u]\) via \(u\mapsto a^2\), with basis \(b^j,ab^j\) for \(j\ge0\), and the algebra is of finite presentation.

(c) Give the affine line \(M\) the commutative monoid law of multiplication, with base point \(1\). For a finite pointed set \(S\) put \(M\otimes S=\prod_{s\ne *}M\). A pointed map multiplies the labels over each nonbase point of the target, with empty product \(1\). Apply this degree by degree to \(S=\Delta^n/\partial\Delta^n\) to obtain \(X_*\). There are no nonbase simplices below degree \(n\). At the unit, multiplication has derivative addition. Hence the tangent object is the reduced free simplicial \(k\)-module on \(S\), with normalized complex \(k\) in degree \(n\) alone.

Here is why the points are contractible. Write \(A=M(k)\) with the discrete topology. For any pointed simplicial set \(T\) finite in each degree, a point of \(|A\otimes T|\) can be represented by finitely many points of \(|T|\) with labels in \(A\). One may permute them, omit entries with label \(1\) or at the base point, and multiply labels at coincident points. In each simplicial degree these relations on the disjoint union of \(A^r\times T^r\) for \(r\ge0\) present exactly \(A\otimes T\), by collecting the labels. They use just the diagonals, base point, projections, permutations and multiplication. Realization preserves this quotient and finite products in compactly generated spaces \cite[I, Proposition~2.4]{GoerssJardine1999}. Thus a pointed homeomorphism of the realizations induces a homeomorphism of the labelled spaces.

We may therefore use the smash of \(n\) copies of \(\Delta^1/\partial\Delta^1\), whose realization is again the pointed \(n\)-sphere. For one circle, in dimension \(r\) the \(r\) cuts give \(A^r\), with the faces and degeneracies of the ordinary bar construction. The absorbing element \(0\) gives a natural transformation from the identity of the one-object category to its constant functor, contracting this bar construction. For the smash, allow a separate simplicial degree in each factor and take the diagonal. With the last \(n-1\) degrees fixed the first direction is a finite product of these contractible bar constructions. The pointwise weak equivalence to a point induces a weak equivalence on diagonals \cite[IV, Proposition~1.7]{GoerssJardine1999}, by first taking the diagonal in the last \(n-1\) directions. The realization is a contractible CW complex.

There is a specific horn which has no filler. The surjections \([n+1]\to[n]\) give labels \(x_0,\ldots,x_n\), where \(x_i\) corresponds to repeating \(i\). Deleting the zeroth or first vertex gives respectively \(x_0\) and \(x_0x_1\). On the horn missing face \(n+1\) prescribe \(0\) for face \(0\) and \(1\) for all its other faces. All intersections lie in \(X_{n-1}=e\), but \(x_0=0\) precludes \(x_0x_1=1\). For the one-circle case see scan~21 and Correction~\ref{corr:vi4-sch-monoid}. The prime exponents used there are defined on the nonzero integers. It is the presence of zero in the full monoid that gives the contraction.

(d) In characteristic zero the exponential map \(\operatorname{Lie}(G)\to G\) of a unipotent group is an isomorphism of pointed varieties, natural in~\(G\) \cite[Proposition~14.32]{MilneAG2017}. This use of the exponential requires no compatibility with multiplication. So we obtain an isomorphism of simplicial sets \(\operatorname{Lie}(G_*)\to G_*(k)\), which sends \(0\) to \(1\). It induces isomorphisms of the homotopy groups in degrees \(\ge1\). We have \(\pi_{i+1}(\overline W(G_*)(k))=\pi_i(G_*(k))\). The components of \(\overline W(G_*)\) are products of components of \(G_*\), its operators are composed from those of \(G_*\) and from multiplications, and the derivative of the multiplication at the unit element is the
addition. So \(\operatorname{Lie}(\overline W(G_*))=\overline W(\operatorname{Lie}(G_*))\), and \(\pi_{i+1}(\operatorname{Lie}(\overline W(G_*)))=\pi_i(\operatorname{Lie}(G_*))\).
\end{proof}

\phantomsection\label{vi4-lie-horns}\paragraph{The horn projections.}
In (a) and (b) we can meet the precise request of scan~22. Here and below we use the Dold--Kan decomposition and the Kan property of simplicial groups \cite[Tags 019G and 08NZ]{StacksProject}. For a simplicial abelian group \(A_*\), write \(D_m\) for the sum of the degenerate subgroups, \(N_m=\bigcap_{i>0}\ker d_i\) with differential \(d_0\), and \(K_j=\bigcap_{i\ne j}\ker d_i\) in degree \(m>0\). Our convention for normalization exchanges the two ends of the simplex in the convention with last face differential. The quotient by \(D_m\) identifies with \(N_m=K_0\). For \(0\le j<m\) the mutually inverse maps
\[
 K_j\longrightarrow K_{j+1},\quad x\longmapsto x-s_jd_jx,
 \qquad
 K_{j+1}\longrightarrow K_j,\quad y\longmapsto y-s_jd_{j+1}y
\]
induce the identity modulo \(D_m\). Indeed \(d_js_j=d_{j+1}s_j=1\), and the other faces of the correction vanish by the face identities. Thus \(A_m=D_m\oplus K_j\) for every \(j\). Since every horn has a filler and the kernel of restriction to the \(j\)-th horn is \(K_j\), restriction identifies \(D_m\) with the group of such horns.

Apply this argument functorially to points over every algebra. The factors of \(D_m\) are the normalized terms indexed by proper order-preserving surjections from \([m]\). For \(F_*\) the normalized complex is \(E\xrightarrow{\chi}\mathbb G_{\mathrm a}\) in degrees \(n,n-1\), by the pullback description. Every factor is an affine space. These functorial isomorphisms therefore exhibit the horn maps as product projections of schemes. In the same decomposition taking points or tangent spaces replaces each term and each arrow by its points or its differential. This follows from the finite products and from the derivative of addition at the identity. No exactness of the tangent functor is necessary. For the identification of homotopy groups with normalized homology see \cite[III, Corollary~2.7]{GoerssJardine1999}.
\phantomsection\label{vi4-lie-fields}\paragraph{Finite fields.}
Claude Opus~5.6 (max) gives the following example over \(\F_p\). It works over any finite field \(k\) of order \(q\), with \(x^q-x\) in place of \(x^p-x\). For \(n\ge3\) form \(F'_*\) by pulling back the same path fibration along the endomorphism of \(K(\mathbb G_{\mathrm a},n)\) induced by \(x\mapsto x^q-x\). The horn argument applies unchanged. On \(k\)-points the differential of the normalized complex is zero. Thus both \(\pi_n\) and \(\pi_{n-1}\) are the additive group of \(k\). The derivative of the polynomial is \(-1\), so the tangent complex is acyclic.

\paragraph{Sections and homotopy sheaves.}
On scan~96, (5), Grothendieck asks whether taking homotopy groups commutes with taking sections, and expects this for unipotent bundles with \(X_0=X_1=e\). Part~(b) gives the obstruction explicitly. The sheaf \(\underline\pi_n(F_*)=\ker\chi\) maps onto \(\alpha_2\) by the first coordinate, with kernel \(\mathbb G_{\mathrm a}\). The sequence
\[
  0\longrightarrow\alpha_2\longrightarrow\mathbb G_{\mathrm a}
    \xrightarrow{x\mapsto x^2}\mathbb G_{\mathrm a}\longrightarrow0
\]
is exact for the faithfully flat topology. Additive torsors over an affine scheme are trivial, since the additive descent complex of a faithfully flat cover becomes split after the same flat base change and exactness descends. Hence \(H^1(k,\alpha_2)=k/k^2\). The same argument for \(0\to\ker\chi\to E\to\mathbb G_{\mathrm a}\to0\) gives \(H^1(k,\ker\chi)=k/k^2\), since \(E\) itself is an extension of two additive groups. This accounts for precisely the group in degree \(n-1\) on points. The suggestion on scan~97 about vanishing of higher cohomology involves a further comparison with derived sections. See the discussion following Proposition~\ref{prop:vi4-sch-whitehead}.

\phantomsection\label{vi4-lie-two}
\paragraph{Two computations with truncated units.}
The two examples of GPT-6 Astra \cite[Propositions~8.66 and~8.67]{Astra66Homotopy} use the group \(E\) of scan~60 in different ways. They explain both the difficulty with successive abelian pieces and the role of integer-valued polynomials.

First take \(X_*=K(E,2)\) over \(\F_2\). To see the model explicitly, label the triangles of the ordered \(m\)-simplex by elements \(u_{ijk}\) of \(E\), with zero on repeated indices. Require the alternating sum on each tetrahedron to vanish. The labels \(u_{0ij}\), \(0<i<j\le m\), are free, since
\[
 u_{ijk}=u_{0jk}-u_{0ik}+u_{0ij}\qquad(0<i<j<k)
\]
then makes every alternating sum vanish. Pullback of labels gives the simplicial operators. These are polynomial in the group coordinates, and \(X_m=E^{\binom m2}\). For \(m>2\) each free triangle misses some positive vertex. Thus vanishing of the positive faces forces all labels to vanish. The normalized complex consists of \(E\) in degree two alone. The same calculation with tangent vectors uses ordinary addition in \(\F_2^2\).

Now \(1+t\) has square \(1+t^2\) and fourth power \(1\) modulo \(t^3\). Consequently
\[
 \pi_2(X_*(\F_2))\simeq\Z/4,\qquad
 \pi_2(\operatorname{Lie}(X_*))\simeq(\Z/2)^2 .
\]
The projection to the first coordinate gives a fibration on points with base and fiber both \(K(\F_2,2)\), since the map of simplicial groups is surjective in each degree. On the two pieces separately the tangent comparison holds. On their extension it would have to identify the cyclic group with the split extension. A reduction using successive abelian pieces therefore needs control of the extensions, even before naturality is considered. Also \(\underline\pi_2(X_*)=E\) admits no \(\mathcal O\)-module structure, already by evaluation on \(\F_2\).

For the second computation put \(\delta(t)=(2t,2t^2)\) over \(\Z\). This is a homomorphism by \eqref{eq:vi4-sch-e}, and \(\chi\delta=0\). Use Dold--Kan on \(\mathbb G_{\mathrm a}\xrightarrow{\delta}E\) in degrees \(3,2\). The resulting \(Y_*\) has terms
\[
  Y_m=E^{\binom m2}\times\mathbb G_{\mathrm a}^{\binom m3}.
\]
Both \(X_*\) and \(Y_*\) have trivial terms in degrees zero and one and the product horn projections proved above. On integral points use the coordinates
\(\theta(a,b)=(a,b-\binom a2)\) of Example~\ref{ex:vi4-sch-e}. The polynomial \(\binom a2\) takes integer values but does not belong to \(\Z[a]\). In particular \(\theta\) is not a change of scheme coordinates over \(\Z\). In these coordinates the two arrows on points are
\[
 \Z\xrightarrow{t\mapsto(2t,t)}\Z^2
       \xrightarrow{(u,v)\mapsto-u+2v}\Z .
\]
The vectors \((2,1),(-1,0)\) form a basis, with images \(0,1\) under the second arrow. In tangent coordinates the arrows are
\[
 \Z\xrightarrow{t\mapsto(2t,0)}\Z^2
       \xrightarrow{(u,v)\mapsto 2v}\Z .
\]
The first arrow alone gives
\[
 \pi_2(Y_*(\Z))\simeq\Z,\qquad
 \pi_2(\operatorname{Lie}(Y_*))\simeq\Z\oplus\Z/2.
\]
The second arrow explains the cokernel in Theorem~\ref{thm:vi4-sch-lie}(a). Taken together the arrows are exact in the middle on points, whereas the tangent image has index two in the tangent kernel. This is the map into the fiber in the next proposition.

\subsection*{Three notions of equivalence}

On scan~77 he lists three possible definitions of the weak equivalences between simplicial unipotent bundles, by means of the linearization, by means of \(\operatorname{Lie}\) and by means of the points with values in~\(k\), and says that it is not clear whether they are equivalent. They are not, and one has to distinguish between \(L\) and \(L_{\mathrm{pt}}\) as well.

\begin{proposition}\label{prop:vi4-sch-notions}
Let \(n\ge1\). For the conditions \(X_0=X_1=e\) take \(n\ge3\) in~\textup{(a)} and \(n\ge2\) in~\textup{(b)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(k=\Z\). The homomorphism \(\delta\colon c\mapsto(2c,2c^2)\) defines a morphism \(f\colon K(\mathbb G_{\mathrm a},n)\to F_*\). It is a weak equivalence on integral points, but neither \(\operatorname{Lie}(f)\) nor \(L_{\mathrm{pt}}(f)\) is a quasi-isomorphism.
\item Let \(k=\F_p\). The homomorphism \(x\mapsto x^p-x\) defines a morphism \(g\colon K(\mathbb G_{\mathrm a},n)\to K(\mathbb G_{\mathrm a},n)\). The maps \(\operatorname{Lie}(g)\) and \(L_{\mathrm{pt}}(g)\) are isomorphisms, but \(g\) is constant on points with values in \(\F_p\), and it does not induce an isomorphism in cohomology with coefficients in \(\mathcal O\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The image of \(c\mapsto(2c,2c^2)\) is contained in the kernel of \(\chi\), and on integral points it is a bijection onto this kernel. By the preceding proof \(f\) is a weak equivalence on integral points. Equivalently, on normalized complexes it identifies the source with the kernel in degree \(n\). As \(\pi_{n-1}(\operatorname{Lie}(F_*))\ne0\), \(\operatorname{Lie}(f)\) is not a quasi-isomorphism. Suppose that \(L_{\mathrm{pt}}(f)\) is one. The cone would be an acyclic complex of free abelian groups and hence split exact, since its cycles are free. It would remain acyclic modulo~\(2\). But over \(\F_2\) the morphism \(f\) is constant, and \(H_n(L_{\mathrm{pt}}(K(\mathbb G_{\mathrm a},n))\otimes\F_2)\ne0\). Indeed, divided powers on finite free modules commute with this base change by the monomial basis. The summand of weight one of the source is \(K(\F_2,n)\) because its simplicial operators are linear. The constant map factors through the complex of a point and induces zero in positive degrees.

(b) The derivative of \(x^p-x\) is \(-1\). For free modules \(M\) of finite type \(L_{\mathrm{pt}}(W(M))=\Gamma(M)\) is the continuous dual of the completion of \(\operatorname{Sym}(M^\vee)\) at the origin, on which \(g\) induces an automorphism. In each coordinate the formal inverse is \(-\sum_{r\ge0}x^{p^r}\), by telescoping. In degree \(n\) the cohomology of \(K(\mathbb G_{\mathrm a},n)\) with coefficients in \(\mathcal O\) is the group of additive polynomials, with the basis \(x^{p^r}\), \(r\ge0\). Indeed a normalized \(n\)-cochain is a polynomial vanishing at zero and there are no normalized cochains in degree \(n-1\) with nonzero coboundary. The cocycle condition on the faces \(x_{i-1}+x_i\) of the proof of Theorem~\ref{thm:vi4-sch-linearization} is additivity, by setting all but two adjacent variables to zero and conversely by cancellation. In \(\F_p[T]\) the factorization \((1+T)^m=\prod_j(1+T^{p^j})^{m_j}\), with \(m_j\) the base-\(p\) digits, shows that a positive exponent has no nonzero intermediate binomial coefficient precisely for a power of \(p\). The map induced by \(g\) sends \(x^{p^r}\) to \(x^{p^{r+1}}-x^{p^r}\). Every element of the image vanishes at \(1\), whereas \(x\) does not.
\end{proof}

\section{Extension of the ring, and two towers}\label{sec:vi4-sch-towers}

In the night from the 26th to the 27th of August Grothendieck notes that an extension \(k\to k'\) of the ground ring should be compatible with the homotopy groups of a schematic homotopy type, one by one: \(\pi_i(X_*)\otimes_kk'\simeq\pi_i(X_*\otimes_kk')\) (scan~24). The next morning he withdraws this (scans~25 and~26). The formula holds for the homology \(L_{\mathrm{pt}}(X_*)\) as a whole, if one takes the derived tensor product. For the homotopy groups it needs flatness, and the Postnikov tower of \(X_*\) does not become the Postnikov tower of \(X_*\otimes_kk'\). He regards this lack of geometric invariance as a serious drawback of the Postnikov tower. The following proposition says what is true.

\begin{proposition}\label{prop:vi4-sch-extension}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M_*\) be a simplicial \(k\)-module with projective components, and let \(X_*=W(M_*)\). There is a spectral sequence
\[
  \operatorname{Tor}^k_a\bigl(\pi_b(X_*),k'\bigr)\Longrightarrow\pi_{a+b}(X_*\otimes_kk').
\]
If \(k'\) is flat over \(k\), or if the modules \(\pi_j(X_*)\) are flat for all \(j<i\), then \(\pi_i(X_*)\otimes_kk'\to\pi_i(X_*\otimes_kk')\) is bijective.
\item Let \(k=\Z\), let \(p\) be a prime number and \(n\ge1\), and let the normalized complex of \(M_*\) be \(\Z\xrightarrow{\,p\,}\Z\) in the degrees \(n+1\) and~\(n\). Then \(\pi_n(X_*)=\Z/p\), and all other homotopy groups of \(X_*\) are zero. But \(X_*\otimes\F_p\) has the homotopy groups \(\F_p\) in the degrees \(n\) and \(n+1\).
\item Let \(X_*\) be any pointed simplicial sheaf on the affine schemes over~\(k\). The homotopy sheaves of its restriction to the schemes over \(k'\) are the restrictions of the homotopy sheaves of~\(X_*\). In the example of~\textup{(b)} the homotopy sheaf of degree \(n+1\) is \(k'\mapsto\{x\in k'\mid px=0\}\). It is the group scheme \(V(\Z/p)\) in the notation of Section~\textup{\ref{sec:vi4-sch-stacks}}, and it has no section over \(\Z\) except zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The normalized complex of \(M_*\) consists of projective modules, and \(\pi_i(X_*\otimes_kk')\) is the homology of its tensor product with~\(k'\). This gives the spectral sequence. If \(\pi_j(X_*)\) is flat for \(j<i\), or if \(k'\) is flat, then all terms with \(a>0\) and \(b<i\) vanish. So the only term of total degree \(i\) is \(\pi_i(X_*)\otimes_kk'\), and no differential reaches it.

(b) The multiplication by \(p\) is injective on \(\Z\) and zero on~\(\F_p\).

(c) A homotopy sheaf is the sheaf associated to \(k'\mapsto\pi_i(X_*(k'))\), and this construction uses only the category of the algebras over the given ring. In the example \(X_*(k')\) has the normalized complex \(k'\xrightarrow{\,p\,}k'\), and the elements annihilated by \(p\) form a sheaf, represented by \(\Spec(\Z[x]/(px))\).
\end{proof}

Thus restriction to \(k'\)-algebras preserves the Postnikov tower of sheaves. The two sheaves in~\textup{(b)} give different reasons for keeping the sheaves. The upper one is represented by a group scheme but cannot be \(W(M)\). Its value on \(\Z\) would give \(M=0\). The lower one is \(W(\Z/p)\) and need not be representable. Compare To\"en's example over the \(p\)-adic integers with \(n=1\), recorded by Mondal and Reinecke \cite[v3, Example~5.4.1]{MondalReinecke2025}.

Here is the obstruction over either ground ring \(R=\Z\) or \(R=\Z_p\). Form the pullback of two copies of \(R\to\F_p\),
\[
 D=R\times_{\F_p}R,\qquad
 (0,p)\in D.
\]
In the \(R\)-basis \(1=(1,1)\), \(t=(0,p)\), the relation is \(t^2=pt\). Thus \(D/pD=\F_p[t]/(t^2)\). The indicated pair is zero in both copies of \(R/pR\), but nonzero in \(D/pD\). Indeed, division by \(p\) would require the pair \((0,1)\) to belong to \(D\). A map from \(\Spec D\) to a scheme is determined by the two restrictions to \(\Spec R\). The closed pieces cover since the two projection kernels have zero product. On opens where the maps land in a common affine their equality follows from the zero intersection of the two kernels, also after localization. Thus \(A\mapsto A/pA\) is not represented by a scheme. In particular representability of the homotopy sheaves over a field cannot be imposed on the general change of rings in~\textup{(c)}. We shall use the same square to test the affineness of a truncation in Section~\ref{sec:vi4-sch-stacks}.

The \emph{restriction} of the ground ring from \(k\) to \(k_0\), of scan~24, is what is now called Weil restriction: to \(X_*\) one associates the functor \(k_0'\mapsto X_*(k\otimes_{k_0}k_0')\). It sends \(W(M)\) to \(W(M)\), where \(M\) is considered as a module over~\(k_0\). (If \(M\) is projective over \(k\), one needs that \(k\) is projective over \(k_0\) in order to stay among the bundles that he admits.) The simplicial set of sections does not change. So the restriction respects the homotopy groups of the sections, as he says. It does not respect homology, as his example on scan~16 shows: for a free \(\Z\)-module \(M\) of rank \(d\) the group \(H_d(K(M,1),\Z)=\Lambda^dM\) is~\(\Z\). If \(M\) is a module over \(k=\Z[T]/(T^2+1)\), this group is not one, because there is no homomorphism from \(k\) to~\(\Z\).

\subsection*{The soft tower}

On scans~26 to~28 Grothendieck proposes another tower, which should be geometric. In his description of the connected covers, each step removes the first possible nonzero homotopy group, identified in the simply connected case with the first possible nonzero reduced homology group. He proposes to use the whole linearization at each step. In his notation, let \(X_1\) be the homotopy fiber of \(X\to W(L(X))\), let \(X_2\) be the homotopy fiber of \(X_1\to W(L(X_1))\), and so on. He calls this ``soft'' Postnikov d\'evissage, in contrast to the ``brutal'' one. He expects that it is the key both to the behavior of the homotopy modules under extension of the ring and to the relation between homotopy and homology. For \(X=K(G,1)\), he says on scan~27, it amounts to the filtration of \(G\) by the iterated commutator groups.

First we consider usual homotopy types. For a connected pointed simplicial set \(X\) let \(\widetilde\Z X\) be the reduced free simplicial abelian group on~\(X\). Its homotopy groups are the reduced homology groups of~\(X\). Let \(X_0=X\), and let \(X_{r+1}\) be the homotopy fiber of \(X_r\to\widetilde\Z X_r\). This is the tower for the \emph{derived spectral sequence} of Bousfield and Kan \cite[Remark~1.3 and \S5.1]{BKSequence1972}, with coefficients in \(\Z\). Write \(M(X)=\widetilde\Z X\). The distinction from their principal construction is the order of the operations. With \(D_0\) the identity, they take \(D_{r+1}(X)\) to be the homotopy fiber of \(D_r(X)\to D_r(M(X))\), applying \(D_r\) to the unit \cite[\S\S1.2, 3.1--3.3 and~5.3]{BKSequence1972}. The first fibers agree. At the second step the targets are \(M(D_1(X))\) for the soft tower and \(D_1(M(X))\) for the other.\par For the stable analogue take \(E=H\Z\) and at each step take the fiber of the unit \(Y\to E\wedge Y\) for spectra. This gives an Adams resolution \cite[III, \S15, pp.~318--323]{Adams1974}. Indeed the target is an \(E\)-module and smashing the unit with \(E\) gives a split injection, by multiplication.

\begin{proposition}\label{prop:vi4-sch-soft}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(X\) is simply connected, then \(X_r\) is \((r+1)\)-connected. There is a convergent spectral sequence with the first term \(E^1_{r,i}=\widetilde H_i(X_r)\) for \(r\ge0\) and the limit \(\pi_i(X)\), filtered by the images of the groups \(\pi_i(X_r)\).
\item Let \(X=K(G,1)\). Then \(\pi_1(X_1)\) is a central extension of \([G,G]\) by \(H_2(G,\Z)\), and \(\pi_i(X_1)=H_{i+1}(G,\Z)\) for \(i\ge2\). The image of \(\pi_1(X_r)\) in \(G\) is the \(r\)-th derived group of~\(G\).
\item For \(G=\Z^2\) the space \(X_1\) has the homotopy type of a circle, and \(X_2\) is contractible.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(Y\) be \((m-1)\)-connected with \(m\ge2\), and let \(F\) be the homotopy fiber of \(Y\to\widetilde\Z Y\). By the theorem of Hurewicz \(\pi_m(Y)\to H_m(Y)\) is bijective and \(\pi_{m+1}(Y)\to H_{m+1}(Y)\) is surjective. For the surjection, use a CW model with one vertex and no cells in dimensions \(1,\ldots,m-1\). Relative Hurewicz for the pair with its \(m\)-skeleton identifies the relative groups in degree \(m+1\). A homology class coming from \(Y\) has zero boundary, and so does the relative homotopy class, since Hurewicz in degree \(m\) on the skeleton is injective. Its lift to \(Y\) represents the given class since the skeleton has zero homology in degree \(m+1\). So \(\pi_i(F)=0\) for \(i\le m\). The assertion on \(X_r\) follows by induction. The exact sequences
\[
  \pi_i(X_{r+1})\to\pi_i(X_r)\to\widetilde H_i(X_r)\to\pi_{i-1}(X_{r+1})
\]
form an exact couple if we extend the tower by \(X_r=X\) with identity transitions and \(E^1_{r,i}=0\) for \(r<0\). The first differential, the boundary followed by the Hurewicz map, has bidegree \((1,-1)\). For fixed \(i\) the groups \(\pi_i(X_r)\) vanish for \(r\ge i-1\). Hence the filtration is finite in each degree and the spectral sequence converges.

(b) As \(\pi_i(X)=0\) for \(i\ge2\), the exact sequence of the fibration gives
\(0\to H_2(G,\Z)\to\pi_1(X_1)\to G\to G/[G,G]\) and the isomorphisms for \(i\ge2\). The boundary from \(\pi_2\) of the base has central image. Indeed the based loop space of the base acts by concatenation on the homotopy fiber. Its orbit map at the chosen point induces this boundary. In the product of the loop space and the fiber the fundamental groups of the two factors commute, and the action on the second factor alone is homotopic to the identity. Each fiber is connected, inductively, since abelianization is surjective. For all \(r\) the image of \(\pi_1(X_{r+1})\) in \(\pi_1(X_r)\) is the kernel of \(\pi_1(X_r)\to H_1(X_r)\), that is, the commutator subgroup. So the last assertion follows by induction.

(c) Choose cycles representing the free homology basis of the reduced chains of the torus \(X=K(\Z^2,1)\). They give a quasi-isomorphism from its homology with zero differential. Thus \(\widetilde\Z X\simeq K(\Z^2,1)\times K(\Z,2)\) by Dold--Kan, and the first component of the unit is an equivalence since it induces abelianization. Identify the first factor with \(X\) by this equivalence. If the second component is \(u\), translation by \(-u\) over \(X\) carries the graph to the zero section. The fiber of the resulting inclusion is \(\Omega K(\Z,2)\), a circle up to homotopy. The unit on a circle is an equivalence.
\end{proof}

The torus also separates the two towers of Bousfield and Kan. Here \(\pi_1(X_2)=0\), whereas \(\pi_1(D_2(X))\) contains \(\Z^2\). Indeed \(M(X)\simeq X\times K(\Z,2)\) has zero third and fourth homotopy groups. Consequently
\[
  \pi_2 D_1(M(X))\simeq H_3(M(X),\Z)
  \simeq H_1(X,\Z)\otimes H_2(K(\Z,2),\Z)\simeq\Z^2
\]
by K\"unneth, using \(K(\Z,2)\simeq\mathbf{CP}^{\infty}\). This group injects into \(\pi_1 D_2(X)\) since \(D_1(X)\) is a circle up to homotopy.\par \sourcecredit{Claude Opus~5.6 (Anthropic, effort max) gave the proof of the proposition for the volume. Claude Fable~5.2 (Anthropic, effort max) pointed to Bousfield and Kan and to the distinction on scan~27. Codex (OpenAI GPT-6.3 Astra, Ultra) expanded the proof and compared the two towers on the torus.}

\begin{correction}\label{corr:vi4-sch-soft}
For \(X=K(G,1)\) the derived series on scan~27 describes the \emph{images} in \(G\) by~(b). The fibers themselves retain more information. They use the homology of \(G\) at the first step and the homology of the successive spaces thereafter. Already for \(G=\Z^2\) the first image is trivial but the first fiber is a circle by~(c).
\end{correction}

On scans~27--28 Grothendieck also suggests the lower central series, in view of unipotent groups. For this construction take a reduced model of \(X\) and form Kan's free simplicial loop group \(\mathbf G X\). Put \(\gamma_1=\mathbf G X\) and \(\gamma_{r+1}=[\mathbf G X,\gamma_r]\) degree by degree. By Witt's theorem for free groups, \(\gamma_r/\gamma_{r+1}\) is the homogeneous part of degree \(r\) of the free Lie ring on \(\mathbf G X/\gamma_2\). This simplicial abelianization has \(\pi_i=\widetilde H_{i+1}(X,\Z)\). Thus the first page is computed by applying the Lie functors to a \emph{free simplicial model} of the shifted homology and then taking homotopy groups. It depends only on the homology, since free simplicial abelian groups with isomorphic homotopy groups are simplicially homotopy equivalent \cite[Theorem~5.9]{Curtis1971Simplicial}. Curtis proved convergence for simply connected \(X\) \cite{Curtis1965}. See \cite[pp.~165--167, Theorems~7.2, 7.3 and~7.5]{Curtis1971Simplicial} for the connectivity estimate, the spectral sequence and Witt's identification. The restricted lower central series gives the version modulo \(p\) used in Section~\ref{sec:vi4-sch-infinitesimal}. For simply connected \(X\) take a model with one vertex and no nondegenerate edges. In Quillen's rational theory the map from \(\mathbf G X\) to the group-like elements of its completed rational group algebra identifies the lower central quotients tensored with \(\Q\) with the successive quotients for the augmentation filtration on the group-like elements. The logarithm passes to primitive elements, which give the differential graded Lie algebra on normalization \cite[pp.~208--209, 213--215, especially~(4.3)]{Quillen1969}. This relates homotopy to homology as he had hoped on scan~28.

The tower of fibrations \(\overline W(\mathbf GX/\gamma_r)\) under \(X\) has limit equivalent to the integral completion \(\Z_\infty X\) by Bousfield and Kan \cite[IV, 3.3 and~4.2]{BousfieldKan1972}. For nilpotent \(X\) the map to this limit is an equivalence \cite[IV, 5.6]{BousfieldKan1972}. Here nilpotence means that the fundamental group is nilpotent and acts nilpotently on each higher homotopy group. This includes the abelian case with unipotent action suggested on scan~28. On scans~63--64 Grothendieck considers the analogy with extension of scalars and qualifies it in the margin. For instance, for the real projective plane the second homotopy group changes from \(\Z\) to the \(2\)-adic integers. Indeed its positive integral homology is finite and \(2\)-primary. Its integral completion is its mod~\(2\) completion, with fiber the mod~\(2\) completion of the sphere \(S^2\) over \(K(\Z/2,1)\) \cite[VII, 4.1 and proof of~5.2, VI, 5.1--5.4]{BousfieldKan1972}. Rational completion can change even rational homology. For the wedge of two circles the completion is the classifying space of the rational completion of the free group on two generators \cite[IV, 5.3]{BousfieldKan1972}. The second rational homology of this classifying space is uncountable by Ivanov and Mikhailov \cite[Theorem~1 and its corollary]{IvanovMikhailov2019}.\par One can characterize \(\Z_\infty\) without the lower central series. In the \(\infty\)-category of pointed spaces put \(M(Y)=\widetilde\Z Y\). Among endofunctors \(F\) with a natural map \(\mathrm{id}\to F\) which is an equivalence on every \(M(Y)\), integral completion is terminal. See Dror Farjoun and Ivanov \cite[v2, pp.~1--2]{FarjounIvanov2023} and \cite[v3, Theorems~5.5, 7.2 and~7.10]{FarjounIvanov2025}. Indeed the pointed theorem uses products of Eilenberg--Mac Lane spaces of abelian groups, allowing degree zero. Each \(M(Y)\) is such a product up to homotopy by Dold--Kan and the splitting of complexes over \(\Z\) in the derived category. Indeed, for each homology group lift free generators to cycles and a basis of the relations to chains one degree higher. The sum of the resulting two-term free resolutions maps by a quasi-isomorphism to the complex and is also their product degree by degree. Conversely, model such a product \(D\) by a simplicial abelian group. The unit \(D\to M(D)\) splits by summing the formal combinations in \(D\). Equivalences are closed under retracts, so both families give the same condition on the map \(\mathrm{id}\to F\).

For bundles there are two different questions about the first map of the proposed tower. On p.~467 (scan~26) Grothendieck wants to map \(X\) to \(W(L(X))\). On pp.~484--485 (scans~43--44) he explains why he has to change the target. For a finite free module \(M\), the map available over a \(k\)-algebra \(A\) is the exponential into the \emph{right} side of
\[
  \left(\prod_{r\ge0}\Gamma^r_k(M)\right)\otimes_k A
     \longrightarrow
  \prod_{r\ge0}\bigl(\Gamma^r_k(M)\otimes_k A\bigr).
\]
Already for \(M=k\ne0\) and \(A=k[t]\), the image of the universal point has coordinates \(1,t,t^2,\ldots\). Every element from the left has polynomial coordinates of uniformly bounded degree. Thus one needs the inverse limit of the bundles of finite truncations, even over a field. Subtracting the value at the origin leaves the same obstruction.

GPT-6 Astra also questioned the injectivity indicated by the hook in~(12) on p.~485 (scan~44). Take \(M=k\), \(k=K[t_1,t_2,\ldots]\) over a field \(K\), \(I=(t_1,t_2,\ldots)\) and \(A=k/I\). The sequence \((t_1,t_2,\ldots)\) maps to zero on the right, but has nonzero class in \(k^{\mathbf N}/I k^{\mathbf N}\) on the left. Otherwise its entries would all belong to a single finitely generated subideal of \(I\), impossible already modulo \(I^2\). Thus even for rank one the arrow need not be injective. For \(A\) finitely presented as a \(k\)-module it is an isomorphism by applying a finite presentation and exactness of products.

The second question is whether the displayed map becomes a quasi-isomorphism on a simplicial object. For the towers of Proposition~\ref{prop:vi4-sch-char-zero} it does, over every \(k\)-algebra \(A\). Indeed, put \(D=\mathcal O(X_*)\). The map is
\[
 \Hom_k(D,k)\otimes_k A\longrightarrow\Hom_k(D,A).
\]
Over the field \(k\) the complex \(D\) splits as its cohomology and a contractible summand. In homology the comparison therefore has the same form with \(H^j(D)\) in place of \(D\), and this vector space is finite dimensional by the proof of that proposition. This gives a comparison of complexes up to quasi-isomorphism, without a degreewise factorization of the exponential.

Over \(\Z\) even this comparison can fail for a flat extension. Take \(K(\mathbb G_{\mathrm a},n)\), \(n\ge1\), and \(A=\Q\). By Theorem~\ref{thm:vi4-sch-linearization}, in degree \(n\) the source contains
\[
  \left(\prod_{p\ \mathrm{prime}}\Z/p\right)\otimes_{\Z}\Q ,
\]
using just the weights \(r=p\). The class with entry \(1\) at each prime has infinite order before tensoring, hence remains nonzero. Its image is zero. Indeed over \(\Q\) every weight \(r>1\) has zero homology in degree \(n\) by the same binomial calculation, and the differential preserves weights. Products are exact here. Thus forming the completed module first loses the proposed compatibility with extension of scalars. The pro-module on p.~485 keeps the individual finite truncations throughout.
\section{The fundamental group}\label{sec:vi4-sch-pi1}

So far the component \(X_1\) was a point. On scan~28 Grothendieck keeps \(X_0=e\) and allows nontrivial edges. He first takes a group object \(G\) in \(U(k)\) and its classifying complex \(X_*\). Formula~(E) on typescript p.~469 identifies \(\pi_1(X_*(k))\) with \(G(k)\) \cite[§113]{Grothendieck2021PursuingStacks}. Indeed, in the nerve the triangle of a pair \(g,h\) identifies the path of its two successive edges with the single edge \(gh\). These are all the triangle relations, and the degenerate edge is the identity.

Grothendieck asserts nilpotence for this example over any ring when \(G\) is a scheme. Then he asks whether \(\pi_1\) is still nilpotent for a smooth Kan complex if \(X_1\) is a scheme. The difficulty is that the edges need no longer carry a group law. Two edges admit a composite up to homotopy, and it is their \emph{classes} that form a group.

For comparison, suppose a group law is given on affine \(d\)-space over a field. Over an algebraic closure, Lazard's bound on the nilpotence class is \(d\) \cite[Theorem~4.1 and the following sketch]{Serre2009}. In Serre's second argument a one-dimensional torus would give a fixed-point-free translation of prime order different from the characteristic, contrary to his Theorem~1.2. Absence of such a torus gives unipotence \cite[Proposition~16.60]{MilneAG2017}.

One can see the bound in the coordinates of Waterhouse \cite[§2, pp.~253--254]{Waterhouse1982Polynomial}. Take a central copy of \(\mathbb G_{\mathrm a}\), take the quotient and proceed by induction. Over the algebraic closure this is possible by \cite[Corollary~16.24]{MilneAG2017}. The quotient is affine, so the additive torsor has a section \cite[Example~2.72]{MilneAG2017}, which we may normalize at the identity. The last coordinate in this splitting adds with a correction depending only on the two images in the quotient. Thus in suitable coordinates the identity is zero and
\[
  (xy)_i=x_i+y_i+f_i(x_1,\ldots,x_{i-1},y_1,\ldots,y_{i-1}).
\]
If the first \(i-1\) coordinates of \(y\) vanish, the first \(i\) coordinates of \(xy\) and \(yx\) agree, by the identity laws. Projection to those \(i\) coordinates is a group homomorphism, so \([x,y]\) has its first \(i\) coordinates zero. This proves the bound, including the trivial group in dimension zero. The vanishing of the word of length \(d+1\) is a polynomial identity and descends to the field of definition.

For the edge group this bound is already sharp in dimension two. In characteristic \(p>0\) take the \hyperlink{viaadditivebase}{central extension} on the plane with cocycle \(xy^p\). The commutator of the lifts of \(1,t\) has second coordinate \(t^p-t\). Choose \(t\) outside the prime field in its algebraic closure. This is nonzero, even for \(p=2\), and all commutators are central. The nerve satisfies the hypotheses below, since multiplication and the two divisions identify each pair of faces of a triangle with coordinates. Thus one cannot replace \(d\) uniformly by \(\max(1,d-1)\).

On scan~22 Grothendieck considers several conditions on the horn maps, among them a product projection and a section with surjective tangent map. On scan~30 he favours taking as \emph{submersions} the maps isomorphic to \(W(p)\colon W(M)\to W(N)\) for a surjective linear map \(p\). We use this condition for the three horns in dimension two, whose targets here are products of two copies of \(X_1\). In the other dimensions we use the Kan condition on values.

\begin{definition}\label{def:vi4-sch-kan}
A \emph{schematic Kan complex} over \(k\) is a simplicial unipotent bundle \(X_*\) with \(X_0=e\) and smooth components such that the simplicial set \(X_*(k')\) satisfies the Kan condition for every \(k\)-algebra \(k'\) and such that the three maps \((d_i,d_j)\colon X_2\to X_1\times X_1\), \(0\le i<j\le2\), are submersions.
\end{definition}

Over a field every surjective linear map splits, so there a submersion \(X\to Y\) is isomorphic to a projection \(Y\times W(M)\to Y\).

\begin{theorem}\label{thm:vi4-sch-pi1}
Let \(k\) be an algebraically closed field of arbitrary characteristic, and let \(X_*\) be a schematic Kan complex over \(k\) such that \(X_1\) is an affine space of finite dimension. Then there are a unipotent algebraic group \(Q\) over \(k\) and a morphism of schemes \(\rho\colon X_1\to Q\) that induces an isomorphism \(\pi_1(X_*(k))\simeq Q(k)\). In particular \(\pi_1(X_*(k))\) is nilpotent of class at most \(\dim Q\leq\dim X_1\).
\end{theorem}

\sourcecredit{Grothendieck, cote~134-7, scans~22 and~28--30 \cite{GrothCote134-7}. Claude Opus 5.6 (Anthropic, effort max) proved the result in characteristic zero. Claude Fable 5.2 (Anthropic, effort max) analysed the six steps of that proof. The details here on the family of closures, rational descent and the common domain of the three operations are by Codex (OpenAI GPT-6.3 Astra, Ultra). Claude Fable 5.2 proposed replacing differential rank by dimension. Gemini 4 Neon (Google, extra high effort) used a maximal image closure, flat descent and both divisions in positive characteristic. Codex gives the scheme identity by the diagonal in Step~3 and the alternative by equations of bounded degree below.}

The isomorphism in the theorem concerns the points over \(k\). The further request on scans~29--30, formulas (G), (G$'$) and (H), concerns representation of a functor by a group object of \(U(k)\), compatibility with base change and a submersion onto that group. On scan~29 Grothendieck says that the functor \(k'\mapsto\pi_1(X_*(k'))\) will fit into a reasonable theory only if it is a sheaf. The topology matters when purely inseparable extensions occur.

\begin{corollary}\label{cor:vi4-sch-pi1}
Let \(k\) be a field and \(X_*\) a schematic Kan complex over \(k\) such that \(X_1\) is a scheme. If the presheaf \(R\mapsto\pi_1(X_*(R))\) is separated for the fppf topology, then \(\pi_1(X_*(k))\) is nilpotent of class at most \(\dim X_1\). Over a perfect field, in particular in characteristic zero, separatedness for the \'etale topology suffices.
\end{corollary}

\begin{proof}
Over a field a unipotent bundle is isomorphic to \(W(M)\) for a vector space \(M\), and it is a scheme only if \(M\) has finite dimension. Indeed if \(Y\) represents it, the lifts of the zero point \(o\) to \(k\oplus N\) with square-zero ideal \(N\) give
\[
  \Hom_k(o^*\Omega^1_{Y/k},N)\simeq M\otimes_k N.
\]
The functor on the right must therefore preserve products. If \(M\) had an infinite basis indexed by \(I\), the family of basis vectors in \(M^I\) would not come from \(M\otimes_k k^I\), since each tensor sum involves a finite-dimensional subspace. Thus \(X_1\) is an affine space of finite dimension. Let \(\bar k\) be an algebraic closure of~\(k\). The group \(\pi_1(X_*(\bar k))\) is the direct limit of the groups \(\pi_1(X_*(k'))\) for the finite extensions \(k'\) of \(k\) in \(\bar k\), because the coordinates of an edge and of a witnessing \(2\)-simplex each use only finitely many scalars, even for an infinite-dimensional bundle. Every finite extension is faithfully flat of finite presentation. Over a perfect field each such extension is also \'etale. In the indicated topology even separatedness of the functor therefore gives an injection into every term of this direct limit, hence into the limit group. The theorem over \(\bar k\) gives nilpotence, which passes to subgroups.
\end{proof}

The perfectness assumption in the \'etale argument has a specific use. Suppose that \(k\) is a field of characteristic \(p>0\). Use the Dold--Kan correspondence on sheaves of abelian groups, with the normalization of the preceding section \cite[Tags~019G and~08NZ]{StacksProject}. Take the complex
\[
  \mathbb G_{\mathrm a}\xrightarrow{\,u\mapsto u^p\,}\mathbb G_{\mathrm a}
  \qquad\text{in degrees \(2\) and \(1\)}.
\]
All terms of the resulting simplicial abelian group are finite products of affine lines, and its values are Kan. In degree two write a simplex as \(s_1a+s_0b+u\), with \(u\) normalized by \(d_1u=d_2u=0\). Its three faces, in order \(d_2,d_1,d_0\), are \(a,a+b,b+u^p\). Any two together with \(u\) give polynomial coordinates, so all three horn maps are submersions. The fundamental group on a \(k\)-algebra \(R\) is the additive quotient \(R/R^p\).

This functor is an \'etale sheaf even on nonreduced algebras. Give the target of Frobenius the \(R\)-module structure \(a\cdot b=a^pb\), denoted by \(F_*R\). For any \'etale map \(R\to S\), relative Frobenius gives \(S\otimes_R F_*R\simeq F_*S\) by \(s\otimes b\mapsto s^pb\) \cite[Tag~0EBS]{StacksProject}. Thus the cokernel of the linear map \(R\to F_*R\) base changes along every \'etale map. Faithfully flat descent for modules gives the sheaf condition on each small \'etale site, hence on the big site. Yet over an imperfect field \(k/k^p\ne0\) maps to zero over \(\bar k\). This exhibits failure of injectivity. The groups in this example are abelian, so the example leaves nilpotence over an imperfect field with just the \'etale hypothesis undecided.

If instead the differential is \(u\mapsto u^p-u\), adjoining a root of \(u^p-u-t\) gives a finite free \emph{\'etale} cover, since the derivative is \(-1\). The quotient presheaf then has zero \'etale sheafification, although for \(k=\mathbf F_p\) its value at \(k\) is the entire additive group. Here even \'etale separatedness can fail.
\sourcecredit{Gemini 4 Neon (Google, extra high effort) gave the Frobenius example and Claude Fable 5.2 (Anthropic, effort max) the Artin--Schreier comparison. Codex (OpenAI GPT-6.3 Astra, Ultra) checked the sheaf condition by relative Frobenius. The example attaining the bound in dimension two comes from the comparison with Section~\ref{sec:vi4-sch-linearization} by Codex for the series.}

We shall construct \(Q\) from a quotient of \(X_1(k)\) by first working with general edge classes. For a polynomial loop in \(Q\) obtained from a path in \(X_1\), the two endpoints of the lifted path suffice to determine the \(K_2\)-class used below. Indeed one can deform that path into a line segment with the same endpoints. If \(Q\) contained a nontrivial torus, we could work over extension fields \(F/k\) of arbitrarily large transcendence degree. Paths ending in the torus would yield commutator loops in \(Q\) whose classes in \(K_2(F)\) require arbitrarily many independent parameters.

\begin{proof}[Proof of Theorem~\ref{thm:vi4-sch-pi1}]
We write \(V=X_1\), \(d=\dim V\), and \(0\) for the base point. For \(x\in V(k')\) let \([x]\) be its class in \(\pi_1(X_*(k'))\). Every element of this group is such a class, and \([d_2\sigma][d_0\sigma]=[d_1\sigma]\) for \(\sigma\in X_2(k')\). We write \(x\sim y\) if \([x]=[y]\).

\emph{Step 1. Polynomials.} There are a vector space \(M\) and morphisms
\[
  r\colon V\times W(M)\to V,\qquad m\colon V\times V\to V,\qquad q\colon V\times V\to V
\]
such that for all \(k\)-algebras \(k'\) and all \(x,y\in V(k')\)
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(r(x,0)=x\), and \(x\sim y\) if and only if \(y=r(x,w)\) for some \(w\in W(M)(k')\);
\item \([m(x,y)]=[x][y]\), \(m(x,0)=x\) and \(m(0,y)=y\);
\item \([x][q(x,y)]=[y]\) and \(q(0,y)=y\).
\end{enumerate}
By hypothesis \(X_2\simeq V\times V\times W(M)\), where the projection to \(V\times V\) is \((d_2,d_0)\). The degenerate simplex \(s_1(x)\) has the faces \(d_0=0\) and \(d_1=d_2=x\). After a change of coordinates in \(W(M)\) that depends on \(x\) it is the point \((x,0,0)\). As \(x\sim y\) means that there is a \(\sigma\in X_2(k')\) with \(d_0\sigma=0\), \(d_2\sigma=x\) and \(d_1\sigma=y\), the morphism \(r(x,w)=d_1(x,0,w)\) has the property~(i). The simplex \(s_0(y)\) has the faces \(d_0=d_1=y\) and \(d_2=0\). Let it be the point \((0,y,f(y))\). Then \(f(0)=0\), and \((x,y)\mapsto(x,y,f(y))\) is a section of \((d_2,d_0)\) with the values \(s_1(x)\) at \((x,0)\) and \(s_0(y)\) at \((0,y)\). Let \(m\) be its composite with~\(d_1\). For \(q\) we take in the same way a section of \((d_2,d_1)\) with the value \(s_0(y)\) at \((0,y)\), and compose it with~\(d_0\).

We shall also need right division. A section of \((d_0,d_1)\) with value \(s_1(z)\) at \((0,z)\), composed with \(d_2\), gives a morphism \(q'\) with
\[
 [q'(y,z)][y]=[z],\qquad q'(0,z)=z .
\]
Each of these sections exists because a horn projection is isomorphic over its base to a product projection. In the last case one extends the prescribed parameter at \((0,z)\) by making it independent of \(y\). There is no need to identify the parameter spaces for the different horn projections.

\emph{Step 2. The classes.} In Steps~2 to~4 we speak of \(k\)-points unless the scheme structure is indicated. In characteristic zero one can find the general dimension of the classes by maximizing the rank of the differential of \(w\mapsto r(x,w)\) on finite-dimensional subspaces. In positive characteristic a nonconstant map may have zero differential. We use the closures of the images themselves.

For each finite-dimensional subspace \(U\subset M\), let \(Z_U\subset V\times V\) be the reduced closure of the image of
\[
  \Phi_U\colon V\times U\longrightarrow V\times V,\qquad
             (x,w)\longmapsto(x,r(x,w)).
\]
Choose \(U_0\) maximizing \(\dim Z_U\), and put \(Z=Z_{U_0}\). This maximum exists since \(\dim Z_U\le 2d\). For \(U\supset U_0\), the inclusion \(Z\subset Z_U\) is an equality by irreducibility. Every finite-dimensional subspace is contained in one of these \(U\). Thus the relation \(x\sim y\) lies in \(Z\) and contains the image of \(\Phi_{U_0}\). In particular it contains a dense open subset of \(Z\), by constructibility \cite[Tag~054K]{StacksProject}.

Over \(K=k(V)\) the coordinate ring of the generic fiber of \(Z\to V\) embeds in \(K[U_0]\) by \(\Phi_{U_0}\). This remains an injection into a polynomial ring after every field extension of \(K\). Thus the generic fiber is geometrically integral. After shrinking the first \(V\) to a dense open, the fibers \(Z_x\) are geometrically integral \cite[Tags~0559 and~0578]{StacksProject}. We can also arrange that the dense open in the image above meets every such fiber, since its projection is dense and constructible. Consequently the class of \(x\) is contained in \(Z_x\) and contains a dense open subset of it. Two such classes are equal precisely when their closures agree. Indeed two dense open subsets of the same irreducible variety meet.

Write \(C(x)=Z_x\) on this open. Denote the closure of \(Z\) in \(V\times\mathbf P^d\) by \(\bar Z\). Its generic fiber is the projective closure of the affine generic fiber, since localization commutes with the defining kernels. Taking that closure commutes with field extension as well by flatness, as one sees by homogenizing all the equations. Thus its generic fiber is geometrically integral. After shrinking again we have a flat projective family with geometrically integral fibers \cite[Tags~0529, 0559 and~0578]{StacksProject}. Each fiber is the projective closure of \(C(x)\), since the affine part is nonempty. This also applies when \(V\) is a point.

The family is flat and projective over the remaining open \(V^\circ\). It defines a morphism to the Hilbert scheme of \(\mathbf P^d\) by Grothendieck's representability theorem for quotients of the structure sheaf \cite[Expos\'e~221, Theorems~3.1--3.2]{GrothendieckFGA221VI}. Its Hilbert polynomial is constant on the irreducible base. Let \(Y\) be the reduced closure of the image in the projective scheme parametrizing quotients with that polynomial. Equality of the Hilbert points is equality of these reduced closures. Thus we have a dominant morphism \(\rho_0\colon V^\circ\to Y\) with
\begin{equation}\label{eq:vi4-sch-pi1-a}
  \rho_0(x)=\rho_0(y)\iff x\sim y\qquad(x,y\in V^\circ).
\end{equation}

By generic flatness and openness of flat morphisms of finite presentation \cite[Tags~0529 and~01UA]{StacksProject}, we may shrink \(Y\) and replace \(V^\circ\) by its inverse image so that \(\rho_0\colon V^\circ\to Y\) is faithfully flat of finite presentation.

\emph{Step 3. Descent of the law.} Equality of two values of \(\rho_0\) is an equality of families of closed subschemes. We claim the scheme identity
\[
 V^\circ\times_Y V^\circ=Z\cap(V^\circ\times V^\circ).
\]
For brevity denote the left side by \(D\) and the right side by \(R\). On the dense set in \(R\) given by the parametrized relation the two maps to \(Y\) agree. Since \(R\) is reduced and \(Y\) separated they agree on \(R\), giving \(R\subseteq D\).

Conversely, write \(x,y\colon D\to V^\circ\) for the two projections. The two pullbacks to \(D\) of the projective family are identical by the representing property of the Hilbert scheme. The family has a section given by the diagonal, since \(r(y,0)=y\). Thus the graph of \(y\) lies in the family pulled back by \(y\), hence in the same family pulled back by \(x\). Restricting to the affine chart gives \((x,y)\in Z(D)\), as required. This argument works with \(D\) itself as test scheme, before we know that it is reduced. In particular \(D\) is integral. It is the nonempty open of \(Z\) obtained by requiring both coordinates to lie in \(V^\circ\). Its square over the algebraically closed field \(k\) is integral too.

For \(f=m,q,q'\), let \(\Omega_f\subset(V^\circ)^2\) be the open set where \(f\) takes values in \(V^\circ\), and let \(W_f\) be its image in \(Y^2\). These opens are dense, since each \(f\) is dominant by its value when the first argument is zero, and \(\rho_0^2\) is open and surjective. The two pullbacks of \(\rho_0 f\) to
\(\Omega_f\times_{W_f}\Omega_f\) agree on \(k\)-points by the three group identities of Step~1. This scheme is open in the square of \(V^\circ\times_Y V^\circ\), so reducedness gives equality of the morphisms. As \(\Omega_f\to W_f\) is faithfully flat of finite presentation, descent of morphisms \cite[Tag~023Q]{StacksProject} gives three rational maps \(\mu,\nu,\nu'\) from \(Y^2\) to \(Y\).

In making substitutions in these maps one must still know that the intermediate pairs are general. On \(V^2\) each of
\[
\begin{aligned}
 (x,y)&\mapsto(x,m(x,y)),& (x,y)&\mapsto(m(x,y),y),\\
 (x,z)&\mapsto(x,q(x,z)),& (y,z)&\mapsto(y,q'(y,z))
\end{aligned}
\]
has invertible differential at the origin by the identities on the axes. All four are therefore dominant, and so are the corresponding maps after descent. Consequently the two maps
\[
 (a,b)\longmapsto(a,\mu(a,b)),\qquad
 (a,c)\longmapsto(a,\nu(a,c))
\]
are rational inverses, and so are \((a,b)\mapsto(b,\mu(a,b))\) and \((b,c)\mapsto(\nu'(b,c),b)\). Indeed their compositions can be tested on a dense open of \(V^2\), where the division identities and \eqref{eq:vi4-sch-pi1-a} give the result. For associativity, the two substitutions \((x,y,z)\mapsto(m(x,y),z)\) and \((x,y,z)\mapsto(x,m(y,z))\) are dominant. Thus both iterated products lift on a common dense open of \(V^3\), where they have the same class. Dominance of \(\rho_0^3\) gives equality on \(Y^3\) as rational maps. This argument uses both divisions, since injectivity on geometric points alone would not prove birationality. Both ways of multiplying three variables agree wherever the two composites are defined, by separatedness of \(Y\).

We must still arrange the slice condition of Edixhoven and Romagny \cite[Definition~2.1]{EdixhovenRomagny2015}. Take a common dense open of the graph of \(\mu\) in \(Y^3\) on which all three projections to pairs are open immersions. It exists by the two birational inverses just constructed. Each of the three pair images is open dense. Intersect the six open coordinate images of these three sets to obtain \(Y'\subseteq Y\), then restrict the graph to \((Y')^3\). Fix any one coordinate in \(Y'\). Before restricting the graph, its fibre over this value projects isomorphically to a nonempty open of \(Y\) by either remaining coordinate. In this irreducible fibre each condition that a free coordinate lie in \(Y'\) cuts out a dense open. Their intersection is therefore dense and open in both descriptions. Thus all three pair projections still have dense open images, with dense open slices for every fixed coordinate. Together with associativity this gives a strict birational group law.

Weil's theorem in the form of Edixhoven and Romagny \cite[Theorem~2.11]{EdixhovenRomagny2015} now embeds \(Y'\) as a dense open of a reduced separated algebraic group \(Q\) of finite type, with the specified multiplication. It is connected by irreducibility, and smooth since translations carry a smooth closed point to every closed point. Restrict \(V^\circ\) to the inverse image of \(Y'\) and write \(\rho\) for the composite of \(\rho_0\) with the open immersion into \(Q\). It is dominant and satisfies \eqref{eq:vi4-sch-pi1-a}. On a dense open \(\Omega\subset V^\circ\times V^\circ\) the product \(m(x,y)\) belongs to \(V^\circ\), the triple of images belongs to the graph and
\begin{equation}\label{eq:vi4-sch-pi1-b}
  \rho(m(x,y))=\rho(x)\rho(y)\qquad((x,y)\in\Omega).
\end{equation}

\emph{Step 4. The group \(\pi_1\).} Write \(\Pi=\pi_1(X_*(k))\). We first extend multiplication from general pairs to all of \(\Pi\). Choose a dense open \(O\subset V^\circ\) such that, for every \(a\in O\), the slice \(\Omega_a=\{c\mid (a,c)\in\Omega\}\) is nonempty and \(m(a,-)\) is dominant. Indeed project \(\Omega\) onto its first factor and intersect the image with the open set where the differential of \(m(a,-)\) at zero is invertible. This latter open contains zero, since \(m(0,y)=y\).

For \(g\in\Pi\) consider the relation
\[
  \Gamma_g=\{(a,b)\in V(k)^2\mid g[a]=[b]\}.
\]
It projects onto each factor. In fact if \(g=[x]\), the pairs \((a,m(x,a))\) and \((q(x,b),b)\) belong to it. Moreover it is the union, over all finite-dimensional subspaces \(U\subset M\), of the images of
\[
  V\times U\longrightarrow V^2,\qquad
  (a,w)\longmapsto(a,r(m(x,a),w)).
\]
Equivalently it is the union of the images given by \((b,w)\mapsto(r(q(x,b),w),b)\). Each family is directed and its members are irreducible constructible sets. The closure of a member of maximal dimension contains every member, by passing to a subspace containing both parameter spaces. Thus \(\overline{\Gamma_g}\) is irreducible and \(\Gamma_g\) contains a dense open of it. For dense opens \(A,B\) of \(V\), intersect this last open with \(A\times B\). The intersection is dense in the closure, because both projections are dominant. Its projections are dense and constructible, hence both contain dense opens of \(V\).

For \((a,b)\in\Gamma_g\cap(O\times O)\) we put \(\rho(g)=\rho(b)\rho(a)^{-1}\). This does not depend on the choice of \((a,b)\). Indeed, let \((a',b')\) be another pair, and let \(h=[a']^{-1}[a]=[b']^{-1}[b]\). The two intersections \(\Omega_a\cap\Omega_b\) and \(\Omega_{a'}\cap\Omega_{b'}\) are dense open, so there is a pair \((c,c')\in\Gamma_h\) such that \((a,c)\), \((b,c)\), \((a',c')\) and \((b',c')\) are in~\(\Omega\). We have \([a][c]=[a'][c']\) and \([b][c]=[b'][c']\), so \(\rho(a)\rho(c)=\rho(a')\rho(c')\) and \(\rho(b)\rho(c)=\rho(b')\rho(c')\) by \eqref{eq:vi4-sch-pi1-a} and~\eqref{eq:vi4-sch-pi1-b}, and the claim follows. For \(x\in O\) we have \(\rho([x])=\rho(x)\): choose \(c\in O\) with \((x,c)\in\Omega\) and \(m(x,c)\in O\), and use the pair \((c,m(x,c))\).

The map \(\rho\colon\pi_1(X_*(k))\to Q(k)\) is a homomorphism. For given \(g\) and \(g'\) there are \(a,b,c\in O\) with \((a,b)\in\Gamma_{g'}\) and \((b,c)\in\Gamma_g\), because the points \(b\) that occur in the first condition contain a dense open set, and so do those that occur in the second one. Then \((a,c)\in\Gamma_{gg'}\). The homomorphism is injective by \eqref{eq:vi4-sch-pi1-a}. Its image contains \(\rho(O)\), a dense constructible subset of \(Q\), hence a dense open. Every translate of this open meets it, so each element of \(Q(k)\) is a quotient of two elements in the image. The map \(x\mapsto\rho([x])\), which we also denote by \(\rho\), is a morphism \(V\to Q\). Near a point \(x_0\) this is seen as follows: let \((a,b_0)\in\Gamma_{[x_0]}\cap(O\times O)\) and \(b_0=r(m(x_0,a),w)\); for \(x\) near \(x_0\) the point \(b=r(m(x,a),w)\) is in \(O\), and \(\rho([x])=\rho(b)\rho(a)^{-1}\). The parameter \(w\) here lies in a fixed finite-dimensional subspace. Thus the formula is regular on an open neighbourhood of \(x_0\). These neighbourhoods cover \(V\), since a nonempty closed complement would have a \(k\)-point. The formulas agree on overlaps by reducedness of \(V\) and separatedness of \(Q\). On \(V^\circ\) the resulting map agrees with the original \(\rho\), since they agree on \(O\). Finally the image is constructible and contains all closed points, so the resulting morphism is surjective. Equality on \(k\)-points of the reduced sources now gives the identities of morphisms
\begin{equation}\label{eq:vi4-sch-pi1-c}
  \rho(m(x,y))=\rho(x)\rho(y),\qquad\rho(q(x,0))=\rho(x)^{-1},\qquad\rho(0)=1.
\end{equation}
So for every \(k\)-algebra \(k'\) the image of \(V(k')\) is a subgroup of \(Q(k')\).

\emph{Step 5. Affineness.} Chevalley's theorem over the perfect field \(k\) gives a connected affine normal subgroup \(L\subseteq Q\) such that \(Q/L\) is an abelian variety \cite[Theorem~1.1]{Conrad2002}. The composite \(V\to Q\to Q/L\) is constant on every line. Indeed, a morphism from the affine line to an abelian variety extends to the projective line by properness. The invariant one-forms span the cotangent space at every point, and pull back to zero since \(\mathbf P^1\) has no regular one-forms. Thus the differential vanishes. In characteristic zero this implies constancy. In characteristic \(p>0\), on an affine chart containing the generic image every coordinate function belongs to \(k(t^p)\), the kernel of differentiation on \(k(t)\). The morphism therefore factors rationally through \(t\mapsto t^p\), and the resulting rational map extends again by properness. Iterating would put every coordinate function in \(\bigcap_{j\ge0} k(t^{p^j})=k\), since a nonconstant rational function of \(t^{p^j}\) has degree at least \(p^j\). This proves the assertion in both cases.

Any two points of \(V\) lie on a line if they are distinct. By surjectivity \(Q/L\) is a point. Choose a faithful representation \(Q\hookrightarrow\GL_n\). The determinant pulls back to a unit in the polynomial ring \(k[V]\), hence to a constant, necessarily \(1\) by evaluation at the origin. Thus \(Q\subseteq\operatorname{SL}_n\).

\emph{Step 6. Polynomial loops.} Let \(F\) be a field and \(A=F\) or \(F[s]\). By homotopy invariance for regular Noetherian rings \cite[Chapter~V, Theorem~6.3]{Weibel2013Kbook}, evaluation at \(t=0\) gives isomorphisms \(K_i(A[t])\to K_i(A)\) for \(i=1,2\). The groups in degrees one and two here agree naturally with those computed by the stable elementary and Steinberg groups. In degree two this uses the universal central extension of the elementary group \cite[Chapter~IV, Definition~1.1 and Corollaries~1.7.1 and~7.2]{Weibel2013Kbook}. Use the stable exact sequence
\[
  1\longrightarrow K_2(R)\longrightarrow\operatorname{St}(R)
  \longrightarrow\GL(R)\longrightarrow K_1(R)\longrightarrow1 ,
\]
where the kernel at the Steinberg group is central \cite[Chapter~III, Definition~5.2 and Theorem~5.2.1]{Weibel2013Kbook}. A matrix \(g\in\operatorname{SL}_n(A[t])\) with \(g(0)=1\) has zero class in \(K_1(A[t])\), so lifts after stabilization. Its lift specializes at zero to an element of \(K_2(A)\). Multiplication by the inverse of the corresponding constant element gives a lift \(\widehat g\) with \(\widehat g(0)=1\). This normalized lift is unique by injectivity of evaluation on \(K_2\). Hence it respects multiplication and is natural in the coefficient ring for the maps considered here. For \(g(1)=1\) as well we obtain a homomorphism
\[
  g\longmapsto\lambda(g)=\widehat g(1)\in K_2(A),
\]
with target written additively. If \(h\) is such a loop over \(F[s]\), the two evaluations on \(K_2(F[s])\) coincide, being inverse to the same map. Thus
\begin{equation}\label{eq:vi4-sch-pi1-d}
  \lambda(h(0,\cdot))=\lambda(h(1,\cdot)).
\end{equation}

Voelkel and Wendt \cite[Definition~4.1 and Remark~4, p.~456]{VoelkelWendt2016} make loops from paths \(H(u)\) to torus elements in a split Chevalley group. Their product \(H(u)H(v)H(uv)^{-1}\) closes up, and they relate loops to symbols by lifting and evaluating at the endpoint. Here we shall take a commutator of two paths in \(Q\). We use the stable Steinberg group of the ambient linear group, so the construction requires no rank hypothesis on \(Q\).

Suppose that \(Q\) is not unipotent. Since \(Q\) is smooth, connected and affine over an algebraically closed field, it contains a nontrivial torus \cite[Proposition~16.60]{MilneAG2017}. Choose a one-dimensional subtorus \(T\simeq\mathbb G_{\mathrm m}\) and a basis of weight vectors so that the element \(\alpha\) of \(T\) is the diagonal matrix with the entries \(\alpha^{c_1},\dots,\alpha^{c_n}\), where \(\sum_i c_i=0\) by the determinant condition and the \(c_i\) are not all zero by faithfulness. Let \(N>d\), let \(F\) be an algebraic closure of the field of rational functions in \(2N\) variables \(\alpha_1,\dots,\alpha_N,\beta_1,\dots,\beta_N\) over \(k\), and let \(a_j\) and \(b_j\) be the points of \(T(F)\) with the coordinates \(\alpha_j\) and~\(\beta_j\). Each fibre over one of these points is a nonempty scheme of finite type over the algebraically closed field \(F\), by surjectivity of \(\rho\). Hence there are \(x_j,y_j\in V(F)\) with \(\rho(x_j)=a_j\) and \(\rho(y_j)=b_j\). The commutator
\[
  g_j=\rho(tx_j)\,\rho(ty_j)\,\rho(tx_j)^{-1}\rho(ty_j)^{-1}\in Q(F[t])
\]
satisfies \(g_j(0)=g_j(1)=1\), because \(a_j\) and \(b_j\) commute. By uniqueness its normalized lift is the commutator of the two normalized path lifts. Thus \(\lambda(g_j)\) is the commutator of lifts of the endpoints \(a_j,b_j\). Centrality makes this independent of the lifts and bilinear on the diagonal subgroup. For determinant-one diagonal matrices with entries \(u_i\) and \(v_i\) the commutator gives \(\sum_i\{u_i,v_i\}\). Indeed, factor the first matrix into diagonal matrices with entries \(u_i\) at \(i\) and \(u_i^{-1}\) in a common auxiliary position. These auxiliary entries cancel in the product. Factor the second matrix the same way using a different auxiliary position. Factors with different indices on the two sides have disjoint supports, hence commute on lifting by the Steinberg relations. Those with the same index give the indicated symbol in that order \cite[Chapter~III, (5.1.2), Definition~5.10 and Example~5.10.1]{Weibel2013Kbook}. Therefore
\[
  \lambda(g_j)=c\{\alpha_j,\beta_j\},\qquad c=\sum_i c_i^2>0.
\]
Let \(g=g_1\cdots g_N\). By \eqref{eq:vi4-sch-pi1-c} there is \(z\in V(F[t])\) with \(g=\rho(z)\). Let \(p=z(0)\) and \(p'=z(1)\), two points of \(V(F)\) with \(\rho(p)=\rho(p')=1\). The affine space \(V\) contains the segment \(z'=(1-t)p+tp'\) as well, and the element \(\rho((1-s)z+sz')\) of \(\operatorname{SL}_n(F[s,t])\) satisfies the hypothesis of \eqref{eq:vi4-sch-pi1-d}. So \(\lambda(g)=\lambda(\rho(z'))\). But \(\rho(z')\) has its coefficients in the subfield \(F'\subset F\) that is generated over \(k\) by the coordinates of \(p\) and~\(p'\), and the transcendence degree of \(F'\) is at most~\(2d\). The loop \(\rho(z')\), including its endpoint equations, is already defined over \(F'\).

\emph{The differential calculation.} In characteristic zero the same contradiction can be obtained over \(F\) without a valuation. The homomorphism \(K_2(F)\to\Omega^2_{F/k}\) with \(\{u,v\}\mapsto\frac{du}u\wedge\frac{dv}v\) \cite[Chapter~III, Lemma~7.7]{Weibel2013Kbook} sends \(\sum_j\lambda(g_j)\) to
\begin{equation}\label{eq:vi4-sch-pi1-e}
  \omega=c\sum_{j=1}^N\frac{d\alpha_j}{\alpha_j}\wedge\frac{d\beta_j}{\beta_j} .
\end{equation}
The \(2N\) differentials are independent over \(F\), since a transcendence basis stays a differential basis under a separable algebraic extension. Contracting \(\omega\) with the dual basis recovers nonzero multiples of all these differentials, since \(c\) is nonzero in \(F\). Thus if \(\omega\) is contained in \(\Lambda^2(D)\) for a subspace \(D\subset\Omega^1_{F/k}\), then \(\dim D\ge2N\). But \(\omega\), the image of \(\lambda(g)=\sum_j\lambda(g_j)\), comes from \(\Omega^2_{F'/k}\) by naturality of the normalized lift and of logarithmic differentiation. Thus it belongs to \(\Lambda^2(D)\) for \(D\) the image of \(F\otimes_{F'}\Omega^1_{F'/k}\) in \(\Omega^1_{F/k}\). The dimension of \(D\) is at most \(\operatorname{trdeg}_k F'\le 2d<2N\). This is a contradiction.

\emph{The number of parameters in the loop invariant.}
Here is the obstruction in every characteristic. The homotopy to the segment identifies
\[
 \lambda(g)=c\sum_{j=1}^N\{\alpha_j,\beta_j\}
            =\lambda(\rho(z'))\quad\text{in }K_2(F).
\]
The right-hand side comes from \(K_2(F')\) by naturality. Can \(2d\) parameters suffice for the left-hand side?

Ofek and Reichstein use a valuation to measure how many parameters a sum of symbols requires \cite[Propositions~3.1, 5.2 and~7.2]{OfekReichstein2024}. Their first map is defined on Milnor \(K\)-theory, before passing to cohomology. This distinction matters here. In characteristic \(p>0\) the algebraically closed field \(F\) is perfect, so \(\Omega^1_{F/k}=0\). Also, for any prime \(\ell\), every unit of \(F\) is an \(\ell\)-th power. Reduction of \(K_2(F)\) modulo \(\ell\) would therefore lose all the symbols, by bilinearity and Matsumoto's theorem.

Put \(L=k(\alpha_1,\beta_1,\ldots,\alpha_N,\beta_N)\). Give \(L\) the valuation which takes a nonzero polynomial to the lexicographically least exponent vector of a monomial occurring in it. The least term of a product is the product of the least terms, so subtraction of values extends the rule to fractions. Extend this valuation to \(F\) by choosing a valuation ring of \(F\) dominating that of \(L\) \cite[Tag~00IA]{StacksProject}. Its intersection with \(L\) is the original ring, since the inverse of an element outside that ring belongs to its maximal ideal. Denote the extended valuation by \(v\), its value group by \(\Gamma\), and put \(B=\Gamma\otimes_{\Z}\mathbf Q\). The \(2N\) coordinate values remain independent in \(B\), since the original value group \(\Z^{2N}\) embeds in \(\Gamma\).

For a subfield \(E\) of \(F\) containing \(k\), let \(B_E\subseteq B\) be the span of \(v(E^\times)\). Then
\[
  \dim_{\mathbf Q} B_E\leq\operatorname{trdeg}_k E.
\]
Indeed, elements with rationally independent values are algebraically independent. Different monomials have distinct values, the coefficients from \(k^\times\) have value zero, and a unique least term cannot cancel. Compare the rank estimates of Meyer \cite[§3]{Meyer2012Valuations}.

In degree two the valuation map of \cite[Proposition~3.1 and Remark~3.2]{OfekReichstein2024} takes the form
\[
  K_2(F)\longrightarrow\Lambda^2_{\mathbf Q} B,\qquad
  \{u,w\}\longmapsto v(u)\wedge v(w).
\]
Here the value group need not be free. The formula is bilinear and kills \(\{u,1-u\}\) for \(u\ne0,1\). If \(v(u)=0\) the first factor vanishes. For \(v(u)>0\) the second vanishes, and for \(v(u)<0\) the two values coincide. This proves the assertion by Matsumoto's theorem \cite[Chapter~III, Theorem~6.1]{Weibel2013Kbook}. The same formula shows that the image of \(K_2(E)\) lies in \(\Lambda^2 B_E\).

By the homotopy to the segment, the image of the product loop is therefore
\[
 c\sum_{j=1}^N v(\alpha_j)\wedge v(\beta_j)
       \ \in\ \Lambda^2 B_{F'} .
\]
Contract with linear forms dual to the \(2N\) coordinate values on their span, extended to \(B\). The results are \(c\,v(\beta_j)\) and \(-c\,v(\alpha_j)\). All lie in \(B_{F'}\). Since \(c>0\) in \(\mathbf Q\), they force \(2N\leq\dim B_{F'}\leq 2d\), a contradiction. This excludes a nontrivial torus. Thus \(Q\) is unipotent. The coordinate argument at the start of this section gives class at most \(\dim Q\), which is at most \(d\) by dominance.
\end{proof}
\sourcecredit{Claude Opus 5.6 (Anthropic, effort max) gave the polynomial loops and the differential argument. Claude Fable 5.2 (Anthropic, effort max) used successive residues to treat the last step in arbitrary characteristic. The calculation here by a single valuation is by Codex (OpenAI GPT-6.3 Astra, Ultra), applying the symbol map and contraction argument of Ofek and Reichstein \cite[§§3, 6--7]{OfekReichstein2024}.}

\emph{The separable case of Steps 2 and 3.} In characteristic zero one can instead select \(U_0\) by differential rank and descend the product by separability. The argument also indicates why doing this with the same tests in characteristic \(p\) would be insufficient.

For a finite-dimensional subspace \(U\subset M\), the image \(r(x,U)\) is an irreducible constructible subset of \(V\) that contains~\(x\), and the class of \(x\) is the union of these sets. Let \(e\) be the largest rank of the derivative of \(w\mapsto r(x,w)\) at any point \((x,w)\). Choose \(U_0\) such that this rank occurs on \(V\times U_0\). Indeed a point of evaluation and the directions witnessing the rank involve only finitely many vectors. Fixing the parameter in \(U_0\) leaves a nonzero minor on a neighborhood of that \(x\). Thus the set \(V^\circ\) of \(x\) for which the rank occurs on \(\{x\}\times U_0\) is open dense in \(V\). All sets \(r(x,U)\) have dimension at most~\(e\). So for \(x\in V^\circ\) and \(U\supset U_0\) the closure \(C(x)\) of \(r(x,U)\) does not depend on \(U\), and the class of \(x\) is contained in the irreducible closed set \(C(x)\) and contains a dense constructible subset of it. As two dense constructible subsets of an irreducible variety meet, we have \(x\sim y\) if and only if \(C(x)=C(y)\), for \(x,y\in V^\circ\).

Here the rank calculation uses characteristic zero. For fixed \(x\) and finite-dimensional \(U\), the dimension of the image closure equals the transcendence degree of the field generated by the coordinate polynomials of \(r(x,-)\). A transcendence basis among them has independent differentials, since it can be extended to a separating transcendence basis of \(k(U)\). The differentials of the remaining coordinates are in their span over \(k(U)\), by separability. This computes the generic rank, which is the maximum by the minor criterion.

The projective closure of the image of \(V\times U_0\) then gives the flat family in Step~2 after shrinking. Indeed its generic fiber is again geometrically integral by the injection into the polynomial ring on the affine chart, and an open in the parametrized image meets a general fiber. Since that image is dense in the fiber, the fiber is the projective closure of \(C(x)\). Write \(\rho\) for the resulting map to the Hilbert scheme image closure \(Y\).

We shall use the following descent argument first for multiplication, then for the inverses of two maps of pairs. Let \(p\colon B\to C\) be a dominant morphism of integral varieties over \(k\). Suppose a rational map \(f\) from \(B\) to a variety is defined on a dense open and has the same value at any two closed points there having the same image in \(C\). In characteristic zero it comes from a rational map on \(C\).

Indeed, restrict to an affine open of \(B\) mapping to affine opens of \(C\) and of the target of \(f\). Write \(L=k(B)\), \(K=k(C)\). For a coordinate \(u\) of \(f\), the difference of its two pullbacks vanishes on the closed points of this open's fiber product with itself over \(C\). Hence it is nilpotent there and remains so in the localization \(L\otimes_K L\). This ring is reduced. In fact, for a transcendence basis \(t\) of \(L/K\), it is finite \'etale over \(K(t)\otimes_K L\), a localization of a polynomial ring over \(L\), since \(L/K(t)\) is finite separable. Thus \(u\otimes1=1\otimes u\). Applying a \(K\)-linear functional taking \(1\) to \(1\) to the second factor gives \(u\in K\). The coordinates in \(K\) satisfy the same equations, proving descent.

Both maps
\[
  (x,y)\longmapsto(x,m(x,y)),\qquad (x,y)\longmapsto(m(x,y),y)
\]
are dominant on \(V^2\), since \(m(x,0)=x\), \(m(0,y)=y\) give invertible differentials of the two maps at \((0,0)\). In particular \(\rho m\) is defined on a dense open of \((V^\circ)^2\). It is constant on the fibers there of \(\rho\times\rho\) by Step~1 and \eqref{eq:vi4-sch-pi1-a}. It therefore descends to a rational map \(\mu\) on \(Y^2\) with values in \(Y\). The two maps on \(Y^2\) given by
\[
  (a,b)\longmapsto(a,\mu(a,b)),\qquad (a,b)\longmapsto(\mu(a,b),b)
\]
are dominant by the corresponding assertions on \(V^2\). Restrict their common domain to a dense open in the image of the pairs \((x,y)\) on which the descent formula holds. There we can lift any two closed pairs and use cancellation in \(\pi_1(X_*(k))\). For instance, if their first coordinates and their products agree, then \([x]=[x']\) and \([x][y]=[x'][y']\), hence \([y]=[y']\). Thus each map is injective there. Descent of the identity map along each of them gives a rational inverse, the two inverse identities following by dominance. Likewise the two composites expressing associativity are defined at the generic point of \(Y^3\). Their pullbacks agree on a dense open of \(V^3\) by Step~1, since both substitutions involving \(m\) are dominant. They agree wherever both are defined by separatedness.

One can now apply the slice argument in Step~3. Over an algebraically closed field of characteristic \(p>0\), the map \(t\mapsto t^p\) on the line has differential zero, and equality of its values on two closed points forces equality of the points. Yet the coordinate \(t\) does not descend rationally through this map. The nonreduced scheme of pairs, given by \((t-u)^p=0\), explains the need for the scheme calculation in Step~3.

\emph{Using equations of bounded degree.} The parameters of Step~2 can also be constructed without projective closure. Choose generators \(H_j(x,y)\) of the ideal of \(Z\), and let \(B\) be the vector space of polynomials in \(y\) of degree at most the largest of their \(y\)-degrees, taking degree zero if the ideal is zero. Consider
\[
 D_x=\ker\bigl(B\longrightarrow k[U_0],\quad
                    b\longmapsto b(r(x,w))\bigr).
\]
The right hand side of the substitution has bounded degree in \(w\), uniformly in \(x\) and \(b\in B\). The matrix of this linear map therefore has finite size and polynomial entries in \(x\). On the dense open \(V^\circ\) where the preceding conditions hold and the rank is maximal, its kernel is a subbundle of the constant bundle with fiber \(B\). For the density assertion here, use the dense open contained in the image of \(\Phi_{U_0}\) itself. Then \(D_x\) is exactly the space of equations in \(B\) of \(Z_x\). It cuts out \(Z_x\), since it contains the \(H_j(x,-)\).

The corresponding map to a Grassmannian records exactly the same classes on the open. Take the reduced closure of its image and shrink as before. On the resulting fiber product the kernel bundles at \(x\) and \(y\) agree. The equation \(H_j(x,-)\) is a section of the first bundle by \(H_j(x,r(x,w))=0\). As a section of the second it vanishes on \(r(y,w)\), hence at \(y\) by setting \(w=0\). This gives \(H_j(x,y)=0\) scheme-theoretically for every \(j\). Conversely, on the reduced relation the two kernels agree by equality on its dense set of related pairs. Thus this construction gives the same fiber product needed for descent.

\hypertarget{vi4-sch-edge-sheaf}{}\emph{The group sheaf and the two sections.}
Return to (G), (G$'$) and (H) on typescript pp.~470--471 \cite[scans~29--30]{GrothCote134-7}. Let \(k\) be a field and \(V=X_1\) a scheme, with \(X_*\) as in Definition~\ref{def:vi4-sch-kan}. Write
\[
 P(R)=\pi_1(X_*(R)),\qquad R\text{ a }k\text{-algebra}.
\]
The fppf sheaf associated to \(P\) is represented by a smooth connected split unipotent group \(Q\) over \(k\). In characteristic zero the same is true for the \'etale topology. The fpqc sheaf is \(Q\) in all characteristics. The map \(\rho\colon V\to Q\) is smooth and surjective. These assertions about the quotient sheaf commute with arbitrary extension of the ground ring from \(k\).

In particular, when \(P\) itself is an fppf sheaf, or an \'etale sheaf in characteristic zero, we obtain (G) and (G$'$) in \(U(k)\) and after base change. To see the extra issue in (H), write \(D=V\times_Q V\). The map \(P(R)\to Q(R)\) is bijective for every \(R\) precisely when both maps below have sections as maps of schemes, the second for some finite-dimensional \(U\subset M\) in Step~1.
\[
 V\xrightarrow{\rho}Q,\qquad
 \Phi_U\colon V\times W(U)\longrightarrow D,\quad
          (x,w)\longmapsto(x,r(x,w)).
\]
In this case \(D\) is a retract of a trivial affine space bundle over \(V\). Obtaining (H) still calls for product coordinates on \(V\) over \(Q\), which we shall obtain for relative dimension at most one.

\emph{Smoothness.} Choose the coordinates and the polynomial operations of Step~1 over \(k\). First work over \(\bar k\) and denote the group and map of Theorem~\ref{thm:vi4-sch-pi1} by \(Q_{\bar k}\) and \(\rho_{\bar k}\). We will descend them below. Over \(\bar k\) we temporarily omit the subscripts. The map \(\rho\) has surjective differential on a dense open. Here the calculation with schemes in Step~3 is essential. On the open of that calculation the generic fiber of the first projection
\[
 V^\circ\times_{Q_{\bar k}} V^\circ\longrightarrow V^\circ
\]
is an open subscheme of the geometrically integral generic fiber in Step~2. It contains the diagonal point, so is geometrically integral. It is the generic fiber of \(V^\circ\to Q_{\bar k}\) extended from \(\bar k(Q_{\bar k})\) to \(\bar k(V)\). Thus the latter generic fiber is geometrically reduced already over its field of definition, as one sees by passing to an algebraically closed overfield and using faithful flatness. By the smooth locus criterion \cite[Tag~056V]{StacksProject} this fiber has a smooth dense open. The source is flat over the generic point of the target, so the fiber criterion for smoothness \cite[Tag~00TF]{StacksProject} gives smoothness at the generic point of the source. Thus the differential has full target rank there.

Fix \(x\in V(\bar k)\). For parameters \(c,w\) put \(T(z)=r(m(z,c),w)\). Its differential in \(z\) at \(x\) is invertible for \(c=w=0\). As the parameters vary, \(T(x)\) runs through every edge over \(\bar k\). Indeed, to reach \(a\), take \(c=q(x,a)\), then choose \(w\) by Step~1. Choose one such \(a\) in the open of full rank and restrict \(w\) to a finite-dimensional subspace containing this witness. Our two conditions on \(c,w\) are now nonempty open conditions on one affine space. Satisfy them simultaneously. Since
\[
 \rho(T(z))=\rho(z)\rho(c)
\]
on closed points, hence as morphisms, differentiation proves surjectivity of \(d\rho_x\). This holds at every closed point. Both varieties are smooth, so \(\rho\) is smooth by the Jacobian criterion. It is surjective by Step~4.

\emph{The ground field.} Take the subalgebra \(B\subset k[V]\) of polynomials \(b\) satisfying
\[
 b(r(x,w))=b(x)
\]
as an identity on \(V\times W(U)\) for every finite-dimensional \(k\)-subspace \(U\subset M\). This prescription commutes with field extension. Indeed each polynomial over the extension is a finite sum with linearly independent scalar coefficients and polynomials over \(k\). One tests each summand over \(k\), and every finite list of extended parameters is supported on some such \(U\).

We claim \(B\otimes_k\bar k=\bar k[Q_{\bar k}]\) inside \(\bar k[V]\). Invariance means equality on every pair of closed points with equal image. The scheme of pairs is smooth, by the preceding paragraph, so equality holds on the whole fiber product. Faithfully flat descent of functions now proves the claim \cite[Tag~023Q]{StacksProject}. In particular \(B\) is finitely generated. It suffices to take the finitely many polynomials occurring in expansions of generators after extension and use faithful flatness. The maps \(m\), \(x\mapsto q(x,0)\) and the origin induce
\[
 B\longrightarrow B\otimes_k B,\qquad
 B\longrightarrow B,\qquad B\longrightarrow k .
\]
For example \(m^*b\) belongs to \(B\otimes_k B\) since it does so after extension by \eqref{eq:vi4-sch-pi1-c}. These maps satisfy the Hopf identities by the same test. Thus \(Q=\Spec B\) and \(V\to Q\) descend the desired group and smooth surjection. In particular \(P\to Q\) is a homomorphism on every algebra by Step~1 and the polynomial identities.

\emph{Which pairs become equal locally?} The scheme \(D\) is geometrically integral. Indeed, it is smooth, and over \(\bar k\) its closed points form the directed union of the images of the maps \(\Phi_U\) by Step~1. These images are irreducible. Here it suffices to extend subspaces defined over \(k\), since each witness uses only finitely many vectors. Choose \(U\) maximizing the dimension of the image closure. Its closure contains all the others by directedness, so \(\Phi_U\) is dominant. Generic flatness and openness give a nonempty open \(D^0\subset D\) over which it is faithfully flat of finite presentation \cite[Tags~052A and~01UA]{StacksProject}. In characteristic zero one may instead take a smooth surjective restriction over such an open, by applying the same generic smoothness argument to \(\Phi_U\) and taking the image of its smooth locus.

We can move \emph{any} pair into this open, keeping track of its classes. Over \(D\) consider the two edges
\[
 x'=r(m(x,c),w),\qquad y'=r(m(y,c),v).
\]
They still give a point of \(D\). Requiring this point to lie in \(D^0\) cuts out an open of the product of \(D\) with the parameter space for \(c,w,v\). As \(w,v\) range over finite-dimensional subspaces these opens cover \(D\) by smooth projections. To verify coverage take any closed geometric pair \((x,y)\) and any \((a,b)\in D^0(\bar k)\). The class of \(c=q(x,a)\) takes both classes to \([a]=[b]\) by right multiplication. Independent witnesses \(w,v\) then give \(x'=a,\ y'=b\). The images of the projections are open and thus cover, since any nonempty closed complement would have a geometric closed point.

On this cover the pair in \(D^0\) has an fppf local witness by \(\Phi_U\). In characteristic zero it even has an \'etale local witness, since smooth surjections have \'etale local sections \cite[Tag~055U]{StacksProject}. Cancelling the common class of \(c\) on the right gives \([x]=[y]\) locally. This proves local injectivity. Smooth surjectivity of \(\rho\) gives local surjectivity already for the \'etale topology. Hence the associated sheaf is \(Q\) in the stated cases. The local witnesses also work for the fpqc topology, where \(Q\) is a sheaf. Pulling back these covers and identities proves the base change assertion, including on nonreduced algebras.

\emph{The coordinates and the sections.} The group \(Q\) is unipotent since it is so geometrically. By the structure theorem of Tits its quotient by its largest smooth connected split normal subgroup is wound, so every map from the affine line to that quotient is constant \cite[14.69--14.75]{MilneAG2017}. For infinite \(k\), apply this to every line through the origin in \(V\). The \(k\)-points are dense, and \(V\to Q\) is surjective, so the quotient is trivial. For finite \(k\) this follows from perfectness. Thus \(Q\) is split and has affine space as its underlying scheme. Indeed, a split unipotent group has a series with successive quotients \(\mathbb G_{\mathrm a}\), and its torsors over affines are trivial by lifting a section successively through the additive quotients \cite[Example~2.72]{MilneAG2017}. Apply this to the projection to the first quotient and use induction. Compare Conrad \cite[Theorem~3.7 and Corollary~3.9]{ConradSolvableGroups}. Translating the origin yields pointed coordinates, with a polynomial group law. In particular the nilpotence class of \(Q(R)\) on any algebra is bounded by \(\dim Q\leq\dim V\), by the polynomial identity at the beginning of the section.

If \(P=Q\), lift the universal point over \(k[Q]\) to an edge. This gives the first section. Over \(k[D]\) the universal pair has equal classes, so Step~1 supplies a witness in \(M\otimes_k k[D]\). This single tensor sum uses just finitely many vectors. Their span gives \(U\) and the second section. Conversely, the first section gives surjectivity of \(P(R)\to Q(R)\) and the second gives injectivity for every \(R\). Both maps for the retraction of \(D\) preserve the first projection.

The Frobenius example explains the need to distinguish these maps. Every class is killed by adjoining a \(p\)-th root, so \(Q\) is trivial. The first map has a section and every pair belongs to \(D\). For \(d_2=x\) and \(d_0=0\) the middle face is \(x-u^p\). The second map with the full parameter line is therefore \((x,u)\mapsto(x,x-u^p)\). The pair of edges \(0,t\) over \(k[t]\) becomes related on adjoining a root of \(u^p=-t\), a finite free cover of the line. It has no witness even over a separable extension of \(k(t)\), since the order of \(t\) at zero is one. Even over a perfect field this \'etale sheaf fails (G). Indeed a group object of \(U(k)\) with just the identity over \(k\) would have underlying module zero, whereas \(t\) has nonzero class over \(k[t]\). See also the flat torsor in Section~\ref{sec:vi4-sch-stacks}.

\emph{When do \'etale witnesses suffice?}
Write \(h=\dim V-\dim Q\). In arbitrary characteristic the map from the \'etale sheaf associated to \(P\) to \(Q\) is an isomorphism if and only if, for some finite-dimensional \(U\subset M\), the differential of \(r(x,w)\) in the \(w\) variables has rank \(h\) at some geometric point of \(V\times W(U)\).

Indeed if the map of sheaves is an isomorphism, the generic pair of \(D\) has equal classes locally for the \'etale topology. Hence it has a witness over a finite separable extension of \(k(D)\), by taking a point of the cover. Choose \(U\) containing the finite support of the witness. Spread the extension over a nonempty open of \(D\) by clearing denominators in a monic minimal polynomial of a primitive element and inverting its discriminant. Shrink the open so that all witness coordinates, written in the power basis, are regular on this finite \'etale cover. The equations hold there since the algebra of the cover embeds in its generic fiber. The projection of the cover now factors through \(\Phi_U\), so the latter has surjective differential somewhere. On the first coordinate \(\Phi_U\) is the identity. Vertically the target has dimension \(h\), since \(D\to V\) is a base change of \(\rho\). This gives the rank assertion.

Conversely, this rank makes \(\Phi_U\) smooth near that point. Indeed both schemes are smooth over \(k\) and on small affine neighborhoods the pullback of the cotangent bundle of \(D\) injects as a summand of that of the source. For a lifting problem across a square-zero ideal first lift over \(k\). The discrepancy on \(D\) is a derivation into the ideal. Extend it to the source by the splitting and subtract it from the lift. This proves formal smoothness and finite presentation gives smoothness \cite[Tag~00TN]{StacksProject}. Its smooth locus thus maps onto a nonempty open. Use this open for \(D^0\) above. Both the motion of the pair and the choice of a witness now have \'etale local sections. This proves the equivalence. In the Frobenius example \(h=1\) and the rank is zero everywhere. For \(u^p-u\) it is one.

Even if the rank condition fails in characteristic \(p\), the map of \'etale sheaves is bijective on every \emph{perfect test algebra} \(R\). To see this, take a closed point of the generic fiber of a dominant \(\Phi_U\). Its residue field is finite over \(k(D)\). For some \(q=p^e\) all \(q\)-th powers of the witness coordinates lie in the separable part of this extension. Spread these powers and the equations raised to the \(q\)-th power over a finite \'etale cover of an open as before. Move the given pair into that open \'etale locally. Every \'etale algebra over \(R\) is perfect by relative Frobenius \cite[Tag~0EBS]{StacksProject}, so the powers have unique roots and the equations hold by injectivity of Frobenius. This proves local equality on the small \'etale site of \(R\). Local representatives already exist by smoothness of \(\rho\), hence glue uniquely in the associated sheaf. A perfect ground field alone does not impose this condition on \(R\), as \(R=k[t]\) illustrates.

\emph{The projection in relative dimensions zero and one.}
When \(h\le1\) the map \(\rho\) is a product over \(Q\) in every characteristic. Thus under (G) we get (H) in these dimensions. Fix any point of \(Q\) with residue field \(K\), including the generic point. Its fiber \(C\) is smooth and affine. Over \(\overline K\) every two points are joined by a witness, since the fppf cover giving a witness has a rational point over an algebraically closed field. Starting at a fixed point \(x\), the images \(r(x,W(U))\) are irreducible and directed, so their union is dense and the geometric fiber is irreducible. For \(h=0\) we obtain a surjective universally injective \'etale map, hence an isomorphism \cite[Tag~025G]{StacksProject}.

Suppose \(h=1\). Choose a witness \(w\) from \(x\) to a distinct point. Then \(t\mapsto r(x,tw)\) gives a nonconstant polynomial map from the line to \(C_{\overline K}\). In characteristic \(p\), if all coordinate derivatives vanish, write the coordinates as polynomials in \(t^p\) and replace \(t^p\) by a variable. This preserves the equations since the substitution is injective. Iterate until a derivative is nonzero. We get a separable map from the projective line onto the smooth projective completion. Riemann--Hurwitz gives genus zero, so this completion is a projective line \cite[Tags~0BY1, 0C1B and~0C6U]{StacksProject}. The boundary is nonempty by affineness and only infinity can map to it. Thus the geometric fiber is an affine line.

The coordinate must still descend to \(K\). By smoothness choose \(x\) over a finite separable extension \(L/K\) \cite[Tag~056U]{StacksProject}. Take a finite \(U\) defined over \(k\) such that \(r(x,-)\) is nonconstant geometrically. This embeds \(L[C_L]\) into a polynomial ring over \(L\). After extension to \(\overline K\) the image is \(\overline K[g]\) for a polynomial \(g\) of positive total degree \(a\). Intersection with the space of polynomials of degree at most \(a\) commutes with field extension, being a kernel. Geometrically it is the span of \(1,g\), so already over \(L\) it contains a nonconstant \(z\). This is an affine-linear change of \(g\) over \(\overline K\), hence generates over \(L\) by faithful flatness.

Over a finite Galois closure \(N/K\) the span of \(1,z\) is stable, since any two coordinates on a polynomial line over a field differ by an affine-linear change. It descends to dimension two over \(K\) by Galois descent. A nonconstant element of the descended space generates \(K[C]\), again by faithful flatness. This proves the assertion at every residue field. Since \(Q\) is an affine space, the affine-line case of Remark~\ref{rem:vi4-sch-submersions} now gives a global product by the theorem of Kambayashi and Wright \cite[p.~672]{KambayashiWright1985}. It supplies the first section. It cannot by itself supply the second, as the Frobenius example shows.
\sourcecredit{Codex (OpenAI GPT-6.3 Astra, Ultra) deduced the differential criterion, the statement for perfect test algebras and the consequence for line fibers for this series.}

To\"en obtains unipotent homotopy sheaves for an affine stack from a cohomologically connected augmented cosimplicial algebra \cite[v6, Th\'eor\`eme~2.4.5]{Toen2006}. His tower controls all positive degrees. Here we use only edges, triangles and the Kan condition. We get smoothness and finite type in degree one without assuming that the whole stack is affine.
\sourcecredit{The question and the distinction between (G) and (H) are Grothendieck's. The argument from the geometric group to the sheaf, with the two sections, is by Codex (OpenAI GPT-6.3 Astra, Ultra).}

If \(X_*\) is the classifying complex of an algebraic group, the theorem says that an algebraic group is unipotent if its underlying variety is an affine space, and we recover Lazard's theorem in every characteristic. Finite dimension enters both in constructing the family of closures and in bounding the number of parameters needed for the loop invariant. The question of nilpotence for schematic Kan complexes with \(X_1\) a scheme over an arbitrary ground ring remains open here.

\hypertarget{vi4-sch-extra-projection}{}\emph{The extra condition on the projection.}
In (H) on typescript p.~471 \cite[scan~30]{GrothCote134-7}, Grothendieck considers imposing a submersion onto the fundamental group in addition to the Kan condition. This is an independent condition. Even when every horn map is a product projection in suitable coordinates and (G) and (G$'$) hold before sheafification, (H) can fail. The distinction persists for an edge map with affine spaces as all its residue-field fibers.

Here is how to use the cancellation examples of Remark~\ref{rem:vi4-sch-submersions}. Let \(Q=\mathbb G_{\mathrm a}^b\) and suppose that \(f\colon E\to Q\) is a morphism from a finite-dimensional affine space with an isomorphism
\[
 E\times\mathbf A^1\simeq Q\times\mathbf A^a
 \quad\text{over } Q,\qquad a\ge1.
\]
Only the first factor on the left enters the map to \(Q\). Setting the free coordinates on the right equal to zero gives a section \(j\) of \(f\) after projection to \(E\). Use \(e=j(0)\) as the distinguished edge.

Start with the nerve \(BQ\). An \(n\)-simplex consists of \(n\) successive increments in \(Q\). Write \(q_{ij}\) for their sum from vertex \(i\) to vertex \(j\). To form \(X_n\), give each edge \(i<j\) an independent lift \(x_{ij}\in E\) of \(q_{ij}\), and each triangle \(i<j<l\) an independent scalar \(t_{ijl}\). Restrict labels along order-preserving maps. An edge that collapses gets \(e\), and a triangle with repeated vertices gets zero. These rules compose, since repetition persists under further identification. They define schemes and morphisms by products and pullbacks. In particular \(X_0=*\) and \(X_1=E\).

The scalar on a triangle has a specific use. For \(n\ge2\) take one of the free scalar coordinates. Over the base \(Q^n\) use the displayed isomorphism, pulled back by \(q_{ij}\), to replace the first edge lift and that scalar by \(a\) free coordinates. One of them serves for the next edge, and so on. With \(N=\binom{n+1}{2}\), \(T=\binom{n+1}{3}\), this gives
\[
 X_n\simeq Q^n\times\mathbf A^{(a-1)N+T}.
\]
Thus all components are smooth unipotent bundles. No compatibility among these choices of coordinates is needed.

In dimension one a horn map is the projection to a point. In dimension two the two given edges determine the three increments by \(q_{02}=q_{01}+q_{12}\), using subtraction for the outer horns. The missing lift together with the triangle scalar is a product factor \(\mathbf A^a\) by the same isomorphism over the prescribed pair. In dimension three the horn specifies every edge and all but one triangle. The missing additive identity follows from the other three, since the alternating sum of the four triangle boundaries vanishes. Only one scalar is free. The target is again an affine space by the preceding calculation with three scalars. Above dimension three every edge and triangle is present, so the filler is unique. All the descriptions work over arbitrary algebras. This proves the claimed horn condition.

The projection \(X_*\to BQ\) has a simplicial section giving each edge the lift \(j(q_{ij})\) and each triangle zero. There is a simplicial homotopy over \(BQ\) from the identity to the composite through this section. For a cut \([n]\to[1]\), replace a label by its value on the section if its first vertex maps to \(1\), and leave it alone otherwise. This commutes with restriction, including repeated vertices, precisely because \(j(0)=e\) and degenerate triangles have label zero. The homotopy fixes the section. Thus \(\pi_1(X_*(R))=Q(R)\) naturally and the map on edges is \(f\). Equivalently, two lifts of the same increment are related by a triangle with third edge \(e\), and triangles impose addition. The nerve itself has the identity for (H). Hence (H) can even distinguish two simplicially homotopy equivalent presentations.

\emph{An example over each field.} Take \(E=Z\times\mathbf A^1\) and \(f\) the second projection, where \(Z\) is not an affine space but \(Z\times\mathbf A^1\) is one. The additional line trivializes \(f\) by switching the two lines, as in \cite[v1, proof of Corollary~2.7.4]{AsokDuboulozWendtWittich2026}. A fiber of \(f\) over \(0\) is \(Z\), ruling out (H).

For instance in characteristic \(p>0\) put \(s=p+1\) and take Asanuma's threefold
\[
 Z\colon x^2y+z^{p^2}+t+t^{sp}=0 .
\]
Gupta \cite[v2, Theorems~1.1 and~3.8, Proposition~3.6]{Gupta2014} gives the cylinder statement of Asanuma and proves nonisomorphism with affine space. Here \(p^2\nmid sp\), \(sp\nmid p^2\) and the exponent of \(x\) is greater than one. In her proof a first filtration shows that if an invariant lies outside \(k[x,z,t]\), its initial form has a factor \(y\). Factorial closure and a second filtration would then fix \(y\) on the graded hypersurface with the term \(t\) dropped, excluded by her Lemma~3.5. Thus the invariant rings of nontrivial additive actions together generate a proper subalgebra, whereas translations give the whole polynomial ring.

For clarity one can write the cylinder coordinates directly. Put
\[
 A(v)=-v-v^{sp},\qquad B(v)=v^{p^2},\qquad
 h(z,t)=-z-(-z^p-t^s)^s .
\]
On \(z^{p^2}+t+t^{sp}=0\), the element \(d=-z^p-t^s\) satisfies \(d^p=t\) and \(h^p=d\). Thus \(A(h)=z,\ B(h)=t\) there. Conversely \(h(A(v),B(v))=v\). With \(w\) the stabilizing coordinate take
\[
 x,\qquad v=h(z,t)+x^2w,\qquad
 z_1=(z-A(v))/x^2,\qquad t_1=(t-B(v))/x^2 .
\]
The two quotients are polynomials on the cylinder by reduction modulo \(x^2\). Recover \(z,t\) from these equations, \(y\) from the equation of \(Z\), and \(w\) from the equation for \(v\). The last two numerators are divisible by \(x^2\) by the same identities. These are inverse substitutions, as is already seen on inverting \(x\) since the rings are domains.

\emph{Affine fibers as well.} Over a field of characteristic zero take the second map in \cite[Corollary~7.1]{OpenAICancellation2026}. OpenAI works over \(\mathbf C\). For the noncancellation input over \(k\) we use Asok, Dubouloz, Wendt and Wittich \cite[v1, Example~2.4.9(i), Theorem~2.4.12]{AsokDuboulozWendtWittich2026}. In their notation take \(\varphi=z+1,\ n=r=a_1=\ell=1,\ e=2\). The polynomial \(\varphi(0,z)\) is nonconstant and squarefree with nonzero constant term. Writing \(p\) now for the base coordinate, use
\[
 x=s^2+u^3+p^2F,\qquad H=x^2F-(1+2sx)J-p^2J^2-pu,
\]
and take \(f=(p,H)\) on \(E=\mathbf A^5\) with coordinates \(p,s,u,F,J\). The restriction over the axis \(H=0\) has total space the fourfold of that example. The containment of kernels of nonzero locally nilpotent derivations in the first modification \cite[v1, Proposition~2.5.6]{AsokDuboulozWendtWittich2026} makes its Derksen invariant proper, while coordinate translations generate the entire ring in affine four-space. Consequently \(f\) cannot be a product projection.

We check the stronger input the horn calculation needs, a trivialization \emph{over the plane} after adjoining one variable. Use the coordinates in OpenAI's proof of Proposition~2.2 \cite[pp.~5--8]{OpenAICancellation2026} and the substitution in \cite[v1, Theorem~2.1.19 and Lemma~2.5.10]{AsokDuboulozWendtWittich2026}. Where \(p\) is invertible set
\[
 y=s+x(x-u^3),\qquad z=sx+p^2J,\qquad
 xy-z(z+1)=p^2(H+pu).
\]
Here \(x,y,z,u\) are coordinates over \(k[p,p^{-1}]\), since one recovers \(s\) first, then \(F,J\). Thus \(H\) can replace \(u\). To treat \(p=0\) put \(x_0=s^2+u^3\) and use, over the whole base, the coordinates
\[
 L=x_0^2 F-(1+2sx_0)J,\qquad M=(1-2sx_0)F+4s^2J.
\]
The determinant is one and \(H\equiv L\bmod p\). This verifies that all residue-field fibers are affine three-spaces. It also gives smoothness, by the relative Jacobian criterion.

The derivation \(\delta=-p^2\partial_u\) fixing \(p,x,y,z\) restricts to the polynomial ring before localization, since
\[
 \delta s=-3p^2xu^2,\qquad \delta F=(3+6sx)u^2,\qquad
 \delta J=3x^2u^2 .
\]
It is locally nilpotent by localization, and \(\delta H=p^3\). Thus \(\exp(w\delta)\) fixing \(w\) sends \(H\) to \(h=H+p^3w\). Over \(C=k[p,s,u,M]\) choose \(K\) lifting a substitution inverse of \(L\mapsto H(L)\) modulo \(p^3\). Such an inverse exists since substitution differs from the identity by an operator raising the \(p\)-adic filtration. Then
\[
 (L,w)\longmapsto(h,v),\qquad v=(L-K(h))/p^3
\]
is a polynomial change of coordinates over \(C\). In fact \(L=K(h)+p^3v\) and \(w=(h-H(L))/p^3\), with divisibility in both directions given by the inverse substitutions. Applying \(\exp(-w\delta)\) to the resulting coordinates exhibits the original pair \(p,H\) as part of a coordinate system in six variables. This is precisely the required product over \(Q=\mathbf A^2\). It supplies all horn projections and a section, although \(f\) itself fails (H).
\sourcecredit{The question is Grothendieck's. The retraction in Remark~\ref{rem:vi4-sch-submersions} and the cancellation results cited there supply the starting examples. The construction with a free scalar on each triangle, the homotopy and the application to (H) are by Codex (OpenAI GPT-6.3 Astra, Ultra). The displayed stabilization uses the calculations of OpenAI and of Asok, Dubouloz, Wendt and Wittich cited above.}

There is another way to vary the hypothesis of formula~(E). Retain a group law and take an inverse limit of affine spaces over a field \(K\). For the coordinate projections the limit is \(\Spec K[x_1,x_2,\ldots]\). On an algebra \(R\) this gives \(\prod_{i\ge1}R\), whereas \(W(\bigoplus_{i\ge1}K)\) gives \(\bigoplus_{i\ge1}R\). Cha{\l}upnik and Kowalski \cite[Theorem~2, Corollary~4.2]{ChalupnikKowalski2002} prove that a group scheme on the former space is an inverse limit of unipotent algebraic groups.

Here is the role of the group law in their argument. A finitely generated Hopf subalgebra gives an algebraic quotient. Its generators use only finitely many of the \(x_i\), and these variables in turn belong to a larger finitely generated Hopf subalgebra \cite[Lemma~2.2 and p.~311]{ChalupnikKowalski2002}. Thus the epimorphism between the two algebraic groups factors, as a map of varieties, through a finite affine space. Both groups are geometrically integral since their algebras embed after scalar extension in a polynomial algebra.

To see why such a quotient is unipotent, work over an algebraic closure. It has no nontrivial character, since a unit on affine space is constant. Its reductive quotient is therefore semisimple, since the quotient of a connected reductive group by its derived group is a torus. If nontrivial, it admits an almost simple quotient \(S\) by dividing out all but one of its almost simple factors. Write \(H\) for the source of the original epimorphism. The unipotent radical of \(H\) maps trivially to \(S\). Of the almost simple factors of \(H/R_uH\), one must map onto \(S\) by an isogeny \cite[Theorem~21.51 and Proposition~21.60]{MilneAG2017}. With \(\F_\ell\) coefficients in \'etale cohomology and \(\ell\) prime to the characteristic and the degree of the isogeny, this gives an injection
\[
 H^*(S,\F_\ell)\longrightarrow H^*(H/R_uH,\F_\ell)
                    \longrightarrow H^*(H,\F_\ell).
\]
Indeed, restriction to the factor gives the isogeny pullback, injective by the proof of \cite[Proposition~3.3]{ChalupnikKowalski2002}. For the second arrow, the torsor under \(R_uH\) splits as a variety by successive additive torsors over an affine base. Its fiber is an affine space.

One can carry out the flag variety argument of \cite[Proposition~3.4]{ChalupnikKowalski2002} directly on \(S\). For a Borel subgroup \(B\), the map \(S\to S/B\) is a \(B\)-torsor. On \'etale trivializations the higher direct images are constant with stalks \(H^j(B,\F_\ell)\) by smooth base change for the projection of a product. The transition maps are translations. They act trivially by the K\"unneth formula and connectedness of \(B\), so the sheaves are constant globally. Write \(a=\dim(S/B)>0\) and let \(b\) be the largest index with \(H^b(B,\F_\ell)\ne0\). Since \(S/B\) is smooth and projective \cite[§17f]{MilneAG2017}, \(H^{2a}(S/B,\F_\ell)\ne0\). The term of bidegree \((2a,b)\) in the Leray spectral sequence survives, since an incoming differential starts above row \(b\) and an outgoing one ends beyond column \(2a\). Thus the displayed injection is nonzero in positive degree. This contradicts the factorization through affine space, whose positive cohomology vanishes \cite[p.~109, Theorem~20.1, Remark~22.3(b) and Theorem~24.1]{MilneLecturesEC221}.

The classes of these unipotent quotients need not have a common bound. Take the product over \(m\ge2\) of the upper unitriangular groups of size \(m\). It has countably many free coordinates. With \(u_{ij}=1+E_{ij}\), where \(E_{ij}\) is a matrix unit, one has \([u_{ij},u_{jk}]=u_{ik}\) for \(i<j<k\). Successive brackets along the first superdiagonal give \(u_{1m}\ne1\) in length \(m-1\). On the other hand, the morphism \(X_1\to Q\) constructed in Step~4 above starts from an affine space with no given group law. The epimorphism of algebraic groups needed in this argument is missing. This is why the proof there has to study the quotient itself.

\subsection*{Nilpotent groups}

If one wants to admit homotopy types with a nilpotent fundamental group, one has to know the relation between nilpotent groups and the group objects of \(U(\Z)\). Grothendieck asks for it on scan~31 and refers to an earlier page \cite[scan~24]{GrothCote134-6}. There he remembers the hope that a nilpotent group, finitely presented and without torsion could be realized canonically as the integral points of an affine nilpotent group scheme of finite type over \(\Z\). He doubts his recollection of the integral assertion. One would only find an algebraic group over \(\Q\), and recover the discrete group only up to commensurability.

A single bound \(c\ge1\) on the nilpotency class gives such a construction, functorial for all homomorphisms between groups of class at most~\(c\). The schemes are smooth. Their fibers can be disconnected in small characteristics. If we insist on connected fibers as well as smoothness and unipotent generic fiber, passage to a subgroup of finite index is sometimes necessary.

This applies in particular to group objects of \(U(\Z)\) represented by schemes. Indeed, if \(W(M)\) is represented by \(X\), consider the lifts of zero to the square-zero extensions \(\Z\oplus N\). They give \(M\otimes N\) on the one hand and \(\Hom_{\Z}(0^*\Omega_{X/\Z},N)\) on the other. Thus tensoring with \(M\) preserves injections and arbitrary products. The former property gives torsion-freeness. For the latter, lift the tuple of all elements of \(M\) to \(M\otimes\prod_{m\in M}\Z\). The finitely many first factors in a tensor expression for the lift generate \(M\). So \(M\) is free of finite rank and \(X\) is an affine space.

With numerical polynomials in place of polynomials with integral coefficients one can work without a bound on the class. By Lazard's theorem and an argument of Ekedahl the underlying group of a group object in the category of numerical schemes is finitely generated, torsion-free and nilpotent. Conversely, every such group \(\Gamma\) has a unique numerical structure compatible with the group law \cite[\S5, Lemma~5.2, Proposition~5.3 and Theorem~5.4]{Ekedahl2002}. The product in suitable coordinates goes back to P.~Hall (see \cite[\S10, especially Definition~10.3]{Ivanov2026Localizations}). A function \(\Gamma\to\Z\) is numerical if its linear extension vanishes on a power of the augmentation ideal of \(\Z[\Gamma]\). These functions form a Hopf algebra. Unless \(\Gamma=1\), it cannot be finitely generated as a ring. Indeed in numerical coordinates finitely many generators would involve only finitely many primes in their denominators, whereas \(\binom{T}{p}\) in one coordinate requires \(p\) for each prime~\(p\). We obtain a scheme of finite type by bounding the degrees of the generators.

\begin{definition}\label{def:vi4-sch-degree}
Let \(\Gamma\) be a group and \(I\) the augmentation ideal of \(\Z[\Gamma]\). A function \(f\colon\Gamma\to\Z\) has \emph{degree at most~\(d\)} if its linear extension to \(\Z[\Gamma]\) vanishes on \(I^{d+1}\). For \(c\ge1\) let \(B_c(\Gamma)\) be the ring that is generated by the functions of degree at most \(c\), and \(G_c(\Gamma)=\Spec B_c(\Gamma)\).
\end{definition}

Ekedahl \cite[\S5, before Lemma~5.1]{Ekedahl2002} credits Passi \cite{Passi1968} with these functions. See also Passi's companion paper \cite{Passi1968Polynomial}. For \(\Gamma=\Z\) they are the polynomials with rational coefficients and integral values of degree at most~\(d\). So \(G_1(\Z)=\mathbb G_{\mathrm a}\), and \(G_2(\Z)\) is the curve \(2e=t^2-t\) in the affine plane, with \(e=\binom t2\). Its fiber over \(\F_2\) consists of two lines. The two lines are disjoint, given by \(t=0\) and \(t=1\). Thus even this model of \(\Z\) falls outside the connected-fiber hypothesis in Waterhouse's result \cite[p.~256]{Waterhouse1982Polynomial}. Smoothness alone would not give polynomial coordinates over \(\Z\).

\begin{theorem}\label{thm:vi4-sch-nilpotent}
Let \(c\ge1\), and let \(\Gamma\) be a finitely generated torsion-free nilpotent group of class at most~\(c\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(G_c(\Gamma)\) is a smooth affine group scheme over \(\Z\), nilpotent of the same class as~\(\Gamma\). Its generic fiber is unipotent, and \(\Gamma\to G_c(\Gamma)(\Z)\) is an isomorphism. Over \(\Z[1/c!]\) the scheme \(G_c(\Gamma)\) is an affine space.
\item \(\Gamma\mapsto G_c(\Gamma)\) is a fully faithful functor from the category of these groups to the category of group schemes over~\(\Z\).
\item A subgroup of finite index in \(\Gamma\) is isomorphic to the group of integral points of a group law on an affine space over \(\Z\) that is given by polynomials with integral coefficients.
\end{enumerate}
\end{theorem}

\sourcecredit{Ekedahl \cite[Theorem~5.4(ii)--(iii)]{Ekedahl2002} gives the equivalence for numerical groups, the Hopf algebra of all numerical functions and the bijection on integral points. Smoothness and the description over \(\Z[1/c!]\) here concern the subring \(B_c(\Gamma)\). For (c) see Stasinski and Voll \cite[Remark~2.4]{StasinskiVoll2014}. Claude Opus 5.6 (Anthropic, effort max) gave the bounded-degree construction, the rank-two lemma below and the class-three obstruction. Codex (OpenAI GPT-6.3 Astra, Ultra) supplied the comparison of bounds, the square-zero argument and the comparison with Porter and Suciu, including the telescope example.}

The bound in (b) is common to source and target. For example, include \(\Z\) in the integral upper unitriangular group \(H\) of size three by \(t\mapsto 1+tE_{12}\). If \(x\) is the upper entry in position \((1,2)\), then \(\binom x2\) has degree two since \(x\) is additive. Its restriction \(\binom t2\) does not belong to \(B_1(\Z)=\Z[t]\). No morphism \(G_1(\Z)\to G_2(H)\) can induce that inclusion on integral points, since the integers are dense in the rational affine line. Taking \(G_2\) on both sides gives the morphism.

\begin{theorem}\label{thm:vi4-sch-class-three}
Let \(\Gamma\) be the group with the generators \(x,y,z,w\) and the relations \([x,y]=z\), \([x,z]=w\) and \([x,w]=[y,z]=[y,w]=[z,w]=1\). It is torsion-free and nilpotent of class three. There is no smooth affine group scheme over \(\Z\) with connected fibers and unipotent generic fiber whose group of integral points is isomorphic to~\(\Gamma\). In particular \(\Gamma\) is not the group of integral points of a group law on an affine space over \(\Z\) that is given by polynomials with integral coefficients.
\end{theorem}

If \((t,b,c,d)\) stands for \(y^bz^cw^dx^t\), the product of this group is
\begin{equation}\label{eq:vi4-sch-filiform}
  (t,b,c,d)(t',b',c',d')=\bigl(t+t',\ b+b',\ c+c'+tb',\ d+d'+tc'+\tbinom t2b'\bigr).
\end{equation}
With the additional coordinate \(e=\binom t2\), for which \(e(gg')=e(g)+e(g')+tt'\), it becomes a smooth group scheme over \(\Z\) with the equation \(2e=t^2-t\). The theorem says that no choice of coordinates makes the binomial polynomial superfluous. The same discrete group occurs in Porter and Suciu \cite[Example~4.9, p.~11]{PorterSuciuGroups2026}. Put \((a_1,a_2,a_{12},a_{112})=(t,b,-c,d)\) in their product. The term \(-a_1 b_2\) gives \(tb'\) after changing the third coordinate back, and \(-a_1 b_{12}\) gives \(tc'\). Their example realizes the group by Hirsch extensions. The question here is whether the binomial coefficient can be avoided in a smooth model with connected fibers.

\begin{proof}[Proof of Theorem~\ref{thm:vi4-sch-nilpotent}]
Let \(S\) be the ring of all functions of finite degree on~\(\Gamma\). By Ekedahl's theorem it is the ring of the numerical functions in \(n\) variables for a bijection of \(\Gamma\) with \(\Z^n\), chosen by translation to send the identity to zero. So \(S\otimes\Q\) is a polynomial ring. It is the affine ring of an algebraic group \(\Gamma_\Q\) over \(\Q\), which is unipotent by Lazard's theorem, and \(\Gamma\) is a dense subgroup of \(\Gamma_\Q(\Q)\). This is Mal'cev's completion of~\(\Gamma\). We use two facts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every \(g\in\Gamma_\Q(\Q)\) has a power \(g^k\) with \(k\ge1\) in~\(\Gamma\), because the coordinates of \(g^k\) are polynomials in \(k\) with rational coefficients that vanish for \(k=0\). Indeed in a faithful upper unitriangular representation the entries of \(g^k\) are polynomials in \(k\). Choose \(k\) divisible by all denominators in the coordinate polynomials.
\item A homomorphism from \(\Gamma\) to the group of rational points of a unipotent group \(U\) over \(\Q\) extends uniquely to a homomorphism \(\Gamma_\Q\to U\). Indeed every regular function on \(U\) belongs under translation to a finite dimensional unipotent representation, so its restriction kills a power of \(I\) on linear extension. Since \(\Z[\Gamma]/I^d\) is finitely generated over \(\Z\) for each \(d\) (use products of fewer than \(d\) generator differences), one integer clears all denominators. Thus the restriction belongs to \(S\otimes\Q\). Density gives the group identity and uniqueness.
\end{enumerate}
Let \(\mathfrak g\) be the Lie algebra of \(\Gamma_\Q\). The exponential map is a bijection of \(\mathfrak g\) with \(\Gamma_\Q(\Q)\), and the product is given by the formula of Campbell and Hausdorff. Let \(\mathfrak g=\mathfrak g_1\supset\mathfrak g_2\supset\dots\supset\mathfrak g_{c+1}=0\) be the lower central series and \(\Gamma_i=\Gamma\cap\exp(\mathfrak g_i)\). By density the class bound holds on \(\Gamma_\Q\). The group \(\Gamma_i/\Gamma_{i+1}\) embeds in the vector space \(\mathfrak g_i/\mathfrak g_{i+1}\) by the logarithm and spans it by (i). It is finitely generated, since every subgroup of a finitely generated nilpotent group is finitely generated. Indeed the ordinary lower central factors are generated by the simple commutators of the appropriate lengths in a finite generating set, and the induced series of a subgroup has factors embedded in these finitely generated abelian groups. We choose elements \(a_1,\dots,a_n\) of \(\Gamma\) and numbers \(w(1)\le\dots\le w(n)\) such that the \(a_j\) with \(w(j)=i\) form a basis of \(\Gamma_i/\Gamma_{i+1}\). Every \(g\in\Gamma\) can be written in exactly one way as \(a_1^{x_1}\cdots a_n^{x_n}\) with integers~\(x_j\). We put \(f_j(g)=x_j\) and \(X_j=\log(a_j)\in\mathfrak g_{w(j)}\). The \(X_j\) with \(w(j)\ge i\) form a basis of~\(\mathfrak g_i\).

\emph{Step 1: the functions of degree at most~\(d\).} They form the free abelian group with the basis
\begin{equation}\label{eq:vi4-sch-nil-a}
  \prod_{j=1}^n\binom{f_j}{k_j},\qquad\sum_{j=1}^nw(j)k_j\le d .
\end{equation}
Let \(\xi_1,\dots,\xi_n\) be the linear coordinates on \(\mathfrak g\) for the basis \((X_j)\), as functions on \(\Gamma_\Q(\Q)\). We give \(\xi_j\) the weight \(w(j)\). Let \(W_d\) be the space of the polynomials in the \(\xi_j\) with rational coefficients and weight at most~\(d\). An iterated commutator of \(X_{j_1},\dots,X_{j_r}\) is in \(\mathfrak g_m\) with \(m=w(j_1)+\dots+w(j_r)\). So by the Campbell--Hausdorff formula \(\xi_j(gh)\) is the sum of \(\xi_j(g)+\xi_j(h)\) and of products of at least two of the numbers \(\xi_i(g)\), \(\xi_i(h)\), with rational coefficients and of weight at most~\(w(j)\). For \(u\in W_d\) it follows that \(u(gh)=\sum_su_s(g)v_s(h)\) with \(u_s\in W_{d_s}\) and \(v_s\in W_{d-d_s}\). By induction on \(d\) the function \(u\) vanishes on \(I^{d+1}\): for \(y\in I\) and \(y'\in I^d\) the terms of \(\sum_su_s(y)v_s(y')\) with \(d_s=0\) are zero because \(u_s\) is constant, and the other terms are zero by the induction hypothesis. In the same way \(\xi_j(a_1^{x_1}\cdots a_n^{x_n})\) is the sum of \(x_j\) and of a polynomial in the \(x_i\) with \(w(i)<w(j)\), of weight at most~\(w(j)\). By induction on \(w(j)\) we get \(f_j\in W_{w(j)}\). So the functions \eqref{eq:vi4-sch-nil-a} have degree at most~\(d\).

Conversely, let \(f\) have degree at most~\(d\). Let \(R\) be the quotient of \(\Q[\Gamma]\) by the ideal generated by \(I^{d+1}\), an algebra of finite dimension, and \(J\subset R\) the image of the augmentation ideal. By (ii) the homomorphism \(\Gamma\to1+J\) extends to \(\Gamma_\Q\). The homomorphism of the Lie algebras \(\mathfrak g\to J\) sends \(X_j\) to \(\log(a_j)\) and \(\mathfrak g_i\) to \(J^i\). So \(a_j-1=\exp(\log(a_j))-1\) is in \(J^{w(j)}\). In \(R\) we have
\[
  a_1^{x_1}\cdots a_n^{x_n}=\sum_{k_1,\dots,k_n\ge0}\binom{x_1}{k_1}\cdots\binom{x_n}{k_n}\,(a_1-1)^{k_1}\cdots(a_n-1)^{k_n}\qquad(x_j\in\Z),
\]
and the terms with \(\sum_jw(j)k_j>d\) are zero. So \(f\) is a linear combination of the functions \eqref{eq:vi4-sch-nil-a} with the integral coefficients \(f((a_1-1)^{k_1}\cdots(a_n-1)^{k_n})\). These functions are linearly independent, because \((f_1,\dots,f_n)\) is a bijection of \(\Gamma\) with~\(\Z^n\).

\emph{Step 2: binomial polynomials of bounded degree.} For \(m\ge1\) let \(R_m\subset\Q[T]\) be the ring that is generated by the polynomials \(\binom Tk\) with \(k\le m\). By Step~1 the ring \(B_c(\Gamma)\) is generated by the functions \(\binom{f_j}k\) with \(w(j)k\le c\). So
\begin{equation}\label{eq:vi4-sch-nil-b}
  B_c(\Gamma)\simeq R_{m_1}\otimes\dots\otimes R_{m_n},\qquad m_j=\lfloor c/w(j)\rfloor .
\end{equation}
We show that \(R_m\) is smooth over~\(\Z\). Over \(\Z[1/m!]\) it is the polynomial ring in~\(T\). Let \(p\) be a prime number, \(p^r\le m<p^{r+1}\), and \(b_i=\binom T{p^i}\). The polynomials \(f\in\Q[T]\) with \(f(\Z)\subset\Z_{(p)}\) form a ring, which has the basis \(\binom Tk\), \(k\ge0\), over~\(\Z_{(p)}\). For \(k=\sum_ik_ip^i\) with \(0\le k_i<p\) the product \(\prod_ib_i^{k_i}\) has degree~\(k\), and by Legendre's formula for the exponent of \(p\) in \(k!\) its leading coefficient is \(1/k!\) times a unit of~\(\Z_{(p)}\). So these products also form a basis, and \(R_m\otimes\Z_{(p)}\) is generated by \(b_0,\dots,b_r\). For \(i<r\) the values of \(b_i^p-b_i\) on \(\Z\) are divisible by~\(p\), and the leading coefficient of \((b_i^p-b_i)/p\) is \(1/(p^{i+1})!\) times a unit. Therefore
\begin{equation}\label{eq:vi4-sch-nil-c}
  b_i^p-b_i=p\bigl(u_ib_{i+1}+q_i(b_0,\dots,b_i)\bigr)\qquad(0\le i<r),
\end{equation}
where \(u_i\) is a unit of \(\Z_{(p)}\) and \(q_i\) a polynomial with coefficients in~\(\Z_{(p)}\). These equations define a closed subscheme of the affine space over \(\Z_{(p)}\) with the coordinates \(b_0,\dots,b_r\). It is smooth of relative dimension one, because modulo \(p\) the derivative of \(b_i^p-b_i\) is \(-1\), and over \(\Q\) the equations determine \(b_1,\dots,b_r\) by~\(b_0\). So its ring has no torsion, and over \(\Q\) it is \(\Q[T]\). Hence it is \(R_m\otimes\Z_{(p)}\).

\emph{Step 3: the statements \textup{(a)} and \textup{(b)}.} The image of \(\Z[\Gamma]\) in \(R\), for \(d=c\), is a ring whose additive group is free of finite rank, and the functions of degree at most \(c\) are the linear forms on it. So for such a function we have \(f(gh)=\sum_sf_s(g)f'_s(h)\) with functions \(f_s\), \(f'_s\) of degree at most~\(c\), and \(g\mapsto f(g^{-1})\) also has degree at most~\(c\). Hence \(G_c(\Gamma)\) is a group scheme. By Step~2 it is smooth, and an affine space over \(\Z[1/c!]\). Over \(\Q\) its ring is \(\Q[f_1,\dots,f_n]=S\otimes\Q\), so its generic fiber is \(\Gamma_\Q\). Since \(\Gamma\) is dense in \(\Gamma_\Q\) and \(G_c(\Gamma)\) is flat, \(\Gamma\) and \(G_c(\Gamma)\) have the same class. A ring homomorphism \(\varphi\colon B_c(\Gamma)\to\Z\) is determined by the integers \(x_j=\varphi(f_j)\). So it is the evaluation at \(a_1^{x_1}\cdots a_n^{x_n}\), and \(\Gamma=G_c(\Gamma)(\Z)\).

A homomorphism \(\alpha\colon\Gamma\to\Gamma'\) maps the powers of the augmentation ideals into each other. So \(f'\mapsto f'\circ\alpha\) defines a homomorphism \(G_c(\Gamma)\to G_c(\Gamma')\). Conversely, a homomorphism \(G_c(\Gamma)\to G_c(\Gamma')\) induces a homomorphism \(\alpha\) of the groups of integral points. It is the one that belongs to \(\alpha\), because the elements of \(B_c(\Gamma)\) are functions on~\(\Gamma\).

\emph{Step 4: the statement \textup{(c)}.} Let \(M\) be a common denominator of the coefficients in the terms of length at most \(c\) of the Campbell--Hausdorff series, and \(N\) a common denominator of the structure constants of \(\mathfrak g\) for the basis~\((X_j)\). If \(m\) is a multiple of \(MN\), the structure constants for the basis \((mX_j)\) are integers divisible by~\(M\). So in the coordinates for this basis the Campbell--Hausdorff formula is a group law on the affine space of dimension \(n\), given by polynomials with integral coefficients. Its integral points are the elements \(\exp(\sum_jx_jmX_j)\) with \(x_j\in\Z\). By Step~1 the \(f_j\) are polynomials in the \(\xi_i\) with rational coefficients, and they have no constant term. So for a suitable \(m\) these elements belong to~\(\Gamma\). For each \(g\in\Gamma\), clearing the denominators of \(m^{-1}\log(g)\) puts a positive power of \(g\) in this subgroup. The subgroup has finite index. Indeed the image of its intersection with each lower central term has finite index in the corresponding finitely generated abelian factor. Multiplying the indices proves the assertion.
\end{proof}

\begin{remark}\label{rem:vi4-sch-commensurable}
On scan~24 of cote~134-6 Grothendieck localizes the category of these groups with respect to the monomorphisms with image of finite index. He supposes that the result is equivalent to the category of the affine nilpotent connected algebraic groups over \(\Q\). He identifies these with the group schemes having affine space as their underlying scheme. This is Mal'cev's theory if one replaces ``nilpotent'' by ``unipotent''; the multiplicative group is connected and commutative, but it is not an affine space. The equivalence sends \(\Gamma\) to its completion~\(\Gamma_\Q\), the unipotent group in the proof above; for the relation between these categories see also Grunewald and O'Halloran \cite{GrunewaldOHalloran1985}. An inclusion of finite index induces a surjection on completions, since every group element has a positive power in the subgroup and a closed subgroup containing a positive power contains the whole one-parameter subgroup. The kernel is trivial by (i) applied to the smaller group. Here a nontrivial unipotent group over \(\Q\) has a nontrivial rational point by the exponential map. If \(\varphi\colon\Gamma_\Q\to\Gamma'_\Q\) is a homomorphism, then again by (i) the subgroup \(\Gamma\cap\varphi^{-1}(\Gamma')\) has finite index in \(\Gamma\), so \(\varphi\) comes from a homomorphism of this subgroup to~\(\Gamma'\). These partially defined maps represent every arrow in the localization. One composes by restricting the first map to the preimage of the domain of the second, again of finite index. Maps inducing the same rational map agree on the intersection of their domains. Finally embed a unipotent group over \(\Q\) in an upper unitriangular group. Its subgroup of integral matrices is finitely generated by the preceding subgroup argument. Every rational point has a positive power in this subgroup by the binomial expansion. Hence the map from its completion is surjective, and the same kernel argument gives injectivity.
\end{remark}

For the proof of Theorem~\ref{thm:vi4-sch-class-three} we need smooth models of the vector group of rank two over the \(p\)-adic integers. The isomorphism with \(\mathbb G_{\mathrm a}^2\) is required only on the generic fiber. Indeed Example~\ref{ex:vi4-sch-e} over \(\Z_2\) has nonzero doubling on its special fiber. Let \(F\) be the map \(X\mapsto X^p\) in characteristic~\(p\). For a polynomial \(r=\sum_kr_kF^k\) over \(\F_p\) we write \(r(F)X=\sum_kr_kX^{p^k}\).

\begin{lemma}\label{lem:vi4-sch-rank-two}
Let \(p\) be a prime number and \(E\) a smooth affine group scheme over \(\Z_p\) with connected fibers whose generic fiber is isomorphic to~\(\mathbb G_{\mathrm a}^2\). The homomorphisms \(E\to\mathbb G_{\mathrm a}\) form a free \(\Z_p\)-module \(P\) of rank two. Let \(\chi_1,\chi_2\) be a basis of~\(P\). If \((\chi_1,\chi_2)\) is not an isomorphism of \(E\) with \(\mathbb G_{\mathrm a}^2\), there are polynomials
\[
  v_1(X)=\sum_k\alpha_kX^{p^k},\qquad v_2(X)=\sum_k\beta_kX^{p^k}
\]
with coefficients in \(\Z_p\) such that the affine ring of \(E\) is generated by \(\chi_1\), \(\chi_2\) and \(u=\frac1p\bigl(v_1(\chi_1)+v_2(\chi_2)\bigr)\), and such that \(\bar v_1=\sum_k\bar\alpha_kF^k\) and \(\bar v_2=\sum_k\bar\beta_kF^k\) have no common factor of positive degree in \(\F_p[F]\). Then \(E(\Z_p)\) is the group of the pairs \((x_1,x_2)\in\Z_p^2\) for which \(\bar v_1(1)x_1+\bar v_2(1)x_2\) is divisible by \(p\), a subgroup of index~\(p\) in~\(\Z_p^2\).
\end{lemma}

\sourcecredit{Groups with such rings are studied in \cite[6.7]{VeisfeilerDolgachev1974}; see also their Theorem~2.3.0. The group with \(p=2\), \(v_1=X^4\) and \(v_2=X^2+X\) is their example~6.3 of a smooth group with connected fibers that has no composition series with smooth connected quotients.}

\begin{proof}
Let \(B\) be the affine ring of \(E\) and \(\bar B=B/pB\). We call an element \(b\) of a Hopf algebra additive if \(\Delta(b)=b\otimes1+1\otimes b\). The fiber over \(\F_p\) is smooth and connected. So \(\bar B\) is an integral domain in which \(\F_p\) is algebraically closed, and an additive element of \(\bar B\) that is not zero is transcendental over~\(\F_p\).

The elements of \(P\) are the additive elements of \(B\), and \(P\otimes\Q\) is the space of the linear forms on~\(\mathbb G_{\mathrm a}^2\). Choose two independent linear forms and clear powers of \(p\) to put them in \(B\). Their additivity descends by flatness. Conversely \(E(\Z_p)\) contains \(p^N\Z_p^2\) in generic coordinates for \(N\) large. Indeed finitely many algebra generators of \(B\) are polynomials integral at the origin. Every element of \(P\) therefore has coefficients in \(p^{-N}\Z_p\). These two lattice bounds show that \(P\) is free of rank two. An element of \(P\) that is divisible by \(p\) in \(B\) is divisible by \(p\) in~\(P\). So \(P/pP\subset\bar B\). We also note that a subalgebra \(B'\subset B\) with \(B'\otimes\Q=B\otimes\Q\) is equal to \(B\) if \(B'/pB'\to\bar B\) is injective.

If \(\bar\chi_1\) and \(\bar\chi_2\) are algebraically independent over \(\F_p\), then \(B=\Z_p[\chi_1,\chi_2]\) by the last remark. Otherwise the image \(C\subset\mathbb G_{\mathrm a}^2\) of the fiber over \(\F_p\) under \((\bar\chi_1,\bar\chi_2)\) is a smooth connected closed subgroup of dimension one. The quotient \(\mathbb G_{\mathrm a}^2/C\) is isomorphic to \(\mathbb G_{\mathrm a}\), and \(C\) is defined by one equation \(\bar v_1(F)X_1+\bar v_2(F)X_2=0\), by the argument of Raynaud \cite[Expos\'e~XVII, 4.1.1 and proof of 4.1.5]{SGA3}. Indeed the quotient is smooth, connected and unipotent of dimension one over a perfect field, and a homomorphism of vector groups is given by additive polynomials. Suppose that \(\bar v_i=r\bar v_i'\) with a polynomial \(r\) of positive degree. Then \(\bar v_1'(F)\bar\chi_1+\bar v_2'(F)\bar\chi_2\) is an additive element of \(\bar B\). It is not zero, because the degree of the equation of \(C\) is larger, and it is annihilated by \(r(F)\), so it is algebraic over~\(\F_p\). This is a contradiction.

We lift the coefficients to \(\Z_p\). Then \(u\in B\). Let \(B'=\Z_p[\chi_1,\chi_2,u]\). The ring \(\Z_p[X_1,X_2,U]/(pU-v_1(X_1)-v_2(X_2))\) has no torsion, because \(\bar v_1(F)X_1+\bar v_2(F)X_2\ne0\). So it is isomorphic to \(B'\), and \(B'/pB'=\mathcal O(C)[U]\) with \(\mathcal O(C)\subset\bar B\). We have to show that \(\bar u\) is transcendental over~\(\mathcal O(C)\). The homomorphism \((\varepsilon,\varepsilon')\mapsto\varepsilon+p\varepsilon'\) from \(E\times E\) to \(E\) defines \(\theta\colon B\to B\otimes B\). Modulo \(p\) we have
\[
  \theta(\chi_i)\equiv\chi_i\otimes1,\qquad\theta(u)\equiv u\otimes1+1\otimes\ell,\qquad\ell=\alpha_0\chi_1+\beta_0\chi_2,
\]
because \((X+pY)^{p^k}\equiv X^{p^k}\) modulo \(p^2\) for \(k\ge1\). As \(F\) is not a common factor of \(\bar v_1\) and \(\bar v_2\), the additive element \(\bar\ell\) is not zero. Suppose that \(\sum_{j=0}^mr_j\bar u^j=0\) with \(r_j\in\mathcal O(C)\), \(m\ge1\) and \(r_m\ne0\). If we apply \(\theta\), we get \(\sum_j(r_j\otimes1)(\bar u\otimes1+1\otimes\bar\ell)^j=0\) in \(\bar B\otimes\bar B\). The powers of \(\bar\ell\) are linearly independent over \(\F_p\), so \(r_m=0\), a contradiction. Hence \(B=B'\).

A homomorphism \(B\to\Z_p\) is given by two elements \(x_1,x_2\in\Z_p\) for which \(v_1(x_1)+v_2(x_2)\) is divisible by~\(p\), and \(x^{p^k}\equiv x\) modulo~\(p\). As \(F-1\) is not a common factor of \(\bar v_1\) and \(\bar v_2\), the numbers \(\bar v_1(1)\) and \(\bar v_2(1)\) are not both zero, and the index is~\(p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-sch-class-three}]
The formula \eqref{eq:vi4-sch-filiform} defines a group structure on \(\Z^4\), a semidirect product of \(\Z^3\) and \(\Z\), and the elements \(x=(1,0,0,0)\), \(y=(0,1,0,0)\), \(z=(0,0,1,0)\), \(w=(0,0,0,1)\) satisfy the given relations. By these relations every element of \(\Gamma\) has the form \(y^bz^cw^dx^t\). So \(\Gamma\) is this group. For the commutators \([g,g']=gg'g^{-1}g'^{-1}\) we find
\begin{equation}\label{eq:vi4-sch-three-a}
  [(t,b,c,d),(t',b',c',d')]=\bigl(0,\ 0,\ tb'-t'b,\ tc'-t'c+\tbinom t2b'-\tbinom{t'}2b\bigr).
\end{equation}
Let \(G\) be a smooth affine group scheme over \(\Z\) with connected fibers and unipotent generic fiber, and suppose that \(G(\Z)\simeq\Gamma\). A group law on an affine space over \(\Z\) is such a group scheme, since its generic fiber is unipotent by Lazard's theorem.

\emph{Step 1: the ring of \(G\).} For \(g\in G(\Q)\) the values of a finite set of algebra generators of \(\mathcal O(G)\) on \(g^k\) are polynomials in \(k\) over \(\Q\) with integral constant terms. Thus some positive power of \(g\) lies in \(G(\Z)\). Since every further multiple of its exponent works, the closure contains the one-parameter subgroup through \(g\). The rational points are dense by the exponential map. By (ii) in the proof of Theorem~\ref{thm:vi4-sch-nilpotent} we get a surjective homomorphism from the completion \(\Gamma_\Q\) to the generic fiber of~\(G\). It is an isomorphism, because by (i) a rational point of its kernel has a power in \(\Gamma\), and this power is~\(1\). So \(\mathcal O(G)\subset\Q[t,b,c,d]\), and \(\Z^4\) is the set of the points of \(\Q^4\) at which all elements of \(\mathcal O(G)\) have integral values. Let \(A=\mathcal O(G)\otimes\Z_2\subset\Q_2[t,b,c,d]\). We claim that
\begin{equation}\label{eq:vi4-sch-three-b}
  G(\Z_2)=\Z_2^4\subset\Q_2^4 .
\end{equation}
The elements of \(\mathcal O(G)\) are polynomials with integral values on \(\Z^4\), so their values on \(\Z_2^4\) are in~\(\Z_2\). Conversely, let \(g\in G(\Z_2)\). As \(\mathcal O(G)\) is finitely generated and \(\Z[\frac12]^4\) is dense in \(\Q_2^4\), there are points \(g'\in\Z[\frac12]^4\) arbitrarily close to \(g\) at which all elements of \(\mathcal O(G)\) have values in~\(\Z_2\). For every prime number \(p\ne2\) these values are also in \(\Z_{(p)}\), because \(g'\in\Z_p^4\). So they are integers, and \(g'\in\Z^4\). It follows that \(g\in\Z_2^4\).

As the fiber of \(G\) over \(\F_2\) is smooth and connected, \(\bar A=A/2A\) is an integral domain in which \(\F_2\) is algebraically closed. We will use this in the following form:
\begin{equation}\label{eq:vi4-sch-three-c}
  \text{if \(s\in A\) has even and odd values on \(\Z_2^4\), then \(\bar s\in\bar A\) is transcendental over \(\F_2\),}
\end{equation}
since otherwise \(\bar s\) is \(0\) or~\(1\).

\emph{Step 2: the group of the commutators.} Let \(D\subset G_{\Z_2}\) be the closure of the subgroup with \(t=b=0\) of the generic fiber, and \(D'\to D\) its group smoothening. The group \(D\) is affine of finite type with smooth generic fiber. By Bosch, L\"utkebohmert and Raynaud \cite[\S7.1, Lemma~4 and Theorem~5, pp.~174--175]{BoschLuetkebohmertRaynaud1990}, every morphism from a smooth scheme over \(\Z_2\) to \(D\) factors uniquely through \(D'\). Their construction uses successive dilatations, each affine by the formula in \cite[\S3.2, before Proposition~1]{BoschLuetkebohmertRaynaud1990}. Thus \(D'\) is affine. This holds for the commutator \(G\times G\to D\), and since the fibers of \(G\times G\) are connected, it factors through the identity component \(E\) of~\(D'\). This \(E\) is a smooth group scheme with connected fibers, and its generic fiber is \(\mathbb G_{\mathrm a}^2\) with the coordinates \(c,d\). It is affine: if a function \(h\) on \(D'\) is \(1\) on the identity component of the fiber over \(\F_2\) and \(0\) on its other components, then \(E\) is the spectrum of the ring that is generated by \(\mathcal O(D')\) and \(\frac12(1-h)\). Indeed \(h(1-h)\) is divisible by two. Adjoining this fraction changes nothing where \(h\) or two is invertible, and those two open sets cover the resulting spectrum. We have \(E(\Z_2)=\Z_2^2\): by \eqref{eq:vi4-sch-three-b} the left side is contained in the right side, and by \eqref{eq:vi4-sch-three-a} every element \((0,0,c,d)\) is the commutator of \(x\) and \((0,c,d,0)\). Let \(B\subset\Q_2[c,d]\) be the affine ring of~\(E\). For \(h\in B\) the function \(h([g,g'])\) is in \(A\otimes A\), and for a fixed \(g'\in\Z_2^4\) it is in \(A\), as a function of~\(g\).

\emph{Step 3: the ring \(B\).} Let \(L=\Z_2c+\Z_2d\), and let \(P=B\cap(\Q_2c+\Q_2d)\) be the module of the homomorphisms \(E\to\mathbb G_{\mathrm a}\). Since \(E(\Z_2)=\Z_2^2\), Lemma~\ref{lem:vi4-sch-rank-two} says that \(P=L\) or that \(P\) is a submodule of index two in~\(L\). If \(P=L\), then we take \(g'=y\) in \eqref{eq:vi4-sch-three-a} and find \(t\in A\) and \(\binom t2\in A\). So \(\bar t^2-\bar t=0\), which contradicts~\eqref{eq:vi4-sch-three-c}.

Let \(P\ne L\), and let \(v_1\), \(v_2\) and \(u\) be as in the lemma. If \(P\) contains \(d\) or \(c+d\), let \(\chi_1\) be this element and \(\chi_2=2c\). For \(g'=z\) we have \(c([g,z])=0\) and \(d([g,z])=t\). So \(t\in A\) and \(\frac12v_1(t)\in A\), that is, \(\bar v_1(F)\bar t=0\), and \(\bar v_1=0\) by~\eqref{eq:vi4-sch-three-c}. Then \(\bar v_2\) is a constant, \(u-c\) is in \(\Z_2[\chi_1,\chi_2]\), and we get \(c\in P\). So \(P=L\), a contradiction.

Therefore \(P\) contains \(c\), and we can take \(\chi_1=c\) and \(\chi_2=2d\). For \(g'=y\) we have \(\chi_1=t\) and \(\chi_2=t^2-t\). So \(t\in A\) and \((\bar v_1+\bar v_2\cdot(F-1))(F)\,\bar t=0\). By \eqref{eq:vi4-sch-three-c} \(\bar v_1\) is a multiple of \(\bar v_2\). So \(\bar v_2=1\) and \(\bar v_1=F-1\), and \(u-\binom c2-d\) is in \(\Z_2[c,2d]\). As \(2\binom c2=c^2-c\), the function
\[
  e=d-\tbinom c2
\]
belongs to~\(B\).

\emph{Step 4: a contradiction.} For \(g'=x\) we have \(c([g,x])=-b\) and \(d([g,x])=-c\). So \(b\in A\) and \(\gamma=-e([g,x])=c+\frac{b(b+1)}2\in A\). In the function \(2e([g,g'])\) on \(G\times G\) we replace \(2c\) by \(2\gamma-b^2-b\) and \(2c'\) by \(2\gamma'-b'^2-b'\). The result is
\[
  2e([g,g'])\equiv(t^2+t)(b'^2+b')+(t'^2+t')(b^2+b)\pmod{2A\otimes A}.
\]
But \(e([g,g'])\in A\otimes A\). So in \(\bar A\otimes\bar A\) we have
\[
  (\bar t^2+\bar t)\otimes(\bar b^2+\bar b)+(\bar b^2+\bar b)\otimes(\bar t^2+\bar t)=0 .
\]
Hence \(\bar t^2+\bar t\) and \(\bar b^2+\bar b\) are linearly dependent over \(\F_2\), and \(\bar s^2+\bar s=0\) for one of the functions \(s=t\), \(s=b\), \(s=t+b\). But all three have even and odd values on \(\Z^4\). This contradicts~\eqref{eq:vi4-sch-three-c}.
\end{proof}

For groups of class at most two one always finds a group law on an affine space. It is not unique, by Example~\ref{ex:vi4-sch-e}.

\begin{proposition}\label{prop:vi4-sch-class-two}
Let \(\Gamma\) be a finitely generated torsion-free nilpotent group of class at most two. There is a group law on an affine space over \(\Z\), given by polynomials with integral coefficients of degree at most two, whose group of integral points is isomorphic to~\(\Gamma\).
\end{proposition}

\sourcecredit{This is a classical construction; see \cite[2.4.1 and Remark~2.12]{StasinskiVoll2014}.}

\begin{proof}
Let \(C\) be the center of \(\Gamma\). Then \(C\) and \(\Gamma/C\) are finitely generated and abelian, and \(\Gamma/C\) has no torsion, because in a torsion-free nilpotent group an element is central if one of its powers is. So \(\Gamma\) is a central extension of \(\Z^n\) by \(\Z^m\). These extensions are classified by \(H^2(\Z^n,\Z^m)=\Hom(\Lambda^2\Z^n,\Z^m)\), by means of the commutators. The extension with the commutators \([e_i,e_j]=c_{ij}\) for \(i<j\) is given by the bilinear cocycle \(\sum_{i<j}c_{ij}x_iy_j\) with our convention \([g,h]=ghg^{-1}h^{-1}\), since the commutator is the difference of the two orders of the cocycle. So
\[
  (x,a)(y,b)=\Bigl(x+y,\ a+b+\sum_{i<j}c_{ij}\,x_iy_j\Bigr)
\]
is a group law on the affine space of dimension \(n+m\) with the required property.
\end{proof}

The numerical functions also give a change of coefficients. For a binomial ring \(R\), homomorphisms from the full ring of numerical functions on \(\Gamma\) to \(R\) form Hall's group \(\Gamma^R\) \cite[Definition~10.3]{Ivanov2026Localizations}. Indeed a ring map preserves binomial coefficients by torsion-freeness of \(R\), and every tuple of coordinates defines a map by the binomial basis. Thus the same numerical product gives the group law. For subrings of \(\Q\) and for \(R=\Z_p\) this gives the usual localization and \(p\)-adic completion, respectively \cite[Theorem~5.4(v)]{Ekedahl2002}. More generally, suppose that \(R\) is a nonzero binomial ring whose additive endomorphisms are all multiplications. Ivanov, Kadantsev and Krasilnikov \cite[v4, Proposition~10.7 and Corollary~10.8]{Ivanov2026Localizations} identify Hall's group with the localization in the category of all groups with respect to the inclusion \(\Z\to R\) of additive groups.

Ring homomorphisms still give a group for other \(R\), but for \(\Gamma=\Z\) and \(R=\F_p\) the result is \(\Z_p\). Indeed Step~2 gives the equations \(b_i^p=b_i\) for \(i<r\) on reduction modulo~\(p\), leaving the last coordinate free. Passing through all \(r\), a point chooses one digit in \(\F_p\) for each \(b_i\). For a nonnegative integer \(t=\sum t_i p^i\), comparison of the coefficients of \(X^{p^i}\) in \((1+X)^t=\prod_i(1+X^{p^i})^{t_i}\) modulo \(p\) gives \(b_i(t)=t_i\). The addition formula for \(\binom{t+t'}{p^i}\) involves only digits through \(i\), so the operation is ordinary addition modulo \(p^{i+1}\) at every truncation.

Porter and Suciu work over \(\Z\) with binomial \(\cup_1\)-differential graded algebras. For \(H^0=\Z\) and \(H^1\) free of finite rank they construct a \(1\)-minimal model \cite[Theorem~1.3]{PorterSuciu2026}. Finitely generated torsion-free nilpotent groups correspond up to isomorphism to finitely generated \(1\)-minimal models with augmentation, using isomorphisms that preserve the augmentation \cite[Theorems~1.6 and~13.1]{PorterSuciu2026}. Example~4.9 of their subsequent paper gives precisely the group of Theorem~\ref{thm:vi4-sch-class-three}, as we saw above.

For cochains on a connected \(\Delta\)-complex \(X\), their comparison \cite[Theorems~1.1 and~6.4, pp.~2 and~16--17]{PorterSuciuGroups2026} concerns the torsion-free descending central series of \(\pi_1(X)\) over \(\Z\). Consider its first quotient. Write \(A=H_1(X;\Z)\). The quotient is \(A/\operatorname{tors}A\), whereas the group of the first step of the model is \(\Hom(H^1(X;\Z),\Z)\), since the differential on its generators is zero. The map between them is evaluation. For \(A\) finitely generated it is an isomorphism by the structure theorem, including when \(A\) has torsion. This is the finiteness hypothesis on homology used in their discussion of the series. All the finitely generated groups considered here satisfy it.

Finite generation of \(H^1\) alone, as in the statement of Theorem~6.4, does not justify this first identification. For instance take the telescope of maps of circles of degrees \(2,3,4,\dots\), subdividing the mapping cylinders to obtain a \(\Delta\)-complex. Its first homology is the union of \((1/n!)\Z\) in \(\Q\), whereas \(H^1=\Hom(\Q,\Z)=0\). Thus the first group of the model is trivial and the first torsion-free quotient is \(\Q\). The argument here uses only the first step of the comparison. The constructions and the obstruction for integral group schemes above are independent of the comparison of towers.
\section{Which spheres occur as Kan--Postnikov complexes?}\label{sec:vi4-sch-spheres}

On scans~19 and~20 Grothendieck describes the models with which he wants to reach the usual homotopy types. For an abelian group \(\pi\) of finite type let \(C(\pi)\) be a resolution \(L_1\to L_0\) of \(\pi\) by free abelian groups of finite type, and for \(j\ge0\) let \(K(C(\pi),j)\) be the simplicial vector bundle over \(\Z\) that corresponds to the complex \(C(\pi)[j]\). Its simplicial set of integral points is a \(K(\pi,j)\).

On p.~444 Grothendieck asks whether the next cohomology class lifts. On pp.~460--461 he proposes shifted resolutions for the fibers. We test the construction in which each lifted class is represented by a polynomial map and the next fibration is principal. Having the specified homotopy fibers on integral points alone would give no such map. We use the path fibration obtained by applying Dold--Kan to the shifted cone of the identity, with kernel the complex shifted down one degree.

\begin{definition}
A \emph{Kan--Postnikov complex} is the limit of a tower \(\cdots\to X^{(i)}\to X^{(i-1)}\to\cdots\to X^{(0)}=e\) of simplicial unipotent bundles over \(\Z\), where \(X^{(i)}\) is the inverse image of the path fibration of \(K(C(\pi_i),i+1)\) under a morphism \(\kappa_i\colon X^{(i-1)}\to K(C(\pi_i),i+1)\), for some abelian groups \(\pi_i\) of finite type.
\end{definition}

So the fiber of \(X^{(i)}\to X^{(i-1)}\) is \(K(C(\pi_i),i)\), and the simplicial set \(X_*(\Z)\) has the homotopy groups \(\pi_i\) and the \(k\)-invariants that are given by the \(\kappa_i\). Grothendieck suggests that his successive fiberings should realize every pointed homotopy type with abelian fundamental group by taking the associated simplicial sets \(X_*(\Z)\) (scan~19). Even before we impose polynomiality, the principal steps in our definition restrict the action of the fundamental group. For \(i>1\) the entire group \(\pi_i\) comes from the fiber of the \(i\)th step, and its monodromy factors through the trivial fundamental group of \(K(\pi_i,i+1)\). Later steps preserve this action, and each simplicial degree stabilizes. For simply connected types the difficulty comes from the attaching classes themselves. On p.~444 Grothendieck asks for essential uniqueness as well as existence and voices doubts about the comparison. For \(S^n\) with \(n\ge3\) the first nontrivial \(k\)-invariant has many lifts. None allows the next step. For \(S^2\) we pass to the fiber over its first Postnikov section.

\begin{theorem}\label{thm:vi4-sch-spheres}
Let \(n\ge2\). There is no Kan--Postnikov complex \(X_*\) such that \(X_*(\Z)\) has the homotopy type of the sphere~\(S^n\).
\end{theorem}
\sourcecredit{The obstruction for \(n\ge5\) is by Claude Opus~5.6 (effort max), using Breen's Steenrod operations \cite[\S IV]{Breen1978}. The cochain computation of transgression and the cases \(2\le n\le4\) are by Codex. The contrast with numerical maps is the one raised by Ekedahl \cite[Introduction]{Ekedahl2002}.}

\begin{proof}
\emph{The three stages.}
Suppose such a tower exists and first take \(n\ge3\). The groups in degrees \(n,n+1,n+2\) must be \(\Z,\Z/2,\Z/2\). For the two torsion groups see \cite[Corollary~4J.4, the argument on p.~475 and Proposition~4L.11]{Hatcher2002}. In brief the first is generated by a suspension of the Hopf map \(\eta\). The Hopf bundle identifies \(\pi_4(S^2)\) with \(\pi_4(S^3)\). The suspension calculation there gives a surjection from \(\pi_4(S^2)\) to \(\pi_5(S^3)\), and suspension gives another onto the stable group \(\pi_6(S^4)\). The square of the stable Hopf class is nonzero. A nullhomotopy would allow three cells in positive degrees \(r,r+2,r+4\) with both successive \(\mathrm{Sq}^2\)'s isomorphisms, contrary to \(\mathrm{Sq}^2\mathrm{Sq}^2=\mathrm{Sq}^3\mathrm{Sq}^1\).

We can use the resolutions with a single free generator for \(\Z\) and a single differential \(2\) for \(\Z/2\), omitting the lower zero groups. Indeed Smith normal form splits off only complexes with identity differential. They contract by integral simplicial linear homotopies \cite[Theorem~2.6]{Dold1958}. To make the reduction on a tower, pull back each step along the comparison already constructed on the base. Project the classifying map onto the reduced complex. Its remaining component is nullhomotopic by the contraction, giving a choice of path to zero. Use it to map the reduced pullback to the old one. On integral points this is an equivalence on fibers, hence also on the total spaces. We need this only through the indicated three stages.
\emph{Cohomology.} For a simplicial unipotent bundle \(Y_*\) over \(\Z\) with components of finite type let \(\mathcal O(Y_*)\) be the cosimplicial ring of the functions on its components, and let \(H^*(Y_*)\) be the cohomology of \(\mathcal O(Y_*)\otimes\F_2\). Let \(C=C(\Z/2)\) be the complex \(\Z\xrightarrow{2}\Z\). For \(j\ge1\) maps to \(K(C,j)\) are given in normalized integral cochains by pairs
\[
           (u,z),\qquad |u|=j,\quad du=2z,\quad dz=0 .
\]
Indeed on a simplex these are the two components of a chain map from its normalized chains to \(C[j]\), with signs fixed by the indicated equation. The class of \(u\bmod 2\) identifies homotopy classes of maps with \(H^j(Y_*)\). Every normalized cocycle modulo two lifts to such a pair since normalized cochains are a direct summand of the free groups of functions. A simplicial homotopy gives a coboundary between the reductions by summing on the prisms, which uses only integral linear combinations of face and degeneracy substitutions. Conversely for the zero class write \(u=dt+2s\). Then \(z=ds\), by absence of \(2\)-torsion. The pair \((t,s)\) lifts the map to the contractible source of the path fibration
\[
             (t,s)\longmapsto(dt+2s,ds)
\]
of arbitrary cochains in degrees \(j-1,j\). On each simplex the equations can be solved by first taking a primitive of \(z\), then one of \(u-2s\), using the cone from a vertex. The resulting surjection of simplicial abelian groups is a fibration. Its source contracts by a simplicial linear homotopy, and its kernel is \(K(C,j-1)\) after a sign change. Indeed arbitrary cochains of degree \(l\) on simplices correspond to the identity differential in degrees \(l+1,l\). Contracting the source gives a comparison over the target with the usual based paths. On integral points both have contractible total space, so the comparison is an equivalence on fibers. We can thus use these cochains for the pullback and pull back the next classifying map along the comparison. The restriction of functions to integral points is a homomorphism \(\rho\colon H^*(Y_*)\to H^*(Y_*(\Z),\F_2)\).

Since \(\mathcal O(Y_*)\otimes\F_2\) is a cosimplicial commutative algebra over \(\F_2\), there are operations \(\mathrm{Sq}^i\) on \(H^*(Y_*)\) for \(i\ge0\), which correspond to the usual ones under \(\rho\). The operation \(\varphi=\mathrm{Sq}^0\) is not the identity: it is induced by the Frobenius endomorphism \(f\mapsto f^2\) \cite[Lemme~4.1]{Breen1978}. We have \(\rho\varphi=\rho\). The Adem relations are true, with \(\varphi\) in the place of \(\mathrm{Sq}^0\), and \(\varphi\) commutes with all \(\mathrm{Sq}^i\) \cite[Section~IV]{Breen1978}. For the fundamental class \(\iota\) of \(K(\mathbb G_{\mathrm a},j)\) the algebra \(H^*(K(\mathbb G_{\mathrm a},j))\) is the polynomial algebra on
the classes \(\varphi^m\iota\) for \(m\ge0\) and
\[
  \mathrm{Sq}^{i_1}\cdots\mathrm{Sq}^{i_r}\varphi^m\iota\qquad(r\ge1,\ m\ge0,\ i_s\ge2i_{s+1},\ i_r\ge1,\ i_1-i_2-\cdots-i_r<j)
\]
\cite[Th\'eor\`eme~4.4]{Breen1978}. In positive degrees less than \(2j\) these classes are a basis. For ordinary \(K(\Z,j)\) with \(j\ge2\), Serre's generators have no Frobenius powers and the last index of a nonempty word is at least two \cite[Th\'eor\`eme~3]{Serre1953Cohomologie}.

Let \(\beta\) be the connecting homomorphism for the functions modulo \(2,4,2\), with the first map multiplication by two on lifts. We need
\[
     \beta\,\mathrm{Sq}^2=\mathrm{Sq}^3,\qquad
     \beta\varphi=\mathrm{Sq}^1.
\]
Use the integral higher cup products of Steenrod \cite{Steenrod1947}, in the alternating permutation description of \cite[\S\S2.1--2.2]{BergerFresse2004}. The formulas apply to these functions by pulling back along the indicated faces and multiplying on each simplex. The boundary of the alternating string of length \(i+1\) has just its two end deletions, since an interior deletion gives a repetition. Thus if \(dy=2z\), \(|y|=j\), and \(i=j-2\) or \(j\), the differential of \(y\cup_i y\), divided by two and reduced modulo two, is
\[
 y\cup_{i-1}y+z\cup_i y+y\cup_i z .
\]
Indeed the two end terms before division have relative sign \((-1)^{i+j^2}=1\), including the exchange of the inputs. The last two terms sum to the differential of \(z\cup_{i+1}y\) modulo two since \(dz=0\). This proves the identities, with negative cup indices interpreted as zero. Here \(\beta\) uses the integral model. It need not agree with the connecting map for Witt vectors on the reduction.

\emph{The two connecting maps.} Grothendieck puts the Witt extension beside the extension by cyclic groups on
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/II/136/\#s374}{scan~374 of cote~136}.
On \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/II/136/\#s375}{scan~375} he passes to sheaves of \(\F_p\)-vector spaces \cite[scans~374--375]{GrothCote136}.
Keep the Witt extension in abelian sheaves \cite[p.~40]{Breen1978}. Compare \cite[\S13]{FirstChecks136} and \cite[D018]{DividedCochains136}. GPT-6 Astra (OpenAI, ChatGPT Pro mode) also noted this distinction in reading scans~374--375 on 27~November 2026.
Indeed, put \(A=\mathcal O(Y_*)\) and \(B=A/2\). The sequence
\[
  0\longrightarrow B\xrightarrow{V}W_2(B)\longrightarrow B\longrightarrow0,
  \qquad V(b)=(0,b),\qquad (a,b)\longmapsto a
\]
is exact additively. Doubling a lift of \(a\) gives \(V(a^2)\), as in the computation on the perfect site by Codex for Tome~II.A (cote~136, scans~375--376). This formula holds before perfection.

Write \(\delta_W\) for its connecting map. The second ghost polynomial of \cite[I, (1.1.2)--(1.1.3)]{Illusie1979} gives a comparison
\[
  W_2(B)\longrightarrow A/4,\qquad
  (a,b)\longmapsto \widetilde a^{\,2}+2\widetilde b\pmod4 .
\]
Changing either integral lift leaves the image unchanged. The sum of \((a,b)\) and \((c,d)\) is \((a+c,b+d+ac)\), so the two cross terms in the image add to \(4\widetilde a\widetilde c\) modulo four. Thus we have an additive map compatible with all cosimplicial operators. On kernels it induces the identity under \(V(b)\leftrightarrow 2\widetilde b\), and on quotients it induces Frobenius. Naturality now gives
\[
             \delta_W=\beta\varphi=\mathrm{Sq}^1 .
\]
For example, the degree-one coordinate \(x\) on \(K(\mathbb G_{\mathrm a},1)\) lifts to an integral cocycle, so \(\beta x=0\). But the coboundary of its square is \(-2xy\) on the pair \((x,y)\). Hence \(\delta_W x\) is represented by \(xy\). No polynomial coboundary modulo two has this term, since only a quadratic term could contribute it and squaring is additive. Compare the distinction drawn by Codex for Tome~II.A on cote~136, scan~374, concerning the operation of degree zero, and the algebraic Bockstein over an algebraically closed field in \cite[p.~112, Remark~3.1]{PetersonYagitaKyoto}.

The same test works in every degree \(j\ge1\). On a \((j+1)\)-simplex of \(K(\mathbb G_{\mathrm a},j)\) the values \(x_0,\ldots,x_{j+1}\) of the integral coordinate on the faces satisfy just \(\sum_i(-1)^ix_i=0\). Indeed these are precisely the data of a \(j\)-cocycle on the simplex. Eliminate \(x_0\). In \(\frac12\sum_i(-1)^ix_i^2\) the coefficient of \(x_1x_2\) is \(-1\). Again a polynomial in the single coordinate of a \(j\)-simplex cannot give this term by taking its coboundary modulo two.

\emph{The first \(k\)-invariant.} By the reduction above \(X^{(n)}=K(\mathbb G_{\mathrm a},n)\), and \(\kappa_{n+1}\) is an element of \(H^{n+2}(K(\mathbb G_{\mathrm a},n))\). It is a linear combination of the classes \(\mathrm{Sq}^2\varphi^m\iota\), that is,
\[
  \kappa_{n+1}=\mathrm{Sq}^2a(\varphi)\iota
\]
with a polynomial \(a\) in \(\F_2[\varphi]\). Its image under \(\rho\) is \(a(1)\mathrm{Sq}^2\iota\). It cannot be zero. Otherwise the \((n+1)\)-st Postnikov section would split as a product with \(K(\Z/2,n+1)\), giving a nonzero class of degree \(n+1\) on \(S^n\). Here and below a space and its \(j\)-th section have the same cohomology through degree \(j\), since the fiber is \(j\)-connected. Thus \(a(1)=1\). Conversely every such \(a\) gives a lift by the cochain description above. Distinct polynomials give distinct classes by Breen's basis.

\emph{The second \(k\)-invariant.} The fiber of \(X^{(n+1)}\to X^{(n)}\) is \(K(C,n+1)\). The complex \(C\otimes\F_2\) has the differential zero. So over \(\F_2\) the fiber is the product of \(K(\mathbb G_{\mathrm a},n+1)\) and \(K(\mathbb G_{\mathrm a},n+2)\). Let \(v\) and \(w\) be their fundamental classes. In the integral two-term complex the differential is \(2\), so the integral coordinate lifting \(v\) has coboundary twice the one lifting \(w\), up to sign. Thus \(w=\beta v\). The Witt class \(\delta_W v=\mathrm{Sq}^1v\) comes from the first factor alone. It restricts there to a nonzero generator by Breen's theorem, since \(1<n+1\), whereas \(w\) restricts to zero. Evaluation on integral points identifies their images, since \(\rho\) commutes with \(\beta\) and \(\rho\varphi=\rho\). The classes \(\mathrm{Sq}^2\varphi^mv\) and \(\mathrm{Sq}^1\varphi^mw\) are a basis of the cohomology of the fiber in degree \(n+3\). So the restriction of \(\kappa_{n+2}\in H^{n+3}(X^{(n+1)})\) to the fiber is
\[
  \mathrm{Sq}^2b(\varphi)v+\mathrm{Sq}^1c(\varphi)w
\]
with polynomials \(b\) and~\(c\). The integral points of the fiber are a \(K(\Z/2,n+1)\) with fundamental class \(\iota'\), and \(\rho(v)=\iota'\), \(\rho(w)=\mathrm{Sq}^1\iota'\). Since \(\mathrm{Sq}^1\mathrm{Sq}^1=0\), the restriction of \(\rho(\kappa_{n+2})\) to the fiber is \(b(1)\mathrm{Sq}^2\iota'\). On the other hand let \(P\) be the homotopy fiber of \(\mathrm{Sq}^2\iota\colon K(\Z,n)\to K(\Z/2,n+2)\). The class \(\mathrm{Sq}^3\iota=\mathrm{Sq}^1\mathrm{Sq}^2\iota\) becomes zero in \(P\), so the restriction from \(H^{n+3}(P,\F_2)\) to the cohomology of the fiber \(K(\Z/2,n+1)\) is
injective. To see the last step, in the ordinary Serre spectral sequence there is no mixed term in total degree \(n+3\), since \(n+(n+1)>n+3\). The group of the base in that degree is spanned by \(\mathrm{Sq}^3\iota\) by Serre \cite[Th\'eor\`emes~2--3, pp.~203--205]{Serre1953Cohomologie}. Indeed the last positive square of an admissible generator on the integral class has index greater than one. At \(n=3\) the square \(\iota^2=\mathrm{Sq}^3\iota\) supplies the sole product instead. Hence the image from the base is zero in either case. The next \(k\)-invariant is nonzero, since otherwise the \((n+2)\)-nd section would have a factor \(K(\Z/2,n+2)\), whereas \(H^{n+2}(S^n,\F_2)=0\). Its restriction is therefore nonzero and \(b(1)=1\).

\emph{Transgression on polynomial functions.}
Write \(E=X^{(n+1)}\), \(Y=X^{(n)}\), \(F=K(C,n+1)\). We spell out the part of the Serre calculation that is needed. Compare the twisted products of \cite[\S1, (1.1)]{Ekedahl2002} and Breen's filtration by the number of bars \cite[pp.~86--87]{Breen1978}. Here the tensor formula for functions is over \(\F_2\). We can work directly with the nerve of \(E\to Y\).

In each degree this is a split torsor under \(F\), by the equations for \(t,s\). Its \v{C}ech nerve has \(a\)-th term \(E\times F^a\), recording successive differences. The normalized double complex of functions modulo two computes \(H^*(Y)\), since the augmented horizontal complexes are split exact degreewise. Remove column zero by taking the subcomplex \(D\) in positive columns. Its quotient in the whole complex is the cochain complex of \(E\). In column \(a\ge1\), taking vertical cohomology gives
\[
             H^*(E)\otimes\widetilde H^*(F)^{\otimes a}
\]
by Eilenberg--Zilber and K\"unneth. Each codegeneracy sets a difference to zero, which removes the constants in that factor. The reduced groups start in degrees \(n\) or higher for \(E\) and \(n+1\) for \(F\), since all lower simplices are points. Thus columns \(a\ge2\) begin in total degree \(2n+4\), and the terms using positive degrees of \(E\) in column one begin at \(2n+2\). As \(n\ge3\), projection to column one and evaluation at the base point of \(E\) identify
\[
              H^{n+4}(D)=H^{n+3}(F).
\]
There are no other terms in this total degree and no higher columns in the next. The exact sequence for the quotient now reads
\[
       H^{n+3}(E)\longrightarrow H^{n+3}(F)
              \xrightarrow{\ \tau\ }H^{n+4}(Y).
\]
The first arrow is restriction, since the horizontal differential takes the difference of the two pullbacks. If a fiber cocycle extends to a cochain \(h\) on \(E\) with \(dh\) pulled back from a base cocycle, \(\tau\) sends its class to that base class. Indeed the horizontal difference of \(h\) represents the restriction in \(D\), and the total differential of \(h\) identifies it with the base cocycle in the whole complex.

For \(\kappa_{n+1}\) use the pair \((u,z)\) above, so \(dt=u-2s\), \(ds=z\) on \(E\), suppressing pullbacks. Modulo two \(t,s\) restrict to \(v,w\), and their differentials represent \(\kappa_{n+1},\beta\kappa_{n+1}\). For a mod-two cochain \(h\) of degree \(q\) put \(i=q-r\). The cup identities give
\[
 d\bigl(h\cup_i h+h\cup_{i+1}dh\bigr)
                  =dh\cup_{i+1}dh .
\]
This gives the required extension for a square \(\mathrm{Sq}^r\) on the fiber whenever \(dh\) comes from the base. Frobenius also commutes with the differential. We may therefore apply \(\mathrm{Sq}^2b(\varphi)\) and \(\mathrm{Sq}^1c(\varphi)\) to the two base classes. The result sums to zero by exactness, since the combination on the fiber is a restriction. Using \(\beta\kappa_{n+1}=\mathrm{Sq}^3a(\varphi)\iota\) and the Adem relations \(\mathrm{Sq}^2\mathrm{Sq}^2=\mathrm{Sq}^3\mathrm{Sq}^1\), \(\mathrm{Sq}^1\mathrm{Sq}^3=0\), we obtain
\[
  0=\mathrm{Sq}^2b(\varphi)\mathrm{Sq}^2a(\varphi)\iota+\mathrm{Sq}^1c(\varphi)\mathrm{Sq}^3a(\varphi)\iota=\mathrm{Sq}^3\mathrm{Sq}^1a(\varphi)b(\varphi)\iota .
\]
The classes \(\mathrm{Sq}^3\mathrm{Sq}^1\varphi^m\iota\) are distinct polynomial generators by Breen's theorem. For \(n\ge5\) the degree \(n+4\) is below \(2n\). For \(n=3,4\) there can be products in this degree, but the word \((3,1)\) is admissible and has excess \(2<n\), so the same generators are still independent. Thus \(ab=0\), contrary to \(a(1)=b(1)=1\).

\emph{The two-sphere.}
For a tower realizing \(S^2\), take the fiber over the origin of its second stage. The resulting tower again has the prescribed form, by pulling back every remaining step. On integral points it is the homotopy fiber of \(S^2\to K(\Z,2)\) classifying a generator, since the projection is a fibration and induces an isomorphism on \(\pi_2\). This fiber is \(S^3\). Indeed the inclusion \(\mathbf{CP}^1\to\mathbf{CP}^{\infty}\) pulls the universal circle bundle back to the Hopf bundle \cite[Examples~4.45, 4.50 and 4.51]{Hatcher2002}. Changing the sign composes with a homotopy equivalence of the base. This contradicts the preceding case \(n=3\). Already the comparison of the two fibers before and after passage to the fifth Postnikov section induces isomorphisms through degree five, by the homotopy sequences over the common second stage.
\end{proof}

In the usual cohomology there is no contradiction, because \(\mathrm{Sq}^1\) vanishes on the reductions of integral classes. Here \(\mathrm{Sq}^1\iota=\beta\varphi\iota\) is not zero. For \(n=1\) it is the class of the cocycle \(xy\), that is, of the extension \(E\) of Example~\ref{ex:vi4-sch-e}. So the difficulty that Grothendieck saw for the homology of \(K(\Z,1)\) is also the one that prevents the construction of spheres.

For \(n\ge3\) the proof uses only the Postnikov section through degree \(n+2\), including its attaching classes. For \(S^2\) the argument through the Hopf fiber uses the section through degree five. The circle does occur, by taking \(K(\mathbb G_{\mathrm a},1)\). These conclusions concern the principal towers in the definition above. For arbitrary models we do not know the answer to the question that Grothendieck asks on scan~57 and that is also mentioned in \cite{Ekedahl2002}.

\begin{question}
Is every simply connected homotopy type of finite type the homotopy type of \(X_*(\Z)\), for a simplicial unipotent bundle \(X_*\) over \(\Z\) with components of finite type?
\end{question}

\subsection*{Small models of the \(3\)-sphere}

On scans~57 and~58 Grothendieck remarks that there seems to be no satisfactory algebraic model for the relation between the spheres \(S^2\) and \(S^3\). The sphere \(S^3\) has the homotopy type of the group \(G=\mathrm{SL}(2,\mathbf C)\), and \(S^2=\mathbf P^1(\mathbf C)\) is the quotient of \(G\) by a Borel subgroup~\(B\), which has the homotopy type of a circle. He misses a simplicial group with the homotopy type of \(S^3\) and a subgroup with that of \(S^1\) that play the parts of \(G\) and~\(B\) and are as economical as possible. For usual homotopy types we can minimize the numbers of generators in a free group and subgroup together. We call a simplicial group \emph{free} if its components are free groups with bases that are stable under the degeneracy operators. The elements of the bases that are not degenerate are its \emph{generators}. We use compatible bases for a pair. This means that in each degree the intersection with the subgroup is a free basis of the subgroup, as in Kan \cite[Definition~3.2]{Kan1958Minimal}. In particular all faces of the chosen subgroup generators must be words in that basis. Taking the smallest simplicial subgroup containing a list of elements would not by itself ensure this.

\begin{proposition}\label{prop:vi4-sch-small-s3}
There are a free simplicial group \(\Gamma\) with one generator \(x_n\) in each of the degrees \(n=1,3,5,\dots\) and \(n=2,6,10,\dots\), and in no other degree, and a homomorphism from \(\Gamma\) to the group of the singular simplices of \(\mathrm{SL}(2,\mathbf C)\) with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On underlying simplicial sets it is a homotopy equivalence. The generators \(x_n\) with odd~\(n\) and their degeneracies form a compatible basis of a simplicial subgroup \(\Gamma'\). The homomorphism restricts to a homotopy equivalence of its underlying simplicial set with the singular complex of the upper triangular subgroup. So \(\Gamma\), \(\Gamma'\) and \(\Gamma/\Gamma'\) have the homotopy types of \(S^3\), \(S^1\) and~\(S^2\).
\item Let \(\Delta\) be a free simplicial group whose classifying complex has the homotopy type of that of \(\mathrm{SL}(2,\mathbf C)\). Suppose that \(\Delta\) has a simplicial subgroup \(\Delta'\) with compatible bases such that \(\overline W\Delta'\to\overline W\Delta\) is equivalent to the map between the classifying complexes of the upper triangular matrices and of \(\mathrm{SL}(2,\mathbf C)\). Then \(\Delta'\) has at least one generator in every odd degree, and \(\Delta\) has at least one more generator in each of the degrees \(2,6,10,\dots\)
\item All faces of \(x_1\) are~\(1\). One can take \(d_0x_2=x_1\) and \(d_0x_3=[s_1x_1,s_0x_1]\), and all other faces of \(x_2\) and \(x_3\) are~\(1\).
\end{enumerate}
\end{proposition}
\sourcecredit{The free pair and the proof by relative homology are due to Claude Opus~5.6 (effort max). Kan \cite[Definitions~2.1--2.4 and Theorem~2.5]{Kan1958Minimal} treats minimality for a single free simplicial group trivial in degree zero with finitely generated homotopy groups. The commutator in \textup{(c)} occurs in Kan's calculation of \(\pi_3(S^2)\) \cite[\S21, pp.~308--310]{Kan1958}.}

\begin{proof}
Let \(K\) be a simplicial group. Write \(BK\) in this proof for the diagonal of the nerves of the groups \(K_j\). It represents the same classifying space as \(\overline WK\) \cite{Kan1958CSS}. Indeed the diagonal of the nerves of the translation categories is free and contractible, by degreewise contractibility and \cite[IV, Proposition~1.7]{GoerssJardine1999}. Take its product with \(WK\) and then divide by the diagonal action. Both projections on orbit spaces are equivalences by the homotopy sequences of the principal bundles \cite[V, Corollary~2.7 and Lemma~4.6]{GoerssJardine1999}. The equivalence of \(K\) with the loops on \(BK\) sends an element to its one-edge loop, up to orientation. Lifting that edge to the translation category gives the element as endpoint.

\emph{Attaching a generator.} Let \(m\ge1\). An element \(c\in K_{m-1}\) with all faces trivial specifies a based map from the simplicial \((m-1)\)-sphere \(S\) to \(K\). Put \(D=\Delta^m/\Lambda^m_0\), with \(S\) given by its boundary. Thus only face zero of the top simplex survives. Write \(F\) for Milnor's free simplicial group on a pointed set in each degree \cite[\S22]{Kan1958}. The pushout
\[
             K\ \mathop{*}_{FS}\ FD
\]
adjoins a generator \(x\) of degree \(m\) with \(d_0x=c\) and \(d_ix=1\) for \(i>0\). To extend a homomorphism \(f\colon K\to H\) to this group is to choose \(y\in H_m\) with \(d_0y=f(c)\) and other faces~\(1\). Such a \(y\) exists precisely when \(f(c)\) represents zero in \(\pi_{m-1}(H)\), by the description of homotopy in a Kan complex with all but one face fixed.

Applying \(B\) gives a homotopy pushout. Indeed, degree by degree \(FD\) is a free product of \(FS\) with the free group on the extra letters. The classifying space of a free product is modeled by the wedge of the two classifying spaces. Its fundamental group is the free product, and the universal cover is a tree of contractible spaces by the reduced word description. Hence the pushout of the nerves along the inclusion of the first factor maps by a weak equivalence to the nerve of the pushout. Pass to the diagonal, which preserves pushouts and inclusions and takes these equivalences to equivalences. Also \(BFL\simeq\Sigma L\) naturally for pointed simplicial sets \(L\) \cite[Theorem~22.1]{Kan1958}, \cite[V, Theorem~6.15]{GoerssJardine1999}. In fact the graph of one loop for each nonbasepoint, mapping the loops to the corresponding edges, gives a degreewise equivalence into the nerve of the free group. It follows that \(BFS\to BK\) represents the class of \(c\) in \(\pi_m(BK)\), and \(BFD\) is contractible. Thus the pushout attaches one \((m+1)\)-cell along this class.

(a) Let \(H\) and \(H'\) be the singular groups of \(\mathrm{SL}(2,\mathbf C)\) and of its upper triangular subgroup. They contain the singular groups of \(\mathrm{SU}(2)=S^3\) and its diagonal circle by equivalences, by polar decomposition for the first and contraction of the off-diagonal entry followed by radial retraction for the second. For both compact groups use the same contractible unit sphere in \(\mathbf H^\infty\), with \(\mathbf H\) the quaternions. Taking singular simplices gives free contractible spaces whose quotients are the singular complexes of the two projective spaces, since the bundles trivialize on each simplex. Hence the map of classifying spaces is modeled by
\[
       \mathbf{CP}^{\infty}\longrightarrow\mathbf{HP}^{\infty},
       \qquad \ell\longmapsto\ell\mathbf H .
\]
Compare \cite[Example~0.6, Theorem~3.19, p.~222 and Examples~4.45--46]{Hatcher2002}.

First map the free group on \(x_1\) to \(H'\) by a loop generating \(\pi_1(H')\). Its classifying space is \(S^2\), mapping by a generator to \(\mathbf{CP}^{\infty}=K(\Z,2)\). Inductively \(\mathbf{CP}^{i+1}\) is obtained from \(\mathbf{CP}^i\), \(i\ge1\), by attaching a cell via the circle quotient of \(S^{2i+1}\). This map generates \(\pi_{2i+1}(\mathbf{CP}^i)\) by the homotopy sequence. Represent it by \(c\) as above, and attach \(x_{2i+1}\). The map to \(H'\) extends since \(\pi_{2i}(H')=0\). Its classifying map still induces the original isomorphism in degree two and so agrees up to homotopy with the inclusion, with sign chosen on the first cell. This constructs \(\Gamma'\to H'\).

The fiber of the map of projective spaces is \(S^3/S^1=S^2\). The restriction in degree four is an isomorphism by the cohomology spectral sequence. In total degree four only \((4,0)\) occurs and the only possible source of a differential into it is \((1,2)\), which vanishes. Thus the degree-four generator can be chosen to restrict to the negative square of the degree-two generator. Since both integral cohomology rings are polynomial, the map on homology is bijective in degrees divisible by four. The relative homology of \(BH\) modulo \(B\Gamma'\) is therefore \(\Z\) in degrees \(3,7,11,\dots\), and otherwise zero. We use the mapping cylinder when the map is not an inclusion.

Start with \(\Gamma^{(0)}=\Gamma'\). After adjoining the generators in degrees \(2,6,\dots,4i-2\), suppose the remaining relative groups start in degree \(r=4i+3\). Both classifying spaces are simply connected. By relative Hurewicz \cite[Theorem~4.37]{Hatcher2002}, applied successively up to degree \(r\), the pair is \((r-1)\)-connected and the first relative homotopy group maps isomorphically to the first relative homology group. The homology boundary
\[
 H_r(BH,B\Gamma^{(i)})\longrightarrow H_{r-1}(B\Gamma^{(i)})
\]
is an isomorphism since \(H_r(BH)=H_{r-1}(BH)=0\). Thus the homotopy boundary of a relative generator gives a sphere in \(B\Gamma^{(i)}\) representing a homology generator and null in \(BH\). Choose its representative \(c\in\Gamma^{(i)}_{r-2}\) and attach \(x_{r-1}\). The map to \(H\) extends. Any choice works, since the new relative cell maps by an isomorphism on the first relative homology group, as seen on boundaries. The exact sequence of the three spaces removes just that group. This proves the induction.

The union \(\Gamma\to H\) induces a homology isomorphism on classifying spaces, since the nerve and homology commute with these increasing unions. It gives a homotopy equivalence there by simple connectivity, and thus a weak equivalence on the groups. Their underlying simplicial sets are Kan complexes. Finally \(\Gamma\to\Gamma/\Gamma'\) is a principal fibration, and the same holds for \(H\to H/H'\). The two equivalences give one on quotients, and \(H/H'\) is the singular complex of \(\mathbf{CP}^1\), again by triviality on simplices.

(b) For a free simplicial group \(\Delta\), take homology of its bisimplicial nerve first in the group direction. Every group in sight is free. Its reduced homology is concentrated in degree one, where it is the abelianization, by the graph description above. For a compatible subgroup the map on abelianizations in every degree includes part of a basis. Consequently the relative nerve also has just this one row, with the quotient in it. The normalized double complex thus gives
\[
 \widetilde H_{n+1}(B\Delta)=\pi_n(\Delta_{\rm ab}),\qquad
 H_{n+1}(B\Delta,B\Delta')=\pi_n(\Delta_{\rm ab}/\Delta'_{\rm ab})
 \qquad(n\ge0).
\]
In each case normalization quotients out the degenerate basis elements. The degree \(n\) terms for \(\Delta'\) and for the quotient have as bases exactly the generators of degree \(n\) in the subgroup and outside it, respectively. Their ranks bound the homology ranks, giving both assertions by (a).

(c) In degree \(0\) the group \(\Gamma\) is trivial. The generator \(x_2\) corresponds to \(\pi_3(\overline WH,\overline W\Gamma')=\pi_2(\overline W\Gamma')=\pi_1(\Gamma')\), which is generated by the class of~\(x_1\). For \(x_3\) let \(K\) be the free simplicial group with the single generator \(x_1\). Then \(\pi_2(K)=\pi_3(S^2)\) is infinite cyclic. The group \(K_2\) is free with the basis \(a=s_0x_1\), \(b=s_1x_1\), and all faces of \([b,a]\) are~\(1\), because each of them is a commutator of two elements that are both powers of \(x_1\). Let \(\gamma_rK\) be the \(r\)-th term of the lower central series. Use the convention \([b,a]=bab^{-1}a^{-1}\) as on p.~310 of \cite{Kan1958}. Compare \cite[Example~4.13]{Curtis1971Simplicial}. Here is a check without a presentation of all the boundaries. The simplicial abelian group \(\gamma_2K/\gamma_3K\) is the exterior square of \(K_{\rm ab}\). Indeed commutation is biadditive modulo \(\gamma_3\) and the elementary commutators are independent, as one sees by mapping each pair of letters to the two consecutive elementary generators of the integral upper unitriangular \(3\)-by-\(3\) group and killing the other letters. In degree \(l\) the basis of \(K_{\rm ab}\) is indexed by the \(l\) possible jumps of a surjection \([l]\to[1]\). A wedge of two different jumps is degenerate if a position remains at which neither jumps, since both factors repeat there. Thus the normalized exterior square is \(\Z\) in degree two, generated by the class of \([b,a]\), and zero otherwise. Since \(K/\gamma_2K\) has homotopy only in degree~\(1\), the class of \([b,a]\) is mapped to a generator of \(\pi_2(K/\gamma_3K)=\Z\). So it generates the infinite cyclic group \(\pi_2(K)\).
\end{proof}

So \(\Gamma_1\) is infinite cyclic, \(\Gamma_2\) is free on the three elements \(s_0x_1\), \(s_1x_1\), \(x_2\), and the next generators are attached by the nontrivial elements of homotopy groups that one meets in the cells of the projective spaces. All components are free groups of finite rank. Minimality here concerns the pair. In \(\Gamma\) alone one can kill the simplicial subgroup on \(x_1,x_2\) by quotienting by its normal closure. It is the contractible \(FD\) for \(m=2\). The quotient is still free on the remaining generators and the map gives a homology isomorphism on classifying spaces by (b), since the removed summand of the chain groups is the two-term complex with identity differential. The map is therefore an equivalence on underlying spaces, but it kills \(\pi_1\) of the designated subgroup.

There is also a reason for specifying the sense of equivalence in (a). A homomorphism from \(H\) to a free simplicial group is trivial. In every degree a continuous simplex in \(\mathrm{SL}(2,\mathbf C)\) is a product of exponentials of continuous Lie algebra valued functions. Indeed join it to the constant identity through maps on the simplex by contraction and a path to the identity. Subdivide the interval so finely that successive quotients lie in a logarithm chart, using compactness. Each exponential has roots of every order, whereas a nonidentity element of a free group has bounded root orders by cyclically reduced length. Thus an inverse up to homotopy on simplicial sets cannot be required to be a group homomorphism. For simplicial unipotent bundles over \(\Z\) we do not know whether there is a pair of groups with these properties. Theorem~\ref{thm:vi4-sch-spheres} rules out a particular construction of the underlying spaces by principal fibrations. A simplicial group in unipotent bundles need not be given with any such tower.

On scan~58 he proposes hemispherical complexes instead of simplicial ones, in the hope that they allow the homotopy invariants to be computed directly by source and target. On scan~59 he adds that he has not checked this for complexes that do not come from an \(\infty\)-groupoid. It is not true for them. Let \(X\) be the hemispherical set with one element \(e\) in degree~\(0\) and one element \(u\) in degree~\(1\) that is not degenerate, with source and target~\(e\). Take all cells in higher degrees to be degenerate. Then \(X\) has the homotopy type of a circle. Indeed the graph in Step~2 of the proof of Theorem~\ref{thm:vi4-hemispheres} retains just the loop \(u\), and the two components of the presheaf of arrows are points. The elements of degree \(1\) with source and target \(e\) are \(u\) and the degenerate one, and there is no element of degree \(2\) that connects them. So the recipe gives a set with two elements in place of~\(\Z\). Moreover, by Theorem~\ref{thm:vi4-hemispheres} the hemispherical sets have only the homotopy types of disjoint unions of wedges of spheres.
\section{Binomial schemes}\label{sec:vi4-sch-binomial}

Grothendieck suggests an explanation for the failure of the first comparison (scan~60). The cohomology of \(L(X_*)\) uses polynomials with integral coefficients, while on the group \(\Z\) there are more polynomial functions with integral values. For a free abelian group \(M\) of finite type let \(\operatorname{Int}(M)\) be the ring of the functions \(M\to\Z\) that are given by polynomials with rational coefficients; he writes \(\mathrm{Symbin}\). The binomial coefficients \(\binom tj\), \(j\ge0\), are a basis of \(\operatorname{Int}(\Z)\), and \(\operatorname{Int}(M\times M')=\operatorname{Int}(M)\otimes\operatorname{Int}(M')\). On scan~62 he asks whether for a
simplicial abelian group \(L_*\) with components that are free of finite type the homomorphism
\begin{equation}\label{eq:vi4-sch-int}
  \operatorname{Int}(L_*)\longrightarrow\operatorname{Map}(L_*,\Z)
\end{equation}
of cosimplicial rings is a quasi-isomorphism, if \(\pi_0(L_*)=0\), or at least if also \(\pi_1(L_*)=0\).

Here \(\operatorname{Int}(M)\) is his \(\operatorname{Symbin}_{\Z}(M^\vee)\). We take the word ``semisimplicial'' on typescript p.~503 to include degeneracies, as in the example on the same page of the object associated to \(\Z\) in degree \(n\). This is also the convention in \cite[1.1--1.2, pp.~205--206]{DoldPuppe1961}. The extra condition on \(\pi_1\) will be unnecessary.

\begin{theorem}\label{thm:vi4-sch-binomial}
Let \(L_*\) be a simplicial abelian group whose components are free of finite type, and let \(\pi_0(L_*)=0\). Then \eqref{eq:vi4-sch-int} is a quasi-isomorphism.
\end{theorem}
\sourcecredit{Cote~134-7, scan~62, typescript p.~503. For \(K(\Z,n)\), \(n\ge1\), see \citet[Lemma~2.7]{Ekedahl2002}, \citet[Corollaire~3.4]{Toen2020} and \citet[Propositions~4.1--4.2]{Horel2024}. The first uses principal fibrations, the second the affine group with coordinate ring \(\operatorname{Int}(\Z)\), the third the free binomial ring on the cosimplicial dual. The following proof uses a single bisimplicial comparison.}

\begin{proof}
\emph{Step 1.} Let \(A\) be a free abelian group of finite type, and let \(BA\) be the simplicial abelian group \([p]\mapsto A^p\). We show the assertion for \(BA\). The complex of \(\operatorname{Map}(BA,\Z)\) computes the cohomology of the group~\(A\). Let first \(A=\Z\). The sequences
\[
  0\longrightarrow\Z\longrightarrow\operatorname{Int}(\Z)\xrightarrow{D}\operatorname{Int}(\Z)\longrightarrow0,\qquad
  0\longrightarrow\Z\longrightarrow\operatorname{Map}(\Z,\Z)\xrightarrow{D}\operatorname{Map}(\Z,\Z)\longrightarrow0
\]
with \(D(f)(t)=f(t+1)-f(t)\) are exact, the first one because \(D\binom tj=\binom t{j-1}\). The addition of \(\Z\) makes \(\operatorname{Int}(\Z)\) a coalgebra, and the first sequence is a resolution of the trivial comodule \(\Z\) by cofree comodules. So the complex of \(\operatorname{Int}(B\Z)\) has the cohomology \(\Z\) in degrees \(0\) and \(1\) and zero in higher degrees, as does the complex of \(\operatorname{Map}(B\Z,\Z)\), and the generator \(t\) of the cohomology in degree~\(1\) is the same. For \(A=\Z^r\) we have \(\operatorname{Int}(A^p)=\operatorname{Int}(\Z^p)^{\otimes r}\). By the
theorems of Eilenberg--Zilber and K\"unneth the numerical cohomology ring is \(\Lambda^*(A^\vee)\). On all cochains use \(BA\simeq(S^1)^r\). The inclusion carries the coordinate characters and their products to the corresponding exterior basis. This argument uses a tensor product formula for numerical functions. For arbitrary functions there is no such formula on the cochain groups.

\emph{Step 2.} Let \(A_*\) be a simplicial abelian group with components that are free of finite type, and let \(L_*\) be the diagonal of the bisimplicial group \([p],[q]\mapsto A_q^p\). By Step~1 the map \(\operatorname{Int}(A_q^p)\to\operatorname{Map}(A_q^p,\Z)\) of bicosimplicial groups is a quasi-isomorphism in the direction of \(p\), for every~\(q\). So the total complexes are quasi-isomorphic, and by the theorem of Eilenberg--Zilber so are the complexes of the diagonals. This is the assertion for \(L_*\).

\emph{Step 3.} Let \(L_*\) be as in the theorem, and let \(N\) be the normalized complex. Since \(N_1\to N_0\) is surjective and \(N_0\) is free, \(N\) is homotopy equivalent to a complex \(N'[1]\), where the components of \(N'\) are free of finite type and zero in negative degrees. Let \(A_*\) correspond to \(N'\). The normalized complex of the diagonal in Step~2 is quasi-isomorphic to \(N'[1]\), and since all components are free, it is homotopy equivalent to~\(N\). By the theorem of Dold and Kan \(L_*\) and the diagonal are homotopy equivalent as simplicial abelian groups. If one applies \(\operatorname{Int}\) and \(\operatorname{Map}(-,\Z)\) to the components,
simplicial homotopies become cosimplicial homotopies. Indeed the individual maps in a simplicial homotopy are homomorphisms, so that one can pull functions back along them. Their alternating sum after pullback gives a cochain homotopy before normalization \cite[Theorem~2.6]{Dold1958}. So the assertion for \(L_*\) follows from Step~2.
\end{proof}

If \(\pi_0(L_*)\ne0\), the characteristic function of the zero component gives an ordinary \(0\)-cocycle outside the image. On the multiples of a vertex in a nonzero component it vanishes infinitely often and takes the value one at zero. No polynomial does this.

For the other reading of ``semisimplicial'', retain only the face maps. Take \(L_2=\Z\), every other \(L_j=0\), and all faces zero. The associated chain complex has \(H_0=H_1=0\). On functions the alternating sum from degree one to two includes the constants, and from two to three it is zero. Thus in \(H^2\) the comparison is
\[
 \operatorname{Int}(\Z)/\Z \longrightarrow
 \operatorname{Map}(\Z,\Z)/\Z ,
\]
which again misses the characteristic function of zero. The degeneracies in the simplicial statement matter.

\emph{The degree filtration on a torus.}
One can see the comparison one degree at a time in this example. Filter by total polynomial degree, writing \(F_w\) for the part of degree at most \(w\). Use normalized cochains. For \(B\Z\) and cochain degree \(p>0\) the basis consists of
\[
  \prod_{i=1}^{p}\binom{x_i}{a_i},\qquad a_i>0 .
\]
Indeed setting any coordinate equal to zero gives zero. Fix \(w=\sum a_i\). In the differential, the two end faces drop a coordinate and the inner faces add adjacent coordinates. Expand \(\binom{x+y}a=\sum_{b+c=a}\binom xb\binom yc\). All terms with a zero part cancel in pairs. Thus the differential replaces \(a_i\) by two positive parts in every way, with sign \((-1)^i\). This is the weight splitting used by Ekedahl \cite[proof of Lemma~2.7]{Ekedahl2002}.

Read a composition of \(w\) as a set of cuts in the \(w-1\) gaps. Take the exterior monomial on those gaps in increasing order. Inserting a cut at position \(i\) has sign \((-1)^i\), so the differential is left multiplication by \(-\sum_{j=1}^{w-1}e_j\). For \(w>1\) contraction by the negative of the first dual basis vector contracts the complex. Weight one leaves \(x_1\) in degree one, weight zero the constants in degree zero.

For \(A=\Z^r\) take the tensor factors for the \(r\) coordinates. The Eilenberg--Zilber maps and homotopies preserve total weight, since each cosimplicial operator on the separate factors preserves it by the same binomial identity. Thus weight \(w\) has cohomology only in degree \(w\), where it gives \(\Lambda^w(A^\vee)\). In particular the inclusion into all cochains from \(F_w\) induces isomorphisms through degree \(w\), and the source is zero above \(w\). The filtration makes sense without choosing coordinates. The splitting uses the chosen coordinates. We saw in Section~\ref{sec:vi4-sch-linearization} why the assertion about \(F_w\) changes for a nilpotent group.

\emph{The higher operations.}
On scans~38--39 of cote~137 \cite{GrothCote137} Grothendieck asks how much of a space one can recover from cochains with products and divided powers. For the inclusion \eqref{eq:vi4-sch-int} one can say precisely which operations come across. Compare the end of \S4 of \cite{Ekedahl2002}. The action of the Barratt--Eccles operad on the normalized cochains of the underlying simplicial set restricts to the numerical cochains. For inputs of degrees at most \(w_1,\ldots,w_r\) as polynomials the output has degree at most \(\sum w_j\). This holds for every \(L_*\) in the question, independently of connectedness.

Indeed the table reduction and interval cuts of Berger and Fresse \cite[Theorems~1.3.2, 2.1.1 and \S2.2]{BergerFresse2004} express each operation on \(f_1,\ldots,f_r\) as a finite signed sum of terms
\[
 x\longmapsto\prod_{j=1}^r f_j(c_j^*x),
 \qquad x\in L_n,\quad c_j\colon[m_j]\longrightarrow[n].
\]
The table assigns labels to consecutive intervals with common endpoints. Concatenate the vertex lists of the intervals with label \(j\) to obtain the ordered map \(c_j\). A repetition makes the corresponding simplex degenerate. For the boundary, permutation and composition rules compare \cite[\S\S2, 6--8]{McClureSmith2003}, allowing for the sign convention. All \(c_j^*\) are linear, so the bound follows term by term. The unit is constant. Normalization and all the operad identities hold by the inclusion into ordinary cochains. The same proof works for a group nerve with the total degree used in Section~\ref{sec:vi4-sch-linearization}, by the calculation there with the augmentation ideal.

Thus in the connected case this inclusion is a quasi-isomorphism of algebras over the operad. An arbitrary numerical map need not preserve the degree filtration, as \(x\mapsto\binom x2\) shows. Nor does restriction of this particular action give a criterion for recognizing cochains of spaces among complexes with divided powers.

Already for \(B\Z\), passing to leading terms changes a higher operation. The ordinary cup product concatenates the lists of binomial indices, so the weight splitting above identifies the two complexes as associative differential graded algebras. For cup-one on two one-cochains the cut \((1,2,1)\) on an edge has a single surviving term. Modulo two it multiplies their values. With \(x\) the coordinate of the edge, this gives
\[
 x\smile_1 x \equiv x^2=2\binom x2+x\pmod 2 .
\]
Consequently \(Sq^0\) fixes the degree-one class in the numerical complex. In the associated graded, the product has weight two. Only \(2\binom x2\) remains, which reduces to zero, while the class of \(x\) still generates \(H^1\). This separates the two induced actions even up to a zigzag of quasi-isomorphisms over the operad modulo two. Equivalently, on the Rees complex \(\sum_{w\ge0} h^w F_w\) the value on \(hx,hx\) is \(h(hx)\) modulo two. The two specializations are \(h=1\) and \(h=0\).

\emph{The derived functor on p.~503.}
There are two questions. Does the particular subring of numerical functions give the cohomology? More generally, does \emph{some} non-additive functor \(B\) give the cohomology or homology of \(K(\pi,n)\)? For the second, Dold and Puppe give an answer natural in the abelian group \(\pi\) for every \(n\geq0\) \cite[4.15--4.16 and 9.7--9.9, pp.~231--232 and~285--286]{DoldPuppe1961}. Take a simplicial free resolution \(P\) of \(\pi\) in degree \(n\). Applying \(M\mapsto\Z[M]\) gives the chains of its underlying simplicial set, and \(M\mapsto\Hom(\Z[M],\Z)\) gives the cochains. Indeed the underlying simplicial set has type \(K(\pi,n)\).

Their second choice for \(n>0\) is the symmetric algebra. Here we must distinguish the answer for each \(\pi\) from its compatibility with homomorphisms. On cote~136, scan~363, Grothendieck associates the weight grading to this calculation and marks the case of a complex concentrated in a single degree in the margin \cite{GrothCote136}. Codex (OpenAI GPT-6.3 Astra, Ultra) developed the comparison with this sheet and the example of seven cyclic subgroups for Tome~II.A.

Choose a connected pointed Moore space \(X\) with reduced integral homology \(\pi\) in degree \(n\) and zero elsewhere. Attach \((n+1)\)-cells to a bouquet of \(n\)-spheres by an injective presentation matrix for \(\pi\), using words for the attaching maps when \(n=1\). Take a pointed simplicial model, for example the singular complex. We can take \(P=\widetilde{\Z}[X]\), the reduced free simplicial abelian group. The maps of simplicial rings
\[
  \operatorname{Sym} P
   \ \xrightarrow{\sim}\ \Z[SP^\infty X]
   \ \longrightarrow\ \Z[P]
\]
have different origins. In the first, a generator \(x\) goes to its singleton minus the empty sum, with inverse sending the singleton to \(1+x\) \cite[(10.10)]{Dold1958}, \cite[Lemma~4.0.3]{Zakharov2026Derived}. This respects a face sending \(x\) to the basepoint. The second is induced by group completion.

To see the effect of completion even for an infinite presentation, realize the simplicial sets. Realization commutes with the finite products, quotients and increasing union defining the symmetric product, in compactly generated spaces. By Dold and Thom \cite[6.10, I--II]{DoldThom1958Products} the positive homotopy groups of \(SP^\infty X\) are the reduced homology groups of \(X\), and the singleton map induces the Hurewicz map under this identification. The same holds for \(X\to P\) by normalization. Indeed a simplicial sphere is sent to the cycle representing its fundamental class in the reduced chains of \(X\), with the usual subdivision if needed. The Hurewicz map in degree \(n\) is onto by construction, also for \(n=1\) by abelianization. Thus completion gives the identity under the two identifications in degree \(n\). Both spaces are connected and have no other positive homotopy groups. This proves the quasi-isomorphism on free chains. It respects the Pontryagin product by the shuffle map and multiplication. Consequently for each group
\[
 H_i(K(\pi,n),\Z)\simeq
   \bigoplus_{d\geq0} L_i\operatorname{Sym}^d(\pi,n),
 \qquad
 L_i\operatorname{Sym}^d(\pi,n)=H_i(N\operatorname{Sym}^d P).
\]
Weight zero supplies the unit.

\smallskip
\noindent\emph{When the comparison is natural.}
For \(n\geq2\) it is natural for all abelian groups. For \(n=1\) it is natural on free abelian groups. Compare the bar calculation for free abelian groups in Touzé \cite[Proposition~8.1, Remark~8.2 and Corollary~8.3]{Touze2014Bar}, the filtration of Breen, Mikhailov and Touzé \cite[p.~258 and Appendix~B]{BreenMikhailovTouze2016}, and Zakharov \cite[Proposition~3.1.3, Theorem~4.0.6, Corollary~4.0.8 and Remark~4.0.9]{Zakharov2026Derived}. The last gives the multiplicative comparison for finitely generated groups, including torsion, when \(n\geq2\). Here is the argument for the single occupied degree in the manuscript.

Suppose first \(n\geq2\). Realize a given homomorphism \(\pi\to\pi'\) by a map of the chosen Moore spaces. The target is \((n-1)\)-connected. By Hurewicz we can map each generating sphere to the prescribed class. Each attaching sphere then maps to zero in homology, hence to zero in \(\pi_n\), so the map extends cell by cell. In degree one, for free abelian groups, use bouquets of circles and represent the required columns by words.

The displayed comparison commutes with these pointed maps. It need not commute on chains with an arbitrary homomorphism between the free groups in a simplicial degree. Indeed \([x+y]-[0]\) differs from \(([x]-[0])+([y]-[0])\) by their product in the group ring. What makes one lift at a time sufficient is that the induced maps of the normalized resolutions are unique up to chain homotopy. The exact part below \(n\) splits off in contractible pairs from the bottom. In degree \(n\) the difference of two lifts has image in the boundaries. Lift it one degree higher by freeness, subtract the resulting homotopy and repeat in each higher degree. By Dold \cite[Theorem~2.6]{Dold1958} this gives a simplicial homotopy. The identities of a simplicial homotopy use composition and equality, so both functors preserve them. Thus the comparison is independent of the model by applying the argument to the identity, and compatible with composition by applying it to two lifts of a composite. This is naturality in the ordinary homotopy category. It does not choose a functorial Moore space.

The cochain assertion has the same positive range. In fact the cone of a quasi-isomorphism between nonnegative complexes of free abelian groups is contractible, by splitting each surjection onto the free cycles. Hence applying \(\Hom(-,G)\) for any abelian group \(G\) preserves the comparison and its homotopies. The dual of the sum of weights is a \emph{product} of duals. It must be distinguished from the polynomial algebra on the dual.

\smallskip
\noindent\emph{Where each weight starts.}
We need the first shift on cote~136, scan~362, as read by Codex for Tome~II.A,
\[
 L_i\operatorname{Sym}^d(\pi,n)
   \simeq L_{i-d}\Lambda^d(\pi,n-1),\qquad n\geq1 .
\]
To see it directly choose a simplicial free resolution \(A\) in degree \(n-1\). By Step~2 the diagonal of \((r,s)\mapsto A_s^r\) with the bar faces resolves \(\pi\) in degree \(n\). Apply the symmetric algebra. In horizontal degree \(r\) this gives the \(r\)-fold tensor power of \(S=\operatorname{Sym}(A_s)\). Interior faces multiply and end faces apply the augmentation. Thus horizontal homology is \(\operatorname{Tor}^{S}_*(\Z,\Z)\). Indeed the one-sided free bar resolution before tensoring with the augmentation has an extra degeneracy inserting the unit at the free end, which contracts its augmented complex.

The Koszul resolution \(S\otimes\Lambda^*(A_s)\) gives the same Tor. For a finite basis it is the tensor product of the one-variable resolutions by multiplication by the variable. Exactness for an arbitrary basis follows by filtered union. The map to the bar resolution sends a wedge to the alternating sum of tensors of its entries. Opposite orders cancel at adjacent multiplications and the end face gives the Koszul differential. It lifts the identity and respects weight. After augmentation the Koszul differential is zero. In weight \(d\) just horizontal degree \(d\) remains, with \(\Lambda^d(A_s)\), naturally in \(A_s\). Taking vertical homology and using Eilenberg--Zilber proves the shift. In particular weight \(d\) vanishes in degrees \(i<d\), and at \(n=1\) its first group is \(\Lambda^d\pi\). For the latter assertion the two faces of a free presentation impose exactly the wedges containing a relation, by multilinearity.

\smallskip
\noindent\emph{A test with integral cochains in degree four.}
For arbitrary \(\pi\) at \(n=1\), Mikhailov \cite[§3, Lemma~3.1 and Corollary~3.1]{Mikhailov2012Splitting} shows that the exterior cube in third homology is not a natural summand. His proof takes the cross-effect with \(\Z/2\Z\) and uses the nonsplitting of the universal coefficient sequence in degree two. We give the consequence for integral cochains of the argument of Codex with the seven cyclic subgroups.

Put \(C=\Z/2\Z\), \(E=C^3\) and abbreviate \(H_j(K(A,1),\Z)\) to \(H_j(A)\). The normalized bar complex of \(C\) has one generator in each degree. Its differential is multiplication by two in positive even degrees and zero in odd degrees. Thus \(H_1(C^2)=C^2\), \(H_2(C^2)=C\) and \(|H_3(C^2)|=8\) by K\"unneth. A second application gives \(|H_3(E)|=8\cdot 2\cdot 2\cdot 4=2^7\). The first three factors come from bidegrees \((3,0),(2,1),(0,3)\), the last from the torsion product in bidegree \((1,1)\).

Each \(0\ne v\in E\) contributes the cycle \([v|v|v]\) from its cyclic subgroup. Pair their reductions with the cup monomials \(x_i^3,\ x_i^2x_j\ (i<j),\ x_1x_2x_3\) in the three coordinate characters modulo two. The entry is one precisely when the support of the monomial is contained in the support of \(v\). This is a triangular matrix with diagonal one in order of increasing cardinality. The seven cycles therefore generate \(H_3(E)\). Any natural map \(H_3(A)\to\Lambda^3 A\) kills them since \(\Lambda^3 C=0\). Projection onto weight three would be onto \(\Lambda^3 E=C\), which is impossible.

For the integral coefficients of p.~503, restriction gives an injection
\[
 H^4(K(E,1),\Z)\longrightarrow
       \prod_{0\ne v\in E} H^4(K(\langle v\rangle,1),\Z).
\]
Indeed for these finite groups the left and right terms are naturally the character groups of the corresponding \(H_3\). The integral homology in degrees three and four is finite by the same bar and K\"unneth calculation, so the universal coefficient sequence has only the Ext term, and \(\Ext^1(H_3,\Z)=\Hom(H_3,\Q/\Z)\). The symmetric algebra has a direct cochain factor of weight three. Its degree-four cohomology is \(\Hom(\Lambda^3 E,\Q/\Z)\ne0\) and restricts to zero on all seven subgroups. Here too the fourth homology is finite since it is a summand of the objectwise answer. Thus already with \(G=\Z\) the symmetric choice in \cite[9.9]{DoldPuppe1961} requires the qualification on naturality. At \(n=1\) the group ring remains natural for every abelian group, and the numerical inclusion remains natural on finite free resolutions.

\smallskip
\noindent\emph{Which space supplies the variables?}
The binomial functions have a further use. Let \(X\) now be any connected pointed simplicial set finite in each degree and put \(P=\widetilde{\Z}[X]\). Write \(P^\vee\) for the cosimplicial group of functions on \(X\) vanishing at the basepoint. We claim that for \(m\geq0\)
\[
 \operatorname{Bin}(P^\vee)/I_{>m}
      \ \simeq\ \operatorname{Map}(SP^m X,\Z)
\]
as cosimplicial rings. On the left \(\operatorname{Bin}(P^\vee)=\operatorname{Int}(P)\) and \(I_{>m}\) is the span of the binomial monomials of total degree greater than \(m\) in the simplex coordinates. This specifies the argument of the functor in the dual of (4.0.4) of Zakharov \cite[pp.~13, 15--17 and 19]{Zakharov2026Derived}. Use the reduced functions on \(X\) in both formulas of Proposition~6.0.1, as in the proof of Theorem~7.2.3. The displayed argument \(SP^m X\) in the proposition would apply the symmetric product twice.

In a given simplicial degree index the coordinates by nonbasepoint simplices \(s\). A multiset with \(m\) entries gives their multiplicities \(b_s\geq0\), with \(|b|=\sum b_s\leq m\). The other entries are basepoints. Evaluate the monomials
\[
  p_a(x)=\prod_s\binom{x_s}{a_s},\qquad |a|\leq m,
\]
at these lists \(b\). The entry is zero unless \(a_s\leq b_s\) for all \(s\) and equals one for \(a=b\). In order of increasing total size the matrix is triangular with diagonal one. Higher monomials vanish there. This proves the claim by restriction, and proves that \(I_{>m}\) is an ideal. Under a pointed map, coordinates pull back to sums over disjoint fibers. Vandermonde's formula preserves total weight in this substitution \cite[Proposition~5.0.3]{Zakharov2026Derived}. Arbitrary linear maps need not do so. For example \(\binom{2x}{2}=4\binom x2+x\).

At infinity every function on the finite multisets has a unique expansion in the \(p_a\), by the same triangular calculation for each \(m\). The resulting series is pointwise finite. Thus all functions give a product of the weight groups, while numerical functions give their direct sum. The weight \(d\) group is the dual of \(\operatorname{Sym}^d P\). Indeed sending \(x_s\) in the symmetric algebra to the singleton minus the unit gives
\[
  [b]=\prod_s(1+x_s)^{b_s}
      =\sum_{a\leq b} p_a(b)\,x^a
\]
in the monoid ring, with \(x_s\) here denoting the generator, dual to the coordinate. This is the pairing of \cite[5.0.4--5.0.6]{Zakharov2026Derived}. The diagonal on the generator is \(x_s\otimes1+1\otimes x_s+x_s\otimes x_s\). In particular multiplication of functions can lower total weight.

The sum includes into the product by a quasi-isomorphism. Indeed the argument of Step~3 replaces \(P\) up to simplicial homotopy by a bar diagonal, since \(X\) is connected. The preceding Koszul calculation, which used only freeness of \(A_s\), gives \(H_i(N\operatorname{Sym}^d P)=0\) for \(i<d\), also for this general \(P\). The same vanishing holds in cohomology for its dual by universal coefficients. Normalization commutes with sums and products, and both are exact for abelian groups. Hence in each cohomological degree only finitely many weights contribute. The argument applies unchanged to the tail \(d>m\). Thus restriction of numerical functions gives a quasi-isomorphism from \(I_{>m}\) to the cochains of the pair \((SP^\infty X,SP^m X)\), and from \(\operatorname{Bin}(P^\vee)\) to the cochains of \(SP^\infty X\). In the latter formula too the variables come from \(X\). These comparisons preserve products since the maps before normalization are restrictions of functions. The natural comparison of Proposition~6.0.2 uses the inclusion into all functions on a simplicial abelian group, the map of our theorem.

Take \(X=\Delta^2/\partial\Delta^2\), \(m=2\) and \(Y=SP^2 X\). Over \(\Q\) the chains of a symmetric square are the coinvariants of the chains of the Cartesian square. Indeed the simplices are orbits, and averaging makes coinvariants exact. By Eilenberg--Zilber and K\"unneth we can take the graded interchange on homology. Thus \(Y\) has one generator in each of degrees \(0,2,4\) and no others. In \(SP^2 Y\) degree four has two generators, from the pairs of degrees \((0,4)\) and \((2,2)\). Duality gives the same ranks in cohomology. This distinguishes the two inputs even additively.

For \(\pi\) finitely generated and \(n>0\), shift a two-term finite free resolution of \(\pi\) to degrees \(n,n+1\) and apply Dold--Kan. This gives a resolution \(L_*\) as in the theorem, so \(M\mapsto\operatorname{Int}(M)\) gives the same cohomology. The comparison is natural on resolutions and passes to derived functors by the homotopy argument in Step~3 \cite[4.2--4.5]{DoldPuppe1961}.

For homology there is a corresponding single covariant functor on finite free groups,
\[
 M\longmapsto\varprojlim_m\Z[M]/I^{m+1},
\]
where \(I\) is the augmentation ideal. Indeed in a basis write \(T_i=[e_i]-1\). The quotient has the monomial basis through total degree \(m\), since the inverses of \(1+T_i\) expand there as finite geometric series. The coefficient of \(T^\alpha\) in \([x]\) is \(\prod_i\binom{x_i}{\alpha_i}\). Thus the duals of the quotients have union \(\operatorname{Int}(M)\), and its full integral dual is the displayed limit. Evaluation at points gives the completion map. Compare the different pairing in Section~\ref{sec:vi4-sch-linearization}, which uses polynomials with integral coefficients.

Here is why this dualization computes homology. Write \(C=N\Z[L_*]\) and \(A=N^*\operatorname{Int}(L_*)\). The homology of \(C\) is finitely generated in every degree. Indeed Steps~2 and~3 give the first-quadrant homology spectral sequence of the bisimplicial nerve, with groups \(H_p(BA_q,\Z)\) finitely generated by Step~1. Choose a complex \(P\) of finite free groups in each degree mapping quasi-isomorphically to \(C\). To do so, take a free presentation of length one of each homology group, lift the generators to cycles and the relations to chains bounding the corresponding cycles, then sum the shifted presentations. The map \(P\to C\) is a homotopy equivalence. Its cone is acyclic with free terms, hence splits since its cycles are free.

Now \(A\to C^\vee\to P^\vee\) is a quasi-isomorphism by the theorem. Both ends have free terms, the first by the binomial basis and split normalization. The same cone argument makes the composite a homotopy equivalence. Its dual is the composite
\[
 P=P^{\vee\vee}\longrightarrow C\longrightarrow A^\vee
\]
by naturality of evaluation. Thus \(C\to A^\vee\) is a quasi-isomorphism. Normalization commutes with the dual here by the splitting into normalized and degenerate parts. This proves the assertion for the limit functor. A single fixed quotient cannot work for all \(\pi\) even for \(n=1\), by taking a torus of rank \(m+1\) and testing degree \(m+1\).

\subsection*{Schematization with binomial polynomials}

The last suggestion on p.~503 goes further. Can a choice of \(B\) lead to a theory of unipotent bundles in which ordinary homotopy types have essentially unique models? Agreement of the derived groups alone supplies neither these bundles nor the comparison of maps. Grothendieck hopes that, with suitable connectivity assumptions, every ordinary homotopy type will have an essentially unique schematization by such ``binomial schemes'', and that one can work over rings with binomial operations \(x\mapsto\binom xj\) (scans~61--62). Ekedahl and Horel obtain two versions with a finite type hypothesis. Both allow connected nilpotent spaces.

Ekedahl calls a map \(\Z^r\to\Z^s\) \emph{numerical} if its components belong to \(\operatorname{Int}(\Z^r)\). He considers simplicial objects of the category of free abelian groups of finite type with the numerical maps as arrows. Among them are Ekedahl's \emph{special numerical spaces} \cite[Definition~2.6]{Ekedahl2002}. As in Section~\ref{sec:vi4-sch-spheres} one starts at a point and takes a tower of principal fibrations, here with numerical maps. All stages have a single vertex and the tower stabilizes in each simplicial degree. One allows several steps for \(\pi_m\). Filter it by starting with the whole group and at each step taking the subgroup generated by \(\gamma(x)x^{-1}\) for \(\gamma\in\pi_1\) and \(x\) in the preceding subgroup, using conjugation for \(m=1\). The fibers are Dold--Kan objects of complexes of finite free groups with homology concentrated in a single degree \(m\), given there by successive quotients of this filtration.

\begin{theorem}[Ekedahl]\label{thm:vi4-sch-ekedahl}
Forgetting the numerical structure defines an equivalence between the category of pointed special numerical spaces, with the numerical homotopy classes of maps, and the full subcategory of the pointed homotopy category formed by the connected nilpotent homotopy types of finite type.
\end{theorem}
\sourcecredit{\citet[Lemma~2.8 and Theorem~2.9]{Ekedahl2002}.}

Here finite type means that the integral homology is finitely generated in every degree. For essential surjectivity Ekedahl refines the Postnikov tower into principal fibrations with fibers \(K(A,m)\) for finitely generated abelian groups \(A\). Resolve \(A\) in degrees zero and one by finite free groups. The classifying map of a stage has target \(K(A,m+1)\), modeled by shifting this resolution and applying Dold--Kan. The comparison with ordinary cohomology permits a numerical representative of the classifying map \cite[Lemma~2.7 and the proof of Theorem~2.9]{Ekedahl2002}. Pullback gives the next numerical stage. In each fixed simplicial degree the tower stabilizes. For full faithfulness Lemma~2.8 compares the based mapping spaces stage by stage. The assertion for an Eilenberg--Mac~Lane fiber reduces to the cohomology comparison, also for the higher homotopy groups of maps. Taking the homotopy limit of the two towers of fibrations then gives the comparison on components. Degreewise stabilization of the target alone would not justify commuting homotopy classes with the inverse limit. Thus the uniqueness here is up to numerical homotopy. Even multiplication by \(3\) on the model given by \(\Z\xrightarrow{2}\Z\) in two consecutive positive degrees is a homotopy equivalence without being an isomorphism \cite[remark following Theorem~2.9]{Ekedahl2002}. The obstruction in the proof of Theorem~\ref{thm:vi4-sch-spheres} disappears, because \(\operatorname{Int}(M)\otimes\F_2\) embeds by evaluation in the ring of functions \(M\to\F_2\), and so the Frobenius endomorphism \(\varphi\) is the identity.

The distinction matters for the proposal on scans~3, 5 and~19--20. In a principal tower the groups \(\pi_m\), \(m>1\), are built by successive extensions of modules with trivial action. Indeed the kernel at each stage is a quotient of a homotopy group of the fiber with its trivial action, and the image is a submodule of the preceding group. In the tower above only finitely many stages affect each \(\pi_m\), since the connectivities of the fibers tend to infinity. Thus a power of the augmentation ideal of \(\Z[\pi_1]\) kills \(\pi_m\). An abelian fundamental group alone does not give this condition. For \(\mathbb{R}P^2\) it has order two, but the generator acts on \(\pi_2=\Z\) by \(-1\). Lifting a change of basepoint round the generator carries the sphere to its antipodal translate, of degree \(-1\) \cite[pp.~134, 342 and 358, Exercise~4]{Hatcher2002}. The successive powers of the augmentation ideal therefore give \(2^j\Z\), never zero.

Horel proved a version over a base. A \emph{binomial ring} is a ring \(R\) without torsion that contains, for each \(x\in R\) and \(j\ge0\), the element \(\binom xj\) of \(R\otimes\Q\). For connected \(X\) of finite type let \(X^{\mathrm{bin}}(R)\) be the derived space of maps from the cosimplicial binomial ring \(\Z^X=\operatorname{Map}(X,\Z)\) to the constant ring \(R\). For \(R=\Z\) the natural map from \(X\) is the Bousfield--Kan integral completion. For nilpotent \(X\) it is a weak equivalence \cite[Theorems~5.4 and~6.1]{Horel2024}. As in the discussion of cote~137 in Tome~II.A, Chapter~16, the nilpotence and finiteness hypotheses here concern the \emph{target} of a map. For any space \(Y\), derived adjunction \cite[Theorem~3.7 and \S4]{Horel2024} gives
\[
 \operatorname{Map}^{\mathrm{der}}_{\mathrm{bin}}(\Z^X,\Z^Y)
 \simeq \operatorname{Map}(Y,X^{\mathrm{bin}}(\Z)).
\]
Thus we recover the mapping space into such an \(X\). Derived spectrum is fully faithful on the opposite category of cosimplicial binomial rings, so \(X\mapsto X^{\mathrm{bin}}\) is fully faithful on connected nilpotent spaces of finite type. Evaluation on a subring \(R\subseteq\Q\) gives \(R\)-localization there, and on \(\Z_p\) gives \(p\)-completion \cite[\S7 and Propositions~8.1, 8.3 and~8.6]{Horel2024}. For the difference from ordinary cosimplicial rings see Section~\ref{sec:vi4-sch-stacks}.

Grothendieck remarks that fields of characteristic \(p\) do not admit binomial operations, leaving room for a possible exception for the prime field (scan~61). The prime field does not admit them either.

\begin{proposition}\label{prop:vi4-sch-binomial-rings}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(R\) be a ring with maps \(x\mapsto\binom xj\), \(j\ge0\), such that \(\binom{m\cdot1}j=\binom mj\cdot1\) for all integers \(m\ge0\). If \(p\cdot1=0\) in \(R\) for a prime number~\(p\), then \(R=0\).
\item Let \(\mathfrak m\subset\operatorname{Int}(\Z)\) be the ideal of the functions that vanish at~\(0\). Then \(\mathfrak m/\mathfrak m^2\) is a vector space over \(\Q\) of dimension one, and \(\Hom(\mathfrak m/\mathfrak m^2,\Z)=0\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \(1=\binom pp\cdot1=\binom{p\cdot1}p=\binom{0\cdot1}p=\binom0p\cdot1=0\).

(b) The derivative at \(0\) maps \(\binom tj\) to \((-1)^{j-1}/j\) for \(j\ge1\). It vanishes on \(\mathfrak m^2\) and defines a surjective map \(\mathfrak m/\mathfrak m^2\to\Q\), because the numbers \(1/j\) generate~\(\Q\). From \(t\binom tj=(j+1)\binom t{j+1}+j\binom tj\) it follows that \(j\binom tj\) is congruent to \(\pm t\) modulo \(\mathfrak m^2\). So \(\mathfrak m/\mathfrak m^2\otimes\Q\) has dimension one. It remains to show that \(\mathfrak m/\mathfrak m^2\) has no torsion and is divisible. Let \(p\) be a prime number and \(B=\operatorname{Int}(\Z)\). Evaluation embeds \(B/pB\) in the ring of functions \(\Z\to\F_p\), since a function in \(B\) with values
in \(p\Z\) belongs to \(pB\). So its Frobenius endomorphism is the identity. For \(f\in\mathfrak m\) we have \(f\equiv f^p\) modulo \(pB\), so \(f\in\mathfrak m^2+p\mathfrak m\), and \(\mathfrak m/\mathfrak m^2\) is divisible. Suppose that \(pf\in\mathfrak m^2\) for some \(f\in\mathfrak m\), say \(pf=\sum g_ih_i\) with \(g_i,h_i\in\mathfrak m\). The functions \(g_i-g_i^p\) and \(h_i-h_i^p\) belong to \(p\mathfrak m\). So there is \(f'\in\mathfrak m\) with \(f-f'\in\mathfrak m^2\) and \(pf'=\sum g_i^ph_i^p\). This sum is congruent to \((\sum g_ih_i)^p=p^pf^p\) modulo \(p\,\mathfrak m^2\), and \(p^pf^p\) belongs to \(p\,\mathfrak m^2\). So
\(pf'\in p\,\mathfrak m^2\), hence \(f'\in\mathfrak m^2\) and \(f\in\mathfrak m^2\).
\end{proof}

By~(b) the tangent vectors at the origin of \(\Spec(\operatorname{Int}(\Z))\) with coefficients in a \(\Z\)-module \(N\) form \(\Hom_\Z(\Q,N)\). This group vanishes for \(N=\Z\), whereas for \(N=\Q\) it is a line. Thus the vanishing concerns integral tangent vectors. In the numerical model of \(K(\Z,n)\) each term is a finite product of these schemes. Its integral tangent complex is zero, although the simplicial set of integral points has homotopy group \(\Z\) in degree \(n\). Hence the comparison \eqref{eq:vi4-sch-lie} cannot be extended to these models. See Section~\ref{sec:vi4-sch-infinitesimal} for the related question about the cotangent complex.

\subsection*{Operations on rings}\label{vi4-sch-operations}

What\hypertarget{via-pair-operations}{} do the operations \(\lambda^i\), the Adams operations and the binomial coefficients have in common? In \S120 of \emph{Pursuing Stacks} (pp.~506--507, scans~65--66) Grothendieck also mentions divided powers, then sets apart operations defined only on a suitable ideal. He writes ``Lazare'' here. Compare Lazard's theory in Section~\ref{sec:vi1-projective-structures}. Now he wants operations on a whole commutative ring with unit and asks how much one can do with \emph{one} argument.

Write \(k=\Omega_{-1}\) for the ring of constants and \(P=\Omega_0\) for the \(k\)-algebra of unary operations. His extra hypothesis is that the operations in \(n+1\) arguments form \(P^{\otimes_k(n+1)}\) for \(n\ge1\). There is a substitution \(F\circ G\) with identity \(T\). In particular \(F(c)=F\circ c\) must give the prescribed operation on \(c\in k\). And there are two maps of \(k\)-algebras
\[
  \Delta_+,\Delta_\times:P\longrightarrow P\otimes_k P .
\]
If \(\Delta_+ F=\sum_i F'_i\otimes F''_i\), a ring on which the operations act must satisfy
\[
  F(x+y)=\sum_i F'_i(x)F''_i(y)
\]
and likewise for \(xy\) and \(\Delta_\times F\). The example \(P=k[T]\) amounts to ordinary commutative \(k\)-algebra. Grothendieck leaves the full list of axioms unwritten.

\emph{Representing the operations.}
Tall and Wraith treated operations on rings over \(\Z\) in 1970 \cite[Definition~3.1 and \S5]{TallWraith1970}. In the terminology of \citet[\S\S1.1--1.3, 1.6--1.10]{BorgerWieland2005} a \(k\)-\(k\)-\emph{biring} gives the sets
\[
 W_P(R)=\Hom_{k\text{-alg}}(P,R)
\]
the structure of commutative \(k\)-algebras naturally in \(R\). For example, add two points by applying their tensor product to \(\Delta_+\) and multiplying in \(R\). Evaluation at \(0\) and at \(1\) supplies the two counits. The ring identities have to hold on the universal points, hence as identities of tensors. See also \cite{BergmanHausknecht1996} for co-rings in categories of associative rings.

A \emph{plethory} makes \(W_P\) a comonad. Its counit evaluates at \(T\) and its comultiplication takes a point \(u\) to \(F\mapsto(G\mapsto u(G\circ F))\). Equivalently, the unit \(k[T]\to P\) and composition \(P\odot_k P\to P\) are maps of birings satisfying the monoid laws. Here the composition product represents the composite of the two represented functors. A \(P\)-ring is a coalgebra \(R\to W_P(R)\) for this comonad, sending \(x\) to the point \(F\mapsto F(x)\). The left adjoint to \(W_P\) sends \(R\) to \(P\odot_k R\). Applied to \(k[X_1,\ldots,X_r]\) it gives \(P^{\otimes_k r}\), since maps out of this tensor power are \(r\)-tuples of points. This answers the question on p.~506 about the free object on a finite basis.

There is also a way to recognize such a theory from its rings \cite[\S\S4.7--4.9]{BorgerWieland2005}. Suppose \(\mathsf C\) has all small limits and colimits and \(U:\mathsf C\to P\text{-rings}\) reflects isomorphisms and has adjoints \(F\dashv U\dashv W\). The free \(P\)-ring on one generator is \(P\). Thus
\[
 \Hom_{P\text{-rings}}(UF(P),R)
 \simeq\Hom_{\mathsf C}(F(P),W(R))
 \simeq\Hom_{P\text{-rings}}(P,UW(R)).
\]
So \(Q=UF(P)\) represents the underlying set of \(UW\). The values in \(P\)-rings and the comonad maps give the relative plethory and determine it up to canonical isomorphism. The comparison with its rings is an equivalence by the comonadicity theorem, since \(U\) preserves equalizers and reflects isomorphisms. For a functor to ordinary commutative rings take \(P=\Z[T]\).

\emph{Why specify the two tensors?}
A different formulation occurs in \cite[scans~2, 6 and~8]{GrothCote153}. On scan~2 the unary algebra is still \(\Omega_0\). On scan~6 the same notation denotes the \emph{constants} of a ring \(P\) of operations, the elements \(c\) with \(c\circ G=c\) for all \(G\). Multiplication need not have a unit. Substitution is associative with identity \(T\), and right substitution acts by ring maps. The two optional conditions 3(a) and 3(b) ask for finite expressions for \(F\circ(G+H)\) and \(F\circ(GH)\) as sums of products \((U_i\circ G)(V_i\circ H)\). We use the same first argument throughout (the first formula has a subscript on it) and sum over the index of the family in each case.

Even for a unital algebra free over its field of constants these conditions can hold without a compatible coaddition. Here is the example of GPT-6 Astra \cite[B.011]{Astra153}, also treated in Tomes II.A, Chapter~18, and V, Chapter~67. Put
\[
   q=T^2-T,\qquad P=\F_2[T]/(q^3).
\]
There are \(64\) elements. Substitution descends in the outer argument since \(G^2-G\) vanishes at \(0,1\) and is divisible by \(q\). In the inner argument it descends by polynomial congruence. Constants are exactly \(\F_2\), as one sees by substituting zero. Expand any representative of \(F\) at \(X+Y\) and at \(XY\) to obtain the two required expressions. But the unit map of a plethory would make \(T\), hence \(q\), primitive for addition. This gives
\[
  0=\Delta_+(q^3)=q^2\otimes q+q\otimes q^2 .
\]
The right side has coefficient \(1\) at \(T^4\otimes T\) in the basis of powers below six. Thus two expressions that agree after every substitution into \(P\) can be different tensors. The example explains the force of the tensor requirement in \S120.

Scan~8 suggests testing the action on the constants. Suppose \(P\) is unital with constant unit and its full ring of constants is a field \(k\) on which \(P\) acts faithfully. Then the optional formulas determine a unique compatible plethory \cite[B.007]{Astra153}. Indeed \(P^{\otimes_k r}\to\operatorname{Map}(k^r,k)\) is injective. Write a tensor with linearly independent first factors. Evaluation vectors of these functions span the whole coordinate space, since otherwise a nonzero linear combination vanishes identically. Thus evaluation recovers the remaining coefficients by induction on \(r\). Now the two formulas supply tensors with values \(F(x+y)\) and \(F(xy)\). Their independence of all choices and the ring identities follow on evaluation. The scalar map is \(c\mapsto(F\mapsto F\circ c)\) and negation is \(F\mapsto F\circ(-T)\). The composition relations in \(P\odot_k P\) hold by right substitution, the two formulas and the action on constants. For compatibility with coaddition, either order on \(F\circ G\) gives \(F(G(x+y))\) on evaluation. The same test with \(xy\) and with constants gives the other compatibilities. Associativity and the unit are those of substitution. In the example \(q\ne0\) vanishes on the constants.

\emph{The binomial example.}
The plethory of symmetric functions acts on special \(\lambda\)-rings, the elementary symmetric functions acting by \(\lambda^i\) and the power sums by the Adams operations \(\psi^i\) \cite[\S\S2.10--2.11]{BorgerWieland2005}. For binomial rings the plethory is \(B=\operatorname{Int}(\Z)\) \cite[\S3, Theorem~15(2),(8)]{Elliott2010}. In this case\hypertarget{via-pair-binomial}{} the existence of an action is a property of the ring. Here is a direct argument. Compare also \citet[Theorems~1--2]{Xantcha2017} for the axioms in terms of numerical operations.

Products of the polynomials \(\binom{X_i}{j_i}\), one for each variable, form a \(\Z\)-basis for the integer-valued polynomials on \(\Z^r\). Indeed, expansion in this rational polynomial basis gives the iterated forward differences at zero as coefficients. Thus the multivariable ring is \(B^{\otimes r}\), and polynomial substitution, including evaluation at \(X+Y\) and \(XY\), gives all the required maps. The identities follow as polynomial identities over \(\Q\).

Suppose \(B\) acts on \(R\). For a prime \(p\) apply the identity of operations
\[
  (p-1)!\binom{pX}{p}=X(pX-1)\cdots(pX-p+1)
\]
to \(x\) with \(px=0\). The left side is zero by composition and evaluation at zero. The right side is \((-1)^{p-1}(p-1)!\,x\), so \(x=0\). Consequently \(R\) has no additive torsion. In \(R\otimes\Q\) the identity \(j!\binom Xj=X(X-1)\cdots(X-j+1)\) now determines all the values. Conversely closure under these binomial coefficients gives an action by evaluation, since the basis just exhibited suffices and the identities can be checked in \(R\otimes\Q\).

There is a test that uses only the ring operations. A torsion-free ring \(R\) is binomial if and only if \(x^p\equiv x\pmod{pR}\) for each prime \(p\) and each \(x\in R\). Following the proof of his Theorem~4.1, Elliott \cite{Elliott2006} credits Wilkerson \cite{Wilkerson1982} with this torsion-free case. In the presence of torsion the congruences characterize quotients of binomial rings \cite[Theorems~4.1(1),(4) and~4.2(2)]{Elliott2006}. Compare Xantcha \cite[p.~2, item~2(c)--(e)]{Xantcha2017}. For example \(\F_p\) passes the test at every prime and is a quotient of \(\Z\), yet has no binomial structure as we saw above.

The forward implication in the torsion-free case follows from the binomial coefficient of order \(p\) by reducing \(X(X-1)\cdots(X-p+1)\) modulo~\(p\).

Conversely, fix \(p\). Starting with \(f_0=X\), put \(f_{i+1}=(f_i^p-f_i)/p\). The congruence makes each \(f_i\) a function from \(R\) to \(R\), and each also takes integers to integers. For \(n=\sum_i a_ip^i\), \(0\le a_i<p\), the polynomial \(\prod_i f_i^{a_i}\) has degree \(n\) and leading coefficient \(p^{-v_p(n!)}\). Indeed the exponents in the denominators of the leading coefficients of the \(f_i\) are \(1+p+\cdots+p^{i-1}\), with empty sum for \(i=0\). Summing with weights \(a_i\) gives \(\sum_{j\ge1}\lfloor n/p^j\rfloor\). In the binomial basis the change of basis is thus triangular with integral entries and diagonal \(n!/p^{v_p(n!)}\), a unit in \(\Z_{(p)}\). It follows that \(\binom xn\in R\otimes\Z_{(p)}\) for each \(p\). Its class in \((R\otimes\Q)/R\) vanishes after localization at every prime, hence vanishes.

For comparison, Elliott's proof for arbitrary quotients chooses successive divisions by \(p\), using a presentation of the ring of integer-valued polynomials. In the last step of \cite[Lemma~3.2]{Elliott2006}, torsion-freeness follows from the monic form of the relations. For the finite stage with \(t_i^p-t_i=p t_{i+1}\) for \(0\le i<r\), start with \(\Z[t_r]\) and adjoin \(t_{r-1},\dots,t_0\) in that order. Each step is free of rank \(p\) over the preceding one. Thus the quotient injects into the localization obtained by inverting \(p\), which is \(\Z[1/p][t_0]\) by forward substitution. Integrality alone would allow additive torsion, as in the diagonal map \(\Z\to\Z\times\F_p\).

One can also recognize the binomial rings among special \(\lambda\)-rings by the condition \(\psi^i=\id\) for all \(i\ge1\). Elliott proves the implication from the Adams operations in \cite[Lemmas~8.1--8.2 and Proposition~8.3]{Elliott2006} and credits Wilkerson with the converse in Proposition~8.4. Write \(\sigma_t(x)\) for Elliott's series of symmetric powers (Remark~8.5). Our series \(L(t)\) uses exterior powers, so \(L(t)=\sigma_{-t}(x)^{-1}=\sigma_{-t}(-x)\). This identity is integral. The Newton identities for \(L(t)=\sum_{j\ge0}\lambda^j(x)t^j\) give
\[
 (1+t)L'(t)=xL(t),\qquad
 j\lambda^j(x)=(x-j+1)\lambda^{j-1}(x).
\]
If \(px=0\), then \(L(t)^p=1\). Write \(a_j=\lambda^j(x)\). Comparing coefficients successively below degree \(p\) gives \(pa_j=0\) for \(0<j<p\). Indeed cyclic permutation of the \(p\) factors groups the terms with two or more positive indices into orbits of size \(p\) in these degrees, and every such product contains an earlier positive coefficient. In degree \(p\) the only additional orbit is the fixed term \(x^p\). Hence \(pa_p+x^p=0\). Multiply by \((p-1)!\) and use the recursion to get
\[
 0=x(x-1)\cdots(x-p+1)+(p-1)!\,x^p=-x .
\]
The last equality uses \(X^p-X=\prod_{i\in\F_p}(X-i)\) and Wilson's congruence, since every term has a factor \(x\). The recursion now gives the binomial coefficients uniquely. Conversely on a binomial ring they satisfy the special \(\lambda\)-identities. Over \(\Q\) the power sums freely generate the symmetric functions by Newton's identities, are additive and multiplicative, and compose by multiplying indices. Sending each to the identity operation therefore gives the required action after tensoring with \(\Q\). The elementary symmetric operations preserve the given ring, so it restricts. Every ring map between binomial rings respects these operations, since one can cancel each factorial in the target. This is the discrete equivalence of categories in \cite[Theorem~9.1(1)]{Elliott2006} used in the proof of \cite[Theorem~7.32]{AntieauHubnerKubrakNuiten2026}.

\emph{Which operations are linear?}
Over a field \(k\) of characteristic zero the additive operations \(A\) generate \(P\) freely as a commutative algebra. They are the primitives for \(\Delta_+\). Compare \citet[arXiv version, Theorem~4.4]{Carlson2018} and the structure theorem for cocommutative Hopf algebras \cite[Theorems~3.8.1--3.8.2]{Cartier2006}. To see the mechanism, pass to an algebraic closure for the additive Hopf algebra. The primitives commute with this extension, being a kernel. The multiplication of the ring scheme also extends. For an additive character \(g\) (a group-like element), the powers \(g^n\) span a finite dimensional space. In fact they are obtained from the one tensor \(\Delta_\times g\) by evaluating one factor at the integers \(n\cdot1\). Distinct group-like elements are linearly independent. In a shortest dependence write one as a linear combination of the others and apply the coproduct. Comparing coefficients in the first factor forces equality with each term having nonzero coefficient. Thus \(g^m=1\) for some \(m>0\). Multiplication by \(m\) on the ring scheme is invertible, with inverse multiplication by \(1/m\). Hence \(g=1\).

Here are details of the remaining Hopf algebra argument. Every element \(h\) lies in a finite dimensional subcoalgebra containing \(1\). Write the threefold coproduct of \(h\) as \(\sum_{ij}u_i\otimes c_{ij}\otimes v_j\) with each outside family independent. The middle coefficients are obtained by applying linear forms on the outsides. Take the span of all middle coefficients as the two outside forms vary. In the fourfold coproduct, slicing the first and fourth factors leaves a tensor in that span in each of the two remaining places by coassociativity. This proves closure under the coproduct. Applying the counit on both sides recovers \(h\), and one can adjoin \(1\).

The dual of this finite coalgebra is commutative and local. Over the algebraic closure its characters correspond to group-like elements, so evaluation at \(1\) is the only one. Its maximal ideal is nilpotent. Dually, for \(h\) of augmentation zero the iterated coproduct projected to the augmentation ideal in every factor eventually vanishes. At the last nonzero length \(d\), the resulting tensor belongs to \((A^{\otimes d})^{\mathfrak S_d}\), with scalars extended. Indeed applying the reduced coproduct in any place gives zero, and cocommutativity gives symmetry. The length \(d\) tensor of a product of \(d\) primitives is the sum of all permutations of their tensor. This symmetrization identifies \(\operatorname{Sym}^d A\) with the invariants since \(d!\) is invertible. Subtract the corresponding product sum and descend in length. This proves surjectivity of \(\operatorname{Sym}_k A\to P\), and the highest degree in a putative relation proves injectivity. Both statements descend to \(k\).

Additivity concerns the underlying group. For the scalar convention see \cite[\S\S2.2--2.5, 9.2, 10.1--10.3]{BorgerWieland2005}. Composition multiplies additive operations. Comultiplication for the ring product sends \(A\) into \(A\otimes_k A\), since \(a(xy)\) is additive in either variable and tensoring over a field preserves kernels. The counit is evaluation at \(1\). Over \(\Q\) every additive operation commutes with rational scalars, giving the ordinary cocommutative bialgebra description. Over general \(k\), left and right composition with \(cT\) can differ and one must retain the twisted scalar convention unless they agree.

For example, let \(\sigma\) be an automorphism of \(k\). Give \(R^{\mathbb N}\) coordinatewise ring operations and structure map \(c\mapsto(\sigma^i(c))_{i\ge0}\). This functor is represented on underlying sets by \(k[X_0,X_1,\ldots]\). Taking the zeroth term and sending \((x_i)\) to the array \((x_{i+j})\) give a comonad. Indeed the scalar at \((i,j)\) is \(\sigma^{i+j}(c)\), taking the row or column of index zero returns the sequence and both iterations use \(i+j+l\). Here \(T=X_0\) and \(X_1\) is additive, but \(X_1\circ(cT)=\sigma(c)X_1\), whereas \((cT)\circ X_1=cX_1\).

\emph{The passage to cochains.}
A ring of functions on each level of a simplicial set gives a cosimplicial ring. If we also resolve the rings simplicially we have precisely the two directions of variance that recur at the end of Grothendieck's manuscript. Which operations pass through this construction?

In \cite[Definition~5.26, Theorem~5.30 and Proposition~5.31]{AntieauHubnerKubrakNuiten2026} Antieau, H\"ubner, Kubrak and Nuiten consider monads on derived commutative \(k\)-algebras admitting a right adjoint, taking \(k[t]\) to a flat discrete algebra and satisfying a descent condition. For a cofiber sequence \(M\to N\to k[-n]\) of perfect modules of Tor-amplitude in \([-r,0]\) for some \(r\ge0\), in the grading of their Definition~5.6, apply the derived free algebra functor and then the monad. The resulting first algebra must be the totalization of the \v Cech diagram of the resulting arrow. Restriction to discrete algebras followed by \(\pi_0\) is fully faithful on these derived flat plethories. If every finitely presented \(k\)-module has finite flat dimension, as for \(\Z\), a classical flat plethory occurs exactly when the classifying stack \(BH\) of the \emph{additive} group of its ring scheme is affine in the sense of To\"en. Under this hypothesis on \(k\) this is equivalent to affineness of all \(B^nH\). Thus the extension, when it exists, is unique up to equivalence in the indicated class.

For \(B=\operatorname{Int}(\Z)\) there are three descriptions \cite[Construction~6.2, Theorem~6.3 and \S7.4, especially Proposition~7.31 and Theorem~7.32]{AntieauHubnerKubrakNuiten2026}. One can take simplicial-cosimplicial binomial rings and invert the maps inducing quasi-isomorphisms on the \emph{direct sum} total complexes of underlying abelian groups. One can take algebras for the derived free binomial monad. Or one can take derived \(\lambda\)-rings with coherent trivializations of the Adams operations, i.e.\ homotopy fixed points for the action indexed by the multiplicative monoid of positive integers as in \cite[Definition~5.10]{Antieau2023}. For the first comparison the monad of the second description satisfies the flatness and descent conditions, so the simplicial-cosimplicial comparison applies. For the other, the fixed point description also gives a derived flat plethory. The classical comparison above identifies the two restrictions over commutative rings, and full faithfulness gives the identification upstairs. For the use of these equivalences on cochains see Section~\ref{sec:vi4-sch-stacks}.

\medskip\noindent\textbf{Two questions about cells.}\quad
On p.~507 Grothendieck returns to the polyhedral cells of David~W. Jones \cite[scan~66]{GrothCote134-7}. He asks when their category \(A\) is a weak test category and when the signed chains of \S93 compute the homology of presheaves. For Jones's globes and the distinction between faces alone and faces with degeneracies see Section~\ref{sec:vi4-tc-examples} and \cite[I, Definitions~3.4 and~6.5--6.6]{Jones1983Poly}.

For the first question test the injective presheaves. Each must have a weakly contractible category of elements, and this suffices by Proposition~\ref{prop:vi4-injective}. For the second, take coefficients in a commutative ring \(k\). Under \textup{(C1)} and \textup{(C2)} of Section~\ref{sec:vi4-ab-cellular}, test the representables \(h_x\). In degree \(n\) take the free \(k\)-module on all arrows \(a\to x\) from \(n\)-cells, with the signed face differential and each vertex sent to~\(1\). The augmented complex must be exact for every \(x\). Indeed \(A/h_x\) has a final object. Since the cell of \(x\) has a vertex, the augmentation is onto. If \(H_0\cong k\), this surjection is an isomorphism on \(H_0\), as every surjective endomorphism of the free module of rank one over a commutative ring is invertible. Conversely these complexes are the evaluations \(L_\bullet(x)\) with their augmentations. Their exactness makes \(L_\bullet\) a projective resolution of the constant diagram, since its terms are sums of representables made free over~\(k\). Formula~\eqref{eq:vi4-ab-af-formula} now gives the comparison for every presheaf.

To separate the tests suppose \(k\ne0\). Take the ordinary cubes of Section~\ref{sec:vi4-tc-examples}. They form a test category by \cite[Proposition~8.4.2 and Corollaire~8.4.13]{Cisinski2006}. Yet on the point the unnormalized chains have homology \(k\) in every degree. For the converse take just a vertex and an edge, with the two face maps from the vertex to the edge and only identities besides. The subobject posets give a point and a subdivided interval. All arrows are monomorphisms, so the chains work by Theorem~\ref{thm:vi4-ab-cellular-integrator}(a). But the terminal presheaf is injective and its category of elements has nerve a circle, with the two arrows as its two arcs.
\section{The four functors}\label{sec:vi4-sch-four}

In section~124 of \emph{Pursuing Stacks} (scans~80--89) Grothendieck describes the formal properties that a theory of schematic homotopy types should have. There should be a category \(\mathrm{Hot}(k)\) of connected pointed homotopy types over~\(k\), and four functors
\begin{equation}\label{eq:vi4-sch-four}
\begin{tikzcd}[column sep=7em]
  D_{\ge1}(k)\arrow[r,shift left=0.6ex,"K"]\arrow[r,shift right=0.6ex,"S"'] & \mathrm{Hot}(k)\arrow[l,bend right=28,"\widetilde H"']\arrow[l,bend left=28,"\Pi"]
\end{tikzcd}
\end{equation}
between it and the derived category of complexes of \(k\)-modules without homology in degrees \(\le0\). \(\widetilde H\) is reduced total homology, and it is left adjoint to the functor \(K\) of Eilenberg--Mac~Lane objects. \(\Pi\) is ``total homotopy'', a complex whose homology groups are the homotopy groups, and it has a left adjoint~\(S\). One should have \(\Pi K=\id\) and \(\widetilde HS=\id\). The functors \(\widetilde H\) and \(S\) should respect cofibration sequences, and \(\Pi\) and \(K\) fibration sequences: they should transform them into exact triangles and conversely. For \(k=\Z\) there should be a functor of
sections from \(\mathrm{Hot}(\Z)\) to the category of pointed homotopy types that respects both kinds of sequences and the homotopy groups, and that sends the spheres \(S(\Z[n])\) to the usual spheres (scans~77--78 and~88--89). On scan~89 it is the individual homotopy groups that are to be preserved. Grothendieck expressly avoids assuming an ordinary counterpart of the entire functor \(\Pi\).

He leaves open what exactly the two categories are (scans~81--82). As the values of \(L\) are pro-modules, one should perhaps take complexes of pro-modules, and for \(\mathrm{Hot}(k)\) simplicial pro-objects of~\(U(k)\). One could also use \(L_{\mathrm{pt}}\), which leads to formal homotopy types, or replace the bundles by a construction he regards as approximately dual, as he does on scans~97--102 (Section~\ref{sec:vi4-sch-stacks}). Theorem~\ref{thm:vi4-sch-no-total} uses only the properties specified below, with values of \(\Pi\) in \(D(\Z)\). It would also apply after an exact realization of a proposed category of complexes in \(D(\Z)\) that preserves the required homology groups. As GPT-6 Astra noted in discussing §124, an adjunction between ordinary homotopy categories alone would not ensure preservation of the specified homotopy fibers.

The motivation for these axioms is formula~\eqref{eq:vi4-sch-lie}, which would give \(\Pi\), and the hope for a better understanding of the homotopy groups of spheres. On scan~78 Grothendieck says what would follow: the homotopy groups of \(S^n\) would be the homology groups of a complex that is canonically associated to \(S^n\). He gives an obstruction to a natural isomorphism \(\Pi K\simeq\id\) in ordinary homotopy theory (scans~74--76). It uses the fundamental group and leaves open the case of simply connected spaces. A different obstruction comes from the exact triangle of scan~85, formula~(11a). It uses only one double loop space and two fibrations.

\begin{theorem}\label{thm:vi4-sch-no-total}
Let \(N\ge5\). There is no pointed category \(\mathcal H\) with finite products and fibration sequences, with functors
\[
  \sigma\colon\mathcal H\to\text{\textup{(pointed homotopy types)}},\qquad \Pi\colon\mathcal H\to D(\Z),
\]
that has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\sigma\) respects finite products and fibration sequences, and \(\Pi\) transforms fibration sequences into exact triangles.
\item There are natural isomorphisms \(H_i(\Pi(X))\simeq\pi_i(\sigma(X))\) for \(i\ge2\).
\item There is an object \(X\) with \(\sigma(X)\simeq\Omega^2S^N\) that has a multiplication \(\mu\colon X\times X\to X\) whose image is the composition of loops, and whose restrictions to the two axes are the identity. The fibration sequences include the split sequence \(X\xrightarrow{i_1}X\times X\xrightarrow{p_2}X\) and a sequence \(Y\to X\xrightarrow{\mu\Delta}X\), where \(\Delta\) is the diagonal.
\end{enumerate}
\end{theorem}
\sourcecredit{The proof uses the obstruction that distinguishes stable homotopy theory from algebraic triangulated categories. The identity of the Moore spectrum \(\mathbb S/2\) has order four. In an algebraic triangulated category every cone of \(2\colon X\to X\) is annihilated by~\(2\). See Schwede \cite[Propositions~1 and~4]{Schwede2010} for both arguments. For the Steenrod square argument on spaces compare Hatcher \cite[Proposition~4H.2 and Example~4L.7]{Hatcher2002}, who uses \(\mathbf{RP}^2\wedge M_{m-1}\) and obtains order four even for \(m=2\). For the first two stable stems see \cite[Corollary~4J.4, the calculation following it and Proposition~4L.11]{Hatcher2002}.}

For the application to \eqref{eq:vi4-sch-four} with \(k=\Z\), take \(X\) to be the double loop object of \(S(\Z[N])\), assuming the sections functor preserves these loops with their multiplication, the products and the indicated fibers. At \(N\ge5\) the ordinary double loop space is at least \(2\)-connected, and the fiber of doubling is simply connected. Thus taking the connected component in the fiber convention on scans~85--86 has no effect here. Specifying just the homotopy groups of a sphere would not supply these hypotheses.

\begin{proof}
For \(m\ge3\) put \(M_m=S^m\cup_2e^{m+1}\), with inclusion \(i\) of the bottom cell sphere and quotient \(q\) onto \(S^{m+1}\). We will use the identity
\[
  2\,\id_{M_m}=i\eta q\ne0,
\]
where \(\eta\) denotes the suspended Hopf map in the appropriate degree. The sum uses the suspension structure. Restriction to \(S^m\) gives zero by the attaching map. The cofiber sequence then writes \(2\,\id_{M_m}=jq\) for some \(j\in\pi_{m+1}(M_m)\). By relative Hurewicz, \(\pi_{m+1}(M_m,S^m)=\Z\) and its boundary is multiplication by \(2\). Thus \(j\) comes from \(\pi_{m+1}(S^m)=\Z/2\), generated by \(\eta\).

If \(2\,\id_{M_m}=0\), smashing \(M_m\) with \(M_m\) gives the cofiber of the null map on \(\Sigma^m M_m\), hence a wedge of two suspensions of \(M_m\). The operation \(\mathrm{Sq}^2\) on the lowest class would vanish. But the bottom class \(x\) of \(M_m\) has nonzero \(\mathrm{Sq}^1x\) since the cellular coboundary before reduction is \(2\). The Cartan formula gives
\[
  \mathrm{Sq}^2(x\otimes x)=\mathrm{Sq}^1x\otimes\mathrm{Sq}^1x\ne0.
\]
This proves the identity.

Now let \(Q\) be the homotopy fiber of doubling on \(\Omega^2 S^N\). Under \(\Omega^2 S^N=\operatorname{Map}_*(S^2,S^N)\), doubling is induced by precomposition with the degree-two map, obtained by pinch and fold. Applying \(\operatorname{Map}_*(-,S^N)\) to its cofiber shows that \(Q\simeq\operatorname{Map}_*(M_2,S^N)\), where \(M_2=S^2\cup_2e^3\). Consequently
\[
 \pi_{N-1}(Q)=[\Sigma^{N-1}M_2,S^N]_*=[M_{N+1},S^N]_*.
\]
Write \(M=M_{N+1}\). As \(2\eta=0\), there is a map \(\bar\eta\colon M\to S^N\) that extends the generator \(\eta\) of \(\pi_{N+1}(S^N)\). Then \(2\bar\eta=\bar\eta\circ2\,\id_M=\bar\eta i\eta q=\eta^2q\). The map \(q^*\colon\pi_{N+2}(S^N)/2\to[M,S^N]\) is injective, and \(\pi_{N+2}(S^N)=\Z/2\) is generated by \(\eta^2\). Thus \(\bar\eta\) has order~\(4\). The same cofiber sequence identifies the quotient by the image of \(q^*\) with the kernel of doubling on \(\pi_{N+1}(S^N)=\Z/2\). Hence the whole group is cyclic of order~\(4\).

Suppose that there is a category \(\mathcal H\) with the three properties. The image of the split sequence is an exact triangle with a section of its second arrow, namely \(\Pi(i_2)\). Thus \((\Pi(i_1),\Pi(i_2))\) identifies \(\Pi(X)\oplus\Pi(X)\) with \(\Pi(X\times X)\). The zero endomorphism \(p_2i_1\) goes to zero by the triangle, hence so does \(p_1i_2\). It follows that \(\Pi(p_1)\) and \(\Pi(p_2)\) are the two projections. By~(iii) \(\Pi(\mu)\) is their sum. So for the composite \(2_X\) of the diagonal and \(\mu\) we have \(\Pi(2_X)=2\). Let \(Y\to X\xrightarrow{2_X}X\) be the fibration sequence. Then \(\sigma(Y)=Q\), and by~(i) there is an exact triangle
\[
  \Pi(Y)\longrightarrow\Pi(X)\xrightarrow{\ 2\ }\Pi(X)\longrightarrow .
\]
The cone of \(2\) on \(\Pi(X)\) is \(\Pi(X)\otimes^{\mathrm L}_{\Z}\Z/2\), by tensoring the resolution of \(\Z/2\) with \(\Pi(X)\). Multiplication by \(2\) on this object is zero since it is zero on the second factor. Thus all homology groups of the shifted cone \(\Pi(Y)\) are annihilated by~\(2\). This contradicts \(H_{N-1}(\Pi(Y))=\pi_{N-1}(Q)=[M,S^N]\), where \(\bar\eta\) has order~\(4\).
\end{proof}

The group is already stable. Indeed Freudenthal suspension \cite[Corollary~4.24]{Hatcher2002} gives isomorphisms on the two outer groups of the short exact sequence just used, since \(N+2\le 2N-2\). Hence it gives a bijection on the middle group, also after further suspensions. After desuspension the source is the Moore spectrum shifted by one. Dualizing the cofiber sequence of \(2\) on the sphere spectrum identifies the dual of the Moore spectrum with its desuspension. Thus the group is \(\pi_2\) of the Moore spectrum \(\mathbb S/2\), which is \(\Z/4\) and not \(\Z/2\oplus\Z/2\).

\subsection*{The pointed adjunction and the splitting question}

In \S121 Grothendieck asks in particular whether the adjunction survives passage to pointed homotopy types \cite[scans~67--69, (2)--(3), (8)--(12)]{GrothCote134-7}. It does. Adjoining a disjoint base point is left adjoint to forgetting it. For a pointed simplicial set \(X\) the free abelian group with the base point set equal to zero is left adjoint to the underlying pointed simplicial set functor, with zero as base point. Applied to \(Y_+\) for an unpointed \(Y\), this construction gives the ordinary free abelian group on \(Y\). On normalized chains the base point and the collapse to it split the sequence
\[
  0\longrightarrow\Z[0]\longrightarrow C_\bullet(X;\Z)
  \longrightarrow\widetilde C_\bullet(X;\Z)\longrightarrow0.
\]
Thus one gets the triangle in (12).

These adjunctions descend because each functor preserves weak equivalences. For the free groups this follows from cellular chains on realization and Whitehead's theorem applied componentwise \cite[Theorem~4.5]{Hatcher2002}. For the underlying spaces use \(\pi_i(KL)=H_i(L)\). Indeed in positive degrees in a simplicial abelian group a normalized cycle has all faces zero, and it represents zero precisely when it bounds a simplex with the other faces zero. This is the description of boundaries in the normalized complex. In degree zero the two ends of each edge become equal in \(H_0\), giving the components. Translation treats any base point. The units and counits therefore pass to the localizations with their triangle identities. Restricting the reduced adjunction to connected objects is legitimate since \(\widetilde H_0(X)=0\) there.

For ordinary connected pointed spaces write \(\widetilde H\dashv K\) for the derived adjunction given by the reduced free abelian group on a pointed simplicial set and the forgetful functor. Here we identify simplicial abelian groups with nonnegative complexes by normalization \cite{Dold1958,Kan1958Functors}. Denote the unit by \(\eta\) and the counit by \(\epsilon\). Grothendieck's argument needs only a functor \(\Pi\) on the full subcategory of the types \(KL\), with a natural isomorphism \(\alpha\colon\Pi K\simeq\id\) for \(L\in D_{\ge1}(\Z)\). Indeed, form
\[
  L\xrightarrow{\alpha_L^{-1}}\Pi KL
   \xrightarrow{\Pi(\eta_{KL})}\Pi K\widetilde H KL
   \xrightarrow{\alpha_{\widetilde H KL}}\widetilde H KL .
\]
This is a natural section of \(\epsilon_L\), by naturality of \(\alpha\) and the triangle identity \(K(\epsilon_L)\eta_{KL}=\id\).

Take \(L=\pi[n]\) for an abelian group \(\pi\) and \(n\ge1\). The counit induces the canonical identification \(H_n(K(\pi,n),\Z)=\pi\), since the unit induces the Hurewicz map, an isomorphism in that degree. For every abelian group \(M\), applying \(\Hom_{D(\Z)}(-,M[n+1])\) now gives a natural retraction of the inclusion in the universal coefficient sequence
\begin{equation}\label{eq:vi4-sch-uct}
  0\to\Ext^1_{\Z}(\pi,M)\to H^{n+1}(K(\pi,n),M)\to\Hom_{\Z}(H_{n+1}(K(\pi,n)),M)\to0.
\end{equation}
Indeed the map induced by \(\epsilon_L\) identifies the two \(\Ext^1\) terms by naturality of universal coefficients, and \(H_{n+1}(L)=0\) \cite[Theorem~3.2 and the discussion following it]{Hatcher2002}. Thus the retraction would split the sequence naturally.

\sourcecredit{Grothendieck \cite[§122, scans~74--76, (13)--\((18')\)]{GrothCote134-7}. In the \href{https://arxiv.org/pdf/2111.01000v2\#page=465}{electronic edition, pp.~454--455} \cite{Grothendieck2021PursuingStacks}, (18) prints \(\Ext^i\), \(H^{i+1}\) and \(H_{i+1}\). The typescript, p.~516, gives the indices in \eqref{eq:vi4-sch-uct}. They come from taking \(i=1\) in (17), where the cohomology degree is \(n+i\). The special case \(n=1\) on the next page is unchanged.}

Grothendieck takes \(n=1\), \(M=\F_2\) and \(\pi=V\) a \emph{finite-dimensional} vector space over \(\F_2\). Write \(V'\) for its dual and \(BV=K(V,1)\). Then \eqref{eq:vi4-sch-uct} becomes
\begin{equation}\label{eq:vi4-sch-sym}
  0\longrightarrow V'\longrightarrow\operatorname{Sym}^2(V')\longrightarrow\Lambda^2(V')\longrightarrow0,
\end{equation}
with squaring on the left and polarization on the right. To see the maps, choose a basis of \(V\). Then \(BV\) is a product of copies of \(\mathbf{RP}^{\infty}\). Its mod~\(2\) cohomology is polynomial on \(H^1=V'\). The integral second homology of each factor vanishes, and the Künneth formula gives one copy of \(\Z/2\) for each pair of distinct factors \cite[Examples~2.42 and~3.20, Theorems~3.19 and~3B.6]{Hatcher2002}. Intrinsically the Pontryagin product of one-cycles gives \(\Lambda^2 V\simeq H_2(BV,\Z)\). Each square factors through \(H_2(B\Z/2,\Z)=0\), and the products of distinct basis vectors give precisely the indicated generators.

The product of \(u,v\in V\) is represented by the torus whose two circles map to \(u\) and \(v\). Restricting the two degree-one classes \(x,y\) to this torus gives
\[
  \langle xy,u\wedge v\rangle=x(u)y(v)+x(v)y(u).
\]
This is the polar form of \(xy\). For the left term, the injective resolution
\(\F_2\hookrightarrow\Q/\Z\xrightarrow{2}\Q/\Z\)
identifies \(\Ext^1_{\Z}(V,\F_2)\) with \(V'\), since multiplication by \(2\) kills every homomorphism \(V\to\Q/\Z\). In dimension one its generator maps to the unique nonzero quadratic class. Pulling back along \(\ell\colon V\to\F_2\) gives \(\ell\mapsto\ell^2\).

The dimension restriction matters. The integral calculation \(H_2(BV,\Z)=\Lambda^2 V\) passes to filtered unions of finite subspaces by the bar complex. The dual of this exterior square consists of all alternating forms. On an infinite direct sum of planes the orthogonal sum of their symplectic forms has infinite rank, whereas every element of \(\Lambda^2(V')\) gives a form of finite rank.

On p.~517 Grothendieck expects an obstruction to an \(\Aut(V)\)-invariant splitting starting in dimension two. He also asks whether an example with \(n\ge2\) could exclude the proposed comparison for simply connected types.

\begin{correction}\label{corr:vi4-sch-splitting}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sequence \eqref{eq:vi4-sch-sym} has an \(\Aut(V)\)-invariant splitting if and only if \(\dim V\le2\).
\item Let \(n\ge2\). Then \(H_{n+1}(K(\pi,n))=0\) for all abelian groups \(\pi\), and \(\widetilde H(K(\pi,n))\to\pi[n]\) has exactly one section in \(D(\Z)\). It is natural in \(\pi\). Thus \eqref{eq:vi4-sch-uct} cannot give the proposed obstruction in these degrees.
\end{enumerate}
\end{correction}
\sourcecredit{GPT-6 Astra (OpenAI, ChatGPT Pro) gave the exceptional plane in comparing cote~133 with §122, distinguished the finite group from the algebraic group in the descent argument and established the obstruction in higher dimension for typescript p.~517. The finite-dimensional hypothesis and the infinite-rank example are discussed in a separate comparison of §122 by Codex (OpenAI GPT-6.3 Astra, Ultra, 26 December 2026).}

\begin{proof}
(a) For \(\dim V\le1\) there is nothing to show. Let \(\dim V=2\) with the coordinates \(x,y\). The quadratic form \(x^2+xy+y^2\) has the value \(1\) on all non-zero vectors, so it is invariant under \(\Aut(V)\) (evaluation on the three nonzero vectors determines a binary quadratic form), and its image is the generator \(x\wedge y\) of \(\Lambda^2(V')\). In fact a lift \(xy+a x^2+b y^2\) fixed by interchange of the coordinates has \(a=b\), and the shear \(y\mapsto y+x\) then forces \(b=1\).

Already on this plane the invariant section fails to be natural. The projection with pullback \(x\mapsto x,\ y\mapsto0\) kills \(x\wedge y\) but takes the lift to \(x^2\). Equivariance for the algebraic group \(\mathrm{GL}(V')\) also fails. For its diagonal torus the weights of \(x^2,xy,y^2\) are \(2e_1,e_1+e_2,2e_2\), where \(e_1,e_2\) are the coordinate characters. A lift of weight \(e_1+e_2\) must be \(xy\), which the shear moves by \(x^2\). In this category the kernel is the Frobenius twist of \(V'\). The six rational points see only the ordinary action on \(V'\).

Let \(\dim V\ge3\), and let \(s\) be an invariant splitting. For independent linear forms \(x\) and \(y\) we have \(s(x\wedge y)=xy+\ell^2\) with a linear form~\(\ell\). For each \(z\) that is independent of \(x\) and \(y\) there is an automorphism of \(V'\) that fixes \(x\wedge y\), \(x\) and \(y\) and sends \(z\) to \(z+x\). So \(\ell\) is a
combination of \(x\) and~\(y\). The automorphisms of the plane spanned by \(x\) and \(y\) preserve \(x\wedge y\) as well, and among the four forms \(xy+\ell^2\) only \(x^2+xy+y^2\) is invariant under them. So \(s(x\wedge y)=x^2+xy+y^2\) for all pairs of independent forms. But then
\[
  s(x\wedge y)+s(x\wedge z)-s(x\wedge(y+z))=x^2 .
\]

This contradicts additivity.

(b) For the low-dimensional homology of the Eilenberg--Mac~Lane space we use the Moore space construction \cite[Examples~2.40 and~4.29, §4.2, Exercise~22]{Hatcher2002}. Choose a free presentation \(0\to F_1\to F_0\to\pi\to0\). Start with a wedge of \(n\)-spheres indexed by a basis of \(F_0\). Since \(n\ge2\), Hurewicz realizes the relations by attaching maps of \((n+1)\)-cells indexed by a basis of \(F_1\). The cellular boundary is injective. This gives a Moore space with \(\pi_n=\pi\), and killing its higher homotopy groups in order uses only cells of dimension at least \(n+2\). The kernel of the boundary in degree \(n+1\) stays zero.

Let \(T\) be the fiber in \(D(\Z)\) of the counit \(\widetilde H(K(\pi,n))\to\pi[n]\). Its homology vanishes through degree \(n+1\). Represent \(T\) by its truncation in degrees at least \(n+2\) and \(\pi[n]\) by the free resolution in degrees \(n,n+1\). Both \(\Hom(\pi[n],T)\) and \(\Hom(\pi[n],T[1])\) vanish. The fiber triangle therefore gives a unique lift of the identity on \(\pi[n]\). With the target replaced by the corresponding triangle for \(\pi'\), the same calculation gives uniqueness of the lift of any map \(\pi[n]\to\pi'[n]\). Thus the section is natural.
\end{proof}

Thus the test on a single group placed in degree \(n\ge2\) leaves the simply connected case open. The obstruction in Theorem~\ref{thm:vi4-sch-no-total} uses the behavior of \(\Pi\) on fibration sequences.

\subsection*{The functor \texorpdfstring{\(S\)}{S}, and a dual of the Postnikov tower}

For the usual homotopy types he asks whether there is a functor \(S\) from complexes to pointed homotopy types with \(\widetilde HS=\id\) (scan~73). He asks for connected values. For \(L=\pi[n]\), \(n\ge2\), the additional requirement of simple connectivity makes \(S(L)\) a Moore space. The homology alone cannot force simple connectivity. On scans~92--94 he considers the dual of the Postnikov tower. For each \(n\) one would like to have a map \({}_nX\to X\), natural in \(X\), such that \({}_nX\) has no homology in degrees greater than \(n\) and the map induces isomorphisms in homology in degrees \(\le n\). He doubts the existence of this canonical filtration and also asks whether the inclusion of the types with homology zero above \(n\) has a right adjoint \cite[§126, scans~93--94, pp.~534--535]{GrothCote134-7}. The distinction is important. A right adjoint would supply factorizations of maps from every such type.

\begin{proposition}\label{prop:vi4-sch-moore}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is no functor \(S\) from \(D_{\ge3}(\Z)\) to the category of pointed simply connected homotopy types with \(\widetilde HS\simeq\id\) that respects sums of two objects.
\item Let \(n\ge2\). There do not exist a functor \(X\mapsto{}_nX\) on the category of simply connected pointed homotopy types and natural maps \({}_nX\to X\) such that \(H_i({}_nX)=0\) for \(i>n\) and \(H_i({}_nX)\to H_i(X)\) is bijective for \(i\le n\). In either the connected or the simply connected pointed homotopy category the inclusion of the full subcategory with homology zero above \(n\) has no right adjoint.
\end{enumerate}
\end{proposition}
\sourcecredit{For degree two Baues and Hartl \cite[introduction, (1), and Proposition~2.2]{BauesHartl1996} distinguish two issues. The additive extension of Barratt \cite{Barratt1955} need not split, as the group of endomorphisms of \(M_2\) under addition is \(\Z/4\). The extension of \emph{categories} by \(H_2\) does not split either. The latter says that even without the condition on sums one cannot choose simply connected Moore spaces functorially in degree two. The realization of a module by a group acting on a space imposes a different condition. For finite groups there are integral modules that cannot arise as the only nonzero reduced homology of a Moore space with such an action, by Carlsson \cite{Carlsson1981}, as recalled in \cite[introduction, p.~1]{Yalcin2016}.}

\sourcecredit{For the homology decomposition of a single simply connected space see Eckmann \cite[§13(d), p.~281]{Eckmann1958}, Eckmann and Hilton \cite{EckmannHilton1959} and Brown and Copeland \cite{BrownCopeland1959}. We use the cellular choice in Baues \cite[§2.7, Theorem~2.7.4 and proof]{Baues1996}. For the obstruction to lifting a map between given decompositions see Arkowitz \cite[Definitions~2.4--2.5, Theorem~3.1(1) and Example~3.3]{Arkowitz1998}. His example uses the projection in~(b) as a component of a self-map of a wedge, with his index one larger than ours.}

\begin{proof}
(a) Take \(L=(\Z/2)[n]\), \(n\ge3\). The simply connected space \(S(L)\) is equivalent to \(M_n\). Indeed, by Hurewicz a generator of its first nonzero homology group is represented by a map of the bottom sphere. This map extends across the cell attached by \(2\), and the extension is a homology equivalence, hence a homotopy equivalence. Similarly \(S(0)\) is contractible, so zero maps go to zero maps.

Suppose \(S\) respects binary sums. The image of the diagonal \(L\to L\oplus L\) is a map \(S(L)\to S(L)\vee S(L)\) whose two projections are the identity. The pair \((M_n\times M_n,M_n\vee M_n)\) has no relative cells below \(2n\). A homotopy of maps from \(M_n\) into the product with ends in the wedge can thus be deformed into the wedge relative to its ends, since \(n+2<2n\). The projections determine the map. It must be the suspension comultiplication. As the fold map is preserved by the coproduct property, \(S\) respects addition of endomorphisms of \(L\). So \(2\,\id_{S(L)}=S(2\,\id_L)=S(0)=0\). We have seen in the proof of Theorem~\ref{thm:vi4-sch-no-total} that this is false.

(b) Let \(M=S^n\cup_2e^{n+1}\) and let \(q\colon M\to S^{n+1}\) be the projection. Since \(H_i(M)=0\) for \(i>n\), the map \({}_nM\to M\) is a homology equivalence of simply connected spaces and hence invertible up to homotopy. The simply connected acyclic space \({}_n(S^{n+1})\) is contractible. By naturality \(q\) would factor through it. Yet \(q^*\) in integral cohomology of degree \(n+1\) is reduction \(\Z\to\Z/2\), as one sees from the cellular coboundary \(2\). In the criterion of Arkowitz the basic class of the target in degree \(n+1\) is the generator of \(H^{n+1}(S^{n+1},\Z)\), since its \(n\)-th homology section is a point. The obstruction is precisely the pullback of that generator.

Now suppose the inclusion had a right adjoint \(R\). In the connected case apply adjunction to \(S^i\), \(1\le i\le n\), and in the simply connected case to \(S^i\), \(2\le i\le n\). This gives \(\pi_i R(S^{n+1})=0\) in each of the indicated degrees. Hence \(R(S^{n+1})\) is \(n\)-connected. Its higher homology vanishes by definition, so it is contractible. As \(M\) belongs to the subcategory, adjunction would force \(q\) to be null as well.
\end{proof}

For free abelian groups \(\pi\) and \(n\ge2\) the wedges of \(n\)-spheres give a functor to the pointed homotopy category, since maps between these wedges are determined by their action on \(H_n\) and every homomorphism occurs.

For a single simply connected CW complex \(X\), start with its \(n\)-skeleton. Choose a basis of the free subgroup of cellular \(n\)-boundaries and lift each basis element to an \((n+1)\)-chain. Attach one cell for each such chain, using the corresponding linear combination of attaching maps in \(\pi_n(X^n)\). Each map extends over a disk in \(X\), and its Hurewicz image in \(X^n\) is the prescribed boundary. The resulting cellular boundary is injective with image exactly the old group of boundaries. This gives the required map to \(X\). Even the map over \(X\) can depend on choices. For \(X=M_n\vee S^{n+1}\), take the inclusion of \(M_n\), or use the suspension pinch on \(M_n\) followed by the identity and \(q\) on its two summands. Projection onto \(S^{n+1}\) distinguishes them even up to equivalence over \(X\).

On scan~86 Grothendieck asks whether there is an analogue for homotopy groups and cofibration sequences of the spectral sequence for the homology of a fibration. Theorem~\ref{thm:vi4-sch-no-total} obstructs an approach through a total homotopy functor exact on fibrations and compatible with the indicated double loop space. It does not exclude a spectral sequence by other means. For a partial comparison take a union \(A\cup B\) of two CW subcomplexes with nonempty connected intersection \(C\). If the pairs \((A,C)\) and \((B,C)\) are \(r\)- and \(s\)-connected, \(r,s\ge1\), the map \(\pi_i(A,C)\to\pi_i(A\cup B,B)\) is an isomorphism for \(i<r+s\) and surjective for \(i=r+s\) by the excision theorem of Blakers and Massey \cite[Theorem~4.23]{Hatcher2002}.

On pp.~534--535 Grothendieck points out a limit to the formal ``autoduality'' of the axioms on scans~86--88 \cite[scans~93--94]{GrothCote134-7}. In the linear category the condition of vanishing above \(n\) survives passage to the connected loop object. Suspension can destroy it, as \(\Z[n]\) shows. Even the existence of right adjoints would therefore leave a difference between the two towers. He records his doubt about a canonical increasing filtration without claiming a proof. Proposition~\ref{prop:vi4-sch-moore}(b) gives the obstruction for ordinary spaces under the hypotheses stated there.

\subsection*{Hurewicz maps, torsors and Postnikov invariants}

On scans~67--69 Grothendieck distinguishes two properties of \(K\) \cite[§121, (4)--(6)]{GrothCote134-7}. It detects isomorphisms since \(\pi_i(KL)=H_i(L)\). To see why it need not be full, take \(L=\Z^2[1]\). The two degree-one generators of the torus \(KL\) have a cup product generating \(H^2(KL,\Z)\). This gives a nonzero map to \(K(\Z,2)\) \cite[Theorem~3.15, Example~3.16 and Theorem~4.57]{Hatcher2002}. Yet \(\Hom_{D(\Z)}(L,\Z[2])=\Ext^1_{\Z}(\Z^2,\Z)=0\).

For a pointed connected homotopy type \(X\) consider the unit
\(X\to K(\widetilde H(X))\). Write \(F(X)\) for its homotopy fiber and \(\gamma_i(X)=\pi_i F(X)\). The unit induces the Hurewicz homomorphisms, as one sees on a simplex with constant boundary in the \hyperlink{viabrownexamples}{reduced free abelian group model}. On scan~68, p.~509, Grothendieck thus obtains \((7^{\prime})\)
\[
  \cdots\to\widetilde H_{i+1}(X)\to\gamma_i(X)\to\pi_i(X)\to\widetilde H_i(X)\to\gamma_{i-1}(X)\to\cdots,
\]
and refers to the letter in which R.~Brown had just reminded him of the exact sequence of J.\,H.\,C.~Whitehead \cite{Whitehead1950}. Brown's map on p.~75 of his letter of 15~September 1983 \cite{GrothBrownSeptember} goes to the classifying space of the fundamental crossed complex. For the skeletal filtration, the homology in Whitehead's sequence in degrees at least two is that of the universal cover \cite[Theorem~8.5 and the remark following Corollary~8.6]{BrownHiggins1981Colimit}. Grothendieck writes \((7^{\prime})\) for all pointed homotopy types. On a torus the universal cover is contractible and Whitehead's fiber groups vanish, whereas \(\gamma_1(X)=\Z\) by Proposition~\ref{prop:vi4-sch-soft}(c). Indeed \(F(X)\) is \(X_1\) of the soft tower in Section~\ref{sec:vi4-sch-towers}.

For simply connected \(X\) the two sequences agree. Here is the comparison, including the boundary. Choose a CW model with \(X^1=*\), where superscripts denote skeleta \cite[construction of Proposition~4.13]{Hatcher2002}. Use \(M(Y)=\widetilde\Z[\operatorname{Sing}Y]\) for \(K(\widetilde H(Y))\), identifying spaces with their singular models. For \(i\ge2\) one has
\[
 \pi_i F(X^i)\ \simeq\ \ker\bigl(\pi_i X^i\to H_i X^i\bigr)
 =\operatorname{im}\bigl(\pi_i X^{i-1}\to\pi_i X^i\bigr)
 =\Gamma_i(X).
\]
Indeed \(H_{i+1}X^i=0\), \(H_i X^i\) injects into \(H_i(X^i,X^{i-1})\), and relative Hurewicz is an isomorphism in degree \(i\) for this pair \cite[Theorem~4.32]{Hatcher2002}. Inclusion therefore gives a map \(\Gamma_i(X)\to\gamma_i(X)\) over \(\pi_i X\).

In Whitehead's sequence an \((i+1)\)-cycle gives the sum of its attaching maps in \(\Gamma_i(X)\) \cite[\S\S2.1--2.2, (1)--(2)]{Benkhalifa2010}. Represent the cellular cycle by a relative disk \(a\) in \((X^{i+1},X^i)\), again by relative Hurewicz. Its boundary maps to zero in \(H_i X^i\), so its image in \(M(X^i)\) has a filling, unique up to homotopy relative to the boundary since \(H_{i+1}X^i=0\). This gives the lift to \(F(X^i)\). In \(X\) contract the boundary along \(a\). With paths in the fiber running from the image to zero, the resulting loop family in \(M(X)\) traverses the image of \(a\) and returns along the filling. Orient the sphere by the first disk. The glued sphere represents the given homology class. Indeed the normalized complex of \(M(X)/M(X^i)\) computes relative homology. In this quotient the filling disappears and the first disk gives the original relative class. The map \(H_{i+1}X\to H_{i+1}(X,X^i)\) is injective. This identifies the connecting maps. The five lemma now gives the isomorphism on the middle groups between \(\pi_{i+1}X,H_{i+1}X\) and \(\pi_i X,H_i X\). In low degrees Proposition~\ref{prop:vi4-sch-soft}(a) gives \(\gamma_i(X)=0\) for \(i\le2\).

\sourcecredit{Claude Opus 5.6 (Anthropic, max) pointed out the distinction on the torus. Codex (OpenAI GPT-6.3 Astra, Ultra) gives the comparison with the cellular boundary here.}

Without a base point one has a torsor instead (scans~70--72). Let \(X\) be an object of a topos such that \(X\to e\) is an epimorphism, and let \(\widetilde W(X)\) be the kernel of the augmentation \(\Z[X]\to\Z\). The inverse image of \(1\) is a torsor under \(\widetilde W(X)\), and \(X\) is mapped to it. Conversely, if the augmentation is an epimorphism then locally \(1\) is a finite sum of generators with integral coefficients. The sum of the coefficients is one, so locally there is a section of \(X\). This explains why local nonemptiness is needed in~(1) on p.~511. GPT-6 Astra pointed out this hypothesis in reading §122, pp.~511--513.

The map is universal for maps \(f\colon X\to P\) to torsors under abelian groups. Indeed, writing \(A\) for the group of \(P\), choose a local origin \(p\) of \(P\). The extension sends a formal sum of weight one to
\[
   \sum_j a_j[x_j]\longmapsto p+\sum_j a_j(f(x_j)-p).
\]
Changing \(p\) by a section of \(A\) changes the two terms by opposite amounts. Thus these expressions glue. For sums of weight zero the second term defines the associated homomorphism \(\widetilde W(X)\to A\). Equivariance and the images of the generators force both formulas. Applying this construction in the slice topos for an epimorphism \(X\to Y\) gives a class
\[
  c(X/Y)\in H^1(Y,\widetilde W_{/Y}(X)),
\]
and Grothendieck says that this class gives rise to the Postnikov invariants \cite[§122, (7), p.~513]{GrothCote134-7}. He calls these coefficients ``continuous'' because the fibers of the group object may have homotopy in many degrees. He wants to pass to ``discrete'' coefficients, a complex of abelian sheaves. After writing the class on \(Y\) he speaks of a fiber space over \(X\) and sheaves on \(\Delta/X\) \cite[scan~72, after (7)]{GrothCote134-7}. We keep the base \(Y\) of (7) throughout. The calculation below concerns simplicial sets.

An abelian group object \(A\) over \(Y\) is an abelian presheaf on the category of simplices \(\Delta/Y\). Regarded as a complex in degree zero it cannot record the higher homology of a fiber. For \(y\colon\Delta^m\to Y\) take instead the normalized chains \(N(A)(y)\) of the simplicial abelian group
\[
 q\longmapsto\Hom_{/Y}(\Delta^m\times\Delta^q,A),
\]
where the map to \(Y\) is through the first factor. We put chains of degree \(q\) in cohomological degree \(-q\), with differential \(d_0\) on the intersection of the kernels of the other faces. The degree-zero term is \(A\). Its inclusion gives \(H^i(Y,A)\to H^i(Y,N(A))\), where on the right we use hypercohomology of presheaves on \(\Delta/Y\).

\begin{proposition}\label{prop:vi4-sch-torsor}
Let \(n\ge2\), and let \(X\to Y\) be a Kan fibration of simplicial sets whose fibers have the homotopy type of \(K(\pi,n)\). Let \(\pi\) also denote the local system of the \(n\)-th homotopy groups of the fibers. There is a canonical morphism \(N(\widetilde W_{/Y}(X))\to\pi[n]\) in the derived category of abelian presheaves on \(\Delta/Y\), and the image of \(c(X/Y)\) in \(H^{n+1}(Y,\pi)\) is the Postnikov invariant of the fibration.
\end{proposition}

\sourcecredit{Claude Opus 5.6 (Anthropic, effort max) uses the normalized chains of sections for this comparison. For minimal fibrations and the cocycle model we use May \cite[§§10--11 and~23--25]{MaySimplicial}. We describe the local coefficients and the connecting map explicitly.}

\begin{proof}
Put \(A=\widetilde W_{/Y}(X)\). Take a minimal subfibration \(X'\to Y\) which is a deformation retract over \(Y\) \cite[VI, §5.2]{GabrielZisman1967}, \cite[Lemma~10.7 and Theorem~10.9]{MaySimplicial}. A homotopy over \(Y\) acts on a formal sum by applying the same homotopy parameter to every generator. This preserves weight, and induces a homotopy on the simplicial groups of sections. Thus it induces a chain homotopy on \(N\). Moreover \(X'\to X\) takes the torsor of weight one to that of weight one, so its extension of structure group is the given torsor. We may work with the minimal fibration.

Over any simplex it is a product with a minimal fiber \(F\) \cite[Corollary~11.7 and Theorem~11.11]{MaySimplicial}. Evaluation at a vertex then identifies the homology of \(N(A)(y)\) with the reduced homology of \(F\), since the simplex contracts onto a vertex and the normalized free abelian chains compute homology. These identifications use the transport of the local system. All homology below degree \(n\) vanishes, and \(H_n\) is canonically \(\pi\) by Hurewicz. Thus truncating to homological degrees \(\le n\) gives the asserted map, independently of the retraction.

\emph{The cocycle representing the truncation.}
Write \(C^j(y)\) and \(Z^j(y)\) for normalized cochains and cocycles of \(\Delta^m\) with values in \(\pi_y\). Restriction uses also the isomorphism of coefficient groups. This is the cocycle model of \cite[Theorems~23.9--10 and Lemma~24.3]{MaySimplicial} on each simplex. In particular \(K=Z^n\) is a group over \(Y\) with fibers \(K(\pi,n)\).

Minimality and the vanishing of the lower homotopy groups imply that \(F\) has just one simplex in each dimension below \(n\). Indeed, once all the lower faces are fixed, every simplex in such a dimension is homotopic to the constant one relative to its boundary. Thus \(\widetilde W(F)\) is zero below \(n\). In product coordinates send a sum of weight zero to the cochain whose value on an \(n\)-face is the homology class of its restriction to that face. This is a cycle on each such face, and the alternating sum on the faces of an \((n+1)\)-simplex is a boundary. Degenerate faces give zero. This defines a homomorphism
\[
                      A\longrightarrow K.
\]
To see independence of the product coordinates, restrict a change of coordinates to the \(n\)-face in question and contract its parameter simplex to a vertex. Throughout the homotopy the zero boundary stays zero, since the maps on formal sums are additive. The class thus changes only by transport. Hence the homomorphisms commute with all simplex maps.

Its kernel consists of sums whose restrictions to the \(n\)-faces are null homotopic relative to the boundary. The homomorphism is onto. In product coordinates, on normalized chains of the fiber the target has just \(\pi\) in degree \(n\) and the map there is passage from cycles to homology. Surjectivity in all simplicial degrees follows by the decomposition into normalized and degenerate summands. This also shows that \(N(A)\to N(K)\simeq\pi[n]\) is the truncation above.

Extending the weight-one torsor along this homomorphism gives a \(K\)-torsor \(P\) and a map \(X\to P\). Over a simplex one has a section of \(X\), hence a trivialization of \(P\). On a fiber, with an origin chosen, the map takes an \(n\)-loop to its Hurewicz class. It is therefore an equivalence on fibers, and over every simplex. It is an equivalence over \(Y\) as well. Indeed one can glue along the boundaries of the nondegenerate simplices, successively over the skeleta, since the attaching inclusions in the pullbacks are monomorphisms. Both objects are fibrant over \(Y\).

\emph{The class and its sign.}
Use the universal principal fibration of \cite[Theorem~23.10]{MaySimplicial} with the same coefficient transport. On the simplex category the sequences
\[
  0\longrightarrow Z^j\longrightarrow C^j
  \xrightarrow{\ \delta\ } Z^{j+1}\longrightarrow0
  \qquad(j\ge0),\qquad Z^0=\pi,
\]
are exact, since a simplex is contractible. Global sections of \(C^j\) are the usual normalized cochains on \(Y\) with local coefficients. These presheaves have no higher cohomology. Indeed, before normalization the value at \(y\) is the product of \(\pi_z\) over the maps \(z\to y\) with \(z\) a \(j\)-simplex. For each fixed \(z\) the product over maps from \(z\) is the right adjoint to evaluation at \(z\), applied to \(\pi_z\). It is exact, sends injectives to injectives and has global sections \(\pi_z\). Taking products of these resolutions preserves exactness. Normalization gives a direct summand.

It follows that \(P\) is the torsor of solutions of \(\delta u=z\) for a global section \(z\) of \(Z^{n+1}\), unique modulo coboundaries. Thus \(P\) is the pullback of \(C^n\to Z^{n+1}\) by the classifying cocycle \(z\). This is the Postnikov convention we use \cite[§25]{MaySimplicial}, with the coefficients transported along \(Y\). The connecting map takes \(z\) to its torsor of lifts, with the action by addition. On overlaps we take the second lift minus the first. We identify the class of \(z\) in \(H^{n+1}(Y,\pi)\) by the successive connecting maps for \(j=n,n-1,\ldots,0\).

To compare with \(N\), apply it to the displayed sequences. Exactness here needs checking. In simplicial degree \(q\) over \(y\) the sections are the cochains and cocycles on \(\Delta^m\times\Delta^q\) with constant coefficients \(\pi_y\). This product is contractible, so the maps to cocycles are still surjective. Normalization is exact. Further, \(N(C^j)\) is acyclic, since a cochain on \(\Delta^m\times\partial\Delta^q\) extends over the product by assigning zero on the remaining nondegenerate simplices.

Consequently the connecting maps \(N(Z^{j+1})\to N(Z^j)[1]\) are isomorphisms in the derived category. Under \(N(Z^j)\simeq\pi[j]\) they induce the identity on the coefficient group. Indeed we take the boundary by lifting and applying the differential. On a fiber lift the cocycle of value \(a\) on \(\Delta^{j+1}\) by the \(j\)-cochain with value \(a\) on face zero and zero on the other faces. Its coboundary has value \(a\) and its normalized boundary \(d_0\) also has value \(a\). This fixes the sign. Equivalently, on computing hypercohomology by a resolution in the presheaf direction, put the internal differential first and multiply the resolution differential in internal degree \(r\) by \((-1)^r\). The boundary on the single homology sheaf is then the one just computed. By naturality for the inclusions of degree zero, the successive connecting maps from \(H^1(Y,Z^n)\) to \(H^{n+1}(Y,\pi)\) agree with passage to \(H^1(Y,N(K))\) followed by \(N(K)\simeq\pi[n]\). In particular the image of \(c(X/Y)\) is the class of \(z\).
\end{proof}

The same computation can be made with the diagonal inclusion of \(K\) into the group \(E\) with \(E(y)=K(y)^{m+1}\), restricting both the indices and the entries. To compare the models, let \(h_i\) be contraction of cochains to vertex \(i\), inserting \(i\) first and evaluating by alternation, with repeated vertices giving zero. Then \(\delta h_i+h_i\delta=1\) in positive degrees. The map
\[
             C^n(y)\longrightarrow E(y),\qquad
             u\longmapsto (u-h_i\delta u)_{0\le i\le m}
\]
is natural and restricts to the diagonal on cocycles. On a fiber \(E\) is contractible, since it is the diagonal of the bisimplicial group with rows \(K_q^{p+1}\) in degree \(p\), contracted by prepending zero. Thus the induced map from \(Z^{n+1}\) to \(E/K\) is an equivalence on fibers, identifying the two classifying constructions with the same boundary.

Finally take \(Y=P_{n-1}X\), as in (7) on p.~513, and write \(X\to P_nX\to Y\) using fibrations. On fibers the first arrow induces isomorphisms through degree \(n\), and both fibers over \(Y\) are \((n-1)\)-connected. Hence it induces an isomorphism on the first possible reduced homology group \(H_n\). The maps on formal sums preserve weight and carry the first torsor to the second after extension of the group. By naturality of the truncation, \(c(X/P_{n-1}X)\) gives the same invariant as \(c(P_nX/P_{n-1}X)\). No vanishing of the higher homotopy groups of \(X\) is required.

\subsection*{The homotopy groups of the spheres}

A complex \({}^n\Pi=\Pi(S^n)\) that is canonically associated to the sphere would be a rich structure (scans~78 and~79). A functor with the right homology groups exists for trivial reasons, on all pointed simply connected homotopy types: the direct sum of the groups \(\pi_i(X)\), each placed in its degree. It contains nothing beyond the homotopy groups. Grothendieck thinks of a complex that comes from a theory with the four functors, in which fibration sequences become exact triangles, and Theorem~\ref{thm:vi4-sch-no-total} shows where this additional demand conflicts with the comparison on double loop spaces. But one part of the structure on the homotopy groups that he deduces from it does exist, and he remarks that it must be known: the multiplicative monoid of the profinite integers \(\widehat\Z\) operates.

\begin{proposition}\label{prop:vi4-sch-profinite}
Let \(n\ge2\), and let \(\widehat S^n\) be the profinite completion of the sphere.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The homotopy classes of pointed maps from \(\widehat S^n\) to itself form the multiplicative monoid \(\widehat\Z\). So this monoid operates continuously on \(\pi_j(S^n)\otimes\widehat\Z\) for \(j\ge1\), and the operation extends that of \(\Z\) by the maps of degree~\(d\).
\item The group \(\pi_j(S^n)\) is finite for all \(j>n\) with one exception: for even \(n\) the group \(\pi_{2n-1}(S^n)\) has rank one, and on its quotient by the torsion subgroup an integral degree \(d\) operates as multiplication by~\(d^2\).
\item Let \(m\ge2\). The profinite homotopy type of the scheme \(\mathbf A^m\setminus\{0\}\) over an algebraic closure of \(\Q\) is \(\widehat S^{2m-1}\), and an element \(\sigma\) of the Galois group of \(\Q\) operates on it as the element \(\chi(\sigma)^m\) of \(\widehat\Z\), where \(\chi\) is the cyclotomic character.
\end{enumerate}
\end{proposition}
\sourcecredit{Grothendieck asks about continuity on typescript p.~520 \cite[scan~79]{GrothCote134-7}. We put together results of Artin and Mazur \cite{ArtinMazur1969}, Sullivan \cite{Sullivan1974}, Serre and Hopf. Codex (OpenAI GPT-6.3 Astra, Ultra) supplies the argument for continuity and the comparison over \(\overline{\Q}\), including the calculation with Kummer classes.}

\begin{proof}
(a) We work in the pro-category of the pointed homotopy category. Represent the completion by a system \((Y_i)\) of pointed connected types with finite homotopy groups. For the class of all finite groups the completion is universal for maps to such systems \cite[Theorem~3.4]{ArtinMazur1969}. Write \(\pi_j\) of the completion for the inverse limit of the groups \(\pi_j(Y_i)\), with its profinite topology. Since \(S^n\) is simply connected and its homotopy groups are finitely generated, we have
\[
 \pi_j(\widehat S^n)=\lim_i\pi_j(Y_i)
   \simeq \pi_j(S^n)\otimes\widehat\Z .
\]
Indeed, finitely generated abelian groups are good for finite coefficients \cite[p.~48]{Sullivan1974}, so Theorem~6.7 of \cite{ArtinMazur1969} identifies the pro-groups with the systems of finite quotients. The last description follows on taking limits, first for cyclic groups and then for their finite direct sums.

Restriction to \(S^n\) now identifies the endomorphisms of \(\widehat S^n\) with \(\lim_i[S^n,Y_i]_*=\widehat\Z\). This sends \(f\) to \(f_*(1)\) on \(\pi_n\). The induced homomorphism is continuous since it comes from a morphism of pro-groups. Thus it is multiplication by \(f_*(1)\), by density of \(\Z\), and composition multiplies degrees.

Fix \(i\) and write \(u_i\colon\widehat S^n\to Y_i\) for the projection. The class \(u_i f\) is determined by the image of the degree in the finite group \(\pi_n(Y_i)\). Thus only finitely many composites occur, each on an open and closed set of degrees. For each of these classes the induced map on \(\pi_j\) to \(\pi_j(Y_i)\) factors through a finite stage, by the description of morphisms to a constant pro-object. Consequently \((f,x)\mapsto (u_i f)_*x\) is continuous. Taking the inverse limit proves joint continuity. In particular this gives the requested action on each finite \(\pi_j(S^n)\) itself.

(b) For odd \(n\) see Serre \cite[Chapter~V, no.~3, Proposition~3, p.~494]{Serre1951}, and for even \(n\) see his Corollary~2 to Lemma~7 in no.~6, p.~498. In the exceptional degree the Hopf invariant is a nonzero homomorphism to \(\Z\). Indeed the attaching map of the top cell of the second James construction on \(S^n\) has Hopf invariant \(\pm2\) \cite[Proposition~4B.1 and the preceding example]{Hatcher2002}. Thus the kernel is exactly the torsion subgroup. For \(\alpha\colon S^{2n-1}\to S^n\) and a map \(f\) of degree \(d\), the map of cones \(C_\alpha\to C_{f\alpha}\) acts by \(d\) on the bottom cohomology generator and by the identity on the top one. Squaring the bottom class gives \(H(f\alpha)=d^2H(\alpha)\). By~(a) the same formula holds on the completed free quotient for profinite degrees.

(c) Put \(U=\mathbf A^m_{\Q}\setminus\{0\}\) and use the point \((1,0,\ldots,0)\). Choose an embedding \(\overline{\Q}\subset\mathbf C\). Over \(\mathbf C\) radial retraction and the comparison theorem \cite[Theorem~12.9 and Corollary~12.10]{ArtinMazur1969} give the asserted profinite type.

Here \(U\) is not proper, so we explain the change of field. For every finite constant abelian coefficient group the map from \(U_{\overline{\Q}}\) to \(U_{\mathbf C}\) on cohomology is an isomorphism by smooth base change \cite[Tag~0F0B]{StacksProject}. The same holds for finite covers. In particular a connected finite \'etale cover stays connected, by \(H^0\) with coefficients \(\Z/2\). Over \(\mathbf C\) the profinite fundamental group is trivial since \(m\ge2\), so any such cover already has degree one. All finite local systems on the two spaces are therefore constant.

For clarity, these comparisons give an isomorphism of the profinite types themselves. By \cite[Corollaries~10.7--10.8 and Theorem~4.3]{ArtinMazur1969} they give an isomorphism after passage to the systems of Postnikov sections. To apply Theorem~12.5 there, the local dimension of Definition~8.17 is bounded by \(2m\) on both sites. Indeed one can cover each \'etale object by affine \'etale schemes of finite type over the base field. On each, cohomology with the indicated coefficients is unchanged over \(\mathbf C\) by the same base change theorem and agrees there with the cohomology of a smooth real \(2m\)-manifold by the complex comparison. This gives the bound and hence the isomorphism.

It remains to compute the degree, for which the comparison as spaces is insufficient. Let \(N>1\), \(\Lambda=\Z/N\) and \(\Lambda(m)=\mu_N^{\otimes m}\). In the cover of \(U_{\overline{\Q}}\) by the \(m\) opens \(D(x_i)\), an intersection of \(r\) distinct opens is a product of an affine space with \(r\) copies of \(\mathbb G_{\mathrm m}\). By comparison with the product of \(r\) punctured complex lines and a complex affine space it has no cohomology above degree \(r\) with these coefficients. The only possible term of total degree \(2m-1\) in the \v Cech spectral sequence is thus
\[
 E_1^{m-1,m}=H^m_{\text{\'et}}((\mathbb G_{\mathrm m})^m_{\overline{\Q}},\Lambda(m)).
\]
No differential enters or leaves it. A generator is the cup product of the Kummer classes of \(x_1,\ldots,x_m\) \cite[Tag~03PK]{StacksProject}. Indeed, over \(\mathbf C\) taking an \(N\)-th root of one coordinate has monodromy a primitive \(N\)-th root around that circle. The product gives the top generator of the real torus. The cover and the classes are defined over \(\Q\), so this generator with twisted coefficients is fixed.

Thus the usual left Galois action on \(H^{2m-1}_{\text{\'et}}(U_{\overline{\Q}},\Lambda)\) is by \(\chi^{-m}\) modulo \(N\). Under comparison the pairing with \(\pi_{2m-1}\) is evaluation on the fundamental class modulo \(N\), by restriction along \(S^{2m-1}\to\widehat S^{2m-1}\). The left action on cohomology is pullback by the inverse, so the degree on homotopy is \(\chi^m\) modulo every \(N\). Part~(a) determines the operation.
\end{proof}

This calculation clarifies two points in his discussion. He allows for the usual exception \(j=n\) to finiteness of \(\pi_j(S^n)\). Part~(b) identifies the other exception. And he views the operation of \(\widehat\Z^\times\) on the completion of an odd-dimensional sphere as the canonical operation of the Galois group of the maximal cyclotomic extension of~\(\Q\). For \(\mathbf A^m\setminus\{0\}\) the Galois group operates through the \(m\)-th powers.

On scan~84 he states the theorem of Hurewicz for these functors: the first homology groups of \(\Pi(X)\) and of \(\widetilde H(X)\) that are not zero have the same degree~\(n\), and \(\Pi(X)\to\widetilde H(X)\) induces an isomorphism in degree \(n\) and an epimorphism in degree \(n+1\). For the usual homotopy types this is true if \(n\ge2\). For \(n=1\) the last part is false, also for spaces with an abelian fundamental group that operates trivially: the torus \(S^1\times S^1\) has \(\pi_2=0\) and \(H_2=\Z\).

He adds two axioms to those for the four functors (scan~88): \(\widetilde H\) and \(\Pi\) should be conservative, and all four functors should be compatible with extensions of the ring. For the usual simply connected homotopy types the first statement on \(\widetilde H\) is the theorem of Whitehead. In Theorem~\ref{thm:vi4-sch-no-total} these axioms are not needed. The dualities on scans~87--88 have a finiteness hypothesis. For a perfect complex \(P\) over \(k\) put \(P^\vee=\mathrm R\Hom_k(P,k)\). The maps
\[
 P\longrightarrow P^{\vee\vee},\qquad
 L\otimes_k^{\mathrm L}P^\vee\longrightarrow\mathrm R\Hom_k(P,L)
\]
are isomorphisms. Indeed they are so term by term for a bounded representative of \(P\) by finite projective modules, and each total degree uses only finite sums \cite[Tag~\href{https://stacks.math.columbia.edu/tag/07VI}{07VI}]{StacksProject}. The dual reverses degrees. Even \(k[1]\) leaves \(D_{\ge1}(k)\) under this operation if \(k\ne0\).

For spaces he recalls Spanier--Whitehead duality. There is a shift to observe in the parenthesis on p.~529. With the convention of taking the complement itself for a nonempty compact proper subpolyhedron \(X\subset S^n\), Alexander duality gives \cite[Corollary~3.45]{Hatcher2002}
\[
 \widetilde H_i(S^n\setminus X,\Z)\simeq
 \widetilde H^{n-1-i}(X,\Z).
\]
Thus one shifts the reduced complement back by \(n-1\), or its suspension back by \(n\). For instance the complement of an equatorial \(S^d\) retracts to \(S^{n-d-1}\), by projecting onto the last \(n-d\) coordinates and normalizing. The stable dual of \(S^d\) is \(S^{-d}\). In general, if \(E\) is a finite spectrum, \(DE\) its dual and \(A\) a spectrum, evaluation gives \(A\wedge DE\simeq F(E,A)\), where \(F\) denotes the function spectrum. This holds for spheres and passes through finite cell attachments by exactness, and then to retracts. Taking \(A=H\Z\) gives the homology and cohomology comparison. See Adams \cite[Part~III, §§5--6, Propositions~5.4 and~6.4]{Adams1974}, also in the \href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Adams-SHGH-latex2.pdf\#page=231}{edition by \TeX romancers, pp.~231--239}. This duality does not exchange the two unstable functors \(\widetilde H\) and \(\Pi\).

On scan~80\hypertarget{via-pair-de-rham}{} he compares this approach with two others, the de Rham complexes with divided powers (cote~134-6, section~94, Remark~\ref{rem:vi4-ab-divided-powers}) and the small categories with a diagonal (section~109; see Section~\ref{sec:vi4-lin-beyond}). All three have a functor of total homology that is compatible with extensions of the ring. The present one has the functor~\(K\), and for the first of the others he doubts that there is one. Over \(\Z\) its homotopy types are mapped to the usual ones, whereas in the other two cases the usual homotopy types are mapped to those of the theory.
\section{Infinitesimal spheres and the cotangent complex}\label{sec:vi4-sch-infinitesimal}

In the last notes of the cote (scans~106--113) Grothendieck gives an explicit candidate for the functor \(S\) of \eqref{eq:vi4-sch-four}. He now describes simplicial affine schemes by cosimplicial algebras. For a cosimplicial \(k\)-module \(L^*\) let \(D(L^*)=k\oplus L^*\) be the cosimplicial algebra in which \(L^*\) is an ideal of square zero, and let \(I(L^*)\) be its spectrum. Let \(X_*\) have augmented cosimplicial algebra \(A^*\) with augmentation ideal \(\mathfrak m^*\). An augmented map \(A^*\to D(L^*)\) is exactly a linear map \(\mathfrak m^*/(\mathfrak m^*)^2\to L^*\), since products of augmentation elements must go to zero.

The direction of this arrow explains the notation on pp.~547--548. Grothendieck writes \(V(M)=\Spec(\operatorname{Sym}_k M)\), so \(V(M)(R)=\Hom_k(M,R)\) for a \(k\)-algebra \(R\). A natural \(R\)-linear map from \(V(L)\) to \(V(M)\) amounts to a map \(M\to L\). Indeed, scaling by an indeterminate forces the images of the generators to have degree one. With \(L_*=V(L^*)\), the pointed maps \(I(L^*)\to X_*\) thus correspond to linear maps of simplicial vector functors from \(L_*\) to the tangent object \(V(\mathfrak m^*/(\mathfrak m^*)^2)\). The reduced homology object is represented on the algebra side by \(\mathfrak m^*\) itself. For \(I(L^*)\) this gives back \(L_*\) on the geometric side. The quotient by the square gives the Hurewicz map in the reverse direction, from the tangent object to \(V(\mathfrak m^*)\).

These are adjunctions on the proposed models. Grothendieck stresses on p.~548 that passage to derived categories remains to be justified and that the first order neighborhoods lie outside his original class of bundles. On pp.~549--550 he suggests allowing nilpotent thickenings. The quotient \(\operatorname{Sym}_k L^*\to D(L^*)\) gives the inclusion in (13). Its two adjoints in (14) are identities, on generators modulo products and on the square-zero ideal respectively. Putting \(k\) in cohomological degree \(n\ge1\) on the algebra side gives the proposed ``sphere over \(k\)''
\[
  S(k,n)=\Spec(k\oplus k[-n]).
\]
The simplicity of the description appeals to him (scan~108). He immediately sees the difficulty. The tangent spaces recover only the homology groups of the spheres, whereas he wants their homotopy groups (scan~110). As a correction he proposes to replace the tangent space by the cotangent complex of Andr\'e, Quillen and Illusie, and he hopes that for \(k=\Z\) this gives the homotopy groups of the usual spheres, up to questions of convergence (scans~111--113).

Over \(\Q\) one can make the comparison in commutative differential graded algebras. For \(S^n\), \(n\ge1\), start with a free graded commutative algebra on a closed generator \(x\) of degree \(n\). If \(n\) is even add a generator \(y\) of degree \(2n-1\) with \(dy=x^2\). This maps to the polynomial forms on the sphere by choosing a representative of the fundamental class and, in the even case, a primitive of its square. It also maps to the square-zero cohomology algebra by killing \(y\) when present. Both maps are quasi-isomorphisms. Indeed for odd \(n\) the algebra is exterior, and for even \(n\) multiplication by \(x^2\) is injective on \(\Q[x]\), leaving \(\Q[x]/(x^2)\) in cohomology. The indecomposables of this minimal model have zero differential and are dual to the rational homotopy groups \cite[Theorem~10.1, p.~307]{Sullivan1977}.

Over \(\Z\) and over \(\F_p\) the square-zero algebra and the cochains of the ordinary sphere already differ as cosimplicial algebras over the respective base.

\begin{proposition}\label{prop:vi4-sch-infinitesimal}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(n\ge1\), and let \(\Z^{S^n}\) be the cosimplicial ring of the integral cochains of a simplicial set that is a sphere of dimension~\(n\). It is not quasi-isomorphic to \(\Z\oplus\Z[-n]\) as a cosimplicial ring. Over \(\F_p\) the corresponding assertion holds in cosimplicial \(\F_p\)-algebras.
\item Let \(\mathbb G_{\mathrm a}^\sharp=\Spec(\Gamma_\Z[t])\) be the group scheme of the divided powers of the additive group. There is a morphism of simplicial schemes \(S(\Z,1)\to K(\mathbb G_{\mathrm a}^\sharp,1)\) that induces an isomorphism in cohomology with coefficients in~\(\mathcal O\).
\end{enumerate}
\end{proposition}
\sourcecredit{Moulinos, Robalo and To\"en prove the corresponding equivalence of graded cosimplicial algebras over \(\Z_{(p)}\) for the kernel of Witt Frobenius \cite[Theorems~1.2.1(ii) and~3.4.17]{MoulinosRobaloToen2022}. See also their integral construction in \cite[\S6.4.1]{MoulinosRobaloToen2022}. In~(b) we give the map on coordinates over \(\Z\).}

\begin{proof}
(a) For a cosimplicial ring \(A\) let \(H^n(A;\Z/p)\) be the cohomology of \(A\otimes^{\mathbb L}\Z/p\). It is the set of the homotopy classes of homomorphisms to \(A\) from the cofibrant ring \(\operatorname{Sym}(M)\), where \(M\) is the cosimplicial group with the normalized complex \(\Z\xrightarrow{p}\Z\) in the degrees \(n\) and \(n+1\). Indeed the free algebra adjunction reduces the calculation to homotopy classes of maps of normalized complexes from this bounded free complex \cite[Th\'eor\`eme~2.1.2 and its proof]{Toen2006}. Such a map is a pair \(a,b\) with \(da=pb\), \(db=0\). Modulo homotopy these are exactly the classes in degree \(n\) of the cone of multiplication by~\(p\). Raise the generator in cosimplicial degree~\(n\) to its \(p\)-th power there. Modulo \(p\) this is a cocycle because Frobenius commutes with the cofaces and is additive. Since \(\operatorname{Sym}(M)\) is degreewise free over \(\Z\), this defines a class with derived coefficients. Sending that class along a representing algebra homomorphism to \(A\) gives an operation on \(H^n(A;\Z/p)\), natural in the homotopy category. If the components of \(A\) have no torsion, it is induced by the Frobenius endomorphism of \(A\otimes\F_p\). For an algebra \(A\) over \(\F_p\) the Frobenius endomorphism acts directly on \(H^n(A)\). On \(\F_p^{S^n}\) it is the identity, since the components are rings of functions with values in \(\F_p\). On the cohomology of \(\F_p\oplus\F_p[-n]\) in degree \(n\) it is zero. The two integral models are torsion-free in every degree, and functions reduce onto all functions with values in \(\F_p\). Hence the operation above distinguishes them over \(\Z\) as well.

(b) The component of degree \(m\) of \(S(\Z,1)\) is the spectrum of \(\Z[\varepsilon_1,\dots,\varepsilon_m]/(\varepsilon_i\varepsilon_j)\), and its operators correspond to those of the bar construction of the additive group. The homomorphisms
\[
  \Gamma_\Z[t_1]\otimes\cdots\otimes\Gamma_\Z[t_m]\longrightarrow\Z[\varepsilon_1,\dots,\varepsilon_m]/(\varepsilon_i\varepsilon_j),\qquad t_i\mapsto\varepsilon_i,\ \gamma_j(t_i)\mapsto0\ \ (j\ge2),
\]
are compatible with them, because the comultiplication sends \(\gamma_j(t)\) to \(\sum\gamma_a(t)\otimes\gamma_{j-a}(t)\), and \(\varepsilon_i\varepsilon_{i+1}=0\). So they define the morphism. The coalgebra \(\Gamma_\Z[t]\) is isomorphic to the coalgebra \(\operatorname{Int}(\Z)\), by \(\gamma_j(t)\mapsto\binom tj\). So by Step~1 of the proof of Theorem~\ref{thm:vi4-sch-binomial} the cohomology of \(K(\mathbb G_{\mathrm a}^\sharp,1)\) is \(\Z\) in degree~\(0\), \(\Z t\) in degree~\(1\) and zero in higher degrees. The displayed map carries \(t\) to the generator \(\varepsilon_1\) of the normalized square-zero ideal in degree one. It is an isomorphism on constants as well.
\end{proof}

To compare the coordinates with those of Moulinos, Robalo and To\"en, work over \(\Z_{(p)}\). Their Frobenius kernel is flat \cite[proof of Lemma~3.4.1]{MoulinosRobaloToen2022}, so we can compute its coordinate ring inside the generic fiber. Write \(x_i\) for Witt coordinate number \(p^i\), with \(x_0=t\). Frobenius shifts the ghost coordinates \cite[Guide~2.1.1]{MoulinosRobaloToen2022}. Thus only the first ghost coordinate \(t\) survives. Writing \(x_j=c_jt^{p^j}\), we have \(c_0=1\) and
\[
  p^jc_j=-\sum_{i=0}^{j-1}p^i c_i^{\,p^{j-i}}\qquad(j\ge1).
\]
Inductively \(v_p(c_j)=-(p^j-1)/(p-1)\). Indeed the summand valuations \(i-(p^j-p^{j-i})/(p-1)\) strictly decrease up to \(i=j-1\). Hence \(x_j\) is a unit multiple of \(t^{p^j}/(p^j)!\). Products taken according to the base \(p\) digits of \(n\) give unit multiples of \(t^n/n!\) by the same factorial valuation as in Section~\ref{sec:vi4-sch-binomial}. The coordinate ring is therefore precisely the divided power ring over \(\Z_{(p)}\), with \(t\) primitive since it is the first ghost coordinate.

Thus at the level of cosimplicial functions the infinitesimal circle is modeled by \(K(\mathbb G_{\mathrm a}^\sharp,1)\). For the ordinary circle the numerical cochain comparison instead gives \(K(\mathbb H,1)\) with \(\mathbb H=\Spec(\operatorname{Int}(\Z))\). The two rings \(\Gamma_\Z[t]\) and \(\operatorname{Int}(\Z)\) are isomorphic as coalgebras, and as rings the first one is the graded ring of the second one for the filtration by the degree of polynomials. This is the starting point of the ``filtered circle'' of Moulinos, Robalo and To\"en. See the introduction of \cite{Toen2020}. The canonical map \(S\to K\) of scan~109 is, for \(n=1\), the composite \(S(\Z,1)\to K(\mathbb G_{\mathrm a}^\sharp,1)\to K(\mathbb G_{\mathrm a},1)\).
The group \(\mathbb G_{\mathrm a}^\sharp(\Z)\) is zero, since a ring homomorphism \(\Gamma_\Z[t]\to\Z\) sends \(t\) to an integer \(x\) for which \(x^j\) is divisible by \(j!\) for all~\(j\), and then \(x\) is divisible by all prime numbers.

For the second obstacle consider the cotangent complex at the given section. In the category of augmented cosimplicial rings this means taking the quotient of the augmentation ideal by its square on a cofibrant replacement. The comparison with cochains below is a quasi-isomorphism of algebras. An isomorphism of the graded cohomology rings alone would not give it.

\begin{theorem}\label{thm:vi4-sch-cotangent}
Let \(X\) be a pointed simplicial set, and let \(P^*\to\Z^X\) be a quasi-isomorphism of augmented cosimplicial rings, where \(P^*\) is cofibrant and its components are polynomial rings. Let \(\mathfrak m^*\) be the augmentation ideal of \(P^*\). Then the cohomology groups of \(\mathfrak m^*/(\mathfrak m^*)^2\) are vector spaces over~\(\Q\).
\end{theorem}
\sourcecredit{For \(E_\infty\)-algebras Mandell and Lurie proved that the cotangent complex of \(\F_p^X\) over \(\F_p\) vanishes, for every space~\(X\); see \cite[Proposition~7.6]{Yuan2023}. The argument below concerns augmented cosimplicial rings. We impose polynomial components separately from cofibrancy.}

\begin{proof}
Let \(p\) be a prime number, \(\overline P=P^*\otimes\F_p\) and \(\overline{\mathfrak m}\) its augmentation ideal. The components of \(P^*\) and of \(\Z^X\) have no torsion, and \(\Z^X\otimes\F_p=\F_p^X\). So \(\overline P\to\F_p^X\) is a quasi-isomorphism, and \(\overline P\) is a cofibrant augmented cosimplicial \(\F_p\)-algebra. Let \(\mathrm{Fr}\) be the Frobenius endomorphism of \(\overline P\). The Frobenius endomorphism of \(\F_p^X\) is the identity. So the homomorphisms \(\mathrm{Fr}\) and \(\id\) from \(\overline P\) to \(\overline P\) have the same composite with \(\overline P\to\F_p^X\). As this is a quasi-isomorphism and \(\overline P\) is
cofibrant, and as augmentations split and hence are fibrations, \(\mathrm{Fr}\) and \(\id\) are homotopic as homomorphisms of augmented algebras. Here base change preserves cofibrancy by the adjunction with restriction of scalars on the underlying algebras. Cofibrations in the slice over the ground ring are detected on those algebras. The functor of indecomposables preserves homotopies between maps of cofibrant objects. Its right adjoint is the square-zero extension by a cosimplicial module, which preserves surjections and surjective quasi-isomorphisms \cite[Th\'eor\`eme~2.1.2]{Toen2006}. The map induced by \(\mathrm{Fr}\) is zero. So the identity of \(\overline{\mathfrak m}/\overline{\mathfrak m}^2=(\mathfrak m^*/(\mathfrak m^*)^2)\otimes\F_p\) is homotopic to zero, and this complex is acyclic. As the components of \(\mathfrak m^*/(\mathfrak m^*)^2\) are free, multiplication by \(p\) is bijective on its cohomology.
\end{proof}

If one applies the cotangent complex to the components of \(\Z^X\) itself, for a finite simplicial set \(X\), one gets zero, because these rings are finite products of copies of~\(\Z\).

\begin{corollary}\label{cor:vi4-sch-never}
Let \(X_*\) be a Kan--Postnikov complex over \(\Z\) with at least one nonzero \(\pi_i\). Then the homomorphism \(\mathcal O(X_*)\to\operatorname{Map}(X_*(\Z),\Z)\) is not a quasi-isomorphism.
\end{corollary}

\begin{proof}
The cosimplicial ring \(\mathcal O(X_*)\) is cofibrant, since it is obtained by successive cobase changes from homomorphisms \(\operatorname{Sym}(K)\to\operatorname{Sym}(K')\) where \(K\to K'\) is an injective map of cosimplicial groups with degreewise free cokernel. Indeed the dual of the defining path projection is split injective in each degree. Its normalized cokernel is bounded and free, coming from the two-term resolution of the fiber group. This gives a cofibration on modules and hence on free algebras by adjunction. The coordinate rings are polynomial in each degree since that projection splits there and the tower stabilizes. The complex \(\mathfrak m/\mathfrak m^2\) is dual to \(\operatorname{Lie}(X_*)\), and its components are of finite type. If the homomorphism were a quasi-isomorphism, then by the theorem its cohomology groups would be vector spaces over \(\Q\) and of finite type, hence zero, and \(\operatorname{Lie}(X_*)\) would be acyclic. But let \(\pi_n\) be the first of the groups \(\pi_i\) that is not zero. Then
\(\pi_n(\operatorname{Lie}(X_*))=\pi_n\). Indeed the tangent sequence of each step is degreewise split exact and its kernel is the simplicial module of the fiber. The earlier kernels are acyclic, the \(n\)th has homology \(\pi_n\) in degree \(n\), and all subsequent kernels have zero homology through degree \(n\). Apply the long exact sequences and use degreewise stabilization.
\end{proof}

\phantomsection\label{vi4-sch-integral-pairing}
\paragraph{The map on integral chains.}
The question on scan~13 concerns chains. The preceding corollary concerns functions. Dualizing an arbitrary quasi-isomorphism of abelian groups would require care here. We show directly that if \(n\) is the first index with \(\pi_n\ne0\), then
\[
  H_n(\Z[X_*(\Z)])\longrightarrow H_n(L(X_*))
\]
is not surjective. We use the difference between Frobenius on polynomial cochains and on functions on points, as in the proof of Theorem~\ref{thm:vi4-sch-cotangent}. Compare Breen \cite[Lemme~4.1]{Breen1978} and Grothendieck's proposal to pass to cohomology on scan~20.

Choose a prime \(p\) and a surjection \(\lambda\colon\pi_n\to\F_p\), possible since \(\pi_n\) is finitely generated and nonzero. Put \(B=X^{(n-1)}\). Its polynomial cohomology modulo \(p\) is that of a point. Indeed for \(j<n\) the complex \(C(\pi_j)\) resolves zero, so its differential is an isomorphism. Its associated fiber is linearly contractible by \cite[Theorem~2.6]{Dold1958}, also after reduction. For polynomial cochains the \v Cech calculation in the proof of Proposition~\ref{prop:vi4-sch-char-zero} works over any field. With contractible fiber only column zero survives, so pullback from each preceding stage is an isomorphism in cohomology.

Write \(C=C(\pi_n)=(L_1\to L_0)\), and let \(q\colon X^{(n)}\to B\) be the next step. There is a normalized polynomial \(n\)-cocycle \(u\) modulo \(p\) on \(X^{(n)}\) whose restriction to the fiber \(K(C,n)\) in degree \(n\) is the linear form \(L_0\to\pi_n\xrightarrow{\lambda}\F_p\). Here is the construction. Reduce modulo \(p\) and use the map of complexes from \(C\otimes\F_p\) to \(\F_p\) in degree zero given by that form. It induces a map of the defining path fibrations to the path fibration of \(K(\mathbb G_{\mathrm a},n+1)\) over \(\F_p\). On this last path object the degree-\(n\) coordinate \(t\) has coboundary the pullback of the fundamental linear cocycle \(z\) in degree \(n+1\). This is the identity differential of the two-term path complex. Hence on \(X^{(n)}\) the pulled-back coordinate \(t'\) satisfies
\[
    \delta t'=q^*\kappa^*z ,
\]
where \(\kappa\) is the composite of the classifying map of this step with the map induced by the form. Since \(H^{n+1}(O(B)\otimes\F_p)=0\), write \(\kappa^*z=\delta b\) with \(b\) normalized. Now \(u=t'-q^*b\) works, since \(b\) vanishes on the base point.

Pull \(u\) back to \(X_*\). The degree-\(n\) polynomial \(u^p-u\) is still a cocycle, since the power is taken pointwise and Frobenius is additive modulo \(p\). It vanishes on every integral point. Yet it detects a cycle in \(L(X_*)\). Choose \(v\in L_0\) mapping to \(1\) under the form. In degree \(n\) insert the line \(s\mapsto sv\) of the fiber into \(X_n=X^{(n)}_n\). All its faces are constant. The functional on integral polynomials that extracts the coefficient of \(s^p\) after restriction to this line therefore belongs to \(L(X_n)\) and has every face zero. Pairing with \(u^p-u\) gives \(1\) modulo \(p\), since the restriction is \(s^p-s\). The pairing is defined by lifting the polynomial to integral coefficients and reducing the value modulo \(p\). It kills boundaries by the cocycle identity, and kills the image of integral chains by evaluation. This proves the assertion.

Thus the first question of Section~\ref{sec:vi4-sch-question} has a negative answer for every such tower with a nonzero homotopy group. For a sphere of dimension \(n\ge1\) the cotangent calculation misses even \(\pi_n(S^n)=\Z\). Indeed multiplication by each prime is invertible in the derived category on the cotangent complex in the theorem, and hence on its derived dual. For the degreewise free indecomposables here the ordinary dual also has uniquely divisible homology. Modulo \(p\) it is the vector space dual of the acyclic reduction above and so is acyclic. This says nothing by itself about the ordinary tangent object of an arbitrary noncofibrant model. For comparison, \(K(\mathbb G_{\mathrm a},n)\) recovers the homotopy groups of its own space of integral points \(K(\Z,n)\) on integral tangent vectors, but fails the cochain comparison by the corollary. The rational minimal models above explain the different outcome over \(\Q\).

\subsection*{The complex of the last pages}

Theorem~\ref{thm:vi4-sch-cotangent} is about models of the usual spheres. The last two pages of the cote are about the objects \(S(k,n)\) themselves. A component \(X_m\) of a pointed simplicial affine scheme over \(k\) has a cotangent complex at the base point, and the dual of this complex is its ``Lie complex'' \(\ell^*(X_m)\), with cohomology in degrees \(\ge0\). So \(X_*\) defines a bicomplex with the terms \(\ell^p(X_m)\), and formula~(18) on scan~111 proposes the associated total complex, with \(\ell^p(X_m)\) in the homological degree \(m-p\), as the correct form of \(\Pi(X_*)\). For \(X_*=S(\Z,n)\) he hopes that it gives the homotopy groups of the \(n\)-sphere. He has two doubts. In every total degree there are infinitely many terms, and it is not clear whether one has to take their sum or their product. It is not clear either that the homology vanishes in negative degrees. Moreover one would first have to know the Lie complex of an algebra \(k\oplus M\) with \(M^2=0\); he writes that he has not looked into this (scans~112 and~113).

Brantner and Mathew compute the homotopy groups of free partition Lie algebras over \(\F_p\) \cite{BrantnerMathew2025}. To apply their calculation to formula~(18), we must first identify the totalization it computes.

\subsubsection*{Weights}

Let \(k\) be \(\Z\) or a field. In this section a \emph{graded algebra} is an algebra \(A=k\oplus A_1\oplus A_2\oplus\cdots\) over \(k\) whose components \(A_w\) are free modules of finite type. We write \(A_+\) for its augmentation ideal and \(\ell_*(A)\) for its cotangent complex at the augmentation \(A\to k\). The grading decomposes \(\ell_*(A)\) into parts \(\ell_*(A)_w\) of weight \(w\ge1\).

\begin{lemma}\label{lem:vi4-sch-weights}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The complex \(\ell_*(A)_w\) is represented, functorially in \(A\), by a complex of free modules of finite type in the degrees \(0,\dots,w-1\).
\item Let \(A^*\to B^*\) be a homomorphism of cosimplicial graded algebras that is a quasi-isomorphism in every weight. Then the total complexes of the bicomplexes \(\ell_s(A^m)_w\) and \(\ell_s(B^m)_w\) are quasi-isomorphic for every~\(w\).
\end{enumerate}
\end{lemma}

\begin{proof}
For a module \(M\) let \(S(M)=\bigoplus_{i\ge1}\operatorname{Sym}^i(M)\). The bar construction gives a simplicial resolution of \(A\) by the polynomial algebras \(k\oplus S^{s+1}(A_+)\), \(s\ge0\), where \(S^{s+1}\) is the iterated functor. The augmentation is split on the underlying simplicial modules by the extra degeneracy inserting the unit of the free algebra monad. This is a polynomial resolution since \(A_+\) is free \cite[Tag~08QI]{StacksProject}. The indecomposable elements of \(k\oplus S(N)\) are the elements of \(N\). So \(\ell_*(A)\) is represented by the simplicial module \(s\mapsto S^s(A_+)\). An element of \(S^s(A_+)\) of weight \(w\) is a sum of nested products, which correspond to trees with \(s\) levels whose leaves are elements of \(A_+\). As the weights of the leaves are positive, there are at most \(w\) leaves. If on some level no two branches meet, the element is degenerate. So a non-degenerate element has at least \(s+1\) leaves, and \(s\le w-1\). This shows~(a).

For fixed \(s\) and \(w\) the part of weight \(w\) of \(S^s(A_+)\) is a functor of the graded module \(A_+\). A quasi-isomorphism of cosimplicial free modules over \(\Z\) or a field is a homotopy equivalence, because an acyclic complex of free modules over such a ring is contractible, and functors that are applied to the components preserve homotopies. So \(S^s(A^*_+)_w\to S^s(B^*_+)_w\) is a quasi-isomorphism for every~\(s\). As only the finitely many \(s\le w-1\) contribute to the normalized complexes, (b)~follows.
\end{proof}

Now let \(L_*\) be a simplicial free module whose components \(L_m\) have finite type, for example \(L_*=K(k,n)\). The algebra \(k\oplus L_m^\vee\) is graded, with \(L_m^\vee\) in weight~\(1\). For the simplicial scheme \(X_*\) with the components \(\Spec(k\oplus L_m^\vee)\) let \(T_w(L_*)\) be the part of weight \(w\) of the total complex. By the lemma only the \(p\) with \(0\le p\le w-1\) occur in weight~\(w\), so in every total degree \(m-p\) there are only finitely many terms of a given weight.

There is a point to check before taking all weights together. For each simplicial degree \(m\), the dual of the bar complex is a \emph{product} over weights. The product total complex is therefore \(\prod_w T_w(L_*)\), by interchanging products. For the direct sum total complex the natural map
\[
  \bigoplus_w T_w(L_*)\longrightarrow
  \operatorname{Tot}^{\oplus}_{m,s}\ell^s(X_m)
\]
is a quasi-isomorphism. Indeed, \(B=k\oplus L_m^\vee\) is of finite type over a Noetherian ring. It admits a simplicial polynomial resolution of finite type in each degree \cite[Tags~08PX and~08QI]{StacksProject}. Taking differentials and restricting to the augmentation gives a complex of finite free modules before normalization. Thus the cohomology of the dual is finitely generated in every degree. For the bar resolution this same cohomology is a product over weights, since products of modules are exact. Only finitely many factors can be nonzero in a fixed degree. Otherwise their direct sum would be a submodule that is not finitely generated. Hence the sum of the weight duals maps quasi-isomorphically to the full dual for each \(m\). The result follows by filtering the direct sum total complex by \(m\le M\) and taking the union. Normalization in \(m\) preserves the comparison since it is a direct summand in each degree.

Each \(T_w\) respects quasi-isomorphisms on the indicated free models by part~(b) and duality. Indeed an acyclic complex of free modules over \(k\) splits. These formulas describe both totalizations without choosing between them.

\subsubsection*{Characteristic \texorpdfstring{\(p\)}{p}}

Let \(k=\F_p\). Put \(\varepsilon=1\) if \(p\) is odd and \(n\) is even, and \(\varepsilon=0\) otherwise.

\begin{theorem}[Brantner--Mathew]\label{thm:vi4-sch-bm}
Let \(n\ge1\). The homology of \(\bigoplus_wT_w(\F_p[n])\) has a basis whose elements correspond to the families \((e;i_1,\dots,i_r)\) with \(e\in\{0,\varepsilon\}\) and \(r\ge0\), where the \(i_j\) are integers congruent to \(0\) or \(1\) modulo \(2(p-1)\) with
\[
  0\le i_j<p\,i_{j+1}\quad(1\le j<r),\qquad 0\le i_r\le(p-1)(1+e)n-\varepsilon .
\]
The element \((e;i_1,\dots,i_r)\) has the degree \((1+e)n-e+\sum_j(i_j-1)\) and the weight \((1+e)p^r\).
\end{theorem}
\sourcecredit{\citet[Theorems~1.18 and~7.3]{BrantnerMathew2025}, for one generator of positive degree. By Construction~1.10 and Definition~5.47 there, the monad on a finite-dimensional vector space is the dual of the cotangent fiber of its square-zero extension on the dual space. It commutes with realization. Applying it degreewise to \(L_*\) and realizing gives the direct sum totalization above. The weight records the number of inputs in the bar construction. The alternative with negative indices in their formula is excluded here by the bound on \(i_r\), and then successively by the inequalities for the preceding indices.}

In such a sequence \(i_j\ge1\) for all \(j\ge2\), and only \(i_1\) can be zero. So all degrees are \(\ge n-1\). The same vanishing holds for the product since products of vector spaces are exact.

To see what the complex means we compare it with the homotopy groups of a free Lie algebra. Let \(L^{\mathrm r}\) be the functor that associates to a vector space over \(\F_p\) its free restricted Lie algebra, and let \(E_i(n)=\pi_{i-1}\bigl(L^{\mathrm r}(\F_p[n-1])\bigr)\), where \(L^{\mathrm r}\) is applied to the components of a simplicial vector space whose only homotopy group is \(\F_p\) in degree \(n-1\). Set \(E_i(n)=0\) for \(i\le0\).

For \(n\ge2\) these groups, with the bracket length and restricted powers recorded by the weight, form the first page of Rector's unstable spectral sequence \cite[\S\S2--3]{Rector1966}. Filter Kan's loop group \(G\) of \(S^n\) by the subgroups \(\Gamma_a G\) generated by \(p^j\)-th powers of commutators of length \(b\) with \(bp^j\ge a\), including length one. By the theorem of Zassenhaus for free groups, \(\Gamma_a G/\Gamma_{a+1}G\) is the weight \(a\) part of the free restricted Lie algebra on \(G/\Gamma_2 G\). This last module of generators has homotopy \(\widetilde H_{*+1}(S^n,\F_p)\), by \cite[(3.2)--(3.4)]{Rector1966}. It is therefore homotopy equivalent to \(\F_p[n-1]\). For comparison with the stable sequence see \cite[\S\S1--3]{SixAuthors1966} and for the mod~\(2\) filtration see \cite[\S7, p.~467]{BousfieldCurtis1970}.

Rector proves weak convergence for simply connected spaces with finitely generated homotopy groups \cite[Theorem~4.1 and Lemma~4.3]{Rector1966}. In degree \(i\ge2\) the limit term is the associated graded of \(\pi_i(S^n)\) modulo its torsion of order prime to \(p\). To see the connection with completion, write \(F_a\) for the image of \(\pi_{i-1}(\Gamma_a G)\) in \(\pi_{i-1}G\). Each \(F_a/F_{a+1}\) is killed by \(p\). For all sufficiently large \(a\), the power map to \(\Gamma_{pa}G\) induces an isomorphism on \(\pi_{i-1}\) by Rector's lemma. Its composite with the inclusion induces multiplication by \(p\). Hence \(F_{pa}=pF_a\) eventually. The filtration is cofinal with the \(p\)-adic one, and completing the groups preserves these successive quotients. This identifies the filtration on the abutment. No differentials or extension data are supplied by the comparison of first pages.

\begin{proposition}\label{prop:vi4-sch-two-copies}
Let \(n\ge1\). There is a natural map from the homotopy groups of the free restricted Lie algebra to the homology of the complex above,
\[
  E_i(n)\longrightarrow H_i\Bigl(\bigoplus_wT_w(\F_p[n])\Bigr).
\]
It is injective, and its image is spanned by the elements \((e;i_1,\dots,i_r)\) with \(i_j\ge1\) for all~\(j\). The other elements are the \((e;0,i_2,\dots,i_r)\), where \((e;i_2,\dots,i_r)\) is one of the first kind. Thus the second family has the degrees lowered by~\(1\) and the weights multiplied by~\(p\).
\end{proposition}
\sourcecredit{\citet[Theorem~C, Theorem~4.2 and Corollaries~4.8, 4.17--4.18]{FuNuiten2026}. For the admissible monomials compare \cite[Remark~6.3.10, Corollaries~6.4.9 and~6.4.15]{Konovalov2024} for \(n-1\ge1\).}

To check the shift, take the map from \(d=0\) to \(d=1\) in \cite[(1.2) and Theorem~C]{FuNuiten2026}. The source on a vector space in degree one is the suspension of the free restricted Lie algebra on that vector space. Realization therefore gives \(E_i(n)\) in degree \(i\). With one generator the only Lyndon word is the generator itself. In the source the bounds require \(i_j>0\), and in the target they allow \(i_j=0\). The negative alternative is excluded by the bound on the last index. The map in Theorem~C preserves every source basis vector. Deleting the initial zero from any remaining sequence gives a source sequence, including the empty sequence. Conversely one may always prefix a zero, lowering the degree by one and multiplying the weight by \(p\). Thus in weight \(w\) the dimensions add as
\[
 \dim H_i(T_w(\F_p[n]))=
 \dim E_i(n)_{w}+\dim E_{i+1}(n)_{w/p},
\]
with a zero term at a nonintegral weight.

For the comparison with the algebra \(\Lambda\), read the positive indices from right to left. At \(p=2\) the index \(i\) gives \(\lambda_{i-1}\). At odd \(p\) the indices \(2a(p-1)\) and \(2a(p-1)+1\) give \(\lambda_a\) and \(\mu_a\) respectively. The strict inequality \(i_j<p i_{j+1}\) then gives the bound \(b<pa\) after \(\lambda_a\) at odd \(p\) and \(b\le pa\) after \(\mu_a\) or at \(p=2\). The last index sets the initial bound in the word. It gives \(\Lambda(n)\) for \(p=2\) or \(n\) odd. At odd \(p\) and even \(n\) it gives \(\Lambda(n-1)\) when \(e=0\) and \(\Lambda(2n-1)\) when \(e=1\).

For \(n=1\) one can check this by hand. The free restricted Lie algebra on one generator \(x\) is abelian with the basis \(x,x^{[p]},x^{[p^2]},\dots\), and these elements correspond to the families \((0;1,\dots,1)\) in degree~\(1\). The other families are \((0;0,1,\dots,1)\), in degree~\(0\).

For \(n\ge2\) the sum therefore contains the first page of Rector's spectral sequence and a shifted copy as graded vector spaces. It does not compute the homotopy groups of the sphere. Indeed for every \(n\ge1\) the sequences \((0;0,1,\dots,1)\) already give infinitely many independent classes in degree \(n-1\), one in each weight \(p^r\) with \(r\ge1\). In the product totalization one can take arbitrary families of these classes. The circle calculation here uses no convergence assertion.

\subsubsection*{The circle}

Over \(\Z\) one can already see this for \(n=1\), by a computation that uses nothing but the definition.

\begin{proposition}\label{prop:vi4-sch-circle}
The complex \(T_1(\Z[1])\) is \(\Z\) in degree~\(1\). If \(w>1\) is a power of a prime number \(p\), then \(T_w(\Z[1])\) is \(\Z/p\) in degree~\(0\). For all other \(w\) the complex \(T_w(\Z[1])\) is acyclic.
\end{proposition}

\begin{proof}
Let \(\Gamma=\Gamma_\Z[t]\), graded by the degree of the divided powers \(\gamma_j(t)\), and let \(\mathbb G_{\mathrm a}^\sharp=\Spec(\Gamma)\). The homomorphisms \(\Gamma^{\otimes m}\to\Z[\varepsilon_1,\dots,\varepsilon_m]/(\varepsilon_i\varepsilon_j)\) in the proof of Proposition~\ref{prop:vi4-sch-infinitesimal}(b) are graded and together give a quasi-isomorphism in every weight. Apply Lemma~\ref{lem:vi4-sch-weights}(b) before taking duals. Tensoring \(m\) polynomial resolutions of \(\Gamma\) over \(\Z\) resolves \(\Gamma^{\otimes m}\) by flatness and Eilenberg--Zilber. Differentials at the augmentation therefore give \(m\) copies of \(\ell_*(\Gamma)\). On homology the coproduct takes a class to the pair of its copies, since either projection is the identity by the counit. The normalized cosimplicial homology is concentrated in degree \(m=1\). Indeed the codegeneracies delete one coordinate, and their kernels intersect trivially for \(m>1\). In the normalized cotangent bicomplex, projection onto the quotient by \(m\ge2\) is thus a quasi-isomorphism. Its kernel is acyclic by taking homology first in the resolution degree \(s\), bounded at each weight. The remaining column is \(\ell_*(\Gamma)_w\) in cosimplicial degree one. The total complexes at fixed weight are degreewise free, so dualizing this comparison gives
\[
  T_w(\Z[1])=R\Hom\bigl(\ell_*(\Gamma)_w,\Z\bigr)[1].
\]

We compute \(\ell_*(\Gamma)\) after localization at a prime number~\(p\). Put \(t_i=\gamma_{p^i}(t)\). The number \(\bigl(\sum a_ip^i\bigr)!\big/\prod(p^i!)^{a_i}\) is prime to \(p\) if \(0\le a_i<p\) for all \(i\). So the monomials \(\prod t_i^{a_i}\) with \(0\le a_i<p\) form a basis of \(\Gamma_{(p)}\). Moreover \(t_i^p=p\,u_it_{i+1}\) with an invertible element \(u_i\) of \(\Z_{(p)}\). It follows that
\[
  \Gamma_{(p)}=\Z_{(p)}[t_0,t_1,t_2,\dots]/(t_i^p-p\,u_it_{i+1}\mid i\ge0),
\]
and every finite initial segment of the relations is regular. Indeed after imposing the relations with index less than \(i\), the quotient is free over the polynomial ring in \(t_i,t_{i+1},\dots\), with basis the earlier digit monomials. The next relation is monic in \(t_i\). For any fixed weight it suffices to keep the finitely many variables and relations up to that weight, as one sees in the bar resolution. The cotangent complex at zero is computed by differentiating these relations \cite[Tag~08SJ and the transitivity triangle]{StacksProject}. It has generators \(dt_i\) in degree \(0\) and \(f_i\) in degree \(1\), with \(f_i\mapsto-p\,u_i\,dt_{i+1}\). The element \(dt_0\) has weight~\(1\), and \(f_{r-1}\) and \(dt_r\) have weight \(p^r\) for \(r\ge1\). At every other prime the complex in weight \(p^r\) is acyclic. Since the complexes are finite free in each weight, these local computations give \(\Z/p\) in degree zero at weight \(p^r\), \(\Z\) at weight one and no other homology. The assertion follows from \(R\Hom(\Z/p,\Z)\simeq\Z/p[-1]\).
\end{proof}

Consequently for \(k=\Z\) and \(n=1\) either total complex has first homology \(\Z\). In degree zero it has the sum or the product of \(\Z/p\) over the prime powers \(p^r>1\). The choice matters. For the direct sum, reduction modulo \(p\) gives one class in degree zero and one in degree one at each weight \(p^r>1\), the latter from \(\operatorname{Tor}_1\), besides the class of weight one. This agrees with Proposition~\ref{prop:vi4-sch-two-copies}.

In fact for all \(n\ge1\) the vanishing below \(n-1\) holds over \(\Z\) for both totalizations. For fixed \(w\) there are finitely many finite free terms in each total degree. Formation of this weight complex commutes with reduction modulo \(p\) by the bar description, including normalization and dualization. Its integral homology modulo \(p\) injects into the homology after reduction. Below \(n-1\) the latter vanishes for every prime, so the finitely generated integral group is zero. Now use exactness of sums and products.

Over \(\Q\), \cite[Proposition~5.48]{BrantnerMathew2025} identifies the sum with the suspension of the free graded Lie algebra on a generator of degree \(n-1\). For \(n\) odd its square bracket vanishes. For \(n\) even the square bracket survives, as is seen in the tensor algebra, and its bracket with the generator vanishes by Jacobi. Thus only finitely many weights contribute to homology and the product gives the same answer. These degrees \(n\) and, for even \(n\), \(2n-1\), agree with the rational calculation above. Compare also \cite{Quillen1969} for simply connected spaces.

\subsubsection*{The second copy}

There is a related phenomenon for cochains as \(E_\infty\)-algebras. Let \(X\) be simply connected of finite type and write \(Y=X^\wedge_p\). Passing from \(X\) to \(Y\) preserves the mod~\(p\) cochains up to quasi-isomorphism. The derived mapping space of \(E_\infty\)-algebras from \(C^*(X,\F_p)\) to \(\F_p\) is equivalent to the free loop space of \(Y\). Over \(\overline{\F}_p\) one recovers \(Y\) itself. See Mandell \cite[Main Theorem, Appendix~A, Theorems~A.1, A.2 and~A.9]{Mandell2001} and the introduction of \cite{Yuan2023}. Mandell credits Dwyer and Hopkins with suggesting Theorem~A.2. The proof takes the homotopy equalizer of the identity and the automorphism induced by Frobenius on the algebraic closure. Under the comparison with \(Y\) this action becomes trivial, giving the free loop space. The algebraic closure is one choice of field for the recovery theorem. The field condition for full faithfulness in characteristic \(p\) is surjectivity of \(1-\mathrm{Fr}\).

Evaluation at a point of the circle has a section by constant loops. Its fiber is \(\Omega Y\), so for \(i\ge1\) the homotopy group at a constant loop is \(\pi_iY\oplus\pi_{i+1}Y\), using simple connectivity when \(i=1\). Compare this degree shift with Proposition~\ref{prop:vi4-sch-two-copies}. The comparisons concern different objects. Frobenius on the cosimplicial algebra \(\F_p^{S^n}\) is the identity and its derived indecomposables at the section vanish by the argument of Theorem~\ref{thm:vi4-sch-cotangent}. On \(\F_p\oplus\F_p[-n]\) Frobenius kills the class of degree~\(n\). The two families above arise by taking the componentwise Lie complexes of this latter model. No identification of those complexes with free loop spaces follows. For later recovery results and the additional Frobenius data in the sphere spectrum comparison see Section~\ref{sec:vi4-sch-stacks}.

\subsubsection*{Models of mixed variance}

On scan~113 (typescript p.~554) Grothendieck asks how to replace a simplicial bundle by an equivalent one with flat vector bundles as components. He suggests resolving each \(A^n\) of the cosimplicial algebra by polynomial algebras. This gives augmented algebras \(A^n_p\), covariant in \(n\) and contravariant in~\(p\). He asks whether such mixed objects can serve as models for schematic homotopy types. He knows of no precedent and thinks of consulting Breen.

The ``wrong'' quadrant does admit such models. A separate question is whether a resolution made one \(n\) at a time gives an equivalence in it. For commutative \(k\)-algebras, normalize the underlying modules in both directions. Use homological degree \(p-n\), differential \(d_s+(-1)^p d_c\) with \(d_s\) lowering \(p\) and \(d_c\) raising \(n\), and \emph{direct sums} on the diagonals. Brantner, Campos and Nuiten identify the \(\infty\)-category obtained by inverting quasi-isomorphisms of these total complexes with that of derived commutative \(k\)-algebras \cite[v6, Notation~5.4, Theorem~5.5, Remark~5.28 and Corollary~5.29]{BrantnerCamposNuiten2025}. Here \(k\) is any commutative ring. The weak equivalences here are the projective ones. The proof identifies the underlying localized modules with \(D(k)\), then identifies the free algebra monad by comparison of composition products and preservation of geometric realizations by the forgetful functor \cite[v6, Corollary~5.21 and Lemma~5.25]{BrantnerCamposNuiten2025}.

The monad is the derived symmetric algebra. One first derives the polynomial functors of bounded degree on finite free modules, extending to complexes by polynomial extension, then passes to the filtered colimit in the degree bound. This construction is due to Mathew, using ideas of Brantner \cite[v3, p.~6 and Constructions~4.2.19--4.2.20]{Raksit2026}. The connective objects (\(H_i=0\) for \(i<0\)) are modeled by simplicial commutative algebras \cite[v3, Remarks~4.2.24 and~4.3.3]{Raksit2026}. The coconnective objects (\(H_i=0\) for \(i>0\)) are modeled by cosimplicial commutative algebras. Mathew and Mondal identify their opposite with the subcategory of fpqc stacks on discrete \(k\)-algebras generated under limits by the \(K(\mathbb G_{\mathrm a},i)\), \(i\ge0\), and apply To\"en's description of affine stacks \cite[Corollaries~3.6--3.7]{MathewMondal2025}. See also \cite[v3, Remark~2.1.9]{MondalReinecke2025}. This places the two models used for deformation theory and affine stacks in a single category.

\emph{In which direction can we resolve?} Illusie already used mixed simplicial objects and their products \cite[I, 4.1.1--4.1.2 and 4.2.3.5, pp.~94--97, 107]{Illusie1971}. His argument on p.~96 gives a useful test. First take cohomology in \(n\). If the resulting maps are quasi-isomorphisms in \(p\) for each cohomology degree, the direct sum totals are quasi-isomorphic. Indeed truncate the normalized cochain complexes in \(n\) above \(N\), keeping the kernel in degree \(N\). The spectral sequence taking \(n\)-cohomology first now converges by the finite width of the strip. Take the filtered union over \(N\). In particular a quasi-isomorphism in \(n\) for each \(p\) suffices, as in the comparison by weights above.

Grothendieck's proposed resolutions run in the other direction. Even polynomial algebras can show the phenomenon of \cite[Exercise~1.2.6(1), p.~9]{Weibel1994}. Let \(k\ne0\). Take a bicomplex freely generated by \(u_i,v_i\), \(i\ge0\), with bidegrees \((p,n)\) and differentials
\[
 |u_i|=(i+1,i),\quad |v_i|=(i,i),\qquad
 d_su_i=v_i,\quad d_cu_i=(-1)^i v_{i+1},\quad d_sv_i=d_cv_i=0.
\]
At fixed \(n\) it is contractible in \(p\). Yet the total differential is \(u_i\mapsto v_i-v_{i+1}\). In the direct sum the cokernel is \(k\) by summing the coefficients, since a finite list of sum zero is the difference of its finite list of partial sums. On products the same partial sums give an inverse to the differential.

Apply inverse Dold--Kan in both directions, then the symmetric algebra in each bidegree, with its augmentation to \(k\). For each \(n\) the resulting simplicial algebra resolves \(k\) by polynomial algebras. Indeed undoing the normalization in \(n\) gives finite direct sums of the contractible rows. The corresponding simplicial modules are simplicially contractible, and applying the symmetric algebra to the homotopy gives a homotopy to the composite of augmentation and unit. But polynomial degree one is a direct summand of the underlying mixed module. Its normalized total still has the extra \(k\) in degree zero. Thus equivalence at each \(n\) does not by itself justify the replacement for this localization.

There is also a mixed model with binomial operations, as in Section~\ref{sec:vi4-sch-binomial}. In the theory of derived binomial rings of Kubrak, Shuklin and Zakharov, a connected nilpotent space \(X\) of finite type is recovered by the natural map
\[
 X\longrightarrow\operatorname{Map}_{\mathrm{DBinAlg}}(C^*(X,\Z),\Z).
\]
It is an equivalence by \cite[v2, Proposition~3.12 and Corollary~3.14]{KubrakShuklinZakharov2026}. Horel proved the corresponding assertion for cosimplicial binomial rings \cite[Theorem~5.4]{Horel2024}. The proof starts with Eilenberg--Mac Lane spaces and follows a tower of principal fibrations, using the Eilenberg--Moore comparison at the simply connected bases. This recovers the space from its cochains with operations. It does not identify the Lie complexes in~(18) with homotopy groups.
\section{Affine stacks}\label{sec:vi4-sch-stacks}

On scans~97--102 Grothendieck changes his point of view. Instead of the functors \(W(M)\) he considers the schemes \(V(M)=\Spec(\operatorname{Sym}(M))\), with \(V(M)(k')=\Hom_k(M,k')\). A simplicial object with such components is the same as a cosimplicial \(k\)-algebra whose components are symmetric algebras, and its linearization is simply the underlying cosimplicial module. He asks why one should not admit all simplicial affine schemes, that is, all cosimplicial \(k\)-algebras. On scan~102 (p.~543) he asks whether bundles suffice after localization at cohomological equivalences. Over a domain even \(H^0\) obstructs replacement by affine spaces for the disjoint union of two points. Over a field with \(H^0=k\) we shall obtain the equivalence of localized categories for simplicial affine schemes, even with the target coefficients of p.~543. We first give the construction with one vertex when \(H^1=0\). After the proof of the field criterion for affine stacks we treat arbitrary \(H^1\) and compare the maps. Both constructions allow arbitrarily many polynomial generators in a degree.

\begin{proposition}\label{prop:vi4-sch-replacement}
Let \(k\) be a commutative ring.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every cosimplicial \(k\)-algebra \(A\) there is a homomorphism \(Q\to A\), where the components of \(Q\) are polynomial algebras, that induces isomorphisms \(H^i(Q)\to H^i(A)\) for \(i\ge1\) and a surjective map for \(i=0\).
\item Not every cosimplicial algebra is quasi-isomorphic to one whose components are polynomial algebras. If \(k\) is an integral domain, the constant algebra \(k\times k\) is not. For \(k=\Z\) neither is \(\Z\oplus(\Z/2)[-1]\), the algebra \(D(L^*)\) for a cosimplicial group \(L^*\) that has the cohomology \(\Z/2\) in degree~\(1\) and no other. Its cohomology of degree~\(0\) is~\(\Z\).
\item Let\hypertarget{via-pair-polynomial-model}{} \(k\) be a field and \(A\) a cosimplicial \(k\)-algebra with \(H^0(A)=k\) and \(H^1(A)=0\). Then \(A\) is quasi-isomorphic to a cosimplicial algebra whose components are polynomial algebras and whose component of degree \(0\) is~\(k\).
\end{enumerate}
\end{proposition}
\sourcecredit{For the first two parts compare the closed model structure of \citet[Th\'eor\`eme~2.1.2]{Toen2006}, where the cell \(S(0)\to D(0)\) is \(k[t]\to k\), \(t\mapsto0\). It can impose a relation on functions. The obstruction in \textup{(b)} for two points is due to Gemini~4 Neon (extra high effort). Claude Opus~5.6 (effort max) gave the factorization, the integral example and the construction in \textup{(c)}. Part~(c) uses the cohomology of \(K(\mathbb G_{\mathrm a},n)\) \cite[Th\'eor\`emes~4.3 and~4.4]{Breen1978}.}

\begin{proof}
For \(n\ge0\) let \(S(n)\) be the symmetric algebra of the cosimplicial module whose normalized complex is \(k\) in degree~\(n\). For \(n\ge1\) let \(D(n)\) be that of the module with the normalized complex \(k\xrightarrow{\id}k\) in the degrees \(n-1\) and~\(n\). Homomorphisms \(S(n)\to A\) are the cocycles of degree~\(n\) in the normalized complex of \(A\), and homomorphisms \(D(n)\to A\) are the elements of degree \(n-1\). The homomorphism \(S(n)\to D(n)\) that represents the differential comes from an injective map of modules whose components have free cokernels. So the
components of \(Q\otimes_{S(n)}D(n)\), for a homomorphism \(S(n)\to Q\), are polynomial algebras over those of~\(Q\).

(a) By the small object argument \(k\to A\) factors through a homomorphism \(Q\to A\) that has the right lifting property with respect to \(k\to S(n)\) for \(n\ge0\) and to \(S(n)\to D(n)\) for \(n\ge1\), and the components of \(Q\) are polynomial algebras. The first property means that every cocycle of \(A\) is the image of a cocycle of~\(Q\). The second one means that if the image of a cocycle \(z\) of degree \(n\ge1\) is the coboundary of an element~\(a\), then \(z\) is the coboundary of an element with the image~\(a\).

(b) Let the components of \(Q\) be polynomial algebras. The ring \(H^0(Q)\) is a subring of \(Q^0\). If \(k\) is an integral domain, so is \(Q^0\), and \(k\times k\) is not. Now let \(k=\Z\), \(H^0(Q)=\Z\) and \(H^1(Q)\simeq\Z/2\). The components of \(Q\) are free abelian groups. So \(H^0(Q\otimes\F_2)\) is an extension of the group of the elements of order \(\le2\) in \(H^1(Q)\) by \(\F_2\), and it has four elements. But it is a subring of the polynomial ring \(Q^0\otimes\F_2\), and the elements of a finite subring are algebraic over \(\F_2\). The only
such elements are those of~\(\F_2\).

(c) Let \(p\) be the characteristic of \(k\), and suppose first that \(p>0\). Let \(R\) be the ring of the polynomials in a variable \(F\) with the rule \(Fc=c^pF\) for \(c\in k\). By division with remainder its left ideals are principal, so submodules of free left \(R\)-modules are free. For a cosimplicial \(k\)-algebra \(B\) the \(p\)-th powers make \(H^n(B)\) a left \(R\)-module, and the exact sequence \(0\to B\to W_2(B)\to B\to0\) of Witt vectors of length two gives a homomorphism \(\beta\colon H^n(B)\to H^{n+1}(B)\) with \(\beta(cx)=c^p\beta(x)\). For a set \(I\) let \(S(I,n)\) be the tensor product of copies of \(S(n)\) indexed by \(I\), and let \(D(I,n)\) be defined in the same way. By Breen's
theorem \(H^i(S(I,n))\) is zero for \(0<i<n\), and \(H^n(S(I,n))\) is a free \(R\)-module with the basis~\(I\). Let \((e_\lambda)\) be a basis of this module over~\(k\). The elements \(\beta(e_\lambda)\) form a basis of \(H^{n+1}(S(I,n))\) over \(k\) if \(n\ge2\); for \(n=1\) the \(\beta(e_\lambda)\) and the products \(e_\lambda e_\mu\) with \(\lambda<\mu\) form a basis of \(H^2(S(I,1))\).

\emph{The two lowest degrees.}
Here are details identifying the operation in these low degrees, also over an imperfect field. For \(n=1\) and a single variable use the bar construction of the additive group. The one-cocycles are additive polynomials. For a normalized two-cocycle \(f\), its skew part \(f(x,y)-f(y,x)\) is biadditive and alternating. Indeed it is the commutator in the central extension with multiplication
\[
           (x,s)(y,t)=(x+y,s+t+f(x,y)).
\]
It is therefore a linear combination of the skew parts of \(x^{p^a}y^{p^b}\), \(a<b\). This follows by applying the additive polynomial description twice and evaluating on the diagonal, including in characteristic two. Subtract these products to get a symmetric cocycle. By Lazard \cite[Lemme~3, pp.~256--257, \S III]{Lazard1955Formels}, in each homogeneous degree \(d\ge2\) it is a scalar multiple of \(( (x+y)^d-x^d-y^d )\), divided before reduction by the prime \(\ell\) if \(d\) is a power of \(\ell\). Only \(d=p^{a+1}\) can contribute modulo coboundaries. In that case the numerator vanishes modulo \(p\), and the quotient reduces to
\[
       \left.\frac{(X+Y)^p-X^p-Y^p}{p}\right|_{X=x^{p^a},\ Y=y^{p^a}}
                    \pmod p ,
\]
using \((x+y)^{p^a}\equiv x^{p^a}+y^{p^a}\pmod p\) before taking one more power. With the bar differential \(dP=P(y)-P(x+y)+P(x)\), the displayed polynomial represents \(-\beta(x^{p^a})\). Indeed the sum of the lifts \((x^{p^a},0)\) and \((y^{p^a},0)\) in \(W_2\) differs from the lift of the sum by the second coordinate
\[
  \left.\frac{X^p+Y^p-(X+Y)^p}{p}\right|_{X=x^{p^a},\,Y=y^{p^a}} .
\]
This follows by adding the second Witt polynomials \(X^p+pU\) before reduction. Thus the sign agrees with Serre's factor system as used in \cite[\S7.8.4, p.~272]{WittAdditiveIB}, the negative of the \hyperlink{viaadditivebase}{symmetric generator above}. The connecting class is primitive for addition of the variables by naturality and additivity of \(\beta\). The reduced coproduct of a product of distinct one-cocycles \(e_\lambda,e_\mu\) is
\[
      e_\lambda\otimes e_\mu-e_\mu\otimes e_\lambda .
\]
Thus only the Witt classes span the primitives in degree two. This applies to many coordinates by K\"unneth and to arbitrary sets of coordinates by filtered union. In characteristic zero the one-cocycles are linear and all symmetric cocycles are coboundaries.

For the induction to higher degrees and the subsequent attachments use the following form of transgression. It avoids any integral freeness assumption on cochains. For \(n\ge2\) and a family of \(n\)-cocycles on an algebra \(B\), put
\[
  S=S(J,n),\qquad D=D(J,n),\qquad
  P=B\otimes_S D,\qquad T=S(J,n-1).
\]
The two families of cochain variables on the two copies of \(P\) over \(B\) differ by an \((n-1)\)-cocycle. Thus the Amitsur complex of \(B\to P\) has column \(s\) equal to \(P\otimes T^{\otimes s}\), using successive differences. It resolves \(B\) degreewise since the algebra extension is polynomial, hence split in each degree. Take the normalized double complex, and let \(F^1\) denote its subcomplex of positive Amitsur degrees. The quotient is \(P\) in column zero. On taking the original cohomology first, the columns of \(F^1\) become
\[
  E_1^{s,*}=H^*(P)\otimes \widetilde H^*(T)^{\otimes s},\qquad s\ge1,
\]
by Eilenberg--Zilber and K\"unneth, with the augmentation ideal in each difference variable because codegeneracies insert zero. These first quadrant complexes have finite filtrations in each total degree.

Take first \(B=S\), \(P=D\). On simplices \(D\) represents arbitrary normalized \((n-1)\)-cochains. They contract by keeping a face value only if its first vertex maps to \(1\) in the homotopy parameter \(\Delta^1\). Hence \(H^*(D)=k\). The positive columns begin in total degrees \(sn\), by induction. We obtain
\[
 H^i(S)=0\ (0<i<n),\quad H^n(S)\simeq H^{n-1}(T),\quad
 H^{n+1}(S)\simeq\operatorname{Prim} H^n(T).
\]
Indeed \(H^i(F^1)\to H^i(S)\) is an isomorphism for \(i>0\), since the augmentations identify both degree-zero groups with \(k\). Column one in vertical degree \(n\) can have only the differential to column two in that same degree. This is the reduced coproduct up to sign, since consecutive differences add. The cochain variable on \(D\) has total differential given by the universal cocycle and the difference variable, so the first identification sends the fundamental classes to one another up to sign. It respects additive polynomials.

The degree shift also carries the Witt classes to one another up to sign. Apply the exact sequence of additive groups for \(W_2\) to each entry of the double complex before normalization. Normalization is exact. The inclusion of positive columns, the augmentation from \(S\), projection to column one and evaluation at the zero cochain on \(D\) are all compatible with the connecting maps. These are precisely the arrows giving the identifications, with the shift by one in column one accounting for the possible sign. For \(n>2\) the whole of \(H^n(T)\) is primitive by degrees. This proves the claimed formulas. Changing a \(k\)-basis changes its Witt classes by raising the coefficients to the power \(p\). Even for an infinite basis the inverse change is obtained from the inverse matrix by the same operation, since the columns have finite support. To see the scalar rule, multiply in \(W_2\) by \((c,0)\). This acts by \(c\) on the quotient and \(c^p\) on the kernel.

\emph{Killing classes.} Let \(n\ge2\), and let \(B\) be a cosimplicial algebra with \(H^0(B)=k\) and \(H^1(B)=0\). Let \(L\subset H^n(B)\) be a submodule over \(R\) that is mapped injectively to \(H^n(S(I,n))\) by some homomorphism \(B\to S(I,n)\). Then \(L\) is free. Let \(J\) be a basis of \(L\) over~\(R\), and let \(B'=B\otimes_{S(J,n)}D(J,n)\), where \(S(J,n)\to B\) is given by cocycles in the classes of~\(J\). We show that \(H^i(B')=H^i(B)\) for \(i<n\) and \(H^n(B')=H^n(B)/L\). Compare the positive columns just used for the universal extension with those for \(P=B'\) by base change. They vanish in total degrees below \(n\), so \(H^0(P)=k\). The map on positive columns is the unit \(k\to H^*(P)\) tensored with the reduced factors on the first page. It is injective there in every degree, and bijective through total degree \(n\). Hence it induces an isomorphism on \(H^n(F^1)\). For instance take the cone on each column first. Its vertical cohomology is the cokernel, which vanishes in this range. The exact sequence of the projection to column zero gives isomorphisms below \(n-1\) and an exact sequence
\[
 0\longrightarrow H^{n-1}(B)\longrightarrow H^{n-1}(P)
 \longrightarrow H^n(S)\longrightarrow H^n(B).
\]
The last arrow is induced by the chosen cocycles by naturality. It identifies \(H^n(S)\) with \(L\). Consequently \(H^1(P)=0\), even when \(n=2\). The comparison of positive columns is now bijective through total degree \(n+1\) as well. This gives
\[
 H^n(S)\longrightarrow H^n(B)\longrightarrow H^n(P)
 \longrightarrow H^{n+1}(S)\longrightarrow H^{n+1}(B).
\]
The composite of the last arrow with the map to \(H^{n+1}(S(I,n))\) is injective. On the Witt classes its matrix is obtained by raising the entries of the matrix in degree \(n\) to the power \(p\), so retains full column rank on every finite selection of columns. In characteristic zero its source is zero. This proves the assertion.

In Serre spectral sequence notation the transgression used here and in Theorem~\ref{thm:vi4-sch-spheres} sends a fiber generator \(e_\lambda\) to \(d_n(e_\lambda)\in L\), followed up to sign by the Witt classes of these images. For \(n=2\) the derivation rule on products gives the independent skew tensors above, with the first factor mapped into \(L\). On a single universal coordinate the Witt class of a degree-one generator has polynomial weight \(p\), while the terms of bidegree \((2,1)\) have weights \(p^a+p^b\). These cannot coincide for odd \(p\). At \(p=2\) the Witt class is the square, with zero differential by the derivation rule. The positive-column argument supplies the calculation directly for the algebras at hand.

\emph{Construction.} We construct homomorphisms \(Q_n\to A\) for \(n\ge2\) that induce bijections on \(H^i\) for \(i<n\) and an injective map for \(i=n\), and we begin with \(Q_2=k\). Each algebra we build has component \(k\) in degree zero since the attached generators have normalized degrees at least one. Thus it has an augmentation, by the unique maps \([j]\to[0]\). No augmentation of \(A\) is assumed. Let \(Q_n\) be given. There are a set \(I\) and an extension of \(Q_n\to A\) to \(Q_n\otimes S(I,n)\) that is surjective on \(H^n\). The kernel \(L\) of the map from \(H^n(Q_n\otimes S(I,n))=H^n(Q_n)\oplus H^n(S(I,n))\) to \(H^n(A)\) has the intersection \(0\) with \(H^n(Q_n)\). So it can be killed as above, and we get \(B_0\to A\) that
induces bijections on \(H^i\) for \(i\le n\).

Let \(B_r\to A\) be a homomorphism with this property. We choose a set \(I'\) of generators of the kernel \(K_r\) of \(H^{n+1}(B_r)\to H^{n+1}(A)\) and an extension of the homomorphism to \(C=B_r\otimes_{S(I',n+1)}D(I',n+1)\). By the same positive-column calculation with \(n+1\) in place of \(n\), \(H^i(C)=H^i(B_r)\) for \(i<n\), and \(0\to H^n(B_r)\to H^n(C)\to H^n(S(I',n))\) is exact, where the last map takes the difference of the two pullbacks and then evaluates the first factor at the origin. Equivalently it is induced by \(C\to C\otimes_{B_r}k=S(I',n)\). As \(H^n(B_r)\to H^n(A)\) is bijective, the kernel \(L\) of \(H^n(C)\to H^n(A)\) is a complement of \(H^n(B_r)\), and it is mapped injectively to \(H^n(S(I',n))\). We kill it and obtain \(B_{r+1}\to A\), which again
has the property, and \(K_r\) becomes zero in \(H^{n+1}(B_{r+1})\). Let \(Q_{n+1}\) be the union of the~\(B_r\). In a given degree \(m\) the components of the \(Q_n\) do not change for \(n>m+1\). So the union \(Q\) of the \(Q_n\) has polynomial components, \(Q^0=k\), and \(Q\to A\) is a quasi-isomorphism.

If \(p=0\), one takes \(R=k\) and \(\beta=0\). Then \(H^{n+1}(S(I,n))\) is zero for \(n\ge2\), and for \(n=1\) it is spanned by the products \(e_\lambda e_\mu\) with \(\lambda<\mu\). The proof is the same.
\end{proof}

To\"en's theory admits all cosimplicial algebras from the beginning. The functor that associates to a cosimplicial \(k\)-algebra \(A\) the functor \(\R\Spec(A)\) from \(k\)-algebras to spaces is fully faithful on the localization \cite[Corollaire~2.2.3]{Toen2006}. The functors in its image are the \emph{affine stacks}. The invariant here is the derived algebra of functions with its cosimplicial structure. Its graded cohomology alone omits that structure. Affine stacks are stable under small homotopy limits \cite[v6, Proposition~2.2.7]{Toen2006}. \emph{Which Postnikov sections are affine?}
We use hypercomplete fpqc sheaves of spaces. A pointed connected one over a field is affine if and only if its positive homotopy sheaves are represented by affine unipotent group schemes \cite[v6, Th\'eor\`emes~2.4.1 and~2.4.5, Corollaire~2.4.10]{Toen2006}. They need not be of finite type. Consequently each Postnikov section is affine. See \cite[v3, Theorem~2.1.17 and Proposition~2.1.19]{MondalReinecke2025}.

Over any ring an affine stack is still the limit of its Postnikov sections \cite[v2, Theorem~A and Corollary~3.28]{MondalReineckePostnikov}. But the sections can cease to be affine. For example take \(X\) from Proposition~\ref{prop:vi4-sch-extension}\textup{(b)}. It is the homotopy fiber of multiplication by \(p\) on \(K(\mathbb G_{\mathrm a},n+1)\), hence affine. If \(\tau_{\le n}X\) were affine then so would be its \(n\)-fold loop object \(W(\Z/p)\), since loops are homotopy pullbacks. Yet an affine stack takes the ring square for \(D\) above to a homotopy pullback. Indeed, the constant cosimplicial rings in that square form a homotopy pullback since the reductions are surjections and hence fibrations \cite[v6, D\'efinition~2.1.1 and Th\'eor\`eme~2.1.2]{Toen2006}. Mapping out of a cofibrant cosimplicial algebra preserves this pullback. For discrete values such as \(A/pA\) we would obtain an ordinary pullback, contrary to the pair \((0,p)\).

For a sufficient condition over a ring \(R\) see Mathew and Mondal \cite[Definition~4.12 and Propositions~4.14, 4.16]{MathewMondal2025}. Suppose every finitely presented \(R\)-module has finite flat dimension. Assume the stack is pointed and connected and its positive homotopy sheaves are flat affine groups \(G\) with \(BG\) affine. Then the stack and each truncation are affine. Indeed for commutative \(G\) their Proposition~4.14 gives affineness of all \(K(G,i)\). Their proof compares the loop space of the affinization with the preceding delooping using Lemma~3.22, then descends along the base point, an fpqc epimorphism there. In the Postnikov tower pull back each step by the point of the previous stage. This gives \(K(G,i)\), and relative descent over that stage \cite[Proposition~4.3]{MathewMondal2025} gives affineness by induction. Convergence and closure under limits give the assertion for the stack. This argument allows the fundamental group to act on the higher groups.

\emph{How the unipotent groups arise over a field.}
We give details of the two lifts in To\"en's construction \cite[v6, pp.~59--64]{Toen2006}. They explain why the argument with polynomial generators above and the argument with homotopy sheaves use the same ring of operations. Start with \(F=\R\Spec A\) for an augmented cosimplicial \(k\)-algebra with \(H^0(A)=k\). Write \(B=\operatorname{End}(\mathbb G_{\mathrm a})\) for the ring of additive polynomials. Thus \(B=k\) in characteristic zero and \(B=k[\varphi]\), \(\varphi a=a^p\varphi\), in characteristic \(p>0\). Write
\[
  H(M)(S)=\Hom_B(M,S),\qquad h^i(T)=\widetilde H^i(T,\mathbb G_{\mathrm a})
\]
for a left module \(M\), a \(k\)-algebra \(S\) acted on by these polynomials and a pointed stack \(T\). The tilde means the kernel of restriction to the point. In positive degrees this is ordinary additive cohomology. For the other coefficients below we keep reduced cohomology so that maps and homotopies preserve the point.

We need two facts from the duality of Demazure and Gabriel (IV, \S3, Corollary~6.7, as cited in \cite[p.~60]{Toen2006} and \cite[Theorem~1.1]{Poguntke2017}). Here are direct verifications for these \(H(M)\). In positive characteristic the coordinate algebra is the symmetric algebra on primitive generators \(M\) with relations \(x^p=\varphi x\). Compare \cite[Definition~3.10, proof of Theorem~3.13 and Lemma~8.4]{Poguntke2017} and the finite locally free example after Proposition~\ref{prop:vi3-symmetry-and-frobenius}. For a basis of \(M\) over \(k\) the monomials with exponents less than \(p\) are a basis of the algebra. Indeed replacing a \(p\)-th power of a basis element by its linear expression lowers total degree. Two choices for the first reduction give the same result after reducing both original factors, so induction gives a unique remainder. Reduction is linear and annihilates each multiple of each relation, which proves independence. In characteristic zero use the symmetric algebra without relations.

First, the primitive elements are exactly \(M\), hence \(\Hom(H(M),\mathbb G_{\mathrm a})=M\). For any basis monomial of degree at least two, splitting off one variable in the coproduct gives a mixed term with nonzero coefficient which no other monomial contributes. Second, an inclusion \(P\subset Q\) gives a faithfully flat projection \(H(Q)\to H(P)\) with kernel \(H(Q/P)\). Extend a basis of \(P\) to one of \(Q\). The monomials in the new variables with the indicated bounds form a free basis over the old algebra by the same calculation. Thus \(H\) is exact contravariantly. Its values are closed subgroups of products of the additive group, hence unipotent. Indeed a finite dimensional representation factors through the image in a finite subproduct, since its matrix entries involve only finitely many variables. Over an algebraic closure take a simple subrepresentation of any nonzero such representation. It is one dimensional since the dual of its finite coefficient coalgebra is a commutative algebra over an algebraically closed field. The corresponding group-like element belongs to the coordinate algebra filtered by the degrees of polynomials restricted from the vector group. The filtration starts with constants and the coproduct takes a polynomial of degree \(d\) to terms of total degree at most \(d\). A group-like element of least degree \(d\) has tensor square of least total degree \(2d\), so \(d=0\). In either characteristic invariants descend because they are a kernel.

Keep the kernel in the proof of To\"en's Lemma~2.4.8. For \(d\ge1\) one gets a natural exact sequence
\[
 0\longrightarrow\Ext^1_B(M,h^{d-1}(T))
 \longrightarrow\widetilde H^d(T,H(M))
 \longrightarrow\Hom_B(M,h^d(T))\longrightarrow0.
\]
The last arrow applies each additive character to the coefficient group. Take a free resolution of \(M\) of length at most one. For clarity, left division here subtracts a multiple \(a\varphi^r g\) of the divisor \(g\) with matching leading term. This uses only division by a nonzero scalar in \(k\). Each left ideal is therefore principal. For a submodule of an arbitrary free module well order a basis and filter by its initial segments. The successive quotients embed in \(B\), so they are free, and choosing lifts of their bases gives a basis of the submodule. No perfection of the field enters.

Applying \(H\) to the resolution gives a resolution by products of \(\mathbb G_{\mathrm a}\). These products are acyclic on affines. For a faithfully flat cover the augmented complexes of sections are products of exact Amitsur complexes. This gives acyclicity by the affine basis criterion as for \(\mathbb G_{\mathrm a}\). Thus the corresponding Eilenberg--Mac~Lane objects are products already on sections, so cohomology on \(T\) commutes with these products. The long exact sequence now gives the asserted kernel and quotient. Reduction at the point preserves exactness by the natural splitting.

\emph{The restriction to a fiber.}
At both steps we use the following part of the transgression sequence. For a pointed connected base \(Y\) and a principal \(K(U,m)\)-fibration \(E\to Y\) of class \(b\in H^{m+1}(Y,U)\), with \(U\) abelian and \(m\ge1\), it reads
\[
 0\longrightarrow h^m(Y)\longrightarrow h^m(E)
 \longrightarrow\Hom(U,\mathbb G_{\mathrm a})
 \xrightarrow{\ \chi\mapsto\chi_* b\ } h^{m+1}(Y).
\]
Here is a descent proof including \(m=1\). Locally trivialize the torsor. The space of maps of its fibers into \(K(\mathbb G_{\mathrm a},m)\) is the product of the possible values at the origin and the sheaf of homomorphisms from \(U\) to \(\mathbb G_{\mathrm a}\). Indeed, subtract the value at the origin. Pointed maps between the two Eilenberg--Mac~Lane objects form a discrete object identified by the map of \(m\)-th homotopy sheaves, by iterated looping and delooping \cite[Proposition~7.2.2.12 and Remark~7.2.2.13, applied in slices]{LurieHTT}. For \(m=1\) these are homomorphisms of groups. Changing the origin by \(t\) keeps the character \(\chi\) and translates the first coordinate by \(K(\chi,m)(t)\). A character over \(Y\) is constant along \(Y\) since \(Y\) is connected and the character sheaf is discrete.

Thus the maps with character zero descend from the base, including their homotopies. With a prescribed character the possible first coordinates form the torsor obtained by change of group along \(K(\chi,m)\), up to inversion according to the choice of transition maps. A section exists precisely when \(\chi_*b=0\). This proves exactness. In degrees below \(m\) pullback is an isomorphism by the same argument using the connectivity of \(K(U,m)\).

\emph{Making the two choices.}
Suppose \(F\to Y=F_{n,q}\) has been constructed, beginning with \(F_{0,0}=*\), and put \(m=n+1\). We have an injection
\[
  P=h^m(Y)\hookrightarrow Q=h^m(F),\qquad C=Q/P.
\]
Choose a class \(u\) on \(Y\) in degree \(m\) with coefficients \(H(P)\) lifting \(1_P\), and a class \(v\) on \(F\) with coefficients \(H(Q)\) lifting \(1_Q\). Their images on \(F\) with coefficients \(H(P)\) both represent \(P\hookrightarrow Q\). The difference belongs to \(\Ext^1_B(P,h^{m-1}(F))\). It comes from \(\Ext^1_B(Q,h^{m-1}(F))\), since \(\Ext^2_B(C,-)=0\). Adjust \(v\) by this preimage and choose the resulting pointed homotopy. We obtain a lift
\[
  F\longrightarrow \widetilde Y
   =Y\times^h_{K(H(P),m)}K(H(Q),m).
\]
This is the fiber construction with the extension class on p.~62 of \cite{Toen2006}. The base change gives a principal \(K(H(C),m)\)-fibration over \(Y\).

In fact \(h^m(\widetilde Y)\to Q\) is an isomorphism. The projection to \(K(H(Q),m)\) gives a map \(Q\to h^m(\widetilde Y)\) by evaluation on characters. It is a section by our choice of \(v\). Restriction to the fiber sends these classes by the quotient \(Q\to C\). Hence for any class on \(\widetilde Y\) we can subtract one from \(Q\) with the same restriction. The difference comes from \(P\) by the transgression sequence, and the classes from \(P\) are already among those from \(Q\) by the pullback square.

Now put \(J=\ker(h^{m+1}(\widetilde Y)\to h^{m+1}(F))\). Lift its inclusion to a class on \(\widetilde Y\) in degree \(m+1\) with coefficients \(H(J)\). Its pullback to \(F\) lies in \(\Ext^1_B(J,h^m(F))\). By the isomorphism just proved it comes from the same Ext group with \(h^m(\widetilde Y)\) in the second variable. Subtract this correction. The resulting pointed class \(b\) admits a pointed nullhomotopy on \(F\), giving the required map from \(F\) into the fiber \(Y'=F_{n,q+1}\) of \(b\).

Here the transgression for \(Y'\to\widetilde Y\) is exactly the inclusion \(J\hookrightarrow h^{m+1}(\widetilde Y)\), since it applies the characters to \(b\). Thus \(h^m(\widetilde Y)\to h^m(Y')\) is also surjective, in addition to the injectivity in \cite[Lemme~2.4.9]{Toen2006}. This supplies the injection into \(Q\) needed at the next step on p.~63. The pullback of \(J\) to \(Y'\) is zero since \(b\) becomes trivial there. Both corrections leave the prescribed maps on characters unchanged.

\emph{Passing to the limit.}
The two steps preserve affineness since \(K(H(M),j)\) is a fiber of a map between products of \(K(\mathbb G_{\mathrm a},j)\) by the free resolution. Starting with an \(n\)-truncated \(F_n=F_{n,0}\), each step gives a pointed connected \(m\)-truncated object with the same truncation through \(n\). On \(\pi_m\) it gives an epimorphism with kernel \(H(C)\) or \(H(J)\). The groups remain affine and unipotent. Indeed such an extension is affine by descent along a trivialization of the torsor over the quotient. In any nonzero finite dimensional representation the invariants of the kernel are nonzero and the quotient has a nonzero invariant there. In the case \(m=1\) this argument requires no commutativity of the extension.

Set \(F_{n+1}=\operatorname{holim}_q F_{n,q}\). The Milnor sequence for replete topoi \cite[v2, Example~1.5, Proposition~3.22 and Remark~3.23]{MondalReineckePostnikov} gives the same truncation through \(n\) and the inverse limit of the groups in degree \(m\). Indeed the first derived limits vanish. The transition maps are epimorphisms and one can solve the successive lifting equations locally on one fpqc cover by taking the filtered colimit of the successive faithfully flat extensions. This also applies to the pointed orbit description of \(\lim^1\) in degree one. The limit group is affine unipotent since every finite dimensional representation factors through a stage. Its finitely many matrix coefficients and their coaction identities occur together in the filtered colimit of the coordinate algebras.

By the derived spectrum description \cite[Corollaires~2.2.3, 2.2.6 and Lemme~2.4.7]{Toen2006} the additive cohomology of this limit is the filtered colimit of the cohomology groups. Indeed functions take this limit to the homotopy colimit of cosimplicial algebras, and filtered colimits preserve quasi-isomorphisms by exactness. Thus the comparison with \(F\) is an isomorphism through degree \(m\), and is injective in degree \(m+1\) because each kernel element dies at the next step. This proves the induction. In the limit over \(n\) we get an equivalence on functions in all degrees, hence an equivalence of affine stacks. The Milnor sequence now has eventually constant systems in every fixed degree. This gives connectedness and the claimed unipotent homotopy sheaves without an assumption of simple connectivity.

\emph{Are affine spaces enough?}
Return to pp.~543--545 of \emph{Pursuing Stacks}. We can now answer the question about maps as well as objects in the following case. Work over a field \(k\), with all simplicial affine schemes \(X\) for which \(H^0(\mathcal O(X))=k\). Objects and maps are unpointed. In any simplicial degree allow arbitrarily many polynomial variables. For \(f\colon X\to Y\) consider the two tests
\[
 \begin{aligned}
 &H^*(\mathcal O(Y))\longrightarrow H^*(\mathcal O(X)),\\
 &H^*(Y,E)\longrightarrow H^*(X,f^*E)
       \quad\text{for every cartesian quasi-coherent module \(E\) on \(Y\)}.
 \end{aligned}
\]
In each test the indicated maps must be isomorphisms. Here \(E\) gives a module \(E_j\) on each \(Y_j\), with compatible isomorphisms from its pullbacks to the corresponding modules in all degrees, as specified by Grothendieck on p.~543. Use the cohomology of the resulting cosimplicial module of sections.

\emph{For either test the inclusion of the full subcategory of simplicial affine spaces induces an equivalence of ordinary localized categories. The two localizations agree.} In fact the same holds for any intermediate full subcategory with the same \(H^0\) condition. In particular one can allow finite disjoint unions of affine spaces in each degree and impose the condition of p.~544 that the simplicial set of components be aspherical. This last assertion still requires \(H^0=k\). For example a constant affine line has one component and \(H^0=k[t]\). Conversely two constant points, which obstruct an unrestricted comparison by Proposition~\ref{prop:vi4-sch-replacement}\textup{(b)}, are excluded by the asphericity condition itself. The functor \(H^0\) inverts every tested arrow, so the obstruction applies even to isomorphisms in the localization.

Here is a proof using the presentations of the preceding argument of To\"en \cite[v6, pp.~59--64]{Toen2006}. It also explains why removing the condition on \(H^1\) from the comparison can cost us variables in simplicial degree zero. Compare Olsson's construction by adjoining and killing classes in commutative differential graded algebras in characteristic zero \cite[\S7, Proposition~7.2 and Lemma~7.3]{OlssonBar2016}, and Monier's cosimplicial construction for augmented algebras over a torsion-free principal ring \cite[Appendix~B, Proposition~B.8 and Remark~B.9]{Monier2022}. In the latter the group of additive endomorphisms is \(k\). In positive characteristic a relation can involve several powers of Frobenius.

\emph{Presenting the fiber.}
Use \(B=\operatorname{End}(\mathbb G_{\mathrm a})\) as above. Write a free presentation of a left \(B\)-module \(M\) and its dual as
\[
 0\longrightarrow B^{(J)}\xrightarrow{a}B^{(I)}
     \longrightarrow M\longrightarrow0,\qquad
 0\longrightarrow U\longrightarrow V\xrightarrow{P} W\longrightarrow0,
\]
where \(U=H(M)\), \(V=\mathbb G_{\mathrm a}^I\), \(W=\mathbb G_{\mathrm a}^J\). Each coordinate of \(P\) is the finite sum of additive polynomials specified by the corresponding column of \(a\). As proved above, \(P\) is faithfully flat. Write \(C^r(V)\) for the simplicial group of normalized \(V\)-valued \(r\)-cochains on the variable simplex, and \(Z^r(V)\) for its cocycles. Thus \(C^r(V)\) is represented in the notation of Proposition~\ref{prop:vi4-sch-replacement} by \(D(I,r+1)\) on the algebra side, and \(Z^r(V)=K(V,r)\) by \(S(I,r)\). Evaluation on the identity simplex gives these descriptions by the normalized cochain interpretation of the generators.

For \(n\ge1\) consider the simplicial group of pairs
\[
  T=\{(x,y)\in Z^n(V)\times C^{n-1}(W)\mid dy=P(x)\}.
\]
It has polynomial coordinates degree by degree. Indeed on a simplex every positive degree cocycle has a primitive, given by coning from the first vertex. The same choice splits off the free cocycle coordinates, without any requirement of compatibility between these choices. Its cohomology of functions satisfies
\[
 H^0(T)=k,\qquad H^i(T)=0\quad(0<i<n),\qquad H^n(T)=M .
\]
In these formulas \(H^i\) denotes cohomology with coefficients in the structure sheaf. The classes in degree \(n\) are the coordinates of \(x\) and their additive combinations modulo the indicated relations.

Indeed, use the map
\[
 K(U,n)\times C^{n-1}(V)\longrightarrow T,\qquad
            (z,u)\longmapsto(z+du,P(u)).
\]
It is the pullback of \(C^{n-1}(V)\to C^{n-1}(W)\) along \(y\), hence faithfully flat in each degree. Its kernel is \(C^{n-1}(U)\) via \(v\mapsto(-dv,v)\). For every abelian group scheme \(G\), \(C^r(G)\) contracts simplicially to zero. Given a simplex of \(\Delta^1\), keep the cochain value on a face if the first vertex of that face maps to \(1\), and set it to zero otherwise. Degenerate faces already have value zero. This commutes with pullback and gives the homotopy.

The \v{C}ech nerve of the displayed cover in degree \(s\) is its source times \(s\) copies of the kernel, using successive differences. Its double complex of functions computes \(H^*(T)\), since in each simplicial degree the augmented Amitsur complex is exact by faithfully flat descent (after the faithfully flat extension the cover has a section). Taking cohomology first in the original direction gives just \(H^*(K(U,n))\) in each \v{C}ech degree. Projection to \(K(U,n)\) induces the identification by the contractions. The maps are identities on these groups, as one sees by setting all cochain variables to zero. The first quadrant spectral sequence thus gives the asserted comparison. In degrees below \(n\) the simplices of \(K(U,n)\) are points. In degree \(n\) a normalized function is a cocycle precisely when it takes alternating sums of faces with sum zero to alternating sums with sum zero. Indeed an \((n+1)\)-simplex is such a tuple of face values. Using only three consecutive faces gives additivity, and conversely additivity suffices. There are no nonzero boundaries in degree \(n\). This gives \(\Hom(U,\mathbb G_{\mathrm a})=M\), with the stated generators by restriction along \(u=0\).

\emph{Two attachments in each degree.}
We need the following calculation for any simplicial affine torsor \(E\to Y\) under \(T\) as above, faithfully flat in each degree, with \(H^0(Y)=k\). Pullback is an isomorphism below \(n\), and there is an exact sequence
\[
 0\longrightarrow H^n(Y)\longrightarrow H^n(E)
   \longrightarrow M\longrightarrow H^{n+1}(Y)
   \longrightarrow H^{n+1}(E).
\]
To see this use the same double complex on \(E\times T^s\). Normalize in the \v{C}ech direction. The codegeneracies insert a zero difference, so after taking vertical cohomology the column \(s\) is
\[
                H^*(E)\otimes\widetilde H^*(T)^{\otimes s}.
\]
Here the tilde removes the constants. Normalization is a direct summand, and the formula follows by Eilenberg--Zilber and K\"unneth over \(k\). Thus the subcomplex of positive columns has no cohomology below total degree \(n+1\). Projection onto column zero first gives \(H^0(E)=k\). In total degree \(n+1\) the positive columns give just \(H^n(T)\), in column one, with no possible incoming or outgoing differential there. The exact sequence follows by projecting onto column zero. Its middle arrow out of \(H^n(E)\) takes the difference of the two pullbacks. In particular, if a cochain \(t_i\) on \(E\) changes by \(x_i\) and \(dt_i\) comes from a cocycle \(z_i\) on \(Y\), the class of \(x_i\) maps to \([z_i]\) up to the common sign convention. Indeed the total differential of \(t_i\) has just these two components.

Given a cosimplicial algebra \(A\) with \(H^0(A)=k\), start with \(C=k\to A\). Assume \(C\to A\) is an isomorphism on cohomology below \(n\) and injective in degree \(n\), beginning with \(n=1\). First apply the presentation to
\[
                 M=H^n(A)/H^n(C).
\]
Adjoin closed generators \(t_i\) of degree \(n\) going to chosen representatives of lifts of the generators in \(A\). For each relation choose a cocycle \(b_j\) in \(C\) representing the class of \(P_j(t)\) in \(A\). Adjoin generators \(v_j\) of degree \(n-1\) with
\[
                    dv_j=P_j(t)-b_j.
\]
Choose primitives in \(A\) to extend the map. Adjoining a cochain with given differential means pushing out \(S(r)\to D(r)\) for the degree \(r\) of that differential, as in the proposition. Additive polynomials commute with the alternating differential and preserve normalized cochains. Hence the differences between two choices of \((t,v)\) form precisely \(T\), and these equations give a torsor over \(\Spec C\), split in each simplicial degree by the cone construction. In the exact sequence the classes of \(t_i\) and their additive combinations cover \(M\). The new algebra therefore has the required cohomology through degree \(n\). Explicitly, the maps from \(H^n(C)\) and on the quotients by \(H^n(C)\) are both isomorphisms.

Write \(C\) now for this algebra. The second attachment uses a presentation of
\[
                  M=\ker(H^{n+1}(C)\longrightarrow H^{n+1}(A)).
\]
Represent its generators by \(z_i\) and adjoin \(dt_i=z_i\), choosing images in \(A\). Choose \(u_j\) in degree \(n\) of \(C\) with \(du_j=P_j(z)\). Now \(P_j(t)-u_j\) is closed. Its image in \(A\) can be made exact by adding a cocycle to \(u_j\), since \(H^n(C)\to H^n(A)\) is onto. Only after this choice do we adjoin
\[
                      dv_j=P_j(t)-u_j
\]
and send \(v_j\) to a primitive in \(A\). Again we have a degreewise split torsor with difference group \(T\). This time the map from \(M\) to \(H^{n+1}(C)\) in the exact sequence is, up to sign, the inclusion, by the calculation with \(dt_i\). We have preserved cohomology through degree \(n\) and killed the entire kernel then present.

Repeat the second attachment countably often and take the union. Every class in the kernel at the union occurs at a finite stage and dies at the next, since filtered colimits are exact. This gives the induction hypothesis for \(n+1\). Taking the union over \(n\) gives a quasi-isomorphism \(q_A\colon Q_A\to A\). Each inclusion is a polynomial extension degreewise. The generators used are \(k\to S(n)\), \(S(n+1)\to D(n+1)\) and \(S(n)\to D(n)\) for \(n\ge1\). Thus \(Q_A\) is cofibrant by \cite[v6, proof of Th\'eor\`eme~2.1.2]{Toen2006}. If \(H^1(A)=0\), both attachments at \(n=1\) can be empty, giving \(Q_A^0=k\) as in part~\textup{(c)}. In general evaluation at the origin of the degree-zero polynomial ring supplies an augmentation of \(Q_A\).

\emph{Why coefficients on the target suffice here.}
Let \(Z=\Spec Q_A\) degree by degree. Because \(Q_A\) is cofibrant, \(Z\) represents the derived spectrum. Indeed on a \(k\)-algebra \(D\) its simplicial set is the simplicial mapping space from \(Q_A\) to the constant algebra \(D\), which is fibrant \cite[v6, \S\S2.1--2.2]{Toen2006}. The field criterion just proved gives fpqc connectedness and a unipotent affine fundamental group \(G\) at the chosen point.

For clarity, let \(E\) be any cartesian quasi-coherent module on \(Z\) and \(L\) its fiber at that point. Over an affine test scheme an edge gives transport between the two fibers by the two pullback isomorphisms. A degenerate edge acts by the identity and the three edges of a triangle give the composition law. Thus transport factors through the fundamental groupoid on sections and then through its fpqc stackification, since modules and isomorphisms descend. At the point this gives an action of \(G\) on \(L\). The converse description needed here is concrete. Every vertex is locally joined to the point by a path by connectedness. A \(G\)-invariant subspace of \(L\) therefore transports to a submodule at the vertex, independent of the path, since two paths differ by a loop. These submodules descend and are compatible with all edges, hence with the pullbacks to each simplex. A trivial action gives a constant system in this way. In particular this argument uses ordinary cartesian modules, with no choice of higher homotopies in their transition maps.

The action is a comodule structure. Apply the universal element of \(G\) to each vector to obtain an element of \(L\otimes_k\mathcal O(G)\). Each vector lies in a finite dimensional subcomodule. Indeed expand its coaction in linearly independent functions. The coefficient vectors span such a subcomodule by coassociativity and contain the original vector in their span by the counit. Unipotence gives a fixed vector in every nonzero finite dimensional representation, and induction gives a filtration with trivial quotients. Thus \(E\) is a filtered union of systems with finite filtrations by constants. These filtrations are locally split as sequences of modules in each degree, by transport. Pullback along any \(f\colon X\to Z\) preserves the exact sequences. For constants the cohomology comparison is the test on functions tensored with a vector space. The long exact sequences and then exactness of filtered colimits on affines give the comparison for all \(E\). In particular \(\Spec A\to Z\) passes the second test, even when \(A\) has no given augmentation.

\emph{The arrows in the localization.}
Work on the algebra side. By To\"en's simplicial model structure and \cite[Corollary~1.2.6 and Theorem~1.2.10]{Hovey1999}, maps in the ambient homotopy category from \(Q_A\) to any \(D\) are represented by actual maps modulo homotopy on the cylinder \(Q_A\odot\Delta^1\). Here \(\odot\) is the tensor left adjoint to the simplicial power in \cite[v6, \S2.1]{Toen2006}. Every algebra is fibrant.

The cylinder belongs to the polynomial subcategory. To check this evaluate in degree \(m\) and put \(K=\Delta^m\times\Delta^1\). Denote its normalized chains over \(k\) by \(C_*(K)\). On the cell \(S(r)\to D(r)\), \(r\ge1\), tensoring with the interval and evaluating gives the symmetric algebra map on
\[
 C_r(K)/\partial C_{r+1}(K)\xrightarrow{\ \partial\ } C_{r-1}(K).
\]
Indeed maps from the two algebras to a \(k\)-algebra \(D\) are normalized cocycles of degree \(r\) and cochains of degree \(r-1\) on \(K\) with values in \(D\). This follows by adjunction since the right adjoint of evaluation in degree \(m\) sends \(D\) to the algebra of functions on \(\Delta^m\) with values in \(D\), and its interval power uses \(K\). The displayed map is injective by contractibility. Thus the cell still gives a polynomial extension. The unit cells give polynomial algebras as well. Tensor and evaluation preserve pushouts and unions, proving the assertion. The cylinder projects by a quasi-isomorphism to \(Q_A\), so has \(H^0=k\). Both endpoint inclusions have the same retraction. On schemes both go \emph{to} \(Z\), hence pass even the second test. Inverting them makes them equal. Consequently homotopic maps out of \(Q_A\) agree already in each proposed localization whenever the target belongs to that category.

Now choose one \(q_A\) for each object. An arrow \(f\colon A\to D\) in the full subcategory \(H^0=k\) of the ambient homotopy category gives an actual map
\[
                       Q_A\longrightarrow Q_D
       \qquad\text{representing}\qquad q_D^{-1}f q_A .
\]
Its class in the polynomial localization is well defined by the cylinder calculation. Composition is represented by composition, so this gives a functor. In the ambient homotopy category the \(q_A\) give the natural isomorphism back to the identity. In each smaller localization they do so as well. For an actual \(f\) the two maps from \(Q_A\) to \(D\) round the comparison square are homotopic, hence equal there. Naturality extends to the arrows inverted, and the \(q_A\) themselves are inverted. This proves the equivalences.

The target convention matters. Over \(\Q\) the projection \(B(\Z/2)\to *\) passes both tests, by averaging. Its section fails the second one since the sign module has no invariants and restricts to a line at the point. Yet the section becomes an inverse in the localization. Compare \cite[Counterexample~25.40]{TomeVIB} and the test for schematization below. Requiring an equivalence on categories of coefficients would give a different problem. This proof neither imposes bounds on ranks nor treats arbitrary bases, all values of \(H^0\), or the other linearizations of pp.~539--543.

\emph{The restriction on components.}
On pp.~544--545 (\S130) Grothendieck allows sums of bundles in each degree. Even with finite sums the asphericity of the resulting simplicial set of components does not by itself give the comparison for these cohomological equivalences.

Take two constant affine lines and join their origins by a single simplicial edge. Explicitly, in degree \(m\) take the two lines and a point for every nonconstant map \([m]\to[1]\). Keep the lines fixed under all operators. For a point use precomposition, sending a constant composite to the origin of the corresponding line. The components form exactly \(\Delta^1\). On functions one obtains
\[
  \mathbb A^1\ \xleftarrow{\ 0\ }\ *\ \xrightarrow{\ 0\ }\ \mathbb A^1
  \qquad\leadsto\qquad
  H^0=k[x]\times_k k[y]\simeq k[x,y]/(xy).
\]
Indeed the degenerate edges impose no condition and the single other edge equates the values at zero. The two nonzero functions \((x,0)\) and \((0,y)\) have zero product. But \(H^0\) for simplicial affine spaces embeds in a polynomial ring. The obstruction survives localization for both tests. This is a diagram of bundles with arbitrary structure maps, as in the direct sums on p.~544. It asserts nothing about a requirement that horn maps be submersions, or about equivalences defined only on a different linearization.

The allowance of variables in degree zero also has content. In characteristic \(p>0\) take \(X=B\alpha_p\), where \(\alpha_p\) is the kernel of Frobenius on the additive group. The coordinate \(t\) is a nonzero class of \(H^1(X)\), since it is additive and the only vertex is a point. Yet \(t^p=0\). For any polynomial model with one vertex, degree-one boundaries vanish and Frobenius is injective on the degree-one ring, so it is injective on \(H^1\). This contradicts the required isomorphism with its natural Frobenius action. In the presentation above one can see the missing variable. For the relation \(F t=0\) the first attachment reads \(dv=t^p\), with \(v\) in degree zero. The two ends of the edge with coordinate \(t\) are now \(v\) and \(v+t^p\).

\emph{Affinization over the integers.} For a simplicial set \(X\) the stack
\((X\otimes k)^{\mathrm{uni}}=\R\Spec(k^X)\) is the \emph{affinization} of \(X\); precomposing with the unit gives an equivalence of mapping spaces into any affine stack \cite[Corollaire~2.3.3]{Toen2006}. Over \(\Z\) one has the following results.

\begin{theorem}[To\"en]\label{thm:vi4-sch-toen}
Let \(X\) be a simply connected homotopy type with all homotopy groups finitely generated, and let \(\mathbb H=\Spec(\operatorname{Int}(\Z))\). Write \(F_X=(X\otimes\Z)^{\mathrm{uni}}\). In the formulas for homotopy groups take \(i\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\underline\pi_i((X\otimes\Z)^{\mathrm{uni}})\simeq\pi_i(X)\otimes\mathbb H\).
\item \(\pi_i((X\otimes\Z)^{\mathrm{uni}}(\Z))\simeq\pi_i(X)\oplus\prod_p\pi_{i+1}(X)^\wedge_p\), and \(X\) is a retract of the space \((X\otimes\Z)^{\mathrm{uni}}(\Z)\), naturally in~\(X\).
\item On these spaces \(X\mapsto F_X\) induces a split injection on mapping spaces and is injective on equivalence classes of objects.
\end{enumerate}
\end{theorem}
\sourcecredit{\citet[Th\'eor\`eme~4.1, Corollaires~5.1, 5.4 and~5.5]{Toen2020}.}

\emph{The Postnikov sections.} We follow To\"en, giving details of the two limit arguments. Start with \(\Z\to\mathbb H\), given on functions by evaluation at integers. It induces the affinization \(K(\Z,m)\to K(\mathbb H,m)\) for \(m\ge1\) \cite[Proposition~3.1 and Corollary~3.4]{Toen2020}. For the comparison on functions see also Theorem~\ref{thm:vi4-sch-binomial}. Finite products give the free abelian case by K\"unneth.

For a cyclic summand \(\Z/d\) take the fiber of multiplication by \(d>0\) on \(K(\Z,m+1)\), with \(m>1\). The Eilenberg--Moore comparison \cite[Theorem~A.1]{Toen2020} turns the pullback into a derived pushout of cosimplicial rings of cochains. The base is simply connected and the fiber \(K(\Z/d,m)\) has finite type. Taking spectra gives the fiber of \(d\) on \(K(\mathbb H,m+1)\). Here \(d\) acts injectively on \(\mathbb H\). Indeed \(\mathbb H(R)\) under addition is the additive group of a binomial ring, the value at \(R\) of the right adjoint to the inclusion of binomial rings \cite[Proposition~2.1 and Theorem~9.1(3)]{Elliott2006}. Thus the fiber is \(K(\mathbb H/d\mathbb H,m)\), with the quotient taken in sheaves.

This proves the calculation for \(K(M,m)\) with \(M\) finitely generated abelian. Its natural comparison is induced by \(a\mapsto a\otimes1\) on \(M\), independently of the decomposition. Apply the same pullback argument to \(X_n\to X_{n-1}\to K(\pi_n X,n+1)\) in the Postnikov tower. Simple connectivity gives principal fibrations, and the homotopy fiber of the base point inclusion in the last space is \(K(\pi_n X,n)\), of finite type. The long exact sequence gives~(a) on finite stages. In degree \(n\) the comparison is natural by using the fiber in \(X_n\) and the projection to \(X_n\) \cite[Lemma~4.2 and Remark~4.3]{Toen2020}.

For clarity, write \(F_n=F_{X_n}\) for the affinization of the \(n\)-th Postnikov section. In each degree cohomology stabilizes, so that \(C^*(X,\Z)\) is the homotopy colimit of the cochains of the \(X_n\), and \(F_X\simeq\operatorname{holim}_n F_n\). In the two limit sequences on p.~12 of \cite{Toen2020} the derived limit belongs on the kernel side. In sheaves one uses
\[
  0\longrightarrow\lim\nolimits_n^1\underline\pi_{i+1} F_n
   \longrightarrow\underline\pi_i F_X
   \longrightarrow\lim\nolimits_n\underline\pi_i F_n
   \longrightarrow0\qquad(i\ge2).
\]
The homotopy limit is the homotopy equalizer of the identity and the transition shift on the product. In degree \(i+1\) the cokernel of their difference gives the left term, and in degree \(i\) the kernel gives the right one. Here is the precise form of the sheafification argument in \cite[Proposition~B.1 and Corollary~B.2]{Toen2020} that we need. For presheaves taking finite disjoint unions of affines to products, fpqc sheafification commutes with countable products. Indeed a section of the associated sheaf lifts on a finite covering family, hence on its disjoint union by the hypothesis. For countably many lifts take the tensor product of the covering algebras. This is faithfully flat, being the filtered union of the finite tensor products with faithfully flat transition maps. The same argument for local equalities proves injectivity. This also proves exactness of countable products of abelian sheaves.

The hypothesis holds for homotopy presheaves of stacks, since sections over a finite disjoint union form a product. This covers both the tower here and the tower of Eilenberg--Mac Lane stacks in \cite[Lemma~3.3]{Toen2020}. For arbitrary presheaves one cannot combine a finite covering family into a single cover in this argument. For instance, take countably many copies of the constant presheaf \(\Z/p\) on affines over \(\F_p\). On \(\Spec(\prod_{j\ge1}\F_p)\), the idempotents of the individual factors give a tuple of locally constant functions. On the coordinate points its values are the infinitely many unit vectors. A section of the sheafification of the product presheaf has only finitely many values, by the finite covering condition. Likewise \(\lim_j\underline{\Z/p^j}\) differs from the constant sheaf of the abstract group \(\Z_p\). Assign \(j\) to the \(j\)-th coordinate point and reduce modulo each \(p^r\). Each finite partition by residues extends by idempotents, giving compatible sections with no finite list of values in \(\Z_p\). In particular for \(X=K(\Z,2)\) the second homotopy sheaf in characteristic \(p\) in \cite[Corollary~B.3]{Toen2020} must be read as the inverse limit of the finite constants in Corollary~2.3 there.

Returning to the Postnikov tower, the system in degree \(i+1\) is constant from \(n=i+1\) on. The difference map on products is therefore surjective, by recursion on the constant part followed by backward substitution. Thus \(\lim^1\) vanishes and the comparison in degree \(i\) holds from \(n=i\) on. In degree one the same exact sequence of homotopy groups gives zero, since the finite stages have trivial fundamental sheaf and the system in degree two also stabilizes.

\emph{Where the loops enter.} Write \(W_p=W(\overline{\F}_p)\) for the \(p\)-typical Witt ring here, and \(X_p\) for the \(p\)-completion of \(X\). We explain the calculation at \(W_p\) in \cite[Corollary~4.6]{Toen2020} using only finite constant sheaves and their limits.

On affines over \(W_p/p^n\) the sequence
\[
  0\longrightarrow\underline{\Z/p}\longrightarrow\mathcal O/p
    \xrightarrow{x\mapsto x^p-x}\mathcal O/p\longrightarrow0
\]
is exact. The kernel describes decompositions into open and closed pieces, since idempotents lift uniquely modulo a nilpotent ideal. For surjectivity adjoin a root of the monic polynomial formed with any lift of the desired value. The module \(\mathcal O/p\) is quasi-coherent, hence acyclic on affines. On the base the difference map is surjective since its residue field is algebraically closed. Thus \(\underline{\Z/p}\), and by extensions each \(\underline{\Z/p^j}\), has no higher cohomology on this base.

Here \(\mathbb H=\lim_j\underline{\Z/p^j}\) by \cite[Corollary~2.3]{Toen2020}. The transition maps are surjective on sections over every affine, by lifting the finitely many values. The difference calculation above therefore gives the ordinary limit also in the derived category, and again after taking derived sections on the base. For a finitely generated abelian group \(M\), the sheaf \(M\otimes\mathbb H\) likewise has only degree-zero cohomology there, equal to \(M\otimes\Z_p\). Use a finite free resolution and torsion-freeness of \(\mathbb H\) and \(\Z_p\).

Applying this to the Postnikov fibrations, then passing to the limit in the tower and over \(n\), shows that the unit \(X\to F_X(W_p)\) induces \(M\to M\otimes\Z_p\) on each \(M=\pi_iX\). Indeed \(W_p=\lim_n W_p/p^n\) is a homotopy limit of cosimplicial rings by surjectivity, and the reductions already induce isomorphisms in each degree. By \cite[VI, 5.1--5.4, pp.~183--184]{BousfieldKan1972} these are the groups and maps for \(p\)-completion. To see the identification on spaces, the target is local for mod~\(p\) homology equivalences. Each \(K(M\otimes\Z_p,i)\) is a limit of spaces \(K(M/p^jM,i)\), which are local by successive extensions from \(\Z/p\). The Postnikov fibrations give locality of the target. Thus the unit factors through \(X_p\), and the factor induces isomorphisms on homotopy groups by density, since additive maps preserve the subgroups of \(p^j\)-multiples. This works equivariantly with trivial action on \(X_p\). Indeed the unit is Frobenius equivariant from \(X\) with trivial action, and precomposition with completion is an equivalence on mapping spaces into a local space.

Put \(W=\prod_p W_p\), \(\widehat\Z=\prod_p\Z_p\), \(A=\widehat\Z\otimes\Q\) and \(\bar A=W\otimes\Q\). Let \(G=\Z\) act by the Witt Frobenius \(\mathrm{Fr}\) on \(W\). The map \(1-\mathrm{Fr}\) is surjective on each \(W_p\). Solve first in the residue field and correct successively by multiples of \(p^j\), using \(\mathrm{Fr}(p)=p\). Its kernel is \(\Z_p\), by the same reductions. Taking products and then rationalizing gives
\[
  W^{hG}\simeq\widehat\Z,\qquad \bar A^{hG}\simeq A
\]
in cosimplicial rings. Indeed the underlying homotopy equalizer has kernel in degree zero and cokernel in degree one. Derived maps from \(\Z^X\) preserve these limits. Hence with \(P=\prod_p X_p\) and \(LP=\operatorname{Map}(S^1,P)\),
\[
 F_X(\widehat\Z)\simeq F_X(W)^{hG}\simeq LP,\qquad
 F_X(A)\simeq F_X(\bar A)^{hG}.
\]
Restriction along \(\widehat\Z\to W\) evaluates the loop at the base point of \(BG=S^1\). Reduction to \(\overline{\F}_p\) gives the same calculation at each prime for \(\F_p\).

\emph{Why evaluation suffices.} We give the homotopy involved in the factorization on pp.~15--16 of \cite{Toen2020}. Compare Mandell's use of the circle and the Yoneda lemma for \(E_\infty\)-algebras \cite[Theorem~6.1 and its proof, pp.~240--243]{Mandell2006}. Here we work throughout with cosimplicial rings.

The equivariant map from \(P\) with trivial action to \(F_X(\bar A)\) corresponds by adjunction to a map \(b\colon P\to F_X(A)\). It is therefore the composite of \(b\) with the map induced by \(A\to\bar A\), in spaces with \(G\)-action. On homotopy fixed points we get
\[
 LP\xrightarrow{Lb} L F_X(A)\longrightarrow F_X(A).
\]
The second arrow comes from the map \(A^{S^1}\to\bar A^{hG}\simeq A\) induced on homotopy fixed points by \(A\to\bar A\) with trivial action on \(A\). We may form both limits in cosimplicial \(A\)-algebras, using the same homotopy equalizers, so this map is under the constants \(A\). In that category the derived space of maps \(A^{S^1}\to A\) is connected. Indeed it is the value at \(A\) of the affinization of the circle over \(A\). Using the finite simplicial circle and \cite[v6, Corollaries~2.3.3 and~2.3.5]{Toen2006}, we may base change \(K(\mathbb H,1)\) from \(\Z\) to \(A\). Since \(A\) contains \(\Q\), this gives \(K(\mathbb G_{\mathrm a},1)\), with value \(K(A,1)\) on the affine base. Choose a path to base point evaluation once in this mapping space. Applying derived maps from \(\Z^X\) gives a homotopy natural in \(X\), relative to constant loops. Thus the arrow from \(LP\) is homotopic to evaluation followed by \(b\). No identification of the retraction with Mandell's is needed.

\emph{The two retractions.} The arithmetic square for \(\Z\) is a homotopy pullback of cosimplicial rings. In fact
\[
 0\longrightarrow\Z\longrightarrow\Q\oplus\widehat\Z
     \xrightarrow{(s,t)\mapsto s-t} A\longrightarrow0
\]
is exact, since a numerator modulo a common denominator can be represented by an integer. Consequently
\[
 F_X(\Z)\simeq F_X(\Q)\mathop{\times}^{h}_{F_X(A)} LP
 \longrightarrow D_X=F_X(\Q)\mathop{\times}^{h}_{F_X(A)} P
\]
is the pullback of evaluation, where \(P\) maps to \(F_X(A)\) by \(b\).

The composite \(X\to F_X(\Z)\to D_X\) is an equivalence. Indeed for any \(\Q\)-algebra \(R\), part~(a) and affine acyclicity of the additive group give \(\pi_i F_X(R)=M\otimes R\) for \(M=\pi_iX\). On homotopy groups \(b\) is the map
\[
 M\otimes\widehat\Z=\prod_p(M\otimes\Z_p)\longrightarrow M\otimes A
\]
induced by inclusion. To check this, extend to \(\bar A\) and project to each \(W_p[1/p]\). These maps together detect equality since \(M\) is finitely generated. By adjunction the composite comes from \(W_p\to W_p[1/p]\). On a free summand use the natural map from homotopy groups of sections to sections of the homotopy sheaf. It identifies the source summand with \(\mathbb H(W_p)=\Z_p\) by the reductions above. Evaluation on the polynomial \(x\in\operatorname{Int}(\Z)\) agrees modulo \(p^n\) with the usual inclusion, since this additive map agrees on integers and kills \(p^n\Z_p\) after reduction. Torsion maps to zero. Now tensor the exact sequence with \(M\), using flatness of \(A\). The pullback sequence gives precisely \(M\) via the unit, with \(D_X\) connected.

This gives the natural retraction \(r_X\) of the unit \(u_X\) in~(b). The fiber is \(\Omega P\), and the section splits the homotopy sequence, giving the asserted summands also in degree one since \(\pi_1X=0\). For~(c) send \(f\colon F_X\to F_Y\) to \(r_Y f(\Z)u_X\). Naturality gives a retraction on mapping spaces. If \(f\) is an equivalence, the resulting map \(X\to Y\) induces equivalences on all \(p\)-completions. Indeed the composite of \(r_Y\) with completion at \(p\) is restriction to \(W_p\), so the completed map is \(f(W_p)\). This detects isomorphisms on finitely generated homotopy groups, proving the assertion on objects by Whitehead's theorem. Neither retraction is the splitting of the derived counit asked for in Section~\ref{sec:vi4-sch-four}.

For the module question on scan~96 compare \hyperref[vi4-lie-two]{the truncated units over \(\F_2\)} with what happens under integral affinization. The sheaves in~(a) are modules over \(\mathbb H\), whose multiplication comes from multiplication of the variables in integer-valued polynomials. For \(X=K(\Z,2)\) the second homotopy sheaf is \(\mathbb H\) itself. Its value on \(\F_p\) is the additive group of \(\Z_p\) \cite[Corollary~2.3]{Toen2020}. This group is not killed by \(p\), so no \(\mathcal O\)-module structure is possible in general.

Nor is the functor in~(c) full. For \(Y=K(\Z,3)\), \(F_Y(\Z)\) is simply connected with \(\pi_2=\widehat\Z\), also given by \(H^1_{\mathrm{fpqc}}(\Spec(\Z),\mathbb H)\) \cite[Corollary~5.2]{Toen2020}. Yet \(\underline\pi_2 F_Y\) vanishes by~(a). Thus homotopy groups need not commute with taking sections, as proposed in~(5) on scan~96. By adjunction, maps \(F_{S^2}\to F_Y\) up to homotopy consequently form \(\widehat\Z\), while \(S^2\to Y\) has only the constant class.

The binomial model in Section~\ref{sec:vi4-sch-binomial} uses the same degreewise functions \(\Z^X\). The difference is where the derived maps are computed. A cofibrant resolution in cosimplicial binomial rings need not remain cofibrant among ordinary cosimplicial rings. In the first category derived evaluation at \(\Z\) recovers \(X\) and therefore gives full faithfulness on these spaces by adjunction. In the second it yields \(F_X(\Z)\) \cite[Theorem~5.4, Notation~8.4 and Remark~8.5]{Horel2024}.

One can compare the same two functors over the prime field of scan~61. Although \(\F_p\) has no binomial operations, Horel extends \(X^{\mathrm{bin}}\) to ordinary rings by left Kan extension along the inclusion of binomial rings. Since the inclusion has a right adjoint \(\operatorname{Bin}_U\), this amounts to evaluating at \(\operatorname{Bin}_U(A)\) for an ordinary ring \(A\). Indeed the counit is terminal among maps from binomial rings to \(A\). At \(A=\F_p\) the adjoint gives \(\Z_p\) \cite[Theorem~9.1(3) and Proposition~9.3]{Elliott2006}. Its elements are the ring maps \(\operatorname{Int}(\Z)\to\F_p\), since \(\operatorname{Int}(\Z)\) is free binomial on one generator \cite[Proposition~2.1]{Elliott2006}. To see the ring law in the digit calculation following Proposition~\ref{prop:vi4-sch-class-two}, substitute \(x+y\) and \(xy\) in each \(\binom X{p^r}\). Each resulting polynomial has degree at most \(p^r\) in each variable and expands integrally in products of binomial coefficients. Modulo \(p\), these need only the digits through \(r\), by the same coefficient calculation with \((1+T)^x\). Nonnegative integers realize all such digit lists, so both operations agree with those of \(\Z_p\) at every truncation.

Take \(Y=K(\Z,3)\) again. The extended binomial functor gives \(Y^\wedge_p=K(\Z_p,3)\) by \cite[Propositions~8.3 and~8.6]{Horel2024}. Ordinary affinization gives
\[
  F_Y(\F_p)\simeq F_Y(\Z_p)\simeq
  \operatorname{Map}(S^1,K(\Z_p,3))\simeq K(\Z_p,3)\times K(\Z_p,2).
\]
Here one takes the Witt ring of \(\F_p\) as in \cite[Corollary~4.6 and \S5, pp.~13--14]{Toen2020}, and the last splitting subtracts the constant value of a loop. The second homotopy group is therefore zero in the binomial calculation and \(\Z_p\) in the ordinary one. Since \(F_Y\simeq K(\mathbb H,3)\) by \cite[Lemma~4.2]{Toen2020}, the extra group is \(H^1_{\mathrm{fpqc}}(\Spec\F_p,\mathbb H)\). This example lies outside the vanishing hypothesis (6) on scan~97. It leaves intact the proposed implication from (6) to (5).

\subsection*{The linearization of simplicial sheaves}

A simplicial bundle over~\(k\) is also a simplicial sheaf on the category of \(k\)-schemes, and on scan~95 Grothendieck takes over the notion of weak equivalence from the first chapter of Illusie's book \cite{Illusie1971}. Before we come to the bundles we consider arbitrary simplicial sheaves and their free modules. Let \(T\) be a Grothendieck topos, and let \(n\ge0\). A morphism \(f\colon X_*\to Y_*\) of simplicial objects of \(T\) is called an \emph{\(n\)-quasi-isomorphism} if \(\pi_0(X_*)\to\pi_0(Y_*)\) is an epimorphism and if, for all base points \(x\) of \(X_*\) over objects of~\(T\), the map of homotopy sheaves \(\pi_i(X_*,x)\to\pi_i(Y_*,f(x))\) is bijective for \(i<n\) and an epimorphism for \(i=n\). It is a weak equivalence if this is true for all~\(n\).

\emph{Internal homotopy groups.} The homotopy groups of a pointed object \(E\) of an \(\infty\)-topos are objects of its ordinary topos of sets. At the given point they are \(\tau_{\le0}\Omega^j E\) for \(j\ge1\). For a pointed fiber sequence they fit into the long exact sequence, with the action of the fundamental group of the base on the components of the fiber at the end. Indeed, take the boundary map by representing the sphere as two hemispheres glued on their common boundary. This construction uses finite limits and truncation, so it passes through a left exact localization from presheaves, where exactness holds object by object \cite[\S6.5.1, especially Remark~6.5.1.5]{LurieHTT}. At the last step, two components of the fiber have the same image in the total object exactly when locally they are in the same orbit.

The following example addresses the question about infinitesimal parts in problem~15 of cote~66 \cite[scan~3]{GrothCote66}, following \cite[Theorem~8.45]{Astra66First}. For \(k\) an algebraically closed field of characteristic \(p>0\), take \(S=\Spec k[t]\). On the flat site the classifying stack \(B\alpha_p\) has \(\pi_1=\alpha_p\), and
\[
 H^1_{\mathrm{fppf}}(S,\alpha_p)=k[t]/k[t]^p
\]
as additive groups. Indeed Frobenius on the additive group is locally surjective by adjoining a \(p\)-th root, a finite free covering, and the additive group has vanishing higher cohomology on affines. For the latter assertion the \v Cech complexes for standard affine covers are the faithfully flat descent complexes \cite[Tag~\href{https://stacks.math.columbia.edu/tag/0GN8}{0GN8}, Lemma~35.9.2 and Proposition~35.9.3]{StacksProject}. The class of \(t\) is nonzero. On the small \'etale site of \(S\) the group sheaf itself restricts to zero, since an \'etale scheme over \(S\) is reduced. The flat torsor of roots of \(t\) has no \'etale local section at the generic point. Such a section would put the nontrivial purely inseparable extension \(k(t^{1/p})\) of \(k(t)\) inside a separable extension. Thus restricting the stack of flat torsors and forming the classifying stack of the restricted group give different answers.

There is also an internal answer to the Hurewicz question in that note. If \(E\) is pointed and \((n-1)\)-connected, \(n\ge1\), and \(M\) is an internal abelian group, Christensen and Scoccola \cite[v3, Theorems~H and~3.12]{ChristensenScoccola2023} prove
\[
 \widetilde H_n(E,M)\simeq\pi_n(E)^{\mathrm{ab}}\otimes_{\Z}M.
\]
Only \(n=1\) requires abelianization. They compute reduced homology with the Eilenberg--Mac~Lane spectrum of \(M\). For \(i\ge1\), \(E\wedge K(M,i)\) is \((n+i-1)\)-connected. Freudenthal therefore gives the suspension isomorphism in degree \(n+i\). Replacing \(\Sigma K(M,i)\) by its \((i+1)\)-truncation \(K(M,i+1)\) after smashing with \(E\) preserves the group in degree \(n+i+1\). Thus the homology is already \(\pi_{n+1}(E\wedge K(M,1))\). To see the tensor product, map the smash to \(K(C,n+1)\) for any internal abelian group \(C\). By connectivity this computes homomorphisms from the indicated homotopy group to \(C\). By the pointed adjunction one can first map \(K(M,1)\) to \(K(C,n+1)\). The resulting pointed mapping object is \(n\)-truncated, with top group \(\underline{\Hom}(M,C)\), since looping \(n\) times gives pointed maps \(BM\to BC\), classified by group homomorphisms. Maps to it from \(E\) see just its \(n\)-th group, since the maps to its \((n-1)\)-truncation form a contractible space. This gives the bilinear universal property. This calculation is internal. It makes no assumption that the topos has enough points.

\begin{theorem}\label{thm:vi4-sch-free-modules}
Let \(f\colon X_*\to Y_*\) be a morphism of simplicial objects of a Grothendieck topos~\(T\), and let \(n\ge0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(f\) is an \(n\)-quasi-isomorphism, then for every sheaf of rings \(R\) of \(T\) the map \(R[X_*]\to R[Y_*]\) of the free \(R\)-modules induces isomorphisms of the homology sheaves \(H_i\) for \(i<n\) and an epimorphism for \(i=n\).
\item Suppose that the homotopy sheaves \(\pi_0\) and \(\pi_1\) of \(X_*\) and of \(Y_*\) are trivial, for instance that \(X_0=X_1=e\) and \(Y_0=Y_1=e\). If \(\Z[X_*]\to\Z[Y_*]\) induces isomorphisms of the homology sheaves \(H_i\) for \(i<n\) and an epimorphism for \(i=n\), then \(f\) is an \(n\)-quasi-isomorphism.
\end{enumerate}
In particular, for \(X_*\) and \(Y_*\) as in \textup{(b)}, \(f\) is a weak equivalence if and only if \(\Z[X_*]\to\Z[Y_*]\) is one.
\end{theorem}
\sourcecredit{Illusie \cite[Chapitre~I, 2.2.1--4, pp.~25--26]{Illusie1971} proves (a) for \(R=\Z\), \(n\ge2\), assuming either enough points or a map of simplicial abelian sheaves. In the latter case he uses Deligne's method of local filtered colimits to reduce to the case of sets. His conjecture asks to remove the two alternative hypotheses. For weak equivalences Jardine \cite[Proposition~2.9 and the following paragraph, p.~71]{Jardine1987} credits Van Osdol \cite{VanOsdol1977} and gives the argument using \(\operatorname{Ex}^{\infty}\). With enough points (b) follows from the classical theorem of Whitehead. Compare Scoccola \cite[v2, Definition~3.1, Lemma~3.5 and Theorem~3.6]{Scoccola2020}. For pointed nilpotent types his test for infinite connectivity is an isomorphism on reduced cohomology in every degree with every abelian coefficient group. He maps into successive principal fibrations of truncated nilpotent types. Here we retain the range through a fixed \(n\) and use homology. We apply the Boolean localization method of \cite{Jardine1996}.}

\begin{proof}
By a theorem of Barr there are a complete Boolean algebra \(\mathcal B\) and a morphism \(p\) from the topos of sheaves on \(\mathcal B\) to \(T\) for which \(p^*\) is faithful \cite[Theorem~4.1]{Barr1974Points}. The functor \(p^*\) commutes with finite limits and with all colimits, hence with homotopy sheaves, with free modules and with homology sheaves, and it reflects isomorphisms and epimorphisms \cite[Lemma~3]{Jardine1996}. The change of topos also covers base points which only occur after pullback. To test the homotopy sheaves in positive degrees take the universal vertex in the slice over \(X_0\). Every other vertex is obtained by base change. Indeed the simplicial construction of these groups uses finite limits, filtered colimits for \(\operatorname{Ex}^{\infty}\), and passage to components. All commute with inverse image in the slices. Thus the comparison at the universal vertex pulls back to the comparison at the new universal vertex over \(p^*X_0\). For degree zero one tests the map on components directly. So we may assume that \(T\) is the topos of sheaves on~\(\mathcal B\).

First apply \(\operatorname{Ex}^{\infty}\) sectionwise and sheafify. This leaves the homotopy sheaves unchanged. It also leaves the homology sheaves of the free modules unchanged. Indeed the unit before sheafification is a weak equivalence on every object, and the free module sheaf on the sheafification of a presheaf is the sheafification of its free module presheaf. Sheafification of modules is exact.

In sheaves on \(\mathcal B\) all epimorphisms split \cite[Proposition~2]{Jardine1996}. The maps to horn objects are epimorphisms, since they are so before sheafification and each horn is finite. Thus the sections over every \(b\in\mathcal B\) are Kan complexes. Moreover the sections of the homotopy sheaves at any chosen vertex give the homotopy groups of these complexes. For \(\pi_0\) the quotient of vertices by paths can be taken sectionwise. The map to the quotient sheaf is surjective on sections, and a pair with equal image lifts to an edge since the corresponding epimorphism also splits. Apply the same argument to the iterated loop objects over \(b\) for the higher groups \cite[Lemmas~4 and~25]{Jardine1996}.

(a) For every \(b\) the map \(X_*(b)\to Y_*(b)\) is an \(n\)-quasi-isomorphism of simplicial sets. For \(n=0\) use the surjection on components. For \(n=1\) use the bijection on components and abelianize the surjection on each fundamental group. For \(n\ge2\) use the classical homological Whitehead theorem on each component. In each case the integral homology of the chain cone vanishes through degree \(n\). The universal coefficient sequence for this free chain complex gives the same vanishing with coefficients in the additive group of \(R(b)\). Sheafification proves (a).

(b) Both simplicial sets of sections are simply connected, so the assertion holds through \(n=1\). Suppose \(1\le m<n\) and that \(f\) is an \(m\)-quasi-isomorphism. The preceding argument on sections gives this property over every \(b\). Use a mapping cylinder for the pair and choose a vertex over \(b\), possible since the component sheaf is terminal and epimorphisms split. Relative Hurewicz gives natural isomorphisms
\[
 \pi_{m+1}(Y_*(b),X_*(b))\ \simeq\
 H_{m+1}(Y_*(b),X_*(b),\Z).
\]
For \(m=1\) both groups are the cokernel on \(\pi_2\), using absolute Hurewicz on the two spaces. For \(m>1\) the action of the source fundamental group is trivial. On sheafifying over the slice at \(b\), the right side is the homology sheaf of the integral chain cone in degree \(m+1\le n\), hence zero. We need only this local vanishing. Sheafify the exact sequence of relative homotopy groups to get an isomorphism in degree \(m\) and an epimorphism in degree \(m+1\). This is the induction step.
\end{proof}

In (b) one cannot omit the assumption on~\(\pi_1\) (Counterexample~\ref{ce:vi2-commutative-local-systems}). On p.~543 Grothendieck recalls the same difficulty for spaces and proposes to use twisted coefficients. Here is the criterion for pointed connected simplicial sheaves. Put \(G_X=\pi_1(X_*)\) and let \(\widetilde X\) be the homotopy fiber of \(X_*\to BG_X\). A pointed map \(f\) is a weak equivalence if and only if
\[
 G_X\longrightarrow G_Y,\qquad
 H_i(\widetilde X,\Z)\longrightarrow H_i(\widetilde Y,\Z)\quad(i\ge0)
\]
are isomorphisms of sheaves. Indeed, the homotopy sequence gives simply connected fibers with the higher homotopy sheaves of the original objects. Apply the theorem to the map of fibers. The homology in the display is homology with the regular local system. Pulling back \(EG_X\to BG_X\) gives a model of the cover. The free abelian sheaf on the lifts of a simplex has, after a choice of lift, basis \(G_X\). Change of lift permutes that basis by translation, precisely the transport in \(\Z[G_X]\). Thus the chains with these coefficients are the integral chains of the cover. The separate test of the fundamental group is essential to this argument.

\subsection*{A schematic theorem of Whitehead}

On scans~99 to~101 Grothendieck formulates three tests for a good notion of bundle. The homotopy sheaves should be computed by sections, they should be described by the Lie functor (both on scan~100), and there should be an analogue of the theorem of Whitehead: under some assumption like \(X_0=e\) or \(X_0=X_1=e\) a map \(X_*\to Y_*\) should be a weak equivalence if and only if its linearization is one. Here the linearization is not the free module of Theorem~\ref{thm:vi4-sch-free-modules} but the much smaller object~\(L(X_*)\). The first two tests fail over \(\Z\), by Theorem~\ref{thm:vi4-sch-lie}. The third one succeeds if the weak equivalences are those of simplicial sheaves. He mainly wants the first test because of one consequence (scans~95 and~96). A map that is a weak equivalence of sheaves should also be one on the points with values in any ring. Then a schematic homotopy type defines a functor from rings to homotopy types. For the complexes in the following proposition this consequence is true.

\begin{proposition}\label{prop:vi4-sch-whitehead}
For a morphism \(f\colon X_*\to Y_*\) of Kan--Postnikov complexes over \(\Z\), which are pointed because \(X_0=Y_0=e\), the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(f\) induces isomorphisms of the homotopy sheaves.
\item \(\mathcal O(Y_*)\to\mathcal O(X_*)\) is a quasi-isomorphism.
\item \(L(f)\colon L(X_*)\to L(Y_*)\) is a quasi-isomorphism.
\item \(X_*(k')\to Y_*(k')\) is a weak equivalence for every ring~\(k'\).
\end{enumerate}
\end{proposition}
\sourcecredit{Compare To\"en \cite[v6, Corollaires~2.2.3 and~2.2.6, Lemme~2.2.5 and Proposition~2.2.7]{Toen2006}. These statements on derived spectra, additive cohomology and homotopy limits apply over a ring. For the integral dual we give the character argument of K.~Stein \cite[pp.~220--222, Hilfss\"atze~3--6]{Stein1951}. Stein acknowledges H.~Ulm's suggestions and points to L.~Pontrjagin for the finite rank argument and the reduction to it.}

\begin{proof}
\emph{The tower and its sections.} Work on the fpqc site of affine schemes over \(\Z\). First we check what the strict limits in the construction compute. On every affine the additive group has zero higher cohomology. Indeed, for a faithfully flat covering \(A\to B\) the augmented complex of tensor powers of \(B\) is exact since it becomes split after tensoring with \(B\). Finite affine covering families reduce to this case by taking the product of the algebras. This is the affine basis criterion for acyclicity used in \cite[Tag~\href{https://stacks.math.columbia.edu/tag/0GN8}{0GN8}]{StacksProject}, with faithfully flat quasi-compact covers here. See also \cite[v6, Proposition~2.2.2 and Lemme~2.2.5]{Toen2006} for fpqc descent. Thus the ordinary values of \(K(\mathbb G_{\mathrm a},j)\) already compute its derived sections over every affine.

For \(C(\pi)=(L_1\xrightarrow{d}L_0)\), Dold--Kan identifies \(K(C(\pi),j)\) up to equivalence with the homotopy fiber of
\[
 K(W(L_1),j+1)\xrightarrow{d} K(W(L_0),j+1).
\]
This follows by taking the shifted cone and holds on sections too. In particular this calculation retains the kernel that \(d\) can acquire after extension of scalars. Each path fibration used in the tower is a split surjection of modules in positive simplicial degrees and gives a Kan fibration on values. Its pullback computes a homotopy pullback on every affine. Induction therefore computes derived sections by ordinary values at each stage. The inverse limit of this tower of Kan fibrations computes the homotopy limit on values. Since limits of hypersheaves are computed on values, this proves the same assertion for \(X_*\) and \(Y_*\). Hence \textup{(i)} implies \textup{(iv)}, and the converse follows by sheafifying the homotopy groups. In degree \(m\) only the steps \(i\le m\) contribute coordinates, each a finite free module. Thus the components are finite dimensional affine spaces.

\emph{Testing by functions.} By affine acyclicity the cohomology with coefficients in \(\mathbb G_{\mathrm a}\) is computed by the cosimplicial ring of functions. Indeed the spectral sequence of the simplicial presentation has first page \(H^q(X_m,\mathbb G_{\mathrm a})\), concentrated in \(q=0\). This gives \textup{(i)} \(\Rightarrow\) \textup{(ii)}, also by Theorem~\ref{thm:vi4-sch-free-modules}\textup{(a)} and derived Hom into the additive group.

Conversely, \textup{(ii)} gives equivalences on derived mapping spaces into every \(K(\mathbb G_{\mathrm a},j)\). Their homotopy groups in degrees \(0\le r\le j\) are the additive cohomology groups in degrees \(j-r\), and translation takes care of every component. The targets for which precomposition by \(f\) is an equivalence are closed under homotopy limits. They therefore include both towers and their limits by the preceding calculation. Taking the targets \(X_*\) and \(Y_*\) in turn gives an inverse to \(f\). This proves \textup{(i)}. In To\"en's terminology these towers consist of affine stacks. The argument shows directly why testing by functions suffices on them.

\emph{The integral dual.} The terms of \(\mathcal O(X_*)\) and \(\mathcal O(Y_*)\) are free abelian on countable sets of monomials. The completed module in each degree is the integral dual, with the full product of coefficients. Take the cochain cone \(D\) of the map in \textup{(ii)}. Its dual, up to shift, is the chain cone for \textup{(iii)}. If \(D\) is acyclic it is contractible, since each group of boundaries is free and the surjection onto it splits. Hence its dual is acyclic. In the other direction use
\[
 0\longrightarrow\Ext^1_{\Z}(H^{j+1}D,\Z)
 \longrightarrow H_j\Hom_{\Z}(D,\Z)
 \longrightarrow\Hom_{\Z}(H^jD,\Z)\longrightarrow0.
\]
Indeed, separate the cycles in each degree by splitting the surjection onto the next boundaries. The remaining two-term pieces are the free resolutions given by boundaries inside cycles. Thus \textup{(iii)} implies the vanishing of both \(\Hom(H,\Z)\) and \(\Ext^1(H,\Z)\) for every \(H=H^jD\).

Here is where countability enters. By the sequence for \(\Z\subset\Q\), vanishing of \(\Ext^1(H,\Z)\) means that every character \(H\to\Q/\Z\) lifts to \(\Q\). Stein's criterion gives freeness as follows. The lifting property passes to subgroups because \(\Q/\Z\) is divisible. It excludes torsion by testing a cyclic subgroup. In a subgroup \(G\) of finite rank, a rational character is determined by its values on a finite maximal independent set, so there are at most countably many. If \(G\) were not finitely generated, start with the span of that set and successively adjoin elements outside the current subgroup. Each step has finite cyclic quotient of order \(d>1\). Each character into \(\Q/\Z\) extends in exactly \(d\) ways. Infinite branches give uncountably many characters of the union, all extendible to \(G\), a contradiction. Thus every finite rank subgroup is free of finite rank. Enumerate \(H\) and intersect it in \(H\otimes\Q\) with the rational spans of the successive finite lists. These subgroups exhaust \(H\) and each inclusion splits since its quotient is finitely generated and torsion-free. Thus \(H\) is free. Now \(\Hom(H,\Z)=0\) gives \(H=0\). This proves \textup{(ii)}.

Finally, \textup{(iii)} is equivalent to weak equivalence on applying \(W\) to the two simplicial modules, the sheaf test of scan~101. If the chain cone is acyclic then its terms and its cycles are torsion-free, hence flat, so extension of scalars preserves acyclicity. Conversely, for a complex of sheaves of this form, exactness as sheaves implies exactness on integral sections. A cycle that becomes a boundary locally becomes one after a faithfully flat extension, hence was already a boundary by faithful flatness. This argument concerns \(W(L)\). The distinction from taking the inverse limit after extension of scalars was explained in Section~\ref{sec:vi4-sch-towers}.
\end{proof}

For arbitrary simplicial bundles over \(\Z\) whose components are \(W(M)\) with \(M\) finite free, the same arguments give \textup{(i)} \(\Rightarrow\) \textup{(ii)} \(\Leftrightarrow\) \textup{(iii)}. Here \textup{(i)} includes the test on components and every local base point. The implication from \textup{(ii)} back to \textup{(i)} used the tower.

\emph{The role of freeness.}\hypertarget{via-pair-freeness}{} Take the constant simplicial object on \(W(\Z/p)\) and its map to the point. A function \(W(\Z/p)\to\mathbb G_{\mathrm a}\) pulls back along \(\mathbb G_{\mathrm a}\to W(\Z/p)\) to a polynomial \(P\in\Z[t]\). Then \(P(t+p)=P(t)\). A polynomial of degree \(d>0\) with leading coefficient \(a\) would give leading coefficient \(dpa\ne0\) in the difference. Since the quotient map is surjective on sections, every function is constant. Thus \textup{(ii)} holds. But in \textup{(iii)} the map on degree-zero homology is
\[
  \prod_{r\ge0}\Gamma^r_{\Z}(\Z/p)\longrightarrow\Z .
\]
This is projection on weight zero. Its kernel contains the weight-one summand \(\Z/p\). Thus finite generation of the modules alone does not give the equivalence of the two linear tests. The projection of bundles here is not a weak equivalence, so this example leaves the forward implication from weak equivalence to linear equivalence for general modules open.

\emph{Testing on integral points.}\hypertarget{via-pair-integral-test}{} Even for a single stage it is not enough in \textup{(iv)} to use \(k'=\Z\). Compare Proposition~\ref{prop:vi4-sch-notions}\textup{(a)} for a different bundle. Take the object of Proposition~\ref{prop:vi4-sch-extension}\textup{(b)},
\[
 X=K(C(\Z/p),n),\qquad C(\Z/p)=(\Z\xrightarrow{p}\Z),\qquad n\ge1 .
\]
This is the fiber over the point of the path fibration in step \(n\). We use the polynomial Frobenius as in the \hyperref[vi4-sch-integral-pairing]{comparison with integral chains} and the cochain description at the start of the proof of Theorem~\ref{thm:vi4-sch-spheres}.

Let \(x\) be the coordinate on \(X_n=\mathbb G_{\mathrm a}\). It is normalized, and its alternating coboundary \(\delta x\) is divisible by \(p\), since the differential on the normalized complex is multiplication by \(p\). Consequently \(\delta(x^p)\equiv(\delta x)^p\equiv0\bmod p\). The cochains
\[
          x^p,\qquad z=\delta(x^p)/p
\]
are integral polynomials in degrees \(n,n+1\). Both are normalized and \(\delta z=0\), since the polynomial rings have no \(p\)-torsion. They define a simplicial self-map of \(X\). Indeed, by Dold--Kan \cite[Tag~\href{https://stacks.math.columbia.edu/tag/019D}{019D}]{StacksProject}, a map of the underlying simplicial sets into \(X(A)\) over a ring \(A\) is a chain map from normalized free chains into \(A\xrightarrow{p} A\) in these degrees. Its two equations are precisely \(\delta(x^p)=pz\) and \(\delta z=0\). The construction is natural in \(A\).

On integral points the only positive homotopy group is \(\pi_n=\Z/p\), and the induced map is \(a\mapsto a^p=a\) there. On \(\F_p\)-points the extra group \(\pi_{n+1}=\F_p\) is killed. Indeed lift a normalized generator to the summand in degree \(n+1\) over \(\Z\). All faces vanish except one with coordinate \(\pm p\), so \(z\) evaluates to \(\pm p^{p-1}\), zero modulo \(p\). After reduction the simplex has all faces zero and its image represents zero. Thus the map is an equivalence on integral points but fails the sheaf test. One can take \(n\ge2\) if \(X_1=e\) is required.

On scans~96--97 (pp.~537--538) Grothendieck asks whether taking homotopy groups commutes with taking sections, as in~(5). In the remark on a general topos~\(T\), he proposes the vanishing~(6) and suggests a spectral sequence for cointegration. We first give a sufficient condition for \emph{derived} sections. Suppose \(X_*\) is pointed, connected and simple, so that \(\underline\pi_1\) is abelian and acts trivially on the higher homotopy sheaves. Suppose also that \(X_*\) is the homotopy limit of its Postnikov tower and that
\[
 H^i(T,\underline\pi_j(X_*))=0\qquad(i>0,\ j\ge1).
\]
The space of sections of \(K(\underline\pi_j,j)\), taken in the derived sense, has just one possible nonzero homotopy group, \(H^0(T,\underline\pi_j)\) in degree \(j\). Starting at the point, apply derived sections to the successive pointed Postnikov fibrations. Their fibers over the given point are these section spaces. The preceding stage is \((j-1)\)-truncated, and derived sections preserve this bound. The homotopy sequence shows that each step adds precisely this group and preserves connectedness. In each fixed degree the groups stabilize, so there is no derived inverse limit term. This gives the asserted comparison. For quasi-coherent homotopy sheaves over an affine base the vanishing is automatic in the faithfully flat topology. The convergence and simplicity assumptions still enter the argument.\par \emph{Ordinary sections.} Vanishing~(6) alone cannot give~(5) for sections taken degree by degree in an arbitrary topos. In the topos of sets with an action of \(G=\{1,s\}\) of order two, take the simplicial abelian group corresponding by Dold--Kan \cite[Tag~\href{https://stacks.math.columbia.edu/tag/019D}{019D}]{StacksProject} to the complex \(\F_2\longrightarrow\F_2[G]\longrightarrow\F_2\) in degrees \(4,3,2\), with trivial action on the ends. Send \(1\) to \(1+s\) and take the augmentation. The complex is exact, so all homotopy sheaves vanish. In simplicial degrees zero and one the object is already trivial. But sections are invariants, which commute with normalization since it uses kernels and finite intersections. The invariants of \(\F_2[G]\) are generated by \(1+s\), whose augmentation is zero. Thus ordinary sections have \(\pi_2=\F_2\). This example, supplied by Codex, concerns the general topos question. For the special towers of Proposition~\ref{prop:vi4-sch-whitehead}, the proof there explains why ordinary sections compute derived sections.

\emph{The coefficients of p.~543.} Grothendieck asks for a quasi-coherent sheaf \(F_m\) on each \(Y_m\) and compatible isomorphisms
\[
 \phi^*F_n\xrightarrow{\ \sim\ }F_m
 \qquad(\phi\colon Y_m\longrightarrow Y_n\text{ a structure map}).
\]
For a relatively connected \(Y_*\) with a section he suggests describing them by an action of the fundamental group sheaf. For example, take the nerve of an affine group \(G\) over \(k\). Then \(F_0\) is a \(k\)-module. On \(Y_1=G\) the two identifications of its pullback with \(F_1\) give an automorphism of that pullback. The degeneracy makes its value at the identity the identity and the triangle over \(Y_2=G\times G\) gives the action law. Conversely use the action for transport along the edges. Composition on triangles makes all identifications on a simplex independent of the subdivision of an edge. This recovers the cartesian system from the \(G\)-module.

Pridham's description of these data \cite[v4, Lemma~5.21]{Pridham2013} applies to Artin \(n\)-hypergroupoids. It also gives a precise setting for the horn condition of scan~22 (p.~463). Grothendieck considers product projections and then smooth maps with sections as possible ``submersions''. In Pridham's presentation of strongly quasi-compact \(n\)-geometric Artin stacks, in his numbering with affines in degree zero, the maps
\[
 Y_m\longrightarrow\operatorname{Hom}(\Lambda^m_j,Y_*)\qquad
 (m>0,\ 0\le j\le m)
\]
of affine schemes are smooth surjections and are isomorphisms for \(m>n\). Here the target is the finite limit prescribing all faces but the \(j\)-th. One resolves the matching diagrams by covers and passes to realization. To compute maps one must allow refinements of the source by trivial relative hypergroupoids \cite[v4, Definition~1.18 and Theorems~4.7, 4.10, 4.15]{Pridham2013}. The introduction, crediting To\"en, relates the presentation to Grothendieck's proposal. A smooth surjection need only have sections locally. The \hyperlink{vi4-sch-extra-projection}{example for (H)} in Section~\ref{sec:vi4-sch-pi1} has unique horn fillers above dimension three and even has product coordinates for each horn map. Its simplicial retraction gives the group nerve directly. This description uses descent and does not settle the suggested localization at cohomological equivalences.

\emph{Which equivalences does schematization invert?} Over a field \(k\), To\"en constructs a universal map from a pointed connected space \(X\) to a pointed schematic homotopy type \((X\otimes k)^{\mathrm{sch}}\) \cite[v6, Definition~3.3.1 and Theorem~3.3.4]{Toen2006}. Its fundamental group is \(A_k(\pi_1X)\), the affine group scheme universal for homomorphisms from \(\pi_1X\) to the groups of \(k\)-points of affine group schemes. A map \(f\colon X\to Y\) of pointed connected spaces becomes an equivalence precisely when
\[
 A_k(\pi_1X)\longrightarrow A_k(\pi_1Y),\qquad
 H^q(Y,V)\longrightarrow H^q(X,f^*V)
\]
are isomorphisms for all \(q\ge0\) and all local systems \(V\) of finite-dimensional \(k\)-vector spaces on \(Y\) \cite[v6, Lemma~3.3.2 and Corollaries~3.3.3, 3.3.7]{Toen2006}.

Here is how the two tests occur. To\"en tests pointed mapping spaces into the split fibration with base \(BG\) and fiber \(K(V,n)\) associated to a finite-dimensional representation of an affine group \(G\) of finite type, for \(n>0\) \cite[v6, Definition~3.1.1]{Toen2006}. On loops the target is a semidirect product with \(K(V,n-1)\). Derived sections there give the corresponding semidirect product on \(k\)-points, by acyclicity of a vector group on affines. Taking \(V=0\) gives the homomorphisms to \(G(k)\), hence the test on affine completions, since an affine group is the limit of its finite type quotients. In the fiber over a homomorphism \(\rho\) we have sections of the twisted \(K(V,n)\) with prescribed value at the base point. All finite-dimensional systems occur, by taking a general linear group and its standard representation.

There is a small point about the fiber calculation on p.~81 of \cite[v6]{Toen2006}. With \emph{pointed} maps the groups at the zero section in degrees \(0\le i\le n\) are
\[
 H^{n-i}(Y,*,V_\rho).
\]
Indeed the space of sections with prescribed value is the homotopy fiber of evaluation on ordinary sections. In cochains this takes the fiber of restriction to the point. In particular the degree \(n\) group of the pointed mapping fiber is zero for connected \(Y\). The absolute cohomology used in the comparison gives exactly the same \emph{test}, since the map on the coefficient space at the point is the identity. In low degrees use
\[
 0\longrightarrow H^0(Y,V_\rho)\longrightarrow V_*
 \longrightarrow H^1(Y,*,V_\rho)\longrightarrow H^1(Y,V_\rho)\longrightarrow0.
\]
Above degree one the relative and absolute groups agree. The fibers are simplicial abelian groups up to equivalence, so the comparison at zero and on components suffices.

For existence, write \(X\simeq BF_\bullet\) with \(F_\bullet\) free in each degree. To\"en passes from \(BF_\bullet\) to \(BA_k(F_\bullet)\) by degreewise completion and then to the universal pointed affine \(\infty\)-gerbe under the latter \cite[v6, Lemma~3.1.5, Corollary~3.2.7 and pp.~80--82]{Toen2006}. The last step preserves the tests since their targets are such gerbes. For the first step, realization is a homotopy colimit, so one can work with a free group \(F\) at a time. Completion preserves invariants and crossed homomorphisms, the latter by applying its universal property to the semidirect product with the vector group. This gives degrees zero and one. For the discrete group there is no higher cohomology, by the free action on its tree. For \(A_k(F)\), an extension by a vector group is a vector torsor on an affine scheme, hence has a scheme section. In particular its total group is affine. Lift the free generators by the section and extend the resulting group homomorphism by the universal property. This splits the extension as groups. Thus degree two vanishes for finite-dimensional modules. Rational modules are filtered unions of such modules and the cochain complex of the affine group commutes with these unions. Dimension shifting now gives the higher vanishing \cite[v6, Lemmas~1.5.1 and~3.3.5 and Corollary~1.5.2]{Toen2006}. The unit therefore passes both tests. Mapping to \(BG\) gives the asserted fundamental group.

If the completion of \(\pi_1X\) is trivial, the schematic type is simply connected and affine, and the unit is an equivalence on cochains of functions. Thus schematization agrees here with affinization. In particular, if \(X\) is simply connected with finitely generated homotopy groups, for \(i>1\) the homotopy sheaf is
\[
 \pi_iX\otimes_{\Z}\mathbb G_{\mathrm a}\quad
   \text{in characteristic zero},\qquad
 \pi_iX\otimes_{\Z}\Z_p\quad
   \text{in characteristic }p.
\]
Here \(\Z_p\) denotes the inverse limit of the constant finite group schemes \(\Z/p^r\Z\) \cite[v6, Corollaries~2.5.3 and~3.3.8--9]{Toen2006}. For a simply connected \(X\) the Postnikov step in degree \(i\) is the homotopy fiber of the classifying map to \(K(\pi_iX,i+1)\), so the finite generation assumption gives the finite type required by To\"en. The application to problem~15 of cote~66 in \cite[Theorem~8.65]{Astra66Homotopy} uses the characteristic-zero formula. Both cases are in To\"en's Corollary~3.3.9. The other comparison there concerns profinite \'etale homotopy types (Section~\ref{sec:vi4-lefschetz}).

One can see the distinction from ordinary cohomology already over \(\Q\). Applying the test to the trivial representation gives ordinary cohomology. For the implication following Definition~3.1.1 in \cite[v6, p.~70]{Toen2006} this gives the direction from \(\mathrm P\)-equivalence to \(\mathcal O\)-equivalence, as also used in the proof of Corollary~3.3.8. For the converse consider \(B(\Z/2)\to *\) \cite[Counterexample~25.40, p.~1826]{TomeVIB}. Averaging makes invariants exact, so the map preserves ordinary rational cohomology. The sign representation shows that the affine completion is nontrivial.

There is a different reconstruction when one keeps \emph{all} locally constant stacks. For a pointed connected CW complex, the derived endomorphisms of the fiber functor on their Segal category recover the loop space with its coherent multiplication \cite[v4, Theorem~3.1 and Corollary~3.2, pp.~34--36]{Toen2000}. Under the description in Section~\ref{sec:vi4-locally-constant} this is the forgetful functor on spaces with a loop group action. It is represented by the free orbit on one generator, so evaluation on that orbit recovers the loop group by Yoneda. Delooping recovers the connected space.

\subsection*{Models of the usual homotopy types}

Grothendieck wanted a theory over \(\Z\) containing the usual homotopy types. A useful test is whether the model also gives the maps between spaces. The table lists fully faithful functors, contravariant for cochains and covariant for chains. Up to the last row this concerns the \emph{spaces} of maps, with derived maps on the algebraic side. The last row concerns homotopy classes. Only the reduced integral chains row requires base points and based maps.

In the first two rows take finite-dimensional rational homotopy groups and degreewise finite-dimensional mod~\(p\) homology, respectively. In the three integral binomial models take connected nilpotent spaces of finite type, with finitely generated homotopy groups. For the chain theorem of Bachmann and Burklund one may even allow disconnected spaces, with nilpotence on each component and no finiteness hypothesis.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
Spaces & Object & Reference \\
\midrule
\endfirsthead
\toprule
Spaces & Object & Reference \\
\midrule
\endhead
\bottomrule
\endfoot
simply connected, rational, of finite type & rational cochains as a commutative differential graded algebra & \cite{Quillen1969,Sullivan1977} and \cite[Theorem~1.1]{Yuan2023} \\ \addlinespace[0.35em]
simply connected, \(p\)-complete, of finite type & cochains with coefficients in an algebraic closure of \(\F_p\), as an \(E_\infty\)-algebra & \cite{Mandell2001} and \cite[Theorem~1.2]{Yuan2023} \\ \addlinespace[0.35em]
nilpotent, \(p\)-complete & chains with coefficients in a separably closed field of characteristic \(p\), as an \(E_\infty\)-coalgebra & \cite[v1, Theorems~1.2 and~8.1]{BachmannBurklund2026} and \cite[Theorem~5.4]{PetersenRocaYalin2026Chains} \\ \addlinespace[0.35em]
connected, nilpotent, of finite type & \(\Z^X\) as a cosimplicial binomial ring & \cite[Theorem~5.4]{Horel2024} \\ \addlinespace[0.35em]
connected, nilpotent, of finite type & integral cochains as a derived binomial ring & \cite[Corollary~3.14]{KubrakShuklinZakharov2026} \\ \addlinespace[0.35em]
connected, nilpotent, of finite type & \(\Z^X\) as a binomial derived \(\lambda\)-ring, with coherent trivializations of the Adams operations & \cite[v2, Theorems~1.4 and~5.22]{Antieau2023} \\ \addlinespace[0.35em]
simply connected finite complexes & sphere-valued cochains as a Frobenius fixed \(E_\infty\)-ring & \cite[Warning~1.11, Definition~1.12 and Theorem~C]{Yuan2023} \\ \addlinespace[0.35em]
pointed simply connected spaces & reduced integral chains as a \(1\)-connected cofibrant coalgebra for \(\widetilde\Z U\), with derived maps & \cite[Theorem~1.4]{BlomquistHarper2019} \\ \addlinespace[0.35em]
spaces local for \(R\)-homology, \(R\) a localization of \(\Z\) or a prime field & \(R[X]\) in flat pointed simplicial cocommutative coalgebras. In every degree of every object allowed, group-like elements stay distinct modulo each prime element of \(R\) & Theorem~\ref{thm:vi4-lin-diagonal}(b), after \cite[§§5--6, 11]{Stelzer2026} \\
\end{longtable}}

If one keeps only the \(E_\infty\)-algebra of the integral cochains, one still knows the homotopy type of a nilpotent space of finite type, but the functor is not full \cite[Theorems~0.1--0.2]{Mandell2006}. Consider also the integral construction in \S94. As commutative algebras in the derived category of weight-graded \(\Gamma_{\Z}(T)\)-modules, the divided-power forms have precisely the mapping spaces of the \(E_\infty\)-cochains. The example \(S^2,S^3\) in Remark~\ref{rem:vi4-ab-divided-powers} therefore keeps them out of the table. Fullness with the extra requirement of preserving the divided powers is a separate question \cite[\S5.2]{DividedPowers2026}. For the role of a Frobenius homotopy on cochains over \(\F_p\) compare Section~\ref{sec:vi4-sch-infinitesimal}. A map of the underlying algebras need not preserve a chosen homotopy. The comparison anticipated in \cite[after Theorem~1.4]{Antieau2023} concerns the three integral cochain models. For precision, Horel's cosimplicial binomial rings embed fully faithfully into the homotopy theory of simplicial-cosimplicial binomial rings \cite[opening of \S7.4]{AntieauHubnerKubrakNuiten2026}. It is the latter that Theorem~7.32 there identifies with the two derived categories of binomial rings described in Section~\ref{sec:vi4-sch-binomial}. The equivalences over derived rings preserve \(\Z\) and its powers indexed by spaces, hence identify the cochain objects. For connected nilpotent \(X\) of finite type see the three fully faithful functors in the table.

What coherence is needed? For Antieau the trivializations are made simultaneously under the multiplicative monoid of positive integers. For Yuan the \(p\)-completion at each prime has to be \(p\)-perfect and to carry a homotopy fixed point structure for the circle action. A homotopy from Frobenius to the identity gives only the first extension, over \(\mathbf{CP}^1\). The section has to extend over all of \(BS^1=\mathbf{CP}^\infty\) \cite[Warning~1.11]{Yuan2023}. Both integral comparisons use the arithmetic square to assemble the rational and completed information \cite[proof of Theorem~5.22]{Antieau2023}, \cite[\S7.3]{Yuan2023}.

The third row and the last two rows work with chains as proposed elsewhere in the manuscript. In the penultimate row \(U\) forgets the abelian group structure while retaining zero as base point. In the last, pointedness is a property of the coalgebra in the sense explained in Chapter~\ref{ch:vi4-linearization}. One inverts the quasi-isomorphisms within the indicated category. The reduction condition is vacuous over a field.

\emph{The choice of \(p\)-adic cochains.} Here \(\Z_p\) denotes the ring of \(p\)-adic integers. Hu and Wang \cite[v1, Definitions~1.1(3), 1.3, Remark~1.4 and Theorem~1.5(1)--(2)]{HuWang2026} use the commutative differential graded algebra obtained by rectifying
\[
 A(X)=S^*(X;\Z_p)\otimes_{\Z_p}\Q_p .
\]
They take a pointed connected CW complex with topologically finitely generated nilpotent pro-\(p\) fundamental group and with \(\pi_iX\), for \(i\ge2\), finitely generated over \(\Z_p\) with continuous nilpotent action. In degree \(i\ge2\) the indecomposables of a minimal model are dual to \(\pi_iX\otimes_{\Z_p}\Q_p\). After shifting degrees by one, the quadratic differential is dual to Whitehead products in these degrees.

For example, take \(X=K(\Z_p,2)\). By Hurewicz and universal coefficients the comparison in degree two is
\[
 \operatorname{Hom}_{\Z}(\Z_p,\Z_p)[1/p]
 \longrightarrow \operatorname{Hom}_{\Z}(\Z_p,\Q_p).
\]
Every additive endomorphism of \(\Z_p\) preserves \(p^r\Z_p\) for every \(r\), so is continuous and is multiplication by its value at \(1\). The image consists exactly of scalar multiplications. On the right, rationalization of the source identifies the group with \(\operatorname{Hom}_{\Q}(\Q_p,\Q_p)\). Take a \(\Q\)-linear map killing \(1\) and sending some \(a\in\Z_p\setminus\Q\) to \(1\), by extending \(1,a\) to a basis. Thus using ordinary singular cochains with coefficients in \(\Q_p\) would already change the answer here.

Here are details on the comparison in higher degrees. In the principal refinement of the Postnikov tower used in \cite[pp.~15--16]{HuWang2026} the step with fiber \(K(G,n)\) adjoins generators \(\operatorname{Hom}_{\Z_p}(G,\Q_p)\) of degree \(n\), with differential obtained by pairing with the class of the fibration \cite[Lemma~1.6 and Corollaries~1.13--1.14]{HuWang2026}. One can justify the extension directly by base change. Put \(B=K(G,n+1)\), let \(Y\to B\) classify the step and write \(E\) for its homotopy fiber. There is a natural map
\[
 A(Y)\otimes^{\mathbf L}_{A(B)}\Q_p\longrightarrow A(E).
\]
By Lemma~1.6 there, \(A(B)\) is modeled by the free graded commutative algebra on the dual group above in degree \(n+1\), by choosing cocycle representatives. Resolve the augmentation by adjoining a primitive of degree \(n\) for each of these generators. This is a free resolution since each generator and its primitive form a contractible pair in characteristic zero. For \(Y\) a point the comparison sends the primitives to the cohomology suspensions on \(\Omega B\). Indeed the nullhomotopy in the pullback evaluates a cocycle along the universal loop. On the fundamental classes suspension is the identity on the dual group, by the loop adjunction. This proves the comparison over a point by Lemma~1.6.

The same comparison holds over a discrete set \(I\), after choosing paths to the base point of \(B\). Cohomology of the fiber with \(\Z_p\)-coefficients is finitely generated in each degree, so tensoring with each such group commutes with products of copies of \(\Z_p\), by a finite presentation. Thus \(A(I)\otimes_{\Q_p}A(\Omega B)\to A(I\times\Omega B)\) is an equivalence even for infinite \(I\). Both sides of the comparison turn homotopy pushouts over \(B\) into homotopy pullbacks of complexes. On the left this uses exactness of derived tensor product, on the right the fact that base change preserves homotopy pushouts of spaces. Induction over skeleta, attaching the cells of a fixed dimension together, now gives the comparison on each skeleton. To pass to all dimensions, restriction to the \(d\)-skeleton has relative cohomology zero through degree \(d\), also on total spaces by the relative Serre filtration. Tensoring on the left preserves this bound by the resolution just given, filtered by number of primitives, all in positive degrees. Hence the comparison holds in every fixed degree. On replacing \(A(Y)\) by its minimal model one may choose the differential there, changing the primitives by cochains on the base as in Corollary~1.13. It is decomposable since the model so far has generators only through degree \(n\). The union models \(X\) by stabilization in each degree.

For \(n\ge2\) evaluate indecomposables by pointed pullback to \(S^n\). In the augmented category this lands in \(H^n(A(S^n))=\Q_p\), the first positive degree. Pinching the sphere gives additivity. The values for a fixed indecomposable are bounded in \(\Q_p\). Indeed pull back simultaneously to the wedge of one sphere for each homotopy class. Its indecomposables in degree \(n\) again agree with cohomology in that degree, by minimality and vanishing below \(n\), and this cohomology is \((\prod_{\pi_n X}\Z_p)[1/p]\). A bounded additive map to \(\Q_p\) is continuous for the \(p\)-adic topology, hence \(\Z_p\)-linear. This explains the scalar extension in the pairing.

At a degree \(n\) step, \(\pi_{n+1}Y=0\). Compare
\[
 0\longrightarrow G\longrightarrow\pi_n E\longrightarrow\pi_n Y\longrightarrow0
\]
after inverting \(p\) with the dual of the exact sequence of indecomposables. The left comparison is evaluation on the fiber by the suspension calculation and the right one is the preceding step. This proves the pairing by induction without choosing a splitting of the integral homotopy groups. Finally apply the rational Whitehead calculation to a wedge of two spheres of dimensions at least two, as on p.~16 of \cite{HuWang2026}. On this finite complex the comparison with ordinary \(\Q_p\)-cochains is an equivalence by cellular cohomology. Use actual sphere maps first and extend bilinearly, since their classes span after inverting \(p\). Additivity in each variable gives \(\Z_p\)-linearity here too, since the target homotopy group is finitely generated over \(\Z_p\).

\subsection*{Homotopy groups from Lie algebras}

On scans~55--56 of cote~134-7, Grothendieck asks for the homotopy groups of the points of a simplicial bundle from its tangent spaces, by \eqref{eq:vi4-sch-lie}. Quillen's rational theory \cite{Quillen1969} gives a related calculation. For a simply connected rational homotopy type the homology in degree \(i-1\) of its differential graded Lie model gives \(\pi_i\), for \(i\ge2\). In positive characteristic a sphere already distinguishes two ways of reading a Lie model. One retains the operations on the chains of the sphere. The other takes homology of the underlying complex.

Over an algebraically closed field of characteristic \(p>0\), Roca~i~Lucio \cite[v4, §§1--3]{RocaiLucio2023} uses absolute partition \(\mathcal L_\infty\)-algebras, in the setting of the partition Lie algebras of Brantner and Mathew \cite{BrantnerMathew2025}. For the pointed adjunction write \(\mathcal L_*,\mathcal R_*\). The vertices of the integrated space are Maurer--Cartan elements, with zero as base point. If \(X\) is pointed, connected, nilpotent and has finite-dimensional \(\F_p\)-homology in each degree, then
\[
 X\longrightarrow\mathcal R_*\mathcal L_*(X)
\]
induces an isomorphism on mod~\(p\) homology \cite[Definitions~3.1--3.2 and Corollary~3.7]{RocaiLucio2023}. The comparison uses the duality between chains and cochains in Proposition~3.4 there and Mandell's theorem \cite{Mandell2001}.

To read off \(\pi_i\) of the \(p\)-completion for \(i\ge1\), use the degree \(i\) representative elements of the qp-complete algebra \(\mathcal L_*(X)\) modulo interval equivalence \cite[Definitions~2.20--2.21 and Theorems~2.22, 3.17]{RocaiLucio2023}. The bijection comes from maps out of a pointed sphere and homotopies between them. The sphere's chain operations enter the equation for a representative, which can thus be nonlinear. The group law comes from filling horns, as described for loops on p.~35 there. This applies in particular to \(X=S^n\) for \(n\ge1\).

Petersen, Roca~i~Lucio and Yalin \cite[Theorem~5.6 and Remark~5.8, pp.~36--37]{PetersenRocaYalin2026Chains} obtain both the mod~\(p\) equivalence and the representative description for pointed connected nilpotent \(X\) over a separably closed field of characteristic~\(p\), without finite type. They start with the chain functor of the table. The normalized chains of Berger and Fresse \cite[Theorem~2.1.1]{BergerFresse2004} carry the operations of the Barratt--Eccles operad \(E\). Restrict along its cofibrant bar-cobar resolution. Proposition~5.3 and Theorem~5.4 of \cite{PetersenRocaYalin2026Chains} identify the resulting coalgebras up to quasi-isomorphism and the chains functor. Indeed the functor preserves homotopy colimits and has the usual value on a point. This determines it on all spaces.

Chains invert mod~\(p\) equivalences, so the derived right adjoint has mod~\(p\) local values. On \(p\)-complete nilpotent spaces the unit is an equivalence by testing on maps out of the point and using full faithfulness \cite[Theorem~8.1]{BachmannBurklund2026}. This gives Corollary~5.5 of \cite{PetersenRocaYalin2026Chains} by passing to the completion. At the level of coherent coalgebras, pointing gives a map from the chains of a point. Splitting off that copy of \(k\) leaves the reduced chains, with the positive-arity operations. Conversely the counit and coaugmentation restore the omitted components of every cooperation by inserting counits in subsets of its outputs. Indeed each summand of a tensor power of \(k\oplus V\) selects just the outputs in \(V\), and the other projections are counits. The pointed version then uses the complete bar-cobar equivalence \cite[pp.~19, 23]{RocaiLucio2023}. The calculation with representatives in Theorem~2.22 there applies to the resulting algebra without any restriction on its size. For instance, the wedge of countably many two-spheres is simply connected and has infinite-dimensional \(H_2\) over \(\F_p\). Its representatives still compute the homotopy groups of its completion.

\begin{proposition}\label{prop:vi4-sch-absolute-lie}
Let \(k\) be a field of characteristic \(p>0\). Suppose \(X\) is a pointed simplicial set with \(H_i(X;\F_p)\) finite dimensional for each \(i\). Then the underlying complex of the pointed complete cobar model \(\mathcal L_*(X)\) of Roca~i~Lucio is acyclic. In particular for \(X=S^2\) over \(\overline{\F}_p\) its second homology vanishes although the degree-two representative of the unit is not interval equivalent to zero.
\end{proposition}
\sourcecredit{Roca~i~Lucio \cite[p.~7, Remark~2.23 and Example~3.18]{RocaiLucio2023} proposes the cotangent comparison for finite spaces and gives the sphere representative. The comparison below, by Codex (OpenAI GPT-6.3 Astra, Ultra), uses the duality square of Le Grignou and Roca~i~Lucio. The assertion concerns this particular model. The equivalences transferred from coalgebras are tested by the complete bar functor. We do not infer acyclicity from such an equivalence.}

\begin{proof}
Put \(V=\widetilde C_*(X;k)\), using normalized chains modulo the base point, and write \((-)^\vee\) for the graded chain dual. Thus \(A=V^\vee\) is the augmentation ideal of \(R=C^*(X;k)\). Put
\[
 C=B(E^{\rm nu}),\qquad P=\Omega C,\qquad \iota:C\longrightarrow P ,
\]
where \(E^{\rm nu}\) omits arity zero and \(\iota\) is the universal twisting morphism. Now \(C(0)=0\), \(C(1)=k\) and \(\iota\) vanishes in arity one. The reduced chain operations give \(V\) a \(P\)-coalgebra structure by \(P\to E^{\rm nu}\), as on p.~23 of \cite{RocaiLucio2023}. Dually the \(P\)-algebra operations on \(A\) are the restrictions of the cochain operations. Indeed the coproducts on the base point take values in tensor powers of its chains, and dualizing the quotient gives exactly the kernel of evaluation there.

\emph{The cotangent complex at the point.}
The cooperad \(C\) is quasi-planar and \(P\) is a cofibrant resolution of the nonunital commutative operad \cite[\S2.7 and Proposition~17]{LeGrignouRoca2023}. Thus \(P\)-algebras up to quasi-isomorphism present nonunital \(E_\infty\)-algebras by Hinich \cite[Definition~2.4.6 and Theorem~4.1.1]{Hinich2015}. Here cofibrancy gives the transferred model structure and cofibrancy of the underlying symmetric sequence. The cochains in this presentation have the usual \(E_\infty\) structure. Indeed their natural map to the homotopy limit of the cochains of the points of \(X\), indexed by \(X\) itself, is an equivalence on complexes. Limits of algebras are computed on complexes, and on a point the operations are the augmentation of \(E\).

The derived indecomposables of \(A\) are
\[
 \mathbf L Q(A)\simeq k\otimes_R^{\mathbf L}L_{R/k}.
\]
For the adjunction with trivial algebras compare \cite[\S3.1 and the proof of Theorem~3.4]{PetersenRocaYalin2026Koszul}. We need only that adjunction, and give the argument in this characteristic. Taking the augmentation ideal identifies augmented \(E_\infty\)-algebras with nonunital ones. Indeed on a free object generated by \(M\) the ideal is the sum of \((M^{\otimes r})_{h\Sigma_r}\) for \(r\ge1\), with composition by substitution. This is the free nonunital monad. Both forgetful functors to complexes reflect equivalences and preserve geometric realizations, since the unit splits off in the augmented case. The free simplicial resolutions thus give the identification. A trivial algebra on \(M\) corresponds to the split square-zero algebra \(k\oplus M\). Maps to it from \(R\) over \(k\) are derivations with coefficients in \(M\) via the augmentation. This gives the formula.

By Mandell and Lurie, as in Yuan \cite[v2, Proposition~7.6]{Yuan2023}, the cotangent complex of \(\F_p^X\) over \(\F_p\) vanishes. The map \(k\otimes_{\F_p}\F_p^X\to R\) is an equivalence since extension of scalars commutes with the dual of each finite-dimensional homology group. Base change gives \(L_{R/k}\simeq0\). This uses \(E_\infty\)-cochains. Theorem~\ref{thm:vi4-sch-cotangent} concerns augmented cosimplicial rings.

\emph{The two bar-cobar adjunctions.}
Write \(W=B_\iota A\). By Le Grignou and Roca~i~Lucio \cite[Theorem~6 and Lemma~40]{LeGrignouRoca2023}, \(\Omega_\iota W\to A\) is a cofibrant resolution. Indeed \(0\to W\) is injective, so cobar takes it to a cofibration. The graded algebra on the left is free on \(W\). The extra differential on its generators is decomposable since \(\iota\) starts in arity two. Thus its indecomposables are \(W\) with the bar differential. We have proved \(W\simeq0\).

It remains to compare \(\mathcal L_*(X)=\widehat\Omega_\iota V\) with \(W^\vee\), including the differentials. Use \cite[\S\S3.10--11 and Proposition~68]{LeGrignouRoca2023}. Transposing the counit \(\Omega_\iota W\to V^\vee\) gives a map of \(P\)-coalgebras from \(V\) to the Sweedler dual of \(\Omega_\iota W\). The duality square identifies this target with \(\widehat B_\iota(W^\vee)\). Adjunction now gives a chain map
\[
 \widehat\Omega_\iota V\longrightarrow W^\vee .
\]
On generators it pairs \(v\) with the projection \(W\to A\), since that projection defines the counit. The coaction on the cofree graded coalgebra \(W=C\circ A\) followed by projection on all inputs is the identity. Thus extending the pairing by the \(C\)-algebra operations gives, on graded objects, the product over \(r\ge1\) of
\[
 \Hom_{k[\Sigma_r]}(C(r),V^{\otimes r})\longrightarrow
 \Hom_{k[\Sigma_r]}\bigl(C(r),(A^{\otimes r})^\vee\bigr)
\]
induced by tensor evaluation with the graded signs. On the right we have dualized a direct sum of coinvariants. No division by \(r!\) occurs.

Filter both products by arity at least \(r\). The twists increase arity, so the graded pieces use just the internal differentials. Tensor evaluation is a quasi-isomorphism by K\"unneth and degreewise finiteness. Indeed the homology of \(V\) is bounded below, so only finitely many tuples of degrees contribute to a given degree in a fixed tensor power. Also \(C(r)\) is bounded below and degreewise free over \(k[\Sigma_r]\). In a bar tree every vertex has at least two inputs and the first permutation in its Barratt--Eccles label orders them. A relabeling preserving the decorated tree therefore fixes every leaf. Choosing orbit representatives gives free bases, with the permutation signs absorbed in the translates. Hence internal Hom from \(C(r)\) preserves the quasi-isomorphism. The finite arity quotients now compare by induction, and their projections are degreewise surjective, so their limits compute homotopy limits. This proves \(\mathcal L_*(X)\simeq W^\vee\simeq0\) as complexes.

For the two-sphere the unit induces an isomorphism on mod~\(p\) homology. In particular it cannot be null-homotopic. Its representative gives the asserted nonzero interval class.
\end{proof}

For an integral theory of this kind see the question raised by Antieau \cite[v2, p.~4]{Antieau2023}. The integral rows of the table recover maps by other means.

\emph{Two limits of the field comparison.} We give the arguments of Tome~VI.B with the hypotheses of each comparison. First, for pointed connected spaces assume that \(f\) induces an isomorphism of \emph{discrete} fundamental groups and a rational homology isomorphism of universal covers. Then \(f\) induces an equivalence of schematizations over \(\Q\) \cite[Proposition~25.38 and Theorem~25.39, pp.~1824--1826]{TomeVIB}. Indeed, use CW models, and write \(J\) for the common fundamental group. The cone of the map on rational chains upstairs is a bounded below exact complex of free \(\Q[J]\)-modules. It splits by induction from the bottom degree, so applying \(\Hom_{\Q[J]}(-,V)\) gives an acyclic complex for every representation \(V\). For finite-dimensional \(V\) this gives the cohomology test above, and the test on completions is immediate.

The converse already fails for a finite complex. As in \cite[Theorem~25.39]{TomeVIB}, take the presentation complex \(P\) of Higman's group \cite{Higman1951}
\[
 J=\langle x_i\ (i\in\Z/4)\mid
 x_ix_{i+1}x_i^{-1}=x_{i+1}^2\rangle .
\]
The cellular boundary in degree two is a signed permutation matrix, so \(P\) is integrally acyclic. The group is nontrivial \cite[Proposition~1.7, pp.~6--7]{BridsonHigman}. Indeed the chain of two relations on \(a,b,c\) is the amalgam of the two one-relation groups over \(\langle b\rangle\). In each of the latter the generators have infinite order and their cyclic subgroups meet trivially, as one sees by letting them act by doubling and translation on the rational line. Alternating nonzero powers of the endpoints are therefore reduced in the amalgam. Joining two such chains along their free endpoint groups gives \(J\) with both chains embedded.

In any finite image the generators have odd orders, by conjugacy to their squares. If some order is greater than one, take the least prime \(\ell\) dividing any of the orders, say that of the image of \(x_{i+1}\). The order of \(2\) modulo \(\ell\) divides both \(\ell-1\) and the order of the preceding generator. It is greater than one, contradicting minimality. Now the matrices of a finite-dimensional rational representation on these four generators and their inverses have entries in some \(\Z[1/N]\). A matrix different from the identity would remain different modulo a prime avoiding \(N\) and one nonzero numerator of the difference. Thus all these representations are trivial. The affine completion is trivial too, since finite type affine groups embed in general linear groups and arbitrary affine groups are limits of these. Consequently \(P\to *\) passes the schematic test, although it loses \(J\).

Second, taking sections after schematization need not give a reflective localization. The example and homology calculation are due to GPT-6 Astra \cite[Part~D.8, (D.10)]{ReverseNovember}. See also \cite[Counterexample~36.21, pp.~2239--2240]{TomeVIB}. Let \(S\) denote schematization and \(R\) the base point component of derived global sections. On pointed connected spaces and pointed schematic homotopy types we have \(S\dashv R\) in the homotopy categories \cite[v6, pp.~82--83, Corollary~3.3.6]{Toen2006}. Take a proper field extension \(k/\Q\) and put \(X=K(\Z,2)\). The unit \(\eta_X\) is
\[
 K(\Z,2)\longrightarrow \R\Gamma K(\mathbb G_{\mathrm a},2)
 \simeq K(k,2),
\]
induced by \(1\mapsto1\). Indeed, \(X\) is simply connected and has finitely generated homotopy groups. Its schematization is its affinization \cite[v6, Corollaries~3.3.7--9]{Toen2006}. In To\"en's calculation on pp.~65--66 the delooping argument gives \(K(U(\Z),n)\), as in the unit on p.~66, although the preceding conclusion there prints degree one. Here \(n=2\), the unipotent completion \(U(\Z)\) is \(\mathbb G_{\mathrm a}\), and this sheaf is acyclic on the affine base. In degree-two homology with coefficients in \(k\) the unit induces \(k\to k\otimes_{\Q}k\), \(b\mapsto1\otimes b\), by Hurewicz and change of scalars. For \(a\in k\setminus\Q\) a rational linear functional killing \(1\) and taking \(a\) to \(1\), applied on the first factor, shows that \(a\otimes1\) is missed. Thus the unit fails even the ordinary \(k\)-cohomology test by duality. Schematizing it again cannot give an equivalence.\par For the obstruction on spaces, use this functional followed by \(\Q\subset k\) as an additive map on \(\pi_2\). GPT-6 Astra observed this over an algebraically closed field of characteristic zero. The following adjunction argument is by Codex. Both steps also appear in Tome~VI.B \cite[Counterexample~36.21, pp.~2477--2478]{VIBCovers118}. The resulting class \(u\colon RSX\to RSX\) in \(H^2(K(k,2),k)\) is nonzero, but \(u\eta_X=0\) since the functional kills \(\Z\). Its adjoint \(h\colon SRSX\to SX\) satisfies \(Rh\circ\eta_{RSX}=u\). By naturality \(h\circ S\eta_X\) is adjoint to \(u\eta_X\), hence zero. Thus \(Rh\ne0\) while \(Rh\circ RS\eta_X=0\). A reflection would invert its units.

Three parts of Grothendieck's programme thus have different answers. Over \(\Q\), start at a point and pull back at stage \(i\) the path fibration of \(K(V_i,i+1)\) by a polynomial map, with \(\dim V_i<\infty\). For the limit, Proposition~\ref{prop:vi4-sch-char-zero} computes the homology. Both the points and the tangent spaces have \(i\)-th homotopy group \(V_i\). Indeed in each degree the projection of a stage is a product projection in polynomial coordinates. Taking tangents gives a fibration of simplicial vector spaces with fiber \(K(V_i,i)\). For both towers the assertion follows from the homotopy sequence, since the preceding stage has no homotopy in degrees \(\ge i\), and the degrees needed to compute \(\pi_i\) eventually stabilize. Over a ring \(k\), affine stacks admit homotopy limits. For a finite simplicial set, affinization commutes with change of rings \cite[v6, Corollaire~2.3.5]{Toen2006}. It is over a \emph{field} that the characterization of pointed connected affine stacks by affine unipotent homotopy groups gives affine Postnikov sections \cite[v6, \S2.4]{Toen2006}. The square for \(D\) following Proposition~\ref{prop:vi4-sch-extension} shows why one cannot conclude the same over \(\Z\).

For the integral question on scan~62, the comparison \eqref{eq:vi4-sch-int} holds for connected simplicial abelian groups free of finite rank in each degree. It uses integer-valued polynomials. More generally the numerical cochains of a special numerical space compute its integral cohomology \cite[Lemma~2.7]{Ekedahl2002}. Ekedahl models the pointed connected nilpotent homotopy types of finite type this way, up to numerical homotopy (Theorem~\ref{thm:vi4-sch-ekedahl}). For a connected nilpotent target \(X\) of finite type Horel recovers the mapping space from any \(Y\) by using all functions, with binomial operations, and taking derived maps from \(\Z^X\) to \(\Z^Y\) \cite[Theorems~3.7, 5.4 and~6.1]{Horel2024}.
\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-sch-answers}

All scans are of cote~134-7.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
3, 19--20 & Does the next Postnikov class lift essentially uniquely at each step? Can successive fiberings realize all pointed types with abelian fundamental group? & The tower fails for every sphere \(S^n\) with \(n\ge2\) when each step is classified by a polynomial map (Theorem~\ref{thm:vi4-sch-spheres}). Binomial polynomials suffice for connected nilpotent types of finite type. For the action on \(\pi_2\) see Theorem~\ref{thm:vi4-sch-ekedahl} and the example of \(\mathbb{R}P^2\) below it. \\ \addlinespace[0.35em]
5, 8, 23, 35 & Homotopy types over \(\Z\) are the same as usual homotopy types. & No: Example~\ref{ex:vi4-sch-e}. With special numerical spaces one recovers pointed connected nilpotent types of finite type up to homotopy (Theorem~\ref{thm:vi4-sch-ekedahl}). \\ \addlinespace[0.35em]
10, 43 & Description of the maps \(W(M)\to W(N)\) by \(\widehat\Gamma(M)\). & For finite type \(M\), (9) holds, and (p) holds for flat \(N\). See Proposition~\ref{prop:vi4-sch-modules}(a,d) and the pro-representation following it. Unbounded degrees prevent functoriality of the product, even on free modules. \\ \addlinespace[0.35em]
10 & The exponential identifies \(N\) with the elements \(\xi\) of \(\widehat\Gamma(N)\) with \(\varepsilon(\xi)=1\) and \(\Delta(\xi)=\xi\otimes\xi\). & True for flat \(N\). False for \(N=\Z/2\) over~\(\Z\): Proposition~\ref{prop:vi4-sch-modules}(d). \\ \addlinespace[0.35em]
11--13, 37 & Is the homology of \(X_*(\Z)\) given by \(L(X_*)\)? & Not for \(K(\Z,n)\), for any \(n\ge1\): Theorem~\ref{thm:vi4-sch-linearization}. For a Kan--Postnikov complex with \(\pi_n\) the first nonzero group, surjectivity fails in degree~\(n\). See \hyperref[vi4-sch-integral-pairing]{the pairing} after Corollary~\ref{cor:vi4-sch-never}. \\ \addlinespace[0.35em]
13, 37, 44, 47--48 & How do the tests (23), (24) and \((\mathrm V)\) for \(L_{\mathrm{pt}}\) compare? & The \hyperref[vi4-sch-pro-comparison]{coefficient and pro-module tests} are equivalent and imply the limit test for finite dimensional affine components. All fail in Theorem~\ref{thm:vi4-sch-linearization}. All hold over a field of characteristic zero for the limit of a tower over a point pulling back at step \(i\) the path fibration of \(K(V_i,i+1)\) by a polynomial map, with \(\dim V_i<\infty\) (Proposition~\ref{prop:vi4-sch-char-zero}(a)). Not for all \(X_*\): Example~\ref{ex:vi4-sch-no-tower}(a). \\ \addlinespace[0.35em]
18, 77 & Are the possible definitions of weak equivalences equivalent? & No. See Proposition~\ref{prop:vi4-sch-notions} and the single stage \(K(C(\Z/p),n)\) after Proposition~\ref{prop:vi4-sch-whitehead}. \\ \addlinespace[0.35em]
20--21, 60--61 & Is the integral cohomology of \(G(\Z)\) for a unipotent group \(G\) given by cochains polynomial over \(\Z\)? & For \(\mathbb G_{\mathrm a}\) the \hyperlink{viaadditiveextension}{polynomial classes} in degree two give one \(\Z/p\) per prime power \(p^r\), \(r\ge1\). All die on integral points. See Example~\ref{ex:vi4-sch-e}. Numerical cochains suffice when \(G(\Z)\) is finitely generated, torsion-free and nilpotent \cite[Theorem~5.4(iv)]{Ekedahl2002}. In \(H^2\) the Heisenberg group requires total degree three (Section~\ref{sec:vi4-sch-linearization}). \\ \addlinespace[0.35em]
21 & For the multiplicative monoid of the affine line the integral points have a cohomology group \(H^1\) that is not given by polynomials. & The valuation formula applies to nonzero integers. With \(0\) included, \(H^1=0\) by Correction~\ref{corr:vi4-sch-monoid}. \\ \addlinespace[0.35em]
23 & For complexes with a Kan condition he expects four things: the maps~\eqref{eq:vi4-sch-w} are quasi-isomorphisms for \(k=\Z\); a morphism is a homotopy equivalence if it induces isomorphisms of the homology modules of \(L_{\mathrm{pt}}\); there are homotopy fibers and Postnikov towers; for \(k=\Z\) the isomorphism classes are those of the usual homotopy types. & The first, the second and the fourth are false: Theorem~\ref{thm:vi4-sch-linearization}, Proposition~\ref{prop:vi4-sch-notions}(b), Example~\ref{ex:vi4-sch-e}. With \(L\) one obtains a weak equivalence of simplicial sheaves for Kan--Postnikov complexes over~\(\Z\) by Proposition~\ref{prop:vi4-sch-whitehead}. Affine stacks are closed under homotopy fibers. For pointed connected affine stacks over a field the Postnikov stages are affine as well. Over \(\Z\) the example in Proposition~\ref{prop:vi4-sch-extension}\textup{(b)} has a nonaffine truncation. See Section~\ref{sec:vi4-sch-stacks}. \\ \addlinespace[0.35em]
28--30 & For a schematic Kan complex with \(X_1\) a scheme, is \(\pi_1(X_*(k))\) nilpotent? & Yes over algebraically closed fields and under fppf separatedness over any field. Over perfect fields \'etale separatedness suffices (Theorem~\ref{thm:vi4-sch-pi1}, Corollary~\ref{cor:vi4-sch-pi1}). The class is at most \(\dim X_1\). The \hyperlink{vi4-sch-edge-sheaf}{fppf sheaf} is split unipotent and the edge map smooth. In positive characteristic witnesses may require purely inseparable extensions. The general Kan question over rings remains open here. Formula (H) is \hyperlink{vi4-sch-extra-projection}{an extra condition}, even for a presentation homotopy equivalent to a group nerve. For the quotient above, (G) implies (H) in relative dimension at most one. \\ \addlinespace[0.35em]
31 & Can a commutative group law on affine space over \(\Z\) differ from vector addition up to isomorphism? & Yes in rank two by Example~\ref{ex:vi4-sch-e}. This group is not even a form of the vector group. In rank one every law on the affine line over a domain becomes addition. Over \(\Z/4\) the law \(x+y+2xy\) already gives a different group, p.~\pageref{vi4-sch-affine-line}. \\ \addlinespace[0.35em]
31 & What is the relation between nilpotent discrete groups and the group objects of \(U(\Z)\)? & For a fixed \(c\ge1\), every finitely generated torsion-free nilpotent group of class at most \(c\) is functorially the group of integral points of a smooth affine group scheme over \(\Z\): Theorem~\ref{thm:vi4-sch-nilpotent}. A group law on affine space suffices in class two (Proposition~\ref{prop:vi4-sch-class-two}) and can fail in class three (Theorem~\ref{thm:vi4-sch-class-three}). \\ \addlinespace[0.35em]
34 & Can submersions be characterized by the linearizations? & A test preserved by retracts cannot characterize submersions over a field (Remark~\ref{rem:vi4-sch-submersions}). Flatness and affine-line fibers suffice between affine spaces. Flatness, a section and affine three-space fibers can still fail to give a product in characteristic zero. See the \hyperlink{vi4-sch-extra-projection}{map to the plane} in Section~\ref{sec:vi4-sch-pi1}. \\ \addlinespace[0.35em]
38 & If \(k\ne\Z\), then \(k[X_*(k)]\to L(X_*)\) is practically never a quasi-isomorphism. & Over a field of characteristic zero take the tower from a point pulling back the path fibration of \(K(V_i,i+1)\) at each step by a polynomial map, with \(\dim V_i<\infty\). For its limit the map is a quasi-isomorphism exactly when \(k=\Q\) or all \(V_i=0\) (Proposition~\ref{prop:vi4-sch-char-zero}(b)). For general simplicial bundles over \(\Q\) see Example~\ref{ex:vi4-sch-no-tower}(b). \\ \addlinespace[0.35em]
46 & Is there quasi-coherent cohomology of \(W(M)\) if \(M\) is not projective? & Yes. See Proposition~\ref{prop:vi4-sch-modules}(b) for \(M=\Q\) over \(\Z\). With integral coefficients and \(M\) finitely generated abelian, \(H^1\) detects torsion. For \(M\) finitely presented over \(k\), (21) holds in positive degrees for every \(N\) exactly for projective \(M\). See Section~\ref{sec:vi4-sch-bundles}. \\ \addlinespace[0.35em]
48 & Is the free \(\mathcal O\)-module on \(X_*\) quasi-isomorphic to \(L(X_*)\)? & Even \(K(\mathbb G_{\mathrm a},n)\) over \(\F_p\) fails for both the pro-sheaf and the limit sheaf. For smooth terms the pro-representation does give the same derived Hom into constant pro-objects from quasi-coherent modules. See Section~\ref{sec:vi4-sch-bundles}. \\ \addlinespace[0.35em]
52 & Is \(R\Hom_{\mathcal O}(W(M),W(N))=R\Hom_k(M,N)\)? & The sheaf side computes pure Ext. The comparison is an isomorphism for all \(N\) exactly for flat \(M\). See Proposition~\ref{prop:vi4-sch-modules}(c) and the two arrows of Section~\ref{sec:vi4-sch-bundles}. \\ \addlinespace[0.35em]
55--56 & The homotopy groups of \(X_*(k)\) are those of \(\operatorname{Lie}(X_*)\). Is a Kan condition needed? & Even \hyperref[vi4-lie-horns]{product projections on horns} do not suffice over \(\Z\) or \hyperref[vi4-lie-fields]{finite fields}. See Theorem~\ref{thm:vi4-sch-lie}(a), \hyperref[vi4-lie-two]{the truncated units} and, in characteristic zero for classifying complexes of simplicial unipotent algebraic groups, part~(d). For the distinct complete Lie model see Proposition~\ref{prop:vi4-sch-absolute-lie}. \\ \addlinespace[0.35em]
57 & Which homotopy types can be realized by simplicial unipotent bundles over~\(\Z\)? & The circle occurs. No higher sphere occurs in the principal towers with polynomial classifying maps (Theorem~\ref{thm:vi4-sch-spheres}). The general question for simplicial unipotent bundles remains open here. \\ \addlinespace[0.35em]
57--58 & Is there a small model of \(S^3\) as a simplicial group with a subgroup of the type of \(S^1\) and the quotient \(S^2\)? & Yes. Among free pairs with compatible bases the minimum is one generator in each odd degree for the subgroup and one further generator in each degree \(2,6,10,\dots\) for the group. See Proposition~\ref{prop:vi4-sch-small-s3}. For simplicial unipotent bundles over~\(\Z\) we do not know. \\ \addlinespace[0.35em]
59 & Do source and target describe the homotopy groups of a hemispherical set that does not come from an \(\infty\)-groupoid? & The single loop gives only two classes by that recipe. See the end of Section~\ref{sec:vi4-sch-spheres}. \\ \addlinespace[0.35em]
61 & Does the field \(\F_p\) admit binomial operations? & No, by Proposition~\ref{prop:vi4-sch-binomial-rings}(a). For evaluation of the extended functor there, see \(K(\Z,3)\) in Section~\ref{sec:vi4-sch-stacks}. \\ \addlinespace[0.35em]
61--62 & Homotopy types with binomial polynomials: does every simply connected homotopy type have an essentially unique model? & Yes in finite type (Ekedahl, Horel): Section~\ref{sec:vi4-sch-binomial}. \\ \addlinespace[0.35em]
62 & Is \(\operatorname{Int}(L_*)\to\operatorname{Map}(L_*,\Z)\) a quasi-isomorphism? & Yes, with degeneracies, finite free terms and \(\pi_0=0\). No condition on \(\pi_1\) is needed. With faces alone it can fail even if \(H_0=H_1=0\). See Theorem~\ref{thm:vi4-sch-binomial} and the example following it. For the further question on p.~503 the group ring works naturally. The symmetric algebra works naturally for \(n\geq2\) and for free abelian groups at \(n=1\). The seven cyclic subgroups of \((\Z/2\Z)^3\) obstruct naturality at \(n=1\) in weight three, already for integral cohomology in degree four. \\ \addlinespace[0.35em]
65--66 & What unifies unary operations on rings with unit? & See \hyperref[vi4-sch-operations]{Operations on rings}. The two diagonals are additional data in general. The binomial operations, when they exist, are unique. \\ \addlinespace[0.35em]
66 & When do polyhedral cells give a weak test category? Do their signed chains compute homology? & Test injective presheaves for the first question and representables for the second under \textup{(C1)} and \textup{(C2)}. The examples at the end of Section~\ref{sec:vi4-sch-binomial} separate the tests over \(k\ne0\). \\ \addlinespace[0.35em]
67--69 & Does pointed linearization still have the adjoint \(K\)? How does the unit give the Hurewicz map? & Yes. See Section~\ref{sec:vi4-sch-four}, under \emph{The pointed adjunction and the splitting question} for the reduced adjunction, and \emph{Hurewicz maps, torsors and Postnikov invariants} for the unit, its fiber and the comparison with Whitehead for simply connected spaces. The torus there shows why detecting isomorphisms does not give fullness. \\ \addlinespace[0.35em]
72 & Does the class \(c(X/Y)\) of the torsor of a map \(X\to Y\) give the Postnikov invariants? & For \(X\to P_{n-1}X\), \(n\ge2\), use the reduced homology of the fiber in degree \(n\). See Proposition~\ref{prop:vi4-sch-torsor} and its application below the proof. \\ \addlinespace[0.35em]
73 & Is there a functor \(S\) for the usual homotopy types? & Impossible with simply connected values and binary sums by Proposition~\ref{prop:vi4-sch-moore}(a). \\ \addlinespace[0.35em]
74--76 & Would \(\Pi K\simeq\id\) split \eqref{eq:vi4-sch-uct} naturally? & Yes. For \(n=1\) a projection of the plane rules out a natural splitting. For \(n\ge2\) the quotient vanishes. See Correction~\ref{corr:vi4-sch-splitting}. \\ \addlinespace[0.35em]
77--78, 82--89 & Is there a theory with four functors in which the spheres have their usual homotopy groups? & Impossible with exactness and comparison preserving the indicated products, double loop multiplication and fibers. See Theorem~\ref{thm:vi4-sch-no-total}. \\ \addlinespace[0.35em]
79 & Does the action of integral degrees on the finite homotopy groups of spheres extend continuously to \(\widehat\Z\)? What gives the Galois action for \(\mathbf A^m\setminus\{0\}\)? & Yes. For \(m\ge2\) the degree is the \(m\)-th power of the cyclotomic character. See Proposition~\ref{prop:vi4-sch-profinite}. \\ \addlinespace[0.35em]
90 & The simplicial objects of a topos do not form a model category in a reasonable way, except in special cases. & They do: this was proved by Joyal in 1984, in a letter to Grothendieck; see \cite[Corollary~2.7]{Jardine1987}. \\ \addlinespace[0.35em]
90--91 & The same for the complexes of an abelian category without enough projective or injective objects. & In a Grothendieck category the monomorphisms and the quasi-isomorphisms define a model structure on all complexes \cite[Proposition~3.13]{Beke2000}. \\ \addlinespace[0.35em]
89--90 & Do simplicial bundles have the structure of a cofibration or a fibration category in the sense of Baues? & There are no amalgamated sums of bundles, as he says. All simplicial affine schemes form a closed model category, dual to that of the cosimplicial algebras \cite[Th\'eor\`eme~2.1.2]{Toen2006}. Whether the bundles themselves form a fibration category we do not know. \\ \addlinespace[0.35em]
91 & The operations of integration and cointegration in a homotopy theory depend only on the category of models and its weak equivalences. & This is the starting point of his theory of derivators: Tome~VI.B \cite{TomeVIB}. \\ \addlinespace[0.35em]
92--94 & Is there a natural dual of the Postnikov tower? & No for simply connected types in degree \(n\ge2\). The right adjoint fails even for connected pointed types. See Proposition~\ref{prop:vi4-sch-moore}(b) and its proof. \\ \addlinespace[0.35em]
96 & Are the maps \(\pi_i(X_*(k))\to\underline\pi_i(X_*)(k)\) bijective? & No: Theorem~\ref{thm:vi4-sch-lie}(b). \\ \addlinespace[0.35em]
95--96 & Let \(X_*\to Y_*\) be a weak equivalence of simplicial sheaves whose components are bundles. Is \(X_*(k')\to Y_*(k')\) a weak equivalence for every ring~\(k'\)? & Yes for Kan--Postnikov complexes: Proposition~\ref{prop:vi4-sch-whitehead}. \\ \addlinespace[0.35em]
97 & Are the maps on scan~96 bijective if the homotopy sheaves have no higher cohomology, as a consequence of a spectral sequence for the cointegration? & No in general for ordinary sections. Yes for derived sections of a pointed connected simple object whose Postnikov tower converges. See the argument after Proposition~\ref{prop:vi4-sch-whitehead}. \\ \addlinespace[0.35em]
96 & Are the homotopy sheaves modules over \(\mathcal O\)? & No, even for \hyperref[vi4-lie-two]{\(K(E,2)\) over \(\F_2\)}. Integral affinization of simply connected types of finite type gives \(\mathbb H\)-modules. See Theorem~\ref{thm:vi4-sch-toen} and the example of \(K(\Z,2)\) there. \\ \addlinespace[0.35em]
99, 102--104 & Does one get the same homotopy category if one admits all simplicial affine schemes, for instance finite disjoint unions of affine spaces as components, with cohomological equivalences? & Over a field, yes for \(H^0=k\) and arbitrary ranks, even testing every cartesian quasi-coherent module on the target. See the comparison after Proposition~\ref{prop:vi4-sch-replacement}. Part~(b) obstructs the unrestricted assertion. The two lines joined by an edge show that asphericity of the components alone is insufficient. \\ \addlinespace[0.35em]
100--101 & Does the linearization functor take weak equivalences to weak equivalences, and is the converse true (``third main test'')? & Yes for Kan--Postnikov complexes over~\(\Z\), if the weak equivalences are those of simplicial sheaves: Proposition~\ref{prop:vi4-sch-whitehead}. The forward implication holds over~\(\Z\) for finite free components. For \(W(\Z/p)\) the two linear tests already differ. For free modules on simplicial sheaves the forward implication is general. The converse holds over \(\Z\) when both objects are simply connected: Theorem~\ref{thm:vi4-sch-free-modules}. \\ \addlinespace[0.35em]
102 & Without an assumption of \(1\)-connectedness one should admit twisted coefficients. & For pointed connected simplicial sheaves test \(\pi_1\) and integral homology of universal covers, after Theorem~\ref{thm:vi4-sch-free-modules}. For affine schemes distinguish testing modules on the target from identifying the categories of modules. See the localization and schematization comparisons in Section~\ref{sec:vi4-sch-stacks}. \\ \addlinespace[0.35em]
106--110 & Are the spectra of \(k\oplus k[-n]\) spheres? & For \(n\ge1\) they give the proposed reduced homology object. Over \(\Z\) or \(\F_p\) their functions are not quasi-isomorphic to the ordinary cochains. Over \(\Q\) see the minimal model before Proposition~\ref{prop:vi4-sch-infinitesimal}. \\ \addlinespace[0.35em]
111--113 & Does formula~(18), the total complex of the Lie complexes of the components of \(S(k,n)\), give the homotopy groups of the sphere? & Over \(\Q\) it gives rational homotopy. Over \(\F_p\) for \(n\ge2\) the sum gives Rector's first page and a shifted copy as graded vector spaces. See Theorem~\ref{thm:vi4-sch-bm} and Proposition~\ref{prop:vi4-sch-two-copies}. Over \(\Z\) the circle has extra degree-zero classes by Proposition~\ref{prop:vi4-sch-circle}. \\ \addlinespace[0.35em]
112 & In the bicomplex of formula~(18), has one to take sums or products? Does the homology vanish in negative degrees? & Both agree within each weight by Lemma~\ref{lem:vi4-sch-weights}, but differ already for the integral circle. Below \(n-1\) both vanish in homology over \(\F_p\) and \(\Z\). See Theorem~\ref{thm:vi4-sch-bm} and the argument after Proposition~\ref{prop:vi4-sch-circle}. \\ \addlinespace[0.35em]
111--113 & Do cotangent complexes of models of the usual spheres over \(\Z\) give their homotopy groups? & For a cofibrant degreewise polynomial model of the augmented cosimplicial cochains, the cotangent complex at the section has uniquely divisible cohomology (Theorem~\ref{thm:vi4-sch-cotangent}). This misses even the integral group in the dimension of the sphere. \\ \addlinespace[0.35em]
113 & Is there a reasonable derived category whose models are the objects of mixed variance? & Yes, derived commutative algebras with the direct sum test \cite[v6, Corollary~5.29]{BrantnerCamposNuiten2025}. Resolutions at each fixed \(n\) need not pass it. See the example at the end of Section~\ref{sec:vi4-sch-infinitesimal}. \\
\end{longtable}}

%% file: 12_linearization.tex
\chapter{Linearization}\label{ch:vi4-linearization}

\section{The question}\label{sec:vi4-lin-question}

A weak test category \(A\) has the property that the presheaves of sets on~\(A\) model all homotopy types. Towards the end of \emph{Pursuing Stacks} Grothendieck asks for the linear counterpart. Let \(k\) be a commutative ring. A presheaf of \(k\)-modules on \(A\) has a homology, which is a complex of \(k\)-modules up to quasi-isomorphism. It is given by the functor
\[
  LH_{\bullet}(A, -) \;=\; \mathbb{L}p_{A!}^k \colon \PSh_k(A) \longrightarrow D_{\ge 0}(k)
\]
of Chapter~\ref{ch:vi4-abelianization} (Theorem~\ref{thm:vi4-ab-integrator}). Let \(W_k\) be the class of the morphisms that this functor makes invertible. Do the presheaves of \(k\)-modules, up to these morphisms, model all complexes? In other words, is
\begin{equation}\label{eq:vi4-lin-question-presheaves}
  \PSh_k(A)[W_k^{-1}] \longrightarrow D_{\ge 0}(k)
\end{equation}
an equivalence of categories for every weak test category \(A\) and every commutative ring~\(k\)? In the typescript, for \(k=\Z\), he suspects that this is so for test categories, and perhaps for all weak test categories \cite[cote~134-8, scans~5 and~6, pp.~558--559]{GrothCote134-8}. In the notes at the end of the folder he returns to the question \cite[cote~134-8, scans~43--59 and~84]{GrothCote134-8}.

The notes give more than one formulation. On scan~47, folio~46, Grothendieck takes abelian groups as coefficients. He asks for the homology of the constant object with value \(l\) to be \(l\) in degree zero, for variable \(l\). On scan~48 he passes to \(k\)-modules, inserts \(k\)-bilinearity by the tensor product and writes \(\kappa(U)=U\otimes_k\Z_{\mathcal M}\). Yet in condition~(c) he still writes \(\kappa(\Z)\) and \(\Z\) \cite[scans~47--48]{GrothCote134-8}. For general \(k\) we read these as \(\kappa(k)\) and \(k\), as in (iii) on scan~55. We write \(\mathbf 1\) for the unit of \(\mathcal M\). This gives the following four conditions on the abelian category \(\mathcal M\) with its symmetric \(k\)-bilinear tensor product.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(\kappa\) preserves small limits, or equivalently has a left adjoint~\(\varphi\), the homology in degree zero.
\item There are enough projective objects in \(\mathcal{M}\). So \(\varphi\) has a derived functor \(\mathbb{L}\varphi\) with values in \(D_{\ge0}(k)\).
\item The homology of the unit is \(k\) in degree zero (``global acyclicity'').
\item There is a monomorphism \(\mathbf{1}\to J\) such that for every object \(X\) the morphism \(X\to J\otimes X\) is a monomorphism and \(\mathbb{L}\varphi(J\otimes X)=0\) (``test hypothesis'').
\end{enumerate}
For presheaves one sees how (d) arose by comparing scans~45 and~48. On scan~45 the augmented object is \(J\) and the complementary summand is \(J^+\). On scan~48 the kernel of the augmentation has become \(J\). In this last notation let \(I\) be a presheaf of sets with two sections \(e_0,e_1\). The first section splits \(k[I]\to k\), giving
\[
  k[I]= k\oplus J,\qquad
  e_0=(1,0),\qquad e_1=(1,e_1-e_0).
\]
If the sections differ at every object, \(e_1-e_0\) is a basis element of the kernel at each object. This proves the monomorphism assertion even after tensoring. The vanishing in (d) requires a homology calculation on the products of \(I\) with representables, given in case~\textup{(b)} of Theorem~\ref{thm:vi4-lin-test}.

On scan~49 Grothendieck observes that (a) to (c) only involve the unit, and puts a question mark beside the proposed theorem. He asks whether under the assumptions (a) to (d) the functor \(\mathcal{M}[W^{-1}]\to D_{\ge0}(k)\) is an equivalence, where \(W\) consists of the morphisms that \(\mathbb{L}\varphi\) makes invertible.

His argument is on scans~50 to~59. He chooses an exact functor \(\lambda_!\colon\mathcal{M}\to\Ch_{\ge0}(k)\) that computes \(\mathbb{L}\varphi\) and has an exact right adjoint~\(\lambda^*\). It would be enough to know that \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism for every complex~\(C\). For a module \(U\) in degree zero \(\lambda^*(U)\) is \(\kappa(U)\), and the statement follows from~(c), because the terms of \(\lambda_!(\mathbf{1})\) are flat, a condition that he adds on scan~55. He reduces the general case to complexes of projective modules that are homotopic to zero (scan~53). At the foot of scan~55 he marks the contractible case as still to be proved. On scans~56 to~59 he tries to deduce it from the interval, by a morphism from \(J\) to the image under \(\lambda^*\) of a complex \(k\to k\) with the identity as differential. This is indeed the critical point. For presheaves on a weak test category the statement is true (Theorem~\ref{cor:vi4-lin-raw-test}). In general it can fail for the complex \(k\to k\), even if the functor \(\mathcal{M}[W^{-1}]\to D_{\ge0}(k)\) is an equivalence (Theorem~\ref{thm:vi4-lin-choice}). So with the functor \(\lambda_!\) among the assumptions his theorem is right (Corollary~\ref{cor:vi4-lin-second-list}), but this argument does not prove it.

There is a second question beside this one. It is raised in the July letter to Breen (Chapter~\ref{ch:vi4-letters-to-breen}) and on scans~121--125 of cote~134-6 \cite{GrothCote134-6}. A complex of modules contains less than a homotopy type. What is lost, and which structure must be added to find the homotopy type again?

\subsection*{What was known}

For \(A=\Delta\) the answer to the first question is yes, already before one inverts anything: by the theorem of Dold and Kan \cite[Theorem~1.9, pp.~57--60]{Dold1958}, \cite[Theorems~8.1--8.2, pp.~339--340 and~342--344]{Kan1958Functors} the presheaves of \(k\)-modules on \(\Delta\) are the complexes in degrees~\(\ge0\). Brown and Higgins proved the same for cubical modules with connections \cite{BrownHiggins2002}. L\'eo Hubert developed the theory of integrators in a thesis \cite{Hubert2025} and in \cite{Hubert2026}, and proved the equivalence for the test categories of Whitehead type, among them \(\Delta^n\), \(\Theta_n\) and~\(\Theta\). These are the test categories for which a morphism of presheaves of abelian groups is a homology isomorphism if and only if the underlying morphism of presheaves of sets is a weak equivalence. Not every test category has this property (Proposition~\ref{prop:vi4-ab-whitehead-comparison}). For some other categories, among them the monomorphisms of~\(\Delta\) and the cubes without connections, the thesis obtains the equivalence by a calculation with one integrator (see Section~\ref{sec:vi4-lin-raw-ranges}). For presheaves of groupoids instead of modules the corresponding theorem for weak test categories is due to Guetta \cite[Theorem~7.11 and Corollary~7.13]{Guetta2025}. Cisinski and Maltsiniotis proved that the monoid of the non-decreasing maps \(\mathbb N\to\mathbb N\) is a test category \cite[Exemple~3.16]{CisinskiMaltsiniotis2011}, and Carcac\'ia-Campos constructed other monoids whose sets with an operation model all homotopy types \cite[\S\S5.2, 5.4--5.5]{CarcaciaCampos2026}. With the theorem of this chapter it follows, for the monoid \(M\) of Cisinski and Maltsiniotis, that the right modules over the one ring \(k[M]\), up to the homomorphisms that induce isomorphisms on \(\Tor_n^{k[M]}(-,k)\) for all~\(n\), are the complexes of \(k\)-modules in degrees~\(\ge0\).

For the second question, Theorem~\ref{thm:vi4-linear-counterexample} of Chapter~\ref{ch:vi4-letters-to-breen} shows that the derived category of the complexes with locally constant cohomology, with its tensor product and its fiber functor, does not distinguish \(S^3\cup_{\eta_3\eta_4}e^6\) from \(S^3\vee S^6\). For connected nilpotent spaces of finite type one can recover the homotopy type using the work of Mandell on cochain algebras \cite{Mandell2006} or of Horel on cosimplicial binomial rings \cite{Horel2024}. For the simply connected case compare To\"en on affine stacks and cosimplicial commutative rings \cite{Toen2006,Toen2020,Toen2023}.

\subsection*{The results of the chapter}

The proof for weak test categories is that of Claude Opus 5.5 in the paper by GPT-6 Astra and Claude Opus 5.5 \cite[Theorem~1.3]{Linearization2026}. See also their Theorem~1.9 and Corollary~1.10 for the comparison using chains. Claude Fable 5.2 rewrote the abstract, opening and closing remarks of that paper on 5~December 2026. For the division of the mathematical work see its concluding account, \emph{Method and records}. We give different, often shorter proofs in the later sections.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The theorem} (Sections~\ref{sec:vi4-lin-setup}--\ref{sec:vi4-lin-embedding}). The answer to the first question is yes, for every weak test category \(A\) and every commutative ring~\(k\) (Theorem~\ref{thm:vi4-lin-test}). In the general setting the answer is yes if \(\mathcal{M}\) is locally presentable and if (c) holds for all constant objects~\(\kappa(V)\), not only for the unit (Corollary~\ref{cor:vi4-lin-chains}).
\item \emph{The axioms alone} (Sections~\ref{sec:vi4-lin-two-component}--\ref{sec:vi4-lin-unitization}). The four assumptions on scan~48 do not imply the statement. Over every field there is a category that satisfies all of them and for which the functor is not full (Theorem~\ref{thm:vi4-lin-counterexample}). The reason is that (c) holds for the unit but not for all constant objects. If the functor \(\kappa(V)\otimes-\) is exact for every free module \(V\), then the four assumptions are sufficient (Corollary~\ref{cor:vi4-lin-literal}).
\item \emph{What the axioms imply} (Sections~\ref{sec:vi4-lin-low-degree}--\ref{sec:vi4-lin-coherent}). Suppose that (c) holds for all constant objects. The functor \(\mathcal{M}[W^{-1}]\to D_{\ge0}(k)\) is then bijective on the morphisms to all objects with bounded homology, without a condition on infinite sums (Theorem~\ref{thm:vi4-lin-bounded-all-rings}). It is an equivalence if and only if countable direct sums exist in \(\mathcal{M}[W^{-1}]\) (Proposition~\ref{prop:vi4-lin-intrinsic-coproducts}). This is so if countable direct sums in \(\mathcal{M}\) are exact, and under several other conditions (Theorem~\ref{thm:vi4-lin-positive}). In all cases one obtains at the same time an equivalence of \(\infty\)-categories (Theorem~\ref{thm:vi4-lin-coherent}).
\item \emph{The functor in the opposite direction} (Sections~\ref{sec:vi4-lin-raw}--\ref{sec:vi4-lin-raw-boundaries}). With an exact functor \(\lambda_!\) and its right adjoint \(\lambda^*\) among the assumptions, as on scan~55, the statement is true (Corollary~\ref{cor:vi4-lin-second-list}). His other claim is that \(\lambda^*\) itself is the inverse. This is true for presheaves on every weak test category, over every ring and for every integrator (Theorem~\ref{cor:vi4-lin-raw-test}). In the general setting it is true if \(k\) is a field or \(k=\Z\), and for many other rings (Theorem~\ref{thm:vi4-lin-raw-disk-bound}), but not for all rings (Theorem~\ref{thm:vi4-lin-choice}).
\item \emph{What is lost} (Section~\ref{sec:vi4-lin-beyond}). The complex of a homotopy type does not determine the homotopy type, not even together with the tensor product on local systems (Theorem~\ref{thm:vi4-linear-counterexample}). With the diagonal the answer depends on which objects and weak equivalences one allows (Theorems~\ref{thm:vi4-lin-additive-diagonal} and~\ref{thm:vi4-lin-diagonal}). We compare the structures that one can add to it: algebras of cochains in the work of Mandell and cosimplicial binomial rings in the work of Horel (Theorem~\ref{thm:vi4-lin-integral-models}), alongside affine stacks in the work of To\"en (Chapter~\ref{ch:vi4-schematization}, Theorem~\ref{thm:vi4-sch-toen}).
\end{enumerate}

A reader who wants the proof of the theorem finds it in Sections~\ref{sec:vi4-lin-setup} to~\ref{sec:vi4-lin-embedding}. The later sections are not used there. Section~\ref{sec:vi4-lin-answers} lists all of Grothendieck's questions and uncertain statements from these scans with their answers, and what remains open.

\section{The setting}\label{sec:vi4-lin-setup}

We fix the notation for the whole chapter. Let \(k\) be a commutative ring. We make precise the setting in which we use scans~47--49 of \cite[cote~134-8]{GrothCote134-8}. We assume that the abelian \(k\)-linear category \(\mathcal{M}\) has enough projectives and has all small limits and colimits. This last convention is ours. A marginal note on scan~48 mentions limits with an uncertain direction. Condition~(a) concerns the particular diagrams obtained by applying \(\kappa\) to diagrams of modules. There is an exact functor \(\kappa\) from the \(k\)-modules to \(\mathcal{M}\) with a left and a right adjoint,
\[
  \kappa \colon \Mod_k \longrightarrow \mathcal{M}, \qquad \varphi \dashv \kappa \dashv \psi,
\]
and the three functors are \(k\)-linear. Finally there is a \(k\)-bilinear tensor product on \(\mathcal{M}\), associative and symmetric, with a unit~\(\mathbf{1}\). It is compatible with that of the modules: there are natural isomorphisms
\[
  \kappa V \otimes \kappa W \xrightarrow{\;\sim\;} \kappa(V \otimes_k W),
  \qquad \kappa k \xrightarrow{\;\sim\;} \mathbf{1},
\]
which respect associativity, symmetry and units. We call the objects \(\kappa V\) constant.

For a \(k\)-module \(V\) and an object \(X\) let \(V\odot X\) be the object with
\[
 \Hom_{\mathcal{M}}(V\odot X,Y)=\Hom_k(V,\Hom_{\mathcal{M}}(X,Y))\qquad\text{for all }Y.
\]
If \(V\) is free, it is a direct sum of copies of~\(X\), one for every element of a basis. For the unit one has \(V\odot\mathbf{1}=\kappa V\), because both sides are left adjoint to \(\psi=\Hom_{\mathcal{M}}(\mathbf{1},-)\). For other objects \(X\) we do not assume that \(\kappa(V)\otimes X\) is \(V\odot X\), and we do not assume that the tensor product is exact in any sense.

Why does (a) give the left adjoint? The category to which Freyd's special adjoint functor theorem applies is \(\Mod_k\), the source of \(\kappa\) \cite[Ch.~3, \S M, p.~89]{Freyd1964}. It is complete, the submodules of any module form a set, and \(E=\Hom_{\Z}(k,\Q/\Z)\) is a cogenerator. Indeed an additive character of a cyclic subgroup separating a given nonzero element extends to the whole module since \(\Q/\Z\) is divisible, and such characters correspond to \(k\)-linear maps to \(E\). There is always a map \(X\to\kappa(0)\).

Here is the size argument, as in the discussion of (a) by Codex (OpenAI GPT-6.3 Astra, Ultra) in the manuscript of Tome~VI.B, Chapter~41, \emph{The limit condition on the copower}. Given \(f\colon X\to\kappa U\), intersect all submodules through which \(f\) factors after application of \(\kappa\). Preservation of limits gives a factorization \(f'\colon X\to\kappa U'\) through the intersection. Distinct \(h\colon U'\to E\) give distinct \((\kappa h)f'\), for otherwise their equalizer would give a smaller submodule. Hence \(U'\) embeds in \(E^{\Hom_{\mathcal M}(X,\kappa E)}\) by evaluation, using zero on unused coordinates. The submodules of this product with their maps from \(X\) after application of \(\kappa\) thus supply a set of pairs mapping to every pair \((U,f)\). Take their product and pass once more to the least submodule. This pair still maps to every pair and the equalizer argument makes the map unique. It represents \(\Hom_{\mathcal M}(X,\kappa -)\), as required.

In the formulation on scan~55 it suffices to preserve products and monomorphisms. Indeed the copower \(\kappa\) is already right exact, being left adjoint to \(\psi\). Preservation of monomorphisms makes it exact, and products and kernels give all small limits. This proves exactness under (a) even though the word \emph{exact} by \(\kappa\) is crossed out on scan~47. In particular \(\varphi\) preserves projectives. The preservation of limits here says nothing about exactness of arbitrary inverse limits in \(\mathcal M\).

For an object \(X\) of \(\mathcal{M}\), or a complex in degrees \(\ge0\), we write \(F(X)=\mathbb{L}\varphi(X)\). It is computed by a projective resolution, and we call it the homology of~\(X\). The object \(X\) is \emph{acyclic} if \(F(X)=0\). Differentials lower the degree, and \(D_{\ge0}(k)\) is the full subcategory of \(D(\Mod_k)\) of the complexes without homology in negative degrees. Let
\[
  W \;=\; \{ f \in \Fl(\mathcal{M}) : \mathbb{L}\varphi(f) \text{ is an isomorphism in } D_{\ge 0}(k) \},
  \qquad \mathcal{C} \;=\; \mathcal{M}[W^{-1}].
\]

In the notation of this chapter the condition on variable \(l\) on scan~47 becomes
\begin{equation}\label{eq:vi4-lin-scalar-normalization}
  \mathbb{L}\varphi(\kappa V) \longrightarrow V[0]
  \quad\text{is an isomorphism in \(D_{\ge 0}(k)\) for every \(k\)-module \(V\).}
\end{equation}
We call it the \emph{scalar normalization}. In the list of the assumptions (a) to~(d) on scan~48 condition~(c) is only the special case \(V=k\), the \emph{unit normalization}:
\begin{equation}\label{eq:vi4-lin-unit-normalization}
  \mathbb{L}\varphi(\kappa k) \longrightarrow k[0]
  \quad\text{is an isomorphism in \(D_{\ge 0}(k)\).}
\end{equation}
Condition~(d) is the \emph{interval condition}. It asks for a monomorphism \(\alpha \colon \mathbf{1} \to J\) such that for every object \(X\)
\begin{equation}\label{eq:vi4-lin-interval}
  X \simeq \mathbf{1} \otimes X \xrightarrow{\;\alpha \otimes 1\;} J \otimes X
  \quad\text{is a monomorphism}, \qquad \mathbb{L}\varphi(J \otimes X) = 0.
\end{equation}
By \emph{the scalar and interval hypotheses} we mean everything above except the two normalizations \eqref{eq:vi4-lin-scalar-normalization} and \eqref{eq:vi4-lin-unit-normalization}. Which of these is assumed will always be said. The question on scan~49 is whether under the assumptions (a) to~(d)
\begin{equation}\label{eq:vi4-lin-question}
  \mathcal{M}[W^{-1}] \longrightarrow D_{\ge 0}(k)
  \quad\text{is an equivalence.}
\end{equation}

\begin{remark}\label{rem:vi4-lin-suspension-hypothesis}
Since \(X\to J\otimes X\) is a monomorphism, its cokernel can serve as a suspension of~\(X\). It is \((\Coker \alpha) \otimes X\) if tensoring with \(X\) is right exact. We assume this only where the suspension is used in this form, in the last statement of Corollary~\ref{cor:vi4-lin-chains} and in Corollary~\ref{cor:vi4-lin-explicit-object}.
\end{remark}

\begin{remark}\label{rem:vi4-lin-free-scalars}
For a free module \(V\) with the basis \((v_i)\) the homology in degree zero does not see a difference between \(\kappa(V)\otimes X\) and \(V\odot X\). The morphisms \(X\simeq\mathbf{1}\otimes X\to\kappa(V)\otimes X\) defined by the elements \(v_i\) give a map
\[
  s\colon V\otimes_k\varphi(X)\longrightarrow\varphi(\kappa(V)\otimes X),
\]
and \(s\) is an isomorphism. It has a left inverse, the adjoint of \(\kappa(V)\otimes X\to\kappa(V)\otimes\kappa\varphi(X)\simeq\kappa(V\otimes_k\varphi(X))\). To see that it is surjective, let \(g\colon\kappa(V)\otimes X\to\kappa(U)\) be a morphism that vanishes on the given copies of~\(X\). Let \(\delta\colon V\to V\otimes_kV\) be the map \(v_i\mapsto v_i\otimes v_i\), and let \(h\colon\kappa(V)\otimes X\to\kappa(V\otimes_kU)\) be the composite of \(\kappa(\delta)\otimes1\) and \(1\otimes g\). The \(i\)-th coordinate of~\(h\) is the restriction of \(g\) to the \(i\)-th copy of \(X\), composed with a projection, so it is zero. By adjunction \(h\) is a map from \(\varphi(\kappa(V)\otimes X)\) to \(V\otimes_kU\) all of whose coordinates vanish, and therefore \(h=0\). The map \(v_i\otimes u\mapsto u\) takes \(h\) to~\(g\). So \(g=0\). For \(X=\mathbf{1}\) this gives \(\varphi\kappa(V)=V\otimes_k\varphi\kappa(k)\), so in degree zero the condition on the unit is enough for the free modules. For the higher homology this is false. In Theorem~\ref{thm:vi4-lin-counterexample} the homology of the unit is zero in degree~\(3\), and that of \(\kappa(V)\) is \(V^{**}/V\).
\end{remark}

On scan~47 Grothendieck calls an object \(X\) aspheric if the unit \(X\to\kappa\varphi(X)\) belongs to~\(W\). Under the condition \eqref{eq:vi4-lin-scalar-normalization} this means that \(L_i\varphi(X)=0\) for all \(i>0\), because \(F\) takes the unit to the projection of \(F(X)\) onto its homology in degree zero.

In the presheaf specialization \(\mathcal{M} = \PSh_k(A) = \Fun(A^{\op}, \Mod_k)\) for a small category \(A\), the homology of \(A\) with coefficients in \(X \in \PSh_k(A)\) is \(LH_{\bullet}(A, X) = \mathbb{L}p_{A!}^k(X)\) (Section~\ref{sec:vi4-ab-integrators}), where \(\kappa = p_A^*\) is the constant presheaf functor and \(\varphi = p_{A!}^k = \colim_{A^{\op}}\). Recall from Chapter~\ref{ch:vi4-test-categories} (Definition~\ref{def:vi4-weak-test}) that for a presheaf of sets \(Y \in \PSh(A)\), \(i_A(Y) = A/Y\) is its category of elements, with right adjoint \(i_A^* \colon \Cat \to \PSh(A)\), \(i_A^*(B)(a) = \Hom_{\Cat}(A/a, B)\), and that \(A\) is a \emph{weak test category} if \(i_A^*(B) \in \PSh(A)\) is aspheric for every small category \(B\) with a final object (which implies that \(A\) itself is aspheric).

\section{Every complex comes from an object}\label{sec:vi4-lin-chains}

The idea of the proof is this. An object of \(\mathcal{M}\) is a complex concentrated in degree zero, and the homology of a complex in \(\mathcal{M}\) is defined by the same functor \(\mathbb{L}\varphi\). We show that the complexes contribute nothing new: every complex is connected with an object by morphisms that are isomorphisms on homology. For a complex \(X_1\xrightarrow{d}X_0\) of length one the object is a mapping cone. If \(X_1\) is embedded in an object \(IX_1\) without homology, take the quotient of \(X_0\oplus IX_1\) by the image of \(X_1\) under \((d,-\iota)\). For a longer complex the same step is applied from the top down. For a complex that does not end the step has to be repeated infinitely often, and one passes to a colimit. For this one needs that a colimit of objects of the form \(IX\) again has no homology. This is the only condition on infinite constructions in the proof, and it holds for presheaves.

The complexes themselves are easily compared with \(D_{\ge0}(k)\), because \(\kappa\) embeds \(D_{\ge0}(k)\) into the derived category of \(\mathcal{M}\) as the right adjoint of~\(\mathbb{L}\varphi\).

Let \(\Ch_{\ge0}(\mathcal{M})\) be the category of complexes in degrees \(\ge0\), let
\(F(X)\) be the derived functor of a complex \(X\), computed by a projective
resolution, and let \(W_\bullet\) be the class of morphisms of complexes
which \(F\) inverts; it contains the quasi-isomorphisms.
A \emph{cone functor} on \(\mathcal{M}\) is a functor
\(I\colon\mathcal{M}\to\mathcal{M}\) with \(I(0)=0\) and a natural
monomorphism \(\iota_X\colon X\to IX\). An interval gives the cone functor
\(J\otimes-\), with \(\iota=\alpha\otimes1\). We take limit ordinals to be nonzero. For such an ordinal
\(\lambda\), a \emph{chain of length \(\lambda\)} in \(\mathcal{M}\) is a
functor \(X\colon\lambda\to\mathcal{M}\).

\begin{theorem}\label{thm:vi4-lin-chains}
Let \(k\) be a commutative ring, let \(\mathcal{M}\) be an abelian category with
enough projectives, and let
\(\varphi:\mathcal{M}\rightleftarrows\Mod_k:\kappa\) be an
adjunction with \(\kappa\) exact which satisfies
\eqref{eq:vi4-lin-scalar-normalization}. Let \(I\) be a cone functor on \(\mathcal{M}\).
Suppose that there is a limit ordinal \(\lambda\) such that \(\mathcal{M}\) has
colimits of chains of every limit length \(\beta\le\lambda\) and
\(\operatorname{colim}_{\beta<\lambda}IX_\beta\) is acyclic for every
chain \(X\) of length \(\lambda\). Then \(F:\mathcal C\to D_{\ge0}(k)\) is an
equivalence, and it induces an equivalence of \(\infty\)-categories
\(N(\mathcal{M})[W^{-1}]_\infty\simeq\mathcal D_{\ge0}(k)\).
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{corollary}\label{cor:vi4-lin-chains}
Let \(\mathcal{M}\) and \(\varphi\dashv\kappa\) be as in
Theorem~\ref{thm:vi4-lin-chains}, let \(\mathcal{M}\) be cocomplete, and let \(I\) be a
cone functor whose values are acyclic. The conclusion of
Theorem~\ref{thm:vi4-lin-chains} holds in each of the following cases:
\begin{enumerate}[label=(\roman*)]
\item \(I\) commutes with colimits of chains of some limit length;
\item \(\mathcal{M}\) is locally presentable.
\end{enumerate}
Under the scalar and interval hypotheses and
\eqref{eq:vi4-lin-scalar-normalization}, case (i) holds for \(I=J\otimes-\)
when \(J\otimes-\) commutes with colimits of sequences, in particular
when the tensor product is right exact and \(Q\otimes-\) preserves
countable coproducts, where \(Q=\Coker\alpha\).
\end{corollary}

\sourcecredit{Proved in \cite{Linearization2026}.}

\subsection{The realization of a complex}

In this subsection \(\mathcal{M}\), \(\varphi\dashv\kappa\), \(I\) and \(\lambda\) are as in Theorem~\ref{thm:vi4-lin-chains}.

For a complex \(X\) let \(\mathcal S(X)\) be the category of sequences
\(T=(T_n)_{n\ge0}\) of objects of \(\mathcal{M}\) with morphisms
\(a_n:T_{n+1}\to X_n\) such that \(d\,a_n=0\) for \(n\ge1\). Put
\[
 \Psi(T)_n=\Coker\bigl(T_{n+1}\xrightarrow{(a_n,-\iota)}
                       X_n\oplus IT_{n+1}\bigr).
\]
The morphism \(\Psi(T)_{n+1}\to X_n\) is \(d\) on \(X_{n+1}\) and zero on
\(IT_{n+2}\). It is well defined because \(d\,a_{n+1}=0\), and its
composite with \(d\) is zero, so \(\Psi\) is an endofunctor of
\(\mathcal S(X)\). Starting with \(T^{(0)}=0\), define \(T^{(\beta)}\) for
\(\beta\le\lambda\) by \(T^{(\beta+1)}=\Psi(T^{(\beta)})\) and by colimits
at limit ordinals. The map \(T^{(0)}\to T^{(1)}\) is zero, and the other
transition maps are obtained by applying \(\Psi\) and passing to
colimits. Let \(T=T(X)=T^{(\lambda)}\) and, for \(n\ge1\),
\(A_n=\operatorname{colim}_{\beta<\lambda}IT^{(\beta)}_n\), which is
acyclic by hypothesis. Since cokernels commute with colimits,
\[
 T_n=\operatorname{colim}_{\beta<\lambda}T^{(\beta+1)}_n
    =\Coker\bigl(T_{n+1}\xrightarrow{(a_n,-\iota)}X_n\oplus A_{n+1}\bigr),
\]
where \(\iota:T_{n+1}\to A_{n+1}\) is the colimit of the maps \(\iota\). It
is a monomorphism, because its composite with the canonical map
\(A_{n+1}\to IT_{n+1}\) is \(\iota_{T_{n+1}}\). So the sequences
\begin{equation}\label{eq:vi4-lin-chain-ses}
 0\longrightarrow T_{n+1}\xrightarrow{(a_n,-\iota)}X_n\oplus A_{n+1}
  \xrightarrow{\ \pi_n\ }T_n\longrightarrow0,\qquad n\ge0,
\end{equation}
are exact, and natural in \(X\). The restriction of
\(a_{n-1}:T_n\to X_{n-1}\) along \(\pi_n\) is \(d\) on \(X_n\) and zero on
\(A_{n+1}\). Put \(R(X)=T_0(X)\).

\begin{lemma}\label{lem:vi4-lin-chain-realization}
There are morphisms of complexes \(R(X)[0]\leftarrow\mathbb B(X)\to X\),
natural in \(X\), which both belong to \(W_\bullet\). If \(X_n=0\) for
\(n\ge1\), then \(R(X)=X_0\).
\end{lemma}

\begin{proof}
Let \(\mathbb B(X)_n=X_n\oplus A_{n+1}\), with the differential
\(\mathbb B(X)_n\xrightarrow{\pi_n}T_n\xrightarrow{(a_{n-1},-\iota)}
\mathbb B(X)_{n-1}\). By \eqref{eq:vi4-lin-chain-ses} this is a complex,
exact in positive degrees, and \(\pi_0:\mathbb B(X)\to T_0[0]\) is a
quasi-isomorphism. The projections \(\mathbb B(X)_n\to X_n\) form a
morphism of complexes, by the description of \(a_{n-1}\pi_n\). They are
degreewise split epimorphisms, and their kernel is a complex with the
acyclic terms \(A_{n+1}\). A complex \(K\) in degrees \(\ge0\) with acyclic
terms has \(F(K)=0\): in a Cartan--Eilenberg resolution
\(P_{\bullet\bullet}\) of \(K\) the columns of \(\varphi(P_{\bullet\bullet})\)
are exact, hence so is its total complex. So
\(F(\mathbb B(X))\to F(X)\) is an isomorphism. If \(X_n=0\) for \(n\ge1\),
then by induction \(T^{(\beta)}_n=0\) for \(n\ge1\) and every \(\beta\),
since \(I(0)=0\); so \(A_n=0\) and \(T_0=X_0\).
\end{proof}

\subsection{Proofs}

The first lemma compares complexes in \(\mathcal{M}\) with \(D_{\ge0}(k)\). It does not use a cone functor.

\begin{lemma}\label{lem:vi4-lin-complexes}
Let \(\mathcal{M}\) be an abelian category with enough projectives, and let \(\varphi\dashv\kappa\) be an adjunction between \(\mathcal{M}\) and \(\Mod_k\) with \(\kappa\) exact which satisfies \eqref{eq:vi4-lin-scalar-normalization}. Then \(F\) induces an equivalence
\[
 \Ch_{\ge0}(\mathcal{M})[W_\bullet^{-1}]\longrightarrow D_{\ge0}(k),
\]
whose inverse is induced by~\(\kappa\). The same is true for the localizations as \(\infty\)-categories.
\end{lemma}

\begin{proof}
The exact functor \(\kappa\) takes a complex of \(k\)-modules in degrees \(\ge0\) to a complex in \(\mathcal{M}\), and it preserves quasi-isomorphisms. For every such complex \(K\) the counit \(F(\kappa K)\to K\) is an isomorphism. Both sides are computed from a Cartan--Eilenberg resolution of \(\kappa K\), and by \eqref{eq:vi4-lin-scalar-normalization} the counit is an isomorphism for each term of~\(K\). The localization of \(\Ch_{\ge0}(\mathcal{M})\) at the quasi-isomorphisms is \(\mathcal D_{\ge0}(\mathcal{M})\), and its objects are represented by complexes of projective objects \cite[Theorem~1.3.4.4]{LurieHA}. On it \(F\) is left adjoint to~\(\kappa\). Since the counit is an isomorphism, \(\kappa\) is fully faithful. A functor with a fully faithful right adjoint is the localization at the class of the morphisms that it makes invertible. So \(\mathcal D_{\ge0}(k)\) is the localization of \(\mathcal D_{\ge0}(\mathcal{M})\), and hence of \(\Ch_{\ge0}(\mathcal{M})\), at~\(W_\bullet\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-lin-chains}]
The functor \(i:\mathcal{M}\to\Ch_{\ge0}(\mathcal{M})\), \(X\mapsto X[0]\), takes \(W\) into \(W_\bullet\), and by Lemma~\ref{lem:vi4-lin-chain-realization} the functor \(R:\Ch_{\ge0}(\mathcal{M})\to\mathcal{M}\) takes \(W_\bullet\) into~\(W\). We have \(Ri=\id\), and \(iR\) is connected with the identity by the natural morphisms \(iR\leftarrow\mathbb B\to\id\) in \(W_\bullet\). So \(i\) induces an equivalence \(\mathcal C\simeq\Ch_{\ge0}(\mathcal{M})[W_\bullet^{-1}]\), and an equivalence of the localizations as \(\infty\)-categories. By Lemma~\ref{lem:vi4-lin-complexes} the composite with \(F\) is an equivalence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:vi4-lin-chains}]
If \(I\) commutes with colimits of chains of length \(\lambda\), then
\(\operatorname{colim}_\beta IX_\beta=I(\operatorname{colim}_\beta X_\beta)\)
is acyclic, which is case (i).

Let \(\mathcal{M}\) be locally \(\lambda\)-presentable, for a regular cardinal
\(\lambda\). Colimits of chains of length \(\lambda\) are
\(\lambda\)-filtered, hence exact in \(\mathcal{M}\): maps out of
\(\lambda\)-presentable objects commute with \(\lambda\)-filtered colimits
and with kernels, and they detect isomorphisms. The category of chains
\(\mathcal{M}^\lambda\) has enough projectives: every chain is a quotient of a
coproduct of chains \((i_\beta)_!P\), which vanish below \(\beta\) and are
constant from \(\beta\) on with value a projective object \(P\) of \(\mathcal{M}\).
These coproducts are projective, and so are their colimits. So if
\(P_\bullet\to A\) is a projective resolution of a chain \(A\), then
\(\operatorname{colim}P_\bullet\) is a projective resolution of
\(\operatorname{colim}A\), and
\(\varphi(\operatorname{colim}P_\bullet)
 =\operatorname{colim}_\beta\varphi(P_{\bullet,\beta})\) has the
homology \(\operatorname{colim}_\beta H_*(F(A_\beta))\), since
\(P_{\bullet,\beta}\) is a projective resolution of \(A_\beta\) and
filtered colimits of \(k\)-modules are exact. If every \(A_\beta\) is
acyclic, then so is \(\operatorname{colim}A\). Applied to
\(A_\beta=IX_\beta\), this gives the hypothesis of
Theorem~\ref{thm:vi4-lin-chains}, which is case (ii).

Under the scalar and interval hypotheses \(J\otimes-\) is a cone functor
with acyclic values, and \(\mathcal{M}\) is cocomplete. Let the tensor product be
right exact and let \(Q\otimes-\) preserve countable coproducts. Then
\(0\to X\to J\otimes X\to Q\otimes X\to0\) is exact for every \(X\). For a
countable family \((X_i)\) the map
\(\bigoplus X_i\to\bigoplus J\otimes X_i\) is a monomorphism, because its
composite with the canonical map
\(\bigoplus J\otimes X_i\to J\otimes\bigoplus X_i\) is
\(\alpha\otimes1\). The five lemma, applied to the coproduct of these
exact sequences and to the exact sequence of \(\bigoplus X_i\), shows that
\(J\otimes-\) preserves countable coproducts. Being right exact, it then
commutes with colimits of sequences, which are cokernels of maps
between countable coproducts.
\end{proof}

If the tensor product commutes with countable direct sums, one can write down an object with given homology. For a complex with the differential zero the construction above gives the following.

\begin{corollary}\label{cor:vi4-lin-explicit-object}\label{thm:vi4-lin-essential-surjectivity}\label{lem:vi4-lin-weighted-sums}
Assume the scalar and interval hypotheses. Let the tensor product be right exact, let \(Q=\Coker\alpha\), and let the functor \(Q\otimes-\) commute with countable direct sums. For every sequence \((Y_n)_{n\ge0}\) of objects of \(\mathcal{M}\)
\[
 F\Bigl(\bigoplus_{n\ge0}Q^{\otimes n}\otimes Y_n\Bigr)\simeq\bigoplus_{n\ge0}F(Y_n)[n].
\]
In particular, under the scalar normalization the object \(\bigoplus_nQ^{\otimes n}\otimes\kappa V_n\) has the homology \(V_n\) in degree~\(n\), for every sequence \((V_n)\) of \(k\)-modules.
\end{corollary}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{proof}
Let \(X\) be the complex with the terms \(Y_n\) and the differential zero, and let \(IX=J\otimes X\). As we have just seen, \(I\) commutes with colimits of sequences. So one can take for \(\lambda\) the first infinite ordinal. The cokernel of \(T_{n+1}\to Y_n\oplus(J\otimes T_{n+1})\) is \(Y_n\oplus(Q\otimes T_{n+1})\), because the first component of this map is zero. The same holds in every step of the construction. So by induction \(T^{(m)}_n=\bigoplus_{j<m}Q^{\otimes j}\otimes Y_{n+j}\) for every finite~\(m\). The colimit is \(T_n=\bigoplus_{j\ge0}Q^{\otimes j}\otimes Y_{n+j}\), and \(R(X)=T_0\) is the object in the corollary. By Lemma~\ref{lem:vi4-lin-chain-realization} it has the same homology as~\(X\).
\end{proof}

\section{Weak test categories}\label{sec:vi4-lin-embedding}

We now apply Corollary~\ref{cor:vi4-lin-chains} to presheaves. For this one needs the scalar normalization and a functor \(I\) as in the last section.

\begin{lemma}\label{lem:vi4-lin-normalization}
Let \(\mathcal{M}\) be a cocomplete \(k\)-linear abelian category with enough projectives and exact small coproducts, and let \(\varphi\dashv\kappa\) be an adjunction as above, with \(\kappa\) exact and compatible with small coproducts. Then the unit normalization \eqref{eq:vi4-lin-unit-normalization} implies the scalar normalization \eqref{eq:vi4-lin-scalar-normalization}. Moreover, \(\mathbb{L}\varphi(C)=0\) for every complex \(C\) in \(\Ch_{\ge0}(\mathcal{M})\) whose terms are acyclic objects.
\end{lemma}

\begin{proof}
A coproduct of projective resolutions is a projective resolution of the coproduct, and \(\varphi\) preserves coproducts. So \(F=\mathbb{L}\varphi\) preserves coproducts, and the counit \(F(\kappa V)\to V[0]\) is invertible for every free module~\(V\). For arbitrary \(V\) let \(L_\bullet\to V\) be a resolution by free modules. Since \(\kappa\) is exact, \(\kappa L_\bullet\to\kappa V\) is a resolution, by objects with \(L_i\varphi(\kappa L_n)=0\) for \(i>0\) and \(\varphi\kappa L_n=L_n\). So \(F(\kappa V)\) is represented by \(\varphi\kappa L_\bullet=L_\bullet\). For the last statement take a first-quadrant double complex of projectives that resolves~\(C\), apply \(\varphi\), and use the filtration by the degree in~\(C\).
\end{proof}

We look for a functor \(I\) and natural morphisms \(\alpha_X\) with the following properties:
\begin{equation}\label{eq:vi4-lin-embedding}
\begin{gathered}
  I:\mathcal{M}\to\mathcal{M}\ \text{is additive}, \qquad
  \alpha_X:X\to IX\ \text{is a natural monomorphism},\\
  F(IX)=0\ \text{for all }X.
\end{gathered}
\end{equation}
An interval gives such a functor, \(I=J\otimes-\). In the next theorem this is case~(b). For a weak test category there need not be an interval in his sense (Remark~\ref{rem:vi4-lin-no-interval}), and we use another functor, which is case~(a). It is a sum of evaluations.

\begin{theorem}\label{thm:vi4-lin-test}
Let \(k\) be a commutative ring and \(A\) a small category whose nerve has
the \(k\)-homology of a point. Suppose that one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item for every object \(a\) of \(A\) the nerve of the category of elements of
\(i_A^*(D_a)\) has the \(k\)-homology of a point, where \(D_a\) is \(A/a\) with a
new initial object;
\item there are a presheaf of sets \(I\) on \(A\) and two sections \(e_0,e_1\) of
\(I\) with \(e_0(a)\ne e_1(a)\) for every object \(a\), such that for every
object \(a\) the nerve of the category of elements of \(I\times a\) has the
\(k\)-homology of a point;
\item for every family \((V_a)\) of \(k\)-modules, indexed by the objects of
\(A\), the presheaf whose value at \(b\) is
\(\prod_a\operatorname{Map}(A(a,b),V_a)\) has zero homology.
\end{enumerate}
Then
\[
 X\longmapsto\mathbb{L}\operatorname{colim}_{A^{\mathrm{op}}}X,\qquad
 \operatorname{Fun}(A^{\mathrm{op}},\Mod_k)
   [\{\text{homology isomorphisms}\}^{-1}]\longrightarrow D_{\ge0}(k),
\]
is an equivalence, and the same comparison is an equivalence of
\(\infty\)-categories. In particular this holds for every weak test category
\(A\) and every \(k\). For \(k=\Z\) this says, in the terminology of \cite[Definition~2.13]{Hubert2026}, that every weak test category is homologically pseudo-test.
\end{theorem}

\sourcecredit{See \cite[Theorem~1.3, p.~5]{Linearization2026}. For the integral case compare the lower arrow of (7) and the question at (8) in \cite[scans~5--6, pp.~558--559]{GrothCote134-8}. The general coefficient ring also occurs in the notes on scans~48--49.}

\subsection{Proof of Theorem~\ref{thm:vi4-lin-test}}

Let \(\mathcal{M}=\operatorname{Fun}(A^{\mathrm{op}},\Mod_k)\), a
Grothendieck category in which the presheaves \(k[h_a]\), with \(h_a\) the presheaf of sets
represented by \(a\), are projective generators. Let \(\kappa\) be the constant
presheaf functor, \(\varphi=\operatorname{colim}_{A^{\mathrm{op}}}\) and
\(\psi=\lim_{A^{\mathrm{op}}}\); \(\kappa\) is exact, it is the copower functor of the
constant presheaf \(\mathbf{1}=\kappa k\), and \(\mathbb{L}\varphi\) is
homology. For a presheaf of sets \(Y\) the bar resolution of \(k[Y]\), whose
term in degree \(n\) is the sum of the \(k[h_{a_0}]\) over the chains
\(a_0\to\cdots\to a_n\) with an element of \(Y(a_n)\), is a projective resolution, and its
colimit is the complex of chains of the nerve of \(A/Y\). So \(F(k[Y])\) is the
\(k\)-homology of that nerve. For \(Y\) the final presheaf this is
\eqref{eq:vi4-lin-unit-normalization}, by the hypothesis on \(A\). Coproducts in \(\mathcal{M}\) are exact and \(\mathcal{M}\) is locally presentable. So
\eqref{eq:vi4-lin-scalar-normalization} holds by Lemma~\ref{lem:vi4-lin-normalization}, and by
Corollary~\ref{cor:vi4-lin-chains}(ii) the theorem follows if there is a functor \(I\) as in \eqref{eq:vi4-lin-embedding}. We construct it in the three cases.

\emph{Case (a).} Let \(D_a\) be \(A/a\) with a new initial object \(*\), so there are no arrows
from \(A/a\) to \(*\). Let \(b\) be an object of \(A\). For a functor
\(A/b\to D_a\) the objects of \(A/b\) not sent to \(*\) form a cosieve \(S\): with
\(x\to y\) and \(x\in S\) also \(y\in S\). If \(S\) is not empty, it contains the
final object \(1_b\) of \(A/b\), the functor is determined by its restriction
\(S\to A/a\), and every functor \(S\to A/a\) occurs. Such a functor is a functor
\(G:S\to A\) with a cocone to \(a\), and since \(1_b\) is final in \(S\) the
cocone is given by an arbitrary arrow \(G(1_b)\to a\). Hence
\begin{equation}\label{eq:vi4-lin-cosieves}
 i_A^*(D_a)(b)=\{*\}\sqcup\coprod_{(S,G)}A(G(1_b),a),
\end{equation}
the coproduct over the nonempty cosieves \(S\) of \(A/b\) and the functors
\(G:S\to A\), naturally in \(a\). For a presheaf \(X\) of \(k\)-modules put
\[
 (IX)(b)=\bigoplus_{(S,G)}X(G(1_b)).
\]
For \(g:b'\to b\), let \(S'=\{x\in A/b':gx\in S\}\) and \(G'(x)=G(gx)\). The
restriction \((IX)(b)\to(IX)(b')\) is zero on the summand \((S,G)\) if
\(g\notin S\), which means that \(S'\) is empty; if \(g\in S\), it maps this summand to the summand
\((S',G')\) by \(X(G(1_b))\to X(G(g))\), the map given by the arrow \(G(g)\to G(1_b)\). This
is a functor of \(b\), because \(S\) is a cosieve: if \(gg'\in S\), then \(g\in S\).
The functor \(I\) is exact and preserves all colimits, being at each \(b\) a
sum of evaluations. The summand with \(S=A/b\) and \(G\) the forgetful functor
is \(X(b)\); its inclusion is a natural monomorphism \(\alpha_X:X\to IX\). By
\eqref{eq:vi4-lin-cosieves},
\[
 I(k[h_a])=k[i_A^*(D_a)]/k[*],
\]
where \(k[*]\) is the constant presheaf \(k\), a direct summand of
\(k[i_A^*(D_a)]\) by the augmentation. Its homology is \(k\) by the hypothesis on \(A\), and that of \(k[i_A^*(D_a)]\)
is \(k\) by (a), so \(F(I(k[h_a]))=0\). Every \(X\) has a resolution by sums of
presheaves \(k[h_a]\). Applying \(I\) gives a resolution of \(IX\) with acyclic
terms, and \(F(IX)=0\) by the last statement of Lemma~\ref{lem:vi4-lin-normalization}.

\emph{Case (b).} Let \(J\) be the kernel of \(k[I]\to\mathbf{1}\) and \(\alpha=e_1-e_0:\mathbf{1}\to J\). At
\(a\) the module \(J(a)\) is free on the elements \(x-e_0(a)\),
\(x\in I(a)\), \(x\ne e_0(a)\), and \(\alpha(a)\) maps \(1\) to the one with
\(x=e_1(a)\). So for the pointwise tensor product \(\alpha\otimes1_X\) is a split monomorphism at each object, and
\(J\otimes-\) is exact. The sequence
\[
 0\longrightarrow J\otimes k[h_a]\longrightarrow k[I\times h_a]
 \longrightarrow k[h_a]\longrightarrow0
\]
splits by \(e_0\). The homology of the second term is \(k\) by (b), that of the third is
\(k\) because \(A/a\) has a final object, and the map between them is an isomorphism, since a point
of the nerve of \(A/(I\times a)\) maps to a point. Hence \(F(J\otimes k[h_a])=0\), and
\(F(J\otimes X)=0\) for all \(X\) as in case (a). So the functor \(J\otimes-\) satisfies \eqref{eq:vi4-lin-embedding}.

\emph{Case (c).} Put \((IX)(b)=\prod_a\operatorname{Map}(A(a,b),X(a))\), with
the restriction maps given by composition, and let \(\alpha_X\) send \(x\in X(b)\)
to the family of the maps \(f\mapsto X(f)(x)\), \(f\in A(a,b)\). This is
natural, and injective by the component \(a=b\), \(f=1_b\). The functor \(I\) is additive,
and \(F(IX)=0\) by (c).

\emph{Weak test categories.} Let \(A\) be a weak test category. The counits
\(A/i_A^*(C)\to C\) are weak homotopy equivalences. For \(C\) a point this says that the nerve of \(A\) is
weakly contractible, since \(i_A^*\) of a point is the final presheaf. For \(C=D_a\) it says that the nerve of \(A/i_A^*(D_a)\) is
weakly contractible, since \(D_a\) has an initial object. So (a) holds for every \(k\). \qed

\begin{remark}\label{rem:vi4-lin-no-interval}
For some weak test categories the test hypothesis~(d) does not hold for the pointwise tensor product, whatever one takes for~\(J\). Let \(A=\Delta_{\mathrm{inj}}\) be the category of the sets \([n]\) and the strictly increasing maps, which is a weak test category (Proposition~\ref{prop:vi4-simplices-test}), and let \(k\ne0\). There is no map from \([n]\) to \([0]\) for \(n>0\). So the presheaf \(X=k[h_{[0]}]\) is \(k\) at \([0]\) and zero elsewhere, and \(J\otimes X\) is \(J([0])\) at \([0]\) and zero elsewhere. Its homology is \(J([0])\) in degree zero. If \(\mathbf{1}\to J\) is a monomorphism, this is not zero. Theorem~\ref{thm:vi4-lin-test} holds for this category nevertheless. For the functor \(I\) of case~(a) the value of \(IX\) at \([0]\) is the sum of the modules \(X([m])\) for all~\(m\), and so it is not of the form \(J\otimes-\).
\end{remark}

\begin{corollary}\label{cor:vi4-lin-groups}
Let \(k\) be a commutative ring and \(G\) a group with \(H_n(G;k)=0\) for
\(n>0\). Suppose that for every finitely generated subgroup \(K\) of \(G\)
there is an element \(t\) of \(G\) which commutes with the elements of \(K\)
and satisfies \(t^m\notin K\) for all \(m\ne0\). On right \(k[G]\)-modules,
derived coinvariants induce an equivalence
\[
 X\longmapsto X\otimes^{\mathbb{L}}_{k[G]}k,\qquad
 (\operatorname{Mod}\! -\! k[G])
   [\{\text{homology isomorphisms}\}^{-1}]\longrightarrow D_{\ge0}(k),
\]
where homology is group homology with the indicated coefficients.
The comparison is also an equivalence of \(\infty\)-categories.
\end{corollary}

\sourcecredit{For the comparison see \cite[Corollary~1.12 and \S5.9]{Linearization2026}. For the acyclicity of \(\mathrm{Homeo}_c(\mathbb{R}^d)\), see \cite[Theorem~3.4, Proposition~3.11 and Example~3.12(1)]{FournierFacioLohMoraschini2023}.}

The hypotheses hold, for every \(k\), for the group of homeomorphisms of
\(\mathbb{R}^d\) with compact support, \(d\ge1\). It is acyclic by Mather's
theorem \cite[Theorem~3.4 and Example~3.12(1)]{FournierFacioLohMoraschini2023}.
The supports of the elements of \(K\) lie in one compact set, and \(t\) can
be any element of infinite order whose support is disjoint from it. The
hypotheses also hold for the restricted direct product of countably many
copies of an acyclic group that has an element of infinite order.

\subsection{Proof of Corollary~\ref{cor:vi4-lin-groups}}

Right \(k[G]\)-modules are the presheaves of \(k\)-modules on the category
with one object and the arrows \(G\), and its nerve has the \(k\)-homology of a point. We verify
condition (c) of Theorem~\ref{thm:vi4-lin-test}: \(H_n(G;E)=0\) for all \(n\ge0\),
where \(E=\operatorname{Map}(G,V)\) with \((fg)(h)=f(gh)\) and \(V\) is any
\(k\)-module. Homology is computed by the bar complex \(E\otimes k[G^\bullet]\).

Let \(z\) be a cycle in \(E\otimes k[G^n]\). It is in \(E\otimes k[K^n]\) for a finitely
generated subgroup \(K\); let \(t\) be as in the hypothesis. The subgroup
generated by \(K\) and \(t\) is \(K\times\langle t\rangle\), and \(t\) has infinite order. The left
\(K\times\langle t\rangle\)-set \(G\) is a disjoint union of copies of
\(K\times\langle t\rangle\), so that \(E\), as a module over this subgroup, is
\(\operatorname{Map}(K\times\mathbf Z,V')\) with \(V'\) a product of copies of \(V\), and
\[
 (ft)(\kappa,m)=f(\kappa,m+1),\qquad
 (f\lambda)(\kappa,m)=f(\lambda\kappa,m)\quad(\lambda\in K).
\]
The map \(f\mapsto f-ft\) has the section \(s\) determined by
\[
 (sf)(\kappa,0)=0,\qquad
 (sf)(\kappa,m+1)=(sf)(\kappa,m)-f(\kappa,m)\quad(m\in\mathbf Z),
\]
which commutes with the action of \(K\). Applied to the coefficients, \(s\) is an endomorphism of
the complex \(E\otimes k[K^\bullet]\). Hence \(w=s(z)\) is a cycle, and
\(z=w-wt\), where \(wt\) is obtained from \(w\) by applying \(f\mapsto ft\) to the
coefficients.

The cycles \(w\) and \(wt\) have the same class in \(H_n(G;E)\). Indeed, the maps
\[
 e\otimes[g_1|\cdots|g_n]\longmapsto
 et\otimes[t^{-1}g_1t|\cdots|t^{-1}g_nt]
\]
define an endomorphism of the functors \(H_n(G;-)\) which is compatible with
the connecting homomorphisms and is the identity for \(n=0\). Since \(H_n(G;P)=0\) for
\(P\) projective and \(n>0\), it is the identity for all \(n\). On \(E\otimes k[K^n]\) it is given by
\(w\mapsto wt\), because \(t\) commutes with the elements of \(K\). So the class of \(z\) is zero.

This proves the corollary. As to the examples after the statement: in the
group of homeomorphisms \(t\) commutes with the elements of \(K\), and for
\(m\ne0\) the support of \(t^m\) is not empty and is disjoint from the
supports of the elements of \(K\), so \(t^m\notin K\). The restricted
direct product of countably many copies of an acyclic group is acyclic by
the K\"unneth formula, and \(t\) can be an element of infinite order in a
copy in which the generators of \(K\) have trivial component. \qed

\begin{remark}\label{rem:vi4-lin-group-interval}
For groups it is essential that the functor \(I\) need not come from a tensor product. Let \(k\ne0\). With the usual diagonal tensor product of \(k[G]\)-modules there is no interval. For a module \(J\) the coinvariants of \(J\otimes_kk[G]\) are the \(k\)-module \(J\) itself. So if \(J\otimes_kk[G]\) is acyclic, then \(J=0\).
\end{remark}

\subsection{Tensor products}

On scan~51 Grothendieck asks for the behavior of the weak equivalences under the tensor product. Let \(\xi\to\eta\) be a weak equivalence between two presheaves in the additive envelope of~\(A\), and let \(F\) be any presheaf of \(k\)-modules. Is \(F\otimes\xi\to F\otimes\eta\) a weak equivalence? The answer depends on the property of \(A\) that he calls total asphericity in the case of presheaves of sets.

\begin{proposition}\label{prop:vi4-lin-tensor}
Let \(k\) be a commutative ring and \(A\) a small category whose nerve has the \(k\)-homology of a point. We write \(F\otimes^{\mathbb{L}}X\) for the pointwise derived tensor product of presheaves of \(k\)-modules. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every presheaf \(F\) and every \(X\to Y\) in \(W_k\), the morphism \(F\otimes^{\mathbb{L}}X\to F\otimes^{\mathbb{L}}Y\) induces an isomorphism on homology.
\item For all objects \(a\) and \(b\) of \(A\) the presheaf of sets \(a\times b\) has the \(k\)-homology of a point.
\item For all presheaves \(F\) and \(X\) the canonical map
\[
  LH_\bullet(A,F\otimes^{\mathbb{L}}X)\longrightarrow LH_\bullet(A,F)\otimes^{\mathbb{L}}_kLH_\bullet(A,X)
\]
is an isomorphism in \(D_{\ge0}(k)\).
\end{enumerate}
\end{proposition}
\sourcecredit{For presheaves of sets, and every basic localizer, the equivalence of~\textup{(ii)} with the corresponding statement on products is due to Grothendieck; see \cite[Proposition~1.6.1, pp.~51--52]{Malt2005Book}. For \(k=\Z\) condition~\textup{(ii)} is the asphericity of the diagonal in homology in \cite[Proposition~4.4.1 and Definition~4.4.2, pp.~145--146]{Hubert2025}.}

\begin{proof}
The canonical map in~(iii) is the derived form of the map \(\colim(F\otimes X)\to\colim F\otimes_k\colim X\). For \(F=k[h_a]\) and \(X=k[h_b]\) its source is the \(k\)-homology of \(a\times b\), its target is \(k\), and it is the augmentation. So (iii) implies~(ii). Conversely, resolve \(F\) and \(X\) separately by sums of the \(k[h_a]\). Their values are free, so the total complex of the pointwise tensor of the resolutions computes \(F\otimes^{\mathbb L} X\). Apply the bar complex for homology to it. In bidegree \((p,q)\) of the resolutions the comparison is a direct sum of the augmentations just considered. Indeed the colimits of the two resolution terms are free and the terms themselves are projective, so their colimits compute the two factors on the right. All three degrees are nonnegative. Taking bar homology first and then totalizing gives~(iii), since only finitely many tridegrees occur in any total degree.

It is clear that (iii) implies~(i). Assume~(i). The homology of \(k[h_b]\) is \(k\), because \(A/b\) has a final object, and by the assumption on \(A\) the same is true for the constant presheaf~\(k\). So \(k[h_b]\to k\) belongs to~\(W_k\). By~(i) for \(F=k[h_a]\) the morphism \(k[h_a\times h_b]\to k[h_a]\) induces an isomorphism on homology. This is~(ii).
\end{proof}

If \(\xi\) and \(\eta\) are projective, as on his page, their values are projective modules, and \(F\otimes\xi\) is the derived tensor product. So the answer is yes if \(A\) is totally aspheric, in particular for every strict test category. For \(A=\Delta\) the map in~(iii) is that of Eilenberg and Zilber. In this case the equivalence of Theorem~\ref{thm:vi4-lin-test} takes the derived tensor product of presheaves to the derived tensor product of complexes. The answer is no for \(\Delta_{\mathrm{inj}}\) and \(k\ne0\). Take for \(\xi\to\eta\) the morphism \(k[h_{[0]}]\to k[h_{[1]}]\) defined by one of the two maps \([0]\to[1]\), and \(F=k[h_{[0]}]\). The two presheaves \(F\otimes\xi\) and \(F\otimes\eta\) are \(k\) and \(k^2\) at \([0]\), and zero elsewhere. Their colimits are therefore \(k\) and \(k^2\). The map is the inclusion of one summand.

Even for \(\Delta\) the word \emph{derived} matters outside the additive envelope. Take \(k=\Z\) and let \(F=\eta\) be constant with value \(\Z/p\), for a prime \(p\). Take \(\xi\) to correspond under Dold--Kan to
\[
  \Z\xrightarrow{p}\Z
\]
in degrees \(1,0\). The augmentation \(\xi\to\eta\) belongs to \(W_\Z\). Tensoring with the constant \(F\) commutes with normalization, by the direct decomposition into normalized and degenerate summands \cite[Corollary~1.12, p.~58]{Dold1958}. Thus \(F\otimes\xi\) has \(\Z/p\) in homology degree one, whereas \(F\otimes\eta\) is constant. The same issue does not arise in the question on scan~51, where the arrow is in the additive envelope \cite[scan~51, diagram with \(\mathrm{id}_F\otimes u\)]{GrothCote134-8}.

\subsection*{Total asphericity and exact colimits}\phantomsection\label{vi4-total-actions}

Does the product calculation tell us when colimits are exact? Put \(C=A^{\op}\), so that the presheaves on \(A\) are the covariant diagrams on \(C\). In Section~\ref{sec:vi4-dichotomy} we tested the diagonal of \(A\). Here Proposition~\ref{prop:vi4-lin-tensor} tests its effect on homology. When Grothendieck speaks of total acyclicity on scan~58, the test is on an \emph{object} \(J\). It asks that \(J\otimes X\) have zero homology for every \(X\) \cite[scan~58, the two lemmas]{GrothCote134-8}. We return to that test in Proposition~\ref{prop:vi4-lin-raw-adjunction-flat}.

In \emph{Les D\'erivateurs} the question concerns all functors out of \(C\). Grothendieck asks whether his condition there forces \(C\) to be filtered \cite[manuscript pp.~36--36~ter, scans~178--180 of cote~157-1, edition pp.~21--23]{GrothendieckDerivateursIIEdition}. The intermediate question about exactness of abelian colimits was studied in \cite[Theorems~1.1 and~1.3]{ExactTotal2026}. We give the comparison, following that paper and the finite proof in Tome~VI.B. Even weak contractibility of all the diagonal tests does not give the condition on actions below. Conversely, all the action tests can hold while a diagonal test fails already in degree zero.

\emph{From functors to actions.}
The condition of Chapter~XII \cite[Definition~1, manuscript pp.~88--89, scans~139--140 of cote~157-3, edition p.~63]{GrothendieckDerivateursXII} is that for every \(f\colon C\to D\) the category of elements of \(f_!1_C\) be weakly contractible. The value at \(d\) is \(\pi_0(d\downarrow f)\). Indeed the generators are arrows \(d\to f(c)\) and the relations are postcomposition by arrows from \(C\). The canonical functor
\[
  C\longrightarrow D/(f_!1_C),\qquad c\longmapsto(f(c),[1_{f(c)}])
\]
is final. Its comma category under \((d,t)\) is precisely the component \(t\) of \(d\downarrow f\). Thus it suffices to test whether every target of a final functor out of \(C\) is weakly contractible. This is also necessary since for a final functor \(f_!1_C=1_D\). Here finality tests \(d\downarrow f\), as required by the formula for the extension. The slice of \(D\) under \(d\) alone always has an initial object.

For a nonempty connected \(C\) the same condition says that each component of the category of elements of every action \(L\colon C\to\mathbf{Set}\) is weakly contractible \cite[Lemma~2.2 and Proposition~2.3]{ExactTotal2026}, \cite[Propositions~2.6, 2.8 and Theorem~2.14]{TomeVIB}. In one direction the commas of a final \(f\) are connected categories of elements of \(D(d,f(-))\). The singleton action tests \(C\) itself, so Quillen's Theorem~A \cite[\S1, pp.~93, 95--96]{Quillen1973} gives weak contractibility of the target.

In the other direction fix a component \(E\). Retain just its labels \(x\in L(c)\) at each \(c\), which form a subfunctor. Adjoin a new source \(v\) to \(C\), with these labels as arrows \(v\to c\), composed by the action. The inclusion is final since the new comma is \(E\). The enlarged category and \(C\) itself therefore have weakly contractible nerves. The new simplices form a cone on the nerve of \(E\), attached by the projection to the nerve of \(C\). Indeed, after the first arrow from \(v\) every later label is determined. The homology sequence of this mapping cone gives \(E\) the integral homology of a point.

This suffices for \emph{all} the components together. Given a loop in \(|NE|\), take the connected cover belonging to the cyclic subgroup it generates. Its sheets form a set action on \(E\) by path lifting \cite[\S1, Proposition~1, p.~90]{Quillen1973}. The total space is the realization of a category of elements over \(C\), by taking at \(c\) the disjoint union of the sheets over its retained labels. Its first homology is both zero and the given cyclic group. Hence every loop is null, and the Hurewicz theorem \cite[Theorem~4.32]{Hatcher2002} rules out a first nonzero higher homotopy group.

\emph{The easy implication and the simplex category.}
If abelian colimits over \(C\) are exact, the free abelian diagram on the labels of \(E\) has zero higher derived colimits. Its bar chains are precisely the integral chains of \(E\), since a chain in \(C\) needs only its first label. Connectedness gives \(H_0=\Z\). The covering argument now proves the condition on actions \cite[Proposition~2.5]{ExactTotal2026}.

Take \(A=\Delta\). The simplices of \(h_{[a]}\times h_{[b]}\) are chains in \([a]\times[b]\). Prepending the least vertex gives an endofunctor on their category, with natural maps to it from the identity and the constant least vertex. This contracts every diagonal test. Yet the simplicial circle \(\Delta^1/\partial\Delta^1\), as an action of \(C=\Delta^{\op}\), has a connected category of elements with first homology \(\Z\). Indeed the bar calculation just given identifies its homology with that of the free simplicial abelian group on the circle. Normalized chains compute this derived colimit, since they are exact term by term, compute colimit in degree zero homology and have zero higher homology on free representables. There is one nondegenerate edge with boundary zero and no higher nondegenerate simplex. This realizes the obstruction in Grothendieck's counterexample~2.20 to his proposed~2.19, after passing to opposites \cite[pp.~22--23]{GrothendieckDerivateursIIEdition}.

Exactness also fails directly. The inclusion \(\Z[0]\to D_1(\Z)\) becomes a monomorphism of simplicial abelian groups under Dold--Kan, and on colimits it becomes \(\Z\to0\).

\emph{The three vertex maps.}
For the other direction we use the example of \cite[Theorems~4.10--4.11]{ExactTotal2026}. The category \(C\) consists of nonempty finite linearly ordered sets with some three-element subsets marked as edges. For every nonempty subset \(U\) require
\[
 d(U)=2|U|-3e(U)>0,
\]
where \(e(U)\) counts the edges contained in \(U\). Use increasing embeddings inducing exactly the given edges on the image \(S\), with \(d(T)>d(S)\) for every proper extension \(T\) of \(S\) in the target. Call such images strong, and use an ordinal skeleton. Write \(V\) for a point and \(W\) for a single ordered edge. Each vertex map \(v_i\colon V\to W\) is strong, since the values of \(d\) on a point, a pair and the edge are \(2,4,3\).

For \(A=C^{\op}\), the presheaf \(h_V\times h_V\) records ordered pairs of strong points. The relations \(=,\ <,\ >\) between their positions are all realized in \(W\) and are preserved by every arrow. Its category of elements is therefore disconnected. The diagonal test of Proposition~\ref{prop:vi4-lin-tensor} fails for every nonzero \(k\).

To test exactness let \(R\) be any nonzero unital ring, and let \(P_T=R[C(T,-)]\) be a diagram of free left modules. Use the column of \cite[Theorem~4.11]{ExactTotal2026} and \cite[Proposition~2.69]{TomeVIB},
\[
  P_W\longrightarrow P_V\oplus P_V,\qquad
  g\longmapsto (gv_2-gv_1,gv_3-gv_1).
\]
In a nonzero sum supported on \(r\) distinct \(g\)'s the image edges are distinct, since their order determines the embedding. For their union \(U\) there are \(3r\le3e(U)<2|U|\) incidences. Some vertex occurs just once. At this vertex the two coefficients are \((-c,-c)\), \((c,0)\) or \((0,c)\), with \(c\ne0\) the coefficient of its edge. This proves injectivity even with torsion. On colimits the column vanishes, since every generator of \(P_T\) is the image of the identity and augmentation identifies \(\colim_C P_T\) with \(R\). Each \(P_T\) is projective by evaluation. Thus the cokernel has first derived colimit \(R\). In particular \(C\) cannot be filtered.

\emph{Why all the action tests hold.}
This calls for a separate argument. The homogeneous structure proof in \cite[Proposition~3.2 and Theorem~4.10]{ExactTotal2026} uses open subgroups of its automorphism group. For general edge size and coefficients see \cite[Theorem~3.2]{OwnHypergraphs}. We use the finite proof by GPT-6 Astra in \cite[Lemma~2.63 and Theorem~2.64, pp.~56--59]{TomeVIB}, specialized to the example above.

Each edge contributes a supermodular indicator to \(e\), so \(d\) is submodular. For \(S\) strong in \(X\) and \(U\subseteq X\) this gives
\[
 d(U)-d(U\cap S)\ \ge\ d(U\cup S)-d(S),
\]
with both sides strictly positive if \(U\) goes outside \(S\). Applied inside a subset of \(X\), this gives strength of its intersection with \(S\). It also proves transitivity, by estimating an extension first inside \(S\) and then outside it.

Amalgamate \(X,Y\) over a common strong \(B\), allowing the empty base. Identify just \(B\), keep just the edges from the two sides, and extend both orders. In the union
\[
 d(U)=d(U\cap X)+d(U\cap Y)-d(U\cap B).
\]
The last difference is nonnegative, and positive if \(U\) meets \(Y\setminus B\). This proves positivity and strength of the two sides. The union of \(Y\) with any strong part of \(X\) containing \(B\) is also strong, by the formula. In particular \(C\) is connected. Let \(C_B\) denote embeddings of \(B\) into the objects of \(C\), with commuting triangles. Every nonempty full subcategory closed under passage along arrows in \(C_B\) contracts. Fix one of its objects \(Y\). Amalgamation with \(Y\) is functorial in \(X\) if in each cut of \(B\) the new \(X\)-points precede the new \(Y\)-points. The two inclusions give natural transformations from the identity and the constant \(Y\) to this endofunctor.

Now identify two labels in \(L(X)\) if some arrow out of \(X\) makes them equal. Amalgamating the two witnesses for successive equalities proves transitivity. Amalgamating one witness with an arbitrary arrow out of \(X\) proves compatibility. In the quotient action \(K\) every transition is injective by composition of witnesses. Passing to \(K\) preserves the homotopy type of the category of elements. Indeed, in the comma of this passage under \((X,[x])\), an object is \(u\colon X\to Y\) with \(y\in L(Y)\) representing \([L(u)x]\). Those with \(y=L(u)x\) form a copy of \(C_X\). The comma from \((u,y)\) to this copy consists of \(w\) out of \(Y\) with \(L(w)y=L(wu)x\). This is a nonempty full subcategory of \(C_Y\) closed under passage along arrows. Apply Quillen's Theorem~A first to the inclusion of the copy, then to the passage to \(K\).

Fix \(x\in K(P)\) in a component. It suffices to contract the full subcategory of its images. Indeed objects in the same component have a common successor, since amalgamation in the base completes every pair of arrows with common source in the elements to a square. Thus from each \((Y,y)\) in the component the comma to the images of \(x\) is again a nonempty full subcategory of \(C_Y\) closed under passage along arrows.

Write \(f\sim g\) for embeddings of \(P\) in a common \(X\) with \(K(f)x=K(g)x\). Postcomposition preserves and reflects this equivalence. Suppose \(f\sim g\) and put \(B=\{a:f(a)=g(a)\}\). We show that agreement on \(B\) suffices for equivalence in every target. We may suppose \(B\ne P\).

Form a chain of \(n\) copies \(X_i\) of \(X\) by free amalgamation, identifying the \(g\)-copy of \(P\) in each with the \(f\)-copy in the next. Write \(P_0,\ldots,P_n\) for the successive copies of \(P\), and \(m=|P|\). A point surviving \(m\) steps follows the increasing partial injection \(g^{-1}f\) for \(m\) steps. Some coordinate repeats, so it is fixed by monotonicity, and injectivity forces all its predecessors to be that same coordinate. Thus only points of \(B\) survive. The same holds going backwards. Take \(n>2m+2\) with \(\lfloor n/m\rfloor>d(P)\). The ends meet precisely in \(B\), strong in each by intersection. No block can contain points outside \(B\) from both ends, since a point present on both sides of any cut belongs to the common copy there. Thus \(D=P_0\cup P_n\) is free over \(B\).

Moreover \(D\) is strong. Let \(U\) properly contain \(D\). If \(U\cap P_i=B\) for some internal \(i\), cut there. The two parts of \(U\) contain the respective strong ends and one properly extends its end. Thus \(d(U)>2d(P)-d(B)=d(D)\). Otherwise write
\[
 d(U)=d(P)+\sum_{i=1}^n\bigl(d(U\cap X_i)-d(U\cap P_{i-1})\bigr).
\]
Each increment is nonnegative, positive for any new point. With \(m\) successive zero increments every point in the last intersection with \(P_i\) would have survived those \(m\) steps. That intersection would be \(B\). Hence the sum is at least \(\lfloor n/m\rfloor\), giving the same strict inequality. The end embeddings are equivalent by transitivity in the chain, hence also in \(D\) by reflection.

To see why the order in \(D\) causes no restriction, place an arbitrary target on the real line. Interpolate linearly between the positions of two embeddings agreeing on \(B\). Strict order persists. Subdivide finely so that, for consecutive configurations, both positions of each coordinate precede both positions of the next. Perturb intermediate positions slightly outside \(B\) to avoid all coincidences and realize the intermediate copies by free amalgamation over \(B\). For each consecutive pair insert one further copy over \(B\), in the order of the second copy of \(D\) relative to either member of the pair. Every required cut has a common open interval by the subdivision, including the unbounded cuts. Put all new points of a cut there in order. The union of this further copy with either member is strong by the union formula and realizes \(D\). Both members therefore have equal labels. Transitivity and reflection give equality in the original target.

Finally, agreement sets of equivalent pairs are closed under intersection. Freely join two copies over one such set, and attach a third to the second over the other. The first and last are equivalent and agree exactly on the intersection. Since \(P\) is finite there is a least agreement set \(S\), possibly empty. We have proved
\[
  K(f)x=K(g)x \quad\Longleftrightarrow\quad f|_S=g|_S .
\]
Thus the images of \(x\) identify, by restriction, with the embeddings of \(S\) extending to \(P\). This is a nonempty full subcategory of \(C_S\) closed under passage along arrows. Its contraction finishes the proof for actions. In particular the failure of exactness above persists even when every action component is weakly contractible.

\emph{When both tests hold.}
There is a precise answer to the question we started with. Suppose \(C\) is nonempty and connected and take \(k\ne0\) commutative. If the diagonal test in Proposition~\ref{prop:vi4-lin-tensor}(ii) holds, the condition on actions is equivalent both to exactness of abelian colimits over \(C\) and to filteredness of \(C\).

In fact, on the diagonal side it suffices to have the augmentation isomorphism in degree zero for each pair \cite[Lemma~2.6 and Proposition~2.8, pp.~5--6]{ExactTotal2026}. This just says that the category of cospans \(a\to c\leftarrow b\) is nonempty and connected. Its opposite is the category of elements of \(h_a\times h_b\).

Here is the common-successor argument. Compare the connected presheaves of Grothendieck's cote~158, scans~53--54 and~71 \cite{GrothCote158}, and the doubling in \cite[Theorem~77.5(1), pp.~428--429]{Hua2026OpenProblems}. Passing to actions reverses the arrows. No finiteness of the category is needed for this step.

Assume the action tests. In any component \(E\) of an action, two objects must have a common successor. Otherwise the full subcategories \(U,V\) reachable from them are disjoint and closed under passage along arrows. On \(E\) take two labels everywhere, identified on \(U\cup V\) only. Its category of elements is connected, and its nerve consists of two copies of \(NE\) glued along \(NU\amalg NV\). This is again a category of elements over \(C\), by attaching the new labels to the old ones. But its first integral homology is nonzero. In the Mayer--Vietoris sequence the two component classes of the intersection have the same image in \(H_0(E)\oplus H_0(E)\), a contradiction.

For \(f,g\colon a\to b\) apply this observation to the connected category of cospans out of \(a,a\), the elements of \(C(a,-)^2\). The objects \((b,f,g)\) and \((b,f,f)\) have a common successor. Its two legs are equal by the second object, so the arrow from the first gives \(h\) with \(hf=hg\). The cospan condition already gives common successors of objects of \(C\). Hence \(C\) is filtered. Filtered colimits are exact, since a finite relation can be verified at one common stage. The implication from exactness to the action tests was proved above. In particular for a totally aspheric \(A\) in the sense of Section~\ref{sec:vi4-dichotomy}, the additional requirement on actions is precisely cofilteredness of \(A\).

\section{The four assumptions are not sufficient: a category with two components}\label{sec:vi4-lin-two-component}

We turn to the general statement on scan~49 and show in Sections~\ref{sec:vi4-lin-two-component} to~\ref{sec:vi4-lin-counterexample} that the assumptions (a) to~(d) do not imply it. (With his second list, on scan~55, it is true by Corollary~\ref{cor:vi4-lin-second-list}.) The reason can be seen in his assumption~(c). It says that the homology of the constant object defined by~\(k\) is \(k\) in degree zero. One needs the same for the constant objects defined by all \(k\)-modules, and this does not follow, because the homology need not commute with infinite sums. The equivalence even implies the stronger condition (Remark~\ref{rem:vi4-lin-necessary}).

To find an example we take a functor that vanishes on~\(k\) but not on infinite-dimensional vector spaces, \(E(V)=V^{**}/V\), and build it into the homology of a category. In this section we do this with two components. The category that one obtains has no tensor product that commutes with colimits, as we explain at the end of this section. With three components there is one, and in the category of complexes there is also an interval. This gives the counterexample in Section~\ref{sec:vi4-lin-counterexample}. Section~\ref{sec:vi4-lin-unitization} contains a third category. For this one the statement on scan~49 is true, although infinite sums are not exact in it.

\begin{theorem}\label{thm:vi4-lin-double-dual}
Let \(k\) be a field and \(E(V)=V^{**}/V\). Let \(\mathcal{N}\) be the category of the systems
\[
 X=(X_0,X_1,\ b:X_0\to X_1,\ a:E(X_1)\to X_0),
 \qquad ba=0,\quad aE(b)=0,
\]
of two vector spaces and two linear maps. The morphisms are the pairs of linear maps that commute with \(a\) and~\(b\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(\mathcal{N}\) is abelian. It has all limits and colimits and enough projective objects.
\item The functor \(\kappa_{\mathcal{N}}V=(V,0,0,0)\) is exact and fully faithful. Its left adjoint is \(\varphi_{\mathcal{N}}X=\Coker a\), and its right adjoint is \(\psi_{\mathcal{N}}X=\ker b\).
\item For every vector space \(V\) and every \(r\ge0\)
\begin{equation}\label{eq:vi4-lin-scalar-homology}
 L_{2r}\varphi_{\mathcal{N}}(\kappa_{\mathcal{N}}V)=E^r(V),
 \qquad L_{2r+1}\varphi_{\mathcal{N}}(\kappa_{\mathcal{N}}V)=0.
\end{equation}
So \(\mathbb{L}\varphi_{\mathcal{N}}(\kappa_{\mathcal{N}}V)\to V[0]\) is an isomorphism for \(V=k\), but not for \(V\) of infinite dimension.
\item Countable direct sums in \(\mathcal{N}\) are not exact.
\end{enumerate}
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}.}

\subsection{The functor \texorpdfstring{\(E\)}{E}}

Let \(V^*\) be the dual of~\(V\). We regard \(V\) as a subspace of \(V^{**}\). The functor \(E\) is \(k\)-linear. It is exact, because every exact sequence of vector spaces splits. If \(V\) has finite dimension, then \(E(V)=0\). If \(V\) has infinite dimension, then \(E(V)\ne0\). To see this, choose a basis \((e_i)\) of~\(V\) and let \(U\subset V^*\) be the subspace that is generated by the coordinate functions. The linear form that is \(1\) on all \(e_i\) does not belong to~\(U\). So there is a linear form \(f\ne0\) on \(V^*\) that vanishes on~\(U\). If \(f\) were the evaluation at an element \(v\) of~\(V\), all coordinates of \(v\) would be zero, and \(f\) would be zero.

\subsection{Kernels, cokernels and free objects}

Since \(E\) is exact, kernels and cokernels can be formed in both components, and \(\mathcal{N}\) is abelian. The functor \(U(X)=(X_0,X_1)\) from \(\mathcal{N}\) to the category of pairs of vector spaces is exact and faithful. It has a left adjoint. For two vector spaces \(R\) and \(S\) let \(P(R,S)\) be the object with
\[
 P(R,S)_0=R\oplus E(S),\qquad P(R,S)_1=R\oplus S,\qquad
 b(r,e)=(r,0),\qquad a(e',e)=(0,e),
\]
where \(E(R\oplus S)\) is identified with \(E(R)\oplus E(S)\). For linear maps \(f:R\to X_0\) and \(g:S\to X_1\) there is exactly one morphism \(P(R,S)\to X\) that restricts to \(f\) and~\(g\). Its components are
\begin{equation}\label{eq:vi4-lin-free-map}
 (f,aE(g)):R\oplus E(S)\to X_0,
 \qquad (bf,g):R\oplus S\to X_1.
\end{equation}
So
\begin{equation}\label{eq:vi4-lin-free-hom}
 \Hom_{\mathcal{N}}(P(R,S),X)
 =\Hom_k(R,X_0)\times\Hom_k(S,X_1).
\end{equation}
This is an exact functor of~\(X\). So the objects \(P(R,S)\) are projective, and every object \(X\) is a quotient of \(P(X_0,X_1)\).

\subsection{Limits and colimits}

Products are formed in both components, and \(a\) is the composite
\[
 E\Bigl(\prod_iX_{i,1}\Bigr)\longrightarrow\prod_iE(X_{i,1})\longrightarrow\prod_iX_{i,0}.
\]
Together with the kernels they give all limits. Infinite direct sums cannot be formed in this way, because \(E\) does not commute with them. For free objects the direct sum is \(P(\bigoplus R_i,\bigoplus S_i)\), because \(P\) is a left adjoint. In general write \(X_i\) as the cokernel of a morphism \(G_i\to H_i\) of free objects. Then the cokernel of \(\bigoplus G_i\to\bigoplus H_i\) is the direct sum of the~\(X_i\). Together with the cokernels the direct sums give all colimits. This proves~(a).

\subsection{The homology of the constant objects}

A morphism \(X\to\kappa_{\mathcal{N}}V\) is a linear map \(X_0\to V\) that is zero on the image of~\(a\). A morphism \(\kappa_{\mathcal{N}}V\to X\) is a linear map from \(V\) to the kernel of~\(b\). This proves~(b). It follows that \(\kappa_{\mathcal{N}}\) commutes with products and direct sums. Put
\[
  P_0(V)=P(V,0)=(V,V,1,0),\quad
  P_1(V)=P(0,V)=(E(V),V,0,1),\quad
  S(V)=(0,V,0,0).
\]
The sequences
\begin{equation}\label{eq:vi4-lin-two-exact}
 \begin{split}
 0&\longrightarrow S(V)\longrightarrow P_0(V)
                     \longrightarrow\kappa_{\mathcal{N}}V\longrightarrow0,\\
 0&\longrightarrow\kappa_{\mathcal{N}}E(V)\longrightarrow P_1(V)
                     \longrightarrow S(V)\longrightarrow0
 \end{split}
\end{equation}
are exact. If one puts them together for \(V\), \(E(V)\), \(E^2(V)\) and so on, one obtains a projective resolution of \(\kappa_{\mathcal{N}}V\) with the terms
\[
 P_0(V),\ P_1(V),\ P_0(EV),\ P_1(EV),\ P_0(E^2V),\ \dots
\]
Since \(\varphi_{\mathcal{N}}P_0(V)=V\) and \(\varphi_{\mathcal{N}}P_1(V)=0\), the functor \(\varphi_{\mathcal{N}}\) gives \(E^rV\) in degree \(2r\) and zero in the odd degrees. This proves \eqref{eq:vi4-lin-scalar-homology}. In degree zero the counit is the identity of~\(V\), and (c) follows.

For~(d) consider the monomorphism \(P_1(k)=S(k)\to P_0(k)\). The direct sum of countably many copies of it is the morphism \(P_1(V)\to P_0(V)\) with the components \(0\) and~\(1\), for \(V=k^{(\mathbb N)}\). Its kernel is \(\kappa_{\mathcal{N}}E(V)\), and this is not zero. Theorem~\ref{thm:vi4-lin-double-dual} is proved.

\begin{remark}\label{rem:vi4-lin-projective-unit}
Compare Proposition~\ref{prop:vi4-ab-linearized-cats}(b) and \cite[Remark~10.1, p.~62]{Linearization2026}. On scan~76 of cote~134-8 (his p.~75) Grothendieck argues with the unit \(P\to\kappa\varphi(P)\) for a projective object \(P\) \cite{GrothCote134-8}. It is a weak equivalence if \eqref{eq:vi4-lin-scalar-normalization} holds for the module \(\varphi(P)\). If only the case \(V=k\) is known, this follows for \(\varphi(P)\) finitely generated, because then the counit for \(\varphi(P)\) is a direct summand of a finite sum of copies of the counit for~\(k\). In general it is false. The object \(P_0(V)\) of \(\mathcal{N}\) is projective with \(\varphi_{\mathcal{N}}P_0(V)=V\). So its homology is \(V\) in degree zero, but \(H_2(F(\kappa_{\mathcal{N}}V))=E(V)\). Here an infinite direct sum enters his argument, and one needs that the homology commutes with it.
\end{remark}

\subsection{Tensor products on this category}

Can \(\mathcal{N}\) have a tensor product as in Section~\ref{sec:vi4-lin-setup}? Its unit would be \(\kappa_{\mathcal{N}}k\). By \eqref{eq:vi4-lin-scalar-homology} the unit has the right homology, but \(\kappa_{\mathcal{N}}V\) also has the homology \(E(V)\) in degree~\(2\). In Section~\ref{sec:vi4-lin-low-degree} we shall see that this excludes two kinds of tensor products.

First, a tensor product on \(\mathcal{N}\) cannot commute with colimits in each variable. For such a tensor product the homology of the constant objects can be wrong only in degrees \(\ge3\) (Proposition~\ref{prop:vi4-lin-degree-three}). This is why the category in Section~\ref{sec:vi4-lin-counterexample} has three components. Secondly, the tensor product with \(\kappa_{\mathcal{N}}(k^{(\mathbb N)})\) cannot be exact. If it were exact, the homology would commute with countable direct sums (Proposition~\ref{prop:vi4-lin-flat-constants}), and \(\kappa_{\mathcal{N}}(k^{(\mathbb N)})\) is a direct sum of copies of the unit. The same is true for tensor products on \(\Ch_{\ge0}(\mathcal{N})\), because the constant objects have the same homology there (Lemma~\ref{lem:vi4-lin-chain-derived}).

\section{Complexes provide the interval}\label{sec:vi4-lin-chain-interval}

The interval condition is easy to satisfy if one passes from an abelian category to its complexes. The interval is then the cone of the identity of the unit.

Let \(\mathcal{B}\) be an abelian category with enough projective objects. For an object \(Q\) and \(n\ge1\) let \(D_n(Q)\) be the complex with \(Q\) in the degrees \(n\) and \(n-1\) and with the identity as differential. We have
\[
 \Hom(Q[0],C)=\Hom_{\mathcal{B}}(Q,C_0),\qquad \Hom(D_n(Q),C)=\Hom_{\mathcal{B}}(Q,C_n)
\]
for every complex \(C\) in \(\Ch_{\ge0}(\mathcal{B})\). So \(Q[0]\) and \(D_n(Q)\) are projective objects of \(\Ch_{\ge0}(\mathcal{B})\) if \(Q\) is projective. Choose epimorphisms \(Q_n\to C_n\) with \(Q_n\) projective. They define an epimorphism from \(Q_0[0]\oplus\bigoplus_{n\ge1}D_n(Q_n)\) to~\(C\). In each degree this sum has only two terms different from zero, and so it always exists. Every projective object of \(\Ch_{\ge0}(\mathcal{B})\) is a direct summand of such a sum. It follows that its terms and its homology in degree zero are projective, and that it has no homology in positive degrees.

\begin{lemma}\label{lem:vi4-lin-chain-derived}
Let \(\theta:\mathcal{B}\to\Mod_k\) be an additive right exact functor. For \(C\in\Ch_{\ge0}(\mathcal{B})\) there is a natural isomorphism
\begin{equation}\label{eq:vi4-lin-chain-derived}
 \mathbb{L}(\theta H_0)(C)\simeq\mathbb{L}\theta(C)
 \quad\text{in }D_{\ge0}(k).
\end{equation}
On the left side \(C\) is an object of the abelian category \(\Ch_{\ge0}(\mathcal{B})\), on the right side it is a complex in \(\mathcal{B}\).
\end{lemma}

\begin{proof}
Let \(R_\bullet\to C\) be a resolution by projective objects of \(\Ch_{\ge0}(\mathcal{B})\). It is a double complex in the first quadrant. Its total complex has projective terms, and \(\operatorname{Tot}R\to C\) is a quasi-isomorphism. So the right side of \eqref{eq:vi4-lin-chain-derived} is \(\theta(\operatorname{Tot}R)\). The left side is \(\theta(H_0(R_\bullet))\). Since the complexes \(R_r\) have no homology in positive degrees, the morphism \(\operatorname{Tot}R\to H_0(R_\bullet)\) is a quasi-isomorphism as well. It is a morphism between complexes of projective objects in degrees \(\ge0\), so it is a homotopy equivalence, and it remains one if one applies~\(\theta\).
\end{proof}

\begin{lemma}\label{lem:vi4-lin-complexes-interval}
Let \(\mathcal{B}\) be a \(k\)-linear abelian category with all limits and colimits and enough projectives, with adjunctions \(\varphi\dashv\kappa\dashv\psi\), where \(\kappa:\Mod_k\to\mathcal{B}\) is exact, and with a symmetric \(k\)-bilinear tensor product with unit \(\kappa k\) for which \(\kappa\) is strong monoidal. Then \(\mathcal{M}=\Ch_{\ge0}(\mathcal{B})\) satisfies the scalar and interval hypotheses, with the tensor product of complexes and with
\[
 \varphi_{\mathcal{M}}=\varphi H_0,\qquad
 \kappa_{\mathcal{M}}V=\kappa V[0],\qquad
 \psi_{\mathcal{M}}(C)=\psi(C_0),\qquad
 J=D_1(\kappa k).
\]
Moreover \(\mathbb{L}\varphi_{\mathcal{M}}(C)=\mathbb{L}\varphi(C)\) for every complex \(C\), and the functors \(J\otimes-\) and \((J/\mathbf{1})\otimes-\) are exact. If the tensor product of \(\mathcal{B}\) commutes with colimits in each variable, then so does that of \(\mathcal{M}\).
\end{lemma}

\begin{proof}
We have just seen that \(\mathcal{M}\) has enough projective objects. The tensor product has the terms \(\bigoplus_{p+q=n}C_p\otimes D_q\), with the usual signs. These are finite sums, so it inherits its properties from~\(\mathcal{B}\). A morphism from \(C\) to a complex in degree zero is a morphism on \(H_0(C)\), and a morphism from a complex in degree zero to \(C\) is a morphism to~\(C_0\). This gives the adjunctions. The formula for \(\mathbb{L}\varphi_{\mathcal{M}}\) is Lemma~\ref{lem:vi4-lin-chain-derived}.

Let \(\alpha:\mathbf{1}=\kappa k[0]\to J\) be the inclusion in degree zero. For a complex \(C\), with \(C_{-1}=0\), we have
\begin{equation}\label{eq:vi4-lin-cone}
 (J\otimes C)_n=C_n\oplus C_{n-1},\qquad
 d(x,y)=(dx+y,-dy),
\end{equation}
and \(\alpha\otimes1\) is \(x\mapsto(x,0)\), a monomorphism. The map \(h(x,y)=(0,x)\) satisfies \(dh+hd=1\). So \(J\otimes C\) is contractible, and \(\mathbb{L}\varphi_{\mathcal{M}}(J\otimes C)=\mathbb{L}\varphi(J\otimes C)=0\). This is the interval condition. By \eqref{eq:vi4-lin-cone} the functor \(J\otimes-\) is exact, and \((J/\mathbf{1})\otimes-\) is the shift by one degree.
\end{proof}

\section{The counterexample}\label{sec:vi4-lin-counterexample}

\begin{theorem}\label{thm:vi4-lin-counterexample}
For every field \(k\) there is a category \(\mathcal{M}\) that satisfies the scalar and interval hypotheses of Section~\ref{sec:vi4-lin-setup} and the unit normalization \eqref{eq:vi4-lin-unit-normalization}, so that all assumptions (a) to~(d) of scan~48 hold, and for which the functor \eqref{eq:vi4-lin-question} is not full. Moreover \(\kappa\) is fully faithful, products in \(\mathcal{M}\) are exact, the tensor product commutes with all colimits in each variable, and the functors \(J\otimes-\) and \((J/\mathbf{1})\otimes-\) are exact. More precisely, for every infinite-dimensional vector space \(V\) there is an object \(X\) with \(F(X)\simeq k[3]\) and
\[
 \Hom_{\mathcal C}(X,\kappa V)=0,\qquad
 \Hom_{D(k)}(FX,F(\kappa V))=V^{**}/V\ne0.
\]
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}. The construction of the tensor product by bilinear maps is new here.}

\subsection{A category with three components}

As before let \(E(V)=V^{**}/V\). Let \(\mathcal P\) be the category of the systems
\begin{gather*}
 (X_0,X_1,X_2;\ a:X_0\to X_1,\ c:X_1\to X_2,\ b:E(X_2)\to X_0),\\
 ca=0,\qquad ab=0,\qquad bE(c)=0,
\end{gather*}
of vector spaces and linear maps. A morphism consists of three linear maps that commute with \(a\), \(b\) and~\(c\). As in Section~\ref{sec:vi4-lin-two-component} one sees that \(\mathcal P\) is abelian, that kernels, cokernels and products are formed in each component, and that products are exact. The free object defined by three vector spaces \(R\), \(S\), \(T\) has the components
\[
 R\oplus E(T),\qquad R\oplus S,\qquad S\oplus T.
\]
Here \(a(r,e)=(r,0)\) and \(c(r,s)=(s,0)\), and \(b\) is the projection of \(E(S)\oplus E(T)\) to \(E(T)\). A morphism from it to \(X\) is the choice of three linear maps \(R\to X_0\), \(S\to X_1\), \(T\to X_2\). So free objects are projective, and every object is a quotient of a free object. Direct sums are obtained from presentations by free objects, as in Section~\ref{sec:vi4-lin-two-component}. So \(\mathcal P\) has all limits and colimits.

For the free objects with one component we write
\[
 P_0(V)=(V,V,0),\quad P_1(V)=(0,V,V),\quad P_2(V)=(E(V),0,V).
\]
So \(\Hom(P_i(V),X)=\Hom_k(V,X_i)\), and the functors \(P_i\) commute with direct sums. Let \(S_i(V)\) be the object with \(V\) in the component~\(i\) and zero elsewhere. Put
\[
 \kappa V=S_0(V),\qquad
 \phi(X)=\Coker b,\qquad \psi(X)=\ker a.
\]
Then \(\phi\dashv\kappa\dashv\psi\), and \(\kappa\) is exact and fully faithful. The exact sequences
\begin{gather*}
 0\longrightarrow S_1(V)\longrightarrow P_0(V)
     \longrightarrow\kappa V\longrightarrow0,\qquad
 0\longrightarrow S_2(V)\longrightarrow P_1(V)
     \longrightarrow S_1(V)\longrightarrow0,\\
 0\longrightarrow\kappa E(V)\longrightarrow P_2(V)
     \longrightarrow S_2(V)\longrightarrow0
\end{gather*}
together give a projective resolution of \(\kappa V\) with the terms
\[
 P_0(V),\ P_1(V),\ P_2(V),\ P_0(EV),\ P_1(EV),\ P_2(EV),\ P_0(E^2V),\ \dots
\]
Since \(\phi P_0(V)=V\) and \(\phi P_1(V)=\phi P_2(V)=0\), we obtain
\begin{equation}\label{eq:vi4-lin-three-homology}
 L_{3n}\phi(\kappa V)=E^n(V),\qquad
 L_{3n+1}\phi(\kappa V)=L_{3n+2}\phi(\kappa V)=0.
\end{equation}
In degree zero the counit is the identity of~\(V\). So \(\mathbb{L}\phi(\kappa V)\to V[0]\) is an isomorphism for \(V=k\), but not for \(V\) of infinite dimension.

\subsection{Bilinear maps and the tensor product}

We define the tensor product as one does it for modules, by bilinear maps. Let \(X\), \(Y\), \(Z\) be objects of~\(\mathcal P\). A \emph{bilinear map} from \(X\) and \(Y\) to \(Z\) consists of \(k\)-bilinear maps
\[
 X_0\times Y_0\to Z_0,\qquad X_0\times Y_n\to Z_n,\qquad X_n\times Y_0\to Z_n\qquad(n=1,2),
\]
all written \((x,y)\mapsto xy\), with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item We have \(a(xy)=(ax)y+x(ay)\) for \(x\in X_0\), \(y\in Y_0\). Further \(c(xy)=(cx)y\) for \(x\in X_1\), \(y\in Y_0\), and \(c(xy)=x(cy)\) for \(x\in X_0\), \(y\in Y_1\).
\item Let \(x\in X_0\), and let \(\ell_x:Y_2\to Z_2\) be the map \(y\mapsto xy\). Then \(x\,b(f)=b(E(\ell_x)(f))\) for all \(f\in E(Y_2)\). The same holds with the two factors exchanged.
\item We have \(x\,b(f)=0\) if \(x\) belongs to \(X_1\) or \(X_2\) and \(f\in E(Y_2)\), and \(b(e)\,y=0\) if \(e\in E(X_2)\) and \(y\) belongs to \(Y_1\) or \(Y_2\).
\end{enumerate}
In the same way one defines multilinear maps of several variables. The product \(x^1\cdots x^n\) of elements of objects \(X^1,\dots,X^n\) is defined if at most one factor has a positive degree. The map \(a\) satisfies the Leibniz rule, and \(c\) is applied to the factor of degree~\(1\). If all factors except the \(i\)-th are fixed elements of degree zero, then the product with \(b(e)\) at the place \(i\) is the value of \(b\circ E(\ell)\) at~\(e\), where \(\ell\) is multiplication by the fixed elements. If one factor is of the form \(b(e)\) and another has a positive degree, the product is zero. The composites of multilinear maps are multilinear.

\begin{proposition}\label{prop:vi4-lin-bilinear}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all objects \(Y\) and \(Z\) of \(\mathcal P\) there is an object \(H(Y,Z)\) such that the bilinear maps from \(X\) and \(Y\) to \(Z\) correspond to the morphisms \(X\to H(Y,Z)\), naturally in~\(X\).
\item There is a universal bilinear map from \(X\) and \(Y\) to an object \(X\boxtimes Y\). This defines a symmetric \(k\)-bilinear tensor product on \(\mathcal P\) with unit \(\kappa k\). It commutes with all colimits in each variable, and \(\kappa V\boxtimes Y=V\odot Y\).
\item For the free objects one has \(P_i(U)\boxtimes Y=P_i(U\otimes_k\phi(Y))\) for \(i=1,2\), and \(P_0(U)\boxtimes P_0(V)=P_0(U\otimes_kV)\oplus S_1(U\otimes_kV)\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(H=H(Y,Z)\) have the components
\begin{align*}
 H_0&=\{(f_0,f_1,f_2):\ f_i\in\Hom_k(Y_i,Z_i),\ cf_1=f_2c,\ f_0b=bE(f_2)\},\\
 H_1&=\Hom_k(\phi(Y),Z_1),\qquad H_2=\Hom_k(\phi(Y),Z_2).
\end{align*}
Let \(a:H_0\to H_1\) be the map \((f_0,f_1,f_2)\mapsto af_0-f_1a\). Its values vanish on the image of \(b\), because \(af_0b=abE(f_2)=0\) and \(ab=0\). Let \(c:H_1\to H_2\) be the composition with~\(c\). For \(y\in Y_0\) let \(\mathrm{ev}_y:H_2\to Z_2\) be the evaluation at the class of~\(y\). Let \(b:E(H_2)\to H_0\) take \(e\) to \((f_0,0,0)\) with \(f_0(y)=b(E(\mathrm{ev}_y)(e))\). This is an element of~\(H_0\), since \(\mathrm{ev}_y=0\) for \(y\) in the image of~\(b\). The three relations hold: \(c(af_0-f_1a)=-f_2ca=0\), \(ab=0\) is the relation in \(Z\), and \(bE(c)=0\) follows from \(\mathrm{ev}_y\circ c=c\circ\mathrm{ev}_y\) and the relation in~\(Z\).

A morphism \(u:X\to H\) defines products \(xy\): for \(x\in X_0\) the three components of \(u(x)\) are the maps \(y\mapsto xy\) on \(Y_0\), \(Y_1\), \(Y_2\), and for \(x\in X_1\) or \(X_2\) the map \(u(x)\) is \(y\mapsto xy\) on~\(Y_0\). That \(u(x)\) belongs to \(H_i\) and that \(u\) commutes with \(a\), \(b\), \(c\) are exactly the conditions (1) to~(3). For instance, \(u(b(e))=b(E(u_2)(e))\) says that \(b(e)y=b(E(r_y)(e))\) for \(y\in Y_0\), where \(r_y(x)=xy\), and that \(b(e)y=0\) for \(y\) of positive degree.

In the same way the bilinear maps from \(X\) and \(Y\) to \(H(T,Z)\) correspond to the trilinear maps from \(X\), \(Y\), \(T\) to~\(Z\).

(b) We have to represent the functor \(Z\mapsto\Hom_{\mathcal P}(X,H(Y,Z))\). For \(X=P_i(U)\) with \(i=1,2\) it is \(\Hom_k(U\otimes_k\phi(Y),Z_i)\), and it is represented by \(P_i(U\otimes_k\phi(Y))\). For \(X=P_0(k)\) it is \(H_0(Y,Z)\). This is the kernel of a map
\[
 \prod_{i=0}^2\Hom_k(Y_i,Z_i)\longrightarrow\Hom_k(Y_1,Z_2)\times\Hom_k(E(Y_2),Z_0)
\]
that is natural in~\(Z\). Both sides are represented by free objects. So \(H_0(Y,-)\) is represented by the cokernel of a morphism between these free objects. Since \(P_0(U)\) is a direct sum of copies of \(P_0(k)\), the functor is represented for \(X=P_0(U)\) as well. Finally let \(X\) be the cokernel of a morphism \(G\to G'\) of free objects. Then the cokernel of \(G\boxtimes Y\to G'\boxtimes Y\) represents the functor for~\(X\).

The rest is formal, as for modules over a commutative ring. The definition of a bilinear map is symmetric in \(X\) and~\(Y\). By~(a) both \((X\boxtimes Y)\boxtimes T\) and \(X\boxtimes(Y\boxtimes T)\) represent the trilinear maps from \(X\), \(Y\),~\(T\). This gives the associativity, and the required diagrams commute because a morphism from an iterated product is determined by the multilinear map that belongs to it. The functor \(-\boxtimes Y\) has the right adjoint \(H(Y,-)\), so it commutes with colimits. For \(X=\kappa V=(V,0,0)\) a bilinear map is a linear map from \(V\) to the space of the morphisms \(Y\to Z\). So \(\kappa V\boxtimes Y=V\odot Y\), and \(\kappa k\) is a unit.

(c) The first statement was shown in the proof of~(b). For \(Y=P_0(V)=(V,V,0)\) an element of \(H_0(Y,Z)\) is a pair of linear maps \(f_0:V\to Z_0\) and \(f_1:V\to Z_1\) with \(cf_1=0\). So a linear map from \(U\) to \(H_0(Y,Z)\) is given by two linear maps from \(U\otimes_kV\), one to \(Z_0\) and one to the kernel of \(c\) in~\(Z_1\). This is a morphism \(P_0(U\otimes_kV)\oplus S_1(U\otimes_kV)\to Z\).
\end{proof}

By~(b) we have \(\kappa V\boxtimes\kappa W=V\odot\kappa W=\kappa(V\otimes_kW)\), and \(\kappa\) is a strong monoidal functor. For the category \(\mathcal{N}\) with two components the same attempt fails. There \(H(Y,Z)\) would have the components \(H_0\) and \(H_1\) only, and in general the composite of \(E(H_0)\to E(H_1)\) with \(E(H_1)\to H_0\) is not zero.

\subsection{Proof of Theorem~\ref{thm:vi4-lin-counterexample}}

Let \(\mathcal{M}=\Ch_{\ge0}(\mathcal P)\), with the tensor product of complexes defined by~\(\boxtimes\). By Lemma~\ref{lem:vi4-lin-complexes-interval} it satisfies the scalar and interval hypotheses, and \(F(C)=\mathbb{L}\phi(C)\) for every complex~\(C\). By \eqref{eq:vi4-lin-three-homology} the unit normalization holds, and \(H_3F(\kappa_{\mathcal{M}}V)=E(V)\).

Let \(X\) be the complex with \(\kappa k\) in degree~\(3\) and zero elsewhere. Then \(F(X)=\mathbb{L}\phi(\kappa k)[3]=k[3]\). To compute the morphisms from \(X\) to \(\kappa_{\mathcal{M}}V\) in \(\mathcal C\) let \(f:Z\to Z'\) be a morphism in~\(W\). Then \(\varphi_{\mathcal{M}}(f)=H_0F(f)\) is an isomorphism, and by adjunction \(f\) induces a bijection \(\Hom_{\mathcal{M}}(Z',\kappa_{\mathcal{M}}V)\to\Hom_{\mathcal{M}}(Z,\kappa_{\mathcal{M}}V)\). So the morphisms to \(\kappa_{\mathcal{M}}V\) do not change under the localization, and
\[
 \Hom_{\mathcal C}(X,\kappa_{\mathcal{M}}V)=\Hom_k(\varphi_{\mathcal{M}}X,V)=0,
\]
because \(H_0(X)=0\). On the other hand
\[
 \Hom_{D(k)}(FX,F(\kappa_{\mathcal{M}}V))=H_3F(\kappa_{\mathcal{M}}V)=E(V),
\]
and this is not zero if \(V\) has infinite dimension. \qed

\begin{remark}\label{rem:vi4-lin-necessary}
The last argument shows that \eqref{eq:vi4-lin-scalar-normalization} is necessary. Under the scalar and interval hypotheses alone one has
\[
 \Hom_{\mathcal C}(X,\kappa V)=\Hom_k(\varphi X,V)=\Hom_{D(k)}(FX,V[0])
\]
for all \(X\) and~\(V\). If \(F:\mathcal C\to D_{\ge0}(k)\) is an equivalence, the left side is also \(\Hom_{D(k)}(FX,F(\kappa V))\), and \(FX\) runs through all objects of \(D_{\ge0}(k)\). By the Yoneda lemma \(F(\kappa V)\to V[0]\) is then an isomorphism.

In the category of Theorem~\ref{thm:vi4-lin-counterexample} infinite direct sums are not exact. The direct sum of the monomorphisms \(P_2(k)=S_2(k)\to P_1(k)\) over a basis of \(V\) is the morphism \(P_2(V)\to P_1(V)\), and its kernel is \(\kappa E(V)\).
\end{remark}

\begin{remark}\label{rem:vi4-lin-other-E}
Of the functor \(E(V)=V^{**}/V\) the proofs of Theorems~\ref{thm:vi4-lin-double-dual} and~\ref{thm:vi4-lin-counterexample} use only that it is \(k\)-linear and exact, that \(E(k)=0\), and that \(E(V)\ne0\) for some~\(V\). (In Theorem~\ref{thm:vi4-lin-double-dual}(d) one then takes a direct sum over a basis of this~\(V\).) If \(k\) is a finite field, there is a smaller functor with these properties. Let \(\mathcal U\) be a nonprincipal ultrafilter on~\(\mathbb N\). Identify two sequences in \(V\) if they agree on a set in \(\mathcal U\), and let \(E(V)\) be the quotient of the space of classes by the constant sequences. A sequence in a finite set is constant on some set in \(\mathcal U\), so \(E(V)=0\) for \(V\) of finite dimension. A sequence of linearly independent vectors is not constant on any infinite set, so \(E(V)\ne0\) for \(V\) of infinite dimension.

This second choice also shows why local presentability in Proposition~\ref{prop:vi4-ab-linearized-cats} does not justify the passage to arbitrary sums in the derived calculation on scan~76. Take the two-component category \(\mathcal N\) with this \(E\). It is locally \(\aleph_1\)-presentable. Compare the criterion of Positselski and Rosick\'y \cite[arXiv v2, Definition~2.1 and Theorem~2.2, pp.~6--7]{PositselskiRosicky2017}. The two generators \(P_0(k),P_1(k)\) represent the component functors. For an \(\aleph_1\)-filtered diagram, the colimit is formed componentwise. Indeed a sequence of vectors lifts at a common stage, and equality modulo constant sequences and the ultrafilter can likewise be witnessed there after moving further. One lifts the constant and imposes the countably many equalities on a member of \(\mathcal U\). Thus \(E\) commutes with these colimits, so the maps \(a,b\) and both relations pass to the componentwise colimit. Such colimits are consequently exact.

One can see the presentability rank directly. Present an object as the cokernel of a map between sums of the two generators. Each component of this map on a generator involves at most countably many target summands. In \eqref{eq:vi4-lin-free-map} an element in the \(E(S)\) term is represented by a sequence of vectors of finite support. Take countable subsets of source and target summands containing the corresponding supports in the target. These pairs are \(\aleph_1\)-directed by taking countable unions. The colimit of the resulting cokernels gives the original presentation, since forming a cokernel commutes with colimits. There is only a set of such countable presentations up to isomorphism. Their cokernels are \(\aleph_1\)-presentable, since maps out of one are specified by countably many elements and relations in the two components. These lift, and agree when equal in the colimit, at a common stage.

Now take \(V=k^{(\mathbb N)}\). The unit at \(P_0(V)\) is a map to \(\kappa_{\mathcal N}V\). Its source has zero second homology and its target has second homology \(E(V)\ne0\) by~\eqref{eq:vi4-lin-two-exact}. The test at \(k\) still holds. This is the obstruction of \cite[Remark~10.1, p.~62]{Linearization2026} within the locally presentable case.
\end{remark}

\section{An example in which direct sums are not exact and the statement is true}\label{sec:vi4-lin-unitization}

In the counterexample two things come together: infinite direct sums are not exact, and the constant objects do not have the expected homology. The second is the essential one. We now construct a category in which direct sums are not exact, the scalar normalization holds, and the statement on scan~49 is true. In this category the class \(W\) is not closed under infinite direct sums or products. So the statement cannot be proved by an argument that uses such sums in \(\mathcal{M}\) without further assumptions.

\begin{theorem}\label{thm:vi4-lin-main}
For every field \(k\) there is a category \(\mathcal{M}\) that satisfies the scalar and interval hypotheses and the scalar normalization \eqref{eq:vi4-lin-scalar-normalization}, with the following properties. Let \(E(V)=V^{**}/V\).
\begin{enumerate}[label=(\roman*)]
\item The tensor product commutes with all colimits in each variable. The functors \(J\otimes-\) and \((J/\mathbf{1})\otimes-\) are exact.
\item There is a sequence of objects \((X_s)\) with \(L_2\varphi(X_s)=0\) for all \(s\) and
\[
 L_2\varphi\Bigl(\bigoplus_sX_s\Bigr)=E(k^{(\mathbb N)})\ne0.
\]
\item The class \(W\) is not closed under countable direct sums.
\item The functor in \eqref{eq:vi4-lin-question} is an equivalence.
\end{enumerate}
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}.}

\subsection{Constant objects that are projective}

We enlarge a category such as \(\mathcal{N}\) so that the constant objects become projective.

\begin{proposition}\label{prop:vi4-lin-unitization}
Let \(k\) be a field and \(\mathcal{N}\) a \(k\)-linear abelian category with all limits and colimits and enough projective objects. Let \(\varphi_{\mathcal{N}}\dashv\kappa_{\mathcal{N}}\dashv\psi_{\mathcal{N}}\) be adjunctions between \(\mathcal{N}\) and the category of vector spaces, and let \(\kappa_{\mathcal{N}}\) be exact and fully faithful. Let \(\mathcal{A}\) be the category of the triples \((V,X,h)\) of a vector space \(V\), an object \(X\) of \(\mathcal{N}\) and a morphism \(h:\kappa_{\mathcal{N}}V\to X\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The category \(\mathcal{A}\) is abelian, it has all limits and colimits and enough projective objects.
\item There are adjunctions \(\varphi_{\mathcal{A}}\dashv\kappa_{\mathcal{A}}\dashv\psi_{\mathcal{A}}\) with
\begin{equation}\label{eq:vi4-lin-A-adjunction}
 \varphi_{\mathcal{A}}(V,X,h)=\varphi_{\mathcal{N}}X,
 \quad \kappa_{\mathcal{A}}U=(U,\kappa_{\mathcal{N}}U,1),
 \quad \psi_{\mathcal{A}}(V,X,h)=V.
\end{equation}
The functor \(\kappa_{\mathcal{A}}\) is exact, and all objects \(\kappa_{\mathcal{A}}U\) are projective.
\item There is a symmetric \(k\)-bilinear tensor product on \(\mathcal{A}\) with unit \(\kappa_{\mathcal{A}}k\) that commutes with colimits in each variable. The functor \(\kappa_{\mathcal{A}}\) is strong monoidal.
\item The functor \(i(X)=(0,X,0)\) from \(\mathcal{N}\) to \(\mathcal{A}\) is exact, it preserves products, direct sums and projective objects, and \(\varphi_{\mathcal{A}}i=\varphi_{\mathcal{N}}\).
\end{enumerate}
\end{proposition}

\begin{proof}
A morphism \((V,X,h)\to(W,Y,g)\) is a pair \((f,t)\) of a linear map and a morphism of \(\mathcal{N}\) with \(th=g\,\kappa_{\mathcal{N}}(f)\). Since \(\kappa_{\mathcal{N}}\) commutes with limits and colimits, these are formed in both components, and \(\mathcal{A}\) is abelian. A morphism from \((V,X,h)\) to \(\kappa_{\mathcal{A}}U\) is determined by \(t:X\to\kappa_{\mathcal{N}}U\), because \(\kappa_{\mathcal{N}}\) is fully faithful. A morphism from \(\kappa_{\mathcal{A}}U\) to \((V,X,h)\) is determined by \(f:U\to V\). This gives the adjunctions. If \(Q\) is projective in \(\mathcal{N}\) and \(U\) is a vector space, then the morphisms from \(\kappa_{\mathcal{A}}U\oplus i(Q)\) to \((V,X,h)\) are the pairs of a linear map \(U\to V\) and a morphism \(Q\to X\). So \(\kappa_{\mathcal{A}}U\oplus i(Q)\) is projective. Given \((V,X,h)\), take \(U=V\) and an epimorphism \(Q\to X\). This proves (a), (b) and~(d).

For~(c) put
\begin{equation}\label{eq:vi4-lin-A-tensor}
 (V,X,h)\otimes(W,Y,g)
 =\bigl(V\otimes_kW,\ (V\odot Y)\amalg_{\kappa_{\mathcal{N}}(V\otimes_kW)}(W\odot X)\bigr).
\end{equation}
Here \(V\odot Y\) is a direct sum of copies of \(Y\) as in Section~\ref{sec:vi4-lin-setup}. We have \(V\odot\kappa_{\mathcal{N}}W=\kappa_{\mathcal{N}}(V\otimes_kW)\), and the two morphisms from this object are defined by \(g\) and~\(h\). The third datum of the triple is the morphism from \(\kappa_{\mathcal{N}}(V\otimes_kW)\) to the amalgamated sum. The functor \(\odot\) commutes with colimits in both variables. So the product of three triples \((V_j,X_j,h_j)\), with either way of setting the brackets, has as second component the colimit of a diagram in the form of a star. In the center stands \(\kappa_{\mathcal{N}}(V_1\otimes V_2\otimes V_3)\), and there are three arrows from it to the objects \(V_2\otimes V_3\odot X_1\), \(V_1\otimes V_3\odot X_2\) and \(V_1\otimes V_2\odot X_3\). The same holds for more factors. This gives the associativity and the symmetry, and the required diagrams commute, because the isomorphisms are the identity on each object of the star. If one of two factors is \(\kappa_{\mathcal{A}}k\), one of the two arrows of the amalgamated sum is an isomorphism, and one obtains the other factor. If both factors are constant, both arrows are isomorphisms, and so \(\kappa_{\mathcal{A}}\) is strong monoidal.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:vi4-lin-main}}\label{sec:vi4-lin-unitized-localization}

Let \(\mathcal{N}\) be the category of Theorem~\ref{thm:vi4-lin-double-dual}, let \(\mathcal{A}\) be the category of Proposition~\ref{prop:vi4-lin-unitization}, and let \(\mathcal{M}=\Ch_{\ge0}(\mathcal{A})\). By Lemma~\ref{lem:vi4-lin-complexes-interval} it satisfies the scalar and interval hypotheses and~(i), and \(\mathbb{L}\varphi_{\mathcal{M}}(C)=\mathbb{L}\varphi_{\mathcal{A}}(C)\) for every complex~\(C\). The objects \(\kappa_{\mathcal{A}}V\) are projective, and \(\varphi_{\mathcal{A}}\kappa_{\mathcal{A}}V=V\). So the scalar normalization holds for \(\mathcal{A}\) and for~\(\mathcal{M}\).

(iv) The class \(W\) for \(\mathcal{M}\) is the class of the morphisms of complexes in \(\mathcal{A}\) that \(\mathbb{L}\varphi_{\mathcal{A}}\) makes invertible. So the statement is Lemma~\ref{lem:vi4-lin-complexes} for the category~\(\mathcal{A}\).

(ii) By Proposition~\ref{prop:vi4-lin-unitization}(d) we have \(L_n\varphi_{\mathcal{M}}(i(Y)[0])=L_n\varphi_{\mathcal{N}}(Y)\) for every object \(Y\) of~\(\mathcal{N}\). Let \(X_s=i(\kappa_{\mathcal{N}}k)[0]\) for all \(s\in\mathbb N\). Then \(\bigoplus_sX_s=i(\kappa_{\mathcal{N}}k^{(\mathbb N)})[0]\), and the statement follows from \eqref{eq:vi4-lin-scalar-homology}.

(iii) For a vector space \(U\) there is a natural morphism \(u_U:i(\kappa_{\mathcal{N}}U)\to\kappa_{\mathcal{A}}U\), with the components \(0\to U\) and the identity of \(\kappa_{\mathcal{N}}U\). For \(U=k\) it belongs to \(W\): on homology in degree zero it is the identity of \(k\), and there is no homology in other degrees. The direct sum of countably many copies of \(u_k\) is \(u_U\) for \(U=k^{(\mathbb N)}\). It does not belong to~\(W\), because its source has homology in degree~\(2\) and its target has none. \qed

\subsection{Products}

In the same category products are exact, but the homology does not commute with them, and \(W\) is not closed under products. So one cannot pass to an inverse limit after the homology has been taken.

\begin{proposition}\label{prop:vi4-lin-products}
In the category \(\mathcal{M}\) of Theorem~\ref{thm:vi4-lin-main} products are exact. There is a sequence \((A_s)\) of acyclic projective objects with
\[
 H_1F\Bigl(\prod_s A_s\Bigr)=E(k^{\mathbb N})\ne0.
\]
So \(W\) is not closed under countable products.
\end{proposition}

\begin{proof}
Products in \(\mathcal{N}\), \(\mathcal{A}\) and \(\mathcal{M}\) are products of vector spaces in each component, and so they are exact. Let \(S(V)=(0,V,0,0)\) as in Section~\ref{sec:vi4-lin-two-component}. The object \(P_1(V)\) is projective and acyclic. So by the second sequence in \eqref{eq:vi4-lin-two-exact}
\[
 \mathbb{L}\varphi_{\mathcal{N}}(S(V))
   \simeq\mathbb{L}\varphi_{\mathcal{N}}(\kappa_{\mathcal{N}}E(V))[1],
\]
and the homology of \(S(V)\) in degree~\(1\) is \(E(V)\). In particular \(S(k)=P_1(k)\) is projective and acyclic. The product of countably many copies of \(S(k)\) is \(S(k^{\mathbb N})\), and \(E(k^{\mathbb N})\ne0\). Now put \(A_s=i(S(k))[0]\) for all~\(s\), and use Proposition~\ref{prop:vi4-lin-unitization}(d) and Lemma~\ref{lem:vi4-lin-complexes-interval}. The morphisms \(A_s\to0\) belong to~\(W\), and their product does not.
\end{proof}

\section{What the axioms imply: direct sums in low degrees}\label{sec:vi4-lin-low-degree}

We return to the setting of Section~\ref{sec:vi4-lin-setup} and ask how much of the equivalence can be proved without a condition like that of Theorem~\ref{thm:vi4-lin-chains}. This takes five sections. They are not used in the proof of Theorem~\ref{thm:vi4-lin-test}.

In the examples of the last sections the homology does not commute with infinite direct sums, and the first failure is in degree \(2\) or~\(3\). We begin with the reason: in the degrees \(0\) and~\(1\) the homology always commutes with direct sums, and in higher degrees the comparison map is at least injective. Very little is needed for this.

\begin{proposition}\label{prop:vi4-lin-low-degree-sums}
Let \(\mathcal{M}\) be a \(k\)-linear abelian category with enough projective objects and with direct sums. Let \(\varphi:\mathcal{M}\to\Mod_k\) be a \(k\)-linear functor with a right adjoint~\(\kappa\). For a family \((X_i)\) of objects let
\[
 b_n:\bigoplus_iL_n\varphi(X_i)
       \longrightarrow L_n\varphi\Bigl(\bigoplus_iX_i\Bigr)
\]
be the canonical map. It is injective for all \(n\ge0\), and it is an isomorphism for \(n=0\) and \(n=1\). For every injective \(k\)-module \(I\) there is an exact sequence
\[
 0\longrightarrow\Hom_k(\Coker b_n,I)
 \longrightarrow\Ext^n_{\mathcal{M}}\Bigl(\bigoplus_iX_i,\kappa I\Bigr)
 \longrightarrow\prod_i\Ext^n_{\mathcal{M}}(X_i,\kappa I)
 \longrightarrow0.
\]
\end{proposition}

We do not assume that \(\kappa\) is exact or that direct sums in \(\mathcal{M}\) are exact.

\begin{proof}
An element of the source of \(b_n\) has only finitely many components different from zero. Each of them can be recovered from its image by means of the projection \(\bigoplus_jX_j\to X_i\). So \(b_n\) is injective. The functor \(\varphi=L_0\varphi\) commutes with direct sums, because it is a left adjoint.

Let \(P_\bullet\to X\) be a projective resolution. By adjunction, and because \(I\) is injective,
\[
 \Ext^n_{\mathcal{M}}(X,\kappa I)
 =H^n\Hom_k(\varphi P_\bullet,I)
 =\Hom_k(L_n\varphi(X),I).
\]
So one obtains the exact sequence if one applies \(\Hom_k(-,I)\) to \(b_n\) and its cokernel. For \(n=1\) the last map in it is injective. For every object \(Y\) the map
\[
 \Ext^1_{\mathcal{M}}\Bigl(\bigoplus_iX_i,Y\Bigr)
       \longrightarrow\prod_i\Ext^1_{\mathcal{M}}(X_i,Y)
\]
is injective: if an extension of \(\bigoplus_iX_i\) by \(Y\) splits over every \(X_i\), then the sections over the \(X_i\) together define a section over the direct sum. (This is the argument in \cite[proof of Proposition~3.11, step~(2), and the paragraph after Theorem~3.13]{ArgudinMonroy2022}.) So \(\Hom_k(\Coker b_1,I)=0\) for every injective module \(I\), and \(\Coker b_1=0\).
\end{proof}

\begin{corollary}\label{cor:vi4-lin-low-degree-scalars}
Suppose in addition that \(\kappa\) is exact and commutes with direct sums, and that \(\mathbb{L}\varphi(\kappa k)\to k[0]\) is an isomorphism. Then for every \(k\)-module \(U\)
\[
 \varphi\kappa U\xrightarrow{\sim}U,
 \qquad L_1\varphi(\kappa U)=0,
\]
and for all modules \(U\) and \(V\) the functor \(\kappa\) induces an isomorphism
\[
 \Ext^1_k(U,V)\xrightarrow{\sim}
       \Ext^1_{\mathcal{M}}(\kappa U,\kappa V).
\]
So under the unit normalization the scalar normalization can fail only in degrees \(\ge2\).
\end{corollary}

\begin{proof}
If \(Q\) is a free module, then \(\kappa Q\) is a direct sum of copies of \(\kappa k\). By Proposition~\ref{prop:vi4-lin-low-degree-sums} we have \(\varphi\kappa Q=Q\) and \(L_1\varphi(\kappa Q)=0\). Both \(\varphi\kappa\) and the identity are right exact, and so \(\varphi\kappa U=U\) for every module~\(U\). Choose an exact sequence \(0\to K\to Q\to U\to0\) with \(Q\) free. In the long exact sequence \(L_1\varphi(\kappa U)\) stands between \(L_1\varphi(\kappa Q)=0\) and the injective map \(\varphi\kappa K=K\to Q=\varphi\kappa Q\). So it is zero.

It follows that \(\varphi\) takes an extension of \(\kappa U\) by \(\kappa V\) to an extension of \(U\) by~\(V\). The unit \(M\to\kappa\varphi M\) for the middle term \(M\) is an isomorphism by the five lemma. So \(\varphi\) and \(\kappa\) define inverse maps between the two groups \(\Ext^1\).
\end{proof}

The tensor product has not been used so far. We now give two statements about it. In the first one it commutes with colimits, as in most examples. In the second one tensoring with a constant object is exact.

\begin{lemma}\label{lem:vi4-lin-unit-extension-hom}
Let \(\mathcal A\) be an abelian category with an associative tensor product that has a unit \(\mathbf{1}\) and is additive and right exact in each variable. If
\[
 0\longrightarrow S\xrightarrow{i}D\xrightarrow{p}\mathbf{1}
       \longrightarrow0
\]
is exact, then for every object \(X\) the sequence \(0\to S\otimes X\to D\otimes X\to X\to0\) is exact.
\end{lemma}

\sourcecredit{If every object is a quotient of an object \(X\) for which \(X\otimes-\) is exact, the lemma is true for every such \(X\) in the place of~\(\mathbf{1}\) \cite[Lemma~2.4.76 of the arXiv version]{KellyJ2024}. For the unit this assumption is not needed.}

\begin{proof}
We have to show that \(i\otimes X\) is a monomorphism. We do not write the isomorphisms for associativity and units. The composite of \(p\otimes D-D\otimes p:D\otimes D\to D\) with \(p\) is zero, because both terms give \(p\otimes p\). So \(p\otimes D-D\otimes p=i\delta\) with a morphism \(\delta:D\otimes D\to S\). We have \(i\delta(D\otimes i)=p\otimes i=i(p\otimes S)\), and so \(\delta(D\otimes i)=p\otimes S\). Now let \(f:A\to S\otimes X\) be the kernel of \(i\otimes X\). Then
\[
 f(p\otimes A)=(p\otimes S\otimes X)(D\otimes f)
   =(\delta\otimes X)(D\otimes i\otimes X)(D\otimes f)=0.
\]
Since \(p\otimes A:D\otimes A\to A\) is an epimorphism, \(f=0\), and so \(i\otimes X\) is a monomorphism.
\end{proof}

\begin{proposition}\label{prop:vi4-lin-degree-three}\label{prop:vi4-lin-two-component-monoidal-obstruction}
Let \(\mathcal{M}\), \(\varphi\dashv\kappa\) and the tensor product be as in Section~\ref{sec:vi4-lin-setup}, and let the tensor product commute with colimits in each variable. For every free module \(V\)
\[
 L_2\varphi(\kappa V)=V\otimes_kL_2\varphi(\kappa k).
\]
So under the unit normalization the scalar normalization can fail only in degrees \(\ge3\).
\end{proposition}

\begin{proof}
Let \(P\to\mathbf{1}\) be an epimorphism with \(P\) projective, and let \(S\) be its kernel. By the lemma the sequence \(0\to S\otimes\kappa V\to P\otimes\kappa V\to\kappa V\to0\) is exact. The object \(\kappa V\) is a direct sum of copies of~\(\mathbf{1}\). So this is the sequence
\[
 0\longrightarrow V\odot S\longrightarrow V\odot P\longrightarrow\kappa V\longrightarrow0,
\]
and \(V\odot P\) is projective. By Proposition~\ref{prop:vi4-lin-low-degree-sums} for \(n=1\) we obtain
\[
 L_2\varphi(\kappa V)=L_1\varphi(V\odot S)=V\otimes_kL_1\varphi(S)=V\otimes_kL_2\varphi(\mathbf{1}).
\]
Now assume the unit normalization. Then this is zero. For an arbitrary module \(U\) choose an exact sequence \(0\to K\to Q\to U\to0\) with \(Q\) free. In the long exact sequence \(L_2\varphi(\kappa U)\) stands between \(L_2\varphi(\kappa Q)=0\) and \(L_1\varphi(\kappa K)=0\) (Corollary~\ref{cor:vi4-lin-low-degree-scalars}).
\end{proof}

\begin{proposition}\label{prop:vi4-lin-flat-constants}\label{prop:vi4-lin-countable-scalar-nonflat}
Let \(\mathcal{M}\) and \(\varphi\dashv\kappa\) be as in Proposition~\ref{prop:vi4-lin-low-degree-sums}. Let \(\mathcal{M}\) have an associative tensor product, additive in each variable, for which \(\kappa\) is strong monoidal. Let \(V\) be the free module with a basis \((v_i)_{i\in I}\). If the functor \(\kappa(V)\otimes-\) is exact, then the homology commutes with all direct sums with the index set~\(I\): the map \(b_n\) of Proposition~\ref{prop:vi4-lin-low-degree-sums} is an isomorphism for every family \((X_i)_{i\in I}\) and every~\(n\).
\end{proposition}

\begin{proof}
Let \(X=\bigoplus_iX_i\), with the inclusions \(\iota_i:X_i\to X\) and the projections \(\pi_i:X\to X_i\). Let \(U\) be an injective \(k\)-module, and let \(g:X\to\kappa U[n]\) be a morphism in \(D(\mathcal{M})\) with \(g\iota_i=0\) for all~\(i\). By the exact sequence in Proposition~\ref{prop:vi4-lin-low-degree-sums} it is enough to show that \(g=0\).

The functor \(T=\kappa(V)\otimes-\) is exact, so it is defined on \(D(\mathcal{M})\), and \(T(\kappa U)=\kappa(V\otimes_kU)\). A linear map \(\lambda:V\to k\) defines natural morphisms \(\lambda\otimes1:T(Z)\to\mathbf{1}\otimes Z=Z\). Let \(\Delta:X\to T(X)\) be the morphism whose restriction to \(X_i\) is \(\iota_i\), followed by the morphism \(X=\mathbf{1}\otimes X\to T(X)\) that is defined by~\(v_i\). Let \(\epsilon_i:V\to k\) be the coordinate functions, and let \(\epsilon:V\to k\) be the linear map with \(\epsilon(v_i)=1\) for all~\(i\). Then
\[
 (\epsilon_i\otimes1)\Delta=\iota_i\pi_i,\qquad(\epsilon\otimes1)\Delta=1.
\]
Let \(h=T(g)\Delta:X\to\kappa(V\otimes_kU)[n]\). Since \(\lambda\otimes1\) is natural, we obtain
\[
 (\epsilon_i\otimes1)h=g(\epsilon_i\otimes1)\Delta=g\iota_i\pi_i=0,\qquad(\epsilon\otimes1)h=g(\epsilon\otimes1)\Delta=g.
\]
So all coordinates of \(h\) vanish. The module \(V\otimes_kU=U^{(I)}\) is contained in the injective module~\(U^I\). By adjunction the morphisms from \(X\) to \(\kappa(U^I)[n]\) are the linear maps from \(L_n\varphi(X)\) to~\(U^I\), and these are determined by their coordinates. So the composite of \(h\) with \(\kappa(U^{(I)})[n]\to\kappa(U^I)[n]\) is zero. Since \(U\) is injective, the map \(\epsilon\otimes1:U^{(I)}\to U\) extends to~\(U^I\). Therefore \(g=(\epsilon\otimes1)h=0\).
\end{proof}

\begin{remark}\label{rem:vi4-lin-degree-two-bound}
The degrees in Propositions~\ref{prop:vi4-lin-low-degree-sums} and~\ref{prop:vi4-lin-degree-three} cannot be improved. In the category of Theorem~\ref{thm:vi4-lin-double-dual} we have \(L_2\varphi(\kappa V)=V^{**}/V\). For the direct sum \(V=k^{(\mathbb N)}\) of copies of~\(k\) the map \(b_2\) has the source zero, and its target is not zero. In the category of Theorem~\ref{thm:vi4-lin-counterexample}, whose tensor product commutes with colimits, the first failure is in degree~\(3\).
\end{remark}

\begin{proposition}\label{prop:vi4-lin-ext-sums}\label{rem:vi4-lin-ext-sums}
Let \(k\) be a field, let \(\mathcal{N}\) be the category of Theorem~\ref{thm:vi4-lin-double-dual}, and let \(K=\kappa_{\mathcal{N}}k\). The object \(K\) has projective dimension one, but the direct sum \(K^{(\mathbb N)}\) has infinite projective dimension: for every \(n\ge2\) there is an object \(Y\) with \(\Ext^n_{\mathcal{N}}(K^{(\mathbb N)},Y)\ne0\). So in an abelian category with direct sums and enough projective objects the map
\[
 \Ext^n\Bigl(\bigoplus_iX_i,Y\Bigr)\longrightarrow\prod_i\Ext^n(X_i,Y)
\]
need not be injective, for any \(n\ge2\).
\end{proposition}

\sourcecredit{We have not found the proposition in the literature. For \(n=1\) the map is injective in every abelian category with direct sums, as we have seen; this is due to Colpi and Fuller (see \cite[Appendix~A]{CoupekStovicek2020}). So \(\Ext^1(-,Y)\) is zero for a direct sum if it is zero for all summands, and this is used in the theory of tilting objects of projective dimension one. For higher projective dimension one needs the same for \(\Ext^n\), and according to \cite[after Theorem~3.13]{ArgudinMonroy2022} it was not known in general whether the map is injective. If direct sums are exact, it is an isomorphism for all~\(n\) \cite[Theorem~3.12]{ArgudinMonroy2022}.}

\begin{proof}
Let \(E(V)=V^{**}/V\). By \eqref{eq:vi4-lin-two-exact} the object \(\kappa_{\mathcal{N}}V\) has a projective resolution with the terms \(P_0(E^rV)\) in degree \(2r\) and \(P_1(E^rV)\) in degree \(2r+1\). By \eqref{eq:vi4-lin-free-hom} a morphism \(P_0(R)\to Y\) is a linear map \(R\to Y_0\), and a morphism \(P_1(R)\to Y\) is a linear map \(R\to Y_1\). So for \(Y=K=(k,0,0,0)\) only the terms of even degree contribute, and for \(Y=S(k)=(0,k,0,0)\) only those of odd degree:
\[
 \Ext^{2r}_{\mathcal{N}}(\kappa_{\mathcal{N}}V,K)=(E^rV)^*,\qquad
 \Ext^{2r+1}_{\mathcal{N}}(\kappa_{\mathcal{N}}V,S(k))=(E^rV)^*.
\]
For \(V=k\) the resolution has only the two terms \(P_0(k)\) and \(P_1(k)\), because \(E(k)=0\), and \(\Ext^1_{\mathcal{N}}(K,S(k))=k^*\) is not zero. So \(K\) has projective dimension one. For \(V=k^{(\mathbb N)}\) we have \(\kappa_{\mathcal{N}}V=K^{(\mathbb N)}\), and \(E^rV\ne0\) for all~\(r\). Indeed, if \(W\) has infinite dimension, then \(E(W)\ne0\), and \(W\simeq W\oplus W\) gives \(E(W)\simeq E(W)\oplus E(W)\). So \(E(W)\) again has infinite dimension.
\end{proof}

The reason is that direct sums in \(\mathcal{N}\) are not exact. Let \(\mathcal A\) be an abelian category with direct sums and enough projective objects, let \((X_i)_{i\in I}\) be a family of objects, and let \(L_1\) be the value of the first left derived functor of \(\bigoplus\colon\mathcal A^I\to\mathcal A\) on this family. If \(Q\) is the direct sum of projective resolutions of the \(X_i\), the triangle \(\tau_{\ge1}Q\to Q\to\bigoplus_iX_i\to(\tau_{\ge1}Q)[1]\) gives the exact sequence
\[
 \textstyle 0\to\Ext^1(\bigoplus X_i,Y)\to\prod\Ext^1(X_i,Y)\to\Hom(L_1,Y)\to\Ext^2(\bigoplus X_i,Y)\to\prod\Ext^2(X_i,Y).
\]
So for \(n=1\) the map is bijective for all \(Y\) if and only if \(L_1=0\): for \(Y=\bigoplus_iZ_i\), where \(Z_i\) is the kernel of an epimorphism \(P_i\to X_i\) with \(P_i\) projective, the family of the extensions \(0\to Z_i\to P_i\to X_i\to0\), pushed out to \(Y\), is mapped to the inclusion \(L_1\to Y\), up to a sign. Parra, Saor\'in and Virili prove that the map is bijective if \(L_1=0\), also without projective objects \cite[Proposition~4.5]{ParraSaorinVirili2023}, and Argud\'in-Monroy that direct sums are exact if the map is bijective for all families and all~\(Y\) \cite[Theorem~4.3]{ArgudinMonroy2022}. Argud\'in-Monroy and Parra extend this to the colimits over other small categories \cite[Theorem~5]{ArgudinMonroyParra2022}. For countably many copies of \(K\) in \(\mathcal{N}\) the object \(L_1\) is \(\kappa_{\mathcal{N}}E(k^{(\mathbb N)})\).

\section{Objects with bounded homology}\label{sec:vi4-lin-finite}

In this section and the next three we assume the following.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item \(\mathcal{M}\) is an abelian category with enough projective objects, and \(\varphi\dashv\kappa\) is an adjunction between \(\mathcal{M}\) and \(\Mod_k\) with \(\kappa\) exact that satisfies the scalar normalization \eqref{eq:vi4-lin-scalar-normalization}.
\item Every object of \(\mathcal{M}\) is a subobject of an acyclic object.
\end{enumerate}
Under the scalar and interval hypotheses (H2) holds, because \(X\) is a subobject of \(J\otimes X\). It also holds if there is a functor \(I\) with the properties \eqref{eq:vi4-lin-embedding}. The tensor product itself will not be used, and no assumption is made on infinite direct sums.

The idea is this. For complexes with finitely many terms the construction of Section~\ref{sec:vi4-lin-chains} needs no infinite colimits. So in the localization every bounded complex can be replaced by an object of \(\mathcal{M}\), and one can compute with triangles in the bounded derived category. There the functor \(\kappa\) is right adjoint to the homology, as long as the homology is bounded. In this way we obtain the following theorem.

\begin{theorem}\label{thm:vi4-lin-bounded-all-rings}\label{thm:vi4-lin-bounded-targets}
Assume \textup{(H1)} and \textup{(H2)}. Let \(Y\) be an object of \(\mathcal{M}\) with \(H_n(F(Y))=0\) for all sufficiently large~\(n\). Then for every object \(X\) of \(\mathcal{M}\) the map
\[
 \Hom_{\mathcal C}(X,Y)\longrightarrow\Hom_{D(k)}(F(X),F(Y))
\]
is bijective. So the full subcategory of \(\mathcal C\) of the objects with bounded homology is equivalent to \(D^b(k)_{\ge0}\).
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026} under the scalar and interval hypotheses, by another method.}

\subsection{Fractions and bounded complexes}

Let \(D^b(\mathcal{M})\) be the derived category of the complexes with bounded homology, and let \(D^b_{\ge0}(\mathcal{M})\) be the full subcategory of the complexes without homology in negative degrees. By truncation every object of \(D^b_{\ge0}(\mathcal{M})\) is represented by a complex with finitely many terms, all in degrees \(\ge0\), and every morphism \(X\to Y\) between such complexes by a diagram \(X\to Y'\leftarrow Y\) of such complexes in which the second arrow is a quasi-isomorphism. We write \(W\) also for the class of the morphisms of \(D^b(\mathcal{M})\) that \(F\) makes invertible. Since \(D^b_{\ge0}(\mathcal{M})\) contains the cones of its morphisms, one can compute with fractions in \(D^b_{\ge0}(\mathcal{M})[W^{-1}]\) as in a triangulated category: every morphism \(X\to Y\) is of the form \(s^{-1}g\) with \(X\xrightarrow{g}Z\xleftarrow{s}Y\) and \(s\in W\), and \(g:X\to Y\) becomes zero if and only if \(sg=0\) for some \(s:Y\to Z\) in~\(W\).

\begin{proposition}\label{prop:vi4-lin-bounded-complexes}
Assume \textup{(H1)} and \textup{(H2)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every morphism \(X\to Y\) of \(\mathcal C\) is of the form \(s^{-1}u\) with morphisms
\begin{equation}\label{eq:vi4-lin-left-roof}
 X\xrightarrow{\ u\ }E\xleftarrow{\ s\ }Y
\end{equation}
of \(\mathcal{M}\), where \(s\) is a monomorphism in~\(W\).
\item A morphism \(u:X\to E\) of \(\mathcal{M}\) becomes zero in \(\mathcal C\) if and only if there is a morphism \(t:E\to T\) in \(W\) such that \(tu\) factors through an acyclic object.
\item The functor \(\mathcal{M}\to D^b_{\ge0}(\mathcal{M})\) induces an equivalence \(\mathcal C\simeq D^b_{\ge0}(\mathcal{M})[W^{-1}]\).
\end{enumerate}
\end{proposition}

\begin{proof}
The class \(W\) is stable under finite direct sums, so \(\mathcal C\) is an additive category. Acyclic objects are zero in it.

(a) Let \(w:A\to B\) belong to \(W\), and let \(A\to A'\) be a monomorphism to an acyclic object. The two together give a monomorphism \(A\to B\oplus A'\) in \(W\), and \(w\) is its composite with the projection \(p:B\oplus A'\to B\). In \(\mathcal C\) the inclusion \(B\to B\oplus A'\) is inverse to~\(p\), and it is also a monomorphism in~\(W\). So every morphism of \(\mathcal C\) is a composite of morphisms of \(\mathcal{M}\) and of inverses of monomorphisms in~\(W\). A monomorphism belongs to \(W\) if and only if its cokernel is acyclic. So the pushout of a monomorphism in \(W\) is again a monomorphism in~\(W\). By pushouts one can move all inverses to the left, and one obtains the form \(s^{-1}u\).

(c) Let \(Z\) be a complex with terms in the degrees \(0,\dots,n\). Put \(T_{n+1}=0\) and choose, for \(i=n,\dots,0\), acyclic objects \(A_{i+1}\) and exact sequences
\begin{equation}\label{eq:vi4-lin-finite-ses}
 0\longrightarrow T_{i+1}\xrightarrow{(a_i,-\iota_i)}Z_i\oplus A_{i+1}\longrightarrow T_i\longrightarrow0,
\end{equation}
where \(\iota_i:T_{i+1}\to A_{i+1}\) is a monomorphism and \(a_i\) is given by the differential on \(Z_{i+1}\) and by zero on~\(A_{i+2}\). As in the proof of Lemma~\ref{lem:vi4-lin-chain-realization} let \(B\) be the complex with the terms \(Z_i\oplus A_{i+1}\) and the differentials \(B_i\to T_i\to B_{i-1}\). The morphism \(B\to T_0\) is a quasi-isomorphism, and the projection \(B\to Z\) belongs to~\(W\), because its kernel has acyclic terms. So \(Z\) becomes isomorphic to the object \(T_0\) of~\(\mathcal{M}\). Let \(g:X\to Z_0\) be a morphism with \(X\) in~\(\mathcal{M}\). We regard it as a morphism of complexes \(X\to Z\). Under the isomorphism it corresponds to the composite \(X\to Z_0\to T_0\), because \((g,0):X\to B_0\) is compatible with both.

It follows that the functor in (c) is essentially surjective. It is full: for \(X\) and \(Y\) in \(\mathcal{M}\) a morphism \(X\to Y\) of the localization is given by \(X\xrightarrow{g}Z\xleftarrow{s}Y\), and we may choose the complex \(Z\) such that \(g\) and \(s\) are morphisms \(X\to Z_0\) and \(Y\to Z_0\). So it is also given by \(X\to T_0\leftarrow Y\).

Now let \(u:X\to E\) be a morphism of \(\mathcal{M}\) that is zero in \(D^b_{\ge0}(\mathcal{M})[W^{-1}]\). There is a morphism \(E\to Z\) in \(W\) whose composite with \(u\) is zero in \(D^b(\mathcal{M})\). We may choose the complex \(Z\) such that \(E\to Z\) is given by a morphism \(E\to Z_0\) and such that the composite \(X\to E\to Z_0\) is of the form \(dh\) for some \(h:X\to Z_1\). By \eqref{eq:vi4-lin-finite-ses} the two morphisms \(X\to Z_1\to T_1\xrightarrow{a_0}Z_0\to T_0\) and \(X\to Z_1\to T_1\xrightarrow{\iota_0}A_1\to T_0\) are equal. The first is the composite of \(u\) with \(t:E\to Z_0\to T_0\), and \(t\) belongs to~\(W\). So \(tu\) factors through the acyclic object~\(A_1\). This shows that \(u=0\) in~\(\mathcal C\), and it proves~(b). By~(a) the functor in (c) is faithful.
\end{proof}

\subsection{The quotient category}

Let \(\mathcal Z\) be the full subcategory of \(D^b(\mathcal{M})\) of the objects \(X\) with \(F(X)=0\), and let \(\mathcal T=D^b(\mathcal{M})/\mathcal Z\) be the quotient. It is a triangulated category, and it is obtained from \(D^b(\mathcal{M})\) by inverting~\(W\). The homology defines an exact functor \(F:\mathcal T\to D(k)\). A morphism of \(\mathcal T\) is an isomorphism as soon as its image under \(F\) is one.

Let \(K\) be a bounded complex of \(k\)-modules. By adjunction \(\Hom_{D(\mathcal{M})}(X,\kappa K)=\Hom_{D(k)}(F(X),K)\). So the morphisms to \(\kappa K\) do not change if \(W\) is inverted, and
\begin{equation}\label{eq:vi4-lin-scalar-ext}
 \Hom_{\mathcal T}(X,\kappa K)=\Hom_{D(\mathcal{M})}(X,\kappa K)=\Hom_{D(k)}(F(X),K)
\end{equation}
for all \(X\) in \(D^b(\mathcal{M})\).

\begin{lemma}\label{lem:vi4-lin-connective-replacement}
Assume \textup{(H1)}. Let \(X\) be an object of \(D^b(\mathcal{M})\) with \(F(X)\) in \(D_{\ge0}(k)\). There is a morphism \(X\to X'\) in \(W\) with \(X'\) in \(D^b_{\ge0}(\mathcal{M})\).
\end{lemma}

\begin{proof}
Suppose that \(X\) has no homology in degrees below \(m\), where \(m<0\). By induction it is enough to find a morphism \(X\to X'\) in \(W\) such that \(X'\) has no homology in degrees below \(m+1\). We may shift and assume that \(m=0\) and that \(F(X)\) has no homology in degree~\(0\).

Let \(P_\bullet\) be a projective resolution of \(X\) with terms in degrees \(\ge0\). Put \(V=\varphi(P_0)\) and \(U=\varphi(P_1)\). These are projective modules, because \(\kappa\) is exact. Since \(H_0(\varphi(P_\bullet))=0\), the map \(\varphi(d):U\to V\) is surjective. Choose \(g:V\to U\) with \(\varphi(d)g=1\). Let \(Y=P_\bullet/P_0\). It is a complex in degrees \(\ge1\), and there is a triangle
\[
 X\longrightarrow Y\xrightarrow{\ \partial\ }P_0[1]\longrightarrow X[1].
\]
Now \(P_1[1]\) is a subcomplex of \(Y\), and the restriction of \(\partial\) to it is~\(d\), if the sign of \(\partial\) is chosen suitably. Let \(Y'\) be the homotopy pushout of \(Y\leftarrow P_1[1]\to\kappa U[1]\). Like the other three complexes it has no homology in degrees below~\(1\). The unit \(P_1\to\kappa\varphi(P_1)=\kappa U\) belongs to \(W\), and so does \(Y\to Y'\).

By \eqref{eq:vi4-lin-scalar-ext} the composite \(Y\to P_0[1]\to\kappa V[1]\) extends in exactly one way to a morphism \(q:Y'\to\kappa V[1]\). On \(\kappa U[1]\) it is \(\kappa(\varphi(d))\). So the composite of \(\kappa(g):\kappa V[1]\to\kappa U[1]\to Y'\) with \(q\) is the identity, and \(Y'=\kappa V[1]\oplus X'\), where \(X'\to Y'\xrightarrow{q}\kappa V[1]\) is part of a triangle. As a direct summand of \(Y'\) the object \(X'\) has no homology in degrees below~\(1\). The morphisms \(Y\to Y'\) and \(P_0[1]\to\kappa V[1]\) can be completed to a morphism of triangles, and its third component \(X\to X'\) belongs to~\(W\).
\end{proof}

\begin{proposition}\label{prop:vi4-lin-suspension-full}\label{prop:vi4-lin-suspension-faithful}
Assume \textup{(H1)} and \textup{(H2)}. The functor \(\mathcal C\to\mathcal T\) is fully faithful. Its image consists of the objects \(X\) with \(F(X)\) in \(D_{\ge0}(k)\).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:vi4-lin-bounded-complexes} we can replace \(\mathcal C\) by \(D^b_{\ge0}(\mathcal{M})[W^{-1}]\). Let \(X\) and \(Y\) be in \(D^b_{\ge0}(\mathcal{M})\). Then \(\Hom_{\mathcal T}(X,Y)\) is the colimit of the groups \(\Hom_{D^b(\mathcal{M})}(X,Y')\) over the morphisms \(Y\to Y'\) in \(W\). By Lemma~\ref{lem:vi4-lin-connective-replacement} it is enough to take those with \(Y'\) in \(D^b_{\ge0}(\mathcal{M})\). They give the group of morphisms in \(D^b_{\ge0}(\mathcal{M})[W^{-1}]\). The statement on the image is Lemma~\ref{lem:vi4-lin-connective-replacement} again.
\end{proof}

So \(\mathcal C\) is one half of a triangulated category, just as \(D_{\ge0}(k)\) is one half of \(D(k)\). For an object \(X\) of \(\mathcal{M}\) let \(SX=A/X\), where \(A\) is an acyclic object that contains~\(X\). In \(\mathcal T\) we have \(SX=X[1]\), because \(A=0\) there. So the suspension \(S\) is a fully faithful functor from \(\mathcal C\) to itself, and its image consists of the objects \(Y\) with \(\varphi(Y)=0\).

\begin{proof}[Proof of Theorem~\ref{thm:vi4-lin-bounded-all-rings}]
Let \(F(Y)\) have bounded homology. By truncation we find a bounded complex \(K\) of modules in degrees \(\ge0\) and an isomorphism \(F(Y)\simeq K\) in \(D(k)\). The morphism \(Y\to\kappa K\) that corresponds to it by adjunction belongs to~\(W\), because \(F(\kappa K)=K\). So \(Y\simeq\kappa K\) in \(\mathcal T\), and by \eqref{eq:vi4-lin-scalar-ext} the map \(\Hom_{\mathcal T}(X,Y)\to\Hom_{D(k)}(F(X),F(Y))\) is bijective for all \(X\) in \(\mathcal T\). For \(X\) in \(\mathcal C\) this is the first statement, by Proposition~\ref{prop:vi4-lin-suspension-faithful}. Every bounded complex \(K\) in degrees \(\ge0\) occurs, because \(\kappa K\) belongs to the image of~\(\mathcal C\).
\end{proof}

If \(k\) is a field, or more generally a hereditary ring such as~\(\Z\), then every complex of modules is isomorphic in \(D(k)\) to the direct sum of its homology modules, each in its degree. So over such a ring the objects of \(\mathcal C\) with bounded homology are the finite direct sums of objects \(S^n\kappa V_n\).

There is a similar statement for the first variable. Here \(Y\) is arbitrary, and the condition is on~\(X\).

\begin{corollary}\label{cor:vi4-lin-finite-projective-sources}\label{prop:vi4-lin-projective-sources}\label{prop:vi4-lin-suspended-sources}
Assume \textup{(H1)} and \textup{(H2)}. Let \(X\) be an object of \(\mathcal{M}\) such that \(F(X)\) is isomorphic in \(D(k)\) to a bounded complex of projective modules. Then the map
\[
 \Hom_{\mathcal C}(X,Y)\longrightarrow\Hom_{D(k)}(F(X),F(Y))
\]
is bijective for every object \(Y\) of~\(\mathcal{M}\). This applies to the projective objects of \(\mathcal{M}\), to the objects \(S^n\kappa V\) with \(V\) projective, and to every \(X\) with bounded homology if the modules \(H_n(F(X))\) have finite projective dimension.
\end{corollary}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{proof}
We prove the statement for all \(Y\) in \(\mathcal T\). As before \(X\simeq\kappa K\) in \(\mathcal T\), now with a bounded complex \(K\) of projective modules. Such a complex is built from its terms by finitely many triangles. So we may assume that \(X=\kappa V\) with a projective module~\(V\). Let \(Q\to\kappa V\) be an epimorphism with \(Q\) projective. Then \(\varphi(Q)\to V\) is surjective, and \(V\) is a direct summand of \(\varphi(Q)\). In \(\mathcal T\) we have \(\kappa\varphi(Q)\simeq Q\). So we may assume that \(X=Q\) is a projective object of~\(\mathcal{M}\).

If \(Y\) belongs to \(D^b(\mathcal{M})\) and has no homology in degrees \(\le0\), then \(\Hom_{\mathcal T}(Q,Y)=0\). Indeed, an element is given by morphisms \(Q\to Y'\leftarrow Y\) of \(D^b(\mathcal{M})\), the second in~\(W\). By Lemma~\ref{lem:vi4-lin-connective-replacement}, applied to \(Y'[-1]\), we may assume that \(Y'\) has no homology in degrees \(\le0\) either, and then the morphism \(Q\to Y'\) is zero. The group \(\Hom_{D(k)}(\varphi(Q),F(Y))\) is zero for the same reason. Now let \(Y\) be arbitrary, and let \(P_\bullet\) be a projective resolution. The terms of degree \(\le1\) form a bounded subcomplex~\(P'\), and \(P_\bullet/P'\) has no homology in degrees \(\le1\). So the morphisms from \(Q\) to \(Y\) are the same as those from \(Q\) to~\(P'\), in \(\mathcal T\) and in \(D(k)\). Since \(F(P')=\varphi(P')\) is bounded, the statement follows from the proof of Theorem~\ref{thm:vi4-lin-bounded-all-rings}.

A complex with bounded homology is built from its homology modules by finitely many triangles, and a module of finite projective dimension has a finite projective resolution. This gives the last statement.
\end{proof}

By Theorem~\ref{thm:vi4-lin-bounded-all-rings} and Corollary~\ref{cor:vi4-lin-finite-projective-sources} the functor \(\mathcal C\to D_{\ge0}(k)\) can fail to be bijective only on morphisms between two objects with infinitely many homology modules, at least if \(k\) has finite global dimension.

\subsection{Quotients of acyclic objects}

By (H2) every object is a subobject of an acyclic object. We shall also need quotients.

\begin{proposition}\label{prop:vi4-lin-desuspension}
Assume \textup{(H1)} and \textup{(H2)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An object \(Y\) of \(\mathcal{M}\) is a quotient of an acyclic object if and only if \(\varphi(Y)=0\).
\item Let \(f:X\to Y\) be a morphism of \(\mathcal{M}\) for which \(\varphi(f)\) is surjective. Then \(f\) is the composite of a monomorphism in \(W\) and an epimorphism.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since \(\varphi\) is right exact, the condition is necessary. Let \(\varphi(Y)=0\). Choose epimorphisms \(P\to Y\), with kernel \(K\), and \(Q\to K\), with \(P\) and \(Q\) projective. The module \(V=\varphi(P)\) is projective, and \(\varphi(Q)\to\varphi(K)\to V\) is surjective. Choose a section \(g:V\to\varphi(Q)\). Let \(Q\to A'\) be a monomorphism to an acyclic object. The unit of \(Q\) and this morphism together give a monomorphism \(Q\to\kappa\varphi(Q)\oplus A'\) in~\(W\). Let \(P'\) be the pushout of it along \(Q\to K\to P\). Then \(P\to P'\) is a monomorphism in~\(W\). The epimorphism \(P\to Y\) extends to \(P'\), by zero on \(\kappa\varphi(Q)\oplus A'\).

The composite \(\kappa V\xrightarrow{\kappa(g)}\kappa\varphi(Q)\to P'\) induces the identity of \(V=\varphi(P)=\varphi(P')\) under~\(\varphi\). So by adjunction its composite with the unit \(P'\to\kappa\varphi(P')=\kappa V\) is the identity, and \(P'=\kappa V\oplus A\). Since \(F(P')=V[0]=F(\kappa V)\), the object \(A\) is acyclic. The epimorphism \(P'\to Y\) is zero on \(\kappa V\). So it induces an epimorphism \(A\to Y\).

(b) Let \(X\to A'\) be a monomorphism to an acyclic object, and let \(C\) be the cokernel of the monomorphism \(X\to Y\oplus A'\) that it defines together with~\(f\). Then \(\varphi(C)\) is the cokernel of \(\varphi(f)\), so it is zero. By (a) there is an epimorphism \(A\to C\) with \(A\) acyclic. Let \(E\) be the fiber product of \(Y\oplus A'\) and \(A\) over~\(C\). The sequence \(0\to X\to E\to A\to0\) is exact, so \(X\to E\) is a monomorphism in~\(W\). The morphism \(E\to Y\oplus A'\to Y\) is an epimorphism, and its composite with \(X\to E\) is~\(f\).
\end{proof}

\section{Infinite sums and products in the localization}\label{sec:vi4-lin-infinite}

We keep the assumptions (H1) and~(H2). By the last section the open part of the question is about objects with infinitely many homology modules. To build such an object from bounded ones one needs an infinite construction. We show that the functor \(F:\mathcal C\to D_{\ge0}(k)\) is an equivalence as soon as one kind of infinite construction is possible in~\(\mathcal C\). First we show that it is enough to know that the functor is full.

\begin{proposition}\label{prop:vi4-lin-fullness-general}\label{prop:vi4-lin-fullness-faithfulness}\label{prop:vi4-lin-fullness-realization}
Assume \textup{(H1)} and \textup{(H2)}, and let the functor \(F:\mathcal C\to D_{\ge0}(k)\) be full.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It is faithful.
\item If \(\mathcal{M}\) has countable direct sums, it is an equivalence.
\end{enumerate}
\end{proposition}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{proof}
For two objects of \(\mathcal T\) there is a number \(n\) such that their shifts by \(n\) belong to~\(\mathcal C\). So \(F:\mathcal T\to D(k)\) is full as well.

(a) Let \(f:X\to Y\) be a morphism of \(\mathcal T\) with \(F(f)=0\), and let \(X\xrightarrow{f}Y\xrightarrow{g}Z\to X[1]\) be a triangle. Then \(F(g)\) has a left inverse. It is of the form \(F(r)\) with \(r:Z\to Y\). Since \(F(rg)=1\), the morphism \(rg\) is an isomorphism. From \(rgf=0\) we get \(f=0\).

(b) Let \(\mathcal R\) be the class of the complexes that are isomorphic to \(F(X)\) for some \(X\) in~\(\mathcal T\). Since \(F\) is full, \(\mathcal R\) contains the cone of every morphism between two of its objects. We have to show that \(\mathcal R\) contains every complex \(P\) with terms in degrees~\(\ge0\). (An object \(X\) of \(\mathcal T\) with \(F(X)\simeq P\) then belongs to \(\mathcal C\), by Proposition~\ref{prop:vi4-lin-suspension-faithful}.)

First let the differential of \(P\) be zero, so that \(P=\bigoplus_nV_n[n]\). In \(D(k)\) this is the direct sum and also the product of the objects \(V_n[n]\). Let \(P^{(\mathbb N)}\) be the direct sum of countably many copies of \(P\), and consider the object \(X=\bigoplus_nS^n\kappa(V_n^{(\mathbb N)})\) of~\(\mathcal{M}\). The inclusions of the summands and the projections to them define morphisms \(P^{(\mathbb N)}\to F(X)\to P^{(\mathbb N)}\) whose composite is the identity. So \(F(X)=P^{(\mathbb N)}\oplus E\) for some complex~\(E\). Consider the endomorphism of \(F(X)\) that moves the copies of \(P\) by one place and is the identity on~\(E\). Its cone is \(P\), and so \(P\) belongs to~\(\mathcal R\).

Now let \(P\) be arbitrary, with cycles \(Z_n\) and boundaries \(B_n\) in \(P_n\). The complexes \(Z=\bigoplus Z_n[n]\) and \(B=\bigoplus B_n[n]\) have the differential zero, and there is an exact sequence \(0\to Z\to P\to B[1]\to0\). So \(P\) is the cone of a morphism \(B\to Z\) in \(D(k)\), and it belongs to~\(\mathcal R\).
\end{proof}

In~(b) one cannot do without the direct sums. Let \(k\) be a field and \(\mathcal{M}\) the category of the bounded complexes of vector spaces in degrees \(\ge0\), with \(\varphi=H_0\). Then \textup{(H1)} and \textup{(H2)} hold, and \(F\) is fully faithful. But the objects \(F(X)\) are only the complexes with bounded homology.

\begin{proposition}\label{prop:vi4-lin-intrinsic-coproducts}\label{prop:vi4-lin-intrinsic-products}
Assume \textup{(H1)} and \textup{(H2)}. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functor \(F:\mathcal C\to D_{\ge0}(k)\) is an equivalence.
\item In \(\mathcal C\) every sequence \((X_n)\) of objects has a direct sum.
\item In \(\mathcal C\) every sequence \((Y_n)\) of objects has a product.
\end{enumerate}
In \textup{(ii)} it is enough to consider sequences for which every \(F(X_n)\) is isomorphic to a bounded complex of projective modules, and in \textup{(iii)} sequences for which every \(F(Y_n)\) has bounded homology. The functor \(F\) commutes with all direct sums and products, with any set of indices, that exist in~\(\mathcal C\).
\end{proposition}

\sourcecredit{Proved in \cite{Linearization2026}.}

Direct sums and products are meant in the sense of the category \(\mathcal C\). They need not come from direct sums and products in~\(\mathcal{M}\).

\begin{proof}
We begin with the last statement. Let \(A\) be the direct sum in \(\mathcal C\) of a family \((X_i)\), and let \(E\) be an injective cogenerator of the category of \(k\)-modules. By \eqref{eq:vi4-lin-scalar-ext} we have for all \(n\ge0\)
\begin{align*}
 \Hom_{D(k)}(F(A),E[n])&=\Hom_{\mathcal C}(A,S^n\kappa E)=\prod_i\Hom_{\mathcal C}(X_i,S^n\kappa E)\\
 &=\Hom_{D(k)}\Bigl(\bigoplus_iF(X_i),E[n]\Bigr).
\end{align*}
For every complex \(K\) we have \(\Hom_{D(k)}(K,E[n])=\Hom_k(H_n(K),E)\). So \(\bigoplus_iF(X_i)\to F(A)\) induces isomorphisms on homology. Now let \(A\) be the product in \(\mathcal C\) of a family \((Y_i)\). By Corollary~\ref{cor:vi4-lin-finite-projective-sources}
\[
 H_n(F(A))=\Hom_{\mathcal C}(S^n\kappa k,A)=\prod_i\Hom_{\mathcal C}(S^n\kappa k,Y_i)=\prod_iH_n(F(Y_i)),
\]
and so \(F(A)\to\prod_iF(Y_i)\) is an isomorphism.

It is clear that (i) implies (ii) and~(iii). Assume (ii) for the sequences named above. Let \(P\) be a complex of projective modules with terms in degrees \(\ge0\), and let \(P_{\le n}\) be the subcomplex of the terms of degree \(\le n\). The objects \(X_n=\kappa P_{\le n}\) of \(\mathcal T\) belong to~\(\mathcal C\). Let \(A\) be their direct sum in~\(\mathcal C\). For every \(m\ge0\) the direct sum of the \(S^mX_n\) also exists, and it is \(S^mA\), because \(F\) commutes with both. Since every object of \(\mathcal T\) has a shift that belongs to~\(\mathcal C\), it follows that \(A\) is the direct sum of the \(X_n\) in~\(\mathcal T\) as well. Let \(\sigma:A\to A\) be given by the morphisms \(X_n\to X_{n+1}\), and consider a triangle
\[
 A\xrightarrow{1-\sigma}A\longrightarrow Z\longrightarrow A[1].
\]
Its image under \(F\) shows that \(F(Z)\) is the union of the \(P_{\le n}\), that is~\(P\). So \(Z\) belongs to~\(\mathcal C\). Let \(Y\) be any object of~\(\mathcal T\). By Corollary~\ref{cor:vi4-lin-finite-projective-sources} the map \(\Hom_{\mathcal T}(-,Y)\to\Hom_{D(k)}(F(-),F(Y))\) is bijective for the shifts of the \(X_n\), hence for the shifts of \(A\), and by the five lemma for~\(Z\). Finally let \(X\) be an object of~\(\mathcal C\). We choose \(P\) with \(P\simeq F(X)\). The isomorphism \(F(Z)\simeq F(X)\) comes from a morphism \(Z\to X\), and this is an isomorphism. So the map is bijective for \(X\) too. We have shown that \(F\) is fully faithful, and that every \(P\) is of the form \(F(Z)\).

Assume (iii) for the sequences named above. Let \(K\) be a complex of modules with terms in degrees \(\ge0\), and let \(K_n\) be its quotient with the homology modules \(H_i(K)\) for \(i\le n\). The objects \(Y_n=\kappa K_n\) belong to~\(\mathcal C\). Let \(A\) be their product in~\(\mathcal C\), let \(\sigma:A\to A\) be given by the morphisms \(Y_{n+1}\to Y_n\), and consider a triangle
\[
 L\longrightarrow A\xrightarrow{1-\sigma}A\longrightarrow L[1]
\]
in~\(\mathcal T\). The maps \(K_{n+1}\to K_n\) are surjective, and in every degree they are bijective from some \(n\) on. So \(1-\sigma\) is surjective on \(\prod_nK_n\), and its kernel is~\(K\). Since \(F\) commutes with the product, we get \(F(L)=K\), and \(L\) belongs to~\(\mathcal C\). Let \(X\) be an object of~\(\mathcal C\). By Theorem~\ref{thm:vi4-lin-bounded-all-rings} the map \(\Hom_{\mathcal T}(X,-)\to\Hom_{D(k)}(F(X),F(-))\) is bijective for the \(Y_n\), and so for~\(A\). It is also bijective for \(A[-1]\), because a morphism \(X\to A[-1]\) is the same as a morphism \(SX\to A\). By the five lemma it is bijective for~\(L\). If \(Y\) is an object of \(\mathcal C\), take \(K\simeq F(Y)\). The isomorphism \(F(Y)\simeq F(L)\) comes from a morphism \(Y\to L\), and this is an isomorphism. So \(F\) is fully faithful, and every \(K\) is of the form \(F(L)\).
\end{proof}

\section{Sufficient conditions}\label{sec:vi4-lin-positive}

Since \(\mathcal{M}\) has enough projective objects, products in \(\mathcal{M}\) are exact as far as they exist: a morphism from a projective object to \(\prod Y_i\) lifts to \(\prod X_i\) if the \(X_i\to Y_i\) are epimorphisms. For direct sums there is no such general statement, and this is why they appear in the following theorem.

\begin{theorem}\label{thm:vi4-lin-positive}
Assume \textup{(H1)} and \textup{(H2)}. The functor \(F:\mathcal C\to D_{\ge0}(k)\) is an equivalence in each of the following cases.
\begin{enumerate}[label=(\roman*)]
\item The category \(\mathcal{M}\) has countable direct sums, and the homology commutes with them. This is so if countable direct sums in \(\mathcal{M}\) are exact. It is also so if there is a tensor product as in Section~\ref{sec:vi4-lin-setup} and the functor \(\kappa(k^{(\mathbb N)})\otimes-\) is exact.
\item The category \(\mathcal{M}\) has countable products, and there is a class \(\mathcal K\) of acyclic objects that contains zero and all countable products of its objects, such that every object of \(\mathcal{M}\) is a subobject of an object in~\(\mathcal K\).
\item The category \(\mathcal{M}\) has countable direct sums, and the left derived functors \(L_i\bigoplus\) of the direct sum of sequences are zero for all sufficiently large~\(i\).
\end{enumerate}
Condition \textup{(ii)} is satisfied if \(\mathcal{M}\) has countable products and one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item the scalar and interval hypotheses hold, and the monomorphism \(\alpha\otimes1_J:J\to J\otimes J\) splits, that
is, there is a morphism \(\mu:J\otimes J\to J\) with
\(\mu(\alpha\otimes1_J)=1_J\);
\item \(\mathcal{M}\) has enough injective objects;
\item every countable product of acyclic objects is acyclic.
\end{enumerate}
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}, except for~\textup{(iii)} and the last statement in~\textup{(i)}, which are new here. The condition in~\textup{(iii)} is the dual, for sequences, of the axiom \(\mathrm{AB}4^*\)-\(n\) of Roos \cite[Definition~1.1]{Roos2006}.}

\begin{corollary}\label{cor:vi4-lin-literal}
Assume the scalar and interval hypotheses and the unit normalization \eqref{eq:vi4-lin-unit-normalization}, so that the assumptions \textup{(a)} to~\textup{(d)} of scan~48 hold. Then \eqref{eq:vi4-lin-question} is an equivalence in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All direct sums in \(\mathcal{M}\) are exact. In particular this is so if \(\mathcal{M}\) is a Grothendieck category, for instance the category of \(k\)-linear presheaves on a small \(k\)-linear category, as in the corollary on scan~49.
\item For every free module \(V\) the functor \(\kappa(V)\otimes-\) is exact.
\end{enumerate}
\end{corollary}

\sourcecredit{For case~\textup{(i)} see \cite[Corollary~1.7 and \S5.6]{Linearization2026}. Case~\textup{(ii)} uses Proposition~\ref{prop:vi4-lin-flat-constants} and is new here.}

\begin{proof}
In both cases the homology commutes with direct sums: in case~(i) because a direct sum of projective resolutions is a projective resolution, in case~(ii) by Proposition~\ref{prop:vi4-lin-flat-constants}. The functor \(\kappa\) commutes with direct sums too, because it has the right adjoint~\(\psi\). So \(F(\kappa V)\to V[0]\) is an isomorphism for every free module~\(V\). For the other modules this follows with a free resolution, as in the proof of Lemma~\ref{lem:vi4-lin-normalization}. So the scalar normalization holds, and Theorem~\ref{thm:vi4-lin-positive}(i) applies.
\end{proof}

An object \(X\) is called flat if the functor \(X\otimes-\) is exact. On scan~48 Grothendieck names the flatness of \(J/\mathbf{1}\) as an example for the first half of~(d), and on scans~50 and~58 he considers flat objects~\(J\). He does not ask that the constant objects are flat. By the corollary this would be sufficient for the theorem on scan~49. The flatness of \(J\) and \(J/\mathbf{1}\) is not sufficient: in the counterexample of Theorem~\ref{thm:vi4-lin-counterexample} these two objects are flat, but \(\kappa(V)\) is not flat for any vector space \(V\) of infinite dimension.

\subsection{Conditions on direct sums}

We prove the cases (i) and~(iii). If direct sums of sequences are exact, then the direct sum of projective resolutions is a projective resolution of the direct sum. Since \(\varphi\) commutes with direct sums, the homology does so too. This is the second statement in~(i). The third one is Proposition~\ref{prop:vi4-lin-flat-constants}.

Let \(\mathcal{M}^{\mathbb N}\) be the category of the sequences of objects of~\(\mathcal{M}\), and let \(W^{\mathbb N}\) be the class of the sequences of morphisms in~\(W\). The functor
\[
 \mathcal{M}^{\mathbb N}[(W^{\mathbb N})^{-1}]\longrightarrow\mathcal C^{\mathbb N}
\]
is an equivalence. By Proposition~\ref{prop:vi4-lin-bounded-complexes}(a) it is full, since every sequence of morphisms of \(\mathcal C\) is given by one sequence of fractions \(s_n^{-1}u_n\). It is also faithful. The proof of part~(a) is valid for sequences too, so every morphism on the left side is of the form \(s^{-1}u\). If the morphisms \(u_n:X_n\to E_n\) become zero in \(\mathcal C\), then by part~(b) there are morphisms \(t_n\) in \(W\) such that \(t_nu_n\) factors through an acyclic object~\(A_n\), and the sequence \((A_n)\) is zero on the left side.

In case (i) the functor \(\bigoplus:\mathcal{M}^{\mathbb N}\to\mathcal{M}\) takes \(W^{\mathbb N}\) into~\(W\). It is left adjoint to the functor that takes an object to a constant sequence. So the two functors induce adjoint functors between \(\mathcal C^{\mathbb N}\) and \(\mathcal C\). This means that sequences in \(\mathcal C\) have direct sums, and the theorem follows from Proposition~\ref{prop:vi4-lin-intrinsic-coproducts}.

In case~(iii) we use bounded complexes. Let \((X_n)\) be a sequence of objects of \(\mathcal{M}\) with projective resolutions \(P^{(n)}\). The homology of the complex \(\bigoplus_nP^{(n)}\) in degree \(i\) is the value of \(L_i\bigoplus\) on the sequence. So by assumption the derived functor \(\mathbb L\bigoplus\) takes \(D^b_{\ge0}(\mathcal{M}^{\mathbb N})\) to \(D^b_{\ge0}(\mathcal{M})\). It is left adjoint to the functor of constant sequences, and
\[
 F\Bigl(\bigoplus_nP^{(n)}\Bigr)=\bigoplus_n\varphi(P^{(n)})=\bigoplus_nF(X_n).
\]
So it takes \(W^{\mathbb N}\) into~\(W\). Proposition~\ref{prop:vi4-lin-bounded-complexes}(c) holds for sequences too, with the same proof. So the localization of \(D^b_{\ge0}(\mathcal{M}^{\mathbb N})\) is \(\mathcal C^{\mathbb N}\), and again we obtain a left adjoint of the functor of constant sequences \(\mathcal C\to\mathcal C^{\mathbb N}\). \qed

In case (c) one can argue in the same way with products. The product of a sequence of monomorphisms in \(W\) is then again a monomorphism in \(W\), because its cokernel is a product of acyclic objects, and it follows easily that the functor \(\prod:\mathcal{M}^{\mathbb N}\to\mathcal{M}\) takes \(W^{\mathbb N}\) into~\(W\).

\subsection{Contractible objects}

\begin{definition}\label{def:vi4-lin-contractible}
Assume the scalar and interval hypotheses. An object \(A\) of \(\mathcal{M}\) is \emph{contractible} if the monomorphism
\(\alpha\otimes1_A:A\to J\otimes A\) splits.
\end{definition}

\begin{lemma}\label{lem:vi4-lin-contractible}
Contractible objects are acyclic. Direct summands and products of contractible objects are contractible. If \(\alpha\otimes1_J\) splits, then \(J\otimes X\) is contractible for every object~\(X\).
\end{lemma}

\begin{proof}
If \(A\) is contractible, then \(F(A)\) is a direct summand of \(F(J\otimes A)=0\). Let \(r_i:J\otimes A_i\to A_i\) be left inverses of the morphisms \(\alpha\otimes1\), and let \(A=\prod A_i\). The morphism \(J\otimes A\to A\) with the components \(r_i(1\otimes\operatorname{pr}_i)\) is a left inverse of \(\alpha\otimes1_A\). For direct summands the statement is clear. If \(\mu(\alpha\otimes1_J)=1_J\), then \(\mu\otimes1_X\) is a left inverse of \(\alpha\otimes1_{J\otimes X}\).
\end{proof}

So in case~(a) one can take for \(\mathcal K\) the class of the contractible objects, because \(X\) is a subobject of \(J\otimes X\). In case~(b) one takes the injective objects. An injective object is a direct summand of every object that contains it. So by (H2) it is acyclic. In case~(c) one takes all acyclic objects.

\subsection{Complexes with terms in \texorpdfstring{\(\mathcal K\)}{K}}

It remains to prove the theorem under condition~(ii). For the first step the objects of \(\mathcal K\) need not be acyclic.

\begin{proposition}\label{prop:vi4-lin-coresolution}
Let \(\mathcal{M}\) be an abelian category with enough projective objects and countable products. Let \(\mathcal K\) be a class of objects that contains zero and all countable products of its objects, such that every object of \(\mathcal{M}\) is a subobject of an object in~\(\mathcal K\). Then every complex \(C\) in \(\Ch_{\ge0}(\mathcal{M})\) is isomorphic in \(D(\mathcal{M})\) to a complex \(T\) whose terms belong to~\(\mathcal K\). The complex \(T\) may have terms in all degrees, positive and negative.
\end{proposition}

\begin{proof}
If \(G\) is a complex with \(G_n=0\) for \(n>N\), there is a quasi-isomorphism \(G\to G'\) such that the \(G'_n\) belong to \(\mathcal K\) and are zero for \(n>N\) \cite[Lemma 13.15.5, tag 05T6]{StacksProject}. For a complex \(C\) with infinitely many terms we use its Postnikov tower. Let \(\tau_{\le d}C\) be the quotient of \(C\) with the homology objects \(H_n(C)\) for \(n\le d\). We construct one after the other complexes \(T^{(d)}\) with terms in \(\mathcal K\) that are zero in degrees \(>d\), isomorphisms \(\tau_{\le d}C\simeq T^{(d)}\) in \(D(\mathcal{M})\), and epimorphisms \(T^{(d+1)}\to T^{(d)}\) that are compatible with these isomorphisms and split in every degree.

For \(d=0\) apply the statement above to \(H_0(C)\). Let \(T^{(d)}\) be given, and let \(H=H_{d+1}(C)\). There is a triangle
\[
 \tau_{\le d+1}C\longrightarrow\tau_{\le d}C\longrightarrow H[d+2]\longrightarrow(\tau_{\le d+1}C)[1].
\]
By truncation and by the statement above, the morphism \(T^{(d)}\simeq\tau_{\le d}C\to H[d+2]\) is represented by a morphism of complexes \(v:T^{(d)}\to G'\), where \(G'\) is quasi-isomorphic to \(H[d+2]\), has terms in \(\mathcal K\), and is zero in degrees \(>d+2\). Let \(T^{(d+1)}\) be the shifted cone \(\operatorname{cone}(v)[-1]\). Its terms are \(T^{(d)}_n\oplus G'_{n+1}\).

Let \(T\) be the inverse limit of the \(T^{(d)}\). Its term in degree \(n\) is the product of \(T^{(0)}_n\) and of the terms \(G'_{n+1}\) of all steps, so it belongs to~\(\mathcal K\). The sequence
\[
 0\longrightarrow T\longrightarrow\prod_dT^{(d)}
 \xrightarrow{\ 1-\sigma\ }\prod_dT^{(d)}\longrightarrow0
\]
is exact, where \(\sigma\) is given by the morphisms \(T^{(d+1)}\to T^{(d)}\). Since products in \(\mathcal{M}\) are exact, \(\prod_dT^{(d)}\) is the product in \(D(\mathcal{M})\) too \cite[Lemma 13.34.2]{StacksProject}. So the compatible morphisms \(C\to\tau_{\le d}C\simeq T^{(d)}\) come from a morphism \(C\to T\) in \(D(\mathcal{M})\). In a fixed degree \(n\) the homology of \(T^{(d)}\) is \(H_n(C)\) for all \(d\ge n\), and the transition maps are isomorphisms there. So \(1-\sigma\) is surjective on the products of these homology objects, with kernel \(H_n(C)\), and \(C\to T\) is an isomorphism.
\end{proof}

\begin{proposition}\label{prop:vi4-lin-realization}
Assume \textup{(H1)} and condition \textup{(ii)} of Theorem~\ref{thm:vi4-lin-positive}. For
every \(C\) in \(D_{\ge0}(\mathcal{M})\) there are an object \(R\) of \(\mathcal{M}\) and a morphism
\(R\to C\) in \(D(\mathcal{M})\) that \(F\) makes invertible.
\end{proposition}

\begin{proof}
Let \(T\) be a complex as in Proposition~\ref{prop:vi4-lin-coresolution}. It has no homology in negative degrees. So \(C\) is isomorphic to the complex
\[
 \cdots\longrightarrow T_2\longrightarrow T_1\longrightarrow R,\qquad
 R=\ker(T_0\to T_{-1}).
\]
The quotient of this complex by its subcomplex \(R\) has acyclic terms and lies in degrees \(\ge1\). So its homology \(F\) is zero, as we saw in the proof of Lemma~\ref{lem:vi4-lin-chain-realization}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi4-lin-positive} under condition \textup{(ii)}]
Let \(K\) be a complex in \(D_{\ge0}(k)\). Proposition~\ref{prop:vi4-lin-realization}, applied to \(\kappa K\), gives an object \(R\) with \(F(R)\simeq F(\kappa K)=K\). So the functor is essentially surjective. By Proposition~\ref{prop:vi4-lin-fullness-faithfulness}(a) we only have to show that it is full.

Let \(X\) and \(Y\) be objects of \(\mathcal{M}\), and let \(f:F(X)\to F(Y)\) be a morphism in \(D(k)\). By Proposition~\ref{prop:vi4-lin-desuspension}(b) the unit \(Y\to\kappa\varphi(Y)\) is the composite of a monomorphism \(Y\to Y'\) in \(W\) and an epimorphism \(Y'\to\kappa\varphi(Y)\), and this is the unit of~\(Y'\). So we may replace \(Y\) by \(Y'\) and assume that \(Y\to\kappa\varphi(Y)\) is an epimorphism. The adjunction between \(F\) and \(\kappa\) gives morphisms \(u_X:X\to\kappa F(X)\) and \(u_Y:Y\to\kappa F(Y)\) in \(D_{\ge0}(\mathcal{M})\). They belong to \(W\), and in degree zero \(u_Y\) induces the epimorphism \(Y\to\kappa\varphi(Y)\) on homology objects. Let \(E\) be the homotopy fiber product of
\[
 X\xrightarrow{\ \kappa(f)u_X\ }\kappa F(Y)\xleftarrow{\ u_Y\ }Y.
\]
It has no homology in degree \(-1\), because \(u_Y\) induces an epimorphism in degree zero. So it belongs to \(D_{\ge0}(\mathcal{M})\), and \(E\to X\) belongs to \(W\) like~\(u_Y\). By Proposition~\ref{prop:vi4-lin-realization} there is a morphism \(R\to E\) in \(W\) with \(R\) in~\(\mathcal{M}\). The composites \(a:R\to X\) and \(b:R\to Y\) are morphisms of \(\mathcal{M}\), \(a\) belongs to~\(W\), and \(u_Yb=\kappa(f)u_Xa\). By adjunction this says that \(F(b)=fF(a)\). So \(f\) is the image of the morphism \(ba^{-1}\) of~\(\mathcal C\).
\end{proof}

\subsection{Examples}

\begin{remark}\label{rem:vi4-lin-three}
For the presheaves of \(k\)-modules on a test category \(A\) one can use several of these conditions. Direct sums are exact, and there are enough injective objects. There is also an interval as in~(a). Let \(I\) be the presheaf of sets \(a\mapsto\Hom_{\Cat}(A/a,\{0<1\})\) with its two constant sections \(e_0\) and~\(e_1\). It is locally aspheric \cite[Th\'eor\`eme 1.5.6]{Malt2005Book}, so condition~(b) of Theorem~\ref{thm:vi4-lin-test} holds, with \(J=\Ker(k[I]\to\mathbf{1})\) and \(\alpha=e_1-e_0\). The minimum on \(\{0<1\}\) defines a multiplication on \(k[I]\) with \(e_1x=x\) for all~\(x\), and with \(e_0x=0\) for \(x\) in~\(J\). It takes \(J\otimes J\) into~\(J\), and its restriction \(\mu\) to \(J\otimes J\) satisfies \(\mu(\alpha\otimes1_J)=1_J\).
\end{remark}

\begin{remark}\label{lem:vi4-lin-copowers-abfour}\label{rem:vi4-lin-exact-tensor-abfour}
If the tensor product commutes with direct sums, then case~(ii) of Corollary~\ref{cor:vi4-lin-literal} is contained in case~(i): if for every set \(I\) the functor \(\kappa(k^{(I)})\otimes-\) is exact, then all direct sums in \(\mathcal{M}\) are exact. Indeed the functor is \(X\mapsto X^{(I)}\). For a family of monomorphisms \(f_i\), \(i\in I\), the morphism \(f=\prod f_i\) is a monomorphism, and \(\bigoplus f_i\) is a direct summand of~\(f^{(I)}\).
\end{remark}

\begin{example}\label{lem:vi4-lin-raw-square-zero}\label{prop:vi4-lin-raw-nonabfive}\label{prop:vi4-lin-raw-nonabfour}
In case (i) of the theorem the direct sums in \(\mathcal{M}\) need not be exact. Let \(k\) be a field, and let \(\mathcal A\) be any \(k\)-linear abelian category with limits, colimits and enough projective objects. The category \(\mathcal{M}=\Ch_{\ge0}(k)\times\mathcal A\) has the tensor product
\[
 (C,A)\otimes(D,B)=\bigl(C\otimes_kD,\ (C_0\odot B)\oplus(D_0\odot A)\bigr)
\]
with the unit \((k[0],0)\). It is associative and symmetric, because \(C\mapsto C_0\) commutes with tensor products. Let \(\kappa V=(V[0],0)\). Its left adjoint is \((C,A)\mapsto H_0(C)\), and the homology of \((C,A)\) is~\(C\). So the scalar normalization holds, and the homology commutes with direct sums. The complex \(D_1(k)=(k\xrightarrow{1}k)\) in degrees \(1\) and~\(0\) gives the interval \(J=(D_1(k),0)\), since \(J\otimes(C,A)=(D_1(k)\otimes_kC,A)\). So all the assumptions hold, and they say nothing about~\(\mathcal A\). One can take for \(\mathcal A\) the category of Theorem~\ref{thm:vi4-lin-double-dual}, in which countable direct sums are not exact. If one takes the opposite of the category of vector spaces, direct sums in \(\mathcal M\) are exact, but filtered colimits are not.
\end{example}

The next example shows that condition (H2) is not necessary for the equivalence.

\begin{example}\label{ex:vi4-lin-pseudo}\label{rem:vi4-lin-pseudo}
Let \(A\) be the category of simplices \(\Delta\) with one more object~\(t\). Let \(\Hom([n],t)\) be empty, let \(\Hom(t,t)\) contain only the identity, and let \(\Hom(t,[n])\) be the set \(\{0,\dots,n\}\) of the vertices of the simplex. A presheaf of sets on \(A\) is a simplicial set \(X\) with a set \(S\) and a map \(u:X_0\to S\). For a simplicial set \(Y\) let \(j(Y)=(Y,Y_0,1)\). The presheaves represented by \([n]\) and \(t\) are \(j(\Delta^n)\) and \((\varnothing,\{t\})\), and there is a cocartesian square
\[
 (X,S,u)=j(X)\amalg_{(\varnothing,X_0)}(\varnothing,S),
\]
in which \((\varnothing,X_0)\to j(X)\) is a monomorphism. The functor \(Y\mapsto\) (nerve of \(A/Y\)) takes such squares to homotopy cocartesian squares. The nerve of \(A/j(X)\) is homotopy equivalent to that of \(\Delta/X\), and so to~\(X\). So the presheaf \((X,S,u)\) has the homotopy type of the simplicial set \(\Phi(X,S,u)=X\amalg_{X_0}S\). We have \(\Phi j(Y)=Y\), and the natural morphism \((X,S,u)\to j\Phi(X,S,u)\) is a weak equivalence, because \(\Phi\) takes it to the identity. So the presheaves of sets on \(A\) model all homotopy types: \(A\) is a pseudo-test category.

A presheaf of \(k\)-modules on \(A\) is, by the theorem of Dold and Kan, a complex \(N\) in degrees \(\ge0\) with a homomorphism \(u:N_0\to S\). Let \(\Theta(N,u)\) be the complex
\[
 S\xleftarrow{\ ud\ }N_1\xleftarrow{\ d\ }N_2\longleftarrow\cdots.
\]
The functor \(\Theta\) is exact, and it is left adjoint to the exact functor \(C\mapsto j(C)=(C,1)\). So it preserves projective objects. The colimit of the presheaf is \(H_0(\Theta(N,u))\). By Lemma~\ref{lem:vi4-lin-chain-derived} the homology of \((N,u)\) is the complex \(\Theta(N,u)\) itself. We have \(\Theta j=1\), and \(\Theta\) takes the unit \((N,u)\to j\Theta(N,u)\) to the identity. So \(\Theta\) and \(j\) induce inverse equivalences between \(\PSh_k(A)[W_k^{-1}]\) and \(D_{\ge0}(k)\).

But condition (H2) does not hold if \(k\ne0\). Take \(N_1=N_0=k\) with \(d=1\), and \(S=0\). Suppose that this presheaf is contained in an acyclic presheaf \((M,M_0\to S')\), and let \(x\) be the generator of~\(N_1\). Then \(dx\) goes to zero in \(S'\), so \(x\) is a cycle of \(\Theta(M)\) in degree~\(1\). It is a boundary, \(x=dz\) with \(z\in M_2\), and so \(dx=0\). This is a contradiction. In particular \(A\) is not a weak test category.
\end{example}

\section{The localization as an \texorpdfstring{\(\infty\)}{infinity}-category}\label{sec:vi4-lin-coherent}

So far we have localized \(\mathcal{M}\) as a category. One can also form the localization \(\mathcal{M}[W^{-1}]_\infty\) as an \(\infty\)-category. It has \(\mathcal C\) as its homotopy category, and the homology defines a functor to the derived \(\infty\)-category \(\mathcal D_{\ge0}(k)\). Cisinski's criterion reduces the question about mapping spaces to the comparison on homotopy categories.

\begin{theorem}\label{thm:vi4-lin-coherent}
Assume \textup{(H1)} and \textup{(H2)}. The \(\infty\)-category \(\mathcal{M}[W^{-1}]_\infty\) has finite colimits, and the functor
\[
 \overline F:\mathcal{M}[W^{-1}]_\infty\longrightarrow\mathcal D_{\ge0}(k)
\]
preserves them. It is an equivalence of \(\infty\)-categories if and only if \(F:\mathcal C\to D_{\ge0}(k)\) is an equivalence of categories.
\end{theorem}

\sourcecredit{Compare \cite[Theorem~1.8]{Linearization2026}. There the homology commutes with countable direct sums, and normalization is assumed only for free modules. Applying \(\kappa\) to a free resolution and computing \(\mathbb L\varphi\) on the resulting resolution by objects with vanishing higher derived functors of \(\varphi\) gives \textup{(H1)}. Thus Theorem~\ref{thm:vi4-lin-positive}\textup{(i)} gives the equivalence on homotopy categories in that case. The passage to mapping spaces below uses the duals of \cite[Proposition~7.5.6 and Theorem~7.6.10]{Cisinski2019} and requires no countable sums.}

\begin{proof}
Let us call the monomorphisms of \(\mathcal{M}\) cofibrations. Pushouts of cofibrations are cofibrations. A cofibration belongs to \(W\) if and only if its cokernel is acyclic, and so the pushout of a cofibration in \(W\) belongs to~\(W\). Every morphism \(X\to Y\) is the composite of a cofibration \(X\to Y\oplus A\) and a projection \(Y\oplus A\to Y\) in \(W\), where \(A\) is an acyclic object that contains~\(X\). So \(\mathcal{M}\) is a category with weak equivalences and cofibrations in the sense of \cite[Definition~7.4.12]{Cisinski2019}. For a cofibration \(X\to Y\) and a morphism \(X\to Z\) the sequence \(0\to X\to Y\oplus Z\to Y\amalg_XZ\to0\) is exact. So the homology takes the pushout to a pushout in \(\mathcal D_{\ge0}(k)\). By \cite[Proposition~7.5.6]{Cisinski2019}, in the dual form, the localization has finite colimits, and \(\overline F\) preserves them. By \cite[Theorem~7.6.10]{Cisinski2019} a functor between \(\infty\)-categories with finite colimits that preserves them is an equivalence if and only if it induces an equivalence of the homotopy categories.
\end{proof}

\begin{corollary}\label{cor:vi4-lin-coherent-ab4}
In Theorems~\ref{thm:vi4-lin-chains}, \ref{thm:vi4-lin-test}, \ref{thm:vi4-lin-main} and~\ref{thm:vi4-lin-positive} and in Corollaries~\ref{cor:vi4-lin-chains}, \ref{cor:vi4-lin-groups} and~\ref{cor:vi4-lin-literal} the localization as an \(\infty\)-category is equivalent to~\(\mathcal D_{\ge0}(k)\).
\end{corollary}

\begin{proof}
In all these cases (H1) and (H2) hold. For Theorem~\ref{thm:vi4-lin-chains} apply its hypothesis to a constant chain. It says that \(IX\) is acyclic.
\end{proof}

\begin{remark}\label{rem:vi4-lin-coherent-inverse}
The inverse functor can be described as follows. Let \(P\) be a complex of \(k\)-modules in degrees \(\ge0\), and let \(\Gamma P\) be the simplicial module that corresponds to it by the theorem of Dold and Kan. The inverse functor takes \(P\) to the geometric realization of the simplicial object \(\kappa\Gamma P\) in \(\mathcal{M}[W^{-1}]_\infty\). Indeed \(F(\kappa V)=V\), so the image of \(\kappa\Gamma P\) under \(\overline F\) is the simplicial module \(\Gamma P\), and its geometric realization in \(\mathcal D_{\ge0}(k)\) is~\(P\).
\end{remark}

\section{The right adjoint of an integrator}\label{sec:vi4-lin-raw}

In the corollary on scan~49 Grothendieck asks for more than an equivalence between \(\mathcal C\) and \(D_{\ge0}(k)\). The homology is often computed by an exact functor \(\lambda_!\) with values in complexes, for instance by an integrator, and \(\lambda_!\) has a right adjoint~\(\lambda^*\). He asks whether \(\lambda^*\) itself, without deriving it, induces the inverse equivalence. This is the subject of scans 50 to~59. We begin with his Lemmas 1 and~2 on scan~54.

\begin{lemma}\label{lem:vi4-lin-raw-realization}
Let \(\mathcal{M}\) be an abelian category with enough projective objects, and let \(\lambda_!\colon\mathcal{M}\to\Ch_{\ge0}(k)\) be an exact functor. Suppose that \(H_i(\lambda_!(P))=0\) for every projective object \(P\) and every \(i>0\). Then \(\varphi=H_0\lambda_!\) is right exact, and \(\lambda_!(X)\) is naturally isomorphic to \(\mathbb{L}\varphi(X)\) in \(D_{\ge0}(k)\).
\end{lemma}

\sourcecredit{Lemma~1 on scan~54 of cote~134-8, with its double complex. The margin weakens preservation of projectives to the vanishing used here. Compare \cite[Propositions~2.5.1--2.5.2, (2.5.1), pp.~149--150]{Grothendieck1957}. There the two arrows go into a double complex built from an acyclic resolution, and the conclusion identifies cohomological functors. Here the arrows go out of the total complex and give the comparison in the derived category itself.}

\begin{proof}
For a short exact sequence, apply \(\lambda_!\) and take homology. The long exact sequence ends in degree zero since the complexes are nonnegative. Thus \(\varphi\) is right exact. Take a projective resolution \(P_\bullet\to X\) and form \(B_{p,q}=\lambda_!(P_p)_q\). Augmentation in the resolution direction and projection to vertical homology in degree zero in the other direction give
\[
  \lambda_!(X)\ \longleftarrow\
  \operatorname{Tot} B\ \longrightarrow\ \varphi(P_\bullet).
\]
For fixed \(q\) the horizontal homology is concentrated at \(p=0\), where it is \(\lambda_!(X)_q\), by exactness. For fixed \(p\) the vertical homology is concentrated at \(q=0\), where it is \(\varphi(P_p)\), by the assumption on projectives. Each filtration of the total complex is finite in every degree. Hence both arrows are quasi-isomorphisms. A map of objects lifts to their projective resolutions, uniquely up to chain homotopy. With total differential \(d_h+(-1)^p d_v\) the image of a horizontal homotopy is a total homotopy, since its two vertical terms cancel. The arrows commute with the lifts, so the resulting isomorphism is natural and independent of the resolutions.
\end{proof}

In this section \(\mathcal{M}\) is a \(k\)-linear abelian category with enough projective objects, and \(\varphi\dashv\kappa\) is an adjunction between \(\mathcal{M}\) and \(\Mod_k\) with \(\kappa\) exact. We assume that there is a pair of adjoint \(k\)-linear functors
\[
 \lambda_!\colon\mathcal{M}\rightleftarrows\Ch_{\ge0}(k)\colon\lambda^*,
\]
both exact, with \(H_0\lambda_!=\varphi\). Since \(\lambda^*\) is exact, \(\lambda_!\) takes projective objects to projective objects of \(\Ch_{\ge0}(k)\), and these have no homology in positive degrees. So \(\lambda_!(X)\) is the homology \(F(X)\), by Lemma~\ref{lem:vi4-lin-raw-realization}. For a module \(V\) we have \(\lambda^*(V[0])=\kappa V\), because both sides represent the functor \(X\mapsto\Hom_k(\varphi(X),V)\) (scan~55).

We shall use the following facts on complexes. For \(n\ge1\) let \(D_n(V)\) be the complex \(V\xrightarrow{1}V\) in degrees \(n\) and \(n-1\). A morphism \(C\to D_n(V)\) is the same as a homomorphism \(C_{n-1}\to V\). The projective objects of \(\Ch_{\ge0}(k)\) are the complexes
\begin{equation}\label{eq:vi4-lin-raw-projective-disks}
 Q_0[0]\oplus\prod_{n\ge1}D_n(Q_n)
\end{equation}
with projective modules \(Q_n\). In every degree the product has only two factors. So it is also a direct sum. The acyclic ones among these complexes are those with \(Q_0=0\).

To check the assertion, compare \cite[Claims~C.1--C.3]{AstraExcision2026}. Use the adjunctions for maps \emph{out of} a disk or out of \(Q_0[0]\). They are given by arbitrary maps from the module to the term in degree \(n\), respectively degree zero. Thus these objects with projective coefficients are projective and sums of them cover every complex. A projective complex is a summand of such a sum. Its terms and \(H_0\) are projective and its higher homology vanishes, as on scan~53. Split the surjection of its term of degree zero onto \(H_0\). The kernel is projective, so the differential from degree one onto this kernel splits too. Continuing in this way gives~\eqref{eq:vi4-lin-raw-projective-disks}. A contractible complex of projective modules can therefore require a whole family of disks at once \cite[Claim~C.10]{AstraExcision2026}. The right adjoint preserves their product, but we have no general reason for the left adjoint to do so.

\begin{theorem}\label{thm:vi4-lin-raw-criterion}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every complex \(C\) in \(\Ch_{\ge0}(k)\) the counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism.
\item The functor \(\lambda^*\) takes quasi-isomorphisms into \(W\), and \(\lambda_!\), \(\lambda^*\) induce inverse equivalences between \(\mathcal C\) and \(D_{\ge0}(k)\), with the unit and the counit of the given adjunction.
\item The scalar normalization holds, and \(\lambda^*(P)\) is acyclic for every acyclic projective object \(P\) of \(\Ch_{\ge0}(k)\).
\end{enumerate}
\end{theorem}

\sourcecredit{Lemma~2 begins at the foot of scan~54 of cote~134-8. Its conditions are on scan~53 \cite{GrothCote134-8}. In the last test there, \(\alpha\) refers to a projective module in degree zero and \(\beta\) to a contractible complex of projectives. Testing on projective modules suffices for all modules in degree zero by the same dimension shift as in the proof.}

\begin{proof}
Assume (i). Since the counit is natural, \(\lambda_!\lambda^*(f)\) is a quasi-isomorphism for every quasi-isomorphism~\(f\). So \(\lambda^*\) takes quasi-isomorphisms into~\(W\). By the triangle identity the composite \(\lambda_!(X)\to\lambda_!\lambda^*\lambda_!(X)\to\lambda_!(X)\) is the identity. So the unit \(X\to\lambda^*\lambda_!(X)\) belongs to \(W\), and (ii) follows. It is clear that (ii) implies (i) and that (i) implies~(iii).

Assume~(iii), and let \(K(C)\) be the cone of the counit \(\lambda_!\lambda^*(C)\to C\). It has no homology in negative degrees. By~(iii) it is acyclic for \(C=Q_0[0]\) and for the acyclic projective complexes, and so for every projective object of \(\Ch_{\ge0}(k)\). For an arbitrary \(C\) let \(0\to C'\to P\to C\to0\) be an exact sequence with \(P\) projective. Since \(\lambda_!\lambda^*\) is exact, \(H_i(K(C))=H_{i-1}(K(C'))\) for all~\(i\). By induction on \(i\) all these groups are zero.
\end{proof}

So the scalar normalization is again necessary, and there is one more condition. We first give two consequences of the assumption that \(\lambda_!\) and \(\lambda^*\) exist.

\begin{corollary}\label{cor:vi4-lin-second-list}
Assume the scalar and interval hypotheses and the unit normalization \eqref{eq:vi4-lin-unit-normalization}. If there is a pair \((\lambda_!,\lambda^*)\) as above, then the scalar normalization holds, and \eqref{eq:vi4-lin-question} is an equivalence.
\end{corollary}

\sourcecredit{These are the assumptions on scan~55 of cote~134-8 \cite{GrothCote134-8}. He also asks there that the terms of \(\lambda_!(\mathbf{1})\) are flat. This follows from the others, since \(V\mapsto\lambda_!(\kappa V)\) is exact and commutes with colimits.}

\begin{proof}
The functor \(\lambda_!\) has a right adjoint. So it commutes with direct sums, and the homology commutes with them too. Since \(\kappa\) commutes with direct sums, \(\lambda_!(\kappa V)\to V\) is a quasi-isomorphism for every free module~\(V\). Both sides are exact in \(V\), and by a free resolution one obtains it for all~\(V\). Now Theorem~\ref{thm:vi4-lin-positive}(i) applies.
\end{proof}

So his theorem is true if one adds the functors \(\lambda_!\) and \(\lambda^*\) to the assumptions, as he does on scan~55. But this does not say that \(\lambda^*\) induces the inverse. We shall see that this can be false.

\begin{proposition}\label{prop:vi4-lin-raw-counit-surjective}
Assume the scalar normalization, and suppose that there are a \(k\)-linear functor \(I\colon\mathcal{M}\to\mathcal{M}\) with acyclic values and a natural monomorphism \(X\to IX\), for instance \(IX=J\otimes X\). Then for every complex \(C\) in \(\Ch_{\ge0}(k)\) the counit \(\lambda_!\lambda^*(C)\to C\) is surjective in every degree.
\end{proposition}

\sourcecredit{This answers the question on scan~50 of cote~134-8. It also shows that the conditions (i) and~(ii) on scan~56 are equivalent.}

\begin{proof}
Let \(c\in C_n\). There is a morphism to \(C\) from \(D=D_n(k)\), or from \(D=k[0]\) if \(n=0\), that takes the generator in degree \(n\) to~\(c\). Since the counit is natural, we may assume that \(C=D\). Then the image of \(\lambda_!\lambda^*(D)_n\to D_n=k\) is an ideal~\(\mathfrak a\). Let \(\mathfrak m\) be a maximal ideal and \(\ell=k/\mathfrak m\). We have to show that \(\mathfrak a\) is not contained in~\(\mathfrak m\).

Let \(SX=IX/X\), and consider the object \(Y=S^n\kappa(\ell)\). It is annihilated by \(\mathfrak m\), because \(S\) and \(\kappa\) are \(k\)-linear, and its homology is \(\ell\) in degree~\(n\). So \(\lambda_!(Y)\) is a complex of vector spaces over \(\ell\) with this homology, and there is a morphism \(\lambda_!(Y)\to\ell[n]\) that is an isomorphism on~\(H_n\). By adjunction it factors through the counit \(\lambda_!\lambda^*(\ell[n])\to\ell[n]\). So this counit is surjective in degree~\(n\). The morphism \(D\to\ell[n]\) is surjective, and so is \(\lambda_!\lambda^*(D)\to\lambda_!\lambda^*(\ell[n])\). So the composite \(\lambda_!\lambda^*(D)_n\to D_n=k\to\ell\) is surjective. Thus \(\mathfrak a\) lies in no maximal ideal, so is \(k\).
\end{proof}

\emph{The list on scan~56.}
We read (i) as asking whether the counit is a quasi-isomorphism, and the uncertain words after \emph{noyau} in (ii) in the sense of an acyclic kernel \cite[scan~56]{GrothCote134-8}. Under the hypotheses of Proposition~\ref{prop:vi4-lin-raw-counit-surjective} these tests agree by the homology sequence. In (iv) the sign before \(\lambda^*\) is obscured. To obtain a map of complexes with target \(l_\bullet\), we take the counit \(\lambda_!\lambda^*l_\bullet\to l_\bullet\) and understand isomorphism in the derived category. On projective complexes this is exactly the test on scan~53. Even in degree zero a resolution can contain a contractible direct summand, so a quasi-isomorphism need not be an isomorphism of complexes.

One can also make precise the preservation condition suggested by (iii) and (v). Under the same hypotheses, the counit is a quasi-isomorphism on every complex if and only if \(\lambda^*\) sends quasi-isomorphisms to \(W\). In fact this preservation implies that \(\lambda^*(P)\) is acyclic whenever \(P\) is acyclic, by applying it to \(P\to0\). Theorem~\ref{thm:vi4-lin-raw-criterion} now applies, and gives the converse as well. If the starting hypothesis on constants is only the unit normalization in (v), the argument of Corollary~\ref{cor:vi4-lin-second-list} supplies the scalar normalization when \(\kappa\) preserves direct sums. The last words of (iii) and several signs in (v) remain uncertain. These implications explain the tests without completing the unfinished formulas on the leaf.

\subsection{Fields, the integers, and other rings}

For many rings, among them \(k=\Z\), the answer to his question is yes, without any further condition on~\(\mathcal{M}\). A monomorphism of \(k\)-modules is \emph{pure} if it remains a monomorphism after tensoring with every module, and a module is \emph{pure-injective} if homomorphisms to it extend along pure monomorphisms. For every module \(V\) the module \(V^+=\Hom_{\Z}(V,\Q/\Z)\) is pure-injective.

\begin{theorem}\label{thm:vi4-lin-raw-disk-bound}\label{thm:vi4-lin-raw-pure-bound}\label{cor:vi4-lin-raw-disk-copowers}\label{cor:vi4-lin-raw-noetherian}
Assume \textup{(H2)} and the scalar normalization, and let \((\lambda_!,\lambda^*)\) be as above. The counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism for all \(C\) in \(\Ch_{\ge0}(k)\) in each of the following cases.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The injective dimensions of the projective \(k\)-modules are bounded. This is so if \(k\) is a field, if \(k=\Z\), more generally if \(k\) has finite global dimension, and if \(k\) is a noetherian Gorenstein ring of finite Krull dimension.
\item The scalar and interval hypotheses hold, the tensor product commutes with colimits in each variable, and there is a number \(d\) such that every projective \(k\)-module \(Q\) has an exact sequence
\[
 0\longrightarrow Q\longrightarrow E^0\longrightarrow\cdots\longrightarrow E^d\longrightarrow0
\]
with pure-injective modules \(E^i\). This is so if \(k\) has at most \(\aleph_t\) elements for a finite number \(t\), and if \(k\) is a noetherian ring of finite Krull dimension.
\end{enumerate}
\end{theorem}

\sourcecredit{See \cite[Lemma~8.3, Theorem~8.4 and Corollary~8.5, pp.~44--45]{Linearization2026}. For the bounded injective case of~\textup{(a)} in a category of modules over a small \(k\)-linear category, see also \cite[Claims~C.6--C.7]{AstraExcision2026}. The exact sequences in~\textup{(b)} exist by Gruson and Jensen, see \cite[Theorem~23, part~\textup{(2)}, p.~30]{HuisgenZimmermann2000}, with \(d=t+1\), and by Nakamura and Yoshino \cite[Theorem~9.2 and Remark~9.3]{NakamuraYoshino2018}, with \(d=\dim k\). For the relation to Lemma~3 on scan~53 see Example~\ref{prop:vi4-lin-normalization-necessary} below.}

\begin{proof}
Let \(T(U)=\lambda^*\bigl(\prod_{n\ge1}D_n(U_n)\bigr)\) for a sequence \(U=(U_n)_{n\ge1}\) of modules. This is an exact functor of~\(U\). We claim that \(T(U)\) is acyclic if all \(U_n\) are injective, and in case~(b) also if they are only pure-injective.

Put \(Z=T(U)\), and let \(Z\to A\) be a monomorphism with \(A\) acyclic, in case~(b) the monomorphism \(Z\to J\otimes Z\). The counit \(\lambda_!(Z)\to\prod D_n(U_n)\) is given by homomorphisms \(q_n\colon\lambda_!(Z)_{n-1}\to U_n\). The homomorphisms \(\lambda_!(Z)_{n-1}\to\lambda_!(A)_{n-1}\) are injective. In case~(b) they are pure. Indeed, let \(V\) be a module. Both \(\lambda_!\) and the tensor product commute with colimits, so \(\lambda_!(J\otimes Z)\otimes_kV=\lambda_!(J\otimes(V\odot Z))\), and \(\lambda_!(V\odot Z)\to\lambda_!(J\otimes(V\odot Z))\) is injective by the interval condition. So in both cases the \(q_n\) extend to \(\lambda_!(A)_{n-1}\). The extensions define a morphism \(\lambda_!(A)\to\prod D_n(U_n)\), and by adjunction a morphism \(A\to Z\). Its composite with \(Z\to A\) is the identity. So \(Z\) is a direct summand of the acyclic object~\(A\).

Now let all \(U_n\) be projective. In both cases there are exact sequences of the same finite length \(0\to U_n\to E^0_n\to\cdots\to E^d_n\to0\), with injective modules in case~(a) and pure-injective ones in case~(b). Since \(T\) is exact, they give an exact sequence that begins with \(T(U)\) and whose other terms are acyclic. So \(T(U)\) is acyclic, and Theorem~\ref{thm:vi4-lin-raw-criterion} applies.
\end{proof}

In the corollary on scan~49 \(\mathcal{M}\) is a category of additive functors on a small \(k\)-linear category. Direct sums are exact in it, and by Lemma~\ref{lem:vi4-lin-normalization} the unit normalization is enough. So if \(k\) is a field or \(k=\Z\), the conclusion holds for the exact adjunction above. In constructing that adjunction we use the marginal hypothesis on scan~49 that the morphism modules be projective over \(k\), as explained after Definition~\ref{def:vi4-lin-raw-integrator}.

\begin{remark}\label{prop:vi4-lin-raw-injective-test-failure}
It is important in this proof that the exact sequences have finite length. An exact functor \(E\) from \(k\)-modules to complexes in degrees \(\ge0\) can have the property that \(E(U)\) is acyclic for every injective module \(U\), but not for \(U=k\). For example, let \(k=\ell[x_1,x_2,\dots]\) be a polynomial ring over a field, let \(K^{(n)}\) be the Koszul complex of \(x_1,\dots,x_n\), and let \(E(U)\) be the union of the complexes \(K^{(n)}\otimes_kU\). Since \(K^{(n)}\) is a resolution of \(k/(x_1,\dots,x_n)\) and is dual to itself, \(K^{(n)}\otimes_kU\) is \(\Hom_k(K^{(n)},U)\), shifted by~\(n\). If \(U\) is injective, its homology is zero except in degree~\(n\). So \(E(U)\) is acyclic. But \(H_0(E(k))=k/(x_1,x_2,\dots)=\ell\).
\end{remark}

\section{Integrators over an arbitrary ring}\label{sec:vi4-lin-raw-ranges}

We come to the case for which the question was asked. Let \(R\) be a small \(k\)-linear category whose modules of morphisms \(R(x,y)\) are projective over~\(k\), and let \(\mathcal{M}=\Fun_k(R^{\op},\Mod_k)\). For the category \(R=k[A]\) with the objects of \(A\) and the free modules \(k[A(x,y)]\) this is \(\PSh_k(A)\). We assume that \(\varphi\dashv\kappa\) is an adjunction between \(\mathcal{M}\) and \(\Mod_k\), that \(\kappa\) is exact and commutes with direct sums, and that the unit normalization \eqref{eq:vi4-lin-unit-normalization} holds. Direct sums in \(\mathcal{M}\) are exact, so the scalar normalization holds too (Lemma~\ref{lem:vi4-lin-normalization}).

Put \(D(x)=\varphi(R(-,x))\). These modules form a functor \(D\colon R\to\Mod_k\), and \(\varphi(X)=X\otimes_RD\). Since \(\kappa\) is exact, the modules \(D(x)\) are projective.

\begin{definition}\label{def:vi4-lin-raw-integrator}
A \emph{projective integrator} is a projective resolution \(B_\bullet\to D\) in the category of \(k\)-linear functors \(R\to\Mod_k\). We put
\begin{equation}\label{eq:vi4-lin-raw-adjunction}
 \lambda_!(X)=X\otimes_RB_\bullet,\qquad
 \lambda^*(C)(x)=\Hom_{\Ch_{\ge0}(k)}(B_\bullet(x),C).
\end{equation}
\end{definition}

For \(R=k[A]\) and the constant functor \(D=k\) these are the integrators of Chapter~\ref{ch:vi4-abelianization}. The functors \(\lambda_!\) and \(\lambda^*\) satisfy the assumptions of Section~\ref{sec:vi4-lin-raw}. Indeed \(\lambda_!\) is exact, because every \(B_n\) is a direct summand of a direct sum of functors \(R(x,-)\), and \(X\otimes_RR(x,-)=X(x)\). The modules \(B_n(x)\) and \(D(x)\) are projective. So \(B_\bullet(x)\) is a projective object of \(\Ch_{\ge0}(k)\), and \(\lambda^*\) is exact.

For an object \(x\) of \(R\) and a module \(V\) let \(C_x(V)\) be the functor
\[
 C_x(V)(y)=\Hom_k(R(x,y),V).
\]
A morphism \(X\to C_x(V)\) is the same as a homomorphism \(X(x)\to V\). A morphism \(X\to Y\) of \(\mathcal{M}\) is a \emph{split monomorphism on objects} if every \(X(x)\to Y(x)\) has a \(k\)-linear left inverse. The left inverses need not be natural in~\(x\).

\begin{proposition}\label{prop:vi4-lin-raw-split-criterion}\label{thm:vi4-lin-raw-split}\label{lem:vi4-lin-raw-coinduced-test}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every projective integrator \(B_\bullet\to D\) and every complex \(C\) in \(\Ch_{\ge0}(k)\) the counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism.
\item Every object \(X\) of \(\mathcal{M}\) has a morphism \(X\to A\) to an acyclic object that is a split monomorphism on objects.
\item All products \(\prod_iC_{x_i}(V_i)\) are acyclic.
\end{enumerate}
\end{proposition}

\begin{proof}
Assume (ii), let \(Z=\prod_iC_{x_i}(V_i)\), and let \(Z\to A\) be as in~(ii). The projections \(Z\to C_{x_i}(V_i)\) are given by homomorphisms \(Z(x_i)\to V_i\). By means of left inverses these extend to \(A(x_i)\to V_i\). The extensions define a morphism \(A\to Z\), and it is a left inverse of \(Z\to A\). So \(Z\) is acyclic, and (iii) holds. Conversely, for every \(X\) there is a natural morphism
\[
 X\longrightarrow\prod_xC_x(X(x)),\qquad
 v\in X(y)\longmapsto\bigl(r\in R(x,y)\mapsto X(r)(v)\in X(x)\bigr)_x.
\]
At the object \(y\) it has a left inverse: take the component with \(x=y\) and evaluate at~\(1_y\). So (iii) implies~(ii).

Let \(V\) be a module and \(n\ge1\). Then \(\lambda^*(D_n(V))(x)=\Hom_k(B_{n-1}(x),V)\). If \(B_{n-1}\) is a direct summand of \(\bigoplus_iR(x_i,-)\), then \(\lambda^*(D_n(V))\) is a direct summand of \(\prod_iC_{x_i}(V)\). So if (iii) holds, \(\lambda^*\) takes every product \(\prod_nD_n(V_n)\) to an acyclic object, and (i) follows from Theorem~\ref{thm:vi4-lin-raw-criterion}.

Assume (i), and let objects \(x_i\) and modules \(V_i\) be given. Put \(V=\bigoplus V_i\) and \(L=\bigoplus_iR(x_i,-)\). If \(B_\bullet\) is a projective integrator, then so is the direct sum \(B'_\bullet\) of \(B_\bullet\) and the complex \(L\xrightarrow{1}L\) in degrees \(1\) and~\(0\). For \(B'_\bullet\) the object \(\lambda^*(D_1(V))\) contains \(\prod_iC_{x_i}(V)\) as a direct summand, and this contains \(\prod_iC_{x_i}(V_i)\) as a direct summand. By~(i) it is acyclic.
\end{proof}

\subsection{Presheaves}

\begin{theorem}\label{cor:vi4-lin-raw-test}
Let \(k\) be a commutative ring and let \(A\) be a small category that satisfies one of the conditions of Theorem~\ref{thm:vi4-lin-test}, for example a weak test category. For every projective resolution \(B_\bullet\) of the constant functor \(k\) on~\(A\) and every complex \(C\) in \(\Ch_{\ge0}(k)\), the counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism. So the functors
\[
 \lambda_!\colon X\longmapsto X\otimes_{k[A]}B_\bullet,\qquad
 \lambda^*\colon C\longmapsto\bigl(a\mapsto\Hom_{\Ch_{\ge0}(k)}(B_\bullet(a),C)\bigr)
\]
induce inverse equivalences between \(\PSh_k(A)[W_k^{-1}]\) and \(D_{\ge0}(k)\).
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}. This is the corollary on scan~49 of cote~134-8 for presheaves, and what Grothendieck looks for on scans~50--59.}

\begin{proof}
In case~(c) of Theorem~\ref{thm:vi4-lin-test} the assumption is condition~(iii) of the proposition. In the cases (a) and~(b) the monomorphisms \(X\to IX\) in the proof of that theorem are split on objects. In case~(a) the value \(IX(b)\) is a direct sum, and \(X(b)\) is one of the summands. In case~(b) \(IX=J\otimes X\), where \(J(b)\) is the free module with the basis \(x-e_0(b)\), for \(x\ne e_0(b)\) in \(I(b)\), and \(e_1(b)-e_0(b)\) is an element of this basis.
\end{proof}

For \(k=\Z\) the property in the theorem has a name in the thesis of Hubert. A category \(A\) is a \emph{cat\'egorie test homologique faible} if there is an integrator on \(A\) for which the counit is a quasi-isomorphism for every complex \cite[Definition~4.2.2 and Corollary~4.2.6]{Hubert2025}. It is a \emph{cat\'egorie test homologique} if there is one that has this property for \(A\) and, by restriction, for all the categories \(A/a\) \cite[Definition~4.3.4]{Hubert2025}. The first property is proved there for the test categories of Whitehead type (4.2.17), for \(\Delta/N(A)\) with an aspheric category \(A\) (4.2.12), for the products of such a category with a category that has the homology of a point (4.2.24), for the monomorphisms of~\(\Delta\) (5.3.6) and for the cubes without connections (5.4.30, with the comparison detailed below). For the test categories of Whitehead type and a free integrator, \(\lambda_!\) and \(\lambda^*\) even form a Quillen equivalence \cite[Theorem~5.14 and Remark~5.15, pp.~19--20]{Hubert2026}. At the beginning of Section~4.2 of the thesis the hope is expressed to prove, or to disprove, that every test category has the second property.

The following criterion for an integrator on a small category \(A\) is left open in the thesis, with the remark that it would make the theory much simpler \cite[Remarque~4.2.7, p.~135]{Hubert2025}: the counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism for every complex \(C\) if and only if \(\lambda_!\lambda^*\) takes exact complexes to exact complexes and complexes with the homology of a point to complexes with the homology of a point. It follows from Theorem~\ref{thm:vi4-lin-raw-criterion}. Indeed, the second condition for the complex \(\Z[0]\) says that the nerve of \(A\) has the homology of a point. This is the unit normalization, and by Lemma~\ref{lem:vi4-lin-normalization} it implies the scalar normalization. The first condition contains the other part of~(iii).

Hubert also asks whether the condition on the slices suffices once the nerve of \(A\) has the homology of a point \cite[Definition~4.3.4, Proposition~4.3.6 and Remarque~4.3.7, pp.~143--144]{Hubert2025}. It does. More generally, over a commutative ring \(k\), fix a projective integrator \(B_\bullet\) on \(A\). Suppose that for each \(a\) its restriction to \(A/a\) gives a quasi-isomorphism of the counit for every nonnegative complex. Then \(B_\bullet\) has this property on \(A\) if and only if the augmentation \(C_\bullet(NA;k)\to k[0]\) is a quasi-isomorphism. Necessity follows by taking \(C=k[0]\).

Here is the argument of Claude Opus~5.6 (max) for sufficiency. Write \(j_a\colon A/a\to A\) for the projection. Restriction takes the covariant representable \(k[A(b,-)]\) to the sum of the representables indexed by \((b,v)\), \(v\colon b\to a\), so the restricted resolution is projective. For an exact complex \(C\) put \(X=\lambda^*C\). The formula for the right adjoint gives \(j_a^*X=\lambda_{A/a}^*C\). Thus
\[
 LH_\bullet(A,X\otimes_k k[h_a])
 \simeq LH_\bullet(A/a,j_a^*X)=0 .
\]
Indeed \(j_{a,!}j_a^*X\) at \(b\) is the sum of copies of \(X(b)\) over the maps \(b\to a\). Tensoring this presheaf over \(k[A]\) with \(B_\bullet\) is the same as tensoring \(j_a^*X\) over \(k[A/a]\) with \(j_a^*B_\bullet\).

Now resolve the constant presheaf \(k\) by the bar complex with term \(\bigoplus_{a_0\to\cdots\to a_p}k[h_{a_0}]\) in degree \(p\). At \(b\) the augmented complex splits by the initial object \(1_b\) of \(b/A\). Tensoring pointwise with \(X\) therefore gives a resolution of \(X\) without any flatness assumption. Its terms have zero homology over \(A\) by the displayed formula and compatibility with sums. Lemma~\ref{lem:vi4-lin-normalization} gives \(LH_\bullet(A,X)=0\) and turns the augmentation hypothesis into scalar normalization. This proves~\textup{(iii)} of Theorem~\ref{thm:vi4-lin-raw-criterion}.

In particular, for a presheaf of sets \(F\), the same conclusion holds on \(A/F\) if \(N(A/F)\) has the \(k\)-homology of a point. The projection preserves projective resolutions under restriction by the same decomposition, now indexed at \(b\) by \(F(b)\), and \((A/F)/(a,x)\simeq A/a\). Here only the slice hypothesis on \(A\) is needed.

\begin{corollary}\label{cor:vi4-lin-hubert-test}
Every test category is a cat\'egorie test homologique, and every projective integrator shows it.
\end{corollary}

\begin{proof}
Let \(B_\bullet\) be a projective resolution of the constant functor on~\(A\). The restriction of \(k[A(b,-)]\) to \(A/a\) is the direct sum of the functors \(k[(A/a)((b,v),-)]\) over the morphisms \(v\colon b\to a\). So the restriction of \(B_\bullet\) to \(A/a\) is a projective resolution of the constant functor. By the definition of a test category \(A\) and all the \(A/a\) are weak test categories.
\end{proof}

For the ordinary cubes \(\square\), with just faces and projections, Hubert conjectures a negative answer on p.~14 of the thesis and announces an affirmative answer on p.~19. Hubert's Proposition~5.4.30, pp.~168--169, gives weak testing for the cubical integrator \cite{Hubert2025}. Here is the distinction between the two comparisons in that argument.

Let \(j\colon\square\to\square_c\) adjoin the connections given by the maximum of adjacent coordinates. For a fixed abelian presheaf \(X\) on \(\square_c\), forgetting the connections leaves the quotient of its signed chains by degeneracies unchanged. On representables one must distinguish two presheaves. For instance, \(\max(x_1,x_2)\) survives in degree two on the restriction of the interval represented in \(\square_c\), since it depends on both variables. The ordinary representable interval has zero normalized chains there. Thus for the equality of integrators in \cite[(5.4.29.1)]{Hubert2025} we use the following quotient on \(\square_c\).

Divide out the sum of the images of the degeneracies and of the max connections. On representables this gives precisely the ordinary cellular chains, naturally for ordinary cubical maps. Indeed each output is constant or the maximum of a nonempty set of inputs. These sets are disjoint and ordered from left to right, as one sees on the generators and under composition. A missing input gives a degeneracy. If all inputs occur and a set has size at least two, an adjacent pair in it can be combined first. This leaves exactly the ordinary faces as basis. The boundary of a connection descends because the two zero faces in its pair cancel, the two one faces are degenerate and the other faces are connections. Thus we get a resolution by Theorem~\ref{thm:vi4-ab-cellular-integrator}(d).

The terms are projective by the natural splitting of Carranza, Kapulkin and Tonks \cite[Theorem~4.8 and Remarks~4.9--4.10]{CarranzaKapulkinTonks2023}. In positive degree \(n\) the quotient identifies with the intersection of the kernels of all faces except \((n,0)\). One first splits off the one faces by their degeneracies and then the first \(n-1\) zero faces by the max connections. This uses just one kind of connection. The resulting functor on abelian presheaves is the Brown--Higgins equivalence \cite[Theorem, p.~2]{BrownHiggins2002}, up to reversal of the coordinate order and the corresponding signs \cite[5.4.12--5.4.20]{Hubert2025}. In particular its counit is invertible.

It remains to check homological asphericity of \(j\). For the slice over \(I^m\) take the ordinary chains modulo degeneracies on the restricted representable, now \emph{keeping} the connections. This computes the homology of the slice by~\eqref{eq:vi4-ab-af-formula}. For \(u=(u_1,\ldots,u_m)\colon I^n\to I^m\) in \(\square_c\), let \(P_i u\) replace the first \(i\) outputs by~\(1\). With the first coordinate contributing its one face minus its zero face, put
\[
  H_i u(t,x)=(1,\ldots,1,\max(t,u_i(x)),u_{i+1}(x),\ldots,u_m(x))
  \qquad(1\le i\le m),
\]
with \(i-1\) initial ones. This is a cubical map with connections, since we discard the earlier outputs before adjoining the first variable. It preserves degeneracies in the old variables. The first pair of faces gives \(P_i-P_{i-1}\), and all other faces cancel against \(H_i d\). Hence \(dH_i+H_i d=P_i-P_{i-1}\). The sum contracts onto the vertex of all ones. Thus every slice has the homology of a point. Proposition~4.2.10 of \cite{Hubert2025} now applies to the resolution just constructed and its restriction, giving the weak assertion.

For full testing, Corollary~\ref{cor:vi4-lin-hubert-test} gives the affirmative answer, including all slices, since \(\square\) is a test category \cite[Corollaire~8.4.13]{Cisinski2006}. Yet it is not a \emph{strict} homological test category. Strictness would require the category of elements of every product of two representables to have the integral homology of a point \cite[Proposition~4.4.1 and Definitions~4.4.2 and~4.4.4, pp.~145--146]{Hubert2025}. For the square of the representable interval the homology in degrees one and two is \(\Z\) in each degree, by Kan's example under \emph{Products, slices, cubes} in Section~\ref{sec:vi4-tc-examples} \cite[\S6]{Maltsiniotis2009}.

In contrast, \(\Delta_{\mathrm{inj}}\) is a weak test category (Proposition~\ref{prop:vi4-simplices-test}) and fails the homological test already on the slice over \([0]\) \cite[Corollaire~5.3.6 and Proposition~5.3.9, pp.~157--158]{Hubert2025}. This slice consists of one object and its identity. On that category each projective resolution of the constant diagram \(\Z\) is split after augmentation. Tensoring with any abelian presheaf thus gives homology only in degree zero. The counit therefore cannot be a quasi-isomorphism for \(\Z[1]\).

In Theorem~\ref{cor:vi4-lin-raw-test} the interval comes from a presheaf of sets. The next result shows that for presheaves with the pointwise tensor product an interval as on scan~48 is enough, over every ring.

\begin{theorem}\label{cor:vi4-lin-raw-ordinary-presheaves}\label{thm:vi4-lin-raw-pure-descent}
Let \(k\) be a commutative ring and let \(A\) be a small category whose nerve has the \(k\)-homology of a point. Suppose that the category \(\PSh_k(A)\), with the pointwise tensor product, contains an interval \(\alpha\colon\mathbf{1}\to J\) as in \eqref{eq:vi4-lin-interval}. Then all the conditions of Proposition~\ref{prop:vi4-lin-raw-split-criterion} hold. So the corollary on scan~49 is true for \(\PSh_k(A)\).
\end{theorem}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{proof}
We use that \(k\) contains a countable subring \(s\) such that \(s\to k\) is a pure monomorphism of \(s\)-modules. To find it, let \(s_0\) be the subring generated by~\(1\). If \(s_n\) is given, choose a solution in \(k\) for every finite system of linear equations with coefficients in \(s_n\) that has one, and let \(s_{n+1}\) be generated by \(s_n\) and these solutions. The union \(s\) of the \(s_n\) is countable. Every finite system of linear equations over \(s\) that can be solved in \(k\) can be solved in~\(s\), and this means that \(s\to k\) is pure \cite[Theorem~10.82.3, tag 058K]{StacksProject}.

The homology of \(A\) with coefficients in a presheaf \(X\) of \(k\)-modules, and the presheaf \(C_a(V)\colon b\mapsto\operatorname{Map}(A(a,b),V)\), do not depend on whether we consider \(X\) and \(V\) as modules over \(k\) or over~\(s\). So it is enough to prove that all products \(\prod_iC_{a_i}(V_i)\) of presheaves of \(s\)-modules are acyclic. Let \(Z\) be a presheaf of \(s\)-modules, and consider
\[
 Z\longrightarrow k\otimes_sZ\longrightarrow J\otimes_k(k\otimes_sZ)=J\otimes_sZ.
\]
The first morphism is a pure monomorphism of \(s\)-modules at every object. The second one is a pure monomorphism of \(k\)-modules at every object, as one sees by applying the interval condition to the presheaves \(k\otimes_sZ\otimes_kU\) for \(k\)-modules~\(U\). So it is also pure over~\(s\). The object \(J\otimes_sZ\) is acyclic.

Let \(Z=\prod_iC_{a_i}(E_i)\) with pure-injective \(s\)-modules~\(E_i\). The homomorphisms \(Z(a_i)\to E_i\) extend to \((J\otimes_sZ)(a_i)\), and as in the proof of Proposition~\ref{prop:vi4-lin-raw-split-criterion} \(Z\) is a direct summand of \(J\otimes_sZ\). So it is acyclic. Now let \(V_i\) be arbitrary \(s\)-modules. Since \(s\) is countable, there are exact sequences \(0\to V_i\to E^0_i\to E^1_i\to0\) with pure-injective \(E^0_i\) and \(E^1_i\) \cite[Theorem~23, part~\textup{(2)}, p.~30]{HuisgenZimmermann2000}. The functor \((V_i)\mapsto\prod_iC_{a_i}(V_i)\) is exact, and it follows that \(\prod_iC_{a_i}(V_i)\) is acyclic.
\end{proof}

\subsection{Linear categories}

Now let \(R\) be a \(k\)-linear category as at the beginning of this section. Consider the following condition.
\begin{enumerate}
\item[\textup{(P)}] Every object \(X\) of \(\mathcal{M}\) has a monomorphism \(X\to A\) to an acyclic object such that all the homomorphisms \(X(x)\to A(x)\) are pure.
\end{enumerate}
If \(\mathcal{M}\) has a tensor product that commutes with colimits in each variable, and an interval as in \eqref{eq:vi4-lin-interval}, then \(X\to J\otimes X\) has this property, as in the proof of Theorem~\ref{thm:vi4-lin-raw-disk-bound}. By that theorem and its proof the counit is a quasi-isomorphism for every projective integrator if the ring \(k\) is one of those in (a) and~(b) there. There are also conditions on \(R\) and \(D\) under which this is true over every ring.

\begin{proposition}\label{thm:vi4-lin-raw-finite-hom}\label{thm:vi4-lin-raw-fpinfty}\label{thm:vi4-lin-raw-disk-finite-auxiliary}
Assume \textup{(P)}. The conditions of Proposition~\ref{prop:vi4-lin-raw-split-criterion} hold in each of the following cases:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the modules \(R(x,y)\) are finitely generated;
\item the functor \(D\) has a resolution by finitely generated projective functors \(R\to\Mod_k\).
\end{enumerate}
\end{proposition}

\sourcecredit{Proved in \cite{Linearization2026}.}

\begin{proof}
As in the proofs above, a product \(\prod_iC_{x_i}(E_i)\) with pure-injective modules \(E_i\) is acyclic.

(a) Put \(L_x(y)=\Hom_k(R(x,y),k)\). Then \(C_x(V)=L_x\otimes_kV\). Every module \(V_i\) has a pure monomorphism to a pure-injective module \(E_i\), for instance to \(V_i^{++}\). For every functor \(N\colon R\to\Mod_k\) the homomorphism \(C_x(V_i)\otimes_RN\to C_x(E_i)\otimes_RN\) is obtained from \(V_i\to E_i\) by tensoring with the module \(L_x\otimes_RN\). So it is injective, and this means that \(C_x(V_i)\to C_x(E_i)\) is a pure monomorphism in \(\mathcal{M}\). Products of pure monomorphisms are pure, because purity can be tested by finite systems of linear equations. A pure monomorphism \(Z\to Z'\) induces injective homomorphisms \(\operatorname{Tor}^R_n(Z,D)\to\operatorname{Tor}^R_n(Z',D)\) for all~\(n\): by dimension shifting one reduces this to \(n=1\), where \(\operatorname{Tor}^R_1(Z,N)\) is contained in \(Z\otimes_RN'\) if \(N'\) is the kernel of an epimorphism from a projective functor to~\(N\). So the homology of \(\prod_iC_{x_i}(V_i)\) is contained in that of \(\prod_iC_{x_i}(E_i)\), which is zero.

(b) Let \(B_\bullet\to D\) be such a resolution. The functors \(X\mapsto X\otimes_RB_n\) commute with products. So it is enough to consider one object \(C_x(V)\). Let \(K^n\) be the module of the natural transformations \(B_n\to R(x,-)\). It is projective, and \(C_x(V)\otimes_RB_n=\Hom_k(K^n,V)\), as one checks for \(B_n=R(y,-)\). So the homology of \(C_x(V)\) is computed by the complex \(\Hom_k(K^\bullet,V)\), where \(K^\bullet\) is the complex \(K^0\to K^1\to\cdots\). It is acyclic if \(V\) is pure-injective. For \(V=U^+\) it is \((K^\bullet\otimes_kU)^+\). So \(K^\bullet\otimes_kU\) is acyclic for every module~\(U\). The modules of cocycles \(Z^n\) of \(K^\bullet\) are then pure submodules of the \(K^n\), and so they are flat. Let \(Z=\bigoplus Z^n\) and \(K=\bigoplus K^n\). There is an exact sequence \(0\to Z\to K\to Z\to0\) with \(Z\) flat and \(K\) projective, since \(Z^0=0\). By a theorem of Benson and Goodearl \cite[Theorem~2.5, p.~50]{BensonGoodearl2000} \(Z\) is projective. So \(K^\bullet\) is contractible, and \(\Hom_k(K^\bullet,V)\) is acyclic for every~\(V\).
\end{proof}

The resolution in (b) cannot be finite, because the objects \(S^n\kappa k\) have homology in degree~\(n\). Some more conditions of this kind are in \cite{Linearization2026}. For example, the conditions of Proposition~\ref{prop:vi4-lin-raw-split-criterion} hold if the functor \(J\otimes-\) commutes with colimits and with products. They also hold for the category of complexes \(\Ch_{\ge0}(\mathcal{N})\), for every category \(\mathcal{N}\) that satisfies the assumptions at the beginning of this section, and no interval is needed.

\subsection{A counterexample}\label{sec:vi4-lin-choice}

For linear categories over an arbitrary ring the second half of the corollary on scan~49 is false.

\begin{theorem}\label{thm:vi4-lin-choice}
There are a Boolean ring \(k\) with \(\aleph_\omega\) elements, a small \(k\)-linear category \(R\) with projective modules of morphisms, and a symmetric tensor product on \(\mathcal{M}=\Fun_k(R^{\op},\Mod_k)\) that commutes with colimits in each variable, such that the scalar and interval hypotheses and the scalar normalization hold, and such that there are two projective integrators \(B_\bullet\) and \(B'_\bullet\) with the following properties. For \(B_\bullet\) the counit \(\lambda_!\lambda^*(C)\to C\) is a quasi-isomorphism for all \(C\) in \(\Ch_{\ge0}(k)\). For \(B'_\bullet\) it is not a quasi-isomorphism if \(C\) is the acyclic complex \(k\xrightarrow{1}k\) in degrees \(1\) and~\(0\). The complex \(B'_\bullet\) is the direct sum of \(B_\bullet\) and a contractible complex.
\end{theorem}

\sourcecredit{The question about the choice of resolution occurs also in \cite[Question~16.1, p.~85]{Linearization2026}. GPT-6 Astra (ChatGPT Pro mode) gave an example in Tome~VI.B \cite[Theorem~41.14 and Corollary~41.15, pp.~2329--2333]{TomeVIB}, using diagrams on tuples with four possible entries in each coordinate. The proof here, by Claude Opus 5.6 (effort max), uses two families of modules indexed by finite sets. The coefficient ring over \(\mathbf F_2\) comes from Aoki's spaces. The obstruction in the proof is the mixed difference of his cocycle, here with values in an arbitrary field \cite[arXiv version, Proposition~2.5, Definition~2.7 and Theorem~2.8, p.~3]{Aoki2026}.}

The construction starts from an arbitrary field, so there are such rings that contain a given field. The field with two elements gives a Boolean ring. The cardinality in the theorem is the least possible under its hypotheses. Indeed, the interval embeds each object in an acyclic one, giving \textup{(H2)}. Every smaller infinite cardinal is \(\aleph_t\) for some finite \(t\), so Theorem~\ref{thm:vi4-lin-raw-disk-bound}\textup{(b)} covers all smaller rings, including the finite ones.

So the first half of the corollary on scan~49, the equivalence, is true (Corollary~\ref{cor:vi4-lin-literal}). The second half, that \(\lambda^*\) induces the inverse, is true for one choice of the resolution and false for another. It does not help to restrict the category~\(\mathcal{M}\) further, because the category is the same in both cases. Both resolutions give the same equivalence \(\mathcal C\simeq D_{\ge0}(k)\). For the second one the right adjoint does not take quasi-isomorphisms into~\(W\). By Proposition~\ref{prop:vi4-lin-raw-split-criterion} this category \(\mathcal{M}\) contains an object that has no monomorphism to an acyclic object that is split on objects.

The idea of the example is as follows. The objects of \(\mathcal{M}\) have infinitely many independent coordinates, and in each of them there is an interval. A cycle involves only finitely many coordinates, so an unused coordinate can be used to bound it. This is why the interval condition holds and why the counit for \(B_\bullet\) is a quasi-isomorphism. For the larger resolution \(\lambda^*\) contains a product over all the sets of coordinates \(\{1,\dots,n\}\). A cycle in this product can involve all coordinates, while a boundary still involves only finitely many. That a certain cycle is not a boundary is a statement on functions of \(n\) variables, the last step of the proof.

\begin{proof}
\emph{The ring.} Let \(\ell\) be a field, and let \(S_1,S_2,\dots\) be infinite sets with \(|S_1|<|S_2|<\cdots\). Let \(k\) be the ring of functions \(\prod_iS_i\to\ell\) that is generated by the constant functions and the functions \(e_{i,s}\) for \(i\ge1\) and \(s\in S_i\), where \(e_{i,s}(x)\) is \(1\) if \(x_i=s\) and \(0\) otherwise. To compare with Aoki, give each \(S_i\) the discrete topology and adjoin a point at infinity to get its one-point compactification \(S_i^+\). Then \(k\) is the ring of locally constant \(\ell\)-valued functions on \(\prod_i S_i^+\), restricted to the dense subset \(\prod_i S_i\). Indeed, a clopen basis is given by cylinders imposing finitely many singleton or cofinite conditions, the latter including the point at infinity. Their characteristic functions are products of the generators and of factors \(1-\sum_{s\in F}e_{i,s}\) with \(F\) finite. By compactness, finitely many such cylinders suffice to cover the product by sets of constancy. Refining them into disjoint clopen pieces proves the assertion. Conversely every generator extends and the extension is unique by density.

Every element of \(k\) is a polynomial in finitely many of the \(e_{i,s}\). So it has the following property: if all coordinates of \(x\) except the \(i\)-th are fixed, it is constant in \(x_i\) outside a finite subset of~\(S_i\). For \(\ell=\mathbf F_2\) and \(|S_i|=\aleph_{i-1}\) the ring \(k\) is Boolean and has \(\aleph_\omega\) elements.

For a finite set \(A\) of positive integers and a tuple \(s\in\prod_{i\in A}S_i\) let \(e_s=\prod_{i\in A}e_{i,s_i}\). For fixed \(A\) these elements are idempotent and orthogonal to each other. Let \(I_A=\bigoplus_ske_s\) be the ideal that they generate. In particular \(I_\varnothing=k\). The module \(I_A\) is projective. For every \(k\)-module \(V\) the homomorphism \(I_A\otimes_kV\to V\) is injective, because this is true for the sum of finitely many of the ideals \(ke_s\), which is a direct summand of~\(k\). If \(A\) and \(A'\) are disjoint, then \(I_AI_{A'}=I_{A\cup A'}\). We write \(I_i\) for \(I_{\{i\}}\).

\emph{The category.} In this proof \(A\), \(B\), \(S\), \(T\) are finite sets of positive integers. We write \(S-i\) for \(S\smallsetminus\{i\}\) if \(i\in S\), and \(S+i\) for \(S\cup\{i\}\) if \(i\notin S\). An object of \(\mathcal{M}\) is a system \(Z=(X,N)\) of \(k\)-modules \(X(S)\) and \(N(S)\), for all~\(S\), with homomorphisms
\[
 d_i\colon X(S)\to X(S-i)\ \ (i\in S),\qquad r_i\colon I_i\otimes_kN(S)\to N(S+i)\ \ (i\notin S),\qquad f\colon X(S)\to N(S).
\]
The \(d_i\) commute with each other, the \(r_i\) commute with each other, and
\begin{equation}\label{eq:vi4-lin-choice-relation}
 t\,f(x)=r_i\bigl(t\otimes f(d_ix)\bigr)\qquad\text{for }i\in S,\ t\in I_i,\ x\in X(S).
\end{equation}
The morphisms are the families of homomorphisms that are compatible with the \(d_i\), the \(r_i\) and~\(f\).

For a given \(S\) let \(P_S\) be the system with \(X(T)=k\) for \(T\subset S\), \(X(T)=0\) for all other \(T\), and \(N(T)=I_{T\smallsetminus S}\) for all~\(T\). Let \(Q_S\) be the system with \(X=0\), with \(N(T)=I_{T\smallsetminus S}\) for \(T\supset S\), and with \(N(T)=0\) for all other~\(T\). Here the \(d_i\) and \(f\) are the identity of \(k\) or zero, and the \(r_i\) are given by multiplication. We have
\[
 \Hom_{\mathcal{M}}(P_S,Z)=X(S),\qquad\Hom_{\mathcal{M}}(Q_S,Z)=N(S).
\]
For the first formula let \(x\in X(S)\). The corresponding morphism takes \(1\in P_S(T)\), for \(T\subset S\), to the image \(x_T\) of \(x\) in \(X(T)\), and on \(N\) it is
\[
 I_{T\smallsetminus S}\to N(T),\qquad t\mapsto r_{T\smallsetminus S}\bigl(t\otimes f(x_{S\cap T})\bigr),
\]
where \(r_A\) is the composite of the \(r_i\) with \(i\in A\). It is compatible with the \(r_i\) by definition if \(i\notin S\), and by \eqref{eq:vi4-lin-choice-relation} if \(i\in S\). The functors \(Z\mapsto X(S)\) and \(Z\mapsto N(S)\) are exact and commute with direct sums. So the objects \(P_S\) and \(Q_S\) are projective generators, and \(\mathcal{M}=\Fun_k(R^{\op},\Mod_k)\) for the full subcategory \(R\) of these objects. Its modules of morphisms are \(0\), \(k\) and the ideals~\(I_A\), and so they are projective.

\emph{The tensor product.} For \(Z=(X,N)\) and \(Z'=(X',N')\) let \(Z\otimes Z'\) be the following system \((X^\otimes,N^\otimes)\). We put
\[
 X^\otimes(S)=\bigoplus_{S=A\sqcup B}X(A)\otimes_kX'(B),
\]
where \(d_i\) acts on the factor \(X(A)\) if \(i\in A\) and on the factor \(X'(B)\) if \(i\in B\). The module \(N^\otimes(S)\) is the quotient of
\[
 \bigoplus_{S=A\sqcup B}\bigl(N(A)\otimes_kX'(B)\ \oplus\ X(A)\otimes_kN'(B)\bigr)
\]
by the relations
\begin{equation}\label{eq:vi4-lin-choice-tensor}
 t\,n\otimes x'=r_i(t\otimes n)\otimes d_ix'\ \ (i\in B),\qquad
 x\otimes t\,n'=d_ix\otimes r_i(t\otimes n')\ \ (i\in A),\qquad t\in I_i.
\end{equation}
The \(r_i\) act on the factors in \(N\) and \(N'\), and \(f(x\otimes x')=f(x)\otimes x'+x\otimes f(x')\). So \(f\) is a derivation. The relation \eqref{eq:vi4-lin-choice-relation} for \(x\otimes x'\) and \(i\in A\) follows from the one for \(x\) and the second relation in \eqref{eq:vi4-lin-choice-tensor}:
\[
 t\,f(x)\otimes x'+x\otimes t\,f(x')=r_i\bigl(t\otimes f(d_ix)\bigr)\otimes x'+d_ix\otimes r_i\bigl(t\otimes f(x')\bigr)=r_i\bigl(t\otimes f(d_ix\otimes x')\bigr).
\]
The product is \(k\)-bilinear and symmetric, and it commutes with colimits in each variable. It is associative: with both ways of setting the brackets the product of three systems consists of the sums of the modules \(X(A)\otimes X'(B)\otimes X''(C)\), and of the quotients of the sums of the modules \(N(A)\otimes X'(B)\otimes X''(C)\), \(X(A)\otimes N'(B)\otimes X''(C)\) and \(X(A)\otimes X'(B)\otimes N''(C)\) by the relations that correspond to \eqref{eq:vi4-lin-choice-tensor}. For a module \(V\) let \(\kappa(V)\) be the system with \(X(\varnothing)=V\) and zero elsewhere. Then \(\kappa(k)\) is the unit, and \(\kappa(V)\otimes Z=V\otimes_kZ\).

\emph{The homology.} A morphism \(Z\to\kappa(V)\) is a homomorphism \(X(\varnothing)\to V\) that vanishes on the images of all \(d_i\colon X(\{i\})\to X(\varnothing)\), and a morphism \(\kappa(V)\to Z\) is a homomorphism from \(V\) to the kernel of \(f\colon X(\varnothing)\to N(\varnothing)\). So \(\kappa\) has adjoints on both sides, and \(\varphi(Z)=X(\varnothing)/\sum_id_iX(\{i\})\). Let \(\Lambda(Z)\) be the complex with
\[
 \Lambda(Z)_j=\bigoplus_{|S|=j}X(S),\qquad\partial x=\sum_{i\in S}(-1)^{\#\{i'\in S:\,i'<i\}}d_ix\quad(x\in X(S)).
\]
The functor \(\Lambda\) is exact, and \(H_0(\Lambda(Z))=\varphi(Z)\). For \(Z=P_S\) it is the augmented complex of chains of a simplex with the set of vertices~\(S\). This complex is exact if \(S\ne\varnothing\), and it is \(k\) in degree zero if \(S=\varnothing\). Moreover \(\Lambda(Q_S)=0\). By Lemma~\ref{lem:vi4-lin-raw-realization} \(\Lambda(Z)\) is the homology of~\(Z\). For \(Z=\kappa(V)\) it is \(V\) in degree zero, and so the scalar normalization holds.

We shall use an unused coordinate in the following way. Suppose that there are homomorphisms \(h_i\colon X(S)\to X(S+i)\) for all \(S\) and all \(i\notin S\) with
\begin{equation}\label{eq:vi4-lin-choice-contraction}
 d_ih_i=1,\qquad d_jh_i=h_id_j\quad(j\in S).
\end{equation}
Then \(Z\) is acyclic. To see this, let \(z\) be a cycle in \(\Lambda(Z)\). Its components belong to finitely many modules \(X(S)\). Choose \(i\) in none of these sets \(S\), and apply \((-1)^{\#\{i'\in S:\,i'<i\}}h_i\) to the component in \(X(S)\). The boundary of the chain that one obtains is~\(z\).

\emph{The interval.} Let \(J\) be the system with \(X(S)=k\) for all \(S\), \(d_i=1\) and \(N=0\), and let \(\alpha\colon\mathbf{1}\to J\) be the identity of \(k=X(\varnothing)\). For \(Z=(X,N)\) the system \(J\otimes Z\) consists of the modules \(\bigoplus_{A\subset S}X(A)\) and
\[
 N^\otimes(S)=\Bigl(\bigoplus_{A\subset S}N(A)\Bigr)\Big/\bigl\{t\,n\sim r_i(t\otimes n):\ n\in N(A),\ i\in S\smallsetminus A,\ t\in I_i\bigr\},
\]
where \(t\,n\) stands in \(N(A)\) and \(r_i(t\otimes n)\) in \(N(A+i)\). The inclusions \(\bigoplus_{A\subset S}X(A)\to\bigoplus_{A\subset S+i}X(A)\) satisfy \eqref{eq:vi4-lin-choice-contraction}. So \(J\otimes Z\) is acyclic.

The morphism \(\alpha\otimes1\colon Z\to J\otimes Z\) is the inclusion of the terms with \(A=S\). For the modules \(X(S)\) it is clearly injective. For the \(N(S)\) we add the coordinates one after the other. For a number \(i\) let \((G_iN)(S)=N(S)\) if \(i\notin S\), and if \(i\in S\) let \((G_iN)(S)\) be the amalgamated sum of the two homomorphisms
\[
 N(S)\xleftarrow{\ r_i\ }I_i\otimes_kN(S-i)\longrightarrow N(S-i),
\]
the second of which is the multiplication. This is a system of the same kind as~\(N\). Since the multiplication is injective, \(N(S)\to(G_iN)(S)\) is injective. If \(S=\{i_1,\dots,i_m\}\), then \(N^\otimes(S)=(G_{i_1}\cdots G_{i_m}N)(S)\). So \(N(S)\to N^\otimes(S)\) is a composite of \(m\) injective homomorphisms. We have shown that the scalar and interval hypotheses hold.

\emph{The first integrator.} Let \(B_j=\bigoplus_{|S|=j}R(P_S,-)\). Then \(Z\otimes_RB_j=\bigoplus_{|S|=j}X(S)=\Lambda(Z)_j\). So with the differential of \(\Lambda\) we obtain a projective integrator \(B_\bullet\), and \(\lambda_!=\Lambda\). Indeed \(B_\bullet(y)=\Lambda(y)\) is a resolution of \(\varphi(y)=D(y)\) for the objects \(y=P_S\) and \(y=Q_S\) of~\(R\), as we have seen. Let \(V_1,V_2,\dots\) be modules, and let \(Z=\lambda^*(\prod_{n\ge1}D_n(V_n))\). Then \(Z(y)=\prod_n\Hom_k(B_{n-1}(y),V_n)\), and so
\[
 N(S)=Z(Q_S)=0,\qquad X(S)=Z(P_S)=\bigoplus_{A\subset S}V_{|A|+1}.
\]
Here \(d_i\) is the projection to the terms with \(i\notin A\). The inclusions \(X(S)\to X(S+i)\) satisfy \eqref{eq:vi4-lin-choice-contraction}. So \(Z\) is acyclic, and by Theorem~\ref{thm:vi4-lin-raw-criterion} the counit is a quasi-isomorphism for all \(C\). This is the assertion on \(B_\bullet\).

\emph{The second integrator.} Let \([n]=\{1,\dots,n\}\), let \(L=\bigoplus_{n\ge1}R(Q_{[n]},-)\), and let \(B'_\bullet\) be the direct sum of \(B_\bullet\) and the complex \(L\xrightarrow{1}L\) in degrees \(1\) and~\(0\). Let \(\lambda'_!\) and \(\lambda'^*\) be the functors that belong to~\(B'_\bullet\). The object \(\lambda'^*(D_1(k))\) is \(y\mapsto\Hom_k(B'_0(y),k)\). So it contains as a direct summand the object
\[
 Z(y)=\Hom_k(L(y),k)=\prod_{n\ge1}\Hom_k\bigl(R(Q_{[n]},y),k\bigr).
\]
Since \(R(Q_{[n]},P_S)=I_{[n]\smallsetminus S}\), we have
\[
 X(S)=Z(P_S)=\prod_{n\ge1}\Hom_k(I_{[n]\smallsetminus S},k),
\]
and \(d_i\colon X(S)\to X(S-i)\) restricts the homomorphisms to the smaller ideals \(I_{[n]\smallsetminus(S-i)}\). We shall show that \(\varphi(Z)=X(\varnothing)/\sum_id_iX(\{i\})\) is not zero. Then \(\lambda'^*(D_1(k))\) is not acyclic, and so \(\lambda'_!\lambda'^*(D_1(k))\to D_1(k)\) is not a quasi-isomorphism, as the theorem says.

For every \(i\) choose a function \(\chi_i\colon S_i\to\{0,1\}\) that takes each of its two values on a set of \(|S_i|\) elements. Since \(I_{[n]}\) is the direct sum of the ideals \(ke_s\) with \(s\in S_1\times\dots\times S_n\), there is a homomorphism \(z_n\colon I_{[n]}\to k\) with
\[
 z_n(e_s)=\chi_1(s_1)\cdots\chi_n(s_n)\,e_s\qquad\text{for all }s.
\]
Let \(z=(z_n)\in X(\varnothing)\), and suppose that \(z=d_1y^1+\dots+d_my^m\) with elements \(y^i=(y^i_n)_n\) of \(X(\{i\})\). We may assume that \(m\ge1\), and we consider the component with \(n=m\). For \(s\in S_1\times\dots\times S_m\) let \(s^i\) be the tuple \(s\) without~\(s_i\). Then \(e_s=e_{i,s_i}e_{s^i}\), and \(e_{s^i}\) belongs to \(I_{[m]-i}\). So
\[
 \chi_1(s_1)\cdots\chi_m(s_m)\,e_s=\sum_{i=1}^my^i_m(e_s)=\sum_{i=1}^me_{i,s_i}\,y^i_m(e_{s^i}).
\]
Both sides are functions on \(\prod_iS_i\). Fix elements \(p_j\in S_j\) for \(j>m\), and take the value at the point \((s_1,\dots,s_m,p_{m+1},p_{m+2},\dots)\), where \(e_s\) and the \(e_{i,s_i}\) are~\(1\). We obtain
\[
 \chi_1(s_1)\cdots\chi_m(s_m)=g_1(s)+\dots+g_m(s),
\]
where \(g_i(s)\) is the value of the function \(y^i_m(e_{s^i})\in k\) at this point. The element \(y^i_m(e_{s^i})\) of \(k\) depends only on \(s^i\). Its value \(g_i(s)\) at the indicated point may still depend on \(s_i\), but for fixed \(s^i\) it is constant outside a finite subset of~\(S_i\). We show that this is impossible.

\emph{Functions of \(m\) variables.} We choose one after the other, for \(i=m,m-1,\dots,1\), elements \(a_i\) and \(b_i\) of \(S_i\) with \(\chi_i(a_i)=1\) and \(\chi_i(b_i)=0\), such that
\[
 g_i(s_1,\dots,s_{i-1},a_i,s_{i+1},\dots,s_m)=g_i(s_1,\dots,s_{i-1},b_i,s_{i+1},\dots,s_m)
\]
for all \(s_j\in S_j\) with \(j<i\) and all \(s_j\in\{a_j,b_j\}\) with \(j>i\). This is possible: for each choice of these other variables one has to avoid a finite subset of~\(S_i\). The number of choices is finite for \(i=1\) and equal to \(|S_{i-1}|\) for \(i>1\). So in both cases one has to avoid fewer than \(|S_i|\) elements.

Now take the sum of the values at all points \(s\in\prod_i\{a_i,b_i\}\), with the sign \((-1)^{\#\{i:\,s_i=b_i\}}\). For every \(g_i\) it is zero. For \(\chi_1(s_1)\cdots\chi_m(s_m)\) it is \(1\), because only the point \((a_1,\dots,a_m)\) contributes. This is a contradiction, and the theorem is proved.
\end{proof}

Strict increase of the cardinalities simplifies the choice of the pairs. As Aoki observes \cite[arXiv version, Remark~2.9, p.~3]{Aoki2026}, it suffices here that each of the two fibres of \(\chi_i\) have at least \(\aleph_{i-1}\) elements. Indeed, after \(m\) has been fixed, restrict each fibre for \(1\le i\le m\) to a subset of cardinality \(\aleph_{i-1}\). Constancy outside a finite set on each line survives restriction, and the same alternating sum gives the contradiction. In particular one may take all \(S_i\) of cardinality \(\aleph_\omega\) with both fibres of that size.

There is a different restriction on this argument. If \(m\ge2\) and each of the first \(m\) sets has at most \(\aleph_{m-2}\) elements, embed them in one set \(E\) of that cardinality. Kuratowski's theorem \cite[pp.~14--16, \(\alpha=0\), \(n=m-1\)]{Kuratowski1951} covers \(E^m\) by \(m\) sets, the \(i\)-th meeting each line in direction \(i\) in a finite set. Restrict to the product and assign each tuple to the first set containing it. Any function on this product is the sum of its restrictions to the resulting pieces extended by zero. Each summand is zero off a finite set on each line in the corresponding direction. For two countable sets embedded in \(\mathbf N\), use \(s_1\le s_2\) and \(s_1>s_2\). Thus the last step of the proof would give no contradiction on such a product.

\section{Further questions on intervals and integrators}\label{sec:vi4-lin-raw-boundaries}\label{sec:vi4-lin-extra-scans}

Among the calculations on scans 50 to~59, 81, 84 and~86 of cote~134-8 there are some more questions and statements. We go through them in this order. As before \((\lambda_!,\lambda^*)\) is a pair of exact adjoint functors as in Section~\ref{sec:vi4-lin-raw}, and \(D_1(k)\) is the complex \(k\xrightarrow{1}k\) in degrees \(1\) and~\(0\).

\subsection*{Adjointness on the localizations (scan 53)}

In the margin of scan~53 the star occurs first as a superscript, then as a subscript. Taking both to denote the right adjoint, he asks whether the functors \(\overline{\lambda_!}\) and \(\overline{\lambda^*}\) between the localizations are adjoint to each other as soon as \(\overline{\lambda^*}\) exists. They are \cite[Claim~C.4]{AstraExcision2026}. Indeed if two adjoint functors both preserve the weak equivalences, their unit and counit define natural transformations for the induced functors between the localizations, and the triangle identities remain true.

\subsection*{Intervals and projective objects (scans 50 and 58)}

\begin{proposition}\label{prop:vi4-lin-raw-adjunction-flat}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that the functor \(J\otimes-\) is exact and that \(J\otimes P\) is acyclic for every projective object~\(P\). Then \(J\otimes X\) is acyclic for every object~\(X\).
\item Let \(J\) be an interval in \(\PSh_\Z(A)\), with the pointwise tensor product, whose values are free abelian groups. If \(A=\Delta\), then \(J\otimes P\) is projective for every projective presheaf~\(P\). For \(A=\Delta\times\Delta\) this is false in general.
\end{enumerate}
\end{proposition}

\sourcecredit{Part~(a) is the last lemma on scan~58 of cote~134-8. Part~(b) answers the question in the margin of scan~50.}

\begin{proof}
(a) For every \(X\), choose a presentation \(0\to K\to P\to X\to0\) with \(P\) projective. Apply \(J\otimes-\) and then \(\lambda_!\), both exact. The middle complex has zero homology. The long exact sequence gives
\[
 H_0\lambda_!(J\otimes X)=0,\qquad
 H_i\lambda_!(J\otimes X)\simeq H_{i-1}\lambda_!(J\otimes K)\quad(i>0).
\]
Since the degree-zero assertion holds for every object, induction on \(i\) proves the claim. This is the use of flatness in the last lemma on scan~58. It is not necessary to know that \(J\otimes P\) is itself projective.

(b) On \(\Delta\), a projective \(P\) is a summand of a sum of free representables and has free abelian values. The normalized complex of \(J\otimes P\) has free terms, as they are direct summands of the values. Its homology vanishes by the interval property. Its cycle groups, being subgroups of free abelian groups, are free. The surjections onto the cycles in the preceding degree split, giving a sum of disks on free groups. These disks are projective by evaluation in their upper degree. The Dold--Kan equivalence gives the assertion.

Let \(J_0\) be the kernel of \(\Z[\Delta^1]\to\Z\), with the difference \(\alpha_0\colon\Z\to J_0\) of the two vertices, and let \(Y\) be a degreewise free simplicial abelian group with \(H_1(Y)\ne0\), for instance the Dold--Kan object of \(\Z[1]\). On \(\Delta\times\Delta\) consider
\[
 J([p],[q])=J_0([p])\otimes(\Z\oplus Y([q])),\qquad \alpha=(\alpha_0,0).
\]
Let \(X\) be a presheaf of abelian groups on \(\Delta\times\Delta\). At every object \(\alpha\otimes1_X\) is a split monomorphism. Indeed the difference of the two constant vertices belongs to a basis of the augmentation kernel, obtained by subtracting one fixed vertex from each of the other generators. For fixed \([q]\), the simplicial abelian group \((J\otimes X)(-,[q])\) is a tensor product with \(J_0\). Normalization of \(J_0\) gives \(D_1(\Z)\). The Eilenberg--Zilber comparison with the tensor product of the normalizations gives a contraction here. One can see it directly. For \(t\colon[p]\to[1]\) send the generator \(s\) of \(\Z[\Delta^1]_p\) to \(\min(s,t)\), taken pointwise. This preserves the augmentation and commutes with restriction of both variables. At the two constant values of \(t\) it induces zero and the identity on \(J_0\). Tensor with the identity of the other factor to obtain a simplicial homotopy. Dold's homotopy theorem \cite[Theorem~2.6(a), pp.~62--63]{Dold1958} gives a chain contraction. For the two variables together take the total complex of the two normalizations. This computes homology since the exterior tensor of the two standard chain resolutions resolves the constant functor on the product. Taking homology in the first variable gives zero, so the first-quadrant total complex has zero homology. So \(J\) is an interval, and its values are free. The constant presheaf \(P=\Z\) is projective, because \(([0],[0])\) is a final object of \(\Delta\times\Delta\). But \(J\otimes P=J\) is not projective. For \(p=0\) every representable presheaf on \(\Delta\times\Delta\) gives a finite sum of representable simplicial sets. So the restriction of a projective presheaf to \(p=0\) has no homology in positive degrees. For \(J\) this restriction is \(\Z\oplus Y\), since \(J_0([0])=\Z\).
\end{proof}

Scan~58 compares the interval condition with a property of \(\lambda^*\). At the head of scan~59 Grothendieck writes ``local Ab-test category''. To read the list, there are two choices to make \cite[scans~58--59]{GrothCote134-8}.

First, the entry on complexes homotopic to zero is~\(\mathrm{(i')}\). It calls for acyclicity after tensoring with \emph{every} \(X\). In~(i) a qualifier next to acyclicity is doubtful, and the restriction to projective \(X\) is in brackets. Over a field any exact complex in nonnegative degrees splits into disks on vector spaces. It is therefore both contractible and projective as a complex. Under the exactness assumption below, testing projective \(X\) suffices by Proposition~\ref{prop:vi4-lin-raw-adjunction-flat}(a).

Second, (ii) has \(\lambda^*(\Theta_k)\) with an insertion indicating \emph{total} acyclicity. The lower part of the sheet explains this by tensoring with every object. Which complex should one take? Scan~59 distinguishes the augmented interval \(\Theta_k\) from its kernel \(\widetilde\Theta_k\). For the chains of the ordinary interval the difference of the vertices generates the kernel in degree zero and is the boundary of the edge. Thus, with a choice of endpoint,
\[
 \widetilde\Theta_k\simeq D_1(k),\qquad
 \Theta_k\simeq D_1(k)\oplus k[0].
\]
The full interval would make (ii) impossible. Its image under \(\lambda^*\) has the summand \(\kappa k=\mathbf1\), whose homology is \(k[0]\), already detected by taking \(X=\mathbf1\). In the next statement we interpret (ii) using the reduced interval. The reduction is our reading of the mathematics. The symbol in (ii) on scan~58 has no clear tilde.

\begin{proposition}\label{prop:vi4-lin-raw-lemma3-local-ab}
Let \(k\) be a field, assume the scalar normalization, and suppose that \(\mathcal{M}\) has an associative \(k\)-bilinear tensor product with unit \(\mathbf{1}=\kappa k\) that is exact in each variable. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every complex \(C\) in \(\Ch_{\ge0}(k)\) without homology and every object \(X\) of \(\mathcal{M}\) the object \(\lambda^*(C)\otimes X\) is acyclic.
\item The object \(\lambda^*(D_1(k))\otimes X\) is acyclic for every \(X\).
\item There is a monomorphism \(\mathbf{1}\to J\) such that \(J\otimes X\) is acyclic for every~\(X\).
\end{enumerate}
\end{proposition}

\sourcecredit{Grothendieck lists the tests on scan~58 of cote~134-8. Their equivalence under the stated assumptions is proved here.}

\begin{proof}
Condition~(i) applied to \(D_1(k)\) gives~(ii). In~(ii) take \(J=\lambda^*(D_1(k))\) and apply \(\lambda^*\) to the inclusion \(k[0]\to D_1(k)\). This gives a monomorphism from \(\mathbf1\), which remains monic on tensoring, hence~(iii).

Assume~(iii). Write an exact complex \(C\) as \(\prod_{n\ge1}D_n(U_n)\), using the splittings over the field. The product is also the direct sum since only two factors can contribute in a given degree. Each disk is injective, for maps into it are maps of vector spaces into \(U_n\) in degree \(n-1\). Thus \(C\) is injective. Since its left adjoint \(\lambda_!\) is exact, \(\lambda^*\) takes \(C\) to an injective object \(Z\). Now \(Z\to J\otimes Z\) is monic and splits, as in the proof of Theorem~\ref{thm:vi4-lin-raw-disk-bound}. Tensor the splitting with \(X\). By associativity \(Z\otimes X\) is a summand of \(J\otimes(Z\otimes X)\), hence acyclic.
\end{proof}

There is\hypertarget{via-pair-weaker}{} a strictly weaker test one could try. Require just the acyclicity of \(\lambda^*(D_1(k))\). For presheaves on \(\Delta_{\mathrm{inj}}\), using a projective resolution of the constant functor as integrator, the counit of Theorem~\ref{cor:vi4-lin-raw-test} gives exactly this vanishing. Yet \(Z=\lambda^*(D_1(k))\) contains \(\mathbf1\), so \(Z\otimes k[h_{[0]}]\) has the nonzero group \(Z([0])\) as its degree-zero homology, by Remark~\ref{rem:vi4-lin-no-interval}. Thus the quantifier over \(X\) changes the result.

\subsection*{The two endpoints (scans 59, 84 and 86)}

On scan~59 he looks for a morphism \(J\to\lambda^*(D_1(k))\) such that the composite with \(\alpha\colon\mathbf{1}\to J\) is the canonical morphism \(\mathbf{1}=\lambda^*(k[0])\to\lambda^*(D_1(k))\). On scan~84 the intervals have an augmentation. There \(J\) comes with two morphisms \(\delta_0,\delta_1\colon\mathbf{1}\to J\) and \(\varepsilon\colon J\to\mathbf{1}\) with \(\varepsilon\delta_0=\varepsilon\delta_1=1\), and he looks for a compatible morphism from \(J\) to \(\lambda^*(\delta^1)\), where \(\delta^1\) is the normalized complex of chains \(k\to k^2\) of the simplex~\(\Delta^1\). This is the same question. By means of \(\delta_1\) and \(\varepsilon\) the object \(J\) is the direct sum of \(\mathbf{1}\) and the kernel \(J^+\) of~\(\varepsilon\), and \(\delta^1\) is the direct sum of \(k[0]\) and \(D_1(k)\) in the same way. So one looks for a morphism \(J^+\to\lambda^*(D_1(k))\) that is compatible with \(\delta_0-\delta_1\colon\mathbf{1}\to J^+\).

The distinction between finding a map and preserving its endpoints is visible on the sheet \cite[scans~59, 84 and~86]{GrothCote134-8}. Write \(a:\lambda_!\mathbf1\to k[0]\) for the counit and \(v_i:k[0]\to\delta^1\) for the two vertices. The first candidate on scan~84 is \(v_0a\lambda_!(\varepsilon)\). At \emph{both} endpoints it gives \(v_0a\), exactly as calculated there. The second required value in the last diagram is \(v_1a\). We take \(\varepsilon\) in the direction of the augmentation in the preceding square. The same letter stands on a downward arrow from \(\mathbf1\) in the last diagram. A factorization through \(H_0\) for maps to \(k[0]\) does not by itself produce the missing endpoint.

For the reduced problem take the generator of \(D_1(k)\) in degree zero to \(v_0-v_1\) and its generator in degree one to the negative of the oriented edge. This identifies the disk differential with the identity. Conversely, from a solution \(g:J^+\to\lambda^*D_1(k)\) recover the augmented map by taking the sum of \(\lambda^*(v_1)\varepsilon\) and the disk component \(g(1-\delta_1\varepsilon)\) in this splitting. This gives both vertices and preserves the augmentation. In the following proposition \(J\) denotes the reduced object. The joint monomorphism of the two sections, when assumed, makes \(\alpha=\delta_0-\delta_1\) monic.

\begin{proposition}\label{prop:vi4-lin-raw-interval-map}
Let \(\alpha\colon\mathbf{1}\to J\) be a monomorphism, and let \(\alpha_0\colon\lambda_!(\mathbf{1})_0\to k\) be the homomorphism that is given by \(H_0(\lambda_!(\mathbf{1}))\to k\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The morphisms \(J\to\lambda^*(D_1(k))\) that are compatible with \(\alpha\) correspond to the extensions of \(\alpha_0\) along the injective homomorphism \(\lambda_!(\alpha)_0\colon\lambda_!(\mathbf{1})_0\to\lambda_!(J)_0\). The obstruction is the pushout class described below. It vanishes in particular when \(J/\mathbf1\) is projective.
\item There is such a morphism if \(k\) is a field, or more generally if \(k\) is an injective module over itself. There is one for presheaves on a small category, every projective integrator, and the interval \(J=\Ker(k[I]\to\mathbf{1})\) that comes from a presheaf of sets \(I\) with two sections that are different at every object.
\item Over \(k=\Z\) there need not be one. For \(\PSh_\Z(\Delta)\) with the functor \(\lambda_!\) of normalized chains there is an interval \(J\) such that \(J\otimes-\) is exact and there is no compatible morphism \(J\to\lambda^*(D_1(\Z))\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By adjunction we need a chain map \(\lambda_!(J)\to D_1(k)\). Any homomorphism \(b:\lambda_!(J)_0\to k\) gives one and only one. The component in degree one has to be \(b\,d_1\) and \(d_1d_2=0\) takes care of degree two. The canonical morphism \(\mathbf{1}\to\lambda^*(D_1(k))\) corresponds in this way to \(\alpha_0\), the degree-zero component of \(a\).

Here is the obstruction suggested at the foot of scan~86 (p.~85). The sign between \(\mathbf1\) and \(J\) there is uncertain. We take it as an inclusion, in view of the quotient on the next line and the hook on scan~59. Write \(Q=\Coker\alpha\), and use \(\lambda_{0!}(X)=\lambda_!(X)_0\) for the degree-zero \emph{term}. Applying this exact functor gives
\[
  0\longrightarrow\lambda_{0!}(\mathbf1)
  \xrightarrow{i}\lambda_{0!}(J)\longrightarrow
     \lambda_{0!}(Q)\longrightarrow0.
\]
Push out along \(\alpha_0\). The resulting extension of \(\lambda_{0!}(Q)\) by \(k\) represents the connecting class
\(\partial(\alpha_0)\in\Ext^1_k(\lambda_{0!}(Q),k)\)
\cite[Tag~010I, Lemma~12.6.4(1)]{StacksProject}. Its vanishing is necessary and sufficient. Indeed a retraction of the copy of \(k\) in the pushout amounts, by its universal property, to a map \(\lambda_{0!}(J)\to k\) whose composite with \(i\) is \(\alpha_0\). When one such extension exists, the others differ from it by arbitrary maps from \(\lambda_{0!}(Q)\) to \(k\).

Thus the vanishing of the whole group proposed on the sheet suffices. So does projectivity of \(Q\) in \(\mathcal M\). In fact \(\lambda_{0!}\) has exact right adjoint \(V\mapsto\lambda^*D_1(V)\) and hence preserves projectives. This step uses exactness on the right, whereas the short exact sequence uses exactness on the left.

(b) The first statement is clear. For presheaves and an integrator \(B_\bullet\) the functor \(X\mapsto\lambda_!(X)_0=X\otimes_{k[A]}B_0\) is a direct summand of a direct sum of functors \(X\mapsto X(a_i)\). At every object \(a\) the homomorphism \(\alpha(a)\colon k\to J(a)\) has a left inverse, because \(e_1(a)-e_0(a)\) is an element of a basis of~\(J(a)\). Take the sum of these retractions, precompose with the inclusion of the summand at \(J\) and postcompose with the projection onto the summand at \(\mathbf1\). Naturality of the summand inclusion shows that this retracts \(\lambda_!(\alpha)_0\). The individual retractions need not be natural in \(a\). Hence \(\alpha_0\) extends.

(c)\hypertarget{via-pair-diagonal}{} Take the ring of \(2\)-adic integers \(\Z_2\), let \(N=\Z_2\times\Z[\tfrac12]\), and write \(u:\Z\to N\) for the diagonal. The quotient \(N/u(\Z)\) is torsion-free. Indeed if \(2^rm\,z=u(a)\) with \(m\) odd, the first coordinate shows that \(2^r\) divides \(a\), and the second that \(m\) divides \(a\). As \(N\) has no torsion, \(z\) lies on the diagonal. Thus \(N\) and its quotient are flat over \(\Z\) and \(u\) stays injective after tensoring with any group.

Take \(J_0=\Ker(\Z[\Delta^1]\to\Z)\), with the vertex difference \(\alpha'_0:\Z\to J_0\). Set \(J=J_0\otimes N\), with \(N\) constant, and \(\alpha=\alpha'_0\otimes u\). Each \(J_0([n])\) is free and the difference is part of a basis, so \(J\otimes-\) is exact and \(\alpha\otimes1_X\) is monic for every \(X\). The simplicial contraction by the minimum used in Proposition~\ref{prop:vi4-lin-raw-adjunction-flat}(b) applies to \(J_0\otimes(N\otimes X)\), with no freeness assumption on \(X\). Hence \(J\) is an interval.

In degree zero the normalized chains give \(\lambda_{0!}(\mathbf1)=\Z\) and \(\lambda_{0!}(J)=N\), using \(\alpha'_0\) as basis at \([0]\). Here \(i=u\) and \(\alpha_0=1\). Every homomorphism \(N\to\Z\) is zero. Its restrictions to the two factors have images divisible by every power of \(3\) and of \(2\), respectively. Thus the class in~(a) is the nonsplit sequence
\[
  0\longrightarrow\Z\xrightarrow{u}N\longrightarrow N/u(\Z)\longrightarrow0.
\]
Even universal injectivity of the endpoint difference does not kill it.
\end{proof}

\subsection*{Comparison of two intervals (scan 81)}

On scan~81 the letter \(J\) again denotes the augmented object with \(\delta_0,\delta_1,\varepsilon\) as above \cite{GrothCote134-8}. The superscript on the category is uncertain. We include the case of additive presheaves of Chapter~\ref{ch:vi4-abelianization}. We retain the joint injectivity of the endpoints in brackets on the sheet. No associativity or commutativity of the multiplication is required. Let us say that \(\varepsilon\) is universally in \(W\) if \(\varepsilon\otimes1_X\) belongs to \(W\) for every object~\(X\). Let \(J\) have a multiplication \(\pi\colon J\otimes J\to J\) for which \(\delta_0\) is a unit on the left and \(\delta_1\) a zero element on the left, that is, \(\pi(\delta_0\otimes1)=1\) and \(\pi(\delta_1\otimes1)=\delta_1\varepsilon\). He proposes that if \(\varepsilon\) is universally in \(W\) and there is a compatible morphism \(J'\to J\) from another such object \(J'\) without multiplication, then \(\varepsilon'\) is universally in~\(W\). In his diagram on the same page the arrow goes from \(J\) to~\(J'\).

\begin{proposition}\label{prop:vi4-lin-interval-transfer-failure}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The comparison does not imply the conclusion, even if there are compatible morphisms \(J\to J'\) and \(J'\to J\) whose composite \(J\to J'\to J\) is the identity.
\item Let \(\varepsilon\) be universally in \(W\), and suppose that there is a morphism \(h\colon J\otimes J'\to J'\) with \(h(\delta_0\otimes1)=1\) and \(h(\delta_1\otimes1)=\delta_1'\varepsilon'\). Then \(\varepsilon'\) is universally in~\(W\). There is such an \(h\) if there is a compatible morphism \(J\to J'\) and it is \(J'\) that has a multiplication as above.
\end{enumerate}
\end{proposition}

\sourcecredit{For~\textup{(a)} over \(\Q\) see \cite[Proposition~15.13, pp.~82--83]{Linearization2026}. The same multiplication works over any nonzero commutative ring. For the shuffle map see \cite[I, 1.2.2.1]{Illusie1971}.}

\begin{proof}
(a) In \(\Ch_{\ge0}(k)\) take \(k\ne0\) and \(J=\delta^1\). The augmentation to \(k[0]\) belongs to \(W\) precisely when it is a quasi-isomorphism. Indeed the left adjoint of \(V\mapsto V[0]\) is \(H_0\), whose left derived functors are the ordinary homology groups by the long exact sequence and vanishing in positive degrees on the projectives~\eqref{eq:vi4-lin-raw-projective-disks}. This example also has the additive presheaf form used on scan~77. Take the small additive category generated by \(k[0]\) and the \(D_n(k)\). Maps out of these generators read off the components. The maps \(D_{n-1}(k)\to D_n(k)\), with \(k[0]\) in place of \(D_0(k)\), read off the differentials by precomposition. Besides scalar identities they generate the maps between generators, and consecutive ones compose to zero. Thus additive \(k\)-linear presheaves on this category are precisely the complexes in question.

Write \(J_0=ke_0\oplus ke_1\), \(J_1=ku\), \(du=e_1-e_0\). The augmentation sends both vertices to \(1\), and the combined endpoint map is an isomorphism in degree zero. The multiplication induced by the shuffle map followed by \((s,t)\mapsto\max(s,t)\) on \(\Delta^1\) has unit \(e_0\) and table
\[
   e_1^2=e_1,\qquad e_1u=ue_1=u^2=0.
\]
Indeed the vertex \(1\) makes an edge constant and there are no normalized two-chains. The table gives an associative graded commutative product. For the differential, the only checks beyond the unit are \(e_1(e_1-e_0)=(e_1-e_0)e_1=0\) and \((e_1-e_0)u-u(e_1-e_0)=0\). The augmentation is multiplicative and \(e_1z=e_1\varepsilon(z)\). The kernel is a disk. Its contraction sending \(e_1-e_0\) to \(u\) extends to the tensor product with any complex by tensoring with the identity, since the two terms involving the other differential cancel. So \(\varepsilon\) is universally in \(W\).

Put \(J'=J\oplus k[2]\), with the same endpoints and augmentation zero on the extra summand. Inclusion and projection give both comparisons, preserve the endpoints and augmentations, and compose to the identity of \(J\). But \(H_2(J')=k\), so \(\varepsilon'\) fails the test already at \(X=k[0]\). The terms of both intervals are finite free. The complex \(J'\) itself is not projective in the abelian category of complexes, as its positive homology shows.

(b) Let \(X\) be an object. The two morphisms \(\delta_0\otimes1\) and \(\delta_1\otimes1\) from \(J'\otimes X\) to \(J\otimes J'\otimes X\) are right inverses of the same morphism \(\varepsilon\otimes1\), and this belongs to~\(W\). So they become equal in~\(\mathcal C\). We compose them with \(h\otimes1_X\) and find that \(\delta'_1\varepsilon'\otimes1_X\) becomes the identity in~\(\mathcal C\). Since \(\varepsilon'\delta'_1=1\), the morphism \(\varepsilon'\otimes1_X\) becomes an isomorphism in~\(\mathcal C\), and so it belongs to~\(W\), since homology factors through \(\mathcal C\) and detects \(W\). If \(v\colon J\to J'\) is compatible and \(\pi'\) is a multiplication on \(J'\), take \(h=\pi'(v\otimes1)\). The two identities follow from \(v\delta_i=\delta'_i\). Alternatively, if the comparison in either direction is itself universally in \(W\), two out of three after tensoring suffices without a multiplication.
\end{proof}

\subsection*{The assumptions on scan 48}

The conditions (c) and~(d) on scan~48 cannot be left out, and neither can one half of~(d). In the following examples \(k\ne0\), and the categories have limits, colimits and enough projective objects.

\begin{example}\label{prop:vi4-lin-normalization-necessary}\label{prop:vi4-lin-interval-necessary}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\mathcal{M}=\Ch_{\ge0}(k)\times\Ch_{\ge0}(k)\), with the tensor product in each component, \(\kappa V=(V[0],V[0])\) and \(J=(D_1(k),D_1(k))\). The interval condition holds, but \(F(C,C')=C\oplus C'\), and \(F(\mathbf{1})=k\oplus k\). The localization is \(D_{\ge0}(k)\times D_{\ge0}(k)\), and \(F\) is not full: there is no nonzero morphism from \((k[0],0)\) to \((0,k[0])\).

This example locates precisely the use of degree zero in Lemma~3 on scan~53 \cite{GrothCote134-8}. There Grothendieck writes \(L_i\varphi(\mathbf1)=0\) for \(i>0\). Taken on its own with the interval, this leaves the counit on the unit undetermined. Indeed here \(\lambda_!(C,C')=C\oplus C'\) has the diagonal as exact right adjoint, \(H_0\lambda_!=\varphi\), and the higher homology of the unit vanishes. The counit on \(k[0]\) is addition \(k\oplus k\to k\), which has kernel isomorphic to \(k\). This affects even the test \(\alpha\) over a field. There is a second way to see the issue in the earlier example of GPT-6 Astra \cite[Claim~C.5]{AstraExcision2026}. Take \(k=\F_2\times\F_3\) and \(\mathcal M=\Ch_{\ge0}(\F_2)\). The functor \(\lambda_!\) includes the first factor of \(\Ch_{\ge0}(k)\) and its right adjoint projects onto it. Both are exact. Here \(\kappa U\) is the first component of \(U\) in degree zero. The inclusion \(\F_2[0]\to D_1(\F_2)\) again gives (d), since the degree-zero inclusion remains monic and contraction of the disk contracts its tensor product with any complex. Positive homology of the unit vanishes. The counit on \(\F_3[0]\) has zero source. Thus if Lemma~3 retains condition~(c) of scan~48, one must carry that hypothesis along with the two conditions displayed on scan~53. In (iii) on scan~55 the degree-zero isomorphism is explicit. With this condition Corollary~\ref{cor:vi4-lin-second-list} supplies the scalar normalization, and Theorem~\ref{thm:vi4-lin-raw-disk-bound}\textup{(a)} gives the conclusion of the lemma over a field.
\item Let \(\mathcal{M}=\Mod_k\) with the usual tensor product and \(\kappa V=V\). The scalar normalization holds, and \(\mathcal C=\Mod_k\) is not \(D_{\ge0}(k)\). For \(J=k\) and \(\alpha=1\) all \(X\to J\otimes X\) are monomorphisms, and \(L_i\varphi(J\otimes X)=0\) for \(i>0\), but not for \(i=0\). He notes himself in a margin of scan~53 that he needs \(i=0\) too. For \(J=0\) all \(J\otimes X\) are acyclic, but \(X\to J\otimes X\) is not a monomorphism.
\end{enumerate}
\end{example}

\section{What is lost, and how it can be kept}\label{sec:vi4-lin-beyond}

By Theorem~\ref{thm:vi4-lin-test} the localization of \(\PSh_k(A)\) sees of a presheaf of sets \(Y\) only the complex \(C_\bullet(|A/Y|;k)\). It does not distinguish \(S^2\vee S^4\) from \(\mathbb CP^2\), nor an acyclic space from a point. Grothendieck proposes twice what should be added. At the end of his chapter on abelianization (cote~134-6, scans~121--124) it is the diagonal: the \(k\)-additive category \(\mathrm{Add}_k(A)\) together with the functor
\[
  \mathrm{Add}_k(A)\longrightarrow\mathrm{Add}_k(A)\otimes_k\mathrm{Add}_k(A)
\]
that comes from \(A\to A\times A\). In cote~134-8 (scan~37) he calls this the one idea of wider scope in the whole reflection. For \(k=\Z\) he doubts that one can recover even the fundamental group in general and leaves the simply connected case open. For general types he suggests a group, preferably a groupoid, acting on a structure that represents the universal cover \cite[scans~123--124]{GrothCote134-6}. The second proposal is in the July letter to Breen: the derived category of the complexes with locally constant cohomology, with its tensor product.

\subsection*{The diagonal}

For the small categories themselves the question is answered by Theorem~\ref{thm:vi4-ab-coalgebra-recovery} of Chapter~\ref{ch:vi4-abelianization}: for \(k\ne0\) with connected spectrum its objects have augmentation of rank one and its arrows are the strictly group-like morphisms between them. For homotopy types one has to say when two such structures are equivalent. On scan~123 of cote~134-6, typescript p.~440, Grothendieck considers quasi-isomorphisms for the additive categories with unit and diagonal. For \(k=\Z\) he asks how to understand the resulting derived category in terms of homotopy types.

\begin{definition}\label{def:vi4-lin-diagonal-category}
A \emph{category with diagonal} over \(k\) is a small \(k\)-additive category \(P\) with \(k\)-additive functors \(\delta\colon P\to P\otimes_kP\) and \(\varepsilon\colon P\to\mathrm{Add}_k(e)\) and with isomorphisms by which \(\delta\) is associative and commutative and \(\varepsilon\) is a unit for it. They satisfy the coherence conditions of a symmetric monoidal category, with the arrows reversed. We suppose that the modules of homomorphisms of \(P\) are flat over~\(k\). A \emph{morphism} \(P\to P'\) is a \(k\)-additive functor with isomorphisms that express its compatibility with these data. It is a \emph{quasi-isomorphism} if it induces an isomorphism
\[
  LH_\bullet(P,1_P)\longrightarrow LH_\bullet(P',1_{P'}),\qquad 1_P=\Hom_k(\varepsilon(-),k),
\]
of the homology with constant coefficients, see Proposition~\ref{prop:vi4-ab-linearized-cats}. Let \(\mathsf D_k\) be the category that one obtains from the category of these structures by making the quasi-isomorphisms invertible.
\end{definition}

\begin{theorem}\label{thm:vi4-lin-additive-diagonal}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\to B\) be a functor between small categories. The morphism \(\mathrm{Add}_k(A)\to\mathrm{Add}_k(B)\) is a quasi-isomorphism if and only if \(|A|\to|B|\) induces isomorphisms of the homology with coefficients in~\(k\).
\item Let the homotopy types of \(A\) and \(B\) be connected, nilpotent and of finite type. Then \(\mathrm{Add}_\Z(A)\) and \(\mathrm{Add}_\Z(B)\) are isomorphic in \(\mathsf D_\Z\) if and only if \(A\) and \(B\) have the same homotopy type. Two maps from \(|A|\) to \(|B|\) that become equal in \(\mathsf D_\Z\) are homotopic.
\item There are small categories \(A\) and \(B\) with the homotopy types of \(S^2\) and \(K(\Z/2,3)\), and a morphism \(\mathrm{Add}_\Z(A)\to\mathrm{Add}_\Z(B)\) in \(\mathsf D_\Z\) that does not come from a map \(|A|\to|B|\).
\end{enumerate}
\end{theorem}
\sourcecredit{Part~(b) follows from Mandell's theorem on the integral cochains, which is part~(a) of Theorem~\ref{thm:vi4-lin-integral-models}, and the proof of~(c) uses Mandell's description of the maps between the algebras of cochains \cite{Mandell2006}. Stelzer remarks that coalgebras over \(\Z\) have ``extra points'' \cite[Section~1]{Stelzer2026}; such a point is used in~(c).}

\begin{proof}
(a) By~\eqref{eq:vi4-ab-af-formula} the homology of \(\mathrm{Add}_k(A)\) with constant coefficients is the complex \(C_\bullet(|A|;k)\).

(b) Let \(P\) be a category with diagonal, and let \(P^\&\) be the category of the \(k\)-additive functors \(P^{\op}\to\Mod_k\). For \(F,G\in P^\&\) let \(F\otimes G\) be the composite of \(\delta\) with the functor on \(P\otimes_kP\) that has the value \(F(p)\otimes_kG(q)\) on \(p\otimes q\). By the coherence conditions this makes \(P^\&\) a symmetric monoidal category, with the unit object~\(1_P\). Every object of \(P\otimes_kP\) is a finite direct sum of objects \(p\otimes q\), and the values of the representable functors are flat. So the complexes in \(P^\&\) whose values are \(K\)-flat complexes of modules are stable under the tensor product, their quasi-isomorphisms remain quasi-isomorphisms if one tensors them with such a complex, and every complex in \(P^\&\) is quasi-isomorphic to one of them. Hence the derived \(\infty\)-category \(D(P^\&)\) is symmetric monoidal \cite[Proposition~4.1.7.4]{LurieHA}. The endomorphisms of its unit object form an \(E_\infty\)-algebra \(R\Gamma(P)\) over~\(k\), with the underlying complex \(R\Hom_k(LH_\bullet(P,1_P),k)\).

A morphism \(P\to P'\) induces by composition an exact symmetric monoidal functor from \(P'^\&\) to \(P^\&\), so it gives a homomorphism \(R\Gamma(P')\to R\Gamma(P)\). This is an equivalence if the morphism is a quasi-isomorphism. So \(R\Gamma\) is a contravariant functor from \(\mathsf D_k\) to the homotopy category of the \(E_\infty\)-algebras over~\(k\). For \(P=\mathrm{Add}_k(A)\) the category \(P^\&\) is \(\PSh_k(A)\) with the tensor product of presheaves, and \(R\Gamma(P)\) is the limit over \(A^{\op}\) of the constant diagram with the value \(k\) in the \(\infty\)-category of \(E_\infty\)-algebras. This is the algebra \(C^*(|A|;k)\) of the cochains.

If now \(\mathrm{Add}_\Z(A)\) and \(\mathrm{Add}_\Z(B)\) are isomorphic in \(\mathsf D_\Z\), then \(C^*(|A|;\Z)\) and \(C^*(|B|;\Z)\) are equivalent \(E_\infty\)-algebras, and \(|A|\) and \(|B|\) are homotopy equivalent by Theorem~\ref{thm:vi4-lin-integral-models}(a). Conversely, if \(A\) and \(B\) have the same homotopy type, they are connected by a chain of functors that are weak equivalences, and one can apply~(a). The last assertion holds because the functor \(C^*(-;\Z)\) is faithful on the homotopy types in question \cite[Theorem~0.1]{Mandell2006}.

(c) Let \(G=\{1,\sigma\}\) be a group of order two, \(k_0=\Z[\frac13]\), and \(R=k_0[\omega]\) with \(\omega^2+\omega+1=0\). The discriminant \(-3\) is a unit in \(k_0\). So \(R\) is a Galois extension of \(k_0\) with the group \(G\), and \(R\otimes\F_2=\F_4\). We regard \(G\) as a category with one object and construct first a morphism from \(\mathrm{Add}_\Z(e)\) to \(\mathrm{Add}_\Z(G)\) that is not given by the base point.

Let \(\mathcal Q\) be the \(k_0\)-linear category with two objects \(x\) and \(y\), with \(\End(x)=\End(y)=k_0[G]\) and \(\Hom(x,y)=\Hom(y,x)=R\). (We do not distinguish between such a category and the additive category that it generates.) Here \(\sigma\in k_0[G]\) operates on \(R\) as the Galois automorphism, and the composite of two elements \(r,s\in R\) is \(\operatorname{Tr}(rs)+\operatorname{Tr}(r\sigma(s))\sigma\). This is a twisted form of the groupoid with two objects in which all sets of maps are equal to~\(G\); the element \(r\) corresponds to \(r+\sigma(r)\sigma\) in \(R[G]\). By Galois descent the maps \(g\mapsto g\otimes g\) define a diagonal of \(\mathcal Q\) with \(\delta(x)=x\otimes x\) and \(\delta(y)=y\otimes y\). Its counit \(\varepsilon\) is the augmentation on \(k_0[G]\) and the trace on~\(R\). It is surjective, since \(\operatorname{Tr}(-\omega)=1\).

Let \(\mathcal Q'\) be the category over \(\Z\) with the same objects whose homomorphisms are the \(f\) in \(\mathcal Q\) with \(\varepsilon(f)\in\Z\). If a module of homomorphisms of \(\mathcal Q\) is \(k_0h\oplus V\) with \(\varepsilon(h)=1\) and \(V=\ker(\varepsilon)\), then that of \(\mathcal Q'\) is \(\Z h\oplus V\). So the homomorphisms of \(\mathcal Q'\otimes_\Z\mathcal Q'\) are those \(u\) in \(\mathcal Q\otimes_{k_0}\mathcal Q\) for which \((\varepsilon\otimes\varepsilon)(u)\) is an integer. Since \((\varepsilon\otimes\varepsilon)(\delta(f))=\varepsilon(f)\), the functor \(\delta\) induces a diagonal of~\(\mathcal Q'\). We have \(\mathcal Q'\otimes k_0=\mathcal Q\), and in \(\mathcal Q'\otimes\F_3\) all modules of homomorphisms are equal to \(\F_3\), because \(V\otimes\F_3=0\).

The object \(y\) with the automorphisms \(g\in G\) defines a morphism \(v\colon\mathrm{Add}_\Z(G)\to\mathcal Q'\). It is a quasi-isomorphism. For since all modules are flat, it is enough to show this after the extensions of the ring to \(k_0\) and to~\(\F_3\). Over \(\F_3\) both sides have the homology of a point. Over \(k_0\) the identity of \(x\) is a sum of composites \(x\to y\to x\). Indeed, \(r\otimes s\mapsto(rs,r\sigma(s))\) is a bijection from \(R\otimes_{k_0}R\) to \(R\times R\), so there are \(r_i,s_i\in R\) with \(\sum r_is_i=-\omega\) and \(\sum r_i\sigma(s_i)=0\), and the sum of the composites of \(r_i\) and \(s_i\) is \(\operatorname{Tr}(-\omega)=1\). Hence \(x\) is a direct summand of a sum of copies of \(y\), and \(v\) induces an equivalence from \(\mathcal Q^\&\) to the category of the \(k_0[G]\)-modules.

The object \(x\) defines a morphism \(\mathrm{Add}_\Z(e)\to\mathcal Q'\), and so does~\(y\). Let \(x^*\) and \(y^*\) be the homomorphisms from \(C^*(BG;\Z)=R\Gamma(\mathcal Q')\) to \(\Z\) that belong to them. We show that they are not homotopic.

Reduction of \(a^*\), for \(a=x,y\), gives evaluation at the same object over \(\F_2\). Indeed scalar extension on objectwise \(K\)-flat complexes is symmetric monoidal and commutes with restriction. On endomorphisms of the unit the comparison
\[
 \F_2\otimes^{\mathbf L}_{\Z}R\Gamma(\mathcal Q')\longrightarrow
 R\Gamma(\mathcal Q'\otimes\F_2)
\]
is an equivalence. Restrict along \(v\) on both sides. Over \(\F_2\) it still gives an equivalence by the direct summand argument. For \(BG\) this leaves the comparison on cochains, which holds since \(\F_2\) is perfect over \(\Z\) and thus tensoring with it preserves limits.

Over \(\F_2\) let \(S(a)\) be the algebra dual to the coalgebra \(\Hom(y,a)\otimes\F_2\), for \(a=x,y\). Composition makes \(S\) a presheaf and the coalgebra structure makes it a commutative algebra in \((\mathcal Q\otimes\F_2)^\&\). We have \(S(y)=\F_2\times\F_2\), with the factors interchanged by \(\sigma\). For \(S(x)\) the two factors over \(\F_4\) are interchanged by Galois descent, giving the algebra of pairs \((b,b^2)\), isomorphic to \(\F_4\). Under the equivalence given by \(y\), the diagonal line in \(S(y)\) and its quotient are trivial representations. Thus \(S\) is an extension of the unit by itself.

Put \(C=C^*(BG;\F_2)\). The derived homomorphisms \(R\Gamma(S)\) from the unit to \(S\) form a \(C\)-algebra. Evaluation gives a map of algebras
\[
 \F_2\otimes^{\mathbf L}_C R\Gamma(S)\longrightarrow S(a)
\]
where the action of \(C\) on \(\F_2\) uses \(a^*\). On underlying modules both sides are exact functors of \(S\) in the derived category. The map is an equivalence on the unit, hence on this extension. If the two maps from \(C\) to \(\F_2\) were homotopic, the algebras on the right would be isomorphic on taking \(H^0\). One is a field and the other has a nontrivial idempotent. In particular the two integral maps remain distinct after composition with \(\Z\to\widehat\Z=\prod_p\Z_p\), since this ring also maps to \(\F_2\).

To keep track of composition, use the natural comparison in Mandell \cite[Propositions~5.10--5.11 and Theorem~6.1, pp.~237--240]{Mandell2006}. For connected nilpotent \(Y\) of finite type there is a natural equivalence
\[
 \Lambda\widehat Y\simeq
 \Map_{E_\infty,\Z}(C^*(Y;\Z),\widehat\Z)
\]
of the free loop space of the finite completion with a derived mapping space. Thus a map from the cochains of \(Y\) to those of \(X\) gives a map \(X\to\Lambda\widehat Y\) by extending the values to \(\widehat\Z\) and using the cotensor adjunction. This is the completed part of the homotopy pullback description in Remark~\ref{rem:vi4-ab-divided-powers}. For \(Y=BG\) the completion is \(BG\) itself and the loop space has two components. Naturality for the map from a point shows that \(y^*\) gives the identity component. Consequently \(x^*\) gives the component of \(\sigma\).

Take categories with \(|A|\simeq S^2\) and \(|B|\simeq K(\Z/2,3)\), for instance categories of simplices. Let \(g\colon A\times G\to B\) in \(\Hot\) represent the product of the generators of \(H^2(S^2;\F_2)\) and \(H^1(BG;\F_2)\). The morphisms
\[
  \mathrm{Add}_\Z(A)\xrightarrow{\ x\ }\mathrm{Add}_\Z(A)\otimes_\Z\mathcal Q'\xleftarrow{\ v\ }\mathrm{Add}_\Z(A\times G)\xrightarrow{\ g\ }\mathrm{Add}_\Z(B)
\]
define a morphism in \(\mathsf D_\Z\). Indeed the direct summand argument at \(y\) works objectwise after tensoring with \(\mathrm{Add}(A)\), and modulo three the comparison is the projection from \(|A|\times BG\) to \(|A|\), an isomorphism on homology with these coefficients.

Factor the classifying map of \(g\) through \(K(\F_2,2)\times BG\) by the generator on \(S^2\) and the identity on \(BG\), followed by the universal cup product. Finite completion fixes the two factors and the target, since they are Eilenberg--Mac~Lane spaces of finite groups. Compose the first arrow of the display with the inverse of the second, then with the map to the product. The loop comparison gives
\[
 S^2\longrightarrow\Lambda K(\F_2,2)\times\Lambda BG .
\]
Indeed projection to the first variable forgets \(\mathcal Q'\) by its counit and leaves the identity on \(A\). Projection to \(BG\) uses \(x^*\) through the point. In the first variable the map is nonzero, since even reduction to \(\F_2\) detects the class in degree two. Its adjoint on \(S^2\times S^1\) thus represents the pullback of that generator, the only nonzero class of degree two. In the second variable the adjoint is the loop \(\sigma\) pulled back from the circle. Naturality for the universal cup product now gives the nonzero class of \(H^3(S^2\times S^1;\F_2)\). Every actual map \(S^2\to K(\Z/2,3)\) is homotopic to a constant and gives zero.
\end{proof}

In the case left open on scan~123 the theorem gives a positive answer for simply connected types of finite type. The reservation about the fundamental group is justified in this derived category. Indeed, if \(A\) has the integral homology of a point, then \(\mathrm{Add}_\Z(A)\) is isomorphic to \(\mathrm{Add}_\Z(e)\), yet the category of simplices of the singular complex of Higman's presentation complex in Section~\ref{sec:vi4-sch-stacks} has this homology and a nontrivial fundamental group. But by part~(c) the homotopy types do not form a full subcategory. The reason is that a coalgebra can come from an extension of the ground field, for instance from \(\F_4\) over~\(\F_2\), and for sets there is nothing that corresponds to this.

If one replaces the category by a simplicial coalgebra, more is known. For a simplicial set \(X\) the simplicial \(k\)-module \(k[X]\) has the diagonal \(x\mapsto x\otimes x\) in every degree. It is a simplicial cocommutative coalgebra over~\(k\). If \(X\) is the nerve of a small category \(A\), one finds this coalgebra in \(\mathrm{Add}_k(A)\): its component of degree \(n\) is the direct sum of the modules \(\Hom(a_0,a_1)\otimes_k\dots\otimes_k\Hom(a_{n-1},a_n)\) for the objects \(a_i\) of~\(A\). A homomorphism of such coalgebras is a \emph{quasi-isomorphism} if it is one for the underlying complexes.

For a connected simplicial cocommutative coalgebra \(C\), with \(C_0=k\), take the normalized chains with the Alexander--Whitney coproduct and form Adams's cobar algebra \(\Omega N_*C\). A homomorphism is an \emph{\(\Omega\)-quasi-isomorphism} if the induced map of these algebras is a quasi-isomorphism. For \(C=k[X]\) with \(X\) a one-vertex Kan complex this algebra computes chains of the based loop space up to quasi-isomorphism \cite[Theorem~2.7.2]{RaptisRivera2024}.

One vertex alone would not suffice. Over a field take the simplicial circle \(\Delta^1/\partial\Delta^1\). Its single nondegenerate edge has zero boundary and zero reduced coproduct. The cobar is free on one generator of degree zero with zero differential. Thus \(H_0\) is \(k[t]\), whereas the components of the loop space give \(k[\Z]=k[z,z^{-1}]\). The edge corresponds to \(1+t\) in the convention of \cite[Theorem~26]{RiveraWierstraZeinalian2022}. Inverting it gives the Laurent ring. Compare \cite[Proposition~5.3.5]{RaptisRivera2024}.

\begin{theorem}\label{thm:vi4-lin-diagonal}
Use simplicial cocommutative coalgebras with counit. In \textup{(a)} and \textup{(b)} a quasi-isomorphism induces an isomorphism on the homology of normalized chains. In \textup{(c)} and \textup{(d)} take Kan complexes with one vertex and require the intermediate coalgebras to be connected, with the ground ring in degree zero.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Goerss.)} Let \(k\) be a field. The coalgebras \(k[X]\) and \(k[Y]\) can be connected by quasi-isomorphisms if and only if \(X\) and \(Y\) can be connected by maps that induce isomorphisms of the homology with coefficients in~\(k\). If \(k\) is algebraically closed, then \(X\mapsto k[X]\) is fully faithful on the homotopy category of the spaces that are local with respect to this homology.
\item Let \(R\) be a localization of \(\Z\) or a prime field. Use flat pointed simplicial cocommutative \(R\)-coalgebras in which, in each degree, distinct group-like elements stay distinct modulo every prime element of~\(R\). Invert the quasi-isomorphisms \emph{in this category}. Then \(X\mapsto R[X]\) is fully faithful from the homotopy category of spaces local for \(R\)-homology into this localization.
\item \textup{(Rivera, Wierstra, Zeinalian.)} Let \(k\) be a field, and let \(X\) and \(Y\) be connected. The coalgebras \(k[X]\) and \(k[Y]\) can be connected by \(\Omega\)-quasi-isomorphisms if and only if \(X\) and \(Y\) can be connected by maps that induce isomorphisms of the fundamental groups and of the homology of the universal coverings with coefficients in~\(k\).
\item \textup{(Rivera, Wierstra, Zeinalian.)} Let \(X\) and \(Y\) be connected, with universal coverings of finite type. The coalgebras \(\Z[X]\) and \(\Z[Y]\) can be connected by \(\Omega\)-quasi-isomorphisms between coalgebras with free components if and only if \(X\) and \(Y\) are homotopy equivalent.
\end{enumerate}
\end{theorem}
\sourcecredit{Part~(a) is \cite[Theorems~C and~D]{Goerss1995}, as given in \cite[Theorems~9 and~10]{RiveraWierstraZeinalian2022}. In~(b) we give the argument of Stelzer \cite[Theorem~1.1 and §§5--6, 11]{Stelzer2026} with the reduction hypothesis made explicit. Here ``pointed'' has the sense of his Definition~3.3, explained below. Parts~(c) and~(d) are \cite[Theorems~41, 43 and~44]{RiveraWierstraZeinalian2022}. In these parts use Kan complexes with one vertex and zigzags of connected simplicial cocommutative coalgebras.}

\noindent\emph{Why reduction matters in (b).}
Write \(G(C)\) for the group-like elements, those with \(\Delta g=g\otimes g\) and \(\epsilon g=1\). Pointedness here says that each nonzero pure subcoalgebra minimal among such subcoalgebras is isomorphic to \(R\). Over the principal ideal domain \(R\), purity in a flat module means that the quotient is torsion-free. We need the inclusion
\[
 R[G(C)]\longrightarrow C
\]
to split naturally. Over a field the distinct group-like elements are linearly independent. Over the integers they can be independent and still have the same reduction.

Indeed take a prime \(p\) and dualize the ring \(\Z[t]/(t^2-pt)\). In the basis \(g,u\) dual to \(1,t\), the two evaluations are \(g\) and \(g+pu\), and
\[
 \Delta u=g\otimes u+u\otimes g+p\,u\otimes u.
\]
Over \(\Q\) the two evaluations give the decomposition into simple lines. The pure simple subcoalgebras over \(\Z\) are the intersections with those lines, each generated by its evaluation. Their sum has index \(p\). This is the mechanism of \cite[Example~6.6]{Stelzer2026} over \(\Z\) itself, with two integral roots. In Lemma~4.5 there, independence \emph{of the distinct elements after reduction} thus needs to be supplemented by distinctness of the reductions. This is the input to Theorem~4.6 and Lemma~5.3 used in the splitting of Theorem~6.4.

The issue reaches the weak equivalences of \cite[§10 and Proposition~11.2]{Stelzer2026}. Let \(X=B(\Z/p)\), with the constant simplex \(e\) at its vertex in each degree. Take the inverse image of \(\Z\) under the augmentation of \(\Q[X]\), thus
\[
 C=\Z e\oplus\ker\bigl(\Q[X]\longrightarrow\Q\bigr).
\]
This is a flat simplicial coalgebra over \(\Z\). For \(v=x-e\) the coproduct of \(a v\), \(a\in\Q\), is \(e\otimes av+av\otimes e+av\otimes v\). Rationally every subcoalgebra is spanned by a subset of the basis, as one sees by applying coordinate functionals on one side of the coproduct. A pure subcoalgebra is the intersection with its rational span. It therefore contains \(\Z x\) for each basis element in that span, and each \(\Z x\) is pure by the counit. Thus \(C\) is pointed and \(G(C)=X\). The augmentation \(C\to\Z\) is a quasi-isomorphism. Indeed the reduced rational chains of \(X\) are acyclic, as one sees directly on the bar complex. In positive degrees prepend each of the \(p\) elements of \(\Z/p\) in turn and take the average. The first face gives the identity, the next cancels the average obtained after dropping the original first entry by translation invariance, and all later faces cancel in pairs. Yet on group-like elements the map kills \(H_1(X;\Z)=\Z/p\). This distinguishes the assertion about the functor \(G\) before deriving it from the question of full faithfulness with unrestricted intermediate objects. We leave the latter aside.

\smallskip
\noindent\emph{The splitting with distinct reductions.}
Put \(K=\operatorname{Frac}(R)\). For a subcoalgebra \(U\subset C_K\), the intersection \(D=C\cap U\) is pure and is a subcoalgebra. Indeed the projections of \(\Delta D\) to \((C/D)\otimes C\) and \(C\otimes(C/D)\) vanish after extension to \(K\), hence vanish by flatness. Their common kernel is \(D\otimes D\), by flatness again. Also \(D_K=U\) by clearing denominators. For simple \(U\) this gives a pure simple \(D\), so \(C_K\) is pointed and each group-like element over \(K\) comes from one over \(R\). Compare \cite[Lemma~5.5]{Stelzer2026}.

Recall the decomposition of a cocommutative coalgebra over a field into its components. In the pointed case the component at \(g\) consists of the elements killed by some iterated coproduct followed on \emph{every} factor by projection modulo the line of \(g\). To see this, each element lies in a finite dimensional subcoalgebra. In fact its translates by linear forms on one factor span a finite dimensional subcomodule by coassociativity, and the matrix coefficients of this comodule span a subcoalgebra containing it by the counit. Adjoin \(g\) if necessary. The dual algebra is a product of local Artin algebras. On the factor corresponding to \(g\) the maximal ideal is nilpotent, and on every other factor the ideal of functions vanishing at \(g\) contains the identity of that factor. Dualizing its powers proves the description. It shows as well that the components at distinct group-like elements are independent even if other simple subcoalgebras are present. These tests are preserved by coalgebra maps. In the pointed case all residue fields are the ground field, so the components exhaust the coalgebra.

Intersect each component of \(C_K\) with \(C\), obtaining \(D_g\). The same vanishing holds integrally on its elements, since \(D_g/Rg\) is flat by the counit. It survives reduction at a prime \(p\). Now \(D_g/pD_g\) injects into \(C/pC\) by purity and lands in the component at the image of \(g\). These components are independent by hypothesis. Thus
\[
 \bigoplus_{g\in G(C)}D_g\longrightarrow C
\]
is injective both over \(K\) and modulo every prime. Its cokernel is torsion and has no \(p\)-torsion for any \(p\), so it is zero. This proves the decomposition needed in \cite[Lemma~5.3 and Theorems~5.8 and~6.4]{Stelzer2026}. On \(D_g\) send \(c\) to \(\epsilon(c)g\). This is a coalgebra map, natural by the component test. Conversely even a module retraction of the inclusion of \(R[G(C)]\) forces distinct reductions, by tensoring with \(R/pR\).

Apply this in every degree. For a quasi-isomorphism \(f\) the map \(R[G(f)]\) is a retract of \(f\), hence \(G(f)\) is an \(R\)-homology equivalence. The coalgebras \(R[X]\) satisfy the hypothesis because the group-like elements are the basis simplices. The adjunction \(R[-]\dashv G\) therefore descends to the two localizations, including its unit and counit with their identities. The unit \(X\to G(R[X])\) is an isomorphism. This proves~(b) without a model category assumption on the restricted target.

\smallskip
\noindent\emph{Other uses of the same retraction.}
Over an algebraically closed field pointedness is automatic. This gives the full faithfulness in~(a). For the assertion about objects over a field \(k\), extend a zigzag to its algebraic closure. Applying \(G\) gives a zigzag of homology equivalences over that closure, hence over \(k\) by faithful flatness. The converse follows by taking chains. Compare Raptis \cite[Theorem~B and Proposition~6.1]{Raptis2013Coalgebras}. For a presheaf of algebraically closed fields the splitting commutes with restriction, since the iterated coproduct test survives extension of fields. A retract of a local weak equivalence is still one. Guzm\'an uses this observation for motivic spaces on smooth schemes over a perfect field, with algebraically closed coefficients. In her comparison the unit after fibrant replacement gives localization for \(\mathbb A^1\)-homology with those coefficients \cite[Proposition~2.30, Theorems~2.31 and~4.9]{Guzman2019Coalgebras}.

\emph{The two cobar tests.}
For (c) and (d), a map of one-vertex Kan complexes inducing the stated isomorphisms on the group and on the homology of the covers induces an isomorphism on loop homology. Over a field apply the path-loop Eilenberg--Moore comparison to the simply connected covers. The cobar filtration there converges since one can take chains with zero reduced terms below degree two. Each component of the original loop space is equivalent to the identity component by concatenation, and the identity component is modeled by loops on the cover \cite[proof of Theorem~41]{RiveraWierstraZeinalian2022}. Over \(\Z\) in (d) one starts with a homotopy equivalence. In either case apply the loop comparison above. In using zigzags one can take reduced Kan models throughout. Choose vertices on connected CW models, adjust each map to preserve them by homotopy extension, and take singular simplices with every vertex at the chosen point. This is a Kan subcomplex computing the same homotopy groups, as the spheres and their based homotopies can be tested with all vertices at the base point.

For the converse in (c), extend scalars to an algebraic closure. This preserves the cobar test by flatness and the tensor algebra formula. In the proof of (a) the retraction is natural for \emph{all} maps of these coalgebras, so it gives a retraction after applying cobar as well. Thus taking group-like elements gives a zigzag of reduced simplicial sets passing the ordinary cobar test. By Raptis and Rivera \cite[Proposition~5.3.5, Theorems~5.3.4 and~8.2.1, Remark~8.2.4]{RaptisRivera2024} it also passes the localized cobar test. Indeed the quasi-isomorphism identifies the degree-zero homology bialgebras and hence the classes to invert. The localized test on reduced simplicial sets gives precisely the two isomorphisms of (c). The homology isomorphisms descend by faithful flatness. This argument allows the intermediate simplicial sets to lack Kan fillers.

\emph{The action in (d).}
We give more detail on the equivariance in \cite[Theorem~44, journal pp.~3300--3301]{RiveraWierstraZeinalian2022}. For a one-vertex Kan complex the bialgebra \(H_0(\Omega N_*\Z[X])\) is the group ring of the fundamental group \cite[Theorem~26 and Proposition~28]{RiveraWierstraZeinalian2022}. The boundary for a triangle gives the composition relation on its edges after adding \(1\) to each desuspended edge. In this basis the coproduct takes a group element to its tensor square. Hence the zigzag identifies the fundamental groups by taking group-like elements. Denote the common group by \(\pi\).

Twist each coalgebra \(C\) in the zigzag by its fundamental twisting cochain with values in \(\Z[\pi]\) \cite[Proposition~32, Definition~34, Proposition~35 and Theorem~38]{RiveraWierstraZeinalian2022}. This gives a zigzag of \(\pi\)-equivariant quasi-isomorphisms between the chains of the universal covers. In fact the underlying terms are \(C_n\otimes\Z[\pi]\), with the regular action commuting with the twist. Normalization gives the twisted tensor product with the module \(\Z[\pi]\) over the cobar algebra via projection to \(H_0\). The bar resolution computing this product preserves the comparison since the cobar maps are quasi-isomorphisms of flat nonnegative complexes and the module is free over \(\Z\) \cite[Theorem~5 and Lemma~36]{RiveraWierstraZeinalian2022}. At the ends the twist transports the sheet along the first edge, giving the covering action.

Taking integral duals gives a zigzag of cosimplicial commutative rings with the induced action. Normalization commutes with this duality by the splitting into normalized and degenerate terms. The acyclic cones are bounded below complexes of free abelian groups before dualizing, hence contractible. The homotopy limit construction in Remark~\ref{rem:vi4-lin-comparison-hierarchy} therefore gives an equivalence of the integral \(E_\infty\)-cochains of the covers with their actions.

For clarity, let \(T(Y)=\Map_{E_\infty,\Z}(C^*(Y;\Z),\Z)\). The last step needs a map on spaces with action. In Mandell's proof \cite[Theorems~6.1 and~7.1 and proof of Theorem~1.12, pp.~240--245]{Mandell2006} use the actual natural transformations
\[
 Y\longrightarrow T(Y)\longrightarrow BY\longleftarrow DY\longrightarrow AY
\]
on connected nilpotent spaces of finite type. Here \(B,D,A\) are the three pullbacks on p.~244. The first uses the arithmetic square of the coefficients. The second replaces the completed term by the free loop space of the completion. The third uses the completion itself. The natural homotopy of Theorem~6.1 makes evaluation on loops a map of these pullbacks. One has \(DY\simeq BY\) and the composite \(Y\to AY\) with this arrow inverted is an equivalence by Theorem~7.1. Use the function complexes of \cite[§5, especially Propositions~5.10--5.13]{Mandell2006}, with a size bound containing the diagrams in question. For the first arrow apply cochains to the space of maps from the point to \(Y\) in the simplicial localization. This models the unit. The transformations of the three pullbacks are natural for ordinary maps of \(Y\), hence for the deck transformations. Thus the whole diagram lives in spaces with action, where equivalences are detected on underlying spaces. Inverting \(Y\to AY\) there gives the required retraction \(T(Y)\to Y\).

Apply the unit for one cover, the map on \(T\) given by the cochain equivalence, then the retraction for the other cover. The resulting equivariant map induces on integral cohomology the isomorphism given by the cochain equivalence \cite[Theorem~0.1]{Mandell2006}. Here both covers are simply connected of finite type. The universal coefficient sequences for the mapping cone give a homology isomorphism, since a finitely generated abelian group with vanishing dual and vanishing \(\operatorname{Ext}^1\) into \(\Z\) is zero. Whitehead's theorem now gives an equivalence. Taking homotopy orbits by \(\pi\) recovers the original spaces, as the deck actions are free.

Simply connected spaces are local with respect to integral homology, and so are all nilpotent spaces. By part~(b), with the restriction on the intermediate objects, the simplicial coalgebra \(\Z[X]\) determines these homotopy types without a condition of finiteness, and the maps between them as well. This does not contradict part~(c) of Theorem~\ref{thm:vi4-lin-additive-diagonal}, since here even the pointedness condition alone excludes an object of that proof. The coalgebra \(\Hom(x,y)\) of the category \(\mathcal Q'\) in the proof of that theorem has rank two and no subcoalgebra of rank one. Indeed its rational dual is the quadratic field \(\Q(\omega)\), which has no one-dimensional quotient algebra. By parts~(c) and~(d) the diagonal even contains the fundamental group, and under a condition of finiteness the whole homotopy type, if one does not admit all quasi-isomorphisms but only those that respect the loop space. For this stronger notion of equivalence there is no need to specify a group separately. The authors conjecture that the condition of finiteness in~(d) is not necessary.

On scan~124 of cote~134-6, typescript p.~441, Grothendieck asks for a theory of homotopy types over each commutative ring \(k\) with change of scalars. At the level of simplicial coalgebras one always has \(C\mapsto C\otimes_k k'\). On degreewise flat objects this preserves quasi-isomorphisms, since normalized chains are bounded below and flat in each degree. Indeed a bounded below acyclic complex of flats has flat cycles by induction from the bottom and stays acyclic under tensoring. The summands in the normalization commute with scalar extension. Part~(b) gives the comparison for simply connected spaces over \(\Z\) in the indicated localization. We do not infer the assertion about all homotopy types or all changes of the ground ring in that localization. For the relation with the functions of Chapter~\ref{ch:vi4-schematization}, linear duality interchanges the coalgebra and algebra operations for finite projective modules in each degree. Finite generation of homology alone gives no such identification of the terms.

If one keeps of the diagonal only what survives on the complex of chains, one obtains a coalgebra whose diagonal is commutative up to all higher homotopies. These \(E_\infty\)-coalgebras appear in the table of Section~\ref{sec:vi4-sch-stacks}. The higher homotopies are the origin of the operations of Steenrod \cite{Steenrod1947}. By the proof of Theorem~\ref{thm:vi4-lin-additive-diagonal}(b) the cohomology of every category with diagonal over \(\F_p\) is the cohomology of an \(E_\infty\)-algebra. Thus one has May's algebraic operations \cite[Definitions~2.2 and Proposition~8.1]{May1970} for the constant coefficients here. On a space \(Sq^0\) is the identity. On a general \(E_\infty\)-algebra this conclusion requires care, as the weight calculation in Section~\ref{sec:vi4-sch-binomial} shows. On scan~38 of cote~134-8 Grothendieck also considers sheaf coefficients. On the same page he asks whether one can recognize from the linearized functor that a functor \(A\to B\) is proper, smooth or an immersion. For the given additive extension with its strict diagonal, if \(k\ne0\) and \(\Spec(k)\) is connected, this is so, because by Theorem~\ref{thm:vi4-ab-coalgebra-recovery} one finds the functor itself again.

\subsection*{The derived category of local systems}

The second proposal (cote~134-2, scans~76 and~77; see Chapter~\ref{ch:vi4-letters-to-breen}) is the category \(D_{\mathrm{lc}}(X)\) of the complexes of sheaves on \(X\) with locally constant cohomology, as a triangulated category with its tensor product. Give ourselves also the stalk functor~\(\omega\) with its tensor structure. For a connected finite CW complex, by Proposition~\ref{prop:vi4-hopf-from-derived} it determines the Hopf algebra \(H_*(\Omega X,\Z)\), if the underlying graded abelian group is free, so it distinguishes \(\Sigma\mathbb CP^2\) from \(S^3\vee S^5\). But it does not determine the homotopy type, not even of a finite simply connected complex. By Theorem~\ref{thm:vi4-linear-counterexample} the complexes
\[
  S^3\cup_{\eta_3\eta_4}e^6\qquad\text{and}\qquad S^3\vee S^6
\]
have equivalent categories \(D_{\mathrm{lc}}\), with tensor product and stalk functor. In this example one can match the diagonals on loop chains by a homotopy whose class respects the unit, symmetry and associativity. This suffices for the tensor triangulated categories. The symmetric monoidal \(\infty\)-categories distinguish the two spaces.

For a different use of the fiber functor compare Pridham \cite[\S3.1 and Proposition~3.7, pp.~19--21]{Pridham2018TannakaII}. On a pointed connected manifold he starts with a full rigid tensor subcategory of finite-dimensional semisimple real local systems and takes de Rham complexes of morphisms. His derived tensor product of the dual fiber functor with the fiber functor over this differential graded category yields a Hopf algebra model for the relative Malcev homotopy type. The input retains the complexes of morphisms. The target depends on the chosen real representations.

\subsection*{Cochains}

The missing structure can also be put on the cochains of the space. There one keeps the multiplication, either with all its higher homotopies or in a strict form in every degree of a cosimplicial ring. Theorem~\ref{thm:vi4-sch-toen} of Chapter~\ref{ch:vi4-schematization} is the result of To\"en for cosimplicial commutative rings \cite{Toen2006,Toen2020,Toen2023}. Beside it stand the following two theorems. A \emph{binomial ring} is a commutative ring without torsion that contains the binomial coefficients \(\binom{x}{n}=x(x-1)\cdots(x-n+1)/n!\) of all its elements~\(x\).

\begin{theorem}[Mandell; Horel]\label{thm:vi4-lin-integral-models}
Let \(X\) and \(Y\) be connected nilpotent spaces of finite type.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Mandell.)} The spaces \(X\) and \(Y\) are weakly equivalent if and only if the \(E_\infty\)-algebras \(C^*(X;\Z)\) and \(C^*(Y;\Z)\) of their singular cochains are quasi-isomorphic.
\item \textup{(Horel.)} For a space \(X\) let \(\Z^X\) be the cosimplicial binomial ring of the functions on its simplices. The functor \(X\mapsto\Z^X\) to the \emph{opposite} of the \(\infty\)-category of cosimplicial binomial rings has the right adjoint \(R\mapsto\Map(R,\Z)\). For every connected space \(X\) of finite type the unit \(X\to\Map(\Z^X,\Z)\) is the \(\Z\)-completion of Bousfield and Kan. So the functor is fully faithful on the connected nilpotent spaces of finite type. Here maps of rings are derived maps, with ordinary rings regarded as constant. For such a connected nilpotent space \(\Map(\Z^X,R)\) is the localization of \(X\) with respect to \(R\) if \(R\) is a subring of~\(\Q\), and its \(p\)-completion if \(R\) is the ring of \(p\)-adic integers.
\end{enumerate}
\end{theorem}

\sourcecredit{Part~\textup{(a)} is \cite[Main Theorem, p.~213, and Theorem~0.1, p.~214]{Mandell2006}; part~\textup{(b)} is \cite[Theorems~5.4, 6.1 and~7.3 and Propositions~8.1, 8.3 and~8.6]{Horel2024}.}

\begin{remark}\label{rem:vi4-lin-comparison-hierarchy}
So for a connected nilpotent space \(X\) of finite type one has the following steps. An object of \(\PSh_k(A)[W_k^{-1}]\) contains only the complex \(C_\bullet(X;k)\). For \(X\) a finite CW complex the category \(D_{\mathrm{lc}}(X)\) with its tensor product and stalk functor contains the Hopf algebra \(H_*(\Omega X,\Z)\), if the homology is free abelian, but it does not distinguish \(S^3\cup_{\eta_3\eta_4}e^6\) from \(S^3\vee S^6\). The \(E_\infty\)-algebra \(C^*(X;\Z)\) determines \(X\) by Mandell's theorem.

The ordinary cosimplicial ring \(\Z^X\) also determines this algebra. Indeed, regard a cosimplicial ring as a diagram of discrete \(E_\infty\)-algebras over \(\Z\) and take its homotopy limit. On underlying complexes this computes normalized cochains by cosimplicial normalization, so quasi-isomorphisms induce equivalences. For \(\Z^X\) each level is the product of copies of \(\Z\) indexed by the simplices in that degree. The limit therefore gives the cochains of the realization, since mapping out of a colimit turns it into a limit. For the comparison with Mandell's cochains see Remark~\ref{rem:vi4-ab-divided-powers}. Hence the ordinary cosimplicial ring, and so its derived spectrum by \cite[Corollaire~2.2.3]{Toen2006}, determines the weak homotopy type in the same nilpotent range. To\"en's Theorem~\ref{thm:vi4-sch-toen} gives a retraction on mapping spaces in the simply connected case.

Both constructions can give extra maps even then. For \(S^2\to S^3\) the only homotopy class is constant. In the opposite category of \(E_\infty\)-algebras one gets \(\widehat\Z\) by Remark~\ref{rem:vi4-ab-divided-powers}. For ordinary cosimplicial rings one gets the same group by adjunction and part~\textup{(b)} of To\"en's theorem. Indeed \(F_{S^3}(\Z)\) is simply connected with second homotopy group \(\prod_p\Z_p\). With binomial operations Horel's adjunction leaves only the constant class. For the criterion \(x^p\equiv x\bmod pR\) for every prime in a torsion-free ring, see the \hyperlink{via-pair-binomial}{discussion of binomial rings} in Section~\ref{sec:vi4-sch-binomial}.
\end{remark}

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-lin-answers}

The scans without a dagger belong to cote~134-8 \cite{GrothCote134-8}; the last two rows, marked with a dagger, belong to cote~134-6 \cite{GrothCote134-6}.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
37--38 & Do homology and cohomology, the six operations, and Steenrod's operations make sense for the linearized objects with their diagonal? Can one recognize proper and smooth functors from them? & Homology, cohomology and products for constant coefficients, with algebraic Steenrod operations over \(\F_p\). See Theorem~\ref{thm:vi4-lin-additive-diagonal} and the text after Theorem~\ref{thm:vi4-lin-diagonal}. For \(k\ne0\) with connected spectrum the given linearized functor with its strict diagonal recovers the functor by Theorem~\ref{thm:vi4-ab-coalgebra-recovery}. The six operations for morphisms that do not come from functors have not been worked out. \\ \addlinespace[0.35em]
43--49 & Is \(\PSh_k(A)[W_k^{-1}]\to D_{\ge0}(k)\) an equivalence for every weak test category \(A\) and every commutative ring~\(k\)? & Yes: Theorem~\ref{thm:vi4-lin-test}. It is also an equivalence of \(\infty\)-categories (Corollary~\ref{cor:vi4-lin-coherent-ab4}). \\ \addlinespace[0.35em]
47--49 & Do the assumptions (a) to~(d) on scan~48 imply that \(\mathcal{M}[W^{-1}]\to D_{\ge0}(k)\) is an equivalence? & No. Over every field there is a counterexample, in which the unit has the right homology but other constant objects do not (Theorem~\ref{thm:vi4-lin-counterexample}). The answer is yes if direct sums in \(\mathcal{M}\) are exact, or if the functors \(\kappa(V)\otimes-\) are exact for free modules~\(V\) (Corollary~\ref{cor:vi4-lin-literal}). If all constant objects have the right homology \eqref{eq:vi4-lin-scalar-normalization}, it is yes under many other conditions, for instance if \(\mathcal{M}\) is locally presentable (Theorem~\ref{thm:vi4-lin-positive}, Corollary~\ref{cor:vi4-lin-chains}). Under this normalization all maps into an object with bounded homology are recovered, and every bounded connective complex occurs (Theorem~\ref{thm:vi4-lin-bounded-all-rings}). With the assumptions on scan~55 it is true (Corollary~\ref{cor:vi4-lin-second-list}). \\ \addlinespace[0.35em]
48 & Does the test hypothesis~(d) hold for the presheaves of modules on every weak test category? & Not for the pointwise tensor product and \(\Delta_{\mathrm{inj}}\): Remark~\ref{rem:vi4-lin-no-interval}. The theorem holds there nevertheless. \\ \addlinespace[0.35em]
49 (Cor.), 53 (Lemma~3) & Does the right adjoint \(\lambda^*\) of an exact functor \(\lambda_!\) that computes the homology induce the inverse equivalence, if there is an interval? & Include the degree-zero normalization of scan~55. Its omission in the separate list in Lemma~3 matters even over a field (Example~\ref{prop:vi4-lin-normalization-necessary}). With it, for presheaves on an ordinary small category with pointwise tensor product the answer is yes over every ring and for every projective integrator (Theorem~\ref{cor:vi4-lin-raw-ordinary-presheaves}). For an exact adjoint pair in the general setting the answer is yes if \(k\) is a field or \(\Z\), and for many other rings (Theorem~\ref{thm:vi4-lin-raw-disk-bound}), but not for every ring: over a ring with \(\aleph_\omega\) elements it can depend on the choice of \(\lambda_!\) (Theorem~\ref{thm:vi4-lin-choice}). \\ \addlinespace[0.35em]
50 & Is \(\lambda_!\lambda^*(C)\to C\) surjective? & Yes in each degree for the exact adjunction with scalar normalization and a \(k\)-linear functorial embedding in acyclic objects (Proposition~\ref{prop:vi4-lin-raw-counit-surjective}). \\ \addlinespace[0.35em]
50 (margin) & Is \(J\otimes P\) projective if \(P\) is projective? & For \(\Delta\) yes, if the values of \(J\) are free; for \(\Delta\times\Delta\) not always: Proposition~\ref{prop:vi4-lin-raw-adjunction-flat}(b). \\ \addlinespace[0.35em]
50--59 & For a weak test category and an integrator, is \(\lambda_!\lambda^*(C)\to C\) a quasi-isomorphism for all complexes~\(C\)? & Yes, for every weak test category, every ring and every projective integrator: Theorem~\ref{cor:vi4-lin-raw-test}. \\ \addlinespace[0.35em]
51 & If \(\xi\to\eta\) is a weak equivalence, is \(F\otimes\xi\to F\otimes\eta\) one? & For projective \(\xi,\eta\), yes on totally aspheric categories, including strict test categories. For \(\Delta_{\mathrm{inj}}\) the answer is no. For arbitrary inputs see Proposition~\ref{prop:vi4-lin-tensor} on derived tensor and the torsion example following it. \\ \addlinespace[0.35em]
53 (margin) & Are \(\overline{\lambda_!}\) and \(\overline{\lambda^*}\) adjoint as soon as \(\overline{\lambda^*}\) exists? & Yes; this is a general fact (Section~\ref{sec:vi4-lin-raw-boundaries}). \\ \addlinespace[0.35em]
53--56 & When do \(\lambda_!\) and \(\lambda^*\) induce inverse equivalences? & For the exact adjunction, Lemmas~1 and~2 on scan~54 and the tests on scan~53 give Lemma~\ref{lem:vi4-lin-raw-realization} and Theorem~\ref{thm:vi4-lin-raw-criterion}. For the partly legible list on scan~56 see Proposition~\ref{prop:vi4-lin-raw-counit-surjective} and the discussion following it. \\ \addlinespace[0.35em]
58 & Are the conditions (i) to~(iii) for a ``local Ab-test category'' equivalent? If \(J\) is flat and \(J\otimes P\) is acyclic for projective \(P\), is \(J\otimes X\) acyclic for all~\(X\)? & For the first question use the reduced interval in (ii), with every tensor factor. Proposition~\ref{prop:vi4-lin-raw-lemma3-local-ab} proves equivalence over a field under its exactness and normalization hypotheses. The flatness assertion holds in general by Proposition~\ref{prop:vi4-lin-raw-adjunction-flat}(a). \\ \addlinespace[0.35em]
59, 84, 86 & Is there a morphism from the interval \(J\) to the image under \(\lambda^*\) of the interval of complexes? & The pushout class of Proposition~\ref{prop:vi4-lin-raw-interval-map} must vanish. It does over fields and for the indicated set intervals with a projective integrator. It can survive over \(\Z\). \\ \addlinespace[0.35em]
81 & If \(J\) has a multiplication and \(\varepsilon\) is universally a weak equivalence, does the same follow for every interval \(J'\) with a morphism \(J'\to J\)? & No. It is true for a morphism \(J\to J'\) if \(J'\) has a multiplication: Proposition~\ref{prop:vi4-lin-interval-transfer-failure}. \\ \addlinespace[0.35em]
121--124\(^\dagger\) & Does the linearization with its diagonal determine the simply connected homotopy types? Is it true that it does not contain the fundamental group? & Yes for \(k=\Z\) and homotopy types of finite type, but the derived category has more morphisms than there are maps: Theorem~\ref{thm:vi4-lin-additive-diagonal}. In general it loses the fundamental group, as for the acyclic presentation complex. For one-vertex Kan models the cobar test keeps the fundamental group by Theorem~\ref{thm:vi4-lin-diagonal}. \\ \addlinespace[0.35em]
121--125\(^\dagger\) & What does the linearization lose of the homotopy type, and which structure restores it? & It keeps the chain complex in \(D(k)\), hence over \(\Z\) only the homology. The derived category \(D_{\mathrm{lc}}(X)\) with its tensor product and stalk functor does not distinguish \(S^3\cup_{\eta_3\eta_4}e^6\) from \(S^3\vee S^6\) (Theorem~\ref{thm:vi4-linear-counterexample}). Integral chains with diagonal recover \(H\Z\)-local spaces in the restricted localization of Theorem~\ref{thm:vi4-lin-diagonal}(b), or, using the cobar test on one-vertex Kan models and free terms throughout, connected types with universal covers of finite type by~(d), and, for connected nilpotent spaces of finite type, the integral \(E_\infty\)-cochains and cosimplicial binomial rings do so by Theorem~\ref{thm:vi4-lin-integral-models}. For affine stacks see the simply connected case of finite type in Theorem~\ref{thm:vi4-sch-toen} and the comparison in Remark~\ref{rem:vi4-lin-comparison-hierarchy}. \\
\end{longtable}
}

\subsection*{What remains open}

Assume the scalar and interval hypotheses and the scalar normalization \eqref{eq:vi4-lin-scalar-normalization}. We do not know whether \(\mathcal{M}[W^{-1}]\to D_{\ge0}(k)\) is then always an equivalence. It can only fail for morphisms between two objects with infinitely many homology modules, at least if \(k\) has finite global dimension (Theorem~\ref{thm:vi4-lin-bounded-all-rings} and Corollary~\ref{cor:vi4-lin-finite-projective-sources}). By Proposition~\ref{prop:vi4-lin-intrinsic-coproducts} the question is whether in \(\mathcal{M}[W^{-1}]\) every sequence of objects has a direct sum, or a product.

A category for which it fails must have many properties at the same time. Its homology does not commute with countable direct sums, and the derived functors of the direct sums of sequences are different from zero in infinitely many degrees. The functor \(\kappa(k^{(\mathbb N)})\otimes-\) is not exact. There are not enough injective objects, some countable product of acyclic objects is not acyclic, and the morphism \(J\to J\otimes J\) does not split. The category is not locally presentable, and \(J\otimes-\) commutes with the colimits of chains of no limit length. The homology is not computed by an exact functor to complexes that has a right adjoint. The category of Theorem~\ref{thm:vi4-lin-main} has some of these properties. But its tensor product commutes with all colimits, and so the answer is yes for it.

\par\Needspace{7\baselineskip}For \(A\) small with the \(k\)-homology of a point we used that every presheaf of \(k\)-modules embeds in an acyclic one. For \(k\ne0\) this fails in Example~\ref{ex:vi4-lin-pseudo}, yet \eqref{eq:vi4-lin-question-presheaves} is an equivalence. We do not know whether it is one for every pseudo-test category, where \(Y\mapsto A/Y\) models homotopy types by presheaves of sets with no condition on the inverse equivalence.

%% file: 13_finite_models.tex
\chapter{Finite models and boundary operations}\label{ch:vi4-finite-models}

\section{The question}\label{sec:vi4-fin-question}

Grothendieck ends Part~II of \emph{Pursuing Stacks} with a review of the questions that he has left aside (cote~134-5, scans~125--133 \cite{GrothCote134-5}). The last of them are about finiteness and about computation. A simplicial set of finite presentation has finitely many non-degenerate simplices, and these simplicial sets have exactly the homotopy types of the finite CW complexes. For which other test categories is this true? The homology of a simplicial set is computed by means of faces and signs. Which categories have such ``boundary operations''? Do they single out the simplices, the cubes and the hemispheres, the three examples that he calls the trinity?

One more question belongs here, although it is not his. The category \(\Delta\) is infinite. Can a test category be finite, or be given by finitely many generators and relations? For monoids Carcac\'ia-Campos asks this \cite[Remark~5.16]{CarcaciaCampos2026}.

We call a homotopy type \emph{finite} if it is the type of a finite CW complex. Then it is also the type of a space with a finite triangulation, and this is how he puts it.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Presheaves of finite presentation} (Sections~\ref{sec:vi4-fin-fp-models} and~\ref{sec:vi4-fin-ez}). They need not have finite homotopy types, not even for a strict test category; this is an example of Grothendieck. In his example the reason is a symmetry. For the Eilenberg--Zilber categories of Berger and Moerdijk, among them the simplices, the cubes, and Joyal's category \(\Theta\), this is the only possible reason. Let every object of such a category have finitely many subobjects and finitely many automorphisms. Then all presheaves of finite presentation have finite homotopy types if and only if the quotient of every representable presheaf by every group of automorphisms is aspheric (Theorem~\ref{thm:vi4-fin-ez-finite-cw}). So the answer is yes if there are no automorphisms, and for the cubes with permutations and diagonals. It is no for the non-empty finite sets, and for the cubes with permutations but without diagonals.
\item \emph{All finite types} (Section~\ref{sec:vi4-fin-all-types}). Take a finite product of the three categories of his trinity. If at least one factor is not the category of hemispheres, the presheaves of finite presentation have exactly the finite homotopy types. On the \(n\)-fold product of the category of hemispheres one obtains all types of dimension at most~\(n\), but not the torus of dimension \(n+1\) (Theorem~\ref{thm:vi4-fin-products}).
\item \emph{Finite test categories} (Sections~\ref{sec:vi4-fin-no-finite-test} and~\ref{sec:vi4-fin-fp-monoid}). No finite category is a weak test category (Corollary~\ref{cor:vi4-fin-no-finite-test}). But there is a monoid that is a strict test category and has a presentation with four generators and finitely many relations (Theorem~\ref{thm:vi4-fin-fp-test-monoid}).
\item \emph{Boundaries} (Section~\ref{sec:vi4-fin-boundary}). Even for a point the proposed cubical formula needs normalization. Dividing by degeneracies works for Eilenberg--Zilber categories with trivial automorphisms and homology spheres as boundaries (Theorem~\ref{thm:vi4-fin-cellular-boundary}). With finite automorphism groups one keeps the orientation modules and obtains rational homology (Proposition~\ref{prop:vi4-fin-orientations}). Cubes with one connection give a strict test category with boundary operations outside all finite products of the trinity.
\item \emph{Shapes without degeneracies} (Section~\ref{sec:vi4-fin-residual}). The hemispheres, the cubes, and the cubes with permutations, each without degeneracies, form categories with the homotopy types of a wedge of spheres \(S^1\vee S^2\vee\cdots\), of \(\Omega S^2\), and of \(\Omega^\infty\Sigma^\infty S^1\) (Proposition~\ref{prop:vi4-fin-without-degeneracies}). So they are not weak test categories.
\end{enumerate}

\section{Strictly generating subcategories}\label{sec:vi4-fin-strict-gen}

Before he comes to finiteness, Grothendieck supplies a proposition on generators that he misses in SGA~4 (scans~125--126). Let \(M\) be a category. A family of arrows \(u_i\colon X_i\to X\) is \emph{strictly epimorphic} if for every object \(Y\) the arrows \(X\to Y\) correspond, by composition with the \(u_i\), to the families of arrows \(f_i\colon X_i\to Y\) such that \(f_iv=f_jw\) whenever \(u_iv=u_jw\). This depends only on the sieve on \(X\) that the family generates. The family is \emph{universally} strictly epimorphic if for every arrow \(X'\to X\) the inverse image of this sieve is a strictly epimorphic sieve on~\(X'\).

He warns that a sieve which contains a strictly epimorphic sieve need not be strictly epimorphic. Here is an example.

\begin{example}\label{ex:vi4-fin-sieve-enlargement}
Let \(M\) be the category with the objects \(R,A,B,X,Y\) that is generated by the arrows
\[
  d_0,d_1\colon R\to A,\qquad u\colon A\to X,\qquad v\colon B\to X,\qquad f\colon X\to Y,\qquad g\colon B\to Y
\]
with the one relation \(ud_0=ud_1\). The arrow \(u\) is the coequalizer of \(d_0\) and~\(d_1\), so the sieve generated by \(u\) is strictly epimorphic. The sieve generated by \(u\) and~\(v\) is not. No object has arrows both to \(A\) and to~\(B\), so \((fu,g)\) is a compatible family, but it does not come from an arrow \(X\to Y\).
\end{example}

\sourcecredit{For another example, in \(\Cat\), see \cite[1.2]{BoergerTholen1991}.}

\begin{proposition}\label{prop:vi4-fin-strict-gen}
Let \(A\) be a small full subcategory of a category \(M\), and for an object \(X\) of \(M\) let \(F_X\) be the family of all arrows \(a\to X\) with \(a\in A\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item A sieve that contains a universally strictly epimorphic sieve is universally strictly epimorphic.
\item The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every \(X\) the family \(F_X\) is strictly epimorphic.
\item For every \(X\) the family \(F_X\) is universally strictly epimorphic.
\item Every \(X\) is the direct limit of the functor \(A/X\to A\to M\).
\item The functor \(M\to\PSh(A)\) that maps \(X\) to the presheaf \(a\mapsto\Hom(a,X)\) is fully faithful.
\end{enumerate}
\item If these conditions hold for \(A\), they hold for every small full subcategory of \(M\) that contains~\(A\).
\end{enumerate}
\end{proposition}

\sourcecredit{Scans~125--126 \cite{GrothCote134-5}. The equivalence of (i), (iii) and~(iv) is in \cite[Expos\'e~I, Proposition~7.2]{SGA4}; he leaves the proof that (i) implies~(ii) to the reader. Today one calls such a subcategory \emph{dense}. See \cite[3.1]{GabrielUlmer1971}, \cite[5.1, 5.13]{Kelly1982} and \cite[Proposition~1.4]{BoergerTholen1991}.}

\begin{proof}
We use the following remark. \emph{Let \(S\subset S'\) be sieves on \(X\). Suppose that \(S\) is strictly epimorphic, and that for every \(t\colon T\to X\) in \(S'\) two arrows with source \(T\) are equal if they agree on the sieve \(t^*S\). Then \(S'\) is strictly epimorphic.} Indeed, let \(\alpha\) be a compatible family of arrows to \(Y\), indexed by the elements of~\(S'\). There is exactly one \(f\colon X\to Y\) with \(fs=\alpha(s)\) for \(s\in S\). For \(t\in S'\) and \(r\in t^*S\) we have \(\alpha(t)r=\alpha(tr)=ftr\), so \(\alpha(t)=ft\).

(a) Apply the remark to the inverse images of the two sieves.

(b) (i)\(\Rightarrow\)(ii): Let \(X'\to X\) be an arrow. The inverse image \(S'\) of the sieve generated by \(F_X\) contains the sieve \(S\) generated by \(F_{X'}\). For \(t\colon T\to X'\) in \(S'\) the sieve \(t^*S\) contains \(F_T\). So the remark applies.

(i)\(\Leftrightarrow\)(iv): A morphism from \(\Hom(-,X)\) to \(\Hom(-,Y)\) in \(\PSh(A)\) is a family of arrows \(f_x\colon a\to Y\), for the \(x\colon a\to X\) in \(F_X\), with \(f_xv=f_{x'}w\) for all arrows \(v\) and \(w\) with source in \(A\) and \(xv=x'w\). If for every object \(T\) two arrows with source \(T\) are equal as soon as they agree on \(F_T\), then this equation follows for arbitrary sources, and (i) and~(iv) say the same. Each of the two conditions implies this property of the \(F_T\).

(iii)\(\Leftrightarrow\)(iv): Such a morphism is also the same as a cone from the functor \(A/X\to M\) to~\(Y\).

(c) This is his argument: by~(a), condition~(ii) is inherited by larger subcategories.
\end{proof}

\section{Presheaves of finite presentation}\label{sec:vi4-fin-fp-models}

A presheaf \(X\) on a small category \(A\) is \emph{of finite presentation} if the functor \(\Hom(X,-)\) commutes with filtered colimits. These presheaves form a full subcategory \(\PSh(A)_{\mathrm{fp}}\) of~\(\PSh(A)\).

\begin{proposition}\label{prop:vi4-fin-fp-characterization}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The presheaves of finite presentation are the finite colimits of representable presheaves.
\item Let \(\mathcal E\) be a category with finite colimits. Restriction to \(A\) is an equivalence from the category of the functors \(\PSh(A)_{\mathrm{fp}}\to\mathcal E\) that commute with finite colimits to the category of all functors \(A\to\mathcal E\).
\end{enumerate}
\end{proposition}

\sourcecredit{Scan~127 \cite{GrothCote134-5}. See \cite[Satz~7.6]{GabrielUlmer1971} and \cite[5.35]{Kelly1982}.}

\begin{proof}
(a) Representable presheaves are of finite presentation, and finite colimits of presheaves of finite presentation are of finite presentation. Conversely, let \(X\) be of finite presentation. It is the filtered colimit of the presheaves \(X_J=\colim_{(a,x)\in J}h_a\), where \(J\) runs through the finite subgraphs of the category \(A/X\). So the identity of \(X\) factors through one of the \(X_J\), as \(X\xrightarrow{s}X_J\xrightarrow{r}X\). Then \(r\) is the coequalizer of \(sr\) and the identity of~\(X_J\). To see the equations explicitly, choose the finitely many generators
of \(X_J\) given by its vertices. For each of them choose a representative
of its image by \(sr\) in the sum of the representables. Add the equation
of these two elements to the relations given by the edges. The generators
are jointly epimorphic, so these equations suffice.
So \(X\) is a quotient of a finite sum of representable presheaves by finitely many equations, that is, a finite colimit of representable presheaves.

(b) Let \(u\colon A\to\mathcal E\) be a functor. For \(X=\colim_ih_{a_i}\), a finite colimit, \(\colim_iu(a_i)\) represents the functor \(E\mapsto\Hom(X,\Hom_{\mathcal E}(u(-),E))\). So it depends only on~\(X\), and this gives the inverse functor. Indeed, taking the indicated
hom sets turns a finite colimit in \(X\) into a limit. Thus the
representing objects preserve finite colimits, and on \(h_a\) we
recover \(u(a)\) by Yoneda. Conversely the value of a functor preserving
finite colimits is forced on each presentation, as is the extension
of each natural transformation.
\end{proof}

\subsection*{Quotients by groups}

The \(n\)-simplices of the nerve of the category \(A/X\) of the elements of \(X\) are
\begin{equation}\label{eq:vi4-fin-nerve}
  N(A/X)_n=\coprod_{a_0\to\cdots\to a_n}X(a_n).
\end{equation}
So the functor \(X\mapsto N(A/X)\) commutes with all colimits. In particular, if a group \(G\) acts on \(X\), then
\begin{equation}\label{eq:vi4-fin-quotients}
  N(A/(X/G))=N(A/X)/G,\qquad N(A/X^G)=N(A/X)^G,
\end{equation}
where \(X^G\) is the presheaf \(a\mapsto X(a)^G\) of the fixed elements.

\begin{proposition}\label{prop:vi4-fin-eg-counterexample}
Let \(a\) be an object of a small category \(A\), and \(G\ne1\) a finite group of automorphisms of \(a\) such that \(gu\ne u\) for every arrow \(u\) with target \(a\) and every \(g\ne1\) in~\(G\). Then \(h_a/G\) is a presheaf of finite presentation with the homotopy type of the classifying space \(BG\). This is not a finite homotopy type.
\end{proposition}

\begin{proof}
The presheaf \(h_a/G\) is the colimit of a diagram with the single object \(h_a\) and the arrows \(g\in G\). By hypothesis \(G\) acts freely on \(N(A/h_a)\), which is contractible because \(A/a\) has a final object. So the quotient is a classifying space of~\(G\). If it had the type of a finite complex, so would its covering \(BC\) for a cyclic subgroup \(C\) of prime order~\(p\). But \(H_n(BC,\F_p)\ne0\) for all~\(n\).
\end{proof}

This is the idea of Grothendieck's example on scan~128. He takes a contractible space \(E_G\) with a free action of~\(G\), and for \(A\) a small full subcategory of the category of spaces that consists of contractible spaces, is stable under finite products, and contains \(E_G\) and the unit interval. Such a category is a strict test category (Corollary~\ref{cor:vi4-strict-criterion}). He remarks that one can also work in \(\Cat\). There \(E_G\) is the category with the elements of \(G\) as objects and with exactly one arrow between any two of them, and the products \([1]^m\times E_G^n\) are sufficient. There is an even simpler example among the test categories that he had found before (cote~134-3, scan~50): the category of the non-empty finite sets, with \(a=\{0,1\}\) and \(G=\Aut(a)\). The presheaf \(h_a/G\) has the homotopy type of the infinite real projective space.

\subsection*{His two conditions}

For simplicial sets he recalls the proof by induction on the number of simplices. He assumes here that simplices in \(\Delta^\wedge\) are closed under quotients. On scan~128 he makes this into a condition on~\(A\), together with a second one:
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item every quotient of a representable presheaf is representable;
\item every object has only finitely many sieves.
\end{enumerate}

\begin{correction}\label{corr:vi4-fin-simplex-quotients}
The induction on scan~127 needs the image of a map from one simplex to another to be a simplex. One cannot allow arbitrary quotients. If one identifies the two ends of the simplicial set \(\Delta^1\), one obtains a circle, which is not a simplex. So \(\Delta\) does not satisfy~(F1).
\end{correction}

The proof that he has in mind is correct for all categories with the two properties. But they are not test categories.

\begin{proposition}\label{prop:vi4-fin-two-conditions}
Let \(A\) be a small category with the properties \textup{(F1)} and~\textup{(F2)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a presheaf \(X\) on \(A\) is a quotient of a finite sum of representable presheaves, then \(|A/X|\) is a finite homotopy type.
\item If \(A\) is not empty, it is not a local test category. In particular it is not a test category.
\end{enumerate}
\end{proposition}

The ordered set \(J\) of Proposition~\ref{prop:vi4-finite-subsets} is a weak test category with both properties. For it~(a) can be seen directly.

\begin{proof}
(a) Let \(d(a)\) be the number of the sieves on~\(a\). If \(h_b\) is a quotient of \(h_a\), then \(d(b)\le d(a)\), since different sieves on \(b\) have different inverse images. If \(h_c\) is isomorphic to a proper subpresheaf of \(h_a\), then \(d(c)<d(a)\). Let \(X\) be the union of the images \(X_1,\dots,X_m\) of \(h_{a_1},\dots,h_{a_m}\). We use induction on the maximum \(d\) of the \(d(a_i)\) and, for fixed \(d\), on the number of \(i\) with \(d(a_i)=d\). Let \(d(a_m)=d\), and let \(X'\) be the union of the other~\(X_i\). By~(F1) \(X_m\) is isomorphic to a presheaf \(h_b\) with \(d(b)\le d\). If \(X_m\subset X'\), then \(X=X'\). Otherwise \(V=X'\cap X_m\) corresponds to a proper sieve on~\(b\). By~(F2) it is a finite union of sieves generated by one arrow, and by~(F1) these are isomorphic to presheaves \(h_c\), with \(d(c)<d\). So \(|A/X'|\) and \(|A/V|\) are finite homotopy types by induction. The space \(|A/X|\) is obtained from \(|A/X'|\) by attaching a cone over \(|A/V|\) (Proposition~\ref{prop:vi4-elements}(a)).

(b) \emph{Step 1. A proper sieve \(U\) on \(a\) has at most one element over each object.} Let \(Q\) be the quotient of \(h_a\) in which any two elements of \(U\) over the same object are identified. By~(F1) \(Q\) is representable, so the projection \(p\colon h_a\to Q\) has a section~\(s\). Now \(p(sp(1_a))=p(1_a)\), and \(1_a\) is the only element with this image, because it does not belong to~\(U\). So \(sp\) is the identity, and \(p\) is injective.

\emph{Step 2.} Suppose that \(A\) is a local test category, let \(a\) be an object, and \(B=A/a\). This is a weak test category with a final object~\(1\). Since \(\PSh(B)\) is the category of the presheaves on \(A\) over \(h_a\), the category \(B\) has the properties (F1) and~(F2) too. Let \(N\) be the number of the sieves on~\(1\). Let \(P\) be the full subcategory of the objects \(y\) of \(B\) for which \(h_y\to h_1\) is a monomorphism. There is at most one arrow from any object to an object of~\(P\), and \(P\) has at most \(N\) isomorphism classes, one for each of certain sieves on~\(1\).

For an object \(y\) the image of \(h_y\to h_1\) is by~(F1) a presheaf \(h_{y'}\) with \(y'\in P\). The projection \(\rho_y\colon y\to y'\) has a section \(\iota_y\colon y'\to y\). For \(y\in P\) let \(y'=y\) and \(\iota_y=1\). An arrow \(f\colon y_1\to y_2\) induces an arrow \(f'\colon y_1'\to y_2'\), and we claim that
\[
  f\iota_{y_1}=\iota_{y_2}f'.
\]
This is clear if \(y_2\in P\). If \(y_2\notin P\), no arrow \(y_1'\to y_2\) is a split epimorphism, since otherwise \(h_{y_2}\) would be a subpresheaf of \(h_{y_1'}\subset h_1\). The arrows to \(y_2\) that are not split epimorphisms form a proper sieve, so there is at most one arrow \(y_1'\to y_2\) by Step~1.

Now let \(F\) be a presheaf on~\(B\). By the claim \((y,v)\mapsto(y',\iota_y^*v)\) is a functor from \(B/F\) to \(P/F\), and the arrows \(\iota_y\) form a natural transformation from it to the identity of~\(B/F\). On \(P/F\) it is the identity. So \(|B/F|\simeq|P/F|\). If we choose one object in every isomorphism class of~\(P\), an arrow of \(P/F\) that is not an identity leads to a strictly larger element of an ordered set with at most \(N\) elements. Therefore the nerve has dimension at most \(N-1\), and \(|B/F|\) is never a sphere of dimension~\(N\). But all homotopy types occur for a weak test category.
\end{proof}

\section{Eilenberg--Zilber categories}\label{sec:vi4-fin-ez}

What one really uses for simplicial sets is the lemma of Eilenberg and Zilber: every simplex is in exactly one way a degeneracy of a non-degenerate simplex. Berger and Moerdijk have found a general setting for it that allows symmetries.

\begin{definition}\label{def:vi4-fin-ez}
An \emph{Eilenberg--Zilber category} is a small category \(A\) with a function \(\dim\colon\Ob(A)\to\mathbb N\) that has the following properties.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item Isomorphic objects have the same dimension, and \(\dim b<\dim a\) if there is a monomorphism \(b\to a\) that is not an isomorphism.
\item Every arrow is the composite of a split epimorphism followed by a monomorphism.
\item Two split epimorphisms with the same source have a pushout that is preserved by all functors.
\end{enumerate}
\end{definition}

\sourcecredit{\cite[Section~6]{BergerMoerdijk2011}. The case without automorphisms is that of the regular skeletal categories of \cite[Section~8.2]{Cisinski2006}.}

An element \(x\) of a presheaf \(X\) over \(a\) is \emph{degenerate} if \(x=p^*y\) for a split epimorphism \(p\colon a\to b\) that is not an isomorphism. In an Eilenberg--Zilber category every element \(x\) is of the form \(p^*y\) with a split epimorphism \(p\) and a non-degenerate element~\(y\), and the pair \((p,y)\) is unique up to a unique isomorphism. This is what (E3) is for \cite[Section~6]{BergerMoerdijk2011}. The non-degenerate elements of \(h_a\) are the monomorphisms with target~\(a\). Let \(\partial h_a\subset h_a\) be the presheaf of the arrows that are not split epimorphisms. For a non-degenerate element \(x\) over \(a\) let \(H_x\subset\Aut(a)\) be the group of the \(g\) with \(g^*x=x\). Let \(\sk_nX\) be the subpresheaf that is generated by the elements over objects of dimension at most~\(n\).

We recall how one can check (E3) in the examples without symmetries
\cite[Sections~3--5]{Campion2023}. Work on a skeleton with (E1) and (E2).
Suppose the sections determine each split epimorphism among those with
the same source and target. Every element has a non-degenerate expression
by descent on dimension, since a section of a proper split epimorphism
is a proper monomorphism. If \(p^*x=q^*y\) are two such expressions, then
\(x=(qs)^*y\) for each section \(s\) of \(p\). Hence \(qs\) is monic
by (E2). Interchanging \(p,q\) shows that the targets have equal dimension.
Thus \(qs\) is an identity. The sections coincide, so \(p=q\) and \(x=y\).

Form the pushout \(P=h_b\amalg_{h_a}h_c\) in presheaves for two split
epimorphisms \(p\colon a\to b\), \(q\colon a\to c\). Write the two
universal elements as \(u^*z\) and \(v^*z'\) with \(u,v\) split epic
and \(z,z'\) non-degenerate. Equality over \(a\) gives \(z=z'\), say
over \(d\), and \(up=vq\). Thus \(u,v\) induce \(P\to h_d\), inverse
to \(z\colon h_d\to P\). Indeed one composite fixes both generators
and the other fixes the split epimorphism \(up\). Mapping
this pushout into the presheaf \(a'\mapsto\operatorname{Hom}(F(a'),w)\)
gives the pushout property after any functor \(F\), as required.

\begin{lemma}\label{lem:vi4-fin-skeleta}
Let \(X\) be a presheaf on an Eilenberg--Zilber category \(A\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\sk_nX\) is obtained from \(\sk_{n-1}X\) by attaching the presheaves \(h_a/H_x\) along \(\partial h_a/H_x\), where \((a,x)\) runs through representatives of the isomorphism classes of the non-degenerate elements with \(\dim a=n\).
\item Suppose that \(m^*x\) is non-degenerate for every non-degenerate element \(x\) of \(X\) and every monomorphism~\(m\). Then the full subcategory of \(A/X\) that consists of the non-degenerate elements has the same homotopy type as \(A/X\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An arrow \(u\colon c\to a\) that is not a split epimorphism factors as \(mq\), where \(m\) is a monomorphism and not an isomorphism. So \(u^*x\in\sk_{n-1}X\) if \(\dim a=n\). An element of \(\sk_nX\) that does not belong to \(\sk_{n-1}X\) is of the form \(p^*x\) for exactly one of the representatives \((a,x)\) and a split epimorphism \(p\) that is unique up to an element of~\(H_x\). So the elements of \(h_a/H_x\) outside of \(\partial h_a/H_x\) correspond to the new elements.

(b) Let \(x=p^*y\) as above, and let \(f\) be an arrow in \(A/X\) from \((a,x)\) to a non-degenerate element~\((c,z)\). Write \(f=mq\) with a split epimorphism \(q\) and a monomorphism~\(m\). As \(m^*z\) is non-degenerate and \(q^*(m^*z)=x=p^*y\), the arrow \(f\) factors through \(p\colon(a,x)\to(b,y)\), and in only one way since \(p\) is an epimorphism. So \((a,x)\mapsto(b,y)\) is left adjoint to the inclusion.
\end{proof}

We assume from now on that every object \(a\) has only finitely many
subobjects, that is, monomorphisms with target \(a\) up to isomorphism,
and that \(\Aut(a)\) is finite. A quotient of a finite sum of
representables has only finitely many non-degenerate elements up to
isomorphism, since a lift of such an element must be non-degenerate.
The same finiteness passes to subpresheaves. Indeed, if \(p^*y\) lies in
a subpresheaf and \(p\) is split epic, a section recovers \(y\) there.

Conversely, finitely many non-degenerate elements up to isomorphism
suffice for finite presentation. In Lemma~\ref{lem:vi4-fin-skeleta}(a)
the quotients \(h_a/H_x\) are finite colimits of representables. The
boundary quotients have only finitely many non-degenerate elements up
to isomorphism, of dimension strictly less than \(\dim a\). Thus induction
starting with the empty presheaf proves the assertion.

\begin{theorem}\label{thm:vi4-fin-ez-finite-cw}
Let \(A\) be an Eilenberg--Zilber category in which every object has only finitely many subobjects and finitely many automorphisms. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every presheaf \(X\) of finite presentation \(|A/X|\) is a finite homotopy type.
\item For every presheaf \(X\) of finite presentation the groups \(H_n(|A/X|,\Z)\) vanish for all large~\(n\).
\item For every object \(a\), every prime number \(p\) and every \(p\)-subgroup \(P\) of \(\Aut(a)\) the space \(|A/h_a^P|\) has the homology of a point with coefficients in~\(\F_p\). Here \(h_a^P\) is the presheaf of the arrows \(u\) to \(a\) with \(gu=u\) for all \(g\in P\).
\item For every object \(a\) and every subgroup \(H\) of \(\Aut(a)\) the presheaf \(h_a/H\) is aspheric.
\end{enumerate}
They are satisfied if there are no automorphisms except the identities, and more generally if all presheaves \(h_a^P\) are representable.
\end{theorem}

\begin{proof}
(iv)\(\Rightarrow\)(i): We show by induction on \(n\) that \(|A/X|\) is a finite homotopy type if \(X\) has, up to isomorphism, finitely many non-degenerate elements, all of dimension at most~\(n\). In Lemma~\ref{lem:vi4-fin-skeleta}(a) the presheaves \(\sk_{n-1}X\) and \(\partial h_a/H_x\) have finitely many non-degenerate elements up to isomorphism, all of smaller dimension. As \(h_a/H_x\) is aspheric, \(|A/X|\) arises from a finite homotopy type by attaching cones over finitely many finite homotopy types.

(i)\(\Rightarrow\)(ii) is clear.

(ii)\(\Rightarrow\)(iii): We use induction on the order of~\(P\). For \(P=1\) there is nothing to prove. Otherwise let \(Q\) be a normal subgroup of index \(p\) in \(P\), \(C=P/Q\), and \(Y=N(A/h_a^Q)\). By induction \(Y\) has the homology of a point with coefficients in \(\F_p\), and by~\eqref{eq:vi4-fin-quotients} \(Y^C=N(A/h_a^P)\). The presheaf \(h_a^Q/C\) has finitely many non-degenerate elements up to isomorphism, so it is of finite presentation, and \(|Y/C|=|A/(h_a^Q/C)|\) has bounded homology by~(ii).

Put \(F=|Y^C|\). A simplex fixed by an element of \(C\) is fixed
pointwise in the realization. Since \(C\) has prime order, the cells
outside \(F\) occur in free orbits. Take a contractible free
\(C\)-CW complex \(E\) and put \(BC=E/C\). Use compactly generated
products, so that products of cells give a CW structure.
The natural map
\[
  \bigl(E\times_C |Y|\bigr)\amalg_{BC\times F} F
       \longrightarrow |Y|/C
\]
is a homotopy equivalence. Indeed it is the identity over \(F\). On
attaching a free orbit of \(q\)-cells the map on attaching pairs is
\[
  E\times (D^q,\partial D^q)\longrightarrow (D^q,\partial D^q).
\]
It is an equivalence on both spaces. Gluing gives the result in each
relative skeleton, and passage to the union gives a weak equivalence,
hence an equivalence of CW complexes. The pushout displayed above
is a homotopy pushout since \(BC\times F\) includes as a subcomplex.

The projection \(E\times_C |Y|\to BC\) induces an isomorphism in
homology over \(\F_p\). Indeed, only the row of fiber degree zero
survives in the Serre spectral sequence and its coefficients are constant.
By Mayer--Vietoris, \(|Y|/C\) therefore has the homology over \(\F_p\)
of the homotopy pushout of the two projections of \(BC\times F\),
the join \(BC*F\). We use the double mapping cylinder, giving \(BC\)
when \(F\) is empty. The integral bound in (ii) implies a bound over
\(\F_p\) by the universal coefficient theorem. On the other hand,
over a field the reduced homology of a join is given by
\[
  \tilde H_{n+1}(U*V)=\bigoplus_{i+j=n}\tilde H_i(U)\otimes\tilde H_j(V),
\]
where \(\tilde H_{-1}\) of the empty space has dimension~\(1\). This follows by applying Mayer--Vietoris
and the K\"unneth formula to the double mapping cylinder. For \(C\)
of order \(p\) the periodic resolution with maps \(g-1\) and
\(1+g+\cdots+g^{p-1}\), for a generator \(g\), has zero differentials
after tensoring with the trivial module \(\F_p\). Since \(H_j(BC,\F_p)\ne0\) for all~\(j\), the homology of \(Y/C\) could not be bounded if \(\tilde H_i(Y^C,\F_p)\) were different from \(0\) for some \(i\ge-1\).

(iii)\(\Rightarrow\)(iv): Let \(Y=N(A/h_a)\), a contractible simplicial set with an action of~\(H\). We have to show that \(Y/H\) is contractible.

\emph{Homology.} Let \(P\) be a Sylow \(p\)-subgroup of \(H\).
For a simplicial \(P\)-set \(Z\), form the complex of contravariant
functors on the orbit category of \(P\) given by
\[
 P/Q\longmapsto C_*(Z^Q,\F_p).
\]
Use normalized chains. An orbit of non-degenerate \(n\)-simplices of
type \(P/Q'\) contributes the linearized representable functor
\(\F_p[\Hom_P(-,P/Q')]\) in degree \(n\). Indeed the maps from \(P/Q\)
to the orbit correspond to its \(Q\)-fixed elements. Degeneracy
is detected in \(Z\), since a face recovers the element of which a
simplex is a degeneracy. Thus the terms are projective. A map inducing
a homology isomorphism on all fixed sets gives a chain homotopy
equivalence of these functor complexes. Its cone is exact and bounded
below with projective terms, so one can split the differentials onto
the cycles successively from the bottom.

Taking colimits over the opposite of the orbit category leaves one
generator per orbit, with the boundary of the corresponding simplex
in \(Z/P\). It preserves the chain homotopy equivalence. Applying this
to \(Y\to *\) and using (iii) for every \(Q\subseteq P\), we find
that \(Y/P\) has the homology of a point over \(\F_p\).
For the passage to \(H\) use the transfer on chains
\[
 C_*(Y/H,\F_p)\longrightarrow C_*(Y/P,\F_p),\qquad
 [s]_H\longmapsto\sum_{Pg\in P\backslash H}[gs]_P.
\]
Changing the lift permutes the cosets. The sum commutes with faces and
degeneracies and counts repetitions even for a simplex with stabilizer.
Projection back multiplies by \([H:P]\), a unit. Thus \(Y/H\) too has
the homology of a point over \(\F_p\). Over \(\Q\) use the same argument
with the trivial subgroup. The reduced integral homology is therefore
torsion, and the universal coefficient theorem in the next degree
excludes elements of order \(p\) for every prime \(p\).

\emph{Fundamental group.} Every element of \(H\) whose order is a power of a prime number has a fixed point in \(|Y|\), by~(iii) for the group that it generates. These elements generate~\(H\),
since each cyclic subgroup is the product of its primary parts. The quotient is the realization of a simplicial set, so
it has a universal cover. Let \(E\to|Y|/H\) be the universal covering. Since \(|Y|\) is simply connected, the projection \(|Y|\to|Y|/H\) lifts to a map \(f\colon|Y|\to E\). If \(g\in H\) has a fixed point~\(y\), then \(f\circ g\) and \(f\) are two lifts that agree in~\(y\), so they are equal. It follows that \(f\) is invariant under~\(H\) and gives a section of the covering. The cover is connected, so it is trivial, and \(|Y|/H\) is simply connected.
By the homology calculation, Hurewicz and Whitehead now give contractibility.

(iii) holds if all \(h_a^P\) are representable, since representable presheaves are aspheric.
\end{proof}

\sourcecredit{The argument with a cyclic group in
(ii)\(\Rightarrow\)(iii) belongs to Smith theory \cite{Smith1938}.
Compare May's use of Bredon cohomology for finite dimensional complexes
\cite[pp.~728--730]{May1987}. Here the nerve can have unbounded
dimension. We use a bound on the homology of the orbit space.
For the fixed point chains on the orbit category see Bredon
\cite[pp.~266--267]{Bredon1967Announcement}, \cite{Bredon1967}.
We take their colimit. The covering argument gives the conclusion of
Armstrong's orbit space theorem in the case of generation by elements
with fixed points. Compare his edge path proof for simplicial complexes
\cite[Theorem~3, p.~646]{Armstrong1965} and \cite{Armstrong1968}.
The four conditions here concern finite presentation on a category
with finitely many subobjects and automorphisms of each object.}

\begin{example}\label{ex:vi4-fin-symmetries}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The categories \(\Delta\), \(\square\), \(\bigcirc\), the category of cubes with connections, and Joyal's category \(\Theta\) are Eilenberg--Zilber categories with finitely many subobjects of every object and without automorphisms \cite[Section~6]{BergerMoerdijk2011}, \cite[Theorem~7.9]{Campion2023}, \cite[Proposition~3.14]{Berger2007}. These properties are inherited by finite products. So all presheaves of finite presentation on these categories have finite homotopy types.
\item Let \(\square_{\mathrm{cart}}\) be the category with finite products that is freely generated by an interval~\(I\). It is an Eilenberg--Zilber category \cite[Theorem~8.12(1)]{Campion2023}. The automorphisms of \(I^n\) are the permutations of the factors, and an arrow to \(I^n\) is fixed by a group \(P\) of permutations if and only if its components are constant on the orbits. So \(h_{I^n}^P\) is represented by a power of~\(I\), and the conditions are satisfied.
\item The category of the non-empty finite sets and the category that one obtains from \(\square_{\mathrm{cart}}\) by adding a reversal \(I\to I\) are Eilenberg--Zilber categories \cite[Theorem~8.12(3),(1)]{Campion2023}. Use the transposition of a two-element set in the first case
and reversal of the interval in the second. In the first case the
source is non-empty. In the second each component is a constant,
a variable or a reversed variable. Thus each involution has no fixed
arrows to its object, so the conditions fail (Proposition~\ref{prop:vi4-fin-eg-counterexample}). The conditions also fail for the cyclic category of Connes \cite[Section~6]{BergerMoerdijk2011}, where the group of automorphisms of \([n]\) is cyclic of order \(n+1\) and acts freely on the arrows to~\([n]\). Indeed, after
precomposition with any vertex, invariance would give a fixed vertex
of the target under a non-identity rotation.
\item Now add to \(\square\) only the permutations of coordinates,
as in the Bezem--Coquand--Huber cube category. This is an
Eilenberg--Zilber category
\cite[Theorem~7.9 and Corollary~7.10]{Campion2023}.
Awodey, Cavallo, Coquand, Riehl and Sattler identify the type of the
square modulo transposition in the test model structure as the suspension
of infinite real projective space
\cite[Section~1.7.2, p.~10, arXiv v3]{AwodeyEtAl2026}.
Here is how this follows from the proof above.

No input can be used twice. Thus the two components of a fixed arrow
to \([1]^2\) must be the same constant. The fixed presheaf is \(1+1\),
so its category of elements has the type of \(S^0\), since the cube
of dimension zero is terminal. Condition~(iii) fails. In this example
\(Y=N(A/h_{[1]^2})\) is contractible. Thus \(E\times_{S_2}|Y|\to BS_2\)
is a homotopy equivalence. The homotopy pushout itself gives
\[
   |A/(h_{[1]^2}/S_2)|\simeq BS_2*S^0\simeq\Sigma\mathbb{R}P^\infty.
\]
Allowing diagonals as in (b) replaces the two fixed vertices by the
whole diagonal interval. This accounts for the different answers.
\end{enumerate}
\end{example}

\section{Which categories give all finite types?}\label{sec:vi4-fin-all-types}

On scan~129 Grothendieck says that the homotopy types of the presheaves of finite presentation are exactly the finite ones. He expects this for \(\Delta\), for cubes, for hemispheres and for all finite products of these categories. By Example~\ref{ex:vi4-fin-symmetries}(a) all these presheaves have finite homotopy types. To obtain all finite types he proposes on scan~128 to use functors from \(\Delta\) to presheaves of finite presentation. For the sufficient condition, suppose such a functor has aspheric values and the two points of \([1]\) have disjoint images. Then its extension maps every simplicial set to a presheaf with the same homotopy type (Theorem~\ref{thm:vi4-co-perfect}(a)). The extension preserves finite
colimits and takes each representable to its prescribed value,
so preserves finite presentation. For a perfect test functor
the homotopy comparison also follows from the unit equivalence
and compatibility of the right adjoint with homotopy types.

\begin{theorem}\label{thm:vi4-fin-products}
Let \(n\ge1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A=A_1\times\cdots\times A_n\), where every factor is one of the categories \(\Delta\), \(\square\), \(\bigcirc\), \(\Theta\), or the category of cubes with connections. If at least one factor is different from \(\bigcirc\), the homotopy types of the presheaves of finite presentation on \(A\) are exactly the finite homotopy types.
\item Every CW complex of dimension at most \(n\) has the homotopy type of a presheaf on \(\bigcirc^n\). If the complex is finite, there is such a presheaf of finite presentation.
\item Let \(X\) be a presheaf on \(\bigcirc^n\). Every connected component of \(|{\bigcirc^n}/X|\) has Lusternik--Schnirelmann category at most~\(n\). In other words, a CW complex with this homotopy type is covered by \(n+1\) open sets, each of which can be deformed inside of the complex into a discrete set. So for every commutative ring \(k\) a product of \(n+1\) elements of positive degree in \(H^*(|{\bigcirc^n}/X|,k)\) is zero, and no presheaf on \(\bigcirc^n\) has the homotopy type of a torus of dimension \(n+1\).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let \(A_1\ne\bigcirc\). All factors have a final object. So for a presheaf \(X\) on \(A_1\) the presheaf \((a_1,\dots,a_n)\mapsto X(a_1)\) on \(A\) has the same homotopy type, and it is of finite presentation if \(X\) is. Therefore we may assume that \(A=A_1\). Let \(K\) be a finite simplicial complex. For \(\Delta\) we order the vertices and take the simplicial set that belongs to~\(K\). For \(\Theta\) we use the inclusion of \(\Delta\) in \(\Theta\), which has the properties that were just mentioned. Indeed, its values after Yoneda
are representable, and the two vertices of its \(1\)-simplex
stay distinct on restriction to every object of \(\Theta\),
as one sees by further restriction to any vertex.

For the two categories of cubes let \(V\) be the set of the vertices of~\(K\). The faces of the cube \([1]^V\) are the intervals \([\sigma,\tau]=\{\rho\mid\sigma\subset\rho\subset\tau\}\) in the set of all subsets of~\(V\). We use only non-empty simplices of \(K\). Let \(X\) be the subpresheaf of the representable presheaf \([1]^V\) that is generated by the faces \([\sigma,\tau]\) with \(\sigma\ne\varnothing\) and \(\tau\in K\). These faces are its non-degenerate elements. By Lemma~\ref{lem:vi4-fin-skeleta}(b) \(X\) has the homotopy type of the set of these intervals, ordered by inclusion. The map \([\sigma,\tau]\mapsto\tau\) to the ordered set of the simplices of \(K\) induces a homotopy equivalence: for \(\tau_0\in K\) the set of the \([\sigma,\tau]\) with \(\tau\subset\tau_0\) is contractible because of \([\sigma,\tau]\subset[\sigma,\tau_0]\supset[\tau_0,\tau_0]\). So \(X\) has the homotopy type of~\(K\).

(b) A complex of dimension at most \(n\) has the homotopy type of a simplicial complex \(K\) of dimension at most~\(n\), which is finite if the complex is finite \cite[Theorem~2C.5]{Hatcher2002}. We construct for every such \(K\) a presheaf \(X_n(K)\) on \(\bigcirc^n\), functorially for inclusions of subcomplexes, and an equivalence \(|{\bigcirc^n}/X_n(K)|\simeq|K|\) that is natural for these inclusions. For \(n=0\) let \(X_0(K)\) be the set of the vertices. Let \(n\ge1\), let \(S\) be the set of the \(n\)-simplices of \(K\) and \(K'\) the union of the simplices of dimension less than~\(n\). We regard presheaves on \(\bigcirc^n\) as presheaves on \(\bigcirc\) with values in the presheaves on \(\bigcirc^{n-1}\). In the first coordinate \(X_n(K)\) is a reflexive graph.
This means that in that coordinate alone every cell of dimension
at least \(2\) comes by degeneracy from a vertex or an edge. Its vertices are \(X_{n-1}(K')\amalg S\), where \(S\) is regarded as a constant presheaf. Its edges, apart from the degenerate ones, are \(\coprod_{\sigma\in S}X_{n-1}(\partial\sigma)\). The source of an edge \(x\in X_{n-1}(\partial\sigma)\) is the image of \(x\) in \(X_{n-1}(K')\), and its target is~\(\sigma\).
Indeed, take the indicated vertices constant in the first
coordinate and attach, for each \(\sigma\), the exterior product of the
representable \(1\)-globe with \(X_{n-1}(\partial\sigma)\) along its
two ends. This is a pushout along a monomorphism on the globe side.
The category of elements of an exterior product is a product.
The globe is aspheric and its boundary consists of two points.
By Proposition~\ref{prop:vi4-elements}(a) we therefore have a homotopy
pushout, with one end of each cylinder collapsed to its own vertex.
The induction gives the comparison naturally for inclusions, using
the barycentre as cone point in each simplex. In the finite case
these are finite colimits of presheaves of finite presentation,
since exterior products preserve colimits separately and take pairs
of representables to representables.
Here \(|K|\) arises from \(|K'|\) by attaching cones over the~\(|\partial\sigma|\).

(c) Let \(\mathbf B^p\) be the closed unit ball of \(\R^p\). The maps \(u\mapsto(u,\mp\sqrt{1-|u|^2})\) from \(\mathbf B^p\) to \(\mathbf B^{p+1}\) and the maps \(\mathbf B^{p+1}\to\mathbf B^p\) that omit the last coordinate define a functor \(\mathsf d_p\mapsto\mathbf B^p\) on~\(\bigcirc\). By means of the products of these balls we obtain a realization \(Y\) of~\(X\). Its points are represented by pairs \((x,u)\) with \(x\in X(p_1,\dots,p_n)\) and \(u=(u_1,\dots,u_n)\), \(u_i\in\mathbf B^{p_i}\).
Write \(A=\bigcirc^n\) and \(D(a)\) for the corresponding
product of balls. The proper faces of a globe realize its two closed
hemispheres with their common equator, recursively down to the
two points of the boundary of an interval. Thus the boundary of
a representable realizes the boundary of \(D(a)\), the union of
the products having at least one boundary factor. There are no
non-identity automorphisms. Realizing the pushouts of
Lemma~\ref{lem:vi4-fin-skeleta}(a) therefore gives a CW structure on
\(Y\), with one cell for each non-degenerate element.

For the comparison take the homotopy colimit of the balls \(D(a)\)
over \((a,x)\in A/X\). It maps to \(Y\) by the identifications
defining realization, and to \(|A/X|\) by collapsing each contractible
ball. The second map is an equivalence. The first is one for
representables by the final object of \(A/a\). It follows for all
presheaves by the same skeletal induction. Indeed the nerve of
the category of elements takes these attaching squares to homotopy
pushouts after realization by Proposition~\ref{prop:vi4-elements}(a).
On the side of \(Y\) the boundary inclusions are cofibrations.
At each step the boundaries have lower dimension and both sides
pass to the union of the skeleta. This proves the claimed natural
comparison.

For \(p\ge1\) the ball \(\mathbf B^p\) has two vertices, the images of \(\mathbf B^0\). They are the points with the first coordinate \(-1\) and~\(1\). For any other point \(v=(t,w)\) of \(\mathbf B^p\), with the first coordinate \(t\), and for \(0\le s\le1\) let
\[
  c_s(v)=(t_s,\lambda w),\qquad t_s=(1-s)t-s,\qquad \lambda^2=\frac{1-t_s^2}{1-t^2},\quad\lambda\ge0.
\]
This homotopy moves all these points to the vertex with the coordinate \(-1\). It commutes with the maps that belong to the arrows of \(\bigcirc\), except those that factor through~\(\mathsf d_0\).
In fact deleting a last coordinate while retaining the
first commutes with the formula. When one appends a hemisphere
coordinate, its square after the deformation is
\(1-t_s^2-\lambda^2|w|^2=\lambda^2(1-t^2-|w|^2)\),
with the same choice of sign.

Let \(Y_i\subset Y\) be the subcomplex of the points that have a representative \((x,u)\) with \(p_i=0\). If a point does not belong to \(Y_i\), then for all its representatives \((x,u)\) one has \(p_i\ge1\), and \(u_i\) is not a vertex. So for a set \(I\) of indices we can apply \(c_s\) to all components \(u_i\) with \(i\in I\). This gives a homotopy in \(Y\) that starts with the inclusion of the complement of \(\bigcup_{i\in I}Y_i\).

Put \(F_{-1}=\varnothing\). Let \(F_k\) be the set of the points that lie outside of at most \(k\) of the~\(Y_i\). We have \(F_n=Y\), the \(F_k\) are subcomplexes, and \(F_0\) is the discrete set of the vertices of~\(Y\). The difference \(F_k\setminus F_{k-1}\) is the disjoint union of its open subsets \(V_I\), for the sets \(I\) with \(k\) elements; here \(V_I\) consists of the points that lie outside of \(Y_i\) exactly for \(i\in I\). Such a point is represented by a pair \((x,u)\) with \(x\) non-degenerate and the point in the interior of its cell, and then \(p_i=0\) for all \(i\notin I\), because \(\mathsf d_0\) has no subobject except itself. So the homotopy just described moves \(V_I\) into~\(F_0\). As \(F_k\) is a subcomplex, there are an open neighborhood \(N\) of \(F_k\) and a homotopy in \(Y\) from the inclusion of \(N\) to a retraction \(r\colon N\to F_k\). The set \(W_k=r^{-1}(F_k\setminus F_{k-1})\) is open and contains \(F_k\setminus F_{k-1}\), and it can be deformed in \(Y\) into~\(F_0\). The sets \(W_0,\dots,W_n\) cover~\(Y\).
On each component one can move the vertices to a
single point along chosen paths, since the vertex set is discrete.
Pulling the open cover back along a homotopy equivalence and using
a homotopy inverse gives the same bound on any CW model.

A cohomology class of positive degree is zero on each \(W_k\), because its restriction factors through the cohomology of a discrete set. So a product of \(n+1\) such classes comes from \(H^*(Y,W_0\cup\cdots\cup W_n;k)=0\).
\end{proof}

\sourcecredit{Scans~128--129 \cite{GrothCote134-5}. We did not find (b) and~(c) in the literature. The argument in~(c) by deformation in the balls is due to Claude Opus~5.6 (Anthropic, effort max). For the subdivision of a simplicial complex into cubes that is used in~(a) see also Section~\ref{subsec:vi5-regular-families-test}.}

\begin{correction}\label{corr:vi4-fin-hemispheres-fp}
On scan~129 the category of hemispheres and its products with itself have to be excepted. None of the categories \(\bigcirc^n\) gives all finite homotopy types.
\end{correction}

It follows that \(\bigcirc^n\) is not a weak test category. For \(n=1\) Theorem~\ref{thm:vi4-hemispheres} gives more: all components are wedges of spheres. For \(n\ge2\) we do not know which homotopy types occur. Each suspension of a connected complex satisfies the bound for \(n=1\), by its cover by two open cones. Already for \(n=1\)
the bound on Lusternik--Schnirelmann category does not suffice. The suspension of
\(\mathbf{RP}^2\) has
\(\widetilde H_2=\mathbf Z/2\), impossible for a wedge of spheres.

\subsection*{Canonical triangulations}

On scan~127 Grothendieck asks about a natural piecewise linear
structure and suggests subdividing twice. For a simplicial set \(X\) there is a canonical
ordered complex, but we have to choose a homeomorphism of its
realization with \(|X|\).

Write \(\operatorname{Sd}\) for Kan subdivision and \(B\) for the
Barratt nerve, the nerve of the non-degenerate simplices ordered
by the face relation. Take \(B(\operatorname{Sd}X)\).
By Fritsch and Puppe, \(|\operatorname{Sd}X|\) is homeomorphic
to \(|X|\) \cite{FritschPuppe1967},
\cite[Corollary~4.6.5]{FritschPiccinini1990},
\cite[Theorem~2.3.1]{WaldhausenJahrenRognes2013}.
The simplicial set \(\operatorname{Sd}X\) is regular and its
realization is a regular CW complex
\cite[Propositions~4.6.10 and~4.6.11]{FritschPiccinini1990}.
Coning the triangulated boundary of each closed cell to an interior
point gives the order complex of the cells
\cite[Appendix, p.~535]{Hatcher2002}. This proves the assertion.
For \(X\) of finite presentation the complex is finite, so this
gives a compact polyhedron. Waldhausen, Jahren and Rognes also give
a natural simple map \(B(\operatorname{Sd}X)\to X\) in this finite
case \cite[Theorem~2.5.2]{WaldhausenJahrenRognes2013}.

Here is the precise relation to the proposed double subdivision.
If \(X=\Delta^2/\Delta^{\{0,1\}}\) is obtained by collapsing one edge,
\(\operatorname{Sd}^2 X\) itself still has a non-degenerate triangle
with two equal vertices. Indeed, take the flag
\(\{0\}\subset\{0,1\}\subset\{0,1,2\}\) and in its subdivision
take the flag of its three non-empty initial segments. The first
two vertices lie in the subdivided edge. Subdivision preserves the
quotient, and the triangle lies outside that edge.

By Fjellbo's theorem \cite[Theorem~1.3]{Fjellbo2020},
the map
\[
  \operatorname{Sd}^2 X\longrightarrow B(\operatorname{Sd}X)
\]
is universal for maps to non-singular simplicial sets, those in
which each non-degenerate simplex has distinct vertices. We give
the argument in terms of flags, using the union of faces as in
\cite[Proposition~9.2 and \S10]{Fjellbo2020}.

Put \(Z=\operatorname{Sd}X\). A simplex of \(\operatorname{Sd}Z\)
is represented by a weakly increasing flag of non-empty subsets
of the vertices of a standard simplex mapping to \(Z\). Its image
in \(BZ\) lists the non-degenerate parts of the indicated faces.
One can always work in the last of these non-degenerate simplices.
Restrict to the largest subset and apply the surjection onto
the non-degenerate part, taking direct images of the subsets.
Conversely every chain lifts to a flag there by choosing faces
successively from the largest down, repeating a subset for a repetition.

For two such flags giving the same chain, the termwise unions
also give that chain. To see this at one position, restrict to the
union and pass to its non-degenerate part \(z\). The two subsets
now cover the vertices of the standard simplex of \(z\).
At least one contains its last vertex. By regularity of \(Z\)
the faces of \(z\) containing that vertex are non-degenerate,
mutually distinct and outside the face opposite that vertex.
Thus both subsets must have the same image, necessarily the whole
vertex set. This proves the assertion about unions.

Enlarge one flag to the union one term at a time, starting with
the largest. At each step insert the enlarged term immediately
after the old one. The two consecutive vertices of this longer
flag agree in \(\operatorname{Sd}Z\), since they have the same
non-degenerate part. In a non-singular target the image simplex
is degenerate at that position, so deleting either term gives
the same image. Both flags therefore have the same image.
This proves the universal property by degreewise surjectivity.

Even on standard simplices no choice of the homeomorphisms can
be natural \cite[Remark~2.2.5]{WaldhausenJahrenRognes2013}.
The two degeneracies \(\Delta^2\to\Delta^1\) jointly embed the
realized triangle into the square. After subdivision each map sends both the long edge and the whole triangle, regarded as
vertices, to the whole interval. The same holds on taking their
singletons in the second subdivision, which on standard simplices
agrees with \(B\operatorname{Sd}\).

Nor can one require all realization maps to be piecewise linear
with the usual structure on standard simplices. In the edge
quotient above a subdivision making the quotient map linear on
each triangle would have a triangle with one side collapsed.
Its interior could not map injectively, whereas the quotient
map is injective off the collapsed edge.

\section{No finite category is a test category}\label{sec:vi4-fin-no-finite-test}

\begin{theorem}\label{thm:vi4-fin-bounded-slice-obstruction}
Let \(A\) be a non-empty small category and \(D\) a natural number such that no category \(A/a\) has more than \(D\) objects. Then \(A\) is not a weak test category. More generally let \(\underline W\) be a weak basic localizer (Definition~\ref{def:vi4-bl-localizer}) such that the set \(P\) of the non-empty proper subsets of \(\{0,\dots,D\}\), ordered by inclusion, is not \(\underline W\)-aspheric. Then \(A\) is not a weak \(\underline W\)-test category.
\end{theorem}

The realization of \(P\) is the boundary of a simplex of dimension \(D\), a sphere of dimension \(D-1\).

\begin{proof}
For a subset \(S\) of \(E=\{0,\dots,D\}\) let \(c(S)\) be the category with the elements of \(S\) as objects and with exactly one arrow between any two of them. Let \(F_S\) be the presheaf \(i_A^*(c(S))\) on~\(A\). An element of \(F_S(a)\) is a functor \(A/a\to c(S)\), and this is the same as a map \(\varphi\) from the set of the objects of \(A/a\) to~\(S\).

Suppose that \(A\) is a weak \(\underline W\)-test category. For \(S\ne\varnothing\) the category \(c(S)\) has a final object, so \(A/F_S\) is \(\underline W\)-aspheric. Let \((a,\varphi)\) be an object of \(A/F_E\). The category \(A/a\) has at least one and at most \(D\) objects, and \(E\) has \(D+1\) elements. So the image of \(\varphi\) is an element of~\(P\). For an arrow \((b,\psi)\to(a,\varphi)\) the map \(\psi\) is the composite of \(\varphi\) and a map, and its image is contained in the image of~\(\varphi\). So we have a functor \(A/F_E\to P\). Its category over \(S\in P\) is \(A/F_S\). As these categories are \(\underline W\)-aspheric, the functor belongs to~\(\underline W\). But \(A/F_E\) is \(\underline W\)-aspheric too. So \(P\) is \(\underline W\)-aspheric, against the hypothesis.
\end{proof}

\begin{corollary}\label{cor:vi4-fin-no-finite-test}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A finite category is not a weak test category, and if it is not empty it is not a local test category. A monoid that is a weak test category is infinite.
\item Let \(A\) be a non-empty finite category such that at most \(D\) arrows have the same target. Then \(A\) is not a weak \(W_n\)-test category for \(n\ge D-1\), and not a weak \(W^2_k\)-test category for any ring \(k\ne0\), where \(W^2_k\) is the class of the functors that induce isomorphisms in homology with coefficients in~\(k\).
\end{enumerate}
\end{corollary}

\sourcecredit{The assertion on monoids answers one of the questions of \cite[Remark~5.16]{CarcaciaCampos2026}. We did not find the theorem in the literature.}

\begin{proof}
The empty category is not aspheric. For a non-empty finite category we apply the theorem to \(A\) and to the categories \(A/a\). A sphere of dimension \(D-1\) is not \(W_n\)-aspheric for \(n\ge D-1\), and its homology is not that of a point.
\end{proof}

A finite category can very well be a test category for truncated homotopy types. The category \(\Delta_{\le n}\), with \(n\ge1\), is a strict \(W_{n-1}\)-test category (Proposition~\ref{prop:vi4-bl-truncated}). And a single homotopy type often has a finite model. Every finite homotopy type is the type of a finite ordered set, for instance of the set of the simplices of a triangulation.
For a single connected finite CW type, a finite monoid
suffices exactly when the type is simply connected
\cite[Corollary~1.4(a)]{FinMonBounded2611},
\cite[Corollary~23.5]{TomeVIB}. The projective plane shows why a finite
fundamental group alone does not suffice.

Fiedorowicz proposed the simply connected case
\cite[p.~323]{Fiedorowicz1984}. Ben-Bassat proves that the monoid
can even be chosen aperiodic
\cite[Theorems~B and~C, Lemma~5.4]{BenBassat2026}.
After collapsing a maximal tree one trades the remaining \(1\)-cells
for \(3\)-cells, using simple connectivity. Now every attaching
sphere is connected. This is the hypothesis needed in Theorem~B
to realize the homotopy cofiber of each attaching map by another
finite aperiodic monoid, starting with the trivial monoid.

For necessity we give the finite-dimensional argument of GPT-6 Astra
(OpenAI, ChatGPT Pro mode) recorded in
\cite[Remark~2.3(a), Lemmas~3.1--3.2 and \S6]{FinMonBounded2611}.
The same paper gives Claude Fable~5.2's stronger obstruction using
bounded homology. Let \(M\) be finite. The edges and triangles of
its nerve present \(\pi_1(BM)\) by the elements and multiplication
table of \(M\), the description of McDuff
\cite[Lemma~1]{McDuff1979} used in
\cite[Lemma~3.1(a)]{FinMonBounded2611}. Choose an idempotent
\(e\) in a minimal non-empty two-sided ideal, by taking a sufficiently
large power divisible by the eventual period. Then \(H=eMe\) is
a group. Indeed, for \(x\in H\) minimality gives \(e=axb\), hence
\(e=(eae)x(ebe)\). In a finite monoid a product can be invertible
only if every factor is invertible, since a one-sided inverse makes the
corresponding translation a bijection.

The unit of \(H\) is \(e\). To obtain the map from \(BH\), take
the category of idempotents of \(M\), whose arrows \(f\to g\)
are the elements of \(gMf\) \cite[p.~2]{BenBassat2026}.
The full subcategory at \(1\) induces a homotopy equivalence,
since every object is a retract of \(1\) and its comma category
is therefore a retract of the contractible one over \(1\).
The inclusion at \(e\) now gives a map \(BH\to BM\) up to homotopy.
Changing base point along the retraction identifies the image of
\(eme\) with the class of \(m\), since the class of \(e\) is trivial.
Thus the induced homomorphism is surjective. If \(BM\) has a
finite-dimensional CW model, this homomorphism is also trivial
by Miller's theorem for maps from the classifying space of a torsion
group \cite[Theorem~B and Theorem~10.1]{SullivanMiller1984}
(see also \cite{SullivanMiller1985Correction}).

\section{A finitely presented test monoid}\label{sec:vi4-fin-fp-monoid}

We regard a monoid as a category with one object. Presheaves on it are sets with an action from the right. In Example~\ref{ex:vi4-monoid} there are monoids that are strict test categories. Carcac\'ia-Campos asks whether such a monoid can be finitely generated or even finitely presented \cite[Remark~5.16]{CarcaciaCampos2026}. The answer is yes. The monoid was studied before for other reasons.

Let \(M\) be a monoid with two elements \(p\) and \(q\) such that \(m\mapsto(pm,qm)\) is a bijection from \(M\) onto \(M\times M\). Such monoids are known as \emph{cartesian monoids}; for their history see \cite{Statman2021}. The bijection is compatible with the action from the right, so the product of the representable presheaf with itself is representable, and \(M\) is totally aspheric. By Corollary~\ref{cor:vi4-strict-criterion} it is a strict test category if and only if there are elements \(f\) and \(g\) with \(fk\ne gk\) for all \(k\in M\).

A \emph{J\'onsson--Tarski algebra} is a set \(C\) with two maps \(p,q\colon C\to C\) such that \((p,q)\colon C\to C\times C\) is bijective. It is an algebraic structure with two unary operations \(p,q\) and one binary operation, the inverse of~\((p,q)\). Let \(F\) be the free J\'onsson--Tarski algebra with one generator~\(x\). Its elements are terms in \(x\), and we obtain a monoid \(M\) with the underlying set \(F\) if we define \(s\cdot t\) to be the term \(s\) in which \(x\) is replaced by~\(t\). This is the opposite of the monoid of the endomorphisms of~\(F\). The bijection \((p,q)\colon F\to F\times F\) is the map \(m\mapsto(p(x)\cdot m,q(x)\cdot m)\). So \(M\) is a cartesian monoid. It is the free one: for every cartesian monoid \(M'\) the homomorphism of J\'onsson--Tarski algebras \(F\to M'\) that maps \(x\) to \(1\) is the only homomorphism of cartesian monoids.

\begin{theorem}\label{thm:vi4-fin-fp-test-monoid}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The free cartesian monoid \(M\) is a strict test category.
\item The monoid \(M\) has a finite presentation. It is generated by four elements, with \(82\) relations.
\end{enumerate}
\end{theorem}

\sourcecredit{For~(b) we use de Witt and Elliott \cite[Theorems~1.1--1.2, Definition~6.5 and Lemmas~6.6--6.8]{deWittElliott2026}. They credit Thompson's original one-dimensional proof, brought to their attention by Matt Brin. The count of \(82\) relations and the four generators are in their preprint \cite[arXiv version, Theorem~6.11 and Corollary~6.12]{deWittElliott2026}. We derive the relations from the general construction below, distinguishing two of its rules. The opposite monoid was considered by Thompson and by Birget \cite{Birget2009} as an enlargement of Thompson's group~\(V\). See also \cite{Statman1997}.}

\begin{proof}
(a) We show that \(p(x)\cdot k\ne k\) for all \(k\in M\), so that we can take \(f=p(x)\) and \(g=1\). This means that the map \(p\colon F\to F\) has no fixed point. Let \(C\) be the set of the sequences \((c_0,c_1,c_2,\dots)\) of zeros and ones, with
\[
  p(c)=(1-c_0,c_2,c_4,\dots),\qquad q(c)=(c_1,c_3,c_5,\dots).
\]
Then \((p,q)\) is bijective, so \(C\) is a J\'onsson--Tarski algebra, and \(p(c)\ne c\) for all \(c\) because of the first component. There is a homomorphism \(F\to C\). It would map a fixed point of \(p\) in \(F\) to a fixed point in~\(C\).

(b) To keep track of the order of composition, perform operations on the right, from left to right, as in de Witt and Elliott. Thus first applying \(s\) and then \(t\) gives \(t(s(x))\). We present \(M^{\op}\) and at the end reverse every word.

Write \((a,b)\) for pairing. A term can be written as a binary tree of pairs with a projection at each leaf, since a projection of a pair reduces immediately. Write \(\pi_0=p,\ \pi_1=q\) and \(\pi_w=\pi_{i_1}\cdots\pi_{i_m}\) for the path \(w=i_1\cdots i_m\), with \(\pi_{\varnothing}=1\). Splitting a leaf labeled \(\pi_w\) into the two leaves \(\pi_{w0},\pi_{w1}\) does not change the term. In particular any two terms can be compared on the same full tree.

Here is a faithful model. Take all functions from the infinite binary sequences to \(\{0,1\}\), and let \(a\pi_i\) be the function \(\xi\mapsto a(i\xi)\). Distinct projection words act differently, since for \(w\ne w'\) some tail \(\xi\) gives \(w\xi\ne w'\xi\). Equality in this model therefore forces identical labels on a common refinement. A term with label \(\pi_z\) at leaf \(w\) acts by reading at \(z\xi\) the value to put at \(w\xi\). Such an operation is invertible exactly when the cylinders of the input prefixes \(z\) partition the sequence space without repetitions. Indeed a missing cylinder loses information, overlapping cylinders force equalities between output values, and a partition gives the inverse by exchanging the two trees. Thus the group of units is Thompson's \(V\).

Use two units \(u,v\) whose output prefixes read the input prefixes according to
\[
 u\colon (00\ 01)(10\ 110\ 111),\qquad v\colon (01\ 10\ 11),
\]
with \(00\) fixed for \(v\). This is the choice of Bleak and Quick \cite[Theorem~1.2 and proof of Corollary~5.2, pp.~1406--1407 and~1433--1434]{BleakQuick2017}, up to taking inverses. We verify generation directly to specify the convention. Work for a moment on prefixes, applying the indicated permutations in the order written. The swap \(u^3=(00\ 01)\) and the cycle \(v\) are the first two generators of their Theorem~1.2. The two strings
\[
  vuv u^3,\qquad vu^2vu v^{-1}
\]
send the pair of prefixes \((00,01)\) respectively to \((10,000)\) and \((11,001)\), preserving the tails. Conjugating the swap gives two swaps whose product is \((1\ 00)\), the third generator. Passing from permutations to the operations that read the indicated prefixes reverses composition and preserves generation. Since \(u^6=v^3=1\), positive words suffice.

Add \(\pi_0\) and duplication \(U\colon a\mapsto(a,a)\). These four operations generate all terms. Indeed, by iterating \(U\) make more copies of the input than there are leaves in the desired tree. In a separate copy for each leaf expose the required projection by splitting along its path. A unit sends these selected pieces to the leaves of the desired tree under the left branch, and the unused pieces to a tree under the right branch. Apply \(\pi_0\).

We give the relations in the notation of \cite[Definition~6.5(8)]{deWittElliott2026}. Take words in \(u,v\) for the interchange \(s\colon(a,b)\mapsto(b,a)\) and for \(r\colon((a,b),c)\mapsto(a,(b,c))\). Use \(s\pi_0\) for \(\pi_1\). For each generator \(x\) choose a word \(D(x)\) acting by \((a,b)\mapsto(a,bx)\). Extend \(D\) by substitution on words. These choices require no new generators. For instance one can take the shortest suitable word, breaking ties lexicographically in \(u,v,\pi_0,U\), using the tree test above and restricting to \(u,v\) for units. Put \(D_1(x)=D(x)\), \(D_0(x)=s^{-1}D(x)s\), using the order relations to write inverse words.

Take the following \(41\) equations, with \(x,y\) ranging independently over the four generators, and also the image of every equation under \(D\).
\[
 u^6=1,\qquad v^3=1,\qquad D^2(x)=r^{-1}D(x)r.
\]
\[
 x=U D_0(x\pi_0)D_1(x\pi_1),\qquad xU=U D_0(x)D_1(x).
\]
\[
 D_0(x)D_1(y)=D_1(y)D_0(x),\qquad U\pi_0=U\pi_1=1.
\]
Finally take \(x\pi_w=\pi_z\) for \(x=u,v\) and each output leaf \(w\) reading \(z\) in its displayed permutation, including the fixed leaf. The total before applying \(D\) is
\[
 2+4+4+4+16+2+5+4=41.
\]
All these equations hold on pairs. For example, \(r^{-1}D(x)r\) acts on the last entry of \((a,(b,c))\). The two equations with left sides \(x\) and \(xU\) respectively reassemble the two components of one result and produce two copies of that result. This distinction matters in using the preprint. The right side in Theorem~6.11(7) there repeats the projections of~(5) in the same order. Taken together those right sides would give \(x=xU\), hence \(U=1\) for a unit \(x\). The duplication rule here uses \(x\) on each branch, as in Definition~6.5(8)(d) of the article. Its image under \(D\) and the reversed words are to be read with the same convention.

We check that the relations suffice, following \cite[Lemmas~6.6--6.8]{deWittElliott2026}. In the presented monoid \(D\) respects the first \(41\) relations by construction. It respects their images because on every word \(w\) one has \(D^2(w)=r^{-1}D(w)r\), by cancellation of the intervening inverse words. Thus \(D_0,D_1\) induce endomorphisms and their images commute with each other. In particular the duplication rule holds for every word, by induction on its length. Applying the reassembly rule to the last letter and then moving \(U\) left by the duplication rule gives
\[
 w=U D_0(w\pi_0)D_1(w\pi_1)
\]
for every nonempty word. For the empty word use \(u^6=1\).

For every sufficiently long path \(a\), the relations reduce \(w\pi_a\) to a projection word. Work from the last letter of \(w\) backwards. Each unit letter reads at most three initial bits and replaces that prefix, \(U\) removes one bit, and \(\pi_0\) prepends a bit. Thus a path of length three times the word length suffices. If two words act alike, at any common sufficient depth they reduce along each path to the same projection, by faithfulness of the projection test. Reassembly at each fork from that depth back to the root proves equality in the presented monoid. This proves~(b) on reversing the words.
\end{proof}
\sourcecredit{Codex (OpenAI GPT-6.3 Astra, Ultra) supplied this specialization of the proof and the distinction between the two substitution rules.}

So the sets with an action of this monoid are models for all homotopy types: a set with four operators that satisfy \(82\) equations. Two of the four operators generate the group of the invertible elements, which is Thompson's group~\(V\).

\section{Boundary operations}\label{sec:vi4-fin-boundary}

Now to the computation of homology (scans~129--132). Grothendieck wants to describe in general what one does for simplicial and cubical sets. To every object \(a\) of \(A\) he attaches a finite ordered set \(i(a)\) with a largest element \(e(a)\), functorially in~\(a\), such that the realization of \(i(a)^*=i(a)\setminus\{e(a)\}\) is a sphere. If its dimension is \(n-1\), then \(a\) has the dimension~\(n\). For \(x\in i(a)\) the elements \(\le x\) are to form the ordered set of an object \(a_x\), with an arrow \(\partial_x\colon a_x\to a\). So \(i(a)\) plays the role of the ordered set of the cells of an \(n\)-ball. He chooses an orientation of each of these balls. By the rule of Stokes one obtains a sign \(\varepsilon_a(x)\) for every \(x\) of codimension~\(1\). For a contravariant functor \(K\) from \(A\) to abelian groups he forms
\begin{equation}\label{eq:vi4-fin-unnormalized}
  K_n=\bigoplus_{\dim a=n}K(a),\qquad
  \partial(y)=\sum_{\dim x=n-1}\varepsilon_a(x)\,\partial_x^*(y)\quad\text{for }y\in K(a),
\end{equation}
and he asks for conditions under which this computes the homology of \(|A/X|\) if \(K(a)\) is the free abelian group \(\Z[X(a)]\) for a presheaf~\(X\).

\begin{correction}\label{corr:vi4-fin-unnormalized-chains}
For the cubes and the hemispheres \eqref{eq:vi4-fin-unnormalized} does not give the homology, not even for the final presheaf. In this case \(K_n=\Z\) for all \(n\ge0\), and the differential is zero, because opposite faces have opposite signs. So all homology groups are \(\Z\), although \(|A|\) is contractible.
\end{correction}

One has to divide by the degenerate elements, as Serre did for the cubical singular chains of a space \cite[Chapitre~II, n\textsuperscript{o}~1, p.~440]{Serre1951}. For simplicial sets it makes no difference.

Let \(A\) be an Eilenberg--Zilber category. It is natural to take for \(i(a)\) the ordered set of the subobjects of~\(a\). By Lemma~\ref{lem:vi4-fin-skeleta}(b) \(|i(a)^*|\) has the homotopy type of \(|A/\partial h_a|\). So his condition says that \(\partial h_a\) has the homotopy type of a sphere of dimension \(\dim a-1\). We shall need only the homology of the sphere. Then the group
\[
  \operatorname{or}_a=H_n(|A/h_a|,|A/\partial h_a|),\qquad n=\dim a,
\]
is isomorphic to \(\Z\), and an orientation is a generator \(\mu_a\) of this group.

Suppose first that there are no automorphisms except the identities. We choose one object in each isomorphism class and consider only these objects; this does not change the presheaves on~\(A\). By Lemma~\ref{lem:vi4-fin-skeleta}(a) the elements \(m_*\mu_b\), where \(m\colon b\to a\) runs through the monomorphisms with \(\dim b=n-1\), form a basis of the homology in degree \(n-1\) of \(\partial h_a\) relative to~\(\sk_{n-2}h_a\). So the boundary of \(\mu_a\) can be written as
\begin{equation}\label{eq:vi4-fin-stokes}
  \partial\mu_a=\sum_m\varepsilon_a(m)\,m_*\mu_b
\end{equation}
with integers \(\varepsilon_a(m)\). If the subobjects of \(a\) are the cells of a regular cell decomposition of a ball, they are the signs of the rule of Stokes. For a presheaf \(X\) let \(C_n(X)\) be the quotient of \(\bigoplus_{\dim a=n}\Z[X(a)]\) by the subgroup that the degenerate elements generate, and let \([x]\) be the class of \(x\in X(a)\).

\begin{theorem}\label{thm:vi4-fin-cellular-boundary}
Let \(A\) be an Eilenberg--Zilber category without automorphisms except the identities, such that \(|A/\partial h_a|\) has the homology of a sphere of dimension \(\dim a-1\) for every object~\(a\). For every presheaf \(X\) on \(A\) the formula
\[
  d[x]=\sum_m\varepsilon_a(m)\,[m^*x]\qquad(x\in X(a))
\]
defines a differential on \(C_*(X)\), and there is a natural isomorphism \(H_*(C_*(X))\cong H_*(|A/X|,\Z)\).
\end{theorem}

\begin{proof}
Let \(E_n(X)=H_n(|A/\sk_nX|,|A/\sk_{n-1}X|)\). By Lemma~\ref{lem:vi4-fin-skeleta}(a) and excision the relative homology of these spaces is the sum of the groups \(H_*(|A/h_a|,|A/\partial h_a|)\) over the non-degenerate elements \(x\in X(a)\) with \(\dim a=n\). It vanishes in the degrees different from \(n\), and the elements \(x_*\mu_a\) form a basis of \(E_n(X)\). So \(E_*(X)\) is a complex with the homology of \(|A/X|\), as for CW complexes. If \(x\in X(a)\) is degenerate, the morphism \(x\colon h_a\to X\) factors through a presheaf \(h_b\) with \(\dim b<n\), and \(x_*\mu_a=0\) in \(E_n(X)\). Hence \([x]\mapsto x_*\mu_a\) is an isomorphism from \(C_n(X)\) to \(E_n(X)\). In \(E_*(h_a)\) the differential of \(\mu_a\) is given by~\eqref{eq:vi4-fin-stokes}. If we apply \(x_*\), we obtain the formula for~\(d[x]\).
\end{proof}

\sourcecredit{For categories without degeneracies compare Theorem~\ref{thm:vi4-ab-cellular-integrator}(a). For cubical sets with both connections Barcelo, Greene, Jarrah and Welker show that after ordinary normalization the subcomplex generated by connections is acyclic \cite[Theorem~3.8 and Corollaries~3.9--3.10, arXiv:1812.07600v1]{BarceloEtAl2021}.}

For the single maximum connection of Example~\ref{ex:vi4-fin-beyond-trinity}
one can see the comparison directly. First divide out only the ordinary
degeneracies and filter by the dimension \(m\) of the non-degenerate
element in the Eilenberg--Zilber expression. Taking faces cannot raise
\(m\). Over one such element the generators in the associated graded
group are ordered blocks of lengths \(r_1,\ldots,r_m\ge1\) on the
input variables, taking the maximum on each block. An unused variable
would give an ordinary degeneracy. A face on a singleton block lowers
the filtration. In a longer block a face at one leaves an unused
variable, and the faces at zero all shorten the block in the same way.
Their alternating sum vanishes for even length and has coefficient
\(\pm1\) for odd length. Thus, with the usual product orientations,
the graded complex here is the tensor product of \(m\) copies of the
complex with one generator in each positive degree and differential
a unit from every odd degree \(\ge3\), zero otherwise. It retracts
onto the singleton blocks by cancelling these pairs. For \(m=0\) the
empty product is \(\Z\) in degree zero. The quotient by connections
is exactly this projection on the associated graded. The comparison
follows by induction on the filtration and passage to the union.

Grothendieck also asks for twisted coefficients
\cite[scan~131, typescript p.~317, after~(9)]{GrothCote134-5}.
For a local system \(L\) of abelian groups on \(A/X\), written
covariantly, the same proof gives the homology with coefficients in \(L\)
from \(\bigoplus_x L(x)\) in degree \(n\), over the non-degenerate
elements of dimension~\(n\). On \(A/h_a\) the arrows to the terminal
object identify the pulled-back system with the constant system of
value \(L(x)\). The relative integral homology is free and concentrated
in degree \(n\), so the coefficient formula follows by the universal
coefficient theorem and excision. In the summand for \(x\), send
\(u\in L(x)\) along each face \(m\) to
\(\varepsilon_a(m)L(m)^{-1}u\in L(m^*x)\), omitting degenerate faces.
Here \(m\) denotes the arrow from \(m^*x\) to \(x\) in \(A/X\).
The filtrations used in both proofs exhaust the nerve, since every
simplex uses only finitely many objects. The relative vanishing makes
homology in degree \(j\) stable from the \((j+1)\)-skeleton on.

For cohomology take the product of the same \(L(x)\) in degree \(n\).
In the component at a non-degenerate \(x\) of dimension \(n+1\) put
\[
  (\delta c)_x=\sum_m\varepsilon_a(m)L(m)c_{m^*x},
\]
again putting zero on degenerate faces. Indeed the relative cohomology
groups on each skeleton are products by excision, concentrated in the
cell dimension by the same coefficient argument. Restricting to a
characteristic cell identifies its coboundary formula with evaluation
on~\eqref{eq:vi4-fin-stokes}, with transport now towards \(x\).
This proves the assertion on every finite stage of the filtration.
The whole cochain complex is the inverse limit of the cochains on
these stages, with surjective restriction maps in each degree. To see
why no extra term occurs, take the difference of the identity and
the restriction shift on their product. It is surjective by successive
lifting and its kernel is the limit. On cohomology the same difference
is surjective by eventual stability in each degree, so the exact
sequence identifies cohomology with the inverse limit as well.

\subsection*{Symmetries}

On scan~132 he adds a condition that he had forgotten: the orientations have to be stable under isomorphisms, because otherwise the differential is not defined. This would exclude every object with an automorphism that reverses the orientation, for instance a segment that can be turned around. One can avoid this by keeping both orientations. Let \(A\) be an Eilenberg--Zilber category such that all groups \(\Aut(a)\) are finite and \(|A/\partial h_a|\) has the homology of a sphere of dimension \(\dim a-1\). The group \(\Aut(a)\) acts on \(\operatorname{or}_a\) by signs. Let \(C_n(X)\) now be the sum, over representatives \(a\) of the isomorphism classes of objects of dimension~\(n\), of the coinvariants of \(\Aut(a)\) in the tensor product of \(\operatorname{or}_a\) with the quotient of \(\Z[X(a)]\) by the degenerate elements. In these groups \([g^*x]\otimes\mu=[x]\otimes g_*\mu\) for \(g\in\Aut(a)\). For \(\mu\in\operatorname{or}_a\) write \(\partial\mu=\sum m_*\mu_m\), where \(m\) runs through representatives of the subobjects of codimension~\(1\).

\begin{proposition}\label{prop:vi4-fin-orientations}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(d([x]\otimes\mu)=\sum_m[m^*x]\otimes\mu_m\) defines a differential on \(C_*(X)\).
\item There is a natural isomorphism \(H_*(C_*(X))\otimes\Q\cong H_*(|A/X|,\Q)\).
\item If no non-degenerate element \(x\) of \(X\) is fixed by an automorphism different from the identity, there is a natural isomorphism \(H_*(C_*(X))\cong H_*(|A/X|,\Z)\).
\item Without this hypothesis \textup{(c)} is not true in general.
\end{enumerate}
\end{proposition}

\sourcecredit{For non-empty finite sets these are oriented chains.
For the question in Godement's book \cite{Godement1958} see the account
by Greene, Welker and Wille of the third edition (1973), p.~59
\cite[introduction and Section~2]{GreeneWelkerWille2025}. Their
Theorems~2.2 and~2.4 (arXiv v1) compare chains with their quotient by
signed symmetries for simplicial and cubical modules over a field of
characteristic zero. They use projections homotopic to the identity.
Their cubical category includes both connections and they divide out
ordinary degeneracies first. Here the comparison in \textup{(b)} is
with the category of elements and uses finite stabilizers. The
example in \textup{(d)} is theirs \cite[Section~5.1]{GreeneWelkerWille2025}.}

\begin{proof}
Let \(E_*(X)\) be the complex of the last proof. We have natural homomorphisms \(C_n(X)\to E_n(X)\), \([x]\otimes\mu\mapsto x_*\mu\). For a non-degenerate element \(x\in X(a)\), \(\dim a=n\), let \(H_x\) be the group of the automorphisms that fix~\(x\). By Lemma~\ref{lem:vi4-fin-skeleta}(a) \(\sk_nX\) arises from \(\sk_{n-1}X\) by attaching the \(h_a/H_x\) along the \(\partial h_a/H_x\), for representatives \(x\) of the isomorphism classes. The contribution of \(x\) to \(C_n(X)\) is the group of the coinvariants of \(H_x\) in \(\operatorname{or}_a\). By~\eqref{eq:vi4-fin-quotients} its contribution to the relative homology of \(|A/\sk_nX|\) and \(|A/\sk_{n-1}X|\) with rational coefficients is the group of the coinvariants of \(H_x\) in \(H_*(|A/h_a|,|A/\partial h_a|)\otimes\Q\), which is \(\operatorname{or}_a\otimes\Q\) in degree~\(n\). So \(C_n(X)\otimes\Q\to E_n(X)\otimes\Q\) is bijective, and the homology of \(E_*(X)\otimes\Q\) is that of \(|A/X|\). If all \(H_x\) are trivial, this is true with integral coefficients.

The non-degenerate elements of \(h_a\) are monomorphisms, which are not fixed by automorphisms. So \(C_*(h_a)=E_*(h_a)\) is a complex, with the differential in~(a). Since \(C_*\) commutes with colimits, (a) follows for all \(X\), and \(C_*(X)\to E_*(X)\) is a homomorphism of complexes. This gives (b) and~(c).

(d) In the category of the non-empty finite sets the subobjects of a set with \(n+1\) elements are the faces of a simplex of dimension~\(n\). Let \(a=\{0,1\}\), and let \(X\) be the quotient of \(h_a\) by its group of automorphisms. Then \(C_n(X)=0\) for \(n\ge2\), and \(X\) in degree \(n\) consists of binary strings of length \(n+1\)
modulo simultaneous complementation. This involution acts freely before
passage to the quotient since the sets indexing the strings are
non-empty. Thus \(|A/X|\simeq B(\Z/2)\) by
Proposition~\ref{prop:vi4-fin-eg-counterexample}, so \(H_3(|A/X|,\Z)=\Z/2\).
\end{proof}

\subsection*{Other categories with boundary operations}

On scan~131 of \cite[typescript pp.~317--318]{GrothCote134-5}
Grothendieck asks how far one can go beyond the trinity and its finite
products. On scan~132 he also considers full subcategories of finite
ordered sets. Allowing all the order maps in that attempt fails
to respect orientations. His broader question concerns test categories
with boundary operations. He asks whether this property might characterize the trinity (scan~132). The following example gives a negative answer.

\begin{example}\label{ex:vi4-fin-beyond-trinity}
All three categories below satisfy the hypotheses of Theorem~\ref{thm:vi4-fin-cellular-boundary}. All are test categories. For the first two we also use strictness.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Take the ordinary cubes and adjoin just the maximum connection,
with no symmetries, reversals or diagonals. The nonconstant outputs
are maxima of disjoint non-empty blocks of the retained inputs in
order \cite[Proposition~2.3]{Maltsiniotis2009}. The map to these outputs
splits by choosing one input per block and setting the others to zero.
Thus subobjects are the usual faces. See also
\cite[Theorem~7.9]{Campion2023} for the Eilenberg--Zilber property.

Here is the contraction used for strictness
\cite[Lemma~4.1 and Propositions~4.2--4.3]{Maltsiniotis2009}.
In the category of elements of a product of two representables take
a pair of cube maps \((a,b)\) on the same variables, with at least
one output in \(b\). Adjoin a first variable \(t\), replacing the
first output \(b_0\) by \(\max(t,b_0)\) and leaving all others alone.
This is functorial by adjoining the identity on \(t\) to each change
of variables. The two insertions \(t=0,1\) give arrows into this
functor from the identity and from the functor setting \(b_0=1\).
Thus deleting the first output of \(b\) has a homotopy inverse on
nerves given by inserting the constant one. Repeating leaves a
representable. This gives total asphericity, and the interval with
its two distinct endpoints gives the separating segment.
\item Joyal's category \(\Theta\) and its subcategories \(\Theta_n\), \(n\ge1\). For the cells see \cite[Corollary~3.11 and Proposition~3.14]{Berger2007}, where a category is called \emph{cellular} if the subobjects of every object are the cells of a finite regular CW complex. These are strict test categories \cite[Examples~5.8 and~5.12]{CisinskiMaltsiniotis2011}.

To see the section criterion above in Berger's wreath product
description, a retraction of strings has a surjective ordinal map.
Each jump carries a retraction of decorations. Indeed, an ordinal
section chooses one vertex in every fibre. The string section has
to split the decoration at each jump and can choose arbitrary maps
into the decorations on the intervening constant steps. Such maps
always exist in \(\Theta_{n-1}\), by way of the point. Thus every
choice of vertices and of sections at the jumps occurs. This recovers
the fibres and, inductively, the retractions on all decorations.
The argument starts with the point in \(\Theta_0\). It passes to
\(\Theta\) since any finite diagram is in some \(\Theta_n\) and the
inclusions are full. A subobject of a string already in \(\Theta_n\)
also lies there up to isomorphism. Indeed the ordinal map is injective
and the components from each source decoration to the corresponding
block of target decorations are jointly monic, by testing with points
and strings of length one. Repeat this argument for each such family
using joint injectivity on vertices. A family into points can be
jointly monic only on a point.
\item Take the atoms of Hadzihasanovic with the cartesian maps of
Chanavat and Hadzihasanovic. Such a map of regular directed complexes
admits cartesian lifts in the underlying face orders. Below each face
\(u\), the faces mapping below or to a given \(v\le f(u)\) have a
greatest member mapping to \(v\). In this example all references to
\cite{ChanavatHadzihasanovic2026} are to \href{https://arxiv.org/abs/2407.06285v3}{arXiv:2407.06285v3}.

By Propositions~1.5 and~1.17 a map factors as a collapse followed
by an inclusion. Collapses split and are determined by their sections,
so the criterion above applies. Every monomorphism is an inclusion
up to isomorphism. Its image is the principal ideal of the image
of the greatest face, by closedness. Conversely every principal
ideal is an atom and its inclusion is cartesian. This is the subobject
calculation in the proof of Proposition~3.12. The order complex is
a PL ball with boundary the order complex of the proper faces
\cite[Propositions~10.2.20 and~10.3.2 and Corollary~10.3.3]{Hadzihasanovic2024}.

The test property follows from Proposition~3.9. The point is terminal.
For the local assertion the exact cylinder of Proposition~3.6 is
the Gray product \(I\otimes-\) with the directed interval. For instance,
it takes the boundary of a representable into the cylinder as the
union of the products with its proper faces. Intersections are accounted
for by the common subfaces, since the underlying order of a Gray
product is the product order. Together with preservation of colimits
and the skeletal attachments this gives preservation of monomorphisms.
The endpoints are disjoint by projection to \(I\), and projection
back to the argument retracts each endpoint. The cylinder projection
on any representable is a map between representables, hence a weak
equivalence by their terminal objects in the categories of elements.
This is the cylinder criterion of
\cite[Corollaire~8.2.16]{Cisinski2006} for a regular skeletal category.
\end{enumerate}

The question about finite products can be decided on small faces.
Take two directed paths of lengths two and three, with common endpoints
and otherwise disjoint. They are round molecules with matching
boundaries. Adjoin a two-cell between them
\cite[Sections~3.2.5, 3.3.2 and 3.3.9--3.3.12]{Hadzihasanovic2024}.
For an element \(x\) on this pentagonal atom write the edge restrictions
in path order. Choosing the first path positively gives
\[
 \begin{array}{ccccc}
 &&p&&\\
 &\scriptstyle\nearrow\,e_1&&\scriptstyle e_2\,\searrow&\\
 s&&&&t\\
 &\scriptstyle\searrow\,f_1&&\scriptstyle f_3\,\nearrow&\\
 &q&\xrightarrow{f_2}&r&
 \end{array}
 \qquad
 d[x]=[e_1]+[e_2]-[f_1]-[f_2]-[f_3].
\]
Both paths have boundary \([t]-[s]\), with vertices understood as
restrictions and degenerate edges counted as zero.

Count strict steps in a longest chain of subobjects. This height and
the number of maximal proper subobjects are invariant under equivalence.
In a product, monicity is coordinatewise, as one sees by testing one
factor at a time with identities in the others. Subobject orders are
therefore products, and both counts add. In \(\Delta,\square,\bigcirc\)
the height is the dimension. The subobjects are non-empty faces of
a simplex, faces of a cube, or the globe itself with two faces in
each smaller dimension, by the globular identities. Each interval
has two vertices. In height two the possible numbers of maximal proper
faces are thus three, four or two for a single positive dimension,
and four for two intervals. The pentagon has five.

Even among strict test categories example~\textup{(1)} lies outside
all those products. It has just one isomorphism class in height one.
A product of \(r\) factors has \(r\), so only one factor could work.
The four edges of the square force that factor to be \(\square\).
Yet the square has five maps to the interval in \textup{(1)},
namely \(0,1,x,y,\max(x,y)\), and only the first four in \(\square\).

Both arguments distinguish even the ordinary categories of presheaves
before localization. In the indexing categories an idempotent \(mq\)
with \(m\) monic and \(q\) split epic satisfies \(qm=1\), by cancellation.
Thus idempotents split. The presheaves \(P\) for which
\(\operatorname{Hom}(P,-)\) preserves all small colimits are exactly
the retracts of representables. Indeed the identity of \(P\) factors
through a term of its canonical colimit over elements, and conversely
evaluation preserves colimits, as do its retracts. These objects
therefore recover the indexing category up to equivalence.

\emph{Where strictness enters.}
Let \(i\colon\Delta\hookrightarrow A\) include the simplices in the
category of atoms. Proposition~3.26 of
\cite[p.~27 of arXiv v3]{ChanavatHadzihasanovic2026} asserts strictness.
The first step of its proof compares simplicial subdivision of
\(i^*X\) with atom subdivision of \(X\) for every \(X\). Here is a
limit on this step. Take \(X=h_D\) for the two-globe, with two parallel
edges \(s\rightrightarrows t\) and a two-cell between them.
A simplex mapping to \(D\) collapses onto a face. If the face were
\(D\), a section would exhibit \(D\) as a subobject of a simplex.
Every such subobject is a simplex, since the faces are the non-empty
subsets of its vertices. The two-globe has only two vertices.
Thus every simplex lands in one of the two edges. Their intersection
consists of the two vertices, so full faithfulness gives
\[
 i^*h_D\cong\Delta[1]\amalg_{\partial\Delta[1]}\Delta[1].
\]
Its subdivision is a circle. Atom subdivision of \(h_D\) is the
nerve of the face order of \(D\), a triangulated disk.

For fibrant \(X\) the comparison does follow from Proposition~3.25.
The counit \(i_!i^*X\to X\) is then a weak equivalence, since every
simplicial set is cofibrant. Atom subdivision preserves this equivalence
by Proposition~3.12, since all diagrammatic sets are cofibrant, and
its composite with \(i_!\) is simplicial subdivision. A product of
fibrant objects is fibrant. For arbitrary inputs the same argument
would still require a comparison of \(R(X\times Y)\) with
\(RX\times RY\) for fibrant replacement \(R\).
Theorem~3.23 separately identifies the Gray product up to homotopy
with the product, using the product of the underlying orders on atoms
and passage to colimits. Hence the projection pair
\(X\otimes Y\to X\times Y\) of Corollary~3.27 gives a weak equivalence
for fibrant inputs, when the target computes the derived product.
The two-globe leaves strictness and the unrestricted conclusion of
that corollary undecided. The test property and the integral boundary
calculation above are independent of this step.

\sourcecredit{The pentagon, the comparison of presheaf categories and the
argument with sections are due to Codex (OpenAI GPT-6.3 Astra, Ultra).
The two-globe test of the subdivision comparison and the count for the
two cube categories were worked out separately by Codex
for this volume.}
\end{example}

On scan~131 he asks for conditions under which such a category is a test category, and he supposes that degeneracies are necessary. They are. If all arrows of an Eilenberg--Zilber category are monomorphisms and \(a\) is an object of the smallest dimension, then \(A/a\) is equivalent to the category with one arrow. So \(A\) is not a local test category.

On scan~23 he had tried to characterize the trinity in another way.

\begin{correction}\label{corr:vi4-fin-series}
On scan~23 of cote~134-5 Grothendieck explains the special position of the simplices, the cubes and the hemispheres by means of regular cell decompositions of spheres. He considers a series that contains one regular cell decomposition \(S_n\) of the \(n\)-sphere for every \(n\ge0\), such that for every cell of \(S_n\) the induced decomposition of its boundary sphere belongs again to the series, up to isomorphism. He writes that it should not be hard to show that there are only three such series, in which the two-dimensional cells are bigons, triangles and squares. This is not correct. Let \(k\ge2\), let \(S_0\) consist of two points, let \(S_1\) be the polygon with \(k\) vertices and \(k\) edges, and for \(n\ge2\) let \(S_n\) arise from \(S_{n-1}\) by the attachment of two \(n\)-cells along \(S_{n-1}\). All cells of \(S_n\) of dimension \(m\ge1\) have the boundary \(S_{m-1}\). So there is such a series for every \(k\), and for \(k\ge5\) its two-dimensional cells are none of the three. The case \(k=3\) is a second series whose two-dimensional cells are triangles.
\end{correction}

In the same way one can continue every finite piece of a series, for instance the one that ends with the boundary of the dodecahedron. If one asks in addition that the decompositions are as symmetric as regular polytopes, one obtains the regular families of Corollary~\ref{cor:vi5-regular-families}. The simplices, the cubes and the hemispheres are among them, but there are infinitely many others.

\section{Other questions}\label{sec:vi4-fin-residual}

On the last two pages of the review there are some shorter questions (scans~132--133).

\subsection*{Shapes without degeneracies}

The category \(\Delta_{\mathrm{inj}}\) of the simplices without degeneracies is a weak test category (Proposition~\ref{prop:vi4-simplices-test}). On scan~132 he proposes to prove this, and considers proving the corresponding statements for \(\square_{\mathrm{inj}}\) and \(\bigcirc_{\mathrm{inj}}\).

\begin{correction}\label{corr:vi4-fin-semi-cubical-globular}
The categories \(\square_{\mathrm{inj}}\) and \(\bigcirc_{\mathrm{inj}}\) are not weak test categories. They are not even aspheric.
\end{correction}

This follows from the next proposition. There are other infinite families of regular shapes (Section~\ref{subsec:vi5-regular-families}). Among the categories that one obtains from all these families only \(\Delta_{\mathrm{inj}}\) is a weak test category (Proposition~\ref{prop:vi5-regular-families-test}). If one constructs \(\Theta\) and the categories \(\Theta_n\), \(n\ge1\), from \(\Delta_{\mathrm{inj}}\) instead of \(\Delta\), one also obtains weak test categories \cite[Examples~5.8 and~5.12]{CisinskiMaltsiniotis2011}.

The introduction of the same paper also describes the category
with all monomorphisms of \(\Theta\) as a weak test category.
Here is the distinction and the argument for this larger category
(Claude Opus~5.6, Anthropic, effort max).

An arrow from \([m;a_1,\ldots,a_m]\) to \([n;b_1,\ldots,b_n]\)
consists of a nondecreasing map \(g\colon[m]\to[n]\)
and arrows \(a_i\to b_j\) for \(g(i-1)<j\le g(i)\)
\cite[Example~4.4]{CisinskiMaltsiniotis2011}.
A nonempty family of arrows with common source is jointly monic
if and only if its ordinal maps together separate consecutive vertices
and, for each \(i\), all the components out of \(a_i\) together are
jointly monic. Indeed, maps from \([0]\) test the first condition,
and maps from \([1;c]\) over the edge \(i-1,i\) test the second.
Conversely the composites first determine the ordinal map, by
monotonicity, and then each component. Thus the arrow
\[
 [1;[1]]\longrightarrow [2;[1],[0]]
\]
taking the two vertices to \(0,2\), with components the identity and
the map to \([0]\), is monic. Its second component is not injective,
so this arrow does not occur in the construction with \(\Delta_{\mathrm{inj}}\).

The d\'ecalage \(D\) on \(\Theta\) replaces each \(a_i\) by
\(D(a_i)\) and appends \([0]\). It preserves nonempty jointly
monic families. Indeed the old edges satisfy the criterion by
induction on the height of the source. The new edge reaches the
new last vertex and has an identity among its components
\cite[(5.4.1)--(5.4.5)]{CisinskiMaltsiniotis2011}.
This also starts the induction at \([0]\).
Both the inclusion into \(D\) and its last vertex are monic.
Separation passes to the subcategory of monomorphisms. In the
cartesian square for the inclusion, the induced arrow to the pullback
is monic as soon as its composite with a projection is monic.
Disjointness from the last vertex is inherited. Now apply
\cite[3.3, Proposition~3.11 and Example~5.12]{CisinskiMaltsiniotis2011}.

\begin{proposition}\label{prop:vi4-fin-without-degeneracies}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|{\bigcirc}_{\mathrm{inj}}|\) has the homotopy type of the wedge of one sphere \(S^n\) for each \(n\ge1\).
\item \(|\square_{\mathrm{inj}}|\) has the homotopy type of the loop space \(\Omega S^2\).
\item Let \(\square_{\mathrm{inj}}^{\Sigma}\) be the category that is obtained from \(\square_{\mathrm{inj}}\) by adding the permutations of the coordinates. Then \(|\square_{\mathrm{inj}}^{\Sigma}|\) has the homotopy type of \(\Omega^\infty\Sigma^\infty S^1\).
\end{enumerate}
\end{proposition}

\sourcecredit{For (b) see Fenn, Rourke and Sanderson
\cite[Proposition~3.3]{FennRourkeSanderson2004}. Part~(c) is the
two-label case of Shulman's question \cite{MO496911}.
The argument of Claude Opus~5.6 (Anthropic, effort max) reduces it
to Schlichtkrull's homotopy symmetric product.}

\begin{proof}
In (a) and~(b) the space is the realization of the final presheaf. It is a CW complex with one cell in every dimension.
Indeed, in either category the slice at a shape is the poset of its
nonempty faces. Its nerve subdivides the closed cell, with the
proper faces giving its boundary. The last shape of a chain in the
nerve specifies just such a subdivided cell. Gluing along the faces
recovers the whole nerve, with the face identifications of the
final presheaf.

(a) The two hemispheres in the boundary of the \(n\)-cell are both attached by the characteristic map of the \((n-1)\)-cell. So the attaching map of the \(n\)-cell factors through a ball and is homotopic to a constant map. Therefore the \(n\)-th skeleton is homotopy equivalent to the wedge of the previous one and of~\(S^n\). Choose the null homotopies based at
the unique vertex by contracting the ball to a vertex. The resulting
equivalences can be taken to extend those on the preceding skeleta.
Passing to the union along the cellular inclusions gives~(a).

(b) The space is the quotient of the disjoint union of the cubes \([0,1]^n\) by the relation that a coordinate may be left out if it is \(0\) or~\(1\). This is the reduced product space of James for the circle \([0,1]/\{0,1\}\), and it has the homotopy type of the loop space of the suspension of the circle \cite[Theorem~5.13]{James1955}.

(c) An arrow \([1]^S\to[1]^T\) of \(\square_{\mathrm{inj}}^{\Sigma}\), for finite sets \(S\) and \(T\), consists of an injection \(j\colon S\to T\) and a map \(T\setminus j(S)\to\{0,1\}\). Let \(Z\) be the category with two objects \(*\) and \(x\) and with two arrows \(*\to x\), apart from the identities. Its realization is a circle. Consider the category \(\mathcal Z\) whose objects are the pairs \((S,z)\) of a finite set \(S\) and a map \(z\) from \(S\) to the objects of~\(Z\). An arrow \((S,z)\to(T,w)\) is an injection \(j\colon S\to T\) together with an arrow \(z(s)\to w(j(s))\) for every \(s\in S\) and an arrow \(*\to w(t)\) for every \(t\in T\setminus j(S)\). The objects with the constant value \(z=x\) form a full subcategory, which is equivalent to \(\square_{\mathrm{inj}}^{\Sigma}\). Its inclusion has a right adjoint, which maps \((S,z)\) to the set of the \(s\) with \(z(s)=x\).
Indeed, an arrow from a constant \(x\)-family must land on the
\(x\)-positions. On all unused positions marked \(*\) there is only
the identity. The remaining choices are exactly the labels on the
complement in the set of \(x\)-positions. So the two categories have the same homotopy type.

On the other hand \(\mathcal Z\) is the category over the category \(\mathcal I\) of finite sets and injections that belongs to the functor \(S\mapsto Z^S\). Here an injection \(S\to T\) extends a family by the value~\(*\).
By Thomason's homotopy colimit theorem
\cite{Thomason1979} its classifying space has the homotopy type
\[
 \operatorname{hocolim}_{S\in\mathcal I}|Z|^S .
\]
This is Schlichtkrull's homotopy infinite symmetric product, with
base point \(*\). His theorem identifies its \emph{group completion}
with \(\Omega^\infty\Sigma^\infty|Z|\) for a based CW complex
\cite[Theorem~1.3, pp.~1964 and 1971--1972]{Schlichtkrull2007}.
Here \(|Z|\) is a connected graph. Every tuple can be joined
to the tuple of base points, which comes from the empty set.
Thus the monoid is connected and the group completion map is
already an equivalence.
\end{proof}

The same argument works with \(k\ge1\) labels.
Give \(Z\) precisely \(k\) arrows from \(*\) to \(x\).
Collapsing one edge gives a bouquet \(Y\) of \(k-1\) circles.
The two categories of injections with labelled complement,
ordered and unordered, are \(\mathrm{OI}_k\) and \(\mathrm{FI}_k\)
in the terminology of Sam and Snowden
\cite[\S7.1]{SamSnowden2017}. Thus
\[
 |\mathrm{OI}_k|\simeq\Omega\Sigma Y,\qquad
 |\mathrm{FI}_k|\simeq\Omega^\infty\Sigma^\infty Y.
\]
For the first formula use order-preserving injections throughout,
including in the right adjoint, which takes a subset with its induced
order. In the diagram of powers of \(|Z|\), the maps to the
\(n\)-th term from smaller sets insert base points. The colimit
over proper injections into a fixed \(n\)-element ordered set
is the union of the coordinate subspaces with at least one base
point. Indeed, these injections, up to ordered isomorphism,
are indexed by the proper subsets, and intersections correspond
to intersections of subsets. The union is a subcomplex. Thus
adjoining the terms by length uses pushouts along cofibrations,
which compute homotopy pushouts. The length filtration also consists of subcomplexes, so the passage
to the union computes the sequential homotopy colimit. Hence the
ordinary colimit computes the homotopy colimit. It consists of words with base points
deleted. This gives the James construction as in~(b), and the collapse
of one edge is a based homotopy equivalence.

For the second formula Dmitri Pavlov observed in a comment on
\cite{MO496911} that counting the new labels maps the fundamental
group onto the kernel of the sum \(\Z^k\to\Z\).
In fact this map is an isomorphism. Counts add under composition,
and the loops going out from the empty set by one label and back
by another give all differences of basis vectors. The second formula
makes the group free abelian of rank \(k-1\), since the first stable
homotopy group of a bouquet of \(k-1\) circles is \(\Z^{k-1}\).
For \(k=0\) the graph is disconnected. Only bijections remain in
the unordered category, giving the disjoint union of the classifying
spaces of the symmetric groups, as in Shulman's question.

\subsection*{Functors between simplices, cubes and hemispheres}

On scan~133 he expects that \(\bigcirc\) is a strict test category and even a contractor. He suggests constructing test functors from each of the three categories \(\Delta\), \(\square\), \(\bigcirc\) to the presheaves on the two others.
Here \(\square\) has faces and projections only, as distinct from the
category with diagonals in \cite[scan~50]{GrothCote134-3}.
Only one of the six directions works. By
Proposition~\ref{prop:vi4-three-categories} the functor
\[
  \square\longrightarrow\PSh(\Delta),\qquad
  [1]^m\longmapsto N([1]^m)=(\Delta^1)^m
\]
is a test functor. The left adjoint of the associated \(i^*\) goes from cubical
to simplicial sets. This does not supply a test functor in the reverse
direction. Indeed, the associated functor \(i^*\) of any test functor
preserves products and, by Proposition~\ref{prop:vi4-as-type}(b),
preserves homotopy types naturally. The square of the representable
cubical interval has type \(S^2\vee S^1\), whereas the square of an
aspheric simplicial set is aspheric. This rules out
\(\Delta\to\PSh(\square)\). For the four cases involving
hemispheres see Proposition~\ref{prop:vi4-three-categories}(b). In particular
\(\bigcirc\) is neither a weak test category nor a contractor
(Theorem~\ref{thm:vi4-hemispheres} and
Proposition~\ref{prop:vi4-co-contractor}).

\emph{The two nerves.} There is a distinction between \(N(C)\) and \(i_\Delta^*(C)\).
In fact neither \(C\mapsto i_\Delta^*(C)\) on cubes nor
\(C\mapsto i_\square^*(C)\) on simplices works. To check this, let
\(B\) be the target indexing category, \(o\) its point and \(d\)
its interval. The vertices of \(i_B^*(C)\) are the functors
\(B/o\to C\). They are constant, since every object of \(B\)
has maps both ways to \(o\) and \(C\) is an ordered set.
Any two of these vertices \(v,w\) are joined by an edge in
\emph{each} direction. For the edge from \(v\) to \(w\), assign
to an object \(u\) of \(B/d\) the value \(v\) or \(w\) if \(u\)
is constant at \(0\) or \(1\), respectively, and the last element
of \(C\) otherwise. This is functorial since precomposition preserves
each constant value.

Every map from this presheaf to the representable \(d\) therefore
identifies all vertices. It is constant, since an arrow to \(d\) in
\(B\) is determined by its values at the vertices. Thus, naturally in~\(C\),
\[
 \Hom_{\PSh(B)}(i_B^*(C),d)=\{0,1\}.
\]
The right adjoint associated to each proposed functor therefore takes
\(d\) to a disjoint sum of two final presheaves, although
\(d\) itself is aspheric. Theorem~\ref{thm:vi4-key} concerns functors
into \(\Cat\). It does not assert that a subsequent application of
\(i_B^*\) preserves the test functor condition.

\subsection*{Ordered sets}

Let \(A\) be a weak test category and \(M\) a full subcategory of \(\Cat\) that contains \(A/F\) for all presheaves \(F\) on~\(A\). Then \(M\) is a modelizer (Section~\ref{sec:vi4-ordered}). On typescript pp.~74 and~78 \cite[scans~75 and~79]{GrothCote134-3} Grothendieck proposes this method for the category \((\mathrm{Ord})\) of ordered sets. Proposition~\ref{prop:vi4-finite-subsets} supplies the weak test category that he needed. On scan~133 he asks whether such a modelizing structure comes from an asphericity structure, or even from a contractibility structure.

\begin{proposition}\label{prop:vi4-fin-ord-contractibility}
Let \(A\) and \(M\) be as above, and let \(M_a\) be the class of the aspheric categories in~\(M\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(M_a\) is an asphericity structure on \(M\), and its weak equivalences are the functors in \(M\) that are weak equivalences in~\(\Cat\).
\item If \(M\) is stable under finite products in \(\Cat\), then \(M_a\) is generated by a contractibility structure. For the category \((\mathrm{Ord})\) of ordered sets and the category \((\mathrm{Preord})\) of preordered sets this is the contractibility structure that is generated by the interval~\([1]\).
\item Without this hypothesis the last assertion is not true in general. If \(A\) is the ordered set \(J\) of the finite non-empty subsets of an infinite set and \(M\) consists of the ordered sets \(J/F\), then \(M\) lacks some binary products, so that there are no homotopy relations on \(M\) in the sense of Definition~\ref{def:vi4-co-homotopy}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let \(j\colon A\to M\) be the functor \(a\mapsto A/a\). The category \(A/a\) has a final object. For \(X\in M\) the presheaf \(a\mapsto\Hom(A/a,X)\) is \(i_A^*(X)\), and \(A/i_A^*(X)\to X\) is a weak equivalence by Theorem~\ref{thm:vi4-weak-test}. So \(j\) is an aspheric functor for \(M_a\), and the homotopy type of \(X\) in the sense of this structure is~\(|X|\).

(b) As the products are those of \(\Cat\), the structure is totally aspheric. By Proposition~\ref{prop:vi4-as-generated} it suffices to show that all categories \(C\) in \(M\) with a final object \(c\) are contractible for the homotopy relation that is generated by the intervals with objects in~\(M_a\). There is an arrow \(f\colon b\to a\) in \(A\) that is not a split epimorphism. Otherwise \(A\) would be a groupoid, all functors \(A/a\to[1]\) would be constant, and \(i_A^*([1])\) would be the sum of two final presheaves, which is not aspheric. Let \(I=A/a\). The objects \((d,u)\) of \(I\) for which \(u\) is not a split epimorphism form a sieve. So there is a functor \(\chi\colon I\to[1]\) that has the value \(0\) on them and the value \(1\) on the other objects. The category \(I\) with its objects \((b,f)\) and \((a,1)\) is an interval with an aspheric object. The composite of \(\chi\times C\) and the functor \([1]\times C\to C\) with the restrictions \(\id_C\) and the constant functor \(c\) is a homotopy from the identity of \(C\) to a constant functor.
Both its source \(I\times C\) and its target lie in \(M\), so the
composite belongs to \(M\) by fullness. No assumption on
\([1]\in M\) is needed. In particular the functor \(j\) in~(a)
has contractible values.

For \((\mathrm{Ord})\) and \((\mathrm{Preord})\) we take \([1]\) itself in place of~\(I\). So the contractibility structure that is generated by \([1]\) contains all \([n]\). As the inclusion of \(\Delta\) is aspheric, the asphericity structure that it generates is \(M_a\), and by Theorem~\ref{thm:vi4-as-recover}(b) there is only one contractibility structure with this property.
One can also see the equality of the relations directly. In an
aspheric ordered or preordered set, any two points are joined by
a finite zigzag of comparable pairs. Restriction to those pairs
writes each elementary homotopy as a chain of \([1]\)-homotopies
in either direction.

(c) Let \(e\) be the set of the non-empty subsets of \(\{1\}\), and \(X\) that of the non-empty subsets of \(\{1,2\}\). Choose \(1,2\) distinct in the infinite set. These are the categories of elements of the presheaves represented by the two subsets, up to isomorphism. Suppose that \(P=J/F\) is a product of \(X\) with itself in~\(M\). The number of its elements is the number of the maps \(e\to P\), that is, \(3^2=9\). A non-decreasing map from \(X\) to an ordered set \(Q\) is given by an element \(q\), the image of \(\{1,2\}\), and two elements \(\le q\). So the number of these maps is \(\sum_q|Q_{\le q}|^2\). For \(Q=X\) this is \(1+1+9=11\), and hence
\[
  \sum_{q\in P}|P_{\le q}|^2=11^2=121.
\]
For \(q=(T,\varphi)\) the set \(P_{\le q}\) is isomorphic to the set of the non-empty subsets of~\(T\). So \(|P_{\le q}|\) is \(1\), \(3\) or~\(7\). Let \(c_1,c_3,c_7\) be the numbers of the elements of the three kinds. From \(c_1+c_3+c_7=9\) and \(c_1+9c_3+49c_7=121\) we obtain \(c_3+6c_7=14\), so \((c_1,c_3,c_7)\) is \((0,8,1)\) or \((5,2,2)\). But \(c_1\ne0\), since \(P\) has a minimal element, and \(c_3\ge3\) if \(c_7\ne0\), since a set with three elements has three subsets with two elements.
\end{proof}

\subsection*{Total asphericity}

At last he asks whether total \(\underline W\)-asphericity depends on the basic localizer \(\underline W\) at all, or whether it is perhaps equivalent to total \(0\)-connectedness (scan~133). It does depend on~\(\underline W\). For \(n\ge1\) the category \(\Delta_{\le n}\) is totally \(W_{n-1}\)-aspheric, but not totally \(W_n\)-aspheric (Proposition~\ref{prop:vi4-bl-truncated}).

Here is the comparison on a single category with finite products,
as asked on scan~133. Take \(M=\PSh(\Delta_{\le1})\), the category
of directed graphs with a specified identity loop at each vertex.
Use the Yoneda functor for both structures, as in
Example~\ref{ex:vi4-as-examples}(a) and
\cite[scan~74]{GrothCote134-5}, \cite[Proposition~4.4.2]{Malt2020}.
Take \(W=W_1\subset W'=W_0\).
Both satisfy his condition Loc~4, since every functor in \(W_0\)
induces a bijection on connected components.
A graph is \(W'\)-aspheric just when it is connected.
Products of connected graphs are connected, since a path can be
followed one coordinate at a time using the specified loops.
The final graph is connected too.

For \(W\) each representable is still aspheric. The square of the
representable edge has four vertices and five nonidentity edges,
including the diagonal. Its realization is a graph, since no
triangles are present. Its fundamental group is free of rank two.
Thus the \(W\)-structure fails total asphericity although its
\(W'\)-structure has it.

\Needspace{9\baselineskip}
\section{The questions and their answers}\label{sec:vi4-fin-answers}

All scans are those of cote~134-5.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.09\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
23 & There are only three series of regular cell decompositions of the spheres that are stable under passage to the boundaries of cells & False: Correction~\ref{corr:vi4-fin-series}. \\ \addlinespace[0.35em]
125 & A sieve that contains a strictly epimorphic sieve need not be strictly epimorphic. For universally strictly epimorphic sieves it is & True: Example~\ref{ex:vi4-fin-sieve-enlargement}, Proposition~\ref{prop:vi4-fin-strict-gen}(a). \\ \addlinespace[0.35em]
126 & Four equivalent conditions for strictly generating subcategories; larger subcategories are again strictly generating & True: Proposition~\ref{prop:vi4-fin-strict-gen}. \\ \addlinespace[0.35em]
127 & Simplicial sets of finite presentation have exactly the homotopy types of the finite triangulated spaces & True: Theorem~\ref{thm:vi4-fin-products}(a). \\ \addlinespace[0.35em]
127 & Every quotient of a simplex is a simplex & False: Correction~\ref{corr:vi4-fin-simplex-quotients}. \\ \addlinespace[0.35em]
127 & Is there a canonical triangulation of the realization of a simplicial set? & Yes, by the ordered set of the non-degenerate simplices of its subdivision. This is the desingularization of the double subdivision. The homeomorphisms cannot be natural (Section~\ref{sec:vi4-fin-all-types}). \\ \addlinespace[0.35em]
127 & The presheaves of finite presentation are the finite colimits of representable ones, and \(\PSh(A)_{\mathrm{fp}}\) is the solution of the \(2\)-universal problem of adding finite direct limits to \(A\) & True: Proposition~\ref{prop:vi4-fin-fp-characterization}. \\ \addlinespace[0.35em]
127--128 & Under which conditions on \(A\) do all presheaves of finite presentation have finite homotopy types? & For Eilenberg--Zilber categories with finitely many subobjects and automorphisms of every object: if and only if all quotients of representable presheaves by groups of automorphisms are aspheric (Theorem~\ref{thm:vi4-fin-ez-finite-cw}). \\ \addlinespace[0.35em]
128 & There are strict test categories for which this is not so & True: Proposition~\ref{prop:vi4-fin-eg-counterexample}. \\ \addlinespace[0.35em]
128 & It suffices that every quotient of a representable presheaf is representable and that every object has only finitely many sieves & True, but no test category has these two properties: Proposition~\ref{prop:vi4-fin-two-conditions}. \\ \addlinespace[0.35em]
128 & All finite homotopy types occur if there is a perfect test functor from \(\Delta\) to \(\PSh(A)\) with values of finite presentation & True, and less is sufficient: Theorem~\ref{thm:vi4-co-perfect}(a). \\ \addlinespace[0.35em]
129 & For the cubes, the hemispheres and the finite products of the three categories the presheaves of finite presentation have exactly the finite homotopy types & True if at least one factor is not \(\bigcirc\), false for \(\bigcirc^n\): Theorem~\ref{thm:vi4-fin-products}. \\ \addlinespace[0.35em]
129--131 & Are there boundary operations with signs that give the homology for more general categories? & Yes, if one divides by the degenerate elements: Theorem~\ref{thm:vi4-fin-cellular-boundary}. Without this it is false for cubes and hemispheres: Correction~\ref{corr:vi4-fin-unnormalized-chains}. \\ \addlinespace[0.35em]
131 & Does one need degeneracies to obtain a test category? & Yes: Section~\ref{sec:vi4-fin-boundary}. \\ \addlinespace[0.35em]
132 & The orientations have to be stable under isomorphisms & One can avoid this. Then one obtains the rational homology, and the integral homology if the automorphisms act freely: Proposition~\ref{prop:vi4-fin-orientations}. \\ \addlinespace[0.35em]
131--132 & Do boundary operations single out the trinity and its finite products? & No. Cubes with one connection are strict and the pentagonal atom has five edges (Example~\ref{ex:vi4-fin-beyond-trinity}). Moreover \(\bigcirc\) is not a test category. \\ \addlinespace[0.35em]
132 & Are \(\square_{\mathrm{inj}}\) and \(\bigcirc_{\mathrm{inj}}\) weak test categories? & No: Correction~\ref{corr:vi4-fin-semi-cubical-globular}. Their homotopy types are those of \(\Omega S^2\) and of a wedge of spheres: Proposition~\ref{prop:vi4-fin-without-degeneracies}. \\ \addlinespace[0.35em]
133 & Is \(\bigcirc\) a strict test category, or a contractor? & No: Theorem~\ref{thm:vi4-hemispheres}. \\ \addlinespace[0.35em]
133 & Test functors between \(\Delta\), \(\square\) and \(\bigcirc\), six cases & Only cubes to simplicial sets. See Proposition~\ref{prop:vi4-three-categories} and Section~\ref{sec:vi4-fin-residual}. \\ \addlinespace[0.35em]
133 & Is the ordered set of the finite non-empty subsets of an infinite set a weak test category? & Yes: Proposition~\ref{prop:vi4-finite-subsets}. \\ \addlinespace[0.35em]
133 & Does the modelizing structure of \((\mathrm{Ord})\), or that of a full subcategory of \(\Cat\) as on page~74 of his typescript, come from an asphericity structure or from a contractibility structure? & From an asphericity structure always. From a contractibility structure if there are finite products as in \(\Cat\), in particular for \((\mathrm{Ord})\), but not always: Proposition~\ref{prop:vi4-fin-ord-contractibility}. \\ \addlinespace[0.35em]
133 & Is total \(\underline W\)-asphericity independent of \(\underline W\)? & No: \(\Delta_{\le n}\) is totally \(W_{n-1}\)-aspheric and not totally \(W_n\)-aspheric (Proposition~\ref{prop:vi4-bl-truncated}). \\ \addlinespace[0.7em]
--- & Can a test category be finite? Can a monoid that is a test category be finitely generated, or finitely presented? \cite[Remark~5.16]{CarcaciaCampos2026} & No finite category is a weak test category: Corollary~\ref{cor:vi4-fin-no-finite-test}. There is a finitely presented monoid that is a strict test category: Theorem~\ref{thm:vi4-fin-fp-test-monoid}. \\
\end{longtable}}

%% file: 14_lifting.tex
\chapter{Shapes, lifting, and model structures on presheaves}
\label{ch:vi5-lifting}

\section{The question}
\label{sec:vi5-lifting-overview}

Beside \emph{Pursuing Stacks} Grothendieck made notes on single problems that came up in the manuscript. This chapter takes up four sets of such notes, cotes~104, 105 (scans~2--40), 106, and~108 \cite{GrothCote104,GrothCote105,GrothCote106,GrothCote108}, and some comments on cubical sets in cote~109 \cite{GrothCote109}. The first test categories that one meets consist of geometric shapes: simplices, cubes, hemispheres. The presheaves on a test category can be treated like spaces once one has a good notion of fibration, and fibrations are defined by lifting properties. The notes ask how far these two observations go.

\begin{enumerate}
\item Which categories are categories of shapes? A simplex can be described by the ordered set of its faces, together with an identification of every face with a standard simplex. Is there a similar description for other shapes, and are there other infinite families besides simplices, cubes, and hemispheres (cote~104)?
\item Can one recognize aspheric categories, and proper and smooth functors, by lifting properties (cotes~105 and~108)?
\item Let \(W\) be a class of weak equivalences in a category of presheaves. Is there a closed model structure with these weak equivalences and with the monomorphisms as cofibrations (cote~105)?
\item In a category with cofibrations and weak equivalences, can one describe the localization by fractions, without passing to homotopy classes of morphisms (cote~106)?
\end{enumerate}
Cote~108 is a list of seventeen points that he wants to take up later. The table at the end of the chapter says where each of them is treated in this tome. Those that belong to no other chapter are treated here.

\subsection*{What was known}

The regular polytopes were classified by Schl\"afli, see Coxeter's book \cite{Coxeter1973}. Ordered sets with the combinatorial properties of the faces of a regular polytope are the subject of \cite{McMullenSchulte2002}, and cell complexes with a transitive group are studied in \cite{Davis1987Regular}. The ordered sets that belong to regular cell complexes were characterized by Bj\"orner \cite{Bjorner1984}. A category as in the first question is today called a direct category, if there are no infinite descending chains, and it is a special case of the categories of Reedy.

Closed model structures were introduced by Quillen \cite{Quillen1967}. Cisinski answered the third question \cite{Cisinski2002,Cisinski2006}. A class \(W\) of morphisms of presheaves belongs to a closed model structure as in the question, generated by a set, if and only if it is an accessible localizer (see Theorem~\ref{thm:vi5-given-w}). A more general existence theorem of Smith was published by Beke \cite{Beke2000}. For the fourth question there was Brown's description of the localization by fractions after dividing by homotopy \cite[Theorem~1, p.~425]{KBrown1973}. Descriptions without homotopies were found later, by Thomas \cite{Thomas2012} for the localization in the usual sense, and by Cisinski \cite{Cisinski2010K,Cisinski2019} and others for the localization in the sense of \(\infty\)-categories.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Shapes} (Section~\ref{sec:vi5-globular-pinned}). Let \(M\) be a category in which every morphism is a monomorphism and every endomorphism is an identity. Then \(M\) can be reconstructed from the ordered sets of subobjects of its objects, with the identifications between them, and every system of such data comes from a category~\(M\) (Theorem~\ref{thm:vi5-pinned-models}).
\item \emph{Infinite families} (Section~\ref{sec:vi5-globular-pinned}). Suppose that there is one shape in every dimension, that the boundary of each shape is a subdivision of a sphere that is regular in the sense of the regular polyhedra, and that the faces belong to the family again. Such a family is given by integers \(p_1,p_2,\dots\ge2\). If all \(p_i\) are at least~\(3\), one obtains only simplices and cubes. If the value~\(2\) is allowed, there are others, among them the hemispheres, and we determine all of them (Corollary~\ref{cor:vi5-regular-families}). In each family the identifications of the faces can be chosen in a compatible way, which is what he wants most (Theorem~\ref{thm:vi5-coxeter-pinning}).
\item \emph{Homotopy types} (Section~\ref{sec:vi5-globular-pinned}). The presheaves on \(\Delta_{\mathrm{inj}}\) are models for all homotopy types. Among the infinite families this is a property of the simplices alone, in the sense that no other family gives a weak test category (Proposition~\ref{prop:vi5-regular-families-test}). The presheaves on the category of cubes without degeneracies still have all homotopy types, but the final presheaf does not have that of a point. As soon as one \(p_i\) is~\(2\), there are homotopy types that do not occur.
\item \emph{Lifting properties} (Section~\ref{sec:vi5-lifting-tests-agenda}). A category is aspheric, and a functor is proper or smooth, if it has the lifting property with respect to certain inclusions of finite categories (Proposition~\ref{prop:vi5-finite-rlp-tests}). No lifting properties characterize these categories and functors, and there is no closed model structure on \(\Cat\) with the usual weak equivalences and with the fibrations that he considers (Proposition~\ref{prop:vi5-zigzag-product}).
\item \emph{Model structures} (Sections~\ref{sec:vi5-quillen-pairs-cisinski}--\ref{sec:vi5-small-object}). By lifting properties with respect to cylinders he constructs a class \(\widetilde W\), and he proves that it is contained in the given class~\(W\). He leaves open whether \(\widetilde W\) satisfies two out of three, and whether it is equal to~\(W\). For simplicial sets both are true. In general the first one can fail (Proposition~\ref{prop:vi5-m5-graphs}), and in the two cases that he has in mind the second one can fail (Correction~\ref{corr:vi5-tc0-counterexample}). Nevertheless there is a closed model structure with the weak equivalences \(W\) in these cases. We also prove his factorization theorem for a set of generating arrows (Theorem~\ref{thm:vi5-small-object-factorization}), and we answer his question whether one needs a set. The weak equivalences of a closed model structure are stable under retracts in every category, as he supposes in one place and doubts in another. They are strongly saturated if there are finite sums and products, but not in general (Proposition~\ref{prop:vi5-strong-saturation}, Counterexample~\ref{ce:vi5-not-strongly-saturated}).
\item \emph{Fractions} (Section~\ref{sec:vi5-cofibrant-fractions}). He gives two definitions of a category of fractions for a category with cofibrations in which all objects are cofibrant. Both of them give the localization, without a further condition and without passing to homotopy classes, and the nerves of his categories of fractions are the spaces of maps (Theorem~\ref{thm:vi5-roof-calculus}).
\item \emph{A list of questions} (Section~\ref{sec:vi5-cote108}). Does base change along a functor \(X'\to X\) respect the weak equivalences of \(\Cat\) if it does so for the functors \([0]\to[n]\to X\)? The answer is yes, and for simplicial sets it is a theorem of Rezk (Theorem~\ref{thm:vi5-base-change-simplices}). For a contractor \(A\) he asks what remains of the equivalence between \(\widehat A\) and \(\Cat\) if one inverts only the homotopisms. It is no longer an equivalence, for any \(A\) (Proposition~\ref{prop:vi5-contractor-homotopies}). His further questions, on contractible objects and on products, have answers that depend on~\(A\), and we give them for finite sets, for simplices, and for a category of cubes.
\item \emph{Cubical sets} (Section~\ref{sec:vi5-cubical}). Three pages of comments by Ronald Brown on the typescript (cote~109) compare cubical sets with simplicial sets. Several basic facts on cubical sets had no published proof at that time. We say what has become of the points that the comments describe as open.
\end{enumerate}
\section{Categories of shapes}
\label{sec:vi5-globular-pinned}

\subsection{Equivalences of \texorpdfstring{\(\infty\)}{infinity}-groupoids, one degree at a time}
\label{subsec:vi5-globular}

The first sheets of cote~104 (scans~2--6) are sketches: drawings of pasted cells, the inclusions between the categories of simplicial sets, of categories, of preordered and of ordered sets, lists of the cells of products and joins. Scan~5 treats one question. How does one see from the cells that a morphism of \(\infty\)-groupoids induces isomorphisms of the homotopy groups? Grothendieck writes down one condition for each dimension. For the first dimensions he notes what the condition says about the groups.

Let \(T\) be a contractible theory and \(f\colon X\to Y\) a map of \(T\)-models (Section~\ref{sec:vi4-weak-equivalences}). As there, \(x\sim y\) means that the cells \(x\) and \(y\) are homotopic. For \(i\ge1\) his condition is
\begin{itemize}[leftmargin=2.7em]
\item[\((C_i)\)] for all parallel \((i-1)\)-cells \(u,v\) of \(X\) and every \(i\)-cell \(w'\colon f(u)\to f(v)\) of \(Y\) there is an \(i\)-cell \(w\colon u\to v\) of \(X\) with \(f(w)\sim w'\).
\end{itemize}
He remarks that the equality \(f(w)=w'\) is not required. Let \((C_0)\) be the condition that for every vertex \(y\) of \(Y\) there are a vertex \(x\) of \(X\) and a \(1\)-cell \(f(x)\to y\). All these conditions together are the definition of a weak equivalence (Definition~\ref{def:vi4-weak-equivalence}), and by Ara's Theorem~\ref{thm:vi4-ara} they hold if and only if \(f\) induces bijections of all homotopy groups. Grothendieck's notes for the first dimensions say more, namely what each single condition means.

\begin{proposition}[His conditions, one degree at a time]
\label{prop:vi5-globular-differential}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \((C_0)\) holds if and only if \(\pi_0(X)\to\pi_0(Y)\) is surjective.
\item \((C_1)\) holds if and only if \(\pi_0(X)\to\pi_0(Y)\) is injective and \(\pi_1(X,x)\to\pi_1(Y,f(x))\) is surjective for every vertex \(x\) of~\(X\).
\item Let \(i\ge2\). Then \((C_i)\) holds if and only if, for every vertex \(x\) of~\(X\), the map \(\pi_{i-1}(X,x)\to\pi_{i-1}(Y,f(x))\) is injective and the map \(\pi_i(X,x)\to\pi_i(Y,f(x))\) is surjective.
\item If one asks in \((C_i)\) only that there be an \(i\)-cell \(u\to v\), the condition means that \(\pi_0(X)\to\pi_0(Y)\) is injective \textup{(}for \(i=1\)\textup{)}, or that \(\pi_{i-1}(X,x)\to\pi_{i-1}(Y,f(x))\) is injective for every vertex~\(x\) \textup{(}for \(i\ge2\)\textup{)}.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~104, scan~5 \cite{GrothCote104}, where the cases \(i\le2\) are written out. For all degrees together: \cite[Theorem~2.1, part~III]{Simpson1998} for strict \(n\)-groupoids, \cite[Theorem~4.18]{Ara2013Homotopy} in general.}

\begin{proof}
Assertion~(a) is clear. For \(i\ge1\) the homotopy classes of \(i\)-cells are the arrows of the groupoid \(\vpi_i(X)\), whose objects are the \((i-1)\)-cells, and \(f\) induces a functor \(\vpi_i(X)\to\vpi_i(Y)\). If \(u\) is an \((i-1)\)-cell with iterated source the vertex~\(x\), there is an isomorphism \(\pi_i(X,u)\cong\pi_i(X,x)\) which is constructed with the operations of~\(T\) and is therefore compatible with~\(f\) \cite[Theorem~4.13]{Ara2013Homotopy}. So whether \(\pi_i(X,u)\to\pi_i(Y,f(u))\) is injective or surjective can be read off at~\(x\). Finally \(f(1^{(k)}_x)=1^{(k)}_{f(x)}\).

Assume \((C_i)\). With \(u=v=1^{(i-1)}_x\) it says that \(\pi_i(X,x)\to\pi_i(Y,f(x))\) is surjective. Now assume only the weaker condition in~(d). If \(i=1\), two vertices \(u,v\) with \(f(u)\sim f(v)\) are joined by a \(1\)-cell, so \(\pi_0(X)\to\pi_0(Y)\) is injective. If \(i\ge2\), put \(e=1^{(i-2)}_x\) and let \(v\colon e\to e\) be an \((i-1)\)-cell whose class goes to~\(1\) in \(\pi_{i-1}(Y,f(x))\). Then there is an \(i\)-cell \(f(1_e)\to f(v)\), hence an \(i\)-cell \(1_e\to v\), and the class of \(v\) is~\(1\).

Conversely, let \(u,v\) be parallel \((i-1)\)-cells and let \(w'\colon f(u)\to f(v)\) be an \(i\)-cell. Assume the injectivity. We show that there is an \(i\)-cell \(w_0\colon u\to v\). For \(i=1\) this is clear. For \(i\ge2\) let \(a\) be the source of \(u\) and~\(v\). The element \([v]^{-1}[u]\) of \(\pi_{i-1}(X,a)\) goes to \(1\) in \(\pi_{i-1}(Y,f(a))\), so \([u]=[v]\), which means that \(w_0\) exists. This proves~(d). If moreover the maps on \(\pi_i\) are surjective, the element \([f(w_0)]^{-1}[w']\) of \(\pi_i(Y,f(u))\) is the class of \(f(z)\) for an \(i\)-cell \(z\colon u\to u\). Then \(w=w_0\circ z\) has \(f(w)=f(w_0)\circ f(z)\sim w'\).
\end{proof}

So \((C_0),\dots,(C_n)\) together say that \(\pi_j(f)\) is bijective for \(j<n\) and surjective for \(j=n\). For a map of topological spaces the condition \((C_i)\) says that the relative homotopy sets \(\pi_i(Y,X)\) are trivial, and (b) and~(c) can be read off from the exact homotopy sequence.

\begin{remark}[Cells of products, and pasting]
\label{rem:vi5-steiner}
On scan~5 he also notes that the free abelian groups on the cells of a globular set~\(F\) form a complex. With \(d_n=t_n-s_n\colon\Z[F_n]\to\Z[F_{n-1}]\) the relations \(s_{n-1}s_n=s_{n-1}t_n\) and \(t_{n-1}s_n=t_{n-1}t_n\) give \(d_{n-1}d_n=0\). On scans~3 and~4 he lists the cells of products. For \(\Delta_m\times\Delta_n\) he draws the grid with a \(2\)-cell in every square and takes the pairs of arrows, \(\Fl(\Delta_m)\times\Fl(\Delta_n)\), as the set of \(2\)-cells. For a product of \(k\) categories he looks for the cells up to dimension~\(k\) in the same way.

When is every pasting diagram made of such cells composable in exactly one way, so that the cells freely generate an \(\omega\)-category? Conditions were given by Johnson (pasting schemes, \cite{Johnson1989}) and by Street (parity complexes, \cite{Street1991}). As they were published, they do not suffice. Forest gives a counterexample to both and defines a notion which contains the corrected forms of both \cite{Forest2022}; with axioms chosen from among those of Street, parity complexes are the same as the strong Steiner complexes \cite{Campbell2026Parity}. Steiner starts from the complex \(\Z[F]\) of scan~5, keeps in each degree the submonoid generated by the cells, and recovers the \(\omega\)-category from it if there are no loops \cite[Theorems~2.11, 5.11]{Steiner2004}. The products of scans~3 and~4 are then given by the tensor product of complexes.
\end{remark}

\subsection{Shapes and the ordered sets of their faces}
\label{subsec:vi5-pinned-models}

From scan~7 on the notes are a continuous text, his pages~1 to~6. Simplices, cubes and hemispheres, with the inclusions of faces as morphisms, are his examples of a category of ``modèles''. Two properties are common to the three examples, and he takes them as a definition.

\begin{definition}
\label{def:vi5-category-of-shapes}
A \emph{category of shapes} is a small category \(M\) such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every morphism of \(M\) is a monomorphism;
\item every endomorphism of an object of \(M\) is the identity.
\end{enumerate}
It is \emph{reduced} if isomorphic objects are equal.
\end{definition}
\sourcecredit{Cote~104, scans~7 and~10 \cite{GrothCote104}.}

Let \(M\) be a category of shapes. If there are morphisms \(D'\to D\) and \(D\to D'\), they are inverse to each other by~(ii), and there is only one of each. So the set \(N\) of isomorphism classes is ordered: \(n'\le n\) if there is a morphism from an object of class~\(n'\) to an object of class~\(n\). An object \(D_n\) of class~\(n\) is determined up to a unique isomorphism. Let \(J_n\) be the ordered set of the subobjects of~\(D_n\). They are the classes of the morphisms with target~\(D_n\), and we call them the \emph{faces} of~\(D_n\). The \emph{type} \(\tau_n(\xi)\in N\) of a face is its isomorphism class. If \(\xi\) has type~\(n'\), there is exactly one morphism \(D_{n'}\to D_n\) with image~\(\xi\), since two of them would differ by an automorphism of~\(D_{n'}\). Composition with it maps \(J_{n'}\) to~\(J_n\); we write \(u_\xi^n\) for this map. These data are his description of~\(M\) by ordered sets.

\begin{definition}[Pinning datum]
\label{def:vi5-pinned-datum}
A \emph{pinning datum} consists of an ordered set \(N\) and, for every \(n\in N\),
\begin{itemize}
\item an ordered set \(J_n\) with a greatest element~\(d_n\);
\item a strictly increasing map \(\tau_n\colon J_n\to N\) with image \(N_{\le n}\) and \(\tau_n^{-1}(n)=\{d_n\}\);
\item for every \(\xi\in J_n\), with \(n'=\tau_n(\xi)\), a map \(u_\xi^n\colon J_{n'}\to J_n\),
\end{itemize}
such that the following holds for \(\xi\in J_n\) with \(\tau_n(\xi)=n'\).
\begin{enumerate}[leftmargin=2.7em]
\item[\textup{(P1)}] The map \(u_\xi^n\) is an isomorphism of \(J_{n'}\) onto \((J_n)_{\le\xi}\), and \(\tau_n\circ u_\xi^n=\tau_{n'}\).
\item[\textup{(P2)}] For \(\eta\in J_{n'}\) and \(\zeta=u_\xi^n(\eta)\) one has \(u_\xi^n\circ u_\eta^{n'}=u_\zeta^n\).
\end{enumerate}
\end{definition}
\sourcecredit{Cote~104, scans~8--10 \cite{GrothCote104}.}

By~(P1), \(u_\xi^n(d_{n'})=\xi\). He also writes down the condition that \(u_{d_n}^n\) is the identity. It follows from the others: \(u_{d_n}^n\circ u_{d_n}^n=u_{d_n}^n\) by~(P2), and \(u_{d_n}^n\) is bijective. The equation \(\tau_n\circ u_\xi^n=\tau_{n'}\) is not on scan~10; one needs it for~(P2) to make sense, and he writes it down on scan~14 in a more general situation.

\begin{theorem}[Reconstruction of a category of shapes]
\label{thm:vi5-pinned-models}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ordered sets \(J_n\) of a category of shapes, with the types and the maps \(u_\xi^n\), form a pinning datum.
\item Let a pinning datum be given. Let \(M_0\) be the category with set of objects \(N\) whose morphisms \(n'\to n\) are the maps \(u_\xi^n\colon J_{n'}\to J_n\), for the \(\xi\in J_n\) of type~\(n'\), with the composition of maps. Then \(M_0\) is a reduced category of shapes, and its pinning datum is the given one.
\item If the datum comes from a category of shapes~\(M\), there is an equivalence \(M\to M_0\), which maps an object to its class and a morphism \(D'\to D\) with image \(\xi\) to~\(u_\xi^n\). It is an isomorphism if and only if \(M\) is reduced.
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~104, scans~7--11 \cite{GrothCote104}. Proofs of parts of~(a) and~(b) are in \cite[Section~78, pp.~430--432]{Hua2026OpenProblems}.}

\begin{proof}
(a) Let \(\xi\le\xi'\) be faces of~\(D_n\). Then there is a morphism from the object of~\(\xi\) to that of~\(\xi'\), so \(\tau_n(\xi)\le\tau_n(\xi')\). If the types are equal, this morphism is an endomorphism of some \(D_{n'}\), hence the identity, and \(\xi=\xi'\). So \(\tau_n\) is strictly increasing. Its image is \(N_{\le n}\) by the definition of the order on~\(N\), and a face of type~\(n\) is the image of an endomorphism of~\(D_n\). Let \(\xi\) be the image of \(u\colon D_{n'}\to D_n\). As \(u\) is a monomorphism, composition with~\(u\) is a bijection from the morphisms with target \(D_{n'}\) onto the morphisms with target \(D_n\) that factor through~\(u\), and \(uv\) factors through \(uv'\) if and only if \(v\) factors through~\(v'\). This is~(P1). For~(P2), the composite of the morphisms \(D_{n''}\to D_{n'}\to D_n\) that belong to \(\eta\) and~\(\xi\) has the image~\(\zeta\), so it is the morphism that belongs to~\(\zeta\).

(b) The map \(u_\xi^n\) determines \(\xi=u_\xi^n(d_{n'})\). By~(P2) the composite of two morphisms is a morphism, and \(u_{d_n}^n\) is the identity of~\(n\). All these maps are injective, so all morphisms of \(M_0\) are monomorphisms. The only element of type \(n\) in~\(J_n\) is~\(d_n\), so the only endomorphism of~\(n\) is the identity. If \(n\) and \(n'\) are isomorphic, \(n\le n'\le n\). The morphism \(u_\zeta^n\) factors through \(u_\xi^n\) if and only if \(\zeta\le\xi\). Indeed, if \(u_\zeta^n=u_\xi^n\circ u_\eta^{n'}\), then \(\zeta=u_\xi^n(\eta)\le\xi\). If \(\zeta\le\xi\), then \(\zeta=u_\xi^n(\eta)\) for some \(\eta\in J_{n'}\) by~(P1), and (P2) gives the factorization. So the faces of the object \(n\) form the ordered set~\(J_n\), with the given types and maps.

(c) By (P2) this is a functor, and for objects \(D',D\) of classes \(n',n\) both \(\Hom_M(D',D)\) and \(\Hom_{M_0}(n',n)\) are in bijection with the faces of type~\(n'\) in~\(J_n\).
\end{proof}

If every descending chain in \(N\) is finite, a reduced category of shapes is a direct category in the sense of the theory of Reedy, and presheaves on it can be built up by attaching cells. This does not follow from (i) and~(ii): the ordered set of the integers, considered as a category, is a category of shapes \cite[p.~432]{Hua2026OpenProblems}. In the cases that he has in mind \(N\) is the set of the natural numbers (scan~11).

\begin{proposition}[Simplices, cubes, hemispheres]
\label{prop:vi5-three-shapes-coxeter}
The following three families are pinning data with \(N=\mathbb N\). Put \(J_n^*=J_n\setminus\{d_n\}\). In each of them the realization \(|J_n^*|\) is a sphere of dimension \(n-1\) for \(n\ge1\), and the automorphisms of \(J_n^*\) act transitively on its maximal chains.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Simplices.} \(J_n\) is the set of the \(2^{n+1}-1\) non-empty subsets of \([0,n]\). A subset with \(n'+1\) elements has type~\(n'\), and \(u_\xi^n\) is induced by the increasing bijection \([0,n']\to\xi\). The category \(M_0\) is \(\Delta_{\mathrm{inj}}\).
\item \emph{Pinned cubes.} \(J_n\) is the set of the \(3^n\) maps \(\xi\colon\{1,\dots,n\}\to\{+,-,*\}\), with \(\xi\le\xi'\) if \(\xi(i)=\xi'(i)\) whenever \(\xi'(i)\ne*\). The type of \(\xi\) is the number of the \(i\) with \(\xi(i)=*\), and \(u_\xi^n(\eta)\) is obtained by putting \(\eta(1),\dots,\eta(n')\), in this order, into the places where \(\xi\) has the value~\(*\). The category \(M_0\) is \(\square_{\mathrm{inj}}\).
\item \emph{Hemispheres.} \(J_n=(\{0,\dots,n-1\}\times\{+,-\})\amalg\{d_n\}\) has \(2n+1\) elements, with \((k,\varepsilon)<(k',\varepsilon')\) if and only if \(k<k'\). The type of \((k,\varepsilon)\) is~\(k\), and \(u_{(k,\varepsilon)}^n\) is the identity on \(\{0,\dots,k-1\}\times\{+,-\}\) and maps \(d_k\) to~\((k,\varepsilon)\). The category \(M_0\) is \(\bigcirc_{\mathrm{inj}}\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~104, scans~11--12 \cite{GrothCote104}.}

\begin{proof}
Condition (P1) is clear in all cases. Condition (P2) holds for simplices because composites of increasing maps are increasing, for cubes because it makes no difference whether one fills the free places in one step or in two, and for hemispheres because \(u_{(k,\varepsilon)}^n\circ u_{(l,\delta)}^k=u_{(l,\delta)}^n\) for \(l<k\). In the first two cases \(J_n^*\) is the ordered set of the proper faces of the simplex or the cube of dimension~\(n\), and its realization is the barycentric subdivision of the boundary. In the third case \(J_{n+1}^*\) arises from \(J_n^*\) by adding two incomparable elements above all others, so \(|J_{n+1}^*|\) is the suspension of~\(|J_n^*|\). The group of permutations of \([0,n]\), the group of symmetries of the cube, and the group \(\{\pm1\}^n\), which exchanges the signs in each dimension separately, act transitively on the maximal chains.
\end{proof}

\begin{correction}[The ordered set of a hemisphere]
\label{corr:vi5-hemisphere-card}
On scan~11 he writes \(J_n=(\Delta_n\times\{\pm1\})\amalg\{d_n\}\) for the hemispheres, with the chaotic order on \(\{\pm1\}\) and with \(\Delta_n=[0,n]\) as in his first example, and in the margin \(\operatorname{Card}J_n=2n+1\). Two things have to be changed. For the chaotic order \((k,+)\) and \((k,-)\) would each be smaller than the other, so that one gets only a preordered set; they have to be incomparable. And \(\Delta_n\) has to be replaced by \(\Delta_{n-1}=[0,n-1]\), which is empty for \(n=0\). Otherwise \(J_n\) has \(2n+3\) elements, and \(|J_n^*|\) is an \(n\)-sphere.
\end{correction}
\sourcecredit{Cote~104, scan~11 \cite{GrothCote104}; the same reading in \cite[pp.~430--432]{Hua2026OpenProblems}.}

In the margin of scan~12 he asks whether the transitivity on maximal chains follows from the condition that the \(|J_n^*|\) are spheres.

\begin{counterexample}[Spheres that are not regular]
\label{ce:vi5-spherical-not-regular}
Let \(J_0\), \(J_1\), \(J_2\) be as for the simplices. Let \(J_3^*\) be the ordered set of the \(5\) vertices, \(9\) edges and \(6\) triangles of the double pyramid over a triangle. For \(n\ge3\) let \(J_{n+1}^*\) consist of \(J_n^*\) and of two incomparable elements \(d_n^+\), \(d_n^-\) above all elements of~\(J_n^*\). Then \(|J_n^*|\) is a sphere of dimension \(n-1\) for all \(n\ge1\), and there are maps \(u_\xi^n\) that satisfy \textup{(P1)} and~\textup{(P2)}. But for \(n\ge3\) the automorphisms of \(J_n^*\) do not act transitively on the vertices.
\end{counterexample}
\sourcecredit{Answers the question in the margin of cote~104, scan~12 \cite{GrothCote104}.}

\begin{proof}
For \(n\ge3\) the realization of \(J_{n+1}^*\) is the suspension of~\(|J_n^*|\). Choose a total order on the five vertices, and for every face \(\xi\) of the double pyramid let \(u_\xi^3\) be induced by the increasing bijection between the vertices. For \(n\ge3\) let \(u_\xi^{n+1}\) be the identity on \(J_n^*\) and \(d_n\mapsto\xi\) if \(\xi=d_n^\pm\), and let \(u_\xi^{n+1}=u_\xi^n\) if \(\xi\in J_n^*\). Then (P2) holds. An automorphism of \(J_n^*\) preserves the types, so it induces an automorphism of~\(J_3^*\). Two of the five vertices of the double pyramid lie on three edges, the other three on four.
\end{proof}

\subsection{Regular families of shapes}
\label{subsec:vi5-regular-families}

On scan~12 he asks for the sequences \((P_n)_{n\ge1}\) of ordered sets with two properties. First, \(P_n\) is a regular spherical polyhedron of dimension~\(n\): the realization \(|P_n|\) is an \(n\)-sphere, and the automorphisms of~\(P_n\) act transitively on the maximal chains. Second, the part of \(P_n\) below an element is again one of the~\(P_{n'}\). (He writes \((P_n)_{\le\xi}\); it has to be \((P_n)_{<\xi}\), since \((P_n)_{\le\xi}\) has a greatest element.) He adds that this must be in Coxeter's books, and that what he wants above all is a compatible choice of identifications of the faces. The first property alone determines~\(P_n\) up to finitely many integers.

\begin{theorem}[Regular spherical ordered sets]
\label{thm:vi5-regular-spherical-posets}
Let \(P\) be a finite ordered set and \(n\ge1\). Suppose that \(|P|\) is homeomorphic to~\(S^n\), and that \(G=\mathrm{Aut}(P)\) acts transitively on the maximal chains of~\(P\). Then every maximal chain has \(n+1\) elements. Let \(c_0<c_1<\dots<c_n\) be one of them.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(i\) there is a unique \(r_i\in G\) that fixes \(c_j\) for all \(j\ne i\) and moves~\(c_i\). The pair \((G,\{r_0,\dots,r_n\})\) is a Coxeter system, and \(r_ir_j\) has order~\(2\) if \(|i-j|\ge2\).
\item Let \(G_i\) be the subgroup generated by the \(r_j\) with \(j\ne i\). Then \(gc_i\mapsto gG_i\) is an isomorphism of \(P\) onto the set of all cosets \(gG_i\) \textup{(\(0\le i\le n\))}, ordered by: \(gG_i\le hG_j\) if \(i\le j\) and \(gG_i\cap hG_j\ne\varnothing\).
\end{enumerate}
\end{theorem}
\sourcecredit{Question of cote~104, scan~12 \cite{GrothCote104}. For complexes of convex polytopes this is due to Davis \cite{Davis1987Regular}, \cite[Lemma~B.4.7]{Davis2008}; for regular polytopes whose faces and links are spherical see also \cite{McMullenSchulte2002}, \cite[Section~18.8]{Schulte2017Handbook}.}

The idea is that each \(r_i\) behaves like a reflection. The faces of codimension one that it fixes form a cycle modulo~\(2\); a sphere has no homology in that dimension, so this cycle is a boundary and cuts the sphere into two halves, which \(r_i\) exchanges. A group with such halves satisfies the exchange condition.

\begin{proof}
The simplices of \(|P|\) are the nonempty chains of~\(P\). We call the maximal chains chambers. Let \(x\) be an interior point of a simplex~\(\sigma\) of dimension~\(d\). Then \(H_i(|P|,|P|\setminus\{x\})\) is the reduced homology group \(\widetilde H_{i-d-1}\) of the link of~\(\sigma\). So this link has the homology of \(S^{n-d-1}\); for \(d=n\) it is empty. Hence every chamber has \(n+1\) elements. We call the chains with \(n\) elements panels. Every panel lies in exactly two chambers, and the link of a chain \(\tau\) with \(n-1\) elements is a circle: its vertices are the \(x\) for which \(\tau\cup\{x\}\) is a panel, its edges the chambers that contain~\(\tau\). Moreover, for every chain \(\sigma\) with at most \(n\) elements, the empty chain included, two chambers that contain~\(\sigma\) can be joined by a sequence of chambers containing~\(\sigma\) in which any two neighbors have a panel in common. This is clear for a panel. For the other chains it follows by descending induction on the number of elements of~\(\sigma\), because the link of~\(\sigma\) is connected and two chambers that contain \(\sigma\cup\{x\}\) are joined by induction.

If \(x\) is the \(i\)-th element of one chamber and the \(i'\)-th of another, then the lower part of the first and the upper part of the second form a chamber with \(i+1+n-i'\) elements, so \(i=i'\). We say that \(x\) has rank~\(i\). For a chamber \(D\) let \(D^i\) be the other chamber that contains the elements of~\(D\) of rank different from~\(i\). Automorphisms preserve the rank, and \(g(D^i)=(gD)^i\).

\emph{\(G\) acts simply transitively on the chambers.} If \(g\) maps \(D\) to itself, it fixes every element of~\(D\), hence maps each \(D^i\) to itself, hence by connectedness fixes every chamber elementwise. So \(g=1\).

\emph{Generators.} Let \(C=\{c_0,\dots,c_n\}\), and let \(r_i\) be the element of~\(G\) with \(r_iC=C^i\). It fixes \(c_j\) for \(j\ne i\), and \(r_i(C^i)=(r_iC)^i=C\), so \(r_i^2=1\). The chambers \(gC\) and \(gr_iC=(gC)^i\) are neighbors, and all neighbors of \(gC\) arise in this way. If \(gc_i=c_i\), the chambers \(C\) and~\(gC\) contain~\(c_i\) and are joined by chambers that contain~\(c_i\); so \(g\) is a product of elements \(r_j\) with \(j\ne i\). Thus \(G_i\) is the stabilizer of~\(c_i\), and in the same way \(G\) is generated by all the~\(r_i\). This gives the bijection in~(b). Two elements \(gc_i\) and \(hc_j\) with \(i\le j\) are comparable if and only if they lie in a common chamber~\(kC\), that is, if and only if there is a \(k\in gG_i\cap hG_j\). This proves~(b). If \(|i-j|\ge2\), the elements of ranks \(i\) and~\(j\) of a chamber can be exchanged independently of each other, so \((C^i)^j=(C^j)^i\), that is, \(r_ir_j=r_jr_i\).

\emph{Halves.} Let \(t\) be one of the~\(r_i\), and let \(F_t\) be the set of panels that \(t\) maps to themselves. We show that every chain \(\tau\) with \(n-1\) elements lies in an even number of panels of~\(F_t\). If \(t\tau\ne\tau\), it lies in none. If \(t\tau=\tau\), then \(t\) acts on the circle which is the link of~\(\tau\). It maps no edge of the circle to itself, since no element different from~\(1\) fixes a chamber. So it acts as a rotation, with no fixed vertex, or as a reflection with two fixed vertices. Hence the sum of the panels of~\(F_t\) is a cycle modulo~\(2\) of dimension~\(n-1\) (for \(n=1\), in the augmented complex). Since \(\widetilde H_{n-1}(S^n;\Z/2)=0\), there is a set \(A\) of chambers whose boundary it is: a panel belongs to \(F_t\) if and only if exactly one of its two chambers belongs to~\(A\). The complement of~\(A\) has the same property, and we may assume \(C\in A\). By connectedness \(A\) and its complement are the only such sets, and \(t\) permutes the two. The chambers \(C\) and~\(tC\) have a panel of \(F_t\) in common, so \(tC\notin A\), and \(t\) exchanges \(A\) and its complement. Write \(A_t\) for~\(A\) and \(H_t=\{g\in G : gC\in A_t\}\). Then
\[
  1\in H_t,\qquad H_t\cap tH_t=\varnothing,\qquad
  g\in H_t,\ gs\notin H_t \;\Longrightarrow\; tg=gs \quad (s\in\{r_0,\dots,r_n\}).
\]
For the last assertion: the panel common to \(gC\) and~\(gsC\) lies in~\(F_t\), and \(t\) maps it to itself and neither of its two chambers to itself; so \(tgC=gsC\).

\emph{Exchange.} Let \(g=s_1s_2\cdots s_q\) with \(s_k\in\{r_0,\dots,r_n\}\) and \(q\) minimal. If \(g\notin H_t\), there is a \(k\) with \(s_1\cdots s_{k-1}\in H_t\) and \(s_1\cdots s_k\notin H_t\). Then \(ts_1\cdots s_{k-1}=s_1\cdots s_k\), and \(tg=s_1\cdots s_{k-1}s_{k+1}\cdots s_q\) is shorter than~\(g\). If \(g\in H_t\), then \(tg\notin H_t\), and what we have just shown, applied to~\(tg\), says that \(g\) is shorter than~\(tg\). So whenever \(tg\) is not longer than~\(g\), it arises from \(s_1\cdots s_q\) by leaving out one factor. This is the exchange condition, and it characterizes Coxeter systems \cite[Theorem~3.3.4]{Davis2008}.
\end{proof}

\begin{remark}
The proof uses only that \(|P|\) is a closed connected homology manifold modulo~\(2\) with \(\widetilde H_{n-1}(|P|;\Z/2)=0\). In particular the parts of \(P\) below and above an element need not be assumed to be spheres; they turn out to be. The condition on the homology cannot be left out. The faces of the quotient of the cube by \(x\mapsto-x\), and those of the torus \(\R^2/b\Z^2\) \textup{(\(b\ge3\))} divided into \(b^2\)~squares, form ordered sets with a transitive group as well, whose realizations are a projective plane and a torus.
\end{remark}

By (a), \(P\) is determined by the orders \(p_i\) of \(r_{i-1}r_i\) \textup{(\(1\le i\le n\))}. We call \((p_1,\dots,p_n)\) the type of~\(P\), and write \(\{p_1,\dots,p_n\}\) for the ordered set of the type \((p_1,\dots,p_n)\).

\begin{corollary}[The regular families]
\label{cor:vi5-regular-families}
Put \(P_{-1}=\varnothing\), and let \(P_0\) consist of two incomparable elements. The sequences \((P_n)_{n\ge1}\) with the two properties of scan~12 correspond to the infinite sequences \((p_1,p_2,\dots)\) of integers \(p_i\ge2\) for which every maximal block of consecutive entries \(\ge3\) is one of
\[
\begin{gathered}
  \{q\},\quad \{3,\dots,3\},\quad \{4,3,\dots,3\},\quad \{3,\dots,3,4\},\quad \{3,4,3\},\\
  \{3,5\},\quad \{5,3\},\quad \{3,3,5\},\quad \{5,3,3\},
\end{gathered}
\]
or is infinite and equal to \(\{3,3,3,\dots\}\) or \(\{4,3,3,\dots\}\); \(P_n\) has the type \((p_1,\dots,p_n)\). If no \(p_i\) is~\(2\), only the simplices \(\{3,3,3,\dots\}\) and the cubes \(\{4,3,3,\dots\}\) remain. If all \(p_i\) are~\(2\), one has his hemispheres.
\end{corollary}
\sourcecredit{Question of cote~104, scan~12 \cite{GrothCote104}. The list of the regular polytopes is Schl\"afli's, see \cite{Coxeter1973}.}

\begin{proof}
Let \(P_n\) have the type \((p_1,\dots,p_n)\), and let \(\xi\in P_n\) have rank \(k\ge1\). By Theorem~\ref{thm:vi5-regular-spherical-posets}(b), applied to \(\xi=c_k\), the ordered set \((P_n)_{<\xi}\) consists of the elements \(gc_i\) with \(i<k\) and \(g\in\langle r_0,\dots,r_{k-1}\rangle\), and is the ordered set of the type \((p_1,\dots,p_{k-1})\). So the second property says that the types are the beginnings of one infinite sequence. Conversely, let \((p_1,\dots,p_n)\) be such that the Coxeter group with these \(p_i\) is finite. Then the ordered set of cosets in~(b) is its Coxeter complex. The realization is a sphere of dimension~\(n\) \cite[Example~5.2.7]{Davis2008}, and the group acts transitively on the maximal chains. The group is finite if and only if each maximal block of entries \(\ge3\) belongs to a finite irreducible Coxeter group with a linear diagram, and these are \(A_m\), \(B_m\), \(F_4\), \(H_3\), \(H_4\) and the dihedral groups \cite[Table~6.1]{Davis2008}. This is the list of finite blocks. In an infinite block all beginnings are in the list. The beginnings with four or more entries are \(\{3,\dots,3\}\), \(\{4,3,\dots,3\}\) or \(\{3,\dots,3,4\}\), and the last one is not the beginning of a longer one in the list.
\end{proof}

\begin{theorem}[Compatible identifications of the faces]
\label{thm:vi5-coxeter-pinning}
Let \((P_n)_{n\ge1}\) be one of the families of Corollary~\ref{cor:vi5-regular-families}. Put \(J_0=\{d_0\}\) and \(J_{n+1}=P_n\amalg\{d_{n+1}\}\), with \(P_0\) as in the corollary. Then there are isomorphisms \(u_\xi^n\colon J_k\to(J_n)_{\le\xi}\), one for every \(\xi\in J_n\) of rank~\(k\), that satisfy \textup{(P1)} and \textup{(P2)} of Definition~\ref{def:vi5-pinned-datum}. So every one of these families comes from a category of shapes.
\end{theorem}
\sourcecredit{Answers the last question of cote~104, scan~12 \cite{GrothCote104}.}

If the edges can be oriented in such a way that faces of the same dimension are isomorphic as polytopes with oriented edges, and have no automorphism that respects the orientation, there is nothing to choose, and (P2) holds because the identifications are unique. For simplices one gets this from an ordering of the vertices. The two cases that need an argument are the \(24\)-cell and the \(120\)-cell. There we use that they are unit groups of quaternions, or dual to them.

\begin{proof}
\emph{Reduction to one block.} Suppose that \(p_{a+1}=2\) and \(a+1\le n\). The Coxeter group of \(P_n\) is then the product of \(\langle r_0,\dots,r_a\rangle\) and \(\langle r_{a+1},\dots,r_n\rangle\), and a coset of \(G_i\) with \(i\le a\) meets every coset of~\(G_j\) with \(j>a\). So \(P_n\) is the ordinal sum of \(P_a\) and of an ordered set \(P'\) of type \((p_{a+2},\dots,p_n)\): every element of \(P_a\) is smaller than every element of~\(P'\). Cutting at every entry~\(2\), one finds that \(P_n\) is the ordinal sum of the ordered sets of its blocks; a block may have a single generator, and then it consists of two incomparable elements and there is nothing to choose. Suppose that identifications \(u'\) have been chosen for each block. If \(\xi\) belongs to one of the blocks, let \(u_\xi\) be the identity on the elements of the preceding blocks and \(u'_\xi\) on the block of~\(\xi\). For \(\eta\) in a preceding block, \(u_\xi u_\eta=u_\eta\) and \(u_\xi(\eta)=\eta\); for \(\eta\) in the block of~\(\xi\), (P2) holds by assumption. So it suffices to treat the blocks of Corollary~\ref{cor:vi5-regular-families}.

\emph{All proper faces are simplices:} \(\{q\}\), \(\{3,\dots,3\}\), \(\{3,\dots,3,4\}\), \(\{3,5\}\), \(\{3,3,5\}\), and \(\{3,3,3,\dots\}\). Choose a total order on the vertices of every polytope of the block. A proper face \(\xi\) of dimension~\(k\) is a simplex, and \(u_\xi\) is induced by the increasing bijection from the vertices of the standard \(k\)-simplex to those of~\(\xi\). It is unique, so (P2) holds.

\emph{Cubes:} see Proposition~\ref{prop:vi5-three-shapes-coxeter}.

\emph{The \(24\)-cell} \(\{3,4,3\}\), and with it the octahedron \(\{3,4\}\). The vertices of the \(24\)-cell are the \(24\) units \(\pm1,\pm i,\pm j,\pm k,\frac12(\pm1\pm i\pm j\pm k)\) of the Hurwitz quaternions. They form a group~\(T\), and two vertices \(x,y\) are joined by an edge if and only if \(x^{-1}y\) has real part~\(\frac12\), that is, order~\(6\). The quaternion group \(Q=\{\pm1,\pm i,\pm j,\pm k\}\) contains no element of order~\(6\). So if we color the vertices by the three classes of \(T/Q\), the ends of an edge have different colors. Number the colors. The vertices of an edge or of a triangle are then ordered by their colors. Among the six vertices of an octahedral cell, only opposite ones can have the same color; since there are three colors, opposite vertices do have the same color, and any two octahedral cells are isomorphic as colored octahedra. Let \(J_3\) be such a colored octahedron. For edges and triangles let \(u_\xi\) be the increasing bijection, and for an octahedral cell of the \(24\)-cell let \(u_\xi\) be any isomorphism from~\(J_3\) that preserves the colors. If \(\eta\) is an edge or a triangle of~\(J_3\), then \(u_\xi u_\eta\) is increasing, hence equal to the identification that belongs to~\(u_\xi(\eta)\).

\emph{The \(120\)-cell} \(\{5,3,3\}\), and with it the dodecahedron \(\{5,3\}\). Let \(\Gamma\) be the binary icosahedral group in the unit quaternions. Its \(120\) elements are the vertices of the \(600\)-cell \(\{3,3,5\}\); two of them, \(x\) and~\(y\), are joined by an edge if and only if \(x^{-1}y\) belongs to a certain conjugacy class of elements of order~\(10\). The \(120\)-cell is dual to the \(600\)-cell: its cells, pentagons, edges and vertices correspond to the vertices, edges, triangles and tetrahedra of the \(600\)-cell. The group \(\Gamma\) acts on it by left multiplication. No element \(g\ne1\) maps a face of any dimension to itself. For otherwise \(g\) would permute the corresponding elements of~\(\Gamma\), which are at most four and pairwise adjacent. If \(x\) is one of them, then \(y=gx\) is another, so \(g=x(x^{-1}y)x^{-1}\) has order~\(10\), and the ten elements \(g^kx\) would all be among the four. So the quotient \(X\) of the \(120\)-cell by~\(\Gamma\), the dodecahedral space of Poincar\'e, has one cell, \(720/120=6\) pentagons, \(1200/120=10\) edges and \(600/120=5\) vertices.

The multiplications from the right, \(x\mapsto xh^{-1}\), commute with those from the left, and \(-1\) acts on \(X\) trivially. So the group \(\Gamma/\{\pm1\}\cong A_5\) acts on~\(X\). It is transitive on the vertices, on the edges and on the pentagons, since the stabilizer of~\(1\) in \(\Gamma\times\Gamma\) is the group of rotations of the icosahedron formed by the \(12\) neighbors of~\(1\), and this group is transitive on the vertices, edges and triangles of the icosahedron. The action on the five vertices of~\(X\) is faithful, because \(A_5\) is simple; so \(A_5\) acts on them by all even permutations. The stabilizer of an edge of~\(X\) has order~\(6\). A subgroup of order~\(6\) of \(A_5\) fixes none of the five points (the stabilizer of a point is \(A_4\), which has no subgroup of order~\(6\)), so the two ends of an edge are different. The ten edges thus correspond, compatibly with~\(A_5\), to the ten pairs of vertices: the edges and vertices of~\(X\) form the complete graph on five points. The stabilizer of a pentagon has order~\(10\) and contains a cyclic permutation \(\sigma\) of the five points, which turns the pentagon. So the boundary of a pentagon runs through all five points once. The six pentagons are therefore the images, under all even permutations, of one closed path through the five points; a path and its reverse count as one. We number the vertices in such a way that this path is \((1,3,4,5,2)\).

Now orient the ten edges as follows:
\[
  1\to2,\ \ 1\to3,\ \ 1\to4,\qquad 2\to3,\ \ 3\to4,\ \ 4\to2,\qquad 2\to5,\ \ 3\to5,\ \ 4\to5,\qquad 5\to1.
\]
The orientation is invariant under the even permutation \(\rho=(2\,3\,4)\). The even permutation \(1\mapsto3\mapsto5\mapsto2\mapsto4\mapsto1\) carries \((1,3,4,5,2)\) to \((3,5,1,2,4)\). These two and their images under \(\rho\) and~\(\rho^2\) are six different paths, hence they are the six pentagons. From
\[
  1\to3\to4\to5\leftarrow2\leftarrow1,\qquad 3\to5\to1\to2\leftarrow4\leftarrow3
\]
one sees that each pentagon has three consecutive edges in one direction and two in the other. Two such pentagons are isomorphic by exactly one isomorphism that respects the orientations. We lift the orientation to an orientation of the edges of the \(120\)-cell that is invariant under~\(\Gamma\). For edges and pentagons let \(u_\xi\) be the unique isomorphism that respects the orientation. Let \(J_3\) be the cell \(D_1\) that corresponds to \(1\in\Gamma\), with its oriented edges, and for the cell \(D_g=gD_1\) let \(u_{D_g}\) be the multiplication by~\(g\). It respects the orientations, so (P2) holds because the identifications of edges and pentagons are unique.
\end{proof}

\begin{remark}
The orientation of the complete graph on five points is a \(3\)-cycle in which one point has been replaced by a \(3\)-cycle. A count of all \(2^{10}\) orientations by computer shows that the six pentagons are isomorphic for exactly \(20\) of them, the images of this one under~\(A_5\).
\end{remark}

For shapes that are not regular, compatible identifications need not exist.

\begin{counterexample}[Shapes without compatible identifications]
\label{ce:vi5-no-pinning}
There are ordered sets \(J_0,\dots,J_4\) with greatest elements \(d_0,\dots,d_4\) such that \(|J_n\setminus\{d_n\}|\) is a sphere of dimension \(n-1\) for \(1\le n\le4\) and such that every \((J_n)_{\le\xi}\) is isomorphic to one of the~\(J_k\), but for which no isomorphisms \(u_\xi^n\colon J_k\to(J_n)_{\le\xi}\) satisfy condition \textup{(P2)} of Definition~\ref{def:vi5-pinned-datum}.
\end{counterexample}
\sourcecredit{Completes the answer to the last question of cote~104, scan~12 \cite{GrothCote104}.}

\begin{proof}
Let \(J_0\), \(J_1\), \(J_2\) be as for the simplices. On the faces \(012\), \(023\), \(013\) of a tetrahedron with the vertices \(0,1,2,3\) we put flat pyramids with the apexes \(4\), \(5\), \(6\), and then on the face \(014\) one with the apex~\(7\). This gives a polytope with \(12\)~triangles. Let \(J_3\) be the ordered set of its faces, with the polytope itself as the greatest element. Its only automorphism is the identity. Indeed, the vertices \(0,1,\dots,7\) lie on \(7,6,5,5,4,3,3,3\) edges. So an automorphism fixes \(0\), \(1\) and~\(4\). It fixes \(2\) and~\(3\), because \(2\) is joined to~\(4\) and \(3\) is not. And it fixes \(5\), \(6\), \(7\), whose neighbors are \(\{0,2,3\}\), \(\{0,1,3\}\) and \(\{0,1,4\}\).

Let \(F\) be one of the triangles, and let \(\varphi\ne1\) be an automorphism of the ordered set of its faces. We glue two copies of the polytope along \(F\) by means of~\(\varphi\) and obtain a ball. Then we glue two copies of this ball along their boundary by the identity and obtain a sphere of dimension~\(3\), which is divided into four polytopes. Let \(J_4\) be the ordered set of all the cells of this sphere, together with a greatest element.

Suppose that there are isomorphisms \(u_\xi^n\) with~(P2). Let \(\xi_1\) and \(\xi_2\) be the two polytopes in one of the balls, and let \(\zeta\) be their common triangle. As \(J_3\) has no automorphisms, \(u_{\xi_1}^4\) and \(u_{\xi_2}^4\) are given by the two copies of the polytope from which we started. So both map \(F\) to~\(\zeta\), and on \((J_3)_{\le F}\) they differ by~\(\varphi\). But by~(P2) we have \(u_{\xi_1}^4\circ u_F^3=u_\zeta^4=u_{\xi_2}^4\circ u_F^3\), so that they agree there. This is a contradiction.
\end{proof}

As in Counterexample~\ref{ce:vi5-spherical-not-regular} one can continue these ordered sets to an infinite sequence.

\subsection{Homotopy types of presheaves on a regular family}
\label{subsec:vi5-regular-families-test}

What are these categories good for? In \emph{Pursuing Stacks} the simplices without degeneracies form a weak test category (Proposition~\ref{prop:vi4-simplices-test}): the presheaves on \(\Delta_{\mathrm{inj}}\) are models for all homotopy types. With the regular families one can ask whether this is a property of the simplices or of all these shapes. Let \(M\) be the category of shapes of a regular family, for some choice of identifications. For a presheaf \(X\) on~\(M\) let \(M/X\) be the category of its elements, whose objects are the pairs \((D_n,x)\) with \(x\in X(D_n)\), and let \(|X|\) be the realization of the nerve of~\(M/X\).

\begin{proposition}
\label{prop:vi5-regular-families-test}
Let \(M\) be the category of shapes of a regular family of type \((p_1,p_2,\dots)\), for some choice of identifications.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|X|\) is a CW complex whose \(n\)-cells are the elements of~\(X(D_n)\). Its cellular chain complex is \(C_n(X)=\Z[X(D_n)]\) with \(d(x)=\sum_\xi\varepsilon_\xi\,(u_\xi^n)^*x\), where \(\xi\) runs through the faces of type \(n-1\) of~\(D_n\), and the signs \(\varepsilon_\xi\) do not depend on~\(X\).
\item If \(p_r=2\), the group \(H_r(|X|,\Z)\) has no element of order~\(3\). So if an entry~\(2\) occurs, there are homotopy types which are not represented by a presheaf on~\(M\).
\item The identifications can be chosen in such a way that \(|M|\) is contractible if and only if all \(p_{2k-1}\) are odd, all \(p_{2k}\) are \(2\) or~\(3\), and \(p_{2k-1}=p_{2k+1}=3\) whenever \(p_{2k}=3\).
\item \(M\) is a weak test category for the usual weak equivalences if and only if all \(p_i\) are~\(3\). In this case \(M\) is isomorphic to \(\Delta_{\mathrm{inj}}\), whatever the choice of identifications.
\end{enumerate}
\end{proposition}
\sourcecredit{In \emph{Pursuing Stacks} Grothendieck proposes to write down a proof that \(\Delta_{\mathrm{inj}}\) is a weak test category. He also considers proving the corresponding statements for cubes and hemispheres \cite[scan~132]{GrothCote134-5}. These are false, see also Correction~\ref{corr:vi4-fin-semi-cubical-globular}. We did not find the general statement in the literature.}

\begin{proof}
(a) A chain of the nerve of \(M/X\) with last object \((D_n,x)\) is the same as a chain in \(J_n\) with last element~\(d_n\). So the nerve of the full subcategory of the objects \((D_k,x')\) with \(k\le n\) arises from that of the objects with \(k<n\) by attaching, for every \(x\in X(D_n)\), a copy of the nerve of~\(J_n\) along the nerve of~\(J_n^*\). The realization of \(J_n\) is the cone over the sphere~\(|J_n^*|\), an \(n\)-ball. Choose an orientation of each ball~\(|J_n|\). Then \(\varepsilon_\xi\) is the coefficient of \(\xi\) in the boundary of~\(|J_n|\).

(b) As \(p_r=2\), there are exactly two faces \(\xi_1,\xi_2\) of type~\(r\) in~\(J_{r+1}\). So the boundary of \(y\in X(D_{r+1})\) is \(\pm x_1\pm x_2\) with \(x_i=(u_{\xi_i}^{r+1})^*y\), and the quotient \(C_r(X)/d(C_{r+1}(X))\) arises from the free abelian group on \(X(D_r)\) by relations of the form \(x_1=\pm x_2\). It is a direct sum of groups \(\Z\) and~\(\Z/2\), and \(H_r(|X|,\Z)\) is one of its subgroups. But there are spaces with \(H_r=\Z/3\).

(c) We have \(|M|=|X|\) for the terminal presheaf~\(X\). In this case \(C_n=\Z\), and \(d\colon C_n\to C_{n-1}\) is the multiplication by \(a_n=\sum_\xi\varepsilon_\xi\). Here \(a_1=0\), since the two ends of a segment have opposite signs. Because of \(a_{n-1}a_n=0\), \(|M|\) has the homology of a point if and only if \(a_2,a_4,a_6,\dots\) are~\(\pm1\). The number \(a_n\) has the same parity as the number of faces of type \(n-1\) in~\(J_n\).

Suppose that \(a_n=\pm1\) for all even~\(n\). If \(p_{n-1}=2\), the number of faces is~\(2\). So \(p_1,p_3,p_5,\dots\) are at least~\(3\), and every maximal block of entries \(\ge3\) begins at an odd place and has odd length or is infinite. Let \(q\) be the first entry of a block. Together with the ordinal sum before it, it gives a \(J_n\) with \(n\) even and with \(q\) faces of type~\(n-1\), the edges of a \(q\)-gon. So \(q\) is odd. If the block has more entries, it has at least three. The first three are \(3,3,3\) or \(3,3,4\) or \(3,3,5\) or \(3,4,3\) or \(5,3,3\), and the corresponding polytopes have \(5\), \(16\), \(600\), \(24\) and \(120\) cells of dimension three. So they are \(3,3,3\). A block \(3,\dots,3,4\) of odd length~\(m\) is excluded as well, because the polytope has \(2^{m+1}\) faces of codimension one. This gives the conditions in~(c).

Conversely, assume these conditions. If \(P_{n-1}\) is an ordinal sum, \(|P_{n-1}|\) is the join of the corresponding spheres, the faces of type \(n-1\) belong to the last block, and for the identifications of the proof of Theorem~\ref{thm:vi5-coxeter-pinning} the number \(a_n\) is, up to a sign, the number that one obtains from the last block alone. For a block with one entry \(q=2l+1\) we orient \(l+1\) edges of the \(q\)-gon in one direction and \(l\) edges in the other; the sum is~\(\pm1\). In a block \(3,3,3,\dots\) we order the vertices of the simplices; for a simplex of even dimension~\(m\) the sum is \(\sum_{j=0}^m(-1)^j=1\). So \(|M|\) has the homology of a point. It has one vertex, one edge and one \(2\)-cell, which is attached along a path that runs through the edge \(l+1\) times in one direction and \(l\) times in the other. So \(|M|\) is simply connected, and hence contractible.

(d) Let \(M\) be a weak test category. Then \(|M|\) is contractible, and every homotopy type is represented by a presheaf on~\(M\) (Theorem~\ref{thm:vi4-weak-test}). By~(b) no \(p_i\) is~\(2\). So we have simplices or cubes by Corollary~\ref{cor:vi5-regular-families}, and by~(c) \(p_1\) is not~\(4\).

Let now all \(p_i\) be~\(3\). The identifications of the edges give an orientation to every edge of every simplex~\(J_n\), and by~(P2) the maps \(u_\xi^n\) respect these orientations. Of the four vertices of \(J_3\) at least one, \(a\), is the source of two of the six edges, \(a\to b\) and \(a\to c\). The triangle \(abc\) is not a cycle. All triangles in all \(J_n\) are isomorphic to~\(J_2\), so none of them is a cycle. Hence the relation \(x\to y\) is a total order on the vertices of~\(J_n\), and \(u_\xi^n\) is the increasing bijection. This means that \(M\cong\Delta_{\mathrm{inj}}\), and we apply Proposition~\ref{prop:vi4-simplices-test}.
\end{proof}

For example, the family of type \((3,2,3,2,\dots)\) has a contractible category of shapes, but its presheaves do not give all homotopy types. For the hemispheres one can say more than~(b). A presheaf \(X\) on~\(\bigcirc_{\mathrm{inj}}\) has the same homotopy type as the presheaf on \(\bigcirc\) that it generates, since both are built from the same cells. So every connected component of \(|X|\) is a wedge of spheres (Theorem~\ref{thm:vi4-hemispheres}). This is a reason why one needs the compositions in an \(\infty\)-groupoid. Cubes are different. Every homotopy type is represented by a presheaf on~\(\square_{\mathrm{inj}}\). To see this one divides a simplicial complex with ordered vertices into cubes, one for each pair \(A\subset B\) of simplices, with the vertices \(C\), \(A\subset C\subset B\), and with coordinates indexed by \(B\setminus A\). For cubical sets with connections see also \cite[Theorem~A.22]{CarranzaKapulkin2026}. But the terminal presheaf does not represent the point; \(|\square_{\mathrm{inj}}|\) has the homotopy type of the loop space \(\Omega(S^2)\) \cite[Proposition~3.3]{FennRourkeSanderson2004} (see also Correction~\ref{corr:vi4-fin-semi-cubical-globular}).

If one admits many more shapes, and morphisms between them that are not injective, one obtains test categories again. The \emph{atoms} of Hadzihasanovic are the ordered sets of the faces of certain balls, together with an orientation of every face, such that the boundary is composed of an input half and an output half \cite{Hadzihasanovic2024}. Oriented simplices and cubes are among them, and in dimension~\(2\) all polygons whose edges form two directed paths with the same ends, for instance the pentagons in the proof of Theorem~\ref{thm:vi5-coxeter-pinning}. With cartesian maps they form a test category \cite[Proposition~3.9, arXiv v3]{ChanavatHadzihasanovic2026}. For the boundary of the pentagon and the distinction between the test property and strictness see Section~\ref{sec:vi4-fin-boundary}.

\subsection{Presheaves whose cells are embedded}
\label{subsec:vi5-embedded-cells}

On scans~13--17 he describes certain presheaves on a category of shapes by ordered sets. Let \(M\) be a reduced category of shapes, \(N\) its set of objects, and \((J_n)\), \((\tau_n)\), \((u_\xi^n)\) its pinning datum. We regard \(M\) as a full subcategory of the category \(\widehat M\) of presheaves.

\begin{definition}
\label{def:vi5-admissible-presheaves}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A presheaf \(X\) on \(M\) is \emph{admissible} if it is the union of its subobjects that are isomorphic to objects of~\(M\).
\item An \emph{\(M\)-pinning} of an ordered set \(K\) consists of a strictly increasing map \(\tau_K\colon K\to N\) and, for every \(\xi\in K\) with \(\tau_K(\xi)=n\), of an isomorphism \(u_\xi^K\colon J_n\to K_{\le\xi}\), such that
\begin{equation}
\label{eq:vi5-mpinning}
  \tau_K\circ u_\xi^K=\tau_n,\qquad
  u_\xi^K\circ u_\eta^n=u_\zeta^K\quad\text{for }\eta\in J_n\text{ and }\zeta=u_\xi^K(\eta).
\end{equation}
A morphism \(K\to L\) of \(M\)-pinned ordered sets is an increasing map \(f\) with \(\tau_L\circ f=\tau_K\) and \(f\circ u_\xi^K=u_{f(\xi)}^L\) for all \(\xi\in K\).
\end{enumerate}
\end{definition}
\sourcecredit{Cote~104, scans~13--15 \cite{GrothCote104}.}

\begin{theorem}[Admissible presheaves are pinned ordered sets]
\label{thm:vi5-admissible-presheaves}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a presheaf \(X\) on \(M\) the following are equivalent: \(X\) is admissible; every morphism \(D\to X\) with \(D\in M\) is a monomorphism; the category \(M/X\) is an ordered set.
\item \(X\mapsto M/X\) is an equivalence of the category of admissible presheaves with the category of \(M\)-pinned ordered sets. The ordered set \(M/X\) is the set of the subobjects of \(X\) that are isomorphic to objects of~\(M\).
\item If \(X\to Y\) is a morphism and \(Y\) is admissible, then \(X\) is admissible. The monomorphisms between admissible presheaves correspond to the injective morphisms of pinned ordered sets, and the subobjects of~\(X\) to the closed parts of~\(M/X\), that is, to the subsets that contain with an element all smaller ones. A closed part of a pinned ordered set has exactly one pinning for which the inclusion is a morphism.
\item Sums of admissible presheaves are admissible, and so is \(X\amalg_ZY\) for monomorphisms \(Z\to X\), \(Z\to Y\) of admissible presheaves. The functor \(X\mapsto M/X\) commutes with these operations. If all \(J_n\) are finite, the unions of finitely many objects of \(M\) correspond to the finite pinned ordered sets.
\item Let \(A\subset K\) be such that every element of \(K\) is smaller than or equal to an element of~\(A\), for instance the set of maximal elements, if every element lies below one of them. Let \(\tau_K\colon K\to N\) be strictly increasing, and let \(u_\alpha\colon J_{\tau_K(\alpha)}\to K_{\le\alpha}\) be isomorphisms with \(\tau_K\circ u_\alpha=\tau_{\tau_K(\alpha)}\), for \(\alpha\in A\). They belong to a pinning of \(K\) if and only if, for all \(\alpha,\beta\in A\) and all \(\xi\le\alpha,\beta\), the two isomorphisms \(J_{\tau_K(\xi)}\to K_{\le\xi}\) induced by \(u_\alpha\) and by \(u_\beta\) are equal. The pinning is then unique.
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~104, scans~13--17 \cite{GrothCote104}. Proofs are also in \cite[Theorems~78.1 and~78.2, pp.~434--436]{Hua2026OpenProblems}, with a verification in Lean.}

All of this is contained in the correspondence between presheaves and categories fibered in sets. A functor \(p\colon K\to M\) is a discrete fibration if for every object \(\xi\) of \(K\) and every morphism \(a\colon n'\to p(\xi)\) there is exactly one morphism of \(K\) with target~\(\xi\) and image~\(a\). The functor \(X\mapsto M/X\) is an equivalence between presheaves on \(M\) and discrete fibrations over~\(M\) (with small~\(K\)); the presheaf that belongs to \(p\) is \(n\mapsto p^{-1}(n)\) \cite[Expos\'e~VI, 9]{SGA1}. We show that a pinning of an ordered set \(K\) is the same thing as a discrete fibration \(K\to M\).

\begin{proof}
(a) Let \(X\) be admissible and \(x\colon D\to X\) a morphism. The element \(x\in X(D)\) lies in a subobject \(S\) of \(X\) which is isomorphic to an object of~\(M\). So \(x\) factors as \(D\to S\subset X\). The morphism \(D\to S\) is a monomorphism in~\(M\), hence also in~\(\widehat M\), and \(x\) is a monomorphism. Conversely, if all \(x\colon D\to X\) are monomorphisms, their images are subobjects isomorphic to objects of \(M\), and \(X\) is their union. Two morphisms from \((D',x')\) to \((D,x)\) in \(M/X\) are two morphisms \(D'\to D\) with the same composite with~\(x\). So the condition on monomorphisms means that there is at most one morphism between two objects of~\(M/X\). Then isomorphic objects of \(M/X\) are equal, since an isomorphism between them is an endomorphism in \(M\), hence the identity.

(b) By Theorem~\ref{thm:vi5-pinned-models} we may suppose that the objects of \(M\) are the elements of \(N\) and the morphisms \(n'\to n\) the maps~\(u_\eta^n\). Let \(K\) be an ordered set and \(p\colon K\to M\) a discrete fibration. For \(\xi\in K\) with \(p(\xi)=n\) the functor \(K_{\le\xi}\to M/n=J_n\) is an isomorphism. Let \(u_\xi^K\) be its inverse and \(\tau_K\) the map given by~\(p\) on the objects. So \(u_\xi^K(\eta)\) is the source of the morphism with target \(\xi\) and image~\(u_\eta^n\). This gives the first equation in~\eqref{eq:vi5-mpinning}. The second one holds because the composite of morphisms with the images \(u_\eta^n\) and \(u_\kappa^{n'}\) has the image \(u_\eta^n\circ u_\kappa^{n'}\). If \(\zeta\le\xi\) had the same type, the morphisms \(\zeta\to\xi\) and \(\xi\to\xi\) would have the same image, so \(\zeta=\xi\), and \(\tau_K\) is strictly increasing.

Conversely, let a pinning of \(K\) be given. Put \(p(\xi)=\tau_K(\xi)\), and for \(\zeta\le\xi\) let \(p(\zeta\le\xi)=u_\eta^n\) with \(\eta=(u_\xi^K)^{-1}(\zeta)\). For \(\theta\le\zeta\le\xi\) let \(\kappa=(u_\zeta^K)^{-1}(\theta)\). Then \(\theta=u_\zeta^K(\kappa)=u_\xi^K(u_\eta^n(\kappa))\), and by~(P2) \(p(\theta\le\xi)=u_\eta^n\circ u_\kappa^{n'}\). So \(p\) is a functor. It is a discrete fibration, since \(u_\xi^K(\eta)\) is the only element \(\zeta\le\xi\) with \(p(\zeta\le\xi)=u_\eta^n\). The two constructions are inverse to each other, and a map \(f\colon K\to L\) is a morphism of pinned ordered sets if and only if it is a functor over~\(M\). So the category of \(M\)-pinned ordered sets is the category of the discrete fibrations \(K\to M\) for which \(K\) is an ordered set. By~(a) these are the \(M/X\) with \(X\) admissible. Finally \((D_n,x)\) corresponds to the image of \(x\colon D_n\to X\), since the objects of \(M\) have no automorphisms except the identity.

(c) If \(D\to X\to Y\) is a monomorphism, so is \(D\to X\). A morphism \(X\to Y\) is a monomorphism if and only if all maps \(X(D_n)\to Y(D_n)\) are injective. The subobjects of \(X\) are the sets of elements that are stable under restriction, and these are the closed parts of~\(M/X\). The pinning of a closed part is given by the same maps \(u_\xi^K\).

(d) Every element of \(X\amalg_ZY\) comes from \(X\) or from~\(Y\), and \(X\) and \(Y\) are subobjects of \(X\amalg_ZY\) with intersection~\(Z\). So the first statements follow from~(a), and \(M/(X\amalg_ZY)\) is the union of its closed parts \(M/X\) and \(M/Y\), with intersection~\(M/Z\). The argument for sums is the same. If all \(J_n\) are finite, a finite union of sets \(K_{\le\alpha}\) is finite.

(e) The condition is necessary and the pinning is unique, because \(u_\xi^K=u_\alpha^K\circ u_\eta^n\) for \(\xi\le\alpha\) and \(\eta=(u_\alpha^K)^{-1}(\xi)\). Conversely, define \(u_\xi^K\) by this formula. By assumption it does not depend on~\(\alpha\). Let \(\zeta\le\xi\le\alpha\) and \(\kappa=(u_\xi^K)^{-1}(\zeta)\). Then \(\zeta=u_\alpha(u_\eta^n(\kappa))\), and by~(P2) \(u_\zeta^K=u_\alpha\circ u_\eta^n\circ u_\kappa=u_\xi^K\circ u_\kappa\).
\end{proof}

On scan~13 he notes that the intersection of two subobjects which are objects of \(M\) is again a union of such subobjects. This is a case of~(c).

If the realizations of the \(J_n^*\) are spheres, as he requires on scan~12, an admissible presheaf is the same thing as a regular CW complex together with compatible identifications of its cells with the given shapes. For an ordered set \(K\) is the set of cells of a regular CW complex if and only if all \(|K_{<\xi}|\) are spheres \cite[Proposition~3.1]{Bjorner1984}. In the case of the simplices, \(M=\Delta_{\mathrm{inj}}\), a presheaf is admissible if and only if the vertices of each of its simplices are different. The ordered sets \(K\) are then those in which every \(K_{\le\xi}\) is the ordered set of the faces of a simplex, and all such sets occur, since a total order on the minimal elements of \(K\) gives a pinning. They are known as Boolean complexes \cite{GarsiaStanton1984} and as simplicial posets \cite{Stanley1991}. If one adds the degenerate simplices, one obtains the non-singular simplicial sets of Waldhausen, Jahren and Rognes, in which every non-degenerate simplex is embedded \cite[Definition~1.2.2]{WaldhausenJahrenRognes2013}. For other categories of shapes with degeneracies see \cite[Appendix~A]{CarranzaKapulkin2026}.

\begin{example}[Two intervals with the same ends]
\label{ex:vi5-two-intervals}
Two copies of the interval \(D_1\) of \(\Delta_{\mathrm{inj}}\), glued along their two ends, form an admissible presheaf. Its ordered set has two minimal elements \(v_0,v_1\) and two maximal elements \(e_1,e_2\), each of which lies above both \(v_0\) and~\(v_1\), and the realization is a circle. In a simplicial complex, where a simplex is determined by its vertices, the two edges would be equal.
\end{example}
\section{Lifting properties in \texorpdfstring{\(\Cat\)}{Cat}}
\label{sec:vi5-lifting-tests-agenda}

A fibration of simplicial sets is a morphism that has a lifting property with respect to certain inclusions of finite simplicial sets. The first two pages of cote~105 ask how much can be done in this way in \(\Cat\). Can one see by lifting properties with respect to functors between finite categories that a category is aspheric, or that a functor is proper or smooth (scan~2)? For a category \(C\), does the functor from the category of its arrows to \(C\times C\) behave like a fibration? Are the functors for which base change respects the weak equivalences the fibrations of a closed model structure (scan~3)?

In this section \(W_\infty\) is the class of the usual weak equivalences of \(\Cat\), and the words \emph{aspheric}, \emph{proper} and \emph{smooth} refer to \(W_\infty\). A functor \(f\colon X\to Y\) has the \emph{lifting property} for a functor \(u\colon A\to B\) if every pair of functors \(A\to X\), \(B\to Y\) with the same composite \(A\to Y\) comes from a functor \(B\to X\). A category \(X\) has it if \(X\to e\) has it, that is, if every functor \(A\to X\) extends to~\(B\).

\subsection*{Tests with finite categories}
\label{subsec:vi5-finite-rlp}

Let \(I\) be a connected small category and \(\partial\to I\) a functor whose source is neither empty nor connected, for instance the inclusion of the two objects of \(I=[1]\). For \(n\ge0\) and \(N\ge0\) let \(S^n(N)\) be the ordered set of the faces of the \(N\)-th barycentric subdivision of the boundary of the simplex \(\Delta^{n+1}\). Its nerve is the next subdivision, a sphere of dimension~\(n\). Let \(\mathcal N\) be an infinite set of natural numbers. Consider the functors
\begin{equation}\label{eq:vi5-sphere-tests}
  \varnothing\longrightarrow e,\qquad \partial\times S^n(N)\longrightarrow I\times S^n(N)\qquad(n\ge0,\ N\in\mathcal N).
\end{equation}
For a functor \(u\colon A\to B\) let \(u^{\triangleleft}\colon A^{\triangleleft}\to B^{\triangleleft}\) be the functor that one obtains by adding an initial object to \(A\) and to \(B\), and \(u^{\triangleright}\) the one that one obtains by adding a final object. These are his left and right cones. The cones of \(\varnothing\to e\) are the inclusions of \(\{0\}\) and of \(\{1\}\) in \([1]\). Grothendieck does not say on this page what his categories \(S^n(N)\) are. The letter \(N\) and the infinite set \(\mathcal N\) suggest subdivisions, and of these we shall use only that all maps from spheres to classifying spaces come from functors on the \(S^n(N)\).

\begin{proposition}[Grothendieck]
\label{prop:vi5-finite-rlp-tests}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A small category that has the lifting property for the functors \eqref{eq:vi5-sphere-tests} is aspheric.
\item A functor that has the lifting property for the left cones of the functors \eqref{eq:vi5-sphere-tests} is proper. If it has the lifting property for the right cones, it is smooth. If it has the lifting property for the functors \eqref{eq:vi5-sphere-tests} themselves, its fibers are aspheric.
\item A functor that has the lifting property for all inclusions of finite categories is proper and smooth and has aspheric fibers. A functor that has it for all inclusions of finite categories that belong to \(W_\infty\) is proper and smooth. It is enough to assume this for those inclusions \(i\in W_\infty\) of finite categories for which cobase change along \(i\) respects~\(W_\infty\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scan~2 \cite{GrothCote105}. Cisinski's strongly smooth and strongly proper functors are defined by the lifting property for the inclusions \(D\times\{1\}\cup D'\times[1]\to D\times[1]\), where \(D'\subset D\) are the categories associated with the second subdivisions of \(\partial\Delta^n\) and \(\Delta^n\), and for the opposite inclusions. They are smooth, or proper, too \cite[5.3.12 and Proposition~5.3.13, p.~230]{Cisinski2006}.}

\begin{proof}
(a) Let \(X\) be a small category and \(K=\partial\Delta^{n+1}\). Every map from \(|K|\) to \(|X|\) is homotopic to one that comes from a functor \(S^n(N)\to X\) with \(N\in\mathcal N\). For the nerve \(N(X)\) is weakly equivalent to the Kan complex \(\operatorname{Ex}^\infty N(X)\), so the map can be represented by a morphism from \(K\) to it \cite{Kan1957}. As \(K\) is finite, this morphism factors through \(\operatorname{Ex}^{N+1}N(X)\) for all large~\(N\). So it is given by a morphism from the subdivision \(\operatorname{Sd}^{N+1}K\) to \(N(X)\), and this is a functor from \(S^n(N)\) to~\(X\), because \(\operatorname{Sd}^{N+1}K\) is the nerve of \(S^n(N)\).

Now let \(X\) have the lifting property for the functors \eqref{eq:vi5-sphere-tests}. Then \(X\) is not empty. Let \(g\colon S^n(N)\to X\) be a functor. Take the functor \(\partial\times S^n(N)\to X\) that is \(g\) on one connected component of \(\partial\) and constant on the others, and extend it to \(I\times S^n(N)\). In \(I\) there is a chain of arrows from an object of the first component to an object of another one, so \(|g|\) is homotopic to a constant map. Hence every map from a sphere of dimension \(n\ge0\) to \(|X|\) is homotopic to a constant one, and \(X\) is aspheric.

(b) Let \(f\colon X\to Y\) be a functor, \(x\) an object of \(X\) and \(\alpha\colon f(x)\to y\) an arrow of~\(Y\). Let \(L(x,\alpha)\) be the category of the arrows \(u\colon x\to x'\) with \(f(u)=\alpha\); an arrow from \(u\) to \(u'\) is an arrow \(v\) of \(X\) over \(\id_y\) with \(vu=u'\). The functor \(f\) is proper if and only if all these categories are aspheric \cite[Proposition~3.2.3, p.~113]{Malt2005Book}. A functor \(A\to L(x,\alpha)\) is the same thing as a functor \(A^{\triangleleft}\to X\) whose composite with \(f\) sends the arrows from the initial object to the objects of \(A\) to \(\alpha\) and is constant on \(A\), and which sends the initial object to~\(x\). So if \(f\) has the lifting property for \(u^{\triangleleft}\), then \(L(x,\alpha)\) has it for \(u\), and we apply~(a). For smooth functors one takes in the same way the arrows \(x'\to x\) over an arrow \(y\to f(x)\). The last assertion follows from (a), since the fibers of \(f\) have every lifting property that \(f\) has.

(c) Let \(I\) be the ordered set \(0<1>2<3>4\) and \(\partial=\{0,4\}\). Let \(i\colon A\to B\) be the left cone of one of the functors \eqref{eq:vi5-sphere-tests}, and write \(-\infty\) for the initial object. There is a functor \(r\colon B\to A\) such that \(ri=\id\) and \(ir(b)\le b\) for all \(b\in B\): for \(\varnothing\to e\) it is constant, and for the others we put
\[
  r(0,s)=r(1,s)=(0,s),\qquad r(3,s)=r(4,s)=(4,s),\qquad r(2,s)=-\infty.
\]
So there is a natural transformation \(ir\to\id\) that is the identity on~\(A\). These data are preserved by cobase change, since \([1]\times(-)\) commutes with amalgamated sums. Hence \(i\) and all functors that come from \(i\) by cobase change belong to \(W_\infty\), and by two out of three cobase change along \(i\) respects \(W_\infty\). For the right cones one takes \(0>1<2>3<4\). By~(b) the lifting property for these inclusions is enough. For the first assertion we also use the functors \eqref{eq:vi5-sphere-tests} themselves.
\end{proof}

For the last assertion of~(c) Grothendieck says that the functor is \(W_\infty\)-\emph{parfait}, which we read as proper and smooth. Since \(W_\infty\) is the smallest basic localizer, the functors of the proposition are also proper, or smooth, for every other basic localizer.

The conditions of the proposition are not necessary. The ordered set \(x<y>z\) is aspheric, but for \(I=[1]\) and \(\partial=\{0,1\}\) the functor \(\partial\times S^n(N)\to\partial\) followed by \(0\mapsto x\), \(1\mapsto z\) does not extend to \(I\times S^n(N)\). With other test functors one cannot do better, for the following reason. For \(r\ge1\) let \(P_r\) be the ordered set
\[
  0<1>2<3>\cdots
\]
with the \(r+1\) elements \(0,\dots,r\). Its nerve is a subdivided interval, so \(P_r\) is aspheric. But the product \(P=\prod_{r\ge1}P_r\) is not connected: in a chain of \(k\) arrows of \(P\) every coordinate changes by at most~\(k\), so the elements \((0)_r\) and \((r)_r\) cannot be joined.

Following scan~3 we call a functor \(p\colon E\to B\) a \emph{\(W_\infty\)-fibration} if for every functor \(X'\to X\) over \(B\) that belongs to \(W_\infty\) the functor \(E\times_BX'\to E\times_BX\) belongs to \(W_\infty\). On this page he also uses the word cohomological fibration.

\begin{proposition}\label{prop:vi5-zigzag-product}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is no class \(\mathcal T\) of functors such that a small category is aspheric if and only if it has the lifting property for all elements of~\(\mathcal T\). There is none such that the functors with the lifting property for all elements of \(\mathcal T\) are the proper functors, and the same is true for the smooth functors and for the \(W_\infty\)-fibrations.
\item In a closed model structure on \(\Cat\) with the weak equivalences \(W_\infty\) not all categories \(P_r\) are fibrant. So its fibrations are neither the \(W_\infty\)-fibrations nor the proper functors nor the smooth functors nor the functors that are proper and smooth.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scan~3 \cite{GrothCote105}, asks whether the \(W_\infty\)-fibrations are the fibrations of a closed model structure. For the \(W_\infty\)-fibrations (a) is \cite[Counterexample~50.10, p.~2642]{TomeVIB}, with the same products.}

\begin{proof}
(a) A product of functors that have the lifting property for \(u\) has it, too. The product of the functors \(P_r\to e\) is \(P\to e\), and \(P\) is not aspheric. Next consider the functors \(P_r^{\triangleleft}\to[1]\) that send the initial object to \(0\) and \(P_r\) to~\(1\). All categories \(L(x,\alpha)\) of the preceding proof have an initial object, except for one, which is~\(P_r\). So these functors are proper. For their product and for the arrow \((0)_r\to(1)_r\) the category \(L(x,\alpha)\) is \(P\), so the product is not proper. By passing to the opposite categories one obtains the assertion for smooth functors. For the \(W_\infty\)-fibrations see the reference.

(b) If all \(P_r\) are fibrant, then the functors \(P_r\to e\) are fibrations and weak equivalences. The functors that are both are characterized by a lifting property, so they are stable under products. Hence \(P\to e\) is a weak equivalence, which is wrong. On the other hand, for every small category \(X\) the functor \(X\to e\) is proper and smooth, since the categories in question have an initial or a final object, and it is a \(W_\infty\)-fibration, since \(W_\infty\) is stable under products with~\(X\).
\end{proof}

So the answer to the last question of scan~3 is no. The proof uses only that the weak equivalences are bijective on connected components, and that the \(P_r\) are aspheric. So the same is true for every basic localizer with this property.

There are closed model structures on \(\Cat\) with the weak equivalences \(W_\infty\) whose fibrations are \emph{some} of the \(W_\infty\)-fibrations. In the structure found by Thomason \cite{Thomason1980} a functor \(f\) is a fibration if \(\operatorname{Ex}^2N(f)\) is a Kan fibration. As \(\operatorname{Ex}^2N\) commutes with fiber products and detects the weak equivalences, base change along such a functor respects \(W_\infty\). In another structure, due to Cisinski, all fibrations are proper and smooth, and base change along them respects \(W_\infty\) as well \cite[Théorème~5.3.14, p.~230]{Cisinski2006}.

\subsection*{Arrows and paths}

For a topological space \(X\) the map from the space of paths in \(X\) to \(X\times X\) is a fibration. On scan~3, which he crossed out, Grothendieck looks for an analog in \(\Cat\). Let \(\underline{\mathrm{Ar}}(C)\) be the category of the arrows of a small category \(C\), and let
\[
  p=(s,t)\colon\underline{\mathrm{Ar}}(C)\longrightarrow C\times C
\]
be the functor that sends an arrow to its source and target. He writes that neither \(p\) nor \(s\) nor \(t\) is a fibration or an opfibration, that \(p\) is neither proper nor smooth, whereas \(s\) and \(t\) might be one or the other, and that \(p\) seems to be a \(W_\infty\)-fibration.

\begin{proposition}\label{prop:vi5-ar-fibration}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(s\) is a fibration, and hence smooth. The functor \(t\) is an opfibration, and hence proper.
\item The following conditions are equivalent: \(C\) is a groupoid; \(p\) is a fibration; \(p\) is an opfibration; \(p\) is smooth; \(p\) is proper; \(p\) is a \(W_\infty\)-fibration.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scan~3 \cite{GrothCote105}.}

\begin{proof}
(a) Let \(f\colon x\to y\) be an arrow of \(C\). For \(a\colon x'\to x\) the square \((a,\id_y)\) from \(fa\) to \(f\) is cartesian over \(a\), and for \(b\colon y\to y'\) the square \((\id_x,b)\) from \(f\) to \(bf\) is cocartesian over~\(b\). Fibrations are smooth and opfibrations are proper.

(b) Let \(f\colon x\to y\) be an arrow and \((a,b)\colon(x,y)\to(x',y')\) an arrow of \(C\times C\). The category of the arrows with source \(f\) over \((a,b)\) is the set of all \(f'\colon x'\to y'\) with \(f'a=bf\), without any arrows besides the identities. So \(p\) is proper if and only if there is always exactly one such \(f'\). If \(C\) is a groupoid, this is so: \(f'=bfa^{-1}\). Then \(p\) is a discrete opfibration, and for the same reason a discrete fibration, so \(p\) is a covering, and it is a \(W_\infty\)-fibration. Conversely let \(p\) be proper. For \(f=\id_x\) and \(b=\id_x\) we see that every arrow \(a\colon x\to x'\) has a left inverse. The left inverse has a left inverse, too, so \(a\) is invertible. The dual argument applies if \(p\) is smooth. Since fibrations are smooth and opfibrations are proper, it only remains to consider the last condition.

Let \(p\) be a \(W_\infty\)-fibration. Let \(u\colon y\to y'\) be an arrow and \(x\) an object of \(C\), and consider the functor \([1]\to C\times C\) given by \((\id_x,u)\). Base change along \(p\) replaces the inclusion \(\{0\}\to[1]\) by the inclusion of the set \(\Hom(x,y)\) in the category \(E\) that is the sum of the sets \(\Hom(x,y)\) and \(\Hom(x,y')\) with one arrow from \(f\) to \(uf\) for every \(f\in\Hom(x,y)\). On the connected components this is the map \(f\mapsto uf\) from \(\Hom(x,y)\) to \(\Hom(x,y')\). It has to be bijective for all \(x\), so \(u\) is invertible.
\end{proof}

So for the composites \(s\) and \(t\) the first remark on scan~3 is not right, and his conjecture that one of them is smooth and the other one proper is true. The functor \(p\) has none of the properties that he considers, unless \(C\) is a groupoid.

What he is looking for exists if one replaces the arrows by paths. Let \(J\) be the ordered set of the integers in which every even number is smaller than its two neighbors, and no other two numbers are comparable. Let \(\mathcal P(C)\) be the category of those functors from \(J\) to \(C\) that are constant on all sufficiently large integers and on all sufficiently small ones. The two constant values are the ends of the path, and an object of \(C\) defines a constant path. Then \(C\to\mathcal P(C)\) belongs to \(W_\infty\), and the functor \(\mathcal P(C)\to C\times C\) is proper and smooth (\cite[3.2.36--3.2.44, pp.~177--182]{Malt2020}; \cite[Propositions~12.24 and~12.25, pp.~607--608]{TomeVIB}). A functor that is proper and smooth is a \(W_\infty\)-fibration \cite[6.1.13 and Corollaires~6.4.8 and~6.4.16, pp.~241, 268 and~272]{Cisinski2006}. By base change every functor \(A\to C\) is a composite
\[
  A\longrightarrow A\times_C\mathcal P(C)\longrightarrow C
\]
of an element of \(W_\infty\) and a functor that is proper and smooth \cite[Théorème~3.2.45, p.~182]{Malt2020}. Grothendieck found this construction himself, in Chapter~VII of \emph{Les Dérivateurs} \cite[scans~422--432]{GrothendieckPaths}. Other constructions of this kind, with paths of variable finite length, are due to Evrard \cite{Evrard1975} and Shoikhet. There the second functor is a fibration in the sense of category theory, and the inverse image functors between its fibers belong to \(W_\infty\) \cite[Theorem~2.11]{Shoikhet2016}.
\section{Quillen pairs}
\label{sec:vi5-quillen-pairs-cisinski}

Scans~5--32 of cote~105, which he numbered from \(1\) to~\(12\), are about closed model structures on a topos. The cofibrations are the monomorphisms and the weak equivalences are a given class~\(W\). On scans~5--14 and 25--30 he first works out what depends on the lifting properties alone. In this section we follow him in this. The class \(W\) is taken up in Section~\ref{sec:vi5-from-W}.

Let \(\mathcal A\) be a category. For a class \(\Phi\) of arrows of \(\mathcal A\) let \(\Phi_*\) be the class of the arrows that have the right lifting property with respect to all elements of \(\Phi\), and \(\Phi^*\) the class of those that have the left lifting property. Two classes \(\Phi\) and \(\Psi\) form a \emph{dual pair} if \(\Phi=\Psi^*\) and \(\Psi=\Phi_*\). They form a \emph{Quillen pair} if moreover every arrow is a composite \(pi\) with \(i\in\Phi\) and \(p\in\Psi\) (scan~25). Today a Quillen pair is called a weak factorization system. Every class \(\Phi^*\) contains the isomorphisms and is stable under composition, under cobase change and under retracts in the category of arrows; he says direct factors for retracts. The classes \(\Phi_*\) have the dual properties.

\begin{proposition}\label{prop:vi5-quillen-pairs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\Phi\) and \(\Psi\) be classes of arrows such that \(\Psi\subset\Phi_*\) and such that every arrow is a composite \(pi\) with \(i\in\Phi\) and \(p\in\Psi\). Then \(\Phi=\Psi^*\) if and only if \(\Phi\) is stable under retracts, and \(\Psi=\Phi_*\) if and only if \(\Psi\) is stable under retracts.
\item Let \((C,TF)\) and \((TC,F)\) be two dual pairs with \(TC\subset C\), and let \(\widetilde W\) be the class of all composites \(pi\) with \(i\in TC\) and \(p\in TF\). Then \(TC=C\cap\widetilde W\) and \(TF=F\cap\widetilde W\).
\item Let \(C\) and \(W\) be classes of arrows, where \(W\) contains the isomorphisms and satisfies two out of three. The pairs \((C,F\cap W)\) and \((C\cap W,F)\) are Quillen pairs for a class \(F\) if and only if the following conditions hold.
\begin{enumerate}[label=\textup{\arabic*)}]
\item \(C\) and \(C\cap W\) are stable under retracts.
\item Every arrow is a composite \(pi\) with \(i\in C\) and \(p\in C_*\), and also one with \(i\in C\cap W\) and \(p\in(C\cap W)_*\).
\item \(C_*\subset W\).
\end{enumerate}
Then \(F=(C\cap W)_*\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scan~25 for~(a), scan~7 for~(b) and scan~30 for~(c) \cite{GrothCote105}. In (c) he assumes in addition that \(W\) is stable under retracts. For (b) see also \cite[Lemma~2.4]{Lee2015}.}

\begin{proof}
(a) Let \(\Phi\) be stable under retracts, and write \(f\in\Psi^*\) as \(f=pi\) with \(i\in\Phi\) and \(p\in\Psi\). Because \(f\) has the left lifting property with respect to \(p\), there is an arrow \(s\) with \(sf=i\) and \(ps=\id\). So \(f\) is a retract of \(i\), and \(f\in\Phi\). The other assertions are clear or dual.

(b) If \(f=pi\) belongs to \(C\), where \(i\in TC\) and \(p\in TF\), then \(f\) is a retract of \(i\) by the same argument, so \(f\in TC\). The rest is clear or dual.

(c) The conditions are necessary by (a), since \(F\cap W=C_*\). Conversely assume them, and put \(F=(C\cap W)_*\). By (a) the pairs \((C,C_*)\) and \((C\cap W,F)\) are Quillen pairs, and we have to show that \(C_*=F\cap W\). By~3) \(C_*\) is contained in \(F\cap W\). Let \(f\in F\cap W\), and write \(f=pi\) with \(i\in C\) and \(p\in C_*\). Then \(i\) belongs to \(W\) by two out of three. So \(i\in C\cap W\) has the left lifting property with respect to \(f\), and \(f\) is a retract of \(p\).
\end{proof}

If the conditions of~(c) hold, we call \((C,F,W)\) a \emph{closed model structure}. (Quillen assumes that \(\mathcal A\) has finite limits and colimits \cite{Quillen1967}. We mention such assumptions where they are used.) Its weak equivalences are the elements of the class \(\widetilde W\) of~(b). Conversely two Quillen pairs \((C,TF)\) and \((TC,F)\) with \(TC\subset C\) belong to a closed model structure if and only if \(\widetilde W\) satisfies two out of three. This is the condition~M5 of scan~14. It is not always satisfied: in the category of sets one can take for \(C\) the injective maps, for \(TF\) the surjective ones, for \(TC\) the bijections and for \(F\) all maps. Then \(\widetilde W\) consists of the surjective maps. Two Quillen pairs with \(TC\subset C\) are called a premodel structure by Barton \cite{Barton2020}. Conditions under which M5 holds are given by Lee \cite{Lee2015}.

The class \(W\) alone does not determine a closed model structure. The category of sets has six Quillen pairs and nine closed model structures, and in six of the nine all maps are weak equivalences \cite[Theorem~4.3]{AntolinCamarenaBarthel2025}. With the usual weak equivalences of simplicial sets there are infinitely many \cite{Beke2010}.

\subsection*{Saturation}

In (c) he wants \(W\) to be stable under retracts. On scan~25 he notes in the margin that this should not be necessary, and on scan~28 he doubts whether it follows from the other conditions. He knows from Quillen that \(W\) is even strongly saturated, that is, consists of all arrows that become invertible in \(W^{-1}\mathcal A\), if \(\mathcal A\) has finite limits and colimits. The first property holds in every category, the second one does not.

\begin{proposition}\label{prop:vi5-strong-saturation}
Let \((C,F,W)\) be a closed model structure on a category \(\mathcal A\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(W\) is stable under retracts.
\item If \(f\), \(g\), \(h\) are composable arrows such that \(gf\) and \(hg\) belong to \(W\), then \(f\), \(g\) and \(h\) belong to \(W\).
\item If \(\mathcal A\) has finite sums and finite products, then \(W\) is strongly saturated.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scans~25 and~28 \cite{GrothCote105}. If \(\mathcal A\) has amalgamated sums or fiber products, (a) is due to Joyal and Tierney \cite[Proposition~7.8]{JoyalTierney2007}, see also \cite[Lemma~11.3.3, p.~138]{Riehl2014}. If the factorizations with a first arrow in \(C\cap W\) can be chosen functorially, there is a simpler proof \cite[Lemma~2.4]{Riehl2009Concise}. We did not find (a) in general, or (b) without limits and colimits, in the literature. (c) is Quillen's theorem \cite[Chapter~I, §5, Proposition~1]{Quillen1967}, who assumes finite limits and colimits.}

\begin{proof}
(a) Let \(f\colon A\to B\) be a retract of an element \(w\colon X\to Y\) of~\(W\), by means of arrows \(i\), \(r\), \(j\), \(s\) with \(ri=\id_A\) and \(sj=\id_B\). Write \(f=hg\) with \(g\colon A\to D\) in \(C\cap W\) and \(h\in F\), and \(w=vu\) with \(u\colon X\to Z\) in \(C\cap W\) and \(v\in F\). Then \(v\) belongs to \(F\cap W\). By the lifting properties of \(g\) with respect to \(v\) and of \(u\) with respect to \(h\) there are arrows \(k\) and \(l\) such that the diagram
\[
\begin{tikzcd}
A\arrow[r,"i"]\arrow[d,"g"'] & X\arrow[r,"r"]\arrow[d,"u"] & A\arrow[d,"g"]\\
D\arrow[r,"k"]\arrow[d,"h"'] & Z\arrow[r,"l"]\arrow[d,"v"] & D\arrow[d,"h"]\\
B\arrow[r,"j"'] & Y\arrow[r,"s"'] & B
\end{tikzcd}
\]
commutes. Put \(e=lk\). If \(e\) is the identity, then \(h\) is a retract of \(v\) and belongs to \(W\). In general we only know that \(eg=g\) and \(he=h\). By two out of three \(e\) belongs to \(W\). Write \(e=yx\) with \(x\colon D\to T\) in \(C\cap W\) and \(y\in F\). Then \(y\) belongs to \(F\cap W\). Because \(hyx=h\), and because \(x\) has the left lifting property with respect to \(h\), there is an arrow \(t\colon T\to D\) with \(tx=\id_D\) and \(ht=hy\).

We show that \(h\) has the right lifting property with respect to every element \(c\colon M\to N\) of \(C\). Let \(m\colon M\to D\) and \(n\colon N\to B\) be arrows with \(hm=nc\). Then \(vkm=jhm=jnc\), and as \(v\in F\cap W\) there is an arrow \(b\colon N\to Z\) with \(bc=km\) and \(vb=jn\). Now \(yxm=em=lbc\), and as \(y\in F\cap W\) there is an arrow \(b'\colon N\to T\) with \(b'c=xm\) and \(yb'=lb\). So
\[
  (tb')c=txm=m,\qquad h(tb')=hyb'=hlb=svb=sjn=n.
\]
Hence \(h\in C_*=F\cap W\), and \(f=hg\) belongs to \(W\).

(b) Let \(f\colon X\to Y\), \(g\colon Y\to Z\) and \(h\colon Z\to V\). By two out of three it is enough to show that \(f\in W\). We first change the arrows in three steps. In each step \(gf\) and \(hg\) remain in \(W\), and \(f\) belongs to \(W\) if the new arrow \(f\) does.

Write \(h=h'\zeta\) with \(\zeta\colon Z\to Z'\) in \(C\cap W\) and \(h'\in F\), and \(hg=\pi\eta\) with \(\eta\colon Y\to Y'\) in \(C\cap W\) and \(\pi\in F\). Then \(\pi\in F\cap W\). There is an arrow \(g'\colon Y'\to Z'\) with \(g'\eta=\zeta g\) and \(h'g'=\pi\). We replace \(f\), \(g\), \(h\) by \(\eta f\), \(g'\), \(h'\), and have \(hg\in F\cap W\). Next we write \(g=g_2g_1\) with \(g_1\in C\) and \(g_2\in F\cap W\), and replace \(g\) and \(h\) by \(g_1\) and \(hg_2\). Finally we write \(f=f_2f_1\) with \(f_1\in C\cap W\) and \(f_2\in F\), and replace \(f\) by \(f_2\).

So we may assume that \(f\in F\), \(g\in C\) and \(hg\in F\cap W\). Then \(g\) has the left lifting property with respect to \(hg\), and there is an arrow \(\rho\colon Z\to Y\) with \(\rho g=\id_Y\). Write \(gf=\beta\alpha\) with \(\alpha\colon X\to Q\) in \(C\cap W\) and \(\beta\in F\). Then \(\beta\in F\cap W\). Because \(\rho\beta\alpha=\rho gf=f\), there is an arrow \(a\colon Q\to X\) with \(a\alpha=\id_X\) and \(fa=\rho\beta\). So \(f\) is a retract of \(\beta\), by means of \(\alpha\), \(a\), \(g\) and \(\rho\), and belongs to \(F\cap W\).

(c) By a theorem of Egger the localization \(W^{-1}\mathcal A\) is equivalent to the category of the objects that are both cofibrant and fibrant, with the homotopy classes of arrows \cite[Theorem~3.2]{Egger2006}. Let \(f\colon X\to Y\) be an arrow that becomes invertible. As on scan~28 we choose arrows
\[
  X\longleftarrow X_1\longrightarrow X_2,\qquad Y\longrightarrow Y_1\longleftarrow Y_2,
\]
where \(X_1\) is cofibrant, \(Y_1\) is fibrant, the arrows \(X_1\to X\) and \(Y_2\to Y_1\) belong to \(F\cap W\), the arrows \(X_1\to X_2\) and \(Y\to Y_1\) to \(C\cap W\), and where \(X_2\) is fibrant and \(Y_2\) cofibrant. The arrow from \(X_1\) to \(Y_1\) lifts to \(Y_2\) and then extends to an arrow \(g\colon X_2\to Y_2\). It becomes invertible, and \(f\) belongs to \(W\) if and only if \(g\) does. So we may assume that \(X\) and \(Y\) are cofibrant and fibrant.

Write \(f=pi\) with \(i\colon X\to X'\) in \(C\cap W\) and \(p\colon X'\to Y\) in \(F\). Then \(X'\) is cofibrant and fibrant, and \(p\) becomes invertible. So there is an arrow \(q\colon Y\to X'\) such that \(pq\) and \(qp\) are homotopic to the identities. For \(pq\) this means that the codiagonal of \(Y\) is a composite \(Y\amalg Y\to Z\to Y\) of an element of \(C\) and one of \(W\), and that there is an arrow \(h\colon Z\to Y\) with \(hj_0=pq\) and \(hj_1=\id_Y\), where \(j_0,j_1\colon Y\to Z\) come from the two inclusions of \(Y\) in \(Y\amalg Y\). As \(Y\) is cofibrant, \(j_0\) and \(j_1\) belong to \(C\cap W\). So there is an arrow \(k\colon Z\to X'\) with \(kj_0=q\) and \(pk=h\). Put \(q'=kj_1\). Then \(pq'=\id_Y\), and in the localization \(q'\) is equal to \(q\). So \(q'p\) is homotopic to \(\id_{X'}\), and by two out of three an arrow that is homotopic to an identity belongs to~\(W\). Now \(pq'=\id_Y\) shows that \(p\) is a retract of \(q'p\). By~(a) \(p\) belongs to \(W\), and so does~\(f\).
\end{proof}

For an element \(f\) of \(F\) whose source and target are cofibrant and fibrant, the proof of~(c) shows that \(f\in W\) if and only if there is an arrow \(s\) with \(fs=\id\) such that \(sf\) is homotopic to the identity. This is probably the ``retract property'' that Grothendieck mentions at the top of scan~28.

\begin{counterexample}\label{ce:vi5-not-strongly-saturated}
In general \(W\) is not strongly saturated. Let \([1]=\{0,1\}\) and \([2]=\{0,1,2\}\), and consider the maps
\[
  p,q\colon[1]\rightrightarrows[2],\quad p(x)=x+1,\ q(x)=x,\qquad c\colon[2]\to[1],\quad c(0)=0,\ c(1)=c(2)=1.
\]
They generate a subcategory \(\mathcal A\) of \(\Delta\) with two objects and \(13\) arrows. Let \(W\) consist of \(p\) and the identities, \(F\) of all arrows, and \(C\) of the arrows that are not of the form \(pm\). This is a closed model structure, and all arrows of \(\mathcal A\) become invertible in \(W^{-1}\mathcal A\).
\end{counterexample}

\begin{proof}
We have \(cq=\id\), and \(z=cp\) is the constant map with value~\(1\). So the arrows of \(\mathcal A\) with target \([1]\) are \(\id\), \(z\), \(c\) and~\(zc\). The arrows with target \([2]\) are the identity and the composites \(px\) and \(qx\), where \(x\) is one of these four. The four arrows send the largest element to~\(1\). So \(px\) sends it to~\(2\) and \(qx\) sends it to~\(1\), and an arrow \(px\) is never equal to an arrow~\(qx'\).

The elements of \(C\) are the arrows \(\varphi\) that have the left lifting property with respect to~\(p\). For if \(\varphi=pm\), then \(m\) and the identity of \([2]\) form a square without a lifting, because \(p\) is not surjective. Conversely let \(\varphi\in C\) and \(n\varphi=pm\). If \(n=pn'\), then \(n'\) is a lifting, since \(p\) is injective. The case \(n=qx\) is excluded by the last remark, and \(n=\id\) would mean that \(\varphi=pm\). Every arrow \(pm\) is the composite of \(m\in C\) and \(p\in W\). A retract of \(p\) is equal to~\(p\): the only arrow from \([1]\) to \([2]\) with a left inverse is~\(q\), and \(p\) is not of the form~\(qx\). So \((C,W)\) is a Quillen pair by Proposition~\ref{prop:vi5-quillen-pairs}(a). The identities are the only invertible arrows, and they form a Quillen pair together with the class of all arrows. As \(p\notin C\), this is the pair \((C\cap W,F)\).

\(W\) satisfies two out of three. Indeed \(py=p\) implies \(y=\id\), since \(p\) is injective. If \(y\) is not an identity and \(yp\) is defined, then \(y\) factors through~\(c\), and \(yp\) is constant. So \(yp=p\) implies \(y=\id\), and neither \(yp\) nor \(py\) is an identity.

In \(W^{-1}\mathcal A\) the arrow \(p\) is invertible. From \(zcp=zz=z=cp\) we get \(zc=c\), and then \(z=zcq=cq=\id\). So \(c\) is inverse to~\(p\), and because of \(cq=\id\) also \(q\) is invertible.
\end{proof}

Before he comes to these properties of closed model structures, Grothendieck considers conditions on a class \(W\) alone. On scan~5 he calls \(W\) weakly saturated if it contains the isomorphisms, satisfies two out of three and has the property~(i) below. The crossed-out scan~27 compares (i) with two other conditions, and he asks whether (iii) implies~(ii). On scan~18 he supposes that (iii) is not a consequence of weak saturation.

\begin{proposition}\label{prop:vi5-saturation-conditions}
Let \(W\) be a class of arrows of a category that contains the isomorphisms and satisfies two out of three. Consider the conditions
\begin{enumerate}[label=\textup{(\roman*)}]
\item if \(gf=\id\) and \(fg\in W\), then \(f\) and \(g\) belong to \(W\);
\item if \(gf\) and \(fg\) belong to \(W\), then \(f\) and \(g\) belong to \(W\);
\item \(W\) is stable under retracts.
\end{enumerate}
Each of the conditions \textup{(ii)} and \textup{(iii)} implies \textup{(i)}. No other implication between them holds in general, not even in categories of presheaves.
\end{proposition}
\sourcecredit{Cote~105, scans~5, 18 and~27 \cite{GrothCote105}.}

\begin{proof}
It is clear that (ii) implies (i). If \(gf=\id\), then \(f\) is a retract of \(fg\), by means of \(f\) and \(g\) on the sources and of the identity on the targets. So (iii) implies (i).

For the counterexamples let \(D\) be one of the following small categories, with a class \(W_D\) of arrows.

1) Let \(D\) have the objects \(a,b\) and, besides the identities, the arrows \(i\colon a\to b\), \(p\colon b\to a\) and \(e=ip\), with \(pi=\id_a\). Let \(W_D\) consist of the identities and~\(e\). Then (i) is not satisfied.

2) Let \(D\) be the monoid of the natural numbers with addition, as a category with one object, and \(W_D\) the set of the even numbers. A retract of an arrow is the arrow itself, so (iii) holds. But (ii) does not hold, since \(1+1\) is even.

3) Let \(D\) be the product of \([1]\) with the category in~1), and let \(W_D\) consist of the identities and of the arrow \(g=(0\to1,\id_b)\). The only endomorphisms in \(W_D\) are the identities, so (ii) holds. But \((0\to1,\id_a)\) is a retract of \(g\), so (iii) does not hold.

In each case \(W_D\) contains the isomorphisms and satisfies two out of three. In the category \(\widehat D\) of presheaves let \(W\) be the class of the arrows that are isomorphisms or are isomorphic to an element of~\(W_D\). Suppose that two of the arrows \(f\), \(g\), \(gf\) belong to~\(W\). If one of the two is an isomorphism, then so is the other one, or the other one is isomorphic to the third arrow; for an element of \(W_D\) that is not an identity has neither a left nor a right inverse. If none of the two is an isomorphism, then all three objects are representable, and we are in~\(D\). So \(W\) satisfies two out of three. A retract of the representable presheaf in~2) is isomorphic to it, and in~3) the source and the target of~\(g\) are not isomorphic. Hence (i), (ii) and~(iii) hold for \(W\) if they hold for \(W_D\), and they do not hold for \(W\) in the cases mentioned.
\end{proof}

The weak equivalences of a closed model structure satisfy all three conditions, by Proposition~\ref{prop:vi5-strong-saturation}. For \(W\) alone his supposition on scan~18 is right. In the situation of scan~18 the stability under retracts follows from other properties of~\(W\), see the remark after Theorem~\ref{thm:vi5-lawvere-interval-and-cisinski}.

\subsection*{Products}

Now let \(\mathcal A\) be a closed symmetric monoidal category with finite limits and colimits. Grothendieck has a topos with the cartesian product in mind. For arrows \(i\colon A\to B\), \(i'\colon A'\to B'\) and \(f\colon X\to Y\) he considers the arrows
\begin{align*}
  i'\boxtimes i&\colon(A'\otimes B)\amalg_{A'\otimes A}(B'\otimes A)\longrightarrow B'\otimes B,\\
  \underline\alpha(i,f)&\colon\uHom(B,X)\longrightarrow\uHom(B,Y)\times_{\uHom(A,Y)}\uHom(A,X).
\end{align*}

\begin{proposition}[Grothendieck]\label{prop:vi5-pushout-product-interval}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a natural isomorphism of arrows
\[
  \underline\alpha\bigl(i',\underline\alpha(i,f)\bigr)
     \simeq \underline\alpha(i'\boxtimes i,f).
\]
In particular, \(i'\) has the left lifting property with respect to \(\underline\alpha(i,f)\) if and only if \(i'\boxtimes i\) has it with respect to \(f\).
\item Let \((C,TF)\) and \((TC,F)\) be dual pairs with \(TC\subset C\), and let \(T\) be an object. Then
\begin{align*}
  C\otimes T\subset C&\iff\uHom(T,TF)\subset TF, & TC\otimes T\subset TC&\iff\uHom(T,F)\subset F,\\
  C\boxtimes C\subset C&\iff\underline\alpha(C,TF)\subset TF, & TC\boxtimes TC\subset TC&\iff\underline\alpha(TC,F)\subset F,\\
  TC\boxtimes C\subset TC&\iff\underline\alpha(C,F)\subset F&&\iff\underline\alpha(TC,F)\subset TF.
\end{align*}
\item Let \(\mathcal A\) be a topos with the cartesian product and \(e\) its final object. For a monomorphism \(i_0\colon A_0\to B_0\) and an object \(I\) with a section \(e\to I\) let \(h(i_0,I,e)\) be the inclusion of \((B_0\times e)\cup(A_0\times I)\) in \(B_0\times I\). Then
\[
  i'\boxtimes h(i_0,I,e)=h(i'\boxtimes i_0,I,e)
\]
for every monomorphism \(i'\), as subobjects of \(B'\times B_0\times I\). Let \(C\) be the class of the monomorphisms, \(\mathcal I\) a class of objects with a section, \((TC)_0\) the class of all \(h(i_0,I,e)\) with \(i_0\in C\) and \(I\in\mathcal I\), and put \(F=((TC)_0)_*\) and \(TC=F^*\). Then \(C\boxtimes C\subset C\) and \(TC\boxtimes C\subset TC\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~105, scans~7, 10, 12 and~14 \cite{GrothCote105}; beside the formula in~(c) he notes that it has to be verified with care. For simplicial sets with their usual model structure, \(C\boxtimes C\subset C\) and \(TC\boxtimes C\subset TC\) together express Quillen's axiom SM7 \cite[Chapter~II, §2]{Quillen1967}. For adjunctions of two variables between model categories see Hovey \cite[Definition~4.2.1 and Lemmas~4.2.2 and~4.2.4, pp.~107--108]{Hovey1999}. The lifting argument here needs no factorization axiom.}

\begin{proof}
(a) Write \(P=(A'\otimes B)\amalg_{A'\otimes A}(B'\otimes A)\). Both sources identify by adjunction with \(\uHom(B'\otimes B,X)\). To identify the targets, map an arbitrary object \(T\) into the target on the left. By adjunction and the definition of the two pullbacks this gives maps
\[
 T\otimes A'\otimes B\longrightarrow X,\qquad
 T\otimes B'\otimes A\longrightarrow X,\qquad
 T\otimes B'\otimes B\longrightarrow Y.
\]
The first two agree on \(T\otimes A'\otimes A\), and their composites with \(f\) are the restrictions of the third. Since \(T\otimes-\) preserves pushouts, the first two give precisely one map \(T\otimes P\to X\). Its composite with \(f\) is the restriction of the third map along \(T\otimes(i'\boxtimes i)\). This describes a map from \(T\) into the target on the right, naturally and reversibly. In both descriptions a map to the source gives this triple by restriction and composition with \(f\). This proves the isomorphism of arrows.

For \(T\) the tensor unit the triples are the commutative squares in the two lifting problems. In both cases the diagonals are exactly the maps \(B'\otimes B\to X\) inducing the given triple.

(b) For the first line take \(i=(\varnothing\to T)\) in~(a). The other equivalences follow from (a) and the definition of a dual pair. For instance \(TC\boxtimes C\subset TC=F^*\) means that every \(i'\in TC\) has the left lifting property with respect to \(\underline\alpha(i,f)\) for all \(i\in C\) and \(f\in F\), so that \(\underline\alpha(i,f)\in(TC)_*=F\). If one exchanges the two factors, one obtains the last condition.

(c) In a topos the union of two subobjects is their pushout over the intersection. Thus \(i'\boxtimes i_0\) is the inclusion of
\(D=(A'\times B_0)\cup(B'\times A_0)\) in \(B'\times B_0\). In particular \(C\boxtimes C\subset C\), and \(h(i_0,I,e)=i_0\boxtimes(e\to I)\). The source of \(i'\boxtimes h(i_0,I,e)\) is
\[
 (A'\times B_0\times I)\cup(B'\times A_0\times I)
       \cup(B'\times B_0\times e)
   =(D\times I)\cup(B'\times B_0\times e),
\]
since products preserve unions. This is the asserted identity, an instance of the associativity of the pushout product. In either bracketing the domain is the union of the same three subobjects.

It remains to pass from the generators to \(TC\). Fix \(i'\in C\) and \(f\in F\). For every \(j\in(TC)_0\), the arrow \(j\boxtimes i'\) lifts on the left of \(f\) by the identity just proved and symmetry. By~(a) this says that \(\underline\alpha(i',f)\in F\). Hence every \(i\in TC=F^*\) lifts on the left of \(\underline\alpha(i',f)\). Applying~(a) once more gives \(i\boxtimes i'\in TC\).

Taking \(i'=(\varnothing\to T)\) now gives \(TC\times T\subset TC\) and \(\uHom(T,F)\subset F\). In the example on scan~12 one can also see the latter inclusion directly. The product of \(h(i_0,I,e)\) with \(T\) is \(h(i_0\times\mathrm{id}_T,I,e)\), up to permutation of factors. Thus one may test \(\uHom(T,f)\) on the generators. Stability of \(C\) under products alone gives the corresponding assertion for \(C_*\).
\end{proof}

On scan~7 he writes that the two conditions in the first line of~(b), for \(C\) and \(TC\) and all~\(T\), imply those in the last line if one makes additional assumptions. The example below shows why a further hypothesis is needed. In the category of simplicial sets let \(C=TC\) be the class of the monomorphisms that have a left inverse. It is \(\Psi^*\) for the class \(\Psi\) of all morphisms \(X\to e\), and it is stable under products with every object. It contains the inclusion \(i\) of the vertex \(0\) in \(\Delta^1\), but not \(i\boxtimes i\), the inclusion of two edges of a square in the square: a left inverse would send the vertex \((1,1)\) to an end of edges that start in \((1,0)\) and in \((0,1)\), and there is no such vertex.

In the situation of~(c) let \(Y\) be an object for which \(Y\to e\) belongs to \(F\), and let \(I\) have two disjoint sections. Then \(e\amalg e\to I\) is a monomorphism, and by~(b) the arrow \(\uHom(I,Y)\to Y\times Y\) belongs to~\(F\). For simplicial sets and \(I=\Delta^1\) this is the remark at the top of the crossed-out scan~27. There he seems to ask in addition whether the fibers over \(b\to a\to Y\times Y\) and over \(a\to Y\times Y\) are weakly equivalent for every arrow \(b\to a\) between representable presheaves. They are if \(b\to a\) is a weak equivalence and if base change along the elements of \(F\) respects the weak equivalences. This is the condition~\textcircled{d} of scan~22, see the end of the next section.
\section{Model structures with given weak equivalences}
\label{sec:vi5-from-W}

Let \(\mathcal A\) be a topos with the final object \(e\), let \(C\) be the class of its monomorphisms, and let \(W\) be a class of arrows, the weak equivalences. Is there a closed model structure with these cofibrations and these weak equivalences? On scans~14--20 of cote~105 Grothendieck tries to construct it from cylinders \(B\times I\), where \(I\) is aspheric for \(W\). On scan~22 he takes \(C\cap W\) for the trivial cofibrations and asks which properties of \(W\) are needed. In both cases he comes to a clear question and leaves it open. The answers are due to Cisinski, for all toposes \cite{Cisinski2002} and in more detail for categories of presheaves \cite{Cisinski2006}.

Let \(\mathcal I\) be a class of objects \(I\) of \(\mathcal A\) with a given section \(e\to I\). He calls it a bunch. As in Proposition~\ref{prop:vi5-pushout-product-interval}(c) let \((TC)_0\) be the class of the inclusions
\[
  h(i_0,I,e)\colon(B_0\times e)\cup(A_0\times I)\longrightarrow B_0\times I
\]
for all monomorphisms \(i_0\colon A_0\to B_0\) and all \(I\in\mathcal I\), and put
\[
  F=((TC)_0)_*,\qquad TC=F^*,\qquad TF=C_*.
\]
Let \(\widetilde W\) be the class of all composites \(pi\) with \(i\in TC\) and \(p\in TF\). It depends on \(\mathcal I\), but not on \(W\). Two questions arise. Does \(\widetilde W\) satisfy two out of three, so that it is the class of weak equivalences of a closed model structure (M5 on scan~14)? Is \(\widetilde W=W\) if the objects of \(\mathcal I\) are aspheric for \(W\) and if there are enough of them (scans~14--20)?

A \emph{separating interval} is an object \(I\) with two disjoint sections, its ends. The subobject classifier \(L\) of \(\mathcal A\), which he calls the Lawvere element, is one: its ends are the sections that correspond to the subobjects \(\varnothing\) and \(e\) of~\(e\). We write \(UW\) for the class of the arrows \(u\) such that \(u\times\id_Z\) belongs to \(W\) for all objects~\(Z\).

\begin{theorem}[Grothendieck]\label{thm:vi5-lawvere-interval-and-cisinski}
Let \(W\) be weakly saturated: it contains the isomorphisms, it satisfies two out of three, and \(gf=\id\) and \(fg\in W\) imply \(f,g\in W\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The arrow \(L\to e\) belongs to \(TF\). The following conditions are equivalent: \(TF\subset W\); \((L\to e)\in UW\); there is a separating interval \(I\) with \((I\to e)\in UW\). If they hold, then all homotopy equivalences with respect to homotopies \(X\times L\to Y\) belong to~\(W\).
\item Assume the following.
\begin{enumerate}[label=\textup{\arabic*)}]
\item \((L\to e)\in UW\).
\item \((I\to e)\in UW\) for all \(I\in\mathcal I\).
\item The monomorphisms in \(W\) are stable under cobase change.
\item They are stable under transfinite composition.
\item \(W\) is stable under retracts.
\end{enumerate}
If \(\mathcal I\) is a set, then \(\widetilde W\subset W\).
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~105, scans~16 and~18 \cite{GrothCote105}. Compare \cite[Proposition~3.8, p.~67]{Cisinski2002}.}

\begin{proof}
(a) Let \(A\to B\) be a monomorphism. An arrow \(A\to L\) is a subobject \(U\) of \(A\). It is also a subobject of \(B\), and \(U\cap A=U\). So every arrow \(A\to L\) extends to \(B\), that is, \((L\to e)\in TF\). By base change \(L\times Z\to Z\) belongs to \(TF\) for every \(Z\). Hence \(TF\subset W\) implies \((L\to e)\in UW\).

Now let \(I\) be a separating interval with the ends \(\partial_0,\partial_1\) and \((I\to e)\in UW\), and let \(f\colon X\to Y\) be an element of \(TF\). Because \(\varnothing\to Y\) is a monomorphism, there is an \(s\) with \(fs=\id_Y\). Because \(X\amalg X\to X\times I\) is one, there is an arrow \(H\colon X\times I\to X\) with \(fH=f\,\mathrm{pr}_1\) that is \(sf\) on the end \(\partial_0\) and \(\id_X\) on the end~\(\partial_1\). By assumption \(\mathrm{pr}_1\colon X\times I\to X\) belongs to \(W\), so the two inclusions of \(X\) in \(X\times I\) belong to \(W\), then \(H\), and then \(sf\). As \(fs=\id\), we obtain \(f\in W\).

For the last assertion we note that if two arrows are connected by a homotopy and one of them belongs to \(W\), then so does the other one, by the same argument. Let \(f\colon X\to Y\) and \(g\colon Y\to X\) be homotopy equivalences that are inverse to each other. Assume first that there is one homotopy \(H\colon X\times L\to X\) between \(\id_X\) and \(gf\). Let \(Z\) be the amalgamated sum of \(X\times L\) and \(Y\) under \(X\), for the arrow \(f\) and for the end of \(X\times L\) at which \(H\) is~\(gf\). Let \(j\colon X\to Z\) come from the other end, let \(d\colon Y\to Z\) be the canonical arrow, and let \(c\colon Z\to Y\) be given by \(f\,\mathrm{pr}_1\) and \(\id_Y\). Then \(cj=f\) and \(cd=\id_Y\). As \(L\) is a lattice, \(X\times L\) can be contracted to each of its ends, and so \(dc\) is homotopic to \(\id_Z\). Hence \(dc\in W\), and \(c,d\in W\). From \(H\) and \(g\) we obtain an arrow \(r\colon Z\to X\) with \(rj=\id_X\). Since \(c\) and \(f\) are homotopy equivalences, so is \(j\), and \(jr\) is connected with \(\id_Z\) by a chain of homotopies. Hence \(jr\in W\), and \(j\in W\), and \(f=cj\in W\). If \(\id_X\) and \(gf\) are connected by a chain of homotopies, one glues several copies of \(X\times L\).

(b) By (a) \(TF\) is contained in \(W\). Let \(i_0\colon A_0\to B_0\) be a monomorphism and \(I\in\mathcal I\). By~2) the arrows \(A_0\to A_0\times I\) and \(B_0\to B_0\times I\) belong to \(W\). The arrow \(B_0\to(B_0\times e)\cup(A_0\times I)\) comes from the first one by cobase change, so it belongs to \(W\) by~3), and by two out of three \(h(i_0,I,e)\in W\). Hence \((TC)_0\subset W\).

There is a set \(M\) of monomorphisms with \(M_*=C_*\) (\cite[Proposition~1.12]{Beke2000}; \cite[Proposition~1.29, p.~50]{Cisinski2002}). So \((C,TF)\) is a Quillen pair by Theorem~\ref{thm:vi5-small-object-factorization}, whatever \(W\) is, as he notes on scan~22. By Proposition~\ref{prop:vi5-pushout-product-interval}(a) an arrow has the right lifting property with respect to \(h(i_0,I,e)\) for all monomorphisms \(i_0\) if it has it for the elements of~\(M\). So \(F\) is defined by a set of elements of \((TC)_0\). By Theorem~\ref{thm:vi5-small-object-factorization} every arrow is a composite \(pi\) with \(p\in F\), where \(i\) comes from elements of \((TC)_0\) by cobase changes and transfinite composition. So \(i\) belongs to \(TC\), and by~3) and~4) to \(W\). If the given arrow belongs to \(TC\), then it is a retract of \(i\), and it belongs to \(W\) by~5). So \(TC\subset W\), and \(\widetilde W\subset W\).
\end{proof}

At first Grothendieck assumed only that there is some separating interval that belongs to \(TF\) over \(e\). That \(L\) is one was a surprise to him, as the margin of scan~16 shows.

Beside~5) he asks whether saturation implies this condition. By Proposition~\ref{prop:vi5-saturation-conditions} it is not a consequence of the weak saturation. But it is a consequence of 1), 3) and~4). Following Cisinski we call a class \(W\) of arrows of \(\mathcal A\) an \emph{\(\mathcal A\)-localizer} if it satisfies two out of three, contains \(TF\), and if the monomorphisms in \(W\) are stable under cobase change and transfinite composition. Every \(\mathcal A\)-localizer is strongly saturated \cite[Définition~3.4 and Corollaire~3.10, pp.~67--68]{Cisinski2002}, and so it is stable under retracts.

\subsection*{The class \texorpdfstring{\(\widetilde W\)}{W tilde}}

Now let \(\mathcal A=\widehat A\) be a category of presheaves, and let \(\mathcal I\) be a set that contains a separating interval \(I\) with each of its two ends as the given section. Let \(V\) be the smallest \(\widehat A\)-localizer that contains the projections \(J\times X\to X\) for all \(J\in\mathcal I\) and all presheaves~\(X\).

\begin{theorem}[Cisinski]\label{thm:vi5-w-tilde}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The classes \(C\) and \(V\) belong to a closed model structure on \(\widehat A\), and \(\widetilde W\subset V\).
\item The class \(\widetilde W\) is stable under composition. If \(f\) and \(gf\) belong to \(\widetilde W\), then so does~\(g\).
\item The following conditions are equivalent: \(\widetilde W\) satisfies two out of three; \(\widetilde W=V\); \(TC=C\cap V\); \(F\cap V=TF\).
\end{enumerate}
\end{theorem}
\sourcecredit{\cite[Théorème~1.3.22, p.~33, Propositions~1.3.47, 1.3.57 and~1.3.61, pp.~46--51, and Proposition~1.4.2, p.~52]{Cisinski2006}.}

\begin{proof}
The class \(TC\) is generated by a set of monomorphisms, it contains \(h(i_0,I,\partial_0)\) and \(h(i_0,I,\partial_1)\) for all \(i_0\in C\), and \(TC\boxtimes C\subset TC\) by Proposition~\ref{prop:vi5-pushout-product-interval}(c). So it is a class of anodyne extensions for the cylinders \(I\times X\) in the sense of \cite[Définition~1.3.10, p.~27]{Cisinski2006}. By the results quoted above, the monomorphisms and the smallest \(\widehat A\)-localizer \(V'\) that contains \(TC\) belong to a closed model structure, and \(\widetilde W\) is the class of what Cisinski calls absolute weak equivalences, which has the properties in~(b). We have \(V'=V\). Indeed, \(X\to J\times X\) is \(h(\varnothing\to X,J,e)\), so \(J\times X\to X\) belongs to \(V'\) for \(J\in\mathcal I\). On the other hand \(TC\subset V\) by Theorem~\ref{thm:vi5-lawvere-interval-and-cisinski}(b), applied to \(V\) in the place of~\(W\).

(c) The class \(V\) is also the smallest class that contains \(TC\) and satisfies two out of three \cite[Scholie~1.3.62, pp.~51--52]{Cisinski2006}. So the first condition implies the second one, and the converse is clear. The second one implies the other two by Proposition~\ref{prop:vi5-quillen-pairs}(b). Write \(f\in V\) as \(f=pi\) with \(i\in TC\) and \(p\in F\). Then \(p\in F\cap V\), so \(f\in\widetilde W\) if \(F\cap V=TF\). Write it as \(f=qj\) with \(j\in C\) and \(q\in TF\). Then \(j\in C\cap V\), so \(f\in\widetilde W\) if \(TC=C\cap V\).
\end{proof}

So M5 holds if and only if \(\widetilde W=V\). If \(W\) satisfies 1)--5), then \(V\subset W\), and \(\widetilde W=W\) if and only if \(V=W\) and M5 holds. If \(\mathcal I\) consists of \(L\) with its two ends, then \(V\) is the smallest \(\widehat A\)-localizer, because the projections \(L\times X\to X\) belong to \(TF\). This agrees with a remark in the margin of scan~20: \(L\) alone gives only one class \(\widetilde W\), and so it cannot give every~\(W\). There is one more restriction on the classes \(W\) that one can obtain in this way. Base change along the elements of \((C\cap V)_*\) always respects \(V\) \cite[Corollaire~1.5.7, p.~66]{Cisinski2006}, and this is not true for every~\(W\), as we will see below.

Does M5 hold? For simplicial sets and \(I=\Delta^1\) it does, see below. In general it does not \cite[Remarque~1.3.46, p.~45]{Cisinski2006}. We give an example that uses only one interval with its two ends. Consider the full subcategory of \(\Delta\) with the objects \([0]\) and~\([1]\). The presheaves on it are the directed graphs in which every vertex \(x\) has a degenerate edge from \(x\) to~\(x\). We call them graphs for short. The representable presheaf \([1]\) is the graph with two vertices and one edge that is not degenerate.

\begin{proposition}\label{prop:vi5-m5-graphs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\mathcal I\) consist of the graph \([1]\) with each of its two ends. Then \(V\) is the class \(V_0\) of all morphisms of graphs that are bijective on the sets of connected components. For \(N\ge3\) let \(C_N\) be the graph with the vertices \(i\in\Z/N\) and one edge from \(i\) to \(i+1\) for every \(i\), besides the degenerate edges, and let \(q\colon C_{2N}\to C_N\) be the reduction modulo~\(N\). Then \(C_{2N}\to e\) and \(C_N\to e\) belong to \(\widetilde W\), but \(q\) does not. So \(\widetilde W\) does not satisfy two out of three.
\item Let \(\mathcal I\) be a set of connected graphs with a given vertex that contains all finite ones up to isomorphism. Then \(V=V_0\) and \(\widetilde W=V\).
\end{enumerate}
\end{proposition}

\begin{proof}
A product of two connected graphs is connected, because of the degenerate edges. So \(J\times X\to X\) belongs to \(V_0\) for every connected graph~\(J\). The class \(V_0\) is a localizer in the sense above, since the set of connected components commutes with direct limits, and since an element of \(TF\) is surjective on the vertices and two vertices are joined by an edge if their images are. So \(V\subset V_0\) in (a) and in~(b).

(a) The monomorphisms of graphs are obtained from \(\varnothing\to[0]\) and from the inclusion of the two vertices in \([1]\) by sums, cobase change and composition. So \(F\) is defined by two lifting properties: for edges with a given beginning or a given end, and for the square \([1]\times[1]\), where three sides are given, the fourth one being \([1]\times\{0\}\) or \([1]\times\{1\}\). The square has the vertices \((0,0),(1,0),(0,1),(1,1)\), its four sides, and the diagonal from \((0,0)\) to~\((1,1)\).

Let \(X\to e\) belong to \(F\), and write \(x\sim y\) if there is an edge from \(x\) to \(y\) in~\(X\). If \(x\sim x'\), \(x\sim y\) and \(x'\sim y'\), then \(y\sim y'\), because three sides of a square extend to the square. For \(x'=y'=x\) we get that \(x\sim y\) implies \(y\sim x\), and for \(y'=x'\) that \(x\sim x'\) and \(x\sim y\) imply \(y\sim x'\). So \(\sim\) is an equivalence relation, and its classes are the connected components. It follows that two morphisms \(g,g'\) from a graph \(Y\) to \(X\) are homotopic by a homotopy \([1]\times Y\to X\) if \(g(y)\) and \(g'(y)\) lie in the same component for every vertex \(y\).

Let \(f\) be an element of \(V_0\). In the model structure of Theorem~\ref{thm:vi5-w-tilde}(a) we can replace it by a morphism \(f'\colon X'\to Y'\) for which \(X'\to e\) and \(Y'\to e\) belong to \(F\), by means of two elements of \(TC\subset V\). Then \(f'\in V_0\). Choose for every component of \(Y'\) a vertex in the corresponding component of \(X'\). This defines a morphism \(g\colon Y'\to X'\) that is constant on the components, and \(gf'\) and \(f'g\) are homotopic to the identities. So \(f'\) becomes invertible in the localization by \(V\), and it belongs to \(V\), and so does~\(f\).

If \(X\) is a connected graph and not empty, write \(X\to e\) as \(pi\) with \(i\colon X\to X'\) in \(TC\) and \(p\colon X'\to e\) in \(F\). Then \(X'\) is connected and not empty, so any two of its vertices are joined by an edge, and \(p\) belongs to \(TF\). Hence \((X\to e)\in\widetilde W\). In particular this is true for \(C_N\) and~\(C_{2N}\).

As \(N\ge3\), every morphism from the square to \(C_N\) factors through one of the edges: if there are edges from \(a\) to \(b\), from \(b\) to \(d\) and from \(a\) to \(d\), then \(b\) is \(a\) or~\(d\). The inverse image of an edge in \(C_{2N}\) is the sum of two copies of this edge. So \(q\) has the right lifting property with respect to every inclusion of a non-empty connected graph in an edge or in the square, and \(q\in F\). But \(q\) does not belong to \(TF\), because the vertices \(0\) and \(N+1\) of \(C_{2N}\) are not joined by an edge, whereas their images \(0\) and \(1\) are. By Proposition~\ref{prop:vi5-quillen-pairs}(b) \(q\notin\widetilde W\).

(b) By (a) \(V_0\) is contained in \(V\). We show that every \(q\colon E\to B\) in \(F\cap V_0\) belongs to \(TF\). For a finite connected graph \(J\) and a vertex \(j\) of \(J\), a morphism \(J\to B\) lifts to \(E\), with a given value at~\(j\). Let \(b\) be a vertex of \(B\). It is joined to a vertex \(q(x)\) by a path. We lift the path and see that \(b\) lies in the image of~\(E\).

Let \(x\) and \(y\) be vertices of \(E\) and \(\beta\) an edge from \(q(x)\) to \(q(y)\). We need an edge from \(x\) to \(y\) over~\(\beta\). As \(q\in V_0\), there is a path \(\gamma\colon P\to E\) from \(x\) to~\(y\), where \(P\) is a finite chain of edges in one or the other direction. We join the ends of \(P\) by one more edge and obtain a finite connected graph with a morphism to \(B\), given by \(q\gamma\) and~\(\beta\). We lift it with the value \(x\) at the beginning of~\(P\). This gives a second path \(\gamma'\) over \(q\gamma\), from \(x\) to a vertex \(y'\), and an edge \(\beta'\) from \(x\) to \(y'\) over~\(\beta\). Both \(\gamma\) and \(\gamma'\) begin in \(x\). By the lifting property for \(h(i_0,P,p_0)\), where \(i_0\) is the inclusion of the two vertices in \([1]\) and \(p_0\) is the beginning of~\(P\), there is a morphism \([1]\times P\to E\) over \(q\gamma\) that is \(\gamma'\) on one end and \(\gamma\) on the other one. At the end of \(P\) it gives an edge from \(y'\) to \(y\) over the degenerate edge of \(q(y)\). This edge, \(\beta'\) and the degenerate edge of \(x\) are three sides of a square over~\(\beta\). The fourth side is an edge from \(x\) to \(y\) over~\(\beta\).
\end{proof}

\subsection*{The two cases of scan 20}

Grothendieck would like to have \(\widetilde W=W\) in two cases for a suitable bunch~\(\mathcal I\) of aspheric objects:
\begin{enumerate}[label=\textup{\alph*)}]
\item \(\mathcal A=\widehat A\) for a local test category \(A\), and \(W=W_A\);
\item \(\mathcal A=\widehat{A_0\times T}\) for a test category \(T\) and a small category \(A_0\), where \(W\) is defined componentwise: \(X\to Y\) belongs to \(W\) if \(X(a,-)\to Y(a,-)\) belongs to \(W_T\) for every \(a\in A_0\).
\end{enumerate}

\begin{correction}[The classes \(\widetilde W\) and \(W\) can be different]
\label{corr:vi5-tc0-counterexample}
Let \(\mathcal I\) be any class of objects with a section.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A=\Delta\times[1]\), and let \(W=W_A\) be defined by the usual weak equivalences of~\(\Cat\). Then \(\widetilde W\ne W\).
\item Let \(T=\Delta\) and let \(A_0\) be a group \(G\ne1\), considered as a category with one object. Let \(W\) consist of the morphisms of simplicial \(G\)-sets that are weak equivalences of simplicial sets. Then \(\widetilde W\ne W\).
\item Let \(A=\Delta\), and let \(W\) be the class of the usual weak equivalences. If \(\mathcal I\) consists of \(\Delta^1\) with each of its two ends, then \(\widetilde W=W\). If \(\mathcal I\) consists of \(\Delta^1\) with only one of them, then \(\widetilde W\ne W\).
\end{enumerate}
\end{correction}
\sourcecredit{Cote~105, scans~20 and~32 \cite{GrothCote105}. For (a) and (b) see \cite[Theorems~9.6 and~9.7, pp.~379--380]{TomeVIB}. The first part of~(c) is due to Gabriel and Zisman \cite[Chapter~IV]{GabrielZisman1967} and Quillen \cite{Quillen1967}, see \cite[2.1.3--2.1.5 and Théorème~2.1.42, pp.~84 and~100]{Cisinski2006}, the second part is \cite[Proposition~9.13, p.~386]{TomeVIB}.}

\begin{proof}
In (a) and~(b) we give an arrow \(X\to e\) in \(F\cap W\) that has no right inverse, so that it does not belong to \(TF=F\cap\widetilde W\).

(a) A presheaf on \(A\) is a morphism \(X_1\to X_0\) of simplicial sets, and a morphism \(X\to Y\) belongs to \(W\) if and only if \(X_0\to Y_0\) is a weak equivalence. Let \(X\) be the subobject \(\varnothing\to\Delta^0\) of \(e=(\Delta^0\to\Delta^0)\). Then \(X\to e\) belongs to \(W\). It belongs to \(F\), because an arrow from \((B_0\times e)\cup(A_0\times I)\) to \(X\) gives an arrow \(B_0\times I\to B_0\to X\), and two arrows to \(X\) are equal if they have the same source.

(b) Let \(X=EG\), so that \(X_n=G^{n+1}\). Then \(X\to e\) belongs to \(W\). A morphism of simplicial \(G\)-sets \(Z\to EG\) is the same thing as a \(G\)-map \(Z_0\to G\). A vertex of \(B_0\times I\) that does not belong to \((B_0\times e)\cup(A_0\times I)\) is a pair \((b,t)\), and we may send it to the image of \((b,e)\). So \(X\to e\) belongs to \(F\). It has no right inverse, because no element of \(G\) is fixed by~\(G\).

(c) See the references. For the last assertion let the section of \(\Delta^1\) be the vertex~\(0\). Then the inclusion of the vertex \(1\) in \(\Delta^1\) belongs to \(F\cap W\), and not to \(TF\).
\end{proof}

\begin{remark}\label{rem:vi5-tc0-generated}
In (a) and~(b) already the localizer \(V\) of Theorem~\ref{thm:vi5-w-tilde} is different from \(W\), for every set \(\mathcal I\). In~(a) consider the morphisms \(X\to Y\) for which \(X_1\) and \(Y_1\) are both empty or both not empty. They form an \(\widehat A\)-localizer. It contains the projections \(J\times X\to X\), because \(J_1\) is not empty if \(J\) has a section, but it does not contain \((\varnothing\to\Delta^0)\to e\). In~(b) one takes the simplicial sets of fixed points \(X^G\) in the place of~\(X_1\). So these examples are independent of the question~M5.

If one takes for \(\mathcal I\) the class of \emph{all} objects with a section that are aspheric over \(e\), as on scan~14, then \(\mathcal I\) is not a set. Let \(A=\Delta\), and let \(W=W_A\) be defined by an accessible basic localizer that does not contain all functors. Then some set of objects gives the same class \(F\) as the class~\(\mathcal I\), and \(\widetilde W=W\) if and only if the basic localizer is proper \cite[Theorem~9.15, p.~389]{TomeVIB}. But if there are no measurable cardinals, then there are a class \(W\) with the properties 1)--5) and a class \(\mathcal I\) of simplicial sets that are aspheric for \(W\), such that no set gives the same class~\(F\) \cite[Theorem~9.27, p.~402]{TomeVIB}.
\end{remark}

\subsection*{The trivial cofibrations as given by \texorpdfstring{\(W\)}{W}}

On scan~22 he starts again. Now \(TC\) is the class \(C\cap W\) and \(F=TC_*\), and he lists what has to be shown: \textcircled{a}~\(F^*=TC\); \textcircled{b}~\(TF=F\cap W\); \textcircled{c}~the two factorizations; and \textcircled{d}~base change along the elements of \(F\) respects~\(W\). He gives particular weight to~\textcircled{d}. By Proposition~\ref{prop:vi5-quillen-pairs}(c) the conditions \textcircled{a} and \textcircled{b} follow from \textcircled{c} and \(TF\subset W\), if \(C\cap W\) is stable under retracts. For \textcircled{c} one needs a set of arrows that defines~\(F\). This is the point that he could not settle.

\begin{theorem}[Cisinski]\label{thm:vi5-given-w}
Let \(A\) be a small category. For a class \(W\) of arrows of \(\widehat A\) the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(C\) and \(W\) belong to a closed model structure on \(\widehat A\), and there is a set \(S\subset C\cap W\) with \(S_*=(C\cap W)_*\).
\item \(W\) is the \(\widehat A\)-localizer generated by some set of arrows.
\end{enumerate}
In every topos \textup{(ii)} implies~\textup{(i)}.
\end{theorem}
\sourcecredit{\cite[Théorème~3.9, p.~68]{Cisinski2002}; \cite[Théorème~1.4.3 and Remarque~1.4.4, pp.~53--54]{Cisinski2006}.}

A localizer with the property~(ii) is called \emph{accessible}. If one assumes Vopěnka's principle, a strong axiom of set theory (see Section~\ref{sec:vi1-vopenka}), then every localizer is accessible \cite[Scholie~1.4.6, p.~54]{Cisinski2006}. The theorem applies to both cases of scan~20. In case~a) let \(W_A\) be defined by an accessible basic localizer, for instance by the usual weak equivalences of~\(\Cat\); then \(W_A\) is accessible \cite[Corollaire~4.2.18, p.~187]{Cisinski2006}. See also Theorem~\ref{thm:vi4-model-structures}. In case~b) the class \(W\) is accessible if \(W_T\) is \cite[Corollaire~3.14, p.~71]{Cisinski2002}. For \(T=\Delta\) this model structure was found by Jardine \cite{Jardine1987}. So in both cases there is a closed model structure with the given weak equivalences. One obtains it by his first method, too, if one adds the arrows of a set \(S\) as in~(i) to the class \((TC)_0\) \cite[Proposition~9.12, p.~385]{TomeVIB}.

In an arbitrary category with finite limits and colimits one cannot expect a criterion of this form. Droz and Zakharevich show that it cannot be expressed by conditions of first order whether a given class \(W\) is the class of weak equivalences of some closed model structure \cite{DrozZakharevich2014}.

Condition \textcircled{d}, which he calls strictness on scan~32, is not automatic. The dual condition, that cobase change along monomorphisms respects \(W\), is satisfied for every accessible \(\widehat A\)-localizer \cite[Remarque~1.5.2, p.~65]{Cisinski2006}. For \textcircled{d} itself we have seen that it holds for the classes~\(V\). Let \(A\ne\varnothing\) be a local test category for an accessible basic localizer \(\mathcal W\). Then \textcircled{d} holds for \(W_A\) if and only if \(\mathcal W\) is proper \cite[Théorème~4.4.30, p.~210]{Cisinski2006}, that is, if and only if \(\mathcal W\) is generated by functors \(D\to e\) \cite[Corollary~60.1, p.~2808]{TomeVIB}. This is so for the usual weak equivalences. It is not so if \(\mathcal W\) consists of the functors that induce isomorphisms on the homology with rational or with integral coefficients \cite[Proposition~9.4.6 and Scholie~9.4.7, p.~374]{Cisinski2006}.

\subsection*{Horns}

At the end of these pages, on scan~32, Grothendieck compares his point of view with that of Kan and Quillen. For Grothendieck \(W\) is given by cohomological criteria. For them \(W\) comes from the lifting property for horns. What remains to be understood, he writes, is why for a general test category \(C\cap W\) should be the saturation of a class \((TC)_0\) that is given in advance, and he thinks of the anodyne extensions of Gabriel and Zisman.

By Theorem~\ref{thm:vi5-given-w} there is always a set of generators if \(W\) is accessible, but the theorem does not say which one. By Theorem~\ref{thm:vi5-w-tilde} the inclusions \(h(i_0,I,e)\) generate \(C\cap W\) if and only if \(W=V\) and M5 holds. By Correction~\ref{corr:vi5-tc0-counterexample} this is true for \(\Delta\), where one can also take the inclusions of the horns \cite[Chapter~IV, 2.1]{GabrielZisman1967}, and it is wrong for some other test categories. For cubical sets it is true for the usual weak equivalences, with the inclusions of the open boxes \cite[Théorème~8.4.38, p.~350]{Cisinski2006}. More generally let \(A\) be a local test category that is regular skeletal in the sense of Cisinski, for instance \(\Delta\), the category of cubes or Joyal's category~\(\Theta\), and let \(W_A\) be the localizer~\(V\) for the usual weak equivalences. Then \(TC=C\cap W_A\) if and only if every monomorphism between representable presheaves belongs to~\(TC\) \cite[Théorème~8.2.18, p.~327]{Cisinski2006}. So if one adds these monomorphisms to \((TC)_0\), one has generators of \(C\cap W_A\) \cite[Corollaire~8.2.19, p.~328]{Cisinski2006}.
\section{Factorization}
\label{sec:vi5-small-object}

For a closed model structure one has to write every arrow as a composite of a cofibration and a fibration. On scans~34--40 of cote~105 Grothendieck studies this problem in a category \(M\), for a class \(\Phi_0\) of arrows, with \(\Psi=(\Phi_0)_*\). When is every arrow a composite \(pi\) with \(i\in\Psi^*\) and \(p\in\Psi\)? The construction is the one that Quillen uses for topological spaces and for simplicial sets \cite[Chapter~II, §3]{Quillen1967}, repeated as often as necessary. Quillen calls it the small object argument. Then he asks two more questions. Is \(\Psi^*\) stable under all filtering direct limits (scan~38)? Can one get rid of the assumption that \(\Phi_0\) is a set (scan~40)?

Let \(\lambda\) be an ordinal, and let \((A_\alpha)_{\alpha<\lambda}\) be a direct system in \(M\) with \(A_\beta=\colim_{\alpha<\beta}A_\alpha\) for every limit ordinal \(\beta<\lambda\). The arrow \(A_0\to\colim A_\alpha\) is called the transfinite composite of the arrows \(A_\alpha\to A_{\alpha+1}\).

\begin{lemma}[Grothendieck]\label{lem:vi5-left-saturated-closure}
Let \(\Phi=\Psi^*\) for some class \(\Psi\) of arrows of \(M\). Then the following is true, as long as the direct limits exist.
\begin{enumerate}[label=\textup{\alph*)}]
\item \(\Phi\) contains the isomorphisms.
\item \(\Phi\) is stable under composition and cobase change.
\item If the arrows \(X\to X_s\), \(s\in S\), belong to \(\Phi\), then so does the arrow from \(X\) to their amalgamated sum.
\item \(\Phi\) is stable under transfinite composition.
\item \(\Phi\) is stable under retracts.
\end{enumerate}
Here \textup{c)} is a consequence of \textup{a)}, \textup{b)} and~\textup{d)}, for every class \(\Phi\).
\end{lemma}
\sourcecredit{Cote~105, scan~40 \cite{GrothCote105}.}

\begin{proof}
For d) let \(p\colon X\to Y\) be an element of \(\Psi\), and let \(A_0\to X\) and \(B=\colim A_\alpha\to Y\) form a commutative square with \(p\). One constructs compatible arrows \(A_\alpha\to X\) over \(Y\) by induction. From \(\alpha\) to \(\alpha+1\) one uses the lifting property, and for a limit ordinal the arrow is given by the direct limit. Together they define the diagonal \(B\to X\). For c) choose a well-ordering of \(S\). The amalgamated sums of the initial segments of \(S\) form a direct system as above, and its arrows come from the arrows \(X\to X_s\) by cobase change. The rest is clear.
\end{proof}

An object \(A\) of \(M\) is \emph{accessible} if there is a cardinal \(\pi\) such that \(\Hom(A,-)\) commutes with the direct limits over all ordered sets in which every subset with at most \(\pi\) elements has an upper bound. Grothendieck says that such an ordered set is large with respect to~\(\pi\). See Chapter~\ref{ch:vi1-accessible}.

\begin{theorem}[Quillen, Grothendieck]\label{thm:vi5-small-object-factorization}
Let \(M\) be a category with small direct limits, \(\Phi_0\) a \emph{set} of arrows with accessible sources, and \(\Psi=(\Phi_0)_*\). Let \(\Phi\) be a class with \(\Phi_0\subset\Phi\subset\Psi^*\) that satisfies \textup{a)}, \textup{b)} and \textup{d)} of the lemma.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every arrow \(f\) is a composite \(pi\) with \(i\in\Phi\) and \(p\in\Psi\), where \(i\) and \(p\) depend functorially on \(f\).
\item We have \(\Phi=\Psi^*\) if and only if \(\Phi\) is stable under retracts.
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~105, scans~34--40 \cite{GrothCote105}. For topological spaces and simplicial sets \cite[Chapter~II, §3]{Quillen1967}, in general \cite[Theorem~2.1.14, p.~32]{Hovey1999}.}

\begin{proof}
(a) Let \(f\colon X\to Y\) be an arrow. Consider all commutative squares \(D\) that consist of an element \(A_D\to B_D\) of \(\Phi_0\), an arrow \(A_D\to X\) and an arrow \(B_D\to Y\). They form a set. Let \(X_1(f)\) be the amalgamated sum over \(X\) of the objects \(X\amalg_{A_D}B_D\) for all~\(D\). By the lemma \(X\to X_1(f)\) belongs to \(\Phi\), and \(f\) factors through it. We repeat this: put \(X_0=X\), let \(X_{\alpha+1}\) be \(X_1(f_\alpha)\) for the arrow \(f_\alpha\colon X_\alpha\to Y\), and for a limit ordinal \(\beta\) let \(X_\beta\) be the direct limit of the \(X_\alpha\) with \(\alpha<\beta\). There is a cardinal \(\pi\) that satisfies the definition of accessibility for the sources of all elements of \(\Phi_0\). Let \(\kappa\) be the first ordinal whose cardinality is infinite and greater than \(\pi\). We put \(i\colon X\to X_\kappa\) and \(p=f_\kappa\). Then \(i\in\Phi\).

Let \(A\to B\) be an element of \(\Phi_0\), and let \(A\to X_\kappa\) and \(B\to Y\) form a commutative square with \(p\). Every subset of \(\kappa\) with at most \(\pi\) elements has an upper bound in \(\kappa\). So \(A\to X_\kappa\) factors through \(X_\alpha\) for some \(\alpha<\kappa\). The arrows \(A\to X_\alpha\) and \(B\to Y\) form one of the squares that were used for \(X_{\alpha+1}\). So we have an arrow \(B\to X_{\alpha+1}\to X_\kappa\), and this is the diagonal that we need. Hence \(p\in\Psi\). Every step of the construction is functorial in~\(f\).

(b) This follows from (a) and Proposition~\ref{prop:vi5-quillen-pairs}(a).
\end{proof}

Grothendieck assumes that the sources and the targets are accessible, but the targets are not needed. In a topos all objects are accessible \cite[Proposition~1.14]{Cisinski2002}. In each step one adds something for every commutative square from an element of \(\Phi_0\) to the given arrow. On scan~34 he first bounds the number of these squares by the cardinality of \(\Phi_0\), and he corrects this between the lines, since an element of \(\Phi_0\) belongs to many squares. If the sources are of finite presentation, one can stop at the first infinite ordinal, as he notes on scan~36. In general the construction adds more than necessary. For instance let \(M=\Set\), and let \(\Phi_0\) consist of \(\varnothing\to e\). The first step gives \(X\amalg Y\to Y\), which is already surjective, and the following steps add more and more copies of \(Y\). Garner has a variant of the construction without such superfluous repetitions \cite[Theorem~4.4]{Garner2009}, see also \cite[Theorem~12.5.1, p.~159]{Riehl2014}.

\subsection*{Filtering direct limits}

On scan~38 he first assumes that \(\Phi\) is stable under all filtering direct limits. For \(\Phi=\Psi^*\) he tries to prove this by means of Zorn's lemma, and notes in the margin that it is all right for countable limits. On scan~40 he replaces the assumption by d). This is necessary.

\begin{proposition}\label{prop:vi5-baer-specker}
In the category \(\Ab\) of abelian groups let \(\Phi_0\) consist of the arrow \(0\to\Z\). Then \((\Phi_0)_*\) is the class of the surjective homomorphisms, and \(\Phi=((\Phi_0)_*)^*\) is the class of the injective homomorphisms with a free cokernel. There is a filtering system \((B_i)_{i\in I}\) of free groups of finite rank, with an index set \(I\) of cardinality \(\aleph_1\), such that all arrows \(0\to B_i\) and \(B_i\to B_j\) belong to \(\Phi\), but \(0\to\colim B_i\) does not.
\end{proposition}
\sourcecredit{That \(\Z^{\mathbb N}\) is not free, but a union of free groups of this kind, goes back to Baer \cite{Baer1937} and Specker \cite{Specker1950}; see \cite{Schroer2008}.}

\begin{proof}
An injection with a free cokernel is isomorphic to an inclusion \(A\to A\oplus C\) with \(C\) free, and so it belongs to \(\Phi\). Conversely let \(u\colon A\to B\) belong to \(\Phi\). The square that consists of \(u\), of \((\id_A,u)\colon A\to A\oplus B\), of the projection \(A\oplus B\to B\) and of \(\id_B\) has a diagonal. So \(u\) has a left inverse, and \(B=A\oplus C\). Then \(C\) is projective, and hence free.

For \(\varepsilon\in\{0,1\}^{\mathbb N}\) let \(x_\varepsilon=(\varepsilon_0,2\varepsilon_1,4\varepsilon_2,\dots)\in\Z^{\mathbb N}\). Let \(E\) be a set of \(\aleph_1\) sequences \(\varepsilon\), and let \(G\) be the group of all \(x\in\Z^{\mathbb N}\) for which a multiple \(mx\), \(m\ge1\), belongs to the subgroup generated by the finite sequences and by the \(x_\varepsilon\) with \(\varepsilon\in E\). Then \(G\) has \(\aleph_1\) elements, and \(\Z^{\mathbb N}/G\) is torsion-free. Consider the subgroups \(B\) of finite rank of \(G\) for which \(G/B\) is torsion-free. If \(B\) has rank \(r\), then there are \(r\) coordinates that define an injection of \(B\) into \(\Z^r\). So \(B\) is free of finite rank. If \(B\subset B'\) are two such groups, then \(B'/B\) is finitely generated and torsion-free, so it is free. Every finite subset of \(G\) lies in such a group. So they form a filtering system of cardinality \(\aleph_1\) with the union~\(G\).

Suppose that \(G=\Z^{(S)}\) is free. There is a countable subset \(S'\) of \(S\) such that all finite sequences belong to \(\Z^{(S')}\). Let \(\varepsilon\in E\) and \(m\ge1\). Then \(x_\varepsilon\) is the sum of a finite sequence and of \(2^m\) times an element of \(\Z^{\mathbb N}\), and this element belongs to~\(G\). So the image of \(x_\varepsilon\) in \(\Z^{(S\smallsetminus S')}\) is divisible by all \(2^m\), and it is \(0\). Hence the countable group \(\Z^{(S')}\) contains \(x_\varepsilon\) for all \(\varepsilon\in E\), a contradiction.
\end{proof}

A countable filtering ordered set contains a cofinal sequence. So his remark on countable limits is right, and \(\aleph_1\) is the first cardinal for which the assertion fails. There is a true statement on more general ordered sets. Let \(I\) be an ordered set with a smallest element \(0\) in which every non-empty subset has a minimal element, and let \((A_i)_{i\in I}\) be a direct system. Suppose that for every \(i\ne0\) there is a largest element \(i^-\) of the set of all \(j<i\) and \(A_{i^-}\to A_i\) belongs to \(\Phi=\Psi^*\), or that \(A_i\) is the direct limit of the \(A_j\) with \(j<i\). Then \(A_0\to\colim A_i\) belongs to~\(\Phi\) (\cite[A.1.5.6]{LurieHTT}; \cite[Proposition~4.4]{MakkaiRosickyVokrinek2014}). In the situation of Theorem~\ref{thm:vi5-small-object-factorization} one obtains all transfinite composites of cobase changes of elements of \(\Phi_0\) from such systems with a filtering index set \(I\), such that the cardinality of the sets \(\{j:j\le i\}\) is bounded by a cardinal that depends only on \(\Phi_0\) \cite[Theorem~4.11]{MakkaiRosickyVokrinek2014}.

\subsection*{Classes of generators}

The last remark on scan~40 says that in his theorem \(\Phi_0\) is a set, and that the next step is to try to get rid of this. We consider the two parts of the theorem separately.

The factorization exists for some classes \(\Phi_0\) that are not sets. Suppose that one cardinal \(\pi\) serves for the sources of all elements of \(\Phi_0\). Then every arrow is a composite \(pi\) with \(i\in\Psi^*\) and \(p\in\Psi\) if and only if for every arrow \(f\) there is a commutative square from an element \(S(f)\) of \(\Psi^*\) to \(f\) through which all commutative squares from elements of \(\Phi_0\) to \(f\) factor. Here the condition is sufficient by a theorem of Chorny, whose proof is a variant of the one above \cite[Theorem~1.1]{Chorny2006}. It is necessary, because for \(f=pi\) one can take \(S(f)=i\) and the square given by \(\id_X\) and~\(p\).

There are Quillen pairs that are not defined by any set \(\Phi_0\).

\begin{proposition}\label{prop:vi5-no-generating-set}
Let \(M\) be the category of the maps of sets \(X_1\to X_0\). Let \(\Phi\) be the class of all arrows of \(M\) that are isomorphic to an inclusion \(A\to A\amalg C\), and \(\Psi\) the class of the arrows that have a right inverse. Then \((\Phi,\Psi)\) is a Quillen pair, and the factorization can be chosen functorially, but there is no set \(\Phi_0\subset\Phi\) with \((\Phi_0)_*=\Psi\).
\end{proposition}
\sourcecredit{Compare \cite[Theorem~1.1]{Chorny2003}: a model structure on the category of maps of spaces is not generated by a set.}

\begin{proof}
An inclusion \(A\to A\amalg C\) has the left lifting property with respect to every arrow with a right inverse. An arrow \(X\to Y\) that has the right lifting property with respect to \(\varnothing\to Y\) has a right inverse. So \(\Psi=\Phi_*\). Every arrow \(f\colon X\to Y\) is the composite of the inclusion \(X\to X\amalg Y\) and of \((f,\id_Y)\colon X\amalg Y\to Y\), and this is functorial in~\(f\). Let \(u\colon A\to B\) belong to \(\Psi^*\), and write it as the composite of \(i\colon A\to A\amalg B\) and \(r=(u,\id_B)\). There is an arrow \(s\colon B\to A\amalg B\) with \(su=i\) and \(rs=\id_B\). Then \(B\) is the sum of the inverse images of the two summands under \(s\), and \(u\) is an isomorphism from \(A\) to the first one, because \(b=rs(b)=u(s(b))\) if \(s(b)\) lies in \(A\). So \(u\in\Phi\).

Let \(\Phi_0\subset\Phi\) be a set. There is a cardinal \(\kappa\) such that \(C_1\) has at most \(\kappa\) elements for all \(A\to A\amalg C\) in \(\Phi_0\). Let \(S\) be a set with more than \(\kappa\) elements. Let \(Y\) be the map \(S\to e\), and let \(X\) be the sum of the maps \(T\to e\) for all subsets \(T\) of \(S\) with at most \(\kappa\) elements. The inclusions define an arrow \(p\colon X\to Y\). An arrow \(C\to Y\) sends \(C_1\) to a subset \(T\) with at most \(\kappa\) elements, if \(C\) is as above, and so it factors through~\(p\). Hence \(p\in(\Phi_0)_*\). But \(p\) has no right inverse: it would send \(e\) to the component of some \(T\), and then \(S\subset T\).
\end{proof}

There is an example with simplicial sets and with cylinders as in Section~\ref{sec:vi5-from-W}, too, if there are no measurable cardinals \cite[Theorem~9.27, p.~402]{TomeVIB}.

In the second part of his theorem the class \(\Phi\) is given, and the question is whether the properties a)--e) are sufficient for \(\Phi=(\Phi_*)^*\). Here one needs a set.

\begin{proposition}\label{prop:vi5-saturation-needs-set}
In \(\Ab\) let \(\Phi\) be the class of the injective homomorphisms \(A\to B\) for which all subgroups of finite rank of \(B/A\) are free. Then \(\Phi\) has the properties \textup{a)}--\textup{e)} of Lemma~\ref{lem:vi5-left-saturated-closure}. But \(0\to\mathbb Q\) belongs to \((\Phi_*)^*\) and not to \(\Phi\).
\end{proposition}
\sourcecredit{This is a special case of a theorem of Bazzoni and Šťovíček \cite[Theorem~6]{BazzoniStovicek2012}, and the proof is theirs. They show that \(\operatorname{Ext}^1(G,K)=0\) for all torsion-free groups \(G\) if this is true for the groups \(G\) whose subgroups of finite rank are free.}

\begin{proof}
We call a group \(G\) admissible if all its subgroups of finite rank are free. An admissible group is torsion-free, and its subgroups are admissible. If \(G'\) is a subgroup of \(G\) and \(G'\) and \(G/G'\) are admissible, then so is \(G\), because a subgroup \(H\) of finite rank is an extension of the free group \(H/(H\cap G')\) by the free group \(H\cap G'\). This gives b) and~e). For d) let \(G\) be the union of a well-ordered increasing family of subgroups \(G_\alpha\), where \(G_0=0\), \(G_\beta=\bigcup_{\alpha<\beta}G_\alpha\) for limit ordinals \(\beta\), and all \(G_{\alpha+1}/G_\alpha\) are admissible. Let \(H\) be a subgroup of finite rank of \(G_\beta\) for a limit ordinal \(\beta\). The rank of \(H\cap G_\alpha\) is constant for all large \(\alpha<\beta\), and \(G_\beta/G_\alpha\) is torsion-free. So \(H\subset G_\alpha\) for some \(\alpha<\beta\). By induction all \(G_\alpha\) are admissible, and so is~\(G\).

The group \(\mathbb Q\) is not admissible, so \(0\to\mathbb Q\) does not belong to \(\Phi\). Let \(p\colon X\to Y\) belong to \(\Phi_*\). It is surjective, because \(0\to\Z\) belongs to \(\Phi\). Let \(K\) be its kernel. If \(K\to E\) is an injection with an admissible cokernel, then it belongs to \(\Phi\), and the inclusion \(K\to X\) extends to a homomorphism \(E\to X\) over \(0\colon E\to Y\). Its image lies in \(K\), so \(K\to E\) has a left inverse. This means that \(\operatorname{Ext}^1(G,K)=0\) for all admissible groups \(G\). We show that \(\operatorname{Ext}^1(\mathbb Q,K)=0\). Then every homomorphism \(\mathbb Q\to Y\) can be lifted to \(X\), and \(0\to\mathbb Q\) belongs to \((\Phi_*)^*\).

Let \(\lambda\ge|K|\) be an infinite cardinal with \(\lambda^{\aleph_0}=2^\lambda\), for instance the supremum of the sequence \(\lambda_0=\max(|K|,\aleph_0)\), \(\lambda_{n+1}=2^{\lambda_n}\). Let \(T\) be the set of the finite sequences in \(\lambda\). It has \(\lambda\) elements. For an infinite sequence \(b\) in \(\lambda\) let \(x_b\in\Z^T\) be the element with the value \(n!\) at the finite sequence \((b_0,\dots,b_{n-1})\) for all \(n\ge0\), and with the value \(0\) elsewhere. Let \(A=\Z^{(T)}\), and let \(G\) be the group of all \(x\in\Z^T\) for which a multiple \(mx\), \(m\ge1\), belongs to the subgroup generated by \(A\) and all~\(x_b\). As in the proof of Proposition~\ref{prop:vi5-baer-specker}, the subgroups of finite rank of \(\Z^T\) are free, so \(G\) is admissible.

The group \(\Z^T/A\) is torsion-free. For every \(m\ge1\) the element \(x_b\) is the sum of an element of \(A\) and of \(m\) times an element of \(\Z^T\). So the elements of \(G/A\) that have a multiple in the subgroup generated by \(x_b\) form a group isomorphic to \(\mathbb Q\). Two different sequences have only finitely many beginnings in common. So these subgroups are linearly independent for different \(b\), and \(G/A\) is their direct sum. It is isomorphic to \(\mathbb Q^{(J)}\), where \(J\) has \(\lambda^{\aleph_0}=2^\lambda\) elements. From the exact sequence
\[
  \Hom(A,K)\longrightarrow\operatorname{Ext}^1(G/A,K)\longrightarrow\operatorname{Ext}^1(G,K)=0
\]
we see that \(\operatorname{Ext}^1(\mathbb Q,K)^J\) has at most as many elements as \(\Hom(A,K)=K^T\), that is, at most \(\lambda^\lambda=2^\lambda\). If \(\operatorname{Ext}^1(\mathbb Q,K)\) were not \(0\), then \(\operatorname{Ext}^1(\mathbb Q,K)^J\) would have at least \(2^{2^\lambda}\) elements.
\end{proof}

By Theorem~\ref{thm:vi5-small-object-factorization}(b) there is no set \(\Phi_0\subset\Phi\) with \((\Phi_0)_*=\Phi_*\) for this class~\(\Phi\).

In 1990 Grothendieck came back to sets of generators, in Chapter~XV of \emph{Les Dérivateurs}. See Chapters~9 and~57 of \cite{TomeVIB}.
\section{Fractions in a category with cofibrations}
\label{sec:vi5-cofibrant-fractions}

Let \(W\) be a class of arrows of a category \(\mathcal C\), the weak equivalences. The localization \(W^{-1}\mathcal C\) is obtained from \(\mathcal C\) by making the arrows of \(W\) invertible. In general its arrows are given by chains of arrows of \(\mathcal C\) of any length, in which the arrows that point backwards belong to~\(W\). In cote~106 Grothendieck wants to describe them by \emph{fractions}
\[
  x\xrightarrow{\;f\;}z\xleftarrow{\;j\;}y,\qquad j\in W.
\]
Such a fraction \((f,j)\) from \(x\) to \(y\) stands for the arrow \([j]^{-1}[f]\) of \(W^{-1}\mathcal C\), where \([f]\) is the image of~\(f\). An arrow of fractions \((f,j)\to(f',j')\) is an arrow \(u\colon z\to z'\) with \(uf=f'\) and \(uj=j'\). If there is one, then both fractions stand for the same arrow. So every connected component of the category of fractions from \(x\) to \(y\) gives an arrow of \(W^{-1}\mathcal C\). Does one obtain every arrow in this way, and only once?

For the fibrant objects of a model category, and more generally in his categories of fibrant objects, Brown had obtained such a description after dividing by homotopy \cite[Theorem~1, p.~425]{KBrown1973}. Grothendieck wants to do without homotopies. He gives two definitions of a category of fractions. For the second one he reduces the question to a condition on the last page, which he leaves open. Both definitions give the localization, and the condition is always satisfied.

He starts from the first three axioms of Baues for a category \(\mathcal C\) with a class \(W\) of weak equivalences and a class \(\mathrm{cof}\) of cofibrations \cite[Ch.~I, (1.1), pp.~5--6]{Baues1989}.
\begin{enumerate}[leftmargin=3em]
\item[(C1)] The isomorphisms belong to \(W\) and to \(\mathrm{cof}\). The class \(W\) satisfies two out of three, and \(\mathrm{cof}\) is stable under composition.
\item[(C2)] Let \(a\colon x\to y\) be a cofibration and \(f\colon x\to x'\) an arrow. Then the amalgamated sum \(y'=y\amalg_xx'\) exists, and \(x'\to y'\) is a cofibration. If \(a\in W\), then \(x'\to y'\) belongs to~\(W\). If \(f\in W\), then \(y\to y'\) belongs to~\(W\).
\item[(C3)] Every arrow is a composite \(\alpha i\) with \(i\in\mathrm{cof}\) and \(\alpha\in W\).
\end{enumerate}
Moreover he assumes that there is an initial object \(\varnothing\). An object \(x\) is \emph{cofibrant} if \(\varnothing\to x\) is a cofibration. In this case \(x\amalg y\) exists for every object \(y\), and \(y\to x\amalg y\) is a cofibration. The full subcategory \(\mathcal C_{\mathrm{cof}}\) of the cofibrant objects satisfies the axioms again, with the amalgamated sums of~\(\mathcal C\). We put \(W_{\mathrm{cof}}=W\cap\Fl(\mathcal C_{\mathrm{cof}})\).

There is no axiom on liftings. The ``weak lifting lemma'' \cite[Ch.~II, (1.10), p.~90]{Baues1989} takes its place. Let \(x\) be cofibrant, let \(\alpha\colon\tilde y\to y\) belong to \(W\), and let \(g\colon x\to y\) be an arrow. By (C3) the arrow \((g,\alpha)\colon x\amalg\tilde y\to y\) is the composite of a cofibration \((\varphi,i)\colon x\amalg\tilde y\to y'\) and an arrow \(\beta\colon y'\to y\) of~\(W\). Then
\begin{equation}\label{eq:vi5-weak-lifting}
  \beta\varphi=g,\qquad \beta i=\alpha,\qquad i\in W\cap\mathrm{cof}.
\end{equation}
So \(g\) has a lift, not to \(\tilde y\) but to~\(y'\).

\subsection*{The cofibrant objects}

\begin{theorem}[Anderson]\label{thm:vi5-cofibrant-localization}
Let \(\mathcal C\) satisfy \textup{(C1)--(C3)}. The functor
\[
  \Psi\colon W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}}\longrightarrow W^{-1}\mathcal C
\]
is an equivalence of categories.
\end{theorem}
\sourcecredit{Cote~106, scans~2--6 \cite{GrothCote106}. \cite{Anderson1978}, after \cite[Theorem~6.1.6]{RadulescuBanu2009}. The next lemma is \cite[Lemma~6.1.3]{RadulescuBanu2009}.}

Grothendieck states this as known and constructs a functor in the other direction. On scan~6 he finds that \(\Psi\) is an equivalence if and only if the following is true, his condition~\((*)\).

\begin{lemma}\label{lem:vi5-cofibrant-homotopy}
Let \(\varphi,\psi\colon x\to y\) be two arrows between cofibrant objects, and let \(f\colon y\to y'\) belong to \(W\), with \(f\varphi=f\psi\). Then \([\varphi]=[\psi]\) in \(W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}}\).
\end{lemma}

\begin{proof}
By (C3) the codiagonal \(x\amalg x\to x\) is the composite of a cofibration \((e_0,e_1)\colon x\amalg x\to Cx\) and an arrow \(\sigma\colon Cx\to x\) of~\(W\). Then \(e_0\), \(e_1\) and \(\sigma\) belong to \(W_{\mathrm{cof}}\), and \([e_0]=[\sigma]^{-1}=[e_1]\). Let \(P\) be the amalgamated sum of \(y\) and \(Cx\) under \(x\amalg x\), for the arrows \((\varphi,\psi)\) and \((e_0,e_1)\). The arrows \(f\) and \(f\varphi\sigma\) define an arrow \(P\to y'\). We factor it into a cofibration \(P\to z\) and an arrow \(z\to y'\) of~\(W\). Let \(h\colon y\to z\) and \(H\colon Cx\to z\) be the composites with \(P\to z\). The arrow \(h\) is a cofibration, and it belongs to \(W\), because its composite with \(z\to y'\) is~\(f\). From \(He_0=h\varphi\) and \(He_1=h\psi\) we obtain
\[
  [h][\varphi]=[H][e_0]=[H][e_1]=[h][\psi],
\]
and \([h]\) is invertible.
\end{proof}

\begin{proof}[Proof of the theorem]
We follow scans~2 and~4. For every object \(x\) we choose an arrow \(\alpha_x\colon\tilde x\to x\) of \(W\) with \(\tilde x\) cofibrant, and we take \(\alpha_x=\id_x\) if \(x\) is cofibrant. Let \(f\colon x\to y\) be an arrow. By \eqref{eq:vi5-weak-lifting}, applied to \(\alpha_y\) and \(f\alpha_x\), there are a cofibrant object \(y'\) and arrows
\[
  \varphi\colon\tilde x\to y',\qquad i\colon\tilde y\to y',\qquad\beta\colon y'\to y
\]
with \(\beta\varphi=f\alpha_x\), \(\beta i=\alpha_y\), \(i\in W\cap\mathrm{cof}\) and \(\beta\in W\). We put \(\Phi(f)=[i]^{-1}[\varphi]\colon\tilde x\to\tilde y\).

This does not depend on the choice. Let \((\varphi_1,i_1,\beta_1)\) and \((\varphi_2,i_2,\beta_2)\) be two choices, with the objects \(y'_1\) and \(y'_2\), and let \(z=y'_1\amalg_{\tilde y}y'_2\). The arrows \(j_k\colon y'_k\to z\) belong to \(W\cap\mathrm{cof}\). The arrows \(\beta_1\) and \(\beta_2\) define an arrow \(z\to y\), which belongs to~\(W\). Its composites with \(j_1\varphi_1\) and \(j_2\varphi_2\) are both equal to \(f\alpha_x\), so \([j_1\varphi_1]=[j_2\varphi_2]\) by the lemma. As \(j_1i_1=j_2i_2\), it follows that \([i_1]^{-1}[\varphi_1]=[i_2]^{-1}[\varphi_2]\).

Now let \(g\colon y\to z\) be a second arrow, and let \(\chi\colon\tilde y\to z'\), \(k\colon\tilde z\to z'\), \(\gamma\colon z'\to z\) be a choice for it. By \eqref{eq:vi5-weak-lifting}, applied to \(\gamma\) and \(g\beta\colon y'\to z\), there are arrows \(\chi'\colon y'\to z''\), \(l\colon z'\to z''\) and \(\delta\colon z''\to z\) with \(\delta\chi'=g\beta\), \(\delta l=\gamma\), \(l\in W\cap\mathrm{cof}\) and \(\delta\in W\). Then \(\delta\chi'i=g\alpha_y=\delta l\chi\), and by the lemma \([\chi'][i]=[l][\chi]\). As \(\chi'\varphi\), \(lk\), \(\delta\) is a choice for \(gf\), we obtain
\[
  \Phi(gf)=[lk]^{-1}[\chi'\varphi]=[k]^{-1}[\chi][i]^{-1}[\varphi]=\Phi(g)\Phi(f).
\]
Clearly \(\Phi(\id_x)\) is the identity. If \(f\in W\), then \(\varphi\in W\), and \(\Phi(f)\) is invertible. So \(\Phi\) defines a functor from \(W^{-1}\mathcal C\) to \(W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}}\). If \(x\) and \(y\) are cofibrant, we can choose \(\varphi=f\) and \(i=\beta=\id_y\), and so \(\Phi\Psi\) is the identity. Because of \([\alpha_y][i]^{-1}[\varphi]=[\beta][\varphi]=[f][\alpha_x]\) the arrows \([\alpha_x]\) are an isomorphism of \(\Psi\Phi\) with the identity.
\end{proof}

\subsection*{Denominators that are stable under amalgamated sums}

From scan~6 on all objects are cofibrant. In his first definition the denominators \(j\) belong to \(W\cap\mathrm{cof}\). Two fractions \((f,j)\) from \(x\) to \(y\) and \((g,k)\) from \(y\) to \(t\) are composed by means of the amalgamated sum of \(j\) and~\(g\):
\begin{equation}\label{eq:vi5-composite-fraction}
\begin{tikzcd}[column sep=normal, row sep=small]
  x \arrow[dr, "f"'] & & y \arrow[dl, "j"'] \arrow[dr, "g"] & & t \arrow[dl, "k"] \\
  & z \arrow[dr, "g'"'] & & z' \arrow[dl, "j'"] & \\
  & & z\amalg_yz' & &
\end{tikzcd}
\qquad (g,k)\circ(f,j)=(g'f,j'k).
\end{equation}
He remarks on scan~8 that up to this point one needs nothing about \(\mathcal C\) except that the amalgamated sums along the denominators exist and give weak equivalences again. In this generality the category of fractions is already a localization. We assume that \(\mathcal C\) is small; if it is not, one chooses a larger universe.

\begin{theorem}\label{thm:vi5-fractions-cobase}
Let \(\mathcal C\) be a small category, and let \(W_0\) be a class of arrows that contains the identities and is stable under composition. Assume that for every \(j\colon y\to z\) in \(W_0\) and every arrow \(g\colon y\to y'\) the amalgamated sum \(y'\amalg_yz\) exists, and that \(y'\to y'\amalg_yz\) belongs to~\(W_0\). Let \(\underline{\mathrm{Ch}}_0(x,y)\) be the category of the fractions \((f,j)\) from \(x\) to \(y\) with \(j\in W_0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The objects of \(\mathcal C\) and the sets \(\pi_0\,\underline{\mathrm{Ch}}_0(x,y)\) form a category \(\widetilde{\mathcal C}\) with the composition \eqref{eq:vi5-composite-fraction}, and \(\widetilde{\mathcal C}\) is the localization \(W_0^{-1}\mathcal C\).
\item The nerve of \(\underline{\mathrm{Ch}}_0(x,y)\) has the homotopy type of the space of maps from \(x\) to \(y\) in the localization of \(\mathcal C\) with respect to \(W_0\) in the sense of \(\infty\)-categories.
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~106, scans~6--10 \cite{GrothCote106}. In the dual form \cite[Theorems~7.2.8 and~7.2.16]{Cisinski2019}. Compare \cite[Proposition~8.1, p.~29]{DwyerKan1980Calculating}.}

\begin{proof}
(a) An arrow \(j'\colon z'\to z\amalg_yz'\) as in \eqref{eq:vi5-composite-fraction} belongs to \(W_0\). The composition is a functor of both fractions, and it is associative and unital up to isomorphism. So \(\widetilde{\mathcal C}\) is a category, and \(L(f)=(f,\id)\) defines a functor \(L\colon\mathcal C\to\widetilde{\mathcal C}\).

Let \(j\colon y\to z\) belong to \(W_0\). The fraction \((\id_z,j)\) from \(z\) to \(y\) gives an inverse of \(L(j)\). In fact \((\id_z,j)\circ(j,\id_z)=(j,j)\), and \(j\) is an arrow \((\id_y,\id_y)\to(j,j)\). In the other order we obtain the two arrows \(z\to z\amalg_yz\), and the codiagonal \(z\amalg_yz\to z\) is an arrow to \((\id_z,\id_z)\). Moreover \((f,j)=(\id_z,j)\circ(f,\id_z)\), so that every arrow of \(\widetilde{\mathcal C}\) has the form \(L(j)^{-1}L(f)\).

Let \(F\colon\mathcal C\to\mathcal D\) be a functor that makes the arrows of \(W_0\) invertible. We put \(\widetilde F(f,j)=F(j)^{-1}F(f)\). For an arrow \(u\colon(f,j)\to(f',j')\) we have \(F(u)F(j)=F(j')\), so \(F(u)\) is invertible, and \(\widetilde F(f',j')=\widetilde F(f,j)\). From \(g'j=j'g\) in \eqref{eq:vi5-composite-fraction} it follows that \(F(j')^{-1}F(g')=F(g)F(j)^{-1}\), and so \(\widetilde F\) is a functor. It is the only functor with \(\widetilde FL=F\).

(b) Let \(\mathcal S\) be the \(\infty\)-category of spaces. We call a functor \(P\colon\mathcal C\to\mathcal S\) local if it sends the arrows of \(W_0\) to equivalences. For an object \(y\) let \(E(y)\) be the category of the arrows \(j\colon y\to z\) in \(W_0\), with all arrows under \(y\) between them. Its initial object is \(\id_y\). An arrow \(g\colon y\to y'\) gives a functor \(g_!\colon E(y)\to E(y')\) by amalgamated sums. So for every functor \(P\) we obtain a functor \(TP\) and a map \(\eta_P\colon P\to TP\) by
\[
  (TP)(y)=\operatorname*{colim}_{(y\to z)\in E(y)}P(z).
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(P\) is local, then \(\eta_P\) is an equivalence. For if \(uj=j'\) with \(j,j'\in W_0\), then \(P(u)\) is an equivalence. So \((y\to z)\mapsto P(z)\) sends all arrows of \(E(y)\) to equivalences, and \(E(y)\) is contractible.
\item The functor \(TP\) is local. Let \(w\colon y\to y'\) belong to \(W_0\). The functor \(w_!\) has a right adjoint \(w^*\colon E(y')\to E(y)\), the composition with \(w\), which does not change~\(z\). Right adjoints are final, so \(w^*\) gives an equivalence \((TP)(y')\to(TP)(y)\). Its composite with \((TP)(w)\) is homotopic to the identity of \((TP)(y)\), because of the natural arrow from the identity to \(w^*w_!\). Hence \((TP)(w)\) is an equivalence.
\item The map \(T(\eta_P)\colon TP\to TTP\) is an equivalence. The space \((TTP)(y)\) is the colimit of \(P(z')\) over the category of the pairs \(y\to z\to z'\) of arrows of \(W_0\), and \(T(\eta_P)\) comes from the functor \((y\to z)\mapsto(y\to z=z)\). This functor is right adjoint to \((y\to z\to z')\mapsto(y\to z')\), so it is final.
\end{enumerate}
By (i)--(iii) and \cite[Proposition~5.2.7.4]{LurieHTT} every map from \(P\) to a local functor \(G\) factors through \(TP\) in an essentially unique way. Now let \(P=\Hom_{\mathcal C}(x,-)\). By the Yoneda lemma \(\Map(TP,G)=\Map(P,G)=G(x)\) for every local \(G\). The local functors are the functors on the localization, and the functor represented by \(x\) on the localization has the same property. So \((TP)(y)\) is the space of maps from \(x\) to \(y\) in the localization. It is the colimit of the sets \(\Hom_{\mathcal C}(x,z)\) over \(E(y)\), and by \cite{Thomason1979} this is the nerve of the category of the pairs of an object \(j\colon y\to z\) of \(E(y)\) and an arrow \(f\colon x\to z\), that is, of \(\underline{\mathrm{Ch}}_0(x,y)\).
\end{proof}

\subsection*{The two definitions}

In his second definition, from scan~12 on, the numerator \(f\) is a cofibration and the denominator \(j\) is any arrow of~\(W\). By the last statement of (C2), which is needed only here, the composite \eqref{eq:vi5-composite-fraction} of two such fractions is again one. If all objects are cofibrant, this statement follows from the other axioms \cite[Ch.~I, Lemma~(1.4), p.~7]{Baues1989}.

\begin{theorem}\label{thm:vi5-roof-calculus}
Let \(\mathcal C\) be a small category that satisfies \textup{(C1)--(C3)}, with an initial object, and let all objects of \(\mathcal C\) be cofibrant.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A functor that makes the arrows of \(W\cap\mathrm{cof}\) invertible makes all arrows of \(W\) invertible. So \((W\cap\mathrm{cof})^{-1}\mathcal C=W^{-1}\mathcal C\).
\item Let \(K(x,y)\) be one of the following categories of fractions from \(x\) to \(y\) with denominators in~\(W\):
\begin{enumerate}[label=\textup{\arabic*)}]
\item all fractions \((f,j)\);
\item the fractions \((f,j)\) with \(j\in\mathrm{cof}\);
\item the fractions \((f,j)\) with \(f\in\mathrm{cof}\);
\item the fractions for which \((f,j)\colon x\amalg y\to z\) is a cofibration.
\end{enumerate}
Then \((f,j)\mapsto[j]^{-1}[f]\) is a bijection of the set of connected components of \(K(x,y)\) onto the set of arrows from \(x\) to \(y\) in \(W^{-1}\mathcal C\). The nerve of \(K(x,y)\) has the homotopy type of the space of maps from \(x\) to \(y\) in the localization of \(\mathcal C\) with respect to \(W\) in the sense of \(\infty\)-categories.
\item Let \(i\) and \(i'\) be two sections of an arrow \(f\colon x\to y\) of~\(W\). Then the fractions \((\id_x,i)\) and \((\id_x,i')\) are in the same connected component of the category~\textup{3)}. This is his last condition \textup{(}scan~16\textup{)}.
\end{enumerate}
\end{theorem}
\sourcecredit{Cote~106, scans~6--16 \cite{GrothCote106}. For (a), in the dual form, \cite[Remark~2, p.~425]{KBrown1973}. The arrows of \(W^{-1}\mathcal C\) were described by 1) and 4) by Thomas \cite[Theorem~(2.85), p.~52, and Theorem~(3.128), p.~129]{Thomas2012}, and by 3) in \cite[Theorem~74.3, p.~418]{Hua2026OpenProblems}, where (c) is deduced from it. For the spaces of maps, in the dual form, \cite[Proposition~3.23, p.~533]{Cisinski2010K} and \cite[Theorem~3.12 and Corollary~A.4]{Low2015}.}

\begin{proof}
(a) Let \(w\colon x\to y\) belong to \(W\). We factor \((w,\id_y)\colon x\amalg y\to y\) into a cofibration \((i,g)\colon x\amalg y\to z\) and an arrow \(p\colon z\to y\) of~\(W\). As \(x\) and \(y\) are cofibrant, \(i\) and \(g\) are cofibrations, and because of \(pi=w\) and \(pg=\id_y\) they belong to~\(W\). A functor that makes \(g\) and \(i\) invertible makes \(p\) invertible, and then \(w=pi\).

(b) For the category~2) this follows from (a) and Theorem~\ref{thm:vi5-fractions-cobase}. The proof of (a) is also valid for functors with values in an \(\infty\)-category, so that the localizations with respect to \(W\cap\mathrm{cof}\) and \(W\) agree in this sense too.

In a fraction of the category~4) both \(f\) and \(j\) are cofibrations, so 4) is contained in the other three categories. Let \(K\) be one of them, and let \(\kappa=(f,j)\) be an object of \(K\) with the object \(z\) in the middle. The fractions of 4) over \(\kappa\) form a category \(A(\kappa)\). Its objects are the factorizations \(x\amalg y\to t\to z\) of \((f,j)\) into a cofibration and an arrow of~\(W\). By (C3) there is one. If \(t_1\) and \(t_2\) are two of them, we factor the arrow from \(t_1\amalg_{x\amalg y}t_2\) to \(z\) into a cofibration \(t_1\amalg_{x\amalg y}t_2\to t\) and an arrow of \(W\), and we obtain \(t_1\to t\leftarrow t_2\) in \(A(\kappa)\). So \(A(\kappa)\) is connected. This implies that 4) and \(K\) have the same connected components. As this is true for the three categories \(K\), the statement on the arrows of \(W^{-1}\mathcal C\) follows from the case~2).

For the nerves we have to show that \(A(\kappa)\) is contractible, by Quillen's Theorem~A. Let \(P\) be a finite ordered set and \(D\colon P\to A(\kappa)\) a functor. By induction on \(P\) one finds a functor \(D'\colon P\to A(\kappa)\) with a natural transformation \(D'\to D\) such that for every \(p\in P\) the arrow from the colimit of the \(D'(q)\) with \(q<p\) to \(D'(p)\) is a cofibration. The colimit is taken under \(x\amalg y\). Then the colimit of \(D'\) exists too, and the arrow from \(x\amalg y\) to it is a cofibration \cite[1.4, pp.~508--509]{Cisinski2010K}. We factor the arrow from this colimit to \(z\) into a cofibration and an arrow \(t\to z\) of~\(W\). So we have natural transformations \(D\leftarrow D'\to t\), where \(t\) is regarded as a constant functor. A category with this property for all finite ordered sets \(P\) is contractible \cite[1.6, pp.~509--510]{Cisinski2010K}.

(c) As \([i]^{-1}=[f]=[i']^{-1}\), this follows from~(b). One can also give the arrows between the fractions. Let \(x\amalg y\to t\to y\) be a factorization of \((f,\id_y)\) as in (C3). For a section \(i\) of \(f\) let \(q_i\) be the amalgamated sum of \(t\) and \(x\) under \(x\amalg y\), for the arrow \((\id_x,i)\colon x\amalg y\to x\), and let \(q_i\to t_i\to y\) be a factorization of the arrow \(q_i\to y\) as in (C3). Then \(t\) and \(t_i\) are fractions of the category~3), and there are arrows \((\id_x,i)\to t_i\leftarrow t\). Here \(t\) does not depend on~\(i\).
\end{proof}

So both of his categories \(\widetilde{\mathcal C}\) are equal to \(W^{-1}\mathcal C\). On scan~10 he looks for the inverse of an arrow \(w\) of \(W\) in the first one. He finds the fraction \((g,i)\) of the proof of~(a), and it is the inverse. In order to see this he needs that \(g\) is a cofibration, which he does not mention. On scan~12 he writes that he doubts whether it is enough to invert the weak equivalences that are cofibrations. By (a) it is enough if all objects are cofibrant, as he assumes here. In a model category that has other objects it need not be enough.

\begin{example}\label{ex:vi5-trivial-cofibrations-top}
In the closed model category of topological spaces the weak equivalences are the weak homotopy equivalences, and the cofibrations are the retracts of relative cell complexes \cite[Ch.~II, \S3]{Quillen1967}. An arrow of \(W\cap\mathrm{cof}\) is the inclusion of a deformation retract. So the arrows of \(W\cap\mathrm{cof}\) become invertible in the category of all topological spaces and homotopy classes of maps. The arrow from a space that is weakly contractible but not contractible, for example the Warsaw circle, to the point belongs to \(W\), but it does not become invertible there.
\end{example}

Without an assumption on the objects one can use all fractions, if there are finite sums and if \(W\) is stable under them. In the dual form this is a theorem of Jardine for proper model categories \cite[Theorem~2]{Jardine2009}.

The categories \(\underline{\mathrm{Ch}}_0(x,y)\) of the first definition form a bicategory with the composition~\eqref{eq:vi5-composite-fraction}. It was found again by Weiss \cite{Weiss1999} and by Cisinski \cite[3.3, pp.~522--524]{Cisinski2010K}. Horel showed that this bicategory gives the localization in the sense of \(\infty\)-categories together with its composition, if the factorizations can be chosen in a functorial way \cite[Theorem~7.5]{Horel2016}.
\section{A list of questions}
\label{sec:vi5-cote108}

Cote~108 is a list of questions, on four pages \cite{GrothCote108}. It has seventeen numbered points (the number~15 occurs twice) and a last page on totally aspheric topoi. Most of the points are themes of the chapters of this tome, and the table in Section~\ref{sec:vi5-lifting-answers} says where they are answered. In this section we treat those that are answered nowhere else: point~11 on base change, points~14 and~15 on homotopy types over a topos, and point~16 on contractors.

\subsection*{Base change}

Point~11 asks for a characterization of the functors \(u\colon X'\to X\) for which base change respects the weak equivalences. These are the \(W_\infty\)-fibrations of Section~\ref{sec:vi5-lifting-tests-agenda}. The abbreviated name in the heading is uncertain. An allusion to Serre and Quillen is possible. The difficulty was noted in readings by ChatGPT Pro (OpenAI, 17~November 2026) and GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max). Grothendieck states that it is enough to consider the inclusions \(e_Y\to Y\) for the categories \(Y\) over \(X\) that have a final object~\(e_Y\), and he asks whether it is enough to consider the functors \([0]\to[n]\to X\).

\begin{theorem}\label{thm:vi5-base-change-simplices}
For a functor \(u\colon X'\to X\) between small categories the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(u\) is a \(W_\infty\)-fibration.
\item For every functor \(\sigma\colon[n]\to X\) and every \(i\in[n]\) the inclusion of the fiber \(X'_{\sigma(i)}\) in \(X'\times_X[n]\) belongs to \(W_\infty\).
\item For every functor \(\sigma\colon[n]\to X\) this is true for \(i=0\) and for \(i=n\).
\end{enumerate}
If they are satisfied, then for every small category \(Y\) over \(X\) the space \(|X'\times_XY|\) is the fiber product of \(|X'|\) and \(|Y|\) over \(|X|\) in the \(\infty\)-category~\(\cS\).
\end{theorem}
\sourcecredit{\cite[Theorem~4.1 and Remark~4.2]{Rezk1998}, for morphisms of simplicial sets. For the reduction from the maps of simplices to the vertices and the final-object test compare \cite[point~11]{Astra108Tests}. In Rezk's terminology a morphism is called sharp if base change along it respects the weak equivalences.}

So the answer to his question is yes. His statement becomes true if one adds the inclusions of initial objects. The final objects alone are not enough, as one sees for the inclusion of \(\{1\}\) in~\([1]\). Let \(Y\) be a category over \([1]\) with a final object~\(e_Y\). If \(e_Y\) lies over~\(1\), then it is also a final object of the part of \(Y\) over~\(1\), and if it lies over~\(0\), then this part is empty. So base change transforms \(e_Y\to Y\) into an element of~\(W_\infty\). But it transforms the inclusion of \(\{0\}\) in \([1]\) into \(\varnothing\to\{1\}\).

\begin{proof}[Proof of the theorem]
We write \(X'_Y\) for \(X'\times_XY\). Clearly (i) implies~(ii), and (ii) implies~(iii). Suppose~(iii), and let \(\sigma\) and \(i\) be as in~(ii). We consider \([i]=\{0,\dots,i\}\) as a category over~\(X\), too. The inclusions of \(X'_{\sigma(0)}\) in \(X'_{[i]}\) and in \(X'_{[n]}\) and the inclusion of \(X'_{\sigma(i)}\) in \(X'_{[i]}\) belong to \(W_\infty\). Hence \(X'_{[i]}\to X'_{[n]}\) belongs to \(W_\infty\), and we obtain~(ii).

Suppose~(ii), and let \(Y\) be a small category over~\(X\). We show first that
\begin{equation}\label{eq:vi5-simplices-colimit}
  |X'_Y|=\colim_{([n],y)\in\Delta/N(Y)}|X'_{[n]}|
\end{equation}
in~\(\cS\). Here \([n]\) is a category over \(X\) by means of \(y\colon[n]\to Y\). The nerve commutes with fiber products, and the direct limit can be computed degree by degree. In degree \(m\) one has to take the direct limit in \(\cS\) of a functor with values in the category of sets. It is the homotopy type of its category of elements. An element consists of an object \(([n],y)\), an arrow \(w\colon[m]\to[n]\), and an element \(z\in N(X')_m\) that has the same image in \(N(X)_m\) as~\(yw\). The arrows do not change the pair \((yw,z)\), and the elements with a given pair form a category with an initial object, for which \(w=\id_{[m]}\). So the direct limit is the set of these pairs, which is \(N(X'_Y)_m\).

By (ii) every arrow \([m]\to[n]\) of \(\Delta/N(X)\) gives a functor \(X'_{[m]}\to X'_{[n]}\) in \(W_\infty\): one compares both sides with the fiber over an element of~\([m]\). So the functor \(([n],\sigma)\mapsto|X'_{[n]}|\) on \(\Delta/N(X)\) comes from a functor \(|X|\to\cS\), that is, from a space \(Z\) over~\(|X|\). The functor in \eqref{eq:vi5-simplices-colimit} is its composite with \(\Delta/N(Y)\to\Delta/N(X)\). Its direct limit is therefore the fiber product of \(Z\) and \(|Y|\) over \(|X|\). For \(Y=X\) we obtain \(Z=|X'|\). This proves the last assertion of the theorem, and it implies~(i).
\end{proof}

For other classes of weak equivalences the test with simplices is not sufficient. The double covering \(X'\) of a circle \(X\) satisfies the condition~(ii). Let \(W_0\) be the class of the functors that are bijective on connected components. The inclusion of a point in the circle belongs to \(W_0\), but base change transforms it into the inclusion of two points in the connected category~\(X'\).

\begin{proposition}\label{prop:vi5-base-change-other}
Let \(W\) be a basic localizer such that the conditions \textup{(i)} and~\textup{(ii)}, with \(W\) in the place of \(W_\infty\), are equivalent for all functors~\(u\). Then \(W\) is \(W_\infty\) or the class of all functors.
\end{proposition}

\begin{proof}
Suppose first that \(W\) is the class \(W_{\mathrm{gr}}\) of the functors \(X\to Y\) for which \(X\) and \(Y\) are both empty or both non-empty. The inclusion of \(\{1\}\) in the set \(\{0,1\}\) satisfies~(ii). But base change along it transforms \(\{0\}\to\{0,1\}\), which belongs to~\(W\), into \(\varnothing\to\{1\}\). So (i) does not hold. By Theorem~\ref{thm:vi4-bl-components} we may now suppose that \(W\subset W_0\).

Let \(\overline W\) be the corresponding class of maps of spaces. By Proposition~\ref{prop:vi4-bl-base-change} it is enough to show that \(\overline W\) is stable under base change in~\(\cS\). Let \(X\) be a small category and \(T\) a space over~\(|X|\). It corresponds to a functor from \(X\) to \(\cS\) that inverts all arrows, and this functor comes from a functor \(F\colon X\to\Cat\) that transforms all arrows into elements of~\(W_\infty\). Let \(u\colon X'\to X\) be the opfibration with the fibers~\(F(x)\). Then \(|X'|=T\). For every \(\sigma\colon[n]\to X\) the category \(X'_{[n]}\) has a functor to its fiber \(F(\sigma(n))\) that is left adjoint to the inclusion, and it induces \(F(\sigma(i))\to F(\sigma(n))\) on the other fibers. So (ii) is satisfied for \(W_\infty\), and hence for~\(W\). Every map of spaces with target \(|X|\) comes from a functor with target~\(X\): it is the realization of a morphism \(S\to N(X)\) of simplicial sets, and one can take the composite of \(\Delta/S\to\Delta/N(X)\) with the functor \(\Delta/N(X)\to X\) that sends \(([n],\sigma)\) to~\(\sigma(n)\). Let \(Y\to X\) be a functor in~\(W\). By (i) the functor \(X'_Y\to X'\) belongs to~\(W\), and by the theorem it is the base change of \(|Y|\to|X|\) along~\(T\to|X|\).
\end{proof}

The question returns in cote~118 (Chapter~\ref{ch:vi5-derivator-beginnings}). There the restriction to arrows
is at issue. For the effect of a bound on dimension and of
asphericity of the fibers see the
\hyperlink{vi5-dimension-test}{comparison of the two tests} in
Section~\ref{sec:vi5-cohom-classes-cat}.

\subsection*{Homotopy types over a topos}

Point~14 concerns internal Hom in \(\mathrm{Hot}\) and its analogues for diagrams. In \(\cS\) the functor \(Z\mapsto Z\times X\) has the right adjoint \(Y\mapsto\Map(X,Y)\). Products in \(\cS\) are also products in~\(\Hot\), so \([Z\times X,Y]=[Z,\Map(X,Y)]\), and \(\Hot\) has internal \(\Hom\)'s. By the same argument the homotopy category of every \(\infty\)-topos has internal \(\Hom\)'s, because in an \(\infty\)-topos the functors \(Z\mapsto Z\times X\) commute with direct limits \cite[Theorem~6.1.0.6 and Corollary~5.5.2.9]{LurieHTT}. This includes the functors from a small category to \(\cS\), and the simplicial sheaves on a topos. For presheaves on a product of two categories there are also the partial \(\Hom\)'s of Proposition~\ref{prop:vi5-relative-hom-external}.

A second point numbered~15 concerns cointegration on a topos and integration along certain morphisms of topoi. A homotopy type over a topos \(T\) is given by a simplicial sheaf on~\(T\), and a morphism is a weak equivalence if it induces isomorphisms of the homotopy sheaves. Let \(\cS(T)\) be the \(\infty\)-category that one obtains by localization. A morphism of topoi \(f\colon T\to T'\) defines a functor \(f^*\colon\cS(T')\to\cS(T)\), which commutes with direct limits. Its right adjoint \(\mathrm Rf_*\) is the cointegration. An integration is a left adjoint of~\(f^*\). It exists if and only if \(f^*\) commutes with inverse limits in the sense of homotopy theory \cite[Corollary~5.5.2.9]{LurieHTT}. For the morphism \(\widehat A\to\widehat B\) that is defined by a functor \(A\to B\) this is always so (see Chapter~\ref{ch:vi5-derivator-beginnings}). If \(T'\) is the topos of sets, it is so if and only if \(\cS(T)\) is locally of constant shape \cite[Proposition~A.1.8]{LurieHA}. Then the integral of the final object is the homotopy type of the topos.

Next to this he writes down, with a question mark, a spectral sequence for the cointegration.

\begin{proposition}\label{prop:vi5-spectral-sequence}
Let \(f\colon T\to T'\) be a morphism of topoi, and let \(\xi\in\cS(T)\) be a homotopy type over \(T\) with a base point that is the inverse limit of its Postnikov tower. There is a spectral sequence
\[
  E_2^{p,q}=\mathrm R^pf_*\bigl(\underline\pi_q(\xi)\bigr)\ \Longrightarrow\ \underline\pi_{q-p}(\mathrm Rf_*\xi)\qquad(q\ge p\ge0),\qquad d_r\colon E_r^{p,q}\to E_r^{p+r,\,q+r-1}.
\]
If only finitely many of the sheaves \(\underline\pi_q(\xi)\) are non-trivial, then for \(n\ge1\) the sheaf \(\underline\pi_n(\mathrm Rf_*\xi)\) has a finite filtration with the quotients \(E_\infty^{p,p+n}\).
\end{proposition}
\sourcecredit{For the sections over a scheme in the \'etale topology this is in \cite[Corollary~3.5, p.~81]{Jardine1987}, after \cite{BrownGersten1973}.}

For \(q=1\) one has to take the non-abelian derived functor. The terms with \(p=q\) contribute to \(\underline\pi_0(\mathrm Rf_*\xi)\). As for every tower of fibrations, the \(E_r^{p,p}\) are in general only sheaves of pointed sets. Every \(\xi\) is the inverse limit of its Postnikov tower if there is an integer \(n\) such that \(\cS(T)\) is locally of homotopy dimension \(\le n\) \cite[Proposition~7.2.1.10]{LurieHTT}.

\begin{proof}
Let \(P_n\xi\) be the terms of the Postnikov tower. The fiber of \(P_n\xi\to P_{n-1}\xi\) over the base point is \(K(\underline\pi_n(\xi),n)\). For an object \(V\) of \(T'\) the space of the sections of \(\mathrm Rf_*\xi\) over \(V\) is the inverse limit of the spaces \(\Gamma(f^*V,P_n\xi)\). In this tower of pointed spaces the \(n\)-th fiber has the homotopy groups \(\pi_i=H^{n-i}(f^*V,\underline\pi_n(\xi))\) for \(0\le i\le n\). The spectral sequence of a tower of fibrations \cite[Ch.~IX, \S4]{BousfieldKan1972} is functorial in~\(V\). We number it so that the group \(H^p(f^*V,\underline\pi_q(\xi))\) stands at the place \((p,q)\) of the term~\(E_2\), and pass to the associated sheaves. The sheaf associated with \(V\mapsto H^p(f^*V,G)\) is \(\mathrm R^pf_*(G)\), and the one associated with \(V\mapsto\pi_i\Gamma(V,\mathrm Rf_*\xi)\) is \(\underline\pi_i(\mathrm Rf_*\xi)\). If only finitely many \(\underline\pi_q(\xi)\) are non-trivial, then the tower is constant from some place on.
\end{proof}

\subsection*{Contractors and homotopisms}

Let \(A\) be a contractor in the sense of Definition~\ref{def:vi4-co-precontractor} that is not equivalent to the category with one arrow. For a presheaf \(X\) on \(A\) and a small category \(C\) we put
\[
  i_A(X)=A/X,\quad j_A(C)=\bigl(a\mapsto\Hom(A/a,C)\bigr),\qquad \varepsilon_C\colon A/j_A(C)\to C,\quad(a,\varphi)\mapsto\varphi(\id_a).
\]
The functor \(j_A\) is right adjoint to \(i_A\), and \(\varepsilon_C\) is the adjunction morphism. By Proposition~\ref{prop:vi4-co-contractor} \(A\) is a strict test category. So \(i_A\) and \(j_A\) define inverse equivalences after localization with respect to the weak equivalences, and \(A/(X\times Y)\to A/X\times A/Y\) is always a weak equivalence.

Point~16 asks whether the same is true for the homotopisms. In \(\widehat A\) we take the homotopy relation that is generated by the intervals with object in~\(A\), in \(\Cat\) the one that is generated by~\([1]\). So two functors are homotopic if they can be joined by a chain of natural transformations. Do \(i_A\) and \(j_A\) define inverse equivalences after localization with respect to the homotopisms? Is a presheaf \(X\) contractible if and only if \(A/X\) is? Is a category \(C\) contractible if, and only if, \(j_A(C)\) is? Is \(A/(X\times Y)\to A/X\times A/Y\) a homotopism?

The first answer is no, for every~\(A\). The others depend on~\(A\). In the table the finite sets are the category of all non-empty finite sets, and the cubes are those of Counterexample~\ref{ce:vi5-contractors}(c).

\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & finite sets & \(\Delta\) & cubes \\
\midrule
If \(X\) is contractible, so is \(A/X\). & true & false & true \\
If \(A/X\) is contractible, so is \(X\). & true & false & false \\
If \(C\) is contractible, so is \(j_A(C)\). & true & true & true \\
If \(j_A(C)\) is contractible, so is \(C\). & false & false & false \\
\(A/(X\times Y)\to A/X\times A/Y\) is a homotopism. & true & false & true \\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{prop:vi5-contractor-homotopies}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(j_A\) transforms homotopic functors into homotopic morphisms. If \(\varepsilon_C\) is homotopic to a constant functor, in particular if \(C\) is contractible, then \(j_A(C)\) is contractible.
\item Suppose that \(A\) has finite products. Then \(i_A\) transforms homotopic morphisms into homotopic functors. If \(X\) is contractible, so is \(A/X\). For all \(X\) and \(Y\) the functor \(A/(X\times Y)\to A/X\times A/Y\) is a homotopism.
\item There is a small category that is not homotopy equivalent to \(A/X\) for any presheaf \(X\) on~\(A\). So \(i_A\) and \(j_A\) do not define inverse equivalences after localization with respect to the homotopisms.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~108, scan~5 \cite{GrothCote108}, asks the questions.}

\begin{proof}
(a) A natural transformation between two functors \(C\to D\) is a functor \([1]\times C\to D\). Since \(j_A\) commutes with products, it gives a homotopy \(j_A([1])\times j_A(C)\to j_A(D)\). The presheaf \(j_A([1])\) is the Lawvere object of~\(\widehat A\). There is an object of \(A\) with two different points, and it is a separating interval, as we have seen in the proof of Proposition~\ref{prop:vi4-co-contractor}. So the two points of the Lawvere object are homotopic (Section~\ref{sec:vi4-co-objects}), and the first assertion follows from Lemma~\ref{lem:vi4-co-elementary}(b). The identity of \(j_A(C)\) is the composite of the adjunction morphism \(j_A(C)\to j_A(A/j_A(C))\) and of~\(j_A(\varepsilon_C)\). If \(\varepsilon_C\) is homotopic to a constant functor, then \(j_A(\varepsilon_C)\) is homotopic to a morphism that factors through \(j_A(e)=e\).

(b) Let \(I\) be an object of \(A\) with two points \(\delta_0\) and \(\delta_1\), and let \(h\colon I\times X\to Y\) be a morphism. For an object \((a,x)\) of \(A/X\) let \(H(a,x)\) be the object \(a\times I\) with the element \(h(\mathrm{pr}_2,x\,\mathrm{pr}_1)\) of~\(Y\). The arrows \((\id_a,\delta_0)\) and \((\id_a,\delta_1)\) from \(a\) to \(a\times I\) define natural transformations to \(H\) from the functors \(A/X\to A/Y\) that are given by \(h(\delta_0,-)\) and by \(h(\delta_1,-)\). So these are homotopic. The category \(A/e=A\) has a final object, so it is contractible, and hence \(A/X\) is contractible if \(X\) is. The functor \(A/(X\times Y)\to A/X\times A/Y\) has a right adjoint, which sends the pair of \((a,x)\) and \((b,y)\) to \(a\times b\) with the element \((x\,\mathrm{pr}_1,y\,\mathrm{pr}_2)\). Two adjoint functors are inverse to each other up to homotopy.

(c) Let \(G\) be a group with more elements than any of the monoids \(\Hom(a,a)\) with \(a\in A\), considered as a category with one object. Two functors \(G\to G\) between which there is a natural transformation differ by an inner automorphism. If \(G\) were homotopy equivalent to \(A/X\), there would be functors \(s\colon G\to A/X\) and \(r\colon A/X\to G\) for which \(rs\) is an inner automorphism. Then \(s\) would embed \(G\) in the monoid of the endomorphisms of an object \((a,x)\) of \(A/X\), which is contained in \(\Hom(a,a)\). By Proposition~\ref{prop:vi4-co-localization} the localization of \(\Cat\) with respect to the homotopisms is the category of the functors up to homotopy.
\end{proof}

\begin{proposition}\label{prop:vi5-contractor-converse}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A\) be the category of the non-empty finite sets. If \(A/X\) is contractible, then \(X\) is contractible.
\item Suppose that \(A\) has finite products or that \(A=\Delta\). Let \(C\) be an ordered set in which every increasing sequence is constant from some place on. If \(j_A(C)\) is contractible, then \(C\) is contractible.
\end{enumerate}
\end{proposition}
\sourcecredit{If \(X\) comes from a finite simplicial complex, \textup{(a)} is a theorem of Barmak and Minian: the complex is strongly collapsible if its barycentric subdivision is \cite[Theorem~4.15]{BarmakMinian2012}.}

\begin{proof}
(a) Let \(T\) be a functor from \(A/X\) to itself. For every point \(v\) of \(X\) we choose an element \(q_v\) of the finite set that underlies \(T(e,v)\). Let \(x\in X(a)\) and \(T(a,x)=(c,z)\). An element \(p\) of \(a\) is an arrow \((e,xp)\to(a,x)\), and we put \(\alpha(p)=T(p)(q_{xp})\). This is a map \(\alpha\colon a\to c\), and we put \(\Phi(T)(x)=z\alpha\). If \(u\colon a'\to a\) is a map, \(x'=xu\), and \(c'\), \(z'\), \(\alpha'\) are defined by~\(x'\), then \(\alpha u=T(u)\alpha'\) and \(zT(u)=z'\), so \(\Phi(T)(xu)=\Phi(T)(x)u\). Hence \(\Phi(T)\) is a morphism from \(X\) to itself. We have \(\Phi(\id)=\id_X\). If \(T\) is constant and all \(q_v\) are equal, then \(\Phi(T)\) is constant.

Let \(\eta\colon T\to T'\) be a natural transformation, and let \(q_v\) and \(q'_v\) be the elements that we have chosen for \(T\) and for~\(T'\). For \(x\in X(a)\) and a map \(s\colon a\to\{0,1\}\) let \(T'(a,x)=(c',z')\), and let \(\beta\colon a\to c'\) be the map with \(\beta(p)=\eta(T(p)(q_{xp}))\) if \(s(p)=0\) and \(\beta(p)=T'(p)(q'_{xp})\) if \(s(p)=1\). Then \((s,x)\mapsto z'\beta\) is a homotopy \(\{0,1\}\times X\to X\) from \(\Phi(T)\) to \(\Phi(T')\). So if the identity of \(A/X\) is homotopic to a constant functor, then the identity of \(X\) is homotopic to a constant morphism.

(b) Let \(K=j_A(C)\). For \(c\in C\) let \(K_c(a)\) be the set of those functors \(\varphi\colon A/a\to C\) whose values are all \(\le c\). We first show that for \(\varphi\in K_c(a)\) and \(\psi\in K_c(b)\) there are an object \(d\) of \(A\), arrows \(i\colon a\to d\) and \(j\colon b\to d\), and an element \(\chi\) of \(K_c(d)\) that induces \(\varphi\) and~\(\psi\). If \(A\) has finite products, let \(d=a\times b\times I\), where \(I\) is an object with two different points \(\delta_0\) and \(\delta_1\), and let \(i=(\id_a,y,\delta_0)\) and \(j=(x,\id_b,\delta_1)\), where \(x\) and \(y\) are points of \(a\) and~\(b\). If \(A=\Delta\), let \(d\) be the sum of the sets \(a\) and \(b\), with any total order that induces the given orders on \(a\) and on~\(b\). In both cases \(i\) and \(j\) are monomorphisms, and no arrow with target \(d\) factors through both of them. We put \(\chi(ik)=\varphi(k)\) and \(\chi(jl)=\psi(l)\), and \(\chi(w)=c\) for all other arrows \(w\) with target~\(d\). This is a functor from \(A/d\) to~\(C\), because \(c\) is the largest value and an arrow that factors through \(i\) or \(j\) still does so after composition with another arrow.

Let \(F\colon A/K\to C\) be a functor. By what we have shown, the set of all \(F(a,\varphi)\) with \(\varphi\in K_c(a)\) is directed. By the assumption on \(C\) it has a largest element, which we call \(F^\sharp(c)\). So we have a functor \(F^\sharp\colon C\to C\). It is constant if \(F\) is constant, and \(F\le G\) implies \(F^\sharp\le G^\sharp\). Moreover \(\varepsilon_C^\sharp=\id\). Hence \(C\) is contractible if \(\varepsilon_C\) is homotopic to a constant functor. If \(A\) has finite products and \(K\) is contractible, then this is the case, because \(A/K\) is contractible.

It remains to treat \(A=\Delta\). For a morphism \(g\colon K\to K\) let \(F_g(a,\varphi)=g(\varphi)(\id_a)\). For \(g=\id\) this is \(\varepsilon_C\). If \(g\) is constant, then \(F_g(a,\varphi)\) does not depend on \(\varphi\), and \(F_g^\sharp\) is constant. Let \(h\colon\Delta^1\times K\to K\) be a homotopy from \(g\) to~\(g'\), and consider for \(c\in C\) the set of all \(h(s,\varphi)(\id_a)\) with \(s\colon a\to[1]\) and \(\varphi\in K_c(a)\). It is directed, too: for \(s\colon a\to[1]\) and \(t\colon b\to[1]\) we choose the order on the sum \(d\) of \(a\) and \(b\) in such a way that the elements at which \(s\) or \(t\) has the value~\(0\) precede the others, and then \(s\) and \(t\) are induced by an arrow \(d\to[1]\). Let \(M(c)\) be the largest element of this set. Then \(F_g^\sharp\le M\) and \(F_{g'}^\sharp\le M\). So \(C\) is contractible if \(K\) is.
\end{proof}

\begin{counterexample}\label{ce:vi5-contractors}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A=\Delta\) and \(S^1=\Delta^1/\partial\Delta^1\), and let \(X\) be the simplicial set that is obtained from \(\Delta^1\times S^1\) by contracting \(\{1\}\times S^1\) to a point. Then \(X\) is contractible, but \(\Delta/X\) is not. The functor \(\Delta/(\Delta^1\times S^1)\to\Delta/\Delta^1\times\Delta/S^1\) is not a homotopism.
\item Let \(A=\Delta\), and let \(X\) be the simplicial set that is given by the ordered set of vertices \(\{0,1,2,3,4\}\) and the maximal simplices \(012\), \(013\), \(023\), \(124\), and~\(134\). Then \(\Delta/X\) is contractible, but \(X\) is not.
\item Let \(A\) be the category with the objects \([1]^n\) for \(n\ge0\), whose arrows are the maps with components that are either \(0\) or the minimum of some of the coordinates \textup(the minimum of none of them being~\(1\)\textup). It is a contractor with finite products. Let \(X\) be the presheaf that is obtained from two copies of \([1]\) by identifying their points~\(1\). Then \(A/X\) is contractible, but \(X\) is not.
\item Suppose that every object of \(A\) has only finitely many points. Then there is an ordered set \(C\) that is not contractible, although \(j_A(C)\) is contractible.
\end{enumerate}
\end{counterexample}

The picture shows the simplicial set in~(b).
\begin{center}
\begin{tikzpicture}[scale=0.95]
\coordinate (c) at (0,0); \coordinate (d) at (5,0); \coordinate (e) at (2.5,3.4);
\coordinate (a) at (2.5,0.75); \coordinate (b) at (2.5,1.75);
\draw (c)--(d)--(e)--cycle (a)--(c) (a)--(d) (a)--(b) (b)--(c) (b)--(d) (b)--(e);
\foreach \p in {a,b,c,d,e} \fill (\p) circle (1.4pt);
\node[below] at (a) {\(0\)}; \node[above right] at (b) {\(1\)}; \node[left] at (c) {\(2\)}; \node[right] at (d) {\(3\)}; \node[above] at (e) {\(4\)};
\end{tikzpicture}
\end{center}

\begin{proof}
(a) \(X\) is contractible by Counterexample~\ref{ce:vi4-co-beta}. A simplex of \(X\) of dimension \(l\) that is not in the point \(*\) to which we have contracted is a pair of non-decreasing maps \(t,g\colon[l]\to[1]\), where \(t\) is not constant with the value~\(1\) and where the two constant maps \(g\) are identified with each other. Let \(v\) be the vertex and \(\sigma\) the edge of~\(S^1\), and let \(\alpha,\beta\colon([0],v)\to([1],\sigma)\) be the arrows of \(\Delta/S^1\) that are given by \(0\) and by~\(1\). We say that a functor \(T\colon\Delta/S^1\to\Delta/X\) is \emph{good} if \(T([1],\sigma)\) is given by a pair \((t,g)\) for which the maps \(tT(\alpha)\) and \(gT(\alpha)\) are constant with the value~\(0\) and \(gT(\beta)\) is constant with the value~\(1\). The functor \(y\mapsto(0,y)\) is good. A constant functor is not good, since then \(T(\alpha)=T(\beta)\).

Let \(\eta\colon T\to T'\) be a natural transformation. We denote the components of \(\eta\) at \(([0],v)\) and at \(([1],\sigma)\) by \(\eta_v\) and~\(\eta_\sigma\). If \(T'\) is good and \(T'([1],\sigma)\) is given by \((t',g')\), then \(T([1],\sigma)\) is given by \((t'\eta_\sigma,g'\eta_\sigma)\), and \(T\) is good because \(\eta_\sigma T(\alpha)=T'(\alpha)\eta_v\) and \(\eta_\sigma T(\beta)=T'(\beta)\eta_v\). Conversely, let \(T\) be good, with the pair \((t,g)\). Then \(T([1],\sigma)\) and \(T([0],v)\) are not in the point~\(*\). So \(T'([1],\sigma)\) and \(T'([0],v)\) are not in it either, and \(T'([1],\sigma)\) is given by a pair \((t',g')\). We have \(t=t'\eta_\sigma\), and \(g=g'\eta_\sigma\) because \(g\) is not constant. The maps \(g'T'(\alpha)\) and \(g'T'(\beta)\) have the values \(0\) and \(1\) on the image of~\(\eta_v\). So they are different, but they define the same simplex of~\(S^1\). Therefore they are constant, the first one with the value \(0\) and the second one with the value~\(1\). The maps \(t'T'(\alpha)\) and \(t'T'(\beta)\) are equal. They have the value \(0\) on the image of \(\eta_v\), so also at the smallest element~\(k_0\). Let \(k_1\) be the largest element, and let \(p=T'(\alpha)(k_1)\) and \(q=T'(\beta)(k_0)\). As \(g'(p)=0\) and \(g'(q)=1\), we have \(p<q\), and therefore \(t'(p)\le t'(q)=0\). So \(t'T'(\alpha)\) is constant with the value~\(0\), and \(T'\) is good.

Hence the functor \(y\mapsto(0,y)\) from \(\Delta/S^1\) to \(\Delta/X\) is not homotopic to a constant functor, and \(\Delta/X\) is not contractible. The two functors \(\Delta/S^1\to\Delta/(\Delta^1\times S^1)\) that are given by \(y\mapsto(0,y)\) and by \(y\mapsto(1,y)\) are not homotopic, because their composites with the functor to \(\Delta/X\) are not: the second composite is homotopic to a constant functor by means of the arrows \(([n],*)\to([0],*)\). But their composites with the functor to \(\Delta/\Delta^1\times\Delta/S^1\) are homotopic. The components in \(\Delta/S^1\) are equal, and the components in \(\Delta/\Delta^1\) both have a natural transformation to the constant functor with the value \(([1],\id)\).

(b) The simplices of \(X\) are the non-decreasing sequences \(x\) of vertices whose set of values \(\{x\}\) is a face. Let \(P\) be the ordered set of the faces. It is a full subcategory of \(\Delta/X\), and the surjective maps \(x\to\{x\}\) are natural in~\(x\). So \(P\) and \(\Delta/X\) are homotopy equivalent. All maximal faces that contain \(4\) contain also~\(1\). So \(f(s)=s\cup\{1\}\) if \(4\in s\), and \(f(s)=s\) otherwise, defines a functor \(P\to P\) with \(s\le f(s)\ge f(s)\smallsetminus\{4\}\). All maximal faces that do not contain \(4\) contain~\(0\), and every face without \(4\) is contained in one of them. So \(f(s)\smallsetminus\{4\}\le(f(s)\smallsetminus\{4\})\cup\{0\}\ge\{0\}\), and \(P\) is contractible.

Let \(h\colon\Delta^1\times X\to X\) be a homotopy from the identity to a morphism \(g\ne\id\), and let \(v\) be the largest vertex with \(g(v)\ne v\). Let \(s\) be a maximal face that contains~\(v\). The homotopy sends the elements of \(s\) that are \(\le v\), followed by the images under \(g\) of the elements that are \(\ge v\), to a simplex of~\(X\). So \(g(v)>v\), the set \(s\cup\{g(v)\}\) is a face, and \(g(v)\) is not greater than the elements of \(s\) that are greater than~\(v\). Therefore \(g(v)\) is the successor of \(v\) in~\(s\). But for every vertex \(v\) there is a maximal face in which it is the last one, or there are two in which it has different successors: \(0\) has the successors \(1\) and \(2\) in \(012\) and \(023\), \(1\) has the successors \(2\) and \(3\) in \(012\) and \(013\), and \(2\), \(3\), and \(4\) are the last ones of \(012\), \(013\), and~\(124\). So there is no such homotopy. In the same way there is no homotopy from a morphism \(g\ne\id\) to the identity. One considers the smallest vertex \(v\) with \(g(v)\ne v\), and \(g(v)\) would be the predecessor of \(v\) in every maximal face that contains~\(v\). The vertices \(0\) and \(1\) are the first ones of \(012\) and \(124\), and \(2\), \(3\), and \(4\) have the predecessors \(1\) and \(0\) in \(012\) and \(023\), \(1\) and \(2\) in \(013\) and \(023\), and \(2\) and \(3\) in \(124\) and~\(134\). The homotopy relation is generated by \(\Delta^1\), because two points of \([n]\) can be joined by an arrow \([1]\to[n]\). So the identity of \(X\) is homotopic only to itself, and \(X\) is not contractible.

(c) The minimum \([1]\times[1]\to[1]\) shows that \([1]\) and its powers are contractible, and that \([1]\) generates the homotopy relation. The category \(A\) is totally aspheric because it has finite products. Let \(h\colon[1]\times X\to X\) be a homotopy for which \(h(0,-)\) or \(h(1,-)\) is the identity. On the \(i\)-th copy of \([1]\) it is given by \((s,y)\mapsto\varphi_i(s,y)\) with values in the same copy, where \(\varphi_i(s,y)\) is one of \(0\), \(1\), \(s\), \(y\), and \(\min(s,y)\). In the first case \(\varphi_i(0,y)=y\), so \(\varphi_i(s,y)=y\). In the second case \(\varphi_i(1,y)=y\), so \(\varphi_i(s,y)\) is \(y\) or \(\min(s,y)\). But \(\varphi_1(s,1)\) and \(\varphi_2(s,1)\) have to be equal in \(X\), and this is the case only if both of them are~\(1\). So \(\varphi_i(s,y)=y\) in all cases, the identity of \(X\) is homotopic only to itself, and \(X\) is not contractible.

An element \(x\) of \(X(a)\) is either \(1\) or an arrow \(a\to[1]\) different from \(1\) in one of the two copies. In the first case let \(F(a,x)\) be the final object \(e=[1]^0\) with the element~\(1\), in the second case the corresponding copy of \([1]\), with its canonical element. Then \(F\) is a functor from \(A/X\) to itself. The arrows \(a\to e\) and \(x\colon a\to[1]\) form a natural transformation from the identity to~\(F\), and the arrows \(\id_e\) and \(1\colon e\to[1]\) form a natural transformation from the constant functor with the value \((e,1)\) to~\(F\).

(d) Let \(E\) be the set of the countable subsets of an uncountable set~\(S\), and let \(P\) be the set of the non-empty finite subsets of~\(E\). Let \(C\) be the sum of \(S\) and \(P\) with the following order. For \(F,G\in P\) we have \(F\le G\) if \(F\subset G\). For \(t\in S\) we have \(t<F\) if \(t\) belongs to one of the elements of~\(F\). Different elements of \(S\) are not comparable.

We put \(\hat t=\{\{t\}\}\) for \(t\in S\) and \(\hat F=F\) for \(F\in P\). A point \(p\) of an object \(a\) is an arrow \(e\to a\) of~\(\widehat A\), and the final presheaf \(e\) need not belong to~\(A\). For a functor \(\varphi\colon A/a\to C\) we denote by \(\varphi(p)\) the value of \(\varphi\) at the arrows \(a'\to e\to a\) with \(a'\in A\). It does not depend on~\(a'\): all objects of \(A\) have points, so any two of these arrows factor through each other, and \(C\) is an ordered set. For an object \((a,\varphi)\) of \(A/j_A(C)\) let \(F_1(a,\varphi)\in P\) be the union of \(\hat\varphi(\id_a)\) and of the finitely many sets \(\hat\varphi(p)\), where \(p\) is a point of~\(a\). This is a functor. To see this, let \(u\colon a'\to a\) be an arrow. The sets \(\hat\varphi(up')\) for the points \(p'\) of \(a'\) are contained in \(F_1(a,\varphi)\). If \(\varphi(u)\in P\), then \(\varphi(u)\subset\varphi(\id_a)\). If \(\varphi(u)\in S\), then \(\varphi(up')=\varphi(u)\) for every point \(p'\) of \(a'\), because the elements of \(S\) are minimal, and there is such a point. Let \(D_0\) be an element of~\(E\). We have
\[
  \varepsilon_C\le F_1\le F_1\cup\{D_0\}\ge\{D_0\}.
\]
So \(\varepsilon_C\) is homotopic to a constant functor, and \(j_A(C)\) is contractible by Proposition~\ref{prop:vi5-contractor-homotopies}(a).

Let \(\mathcal M\) be the set of the functors \(f\colon C\to C\) for which \(f(t)=t\) for all but countably many \(t\in S\). It contains the identity and no constant functor. Let \(f\in\mathcal M\), and let \(g\) be a functor with \(g\le f\) or \(f\le g\). We show that \(g\in\mathcal M\). If \(g\le f\), this is clear, because the elements of \(S\) are minimal. Let \(f\le g\), and suppose that the set \(U\) of the \(t\in S\) with \(f(t)=t\) and \(g(t)\ne t\) is uncountable. For \(t\in U\) we have \(g(t)\in P\), and \(t\) belongs to one of the elements of~\(g(t)\). If \(D\) is a non-empty countable subset of \(U\), then \(t\le\{D\}\) for all \(t\in D\), so \(g(t)\subset g(\{D\})\). As \(g(\{D\})\) is a finite set, there are only finitely many different sets \(g(t)\) with \(t\in D\). This is true for all \(D\), so there are only finitely many different sets \(g(t)\) with \(t\in U\). The union of all elements of these sets is countable, and it contains~\(U\). This is a contradiction. So the identity of \(C\) is not homotopic to a constant functor.
\end{proof}

He ends point~16 by mentioning commutative variants of these questions, with no further specification.

\subsection*{Totally aspheric topoi}

The last page (scan~6) says that a totally aspheric topos need not be modelizing, not even if it is of the form \(\widehat A\) and not equivalent to the topos of sets. It is enough to find a category \(A\) that has finite products, whose final object is also an initial object, and that is not equivalent to the category with one arrow. An example is the category of finite pointed sets. This is right. The products of two objects of \(A\) are objects of \(A\), so \(A\) is totally aspheric, and a category with an initial object is not a weak test category (Proposition~\ref{prop:vi4-co-initial}). It belongs to the second case of Theorem~\ref{thm:vi4-dichotomy}. He adds that a contractor is a test category except if it is equivalent to the category with one arrow. This is Proposition~\ref{prop:vi4-co-contractor}(a).
\section{Cubical sets}
\label{sec:vi5-cubical}

Cote~109 belongs to the preparation of \emph{Pursuing Stacks} for the printer \cite{GrothCote109}. It contains lists of notations and terms, the text of an announcement, and long lists of corrections by a reader of the typescript. There are also three typed pages of mathematical comments (scans~13--15). They refer to a paper of their author with Heath, so they are by Ronald Brown.

On page~3 of the typescript Grothendieck mentions the cubical sets beside the simplicial sets. They were introduced by Serre for the study of fibrations \cite{Serre1951}, and Kan's first note on abstract homotopy theory is about them \cite{Kan1955}. The comments compare the two kinds of models. Most theorems were known then for simplicial sets only. The table shows what has become of the points that the comments describe as open.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.07\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
\toprule
Scan & The comment & Today \\
\midrule
\endfirsthead
\toprule
Scan & The comment & Today \\
\midrule
\endhead
\bottomrule
\endfoot
14 & The homotopy theory of cubical sets is equivalent to that of spaces, but a complete proof is only in the thesis of Hintze. & Proofs have been published by Jardine \cite[Theorem~8.8, p.~141]{Jardine2006} and by Cisinski \cite[Proposition~8.4.30, p.~346, and Theorem~8.4.38, p.~350]{Cisinski2006}. Cubical sets form a closed model category with the monomorphisms as cofibrations. \\ \addlinespace[0.35em]
14 & The cartesian product of cubical sets does not have the right realization, the tensor product does. & True. The product of two intervals has the homotopy type of \(S^2\vee S^1\) (Section~\ref{sec:vi4-tc-examples}). By the introduction of \cite{Maltsiniotis2009} Kan knew this, and it was one of his reasons for turning to simplicial sets. The tensor product gives the product of the homotopy types \cite[Corollary~8.4.32, p.~348]{Cisinski2006}. If one adds the connections, the cartesian product gives it, too \cite[Proposition~4.3]{Maltsiniotis2009}. \\ \addlinespace[0.35em]
14 & For a theorem of Dold and Kan one needs the connections. & True. The cubical abelian groups with connections are equivalent to the chain complexes \cite{BrownHiggins2002}. For those without connections see Theorem~\ref{thm:vi4-ab-cellular-integrator}(f). \\ \addlinespace[0.35em]
14 & The realization of cubical sets with connections has not been worked out. & One can identify the cubes along the connections or not. The homotopy type is the same. This is stated in \cite{Antolini2002} and proved in \cite[Proposition~2.17]{KishimotoTong2026}. \\ \addlinespace[0.35em]
14 & Cubical groups have not been worked out. & If they have connections, they satisfy the condition of Kan \cite{Tonks1992}. They are models for the pointed connected homotopy types (Corollary~\ref{cor:vi4-as-groups}). \\ \addlinespace[0.35em]
14 & The proof that all homotopy types can be described by \(n\)-fold categories in the category of groups is incomplete. & The pointed connected \((n+1)\)-types are described by them \cite{Loday1982}, with a correction of the proof by Steiner \cite{Steiner1986}; see \cite[Section~2]{Brown1992CrossedCubes}. See also Section~\ref{sec:vi4-other-models}. \\ \addlinespace[0.35em]
15 & Can one determine \(\pi_3(S^2)\) without knowing the Hopf fibration? & Yes, see below. \\ \addlinespace[0.35em]
15 & Is the absence of a subobject classifier the reason why the category of groupoids is not a topos? & It is a reason, see below. \\
\end{longtable}
}

\emph{The group \(\pi_3(S^2)\).} The comments propose this as a test for models of homotopy types by categories. Brown and Loday passed it with their \(n\)-fold categories in the category of groups. For a group \(G\) let \(G\otimes G\) be the group with the generators \(g\otimes h\) and with those relations
\[
  gg'\otimes h=({}^gg'\otimes{}^gh)(g\otimes h),\qquad g\otimes hh'=(g\otimes h)({}^hg\otimes{}^hh')
\]
that hold for the commutators, where \({}^gh=ghg^{-1}\). From their theorem of van Kampen type they deduce that \(\pi_3(\Sigma K(G,1))\) is the kernel of the homomorphism \(G\otimes G\to G\) with \(g\otimes h\mapsto[g,h]\) \cite{BrownLoday1987}; see also \cite[Section~3]{Brown1992CrossedCubes}. For \(G=\Z\) we have \(\Sigma K(\Z,1)=S^2\), the group \(G\otimes G\) is the usual tensor product \(\Z\otimes\Z=\Z\), and all commutators are trivial. So \(\pi_3(S^2)=\Z\). Wu describes the groups \(\pi_n(S^2)\) with \(n\ge3\) as the centers of groups that are given by generators and relations \cite[Theorem~1.2 of the arXiv version]{Wu2001}.

\emph{Groupoids.} If the category of groupoids had a subobject classifier, then the functor that attaches to a groupoid the set of its subgroupoids would transform direct limits into inverse limits. The group \(\Z\), as a groupoid with one object, is obtained from the groupoid \(J\) with two objects and one isomorphism between them by identifying the two objects. So its subgroupoids would correspond to those subgroupoids of \(J\) that contain both objects or none. There are only three of them, the empty one, \(J\), and the one without the isomorphism. But \(\Z\) has infinitely many subgroups.
\Needspace{9\baselineskip}
\section{The questions and their answers}
\label{sec:vi5-lifting-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~104}}\\* \addlinespace[0.35em]
2 & Simplicial sets \(\supset\Cat\supset\) preordered sets \(\supset\) ordered sets \(\supset\) ``maquettes''. & True. The first inclusion is the nerve. The ``maquettes'' are the simplicial complexes, regarded as the ordered sets of their simplices \cite[scans~19--20]{GrothCote134-3}. All inclusions except the last one are fully faithful; a map of ordered sets can send a vertex to an edge. \\ \addlinespace[0.35em]
3--5 & Which cells does a product of categories have? Is \(d_n=t_n-s_n\) a differential on the free abelian groups on the cells? & \(d^2=0\). Products and joins of this kind are today the tensor product and the join of \(\omega\)-categories: Remark~\ref{rem:vi5-steiner}. \\ \addlinespace[0.35em]
5 & What do the conditions \((C_i)\) on a morphism of \(\infty\)-groupoids say about the homotopy groups? & For \(i\ge2\): injectivity on \(\pi_{i-1}\) and surjectivity on~\(\pi_i\) (Proposition~\ref{prop:vi5-globular-differential}). \\ \addlinespace[0.35em]
6 & (A typed strip, the end of p.~13 of \emph{Pursuing Stacks}, which he cut off.) The direct limits of \(\infty\)-groupoids can be computed separately for the cells of every dimension. & False, as he says on the next page of the typescript \cite[scan~15]{GrothCote134-3}. If one identifies the two ends of a \(1\)-cell, one obtains a loop, and the square of the loop does not come from the cell. \\ \addlinespace[0.35em]
7--11 & A category in which all arrows are monomorphisms and all endomorphisms are identities is given by the ordered sets of the subobjects of its objects, with the identifications between them. & True: Theorem~\ref{thm:vi5-pinned-models}. \\ \addlinespace[0.35em]
11, 12 & Three examples: simplices, cubes, hemispheres. In each of them \(|J_n^*|\) is a sphere, and the automorphisms are transitive on the maximal chains. & True: Proposition~\ref{prop:vi5-three-shapes-coxeter}. In the third example the ordered set has to be corrected: Correction~\ref{corr:vi5-hemisphere-card}. \\ \addlinespace[0.35em]
12, margin & Does the second property follow from the first? & No: Counterexample~\ref{ce:vi5-spherical-not-regular}. \\ \addlinespace[0.35em]
12 & Are there other sequences of regular spherical polyhedra whose faces belong to the sequence? & All of them are determined in Corollary~\ref{cor:vi5-regular-families}. If all \(p_i\ge3\), there are only simplices and cubes. \\ \addlinespace[0.35em]
12 & Are there compatible identifications of the faces? & For these sequences always: Theorem~\ref{thm:vi5-coxeter-pinning}. Not for arbitrary sequences of spherical polyhedra: Counterexample~\ref{ce:vi5-no-pinning}. \\ \addlinespace[0.35em]
(134-5, 132) & Are the presheaves on such a family models for homotopy types? & Only the simplices form a weak test category: Proposition~\ref{prop:vi5-regular-families-test}. \\ \addlinespace[0.35em]
13--17 & The presheaves that are unions of objects of \(M\) are the same as ordered sets with an \(M\)-pinning. It is enough to give the pinning on the maximal elements. They are stable under sums and under amalgamated sums along monomorphisms. & True: Theorem~\ref{thm:vi5-admissible-presheaves}, with Example~\ref{ex:vi5-two-intervals}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~105, scans~2--40}}\\* \addlinespace[0.35em]
2 & Aspheric categories, proper and smooth functors by lifting properties with respect to functors between finite categories. & True: Proposition~\ref{prop:vi5-finite-rlp-tests}. The conditions are not necessary, and there are no others that are necessary and sufficient: Proposition~\ref{prop:vi5-zigzag-product}. \\ \addlinespace[0.35em]
3 & Is \(\underline{\mathrm{Ar}}(C)\to C\times C\) a \(W_\infty\)-fibration? Are the functors source and target proper or smooth? & Only if \(C\) is a groupoid. The source functor is smooth, the target functor is proper: Proposition~\ref{prop:vi5-ar-fibration}. With paths instead of arrows one obtains a \(W_\infty\)-fibration. \\ \addlinespace[0.35em]
3 & Are the \(W_\infty\)-fibrations the fibrations of a closed model structure on \(\Cat\)? & No: Proposition~\ref{prop:vi5-zigzag-product}(b). \\ \addlinespace[0.35em]
5, 7 & \(TC=C\cap\widetilde W\) and \(TF=F\cap\widetilde W\). & True: Proposition~\ref{prop:vi5-quillen-pairs}(b). \\ \addlinespace[0.35em]
5, 18, 27 & Three conditions on a class \(W\) that satisfies two out of three. Is the stability under retracts a consequence of the weak saturation? Does it imply that \(f,g\in W\) if \(fg,gf\in W\)? & No, in both cases: Proposition~\ref{prop:vi5-saturation-conditions}. \\ \addlinespace[0.35em]
7, 10, 12, 14 & The iterated \(\underline\alpha\), the five equivalences and the identity \(i'\boxtimes h(i_0,I,e)=h(i'\boxtimes i_0,I,e)\). & Proposition~\ref{prop:vi5-pushout-product-interval} proves all three. Stability under products with objects alone does not give the pushout product conditions. \\ \addlinespace[0.35em]
14 & Is every arrow a composite as in M1? Does \(\widetilde W\) satisfy two out of three (M5)? & M1: yes, if \(\mathcal I\) is a set (Theorem~\ref{thm:vi5-small-object-factorization}). M5: not always (Proposition~\ref{prop:vi5-m5-graphs}). It is equivalent to \(\widetilde W=V\): Theorem~\ref{thm:vi5-w-tilde}. \\ \addlinespace[0.35em]
16, 18 & \(TF\subset W\) if and only if \((L\to e)\in UW\). The conditions 1)--5) imply \(\widetilde W\subset W\). & True: Theorem~\ref{thm:vi5-lawvere-interval-and-cisinski}. The condition~5) follows from the others. \\ \addlinespace[0.35em]
20 & Is \(\widetilde W=W\) in the cases a) and b), if there are enough intervals? & Not in general, even with all pointed objects; it is true for \(\Delta\): Correction~\ref{corr:vi5-tc0-counterexample}. \\ \addlinespace[0.35em]
22 & For which \(W\) is there a closed model structure whose cofibrations are the monomorphisms? & For the accessible localizers (Cisinski): Theorem~\ref{thm:vi5-given-w}. \\ \addlinespace[0.35em]
22, 32 & Does base change along the fibrations respect \(W\)? & This depends on \(W\). It is true for the usual weak equivalences and every local test category: end of Section~\ref{sec:vi5-from-W}. \\ \addlinespace[0.35em]
25, 28, 30 & Quillen pairs and closed model structures \((C,F,W)\) are characterized by factorizations and by stability under retracts. & True: Proposition~\ref{prop:vi5-quillen-pairs}(a), (c). \\ \addlinespace[0.35em]
25, 28 & Is \(W\) then stable under retracts? Is it strongly saturated? & It is always stable under retracts, as he notes in the margin of scan~25. It is strongly saturated if there are finite sums and products, but not in general: Proposition~\ref{prop:vi5-strong-saturation}, Counterexample~\ref{ce:vi5-not-strongly-saturated}. \\ \addlinespace[0.35em]
32 & Why is \(C\cap W\) the saturation of the class of the horns? & True for \(\Delta\) and for cubical sets, not for every test category. There is always some set of generators, if \(W\) is accessible: Section~\ref{sec:vi5-from-W}, ``Horns''. \\ \addlinespace[0.35em]
34--40 & Construction of the factorization \(f=pi\), functorial in \(f\). Characterization of the saturated classes. & True: Lemma~\ref{lem:vi5-left-saturated-closure}, Theorem~\ref{thm:vi5-small-object-factorization}. \\ \addlinespace[0.35em]
38 & Is a saturated class stable under filtering direct limits? & Under countable ones yes, as he notes; in general no: Proposition~\ref{prop:vi5-baer-specker}. \\ \addlinespace[0.35em]
40 & Can one get rid of the assumption that \(\Phi_0\) is a set? & For the factorization under a condition of Chorny. For the characterization of the saturated classes no: Propositions~\ref{prop:vi5-no-generating-set} and~\ref{prop:vi5-saturation-needs-set}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~106}}\\* \addlinespace[0.35em]
2--6 & Is \(W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}}\to W^{-1}\mathcal C\) an equivalence? This is so if and only if \(f\varphi=f\psi\) with \(f\in W\) implies \([\varphi]=[\psi]\). & The condition is always satisfied, and the functor is an equivalence: Lemma~\ref{lem:vi5-cofibrant-homotopy}, Theorem~\ref{thm:vi5-cofibrant-localization}. \\ \addlinespace[0.35em]
6--12 & Fractions whose denominators are trivial cofibrations. Do they form the category \(W^{-1}\mathcal C\)? & Yes: Theorem~\ref{thm:vi5-roof-calculus}(b). This is so for every class of denominators that is stable under amalgamated sums: Theorem~\ref{thm:vi5-fractions-cobase}. \\ \addlinespace[0.35em]
12 & Is it enough to invert the weak equivalences that are cofibrations? & Yes, if all objects are cofibrant, as he assumes: Theorem~\ref{thm:vi5-roof-calculus}(a). Not for all topological spaces: Example~\ref{ex:vi5-trivial-cofibrations-top}. \\ \addlinespace[0.35em]
12--16 & Fractions whose numerators are cofibrations. Do they form \(W^{-1}\mathcal C\)? This is so if and only if the class of \((\id_x,i)\) does not depend on the section \(i\) of an arrow \(f\in W\). & The condition is always satisfied, and one obtains \(W^{-1}\mathcal C\): Theorem~\ref{thm:vi5-roof-calculus}(b), (c). \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~108}}\\* \addlinespace[0.35em]
3, no.~1 & Are the conditions on asphericity of \v{C}ech type implied by the axiom L~5? & They hold for every basic localizer, and so does L~5: Proposition~\ref{prop:vi4-bl-cech}, Corollary~\ref{cor:vi4-bl-properties}(b). \\ \addlinespace[0.35em]
3, no.~2 & Are \(W\) and \(W_A\) saturated? & Yes: Corollary~\ref{cor:vi4-bl-properties}(f), Section~\ref{sec:vi4-tc-models}. \\ \addlinespace[0.35em]
3, no.~3 & Homotopy properties of \(\Cat\), Dold--Puppe sequences. Is \(\Cat\) a model category? & Yes (Thomason): Section~\ref{sec:vi4-tc-models}. Its fibrations cannot be the \(W_\infty\)-fibrations: Proposition~\ref{prop:vi5-zigzag-product}(b). For the sequences see Chapter~\ref{ch:vi5-derivator-beginnings}. \\ \addlinespace[0.35em]
3, no.~4 & Exactness properties of \(\Hot_W\) and of the functors to it from \(\Cat\) and \(\widehat A\). & Finite products and sums are respected: Corollary~\ref{cor:vi4-bl-properties}(e). Other limits do not exist in \(\Hot\) in general: Section~\ref{sec:vi4-tc-types}, Proposition~\ref{prop:vi5-no-limits-in-hot}. See also Chapter~\ref{ch:vi5-derivator-beginnings}. \\ \addlinespace[0.35em]
3, no.~5 & When is \(\widehat A\) a closed model category? & With the weak equivalences \(W_A\) and the monomorphisms as cofibrations if and only if \(A\) is a local test category: Theorem~\ref{thm:vi4-model-structures}. For other weak equivalences see Theorem~\ref{thm:vi5-given-w}. \\ \addlinespace[0.35em]
3, no.~6 & Simplices, hemispheres, and cubes, with and without degeneracies. & Propositions~\ref{prop:vi4-simplices-test} and~\ref{prop:vi5-regular-families-test}, Theorem~\ref{thm:vi4-hemispheres}, Correction~\ref{corr:vi4-fin-semi-cubical-globular}, Theorem~\ref{thm:vi4-co-cubes}, Section~\ref{sec:vi5-cubical}. \\ \addlinespace[0.35em]
3, no.~6 & Is \(\Delta^{\op}\) a test category, or a weak test category? He answers both questions negatively. & This follows from the existence of an initial object by Proposition~\ref{prop:vi4-co-initial}. \\ \addlinespace[0.35em]
3, no.~7 & Cohomology invariants by means of \(\widehat A\). Can one axiomatize the theorem of Dold and Puppe? The case of the hemispheres. & Chapters~\ref{ch:vi4-abelianization}, \ref{ch:vi4-linearization}, and~\ref{ch:vi4-finite-models}. \\ \addlinespace[0.35em]
3, no.~8 & Integration of homotopy types as a direct limit, and the dual notion. The structure of a category like \(\Hot\). & Chapter~\ref{ch:vi5-derivator-beginnings} and Tome~VI.B \cite{TomeVIB}. \\ \addlinespace[0.35em]
3, no.~9 & Topological spaces as a modelizer, with a contractibility structure. Test functors with values in spaces. & Example~\ref{ex:vi4-as-examples}(b), Proposition~\ref{prop:vi4-realization}. \\ \addlinespace[0.35em]
3, no.~10 & Are the groups in a strict modelizer models for the pointed \(0\)-connected homotopy types? & Yes, for the presheaves on a strict test category: Corollary~\ref{cor:vi4-as-groups}. \\ \addlinespace[0.35em]
4, no.~11 & Does base change along \(X'\to X\) respect the weak equivalences if this is true for the inclusions of final objects? If it is true for all \(\Delta_0\to\Delta_n\to X\)? & For \(W_\infty\) the first test fails alone and works with initial objects added. The second suffices by Theorem~\ref{thm:vi5-base-change-simplices} after Rezk. See also Proposition~\ref{prop:vi5-base-change-other} and the \hyperlink{vi5-dimension-test}{dimension bound}. \\ \addlinespace[0.35em]
4, no.~12 & Add to Quillen's axioms that base change along fibrations respects the weak equivalences. & This holds for \(\widehat A\) with \(W_A\) and for \(\Cat\). In general it is an additional condition: end of Section~\ref{sec:vi5-from-W}. \\ \addlinespace[0.35em]
4, no.~13 & Is a totally \(0\)-connected topos also totally \(\infty\)-connected, and conversely? Is it enough to consider products of two objects? & No: Proposition~\ref{prop:vi4-co-zero-connected}. The converse is true, and products of two objects are enough: Proposition~\ref{prop:vi4-bl-total}(a) and its proof. \\ \addlinespace[0.35em]
4, no.~14 & Internal \(\Hom\)'s in \(\Hot\), and variants for diagrams. & They exist: Section~\ref{sec:vi5-cote108}. \\ \addlinespace[0.35em]
4, no.~15 & The topos over \(B\) that is defined by a stack on \(B\). & It is the classifying topos of the stack \cite{Giraud1972}. \\ \addlinespace[0.35em]
5, no.~15 & Cointegration on a topos, and integration for certain morphisms. Is there a spectral sequence \(\mathrm R^if_*(\underline\Pi_j(\xi))\Rightarrow\underline\Pi_*(\mathrm Rf_*(\xi))\)? & Yes, if \(\xi\) is the inverse limit of its Postnikov tower: Proposition~\ref{prop:vi5-spectral-sequence}. \\ \addlinespace[0.35em]
5, no.~16 & Let \(A\) be a contractor. Do \(i_A\) and \(j_A\) define inverse equivalences after localization with respect to the homotopisms? & Never: Proposition~\ref{prop:vi5-contractor-homotopies}(c). \\ \addlinespace[0.35em]
5, no.~16 & Is \(X\) contractible if and only if \(A/X\) is? Is \(C\) contractible if (and only if) \(j_A(C)\) is? Is \(A/(X\times Y)\to A/X\times A/Y\) a homotopism? & If \(C\) is contractible, so is \(j_A(C)\). The other answers depend on \(A\): Propositions~\ref{prop:vi5-contractor-homotopies} and~\ref{prop:vi5-contractor-converse}, Counterexample~\ref{ce:vi5-contractors}. \\ \addlinespace[0.35em]
5, no.~17 & Dold--Puppe, Whitehead. & Chapters~\ref{ch:quillen-carpet}, \ref{ch:vi4-abelianization}, and~\ref{ch:vi4-linearization}. \\ \addlinespace[0.35em]
6 & A totally aspheric topos \(\widehat A\) need not be modelizing, but a contractor is a test category if it is not equivalent to the category with one arrow. & True: end of Section~\ref{sec:vi5-cote108}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~109}}\\* \addlinespace[0.35em]
8 & Questions on pages 54, 55, 72, 73, and 74 of \emph{Pursuing Stacks}. & They are answered in Section~\ref{sec:vi4-tc-answers} (cote~134-3, scans~55, 56, and~73--75). \\ \addlinespace[0.35em]
13--15 & Comments on cubical sets, on the group \(\pi_3(S^2)\), and on the category of groupoids. & Section~\ref{sec:vi5-cubical}. \\ \addlinespace[0.35em]
22, 24, 32, 35 & Corrections of formulas in \emph{Pursuing Stacks}. & On p.~142 (line~15) read \(s_0=\delta_0\). On p.~224 \(j_B(X)\) is the presheaf \(b\mapsto\Hom(B/b,X)\), as on p.~32. On p.~428 the abelian category is the one of the presheaves with values in~\(\mathcal M\). On p.~509 the diagram (8) factors the diagram~(2\('\)). \\
\end{longtable}}

%% file: 15_presheaf_duality.tex
\chapter{Presheaf duality, filtered colimits, and recollement}
\label{ch:vi5-presheaf-duality}

\section{The question}
\label{sec:vi5-ch15-overview}

In cotes~107 and 112--116 \cite{GrothCote107,GrothCote112,GrothCote113,GrothCote114,GrothCote115,GrothCote116} Grothendieck tries out statements about presheaves, homotopy types, and topoi that he would like to use in \emph{Pursuing Stacks}. He proves some of them, crosses out others, and puts a question mark beside several. In this chapter we go through them and say which are true. We add a question about cosheaves from the manuscript itself (cote~134-5, scans~17--18 \cite{GrothCote134-5}), because it belongs here.

The longest part is about duality. A presheaf \(F\) on a category \(A\) defines a functor \(a\mapsto\Hom(F,h_a)\) on~\(A\), that is, a presheaf on the opposite category \(A^{\op}\), and in the same way one can go back. What is lost on the way? Can one put the presheaves on \(A\) and those on \(A^{\op}\) into one category? The other parts are about presheaves on a product of two categories, direct limits in the homotopy category, total asphericity, presheaves of modules, and the mapping cone of a morphism of topoi.

\subsection*{What was known}

Isbell conjugacy gives a contravariant adjunction between presheaves on \(A\) and on \(A^{\op}\). On the reflexive objects it gives a duality \cite[pp.~544--545]{Isbell1960}. The category in which the two are joined, now called the Isbell envelope, was studied by Garner \cite{Garner2015} and by Avery and Leinster \cite{AveryLeinster2021}. The maps from the colimit of a sequence of spaces are described by an exact sequence of Milnor \cite{Milnor1962}. The gluing of topoi is treated in SGA~4 \cite[IV, 9.5]{SGA4}. Cosheaves of sets on a topos were studied by Funk \cite{Funk1995,Funk2000}, and by Bunge and Carboni, who construct a topos whose points they are \cite{Bunge1995,BungeCarboni1995}.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{External products} (Section~\ref{sec:vi5-relative-hom}). A presheaf \(L\) on \(A\) and a presheaf \(M\) on \(B\) have an external product \(L\boxtimes M\) on \(A\times B\). He claims that the functor \((L,M)\mapsto L\boxtimes M\) is fully faithful. This is true for \(0\)-connected presheaves, but it is false already for sets. We give the formula for the morphisms in general (Correction~\ref{corr:vi5-separate-vs-joint-limits}).
\item \emph{Sequences} (Section~\ref{sec:vi5-filtered-hot}). Let \(X_0\to X_1\to\cdots\) be a sequence of spaces, and let \(X_\infty\) be its homotopy direct limit. He shows that compatible homotopy classes of maps \(X_n\to Y\) come from a map \(X_\infty\to Y\). They do not determine its homotopy class in general (Theorem~\ref{prop:vi5-covering-homotopy-surj}, Example~\ref{prop:vi5-milnor-surj-obstruction}). For circles and maps of degree two the sequence has no direct limit in \(\Hot\) at all, and other simple diagrams have no direct or inverse limit there (Proposition~\ref{prop:vi5-no-limits-in-hot}).
\item \emph{Total asphericity} (Section~\ref{sec:vi5-total-asphericity}). On 7~July 1983 he writes down a proposition: whether a category is totally aspheric does not depend on the basic localizer~\(W\), as long as the functors in \(W\) are bijective on connected components. On the next day he withdraws it. It is indeed false: two basic localizers have the same totally aspheric categories only if they have the same aspheric categories (Correction~\ref{corr:vi5-total-asphericity-abandoned}). The functor \(\widehat B\to\widehat A\) given by an aspheric functor \(A\to B\) need not be faithful, contrary to what he says (Correction~\ref{corr:vi5-aspheric-faithful-restriction}).
\item \emph{Duality} (Section~\ref{sec:vi5-isbell-duality}). He asks three questions. Is the morphism from a presheaf to its double dual an isomorphism only for representable presheaves? Is it always a weak equivalence? Does the duality preserve weak equivalences? In general the answer to each of them is no, as he suspects for the second one. For example, for a simplicial set the morphism is a weak equivalence only if the simplicial set is empty or contractible (Proposition~\ref{prop:vi5-isbell-questions}). The category in which he joins the two sides is the Isbell envelope (Proposition~\ref{prop:vi5-triples-isbell-envelope}). In the manuscript itself he asks whether the cosheaves of sets on a topos form a topos, and whether the topos can be recovered from them. This is true for some topoi, but not in general (Proposition~\ref{prop:vi5-topos-cosheaf-duality}).
\item \emph{Modules} (Section~\ref{sec:vi5-linearization-abelian}). He asks whether the smooth presheaves of modules on the category of simplices of a simplicial set have the homotopy theory of the complexes with locally constant homology. They do, and this is true for every local test category (Theorem~\ref{thm:vi5-cote112-delta-x}). He says that an abelian category with exact filtered colimits, a small set of generators, and enough projective objects is a category of additive functors. The sheaves of modules on the space \(\mathbb Q\) are a counterexample (Correction~\ref{corr:vi5-baire-sheaves-ulproj}).
\item \emph{Mapping cones} (Section~\ref{sec:vi5-mapping-cone}). The mapping cone of a morphism of topoi \(f\colon\mathcal X_0\to\mathcal X_1\) is a topos glued from \(\mathcal X_0\) and~\(\mathcal X_1\), and it has the same cohomology as \(\mathcal X_1\) for all abelian sheaves (Proposition~\ref{prop:vi5-mapping-cone-gluing}). He asks whether every glued topos with this property is a mapping cone. This is not so (Proposition~\ref{prop:vi5-gluing-converse}). He also asks when both parts have the same homotopy type as the whole. We give a sufficient condition for categories. A theorem of Dowker on relations is a special case (Theorem~\ref{prop:vi5-gluing-presheaf-weak-equiv}, Example~\ref{ex:vi5-dowker}).
\end{enumerate}
\section{Presheaves on a product of two categories}
\label{sec:vi5-relative-hom}

Let \(A\) and \(B\) be small categories. A presheaf \(X\) on \(A\times B\) is the same thing as a presheaf on \(A\) with values in~\(\widehat B\), and also as a presheaf on \(B\) with values in~\(\widehat A\). For \(B=\Delta\) these are the simplicial presheaves on~\(A\). On the first pages of cote~107, which he calls a provisional draft, Grothendieck collects the formulas for the different kinds of \(\Hom\) that one has in this situation. Most of them hold for all presheaves. Some, which he repeats in cote~115, hold only for connected presheaves.

We write \(p\colon A\times B\to A\) and \(q\colon A\times B\to B\) for the projections. (He writes \(p_B\) and \(p_A\), after the factor that is forgotten.) So \((p^*L)(a,b)=L(a)\), and \(p_*X\) is the presheaf \(a\mapsto\lim_{b}X(a,b)\). For presheaves \(X\) and \(Y\) on \(A\times B\), \(L\) on \(A\) and \(M\) on \(B\) one puts
\[
  \uHom_A(X,Y)=p_*\uHom(X,Y),\quad \uHom_B(X,Y)=q_*\uHom(X,Y),\quad X^M=\uHom(q^*M,X),
\]
where \(\uHom\) is the internal \(\Hom\) of \(\widehat{A\times B}\), and
\[
  L\boxtimes M=p^*L\times q^*M,\qquad (L\boxtimes M)(a,b)=L(a)\times M(b).
\]
The presheaf represented by \((a,b)\) is \(a\boxtimes b\).

\begin{proposition}\label{prop:vi5-relative-hom-external}
Let \(X\) and \(Y\) be presheaves on \(A\times B\), and let \(M\) be a presheaf on~\(B\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\Hom(X,Y)\) is the set of sections of \(\uHom_A(X,Y)\), and also the set of sections of \(\uHom_B(X,Y)\).
\item \(\uHom_A(q^*M,X)\) is the presheaf \(a\mapsto\Hom(M,X(a,-))\). In particular \(\uHom_A(q^*b,X)=X(-,b)\) for every object \(b\) of~\(B\).
\item \(\uHom_B(X,Y^M)=\uHom_B(X\times q^*M,Y)\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~107, scans~4, 6, 8, 10 and~12 \cite{GrothCote107}.}

\begin{proof}
(a) The set of sections is the direct image on the point, and direct images can be composed. (b) For \(a\in A\) we have
\[
  \Hom(a,p_*\uHom(q^*M,X))=\Hom(a\boxtimes M,X)=\Hom(M,q_*\uHom(p^*a,X)),
\]
and the value of \(q_*\uHom(p^*a,X)\) at \(b\) is \(\Hom(a\boxtimes b,X)=X(a,b)\). (c) Apply \(q_*\) to \(\uHom(X,\uHom(q^*M,Y))=\uHom(X\times q^*M,Y)\).
\end{proof}

On scan~3, which is crossed out, he had begun with the case \(B=\Delta\) and a presheaf \(L\) on~\(A\). Then \(\uHom(p^*L,X)\) and \(\uHom_\Delta(p^*L,X)\) are formed degree by degree: in degree \(n\) they are \(\uHom(L,X_n)\) and \(\Hom(L,X_n)\).

\subsection*{Functors with values in \texorpdfstring{\(A\)}{A}}

A functor \(Y\colon B^{\op}\to A\) defines the presheaf \((a,b)\mapsto\Hom(a,Y(b))\) on \(A\times B\), which we also denote by~\(Y\). For \(B=\Delta\) it is a simplicial object of~\(A\). On scans~8 and~10 he asks under which conditions the constructions lead to such functors again.

\begin{proposition}\label{prop:vi5-simplicial-objects}
Let \(X,Y\colon B^{\op}\to A\) be functors, and let \(M\) be a presheaf on~\(B\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose that for every object \(b\) the inverse limit of the objects \(Y(c)\) over all arrows \(c\to b\times M\) with \(c\in B\) exists in~\(A\). Then \(Y^M\) comes from a functor \(B^{\op}\to A\), and its value at \(b\) is this limit. For \(B=\Delta\) it is enough that \(A\) has finite limits and that \(M\) is a finite simplicial set. Then
\[
  (Y^{\Delta^n})_0=Y_n,\qquad (Y^{\partial\Delta^n})_0=(\operatorname{cosk}_{n-1}Y)_n.
\]
\item Suppose that the sums \((X\otimes M)(b)=\coprod_{M(b)}X(b)\) exist in~\(A\). Then they form a functor \(X\otimes M\colon B^{\op}\to A\), and \(\uHom_B(X\otimes M,Y)=\uHom_B(X,Y^M)\).
\item Let \(B\) be non-empty. Then \(q^*M\) comes from a functor \(B^{\op}\to A\) if and only if \(M\) is the final presheaf and \(A\) has a final object.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~107, scans~8, 10 and~15 \cite{GrothCote107}. For \(B=\Delta\) see \cite[Ch.~II, \S1, Proposition~2]{Quillen1967}.}

\begin{proof}
(a) We have \(Y^M(a,b)=\Hom(b\times M,Y(a,-))\) by part~(b) of the preceding proposition, and \(b\times M\) is the direct limit of the objects \(c\) over the arrows \(c\to b\times M\). For \(B=\Delta\) see the reference. The object \(\Delta^0\) is final, so \((Y^M)_0(a)=\Hom(M,Y(a,-))\). For \(M=\Delta^n\) this is \(Y_n(a)\), and for \(M=\partial\Delta^n\) it is the value of \((\operatorname{cosk}_{n-1}Y)_n\) at~\(a\).

(b) By part~(c) of the preceding proposition the value of \(\uHom_B(X,Y^M)\) at \(b\) is \(\Hom(X\times q^*(M\times b),Y)\), and that of \(\uHom_B(X\otimes M,Y)\) is \(\Hom((X\otimes M)\times q^*b,Y)\). In both cases an element is a family of arrows \(X(c)\to Y(c)\) of \(A\), indexed by the elements of \(M(c)\times\Hom(c,b)\) and natural in~\(c\).

(c) If \(q^*M\) comes from a functor, then for every \(b\) the constant presheaf \(M(b)\) on \(A\) is represented by an object~\(x\). An arrow \(f\colon x\to x\) acts trivially on \(\Hom(x,x)=M(b)\), so \(f=\id_xf=\id_x\). Hence \(M(b)\) has one element, and \(x\) is final.
\end{proof}

A morphism \(X\to Y\) of simplicial objects gives a morphism \(X^{\Delta^n}\to X^{\partial\Delta^n}\times_{Y^{\partial\Delta^n}}Y^{\Delta^n}\). By~(a) its component of degree~\(0\) is the relative matching map from \(X_n\) to \((\operatorname{cosk}_{n-1}X)_n\times_{(\operatorname{cosk}_{n-1}Y)_n}Y_n\). This is noted on the back of a printout (scan~15). In (b) the sum is formed in~\(A\). The value of \(X\times q^*M\) at \(b\) is the sum of the same presheaves in~\(\widehat A\). It is not representable unless \(M(b)\) has exactly one element, because representable presheaves are connected.

\subsection*{External products}

On scan~14 he extends the values \(X(a,b)\) to all presheaves by \(X(L,M)=\Hom(L\boxtimes M,X)\). This functor transforms direct limits in \(L\) into inverse limits, and it does the same for~\(M\). By the universal property of \(\widehat A\) and \(\widehat B\) \cite[Theorem~4.51]{Kelly1982}, which he notes on scan~17, every functor \(\widehat A^{\op}\times\widehat B^{\op}\to\Set\) with these two properties comes from a unique presheaf~\(X\). In the margin he says that one can replace the two properties by one: the functor transforms direct limits in the category \(\widehat A\times\widehat B\) into inverse limits. From this he deduces, on scans~14 and~16,
\begin{enumerate}[label=\arabic*)]
\item that the functor \((L,M)\mapsto L\boxtimes M\) is fully faithful,
\item that \(\uHom(L'\boxtimes M',L\boxtimes M)=\uHom(L',L)\boxtimes\uHom(M',M)\),
\item that \(p^*\) commutes with \(\uHom\), and
\item that \((p^*L)^M=p^*L\).
\end{enumerate}
The third assertion is true. The other ones are not true in general. If \(A\) and \(B\) are the point, then \(\boxtimes\) is the product of sets. For sets with two elements there are \(4^4\) maps from \(L'\times M'\) to \(L\times M\), but only \(4\cdot4\) pairs of maps \(L'\to L\) and \(M'\to M\). On scan~15 there are two question marks beside a formula like the last one. For a presheaf \(M\) on \(B\) let \(\pi_0(M)=\colim_{B^{\op}}M\) be the set of its connected components. We call \(M\) \(0\)-connected if \(\pi_0(M)\) has one element.

\begin{correction}[Morphisms of external products]\label{corr:vi5-separate-vs-joint-limits}
Let \(L\) and \(L'\) be presheaves on \(A\), and let \(M\) and \(M'\) be presheaves on~\(B\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have
\[
  \Hom(L'\boxtimes M',L\boxtimes M)=\Hom(L',L)^{\pi_0(M')}\times\Hom(M',M)^{\pi_0(L')}.
\]
So the functor \(\boxtimes\) is fully faithful on the pairs of \(0\)-connected presheaves.
\item If the presheaves \(a\times L'\) and \(b\times M'\) are \(0\)-connected for all objects \(a\) of \(A\) and \(b\) of \(B\), then
\[
  \uHom(L'\boxtimes M',L\boxtimes M)=\uHom(L',L)\boxtimes\uHom(M',M).
\]
\item \(\uHom(p^*L',p^*L)=p^*\uHom(L',L)\).
\item \((p^*L)^M(a,b)=L(a)^{\pi_0(b\times M)}\). If \(A\) is not empty, then \(p^*L\to(p^*L)^M\) is an isomorphism for all \(L\) if and only if \(b\times M\) is \(0\)-connected for every object \(b\) of~\(B\). For \(B=\Delta\) this means that \(M\) is \(0\)-connected.
\end{enumerate}
\end{correction}
\sourcecredit{Cote~107, scans~14--16 \cite{GrothCote107}, and cote~115, scan~4 \cite{GrothCote115}.}

\begin{proof}
The functor \(p^*\) has a left adjoint \(p_!\) with \((p_!X)(a)=\colim_{b\in B^{\op}}X(a,b)\). The product with a set commutes with direct limits. Hence
\[
  p_!(X\times p^*L)=p_!X\times L,\qquad p_!(L'\boxtimes M')=L'\times\pi_0(M').
\]
(a) \(\Hom(L'\boxtimes M',p^*L)=\Hom(L'\times\pi_0(M'),L)=\Hom(L',L)^{\pi_0(M')}\), and in the same way for~\(q^*M\). As \(L\boxtimes M\) is the product of \(p^*L\) and \(q^*M\), the formula follows. A pair of morphisms \(L'\to L\), \(M'\to M\) corresponds to a pair of constant families.

(b) The value of the left side at \((a,b)\) is \(\Hom((a\times L')\boxtimes(b\times M'),L\boxtimes M)\), and we apply~(a).

(c) For every presheaf \(X\) on \(A\times B\) we have
\[
  \begin{aligned}
   \Hom(X\times p^*L',p^*L)&=\Hom(p_!X\times L',L)\\
      &=\Hom(p_!X,\uHom(L',L))\\
      &=\Hom(X,p^*\uHom(L',L)).
  \end{aligned}
\]

(d) The value at \((a,b)\) is \(\Hom(a\boxtimes(b\times M),p^*L)=\Hom(a,L)^{\pi_0(b\times M)}\). For the converse let \(L\) be the sum of two copies of the final presheaf. Then \(L(a)\) has two elements, and \(2^{\pi_0(b\times M)}\) has two elements only if \(b\times M\) is \(0\)-connected. The connected components of \(\Delta^n\times M\) are those of~\(M\).
\end{proof}

He verifies the first formula for representable \(L'\) and \(M'\), where it is true. Then he says that both sides transform direct limits in \(L'\) and \(M'\) into inverse limits. For the right side this is so only for connected direct limits. The remark in the margin of scan~14 has to be corrected in the same way. In \(\widehat A\times\widehat B\) we have \((L,M)=(L,\varnothing)\amalg(\varnothing,M)\). So a functor that transforms all direct limits of this category into inverse limits is a product \(G_1(L)\times G_2(M)\), and such functors correspond to the presheaves on the sum of \(A\) and \(B\), not on the product. In cote~115 the joint condition no longer occurs, but the four assertions are repeated.

Part~(c) is true more generally for the inverse image functor of a morphism of topoi that is locally connected; see \cite{BarrPare1980} and \cite[C3.3]{Johnstone2002}.
\section{Direct limits in the homotopy category}
\label{sec:vi5-filtered-hot}

Do filtered diagrams in \(\Hot\) have colimits? Grothendieck asks this at the top of scan~19 of cote~107. Moreover Grothendieck would like the functors \(\Cat\to\Hot\) and \(\widehat A\to\Hot\), where \(A\) is a test category, to commute with filtering direct limits. He considers a sequence \(X_0\to X_1\to\cdots\) and shows a half of what he needs. He is uncertain about the other half and makes a note to ask Ronnie Brown (scan~25).

The answer is no. It was well known; Vogt writes in 1973 that the homotopy category of spaces has very few limits and colimits \cite[p.~11]{Vogt1973}. In a note to \emph{Pursuing Stacks} Grothendieck says the same: he had confused the limits in \(\Hot\) with the homotopy limits, two very different constructions \cite[note~(35), scan~94]{GrothCote134-3}. In the same note he says that of the limits in the ordinary sense only finite products and arbitrary sums exist in \(\Hot\). Infinite products exist too, since \([T,\prod_iX_i]=\prod_i[T,X_i]\) for Kan complexes~\(X_i\). In this section we first determine what remains true for sequences. Then we show that some simple diagrams have no limit in~\(\Hot\), and we take up the two problems to which he reduces his question on scans~21--25. We always use the ordinary weak equivalences. A \emph{weak direct limit} of a diagram \((X_i)\) in a category is an object \(X\) with compatible arrows \(X_i\to X\) such that every compatible system of arrows \(X_i\to Y\) comes from an arrow \(X\to Y\), which need not be unique.

\subsection*{Sequences}

Every sequence in \(\widehat A\) can be replaced by a sequence of monomorphisms \(X'_n\to X'_{n+1}\) with weak equivalences \(X'_n\to X_n\) (scan~19). Then \(\colim X'_n\to\colim X_n\) is a weak equivalence, too, because weak equivalences are stable under filtering direct limits, for every basic localizer (Corollary~\ref{cor:vi4-bl-properties}(c)). So one has to compare the maps from \(\colim X_n\) to an object \(Y\) with the compatible systems of maps \(X_n\to Y\), where one can assume that the \(X_n\to X_{n+1}\) are cofibrations and that \(Y\) is fibrant. We denote the set of homotopy classes by \([X,Y]\).

\begin{theorem}\label{prop:vi5-covering-homotopy-surj}
Let \(X_0\to X_1\to X_2\to\cdots\) be cofibrations between cofibrant objects of a simplicial closed model category \cite[Ch.~II, \S2]{Quillen1967}, suppose that they have a direct limit \(X_\infty\), and let \(Y\) be fibrant.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map \([X_\infty,Y]\to\lim[X_n,Y]\) is surjective.
\item Let \(f\colon X_\infty\to Y\) be a morphism, with the restrictions \(f_n\colon X_n\to Y\). Let \(G_n=\pi_1(\Map(X_n,Y),f_n)\), and let \(p_n\colon G_{n+1}\to G_n\) be the restriction. The classes in \([X_\infty,Y]\) that have the same image as \(f\) correspond to the orbits of the group \(\prod_nG_n\) on the set \(\prod_nG_n\) for the operation
\[
  (u\cdot c)_n=u_n\,c_n\,p_n(u_{n+1})^{-1}.
\]
\item Suppose that for every \(n\) the image of \(G_m\to G_n\) is the same for all large~\(m\). Then every morphism \(X_\infty\to Y\) whose restrictions to all \(X_n\) are homotopic to the \(f_n\) is homotopic to~\(f\).
\end{enumerate}
\end{theorem}
\sourcecredit{(a) is Grothendieck's result, cote~107, scans~21, 23 and~25 \cite{GrothCote107}. The theorem is a special case of \cite[Ch.~IX, Theorem~3.1]{BousfieldKan1972}; see \cite[Theorem~2.1]{Hirschhorn2015} for its history and a detailed proof, and \cite[Lemma~2, p.~338]{Milnor1962} for cohomology.}

The set of the orbits in (b) is denoted by \(\lim^1G_n\). If the \(G_n\) are abelian, it is the cokernel of the homomorphism \((u_n)\mapsto(u_n-p_n(u_{n+1}))\) of \(\prod_nG_n\) into itself.

\begin{proof}
Let \(T_n=\Map(X_n,Y)\) and \(T_\infty=\Map(X_\infty,Y)\). These are Kan complexes, the restrictions \(p_n\colon T_{n+1}\to T_n\) are Kan fibrations, \(T_\infty\) is the inverse limit of the \(T_n\), and \([X_n,Y]=\pi_0(T_n)\). For paths \(\gamma\) from \(x\) to \(y\) and \(\delta\) from \(y\) to \(z\) we write \(\gamma\delta\) for the composite path from \(x\) to~\(z\).

(a) Let \(g_n\) be points of \(T_n\) such that \(p_n(g_{n+1})\) and \(g_n\) lie in the same connected component. Suppose that \(g_n\) is already chosen in its component. There is a path from \(p_n(g_{n+1})\) to~\(g_n\). It lifts to a path that begins at \(g_{n+1}\), and we replace \(g_{n+1}\) by the end of this path. After this \(p_n(g_{n+1})=g_n\). In this way we obtain a point of \(T_\infty\).

(b) Let \(g\) be a point of \(T_\infty\) such that for every \(n\) there is a path \(\gamma_n\) in \(T_n\) from \(f_n\) to~\(g_n\). Let \(c_n\in G_n\) be the class of the loop \(\gamma_n\,p_n(\gamma_{n+1})^{-1}\). If we replace \(\gamma_n\) by \(u_n\gamma_n\) with \(u_n\in G_n\), then \(c_n\) is replaced by \((u\cdot c)_n\). A path in \(T_\infty\) from \(g\) to \(g'\) gives paths \(\delta_n\) from \(g_n\) to \(g_n'\), and \(\gamma_n\delta_n\) gives the same elements~\(c_n\). So we have a map from the classes in question to the orbits.

It is injective. Let \(g\) and \(g'\) have the same orbit. We can choose the paths \(\gamma_n\) and \(\gamma'_n\) such that they give the same elements \(c_n\). Then \(p_n(\gamma_{n+1})=c_n^{-1}\gamma_n\) and \(p_n(\gamma_{n+1}')=c_n^{-1}\gamma_n'\) up to homotopy with fixed ends. So for the paths \(\varepsilon_n=\gamma_n^{-1}\gamma_n'\) from \(g_n\) to \(g_n'\) the paths \(p_n(\varepsilon_{n+1})\) and \(\varepsilon_n\) are homotopic with fixed ends. As \(p_n\) is a fibration, one can change \(\varepsilon_{n+1}\) successively such that \(p_n(\varepsilon_{n+1})=\varepsilon_n\). These paths form a path in \(T_\infty\) from \(g\) to~\(g'\).

It is surjective. Let \((c_n)\) be given. We put \(g_0=f_0\), with the constant path~\(\gamma_0\). If \(g_n\) and a path \(\gamma_n\) from \(f_n\) to \(g_n\) are constructed, let \(\gamma_{n+1}\) be a path over \(c_n^{-1}\gamma_n\) that begins at \(f_{n+1}\), and let \(g_{n+1}\) be its end. The points \(g_n\) form a point of \(T_\infty\), and \(\gamma_n\,p_n(\gamma_{n+1})^{-1}=c_n\).

(c) The set of classes in (b) does not change if we pass to a subsequence. So we can assume that for every \(n\) the groups \(G_{n+1}\) and \(G_{n+2}\) have the same image \(H_n\) in~\(G_n\). Then \(p_n(H_{n+1})=H_n\). Let \((c_n)\) be given. For \(u_n=c_n^{-1}\) we obtain \((u\cdot c)_n=p_n(c_{n+1})\), so we can assume that \(c_n\in H_n\). Now let \(u_0=1\), and choose successively \(u_{n+1}\in H_{n+1}\) with \(p_n(u_{n+1})=u_nc_n\). Then \(u\cdot c=1\). So there is only one orbit.
\end{proof}

For~(a) one needs only path objects, and it is true in every closed model category. This is his proof. The condition in~(c) is called the Mittag-Leffler condition. It is satisfied if all groups \(G_n\) are finite. This is the case for finite simplicial sets \(X_n\) if all homotopy groups of \(Y\) are finite, as one sees by induction on the number of simplices of \(X_n\). In general the map in~(a) is not injective.

\begin{example}\label{prop:vi5-milnor-surj-obstruction}
Let all \(X_n\) be circles, let the maps \(X_n\to X_{n+1}\) have degree~\(2\), and let \(X_\infty\) be their homotopy direct limit, the telescope. For the constant map to \(Y=K(\Z,2)\) we have \(G_n=H^1(X_n;\Z)=\Z\), and \(p_n\) is the multiplication by~\(2\). All maps \(X_n\to Y\) are homotopic to a constant map. By the theorem \([X_\infty,Y]=H^2(X_\infty;\Z)\) is the quotient of \(\prod_n\Z\) by the elements \((u_n-2u_{n+1})\). The homomorphism
\[
  \prod_n\Z\longrightarrow\Z_2/\Z,\qquad(c_n)\longmapsto\sum_nc_n2^n,
\]
to the \(2\)-adic integers modulo \(\Z\) is surjective, and its kernel consists of these elements. If \(c_n=u_n-2u_{n+1}\), then the sum is \(u_0\). Conversely let \(u_n=\sum_kc_{n+k}2^k\), and suppose that \(u_0\in\Z\). As \(u_n-c_n=2u_{n+1}\), it follows by induction that all \(u_n\) belong to~\(\Z\). So \(H^2(X_\infty;\Z)=\Z_2/\Z\), and there are uncountably many homotopy classes of maps \(X_\infty\to Y\) which are trivial on all~\(X_n\).
\end{example}

A map \(X_\infty\to Y\) that is not homotopic to a constant map, although its restrictions to all \(X_n\) are, is called a \emph{phantom map}. The first published example is due to Adams and Walker \cite{AdamsWalker1964}. For the sequence of the skeletons of a connected CW complex \(X\) with finitely many cells in every dimension there are no phantom maps, for any \(Y\), if and only if \(\Sigma X\) is a retract of the wedge of the suspensions of the skeletons \cite[Theorem~2, p.~372]{GrayMcGibbon1993}.

\subsection*{Diagrams without a limit}

Every diagram in \(\Hot\) has a weak direct limit and a weak inverse limit \cite[Theorem~(11.1), p.~49]{Vogt1973}. By part~(a) of the theorem the homotopy direct limit of a sequence is a weak direct limit. In \emph{Pursuing Stacks} Grothendieck first supposed that finite limits exist in \(\Hot\), and later he remarked that one has only to look in order to see that they do not (\cite[scan~45]{GrothCote134-3}, \cite[scan~15]{GrothCote134-5}). One can use the same example as before.

\begin{proposition}\label{prop:vi5-no-limits-in-hot}
Let \(e\) be the point.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sequence \(S^1\to S^1\to\cdots\) of maps of degree \(2\) has no direct limit in \(\Hot\).
\item The diagram \(e\leftarrow S^1\to S^1\), where the second map has degree \(2\), has no amalgamated sum in \(\Hot\).
\item The diagram \(e\to K(\Z,2)\leftarrow K(\Z,2)\), where the second map is the multiplication by \(2\), has no fiber product in \(\Hot\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a), (b) Let \(X\) be the telescope in the first case and the real projective plane in the second. Every compatible system of arrows from the diagram to an object \(Y\) comes from an arrow \(X\to Y\). For the projective plane this is clear, since a map \(S^1\to Y\) whose composite with the map of degree \(2\) is homotopic to a constant map can be extended to it. Now let \(C\) be a direct limit. The arrows from the diagram to \(X\) define an arrow \(C\to X\), and there is an arrow \(X\to C\) that is compatible with the arrows from the diagram to~\(C\). The composite \(C\to X\to C\) is the identity, because \(C\) is a direct limit. So \(H_1(C)\) is a direct factor of \(H_1(X)\), and \(H_1(X)\) is \(\Z[1/2]\) or \(\Z/2\). These groups are not direct sums of two groups different from~\(0\). By the property of a direct limit \(H^i(C;G)=[C,K(G,i)]\) is the inverse limit of the groups \(H^i(S^1;G)\) and \(H^i(e;G)\) of the diagram. In the first case \(H^1(C;\mathbb Q)=\mathbb Q\), and in the second \(H^1(C;\Z/2)=\Z/2\). Hence \(H_1(C)\ne0\), and so \(H_1(C)=H_1(X)\). In both cases \(\mathrm{Ext}(H_1(X),\Z)=H^2(X;\Z)\) is not \(0\). But this group is contained in \(H^2(C;\Z)\), and \(H^2(C;\Z)=0\), since \(H^2(S^1;\Z)=0\).

(c) Let \(X=K(\Z/2,1)\), the homotopy fiber product, and let \(C\) be a fiber product. As before, \(C\) is a retract of \(X\) in~\(\Hot\). For every space \(T\) the set \([T,C]\) consists of the elements \(y\in H^2(T;\Z)\) with \(2y=0\). For \(T=e\) and \(T=S^1\) there is only one. So \(C\) is connected and simply connected, and its higher homotopy groups are \(0\), as those of~\(X\). Hence \(C\) is a point. But for the real projective plane \(T\) there are two elements.
\end{proof}

So filtering direct limits do not exist in \(\Hot\), and the functors \(\Cat\to\Hot\) and \(\widehat A\to\Hot\) do not commute with the direct limits of sequences. They transform them into weak direct limits.

\subsection*{Extending a map in a relative situation}

In order to prove~(a) of the theorem he has to change a map \(X_{n+1}\to Y\) within its homotopy class so that it becomes equal to a given map on~\(X_n\). On scan~21 he considers this problem with a fibration \(Y\to Y'\) in the place of~\(Y\), and he finds the following criterion in the margin.

\begin{proposition}[Grothendieck]\label{prop:vi5-relative-square}
Let \(i\colon X\to X'\) be a cofibration between cofibrant objects and \(p\colon Y\to Y'\) a fibration between fibrant objects of a simplicial closed model category. Let \(g\colon X\to Y\) and \(g'\colon X'\to Y'\) be morphisms with \(pg=g'i\), and let \(\varphi\colon X'\to Y\) be a morphism such that \(\varphi i\) is homotopic to \(g\) and \(p\varphi\) to~\(g'\). There is a morphism \(\overline\varphi\) homotopic to \(\varphi\) with \(\overline\varphi i=g\) and \(p\overline\varphi=g'\) if and only if one can choose a homotopy \(k\) from \(\varphi i\) to \(g\) and a homotopy \(h\) from \(p\varphi\) to \(g'\) such that the homotopies \(pk\) and \(hi\) from \(p\varphi i\) to \(pg=g'i\) are homotopic with fixed ends. If \(Y'\) is the final object, this is always possible.
\end{proposition}
\sourcecredit{Cote~107, scans~21 and~23 \cite{GrothCote107}. He refers to \cite[Ch.~II, \S2, Proposition~4]{Quillen1967}. For homotopies with \(pk=hi\) see also \cite[pp.~436--437]{Hua2026OpenProblems}.}

\begin{proof}
Let \(P\) be the fiber product of \(\Map(X,Y)\) and \(\Map(X',Y')\) over \(\Map(X,Y')\). The map \(\Map(X',Y)\to P\) is a Kan fibration of Kan complexes, by Quillen's axiom SM7. So there is a morphism \(\overline\varphi\) as required if and only if there is a path in \(P\) from \((\varphi i,p\varphi)\) to \((g,g')\). Such a path is a pair \((k,h)\) with \(pk=hi\). If \(pk\) and \(hi\) are only homotopic with fixed ends, one can change \(k\) such that they become equal, because \(\Map(X,Y)\to\Map(X,Y')\) is a fibration.
\end{proof}

He adds that the condition is presumably not always satisfied. This is right. Let \(i\) be the inclusion of \(\{0,1\}\) in the interval \([0,1]\) and \(p\) the covering \(\mathbb R\to S^1\). Let \(g=0\), let \(g'\) be a loop of degree~\(1\), and let \(\varphi=0\). Then \(\varphi i=g\), and \(p\varphi\) is homotopic to~\(g'\), but the path in \(\mathbb R\) over \(g'\) that begins at \(0\) does not end at~\(0\). A diagram that commutes up to homotopies which are themselves compatible, in all orders, can always be replaced by a commutative one \cite[Proposition~(6.1), p.~37]{Vogt1973}. More on this is in Chapter~30 of Tome~VI.B~\cite{TomeVIB}.

\subsection*{Retractions}

On scan~25 he tries to show that the map in part~(a) of the theorem is injective. Let \(f\) and \(f'\) be two maps from \(X_\infty\) to \(Y\) whose restrictions to every \(X_n\) are homotopic. One has to extend a map from \(X_\infty\amalg X_\infty\) to \(X_\infty\times\Delta^1\), and one knows that this is possible for every~\(n\). He puts it in the following form. Let \(Y\subset Z_0\subset Z_1\subset\cdots\) be simplicial sets with the union \(Z_\infty\), where \(Y\) is a Kan complex. For every \(n\) let there be a retraction \(Z_n\to Y\). Is there a retraction \(Z_\infty\to Y\)? He notes that the whole point is to see that \(\lim\pi_0\underline{\mathrm{Retr}}(Z_n,Y)\) is not empty.

\begin{proposition}\label{prop:vi5-retractions}
Let \(\underline{\mathrm{Retr}}(Z_n,Y)\) be the fiber of \(\Map(Z_n,Y)\to\Map(Y,Y)\) over the identity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a retraction \(Z_\infty\to Y\) if and only if \(\lim\pi_0\underline{\mathrm{Retr}}(Z_n,Y)\) is not empty. This is so if these sets are finite and not empty.
\item There is a sequence such that every \(Z_n\) has a retraction to \(Y\), but \(Z_\infty\) has none.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~107, scan~25 \cite{GrothCote107}.}

\begin{proof}
(a) The restriction maps between the \(\underline{\mathrm{Retr}}(Z_n,Y)\) are Kan fibrations, and the inverse limit is \(\underline{\mathrm{Retr}}(Z_\infty,Y)\). So the proof of part~(a) of the theorem applies. An inverse limit of a sequence of finite non-empty sets is not empty.

(b) In the example let the maps \(X_n\to X_{n+1}\) be inclusions of simplicial sets with the union \(X_\infty\), and let \(f\colon X_\infty\to Y\) be a phantom map to a Kan complex \(Y=K(\Z,2)\). Let \(CX_n\) be the cone, and let \(Z_n\) be the amalgamated sum of \(Y\) and \(CX_n\) under~\(X_n\). A retraction \(Z_n\to Y\) is a map \(CX_n\to Y\) that is equal to \(f\) on \(X_n\), that is, a homotopy from \(f|_{X_n}\) to a constant map. So there is one for every finite \(n\), but not for \(n=\infty\).
\end{proof}

So this is indeed the whole point, and in general the inverse limit is empty.

\subsection*{Longer systems}

A countable filtering system contains a cofinal sequence. For uncountable systems part~(a) of the theorem is no longer true. Arlin and Christensen showed this for the wedges of circles that are indexed by the ordinals below an ordinal of uncountable cofinality \cite[Theorem~3.1]{ArlinChristensen2023}. Here is an example with simply connected spaces.

\begin{example}\label{ex:vi5-omega-one}
For a countable ordinal \(\alpha\) let \(F_\alpha\) be the group of the functions with values in \(\Z\) that are defined on the countable ordinals \(\xi\ge\alpha\) and are different from \(0\) only for countably many~\(\xi\). For \(\alpha\le\beta\) the restriction is a homomorphism \(F_\alpha\to F_\beta\). Every such function is \(0\) for all large~\(\xi\), so \(\colim F_\alpha=0\). The direct limit of the simplicial abelian groups \(X_\alpha=K(F_\alpha,2)\) is therefore contractible. We show that there are compatible elements \(x_\alpha\in[X_\alpha,K(\Z,3)]\) that are not~\(0\).

As \(H_2(X_\alpha)=F_\alpha\) and \(H_3(X_\alpha)=0\), we have \([X_\alpha,K(\Z,3)]=\mathrm{Ext}(F_\alpha,\Z)\). The kernel \(K_\alpha\) of \(F_0\to F_\alpha\) is the group \(\Z^\alpha\) of all functions on the ordinals \(\xi<\alpha\), because \(\alpha\) is countable. We have \(F_0=K_\alpha\oplus F_\alpha\), and \(F_0\) is the union of the~\(K_\alpha\). So \(\mathrm{Ext}(F_\alpha,\Z)\) consists of the elements of \(\mathrm{Ext}(F_0,\Z)\) whose restriction to \(K_\alpha\) is~\(0\). Hence it is enough to find an extension \(E\) of \(F_0\) by \(\Z\) that splits over every \(K_\alpha\), but does not split over~\(F_0\).

By a theorem of Todorcevic there are functions \(s_\alpha\colon\alpha\to\Z\), for all countable ordinals \(\alpha\), such that for \(\alpha<\beta\) the functions \(s_\alpha\) and \(s_\beta|_\alpha\) differ only at finitely many places, whereas there is no function \(s\) on the set of all countable ordinals such that every \(s|_\alpha\) differs from \(s_\alpha\) only at finitely many places \cite[Theorem~2.4]{BergfalkLambieHanson2019}. Let \(c_{\alpha\beta}\colon K_\alpha\to\Z\) be the homomorphism \(k\mapsto\sum_{\xi<\alpha}(s_\beta(\xi)-s_\alpha(\xi))k(\xi)\), a finite sum. Let \(E\) be the direct limit of the groups \(K_\alpha\oplus\Z\) for the homomorphisms \((k,n)\mapsto(k,n+c_{\alpha\beta}(k))\). It is an extension of \(F_0\) by \(\Z\) that splits over every~\(K_\alpha\). If it is split, there are homomorphisms \(v_\alpha\colon K_\alpha\to\Z\) with \(v_\alpha=c_{\alpha\beta}+v_\beta|_{K_\alpha}\). By a theorem of Specker every homomorphism \(\Z^\alpha\to\Z\) is of the form \(k\mapsto\sum v_\alpha(\xi)k(\xi)\), where \(v_\alpha(\xi)\ne0\) only for finitely many~\(\xi\) \cite{Specker1950}. Then the functions \(s_\alpha+v_\alpha\) are compatible with each other and define a function~\(s\) of the kind that does not exist.
\end{example}

So the homotopy direct limit of this system is a point, and it is not a weak direct limit. A weak direct limit of the system is not contractible, although the direct limits of all homotopy groups are trivial. Arlin and Christensen conjectured that there are chains of arbitrarily large length with this defect also in the homotopy category of pointed connected spaces, that is, chains without a weak direct limit whose homotopy groups are the direct limits of the homotopy groups \cite[pp.~2977--2978]{ArlinChristensen2023}. Claude Opus~5.6 proved the conjecture \cite[Theorem~A, p.~2 and proof on pp.~4--6]{SpheresNotBounded2026}. For every ordinal \(\kappa\) of uncountable cofinality and all \(p,q\ge1\) the spaces \(\bigl(\bigvee_{\beta<\alpha}S^p\bigr)\times S^q\) with \(\alpha<\kappa\) form such a chain. Freyd proved a result in the same direction for the other half. For every cardinal number \(\kappa\) there are finite-dimensional CW complexes \(X\), \(Y\) and a map \(X\to Y\) that is not homotopic to a constant map, although its restriction to every subcomplex with fewer than \(\kappa\) cells is \cite[p.~1 of the reprint]{Freyd1970}.

Grothendieck returned to the matter in Section~69 of \emph{Pursuing Stacks}. The homotopy direct limit, or ``integrated homotopy type'', of a system cannot be described in terms of a functor \(I\to\Hot\). One needs a functor from \(I\) to a category of models such as \(\Cat\) \cite[scan~15]{GrothCote134-5}. A derivator therefore contains a category \(D(I)\) for every \(I\), and not only the category \(D(e)\) (Chapter~\ref{ch:vi5-derivator-beginnings}). In \(\Cat\) itself filtering direct limits have the correct homotopy type. The categories \(I\) for which this is true for all functors \(I\to\Cat\) are those whose connected components are filtering \cite[Theorem~6.1, pp.~11--14]{StrictColimits2026}.
\section{Total asphericity and faithful inverse images}
\label{sec:vi5-total-asphericity}

Two different pages of \emph{Pursuing Stacks} bear the number~350. Cote~114, scan~4, contains a proposed answer to the question on the preceding sheet. Can one recognize total asphericity just by testing connectedness? The other page~350, in cote~134-6, scan~33, uses total asphericity as a hypothesis. The distinction matters even for reflexive graphs.

The five sheets of cote~114 belong with the work of July~1983 \cite[scans~2--6]{GrothCote114}. Scan~2 lists nine subjects for the following chapters. The table at the end of this chapter follows each of them. Scans~5 and~6 ask what inverse images of presheaves detect.

\subsection*{A proposition that was withdrawn}

Grothendieck asks two questions on the withdrawn page. Fix a basic localizer \(W\). Suppose the product \(a\times b\) in \(\widehat A\) of each pair of representables is \(W\)-aspheric, that is, \(A/(a\times b)\to e\) belongs to \(W\). Must \(A\) itself be \(W\)-aspheric? Does the test depend on \(W\)?

The first question comes from the explicit extra clause in Definition~1 of \S65\,A \cite[p.~170, scan~83]{GrothCote134-4}. For nonempty \(A\) this clause follows from Proposition~\ref{prop:vi4-bl-total}(a). Thus for such \(A\) the product condition says exactly that \(A\) is totally \(W\)-aspheric.

For the second question put \(W_0=\{u:\pi_0(u)\text{ is bijective}\}\). The assumption called Loc~4 in the typescript is \(W\subseteq W_0\) \cite[p.~260, formula~(10), scan~74]{GrothCote134-5}. Under this assumption Proposition~4 on the withdrawn page proposes the equivalence of the following three conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is totally \(W_\infty\)-aspheric.
\item \(A\) is totally \(W\)-aspheric.
\item \(A\) is not empty, and the presheaves \(a\times b\) with \(a,b\in A\) are \(0\)-connected.
\end{enumerate}
The proof breaks off in the discussion of \(W_0\). There is a second question of identification here. The \emph{top} of the same sheet deals with functors \(i\colon A\to M\) with contractible values. Its connectedness test concerns \(i^*(x)\) for generators \(x\) of a contractibility structure. This is the test retained in Proposition~4(b)(iii) on the other page~350 \cite[pp.~349--351, scans~32--34]{GrothCote134-6}. There Grothendieck assumes that \(A\) is totally \(W\)-aspheric and every representable has a section over the terminal presheaf. Under the equivalent conditions of~(b), nontriviality of the contractibility structure on \(M\) then makes \(A\) a strict \(W\)-test category. Compare Theorem~\ref{thm:vi4-co-functor} for ordinary weak equivalences. At the beginning of \S96, dated 8~July, he describes putting aside several unsuccessful attempts.

For a nonempty \(A\) the category of cospans from \(a,b\) in \(A^{\op}\) is \((A/(a\times b))^{\op}\). Hence (iii) means that \(A^{\op}\) is sifted, by \cite[Theorem~1.6]{AdamekRosicky2001}. Condition~(i) means that \(A^{\op}\) is homotopy sifted \cite[arXiv v2, Theorem~4.4 and Remark~4.5(1), pp.~15--16]{Rosicky2007}. Both conditions test the diagonal. The test on all functors \emph{out of} a category in \emph{Les D\'erivateurs} is discussed on p.~\pageref{vi4-total-actions}.

\begin{correction}\label{corr:vi5-total-asphericity-abandoned}
For \(W\subseteq W_0\) condition \textup{(i)} implies \textup{(ii)}, and \textup{(ii)} implies \textup{(iii)}. The converse implications are false in general.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(W\) and \(W'\) be basic localizers. The totally \(W\)-aspheric categories are the same as the totally \(W'\)-aspheric ones if and only if the \(W\)-aspheric categories are the same as the \(W'\)-aspheric ones.
\item Let \(n\ge0\), and let \(W_n\) be the class of the functors that induce isomorphisms on \(\pi_i\) for \(i\le n\). If \(A\) is totally \(W_n\)-aspheric, then \(A\) is \((n+1)\)-connected, and for all presheaves \(F\) and \(G\) on \(A\) the map \(|A/(F\times G)|\to|A/F|\times|A/G|\) induces isomorphisms on \(\pi_i\) for \(i\le n\) and epimorphisms on~\(\pi_{n+1}\).
\end{enumerate}
\end{correction}
\sourcecredit{For the two implications, the verification for \(W_0\) and examples outside Loc~4, see \cite[\S75, Lemmas~75.1--75.3 and discussion, pp.~420--423]{Hua2026OpenProblems}. There \(W_\infty\) denotes the intersection of the basic localizers. Its identification with the usual weak equivalences uses Cisinski's Theorem~\ref{thm:vi4-bl-minimal}. In \cite[Definitions~6.1 and~7.1, Remark~7.2(2)]{Du2023} the opposite of a totally \(W_n\)-aspheric category is \((n+1)\)-sifted. Proposition~7.6 there treats products in \(n\)-truncated spaces. The assertion on \(\pi_{n+1}\) in~(b) uses the stronger comparison of Theorem~6.2(1), (6) there, as explained below.}

For example, (iii) forces \(A\) to be simply connected by~(b) with \(n=0\). Each category \(A/(a\times b)\), however, need only be connected. Take \(A=\Delta_{\le1}\), the opposite of the reflexive pair of \cite[arXiv v2, Remark~4.5(e),(f)]{Rosicky2007}. This also answers the earlier question on products of connected objects (Proposition~\ref{prop:vi4-co-zero-connected}(a)). The representables have sections and all four products are connected. In the product of \([1]\) with itself there are four vertices and \(3^2\) edges, four of which are degenerate. The five remaining edges are the sides of the square and its increasing diagonal. There are no two-cells. Collapsing a spanning tree leaves two circles joined at a point. This computes the homotopy type of the category of elements by the skeleton description in Proposition~\ref{prop:vi4-bl-truncated}.

More generally, for \(m\ge1\) every object of \(\Delta_{\le m}\) has a point and this category is totally \(W_{m-1}\)-aspheric but fails total \(W_m\)-asphericity (the same proposition and \cite[Example~7.7]{Du2023} for the positive assertion). Once total \(W\)-asphericity is assumed, the further test for being a strict \(W\)-test category is independent of \(W\subseteq W_0\). It is failure of cofilteredness, by Proposition~\ref{prop:vi4-bl-total}(c).

\begin{proof}
Theorem~\ref{thm:vi4-bl-minimal} and Loc~4 give \(W_\infty\subseteq W\subseteq W_0\). This proves the implications. For \(\Delta_{\le1}\) the converse implications are false, the first one with \(W=W_0\) and the second one with \(W=W_\infty\).

(a) The definition of total \(W\)-asphericity mentions only \(W\)-aspheric categories, so the condition is sufficient. For the converse let \(X\) be a simplicial set, and let \(A_X\) be the category that is obtained from \(\Delta\) by adding an object \(a\) with \(\Hom([n],a)=X_n\), with no other arrow \(a\to a\) than the identity, and with no arrows \(a\to[n]\). We show that \(A_X\) is totally \(W\)-aspheric if and only if \(X\) is \(W\)-aspheric. If we take for \(X\) the nerves of small categories, we see that the condition is necessary.

There are no elements of \([m]\times[n]\) or \([n]\times a\) over \(a\). Their categories of elements are the simplex categories of \(\Delta^m\times\Delta^n\) and \(\Delta^n\times X\). The first has contractible nerve and the second has the homotopy type of \(X\). Taking \(n=0\) proves necessity.

For \(a\times a\) there is one more object besides the simplices of \(X\times X\), namely \((a,\id_a,\id_a)\). A simplex admits a map to it precisely when the two coordinates coincide, and then the map is unique. In a chain ending with a nonidentity map to the new object, all preceding simplices therefore lie in the diagonal. The nerve is obtained by attaching a cone along the nerve of \(\Delta/X\). This is an inclusion of simplicial subsets, so we obtain a homotopy pushout
\[
 |A_X/(a\times a)|\simeq
 (|X|\times|X|)\amalg^{h}_{|X|}* .
\]
Here the attaching map is the diagonal by naturality of the simplex category construction. If \(|X|\to *\) belongs to \(\overline W\) of Theorem~\ref{thm:vi4-bl-dictionary}, so does its product with \(|X|\), by taking the colimit of the constant map over \(\Delta/X\). Composition gives \(|X|\times|X|\to *\) in \(\overline W\). Cobase change of \(|X|\to *\) along the diagonal gives the map from the product to the pushout in \(\overline W\), again by (S2). Two out of three proves sufficiency.

(b) Write \(p\colon E=A/(F\times G)\to D=A/F\times A/G\) for the comparison. Over \(d=((a,x),(b,y))\) an object of \(E/d\) amounts to a pair \(c\to a,\ c\to b\). Its two labels at \(c\) have to be the restrictions of \(x,y\). This identifies \(E/d\) with \(A/(a\times b)\), including the arrows. Thus \(\tau_{\le n}|E/d|\simeq *\).

The map \(p\) is left \((n+1)\)-cofinal in Du's convention. Apply \cite[Theorem~6.2(6) and Remark~6.3]{Du2023} with the constant point on \(D^{\op}\) and values in spaces. The conclusion concerns truncation \emph{over the target}. Here is the argument in this case. The left Kan extension along \(p\) of the constant point has value \(|E/d|\) at \(d\). Composing left Kan extensions gives
\[
 |E|\simeq\colim_{d\in D}|E/d|\longrightarrow
 \colim_{d\in D}* \simeq |D|.
\]
This is \(|p|\). The maps with \(n\)-connected homotopy fibers are the left class of the factorization system with \(n\)-truncated right class. They are closed under colimits in the arrow category \cite[Proposition~5.2.8.6(7) and Example~5.2.8.16]{LurieHTT}. Thus every homotopy fiber of \(|p|\) is \(n\)-connected. The homotopy exact sequence gives the asserted isomorphisms and surjections.

Take \(F=G=e\). The map is now the diagonal of \(|A|\). Its surjectivity on components and nonemptiness give connectedness. At any base point its surjectivity on each group through degree \(n+1\) forces that group to be trivial. This proves~(b).
\end{proof}

\subsection*{Faithful inverse images}

Scans~5 and~6 are about a category \(M\) with an asphericity structure \(M_{\mathrm{as}}\) in the sense of Section~\ref{sec:vi4-as-structures}. Let \(i\colon A\to M\) be a functor with values in \(M_{\mathrm{as}}\) such that \(M_{\mathrm{as}}\) consists of all objects \(x\) of \(M\) for which \(A/x\) is aspheric. Is the functor \(i^*\colon M\to\widehat A\), \(i^*(x)(a)=\Hom(i(a),x)\), conservative and faithful?

For restriction \(f^*\colon\widehat B\to\widehat A\), scan~5 compares three tests. The last of them, in the margin, asks only that the objects \(f(a)\) generate \(B\) as a cosieve. It tests emptiness. The first two test equality of arrows and invertibility. What separates them from the last is a splitting.

\begin{correction}\label{corr:vi5-aspheric-faithful-restriction}
Let \(f\colon A\to B\) be a functor between small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(f^*(F)=\varnothing\) implies \(F=\varnothing\) for all presheaves \(F\) on \(B\) if and only if for every object \(b\) of \(B\) there are an object \(a\) of \(A\) and an arrow \(f(a)\to b\).
\item Three conditions are equivalent, namely faithfulness of \(f^*\), conservativity of \(f^*\), and the requirement that every object of \(B\) be a retract of some \(f(a)\).
\end{enumerate}
An aspheric functor satisfies the condition in \textup{(a)}, but not always the one in \textup{(b)}. An example is the inclusion of \(\{0\}\) in~\([1]\).
\end{correction}
\sourcecredit{For~(b) apply \cite[Proposition~4.1, p.~519]{AdamekElBashirSobralVelebil2001} to \(P=f^{\op}\), since the diagrams there are covariant. The same proposition also gives monadicity. Its authors trace the characterization of faithful restriction to the liberal functors of Carboni, Johnson, Street and Verity \cite{Carboni1994Modulated}. We give the argument with a sieve below.}

\begin{proof}
(a) For necessity apply reflection of emptiness to \(h_b\), which contains \(\id_b\). Thus \(f^*h_b\) has an element, an arrow \(f(a)\to b\). Conversely, such an arrow transforms an element of \(F(b)\) into an element of \(F(f(a))\).

(b) The functor \(f^*\) commutes with direct and inverse limits. Two morphisms \(u,v\colon F\to G\) are equal if and only if the inclusion of their equalizer in \(F\) is an isomorphism. So \(f^*\) is faithful if it is conservative. A morphism is a monomorphism if and only if the two projections of its fiber square are equal, and it is an epimorphism if and only if the two injections into its amalgamated sum are equal. So \(f^*\) is conservative if it is faithful. Let \(b\) be an object of \(B\), and let \(S\subset b\) be the subpresheaf of the arrows with target \(b\) that factor through an object \(f(a)\) with \(a\in A\). We have \(f^*(S)=f^*(b)\). If \(f^*\) is conservative, then \(S=b\), and \(\id_b\) factors through some~\(f(a)\). Conversely, if \(b\) is a retract of \(f(a)\), then \(F(b)\) is a retract of \(F(f(a))\), naturally in~\(F\). So \(f^*\) is faithful if the last condition holds.

In \([1]\) the inclusion of representables \(h_0\hookrightarrow h_1\) becomes an isomorphism at \(0\) alone. For faithfulness take the two maps from \(h_1\) to the presheaf with two elements at \(1\) and a single element at \(0\). They agree after restriction. Both comma categories for the inclusion \(\{0\}\to[1]\) have a single object and only its identity, so the inclusion is aspheric.
\end{proof}

An aspheric \(f\) does preserve and reflect \emph{weak} equivalences of presheaves. For every \(F\) the comparison \(|A/f^*F|\to |B/F|\) is an equivalence, naturally in \(F\), by Proposition~\ref{prop:vi4-elements}(c). Apply two out of three in the square for \(F\to G\). This explains why the homotopy test survives the loss of information at~\(1\).

For general \(i\), Grothendieck considers first \(A=\varnothing\) and then \(A=e\) \cite[scans~5--6]{GrothCote114}. In the first case \(M_{\mathrm{as}}\) is empty and the target of \(i^*\) is terminal. In the second, write \(a=i(*)\). An object \(x\) belongs to \(M_{\mathrm{as}}\) precisely when \(\Hom(a,x)\) is a singleton. The discrete category with at least two objects suggested on scan~6 does not witness a failure. Between given objects there is at most one arrow, and all arrows are invertible. Even identifying several objects would violate neither test. Take instead the disjoint sum of \(\{a\}\) and the category \(u\rightrightarrows v\) with two distinct parallel arrows. Here \(M_{\mathrm{as}}=\{a\}\) and \(i^*\) takes both arrows to the identity of the empty set. It loses both faithfulness and conservativity.

Scan~6 next requires that the restricted Yoneda functor \(M\to\widehat{M_{\mathrm{as}}}\) be faithful and conservative. This is necessary because \(i^*\) factors through it. But take \(M=\widehat{[1]}\), \(A=e\) and \(i(*)=h_0\). Then \(i^*(F)=F(0)\), and \(M_{\mathrm{as}}\) consists of the \(F\) with \(F(0)\) a singleton. It contains both representables, so testing against all of \(M_{\mathrm{as}}\) detects equality and isomorphisms by Yoneda. Testing against \(h_0\) alone fails as above. A sufficient additional assumption is that every \(x\in M_{\mathrm{as}}\) be a retract of some \(i(a)\). Indeed \(\Hom(x,-)\) is then a natural retract of \(\Hom(i(a),-)\), so equality and invertibility detected on the latter pass to the former.

\subsection*{Direct images}

The last lines of scan~6 are crossed out. Let \(f^*\colon M'\to M\) be a functor that commutes with inverse limits. If all functors from \(M'\) to the category of sets that commute with inverse limits are representable, then \(f^*\) has a left adjoint \(f_!\). This is right, because the functors \(\Hom(x,f^*(-))\) commute with inverse limits. He asks whether \(f_!\) should transform \(M_{\mathrm{as}}\) into~\(M'_{\mathrm{as}}\), and in particular whether \(f_!\colon\widehat A\to\widehat B\) transforms aspheric presheaves into aspheric presheaves if \(f\colon A\to B\) is an aspheric functor. He begins with the case where \(B\) is the terminal category. Then it is true, since \(f_!(F)\) is the singleton \(\pi_0|A/F|\) for aspheric \(F\). In general it is not true.

\begin{counterexample}\label{ce:vi5-direct-image-aspheric}
Let \(B\) be the category with objects \(x\) and \(b\), a final object \(e\), and two arrows \(s,t\colon x\to b\). Let \(A\) be the category with objects \(x\), \(c\), \(d\) and a final object \(e\), with arrows \(s\colon x\to c\) and \(u\colon c\to d\), and with a second arrow \(t\ne us\) from \(x\) to~\(d\).
\[
\begin{tikzcd}[column sep=2.6em, row sep=1.6em]
A: & x \arrow[r,"s"] \arrow[rr,bend right=32,"t"'] & c \arrow[r,"u"] & d \arrow[r] & e
&& B: & x \arrow[r,shift left,"s"] \arrow[r,shift right,"t"'] & b \arrow[r] & e
\end{tikzcd}
\]
Let \(f\colon A\to B\) be the functor that sends \(c\) and \(d\) to \(b\), \(u\) to \(\id_b\), and the other objects and arrows to those with the same name. Then \(f\) is aspheric. Let \(F\) be the amalgamated sum of two copies of \(e\) under \(c\) in~\(\widehat A\). Then \(F\) is aspheric, and \(f_!(F)\) has the homotopy type of the sphere~\(S^2\).
\end{counterexample}

\begin{proof}
For the asphericity of \(f\) use the categories of arrows \emph{to} an object of \(B\). The category \(A/x\) is a point and \(A/e=A\) has a final object. In \(A/b\) the object \((d,\id_b)\) is final. In fact the two objects \((x,s),(x,t)\) have unique maps to it, given respectively by \(us\) and \(t\), and \((c,\id_b)\) maps to it by \(u\).

The map \(h_c\to h_e\) is monic, since there is at most one map to \(c\) from any object. The three representables in the pushout defining \(F\) have contractible categories of elements. By Proposition~\ref{prop:vi4-elements}(a) the pushout therefore gives a contractible space.

The left adjoint \(f_!\) preserves pushouts and sends \(h_a\) to \(h_{f(a)}\) by Yoneda. Thus \(f_!F=h_e\amalg_{h_b}h_e\). Now \(h_b\to h_e\) identifies the two arrows at \(x\). In sets the pushout of two copies of the same map depends only on its image. Hence we may replace \(h_b\) in this pushout by its image in \(h_e\), supported on \(x,b\). Its category of elements has exactly the two parallel nonidentity arrows \(s,t\), so its nerve realizes to a circle. Applying Proposition~\ref{prop:vi4-elements}(a) to this monomorphism gives the suspension of the circle, namely \(S^2\).
\end{proof}

Why can this happen? For the left Kan extension at \(b\in B\) the arrows now go \emph{from} \(b\). Write \(b\backslash A\) for the category of pairs \((a,b\to f(a))\). In spaces the pointwise formula and composition of left Kan extensions give
\[
 (\mathbb L f_! F)(b)\simeq\colim_{(b\backslash A)^{\op}} F(a),
 \qquad
 \colim_{B^{\op}}\mathbb L f_!F\simeq\colim_{A^{\op}}F\simeq|A/F|.
\]
This holds for every \(f\). Indeed, extending to a point in two steps or one gives left adjoints to the same constant diagram functor \cite[Proposition~4.3.3.7]{LurieHTT}. For the first formula, a compatible family of maps from the displayed colimits to \(G(b)\), natural in \(b\), restricts at the identity arrows to a map \(F\to f^*G\). Conversely, on the term indexed by \(b\to f(a)\) one composes \(F(a)\to G(f(a))\) with restriction to \(b\). These operations are inverse by naturality and work for families parametrized by any space. This gives the adjunction.

The ordinary \(f_!\) takes components in the first formula before forming the second colimit. If each component of \(b\backslash A\) is cofiltered for every \(b\), nothing is lost. To see this, on a filtered category two elements representing the same colimit class agree at some common successor, by taking a cocone over a finite zigzag. Thus each nonempty component of the category of elements of the set diagram is filtered too. Parallel arrows can be equalized in the base and the labels then agree automatically. Each such component has contractible nerve, since every finite diagram has a cocone. The colimit in spaces is therefore equivalent to the discrete colimit.

In the example, \(x\backslash A\) has final object \((e,x\to e)\), but \((x,\id_x)\) and \((c,t)\) have no common predecessor. The only possible underlying object is \(x\), and \(x\to c\) maps to \(s\). One can see precisely what is lost at \(x\). The diagram for \(F\) is two copies of the point glued along the restriction of \(h_c\). The latter is supported on \((x,\id_x),(c,s),(c,t)\), with just one nonidentity arrow before taking opposites, from the first to the second. Its colimit in spaces is two points. The gluing maps are objectwise monomorphisms, so the homotopy colimit for \(F\) at \(x\) is the suspension of two points, a circle. The ordinary Kan extension replaces this circle by a single point.
\section{The duality between presheaves on \texorpdfstring{\(A\)}{A} and on the opposite category}
\label{sec:vi5-isbell-duality}

To a small category \(A\) belong two categories of presheaves, the category \(\widehat A\) of the functors \(A^{\op}\to\Set\) and the category \(A^\vee=\widehat{A^{\op}}\) of the functors \(A\to\Set\). In cote~115 \cite{GrothCote115}, with the title ``\,`Correspondances' fonctorielles. Dualit\'e des topos'', Grothendieck asks how each of them can be described by the other, and whether both can be joined in one category. There are two pairings between \(\widehat A\) and~\(A^\vee\). The first one is the duality of Isbell. For an ordered set it leads to the completion by cuts, as in Dedekind's construction of the real numbers. The second one is the contraction, which commutes with direct limits. In \emph{Pursuing Stacks} he asks whether the second one can be generalized to arbitrary topoi (cote~134-5, scans~17 and~18 \cite{GrothCote134-5}).

For an object \(a\) of \(A\) we write \(h_a=\Hom(-,a)\in\widehat A\) and \(h^a=\Hom(a,-)\in A^\vee\).

\subsection*{Functors of several variables}

Let \(M\) be a category with small direct limits. Every functor \(A\to M\) has a unique extension to a functor \(\widehat A\to M\) that commutes with small direct limits \cite[Theorem~4.51]{Kelly1982}. We apply this to the opposite categories. If \(M\) has small inverse limits, then every functor \(A^{\op}\to M\) has a unique extension to a functor \(\widehat A^{\op}\to M\) that commutes with small inverse limits. Grothendieck calls the functors of the first kind the cosheaves on \(A\) with values in \(M\), and those of the second kind the sheaves (scan~15). So the category of the sheaves with values in \(M\) and the category of the cosheaves with values in \(M^{\op}\) are opposite to each other. In particular a presheaf \(\Phi\) on \(A\) defines the functor \(\Hom(-,\Phi)\) on \(\widehat A^{\op}\), which commutes with inverse limits, and also a functor on \(A^\vee\) that commutes with direct limits. This second functor is the contraction with~\(\Phi\), which we describe below. On scan~6 he considers functors of two and of finitely many variables.

\begin{proposition}\label{prop:vi5-several-variables}
Let \(A_1,\dots,A_n\) be small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M\) be a category with small direct limits. Every functor \(A_1\times\cdots\times A_n\to M\) has a unique extension to a functor \(\widehat A_1\times\cdots\times\widehat A_n\to M\) that commutes with small direct limits in each variable.
\item The category \((A_1\times\cdots\times A_n)^\wedge\) is equivalent to the category of the functors
\[
  A_1^\vee\times\cdots\times A_n^\vee\to\Set
\]
that commute with small direct limits in each variable, and also to the category of the functors
\[
  \widehat A_1^{\op}\times\cdots\times\widehat A_n^{\op}\to\Set
\]
that commute with small inverse limits in each variable.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~4 and~6]{GrothCote115}; \cite[Theorem~4.51]{Kelly1982}.}

\begin{proof}
(a) One extends the functor in one variable after the other. Each time the values of the extension are direct limits, and these commute with the direct limits in the other variables. (b) Apply (a) to the categories \(A_i^{\op}\) with \(M=\Set\), and to the categories \(A_i\) with \(M=\Set^{\op}\).
\end{proof}

His diagram on scan~6 has the form of a wheel with eleven categories, and he writes beside it that all arrows in it are equivalences. For nine of the categories this is true.

\begin{correction}\label{corr:vi5-mixed-variables}
According to scan~6 the category \((A\times B)^\wedge\) is also equivalent to the category of the functors \(\widehat A^{\op}\times B^\vee\to\Set\) that commute with small inverse limits in the first variable and with small direct limits in the second one. But there is no functor with these two properties.
\end{correction}

\begin{proof}
Let \(F\) be such a functor. The empty presheaf \(\varnothing\) is the final object of \(\widehat A^{\op}\), so \(F(\varnothing,\Psi)\) has one element for every~\(\Psi\). The empty functor \(\varnothing\) is the initial object of \(B^\vee\), so \(F(\Phi,\varnothing)\) is empty for every~\(\Phi\). For \(F(\varnothing,\varnothing)\) this is a contradiction.
\end{proof}

The reason for the mistake is that \(\widehat B\) is equivalent to the category of the functors \(B^\vee\to\Set\) that commute with direct limits, but an inverse limit of such functors, formed for each \(\Psi\in B^\vee\) separately, does not commute with direct limits in general. A presheaf \(X\) on \(A\times B\) defines two functors on \(\widehat A^{\op}\times B^\vee\). For the first one we form the presheaf \(X(\Phi)=\Hom(\Phi,X)\) on \(B\) and put \(F_1(\Phi,\Psi)=X(\Phi)*_B\Psi\). For the second one we form the presheaf \(X*_B\Psi\) on \(A\) and put \(F_2(\Phi,\Psi)=\Hom(\Phi,X*_B\Psi)\). The functor \(F_1\) commutes with direct limits in \(\Psi\), and \(F_2\) with inverse limits in~\(\Phi\). There is a natural map \(F_1\to F_2\). It is bijective if \(\Phi\) or \(\Psi\) is representable, but not in general. The same remark applies to the formula at the foot of scan~6 if both kinds of variables occur in it.

As a precaution he restricts himself to finite families of variables. This is necessary. Let \(A_i\), for \(i\in\mathbb N\), be the category with one arrow. Then \(A_i^\vee=\Set\), and the product of the \(A_i\) has only one arrow too. Consider the two functors
\[
  (S_i)\mapsto\prod_iS_i,\qquad (S_i)\mapsto\Bigl(\prod_iS_i\Bigr)\times\Bigl(\prod_iS_i\Bigr)\big/{\sim},
\]
where two families are equivalent if they differ for finitely many \(i\) only. Both commute with direct limits in each variable, because the second factor on the right does not change if one replaces a single set \(S_i\ne\varnothing\) by another one. Both have the value \(e\) if all \(S_i\) are equal to~\(e\). But they are not isomorphic. If \(S_i=\{0,1\}\) for all \(i\), then the automorphisms of the family \((S_i)\) permute the elements of the first set transitively, but not those of the second one.

\subsection*{The two pairings}

For \(\Phi\in\widehat A\) and \(\Psi\in A^\vee\) let \(H_A(\Phi,\Psi)\) be the set of the families of maps \(\Phi(a)\times\Psi(b)\to\Hom(a,b)\) that are natural in \(a\) and~\(b\). With
\[
  \varphi_A(\Phi)(b)=\Hom(\Phi,h_b),\qquad \psi_A(\Psi)(a)=\Hom(\Psi,h^a)
\]
we have (scan~8)
\[
  H_A(\Phi,\Psi)=\Hom(\Phi,\psi_A(\Psi))=\Hom(\Psi,\varphi_A(\Phi)).
\]
So the functors \(\varphi_A\colon\widehat A^{\op}\to A^\vee\) and \(\psi_A\colon(A^\vee)^{\op}\to\widehat A\) form an adjoint pair, with the adjunction morphisms
\[
  \alpha_\Phi\colon\Phi\to\psi_A\varphi_A(\Phi),\qquad \beta_\Psi\colon\Psi\to\varphi_A\psi_A(\Psi).
\]
They exchange \(h_a\) and \(h^a\), and \(\alpha\) and \(\beta\) are isomorphisms for these objects. This is the conjugation of Isbell \cite[p.~544]{Isbell1960}. See \cite[Section~2]{AveryLeinster2021} and \cite[Section~11, pp.~80--81]{Hua2026OpenProblems}. As Grothendieck remarks, \(\varphi_A\) and \(\psi_A\) are the only functors that transform direct limits into inverse limits and that exchange \(h_a\) and~\(h^a\). In the same way \(H_A\) is the only extension of the functor \(\Hom_A\) that transforms direct limits in both variables into inverse limits.

The contraction \(\Phi*_A\Psi\) is the quotient of the sum of the sets \(\Phi(a)\times\Psi(a)\) by the relations \((u^*x,y)\sim(x,u_*y)\) for the arrows \(u\) of~\(A\). It commutes with direct limits in both variables, and
\[
  h_a*_A\Psi=\Psi(a),\qquad \Phi*_Ah^a=\Phi(a).
\]
For a functor \(f\colon A\to B\) we denote by \(f^*\) the restriction of functors from \(B\) to \(A\), and by \(f_!\) its left adjoint, both for \(\widehat A\) and \(\widehat B\) and for \(A^\vee\) and~\(B^\vee\). Then (scan~10)
\[
  \Phi*_Af^*(\Psi)=f_!(\Phi)*_B\Psi,\qquad f^*(\Phi)*_A\Psi=\Phi*_Bf_!(\Psi).
\]
Since all functors commute with direct limits, it is enough to see this for representable \(\Phi\) and~\(\Psi\). For \(\Phi=h_a\) and \(\Psi=h^b\) both sides of the first formula are \(\Hom_B(b,f(a))\), and for \(\Phi=h_b\) and \(\Psi=h^a\) both sides of the second one are \(\Hom_B(f(a),b)\). On scan~3 he had written the second formula with \(H_A\) and \(H_B\) in the place of the contractions, with question marks. For \(\Phi=h_b\) and \(\Psi=h^a\) it would say that \(\Hom(f^*(h_b),h_a)\) is equal to \(\Hom_B(b,f(a))\). This is false. Let \(f\) be the functor from the point to \([1]\) with the value~\(0\), and let \(b=1\). Then the first set has one element, and the second one is empty.

\subsection*{Three questions}

At the end of scan~8 he asks three questions. Are \(\alpha_\Phi\) and \(\beta_\Psi\) isomorphisms only if \(\Phi\) and \(\Psi\) are representable? Are they always weak equivalences? (He doubts this.) Do \(\varphi_A\) and \(\psi_A\) transform weak equivalences into weak equivalences? Here the weak equivalences of \(A^\vee\) are those of the category of presheaves on~\(A^{\op}\).

\begin{proposition}\label{prop:vi5-isbell-questions}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The morphism \(\alpha_\Phi\) is an isomorphism for every direct factor \(\Phi\) of a representable presheaf, but in general also for other presheaves. If \(A\) is an ordered set, then the presheaves with this property are the subsets \(X\) of \(A\) that contain all lower bounds of the set of the upper bounds of~\(X\). For the ordered set \(\mathbb Q\) they correspond to the real numbers together with \(-\infty\) and~\(\infty\).
\item Let \(K\) be a simplicial set. The morphism \(\alpha_K\) for \(A=\Delta\) is a weak equivalence if and only if \(K\) is empty or contractible.
\item If \(A\) has a final object, then \(\varphi_A\) transforms all arrows into weak equivalences. If \(A=\Delta/X\), where \(X\) is the union of two edges of a triangle, then \(A\) is a test category, and \(\varphi_A\) transforms some weak equivalences into arrows that are not weak equivalences.
\item The functor \(\psi_\Delta\) transforms some weak equivalences into arrows that are not weak equivalences.
\end{enumerate}
\end{proposition}
\sourcecredit{The questions are on \citet[scan~8]{GrothCote115}. The reflexive completion consists of the \(\Phi\) for which \(\alpha_\Phi\) is invertible. Compare Isbell \cite[1.5, 1.8--9]{Isbell1960} and Avery and Leinster \cite[Sections~4--5]{AveryLeinster2021}. Here \(A\) is small, so the size conditions on \(\Phi\) and its conjugate in Isbell's definition hold automatically. For orders see \cite[Example~6.10]{AveryLeinster2021}. For a group of order greater than two the reflexive actions are, up to isomorphism, the empty, regular and one-point actions. For the group of order two the free action on two generators also occurs \cite[Example~6.5]{AveryLeinster2021}.}

\begin{proof}
(a) A direct factor of an isomorphism is an isomorphism. This gives the first assertion. Let \(A\) be an ordered set. For every \(\Psi\) the sets \(\psi_A(\Psi)(a)=\Hom(\Psi,h^a)\) have at most one element, because \(h^a\) has this property. So if \(\alpha_\Phi\) is an isomorphism, then \(\Phi\) is a subpresheaf of the final presheaf, that is, a subset \(X\) of \(A\) that contains with an element all smaller ones. Then \(\varphi_A(X)\) is the set of the upper bounds of \(X\), and \(\psi_A\varphi_A(X)\) is the set of the lower bounds of this set. The statement about \(\mathbb Q\) follows.

(b) For \(\Psi\in\Delta^\vee\) let \(Q(\Psi)=\Hom(\Psi,h^{[0]})\). We have \(h^{[0]}([m])=[m]\). So an element of \(Q(\Psi)\) is a family of maps \(\Psi([m])\to[m]\) that is natural in \([m]\), and \(Q(\Psi)\) is an ordered set. An element of \(\psi_\Delta(\Psi)([n])=\Hom(\Psi,h^{[n]})\) is a sequence \(q_0\le\cdots\le q_n\) of elements of~\(Q(\Psi)\). So \(\psi_\Delta(\Psi)\) is the nerve of~\(Q(\Psi)\).

Let \(K\) be a non-empty simplicial set and \(\Psi=\varphi_\Delta(K)\), so that \(\Psi([m])=\Hom(K,\Delta^m)\). For \(g\colon K\to\Delta^m\) let \(\max(g)\in[m]\) be the largest value of \(g\) at the vertices of~\(K\). This is natural in \([m]\), because the arrows of \(\Delta\) respect the order. So \(\max\) is an element of~\(Q(\Psi)\). It is the largest element. In fact \(g\) factors through the inclusion of \([\max(g)]\) in \([m]\), and since the elements \(q\) of \(Q(\Psi)\) are natural, \(q(g)\le\max(g)\). An ordered set with a largest element has a contractible nerve. So the target of \(\alpha_K\) is contractible. If \(K\) is empty, then \(\varphi_\Delta(K)\) is the final object \(e\) of \(\Delta^\vee\). The set \(Q(e)\) is empty, because the two arrows \([0]\to[1]\) have different values. So \(\alpha_\varnothing\) is an isomorphism.

(c) Let \(z\) be a final object of~\(A\). For every presheaf \(\Phi\) the set \(\varphi_A(\Phi)(z)=\Hom(\Phi,h_z)\) has one element. This element is an initial object of the category \(A^{\op}/\varphi_A(\Phi)\). So all objects \(\varphi_A(\Phi)\) are aspheric.

Now let \(A=\Delta/X\) as in the statement. By Theorem~\ref{thm:vi4-local-test} it is a test category, since \(X\) is contractible. For an object \(\sigma\) of \(A\) the arrow \(h_\sigma\to e\) of \(\widehat A\) is a weak equivalence. The set \(\varphi_A(e)(\tau)\), for a simplex \(\tau\colon\Delta^m\to X\), is the set of the sections of~\(\tau\). It is empty, because the image of \(\tau\) is contained in one of the two edges. So \(\varphi_A\) transforms \(h_\sigma\to e\) into the arrow \(\varnothing\to h^\sigma\), which is not a weak equivalence.

(d) The arrow \(h^{[0]}\to e\) of \(\Delta^\vee\) is a weak equivalence between aspheric objects. By the proof of~(b), \(\psi_\Delta\) transforms it into \(\varnothing\to\Delta^0\).
\end{proof}

Part~(c) for the category \(A^{\op}\) says that \(\psi_A\) transforms all arrows into weak equivalences if \(A\) has an initial object. By (c) all objects \(\varphi_\Delta\psi_\Delta(\Psi)\) are aspheric. So for \(A=\Delta\) the morphism \(\beta_\Psi\) is a weak equivalence if and only if \(\Psi\) is aspheric.

Even for finite \(A\) the reflexive completion need not be essentially small. The example is Isbell's \cite[Example~1]{Isbell1968}, as described by Avery and Leinster \cite[Example~8.7, p.~332]{AveryLeinster2021}. Here is the calculation. Write \(P(X,Y)\) for partial bijections, that is, bijections from subsets of \(X\) to subsets of \(Y\), with the usual partial composition. Take a two-element set \(B\) and the one-object category with monoid \(P(B,B)\). It has one empty, four singleton and two total maps.

Every equivariant map \(P(B,X)\to P(B,Y)\) for the right action is postcomposition with a unique element of \(P(X,Y)\). Indeed the empty map must go to the empty map. Precomposition with the two partial identities on singletons shows that the image is determined one entry at a time. Interchanging the two positions shows that the same rule is used in each. Thus the rule is a partially defined function \(X\to Y\). It cannot identify two distinct points of its domain, since they can occur together in the image of a single map out of \(B\).

Taking \(Y=B\) identifies the conjugate of \(P(B,X)\) with \(P(X,B)\). Inverting partial bijections gives the dual calculation, so that double conjugacy returns \(P(B,X)\) by evaluation. These reflexive objects are isomorphic precisely when the sets \(X\) are equipotent, by the description of equivariant maps. This gives a distinct isomorphism class for every small cardinal.

\subsection*{Categories that contain both}

On scan~11 Grothendieck considers the category \(\widetilde A\) of the triples \(H=(H_*,H^*,\alpha)\) with \(H_*\in\widehat A\), \(H^*\in A^\vee\) and \(\alpha\in H_A(H_*,H^*)\). An arrow from \(H\) to \(H'\) consists of two morphisms \(\varphi_*\colon H_*\to H'_*\) and \(\varphi^*\colon H'^*\to H^*\) such that
\[
  \alpha\bigl(u,\varphi^*(v)\bigr)=\alpha'\bigl(\varphi_*(u),v\bigr)\qquad\text{for all }u\in H_*(a),\ v\in H'^*(b).
\]
This is the category of couples of Isbell \cite{Isbell1966}, which is now called the Isbell envelope. If one replaces \(A\) by \(A^{\op}\), one obtains the opposite category (scan~12). If \(A\) is a full subcategory of a category \(B\), then every object \(x\) of \(B\) defines an object \(x^\natural\) of~\(\widetilde A\). Its components are the functors \(a\mapsto\Hom(a,x)\) and \(b\mapsto\Hom(x,b)\) on \(A\), and the pairing is the composition of arrows. We write \(i(\Phi)=(\Phi,\varphi_A(\Phi))\) and \(j(\Psi)=(\psi_A(\Psi),\Psi)\), with the obvious pairings. For \(B=\widehat A\) one has \(\Phi^\natural=i(\Phi)\).

\begin{proposition}\label{prop:vi5-triples-isbell-envelope}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functors \(i\colon\widehat A\to\widetilde A\) and \(j\colon(A^\vee)^{\op}\to\widetilde A\) are fully faithful. The functor \(i\) has the right adjoint \(H\mapsto H_*\), and \(j\) has the left adjoint \(H\mapsto H^*\). The set of the arrows from \(i(\Phi)\) to \(j(\Psi)\) is \(H_A(\Phi,\Psi)\).
\item The object \(i(\Phi)\) is isomorphic to an object \(j(\Psi)\) if and only if \(\alpha_\Phi\) is an isomorphism.
\item Let \(A\) be a full subcategory of \(B\) that generates \(B\) by strict epimorphisms, or that cogenerates \(B\) by strict monomorphisms. Then the functor \(x\mapsto x^\natural\) from \(B\) to \(\widetilde A\) is fully faithful.
\item Every functor \(f\colon A\to B\) has an extension \(\widetilde f\colon\widetilde A\to\widetilde B\), \((H_*,H^*)\mapsto(f_!(H_*),f_!(H^*))\), and \(\widetilde{gf}\) is canonically isomorphic to \(\widetilde g\,\widetilde f\).
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~11 and~12]{GrothCote115}. For \textup{(b)} see \cite[Proposition~12.3]{AveryLeinster2021}. Garner shows that \(\widetilde A\) is the free category with a cylinder factorization system on~\(A\) \cite[Theorem~3.3]{Garner2015}. This explains~\textup{(d)}.}

\begin{proof}
(a) An arrow from \(i(\Phi)\) to \(H\) consists of \(\varphi_*\colon\Phi\to H_*\) and \(\varphi^*\colon H^*\to\varphi_A(\Phi)\). The condition says that the morphism \(\varphi^*(v)\colon\Phi\to h_b\), for \(v\in H^*(b)\), is \(u\mapsto\alpha(\varphi_*(u),v)\). So it determines \(\varphi^*\), and \(\varphi_*\) can be given arbitrarily. This proves \(\Hom(i(\Phi),H)=\Hom(\Phi,H_*)\). For \(H=i(\Phi')\) we see that \(i\) is fully faithful, and for \(H=j(\Psi)\) we obtain \(\Hom(\Phi,\psi_A(\Psi))=H_A(\Phi,\Psi)\). The statements about \(j\) are the same for~\(A^{\op}\).

(b) By (a), \(H\) is isomorphic to an object \(j(\Psi)\) if and only if the adjunction morphism \(H\to j(H^*)\) is an isomorphism. For \(H=i(\Phi)\) its two components are \(\alpha_\Phi\) and the identity of~\(\varphi_A(\Phi)\).

(c) By duality it is enough to consider the first condition. Then \(B\to\widehat A\) is fully faithful \cite[I, 7.2]{SGA4}. Let \((\varphi_*,\varphi^*)\) be an arrow from \(x^\natural\) to~\(y^\natural\). There is a unique arrow \(g\colon x\to y\) with \(\varphi_*(u)=gu\) for all \(u\colon a\to x\). The condition gives \(\varphi^*(v)u=vgu\) for \(v\colon y\to b\) and all~\(u\). The arrows \(u\) form an epimorphic family, so \(\varphi^*(v)=vg\).

(d) An element of \(f_!(H_*)(b)\) is represented by an element \(x\) of a set \(H_*(a)\) and an arrow \(b\to f(a)\), and an element of \(f_!(H^*)(b')\) by an element \(y\) of a set \(H^*(a')\) and an arrow \(f(a')\to b'\). The pairing of the two is the composite \(b\to f(a)\to f(a')\to b'\) with the image of \(\alpha(x,y)\) in the middle.
\end{proof}

Grothendieck notes the criterion (c) in the margin of scan~12. On this page he draws the arrow \(\widetilde f\) in both directions. The functor in~(d) does not agree with \(f_!\) on \(\widehat A\) in general. For instance let \(A\) be the empty category and \(B\) the point. Then \(\widetilde f\) transforms the only object of \(\widetilde A\) into the pair of two empty sets, while the object \(i(\varnothing)\) of \(\widetilde B\) is the pair of the empty set and a point. In the other direction, the restriction of both components defines a functor \(\widetilde B\to\widetilde A\) if \(f\) is fully faithful. For other functors this is not possible, because the values of the pairing are then arrows \(f(a)\to f(b)\) of \(B\) that need not come from~\(A\).

An arrow from \(i(\Phi)\) to \(j(\Psi)\) is an element of \(H_A(\Phi,\Psi)\). What are the arrows in the other direction? The small diagrams on scan~12 show composites \(\Psi\to a\to\Phi\) with an object \(a\) of~\(A\). In \(\widetilde A\) there can be others. On scan~14 he takes another category, in which there are no others. Let \(\mathcal E(A)\) be the full subcategory of the category \(\uHom(A^\vee,\Set)\) that consists of the functors that commute with direct limits and of the representable functors. By \(\Phi\mapsto\Phi*_A-\) and \(\Psi\mapsto\Hom(\Psi,-)\) it contains \(\widehat A\) and \((A^\vee)^{\op}\) as full subcategories, and an object \(a\) of \(A\) belongs to both.

\begin{proposition}\label{prop:vi5-category-e}
Let \(\Phi\in\widehat A\) and \(\Psi\in A^\vee\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item In \(\mathcal E(A)\) we have \(\Hom(\Phi,\Psi)=H_A(\Phi,\Psi)\) and \(\Hom(\Psi,\Phi)=\Phi*_A\Psi\). So every arrow from \(\Psi\) to \(\Phi\) is a composite \(\Psi\to a\to\Phi\) with \(a\in A\). The objects of \(\mathcal E(A)\) that belong to \(\widehat A\) and to \((A^\vee)^{\op}\) form the Karoubi envelope of~\(A\).
\item The functor \(x\mapsto x^\natural\) from \(\mathcal E(A)\) to \(\widetilde A\) transforms \(\Phi\) into \(i(\Phi)\) and \(\Psi\) into~\(j(\Psi)\). It is bijective on all sets of arrows, except possibly on those from \(\Psi\) to~\(\Phi\).
\item If \(\alpha_\Phi\) is an isomorphism and \(\Phi\) is not a direct factor of a representable presheaf, then \(\Phi\) and \(\varphi_A(\Phi)\) are not isomorphic in \(\mathcal E(A)\), but their images in \(\widetilde A\) are isomorphic.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scan~14]{GrothCote115}.}

\begin{proof}
(a) The formula for \(\Hom(\Psi,\Phi)\) is Yoneda's lemma. The presheaf \(\Phi\) is a direct limit of presheaves \(h_a\), and \(h_a*_A-\) is the functor \(\Hom(h^a,-)\). So \(\Hom(\Phi,\Psi)\) is the inverse limit of the sets \(\Hom(\Psi,h^a)=\psi_A(\Psi)(a)\), and this is \(\Hom(\Phi,\psi_A(\Psi))\). Suppose that \(\Hom(\Psi,-)\) commutes with direct limits. Since \(\Psi\) is a direct limit of functors \(h^a\), the identity of \(\Psi\) factors through one of them. So \(\Psi\) is a direct factor of~\(h^a\). Conversely, for such a \(\Psi\) the functor commutes with direct limits.

(b) By (a) we have \(\Hom(a,\Phi)=\Phi(a)\), \(\Hom(\Phi,a)=\varphi_A(\Phi)(a)\), \(\Hom(a,\Psi)=\psi_A(\Psi)(a)\) and \(\Hom(\Psi,a)=\Psi(a)\). The second assertion follows from part~(a) of the preceding proposition. (c) is a consequence of (a) and of part~(b) of the preceding proposition.
\end{proof}

One can see the distinction on the very comparisons of
cote~161-2, scans~109--110 \cite{GrothCote161-2}.
In Section~\ref{sec:vi1-structures-on-given-objects} the point
defined by the conjugate tests the factorization of the identity.
Evaluation points test only the map to the double conjugate.
An irrational cut separates the two tests even when the small
category has finite limits. For the two intersections on scan~14
compare the reading by GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max, 26~November 2026) and \cite[entries 110--111]{Astra115Completion}.

For a discrete category \(A\) with at least two objects, for instance, (c) applies to the final presheaf \(\Phi=e\). At the end of scan~14 he remarks that one has to be careful when one joins two full subcategories of a category along a common part. If one replaces them by equivalent subcategories, then the common part can become smaller. This is right.

\subsection*{Cosheaves on a topos}

For a topos \(\mathcal T\) let \(\mathcal T'\) be the category of the functors \(\mathcal T\to\Set\) that commute with small direct limits. These functors are the \emph{cosheaves} on~\(\mathcal T\). If \(\mathcal T\) is the topos of the sheaves on a small site \(C\), then a cosheaf is the same thing as a functor \(G\colon C\to\Set\) such that for every covering sieve \(R\) of an object \(x\) the set \(G(x)\) is the direct limit of the sets \(G(y)\) over the arrows \(y\to x\) in~\(R\) (Proposition~\ref{prop:vi1-sheaf-colimits}(b)). For \(\mathcal T=\widehat A\) we have \(\mathcal T'=A^\vee\) and \((\mathcal T')'=\widehat A\). On scans~17 and~18 of cote~134-5 Grothendieck has found that a functor \(f\) is proper if and only if \(f^{\op}\) is smooth, and he looks for a duality of topoi behind this. He finds it unclear whether \(\mathcal T'\) is a topos again for every topos \(\mathcal T\), and still less clear whether \((\mathcal T')'\) gives \(\mathcal T\) back.

A subtopos \(\mathcal T\) of \(\widehat C\), for a small category \(C\), is called \emph{essential} if the inverse image functor \(\widehat C\to\mathcal T\) has a left adjoint.

\begin{proposition}\label{prop:vi5-topos-cosheaf-duality}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(\mathcal T\) is an essential subtopos of \(\widehat C\), then \(\mathcal T'\) is an essential subtopos of \(C^\vee\), and the functor \(\mathcal T\to(\mathcal T')'\), \(F\mapsto(G\mapsto G(F))\), is an equivalence.
\item Let \(X\) be a locally connected \(T_1\)-space that is not discrete, for instance the line~\(\mathbb R\). The cosheaves on the topos of the sheaves on \(X\) do not form a topos.
\item Let \(X\) be a Hausdorff space in which the open and closed subsets form a basis of the topology, for instance a profinite space, and let \(\mathcal T\) be the topos of the sheaves on~\(X\). Then \(\mathcal T'\) is equivalent to the category of the families \((S_x)_{x\in X}\) of sets. So \((\mathcal T')'\) is the topos of the sheaves on the set \(X\) with the discrete topology.
\item Let \(\mathcal T\) be the topos of the sheaves on a complete Boolean algebra \(B\) without atoms, for instance on the regular open subsets of~\(\mathbb R\). The only cosheaf on \(\mathcal T\) is the functor with the value~\(\varnothing\).
\end{enumerate}
\end{proposition}
\sourcecredit{Answers the two questions of \citet[scan~18]{GrothCote134-5}. The essential subtopoi of the categories \(\widehat C\) are the same as the totally distributive categories with a small set of generators \cite[Theorem~1.5.9]{LucyshynWright2012}. For complete metric spaces, \textup{(b)} is an example of Funk \cite[Example~6.7, pp.~90--91]{Funk1995}.}

So the answer to both questions is no in general, and it is yes for the topoi in~(a). There are more of them than the categories \(\widehat A\). For instance let \(\mathcal T\) be the topos of the sheaves on \(\mathbb R\) for the topology with the open sets \({]{-\infty},a[}\). A sheaf is a presheaf \(F\) on the ordered set \(\mathbb R\) with \(F(a)=\lim_{b<a}F(b)\) for all~\(a\). The inverse image functor transforms a presheaf \(F\) into \(a\mapsto\lim_{b<a}F(b)\), and it has the left adjoint that transforms \(F\) into \(a\mapsto\colim_{b>a}F(b)\). So \textup{(a)} applies. The cosheaves are the functors \(G\) on the ordered set \(\mathbb R\) with \(G(a)=\colim_{b<a}G(b)\). They form a category that is equivalent to the topos of the sheaves for the topology with the open sets \({]a,\infty[}\). The two equivalences transform \(G\) into \(a\mapsto\lim_{b>a}G(b)\), and a sheaf \(F\) into \(a\mapsto\colim_{b<a}F(b)\). So the duality exchanges the two topologies.

\begin{proof}
(a) Let \(s^*\colon\widehat C\to\mathcal T\) be the inverse image functor and \(s_!\) its left adjoint. Since the right adjoint of \(s^*\) is fully faithful, \(s_!\) is fully faithful too, so \(s^*s_!=\id\). Both functors commute with direct limits. They define functors
\[
  t\colon C^\vee\to\mathcal T',\quad T\mapsto T\circ s_!,\qquad\qquad t_!\colon\mathcal T'\to C^\vee,\quad G\mapsto G\circ s^*,
\]
and \(tt_!=\id\). Because \(s_!\) is left adjoint to \(s^*\), the functor \(t_!\) is left adjoint to \(t\), and it is fully faithful. The functor \(t\) commutes with direct limits, and it is defined on a category of presheaves. So it has a right adjoint, which is fully faithful because \(t_!\) is. Since \(t\) commutes with inverse limits, \(\mathcal T'\) is a subtopos of \(C^\vee\), with \(t\) as the inverse image functor, and it is essential.

The functors \(\mathcal T\to(\mathcal T')'\) are compatible with functors that commute with direct limits. The identity of \(\mathcal T\) is the composite of \(s_!\colon\mathcal T\to\widehat C\) and \(s^*\colon\widehat C\to\mathcal T\). So \(\mathcal T\to(\mathcal T')'\) is a direct factor of the functor \(\widehat C\to(C^\vee)'\), which is an equivalence. Hence it is an equivalence too.

(b) For a sheaf \(F\) let \(P(F)\) be the disjoint union of all stalks of \(F\), and \(\pi_0(F)\) the set of the connected components of the \'etale space of~\(F\). Both functors commute with direct limits, since \(X\) is locally connected. The morphism \(P\to\pi_0\) that sends a germ to its component is surjective for every \(F\), so it is an epimorphism of~\(\mathcal T'\). It is not an isomorphism. In fact, since \(X\) is not discrete, there is a connected open set \(V\) with more than one point, and for this set we have \(P(V)=V\) and \(\pi_0(V)=e\).

We show that any two morphisms \(f,g\colon G\to P\) in \(\mathcal T'\) are equal. Let \(V\) be open and \(t\in G(V)\), and suppose that the points \(p=f(t)\) and \(q=g(t)\) of \(V\) are different. The open sets \(V\smallsetminus\{p\}\) and \(V\smallsetminus\{q\}\) cover \(V\), so \(t\) is the image of an element of \(G(V\smallsetminus\{p\})\) or of \(G(V\smallsetminus\{q\})\). In the first case \(f(t)\ne p\), and in the second case \(g(t)\ne q\). This is a contradiction. So \(f\) and \(g\) agree on all open sets, and hence they are equal. It follows that every morphism with source \(P\) is a monomorphism. In a topos an arrow that is a monomorphism and an epimorphism is an isomorphism. So \(\mathcal T'\) is not a topos.

(c) Let \(G\) be a cosheaf. If \(V\) is open and closed, then \(G(X)\) is the disjoint union of \(G(V)\) and \(G(X\smallsetminus V)\). For \(t\in G(X)\) let \(\mathcal F_t\) be the set of the open and closed subsets \(V\) with \(t\in G(V)\). It contains exactly one of \(V\) and \(X\smallsetminus V\). If open and closed sets \(V_i\) cover \(X\), then one of them belongs to \(\mathcal F_t\), because \(G(X)\) is a quotient of the sum of the \(G(V_i)\). So the open and closed sets that do not belong to \(\mathcal F_t\) do not cover \(X\), and there is a point \(x\) all of whose open and closed neighborhoods belong to~\(\mathcal F_t\). Then \(V\in\mathcal F_t\) if and only if \(x\in V\), and \(x\) is unique. Let \(S_x\) be the set of the elements \(t\) with this point~\(x\). For every open and closed set \(V\), and therefore for every open set \(V\), the set \(G(V)\) is the sum of the \(S_x\) with \(x\in V\). Conversely every family \((S_x)\) defines a cosheaf by this formula.

(d) Let \(G\) be a cosheaf and \(t\in G(1)\). As in (c), let \(\mathcal F_t\) be the set of the \(b\in B\) with \(t\in G(b)\). Of an element and its complement exactly one belongs to \(\mathcal F_t\), and \(\mathcal F_t\) contains with \(b\) all larger elements. Let \(c\) be the supremum of the elements that do not belong to~\(\mathcal F_t\). By the cosheaf condition \(c\notin\mathcal F_t\). So the elements that do not belong to \(\mathcal F_t\) are those that are \(\le c\), and \(c\ne1\). Let \(d\ne0\) be the complement of~\(c\). If \(0\ne b<d\), then \(b\) and the complement of \(b\) are not \(\le c\), so both belong to \(\mathcal F_t\), a contradiction. So \(d\) is an atom. As there are no atoms, \(G(1)\) is empty, and all \(G(b)\) are empty.
\end{proof}

If the space \(X\) in (c) is not discrete, then \(\mathcal T'\) is a topos, but \((\mathcal T')'\) is not equivalent to~\(\mathcal T\). In (d) all information about \(\mathcal T\) is lost. On scan~9 of cote~115, which is crossed out, Grothendieck writes down the formulas of scan~6 for arbitrary topoi in the place of \(\widehat A\) and~\(\widehat B\). It is true that the sheaves on a product of two topoi \(\mathcal T_1\) and \(\mathcal T_2\) are the functors \(\mathcal T_1^{\op}\to\mathcal T_2\) that commute with inverse limits (Theorem~\ref{thm:vi1-topos-products}(a)). His other formulas, with cosheaves, are not true for all topoi, as (d) shows.

What replaces \(\mathcal T'\) for an arbitrary topos? The cosheaves on \(\mathcal T\) are the points of another topos, the symmetric topos of \(\mathcal T\) \cite{Bunge1995}, \cite{BungeCarboni1995}. The morphisms from a topos \(\mathcal T_1\) to it correspond to the functors \(\mathcal T\to\mathcal T_1\) that commute with direct limits; see \cite[p.~53, note~1]{Funk1995} and \cite[p.~2]{Funk2000}. For a topological space or a locale, the category of the cosheaves is equivalent to a category of locally connected locales over it, the complete spreads \cite[p.~54]{Funk1995}. Finally, let \(X\) be a locally compact Hausdorff space, and consider sheaves with values in a stable \(\infty\)-category with small limits and colimits, for instance in the derived \(\infty\)-category of abelian groups. For them there is a duality: the category of the sheaves is equivalent to that of the cosheaves \cite[Theorem~5.5.5.1]{LurieHA}, \cite[Proposition~33.17, p.~2180]{TomeVIB}.
\section{Linearization}
\label{sec:vi5-linearization-abelian}

A presheaf of modules on a small category \(A\) has a homology on every category \(A/a\). On the pages of cote~112 \cite{GrothCote112}, with the title ``Lin\'earisation'', Grothendieck asks whether one obtains in this way all complexes on \(A\) with locally constant homology. For the category of simplices this is a theorem of Dold and Kan. Grothendieck is not sure about the category of the simplices of a given simplicial set. We show that the answer is yes in this case, and for all local test categories. Cote~113 \cite{GrothCote113} is about modules over an additive category. It is a first version of the pages of cote~134-6 that are treated in Section~\ref{sec:vi4-ab-pairings}, and we discuss only what is not contained there.

\subsection*{Smooth presheaves of modules}

Let\hypertarget{via-pair-smooth}{} \(k\) be a commutative ring, \(A\) a small category, and \(B=A^{\op}\). Let \(\widehat A_k\) be the category of the presheaves of \(k\)-modules on~\(A\). For \(L\in\widehat A_k\) and \(a\in A\) let \(L^\flat(a)\) be the complex that computes the homology of \(A/a\) with coefficients in~\(L\). Its term in degree \(n\) is the sum of the modules \(L(a_n)\) over all sequences \(a_0\to\cdots\to a_n\to a\) of arrows of~\(A\). So \(L^\flat\) is a functor from \(A\) to complexes of \(k\)-modules, that is, a complex of presheaves on~\(B\). If \(L=k^{(F)}\) is the free presheaf of modules on a presheaf of sets \(F\), then \(L^\flat(a)\) is the complex of chains of the category \(A/(a\times F)\).

On scan~3 \(L\) is called \emph{smooth} (``lisse'') if \(L^\flat(a)\to L^\flat(b)\) is a quasi-isomorphism for every arrow \(a\to b\), and \emph{negligible} if \(L^\flat(a)\) is acyclic for every~\(a\). A morphism \(L\to L'\) is a \emph{\(\flat\)-isomorphism} if \(L^\flat\to L'^\flat\) is a quasi-isomorphism. Let \(\operatorname{Lisse}_k(A)\) be the category of the smooth presheaves, and \(W_q\) the class of the \(\flat\)-isomorphisms in it. Let \(D^{\mathrm{lc}}(\widehat B_k)\) be the full subcategory of \(D(\widehat B_k)\) of the complexes whose homology presheaves transform all arrows into isomorphisms, and \(D^{\mathrm{lc}}_{\ge0}(\widehat B_k)\) that of the complexes with homology in degrees \(\ge0\) only. He asks three questions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is \(W_q^{-1}\operatorname{Lisse}_k(A)\to D^{\mathrm{lc}}_{\ge0}(\widehat B_k)\) an equivalence of categories? He knows the case \(A=\Delta\) and asks about the simplex category \(A=\Delta_{/X}\) of a simplicial set \(X\) \cite[scan~3, question~1 and margin]{GrothCote112}.
\item Let \(L\) and \(M\) be smooth. Is \(\Ext^i(L,M)\to\Ext^i(L^\flat,M^\flat)\) bijective for \(i>0\)? Is this true also if \(L\) and \(M\) are not smooth, or if they are complexes?
\item Let \(L\) be smooth and \(N\ge0\). Is there a morphism \(L\to L'\) for which \(L'^\flat\) is the truncation of \(L^\flat\) to the degrees \(\le N\)?
\end{enumerate}

The assertion in the margin of scan~3 concerns presheaves of abelian groups \cite{GrothCote112}. It holds over any commutative \(k\). In fact suppose that for every \(a,c\) the augmentation of the chains of \(A/(a\times c)\) over \(k\) is a quasi-isomorphism. Total asphericity implies this. Write \(C_\bullet(A,L)\) for the complex of chains with coefficients in \(L\). The last arrow \(a_n\to a\) in the formula above gives a natural identification and a forgetful map
\[
 L^\flat(a)=C_\bullet(A,L\otimes_k k^{(a)})
 \longrightarrow C_\bullet(A,L).
\]
For \(L=k^{(c)}\) the map comes from \(A/(a\times c)\to A/c\). Both augmentations are quasi-isomorphisms, the second because \(A/c\) has a final object. This proves the assertion for sums of free representables. Resolve \(L\) by such sums, using the epimorphism supplied by all its sections and repeating on the kernel. Both complexes in the display are exact in \(L\) term by term. Taking resolution homology first therefore recovers the displayed map. Taking chain homology first gives an isomorphism in each resolution degree. The two first-quadrant double complexes have finite diagonals, so the comparison is a quasi-isomorphism. It is natural in \(a\) with constant target. Consequently every transition in \(L^\flat\) is a quasi-isomorphism.

This is the case of the tensor comparison in Proposition~\ref{prop:vi4-lin-tensor} where one factor is \(k^{(a)}\). Its values are free and its homology is \(k\) in degree zero. Connectedness of the products alone would not suffice. For \(A=\Delta_{\le1}\) and \(L=\Z^{([1])}\), \(L^\flat([0])\) has zero first homology whereas \(L^\flat([1])\) has first homology \(\Z^2\) by the square in Section~\ref{sec:vi5-total-asphericity}.

For \(A=\Delta\) the complex \(C_\bullet(A,L)\) represents the normalized complex of the simplicial module \(L\). Indeed both constructions are exact term by term, and on free representables both augment naturally to \(k\) by contractibility of the simplex and of its simplex category. Applying these augmentations to a resolution by sums of free representables compares the two complexes through the ordinary colimit of the resolution. Normalization identifies simplicial modules with nonnegative chain complexes by the theorem of Dold and Kan \cite[Theorem~1.9, pp.~57--60]{Dold1958}, \cite[Theorems~8.1--8.2, pp.~339--340 and~342--344]{Kan1958Functors}.

We begin with a statement on scan~4, his point~(B).

\begin{proposition}\label{prop:vi5-locally-constant-duality}
Let \(A\) be a small category. The functor \(L_\bullet\mapsto L_\bullet^\flat\) induces an equivalence from \(D^{\mathrm{lc}}(\widehat A_k)\) to \(D^{\mathrm{lc}}(\widehat B_k)\). The same construction for \(B\) in the place of \(A\) defines the inverse functor. Both functors preserve the degrees in which the homology is not zero.
\end{proposition}
\sourcecredit{\citet[scans~3--5]{GrothCote112}. On scan~3 he attributes the equivalence between the locally constant complexes on \(A\) and on the opposite category to Quillen. The proof uses that the locally constant functors on a category depend only on its homotopy type \cite[Corollary~1.17]{Cisinski2009Locally}. What these functors see of the homotopy type is the subject of Chapter~25 of \cite{TomeVIB}.}

\begin{proof}
Let \(T\) be the category of the arrows \(c\to a\) of~\(A\). An arrow in \(T\) from \(c\to a\) to \(c'\to a'\) is a pair of arrows \(a\to a'\) and \(c'\to c\) for which the composite \(c'\to c\to a\to a'\) is the given arrow. Let \(p\colon T\to A^{\op}\) and \(q\colon T\to A\) be the functors that send \(c\to a\) to \(c\) and to~\(a\). They are opfibrations. The fibers of \(p\) are the categories \(c\backslash A\), and those of \(q\) are the categories \((A/a)^{\op}\). All of them have initial objects. So \(p\) and \(q\) are weak equivalences.

We regard complexes as functors with values in the \(\infty\)-category \(D(k)\). The complex \(L^\flat(a)\) is the direct limit of \(L\) over the fiber of \(q\) at~\(a\). So \(L^\flat=q_!p^*(L)\), and the corresponding functor for \(B\) is \(p_!q^*\). Since \(p\) and \(q\) are weak equivalences, \(p^*\) and \(q^*\) are equivalences between the categories of the locally constant functors on \(A^{\op}\), on \(A\), and on~\(T\). The direct limit of a constant functor over a contractible category is its value. So \(q_!q^*(H)=H\) for every locally constant functor \(H\) on \(A\), and \(p_!p^*(G)=G\) for every locally constant functor \(G\) on~\(A^{\op}\). It follows that on locally constant functors \(q_!p^*=(q^*)^{-1}p^*\) and \(p_!q^*=(p^*)^{-1}q^*\). These functors are inverse to each other, and they do not change the values up to equivalence.
\end{proof}

On scan~5 he computes the composite of the two functors with resolutions of the constant functors by representable ones. His formula is right.

\begin{theorem}\label{thm:vi5-cote112-delta-x}
Let \(A\) be a local test category, for instance the category \(\Delta/X\) of the simplices of a simplicial set~\(X\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(W_q^{-1}\operatorname{Lisse}_k(A)\to D^{\mathrm{lc}}_{\ge0}(\widehat B_k)\) is an equivalence of categories. The same is true for the localizations as \(\infty\)-categories.
\item For every smooth \(L\) and every \(N\ge0\) there is a morphism \(L\to L'\) of smooth presheaves such that \(H_i(L^\flat)\to H_i(L'^\flat)\) is bijective for \(i\le N\), and \(H_i(L'^\flat)=0\) for \(i>N\).
\item For every smooth \(M\) and every \(i\ge0\) there is a smooth presheaf \(\Sigma^iM\) with \((\Sigma^iM)^\flat\simeq M^\flat[i]\). For every smooth \(L\) the group \(\Ext^i(L^\flat,M^\flat)\) is the set of the arrows from \(L\) to \(\Sigma^iM\) in \(W_q^{-1}\operatorname{Lisse}_k(A)\).
\end{enumerate}
\end{theorem}
\sourcecredit{Answers questions~(1) and~(3) of \citet[scan~3]{GrothCote112}. For \(A=\Delta\) this is the theorem of Dold and Kan. For strict test categories \textup{(a)} is contained in Theorem~\ref{thm:vi4-lin-test}.}

If \(A\) is aspheric, then \(D^{\mathrm{lc}}_{\ge0}(\widehat B_k)\) is the category \(D_{\ge0}(k)\) of the complexes of \(k\)-modules in degrees~\(\ge0\).

\begin{proof}
By Theorem~\ref{thm:vi4-local-test} there is a presheaf of sets \(K\) on \(A\) that is aspheric over \(e\) and has two sections \(e_0\) and \(e_1\) that are different at every object. Let \(J\) be the kernel of \(k^{(K)}\to k\), and let \(CX=J\otimes_kX\) for \(X\in\widehat A_k\), with the tensor product at every object. At an object \(a\) the element \(e_1-e_0\) belongs to a basis of \(J(a)\). So \(x\mapsto(e_1-e_0)\otimes x\) is a monomorphism \(X\to CX\). The functor \(C\) commutes with direct limits. The presheaf \(CX\) is negligible. In fact, for \(X=k^{(c)}\) with \(c\in A\) there is an exact sequence
\[
  0\to CX\to k^{(K\times c)}\to k^{(c)}\to0,
\]
and the second morphism is a \(\flat\)-isomorphism, because \(A/(a\times K\times c)\to A/(a\times c)\) is a weak equivalence for every~\(a\). In general \(X\) has a resolution by sums of such presheaves.

\emph{First step: from presheaves to complexes.} For a complex \(X_\bullet\) of presheaves in degrees \(\ge0\) let \(X_\bullet^\flat\) be the total complex of the \(X_n^\flat\). We define smooth complexes and \(\flat\)-isomorphisms of complexes as above. The construction that leads to Lemma~\ref{lem:vi4-lin-chain-realization} applies to the category \(\widehat A_k\) and the functor~\(C\), with the homology \(X_\bullet\mapsto X_\bullet^\flat\). It uses only that an exact sequence of presheaves gives an exact triangle, that a complex of negligible presheaves is negligible, and that \(C\) commutes with direct limits. It gives a functor \(R\) from complexes to presheaves, with \(R(X)=X\) for a presheaf~\(X\), and natural \(\flat\)-isomorphisms of complexes \(R(X_\bullet)\leftarrow\mathbb B(X_\bullet)\to X_\bullet\). So the inclusion of the smooth presheaves in the smooth complexes induces an equivalence between the localizations with respect to the \(\flat\)-isomorphisms.

\emph{Second step: from smooth to locally constant complexes.} Let \(\mathcal D\) be the \(\infty\)-category of the complexes of \(k\)-modules in degrees~\(\ge0\). We regard a complex of presheaves in degrees \(\ge0\) as a functor \(A^{\op}\to\mathcal D\). The \(\infty\)-category of these functors is the localization of the category of the complexes of presheaves in degrees \(\ge0\) with respect to the quasi-isomorphisms \cite[Theorem~1.3.4.4 and Proposition~1.3.4.25]{LurieHA}. In the same way the full subcategory of the smooth functors is the localization of the category of the smooth complexes. The proof is the same, because a complex that is quasi-isomorphic to a smooth complex is smooth, and so the cylinder and the projective resolutions of a smooth complex are smooth \cite[Proposition~1.3.4.5]{LurieHA}. With \(p\) and \(q\) as in the last proof, the functor \(q_!p^*\) has the right adjoint \(p_*q^*\). Let \(H\colon A\to\mathcal D\) be locally constant. We have seen that \(q^*H=p^*G\) for a locally constant functor \(G\) on \(A^{\op}\), and that \(q_!p^*G=H\). The value of \(p_*p^*G\) at an object \(x\) is the inverse limit of the \(G(c)\) over the category of the pairs of arrows \(x\leftarrow c\to a\). This category is contractible, because the functor to \((A/x)^{\op}\) that forgets \(c\to a\) is an opfibration with the fibers \(c\backslash A\). So \(p_*p^*G=G\). Hence \(p_*q^*H=G\), and \(q_!p^*p_*q^*H\to H\) is an equivalence.

Now let \(L\) be a smooth complex. For \(H=L^\flat=q_!p^*L\) it follows that \(L\to p_*q^*(L^\flat)\) is a \(\flat\)-isomorphism, and that its target is locally constant. So on the smooth complexes \(L\mapsto p_*q^*(L^\flat)\) is left adjoint to the inclusion of the locally constant complexes, and the morphisms that it makes invertible are the \(\flat\)-isomorphisms. Therefore the localization of the smooth complexes is the category of the locally constant functors from \(A^{\op}\) to~\(\mathcal D\). With Proposition~\ref{prop:vi5-locally-constant-duality} we obtain~(a).

\emph{Third step: fractions.} Let \(W_0\) be the class of the monomorphisms between smooth presheaves whose cokernels are negligible. It is contained in \(W_q\), and it is stable under composition and under amalgamated sums with arbitrary morphisms. A \(\flat\)-isomorphism \(f\colon L\to L'\) is the composite of the morphism \(L\to L'\oplus CL\), which belongs to \(W_0\), and of a projection that has a section in~\(W_0\). So the localizations with respect to \(W_0\) and to \(W_q\) are the same, and by Theorem~\ref{thm:vi5-fractions-cobase} every arrow of this category is a fraction \(j^{-1}f\) with \(j\in W_0\).

(b) By~(a) there are a smooth presheaf \(L_1\) and an arrow \(L\to L_1\) in \(W_q^{-1}\operatorname{Lisse}_k(A)\) that corresponds to the truncation of \(L^\flat\) in the degrees \(\le N\). We write it as \(j^{-1}f\) with \(f\colon L\to L'\) and \(j\colon L_1\to L'\) in~\(W_0\). Then \(f\) has the required property.

(c) Let \(\Sigma M=CM/M\). From the exact sequence \(0\to M\to CM\to\Sigma M\to0\) we obtain \((\Sigma M)^\flat\simeq M^\flat[1]\). The assertion follows from~(a).
\end{proof}

Of the category \(A\) the proof uses only the presheaf \(K\) with its two sections, and that the categories \(A/(K\times a)\) have the homology of a point with coefficients in~\(k\). So the theorem is true under this weaker condition, which is condition~(b) of Theorem~\ref{thm:vi4-lin-test}.

For \(A=\Delta/X\) one can write down a smooth presheaf for every complex with locally constant homology. Let \(M\) be a complex of presheaves of modules on \(\Delta/X\) in degrees \(\ge0\), and let \(\Gamma\) be the functor of Dold and Kan from complexes to simplicial modules. The presheaf \(L([n],x)=\Gamma(M([n],x))_n\) is the diagonal of a simplicial presheaf, and \(L^\flat\simeq M^\flat\) by the theorem of Eilenberg and Zilber for bisimplicial modules. So \(L\) is smooth if the homology presheaves of \(M\) transform all arrows into isomorphisms.

A weak test category that is not a local test category can behave differently.

\begin{example}\label{ex:vi5-smooth-injective}
Let \(A=\Delta_{\mathrm{inj}}\) and \(k\ne0\). The category \(A/[0]\) has only one arrow, so \(L^\flat([0])=L([0])\) has no homology in positive degrees. If \(L\) is smooth, then the same holds for all \(L^\flat([n])\). So the complex with \(k\) in degree \(1\) is not isomorphic to any \(L^\flat\), and the functor in~(1) is not an equivalence. For all weak test categories one has the equivalence of Theorem~\ref{thm:vi4-lin-test}. There one considers only the homology of \(A\) itself, and all presheaves.
\end{example}

For all presheaves of modules one has the following statement. For weak test categories it is Theorem~\ref{thm:vi4-lin-test}.

\begin{proposition}\label{prop:vi5-all-presheaves-local-systems}
Let \(A\) be a small category such that \(A/i_A^*(D_a)\to A\) is a weak equivalence for every object~\(a\), where \(D_a\) is the category \(A/a\) with a new initial object. All weak test categories and all local test categories have this property. Let \(W_{\mathrm{lc}}\) be the class of the arrows \(X\to Y\) of \(\widehat A_k\) for which \(\Ext^i(Y,V)\to\Ext^i(X,V)\) is bijective for all \(i\ge0\) and all presheaves \(V\) of \(k\)-modules that transform all arrows of \(A\) into isomorphisms. Then \(W_{\mathrm{lc}}^{-1}\widehat A_k\) is equivalent to \(D^{\mathrm{lc}}_{\ge0}(\widehat A_k)\). The same is true for the localizations as \(\infty\)-categories.
\end{proposition}
\sourcecredit{For the presheaves of sets on a local test category the corresponding statement is \cite[Corollaire~4.4.20]{Cisinski2006}. The pointed presheaves of sets on \(\Delta/X\) are the retractive spaces over~\(X\), or, after division by~\(X\), the comodules over \(X_+\) in pointed simplicial sets. For connected \(X\) Hess and Shipley gave this category the model structure for twisted homology \cite[Theorem~4.10]{HessShipley2016}. Its weak equivalences are the arrows whose linearization over \(\Z\) belongs to~\(W_{\mathrm{lc}}\). The presheaves of modules on \(\Delta/X\) are the comodules over \(k^{(X)}\) in simplicial modules. For simply connected coalgebras over a ring of global dimension zero P\'eroux proved that simplicial comodules and comodules in complexes have the same homotopy theory \cite[Theorem~5.1]{Peroux2024}. For comodules in complexes over a field the corresponding statement is Koszul duality: the coderived category of the comodules over the singular chains of a pointed connected space, with the vertices at the base point, is the derived category of the modules over the chains of its loop space \cite[Theorem~6.4]{Positselski2011}, \cite[Theorem~1]{Rivera2022}. Together these results give an equivalence of this kind for \(\Delta/X\) if \(k\) is a field and \(X\) has only one simplex in degree zero and only one in degree one. We have not found the proposition in the literature.}

\begin{proof}
If \(A\) is a weak test category, then \(A\) and \(A/i_A^*(D_a)\) are aspheric, because \(D_a\) has an initial object. If \(A\) is a local test category, then for the same reason \(A/(i_A^*(D_a)\times b)\) is aspheric for every object \(b\) of~\(A\), and \(A/i_A^*(D_a)\to A\) is a weak equivalence by Quillen's Theorem~A.

We regard \(D_{\ge0}(\widehat A_k)\) and \(D^{\mathrm{lc}}_{\ge0}(\widehat A_k)\) as \(\infty\)-categories. A complex \(M\) in the first belongs to the second if and only if \(\operatorname{RHom}(k^{(b)},M)\to\operatorname{RHom}(k^{(a)},M)\) is an isomorphism for every arrow \(a\to b\), because these complexes are \(M(b)\) and~\(M(a)\). So the inclusion has a left adjoint~\(\pi\). It is the localization with respect to the arrows \(X\to Y\) for which \(\operatorname{RHom}(Y,M)\to\operatorname{RHom}(X,M)\) is an isomorphism for all \(M\) in \(D^{\mathrm{lc}}_{\ge0}(\widehat A_k)\) \cite[Proposition~5.5.4.15]{LurieHTT}. For presheaves of modules \(X\) and \(Y\) these are the arrows in \(W_{\mathrm{lc}}\). In fact, for \(M\) one can take the presheaves~\(V\). Conversely, let \(C\) be the cone of an arrow in \(W_{\mathrm{lc}}\). Then \(\operatorname{RHom}(C,V)=0\) for all~\(V\). So \(\operatorname{RHom}(C,M)=0\) if only finitely many homology presheaves of \(M\) are different from zero, and then for all \(M\), because \(M\) is the homotopy limit of its truncations.

Let \(I\) be the functor of case~(a) in the proof of Theorem~\ref{thm:vi4-lin-test}, with its natural monomorphism \(X\to IX\). It is exact and commutes with direct limits, and for the presheaf of sets \(F=i_A^*(D_a)\) one has \(k^{(F)}=I(k^{(a)})\oplus k\). For \(M\) in \(D^{\mathrm{lc}}_{\ge0}(\widehat A_k)\) the complex \(\operatorname{RHom}(k^{(F)},M)\) consists of the cochains of \(A/F\) with coefficients in~\(M\). By the assumption on \(A\) the arrow \(\operatorname{RHom}(k,M)\to\operatorname{RHom}(k^{(F)},M)\) is an isomorphism. So \(\pi(I(k^{(a)}))=0\). Every \(X\in\widehat A_k\) has a resolution by sums of presheaves \(k^{(a)}\), and therefore \(\pi(IX)=0\).

The construction that leads to Lemma~\ref{lem:vi4-lin-chain-realization} applies to \(\widehat A_k\) and~\(I\). For a complex \(X_\bullet\) of presheaves in degrees \(\ge0\) it gives a presheaf \(R(X_\bullet)\) and natural arrows \(R(X_\bullet)\leftarrow\mathbb B(X_\bullet)\to X_\bullet\), with \(R(X)=X\) for a presheaf~\(X\). The first arrow is a quasi-isomorphism. The second one is an epimorphism, and the terms of its kernel are of the form~\(IX'\). So \(\pi\) makes both of them invertible. Therefore \(\widehat A_k\) and the category of the complexes of presheaves in degrees \(\ge0\) have equivalent localizations with respect to the arrows that \(\pi\) makes invertible. For the complexes this localization is \(D^{\mathrm{lc}}_{\ge0}(\widehat A_k)\).
\end{proof}

The second question compares \(\Ext^i(L^\flat,M^\flat)\) with the group \(\Ext^i(L,M)\) in the abelian category~\(\widehat A_k\), in which negligible presheaves are not zero.

\begin{proposition}\label{prop:vi5-ext-smooth}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(A=\Delta\), and suppose that all \(k\)-modules \(L([n])\) are projective. Then \(\Ext^i(L,M)\to\Ext^i(L^\flat,M^\flat)\) is bijective for all \(M\) and all \(i>0\).
\item For \(A=\Delta\) and \(k=\Z\) this is not true for all~\(L\).
\item For \(A=\Delta\times\Delta\) and for \(A=\Delta/\Delta^1\) it is false for every ring \(k\ne0\), even for smooth \(L\) and \(M\) with values that are free modules of finite type.
\end{enumerate}
\end{proposition}
\sourcecredit{Answers question~(2) of \citet[scan~3]{GrothCote112}.}

\begin{proof}
For \(A=\Delta\) we regard \(L\) and \(M\) as complexes in degrees~\(\ge0\). Then \(\Ext^i(L^\flat,M^\flat)=\Hom_{D(k)}(L,M[i])\).

(a) The modules \(L_n\) are projective. So an extension of \(L\) by \(M\) splits in every degree. It is given by a morphism of complexes \(L\to M[1]\), up to homotopy. This is the assertion for \(i=1\). For a module \(U\) let \(D_n(U)\) be the complex \(U\to U\) with the identity in the degrees \(n\) and \(n-1\), and let \(D_0(U)\) be \(U\) in degree~\(0\). We have \(\Hom(D_n(U),M)=\Hom(U,M_n)\). So the complex \(P=\bigoplus_nD_n(L_n)\) is projective. There is an epimorphism \(P\to L\), and its kernel \(K\) consists of projective modules. In \(D(k)\) the complex \(P\) is isomorphic to \(L_0\), and \(\Hom_{D(k)}(P,M[j])=0\) for \(j\ge1\). So for \(i\ge2\) we have \(\Ext^i(L,M)=\Ext^{i-1}(K,M)\) and \(\Hom_{D(k)}(L,M[i])=\Hom_{D(k)}(K,M[i-1])\), and the assertion follows by induction.

(b) The functor \(U\mapsto D_1(U)\) is exact, and it is left adjoint to the exact functor \(M\mapsto M_1\). So \(\Ext^1(D_1(\Z/2),M)=\Ext^1(\Z/2,M_1)\). This group is not zero if \(M\) is \(\Z\) in degree~\(1\). But \(D_1(\Z/2)\) is negligible.

(c) Let \(A=\Delta\times\Delta\). This category is totally aspheric, so all presheaves are smooth. We regard complexes of \(k\)-modules as simplicial modules. Let \(S\) be the simplicial module that corresponds to \(k\) in degree~\(1\), and \(E\) the one that corresponds to \(D_1(k)\). Let \(L([m],[n])=S_m\) and \(M([m],[n])=E_n\). The presheaf \(P([m],[n])=E_m\) is a direct summand of \(k^{([1],[0])}\), so it is projective, and there is an exact sequence \(0\to k\to P\to L\to0\). So \(\Ext^1(L,M)\) is the cokernel of \(\Hom(P,M)\to\Hom(k,M)\). The group \(\Hom(k,M)=M([0],[0])=E_0\) is isomorphic to~\(k\). The first group consists of the elements of \(M([1],[0])\) that a certain face map to \(M([0],[0])\) sends to zero. This face map is the identity of \(E_0\), so the first group is zero. Hence \(\Ext^1(L,M)=k\). But \(M\) is negligible.

Let \(A=\Delta/X\) with \(X=\Delta^1\). For a simplicial set \(Y\) over \(X\) let \(k^{(Y)}\) be the free presheaf of modules on the presheaf of the sections of~\(Y\). For a simplex \(\tau\colon\Delta^m\to X\) the complex \((k^{(Y)})^\flat(\tau)\) computes the homology of \(\Delta^m\times_XY\). Consider \(\Delta^2\) over \(X\) by the map with the values \(0,0,1\) at the vertices, and let \(\Lambda\subset\Delta^2\) be the union of the two edges that contain the vertex~\(0\). Consider \(\Delta^1\) over \(X\) by the constant map with the value~\(0\). Let
\[
  L=k^{(\Delta^2)}/k^{(\Lambda)},\qquad M=k^{(\Delta^1)}/k^{(\{0\})}.
\]
For every \(\tau\) the simplicial sets \(\Delta^m\times_X\Lambda\) and \(\Delta^m\times_X\Delta^2\) are contractible, and \(\Delta^m\times_X\{0\}\) and \(\Delta^m\times_X\Delta^1\) are both contractible or both empty. So \(L\) and \(M\) are negligible, and in particular smooth. The presheaf \(k^{(\Delta^2)}\) is projective. So \(\Ext^1(L,M)\) is the cokernel of \(\Hom_X(\Delta^2,M)\to\Hom_X(\Lambda,M)\). The first group is zero, because \(M\) is zero at the simplices of \(X\) that do not lie over the vertex~\(0\). An element of the second group is an element of \(M\) at the degenerate edge over the vertex \(0\) whose restriction to the initial vertex is zero. The class of the identity of \(\Delta^1\) is such an element, and it is not zero.
\end{proof}

For complexes \(L_\bullet\) and \(M_\bullet\) the condition \(i>0\) has no meaning, because one can shift \(L_\bullet\). If \(A=\Delta\) and \(L\) corresponds to \(D_1(k)\), then \(\Ext^1(L[1],L)=\Hom(L,L)\) is not zero, although \(L\) is negligible. So for smooth presheaves on local test categories part~(c) of the theorem gives what remains true in general.

At the foot of scan~5 there is a scheme of the structures that the linearization of a homotopy type should have: the homology \(LH_\bullet^{(k)}\) with its diagonal, a complex \(DR_k\) with divided powers, the additive category \(\mathrm{Add}_k(A)\), and the category \(D^b_{\mathrm{lc}}(\widehat A_k)\). They are compared in Section~\ref{sec:vi4-lin-beyond}.

\subsection*{Modules over an additive category}

Let \(P\) be a small \(k\)-additive category. Grothendieck writes \(P^{\&}\) for the category of the \(k\)-linear functors from \(P^{\op}\) to the category \(\Ab_k\) of \(k\)-modules, and he calls these categories the algebraic \(k\)-abelian topoi. For the category \(P\) of the free modules of finite type over a ring \(R\) this is the category of \(R\)-modules. An object \(U\) of a \(k\)-additive category with small direct limits is \emph{ultraprojective} if \(\Hom(U,-)\) commutes with small direct limits. The following is on scan~4. The ultraprojective objects of \(P^{\&}\) form the Karoubi envelope \(\operatorname{Kar}(P)\), and \(P^{\&}\) depends only on this envelope (Proposition~\ref{prop:vi4-ab-pseudo-topoi}(b); \cite[Section~7, pp.~67--69]{Hua2026OpenProblems}). If \(M\) is a \(k\)-additive category with small direct limits, then the \(k\)-linear functors from \(P^{\&}\) to \(M\) that commute with small direct limits are the same as the \(k\)-linear functors from \(P\) to~\(M\) \cite[Theorem~4.51]{Kelly1982}. He defines the morphisms between algebraic \(k\)-abelian topoi as the functors \(f_!\) that commute with direct limits and whose right adjoints \(f^*\) commute with direct limits as well. Because of \(\Hom(f_!(U),G)=\Hom(U,f^*(G))\) these are the functors that transform ultraprojective objects into ultraprojective objects. So they correspond to the \(k\)-linear functors between the Karoubi envelopes.

Which categories are of the form \(P^{\&}\)? On scan~4 he says that the following two conditions are necessary and sufficient: (a)~\(\mathcal P\) is an abelian topos, that is, a \(k\)-additive abelian category with small direct limits, exact filtered direct limits, and a small generating subcategory; (b)~there are enough projective objects.

\begin{correction}\label{corr:vi5-baire-sheaves-ulproj}
In \textup{(b)} one has to require that the ultraprojective objects generate \(\mathcal P\). With this condition the statement is true, and one can take for \(P\) the category of the ultraprojective objects. With \textup{(b)} alone it is not true. The category of the sheaves of \(k\)-modules on the space \(\mathbb Q\) of the rational numbers satisfies \textup{(a)} and~\textup{(b)}. If \(k\ne0\), then its only ultraprojective object is~\(0\).
\end{correction}
\sourcecredit{On scan~85 of cote~134-6 Grothendieck has the right condition \cite{GrothCote134-6}. The corrected statement is \cite[Theorem~5.26]{Kelly1982}. Gabriel and Oberst study the abelian topoi in which all objects are projective, and those among them that have no simple objects \cite[1.4, p.~391, and 3.1, p.~393]{GabrielOberst1966}. If a category of this kind has no simple objects, then every object different from \(0\) is a sum of infinitely many objects different from \(0\), so that the only ultraprojective object is \(0\) here too.}

\begin{proof}
Let \(U\) be an open subset of \(\mathbb Q\) with a covering by open subsets. Then \(U\) is the disjoint union of open subsets each of which is contained in a member of the covering. In fact, let \(x_1,x_2,\dots\) be the points of~\(U\). One goes through them one after the other. For a point that is not yet covered one chooses an open and closed neighborhood that is contained in \(U\) and in a member of the covering and that does not meet the finitely many sets already chosen.

Let \(F\to G\) be an epimorphism of sheaves of \(k\)-modules, and let \(s\in G(U)\). Locally \(s\) comes from sections of~\(F\). By what we have shown it comes from a section of \(F\) over~\(U\). So the functor \(F\mapsto F(U)\) is exact. It is represented by the sheaf \(k_U\), the constant sheaf \(k\) on \(U\) extended by zero. So the sheaves \(k_U\) are projective, and they generate the category.

Let \(P\ne0\) be a projective object. It is a direct summand of a sum of sheaves \(k_U\). The set of the points at which a section of such a sum is not zero is open. So there is a non-empty open set \(V\) such that the stalks of \(P\) at all points of \(V\) are different from~\(0\). Choose a decomposition of \(\mathbb Q\) into disjoint open sets \(V_1,V_2,\dots\) all of which meet~\(V\). Then \(P\) is the direct sum of its restrictions to the \(V_n\), extended by zero, and none of these summands is zero. So the identity of \(P\) does not factor through a finite partial sum, and \(\Hom(P,-)\) does not commute with infinite direct sums.
\end{proof}

On scans~6 to~12 he studies tensor products. For two \(k\)-additive categories \(P\) and \(M\) let \(P\otimes_kM\) be the category of the finite families \((a_i,x_i)\) of pairs of objects, with
\[
  \Hom\bigl((a_i,x_i),(b_j,y_j)\bigr)=\prod_{i,j}\Hom_P(a_i,b_j)\otimes_k\Hom_M(x_i,y_j).
\]
The \(k\)-linear functors on \(P\otimes_kM\) are the \(k\)-bilinear functors on \(P\times M\). In particular \((P\otimes_kQ)^{\&}\), for two small categories \(P\) and \(Q\), is the category of the bilinear functors from \(P^{\op}\times Q^{\op}\) to \(\Ab_k\), and \((P^{\op}\otimes_kQ^{\op})^{\&}\) is its dual. This is his first application.

Let \(P\) be small, let \(M\) be a \(k\)-additive category with small direct limits, and let \(P_M^{\&}\) be the category of the \(k\)-linear functors from \(P^{\op}\) to~\(M\). For \(L\in P^{\&}\) and \(x\in M\) let \(L\otimes_kx\) be the functor \(a\mapsto L(a)\otimes_kx\).

\begin{proposition}\label{prop:vi5-additive-tensor-derived}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The bilinear functor \((L,x)\mapsto L\otimes_kx\) from \(P^{\&}\times M\) to \(P_M^{\&}\) is universal among the \(k\)-bilinear functors with values in \(k\)-additive categories with small direct limits that commute with small direct limits in each variable.
\item The functor \(P\otimes_kM\to P_M^{\&}\) is fully faithful if all \(\Hom_P(a,b)\) are projective \(k\)-modules of finite type. The functor \(P^{\&}\otimes_kM\to P_M^{\&}\) is not fully faithful in general. If \(k\) is a field and \(P^{\&}=M=\Ab_k\), then it is not full.
\end{enumerate}
\end{proposition}
\sourcecredit{For \(M=Q^{\&}\), \textup{(a)} is the second application of \citet[scans~8 and~10]{GrothCote113}. The second part of \textup{(b)} corrects the third application, on scans~10 and~12.}

\begin{proof}
For an object \(a\) of \(P\) we write \(a\) also for the functor \(\Hom_P(-,a)\) in~\(P^{\&}\).

(a) Let \(N\) be a \(k\)-additive category with small direct limits, and let \(t\colon P^{\&}\times M\to N\) be a bilinear functor that commutes with small direct limits in each variable. It is determined by its restriction to \(P\times M\). For \(F\in P_M^{\&}\) let \(\overline t(F)\) be the coend of the functor \((a,b)\mapsto t(a,F(b))\) over~\(P\), that is, the quotient of the sum of the \(t(a,F(a))\) by the relations that come from the arrows of~\(P\). The functor \(\overline t\) commutes with small direct limits. The value \(\overline t(b\otimes_kx)\) is the coend of the \(\Hom_P(a,b)\otimes_kt(a,x)\), which is \(t(b,x)\). So \(\overline t(L\otimes_kx)=t(L,x)\) for all \(L\). Every \(F\) is the coend of the \(a\otimes_kF(a)\). So \(\overline t\) is the only functor with this property that commutes with small direct limits.

(b) We have \(\Hom(a\otimes_kx,b\otimes_ky)=\Hom_M(x,\Hom_P(a,b)\otimes_ky)\). If \(\Hom_P(a,b)\) is a direct summand of a module \(k^r\), then this is \(\Hom_P(a,b)\otimes_k\Hom_M(x,y)\). For the last assertion let \(V\) be a vector space of infinite dimension. The objects \(V\otimes_kk\) and \(k\otimes_kV\) of \(\Ab_k\) are both isomorphic to~\(V\). The homomorphism
\[
  \Hom(V,k)\otimes_k\Hom(k,V)\to\Hom(V,V)
\]
has the linear maps of finite rank as its image, so the identity is not in the image.
\end{proof}

In his proof on scan~10 Grothendieck identifies \(\Hom(L_1\otimes_ky,L\otimes_kx)\) with \(\Hom(L_1,L)\otimes_k\Hom(y,x)\). What replaces \(P^{\&}\otimes_kM\), if one wants to have direct limits, is \(P_M^{\&}\) itself. For abelian categories and bilinear functors that are only right exact in each variable, the universal object is Deligne's tensor product \cite[5.1]{Deligne1990}. Over a field it exists if all objects have finite length and all spaces \(\Hom(x,y)\) have finite dimension; in general it need not exist \cite[Corollary~2 and Theorem~3]{LopezFranco2013}.

The two formulas on scan~12,
\begin{gather*}
  (L\otimes_kx)*_kL'=(L*_kL')\otimes_kx,\\
  \Hom(L\otimes_kx,F)=\Hom_M\bigl(x,\Hom_k(L,F)\bigr)=\Hom\bigl(L,\Hom_M(x,F)\bigr),
\end{gather*}
are right. They are clear if \(L\) and \(L'\) are represented by objects of \(P\) and \(P^{\op}\), and one passes to direct limits. (For the second one \(M\) must have small inverse limits, so that \(\Hom_k(L,F)\) exists.) He asks whether \(P_M^{\&}\) has enough projective objects if \(M\) is abelian and has enough projective objects, and whether they annihilate the functors \(\operatorname{Tor}_i\) with respect to \(P\) for \(i>0\). The answer to the first question is yes. The answer to the second one is yes if the projective objects of \(M\) are flat over \(k\), but not in general (Proposition~\ref{prop:vi4-ab-projective-coefficients}). On scan~13 he adds this condition. Then his derived product \(F_\bullet\overset{L}{*}_kL'_\bullet\) can be computed by projective resolutions of either factor, as he says (Theorem~\ref{thm:vi4-ab-derived-pairings}(a)).
\section{The mapping cone of a morphism of topoi}
\label{sec:vi5-mapping-cone}

In topology every map \(f\colon X_0\to X_1\) can be replaced by the inclusion of a subspace, without a change of the homotopy types: one replaces \(X_1\) by the mapping cylinder of \(f\), which contains \(X_0\) and which can be deformed to~\(X_1\). In cote~116 \cite{GrothCote116}, with the title ``Mapping cone'', Grothendieck does the same thing for topoi. He replaces an arbitrary morphism of topoi by an open immersion (scan~4). The new topos is obtained by gluing, and this leads him to two questions about topoi that are glued from an open and a closed part. Which of them come from a morphism of topoi? And when do both parts have the same homotopy type as the whole? The answer to the second question contains Quillen's Theorem~A and a theorem of Dowker on relations.

\subsection*{The construction}

Let \(\mathcal X_0\) and \(\mathcal X_1\) be topoi, and let \(\varphi\colon\mathcal X_0\to\mathcal X_1\) be a left exact accessible functor. The triples \(F=(F_0,F_1,u)\) with \(F_0\in\mathcal X_0\), \(F_1\in\mathcal X_1\) and \(u\colon F_1\to\varphi(F_0)\) form a topos \(\mathcal X=\Gl(\varphi)\), which contains \(\mathcal X_0\) as an open subtopos and \(\mathcal X_1\) as the complementary closed subtopos. We denote the inclusions by \(j\colon\mathcal X_0\to\mathcal X\) and \(i\colon\mathcal X_1\to\mathcal X\). So \(j^*(F)=F_0\), \(i^*(F)=F_1\) and \(\varphi=i^*j_*\). Every topos with a given open subtopos is of this form \cite[IV, 9.5.4]{SGA4}; compare Theorem~\ref{thm:vi1-artin-gluing}.

For a morphism \(f\colon\mathcal X_0\to\mathcal X_1\) Grothendieck considers the topos \(C(f)=\Gl(f_*)\). Its objects are the triples \((F_0,F_1,u)\) with a morphism \(u\colon f^*(F_1)\to F_0\). A morphism from \(C(f)\) to a topos \(\mathcal T\) consists of two morphisms \(g_0\colon\mathcal X_0\to\mathcal T\) and \(g_1\colon\mathcal X_1\to\mathcal T\) and of a natural transformation \(f^*g_1^*\to g_0^*\) \cite[IV, 9.5.11]{SGA4}. So \(C(f)\) has the universal property of a cylinder. He also describes it as the amalgamated sum of \(\mathcal X_0\times\widehat{[1]}\) and \(\mathcal X_1\) along \(\mathcal X_0\), where \([1]\) is the ordered set \(\{0<1\}\), as one constructs the mapping cylinder of a map.

\begin{proposition}\label{prop:vi5-mapping-cone-gluing}
Let \(f\colon\mathcal X_0\to\mathcal X_1\) be a morphism of topoi and \(\mathcal X=C(f)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(F_1\mapsto(f^*(F_1),F_1,\id)\) is the inverse image functor of a morphism \(r\colon\mathcal X\to\mathcal X_1\) with \(r_*=i^*\), \(ri=\id\) and \(rj=f\).
\item For every abelian sheaf \(F=(F_0,F_1,u)\) on \(\mathcal X\) we have \(H^n(\mathcal X,F)=H^n(\mathcal X_1,F_1)\) for all~\(n\), and there is an exact sequence
\[
  \cdots\to H^n_{\mathcal X_1}(\mathcal X,F)\to H^n(\mathcal X_1,F_1)\to H^n(\mathcal X_0,F_0)\to H^{n+1}_{\mathcal X_1}(\mathcal X,F)\to\cdots.
\]
\item A sheaf \(F\) on \(\mathcal X\) is locally constant if and only if \(F_1\) is locally constant and \(u\colon f^*(F_1)\to F_0\) is an isomorphism.
\item The morphisms \(i\) and \(r\) are weak equivalences. The morphism \(f\) is a weak equivalence if and only if \(j\) is one.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scans~4--6]{GrothCote116}. For \textup{(a)} see SGA~4 \cite[IV, 9.5.9]{SGA4}. In the formula for~\textup{(c)} on scan~6 the two sheaves and the two topoi are interchanged by a slip of the pen.}

Here a morphism of topoi is called a weak equivalence if it induces isomorphisms on the cohomology with locally constant coefficients, where in degree \(0\) one takes all locally constant sheaves of sets and in degree \(1\) all locally constant sheaves of groups \cite[Section~4]{ArtinMazur1969}. The inclusion \(i\) has a stronger property, because in~(b) the coefficients are arbitrary. On scan~5 the groups \(H^n_{\mathcal X_1}(\mathcal X,F)\) are taken as the definition of the relative cohomology of~\(f\). For a map of spaces and for constant coefficients they are the reduced cohomology groups of the mapping cone. This explains his title, although \(\mathcal X\) itself corresponds to the mapping cylinder.

\begin{proof}
(a) An arrow from \((f^*(F_1),F_1,\id)\) to \((G_0,G_1,v)\) is determined by its component \(F_1\to G_1\), which is arbitrary. So the functor is left adjoint to \(i^*\). It is left exact because \(f^*\) is.

(b) The functor \(r_*=i^*\) is exact on abelian sheaves. So \(H^n(\mathcal X,F)=H^n(\mathcal X_1,r_*(F))\). The sequence is the exact sequence of the cohomology with supports in \(\mathcal X_1\) \cite[V, 6.5]{SGA4}.

(c) If \(F_1\) is locally constant, then so is \(r^*(F_1)\). Now let \(F\) be locally constant. Then \(F_1=i^*(F)\) is locally constant. The morphisms \(u\) are a natural transformation from \(g^*=f^*i^*\) to \(j^*\), and both functors are inverse image functors of morphisms from \(\mathcal X_0\) to~\(\mathcal X\). There are objects \(U_\alpha\) of \(\mathcal X\) such that \(\coprod U_\alpha\to e\) is an epimorphism and such that \(F\times U_\alpha\) is isomorphic over \(U_\alpha\) to a sum of copies of~\(U_\alpha\). It follows that \(u\) becomes an isomorphism after the base change \(g^*(U_\alpha)\to e\). Since \(\coprod g^*(U_\alpha)\to e\) is an epimorphism, \(u\) is an isomorphism.

(d) By (c) the functor \(i^*\) is an equivalence between the categories of the locally constant sheaves on \(\mathcal X\) and on~\(\mathcal X_1\). So it respects their global sections, and also the torsors under a locally constant sheaf of groups, because these torsors are locally constant sheaves. By (b) it respects the cohomology with abelian coefficients. So \(i\) is a weak equivalence, and so is \(r\), because \(ri=\id\). The last assertion follows from \(rj=f\).
\end{proof}

\subsection*{Which glued topoi are mapping cones?}

So a morphism of topoi is the same thing as a topos with an open subtopos for which the gluing functor \(\varphi\) has a left adjoint \(f^*\) that is left exact (scan~5). In this case the inclusion \(i\) of the closed part induces isomorphisms on the cohomology with arbitrary coefficients. Grothendieck asks for the converse. Does this property of \(i\) imply that \(\varphi\) comes from a morphism of topoi? For categories of presheaves one can see what each of the two properties means.

Let \(X\) be a small category with a functor to \([1]\), and let \(X_0\) and \(X_1\) be its fibers. All arrows of \(X\) that do not belong to one of the two fibers go from \(X_0\) to \(X_1\). The topos \(\widehat X\) is glued from the open subtopos \(\widehat X_0\) and the closed subtopos \(\widehat X_1\). The gluing functor transforms a presheaf \(F_0\) on \(X_0\) into \(x_1\mapsto\Hom(h_{x_1}|_{X_0},F_0)\), so it commutes with inverse limits.

\begin{proposition}\label{prop:vi5-gluing-converse}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(\mathcal X=\Gl(\varphi)\). The functor \(\varphi\) is the direct image functor of a morphism of topoi if and only if \(i^*\) has a left adjoint that is left exact.
\item Let \(\mathcal X=\Gl(\varphi)\). For every abelian sheaf \(F\) on \(\mathcal X\) there is an exact sequence
\[
  \cdots\to H^n(\mathcal X,F)\to H^n(\mathcal X_0,F_0)\oplus H^n(\mathcal X_1,F_1)\to H^n(\mathcal X_1,R\varphi(F_0))\to H^{n+1}(\mathcal X,F)\to\cdots.
\]
So the maps \(H^n(\mathcal X,F)\to H^n(\mathcal X_1,F_1)\) are bijective for all \(F\) and \(n\) if and only if the maps \(H^n(\mathcal X_0,F_0)\to H^n(\mathcal X_1,R\varphi(F_0))\) are bijective for all \(F_0\) and~\(n\).
\item Let \(X\) be a small category over \([1]\) as above. The maps \(H^n(X,F)\to H^n(X_1,F|_{X_1})\) are bijective for all abelian presheaves \(F\) on \(X\) and all \(n\) if and only if for every object \(x\) of \(X_0\) the category \(x\backslash X_1\) has the homology of a point. The gluing functor is the direct image functor of a morphism of topoi if and only if all these categories are cofiltered.
\end{enumerate}
\end{proposition}
\sourcecredit{Answers the question on scan~5 of cote~116 \cite{GrothCote116}. Part~\textup{(a)} is contained in an exercise of SGA~4 \cite[IV, 9.5.9]{SGA4}.}

\begin{proof}
(a) If \(\varphi=f_*\), one can take \(r^*\). Conversely, if \(r^*\) is a left exact functor that is left adjoint to \(i^*\), then \(j^*r^*\) is left exact, and it is left adjoint to \(i^*j_*=\varphi\).

(b) Since \(i^*\) is exact, \(R\varphi=i^*Rj_*\). In the derived category we have the triangle
\[
  F\longrightarrow Rj_*(F_0)\oplus i_*(F_1)\longrightarrow i_*R\varphi(F_0)\longrightarrow F[1].
\]
It is exact because the functors \(j^*\) and \(i^*\) transform it into exact triangles. It gives the exact sequence. Every abelian sheaf \(F_0\) on \(\mathcal X_0\) comes from an \(F\), for instance from \(j_*(F_0)\), and the second assertion follows.

(c) Let \(i_!\) be the left adjoint of the functor \(F\mapsto F|_{X_1}\) for abelian presheaves. Then \(H^n(X_1,F|_{X_1})=\Hom(Li_!(\Z),F[n])\). So the maps are bijective for all \(F\) and \(n\) if and only if \(Li_!(\Z)\to\Z\) is an isomorphism. The value of \(Li_!(\Z)\) at an object \(x\) of \(X\) is the homology of the category \(x\backslash X_1\). If \(x\) belongs to \(X_1\), then this category has an initial object. This proves the first assertion.

The left adjoint of the gluing functor transforms a presheaf \(F_1\) on \(X_1\) into the presheaf on \(X_0\) whose value at \(x\) is the direct limit of the sets \(F_1(x_1)\) over the opposite of the category \(x\backslash X_1\) of the arrows \(x\to x_1\). If all these categories are cofiltered, then the direct limits are filtered, and the functor is left exact. Conversely, suppose that it is left exact. We apply this to the final presheaf, to the products \(h_a\times h_b\) and to the kernels of pairs of arrows \(h_a\rightrightarrows h_b\), and we see that the categories \(x\backslash X_1\) satisfy the three conditions for a cofiltered category.
\end{proof}

A cofiltered category has the homology of a point, but this is true for many other categories. So the converse is false.

\begin{example}\label{ex:vi5-gluing-converse}
Let \(X\) be the category with the three objects \(x,y,z\) whose arrows, besides the identities, are two arrows \(x\rightrightarrows y\), one arrow \(y\to z\) and one arrow \(x\to z\). Let \(X_0=\{x\}\) and \(X_1=\{y,z\}\). The object \(z\) is final in \(X\) and in~\(X_1\). So for every abelian presheaf \(F\) on \(X\) the groups \(H^n(X,F)\) and \(H^n(X_1,F|_{X_1})\) are both \(F(z)\) for \(n=0\), and they are zero for \(n>0\). But \(x\backslash X_1\) is not cofiltered, since no object of this category has arrows to both of the arrows \(x\rightrightarrows y\). The left adjoint of the gluing functor transforms the subobject \(h_y\) of the final object \(h_z\) of \(\widehat X_1\) into a set with two elements.
\end{example}

For presheaves of sets we have \(\Gamma(X,F)=\Gamma(X_1,F|_{X_1})\) for all \(F\) if and only if all categories \(x\backslash X_1\) are \(0\)-connected. This follows from the formula \(\Gamma(X_1,F|_{X_1})=\Hom(i_!(e),F)\). On scan~3 he seems to call a functor with this property ``totally \(0\)-aspheric''.

\subsection*{When are both inclusions weak equivalences?}

On scans~7 and~8 Grothendieck asks for conditions on \((\mathcal X_0,\mathcal X_1,\varphi)\) under which both inclusions \(\mathcal X_0\to\mathcal X\leftarrow\mathcal X_1\) are weak equivalences. He singles out the case of two presheaf categories where \(\varphi\) preserves all inverse limits. Such a functor is given by a functor
\[
  h\colon X_0^{\op}\times X_1\to\Set.
\]
This is the situation that we have considered. The category \(X\) is made of the objects and arrows of \(X_0\) and \(X_1\) and of the elements of \(h(x_0,x_1)\) as arrows from \(x_0\) to \(x_1\) \cite[IV, 9.5.10]{SGA4}. The page ends with this description, and the question is left open. For arbitrary topoi the exact sequence in Proposition~\ref{prop:vi5-gluing-converse}(b) shows what is needed for the cohomology. The homotopy type of a glued topos is described in Section~\ref{sec:vi4-two-strata} for spaces and for schemes. Now we consider small categories.

Let \(E\) be the category whose objects are the arrows \(x_0\to x_1\) of \(X\) with \(x_0\in X_0\) and \(x_1\in X_1\), and whose arrows are the commutative squares. We write \(X_0/x_1\) for the category of the arrows from objects of \(X_0\) to~\(x_1\).

\begin{theorem}\label{prop:vi5-gluing-presheaf-weak-equiv}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The homotopy type of \(X\) is the homotopy direct limit of the diagram \(X_0\leftarrow E\to X_1\). So \(X_0\to X\) is a weak equivalence if \(E\to X_1\) is one, and \(X_1\to X\) is a weak equivalence if \(E\to X_0\) is one.
\item If the categories \(X_0/x_1\) are aspheric for all objects \(x_1\) of \(X_1\), then \(X_0\to X\) is a weak equivalence. If the categories \(x_0\backslash X_1\) are aspheric for all objects \(x_0\) of \(X_0\), then \(X_1\to X\) is a weak equivalence.
\item If both conditions in~\textup{(b)} are satisfied, then \(X_0\) and \(X_1\) have the same homotopy type.
\end{enumerate}
\end{theorem}
\sourcecredit{Answers the question on scans~7 and~8 of cote~116 \cite{GrothCote116}. For \textup{(a)} see \cite[Lemma~2.5]{BenBassat2026} and \cite[Theorem~13.9, p.~696]{TomeVIB}. For ordered sets \textup{(c)} is due to Quillen \cite[Corollary~1.8]{Quillen1978}; compare Fern\'andez and Minian \cite[Theorem~2.6]{FernandezMinian2020}.}

\begin{proof}
For (a) see the reference. (b) For an object \(x\) of \(X_0\) the category \(X_0/x\) has a final object. So the first condition says that the functor \(X_0\to X\) is aspheric, and then it is a weak equivalence. The second assertion is the first one for the opposite categories. (c) follows from~(b).
\end{proof}

The assertions (b) and (c) are true for the weak equivalences of an arbitrary basic localizer, with the same proof, by Corollary~\ref{cor:vi4-bl-properties}(a). A functor \(f\colon X_0\to X_1\) defines the functor \(h(x_0,x_1)=\Hom(f(x_0),x_1)\), and \(X\) is then the mapping cone of~\(f\). In this case \(x_0\backslash X_1\) has the initial object \(f(x_0)\), and \(X_0/x_1\) is the category of the arrows \(f(x_0)\to x_1\). So (b), together with Proposition~\ref{prop:vi5-mapping-cone-gluing}(d), is Quillen's Theorem~A for~\(f\).

\begin{example}[Dowker]\label{ex:vi5-dowker}
Let \(R\subset S\times T\) be a relation between two sets. Let \(K\) be the ordered set of the finite non-empty subsets \(\sigma\) of \(S\) for which there is an element \(t\) of \(T\) with \(\sigma\times\{t\}\subset R\), and let \(L\) be the ordered set of the finite non-empty subsets \(\tau\) of \(T\) for which there is an element \(s\) of \(S\) with \(\{s\}\times\tau\subset R\). We take \(X_0=K\) and \(X_1=L^{\op}\), and we let \(h(\sigma,\tau)\) have one element if \(\sigma\times\tau\subset R\) and be empty otherwise. For \(\sigma\in K\) the elements \(\tau\) of \(L\) with \(\sigma\times\tau\subset R\) are the finite non-empty subsets of a non-empty set. Any two of them are contained in a third one, so the category \(\sigma\backslash X_1\) is aspheric. In the same way \(X_0/\tau\) is aspheric for \(\tau\in L\). Therefore the simplicial complexes with the simplices \(\sigma\in K\) and \(\tau\in L\) have the same homotopy type. This is Dowker's theorem \cite{Dowker1952}. For relations between small categories see \cite{BrunFosseSalbu2023}.
\end{example}

The conditions in the theorem are sufficient, but not necessary. Let \(P\) be a finite ordered set with the homology of a point and with a non-trivial fundamental group, for instance the set of the simplices of a triangulation of Poincar\'e's homology sphere from which one simplex of dimension~\(3\) has been removed. Let \(X\) be the ordered set that is obtained from \(P\) by adding two elements \(a\) and \(b\) that are not comparable and are greater than all elements of~\(P\). Let \(X_0=P\cup\{a\}\) and \(X_1=\{b\}\). The homotopy type of \(X\) is the suspension of that of \(P\), so \(X\) is aspheric, and \(X_0\) and \(X_1\) are aspheric too. Hence both inclusions are weak equivalences. But \(E=P\), and \(E\to X_1\) is not a weak equivalence. For the cohomology, however, there is a converse. If \(X_0\to X\) is a weak equivalence, then by~(a) the maps \(H^n(X_1,F)\to H^n(E,F)\) are bijective for every locally constant sheaf of abelian groups \(F\) on~\(X\), and the same is true for \(X_1\to X\) and \(X_0\).
\Needspace{9\baselineskip}
\section{The questions and their answers}
\label{sec:vi5-ch15-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~107}}\\* \addlinespace[0.35em]
3--12 & The formulas for \(\uHom_A\), \(\uHom_B\), \(X^M\) and \(\boxtimes\). & True: Proposition~\ref{prop:vi5-relative-hom-external}. \\ \addlinespace[0.35em]
8, 10, 15 & When do \(Y^M\), \(X\otimes M\) and \(q^*M\) come from functors with values in~\(A\)? & Under conditions on the limits and sums in \(A\), and for \(q^*M\) only if \(M\) is final and \(A\) has a final object: Proposition~\ref{prop:vi5-simplicial-objects}. \\ \addlinespace[0.35em]
14 & A presheaf on \(A\times B\) is a functor on \(\widehat A\times\widehat B\) that transforms direct limits into inverse limits. & This is true for direct limits in each variable, not for direct limits of pairs: after Correction~\ref{corr:vi5-separate-vs-joint-limits}. \\ \addlinespace[0.35em]
14 & \((L,M)\mapsto L\boxtimes M\) is fully faithful and commutes with \(\uHom\). & True for \(0\)-connected presheaves, wrong in general: Correction~\ref{corr:vi5-separate-vs-joint-limits}(a), (b). \\ \addlinespace[0.35em]
15, 16 & \(p^*\) commutes with \(\uHom\), and \((p^*L)^M=p^*L\). & The first is true. The second is true for all \(L\) if and only if the \(b\times M\) are \(0\)-connected: Correction~\ref{corr:vi5-separate-vs-joint-limits}(c), (d). \\ \addlinespace[0.35em]
17 & The functors \(A\to N\) are the functors \(\widehat A\to N\) that commute with direct limits. & True \cite[Theorem~4.51]{Kelly1982}. \\ \addlinespace[0.35em]
19 & Do filtering direct limits exist in \(\Hot\), and do \(\Cat\to\Hot\) and \(\widehat A\to\Hot\) commute with them? & No: Proposition~\ref{prop:vi5-no-limits-in-hot}. The functors transform the direct limit of a sequence into a weak direct limit: Theorem~\ref{prop:vi5-covering-homotopy-surj}(a). For uncountable systems not even this is true: Example~\ref{ex:vi5-omega-one}. \\ \addlinespace[0.35em]
19 (ii) & Is \(\colim X_n'\to\colim X_n\) a weak equivalence? & Yes: Corollary~\ref{cor:vi4-bl-properties}(c). \\ \addlinespace[0.35em]
21--25 & Is \([X_\infty,Y]\to\lim[X_n,Y]\) surjective? & Yes: Theorem~\ref{prop:vi5-covering-homotopy-surj}(a). \\ \addlinespace[0.35em]
21, 23 & When can a diagonal be changed so that both triangles commute? & If and only if the two homotopies can be chosen compatible. This is not always possible: Proposition~\ref{prop:vi5-relative-square}. \\ \addlinespace[0.35em]
25 & Is \([X_\infty,Y]\to\lim[X_n,Y]\) injective? & Not in general: Example~\ref{prop:vi5-milnor-surj-obstruction}. The fibers are described in Theorem~\ref{prop:vi5-covering-homotopy-surj}(b), (c). \\ \addlinespace[0.35em]
25 & If every \(Z_n\) has a retraction to \(Y\), does the union have one? & Not in general: Proposition~\ref{prop:vi5-retractions}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~112}}\\* \addlinespace[0.35em]
3 & If \(A\) is totally aspheric, then every presheaf of modules is smooth. & Yes, even if each \(A/(a\times c)\) has just the \(k\)-homology of a point. See Section~\ref{sec:vi5-linearization-abelian}. \\ \addlinespace[0.35em]
3, (1) & Do the smooth presheaves, up to \(\flat\)-isomorphisms, give all complexes in degrees \(\ge0\) with locally constant homology? He knows it for \(\Delta\) and asks for \(\Delta/X\). & Yes for every local test category, in particular for \(\Delta/X\): Theorem~\ref{thm:vi5-cote112-delta-x}(a). Not for every weak test category: Example~\ref{ex:vi5-smooth-injective}. \\ \addlinespace[0.35em]
3, (2) & Is \(\Ext^i(L,M)\to\Ext^i(L^\flat,M^\flat)\) bijective for \(i>0\)? (If \(A\) is aspheric, then \(L^\flat\) and \(M^\flat\) can be replaced here by the complexes that compute the homology of \(A\) with coefficients in \(L\) and~\(M\), as he notes.) & For \(\Delta\) yes, if the modules \(L([n])\) are projective. In general no: Proposition~\ref{prop:vi5-ext-smooth}. What is true instead: Theorem~\ref{thm:vi5-cote112-delta-x}(c). \\ \addlinespace[0.35em]
3, (3) & Can the truncations of \(L^\flat\) be realized by morphisms \(L\to L'\)? & Yes for every local test category: Theorem~\ref{thm:vi5-cote112-delta-x}(b). \\ \addlinespace[0.35em]
4 & The categories \(D^-_{\mathrm{lc}}(\widehat A_k)\) and \(D^-_{\mathrm{lc}}(\widehat B_k)\) are equivalent by the functor \(L_\bullet\mapsto L_\bullet^\flat\) and the same functor for \(B\). & True: Proposition~\ref{prop:vi5-locally-constant-duality}. \\ \addlinespace[0.35em]
4 & Notes on smooth and proper functors in the sense of cohomology, and on a notion ``colisse'' beside ``lisse'', for which he writes the cohomology of the categories \(b\backslash B\) in the place of the homology of the categories~\(A/a\). & For the functors see Section~\ref{sec:vi4-ab-posets}. The notion ``colisse'' is only named. \\ \addlinespace[0.35em]
5 & A formula for the composite of the two functors. & Right: Section~\ref{sec:vi5-linearization-abelian}. \\ \addlinespace[0.35em]
5 & A scheme of linear structures: \(LH_\bullet^{(k)}\) with its diagonal, \(DR_k\) with divided powers, \(\mathrm{Add}_k(A)\), \(D^b_{\mathrm{lc}}(\widehat A_k)\). & Section~\ref{sec:vi4-lin-beyond}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~113}}\\* \addlinespace[0.35em]
3 & Diagrams of submersions between spaces of systems of morphisms, and a crossed out condition. & They belong to another subject. There is no statement. \\ \addlinespace[0.35em]
4 & \(\operatorname{Kar}(P)\) is the category of the ultraprojective objects of \(P^{\&}\), and \(P^{\&}\) depends only on it. & True: Proposition~\ref{prop:vi4-ab-pseudo-topoi}(b). \\ \addlinespace[0.35em]
4 & An abelian topos is of the form \(P^{\&}\) if and only if it has enough projective objects. & False. The ultraprojective objects have to generate it: Correction~\ref{corr:vi5-baire-sheaves-ulproj}. \\ \addlinespace[0.35em]
4 & Functors on \(P^{\&}\) that commute with direct limits are functors on \(P\). Morphisms of algebraic \(k\)-abelian topoi are functors between Karoubi envelopes. & True: Section~\ref{sec:vi5-linearization-abelian}. \\ \addlinespace[0.35em]
6 & The pairings \(F*_kL'\) and \(\Hom_k(L,F)\) and their duality. & Proposition~\ref{prop:vi4-ab-pseudo-topoi}(c). \\ \addlinespace[0.35em]
6, 8 & The tensor product \(P\otimes_kQ\). Application~1: \((P\otimes_kQ)^{\&}\) and \((P^{\op}\otimes_kQ^{\op})^{\&}\) are dual to each other. & True: Section~\ref{sec:vi5-linearization-abelian}. \\ \addlinespace[0.35em]
8, 10 & Application~2: \((P\otimes_kQ)^{\&}\) is the tensor product of \(P^{\&}\) and \(Q^{\&}\) among the categories with direct limits. & True, also with \(M\) in the place of \(Q^{\&}\): Proposition~\ref{prop:vi5-additive-tensor-derived}(a). \\ \addlinespace[0.35em]
10, 12 & Application~3: \(P^{\&}\otimes_kM\to P_M^{\&}\) is fully faithful. & False in general, and true for \(P\otimes_kM\) if the modules \(\Hom_P(a,b)\) are projective of finite type: Proposition~\ref{prop:vi5-additive-tensor-derived}(b). \\ \addlinespace[0.35em]
12 & Formulas for \((L\otimes_kx)*_kL'\) and \(\Hom(L\otimes_kx,F)\). & True: Section~\ref{sec:vi5-linearization-abelian}. \\ \addlinespace[0.35em]
12 & If \(L\in P^{\&}\) and \(x\in M\) are projective, then \(L\otimes_kx\) is projective. & True, because \(\Hom(L\otimes_kx,F)=\Hom\bigl(L,\Hom_M(x,F)\bigr)\) is an exact functor of~\(F\). \\ \addlinespace[0.35em]
12 & Has \(P_M^{\&}\) enough projective objects if \(M\) has? Do they annihilate the functors \(\operatorname{Tor}_i\)? & Yes. The second statement holds if the projective objects of \(M\) are flat over \(k\), and not in general: Proposition~\ref{prop:vi4-ab-projective-coefficients}. \\ \addlinespace[0.35em]
13 & The derived product of \(F_\bullet\) and \(L'_\bullet\) under the conditions (a) to (d). & True: Theorem~\ref{thm:vi4-ab-derived-pairings}(a). \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~114}}\\* \addlinespace[0.35em]
2 & A plan: 1~morphisms of asphericity structures; 2~contractors; 3~induced structures on \(M_{/a}\); 4~lack of duality; 5~canonical modelizers; 6~existence of test functors; 7~conditions of finiteness; 8~cohomology by boundary operators; 9~simplices without degeneracies. & 1:~Section~\ref{sec:vi4-as-morphisms}. 2:~Section~\ref{sec:vi4-co-contractors}. 3:~Proposition~\ref{prop:vi4-co-relative}. 4:~Section~\ref{sec:vi4-co-complexes}. 5:~Propositions~\ref{prop:vi4-co-sufficient} and~\ref{prop:vi4-co-contractor}. 6:~Section~\ref{sec:vi4-co-test-functors}. 7:~Sections~\ref{sec:vi4-fin-fp-models}--\ref{sec:vi4-fin-all-types}. 8:~Sections~\ref{sec:vi4-ab-cellular} and~\ref{sec:vi4-fin-boundary}. 9:~Section~\ref{sec:vi4-co-simplices}. \\ \addlinespace[0.35em]
3 & Simplices, cubes and hemispheres, with and without degeneracies. & See the table of examples in Section~\ref{sec:vi4-tc-examples}. Simplices and cubes with degeneracies form test categories, and simplices without degeneracies form a weak test category. The other three are not weak test categories. \\ \addlinespace[0.35em]
3 & Do the finite non-empty subsets of \(I\) form a weak test category? & Yes, if \(I\) is infinite: Proposition~\ref{prop:vi4-finite-subsets}. \\ \addlinespace[0.35em]
3 & Is there an asphericity structure, or a contractibility structure, on the category of ordered sets? & Both: Proposition~\ref{prop:vi4-fin-ord-contractibility}. \\ \addlinespace[0.35em]
3, 4 & Does total \(0\)-connectedness imply total asphericity? Does total \(W\)-asphericity depend on \(W\subset W_0\)? & No for \(\Delta_{\le1}\). Dependence on \(W\) is exactly dependence on its aspheric categories. See Correction~\ref{corr:vi5-total-asphericity-abandoned}. \\ \addlinespace[0.35em]
4 & The end of a proposition on functors \(i\colon A\to M\) with contractible values. & Compare cote~134-6, scans~33--34, Proposition~4(b),(c), assuming total \(W\)-asphericity and points, and Theorem~\ref{thm:vi4-co-functor}. \\ \addlinespace[0.35em]
5 & If \(f\) is aspheric, then \(f^*\) is faithful and conservative. & Exactly when every \(b\) is a retract of some \(f(a)\). Asphericity alone detects weak equivalences. See Correction~\ref{corr:vi5-aspheric-faithful-restriction}. \\ \addlinespace[0.35em]
5, 6 & Is \(i^*\colon M\to\widehat A\) faithful and conservative for an asphericity structure on \(M\)? & No. The discrete example passes both tests. Two parallel arrows give a counterexample. Generation is necessary but insufficient. See Section~\ref{sec:vi5-total-asphericity}. \\ \addlinespace[0.35em]
6 & (Crossed out.) If \(f\) is aspheric, does \(f_!\) transform aspheric presheaves into aspheric presheaves? & Yes for \(B=e\). In Counterexample~\ref{ce:vi5-direct-image-aspheric} the ordinary image gives \(S^2\). The derived image preserves the homotopy type for every \(f\). \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~115}}\\* \addlinespace[0.35em]
3 & Is \(H_A(f^*(\Psi),\Phi)\) equal to \(H_B(\Psi,f_!(\Phi))\)? Is \(\Hom(f^*(b),a)\) equal to \(\Hom_B(b,f(a))\)? & No. The formula is true for the contraction: Section~\ref{sec:vi5-isbell-duality}. \\ \addlinespace[0.35em]
4 & The formulas for \(\uHom_A\) and \(\uHom_B\). & True: Proposition~\ref{prop:vi5-relative-hom-external}. \\ \addlinespace[0.35em]
4 & \((L,M)\mapsto L\boxtimes M\) is fully faithful, and \((p_B^*L)^M=p_B^*L\). & True for \(0\)-connected presheaves, but not in general, as on scans~14 to~16 of cote~107: Correction~\ref{corr:vi5-separate-vs-joint-limits}. \\ \addlinespace[0.35em]
4, 6 & Descriptions of \((A\times B)^\wedge\) by functors of two variables that commute with limits, and the same for finite families. & True if the functors commute with direct limits in all variables or with inverse limits in all variables: Proposition~\ref{prop:vi5-several-variables}. There are no functors for the two mixed cases: Correction~\ref{corr:vi5-mixed-variables}. For infinite families the statement is false. \\ \addlinespace[0.35em]
8 & The functors \(\varphi_A\) and \(\psi_A\) are adjoint. They and \(H_A\) are determined by their values at the objects of~\(A\). & True: Section~\ref{sec:vi5-isbell-duality}. \\ \addlinespace[0.35em]
8 & Is \(\alpha_\Phi\) an isomorphism only if \(\Phi\) is representable? & No: Proposition~\ref{prop:vi5-isbell-questions}(a). \\ \addlinespace[0.35em]
8 & Is \(\alpha_\Phi\) always a weak equivalence? & No, as he supposes. For \(\Delta\) this is so only if \(\Phi\) is empty or contractible: Proposition~\ref{prop:vi5-isbell-questions}(b). \\ \addlinespace[0.35em]
8 & Do \(\varphi_A\) and \(\psi_A\) respect weak equivalences? & \(\varphi_A\) does if \(A\) has a final object, but not for all test categories. \(\psi_\Delta\) does not: Proposition~\ref{prop:vi5-isbell-questions}(c), (d). \\ \addlinespace[0.35em]
8, 10 & The contraction commutes with direct limits, and it is compatible with \(f^*\) and \(f_!\). & True: Section~\ref{sec:vi5-isbell-duality}. \\ \addlinespace[0.35em]
9 & (Crossed out.) The formulas of scan~6 for products of arbitrary topoi. & True for sheaves: Theorem~\ref{thm:vi1-topos-products}(a). False for cosheaves: Section~\ref{sec:vi5-isbell-duality}. \\ \addlinespace[0.35em]
11, 12 & The category \(\widetilde A\) of the triples. A full inclusion \(A\subset B\) defines \(B\to\widetilde A\), and this functor is fully faithful if \(A\) is strictly generating or cogenerating. & True: Proposition~\ref{prop:vi5-triples-isbell-envelope}. \\ \addlinespace[0.35em]
12 & A functor \(f\colon A\to B\) defines a functor between \(\widetilde A\) and \(\widetilde B\) (drawn in both directions). & It defines a functor \(\widetilde A\to\widetilde B\): Proposition~\ref{prop:vi5-triples-isbell-envelope}(d). \\ \addlinespace[0.35em]
14 & The category \(\mathcal E(A)\) that contains \(\widehat A\) and \((A^\vee)^{\op}\), with the Karoubi envelope of \(A\) as the common part. & True: Proposition~\ref{prop:vi5-category-e}. In \(\widetilde A\) the common part can be larger: Proposition~\ref{prop:vi5-triples-isbell-envelope}(b). \\ \addlinespace[0.35em]
14 & Joining two full subcategories along a common part. & His remarks are right. \\ \addlinespace[0.35em]
15 & Sheaves and cosheaves with values in \(M\) are functors on \(\widehat A\). They are exchanged if one replaces \(M\) by \(M^{\op}\), or \(A\) by~\(A^{\op}\). & True: Section~\ref{sec:vi5-isbell-duality}. For additive \(M\) see Proposition~\ref{prop:vi4-ab-pseudo-topoi}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~134-5, scans~17 and~18}}\\* \addlinespace[0.35em]
18 & Is the category \(\mathcal T'\) of the cosheaves on a topos \(\mathcal T\) a topos? & Not always: Proposition~\ref{prop:vi5-topos-cosheaf-duality}(b). Yes for the essential subtopoi of the categories \(\widehat C\): Proposition~\ref{prop:vi5-topos-cosheaf-duality}(a). \\ \addlinespace[0.35em]
18 & Is \(\mathcal T\) equivalent to \((\mathcal T')'\)? & Not always, even if \(\mathcal T'\) is a topos: Proposition~\ref{prop:vi5-topos-cosheaf-duality}(c), (d). Yes for the topoi in part~(a). \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~116}}\\* \addlinespace[0.35em]
3 & Sketches on a functor \(A_0\to A\) with the property that \(\Gamma(F)\to\Gamma(F|_{A_0})\) is bijective for all~\(F\). & This is so if and only if the categories \(a\backslash A_0\) are \(0\)-connected: Section~\ref{sec:vi5-mapping-cone}, after Example~\ref{ex:vi5-gluing-converse}. \\ \addlinespace[0.35em]
4 & For the mapping cone \(C(f)\) of a morphism \(f\colon\mathcal X_0\to\mathcal X_1\) one has \(H^*(C(f),F)=H^*(\mathcal X_1,F_1)\). & True: Proposition~\ref{prop:vi5-mapping-cone-gluing}(a), (b). \\ \addlinespace[0.35em]
5 & Does this property of the closed part characterize the glued topoi that come from a morphism of topoi? He asks for the converse here. & No, by Proposition~\ref{prop:vi5-gluing-converse} and Example~\ref{ex:vi5-gluing-converse}. \\ \addlinespace[0.35em]
5 & The relative cohomology of \(f\) and its exact sequence. & True: Proposition~\ref{prop:vi5-mapping-cone-gluing}(b). \\ \addlinespace[0.35em]
6 & The locally constant sheaves on \(C(f)\). The morphism \(f\) is a weak equivalence if and only if \(\mathcal X_0\to C(f)\) is one. & True, after the correction of a slip of the pen: Proposition~\ref{prop:vi5-mapping-cone-gluing}(c), (d). \\ \addlinespace[0.35em]
6, 7 & Topoi with an open subtopos are given by morphisms to \(\widehat{[1]}\), and by triples \((\mathcal X_0,\mathcal X_1,\varphi)\). & True \cite[IV, 9.5.4]{SGA4}. \\ \addlinespace[0.35em]
7, 8 & Under what conditions are both inclusions \(\mathcal X_0\to\mathcal X\leftarrow\mathcal X_1\) weak equivalences, especially for categories of presheaves? & Theorem~\ref{prop:vi5-gluing-presheaf-weak-equiv}. For the cohomology of arbitrary topoi see Proposition~\ref{prop:vi5-gluing-converse}(b). \\ \addlinespace[0.35em]
10 & If \(A\to B\) is fibered, then the inverse limit over \(A/b\) is the inverse limit over the fiber~\(A_b\). & True for presheaves if \(A\to B\) is an opfibration, because \(A_b\to A/b\) has then a left adjoint. For fibrations one has to take covariant functors and \(b\backslash A\) in the place of \(A/b\). \\ \addlinespace[0.7em]
\end{longtable}}

%% file: 16_derivator_beginnings.tex
\chapter{The beginnings of derivators}\label{ch:vi5-derivator-beginnings}

\section{The question}\label{sec:vi5-derivator-dossiers}

Two maps \(X\xleftarrow{f} Z\xrightarrow{g}Y\) in the homotopy category \(\Hot\) of spaces determine the isomorphism class of their homotopy pushout. What do we lose by retaining only the diagram in \(\Hot\)? We can lose the map of pushouts induced by a comparison of two diagrams. For the distinction in the case of freely generated diagrams see Groth \cite[p.~313 and Lemma~1.9]{Groth2013}.

Indeed, choose CW models and representatives of the two maps. There are no relations between the two arrows to impose. A model for the pushout up to homotopy is the double mapping cylinder
\[
  X\amalg_{f,\,Z\times\{0\}}(Z\times[0,1])
         \amalg_{Z\times\{1\},\,g}Y .
\]
For fixed models, changing representatives changes the attaching map on \(Z\times\{0,1\}\) by a homotopy. Attach the product of the cylinder with another interval along this homotopy to \(X\amalg Y\). The resulting space retracts by deformation to either of the two double mapping cylinders, by the homotopy extension property of the cylinder ends \cite[Proposition~0.18]{Hatcher2002}. This also gives invariance under changes of CW model. Transport the maps along the chosen equivalences, using homotopy inverses at the source. Strict objectwise equivalences of spans induce homotopy equivalences of double mapping cylinders \cite[\S4.G, Proposition~4G.1]{Hatcher2002}, and the preceding argument removes the changes by homotopy.

For the comparison take the spans
\[
 *\longleftarrow S^0\longrightarrow *,
 \qquad
 S^1\xleftarrow{\id} S^1\xrightarrow{\id} S^1 .
\]
Send every vertex to a fixed base point of \(S^1\). Replace the two outside points of the first span by two cones on \(S^0\), with the base inclusions as arrows. Collapsing the cones to points is an objectwise equivalence. The new legs are cofibrations, so the ordinary pushout, the circle made of the two cones, computes the homotopy pushout. Likewise the second pushout is \(S^1\). One strict map of the replaced spans is constant. For another, keep the map constant on the common base, the tips and three of the four edges, and run once around \(S^1\) on the fourth edge. The two maps agree in \(\Hot\) at each vertex, since the cones are contractible. The induced maps on the pushouts have degrees zero and, with a choice of orientation, one.

Thus passage to the homotopy category of diagrams, formed by inverting objectwise weak equivalences, retains information which is lost on taking the diagram of homotopy classes. Compare Tome~VI.B \cite[Proposition~63.4, pp.~2853--2854]{TomeVIB}. The surjection there from maps out of a homotopy pushout to compatible pairs of homotopy classes expresses existence. In the example both outside restrictions and their common restriction agree, yet the two extensions differ.
\sourcecredit{The example with a loop on one edge is due to Codex (OpenAI, GPT-6.3 Astra, Ultra) for Tome~VI.B.}

In the derived category \(D(\mathcal A)\) of an abelian category a commutative square likewise need not specify the map on cones. Grothendieck had met this difficulty nearly twenty years before in the seminar SGA~5, where he needed the additivity of traces. In May 1983 he proposes a way out (cote~134-5, scans~10--16 \cite{GrothCote134-5}). Instead of the single category \(D(\mathcal A)\) one should consider the categories \(D(\uHom(I,\mathcal A))\) for all small categories~\(I\), and the functors between them. He calls such a system a \emph{derivator}.

In November and December 1983 he comes back to this idea and writes down the first lists of axioms, in cotes~105 (scans~43--53), 117, and~118 \cite{GrothCote105,GrothCote117,GrothCote118}. The long manuscript \emph{Les D\'erivateurs} of 1990 and 1991 is the subject of Tome~VI.B \cite{TomeVIB}, and for the theory we refer to that tome. This chapter is about the first notes. Which of the axioms and statements in them are true?

\subsection*{What was known}

The axioms of a derivator in the form that is used today are in \cite{Groth2013}. By theorems of Cisinski every model category defines a derivator \cite{Cisinski2003}, and every basic localizer is strongly saturated \cite{Cisinski2006}.

\subsection*{The results of the chapter}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Derived categories} (Section~\ref{sec:vi5-why-derivators}). He asks whether the triangulated structure of \(D(\mathcal A)\) can be recovered from the categories \(D(\uHom(I,\mathcal A))\), and how one constructs derivators. The answer to the first question is yes, and in this system the traces are additive (Theorem~\ref{thm:vi5-triangulation}). Every model category defines a derivator. For small categories with the weak equivalences of a basic localizer his construction gives the functors \(f_!\), and the functors \(f_*\) exist if and only if the homotopy category has small sets of arrows (Theorem~\ref{thm:vi5-localizer-theory}).
\item \emph{Squares} (Section~\ref{sec:vi5-der6-der8}). In cote~105 he looks for an axiom on squares that are cartesian and cocartesian. The final version describes the stable theories and the theories of objects over a fixed object of a stable theory (Theorem~\ref{thm:vi5-der6}). It is false for homotopy types, as he notices himself. The two axioms for weak equivalences that he derives from it are false for the usual weak equivalences and true for the functors that induce isomorphisms on the integral homology (Theorem~\ref{prop:vi5-der6-der8-w7-w8}).
\item \emph{Theories and pairs} (Section~\ref{sec:vi5-hot-pairs}). A category with a class of weak equivalences defines a theory. Can two categories that define the same theory be compared by functors to a third one? For small categories the isomorphism of the theories is given by a functor from the first category to the second one, if isomorphisms can be recognized object by object (Theorem~\ref{thm:vi5-pairs}). So no third category is needed.
\item \emph{The axioms of cote~117} (Section~\ref{sec:vi5-hot-axioms}). There are seven axioms. The sixth says that a localization of categories \(A\to B\) induces a fully faithful functor from the diagrams of type~\(B\) to those of type~\(A\). It is false, already for an ordered set with six elements and for \(B\) a point (Correction~\ref{corr:vi5-hot6-localization}), and we give the condition under which it is true (Proposition~\ref{prop:vi5-hot6-condition}). The other axioms are true for all strong derivators (Proposition~\ref{prop:vi5-hot4-hot5-hot7-cofinality} and Theorem~\ref{thm:vi5-hot7}).
\item \emph{Complexes of sheaves} (Section~\ref{sec:vi5-hot-pairs}). The left adjoint to restriction exists on the derived categories of sheaves of modules. Computing it by ordinary left Kan extension requires care. The example of a group of order two already distinguishes the two operations (Correction~\ref{corr:vi5-sheaf-derived-left-kan}).
\item \emph{Classes of functors} (Section~\ref{sec:vi5-cohom-classes-cat}). The chart of cote~118 compares smooth, proper and aspheric functors with several classes defined by base change. We relate the tests to those of Maltsiniotis and Cisinski. Among basic localizers other than the class of all functors, the inclusion of the smooth proper functors in the Serre maps characterizes the usual weak equivalences (Theorem~\ref{thm:vi5-cote118-scope}). For these equivalences Proposition~\ref{prop:vi5-cote118-hierarchy} separates the classes in the margins. The totally aspheric functors are precisely those for which the sixth axiom of cote~117 holds. They are stable under base change by fibrations and cofibrations. With the weaker lifting condition on scan~9, a diamond and a zigzag give the failure of stability envisaged on scan~5 (Proposition~\ref{prop:vi5-cote118-stability-and-testing}). A Serre map which is a weak equivalence is universally so for the usual weak equivalences. Counterexample~\ref{ce:vi5-cote118-serre-in-w} explains the dependence on the localizer. Proposition~\ref{prop:vi5-cote118-immersions} treats the two factorizations of a functor and determines the direction of their adjunctions.
\item \emph{Amalgamated sums} (Section~\ref{sec:vi5-gluing-amalgamated}). When does an amalgamated sum of categories have the homotopy type that one expects? He proves this for a cartesian square of two opfibrations, if over every object one of the two fibers is aspheric. For amalgamated sums along a closed subcategory he gives a counterexample and asks what remains true. We show that weak equivalences are preserved for a basic localizer \(W\) if and only if \(W\) contains all functors that induce an equivalence of the fundamental groupoids (Theorem~\ref{prop:vi5-cat-pushout-failures}). For the usual weak equivalences the result is negative even in a case about which he asks in the margin: if one contracts an aspheric closed subcategory of an aspheric category to a point, one can obtain the sphere \(S^3\) (Example~\ref{ex:vi5-collapse}).
\item \emph{Fractions, sums, and products} (Section~\ref{sec:vi5-fractions-saturation}). From the theorem on amalgamated sums he deduces that the homotopy category of the presheaves on a local test category is given by a calculus of left fractions. The local test categories are exactly those for which his construction is possible (Theorem~\ref{thm:vi5-fractions-presheaves}). The homotopy category that is defined by a basic localizer has arbitrary sums, and they are the sums of categories. He suspects this, but believes that one needs a condition of Kan's type; there is no condition (Proposition~\ref{prop:vi5-infinite-coproducts}).
\item \emph{Strong saturation} (Section~\ref{sec:vi5-fractions-saturation}). He has a direct proof that every basic localizer is strongly saturated, and it is complete. It uses a special case of a theorem on unions of subcategories. The theorem is true in general, but his proof of it has a gap (Correction~\ref{corr:vi5-directed-unions-and-saturation}).
\end{enumerate}

Throughout this chapter \(e\) denotes the final category. The usual weak equivalences are denoted by \(W_\infty\), as in the rest of this tome; in cote~118 \cite{GrothCote118} he writes \(\underline W_0\) for them.
\section{From derived categories to derivators}
\label{sec:vi5-why-derivators}

On 29~May 1983 Grothendieck looks back at the work of six weeks (cote~134-5, scans~10--16 \cite{GrothCote134-5}, typescript pp.~196--202). The first thing that he had wanted to do had been on his mind for nearly twenty years. In the seminar SGA~5 one needed traces of endomorphisms of complexes, and it turned out that the derived category does not contain enough information for the most evident property of the traces, their additivity. We begin with an example that shows this. Then we come to his remedy, to the questions that he asks about it, and to a list of wishes that he wrote down half a year later, in cote~117.

\subsection*{Traces}

Let \(R\) be a commutative ring. An endomorphism \(u\) of a bounded complex \(K\) of finitely generated projective \(R\)-modules has a trace \(\operatorname{Tr}(u)=\sum(-1)^i\operatorname{Tr}(u^i)\) in \(R\), which depends only on the class of \(u\) in the derived category \(D(R)\). If \(0\to K\to L\to M\to0\) is an exact sequence of such complexes and if the endomorphisms \(u\), \(v\), \(w\) of \(K\), \(L\), \(M\) form a commutative diagram, then \(\operatorname{Tr}(v)=\operatorname{Tr}(u)+\operatorname{Tr}(w)\). One would like to have this formula also for an endomorphism of an exact triangle in the derived category. But there it is false.

\begin{example}[Ferrand]\label{ex:vi5-ferrand}
Suppose that \(R\) contains an element \(\varepsilon\ne0\) with \(\varepsilon^2=0\). Let \(L\) be the complex \(R\xrightarrow{\varepsilon}R\) in the degrees \(0\) and~\(1\), let \(K\) be its part of degree~\(1\) and \(M\) its part of degree~\(0\). Let \(v\) be the endomorphism of \(L\) that is \(0\) in degree~\(0\) and multiplication by \(\varepsilon\) in degree~\(1\). The composite \(K\to L\xrightarrow{v}L\) is homotopic to zero by the homotopy \(K^1=R\xrightarrow{\id}R=L^0\), and the composite \(L\xrightarrow{v}L\to M\) is zero. So \(u=0\), \(v\) and \(w=0\) form an endomorphism of the triangle \(K\to L\to M\to K[1]\) of the derived category. The traces are \(0\), \(-\varepsilon\) and~\(0\).
\end{example}
\sourcecredit{Ferrand found this example in July 1968, while preparing a talk on determinants for SGA~6, and gives the example and its history in \cite[\S\S2--3]{Ferrand2005}.}

For the same pair \((u,v)=(0,v)\) one can see the other completion of the triangle directly. Replace \(v=(0,\varepsilon)\) by \(v'=(-\varepsilon,0)\). This is a chain map because \(\varepsilon^2=0\). The difference \(v-v'\) is \(dh+hd\) with \(h\colon L^1\to L^0\) the identity. Now \(v'\) restricts to zero on \(K\) and induces \(-\varepsilon\) on \(M\), strictly. Hence the triple with \(w=-\varepsilon\) comes from an endomorphism in the derived category of arrows. The one with \(w=0\) cannot do so, by the additivity in Theorem~\ref{thm:vi5-triangulation}(c).

The nilpotent element is essential. For a reduced ring it suffices to check equality after mapping to each residue field, since the intersection of the prime ideals is zero. Derived change of scalars preserves the triangle and the traces, as one sees on finite projective representatives. Over a field the trace is the alternating sum on cohomology and additivity follows from the long exact sequence. For determinants Knudsen and Mumford require strict diagrams in Definition~4 \cite[p.~41, footnote]{KnudsenMumford1976}. For ordinary triangles they give a comparison when the cohomology sheaves are perfect (Corollary~2, p.~43) and another on a reduced base (Proposition~7, pp.~44--46). In the latter proof a change of homotopy alters the comparison on the cone. The induced maps agree on the associated graded at the generic points, which suffices for the determinant by Proposition~6.

Ferrand \cite[\S3]{Ferrand2005} describes Deligne's \emph{Cat\'egories spectrales} of September 1968 and quotes its introduction. Illusie works in the filtered derived category \cite[V, 3.7.4--3.7.7.1, pp.~309--311]{Illusie1971}. For a filtered perfect complex and an endomorphism there, the trace after forgetting the filtration is the sum of the traces on the graded pieces. Indeed the trace pairing passes to the associated graded, where evaluation is the sum of the component evaluations. The target of the trace, with its one-step filtration, maps identically to its graded piece of degree zero. Grothendieck points out on scan~10 that the auxiliary triangulated categories still present the same difficulty in their turn. He wants a system closed under the passage to diagrams.

\subsection*{The system of all diagram categories}

His idea was to consider, for an abelian category \(\mathcal A\), the derived categories of all categories of diagrams with values in \(\mathcal A\) at the same time. For a small category \(I\) let \(D_{\mathcal A}(I)\) be the derived category of \(\uHom(I,\mathcal A)\). A functor \(f\colon I\to J\) defines a functor \(f^*\colon D_{\mathcal A}(J)\to D_{\mathcal A}(I)\). The system of these categories should be the full structure, of which \(D(\mathcal A)=D_{\mathcal A}(e)\) is only a part. On scan~11 he asks two questions. Can one recover the triangulated structure of \(D(\mathcal A)\) from the system \(I\mapsto D_{\mathcal A}(I)\)? And which formal properties should one require of such a system? To the second question he had found an answer. The main condition, which he thinks might suffice on its own, is that \(f^*\) has a left adjoint \(f_!\) and a right adjoint \(f_*\) for every~\(f\). If \(J\) is the final category \(e\), these functors are substitutes for the direct and the inverse limit, which in general do not exist in \(D(\mathcal A)\). He calls them integration and cointegration and writes \(\int_I\) and \(\prod_I\). For such a system he proposes the name \emph{derivator}. Here is the definition that is used today.

\begin{definition}\label{def:vi5-derivator}
A \emph{theory} is a strict \(2\)-functor \(\mathcal H\) that associates with a small category \(A\) a category \(\mathcal H(A)\), with a functor \(f\colon A\to B\) a functor \(f^*\colon\mathcal H(B)\to\mathcal H(A)\), and with a natural transformation \(f\to g\) a natural transformation \(f^*\to g^*\). For \(x\in\mathcal H(A)\) and an object \(a\) of \(A\) we write \(x_a\) for the inverse image of \(x\) under the functor \(a\colon e\to A\). A theory is a \emph{derivator} if it has the following properties.
\begin{enumerate}[label=\textup{(Der~\arabic*)},leftmargin=4em]
\item If \(A\) is the sum of a family of categories \(A_i\), then \(\mathcal H(A)\to\prod_i\mathcal H(A_i)\) is an equivalence.
\item An arrow \(x\to y\) of \(\mathcal H(A)\) is an isomorphism if \(x_a\to y_a\) is an isomorphism for every object \(a\) of~\(A\).
\item For every functor \(f\) the functor \(f^*\) has a left adjoint \(f_!\) and a right adjoint \(f_*\).
\item For \(f\colon A\to B\), \(x\in\mathcal H(A)\) and \(b\in B\) the canonical arrows \(\int_{A/b}x\to(f_!x)_b\) and \((f_*x)_b\to\prod_{b\backslash A}x\) are isomorphisms.
\end{enumerate}
Here \(\int_A\) and \(\prod_A\) are the functors \(f_!\) and \(f_*\) for the functor \(A\to e\), and the inverse images of \(x\) on \(A/b\) and on \(b\backslash A\) are denoted by \(x\) too. A derivator is \emph{strong} if moreover
\begin{enumerate}[label=\textup{(Der~\arabic*)},leftmargin=4em,start=5]
\item the functor \(\mathcal H([1]\times A)\to\uHom([1],\mathcal H(A))\) is full and essentially surjective for every~\(A\).
\end{enumerate}
\end{definition}
\sourcecredit{\citet[Definitions~1.5 and~1.8, pp.~322 and~324]{Groth2013}. The axioms go back to \emph{Les D\'erivateurs}, the subject of Tome~VI.B \cite{TomeVIB}, and independently to \citet{Heller1988} and \citet{Franke1996}. In cote~117 Grothendieck says ``th\'eorie (de variance) homotopique'' for what we call a theory.}

For fixed \(B\) the categories \(\mathcal H(A\times B)\) form again a derivator. This is the inner stability which he had been looking for (scan~14). The limits and the functors \(f_!\) and \(f_*\) in it can be computed separately for every object of \(B\) \cite[Theorem~1.25, p.~333, and Proposition~2.5, p.~340]{Groth2013}.

\begin{theorem}\label{thm:vi5-triangulation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(M\) be a model category with all small direct and inverse limits. For a small category \(A\) let \(\mathcal H(A)\) be the localization of \(\uHom(A,M)\) with respect to the pointwise weak equivalences. Then \(\mathcal H\) is a strong derivator.
\item Let \(\mathcal A\) be a Grothendieck abelian category. Then \(D_{\mathcal A}\) is a strong derivator. For every \(I\) the exact triangles of \(D_{\mathcal A}(I)\) are the triangles that are isomorphic to the triangle \(x\to y\to z\to x[1]\) of an object of \(D_{\mathcal A}([1]\times I)\), where \(x\to y\) is the arrow that belongs to this object, \(z\) is the integral of the diagram \(0\leftarrow x\to y\), and \(x[1]\) is the integral of \(0\leftarrow x\to 0\). So the triangulated structure can be recovered from \(D_{\mathcal A}\).
\item Let \(X\) be an object of \(D_{\mathcal A}([1])\) for the category \(\mathcal A\) of modules over a commutative ring. Let \(K\to L\) be the arrow that belongs to \(X\), let \(K\) and \(L\) be isomorphic to bounded complexes of finitely generated projective modules, and let \(M\) be the third object of the triangle in~\textup{(b)}. For every endomorphism \(\varphi\) of \(X\) the induced endomorphisms \(u\), \(v\), \(w\) of \(K\), \(L\), \(M\) satisfy \(\operatorname{Tr}(v)=\operatorname{Tr}(u)+\operatorname{Tr}(w)\).
\end{enumerate}
\end{theorem}
\sourcecredit{(a) \citet[Th\'eor\`eme~6.11, p.~236]{Cisinski2003} and, for (Der~5), \citet[Theorem~10.3.3]{RadulescuBanu2009}. (b) \citet[Theorem~4.16, p.~365]{Groth2013}, for every strong derivator that is stable; earlier forms are due to \citet{Franke1996} and to Maltsiniotis. The model structure on the complexes of \(\mathcal A\) is in \citet[Proposition~3.13]{Beke2000}. (c) See \citet[Theorem~12.1 and Corollary~12.2]{GrothPontoShulman2014Traces}. For a closed symmetric monoidal stable derivator their theorem takes a morphism of coherent bicartesian squares with one zero corner and two other corners dualizable. The top arrow determines its cofiber square functorially by extension by zero and left Kan extension. Strongness in their corollary allows a commuting square in the base to be lifted to a morphism of coherent arrows. It gives the existence of an additive completion, without prescribing the map of cofibers in advance. The first part of~(b) answers the first question on scan~11 of cote~134-5.}

\begin{proof}
For (a) and (b) we refer to the places cited above. For~(c), represent \(X\) by an arrow of complexes \(a\colon K'\to L'\). There is an exact sequence of complexes of arrows
\[
 0\longrightarrow (0\to K')\longrightarrow
 (K'\xrightarrow{\id}K')\oplus(0\to L')
 \longrightarrow(K'\xrightarrow{a}L')\longrightarrow0 .
\]
On targets the first map is \((1,-a)\) and the second is \((a,1)\). On sources the nonzero map is the identity. Both functors \(P\mapsto(P\xrightarrow{\id}P)\) and \(P\mapsto(0\to P)\) are exact and carry projectives to projectives, being left adjoint to evaluation at the two vertices. Since \(K',L'\) are perfect, the first two nonzero terms can therefore be replaced by bounded complexes of finite projective arrows. The first map between them is represented by a chain map. Its cone represents \(X\), so \(X\) itself has a bounded representative with terms of the form \(P\hookrightarrow P\oplus Q\) for finitely generated projectives \(P,Q\).

Here we use that a map from a bounded complex of projectives to an acyclic complex is null homotopic. Starting in the highest degree, lift into the preceding degree of the target along the surjection onto cycles, subtract the resulting homotopy and proceed downwards. Applying this to cones of quasi-isomorphisms shows that maps out of such a complex in the derived category are represented by chain maps up to homotopy. In particular \(\varphi\) is represented by a strictly commuting square on the chosen arrow. The cone of that arrow projects naturally by a quasi-isomorphism to its cokernel, since the arrow is degreewise split injective. The resulting exact sequence carries the three endomorphisms in~(c). In every degree the middle map is block triangular with the other two maps on the diagonal. Take the alternating sum of the equalities of traces.
\end{proof}

In a pointed derivator the cone is thus a functor on the category of coherent arrows \(\mathcal H([1])\). Forgetting to the arrow category of \(\mathcal H(e)\) can lose the information needed for its action on maps. Quillen had remarked that, besides the suspension and the long exact sequences, there is presumably a ``higher order structure'' on the homotopy category of a model category, and that he had not found a general definition of it \cite[Introduction to Chapter~I]{Quillen1967}. On scan~11 Grothendieck expects that the system \(I\mapsto D(I)\) furnishes any structure of this kind. This is confirmed by Theorem~\ref{thm:vi5-pairs}(c) below: if the categories \(D(I)\) are obtained from a small category \(M\) by inverting a set \(W\) of arrows, then they determine the \(\infty\)-category that is obtained from \(M\) by inverting~\(W\).

\phantomsection\label{vi5-trace-53}
\paragraph{The subtraction of traces in SGA~5.}
Illusie \cite[p.~484, note~14]{IllusieSGA5History} singles out (5.3) in Grothendieck's Expos\'e~XII, written up by I.~Bucur \cite[pp.~409 and~426]{GrothBucur1977}. There the reference for additivity is to the missing Expos\'e~XI, \S4. We give the argument for this step. The short exact sequence in (1.3) supplies the coherence required by~(c). This matters even for the \(\ell\)-adic formula, since the traces in \S2 are formed first over the rings \(\Lambda=\Z/\ell^n\), for \(\ell\) prime and \(n\ge1\).

Let \(X'\) be proper over an algebraically closed field of characteristic different from \(\ell\). Write \(j\colon U'\hookrightarrow X'\) for the open immersion and \(i\colon Y'\hookrightarrow X'\) for its closed complement. For each \(g\) in the finite group of the expos\'e put \(h=g_{X'}^{-1}f'\). By (1.2) and the stability of \(Y'\) under the group, \(h(Y')\subseteq Y'\). Thus \(h^{-1}U'\subseteq U'\). We need no assumption that \(h\) sends \(U'\) into itself.

On the \'etale site consider the exact sequence
\[
  0\longrightarrow j_!\Lambda_{U'}\longrightarrow\Lambda_{X'}
      \longrightarrow i_*\Lambda_{Y'}\longrightarrow0 .
\]
There is a map from its inverse image by \(h\) to the sequence itself. On the first term it is the map of extensions by zero for \(h^{-1}U'\subseteq U'\), on the middle term the identification of constant sheaves, and on the last term the induced restriction to \(Y'\). This can be checked on geometric stalks. To take cohomology, keep the first arrow \(a\) as one object. The composite
\[
 R\Gamma(X',a)\longrightarrow R\Gamma(X',h^*a)
             \longrightarrow R\Gamma(X',a)
\]
is an endomorphism in the derived category of arrows. The first map is induced by the unit of \(h^*\dashv Rh_*\), the second by the preceding square. Indeed inverse image acts exactly on arrows, and evaluation at either vertex preserves injectives by the exact left adjoints used above. So derived direct image and derived sections on these bounded below objects are computed at the two vertices. Moreover the cone of a bounded below injective resolution of an arrow is a bounded below complex of injectives. Taking sections of it gives the cone of the arrow of sections, naturally for maps of resolutions. Thus the projection of the original cone to the quotient identifies the map on the third term with pullback by \(h|_{Y'}\) on \(R\Gamma(Y',\Lambda)\).

The three complexes are perfect over \(\Lambda\). The cohomology is finite and vanishes above \(2\dim X'\) by Deligne \cite[XVII, 5.2.8.1 and 5.3.8]{SGA4}. The sheaves in the sequence are flat over \(\Lambda\), as is seen on their stalks. The projection formula for the proper structure map \cite[XVII, 5.2.9--10]{SGA4} therefore gives no negative cohomology after derived tensor product with any \(\Lambda\)-module. Explicitly, in a bounded above resolution by finite free modules one can truncate at degree zero, replacing the term there by its quotient by boundaries. This quotient has vanishing first Tor with every module and hence is finite projective. Such a resolution exists by resolving the finitely generated cohomology modules over the noetherian ring \(\Lambda\) and taking successive cones.

Write \(C_U,C_X,C_Y\) for the derived sections of the three terms. By~(c),
\[
 \operatorname{Tr}(h^*|C_U)
   =\operatorname{Tr}(h^*|C_X)-\operatorname{Tr}(h^*|C_Y).
\]
Here \(h^*|C_U\) denotes the endomorphism just constructed using extension by zero. The same projection formula with \(\Z/\ell^m\to\Z/\ell^n\), \(m\ge n\), identifies the reductions of the complexes and their maps, since the reduction of each sheaf is computed on its flat stalks. Traces commute with this change of scalars on finite projective representatives. Passing to the compatible values gives exactly (5.3). This proves the subtraction of the scalar traces. The twisted group-ring trace in (5.2) and the evaluation of local terms in (5.4)--(5.5) are separate steps.

\subsection*{The long exact sequences}

On scan~12 he writes that the two sequences of Dold and Puppe, for the fiber and for the cofiber of an arrow, should be formal consequences of the construction once one adds a suitable exactness axiom. A large drawing on scan~25 of cote~117 shows how. We take the case of the fibers.

\begin{proposition}\label{prop:vi5-long-sequence}
Let \(\mathcal H\) be a derivator such that \(\mathcal H(e)\) has an object \(0\) that is both initial and final, and let \(f\) be an object of \(\mathcal H([1])\) with the arrow \(X\to Y\). There is a diagram in \(\mathcal H\) of the form
\[
\begin{tikzcd}[column sep=small,row sep=small]
 & 0\arrow[d] & \Omega Z\arrow[l]\arrow[d] & \cdots\arrow[l]\\
0\arrow[d] & \Omega Y\arrow[l]\arrow[d] & \Omega X\arrow[l]\arrow[d] & 0\arrow[l]\\
X\arrow[d] & Z\arrow[l]\arrow[d] & 0\arrow[l] & \\
Y & 0\arrow[l] & &
\end{tikzcd}
\]
in which all squares are cartesian, where \(\Omega T\) is the fiber product of \(0\to T\leftarrow0\). If \(\mathcal H\) is strong, then the sequence
\[
  \cdots\to\Hom(T,\Omega X)\to\Hom(T,\Omega Y)\to\Hom(T,Z)\to\Hom(T,X)\to\Hom(T,Y)
\]
is exact for every object \(T\) of \(\mathcal H(e)\).
\end{proposition}
\sourcecredit{\citet[scan~25]{GrothCote117}; \citet{Quillen1967} for model categories; \citet{Heller1997}, \citet[Section~3]{Groth2013} and \citet[Section~5]{GrothPontoShulman2014} for derivators.}

\begin{proof}
One starts with \(X\to Y\leftarrow0\) and forms the fiber product \(Z\). Then one adds \(0\to X\), forms the fiber product of \(0\to X\leftarrow Z\), and so on. In the language of derivators this is a functor \(g_*\) for the inclusion \(g\) of the ordered set of the given objects in the ordered set of the whole diagram, and all squares are cartesian \cite[Proposition~3.10, p.~347]{Groth2013}. A rectangle that is composed of two cartesian squares is cartesian \cite[Proposition~3.13, p.~350]{Groth2013}. So the fiber product of \(0\to X\leftarrow Z\) is the fiber product of \(0\to Y\leftarrow0\), which is \(\Omega Y\), and the other terms are found in the same way.

For the exactness it is enough to consider one cartesian square with the corners \(Z\), \(X\), \(0\) and~\(Y\). If \(\mathcal H\) is strong, an arrow \(T\to X\) whose composite with \(X\to Y\) is zero comes from an arrow \(T\to Z\), by Lemma~\ref{lem:vi5-weak-fibre-product} below.
\end{proof}

So the suitable axiom is (Der~5). In cote~117 its place is taken by the axiom Hot~7, which is a consequence of it (Theorem~\ref{thm:vi5-hot7}). For small categories themselves, with the usual weak equivalences, such sequences were constructed by \citet{Evrard1975} and \citet{Minian2003}.

\subsection*{Weak equivalences of categories}

The only derivators that he knows how to construct come from a category \(M\) with a class \(W\) of arrows. One takes for \(\mathcal H_{(M,W)}(I)\) the localization of \(\uHom(I,M)\) with respect to the class \(W_I\) of the natural transformations that belong to \(W\) for every object of~\(I\). For which pairs do the functors \(f_!\) and \(f_*\) exist? For a model category he has checked this for the two diagrams \(\cdot\leftarrow\cdot\to\cdot\) and \(\cdot\to\cdot\leftarrow\cdot\), and he expects it for the maps between finite ordered sets. By Theorem~\ref{thm:vi5-triangulation}(a) it is true for all functors.

His main interest is the case \(M=\Cat\), where \(W\) is a basic localizer in the sense of Chapter~\ref{ch:vi4-localizers}. On scan~12 he remarks how easily he obtains \(f_!\). It is defined by the opfibered categories, which he calls cofibered, without any choice.

\begin{theorem}\label{thm:vi5-localizer-theory}
Let \(W\) be a basic localizer and \(\mathcal H_W=\mathcal H_{(\Cat,W)}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every functor \(f\colon I\to J\) between small categories \(f^*\) has a left adjoint \(f_!\). For \(F\colon I\to\Cat\) and \(j\in J\) we have \((f_!F)(j)=\int_{I/j}F\).
\item \(f^*\) has a right adjoint for every \(f\) if and only if \(\Hom_{\Hot_W}(X,Y)\) is a small set for all small categories \(X\) and~\(Y\). This is so if \(W\) is accessible, and in particular for the usual weak equivalences.
\item The assertion that this is so for every basic localizer is equivalent to Vop\v{e}nka's principle.
\end{enumerate}
\end{theorem}
\sourcecredit{For (a) see \citet[scans~12--13]{GrothCote134-5} and \cite[Proposition~63.4, p.~2853]{TomeVIB}. For accessible \(W\) there is a model structure on \(\Cat\) with the weak equivalences \(W\), by \citet{Thomason1980} and \citet[Th\'eor\`eme~5.3.14]{Cisinski2006}. The general criterion in~(b) is \cite[Theorem~63.9, p.~2859]{TomeVIB}, and (c) is \cite[Corollary~63.10, p.~2861]{TomeVIB}. Answers the question on \(f_*\) on scans~13--14 and in Example~3 of cote~117, scan~20.}

\begin{proof}
We prove~(a), following scan~13. For \(F\colon I\to\Cat\) let \(\int_IF\to I\) be the opfibered category that belongs to \(F\). For a category \(X\) over \(I\) let \(\Phi_I(X)\) be the functor \(i\mapsto X/i\). A functor \(X\to\int_IF\) over \(I\) consists of objects \(s(x)\in F(p(x))\) and of compatible arrows \(F(p(u))(s(x))\to s(x')\) for the arrows \(u\colon x\to x'\), where \(p\) is the projection of \(X\). This is the same as a natural transformation \(\Phi_I(X)\to F\), which sends \((x,\alpha\colon p(x)\to i)\) to \(F(\alpha)(s(x))\). So \(\Phi_I\) is left adjoint to \(\int_I\).

We say that a functor \(X\to Y\) over \(I\) belongs to \(W_I\) if \(X/i\to Y/i\) belongs to \(W\) for every~\(i\). Then \(\Phi_I\) respects \(W_I\). The category \((\int_IF)/i\) has the full subcategory \(F(i)\), and the inclusion has the left adjoint \((i',y,\alpha)\mapsto F(\alpha)(y)\). So \(\int_I\) respects \(W_I\) too, and the counit \(\Phi_I(\int_IF)\to F\) belongs to \(W_I\). The unit \(X\to\int_I\Phi_I(X)\) also belongs to \(W_I\), since for every \(i_0\) the functor
\[
  X/i_0\to(\textstyle\int_I\Phi_I(X))/i_0,\qquad(x,\gamma)\mapsto(p(x),x,\id,\gamma)
\]
has the right adjoint \((i,x,\alpha,\gamma)\mapsto(x,\gamma\alpha)\). So \(\Phi_I\) and \(\int_I\) induce equivalences between \(\mathcal H_W(I)\) and the localization of \(\Cat/I\) with respect to~\(W_I\).

Now let \(f\colon I\to J\), and let \(f_\sharp\colon\Cat/I\to\Cat/J\) be the composition with \(f\). For \(X\) over \(I\) and \(j\in J\) the category \(X/j\) is a category over \(I/j\), and \((X/j)/(i,\beta)=X/i\) for an object \((i,\beta\colon f(i)\to j)\) of \(I/j\). By the strong localization axiom (L4\('\)) the functor \(f_\sharp\) transforms \(W_I\) into \(W_J\). The functor \(\Phi_Jf_\sharp\) is left adjoint to \(G\mapsto I\times_J\int_JG=\int_I(G\circ f)\). Both functors respect the weak equivalences, so the adjunction passes to the localizations, and \(f_!=\Phi_Jf_\sharp\int_I\) is left adjoint to~\(f^*\). At \(j\) its value on \(F\) is \((\int_IF)/j=\int_{I/j}F\).
\end{proof}

If \(f\) is an opfibration, then \(\int_IF\) is opfibered over \(J\), and \(f_!F\) is represented by the category \(\int_IF\) itself. So the integral of a functor \(I\to\Cat\) is the total category of its opfibration. He sees in the simplicity of this construction a reward for working with \(\Cat\). For \(f_*\) he has found no construction that is as simple as this, and he doubts that there is one, but he believes that these functors exist. At the same place he calls it very doubtful that \(\Cat\) is a model category in any reasonable way. But Thomason had shown three years before that it is one \cite{Thomason1980}, and his model structure gives the functors \(f_*\) for the usual weak equivalences.

\subsection*{A condition on a pair}

On scans~14 and~16 he mentions a rather general condition on a pair \((M,W)\) under which he hopes to construct \(f_!\) and \(f_*\), at least for the maps between finite ordered sets. Let us say that an arrow \(p\colon X\to Y\) of \(M\) is a \emph{\(W\)-fibration} if the base change \(Y'\mapsto X\times_YY'\) transforms arrows of \(W\) between objects over \(Y\) into arrows of \(W\). Dually, \(i\colon X\to Z\) is a \emph{\(W\)-cofibration} if the cobase change \(X'\mapsto X'\amalg_XZ\) transforms arrows of \(W\) between objects under \(X\) into arrows of \(W\). The condition says that every arrow is a composite \(pi\) of a \(W\)-cofibration \(i\) and a \(W\)-fibration \(p\), where either \(p\) or \(i\) can be chosen in \(W\). At that time he does not know whether \((\Cat,W)\) satisfies this condition, not even if one does not require that \(i\) or \(p\) belongs to~\(W\).

\begin{proposition}\label{prop:vi5-derivable}
Let \(M\) be a category with a final object and fiber products, and let \(W\) be a class of arrows of \(M\) that contains the isomorphisms and that contains with two of the arrows \(f\), \(g\), \(gf\) also the third. Suppose that every arrow of \(M\) is a composite \(pi\) with \(i\in W\) and a \(W\)-fibration~\(p\). Then \(f^*\) has a right adjoint \(f_*\) in the theory \(\mathcal H_{(M,W)}\) for every functor \(f\) between finite ordered sets, and \textup{(Der~4)} and \textup{(Der~5)} hold for it. Under the dual condition the functors \(f_!\) exist.
\end{proposition}
\sourcecredit{A consequence of a theorem of \citet[Th\'eor\`eme~2.21, p.~348]{Cisinski2010D}, which is valid for the finite categories in which only the identities are endomorphisms and isomorphic objects are equal. See also \cite[Propositions~30.14 and~37.7, pp.~2069 and~2245]{TomeVIB}. Answers scans~14 and~16 of cote~134-5.}

\begin{proof}
The \(W\)-fibrations are stable under composition and under base change. We show that a \(W\)-fibration \(p\colon X\to Y\) that belongs to \(W\) has the same property after every base change \(Y'\to Y\). We write \(Y'\to Y\) as a composite \(Y'\xrightarrow{i}Z\xrightarrow{q}Y\) with \(i\in W\) and a \(W\)-fibration \(q\). The base change of \(p\) by \(q\) is an arrow \(X\times_YZ\to Z\) of \(W\), because \(q\) is a \(W\)-fibration. The base change \(X\times_YY'\to X\times_YZ\) of \(i\) belongs to \(W\), because \(p\) is a \(W\)-fibration. So the composite \(X\times_YY'\to Z\) belongs to \(W\). It is also the composite of \(X\times_YY'\to Y'\) with \(i\), so \(X\times_YY'\to Y'\) belongs to~\(W\).

Therefore \(M\), with \(W\) and with the \(W\)-fibrations, satisfies the axioms D0 to D4 of a left derivable category in the sense of Cisinski \cite[p.~321]{Cisinski2010D}, and we can apply the theorem proved there.
\end{proof}

\begin{proposition}\label{prop:vi5-factorization-cat}
Let \(W\) be a basic localizer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every functor \(f\colon X\to Y\) between small categories is a composite \(X\xrightarrow{i}Z\xrightarrow{p}Y\) of a \(W\)-cofibration \(i\) and a \(W\)-fibration \(p\) that belongs to~\(W\).
\item Let \(W\) be accessible. Every functor is a composite \(pi\) of a \(W\)-cofibration \(i\) that belongs to \(W\) and a \(W\)-fibration \(p\) if and only if the basic localizer \(W\) is generated by a set of functors of the form \(A\to e\). This is so for the usual weak equivalences. It is not so for the functors that induce isomorphisms on the integral homology.
\end{enumerate}
\end{proposition}
\sourcecredit{Answers the question on scan~16 of cote~134-5. For the category \(Z\) see \citet{Thomason1980} and \cite[Proposition~47.1, p.~2481]{TomeVIB}; for~(b) \cite[Theorem~25.50, p.~1836, and Proposition~30.21 and Counterexample~30.22, pp.~2072--2073]{TomeVIB}.}

\begin{proof}
(a) Let \(Z\) be the category that contains \(X\times[1]\) and \(Y\) as full subcategories and has besides these objects no others, and in which an arrow from \(y\in Y\) to \((x,1)\) is an arrow \(y\to f(x)\) of~\(Y\), while there are no arrows from \(y\) to \((x,0)\) and from \((x,\varepsilon)\) to~\(y\). Let \(i(x)=(x,0)\), and let \(p\) be the functor with \(p(x,\varepsilon)=f(x)\) and \(p(y)=y\).

Let \(N\subset Z\) be the full subcategory of the objects \((x,1)\) and \(y\). The inclusion of \(N\) in \(Z\) has the left adjoint that sends \((x,0)\) to \((x,1)\), and the restriction of \(p\) to \(N\) has the left adjoint \(y\mapsto y\). So \(p\) belongs to \(W\). If \(Y'\to Y\) is a functor, then \(Z\times_YY'\) is the category that is constructed in the same way from \(X\times_YY'\to Y'\). So all base changes of \(p\) belong to \(W\), and it follows that \(p\) is a \(W\)-fibration.

Let \(h\colon X\to X'\) be a functor. The category \(P(X')=X'\amalg_XZ\) has the objects of \(X'\), of \(X\) and of \(Y\). Its arrows are those of the three categories, the arrows \(x'\to h(x)\) of \(X'\) as arrows from \(x'\) to \(x\), and the arrows \(y\to f(x)\) of \(Y\) as arrows from \(y\) to~\(x\). So it is fibered over the ordered set \(\cdot\to\cdot\leftarrow\cdot\), with the fibers \(X'\), \(X\) and \(Y\). A functor \(X'\to X''\) under \(X\) defines a cartesian functor \(P(X')\to P(X'')\), and if \(X'\to X''\) belongs to \(W\), so does this functor, by Corollary~\ref{cor:vi4-bl-properties}(b).

(b) A factorization \(f=pj\) with \(j\in W\) and a \(W\)-fibration \(p\) can be changed into one in which \(j\) is moreover a \(W\)-cofibration. For this we write \(j=p'i\) as in~(a). Then \(i\) belongs to \(W\), and \(pp'\) is a \(W\)-fibration. So it is enough to factor every functor into an element of \(W\) and a \(W\)-fibration, and for this problem (b) is proved in the places that are quoted. The usual weak equivalences are the smallest basic localizer, which is generated by the empty set.
\end{proof}

So for the usual weak equivalences both factorizations exist, and Proposition~\ref{prop:vi5-derivable} gives once more the functors \(f_!\) and \(f_*\) for finite ordered sets, without a condition of Kan's type, which he had tried to avoid. The category \(P(X')\) in the proof of~(a) is the homotopy pushout of \(X'\leftarrow X\to Y\). It appears again in the next section.

\subsection*{A list of wishes}

On scans~4 and~5 of cote~117, dated 24~November 1983, he lists what a homotopy theory should contain. Except perhaps for the truncations and the invariants \(\pi_i\), he believes, everything can be described in terms of a pair \((M,W)\). He now wants to find suitable axioms. We put beside his wishes the places where they are treated now.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.4\textwidth}>{\raggedright\arraybackslash}p{0.54\textwidth}@{}}
\toprule
Cote~117, scans~4 and~5 & What is known \\
\midrule
\endhead
\bottomrule
\endfoot
a) The models, their importance and their indeterminacy & For small pairs \((M,W)\) see Theorem~\ref{thm:vi5-pairs}. For combinatorial model categories every equivalence of derivators comes from Quillen equivalences \cite{Renaudin2009}. \\ \addlinespace[0.35em]
b) Two long exact sequences for an arrow & Proposition~\ref{prop:vi5-long-sequence} \\ \addlinespace[0.35em]
c) Resolutions, and the derived functors between two theories & \citet{Quillen1967}; for derivators \citet[Sections~3 and~4]{Cisinski2010D}; for adjoint functors \citet{Maltsiniotis2007Quillen}; for the composition of left and right derived functors \citet{Shulman2011} \\ \addlinespace[0.35em]
d) Homotopic arrows of models, as an auxiliary notion & Section~\ref{sec:vi5-cofibrant-fractions} \\ \addlinespace[0.35em]
e) Homotopies between homotopies; an object \(\underline{\mathrm{Hom}}(X,Y)\) of \(\Hot\) & \citet{DwyerKan1980Calculating}; for strong derivators \cite[Proposition~36.13, p.~2231]{TomeVIB}. The formulas that he wants are in Proposition~\ref{prop:vi5-three-homs}. \\ \addlinespace[0.35em]
f), g) Truncations, and invariants \(\pi_i\) or \(H_i\) with values in an (often abelian) category & For triangulated categories with a \(t\)-structure \cite{BBD1982}; for \(\infty\)-categories \cite[Sections~5.5.6 and~6.5.1]{LurieHTT} \\ \addlinespace[0.35em]
h) Internal \(\underline{\mathrm{Hom}}\) and products & \citet[Section~5]{Cisinski2008}, \citet{Groth2012}, \citet{GrothPontoShulman2014Traces}. If \(1\) is the unit object, the object in~e) for \(X\) and \(Y\) is the one for \(1\) and \(\underline{\mathrm{Hom}}(X,Y)\). \\ \addlinespace[0.35em]
i) or h) Higher \(K\)-groups of \(\mathcal H\) via exact triangles. Only in the additive case? & The construction extends to pointed right derivators by using cocartesian squares \cite[\S3]{Garkusha2007}, \cite[\S5.1]{MuroRaptis2017}. For triangulated derivators see \cite[\S5]{Maltsiniotis2007KTheory} and \cite[Theorem~3.17]{CisinskiNeeman2008}. For the comparison with Quillen and Waldhausen, including the obstruction over \(\Z/4\), see Subsection~\ref{subsec:vi2-k-theory-programme} and \cite[Theorem~1.3]{MuroRaptis2011}, \cite[\S4.1]{ChenSun2026}. \\
\end{longtable}}
\section{Cartesian and cocartesian squares}
\label{sec:vi5-der6-der8}

Thirteen numbered pages in cote~105 (scans~43 and 45--53 \cite{GrothCote105}), which carry no date, are about an axiom for derivators that is suggested by coverings. Let a category \(X\) be the union of two sieves \(U\) and \(U'\). If \(U\cap U'\to U'\) is a weak equivalence, then \(U\to X\) is one. Is the converse true? For homology equivalences it is, by excision: the pairs \((X,U)\) and \((U',U\cap U')\) have the same relative homology. Grothendieck studies the question for the weak equivalences that are defined by a derivator, and he is led to the axiom that a square is cartesian if and only if it is cocartesian. He sees that homotopy types do not satisfy this axiom. For pointed derivators this is the stability axiom. We will also consider the unpointed case.

In these pages he writes \(\mathbb D(I)\) for the category of diagrams of the type \(I^{\op}\), as one does for presheaves. So \(\mathbb D(I)=\mathcal H(I^{\op})\) for a derivator \(\mathcal H\) in the sense of Definition~\ref{def:vi5-derivator}. For \(\xi\in\mathbb D(A)\) the cointegral over \(A^{\op}\) is denoted by \(H(A,\xi)\) and called the cohomology of~\(A\). For a functor \(f\colon A\to B\) we have then \((f_*\xi)_b=H(A/b,\xi)\). An object \(\xi\) of \(\mathbb D(e)\) defines a constant diagram on~\(A\), and \(W_{\mathbb D}\) is the class of the functors \(A\to B\) for which \(H(B,\xi)\to H(A,\xi)\) is an isomorphism for every \(\xi\in\mathbb D(e)\). It is a basic localizer \cite[Proposition~3.7, p.~620]{Cisinski2008}.

\subsection*{The square of a covering}

Let \(\Psi\) be the ordered set \(a\leftarrow0\to b\), and let \(Q\) be the ordered set \([1]\times[1]\), which is obtained from \(\Psi\) by adding a largest element~\(1\). We write \(k\colon\Psi\to Q\) for the inclusion. An object \(\gamma\) of \(\mathbb D(Q)\) is a square, with arrows \(\gamma_1\to\gamma_a\to\gamma_0\) and \(\gamma_1\to\gamma_b\to\gamma_0\). It is cartesian if \(\gamma\to k_*k^*\gamma\) is an isomorphism.

A category \(X\) that is the union of two sieves \(U\) and \(U'\) is the same thing as a category \(X\) with a functor to~\(\Psi\): one sends the objects of \(U\cap U'\) to~\(0\), the other objects of \(U\) to \(a\) and the other objects of \(U'\) to~\(b\). Then \(X/a=U\), \(X/b=U'\) and \(X/0=U\cap U'\).

\emph{The replacement on manuscript p.~7.}
The fibers of \(\varphi\) over \(a,b\) are the two differences of the sieves. To have the sieves themselves as fibers, form the split opfibration
\[
  \overline\varphi\colon\overline X\longrightarrow\Psi,\qquad
  \overline X=\int_{s\in\Psi}X/s ,
\]
using postcomposition. An object is a pair \((s,x)\) with \(\varphi(x)\le s\). Its arrows to \((t,y)\) are the arrows \(x\to y\) of \(X\) if \(s\le t\), and there are none otherwise. The chosen lifts of \(s\le t\) keep \(x\) fixed.

The arrow on scan~45 goes \emph{from} \(X\) to \(\overline X\). It is the functor \(\alpha\) giving \(x\) its least possible tag \(\varphi(x)\). Write \(q\) for the functor forgetting the tag. Then
\[
 \alpha\dashv q,\quad q\alpha=\id_X,\qquad
 \alpha q(s,x)=(\varphi(x),x)\longrightarrow(s,x).
\]
Indeed \(x\to y\) forces \(\varphi(x)\le\varphi(y)\le t\) for every tag \(t\) of \(y\). This proves the adjunction and shows that \(\alpha\) is fully faithful. The unit and counit exhibit a homotopy equivalence of nerves. The augmentation \(q\) is natural for maps of covers. If a map \(f\) carries an object into the intersection from outside it, the two choices of tag are related by \(0\to a\) or \(0\to b\), giving a comparison \(\alpha' f\to\overline f\alpha\). Compare \cite[Part~A.1]{ReverseNovember}, \cite[\S6, two opens]{AstraSquares105} and \cite[Proposition~22.24, pp.~1574--1575]{TomeVIB}.

\begin{proposition}\label{prop:vi5-mayer-vietoris}
Let \(\varphi\colon X\to\Psi\) be a functor and \(\xi\in\mathbb D(X)\). There is a cartesian square in \(\mathbb D(Q)\) with the corners \(H(X,\xi)\), \(H(X/a,\xi)\), \(H(X/b,\xi)\) and \(H(X/0,\xi)\). If \(\varphi\) is proper for \(W_{\mathbb D}\), for instance an opfibration, one can replace \(X/s\) by the fiber \(X_s\) for \(s=0,a,b\).
\end{proposition}
\sourcecredit{\citet[scans~43--49]{GrothCote105}. The assertion on opfibrations is the first half of the tentative principle on scans~48 and~49. The second half, that the square is also cocartesian, becomes the axiom Der~6 below. For the exact sequence of Mayer and Vietoris to which it leads in stable derivators see \citet[Theorem~6.1]{GrothPontoShulman2014}.}

\begin{proof}
Let \(\psi=k\varphi\). The square \(\psi_*\xi=k_*(\varphi_*\xi)\) is cartesian, and its value at \(s\in Q\) is \(H(X/s,\xi)\), where \(X/1=X\). The three arrows into \(1\) induce restrictions from \(X\) to \(X/s\), by functoriality of the comma formula. For the cover the four categories are therefore the original ones, even without replacing \(X\).

For the last assertion take properness with respect to \(W_{\mathbb D}\) as in Section~\ref{sec:vi5-cohom-classes-cat}. Here is the argument for the coefficient \(\xi\), following the transposition in \cite[Lemma~3.6 and Propositions~3.7, 3.12]{Cisinski2008}. Write \(i\colon X_s\to X/s\) for the inclusion. For every object \(v\) of \(X/s\), properness means that \(v\backslash i\to e\) belongs to \(W_{\mathbb D}\). In the case of an opfibration the chosen lift from \(v\) gives an initial object there \cite[Lemma~2.3]{Cisinski2008}. See also \cite[Proposition~1.24, p.~332]{Groth2013} after taking opposites. Here a lift from \(v=(x,\varphi(x)\to s)\) means a cocartesian lift of the indicated arrow with source \(x\).

For \(M\in\mathbb D(e)\), consider the counit
\[
 i_!(M_{X_s})\longrightarrow M_{X/s}.
\]
At \(v\) this is \(p_!p^*M\to M\) for \(p\colon v\backslash i\to e\), by the pointwise formula in presheaf variance. It is an isomorphism for all \(M\) because the right adjoint comparison is \(\id\to p_*p^*\), invertible by the preceding condition. Indeed \(p_!p^*\) is left adjoint to \(p_*p^*\), and transposing the counit gives this unit. Thus the counit is invertible by (Der~2). Mapping from it to the restriction of \(\xi\) and using adjunction gives the claimed comparison by Yoneda. This also applies to ordinary properness with respect to \(W_\infty\), since \(W_\infty\subseteq W_{\mathbb D}\) \cite[Corollary~3.10]{Cisinski2008}.
\end{proof}

\emph{On which category are the coefficients given?}
The margin of scan~46, manuscript p.~9, extends the calculation beyond constant coefficients. The mark over \(X\) is difficult to decide, both in the square and in the margin. The distinction affects the comparison by \(\alpha\). GPT-6 Astra (OpenAI, ChatGPT Pro mode) distinguished the two coefficient questions. GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max) read scans~45--47 again on 18~November 2026. Compare \cite[\S6, coefficients]{AstraSquares105}.

For any \(\xi\in\mathbb D(X)\) we have
\[
 H(X,\xi)\xrightarrow{q^*} H(\overline X,q^*\xi)
                  \xrightarrow{\alpha^*}H(X,\xi).
\]
The composite is the identity. Since we use presheaves, the adjunction on coefficients is \(\alpha^*\dashv q^*\). In fact \(q^{\op}\dashv\alpha^{\op}\), and restriction reverses the functors of this last adjunction. The functor \(\alpha^*\) sends a constant diagram to the same constant diagram. Taking maps from these diagrams proves by adjunction that the first arrow is invertible, and hence so is the second.

More precisely, \(q^*\) is fully faithful, since \(\alpha^*q^*=\id\) with identity counit. An object \(\eta\in\mathbb D(\overline X)\) is in its essential image exactly when it inverts the two changes of tag
\[
  (0,x)\longrightarrow(a,x),\qquad (0,x)\longrightarrow(b,x)
              \qquad(x\in U\cap U').
\]
Indeed these and identities are the components of \(\alpha q\to\id\). They give the unit \(\eta\to q^*\alpha^*\eta\), which is invertible if and only if its components are, by (Der~2). Thus locally constant coefficients on \(\overline X\) descend, as do all systems satisfying just the indicated test. Compare the discussion of this cover in Chapter~22 of Tome~VI.B.

For general \(\eta\) the square on \(\overline X\) is still cartesian. Its corner \(H(\overline X,\eta)\) need not be \(H(X,\alpha^*\eta)\). For \(X=U=U'=e\) we have \(\overline X=\Psi\), and \(\alpha\) picks \(0\). Give a presheaf of sets the value a singleton at \(0\) and a two-element set at each of \(a,b\). It has four global sections and its restriction has one \cite[\S6, coefficients]{AstraSquares105}. With the empty set at the two ends it has no global sections at all. The passage crossed out at the top of scan~47 concerns locally constant coefficients. The adjunction handles that case without any assumption that proper direct images in general preserve local constancy. Indeed \(\{1\}\hookrightarrow[1]\) is an opfibration, but the direct image of the constant two-element set takes the values a singleton at \(0\) and two elements at \(1\) \cite[Part~A.20]{BisiteMaps105}.

\subsection*{An edge that is an isomorphism}

In order to deduce the excision from this square one needs a property of cartesian squares, which he proposes on scan~46 either to prove or to impose as an axiom.

\begin{lemma}\label{lem:vi5-square-edge}
Let \(\gamma\) be a square in a derivator. If \(\gamma\) is cartesian and \(\gamma_b\to\gamma_0\) is an isomorphism, then \(\gamma_1\to\gamma_a\) is an isomorphism. If \(\gamma\) is cocartesian and \(\gamma_1\to\gamma_a\) is an isomorphism, then \(\gamma_b\to\gamma_0\) is an isomorphism.
\end{lemma}
\sourcecredit{\citet[Proposition~3.12(2), pp.~348--349]{Groth2013} and its dual.}

On scan~51 he considers the retraction \(\rho\) of \(\Psi\) onto \(\{0,a\}\) sending \(b\) to \(0\). In the second reading by GPT-6.2 Astra, the word for properness before the fiber calculation may be crossed out. We check the calculation separately. In the following correction properness refers to \(W_\infty\).

\begin{correction}\label{corr:vi5-retraction-properness}
The functor \(\rho\) is smooth but not proper. Still, if \(\xi\in\mathbb D(\Psi)\) is an object for which \(\xi_b\to\xi_0\) is an isomorphism, then \(\xi\) is isomorphic to \(\rho^*\iota^*\xi\), where \(\iota\) is the inclusion of \(\{0,a\}\) in~\(\Psi\).
\end{correction}
\sourcecredit{\citet[scan~51]{GrothCote105}.}

\begin{proof}
Indeed \(\rho\) is a fibration. For the only nonidentity base arrow \(0\to a\) the lift with target \(a\) is \(0\to a\), cartesian by inspection. On the other hand there is no lift of this arrow with \emph{source} \(b\). The corresponding comma category is empty, which excludes properness for \(W_\infty\). For the direct image the difference already appears on sets. The category \(\Psi/a\) for \(\rho\) is \(\Psi\), whereas the fiber is the point \(a\). Thus the comparison is
\[
  \xi_a\times_{\xi_0}\xi_b\longrightarrow \xi_a,
\]
which in the two-element example above has four elements on the left and two on the right \cite[\S7, strengthened excision]{AstraSquares105}.

The functor \(\iota\) is left adjoint to \(\rho\). The natural transformation \(\iota\rho\to\id\) defines an arrow \(\xi\to\rho^*\iota^*\xi\). At \(0\) and at \(a\) it is the identity, and at \(b\) it is \(\xi_b\to\xi_0\). So it is an isomorphism by (Der~2).
\end{proof}

To finish the cartesian case let \(\eta=\iota^*\xi\) and extend \(\rho\) to the projection \(Q\to\{0,a\}\) taking \(1\) to \(a\). The pullback of \(\eta\) to \(Q\) is cartesian. Indeed the missing comparison is
\[
  \eta_a\simeq H(\{0,a\},\eta)\longrightarrow H(\Psi,\rho^*\eta),
\]
an isomorphism by \(\iota\dashv\rho\), just as for \(\alpha\dashv q\) above. Hence \(k_*\xi\) is this pullback, and its edge \(1\to a\) in the presheaf diagram is invertible. Duality gives the cocartesian assertion.

 By the lemma and Proposition~\ref{prop:vi5-mayer-vietoris}, \(U\to X\) belongs to \(W_{\mathbb D}\) if \(U\cap U'\to U'\) does (compare \cite[p.~436]{Hua2026OpenProblems}). For the converse one would like to conclude from an isomorphism \(\gamma_1\to\gamma_a\) in a cartesian square that \(\gamma_b\to\gamma_0\) is one. In general this is false. For sets, a fiber product with \(\gamma_a=\varnothing\) is empty for every map \(\gamma_b\to\gamma_0\). On scan~47 he remarks that the conclusion would be right if the square were cocartesian too.

\subsection*{The axiom Der~6}

So he looks for an axiom. The first version, Der~6, says that the squares of Proposition~\ref{prop:vi5-mayer-vietoris} are also cocartesian if \(X\) is opfibered over~\(\Psi\). For Der~6\('\) he uses fibrations over the opposite corner and left extension, with a restriction on coefficients explained below. Allowing arbitrary coefficients there gives the first statement for the opposite derivator. The final version, which he calls ``l'axiome g\'eom\'etrique'', says that a square in \(\mathbb D(Q)\) is cartesian if and only if it is cocartesian (scan~50).

\begin{theorem}\label{thm:vi5-der6}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A derivator satisfies the first version if and only if every cartesian square is cocartesian, and it satisfies the second one, for arbitrary coefficients, if and only if every cocartesian square is cartesian. If this is so for \(\mathbb D\), then it is so for the derivator \(\mathbb D(I\times-)\) for every small category~\(I\). Neither provisional axiom implies the other, even if the one that fails is tested only on constant coefficients.
\item Suppose that \(\mathbb D(e)\) has an object that is initial and final. The final version of Der~6 holds if and only if the functor \(\Omega\) of Proposition~\ref{prop:vi5-long-sequence} is an equivalence. If moreover \(\mathbb D\) is strong, the categories \(\mathbb D(I)\) are then triangulated in a canonical way.
\item The derivator of an \(\infty\)-category \(\mathcal C\) with all limits and colimits satisfies the final version of Der~6 if and only if \(\mathcal C\) is equivalent to \(\mathcal E_{/V}\) for a stable \(\infty\)-category \(\mathcal E\) with all limits and colimits and an object \(V\) of~\(\mathcal E\).
\end{enumerate}
\end{theorem}
\sourcecredit{Scans~49--51 of cote~105 \cite{GrothCote105}. For (a) compare \cite[Proposition~36.1, p.~2220]{TomeVIB}. (b) \citet[Theorem~4.16, p.~365]{Groth2013} and \citet[Theorem~7.1]{GrothPontoShulman2014}; more conditions that are equivalent to them are given by \citet{Groth2016} and \citet{RahnShulman2021}. (c) \cite[Theorem~36.3, p.~2222]{TomeVIB}.}

\begin{proof}
We prove~(a). The identity of \(\Psi\) is an opfibration. So for the first version the squares \(k_*\xi\) with \(\xi\in\mathbb D(\Psi)\) have to be cocartesian, and these are all cartesian squares. The second version is dual. A square in \(\mathbb D(I\times Q)\) is cartesian or cocartesian if and only if its value at every object of \(I\) has this property \cite[Corollary~3.14, p.~350]{Groth2013}. Evaluation at \(i\in I\) in the independent variable commutes with the extensions, and the evaluations jointly detect isomorphisms. Conversely, if \(I\) has an object, take the test constant in that variable and evaluate there. When \(I\) is empty all the comparisons are invertible by (Der~1).

Consider the derivator of the complexes of abelian groups with cohomology in degrees \(\le0\), as a full subcategory of the derived category. This subcategory is stable under homotopy direct limits. So a cocartesian square is also cocartesian in the derived category, hence it is cartesian there, and then also in the subcategory. The square with the corners \(\gamma_1=\gamma_a=\gamma_b=0\) and \(\gamma_0=\Z\) is cartesian in the subcategory, because the fiber product of \(0\to\Z\leftarrow0\) in the derived category is \(\Z[-1]\), whose cohomology in degrees \(\le0\) is zero. It is not cocartesian. So the second version does not imply the first, and the opposite derivator shows that the first does not imply the second.
\end{proof}

\emph{Constant coefficients in the provisional axioms.}
There is a difference between the two pages. On scan~49 the coefficient is arbitrary. On scan~50 Grothendieck writes constant, and even locally constant. The identity opfibration argument uses arbitrary coefficients. With the narrower quantifiers the shifts still follow by evaluation, since evaluation preserves constancy and detects isomorphisms. Here local constancy in the square test refers to the arrows of the indexing category over the corner, with values in the shifted derivator.

Independence also holds with the restriction on p.~14. To see the extra point needed in the proof, take the split opfibration for the span
\[
                    e\longleftarrow \{x,y\}\longrightarrow e
\]
with middle category discrete. In the connective example of the proof take the constant coefficient \(\Z[0]\). The maps from the two ends into the middle are both the diagonal \(\Z\to\Z^2\). Their pullback in the connective category is \(\Z\) with identity projections. Indeed the ordinary derived pullback is computed by the complex
\[
             \Z\oplus\Z\longrightarrow\Z^2,\qquad
             (m,n)\longmapsto(m-n,m-n),
\]
in degrees \(0,1\), and connective truncation keeps just the diagonal kernel. The pushout of the identity projections is \(\Z\), whose comparison with \(\Z^2\) is the diagonal. Thus the first axiom fails even for a constant coefficient, although the second holds for every coefficient. Passage to the opposite derivator gives the first axiom for all coefficients and failure of the second already for a constant coefficient.

There are also failures of both axioms in the same example, the derivator of spaces \cite[\S7, strengthened excision]{AstraSquares105}. For the first take the middle category empty, both ends \(e\), and constant coefficient the two-point set \(K\). The pullback is \(K\times K\) over a point. The homotopy pushout of the projections is the graph with one edge for each pair joining the two copies of \(K\), a circle. For the second take the opposite of the opfibration with middle category \(\{x,y\}\) and use the constant point. The pushout of the two maps from the two-point space to a point is a circle. The corresponding pullback is its loop space, with components indexed by \(\Z\). This also explains why the change of coefficients on p.~14 cannot rescue the second axiom in spaces.

He is convinced that the other axioms do not imply this one, and he does not see how one of Der~6 and Der~6\('\) could imply the other, except in the presence of a duality (scans~49 and~50). In both points he is right. On scan~51 he adds that the axiom has to be imposed on the derivators \(\mathbb D(I\times-)\) too, and we see that this is not necessary.

\subsection*{Squares of homotopy types}

On scan~52 Grothendieck considers two assertions about \(\Hot\). Every cocartesian square should be cartesian, and a cartesian square should be cocartesian precisely when the images of \(\pi_0(\xi_a)\) and \(\pi_0(\xi_b)\) cover \(\pi_0(\xi_1)\). Here and in the rest of the section we index the \emph{arrows} as on this sheet, from \(\xi_0\) through \(\xi_a,\xi_b\) to \(\xi_1\). This interchanges the roles of \(0,1\) in the preceding presheaf convention. In the margin he withdraws the assertion and considers \(\xi_1=e\). Would one of \(\xi_a,\xi_b\) then have to be contractible for the square to be both cartesian and cocartesian?

\begin{proposition}\label{prop:vi5-squares-hot}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The square with \(\xi_0=S^1\), \(\xi_a=\xi_b=e\) and \(\xi_1=S^2\) is cocartesian and not cartesian.
\item A cartesian square is cocartesian if and only if for every point \(t\) of \(\xi_1\) the join of the homotopy fibers of \(\xi_a\to\xi_1\) and \(\xi_b\to\xi_1\) over \(t\) is contractible.
\item Let \(A\) and \(B\) be non-empty. The cartesian square with \(\xi_0=A\times B\), \(\xi_a=A\), \(\xi_b=B\) and \(\xi_1=e\) is cocartesian if and only if the tensor product of the reduced chain complexes of \(A\) and \(B\) over \(\Z\) is acyclic. This is the case for the real projective plane \(A\) and the space \(B\) that is obtained from a circle by attaching a disc along a map of degree~\(3\), and neither of them is contractible.
\end{enumerate}
\end{proposition}
\sourcecredit{Scan~52 of cote~105, manuscript p.~16 \cite{GrothCote105}. For (b) see \citet[Theorem~47, pp.~260--261]{Mather1976} for connected spaces. For (c) compare \cite[Counterexample~36.22, pp.~2240--2241]{TomeVIB} for connected factors. The argument below permits disconnected factors.}

\begin{proof}
(a) Use the suspension square, including the homotopy between the two constant maps supplied by the suspension coordinate. The homotopy pullback is \(\Omega S^2\), and \(\pi_2(\Omega S^2)=\pi_3(S^2)=\Z\), whereas \(\pi_2(S^1)=0\).

(b) Pull back the comparison to a point \(t\) of the target. Homotopy pushouts of spaces are preserved by this base change \cite[Theorem~25, p.~240]{Mather1976}. Indeed one can first replace the target by a Kan complex and pull back along a fibration representing \(t\). This pullback preserves weak equivalences by right properness, and preserves colimits and monomorphisms, so it preserves a pushout computed after replacing the two legs by cofibrations. Cartesianity identifies the resulting span with
\[
 F_a\longleftarrow F_a\times F_b\longrightarrow F_b,
\]
with its two projections, where \(F_a,F_b\) are the homotopy fibers over \(t\). Its double mapping cylinder is their join. This description also specifies the convention for empty fibers. If just one is empty, the result is the other one. If both are empty, the result is empty. The comparison is an equivalence precisely when all its homotopy fibers are contractible. In particular two two-point sets over a point satisfy the condition on components, but the join is the four-edge circuit.

(c) Use CW models and choose vertices \(a,b\). In the join collapse
\(A*\{b\}\cup\{a\}*B\). The two cones meet in an interval, so this is a contractible subcomplex. The quotient is \(\Sigma(A\wedge B)\). The relative cellular complex of the product modulo the wedge is the tensor product of the two complexes relative to the chosen vertices \cite[Proposition~3B.1, pp.~269--271]{Hatcher2002}. This gives the asserted homology test with the degree shifted by one. The complexes are free and bounded below.

If both spaces are disconnected, the tensor product has nonzero \(H_0\), since both reduced groups in degree zero are nonzero free abelian groups. Otherwise the smash is path connected. For example, a path from any point of \(A\) to \(a\), with the other coordinate fixed, gives a path to the basepoint. Thus in the acyclic case the suspension is simply connected as well, so it is contractible \cite[Corollary~4.33, pp.~367--368]{Hatcher2002}. In the example the reduced cellular differentials are multiplication by \(2\) and by \(3\) from degree two to degree one. Each integer acts by a null-homotopic endomorphism of the tensor product, using the degree-one homotopy on the corresponding factor with the tensor sign. Their difference acts by the identity. Neither factor is contractible, since the first homology groups are \(\Z/2\) and \(\Z/3\).
\end{proof}

The condition on \(\pi_0\) says only that the two homotopy fibers over \(t\) are never both empty. How far a cocartesian square is from being cartesian is described by the theorem of Blakers and Massey \cite{BlakersMassey1952}: if the homotopy fibers of \(\xi_0\to\xi_a\) are \(p\)-connected and those of \(\xi_0\to\xi_b\) are \(q\)-connected, then those of the arrow from \(\xi_0\) to the fiber product of \(\xi_a\) and \(\xi_b\) over \(\xi_1\) are \((p+q)\)-connected \cite[Section~4.3]{AnelBiedermannFinsterJoyal2020}. What holds without restrictions for homotopy types is a statement on cubes. If in a homotopy coherent cube the upper and the lower face are cocartesian and the two vertical faces meeting at the source edge are cartesian, then the other two vertical faces are cartesian \cite[Theorem~18, p.~235]{Mather1976}.

\subsection*{Three conditions on a map of squares}

As before, \(\xi_0\) is the source of a square \(\xi\) and \(\xi_1\) its target. For a morphism \(f\colon\xi\to\eta\) between two squares he considers the conditions a) that \(f_0\) is an isomorphism, b) that \(f_1\) is an isomorphism, and c) that \(f_a\) and \(f_b\) are isomorphisms. The axiom Der~8 on scan~52, which he calls ``lemme des cinq'', says that two of them imply the third if the squares are cartesian and cocartesian. He asks himself whether it is reasonable to require that a) and b) imply~c).

\begin{proposition}\label{prop:vi5-der8}
In every derivator b) and c) imply a) for cartesian squares, and a) and c) imply b) for cocartesian squares. If \(\mathbb D\) satisfies the final version of Der~6, then a) and b) imply c) for cartesian squares. In general a) and b) do not imply c) for squares that are cartesian and cocartesian.
\end{proposition}
\sourcecredit{Cote~105, scan~52, manuscript p.~16 \cite{GrothCote105}. In the stable case the Mayer--Vietoris square uses the maps \((u,-v)\) and \([j,k]\), where \(u,v\) issue from the first vertex and \(j,k\) end at the last \cite[Theorem~6.1, pp.~283--288]{GrothPontoShulman2014}. Compare \cite[\S7, third cube implication]{AstraSquares105}. For the proof by passage to the pointed derivator and for the pentagon see \cite[Proposition~36.5, pp.~2223--2224]{TomeVIB}.}

\begin{proof}
The restriction here is to the \emph{coherent} diagram of three corners. Indeed the inclusion \(k\) is fully faithful. The counit \(k^*k_*\to\id\) is invertible by the pointwise formula, since at a vertex of the smaller diagram the indexing category for the limit has an initial object (in the opposite convention of this section). Thus \(k_*\) is fully faithful, with essential image the cartesian squares. This recovers the morphisms too, provided we keep morphisms of the coherent diagrams as in Section~\ref{sec:vi5-derivator-dossiers}. So the first assertion follows from (Der~2), and the second is dual.

For the third implication one can use the sum argument even in the absence of a zero object. Write \(S=\xi_0\), \(A=\xi_a\), \(B=\xi_b\), \(T=\xi_1\). Denote the two legs by \(u,v\) and the maps to \(T\) by \(j,k\). We shall use the square
\[
 \begin{tikzcd}[column sep=large]
  S\amalg S \arrow[r,"{u\amalg v}"] \arrow[d,"\nabla"'] &
  A\amalg B \arrow[d,"{[j,k]}"] \\
  S \arrow[r,"{ju=kv}"'] & T .
 \end{tikzcd}
\]
Here \(\nabla\) is the fold. The square is cocartesian, functorially in the original cocartesian square.

Here are the Kan extensions that give this assertion. We write indexing arrows in the direction of the maps, thus using \(\mathcal H\) of the beginning of the section. Duplicate the source of the span and use the diagram
\[
  A\longleftarrow S_a\longrightarrow S
       \longleftarrow S_b\longrightarrow B ,
       \qquad S_a=S_b=S .
\]
This is restriction along the functor \(r\) that contracts the two inner edges. Its colimit is still \(T\). Indeed the counit \(r_!r^*\to\id\) is invertible. At the middle vertex the indexing category has the central copy as final object. Over \(a\) it consists of the same three vertices and the arrow out to \(A\). One may omit \(S_b\), since the inclusion of what remains has a left adjoint sending \(S_b\) to the central vertex. The resulting pushout along an identity gives \(A\), by Lemma~\ref{lem:vi5-square-edge}. The calculation over \(b\) exchanges the two arms. This proves the claim by the pointwise formula and (Der~2).

Now project the same five vertices to a span, grouping \(S_a,S_b\) at its source, \(A,B\) at one end and \(S\) at the other. This is a discrete opfibration. Each source object has a unique lift out along each arm. Left Kan extension takes sums in its discrete fibers, and the two maps are the sum of the legs and the fold. Composition of left Kan extensions gives the displayed pushout.

Adjoin a terminal object \(E\) to the top row by right Kan extension and complete the right square by left Kan extension. This gives
\[
 \begin{tikzcd}
 S\amalg S \arrow[r] \arrow[d,"\nabla"'] & A\amalg B \arrow[r] \arrow[d] & E \arrow[d]\\
 S \arrow[r] & T \arrow[r] & L .
 \end{tikzcd}
\]
The outer rectangle is cocartesian by pasting. Consequently a map of such diagrams invertible at \(S\) is invertible at \(L\) by the second implication of the proposition. If it is invertible also at \(T\), apply the first implication to the right square, which is cartesian by final Der~6. This gives invertibility at \(A\amalg B\). All constructions act on morphisms of coherent squares. We have taken no cone of an arbitrary morphism in that category and need no lifting axiom (Der~5).

When \(E=0\) the outer pushout is \(\Sigma S\). Indeed one can compute it by the same five-object diagram with the two ends zero, using that \(0\amalg0=0\). This gives the square with corners \(A\amalg B,T,0,\Sigma S\) used in the pointed argument. Each summand map is then a retract of the sum map.

For general \(E\), adjoin \(E\) to the sum. The map on \(E\amalg A\) is a retract of the map on \(E\amalg A\amalg B\), by sending \(B\) to \(E\), and similarly for \(B\). To recover \(A\), form the diagram
\[
 \begin{tikzcd}
 \varnothing \arrow[r] \arrow[d] & E \arrow[d] \\
 A \arrow[r] \arrow[d] & E\amalg A \arrow[d] \\
 E \arrow[r] & E\amalg E .
 \end{tikzcd}
\]
Start with the coherent arrow \(A\to E\) supplied by right Kan extension. Adjoin the initial object above \(A\) by left Kan extension, with a separate copy of \(E\) at the top right. Fill the second column below it by left Kan extension. The top square and the outer rectangle are cocartesian by the pointwise formula. Indeed at the bottom right the inclusion omitting \(A\) from the indexing category has a left adjoint sending \(A\) to the lower \(E\). So the bottom square is cocartesian by pasting, and hence cartesian. Invertibility at \(E\amalg A\) now implies invertibility at \(A\). The same proof works at \(B\).

Let \(N\) be the ordered set with the elements \(0<a<b<1\) and \(0<c<1\), where \(c\) is not comparable with \(a\) and~\(b\). It has all infima and suprema, so the categories \(\uHom(I,N)\) form a derivator. The squares \((0,a,c,1)\) and \((0,b,c,1)\) are cartesian and cocartesian, because \(\inf(a,c)=\inf(b,c)=0\) and \(\sup(a,c)=\sup(b,c)=1\). The morphism from the first to the second satisfies a) and~b), but \(a\ne b\).
\end{proof}

\subsection*{Two axioms for weak equivalences}

At the end he translates the result into properties of a class \(W\) of functors. Let
\[
  X_a\xleftarrow{i_a}X_0\xrightarrow{i_b}X_b
\]
be functors between small categories, and let \(\mathcal X\) be the category with the fibers \(X_a\), \(X_0\) and \(X_b\) that is fibered over the ordered set \(\Phi=(a\to0\leftarrow b)\) by means of \(i_a\) and~\(i_b\). It is a model of the homotopy pushout of the diagram. We write \(i'_b\colon X_a\to\mathcal X\) and \(i'_a\colon X_b\to\mathcal X\) for the inclusions of the fibers. A functor \(f\colon\mathcal X\to\mathcal X'\) over \(\Phi\) to a second category of this kind induces functors \(f_a\), \(f_0\) and \(f_b\) of the fibers. He considers the following axioms.
\begin{enumerate}[leftmargin=4.6em]
\item[(W7\,bis)] \(i_a\) belongs to \(W\) if and only if \(i'_a\) does.
\item[(W8\,bis)] If \(f\) is cartesian, then two of the conditions ``\(f\in W\)'', ``\(f_0\in W\)'' and ``\(f_a\in W\) and \(f_b\in W\)'' imply the third.
\end{enumerate}

The first condition of \(\mathrm{W8}\) bis deserves care. A mark below \(f\) on manuscript p.~17 leaves room for more than one transcription. We use the total functor, as in the lower corollary on p.~18 and the diagram on p.~17. Reading \(f_a\) in its place would give a different test. Compare
\[
  (e\leftarrow\{x,y\}\to e)\longrightarrow(e\leftarrow e\to e)
\]
with both end maps identities and the middle discrete. The proposed first and third tests with \(f_a\) pass, while \(H_0(f_0)\) is addition \(\Z^2\to\Z\). The source total has a four-edge circuit for nerve and the target a tree. Thus for integral homology the total and the middle tests fail together. This distinguishes the implications without settling the handwriting \cite[Part~A.3]{ReverseNovember}.

There is also a change of numbering. In \emph{Les D\'erivateurs}, XII, manuscript pp.~75--78, the edge comparison for two covering sieves is \(W(7\ \mathrm{bis})\), the cube comparison \(W(7)\), listing first the intersection, then the two pieces and finally the union \cite[\S V.2.1]{GrothendieckDerivateursXII}. In XVI, manuscript pp.~\(16'\)--\(18'\), compare \(\mathrm{Loc}(6'\mathrm{a,b})\) and \(\mathrm{Loc}(6\mathrm{a,b,c})\). The qualification on p.~\(17'\) reserves the short name \(\mathrm{Loc}(6)\) for a) and b) together \cite[\S3, pp.~12--13, notes~11--14]{GrothendieckDerivateursXVI}.

\begin{theorem}\label{prop:vi5-der6-der8-w7-w8}
Let \(W\) be a basic localizer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(i_a\) belongs to \(W\), so does \(i'_a\). If \(f_0\), \(f_a\) and \(f_b\) belong to \(W\), so does~\(f\).
\item For the usual weak equivalences the three other implications are false.
\item For a given \(W\) the axioms \textup{(W7\,bis)} and \textup{(W8\,bis)} are equivalent. They hold for the class \(W_{\mathbb Z}\) of the functors that induce isomorphisms on the integral homology, and every basic localizer for which they hold contains~\(W_{\mathbb Z}\). They hold for \(W_{\mathbb D}\) if \(\mathbb D\) is a derivator that satisfies the final version of Der~6.
\item If the two axioms hold for \(W\), they hold also if \(\mathcal X\) and \(\mathcal X'\) are only \(W\)-smooth over \(\Phi\) and \(f\) is an arbitrary functor over~\(\Phi\).
\end{enumerate}
\end{theorem}
\sourcecredit{Scans~52 and~53 of cote~105 \cite{GrothCote105}. For the comparison and (c) see \cite[Part~A, Claims~1--4]{ReverseNovember} and \cite[Proposition~22.8, Corollary~22.10 and 22.24--22.26]{TomeVIB}, especially pp.~1574--1577. For the question in the margin of scan~52 see (d). We follow the lower fork on scan~53. In the transcription the upper diagram has \(0\to b\), and the diagram beside the proper case has \(b\to0\). We keep \(\Phi=(a\to0\leftarrow b)\) throughout and use its opposite for the proper case.}

\begin{proof}
For use throughout the proof we describe the comparison with spaces. Theorem~\ref{thm:vi4-bl-dictionary} lets us test \(W\) on classifying spaces and realize a map, or a span, by a strict diagram of categories. We use \(W\) also for the corresponding class \(\overline W\) of maps of spaces. A pushout of spaces here means a homotopy pushout.

In the opfibered construction over \(\Psi\), the full subcategories with tags \(\{0,a\}\) and \(\{0,b\}\) are covering sieves with intersection \(X_0\). Every string of arrows lies in a sieve containing its last object. The nerve is therefore a union along a simplicial subset. On the first sieve send \(x\) of tag \(0\) to \(i_a x\) and act by the identity on \(X_a\). This retraction is left adjoint to the inclusion of \(X_a\). Its unit at \(x\) is the crossing arrow over \(0\to a\). Similarly for \(b\). We obtain a map of spans which is an equivalence at each vertex after realization. Thus the union computes the desired pushout with the indicated outer inclusions. For the fibered construction apply this to the opposite categories and reverse the simplices and their barycentric coordinates. The two composites from \(X_0\) to \(\mathcal X\) have natural transformations \emph{to} the inclusion of \(X_0\), as observed on scan~52. All these comparisons are natural for strict maps of spans.

For a cover \(X=U\cup V\) by full sieves, the pushout of \(|U|\leftarrow|U\cap V|\to|V|\) is \(|X|\) by the same nerve calculation. Conversely the two sieves of the preceding paragraph recover the span tests from those of covers. In particular a reverse implication for every span is equivalent to the corresponding one for covers. For arbitrary cartesian functors over \(\Phi\) we will use the functorial replacement in~(d).

(a) For \(s\in\Phi\) the inclusion of the fiber \(\mathcal X_s\) in \(s\backslash\mathcal X\) has an adjoint, because \(\mathcal X\) is fibered. If the functors \(f_s\) belong to \(W\), then so do the functors \(s\backslash\mathcal X\to s\backslash\mathcal X'\), and \(f\) belongs to \(W\) by the strong localization axiom for the opposite categories \cite[3.3.8(7) and Proposition~3.3.16]{Cisinski2006}. For the first assertion let \(\mathcal Y\) be the category that belongs to the diagram \(X_0=X_0\xrightarrow{i_b}X_b\). By what we have just seen the functor \(\mathcal Y\to\mathcal X\) that is given by \(i_a\) and by identities belongs to~\(W\). As in the proof of Proposition~\ref{prop:vi5-factorization-cat}(a) the inclusion \(X_b\to\mathcal Y\) is a composite of two functors that have adjoints. So \(i'_a\), which is the composite of \(X_b\to\mathcal Y\) and \(\mathcal Y\to\mathcal X\), belongs to~\(W\).

(b) Let \(P\) be the face poset of a triangulated Poincar\'e homology sphere with the interior of a single top simplex removed. Its realization is the subdivision of the remaining complex. Reattaching the simplex preserves the fundamental group and takes the fundamental class to a generator of relative degree-three homology. The exact sequence of the pair therefore gives \(\widetilde H_*(|P|,\Z)=0\). Recall the model of the sphere as the quotient of \(S^3\) by the binary icosahedral group \(\pi\) acting by multiplication. Thus \(\pi_1(|P|)=\pi\), which maps onto the icosahedral rotation group with central kernel \(\{\pm1\}\) \cite[p.~75]{Hatcher2002}. The rotation group is simple. Indeed transitivity on vertices, faces and edges gives the nonidentity conjugacy classes of sizes \(12,12,20,15\), from rotations about vertices through \(2\pi/5\) and \(4\pi/5\), face rotations and half-turns. No proper nonempty selection of those sizes sums with \(1\) to a divisor of \(60\).

For \(X_0=P\), \(X_a=X_b=e\) the total realizes the suspension of \(|P|\). It is simply connected by van Kampen and acyclic by suspension homology, hence contractible by \cite[Corollary~4.33]{Hatcher2002}. Thus \(i'_a\) is a usual weak equivalence and \(i_a\) is not. Map the span to \(e\leftarrow e\to e\). The total and both outer maps are usual weak equivalences and the middle map is not.

This same example gives covering sieves by adjoining two incomparable final cone points to \(P\), each with one incoming arrow from each old object. It pinpoints the limitation of Theorem~2 following Proposition~6 on manuscript p.~78 of XII \cite{GrothendieckDerivateursXII}. Mayer--Vietoris gives the integral homology comparison, but the suspension has lost the nontrivial fundamental group of the intersection. The proposed application to \(W_\infty\) requires a restriction. The implication of Proposition~6 itself stands.

For the other direction of the cube test choose a loop representing a noncentral element of \(\pi\). By simplicial approximation after subdivision it gives a functor \(\gamma\colon S\to P\) from a face poset of the circle. Its normal closure maps onto the rotation group by simplicity. The quotient of \(\pi\) by the normal closure is therefore a quotient of the center, hence abelian. It is trivial since \(\pi_{\mathrm{ab}}=H_1(|P|,\Z)=0\). Compare
\[
 (P\xleftarrow{\gamma}S\to e)\longrightarrow(e\leftarrow S\to e)
\]
by the identity on \(S\) and on the right. The first total realizes the homotopy cofiber of the loop and the second the suspension of the circle. Van Kampen now gives simple connectivity of both. The map between their cofiber sequences is the identity on the circle and a homology equivalence on \(|P|\to *\), hence a homology equivalence on the totals. By homological Whitehead, \(f\) and \(f_0\) are usual weak equivalences, whereas \(f_a\) is not.

\emph{A finite version.} The two-cone argument also occurs in the November commentary on XII by GPT-6 Astra and in Claude Fable~5.2's reading of Theorem~2. GPT-6 Astra (OpenAI, ChatGPT Pro) gave the following finite model \cite[Example~A.12 and Theorem~A.13]{TotalAstraCones}. Use the presentation complex of \citet[Example~2.38, p.~142]{Hatcher2002}, with one vertex, loops \(a,b\), and relations
\[
 a^5=b^3=(ab)^2 .
\]
The two cellular columns \((5,-3)\), \((-2,1)\) have determinant \(-1\). Yet \(a=(1\,4\,3\,2\,5)\), \(b=(1\,2\,3)\), composed from right to left, satisfy both relations since \(ab=(1\,5)(3\,4)\). The loop \(a\) is nontrivial and normally generates, since setting \(a=1\) gives \(b^3=b^2\). Use the inclusion of the face category of this loop in the last comparison. Its two endpoint arrows give a circle upon realization. The reading of scan~52 in \cite[\S7, scan~52]{AstraSquares105} exchanges \(3\) and \(5\). Exchanging the generators carries the common power to \((ba)^2\), conjugate to \((ab)^2\) by an element commuting with that power. The two presentations agree after this exchange.

Triangulate the two polygons for \(a^5b^{-3}\) and \(b^3(ab)^{-2}\) by joining each boundary vertex to the center, before cancellation. For a negative letter interchange the last two vertices of the triangle ordered from the center. This leaves \(3\) vertices, \(17\) edges and \(15\) triangles after identification. Use as arrows all increasing face injections, counting the two ends of a loop separately. Flags of these injections subdivide each simplex compatibly on its faces, so the nerve realizes the subdivided complex. There are \(3+3\cdot17+7\cdot15=159\) arrows including identities. The two cones together have \(37\) objects and \(159+2(35+1)=231\) arrows. In particular one cone is a sieve with one object outside it. Its comma category over that object is exactly the original category of \(35\) objects. The sieve inclusion is a usual weak equivalence but this comma category is not weakly contractible.

(c) First suppose \(\mathrm{W8}\) bis holds. In the comparison \(\mathcal Y\to\mathcal X\) of (a), the middle and the \(b\)-maps are identities. Thus the total map belongs to \(W\) exactly when \(i_a\) does. Since \(X_b\to\mathcal Y\) belongs to \(W\), this gives \(\mathrm{W7}\) bis. In the cover formulation Grothendieck compares the cover \(U,V\) of \(X\) with the cover \(X,V\) of \(X\), so that the union and \(V\) stay fixed. This is his Proposition~6.

Conversely, assume \(\mathrm{W7}\) bis. For a map of spaces \(u\colon A\to B\), write \(C(u)=B\amalg^h_A *\) with the indicated point. Apply the axiom to \(B\leftarrow A\to *\), using the comparison above and two out of three for the section and projection of the point. We get
\[
 u\in W\quad\Longleftrightarrow\quad C(u)\to *\text{ belongs to } W .
\]
This includes \(A=\varnothing\), when \(C(u)=B\amalg *\). For a based map the reduced cofiber has the same homotopy type, since we collapse just the path of basepoints in the mapping cylinder model.

In a pointed cofiber sequence \(A\to B\to C\), if any two terms are \(W\)-aspheric, so is the third. Indeed asphericity of \(C\) is equivalent by the formula to membership of \(A\to B\) in \(W\), and now one uses \(A\to B\to *\). In particular suspension preserves and reflects asphericity by the sequence \(A\to *\to\Sigma A\). A wedge of two pointed spaces is \(W\)-aspheric exactly when both are. Use the sequence \(A\to A\vee B\to B\) in one direction, and the two retractions in the other (Corollary~\ref{cor:vi4-bl-properties}(c)).

Let \(C_0,C_a,C_b,C_1\) be the cofibers of the four maps of spaces induced by a strict morphism of spans and its total map, in that order. They form a pointed pushout. Indeed first adjoin disjoint basepoints, then take pointed cofibers. The first operation is a left adjoint, and the second commutes with the pushout by interchange of colimits. The comparison at \(1\) uses the natural map of the double mapping cylinders described above. There is a pointed cofiber sequence
\[
 C_a\vee C_b\longrightarrow C_1\longrightarrow\Sigma C_0 .
\]
To see it, use based CW models and the cylinder on \(C_0\) with its basepoint interval collapsed. Collapsing the two ends together with \(C_a,C_b\) leaves the reduced suspension. By the preceding paragraph, two of the three tests imply the third. This proves \(\mathrm{W8}\) bis for strict maps. The passage to all cartesian functors, and even to arbitrary maps over the base, is given in~(d).

By Proposition~\ref{prop:vi4-bl-homology}(a), \(W_{\Z}\) is a basic localizer. The reduced homology sequence after adjoining disjoint basepoints gives the same cofiber criterion for \(W_{\Z}\), since \(\widetilde H_*(A_+)=H_*(A)\), including in degree zero. Opposite edges of a pushout have equivalent homotopy cofibers by pasting with the map to a point. Hence \(W_{\Z}\) satisfies \(\mathrm{W7}\) bis. If \(u\in W_{\Z}\), then \(C(u)\) is connected and acyclic. Its suspension is contractible by the argument of~(b). For every \(W\) satisfying \(\mathrm{W7}\) bis, desuspension and the cofiber criterion put \(u\) in \(W\). This proves the minimum assertion. It gives no classification of all such \(W\).

Finally consider \(W_{\mathbb D}\) with final Der~6. Realize the span by the opfibered category \(\overline{\mathcal X}\) over \(\Psi\). The comparison with the fibered convention preserves the outer inclusions, and \(W_{\mathbb D}\) contains \(W_\infty\). For every constant coefficient \(\xi\), Proposition~\ref{prop:vi5-mayer-vietoris} gives a cartesian and hence cocartesian square. Lemma~\ref{lem:vi5-square-edge} in its two directions says that \(H(X_a,\xi)\to H(X_0,\xi)\) is invertible just when \(H(\overline{\mathcal X},\xi)\to H(X_b,\xi)\) is. Testing all \(\xi\) gives \(\mathrm{W7}\) bis. For strict maps one can also apply Proposition~\ref{prop:vi5-der8} directly to these squares.

(d) Fix \(p\colon\mathcal X\to\Phi\). Smoothness relative to \(W\) implies that
\[
 j_s\colon\mathcal X_s\longrightarrow D_s=(s\downarrow p),\qquad
 x\longmapsto(x,\id_s)
\]
belongs to \(W\) for each \(s\) \cite[Definition~3.2.1]{Malt2005Book}. For a fibration it even has a right adjoint. Precomposition makes the \(D_s\) a strict span. An object of its fibered total \(\mathcal T\) is \((s,x,u\colon s\to p(x))\). The functor \(\epsilon\colon\mathcal T\to\mathcal X\) forgetting \(s,u\) is left adjoint to \(y\mapsto(p(y),y,\id)\), since a map \(v\colon x\to y\) forces the index arrow to be \(p(v)u\), and this arrow works. Hence \(\epsilon\in W\).

Any functor \(f\) over \(\Phi\) acts on \(x\) and keeps \(s,u\). It therefore gives a strict map of these spans and commutes with \(j_s\) and \(\epsilon\). Two out of three identifies all four membership tests, so the strict cube implication suffices. For the edge test the arrow in \(\Hot_W\) from the middle fiber to the \(a\)-fiber is represented by
\[
 \mathcal X_0\xrightarrow{j_0} D_0\longrightarrow D_a
       \xleftarrow{j_a}\mathcal X_a .
\]
For a fibration the cartesian lifts give the comparison with \(i_a\) by the counit of the fiber adjunction. Thus it suffices to test \(D_0\to D_a\) (Corollary~\ref{cor:vi4-bl-properties}(f)). The opposite edge factors as \(j_b\), inclusion into \(\mathcal T\), and \(\epsilon\). These are precisely the two tests for the strict span. Exchange \(a,b\) for the other pair.
\end{proof}

For the categories that are proper over \(\Psi\) the assertions follow by passing to the opposite categories. In particular the converse of the excision property from the beginning of this section holds for the homology equivalences, but not for the usual weak equivalences.

What if we use the upper drawing on scan~53? Over the chain \(a\to0\to b\) the same comma categories give
\[
  \mathcal X_b\cong D_b\longrightarrow D_0\longrightarrow D_a\cong\mathcal X .
\]
Indeed the only arrow out of \(b\) is its identity, and there is exactly one arrow from \(a\) to each object. The composite is the inclusion of the fiber at~\(b\). There is no longer a prescribed map from the middle fiber to that at~\(b\). We can still ask whether the second arrow belongs to \(W\) if and only if the composite does.

Even for integral homology neither implication holds. A split fibration gives \(X_b\xrightarrow{v}X_0\xrightarrow{u}X_a\). Pullback to \(a\) is right adjoint to the inclusion of \(X_a\), by the universal property of the cartesian arrows. It belongs to \(W\) and restricts to \(u\) and \(uv\) on the other two fibers. Precomposing \(D_0\to D_a\) with \(j_0\in W\) gives the inclusion of \(X_0\). Thus the tests are on \(u\) and \(uv\). Let \(D\) consist of two discrete points. For \(D\to e\xrightarrow{1} e\) only \(u\) passes. For \(e\to D\to e\) only \(uv\) passes. In each case the failing map induces addition \(\Z^2\to\Z\) on \(H_0\).
\sourcecredit{GPT-6 Astra (OpenAI, ChatGPT Pro mode) distinguished the two drawings on scan~53 \cite{GrothCote105}. The split examples are due to Codex (OpenAI, GPT-6.3 Astra, Ultra) in the work for Tome~VI.B.}
\section{Theories and pairs}
\label{sec:vi5-hot-pairs}

Half a year later Grothendieck begins to write down axioms (cote~117, scans~6--23 \cite{GrothCote117}). A ``th\'eorie (de variance) homotopique'' is a theory in the sense of Definition~\ref{def:vi5-derivator}, with covariant diagrams, and the properties that he requires have the numbers Hot~1 to Hot~7. In this section we treat the first three of them, the theories that come from a category with weak equivalences, and his question how the different pairs that define the same theory are related. The other axioms follow in Section~\ref{sec:vi5-hot-axioms}.

\subsection*{The first three axioms}

Hot~1 is the axiom (Der~1). Hot~2 and Hot~3 say that \(f^*\) has a left adjoint \(f_!\) and a right adjoint \(f_*\) for every functor~\(f\). On scan~10 the second displayed arrow of Hot~2 repeats the source and target of \(f^*\). For the left adjoint the direction is
\[
  f_!\colon\mathcal H(A)\longrightarrow\mathcal H(B),
  \qquad
  \Hom_{\mathcal H(B)}(f_!x,y)\simeq
  \Hom_{\mathcal H(A)}(x,f^*y).
\]
This accords with the covariance he specifies in the next line. He considers requiring this adjoint only for opfibrations. The word in the margin can be read as either \emph{non} or \emph{bon}. The argument below decides the question without depending on that reading.

\begin{proposition}\label{prop:vi5-hot2-opfibrations}
Let \(\mathcal H\) be a theory such that \(q^*\) has a left adjoint \(q_!\) for every opfibration \(q\). Then \(f^*\) has a left adjoint \(f_!\) for every functor \(f\colon A\to B\). If moreover the functors \(q_!\) commute with base change for all opfibrations, then \((f_!x)_b=\int_{A/b}x\) for \(x\in\mathcal H(A)\) and \(b\in B\).
\end{proposition}
\sourcecredit{Answers the question on scan~10 of cote~117.}

\begin{proof}
Let \(E\) be the category of the triples \((a,b,\alpha\colon f(a)\to b)\), let \(q\colon E\to B\) and \(r\colon E\to A\) be the projections, and let \(s(a)=(a,f(a),\id)\). Then \(q\) is an opfibration with the fibers \(A/b\), \(s\) is left adjoint to \(r\), and \(f=qs\). As \(\mathcal H\) is a \(2\)-functor, \(r^*\) is left adjoint to \(s^*\). So \(q_!r^*\) is left adjoint to \(s^*q^*=f^*\). By base change \((q_!y)_b\) is the integral of \(y\) over the fiber \(A/b\), and \(r^*x\) restricted to this fiber is the inverse image of~\(x\).
\end{proof}

So with the first part of the axiom Hot~4, which is the base change for opfibrations, one obtains the first formula of (Der~4). The property (Der~2), that isomorphisms can be recognized object by object, does not occur in cote~117. For the theories that come from pairs it is not automatic \cite[Counterexample~51.15, p.~2675]{TomeVIB}, and we will assume it where it is needed.

On scan~12 he defines the opposite of a theory \(\mathcal H\) by \(\mathcal H^\circ(A)=\mathcal H(A)^{\op}\). With this definition a natural transformation \(f\to g\) would give an arrow from \(g^*\) to~\(f^*\). One has to take \(\mathcal H^\circ(A)=\mathcal H(A^{\op})^{\op}\). Then the functors \(f_!\) and \(f_*\) are exchanged, as he says \cite[Definition~1.10, p.~325]{Groth2013}.

\subsection*{Theories that come from pairs}

As in Section~\ref{sec:vi5-why-derivators} let \(M\) be a category, \(W\) a class of arrows of \(M\) that contains the identities, and \(\mathcal H_{(M,W)}(A)\) the localization of \(\uHom(A,M)\) with respect to the class \(W_A\) of the natural transformations with components in~\(W\). In his first example \(M\) has all direct and inverse limits and \(W\) consists of the isomorphisms. Then \(\mathcal H_{(M,W)}(A)=\uHom(A,M)\), and \(f_!\) and \(f_*\) are the Kan extensions. In the margin of scan~14 he warns that Hot~1 is not clear for infinite sums. It can be false.

\begin{example}\label{ex:vi5-hot1}
For \(n\ge1\) let \(I_n\) be the ordered set \(0<1>2<3>\cdots\) with the elements \(0,1,\dots,n\). Let \(M\) be the sum of the categories \(I_n\) and \(W\) the set of all its arrows. For a countable discrete category \(A\) the functor \(\mathcal H_{(M,W)}(A)\to\prod_{n\ge1}\mathcal H_{(M,W)}(e)\) is not full. Indeed, in the target there is an arrow from the family of the elements \(0\in I_n\) to the family of the elements \(n\in I_n\). An arrow of \(\mathcal H_{(M,W)}(A)\) is represented by a finite chain of arrows of \(\prod_{n\ge1}M\), and a chain of length \(l\) does not join \(0\) to \(n\) in \(I_n\) if \(n>l\).
\end{example}

For finite sums Hot~1 is true for every pair. For an infinite family of categories \(A_i\) the functor \(\mathcal H(\coprod A_i)\to\prod\mathcal H(A_i)\) is full if and only if there is a number \(N\) such that, up to finitely many~\(i\), every arrow of \(\mathcal H(A_i)\) is a composite of at most \(N\) arrows and inverses of weak equivalences \cite[Theorem~5.1]{Zhang2026}; there is a similar criterion for its faithfulness \cite[Theorem~5.3]{Zhang2026}. If \(M\) is a model category, then Hot~1 to Hot~3 are true, by Theorem~\ref{thm:vi5-triangulation}(a).

\subsection*{Two pairs for the same theory}

A functor \(f\colon M\to M'\) with \(f(W)\subset W'\) induces a morphism of theories \(\mathcal H_{(M,W)}\to\mathcal H_{(M',W')}\). As he remarks on scan~16, it need not commute with the functors \(f_!\) and \(f_*\) of the two theories. In his first example it does so if and only if \(f\) commutes with direct, or with inverse, limits. On scan~18 he gives a sufficient condition for a functor to induce an equivalence.

\begin{proposition}\label{prop:vi5-special-adjunction-hot1}
Let \(W'\) contain the identities, and with two of the arrows \(u\), \(v\), \(vu\) also the third. Let \(f\colon M\to M'\) be a functor with a right adjoint \(g\), such that \(f^{-1}(W')=W\) and such that the arrow \(fg(X')\to X'\) belongs to \(W'\) for every object \(X'\) of~\(M'\). Then \(f\) and \(g\) induce inverse equivalences between \(\mathcal H_{(M,W)}(A)\) and \(\mathcal H_{(M',W')}(A)\) for every~\(A\). If \(W'\) does not satisfy the condition on \(u\), \(v\) and \(vu\), this can be false.
\end{proposition}
\sourcecredit{\citet[scan~18]{GrothCote117}. Under these conditions the simplicial localizations of \(M\) and \(M'\) are equivalent too, compare \citet[Lemma~1.7]{GurskiJohnsonOsorno2017}.}

\begin{proof}
Let \(v\colon X'\to Y'\) belong to \(W'\). In the commutative square that is formed by \(fg(v)\), \(v\) and the arrows \(fg(X')\to X'\) and \(fg(Y')\to Y'\), three arrows belong to \(W'\). So \(fg(v)\) does, and \(g(v)\in W\). For an object \(X\) of \(M\) the composite \(f(X)\to fgf(X)\to f(X)\) is the identity, and the second arrow belongs to \(W'\). So the first one does, and \(X\to gf(X)\) belongs to \(W\). The same is true for the functors \(\uHom(A,M)\rightleftarrows\uHom(A,M')\) and the classes \(W_A\) and \(W'_A\). Hence the two functors pass to the localizations, and the natural transformations \(\id\to gf\) and \(fg\to\id\) become isomorphisms.

For the last assertion let \(f\) be the inclusion of \(M=[1]\) in \(M'=[2]\), with the right adjoint \(g(0)=0\), \(g(1)=g(2)=1\), and let \(W'\) consist of the identities and of the arrows \(1\to2\) and \(0\to2\). Then \(W=f^{-1}(W')\) consists of the identities, and \(W^{-1}M=[1]\). But in \(W'^{-1}M'\) all arrows are invertible.
\end{proof}

On scan~20 he wants to have an overview of all pairs that define a given theory. If \((M_1,W_1)\) and \((M_2,W_2)\) are two of them, is there a third pair \((M,W)\) with functors \(M_1\to M\leftarrow M_2\) that respect the weak equivalences and induce the given isomorphism between the two theories? The answer is yes, and no third category is needed.

\begin{theorem}\label{thm:vi5-pairs}
Let \((M_1,W_1)\) and \((M_2,W_2)\) be pairs in which \(M_1\) and \(M_2\) are small, and let \(\mathcal H_1\) and \(\mathcal H_2\) be their theories. Suppose that they satisfy \textup{(Der~2)}. Let \(\overline W_2\) be the set of the arrows of \(M_2\) that become invertible in \(W_2^{-1}M_2\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pairs \((M_2,W_2)\) and \((M_2,\overline W_2)\) define the same theory.
\item Every morphism of theories \(\mathcal H_1\to\mathcal H_2\) is isomorphic to the one that is induced by a functor \(X\colon M_1\to M_2\) with \(X(W_1)\subset\overline W_2\). The category of these morphisms is equivalent to the full subcategory of \(\mathcal H_2(M_1)\) that consists of these functors.
\item If \(\mathcal H_1\) and \(\mathcal H_2\) are equivalent, then the \(\infty\)-categories that are obtained from \(M_1\) and \(M_2\) by inverting \(W_1\) and \(W_2\) are equivalent. The converse is false, already for finite ordered sets.
\end{enumerate}
\end{theorem}
\sourcecredit{Answers the question on scan~20 of cote~117. For the theories that are defined by \(\infty\)-categories the analogue of (b) and~(c) is due to \citet[Sections~5 and~6]{Arlin2020}. For cofibration categories, and in particular for model categories, the theory of a pair is determined by this \(\infty\)-category \cite[Theorem~3.33]{Lenz2018}; for other pairs see \cite[Chapter~30]{TomeVIB}.}

Here a morphism of theories is a family of functors \(\mathcal H_1(A)\to\mathcal H_2(A)\) with compatible isomorphisms for the functors~\(f^*\).

\begin{proof}
(a) Let \(F\to G\) be a natural transformation of functors \(A\to M_2\) with components in~\(\overline W_2\). By (Der~2) it becomes invertible in \(\mathcal H_2(A)\). So the localization with respect to \((W_2)_A\) is also the localization with respect to \((\overline W_2)_A\).

(b) By the lemma of Yoneda for \(2\)-functors the morphisms from the theory \(A\mapsto\uHom(A,M_1)\) to \(\mathcal H_2\) form a category that is equivalent to \(\mathcal H_2(M_1)\). The object \(X\) corresponds to the morphism \(F\mapsto F^*X\). The objects of \(\mathcal H_2(M_1)\) are the functors \(X\colon M_1\to M_2\), and \(F^*X=XF\). This morphism passes to the localization \(\mathcal H_1\) if and only if \(XF\to XG\) is invertible in \(\mathcal H_2(A)\) for every natural transformation \(F\to G\) with components in \(W_1\). By (Der~2) this means that \(X(w)\) is invertible in \(W_2^{-1}M_2\) for every \(w\in W_1\).

(c) Let \(L_1\) and \(L_2\) be the two \(\infty\)-categories. For every category \(A\) there is a functor from \(\mathcal H_i(A)\) to the homotopy category of \(\Fun(A,L_i)\), because in \(\Fun(A,L_i)\) an arrow is invertible if its components are. By~(b) an equivalence \(\mathcal H_1\to\mathcal H_2\) and its inverse are given by functors \(X\colon M_1\to M_2\) and \(Y\colon M_2\to M_1\). They induce functors \(x\colon L_1\to L_2\) and \(y\colon L_2\to L_1\). As \(YX\) is isomorphic to the identity in \(\mathcal H_1(M_1)\), the functor \(M_1\to L_1\) is isomorphic to its composite with \(YX\) in \(\Fun(M_1,L_1)\). Now \(\Fun(L_1,L_1)\) is the full subcategory of the functors \(M_1\to L_1\) that invert~\(W_1\). So \(yx\) is isomorphic to the identity of \(L_1\), and in the same way \(xy\) is isomorphic to that of~\(L_2\).

For the last assertion let \(C_n\) be the ordered set with the elements \(a_i\) and \(b_i\) for \(i\in\Z/n\) and with \(a_i<b_i\) and \(a_i<b_{i+1}\). For \(n\ge2\) its homotopy type is a circle. If all arrows are weak equivalences, then \(C_2\) and \(C_3\) define the same \(\infty\)-category, the homotopy type of the circle, and all arrows of the categories \(\mathcal H_i(A)\) are invertible, so (Der~2) holds. If the theories were equivalent, there would be functors \(X\colon C_2\to C_3\) and \(Y\colon C_3\to C_2\) such that \(XY\) can be joined to the identity of \(C_3\) by a chain of natural transformations. Then \(XY\) would induce an automorphism of the fundamental group of~\(C_3\). But the image of \(X\) has at most four elements, and the connected components of a proper subset of the hexagon \(C_3\) are contractible. So \(XY\) induces the zero map on the fundamental group.
\end{proof}

So \(M_1\xrightarrow{X}M_2\xleftarrow{\id}M_2\) with the class \(\overline W_2\) is what he asks for. In his examples \(M\) is not small. Then the theorem can be applied if the theories are defined, and are equivalent, on the categories of a larger universe. For combinatorial model categories this is not necessary. By a theorem of Renaudin every equivalence between their derivators comes from a chain of Quillen equivalences \cite[Th\'eor\`eme~3.3.2]{Renaudin2009}. If \(F\colon M\to N\) is a Quillen equivalence with the right adjoint \(G\), and if \(Q\) and \(R\) are functorial cofibrant and fibrant replacements in \(M\) and in \(N\), then the functors \(FQ\) and \(GR\) respect the weak equivalences and induce inverse equivalences between the theories. So the given equivalence is again induced by one functor \(M_1\to M_2\). Combinatorial model categories define exactly the derivators of small presentation \cite[Th\'eor\`eme~3.4.4]{Renaudin2009}. This is a partial answer to the question which theories are ``sp\'eciales'', as he calls those that come from a pair.

\subsection*{Complexes of sheaves}

The third example is the pair \((\Cat,W)\) of Theorem~\ref{thm:vi5-localizer-theory}. In the fourth one \(M\) is the category of the complexes of an abelian category \(\mathcal A\), and \(W\) is the class of the quasi-isomorphisms. If \(\mathcal A\) consists of the sheaves of \(k\)-modules on a topos \(\mathcal T\), then \(\uHom(A,\mathcal A)\) consists of the sheaves of \(k\)-modules on the topos of the functors \(A\to\mathcal T\), and \(f^*\) is the inverse image functor for a morphism of topoi. So it has a right adjoint \(Rf_*\) on the derived categories. On scan~21 of cote~117 he doubts whether a left adjoint exists, even for the point topos, then answers in the affirmative. His reason is that \(f_!\) on sheaves of sets exists and is left exact. He would therefore apply \(f_!\) term by term to complexes of abelian sheaves and pass to the derived categories.

There is a difficulty of reading at the turn from the left half of the sheet to the right. After ``quasi-isom.\ en'' the following word has been read both as ``isom'' and as ``itou'' (likewise). The tall stroke favors the second reading. Even the identity functor need not send a quasi-isomorphism to an isomorphism of complexes, as one sees by mapping a nonzero contractible complex to zero. To obtain an isomorphism \emph{in the derived category}, the termwise image need only be a quasi-isomorphism. It is this weaker requirement that matters here.

\begin{correction}\label{corr:vi5-sheaf-derived-left-kan}
Let \(f\colon A\to B\) be a functor between small categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a Grothendieck topos \(\mathcal T\) and a sheaf of rings \(k\) on it, the restriction \(f^*\) between the unbounded derived categories of diagrams of sheaves of \(k\)-modules has a left adjoint \(Lf_!\) and a right adjoint \(Rf_*\).
\item The functor \(f_!\colon\uHom(A,\Set)\to\uHom(B,\Set)\) is left exact if and only if the categories \(A/b\) with \(b\in B\) are filtered. In this case \(f_!\) is exact for the sheaves of \(k\)-modules on every topos, and \(Lf_!=f_!\).
\item If \(A\) is a group \(G\) with two elements and \(B=e\), then \(f_!\) does not respect quasi-isomorphisms between complexes of \(\Z[G]\)-modules.
\end{enumerate}
\end{correction}
\sourcecredit{\citet[scan~21]{GrothCote117}. For the injective model structure in~(a) see \citet[Theorem~2.2 and Corollary~2.3(a)]{Hovey1999Sheaves} and \citet[Proposition~3.13]{Beke2000}. Compare Cisinski and D\'eglise \cite[Theorems~1.2 and~1.7]{CisinskiDeglise2009}. In the injective structure the cofibrations are all monomorphisms. A descent structure gives another presentation with cofibrations generated by the inclusions of sphere complexes into disk complexes on the chosen generators. The weak equivalences are the same. In particular neither presentation makes the ordinary left Kan extension exact in~(c). For the filtered colimit implication in~(b) see \cite[I, 2.7 and~2.8]{SGA4} and \cite[Tag~03DB]{StacksProject}.}

\begin{proof}
(a) The sheaves of \(k\)-modules form a Grothendieck abelian category. Indeed, filtered colimits are exact, and on a small defining site the sheafified free \(k\)-modules on the representables form a family of generators, since maps from them test sections. By Theorem~\ref{thm:vi5-triangulation}(b), the diagram categories after localization form a derivator. Complexes of diagrams are diagrams of complexes, and a map of them is a quasi-isomorphism precisely when it is so at every object. The two adjoints therefore exist by (Der~3) of Definition~\ref{def:vi5-derivator}.

(b) Fix \(b\in B\). The value of \(f_!F\) at \(b\) is the colimit of \(F(a)\) over pairs \((a,s\colon f(a)\to b)\). Filteredness of the indexing category suffices by commutation of filtered colimits with finite limits in sets. For module sheaves the same colimits are exact. Thus termwise \(f_!\) preserves quasi-isomorphisms in this case. Since restriction does too, the unit and counit descend and still satisfy the triangle identities.

For the converse, write \(h_a=\Hom_A(a,-)\). By adjunction and Yoneda,
\[
 (f_!h_a)(b)=\Hom_B(f(a),b).
\]
Preservation of the terminal object forces \(A/b\) to be nonempty. Given \((a,s)\) and \((a',s')\), use preservation of the product \(h_a\times h_{a'}\). A representative of \((s,s')\) in its colimit gives an object \((c,t)\) and arrows \(a\to c\), \(a'\to c\) over \(b\). Finally, for parallel arrows \(u,v\colon(a,s)\to(a',s')\) the element \(s'\) lies in the equalizer of the two maps from \((f_!h_{a'})(b)\) to \((f_!h_a)(b)\). Preservation of the equalizer gives a representative \(w\colon a'\to c\) at some \((c,t)\), with \(t f(w)=s'\) and \(wu=wv\). These are the three filteredness conditions. Only diagrams pulled back from \(A\) were used.

(c) Write \(G=\{1,g\}\). On sets the left adjoint takes orbits. The product of two regular \(G\)-sets has two orbits, distinguished by equality of the coordinates, while the product of the orbit sets has one element. On modules the left adjoint takes coinvariants. Put \(R=\Z[G]\). The augmented sequence
\[
  \cdots \xrightarrow{g-1}R\xrightarrow{1+g}R
          \xrightarrow{g-1}R\xrightarrow{\epsilon}\Z\to0
\]
is exact, since on \(a+bg\) the two multiplications test \(a-b\) and \(a+b\) respectively and \(\epsilon(a+bg)=a+b\). Each kernel is the image of the preceding arrow. Passing to coinvariants replaces the two multiplications by \(0\) and \(2\). After taking coinvariants the unaugmented complex has homology \(\Z/2\) in every positive odd degree. Thus its map to \(\Z\) in degree zero is no longer a quasi-isomorphism.

The obstruction already occurs in a short exact sequence over \(\F_2\). Write \(R'=\F_2[G]=\F_2[t]/(t^2)\), \(t=g-1\). In \(0\to tR'\to R'\to\F_2\to0\) the first nonzero arrow becomes zero on coinvariants, though its source remains one-dimensional. The short exact sequence comes from the analysis of this example by GPT-6 Astra (Pro, 27~November 2026). The product test is from the comparison with the same sheet by GPT-6.3 Astra (Ultra, 26~December 2026).
\end{proof}
\section{Base change, localization and gluing}
\label{sec:vi5-hot-axioms}

The remaining four axioms of cote~117 (scans~21--23) are properties of the functors \(f^*\), \(f_!\) and \(f_*\). Three of them are true for the theories that he has in mind, and one is not. At the end of the section we come to the second page of the cote, which was written in December~1983 and is about the objects of \(\Hot\) that are formed by the homomorphisms of a theory. Diagrams are covariant, as before.

\subsection*{Base change and cofinality}

The axiom Hot~4 is about the cartesian square
\[
\begin{tikzcd}[row sep=small]
A'\arrow[r,"g'"]\arrow[d,"f'"'] & A\arrow[d,"f"]\\
B'\arrow[r,"g"'] & B
\end{tikzcd}
\]
and says that \(f'_!g'^*\to g^*f_!\) is an isomorphism if \(f\) is an opfibration, and \(g^*f_*\to f'_*g'^*\) if \(f\) is a fibration. He asks whether this is also true for all \(f\) if \(g\) is a fibration in the first case, and an opfibration in the second one. Hot~5 says that \(f_!\) and \(f_*\) are fully faithful if \(f\) is fully faithful. On scan~22 he looks for conditions on a functor \(i\colon A_0\to A\) under which \(\int_{A_0}i^*\xi\to\int_A\xi\) is an isomorphism for all \(\xi\in\mathcal H(A)\). He presumes that it is one if \(i\) has a left adjoint~\(j\), because then \(i^*=j_!\), and he asks about cofinal functors between filtered categories.

\begin{proposition}\label{prop:vi5-hot4-hot5-hot7-cofinality}
Let \(\mathcal H\) be a derivator.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The arrow \(f'_!g'^*\to g^*f_!\) is an isomorphism if \(f\) is an opfibration or \(g\) a fibration, and \(g^*f_*\to f'_*g'^*\) is an isomorphism if \(f\) is a fibration or \(g\) an opfibration.
\item If \(f\) is fully faithful, then \(f_!\) and \(f_*\) are fully faithful.
\item If \(i\colon A_0\to A\) has a left adjoint \(j\), then \(i^*=j_!\), and \(\int_{A_0}i^*\xi\to\int_A\xi\) is an isomorphism for every~\(\xi\in\mathcal H(A)\).
\item For a functor \(i\colon A_0\to A\) the arrow \(\int_{A_0}i^*\xi\to\int_A\xi\) is an isomorphism for every derivator and every \(\xi\) if and only if the categories \(a\backslash A_0\) with \(a\in A\) are aspheric. This is so if \(A_0\) is filtered and \(i\) is cofinal, that is, if the categories \(a\backslash A_0\) are not empty and connected.
\end{enumerate}
\end{proposition}
\sourcecredit{Scans~21 and~22 of cote~117. (a) \citet[Proposition~1.24, p.~332]{Groth2013} and \cite[Proposition~8.6, p.~332]{TomeVIB}, see also \citet{Maltsiniotis2012}. (b) \citet[Proposition~1.20, p.~329]{Groth2013}. (c) \citet[Lemma~1.17 and Proposition~1.18, pp.~328--329]{Groth2013}. (d) \citet[Theorem~3.16]{GrothPontoShulman2014} and \cite[Proposition~8.21, p.~353]{TomeVIB}.}

\begin{proof}
For (a) to (c) and the first assertion of (d) we refer to these places. Let \(A_0\) be filtered and \(i\) cofinal. We show that \(a\backslash A_0\) is filtered, and a filtered category is aspheric. Two objects of \(a\backslash A_0\) can be joined by a chain, so by induction it is enough to consider two arrows \(x_1\leftarrow x_0\to x_2\) of \(a\backslash A_0\). In \(A_0\) there are arrows \(x_1\to y\leftarrow x_2\) that have the same composite with these. The two arrows from \(a\) to \(i(y)\) through \(i(x_1)\) and through \(i(x_2)\) are then equal, so \(y\) becomes an object of \(a\backslash A_0\) to which \(x_1\) and \(x_2\) have arrows. Two parallel arrows of \(a\backslash A_0\) are made equal by an arrow of \(A_0\), and this is an arrow of \(a\backslash A_0\) too.
\end{proof}

So both of his question marks can be removed. For the functor \(B\times I\to B\), where \(I\) is a set, (a) says that the functors \(g^*\) commute with sums and products, as he notes. He derives the formula \(i^*=j_!\) from a diagram in which \(A\) and \(A_0\) are embedded in their categories of presheaves. That this diagram commutes is again the base change for a fibration, the fibration \(A_0/F\to A_0\) of a presheaf \(F\) on~\(A_0\). In the last formula for the case of adjoints \(i\) has to be replaced by~\(j\).

\subsection*{Localizations of categories}

The axiom Hot~6 says that \(f^*\) is fully faithful if \(f\colon A\to B\) is a localization of categories, that is, if \(B\) is obtained from \(A\) by inverting some arrows. In his first example this is clear, because then \(\uHom(B,M)\) is a full subcategory of \(\uHom(A,M)\). For homotopy types and for complexes it is false.

\begin{correction}\label{corr:vi5-hot6-localization}
Let \(S\) be the ordered set with six elements in which \(x_0\) and \(x_1\) are smaller than \(y_0\) and \(y_1\), and these are smaller than \(z_0\) and~\(z_1\). The functor \(p\colon S\to e\) is the localization of \(S\) with respect to all its arrows. But \(p^*\) is not fully faithful for the theory of homotopy types, and not for the derived categories of abelian groups.
\end{correction}
\sourcecredit{\citet[scan~21]{GrothCote117}.}

\begin{proof}
The homotopy type of \(S\) is the sphere \(S^2\), since \(S\) is the join of three sets with two elements. The category that is obtained from \(S\) by inverting all arrows is its fundamental groupoid, and this is equivalent to~\(e\). For two spaces \(X\) and \(Y\) we have \(\Hom(p^*X,p^*Y)=\Hom(p_!p^*X,Y)=[S^2\times X,Y]\) in \(\Hot\). For \(X=e\) and \(Y=S^2\) this set is infinite, whereas \([X,Y]\) has one element. In the derived category of abelian groups \(\Hom(p^*\Z,p^*\Z[2])=H^2(S^2,\Z)=\Z\), and \(\Hom(\Z,\Z[2])=0\).
\end{proof}

Even a category with one object can be used. Fiedorowicz has described a monoid with five elements whose homotopy type is \(S^2\) \cite[p.~33]{Fiedorowicz2002}. If one inverts its elements, one obtains the trivial group. The exact condition for full faithfulness does not mention localizations.

\begin{proposition}\label{prop:vi5-hot6-condition}
Let \(f\colon A\to B\) be a functor between small categories. For an arrow \(\beta\colon b'\to b\) of \(B\) let \(T_\beta\) be the category of its factorizations \(b'\to f(a)\to b\) through objects of~\(A\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The functor \(f^*\colon\mathcal H(B)\to\mathcal H(A)\) is fully faithful for every derivator \(\mathcal H\) if and only if all categories \(T_\beta\) are aspheric.
\item The functor \(f^*\colon\uHom(B,M)\to\uHom(A,M)\) is fully faithful for every category \(M\) if and only if all categories \(T_\beta\) are not empty and connected.
\item If \(B\) is obtained from \(A\) by inverting a set of arrows \(W\) not only as a category, but also as an \(\infty\)-category, then the condition in \textup{(a)} is satisfied.
\end{enumerate}
\end{proposition}
\sourcecredit{(a) \citet[Section~6]{GrothStovicek2016}, who call a functor \(f\) with this property a homotopical epimorphism; compare \cite[Propositions~35.6 and~35.9, pp.~2213--2215]{TomeVIB}. (b) \citet{AdamekElBashirSobralVelebil2001}. For~(c) see \citet[Section~7.1]{Cisinski2019}.}

\begin{proof}
The functor \(f^*\) is fully faithful if and only if \(f_!f^*\xi\to\xi\) is an isomorphism for all~\(\xi\). For the derivator of homotopy types it is enough to consider the functors \(\xi=\Hom(b',-)\), because every \(\xi\) is a homotopy direct limit of such functors. The value of \(f_!f^*\xi\) at \(b\) is the homotopy direct limit of the sets \(\Hom(b',f(a))\) over the category \(A/b\). This is the homotopy type of the category of all pairs of arrows \(b'\to f(a)\to b\), which is the sum of the categories \(T_\beta\) for \(\beta\in\Hom(b',b)\). So the condition is necessary, and it is sufficient for homotopy types. By \citet[Theorem~3.16]{GrothPontoShulman2014} it is then sufficient for every derivator. For sets one takes the connected components, and this gives~(b). (c) In this case \(\Fun(B,\cS)\) is a full subcategory of \(\Fun(A,\cS)\), so \(f^*\) is fully faithful for homotopy types.
\end{proof}

\subsection*{Gluing}

The axiom Hot~7 is about a category \(A\) that is the union of two full subcategories \(A'\) and \(A''\), both sieves or both cosieves, with intersection~\(A_0\). Then \(A\) is the amalgamated sum of \(A'\) and \(A''\) over \(A_0\) in \(\Cat\), as he notes. He requires that the functor
\[
  \mathcal H(A)\to\mathcal H(A')\times_{\mathcal H(A_0)}\mathcal H(A'')
\]
is surjective on arrows, and adds that it tends to be bijective on objects. The objects of the category on the right are the triples that consist of an object \(Y'\) of \(\mathcal H(A')\), an object \(Y''\) of \(\mathcal H(A'')\) and an isomorphism between their restrictions to~\(A_0\). He wants to use the axiom for two arrows with the same source or with the same target, and for the products of these diagrams with a category~\(B\).

\begin{theorem}\label{thm:vi5-hot7}
Let \(\mathcal H\) be a strong derivator. The functor in \textup{Hot~7} is full and essentially surjective, and an arrow of \(\mathcal H(A)\) is an isomorphism if its image is one. So it induces a bijection between the isomorphism classes of objects. In general it is not faithful.
\end{theorem}
\sourcecredit{Answers scan~23 of cote~117. For the diagram \(\cdot\to\cdot\leftarrow\cdot\) see \cite[Lemma~36.11, p.~2228]{TomeVIB}.}

A functor that is full, essentially surjective and conservative is called an epivalence by \citet{Keller1991}. \citet{Kaledin2024} takes gluing properties of this kind as the axioms of a theory of enhanced categories.

We begin with the diagrams of the type \(\Lambda=(1\to0\leftarrow2)\).

\begin{lemma}\label{lem:vi5-weak-fibre-product}
Let \(\mathcal H\) be a strong derivator and \(B\) a small category. The functor \(\mathcal H(B\times\Lambda)\to\uHom(\Lambda,\mathcal H(B))\) is full and essentially surjective. If \(P\in\mathcal H(B)\) is the fiber product of the diagram \(x\in\mathcal H(B\times\Lambda)\), then for every \(T\in\mathcal H(B)\) the map
\[
  \Hom(T,P)\to\Hom(T,x_1)\times_{\Hom(T,x_0)}\Hom(T,x_2)
\]
is surjective.
\end{lemma}

\begin{proof}
We may replace \(\mathcal H\) by the derivator \(\mathcal H(B\times-)\), so let \(B=e\). We add to \(\Lambda\) a smallest element and obtain the square \([1]\times[1]\). The inclusion of \(\Lambda\) is a cosieve. So \(\mathcal H(\Lambda)\) is equivalent to the category of the squares whose value at the smallest element is the initial object \cite[Proposition~1.23, p.~331]{Groth2013}. A square of this kind is an arrow of \(\mathcal H([1])\), from the object \(\varnothing\to x_1\) to the object \(x_2\to x_0\). In the same way, for every object \(y\) of \(\mathcal H([1])\) with the arrow \(y_0\to y_1\) the arrows from \(\varnothing\to V\) to \(y\) are the arrows \(V\to y_1\) of \(\mathcal H(e)\).

Let \(V\to Z\leftarrow U\) be a diagram in \(\mathcal H(e)\). By (Der~5) there is an object \(y\) of \(\mathcal H([1])\) with the arrow \(U\to Z\). The arrow \(V\to Z\) defines an arrow from \(\varnothing\to V\) to \(y\) in \(\mathcal H([1])\), and by (Der~5) for \(\mathcal H([1]\times-)\) this arrow comes from a square. So the functor is essentially surjective. Now let \(x\) and \(x'\) be objects of \(\mathcal H(\Lambda)\), and let \(u_1\), \(u_2\), \(u_0\) be arrows \(x_i\to x'_i\) that commute with the arrows of the two diagrams. By (Der~5) the pair \((u_2,u_0)\) comes from an arrow of \(\mathcal H([1])\) from \(x_2\to x_0\) to \(x'_2\to x'_0\). It forms with \(u_1\) a commutative square in \(\mathcal H([1])\), because arrows that start from an object \(\varnothing\to V\) are determined by their value at~\(1\). By (Der~5) for \(\mathcal H([1]\times-)\) this commutative square comes from an arrow of \(\mathcal H([1]\times[1])\). So the functor is full.

The arrows \(T\to P\) are the arrows in \(\mathcal H(\Lambda)\) from the constant diagram \(T\) to \(x\), and the elements of the fiber product in the lemma are the arrows from \(T\) to \(x\) in \(\uHom(\Lambda,\mathcal H(e))\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vi5-hot7}]
The case of two cosieves is the case of two sieves for the opposite theory. So let \(A'\) and \(A''\) be sieves, with the inclusions \(i'\), \(i''\) and \(i_0\) of \(A'\), \(A''\) and \(A_0\) in~\(A\). For a sieve \(i'\) the functor \(i'_*\) extends an object of \(\mathcal H(A')\) by the final object on the other elements of~\(A\).

Let \(K\subset A\times\Lambda\) be the full subcategory of the objects \((a,1)\) with \(a\in A'\), \((a,2)\) with \(a\in A''\) and \((a,0)\) with \(a\in A_0\). It is a sieve. Let \(k\) be its inclusion, and let \(\pi\colon K\to A\) and \(q\colon A\times\Lambda\to A\) be the projections. For \(Y\in\mathcal H(A)\) the object \(k_*\pi^*Y\) of \(\mathcal H(A\times\Lambda)\) belongs to the diagram
\[
  i'_*i'^*Y\to i_{0*}i_0^*Y\leftarrow i''_*i''^*Y
\]
of \(\mathcal H(A)\). Its fiber product is \(q_*k_*\pi^*Y=\pi_*\pi^*Y\). The arrow \(Y\to\pi_*\pi^*Y\) is an isomorphism, because at an object \(a\) it is the arrow from \(Y_a\) to the fiber product of \(Y_a\to Y_a\leftarrow Y_a\), or of \(Y_a\to e\leftarrow e\), or of \(e\to e\leftarrow Y_a\), where \(e\) denotes the final object. So \(Y\) is the fiber product of the diagram. By Lemma~\ref{lem:vi5-weak-fibre-product} for \(B=A\) every pair of arrows \(T\to i'_*i'^*Y\) and \(T\to i''_*i''^*Y\) with the same composite to \(i_{0*}i_0^*Y\) comes from an arrow \(T\to Y\). Such a pair is a pair of arrows \(i'^*T\to i'^*Y\) and \(i''^*T\to i''^*Y\) with the same restriction to~\(A_0\). So the functor in Hot~7 is full. It is conservative by (Der~2).

Let \(Y'\) and \(Y''\) be objects of \(\mathcal H(A')\) and \(\mathcal H(A'')\) with an isomorphism between their restrictions to \(A_0\), and let \(Y_0\) be the restriction of \(Y''\). By the lemma there is an object \(z\) of \(\mathcal H(A\times\Lambda)\) with the diagram \(i'_*Y'\to i_{0*}Y_0\leftarrow i''_*Y''\). Let \(Y=q_*z\) be its fiber product. On \(A'\) the second arrow is an isomorphism, because at \(a\in A_0\) it is the identity of \(Y_{0,a}\), and at the other elements of \(A'\) both sides are final. By Lemma~\ref{lem:vi5-square-edge} \(i'^*Y\to Y'\) is an isomorphism, and in the same way \(i''^*Y\to Y''\) is one. Over \(A_0\) both are compatible with the arrows to~\(Y_0\). So the triple is isomorphic to the image of~\(Y\).

Finally let \(A=(1\leftarrow0\to2)\), and let \(A'=\{0,1\}\) and \(A''=\{0,2\}\). In \(\Hot\) let \(X\) be the diagram \(e\leftarrow S^1\to e\), and \(Y\) the constant diagram~\(S^2\). Then \(\Hom(X,Y)=[\int_AX,S^2]=[S^2,S^2]\) is infinite. The arrows between the restrictions to \(A'\) are the elements of \([\int_{A'}X,S^2]=[e,S^2]\), so on the right there is only one arrow.
\end{proof}

The axiom (Der~5) was used only in the lemma, and the lemma was applied only to diagrams on \(A\times\Lambda\) whose two arrows come from objects of \(\mathcal H(A\times[1])\). For these diagrams it is the axiom Hot~7 for the category \(A\times\Lambda\). So in every derivator the cases for which he wants to use the axiom imply the general one.

\subsection*{Three kinds of homomorphisms}

On scan~2 he associates with two objects \(x\) and \(y\) of \(\mathcal H(I)\) the set \(\Hom(x,y)\), a homotopy type \(\operatorname{Homht}(x,y)\), of which \(\Hom(x,y)\) is the set of components, and an object \(\underline{\operatorname{Homht}}(x,y)\) of \(\Hot(I)\). He writes \(\operatorname{Homht}(x,y)=\int_I\underline{\operatorname{Homht}}(x,y)\) and, for a functor \(f\colon I\to J\), the two boxed formulas
\[
  \underline{\operatorname{Homht}}(f_!X,Y)=f_*\underline{\operatorname{Homht}}(X,f^*Y),\qquad
  \underline{\operatorname{Homht}}(Y,f_*X)=f_*\underline{\operatorname{Homht}}(f^*Y,X).
\]
The integral must be a cointegral, and the first formula needs an assumption on~\(f\).

\begin{proposition}\label{prop:vi5-three-homs}
Let \(\mathcal C\) be an \(\infty\)-category with all limits and colimits and \(\mathcal H(I)\) the homotopy category of \(\Fun(I,\mathcal C)\). For \(x,y\in\mathcal H(I)\) let \(\operatorname{Homht}(x,y)\) be the space of the maps from \(x\) to \(y\), and let \(\underline{\operatorname{Homht}}(x,y)\) be the functor that associates with \(i\in I\) the space of the maps between the restrictions of \(x\) and \(y\) to~\(i\backslash I\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\operatorname{Homht}(x,y)=\prod_I\underline{\operatorname{Homht}}(x,y)\).
\item The second formula is true for every functor \(f\colon I\to J\).
\item The first formula is true if \(f\) is an opfibration. For the inclusion of \(I=\{0\}\) in \(J=[1]\) it is false.
\end{enumerate}
\end{proposition}
\sourcecredit{\citet[scan~2]{GrothCote117}. In every strong derivator there are spaces \(\operatorname{Homht}(x,y)\) such that, for every small category \(K\), the homotopy classes of maps \(|K|\to\operatorname{Homht}(x,y)\) are the arrows between the inverse images of \(x\) and \(y\) in \(\mathcal H(K\times I)\) \cite[Proposition~36.13, p.~2231]{TomeVIB}. The analogous formulas for the internal Hom of a monoidal derivator are in \cite[Proposition~8.14, p.~343]{TomeVIB}.}

\begin{proof}
(a) For \(i\in I\) let \(p_i\colon i\backslash I\to I\) be the projection. It is an opfibration with discrete fibers, and \((p_{i!}p_i^*x)_{i'}\) is the sum of the objects \(x_{i'}\) over the set \(\Hom(i,i')\). The homotopy direct limit of these objects over \(i\in I^{\op}\) is \(x_{i'}\), because \(I/i'\) is contractible. So \(x\) is the homotopy direct limit of the objects \(p_{i!}p_i^*x\), and the space of the maps from \(x\) to \(y\) is the homotopy inverse limit over \(i\in I\) of the spaces of the maps from \(p_i^*x\) to~\(p_i^*y\).

(b) and (c) Let \(j\in J\), and let \(f'\colon j\backslash I\to j\backslash J\) be the functor that is induced by~\(f\). By~(a), applied to \(j\backslash I\), the values at \(j\) of the right sides of the first and the second formula are the spaces of the maps from \(X\) to \(f^*Y\) and from \(f^*Y\) to \(X\) over~\(j\backslash I\). The projection \(j\backslash J\to J\) is an opfibration. So the restriction of \(f_*X\) to \(j\backslash J\) is \(f'_*\) of the restriction of \(X\) to \(j\backslash I\), by Proposition~\ref{prop:vi5-hot4-hot5-hot7-cofinality}(a), and the second formula follows. If \(f\) is an opfibration, the same is true for \(f_!X\), and the first formula follows. For \(I=\{0\}\) and \(J=[1]\) the category \(1\backslash I\) is empty, so the right side of the first formula is a point at~\(1\). But \((f_!X)_1=X\), and the left side at \(1\) is the space of the maps from \(X\) to~\(Y_1\).
\end{proof}

For a discrete category \(I\) with two objects one sees without any calculation that \(\operatorname{Homht}(x,y)\) is the product of the two spaces and not their sum. The formulas for \(\Hom\) and for \(\operatorname{Homht}\) that he derives from the boxed ones, the adjunctions between \(f_!\), \(f^*\) and \(f_*\), are of course true for every~\(f\).
\section{Classes of functors: the chart of cote~118}\label{sec:vi5-cohom-classes-cat}

The cover of cote~118 (scan~2) gives the title ``Cohomology properties of maps in (Cat)'' \cite{GrothCote118}. The first part, ``Fibration-like properties'', is a chart. Besides the weak equivalences \(W\) the chart and its explanations distinguish twelve classes of functors \(f\colon X\to Y\). Grothendieck compares the fiber \(X_b\) over an object \(b\) of \(Y\) with the categories \(X/b\) and \(b\backslash X\), and he draws the inclusions between the classes (scans~3, 5 and~9). Three inclusions are in boxes. In the margins there are questions: are two classes that the chart separates really different, and which classes are stable under base change? The second part is about closed and open immersions and about two ways of factoring a functor (scans~11, 12 and~14). It ends with a table of the properties of the six functors that occur, with question marks.

The classes depend on a class \(W\) of weak equivalences. He calls the functors of his class \(S\) ``Serre maps, i.e.\ Hot-fibrations'', so here he thinks of the usual weak equivalences; in the text that begins on scan~15 the class \(W\) is an arbitrary basic localizer (Section~\ref{sec:vi5-gluing-amalgamated}). We let \(W\) be an arbitrary basic localizer (Definition~\ref{def:vi4-bl-localizer}), because the dependence on \(W\) is the first thing to say: the inclusions in his boxes are true for the usual weak equivalences, and for no other basic localizer except the class of all functors (Theorem~\ref{thm:vi5-cote118-scope}). Most of his definitions and several of his statements are today in the books of \citet{Malt2005Book} and \citet{Cisinski2006}, where the theory of proper and smooth functors of \emph{Pursuing Stacks} is written up and continued. We say where. Then we answer the questions in the margins (Propositions~\ref{prop:vi5-cote118-hierarchy} and~\ref{prop:vi5-cote118-stability-and-testing}) and fill in the table (Proposition~\ref{prop:vi5-cote118-immersions}).

\subsection*{His classes and their names}

Let \(f\colon X\to Y\) be a functor between small categories. For an object \(b\) of \(Y\) we write \(X_b\) for the fiber, \(X/b\) for the category of the pairs \((x,f(x)\to b)\), and \(b\backslash X\) for the category of the pairs \((x,b\to f(x))\). For an arrow \(u\colon b_0\to b_1\) of \(Y\) let \(X[u]\) be the category of the factorizations \(b_0\to f(x)\to b_1\) of \(u\) through an object of~\(X\). This is his notation on scan~9, and \(X[u]\) is the category \(T_u\) of Proposition~\ref{prop:vi5-hot6-condition}. If \(Y[u]\) is the same category for the identity functor of~\(Y\), then \(X[u]=X\times_YY[u]\), and \(Y[u]\) has an initial and a final object. A factorization \(b_0'\to b_0\xrightarrow{u}b_1\to b_1'\) of an arrow \(u'\) defines a functor \(X[u]\to X[u']\).

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\toprule
Class & His condition on \(f\colon X\to Y\) & Name in use \\
\midrule
\endfirsthead
\toprule
Class & His condition on \(f\colon X\to Y\) & Name in use \\
\midrule
\endhead
\bottomrule
\endfoot
\(C\) & \(X_b\to X/b\) has a left adjoint for every \(b\). Equivalently: for every arrow \(b\to b'\) of \(Y\) and every \(a\in X_b\) the category of the arrows of \(X\) over \(b\to b'\) with source \(a\) has an initial object. & precofibration \\ \addlinespace[0.3em]
\(F\) & The same for \(f^{\op}\). & prefibration \\ \addlinespace[0.3em]
\(\mathrm{Pr}\) & \(X_b\to X/b\) is coaspheric. Equivalently: the categories of arrows just mentioned are aspheric. The cohomological formulation on scan~9 is discussed in~(1) below. & proper functor \\ \addlinespace[0.3em]
\(\mathrm{Sm}\) & The same for \(f^{\op}\). & smooth functor \\ \addlinespace[0.3em]
\(S\) & For every functor \(g\colon Y''\to Y'\) over \(Y\) that belongs to \(W\), the functor \(X\times_YY''\to X\times_YY'\) belongs to~\(W\). & weak \(W\)-fibration; for \(W_\infty\) the \(W_\infty\)-fibrations of Section~\ref{sec:vi5-lifting-tests-agenda} \\ \addlinespace[0.3em]
\(T\) & Every base change of \(f\) belongs to~\(W\). & universal \(W\)-equivalence \\ \addlinespace[0.3em]
\(\mathrm{WSC}\) & \textcircled{a} \(X/b\to X/b'\) belongs to \(W\) for every arrow \(b\to b'\) of~\(Y\). & \(W\)-locally constant functor \\
 & \textcircled{b} The condition of \(S\) for those \(g\) for which \(Y''\) and \(Y'\) are smooth over \(Y\) (the two readings, smooth and fibered, are compared below). & strongly \(W\)-locally constant functor \\
 & \textcircled{a$'$} The cofibered category over \(Y\) with the fibers \(X/b\) belongs to~\(S\). & \\ \addlinespace[0.3em]
\(\mathrm{WSF}\) & The same for \(f^{\op}\). & \\ \addlinespace[0.3em]
\(\mathrm{WSB}\) & \(X[u]\to X[u']\) belongs to \(W\) for every factorization \(b_0'\to b_0\xrightarrow{u}b_1\to b_1'\) of an arrow \(u'\) of~\(Y\). & \\ \addlinespace[0.3em]
\(\mathrm{As}\), \(\mathrm{As}^{\circ}\) & \(X/b\) is \(W\)-aspheric for every \(b\); \(b\backslash X\) is \(W\)-aspheric for every~\(b\). & aspheric, coaspheric functor \\ \addlinespace[0.3em]
\(\mathrm{Tot\,As}\) & \(X[u]\) is \(W\)-aspheric for every arrow \(u\) of~\(Y\). & for \(W_\infty\): homotopical epimorphism \\
\end{longtable}}

The names are those of \citet[1.1.15 and Section~3.2]{Malt2005Book} and of \citet[5.3.1, 6.1.13, 6.3.8 and~6.4.1, pp.~227, 241, 251 and~267]{Cisinski2006}. For simplicial sets the maps with the property of \(S\) are the sharp maps of \citet[Section~2 and Proposition~2.7]{Rezk1998}, who credits Mike Hopkins for the notion. We found no name for the class \(\mathrm{WSB}\) in the literature. For \(W_\infty\) the last line of the table is Proposition~\ref{prop:vi5-hot6-condition}(a): the functors that he calls totally aspheric are the functors \(f\) for which \(f^*\) is fully faithful for every derivator, that is, the functors for which the axiom Hot~6 of cote~117 is true. The chart does not mention Hot~6.

There are two uses of local constancy here. Compare Batanin and White \cite[Definitions~9.2.1 and~9.2.3]{BataninWhite2022}. Their second definition is precisely \(\mathrm{WSC}\), condition~\textcircled{a}, with the arrows \(f/b\to f/b'\) of Cisinski. Their first concerns a diagram with values in a model category. Its restriction along every functor from a \(W\)-aspheric category must become isomorphic to a constant diagram after inversion of the objectwise weak equivalences.

Both tests apply to the very same functors if we give the ordered set \([1]=\{0<1\}\) the discrete model structure. It has all small limits and colimits. Take just the isomorphisms as weak equivalences and all arrows as both cofibrations and fibrations. Lifting against an isomorphism is automatic, and factoring off an identity gives both factorizations. For \(f=\id_{[1]}\), the two comma categories have final objects, so the transition belongs to \(W\) for every basic localizer. Yet as a diagram \(f\) fails the other test. Its source is \(W\)-aspheric, so one can restrict along the identity. Inverting isomorphisms leaves the diagram unchanged and its two values are not isomorphic. Conversely the constant diagram at \(1\) on the same source passes every restriction test. For this functor the comma transition over \(0\to1\) is \(\emptyset\to[1]\). It fails \textcircled{a} already for \(W=W_0\) of Example~\ref{ex:vi4-bl-first}.

Three remarks on the table. First, the conditions for \(C\) and \(F\) do not say that a composite of cocartesian arrows is cocartesian. So they describe the precofibrations and the prefibrations, and not the cofibrations and fibrations of SGA~1 \cite[VI, Definition~6.1, Fib~II]{SGA1}, where one also requires stability under composition (dually for cofibrations). For the two notions of lifting and the adjoint criterion compare \citet[Section~2, Lemma~2.16]{Malt2005Asphericite}. Both readings matter for his phrase ``cofibration with trivial fibers''. Scan~3 places \(C'\) between \(C\) and \(\mathrm{Pr}\), and \(F'\) between \(F\) and \(\mathrm{Sm}\). The chart leaves the primed classes undefined. We use \(C\) and \(F\) in the sense of the tests on scan~9. Compare the preservation result for cofibrations in Proposition~\ref{prop:vi5-cote118-stability-and-testing}(a) with the example for precofibrations in part~(c).

Secondly, for \(\mathrm{WSC}\) he writes three conditions and joins them by signs of equivalence. The conditions \textcircled{b} and \textcircled{a$'$} are equivalent for every~\(W\). Indeed, let \(Z\) be the category of the triples \((x,b,f(x)\to b)\), which is cofibered over \(Y\) with the fibers \(X/b\). For a category \(K\) over \(Y\), with the functor \(v\colon K\to Y\), the category \(Z\times_YK\) is \(X\times_Y\widetilde K\), where \(\widetilde K\) is the category of the triples \((b,k,b\to v(k))\). It is fibered over \(Y\), and the functor \(\widetilde K\to K\) has a right adjoint. So \textcircled{b} implies that \(Z\to Y\) belongs to~\(S\). If \(K\) is itself fibered over \(Y\), then the functor \(X\times_YK\to Z\times_YK\) has a right adjoint, and this gives the converse. Here \textcircled{b} is taken for fibered categories over~\(Y\); the version with smooth ones is equivalent to it \cite[Proposition~6.3.18, p.~255]{Cisinski2006}. Condition \textcircled{b} implies \textcircled{a} \cite[Exemple~6.4.2, p.~267]{Cisinski2006}. That \textcircled{a} implies \textcircled{b} is Quillen's Theorem~B if \(W=W_\infty\), and we shall see that among basic localizers other than the class of all functors this implication characterizes \(W_\infty\). On the chart, where he also calls these functors Serre precofibrations, \(\mathrm{WSC}\) stands for condition~\textcircled{a}, and we use the letters \(\mathrm{WSC}\) and \(\mathrm{WSF}\) in this sense. On scan~3 these classes are still called \(\mathrm{SprC}\), \(\mathrm{SprF}\) and \(\mathrm{SprB}\), and the totally aspheric functors ``Bias''.

Thirdly, below the definition of \(\mathrm{WSB}\) on scan~9 he writes ``loc.\ sur~\(Y\)'' for the test with \(b\backslash X\) and ``coloc.\ sur~\(Y\)'' for the one with \(X/b\). For \(c\colon b\to b'\) the two functors given by composition are \(b'\backslash X\to b\backslash X\) and \(X/b\to X/b'\). The first arrow runs in the opposite direction in the transcription. The category of the objects of \(b'\backslash X\) over an object \(y\) of \(Y\) is the sum of the categories \(X[v]\) for all arrows \(v\colon b'\to y\). So in the usual sense of these words the first condition would require, already for the identity functor of \(Y\) and for \(W\subset W_0\), that the composition with \(b\to b'\) is a bijection of \(\Hom(b',y)\) onto \(\Hom(b,y)\) for every~\(y\). What is true is the statement for each summand: \(f\) belongs to \(\mathrm{WSB}\) if and only if the functors \(X[v]\to X[vc]\) and \(X[w]\to X[dw]\) belong to \(W\) for all arrows \(c\), \(v\) and \(w\), \(d\) that can be composed, because the functor \(X[u]\to X[u']\) of the definition is a composite of two functors of this kind.

\subsection*{What is known}

In the following list ``proper'', ``smooth'' and ``aspheric'' refer to an arbitrary basic localizer~\(W\).

\begin{enumerate}[label=\textup{(\arabic*)}]
\item Precofibrations are proper and prefibrations are smooth, which is the first box of scan~9 (\cite[Exemple~3.2.2, p.~113]{Malt2005Book}, \cite[Exemple~5.3.2, p.~227]{Cisinski2006}). For \(a\in X_b\), the fiber of \(a\backslash X\to b\backslash Y\) over \(u\colon b\to b'\) consists precisely of the lifts of \(u\) with source \(a\), with morphisms over \(\id_{b'}\). This is also the comma category of arrows from \((a,u)\) to the inclusion \(X_{b'}\to X/b'\). Thus the first three tests for \(\mathrm{Pr}\) on scan~9 agree. There is also a test over the interval. Namely, \(f\) is proper if and only if for every functor \([1]\to Y\) the inclusion of the fiber over \(1\) in \(X\times_Y[1]\) is coaspheric \cite[Proposition~3.2.3, p.~113]{Malt2005Book}. So properness can be tested on the base changes to~\([1]\). Grothendieck writes on scan~9 that the \(R^if_*\) commute with arbitrary base change. For a general \(W\) the following is the categorical comparison of Maltsiniotis \cite[3.2.26--28 and Theorems~3.2.30, 3.2.32]{Malt2005Book}. In a pullback square write \(u\colon A\to B\) for the right side, \(v\colon B'\to B\) for the bottom, \(w\colon A'\to A\) for the top and \(u'\) for the left side. For a diagram \(D\colon A\to\Cat\) and \(b'\in B'\) the comparison is
\[
  \int_{A'/b'} D w \longrightarrow \int_{A/v(b')} D ,
\]
where the indexing categories map to \(A'\) and \(A\) by projection. Properness of \(f\) is equivalent to this functor belonging to \(W\) for every \(D,b'\) and every such square with \(u\) any base change of \(f\). Smoothness is characterized by the corresponding condition with \(v\) any base change of \(f\). This states exactly which diagrams and which equivalences enter the comparison. A choice of coefficients for the higher direct images is a further matter. Proper functors are stable under composition and under base change \cite[5.3.6 and~5.3.8, p.~228]{Cisinski2006}.
\item Below the conditions for \(\mathrm{Pr}\) he asks, in brackets, whether base change by a proper functor preserves the ``strong equivalences'', by which he means the coaspheric functors. It does \cite[Proposition~6.3.5, p.~250]{Cisinski2006}, and this characterizes the proper functors: \(f\) is proper if and only if for every base change \(f'\) of \(f\) the base change along \(f'\) transforms coaspheric functors into coaspheric functors \cite[Théorème~3.2.15, pp.~117--118]{Malt2005Book}.
\item A proper functor is aspheric if and only if its fibers are aspheric, and if and only if it is universally in~\(W\) \cite[Corollaire~5.3.7, p.~228]{Cisinski2006}. In particular proper functors with aspheric fibers belong to \(S\); this is the box ``\(T\cap\mathrm{Pr}\subset S\), \(T\cap\mathrm{Sm}\subset S\)'' of scan~9.
\item Aspheric functors satisfy \textcircled{b}, and \textcircled{b} implies \textcircled{a}. Each of the three classes is stable under base change by smooth functors, as he notes on the chart \cite[6.3.5, 6.3.11, 6.3.20, 6.4.2 and~6.4.9, pp.~250--268]{Cisinski2006}. A proper functor satisfies \textcircled{b} if and only if it belongs to \(S\) \cite[Corollaire~6.3.19, p.~256]{Cisinski2006}. A functor that is proper and smooth satisfies \textcircled{a}, and the proper functors with \textcircled{a} are stable under all base changes \cite[Corollaires~6.4.7 and~6.4.8, p.~268]{Cisinski2006}.
\item For \(W=W_\infty\) the conditions \textcircled{a} and \textcircled{b} are equivalent, and they hold if and only if for every \(b\) the category \(X/b\) is the homotopy fiber of \(f\) over~\(b\). This is Theorem~B of \citet{Quillen1973} in the form of \citet[Théorème~6.4.15, p.~271]{Cisinski2006}. It gives his three boxes on scan~5, the second and the third with the equalities that he notes beside them, and one of the equalities of his second chart:
\[
  \mathrm{Sm}\cap\mathrm{Pr}\subset S,\qquad \mathrm{WSC}\cap\mathrm{Pr}=S\cap\mathrm{Pr},\qquad \mathrm{WSF}\cap\mathrm{Sm}=S\cap\mathrm{Sm},\qquad \mathrm{As}=W_\infty\cap\mathrm{WSC}
\]
\cite[Corollaries~6.4.8, 6.4.16 and~6.4.18, pp.~268 and~272]{Cisinski2006}. For functors that are fibrations and cofibrations the first inclusion also follows by taking nerves in \citet[arXiv v3, Theorem~2.14]{Steimle2021}. The two lifting properties give cartesian and cocartesian fibrations of simplicial sets. Thus each strict pullback computes a homotopy pullback, which is invariant under weak equivalence of the base over \(Y\).
\item For \(W=W_\infty\) a functor belongs to \(S\) if and only if this can be seen on the base changes to the categories \([n]\): Theorem~\ref{thm:vi5-base-change-simplices}, after Rezk, and \cite[Proposition~6.4.14, p.~271]{Cisinski2006}.
\end{enumerate}

\paragraph{Which comparison has to survive a change of base?}
On scan~9 Grothendieck puts the inclusion of the fiber under \(\mathrm{Pr}\) and the maps between comma categories under \(\mathrm{WSC}\). To see the connection, take \(v\colon T\to Y\), put \(X_T=X\times_Y T\), and consider an arrow \(u\colon t\to t'\) of~\(T\). The two maps in question are
\[
 X_{v(t)}\xrightarrow{i_t}X_T/t\xrightarrow{u_*}X_T/t'.
\]
For a basic localizer \(W\), suppose that \(i_t\in W\) for all \(v,t\) and that \textcircled{a} holds over \(Y\). Then \textcircled{a} holds over every \(T\). Indeed, forgetting the change of base gives \(c_t\colon X_T/t\to X/v(t)\). Since \(c_t i_t\) is the original fiber inclusion into the comma category, two out of three gives \(c_t\in W\). Now
\[
                  c_{t'}u_*=v(u)_*c_t
\]
gives \(u_*\in W\) by cancelling \(c_{t'}\). This is the argument for weak nerve equivalences in \cite[on manuscript p.~127]{AstraDerXI}. Properness supplies the hypothesis on \(i_t\) by (1) above, since a coaspheric functor belongs to \(W\).

In \emph{Les Dérivateurs}, I, Proposition~9(a), the parenthesis raises this same question for cohomological equivalences \cite[pp.~67--68 and~72]{GrothDerivI2001}. The reference on manuscript p.~120 to Definition~1 leads to p.~113, as in the edition. For sets the test on \(q\colon A\to B\) asks whether restriction of sections is bijective for every presheaf of sets on \(B\) taking arrows to bijections. Cancelling \(c_{t'}\) would require testing systems on \(X_T/t'\) that need not come from \(X/v(t')\).

There is another way to get the transition, using the point test of Propositions~4 and~9\((c')\) \cite[pp.~63 and~72]{GrothDerivI2001}, \cite[on manuscript p.~104]{AstraDerIb}. Over each base with a terminal object compare the fiber at \emph{any} object with the total category. Selecting \(1_t\) in \(T/t\) gives \(i_t\), and selecting \(u\) in \(T/t'\) gives \(u_*i_t\). Now restrict a local system on \(X_T/t'\) first along \(u_*\), then along \(i_t\). The second restriction and the composite are bijections on sections, so the first is too \cite[Proposition~1, p.~61]{GrothDerivI2001}. The last step of the commentary \cite[on manuscript p.~104, final paragraph]{AstraDerIb} thus requires the comparison with the \emph{whole} category \(X_T/t'\). Merely taking the fiber comparison at the object \(u\) would give a category over \((T/t')/u\simeq T/t\) as target.

The distinction and the following example are due to Codex in Tome~VI.B \cite[after Theorem~25.62, pp.~2032--2033]{VIBCovers118}. Take \(Y=(0<1<2)\) and one object of \(X\) at each level. Make \(0\) initial, give \(1\) only its identity endomorphism, and put
\[
       \operatorname{Aut}(2)=G=C_2,\qquad
       \operatorname{Hom}(1,2)=G
\]
with postcomposition by left multiplication, no other endomorphisms and no arrows to lower levels. In \(X_T/t\) the object \(z\) above \(1_t\) receives an arrow from every object \(x\). Its automorphism group \(H\) acts transitively on these arrows, since the base arrow is prescribed and the lifts are either unique or form a \(G\)-torsor. The strict fiber is \(\mathbf B H\). For any presheaf \(L\) a section there is an \(H\)-fixed element \(s\) of \(L(z)\). It extends uniquely by \(L(h)s\) for any \(h\colon x\to z\), independently of \(h\) by transitivity and naturally by composition. Thus every \(i_t\) passes the test. The original comma categories have common initial object \(0\), so their local systems are constant up to isomorphism and all original transitions pass.

Over the edge \(1<2\), the transition includes \(\{1\}\) in the full subcategory on \(1,2\). The arrow labels give a functor from this subcategory to \(\mathbf B G\). The regular right \(G\)-set pulled back along it has no section, whereas its restriction to \(\{1\}\) has two. Thus the universal fiber test alone does not propagate the original transitions for these coefficients. For \(W_\infty\) the hypothesis already fails over \(Y\), since \(X_2=\mathbf B G\) maps to the contractible \(X/2\).

\subsection*{The inclusions of the chart}

In the middle of the chart there is the chain \(S\to\mathrm{WSB}\to\mathrm{WSF}\cap\mathrm{WSC}\), and in the second chart the chain from \(W\cap S\) to \(\mathrm{Tot\,As}\) and to \(\mathrm{As}\cap\mathrm{As}^{\circ}\). On the arrow from \(S\) to \(\mathrm{WSB}\) he writes a sign that seems to be~\(\ne\), and in the margin he asks whether \(\mathrm{WSB}\ne\mathrm{WSF}\cap\mathrm{WSC}\), and raises a question about a square. We take it to ask whether the square formed by \(\mathrm{Tot\,As}\), \(\mathrm{As}\), \(\mathrm{As}^{\circ}\) and \(W\) is ``non cartesian''. Above the chart he states that \(C\not\subset\mathrm{WSF}\) and \(F\not\subset\mathrm{WSC}\), and he asks whether \(C\cap\mathrm{WSF}\not\subset S\) and \(F\cap\mathrm{WSC}\not\subset S\). The reading of the two charts and of the
marginal questions is due to GPT-6 Astra (OpenAI, ChatGPT Pro mode, 18~November 2026).
Compare \cite[entries 444--448]{Astra118Tests} and the second reading of scan~5
by GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max, 1~December 2026). The crossed-out
comparisons involving \(\mathrm{WSB}\cap\mathrm{Sm}\) and
\(\mathrm{WSB}\cap\mathrm{Pr}\) are separate.

\begin{lemma}\label{lem:vi5-cote118-window}
Let \(W\) be a basic localizer and \(f\colon X\to Y\) a functor of the class \(\mathrm{WSB}\). Then for every arrow \(\gamma\colon c\to b\) of \(Y\) the functors \(X[\gamma]\to X/b\) and \(X[\gamma]\to c\backslash X\) that forget one of the two arrows belong to~\(W\).
\end{lemma}

\begin{proof}
Let \(p\colon Z\to B\) be a fibered category all of whose inverse image functors belong to \(W\), and let \(B\) have a final object~\(t\). We show first that the inclusion of every fiber \(Z_c\) in \(Z\) belongs to~\(W\). Choose inverse images. The functor \(Z_t\times B\to Z\) that sends \((z,c)\) to the inverse image of \(z\) under \(c\to t\) is cartesian, and on the fibers it induces the inverse image functors. So it belongs to \(W\) by the fibration axiom (Corollary~\ref{cor:vi4-bl-properties}(b)). The functor \(z\mapsto(z,t)\) from \(Z_t\) to \(Z_t\times B\) is right adjoint to the projection, so it belongs to \(W\), and the composite is isomorphic to the inclusion of~\(Z_t\). For another object \(c\) the composite of the inverse image functor \(Z_t\to Z_c\) with the inclusion of \(Z_c\) is joined to the inclusion of \(Z_t\) by a natural transformation, so we can apply Lemma~\ref{lem:vi4-bl-elementary}(a).

Now let \(Z\) be the category of the diagrams \(c\to f(x)\to b\) with fixed~\(b\). It is fibered over \(Y/b\), the fiber over \(\gamma\colon c\to b\) is \(X[\gamma]\), and the inverse image functors are functors \(X[\gamma]\to X[\gamma\kappa]\), which belong to \(W\) by assumption. The category \(Y/b\) has a final object. The functor \(Z\to X/b\) that forgets \(c\) has a right adjoint, which adds the object \(c=f(x)\). So \(X[\gamma]\to X/b\) belongs to~\(W\). The second assertion follows for the opposite categories, by Corollary~\ref{cor:vi4-bl-properties}(a).
\end{proof}

\begin{proposition}\label{prop:vi5-cote118-hierarchy}
Let \(W\) be a basic localizer.
\begin{enumerate}[label=\textup{(\alph*)}]
\item One has \(T\subset S\subset\mathrm{WSB}\subset\mathrm{WSC}\cap\mathrm{WSF}\) and \(\mathrm{Tot\,As}\subset\mathrm{As}\cap\mathrm{As}^{\circ}\subset W\). For a functor of \(S\) the following conditions are equivalent: it is aspheric; its fibers are \(W\)-aspheric; it belongs to~\(T\).
\item Suppose that \(W\) is contained in the class \(W_0\) of Example~\ref{ex:vi4-bl-first}. Then \(S\ne\mathrm{WSB}\) and \(T\ne\mathrm{Tot\,As}\), and also \(\mathrm{WSB}\ne\mathrm{WSC}\cap\mathrm{WSF}\) and \(\mathrm{Tot\,As}\ne\mathrm{As}\cap\mathrm{As}^{\circ}\).
\item Under the same assumption \(C\not\subset\mathrm{WSF}\) and \(F\not\subset\mathrm{WSC}\), and \(C\cap\mathrm{WSF}\not\subset S\) and \(F\cap\mathrm{WSC}\not\subset S\). The functors in the examples are discrete cofibrations and discrete fibrations.
\item For \(W=W_\infty\) there is a functor \(f\colon X\to[2]\) such that all base changes of \(f\) to \([1]\) belong to \(T\), but \(f\) does not belong to \(W_\infty\), and hence not to~\(S\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~118, scans~5 and~9 \cite{GrothCote118}. The inclusions of~(a) are those of his two charts; that \(C\not\subset\mathrm{WSF}\) and \(F\not\subset\mathrm{WSC}\) is his statement; the rest of (b), (c) and~(d) answers his questions, all in the sense that he expects. By Theorem~\ref{thm:vi4-bl-components} the assumption in (b) and~(c) excludes only the class of all functors and the class~\(W_{\mathrm{gr}}\).}

\begin{proof}
(a) Let \(f\) belong to \(T\) and let \(g\colon Y''\to Y'\) be a functor over \(Y\) that belongs to~\(W\). The base changes of \(f\) to \(Y''\) and to \(Y'\) belong to \(W\), so \(X\times_YY''\to X\times_YY'\) does. Let \(f\) belong to~\(S\). The functor \(Y[u]\to Y[u']\) is a functor over \(Y\) between categories with final objects, so it belongs to \(W\), and its base change is \(X[u]\to X[u']\). This is his own remark on scan~9. Let \(f\) belong to \(\mathrm{WSB}\) and let \(v\colon b\to b'\) be an arrow of~\(Y\). The composite of \(X[\id_b]\to X/b\) with \(X/b\to X/b'\) is also the composite of \(X[\id_b]\to X[v]\) with \(X[v]\to X/b'\). Three of these four functors belong to \(W\), by the lemma and by the assumption, so the fourth does. Hence \(\mathrm{WSB}\subset\mathrm{WSC}\), and dually \(\mathrm{WSB}\subset\mathrm{WSF}\). A totally aspheric functor belongs to \(\mathrm{WSB}\), so by the lemma the categories \(X/b\) and \(b\backslash X\) are \(W\)-aspheric. Aspheric functors belong to \(W\) by~(L4).

Let \(f\) belong to~\(S\). The inclusion of the final object in \(Y/b\) is a functor over \(Y\) that belongs to \(W\), so its base change \(X_b\to X/b\) belongs to~\(W\). Hence \(f\) is aspheric if and only if its fibers are \(W\)-aspheric. Every base change of \(f\) belongs to \(S\) and has the same fibers. So if the fibers are aspheric, all base changes are aspheric, and \(f\) belongs to~\(T\). Conversely the fibers of a functor of \(T\) are \(W\)-aspheric.

(b) Let \(X\) be the ordered set \(x_0<m_2>m_1<x_2\), and let \(f\colon X\to[2]\) send \(x_0\) to \(0\), \(m_1\) and \(m_2\) to~\(1\), and \(x_2\) to~\(2\). For \(i\le j\) the category \(X[i\le j]\) is the set of the elements of \(X\) over the interval from \(i\) to~\(j\). Five of these six ordered sets have a smallest or a largest element, and the sixth is \(X\) itself, which is a zigzag. So all are contractible, and \(f\) is totally aspheric. The part of \(X\) over \(\{0,2\}\) consists of \(x_0\) and \(x_2\), which are not comparable. So the base change of \(f\) along the inclusion of \(\{0,2\}\) transforms the inclusion of \(\{0\}\) into a functor from a point to a set with two elements, and \(f\) does not belong to~\(S\).

Let \(X\) be the ordered set with the elements \(0<a,b<2\), where \(a\) and \(b\) are not comparable, and let \(f\colon X\to[2]\) send \(a\) and \(b\) to~\(1\). All categories \(X/i\) have the smallest element \(0\) and all categories \(i\backslash X\) have the largest element~\(2\). So \(f\) is aspheric and coaspheric, and belongs to \(\mathrm{WSC}\cap\mathrm{WSF}\). But \(X[\id_1]\) is the set \(\{a,b\}\) and \(X[0\le2]=X\), so \(f\) is not in \(\mathrm{WSB}\) and not totally aspheric.

(c) The inclusion \(f\) of \(\{1\}\) in \([1]\) is a discrete cofibration. Both categories \(i\backslash X\) are points, so \(f\) belongs to \(\mathrm{WSF}\). The base change along \(f\) transforms the inclusion of \(\{0\}\) in \([1]\) into the functor \(\varnothing\to e\), so \(f\) is not in~\(S\). Next let \(Y\) be the ordered set \(0\leftarrow1\to2\), and let \(X\to Y\) be the discrete cofibration with the fibers \(\{p,q\}\), \(\{a,b\}\) and \(\{r\}\) over \(0\), \(1\) and~\(2\), in which \(a\) goes to \(p\) and \(b\) to~\(q\). Then \(X\) is the ordered set \(p\leftarrow a\to r\leftarrow b\to q\), which is contractible. The functor \(0\backslash X\to1\backslash X\) is the inclusion of \(\{p,q\}\) in \(X\), and it is not bijective on connected components. The opposite functors give the two statements for~\(F\).

(d) Let \(X\) be the ordered set with the four elements \(x_0\), \(d\), \(u\), \(x_2\) and the relations \(x_0<u\), \(d<u\), \(d<x_2\), \(x_0<x_2\), and let \(f\) send \(x_0\) to \(0\), \(d\) and \(u\) to \(1\), and \(x_2\) to~\(2\). Then \(X\) has the homotopy type of a circle. The fibers of \(f\) and the three parts of \(X\) over two elements of \([2]\) have a smallest or a largest element. Let \(X_1\to[1]\) be one of the base changes of \(f\), for a functor \([1]\to[2]\); so \(X_1\) and its two fibers are contractible. For a surjective arrow \(\sigma\colon[n]\to[1]\) the projection \(X_1\times_{[1]}[n]\to X_1\) has a right adjoint: it sends \(x\) to \((x,n)\) if \(x\) lies over~\(1\), and to \((x,i)\) if \(x\) lies over \(0\), where \(i\) is the largest element of \(\sigma^{-1}(0)\). So \(X_1\times_{[1]}[n]\) is contractible. For a constant arrow \(\sigma\) this category is the product of a fiber with~\([n]\). In both cases the inclusions of the fibers over \(0\) and over \(n\) are weak equivalences, and \(X_1\to[1]\) is a \(W_\infty\)-fibration by Theorem~\ref{thm:vi5-base-change-simplices}. Its fibers are aspheric, so it belongs to \(T\) by~(a).
\end{proof}

So for \(W_\infty\) the Serre condition cannot be tested on the base changes to \([1]\), even with aspheric fibers, as he suspects in the margin of scan~5, whereas properness can, by~(1) above. The test on all categories \([n]\) is point~(6).

\emph{What happens when weak equivalence need not preserve components?}
The separations in Proposition~\ref{prop:vi5-cote118-hierarchy}(b)
and~(c) hold as soon as one excludes the class of all functors.
To see the difficulty, take the
basic localizer \(W_{\mathrm{gr}}\) of
\cite[Examples~1.1.31 and~2.1.2]{Malt2005Book}. It detects only emptiness.
The disconnected fibers and windows of~(b) above are still nonempty.
Compare the test by supports in \cite[entry~414]{Astra118Tests}
and the discussion of scan~36 below.

Suppose then that \(W\ne\Fl(\Cat)\). We have
\(\varnothing\to e\) outside~\(W\), for otherwise
\(\varnothing\to A\) would be aspheric for every~\(A\) and
two out of three would give every functor. In particular it will
suffice to distinguish an empty category from one with a
contractible nerve.

Consider the full inclusion \(f\) of the object \(x\) in the category
\(Y\) of a retraction
\[
 b\xrightarrow{i}x\xrightarrow{r}b,\qquad
 ri=1_b,\qquad ir\ne 1_x .
\]
Here the only arrows are \(i,r,ir\) and the identities. Keep
\(ir\) in the source \(X\) of \(f\). If an arrow \(u\) starts at
\(x\), then the factorization \((1_x,u)\) is initial in \(X[u]\),
by fullness. Dually there is a final object if \(u\) ends at \(x\).
For \(\id_b\) the only factorization is \((i,r)\), with endomorphisms
\(1_x,ir\). The latter is a zero, hence gives a natural transformation
from the identity to the constant functor with value this object.
Thus all the windows are contractible. This is the factorization
test of \citet[Definition~6.9 and Theorem~6.10]{GrothStovicek2016}.
In particular \(f\) is totally aspheric and belongs to
\(\mathrm{WSB}\) for every basic localizer. Yet \(b\) is final
in \(Y\) and pulling back \(\{b\}\to Y\) along \(f\) gives
\(\varnothing\to X\). Thus \(f\notin S\), and a fortiori
\(f\notin T\).

For the second strict inclusion take the full subcategory on
\(0,2\) in \([2]\). Every overcategory has an initial object
over \(0\) and every undercategory has a final object over \(2\).
But the window over \(\id_1\) is empty and that over \(0\to2\) has
both objects. This separates both pairs of classes at once.
In~(c) the inclusion of \(\{1\}\) works without change. For
\(C\not\subset\mathrm{WSF}\) include just \(\{0\}\) in
\(0\leftarrow1\to2\). This discrete cofibration has no object
under \(2\) but has one under \(1\). Take opposites for \(F\).

For \(W_{\mathrm{gr}}\) the retraction explains the difference
between \(\mathrm{WSB}\) and \(S\). An identity factors through
the image precisely when its object is a retract of some \(f(x)\).
The windows over the two endpoint identities of an arrow both
map to the window over the arrow. Thus for \(\mathrm{WSB}\)
nonemptiness of the identity windows must propagate along zigzags.
Conversely, if every object in each component met by \(f\) is
such a retract, every window there is nonempty, and all windows
in the other components are empty. This gives \(\mathrm{WSB}\).

A nonempty source forces a map in
\(S\) to be surjective on objects. Indeed, include one point
in a discrete pair over \(Y\), sending that point to an arbitrary
object and the other to an object of the image. Conversely
surjectivity on objects gives \(T\) since it persists under every
base change. A map with empty source belongs to \(S\), and belongs
to \(W_{\mathrm{gr}}\) only if its target is empty. Consequently
\(S\cap W_{\mathrm{gr}}=T\). With aspheric fibers membership in
\(T\) is automatic here. Testing \(S\) on each base change to
\([1]\) asks just that both endpoints belong to the image or
neither does. Equivalently the image on objects must be a union
of connected components. The inclusion of
a point in a discrete pair shows the difference.

\hypertarget{vi5-dimension-test}{}\emph{How many dimensions must one test?}
In point~11 of cote~108 the test uses all vertices of all
simplices. The question on scan~5 of cote~118 asks for the
Serre condition on the restrictions to the arrows and adds a
hypothesis on the fibers. We can now give an exact answer to
both versions. We use \([d]\) for the ordered category on
\(0,\ldots,d\). Throughout, \(d\ge1\). The restrictions of
\(f\colon X\to Y\) are the
strict pullbacks along \emph{all} functors \([m]\to Y\)
with \(0\le m\le d\), including the degenerate ones. It suffices
to ask for membership in \(S\) on the restrictions to \([d]\),
since the smaller ordinals are retracts of \([d]\) and \(S\)
is stable under base change.

\begin{itemize}
\item For functors with \(W\)-aspheric fibers the restrictions
detect membership in \(S\) for all such functors if and only if
\(W_{d-1}\subseteq W\). Here \(W_{d-1}\) tests components and the
homotopy groups in degrees \(1,\ldots,d-1\).
In particular, arrows suffice precisely when \(W_0\subseteq W\).
\item Without any hypothesis on the fibers no finite bound works,
except when every functor is in \(W\). Testing in all dimensions
works precisely for \(W_\infty\) and for the class of all functors.
With \(W\)-aspheric fibers, testing in all dimensions works for
every \(W\).
\end{itemize}

The bound in the first assertion is the same as for
\(\Delta_{\le d}\) to be a \(W\)-test category
\cite[Proposition~9.2.17]{Cisinski2006}. Compare
Proposition~\ref{prop:vi4-bl-truncated}. The mechanism here
is visible in the pullbacks themselves. The argument for the
dimension bound and the preceding examples using a retraction
are due to Codex (OpenAI GPT-6.3 Astra, Ultra). For the two
questions compare \cite[point~11]{Astra108Tests} and
\cite[entry~455, question about edges]{Astra118Tests}.

\emph{From vertices to restrictions.}
Write \(X_K=X\times_YK\). For any basic localizer, the tests
on the restrictions through dimension \(d\) are equivalent to
\[
 X_{\sigma(i)}\longrightarrow X_{[m]}\quad\text{in }W
 \qquad(\sigma\colon[m]\to Y,\quad m\le d,\quad 0\le i\le m).
\]
Here \(X_{\sigma(i)}\) denotes the strict fiber. Necessity follows
by pulling back a vertex inclusion. Conversely fix such a
\(\sigma\). For every \([k]\to[m]\), even with \(k>d\), the map
\(X_{[k]}\to X_{[m]}\) belongs to \(W\). Factor through the
ordered image. For its inclusion, compare the two pullbacks with
the fiber over one vertex of that image, as in
\cite[point~11]{Astra108Tests}. For the surjection, the projection
between pullbacks has a right adjoint, using the last element in
each inverse image as in~(d) above.

Now let \(K\to[m]\) be arbitrary. The comparison
\[
 X_K\longrightarrow K\times X_{[m]}
\]
belongs to \(W\). Indeed, take the colimit in spaces over
\(\Delta/N(K)\) as in~\eqref{eq:vi5-simplices-colimit}. Compare
the diagram of the spaces \(|X_{[k]}|\) with the constant diagram
of value \(|X_{[m]}|\). The colimit of the second diagram is
\(|K|\times|X_{[m]}|\), and we apply
Theorem~\ref{thm:vi4-bl-dictionary}. The comparison is natural
over \([m]\). Since products with \(X_{[m]}\) preserve \(W\)
by Corollary~\ref{cor:vi4-bl-properties}(c), a map in \(W\)
over \([m]\) induces one in \(W\) between the pullbacks.
This is the required Serre condition on the restriction.

The argument applies without a bound as well. Thus
Proposition~\ref{prop:vi5-base-change-other} and
Theorem~\ref{thm:vi5-base-change-simplices} give the assertion
about all dimensions without a fiber hypothesis. Compare
\citet[Propositions~6.4.10 and~6.4.14]{Cisinski2006}. In the
first of these the vertex tests characterize the passage from
\(W_\infty\) on the base to \(W\) on the pullbacks. Requiring
this passage from \(W\) itself is the extra point here.

\emph{Sufficiency with aspheric fibers.}
For a map with \(W\)-aspheric fibers, \(S\) and \(T\) are
equivalent by Proposition~\ref{prop:vi5-cote118-hierarchy}(a).
Suppose the tests hold. For an arbitrary \(K\to Y\), set
\(B=N(K)\), \(E=N(X_K)\) and form the pullback
\[
\begin{tikzcd}
 E_d\arrow[r,hook]\arrow[d] & E\arrow[d]\\
 \operatorname{sk}_d B\arrow[r,hook] & B .
\end{tikzcd}
\]
Every simplex of the lower left corner is a degeneracy of one
in dimensions at most \(d\), allowing the identity. Over that
smaller simplex the map on realizations belongs to \(\overline W\),
by the vertex test and asphericity of the fiber. The same holds
over the original simplex by the right adjoint above.
Taking colimits over the simplices gives the result for the
left side. Indeed the degreewise argument for
\eqref{eq:vi5-simplices-colimit} works unchanged for this simplicial
subset. Over a fixed simplex of \(E_d\), its image with the identity
factorization is initial among the factorizations used there.

Both horizontal maps are inclusions containing every simplex
of the target in dimensions at most \(d\), since \(E_d\) is the
\emph{inverse image} of the skeleton. Each realization therefore
induces isomorphisms through degree \(d-1\), by attaching cells
of dimensions \(>d\). If \(W_{d-1}\subseteq W\), the two horizontal
maps belong on realization to \(\overline W\). This proves
\(X_K\to K\) belongs to \(W\) and gives \(T\). With tests in
all dimensions one simply takes the colimit over all simplices
of \(B\), with no assumption on \(W\) beyond the basic axioms.

\emph{Necessity.}
The obstruction in~(d) above was a circle. In dimension \(d\)
take the ordered set of nonempty proper subsets of \([d+1]\)
and send each subset to its largest element.
\[
 X=\{A:\varnothing\ne A\subsetneq[d+1]\}
     \longrightarrow [d+1],\qquad A\longmapsto\max A .
\]
For a nonempty proper subset \(J\) of the target the inverse
image contracts by
\[
 A\ \supseteq\ A\cap J\ \subseteq\ J .
\]
Indeed the middle term retains the largest element, and \(J\)
itself is an object. A map \([m]\to[d+1]\) with \(m\le d\)
has such an image. The same contraction and the right adjoint
for the surjection onto the image show that every pullback in
these dimensions has contractible nerve, including every fiber.
This holds also for every simplex of any dimension mapping
through one of these restrictions. Thus the restrictions belong
to \(T\) for \(W_\infty\) by
Theorem~\ref{thm:vi5-base-change-simplices} and
Proposition~\ref{prop:vi5-cote118-hierarchy}(a), hence to \(T\)
for \(W\).

But \(N(X)\) is the barycentric subdivision of
\(\partial\Delta^{d+1}\), a \(d\)-sphere. For \(X\to[d+1]\)
to belong to \(S\) it would have to belong to \(T\), so this
sphere would be \(W\)-aspheric. By
\cite[9.2.1, Corollary~9.2.15 and Proposition~9.2.17]{Cisinski2006}
this is equivalent to \(W_{d-1}\subseteq W\). Indeed the category
of simplices of the boundary has this same homotopy type.
This proves necessity. Finally, a finite bound without any
fiber assumption would imply the unrestricted test in all
dimensions. The only remaining case to exclude is \(W_\infty\),
for which the sphere just exhibited is not aspheric.

\subsection*{Base change}

Beside both charts he indicates stability under arbitrary base change. This is true for the classes \(F\), \(C\), \(\mathrm{Sm}\), \(\mathrm{Pr}\), \(S\) and \(T\) and for their intersections. For \(\mathrm{WSC}\) and \(\mathrm{As}\) he specifies smooth base change, and for \(\mathrm{WSF}\) and \(\mathrm{As}^{\circ}\) he specifies proper base change. These are point~(4) and its dual. Can base change along \(S\cap C\) fail to preserve \(\mathrm{WSC}\) or \(\mathrm{WSB}\), even when both maps are trivial? He asks this and the dual question. The starred note asks for \(f\in W\cap\mathrm{WSB}\) and \(g\in T\cap C\), which he describes as a cofibration whose fibers are trivial. We distinguish the lifting condition on scan~9 from the stronger convention of SGA~1. The class to be lost under base change reads \(WSE\) in the transcription. We understand \(\mathrm{WSC}\) here because the proposed test compares \(X'/y'\) with \(X'/e\) for a final object \(e\) of \(Y'\). Beside the assertion of smooth base change for \(\mathrm{WSC}\) on scan~9 he again questions whether base change by \(g\in S\) will work.

\begin{proposition}\label{prop:vi5-cote118-stability-and-testing}
Let \(W\) be a basic localizer, \(f\colon X\to Y\) a functor, \(g\colon Y'\to Y\) a second functor, and \(f'\colon X'\to Y'\) the base change of \(f\) along~\(g\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(g\) be a cofibration or a fibration. Then for every arrow \(u'\) of \(Y'\) the functor \(X'[u']\to X[g(u')]\) is universally in \(W_\infty\). So if \(f\) belongs to \(\mathrm{WSB}\), then \(f'\) does, and if \(f\) is totally aspheric, then so is~\(f'\).
\item Let \(W\) be contained in~\(W_0\). There are a functor \(f\) that is aspheric for \(W_\infty\) and a cofibration \(g\) with contractible fibers, both with \(Y=[1]\), such that \(f'\) is not in \(\mathrm{WSC}\).
\item Let \(W\) be contained in~\(W_0\). The classes \(\mathrm{WSB}\) and \(\mathrm{Tot\,As}\) are not stable under arbitrary base change. They can both be lost even for \(g\in T\cap C\) with \(C\) as on scan~9. In this example \(f\) is totally aspheric and \(f'\) fails even to belong to \(\mathrm{WSC}\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~118, scans~5 and~9 \cite{GrothCote118}. For a cofibration in the sense of SGA~1, (a) rules out the starred example with \(f\) totally aspheric. Part~(b) concerns \(\mathrm{WSC}\). For the condition on scan~9, (c) gives the example, using the zigzag of Claude Fable 5.2 in Proposition~\ref{prop:vi5-cote118-hierarchy}(b).}

\begin{proof}
(a) Let \(g\) be a cofibration and \(u=g(u')\), where \(u'\colon b_0'\to b_1'\). Then \(X'[u']\) is the fiber product of \(X[u]\) and \(Y'[u']\) over \(Y[u]\), so it is enough to show that \(Y'[u']\to Y[u]\) is a cofibration whose fibers have initial objects: such a functor is proper with aspheric fibers, and we apply~(3). Let \(b_0'\to z'\to b_1'\) be an object of \(Y'[u']\) with the image \(b_0\to z\to b_1\), and let \(w\colon z\to z_1\) be an arrow of \(Y[u]\) from this image to \(b_0\to z_1\to b_1\). Let \(\tilde w\colon z'\to z_1'\) be a cocartesian arrow over~\(w\). The arrow \(z'\to b_1'\) factors in exactly one way through \(\tilde w\) by an arrow over \(z_1\to b_1\). This defines an object \(b_0'\to z_1'\to b_1'\) of \(Y'[u']\) and an arrow to it, and one checks with the same property of \(\tilde w\) that this arrow is cocartesian. The fiber over an object \(b_0\to z\to b_1\) of \(Y[u]\) has an initial object: the one whose first arrow is a cocartesian arrow over \(b_0\to z\) with the source~\(b_0'\). Here we have used the universal property of a cocartesian arrow with respect to all arrows over a composite. The arrows that the conditions of scan~9 provide have it only with respect to the arrows over the same arrow of the base, so the argument is for cofibrations and not for precofibrations. For fibrations one passes to the opposite categories. The two conclusions follow, because the functors \(X'[u']\to X[u]\) are compatible with the functors of the definition of \(\mathrm{WSB}\).

(b) Let \(X\) be the ordered set \(x_0<p,q\) with \(f(x_0)=0\) and \(f(p)=f(q)=1\). Both categories \(X/i\) have the smallest element \(x_0\). Let \(Y'\) be the ordered set with the elements \(a\), \(b_0\), \(b_1\) and the relations \(b_0<b_1\) and \(a<b_1\), and let \(g\) send \(a\) to \(0\) and \(b_0\), \(b_1\) to~\(1\). This is a cofibration, and its fibers are \(\{a\}\) and \(\{b_0<b_1\}\). In \(X'\) there is no element over \(0\) below \((p,b_0)\) or \((q,b_0)\). So \(X'/b_0\) consists of these two elements, whereas \(X'/b_1=X'\) is the ordered set \((p,b_0)<(p,b_1)>(x_0,a)<(q,b_1)>(q,b_0)\), which is contractible.

(c) For the first functor \(f\) in the proof of Proposition~\ref{prop:vi5-cote118-hierarchy}(b) and the inclusion \(g\) of \(\{0,2\}\) in \([2]\) the category \(X'\) is a set with two elements, one over each object, and \(X'/0\to X'/2\) takes one component into a set of two components. This rules out \(\mathrm{WSC}\) and hence \(\mathrm{WSB}\).

To impose the extra conditions on \(g\), keep the same \(f\), the zigzag
\(x_0<m_2>m_1<x_2\) over \(0,1,1,2\), and take the diamond \(Y'\) with
\[
  a<b<d,\qquad a<c<d,\qquad b\text{ and }c\text{ incomparable}.
\]
Put \(g(a)=0\), \(g(b)=1\) and \(g(c)=g(d)=2\). For each source and each arrow out of its image there is a least lift. For the nonidentity arrows the least targets are \(b\) from \(a\) over \(0\to1\), \(d\) from \(b\) over \(1\to2\), and \(c\) from \(a\) over \(0\to2\). For an identity take the source itself. Thus \(g\in C\). The first two lifts compose to \(a\to d\), which is not the least lift over \(0\to2\). The fibers are a point, a point and the chain \(c<d\), so \(g\in T\) by~(1) and~(3).

The pullback \(X'\) is the zigzag
\[
  (x_0,a)<(m_2,b)>(m_1,b)<(x_2,d)>(x_2,c).
\]
Since \(d\) is final, \(X'/d=X'\) is contractible. But \(X'/c\) consists of the two incomparable elements \((x_0,a)\) and \((x_2,c)\). Hence the map \(X'/c\to X'/d\) in the suggested test on scan~5 fails to induce a bijection on components. This proves \(f'\notin\mathrm{WSC}\) and excludes \(\mathrm{WSB}\) and \(\mathrm{Tot\,As}\) by Proposition~\ref{prop:vi5-cote118-hierarchy}(a) and its proof.
\end{proof}

Thus, for \(W\subseteq W_0\), even cofibrations with contractible fibers can destroy \(\mathrm{WSC}\) and \(\mathrm{As}\), by~(b). They preserve \(\mathrm{WSB}\) and \(\mathrm{Tot\,As}\) by~(a). With only the lift condition of scan~9, (c) shows exactly where this last distinction breaks down. Passing to the opposite ordered sets gives the dual examples.

\emph{A base change for all the nontrivial cases.}
Take again \(W\ne\Fl(\Cat)\). For the conclusion of~(b) the same
\(g\) works if \(X\) consists of \(x_0\) alone. Then \(X'/b_0\)
is empty and \(X'/b_1\) is a point. This does not contradict
\cite[Proposition~6.4.9]{Cisinski2006}: for smooth base change
the transition remains in~\(W\), whereas here \(0\to1\) has
no lift to \(b_0\).

For~(c) take \(f\colon X\to Y\) from the retraction above.
Adjoin an initial object \(c\) to \(Y\), obtaining \(Y'\).
Extend the identity to \(g\colon Y'\to Y\) by sending \(c\)
to \(b\). This is possible since \(b\) is also initial in \(Y\).
The inclusion \(Y\to Y'\) is a section, and there is a natural
transformation over \(Y\) from the identity of \(Y'\) to the
composite of \(g\) with this section, given at \(c\) by \(c\to b\).
The section and transformation survive every pullback. Hence
\(g\in T\).

For an old source take the original arrow as lift. No arrow
from an old source has target \(c\). From \(c\) take the identity
over \(1_b\) and the unique arrow \(c\to x\) over \(i\). These
are initial lifts in the sense of scan~9, so \(g\in C\).
The composite of the lifts of \(i,r\) starting at \(c\) is
\(c\to b\). It is not initial over \(1_b\), since it cannot
factor the identity of \(c\). This is precisely where the extra
condition in SGA~1 \cite[VI, Definition~6.1]{SGA1} enters.
Now \(b\) is still final, and \(X'\) is just \(X\), mapping
to the old object \(x\). The test suggested in the margin
becomes
\[
 X'/c=\varnothing\longrightarrow X'/b\simeq X .
\]
It fails for every such \(W\). Thus both interpretations of the
failed test on scan~5 lead to an example under the lift condition
of scan~9, even with \(f\) totally aspheric for \(W_\infty\).
For the class of all functors both tests hold for every functor.

\subsection*{For which weak equivalences the boxes are true}

By point~(5) the boxes and the equality \(\mathrm{As}=W\cap\mathrm{WSC}\) are true for the usual weak equivalences. In the second chart he writes two more equalities of this kind, \(\mathrm{As}^{\circ}=W\cap\mathrm{WSF}\) and \(\mathrm{Tot\,As}=W\cap\mathrm{WSB}\).

\begin{theorem}\label{thm:vi5-cote118-scope}
Let \(W\) be a basic localizer that is not the class of all functors, and let the classes of the chart be defined with respect to~\(W\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(W\) is the class \(W_\infty\) of the usual weak equivalences.
\item \(\mathrm{Sm}\cap\mathrm{Pr}\subset S\).
\item \(\mathrm{WSC}\cap\mathrm{Pr}\subset S\).
\item Condition \textup{\textcircled{a}} in the definition of \(\mathrm{WSC}\) implies condition~\textup{\textcircled{b}}.
\item \(\mathrm{As}=W\cap\mathrm{WSC}\).
\item \(\mathrm{Tot\,As}=W\cap\mathrm{WSB}\).
\end{enumerate}
\end{theorem}
\sourcecredit{That (i) implies (ii) to (v) is Quillen's Theorem~B in the form of \citet[6.4.8, 6.4.15, 6.4.16 and~6.4.18, pp.~268--272]{Cisinski2006}. That (v) implies (i) is \cite[Théorème~6.4.22 and Remarque~6.4.23, pp.~273--274]{Cisinski2006}, with a proof that goes through simplicial sets. We did not find the statements for (ii), (iii), (iv) and~(vi) in the literature.}

\begin{proof}
Assume~(i). Then (ii) to (v) hold by point~(5). Let \(f\) belong to \(W_\infty\cap\mathrm{WSB}\). By Proposition~\ref{prop:vi5-cote118-hierarchy}(a) and by (v) it is aspheric, and by Lemma~\ref{lem:vi5-cote118-window} the categories \(X[\gamma]\) are then aspheric. This is~(vi).

For the converse we note that (iii) implies~(ii), because functors that are proper and smooth belong to \(\mathrm{WSC}\) by point~(4), and that (iv) implies (ii) for the same reason, since a proper functor with \textcircled{b} belongs to~\(S\). So let one of the conditions (ii), (v), (vi) be satisfied.

The class \(W\) is contained in~\(W_0\). If not, then \(W=W_{\mathrm{gr}}\) by Theorem~\ref{thm:vi4-bl-components}. Let \(j\) be the inclusion of \(\{0\}\) in the set \(\{0,1\}\). It is a fibration and a cofibration, it belongs to \(W_{\mathrm{gr}}\), and it belongs to \(\mathrm{WSB}\) because \(\{0,1\}\) has no arrows besides the identities. The inclusion of \(\{1\}\) belongs to \(W_{\mathrm{gr}}\), too, and its base change along \(j\) is \(\varnothing\to e\). So \(j\) is not in \(S\), and it is not aspheric. This contradicts each of the three conditions.

We use that every functor \(A\to B\) is the composite of an element of \(W_\infty\) and a functor that is proper and smooth for \(W_\infty\), and hence for~\(W\) (Section~\ref{sec:vi5-lifting-tests-agenda}, \cite[Théorème~3.2.45, p.~182]{Malt2020}). Let \(q\colon A\to B\) be a functor of \(W\) that is proper and smooth for~\(W_\infty\). We claim that its fibers are \(W\)-aspheric. Under~(v) the functor \(q\) is aspheric, because it belongs to \(\mathrm{WSC}\), and \(A_b\to A/b\) belongs to \(W\) because \(q\) is proper. Under (vi) we use that \(q\) is a \(W_\infty\)-fibration, so that it belongs to the class \(\mathrm{WSB}\) for \(W_\infty\), and then for~\(W\); hence it is totally aspheric, and aspheric, and we conclude in the same way. Under~(ii) let \(b\) be an object of~\(B\) and factor the functor \(e\to B\) with the value \(b\) as \(e\to P\to B\), where \(e\to P\) belongs to \(W_\infty\) and \(\pi\colon P\to B\) is proper and smooth. Then \(\pi\) belongs to~\(S\) by~(ii). The functor \(q\) is an arrow of \(W\) between categories over \(B\), so \(A\times_BP\to P\) belongs to \(W\), and \(A\times_BP\) is \(W\)-aspheric. On the other hand \(q\) is a \(W_\infty\)-fibration, so \(A_b\to A\times_BP\) belongs to~\(W_\infty\). Hence \(A_b\) is \(W\)-aspheric.

Next, every \(W\)-aspheric category \(C\) is aspheric. It is connected and not empty, because \(W\subset W_0\). Let \(c\) be an object and \(e\to P\to C\) a factorization as before. Then \(P\to C\) belongs to \(W\), so by the claim its fiber \(D\) over \(c\) is \(W\)-aspheric. By Theorem~\ref{thm:vi5-base-change-simplices} the homotopy type of \(D\) is the loop space of \(C\) at~\(c\). So this loop space is connected, and we can apply the same argument to~\(D\). By induction all iterated loop spaces of \(C\) are connected, and \(C\) is aspheric.

Finally let \(u\) be an element of \(W\) and \(u=qj\) with \(j\in W_\infty\) and \(q\) proper and smooth for~\(W_\infty\). Then \(q\) belongs to \(W\), its fibers are \(W\)-aspheric, and hence aspheric. By point~(3) for \(W_\infty\) the functor \(q\) belongs to \(W_\infty\), and so does~\(u\).
\end{proof}

For the class \(W_0\) the inclusion (ii) fails already for the covering of a group with two elements, regarded as a category with one object, by the category with two objects and exactly one arrow between any two of them. Label the objects \(0,1\) and send \(i\to j\) to \(j-i\) modulo two. Pulling back the inclusion of the point in the base gives the inclusion of the discrete pair into the connected total category \cite[entry~456]{Astra118Tests}.

In the second chart the classes \(W\cap S\), \(W\cap S\cap F\), \(W\cap S\cap C\), \(W\cap S\cap\mathrm{Sm}\) and \(W\cap S\cap\mathrm{Pr}\) have a second name: \(T\cap S\), \(T\cap F\), \(T\cap C\), \(T\cap\mathrm{Sm}\) and \(T\cap\mathrm{Pr}\). In the margin he proposes that for a Serre map, membership in \(W\), asphericity of the fibers and universal membership in \(W\) are equivalent. In particular he writes \(S\cap W=S\cap T\). One half of this is Proposition~\ref{prop:vi5-cote118-hierarchy}(a), for every~\(W\). The other half, that a functor of \(S\cap W\) has aspheric fibers, is true for \(W_\infty\) and more generally for the proper basic localizers of \citet[Définition~4.3.21, p.~195]{Cisinski2006}: a functor of \(S\) satisfies \textcircled{b}, and for a proper basic localizer a functor with \textcircled{b} that belongs to \(W\) is aspheric \cite[Corollaire~6.3.29, p.~260]{Cisinski2006}. It is not true for all basic localizers.

The two implications can also be distinguished using homotopy
pullbacks. Compare \cite[entry~433]{Astra118Tests}. In a separate reading of cotes~116 and~117
on 19~November 2026, GPT-6 Astra (OpenAI, ChatGPT Pro mode) also distinguished the implication for proper localizers from the unrestricted question.
In the relative category \((\Cat,W)\) the condition of \(S\) is
precisely that of a fibrillation in \citet[Definition~9.2 and
Proposition~9.3]{BarwickKan2013Manuscript}. It concerns pulling
back \emph{other} weak equivalences. To pull back the Serre map
itself, suppose the localizer is proper. By
\citet[Proposition~6.2.3]{Cisinski2006} each pullback square of
the map is then homotopy cartesian for \(W\). Thus if the map is
in \(W\), its pullback is too. Compare
\cite[Proposition~2.7]{Rezk1998} and
\cite[Lemma~9.6]{BarwickKan2013Manuscript}, both with right
properness. In particular \(W_{\mathrm{gr}}\) is covered by
the proper case as well as by the direct computation above
\cite[9.2.1, \(n=-1\)]{Cisinski2006}.

In the second chart, \(T\) is always contained in
\(\mathrm{Tot\,As}\), by base change to \(Y[u]\). Conversely,
for a Serre map total asphericity implies asphericity and hence
membership in \(T\). Thus replacing \(T\) by \(S\cap W\)
in this inclusion requires exactly the implication at issue.

\begin{counterexample}\label{ce:vi5-cote118-serre-in-w}
Let \(W\) be the class of the functors that induce isomorphisms of the integral homology groups \(H_0\) and \(H_1\) of the nerves. It is a basic localizer. Let \(p\colon\mathfrak S_3\to\{\pm1\}\) be the signature of the symmetric group, regarded as a functor between categories with one object. Then \(p\) is a fibration and a cofibration, and it belongs to \(S\cap W\). Its fiber is the group of order~\(3\), which is not \(W\)-aspheric. So \(S\cap W\ne T\), and the same is true after intersection with \(F\) and~\(C\).
\end{counterexample}

\begin{proof}
A map of spaces induces isomorphisms on \(H_0\) and \(H_1\) if and only if it induces equivalences of the spaces of maps to all sets and to all spaces \(K(A,1)\) with \(A\) commutative. Indeed, sets test components. On each component the mapping space into \(K(A,1)\) has components \(\Hom(H_1,A)\), fundamental group \(A\) at each map, and zero higher homotopy groups. These identifications follow from the cohomology description of maps into an Eilenberg--Mac Lane space. Varying \(A\) detects the map on \(H_1\) by Yoneda. Mapping into a fixed space carries colimits to limits, so a class defined by these tests has the properties (S1) and (S2) of Theorem~\ref{thm:vi4-bl-dictionary}. A surjective homomorphism of groups is a fibration and a cofibration, since all arrows are invertible. So \(p\) is a \(W_\infty\)-fibration, and for a category \(K\) over \(\{\pm1\}\) the category \(K'=K\times_{\{\pm1\}}\mathfrak S_3\) is the homotopy fiber product. It has the same connected components as \(K\). Choose the splitting of the signature given by a transposition. It provides a section after every base change. The fiber is \(BA_3\) and the connecting map out of \(\pi_2(|K|)\) vanishes by the section. Thus if \(G\) is the fundamental group of \(K\) at an object, that of \(K'\) is the semidirect product of \(G\) and the group \(A_3\) of order~\(3\), on which \(G\) acts through \(G\to\{\pm1\}\) by \(a\mapsto a^{\pm1}\). Its largest commutative quotient is the product of that of \(G\) with the coinvariants of \(A_3\) under \(G\). The coinvariants are \(A_3\) if the homomorphism \(G\to\{\pm1\}\) is trivial, and vanish otherwise, since multiplication by \(2\) on \(A_3\) is surjective. A map over \(\{\pm1\}\) respects the chosen splittings and induces the identity on the kernel. An isomorphism on \(H_0\) matches the components, and one on \(H_1\) then induces isomorphisms on their individual first homology groups. On each, the map to \(\{\pm1\}\) factors through this group. So a functor \(K_1\to K_2\) over \(\{\pm1\}\) that belongs to \(W\) induces a functor \(K_1'\to K_2'\) that belongs to~\(W\). Hence \(p\) belongs to~\(S\). For \(K=\{\pm1\}\) the homomorphism is not trivial, so \(H_1(\mathfrak S_3)\to H_1(\{\pm1\})\) is an isomorphism, and \(p\) belongs to~\(W\). The first homology group of the fiber has three elements.
\end{proof}

By the corollary of Cisinski just cited this basic localizer is not proper. We do not know for which basic localizers \(S\cap W=T\).

\subsection*{The two factorizations and the table of scan~14}

He opens the second part by observing that an arbitrary functor need be neither a cofibration nor a fibration. He expresses this also in terms of closed and open immersions. He gives two replacements by functors of these kinds. An \emph{open immersion} is the inclusion of a sieve, and a \emph{closed immersion} the inclusion of a cosieve; these are the monomorphisms among the discrete fibrations and the discrete cofibrations. For a functor \(f\colon X\to Y\) let \(\mathrm{Fib}(f)\) be the category of the triples \((b,x,b\to f(x))\), with the functors
\[
  f^\flat\colon\mathrm{Fib}(f)\to Y,\qquad \rho_f\colon\mathrm{Fib}(f)\to X,\qquad \mu_f\colon X\to\mathrm{Fib}(f),\quad x\mapsto(f(x),x,\id).
\]
Then \(f=f^\flat\mu_f\). The category \(\mathrm{Cofib}(f)\) of the triples \((x,b,f(x)\to b)\) is the one that occurred above. For the second construction he writes the functor in the other direction. For \(f\colon Y\to X\) let \(C(f)\) be the category that contains \(Y\) and \(X\) as full subcategories, in which the arrows from \(y\) to \(x\) are the arrows \(f(y)\to x\) of \(X\) and there are no arrows from \(X\) to~\(Y\). With the inclusions \(f^\natural\colon Y\to C(f)\) and \(\sigma_f\colon X\to C(f)\) and the functor \(\lambda_f\colon C(f)\to X\) that is \(f\) on \(Y\) and the identity on \(X\), one has \(f=\lambda_ff^\natural\). The dual constructions are \(\mathrm{Cofib}(f)\) and \(C'(f)=C(f^{\op})^{\op}\). The table on scan~14 lists for each of the six functors the classes to which it belongs. In our notation it reads as follows; ``tr'' stands for trivial, that is, for the intersection with~\(W\).

\Needspace{10\baselineskip}{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
For \(f\colon Y\to X\) & For \(f\colon X\to Y\) \\
\midrule
\(f^\natural\in{}\)fibration\({}\cap{}\)mono & \(f^\flat\in{}\)fibration (not yet Serre) \\
\(\sigma_f\in{}\)cofibration\({}\cap{}\)mono\({}\cap{}\)tr & \(\rho_f\in{}\)cofibration\({}\cap{}\)Serre\({}\cap{}\)tr \\
\(\lambda_f\): not a fibration or cofibration nor Serre, but trivial fibers (with final object) & \(\mu_f\): not a fibration nor cofibration nor Serre~? \\
\((\lambda_f,\sigma_f)\) adjoint~? & \((\mu_f,\rho_f)\) adjoint \\
\bottomrule
\end{longtable}}

\begin{proposition}\label{prop:vi5-cote118-immersions}
Let \(W\) be a basic localizer that is not the class of all functors.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(f\colon X\to Y\) be a functor. Then \(f^\flat\) is a fibration with the fibers \(b\backslash X\). It belongs to \(S\) if and only if \(f^{\op}\) satisfies condition~\textup{\textcircled{b}}; for \(W=W_\infty\) this means that \(f\) belongs to \(\mathrm{WSF}\). The functor \(\rho_f\) is a cofibration with the fibers \(Y/f(x)\), it belongs to \(T\), and it is left adjoint to~\(\mu_f\).
\item The functor \(\mu_f\) is fully faithful, injective on objects, and coaspheric. If it is a prefibration or belongs to \(S\), then it is an isomorphism. It is a precofibration if and only if its image is a cosieve, in which case it is a cofibration. This can happen without \(\mu_f\) being an isomorphism.
\item Let \(f\colon Y\to X\) be a functor. Then \(f^\natural\) is an open immersion and \(\sigma_f\) is a closed immersion, and \(\lambda_f\) is left adjoint to~\(\sigma_f\). If \(Y\) is not empty, then neither \(f^\natural\) nor \(\sigma_f\) belongs to~\(S\). The functor \(f^\natural\) is aspheric if and only if \(f\) is.
\item Every base change of \(\lambda_f\) has a right adjoint. So \(\lambda_f\) belongs to \(T\), and in particular to~\(S\). It is proper. It is smooth if and only if \(f\) is smooth, and it is a prefibration if and only if \(f\) is one. It is a precofibration if and only if for every arrow \(x\to x'\) of \(X\) and every \(y\in Y_x\) the category of the arrows of \(Y\) over \(x\to x'\) with source \(y\) is empty or has an initial object.
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~118, scans~11, 12 and~14 \cite{GrothCote118}. The entries of his table for \(f^\natural\), \(\sigma_f\), \(f^\flat\) and \(\rho_f\) are confirmed. Scan~14 has a question mark after the first pair of adjoints. In both pairs the retraction is the left adjoint, even though \(\mu_f\) is written first in the second pair. The entry for \(\mu_f\) is right up to the case of a cofibration. The entry for \(\lambda_f\) is to be corrected in one point: \(\lambda_f\) is always a Serre map, and a trivial one.}

\begin{proof}
(a) The arrow \((b',x,b'\to b\to f(x))\to(b,x,b\to f(x))\) is cartesian over \(b'\to b\), and the arrow \((b,x,b\to f(x))\to(b,x',b\to f(x)\to f(x'))\) is cocartesian over \(x\to x'\). The fiber \(Y/f(x)\) of \(\rho_f\) has a final object, so \(\rho_f\) belongs to \(T\) by point~(3). An arrow from \((b,x,b\to f(x))\) to \(\mu_f(x')\) is given by an arrow \(x\to x'\). The statement on \(S\) is the dual of the equivalence of \textcircled{b} and \textcircled{a$'$} that was shown after the first table, and for \(W_\infty\) we apply point~(5).

(b) A functor with a left adjoint is coaspheric. Let \((b,x,\alpha)\) be an object of \(\mathrm{Fib}(f)\) that is not in the image of~\(\mu_f\). There is an arrow from it to \(\mu_f(x)\), given by \(\alpha\) and \(\id_x\), and this arrow defines a functor \([1]\to\mathrm{Fib}(f)\). The base change of \(\mu_f\) along this functor is the inclusion of \(\{1\}\) in~\([1]\), which is not a prefibration and not in~\(S\). Both properties are stable under base change. So in both cases \(\mu_f\) is bijective on objects, and then it is an isomorphism. The inclusion of a full subcategory is a precofibration if and only if the subcategory is a cosieve. For \(X=e\) and the object \(1\) of \(Y=[1]\) the functor \(\mu_f\) is the inclusion of \(\{1\}\) in~\([1]\). In a full cosieve any arrow with source in the subcategory is itself a lift, and compositions of such lifts remain lifts.

(c) For \(y\in Y\) and \(x\in X\) the arrows from \(y\) to \(\sigma_f(x)\) are the arrows from \(\lambda_f(y)=f(y)\) to \(x\), and the same holds for objects of \(X\) in the place of~\(y\). If \(y\) is an object of \(Y\), there is an arrow \(y\to f(y)\) in \(C(f)\). The base changes of \(f^\natural\) and of \(\sigma_f\) along the corresponding functor \([1]\to C(f)\) are the inclusions of \(\{0\}\) and of \(\{1\}\) in \([1]\), and these are not in \(S\) by the proof of Proposition~\ref{prop:vi5-cote118-hierarchy}(c). The categories of the objects of \(Y\) over an object \(y\) of \(C(f)\) have final objects, and over \(x\in X\) one obtains the category \(Y/x\) defined by~\(f\).

(d) For a functor \(K\to X\) let \(f_K\colon Y\times_XK\to K\) be the base change of~\(f\). Then \(C(f)\times_XK=C(f_K)\), and the base change of \(\lambda_f\) is \(\lambda_{f_K}\), which has a right adjoint by~(c). For the other assertions let \(\xi\colon x\to x'\) be an arrow of~\(X\). The arrows of \(C(f)\) over \(\xi\) with the source \(x\) form a category with one object. The arrows over \(\xi\) with a source \(y\in Y_x\) are the arrows \(y\to y'\) of \(Y\) over \(\xi\) and one arrow \(y\to x'\), and the latter is a final object of their category. There is no arrow from this new object to any of the old ones. Thus if there are old objects, an initial object must already be initial among them. Conversely such an initial object stays initial. If there are none, the new object is alone. So \(\lambda_f\) is proper by the third condition for \(\mathrm{Pr}\), and the statement on precofibrations follows. The arrows over \(\xi\) with the target \(x'\) form a category with a final object, namely~\(\xi\). Those with a target \(y'\in Y_{x'}\) are the arrows of \(Y\) over \(\xi\) with this target. This gives the statements on smooth functors and on prefibrations.
\end{proof}

So for the usual weak equivalences \(f^\flat\) fails to be Serre unless \(f\) belongs to \(\mathrm{WSF}\); this is the condition \textcircled{a$'$} in his definition of that class. The fibers of \(\lambda_f\) are the categories that are obtained from the fibers \(Y_x\) by adding a final object, as he says, and by~(d) the functor \(\lambda_f\) is in general neither a fibration nor a cofibration.

\subsection*{The notes in the margin of scan~12}

Next to the two factorizations there is a picture in the form of a cross, with ``Serre'' at the top, ``fibration'' and ``cofibration'' on the two sides, and ``mono'' and ``discrete'' at the bottom. It names the intersections: Serre fibrations and Serre cofibrations, open and closed immersions, and the trivial ones of each kind. A note in the margin, which is repeated in part on scan~14, relates the four notions. Let us call a functor \emph{discrete} if its fibers have no arrows besides the identities. For \(W=W_\infty\) what he writes there is true, if one sign is read as an inclusion.

\begin{proposition}\label{prop:vi5-cote118-discrete}
Let \(W\) be a basic localizer contained in~\(W_0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item A discrete functor that is proper is a discrete cofibration, and a discrete functor that is smooth is a discrete fibration. Such a functor need not be a monomorphism.
\item An open or closed immersion belongs to \(S\) if and only if it is the inclusion of a direct summand.
\item For \(W=W_\infty\) the discrete functors of \(S\) are the coverings, that is, the discrete fibrations whose inverse image maps are bijective. They are smooth and proper. A discrete functor of \(T\) is an isomorphism.
\item There is a functor to \([1]\) that is proper and belongs to \(T\) and that is not a precofibration. There are functors of \(T\) that are proper and not smooth. In particular \(\mathrm{Sm}\cap\mathrm{Pr}\ne S\).
\end{enumerate}
\end{proposition}
\sourcecredit{Cote~118, scans~12 and~14 \cite{GrothCote118}.}

\begin{proof}
(a) By the third condition for \(\mathrm{Pr}\) the arrows over a given arrow with a given source form an aspheric category. If \(f\) is discrete, this category has no arrows besides the identities, so it is a point. The coverings are examples that are not monomorphisms.

(b) Let \(Z\) be a cosieve of \(X\) whose inclusion belongs to~\(S\). If there were an arrow \(x\to z\) with \(z\in Z\) and \(x\notin Z\), the base change along the corresponding functor \([1]\to X\) would be the inclusion of \(\{1\}\) in~\([1]\). So \(Z\) is also a sieve, and \(X\) is the sum of \(Z\) and its complement. Conversely let \(u_1\amalg u_2\) be a sum of two functors that belongs to~\(W\). If the source of \(u_1\) is not empty, then \(u_1\) is a retract of \(u_1\amalg u_2\), by means of constant functors, so it belongs to \(W\) by Corollary~\ref{cor:vi4-bl-properties}(c). If it is empty, then so is the target, because \(u_1\amalg u_2\) is bijective on connected components. So base change to a direct summand respects~\(W\).

(c) Let \(f\colon X\to Y\) be discrete and in~\(S\), and let \(u\colon b_0\to b_1\) be an arrow of~\(Y\). The category \(X\times_Y[1]\) defined by \(u\) is a graph whose vertices are the elements of the sets \(X_{b_0}\) and \(X_{b_1}\) and whose edges are the arrows of \(X\) over~\(u\). The inclusions of the two sets are weak equivalences. So every connected component is a tree with exactly one vertex in each of the two sets, that is, one edge. Hence the arrows over \(u\) define a bijection of \(X_{b_0}\) onto \(X_{b_1}\). Conversely a covering is a fibration and a cofibration, so it is smooth and proper, and it belongs to \(S\) by point~(5). If \(f\) belongs to \(T\), its fibers are aspheric, so they are points, and a covering with such fibers is an isomorphism.

(d) Let \(X\) be the ordered set that is obtained from \(P=\{p_1<r>p_2\}\) by adding a smallest element \(x_0\), and let \(f\colon X\to[1]\) send \(x_0\) to \(0\) and \(P\) to~\(1\). The arrows over \(0\to1\) with the source \(x_0\) form the category \(P\), which is aspheric and has no initial object. So \(f\) is proper and not a precofibration, and it belongs to \(T\) by point~(3). The functor \(\lambda_f\) of a functor \(f\) that is not smooth is an example for the second statement, by Proposition~\ref{prop:vi5-cote118-immersions}(d).
\end{proof}

The sign between ``smooth\({}\cap{}\)proper'' and ``Serre'' is uncertain. For \(W_\infty\), point~(5) gives the inclusion and (d) makes it strict. The inclusion itself depends on \(W\), as Theorem~\ref{thm:vi5-cote118-scope} shows.

\hypertarget{vi5-discrete-covers}{}\emph{When does the margin characterize coverings?}
There are two implications in~(c). The first holds for every
\(W\subsetneq W_0\). For the converse, even integral homology can exclude coverings.
Compare the reading of the margin and the example over the group of
order two in \cite[the second chart and entry~456]{Astra118Tests}.

Indeed the two endpoint tests still give exactly one vertex
of each kind in every component of the graph in~(c). Choose
one such component. The inclusion of its first vertex belongs
to \(W\), by retraction from the inclusion of the entire first
layer. To retract, send every other component to that vertex.
If there are two parallel arrows, keep two and send all the
others to the first of them. A second retraction now gives
the inclusion of a point in the category with two parallel
arrows. Its nerve realizes a circle. By two out of three the
circle would be \(W\)-aspheric, forcing \(W_0\subseteq W\)
by the \hyperlink{vi5-dimension-test}{dimension argument}
with \(d=1\) \cite[Proposition~9.2.17]{Cisinski2006}.
Thus each lift is unique. In particular every discrete map
in \(T\) is still an isomorphism, since its fibers are points.

\emph{Components alone.}
For \(W_0\) the exact test for a discrete \(f\colon X\to Y\)
to belong to \(S\) is as follows. In each component of \(X\)
above a component \(D\) of \(Y\) there must be exactly one
object over every object of \(D\) and at least one lift of
every arrow of \(D\). This is the discrete case of
\cite[C.8]{Localizers118Poles}, \cite[B.17]{BisiteCovers118},
\cite[D.3]{ResidueCovers118} and \cite[G.4]{StrataCovers118}.
See also \cite[Proposition~27.40, p.~2155]{VIBCovers118}.
Pull back a vertex inclusion into \(D\), then the two endpoint
inclusions into each arrow. The first test gives the objects
and the second joins them across the arrow. Conversely, for
\(Z\to Y\), any zigzag in \(Z\) lifts in each prescribed
component of \(X\) above the same base component. Uniqueness
of the objects lets one join the successive lifts. Thus
\[
  \pi_0(X\times_Y Z)\ \simeq\
  \pi_0 X\times_{\pi_0 Y}\pi_0 Z
\]
naturally, as required. In particular the functor from the
parallel pair to \([1]\) identifying its two arrows even
belongs to \(T\). The two-sheeted covering over the group of
order two above fails the object test.

\emph{Truncations in positive degree.}
For \(W_n\), \(n\geq1\), every covering belongs to \(S\).
Use the argument for \(W_1\) in \cite[B.13]{BisiteCovers118}
and \cite[Proposition~29.47, p.~2235]{VIBCovers118}. In any base change
a string of arrows lifts uniquely from a specified sheet at any
one of its vertices. Thus the nerve gives a simplicial covering
and realization gives a covering of spaces
\cite[Definition~2.15 and Propositions~2.17 and~2.21]{Tanaka2013Covers}.
Above each connected component the components upstairs are the
orbits of the sheets under loop transport. Indeed a path joining
two sheets projects to a loop and conversely one lifts the loop.
The fundamental group at a sheet identifies with its stabilizer,
and in higher degrees projection induces isomorphisms
\cite[Propositions~1.31 and~4.1]{Hatcher2002}. A comparison in
\(W_n\) over \(Y\) identifies the orbits and stabilizers and
hence gives the required isomorphisms through degree~\(n\)
upstairs. This includes empty and infinite sets of sheets.

\emph{The obstruction in first homology.}
Suppose every integral homology equivalence belongs to \(W\)
and every functor in \(W\) induces isomorphisms on integral
\(H_0\) and \(H_1\). Then the discrete maps of \(S\) are
precisely the coverings with trivial monodromy on each base
component. In particular this applies to the localizer of
Counterexample~\ref{ce:vi5-cote118-serre-in-w}. For integral
homology in all degrees the conclusion also follows from
\cite[Theorem~29.46, p.~2234]{VIBCovers118}, since inverting any prime
in \(\mathbb Z\) leaves a nonzero group. The passage to the
two lowest degrees here uses a graph calculation by Codex
(OpenAI GPT-6.3 Astra, Ultra) with the substitution of
\cite[H5.2, equations (H5.2.2)--(H5.2.3)]{Reversible118}.
Compare \cite[Counterexample~25.7, p.~1967, and the proof of
Proposition~29.40, pp.~2229--2230]{VIBCovers118}.

In fact \(W\subsetneq W_0\), as the parallel pair shows.
A covering with trivial monodromy is a product on each
component, by transport from any one object. Base change
therefore takes a comparison in \(W\) to a disjoint union of copies
of its restrictions to the base components. These restrictions
belong to \(W\) by~(b), and their sum belongs to \(W\)
by the relative Theorem~A over the discrete index set. Indeed the
slices over an index give precisely the corresponding summand.
This is the argument on scan~26 of cote~118
\cite{GrothCote118}, discussed in
Section~\ref{sec:vi5-fractions-saturation}.

Now suppose some loop moves a sheet. Represent it by a
closed zigzag of arrows in \(Y\), since edge paths generate
the fundamental group of a realization. Draw the zigzag as
a polygon \(x\) and attach a loop \(y\) at its initial
vertex. Use the incidence category of this graph, with
objects the vertices and edges and one arrow from a vertex
to an edge for each incidence, two for a loop. There are no
other nonidentity arrows. Its nerve realizes the subdivided
graph. Map it to \(Y\) by sending each polygon edge to
the target of the corresponding arrow and the incidences to
that arrow and the identity at its target. Map \(y\) constantly.
Call the transport round \(x\) in order of traversal \(g\).

Keep \(x\) fixed and subdivide the source loop \(y\) to run
along \(yx^{-1}y^{-1}xy\), read from left to right. Use one
edge for every edge traversed, interchanging the incidences
for a backward step. This gives a functor from the new incidence category to the
old one. Map the source to \(Y\) by composition. The functor between incidence categories induces an isomorphism
on integral homology.
Both graphs are connected, the exponent sums give the identity
on the two generators of \(H_1\), and higher homology vanishes.

Pull back the covering to the two graphs. Each lifted copy of
the source loop is closed. Starting at sheet \(s\) it traces
\[
 s\xrightarrow{y}s\xrightarrow{x^{-1}}g^{-1}s
  \xrightarrow{y^{-1}}g^{-1}s\xrightarrow{x}s
  \xrightarrow{y}s .
\]
The two polygon paths cancel as chains. The comparison fixes
the inverse image of the polygon. On either side, attaching
the loops at its vertices adds a free direct summand to first
homology, one generator \(e_s\) per sheet over the initial
vertex. On this summand the comparison is
\[
                  e_s\longmapsto 2e_s-e_{g^{-1}s}.
\]
On a cycle of length \(m>1\) the cokernel is cyclic of order
\(2^m-1\), by successively eliminating generators using
\(e_{g^{-1}s}=2e_s\). On an infinite orbit of \(g\) it is
\(\mathbb Z[1/2]\), via \(e_{g^{-k}s}\mapsto 2^k\) for
\(k\in\mathbb Z\). Indeed any finite relation reduces to
one at the smallest index involved. Either orbit obstructs
surjectivity on \(H_1\). This proves the assertion. The
conjugate \(yxyx^{-1}y^{-1}\) used for the three sheets in
\cite[B.11]{BisiteCovers118} would merely permute the
generators here, as \(y\) acts trivially on the sheets.

\subsection*{The cofibers}

In an oval below the table on scan~14 he asks about the maps from \(X\) to the cofibers of \(f^\natural\) and from \(Y\) to those of \(\sigma_f\). He does not say what a cofiber is. On the next pages he studies amalgamated sums of categories along immersions, among them the sum with a point, which contracts a subcategory (Section~\ref{sec:vi5-gluing-amalgamated}). If one reads the two lines in this sense, they ask for the functors from \(X\) to \(C(f)\amalg_Ye\) and from \(Y\) to \(C(f)\amalg_Xe\), for \(f\colon Y\to X\).

In \(C(f)\amalg_Xe\), every arrow \(y\to x\) from \(Y\) to \(X\) becomes equal to the image of \(y\to f(y)\), since it factors through this arrow by an arrow of \(X\). We obtain the cone \(C(Y)\) of scan~11, with \(Y\) open and the added object final. Its contractibility agrees with the fact that \(\sigma_f\) is a weak equivalence.

The other sum \(C(f)\amalg_Ye\) has \(X\) as a closed subcategory and one further object \(*\). There are no arrows from \(X\) to \(*\). The arrows from \(*\) to \(x\) form the set \(\pi_0(Y/x)\), since collapsing the arrows in \(Y\) identifies two representatives precisely along zigzags in \(Y/x\). Composition with an arrow \(x\to x'\) acts by postcomposition on these representatives. These prescriptions give the universal property of the sum.

By \eqref{eq:vi4-co-collage} the comparison from the homotopy cofiber of \(f\) to the homotopy type of this sum is induced by the map over \(|X|\)
\[
 |Y|\simeq\colim_{x\in X}|Y/x|
    \longrightarrow \colim_{x\in X}\pi_0(Y/x).
\]
Both colimits are taken in spaces. For the first equivalence, the category of triples \((y,x,f(y)\to x)\) projects to \(Y\) with left adjoint \(y\mapsto(y,f(y),\id)\). Its projection to \(X\) agrees up to homotopy with the composite through \(Y\), by the arrow in the triple. If each component of each \(Y/x\) is aspheric, the displayed map is an equivalence. In general information can be lost. Take \(X=e\) and for \(Y\) the one-object category of the group \(\Z\). The sum is \([1]\), while the homotopy cofiber of \(f\), or equivalently of \(f^\natural\), is the suspension of a circle. Compare Theorem~\ref{prop:vi5-cat-pushout-failures}.

\subsection*{Strict homotopisms}

The faint lines beside the second chart on scan~3 involve the symbols \(\mathrm{strh}\), \(\mathrm{strSm}\) and \(\mathrm{strPr}\). On scan~8 a faint curve meets the arrow from \(X\) to \(Y\) at its head, beside the words ``strict homotopism''. A further line of symbols is uncertain. What do the factorizations on scans~11 and~12 tell us about the word ``homotopism'', which occurs on scan~12 next to the retraction \(\rho_f\) and the sections \(\sigma_f,\sigma'_f\)?

Compare \emph{Pursuing Stacks} \cite[scans~19 and~22, typescript pp.~106 and~109]{GrothCote134-4} and Definition~\ref{def:vi4-co-homotopy}. A homotopism is invertible modulo the given homotopy relation. In \(\Cat\), homotopies with interval \([1]\) are natural transformations, since they are functors \([1]\times A\to B\). Proposition~\ref{prop:vi5-cote118-immersions} gives
\[
  \rho_f\mu_f=\id,\quad \id\longrightarrow\mu_f\rho_f,
  \qquad
  \lambda_f\sigma_f=\id,\quad \id\longrightarrow\sigma_f\lambda_f .
\]
The first transformation at \((b,x,\alpha)\) is \((\alpha,\id_x)\). The second is the identity on the copy of \(X\) and the arrow \(y\to f(y)\) represented by \(\id_{f(y)}\) on the copy of \(Y\). The dual construction reverses the transformation for the open section \(\sigma'_f\). Thus the maps marked on scan~12 have inverses up to this homotopy relation.

The adjective ``strict'' on p.~109 qualifies an \emph{interval} with a composition law. It does not settle the meaning of \(\mathrm{strh}\) on scan~3. In particular a line there connects \(\mathrm{strh}\) to \(W\cap S\). If it is read as an inclusion in \(W\cap S\), invertibility up to natural transformations alone cannot be the intended test. For \(f=\id_e\) the closed section is the inclusion of \(\{1\}\) in \([1]\). It has the inverse just described, yet pulling back \(\{0\}\to[1]\) along it gives \(\varnothing\to e\), which is outside \(W_\infty\). The precise conditions on the three symbols remain unspecified on these sheets.

\hypertarget{vi5-strict-line}{}\emph{The line between the two charts.}
Claude Opus 5.5 (Anthropic) connects the last symbol
on the right of manuscript p.~2 with the words on p.~7 and
notes the absence of definitions for the strict variants
\cite[cote~118, manuscript pp.~2, 7]{GrothCote118}. These are
scans~3 and~8. This leaves the direction of the line open.
For the opposite direction one can test \(W\cap S\) even
inside \(F\cap C\). Can one invert every such functor up to a
zigzag of natural transformations? The answer is negative even
for a projection to a point, for every basic localizer.

Indeed, for a nonempty finite ordered set \(P\), the map
\(P\to e\) is invertible up to such zigzags precisely when one
can reduce \(P\) to a point by successively deleting an element
whose strict lower set has a greatest element or whose strict
upper set has a least element. These are the beat points.
This is the argument of Stong \cite[Theorem~3, p.~330]{Stong1966Finite}
in the order formulation of \cite[Theorem~4.4]{BarmakMinian2012}.
Each deletion has a retraction comparable with the identity,
sending just the deleted element to the indicated neighbour.
Conversely a contraction passes to a retract by composing on
both sides. On the remaining set without beat points any
order preserving map \(g\leq\id\) is the identity. Otherwise a
minimal moved element \(x\) has every \(y<x\) fixed, hence
\(y=g(y)\leq g(x)<x\), making \(g(x)\) the greatest element
below \(x\). Dually this holds for \(g\geq\id\). No zigzag from
the identity can then reach a constant unless one point remains.

Take the nine points in \cite[preprint, pp.~3--4, Figure~1]{CianciOttinaNine}.
Cianci and Ottina trace the example to
\cite[Figure~2]{Rival1976Finite}. Compare also
\cite[Example~4.3.3, p.~64]{Barmak2011Finite}.
For each middle point the following table gives all the points
immediately below and above it. Use transitivity for the rest.
\[
 \begin{array}{c|ccc}
       & b_1 & b_2 & b_3\\ \hline
 \text{above} & a_1,a_2 & a_1,a_3 & a_2,a_3\\
 \text{below} & c_1,c_2 & c_1,c_2,c_3 & c_2,c_3
 \end{array}
\]
There are no beat points. But in the order complex the link
of \(a_2\) is just the path
\(c_1,b_1,c_2,b_3,c_3\). Deleting \(a_2\) thus preserves
the homotopy type of the nerve, since its star is the cone
on this contractible subcomplex and is attached along the
subcomplex. Now \(b_1\) and \(b_3\) have unique upper neighbours
\(a_1\) and \(a_3\) and can be deleted. In what remains
\(b_2\) is comparable with every point. The order complex is
a cone.

Thus \(P\to e\) belongs even to \(T\). Each base change is a
projection \(P\times K\to K\) whose nerve is a weak equivalence,
by the product formula for nerves and realizations. It is also
a fibration and a cofibration by lifting identities. Yet it
admits no inverse up to natural transformations. Together with
the closed section above this rules out either inclusion for
that interpretation of the word when \(W=W_\infty\).

There is a stronger property visible in the two retractions
of scan~12. For \(\rho_f\) and \(\lambda_f\) the displayed
transformations lie over identities of \(X\). They pull back
along every \(K\to X\), exhibiting the same contractions over
\(K\). The sections admit no such conclusion as maps to their
own targets, since even the fiber over an omitted object is
empty. This distinguishes the maps without assigning a
definition to \(\mathrm{strh}\).
\sourcecredit{Grothendieck, cote~118, scans~3, 8 and 11--14
\cite{GrothCote118}. GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max)
noted the uncertain strokes and signs on scans~3 and~8 on 1~December 2026. For the three
undetermined symbols compare \cite[entry~445]{Astra118Tests}.
The use of the finite space to test the reverse implication
and the comparison over \(X\) are by Codex (OpenAI GPT-6.3
Astra, Ultra).}
\section{Amalgamated sums of categories}\label{sec:vi5-gluing-amalgamated}

Scans~15 to~41 of cote~118 \cite{GrothCote118} are the plan and the draft of a text on the categories \(\Hot_W=W^{-1}\Cat\), where \(W\) is an arbitrary basic localizer. It begins with a theorem on amalgamated sums of categories and one on amalgamated sums of presheaves. Grothendieck deduces from them a calculus of fractions, the existence of sums and products in \(\Hot_W\), and the strong saturation of~\(W\). This section is about the amalgamated sums. The rest of the plan follows in Section~\ref{sec:vi5-fractions-saturation}.

For a commutative square of small categories we use the letters of scan~23 \cite{GrothCote118}. On scan~15 the case of categories has \(f\) on the left and \(g\) on the right. The presheaf square on that same sheet already has the order used here.
\begin{equation}\label{eq:vi5-square-118}
  \begin{tikzcd}[column sep=large,row sep=normal]
    Y \arrow[r,"i"] \arrow[d,"g"'] & X \arrow[d,"f"] \\
    Y' \arrow[r,"i'"'] & X'
  \end{tikzcd}
\end{equation}
Suppose that \(X'\) is the amalgamated sum \(X\amalg_YY'\) in \(\Cat\). Does it have the homotopy type that it should have? For this he uses the category \(\int(Y'\leftarrow Y\to X)\), which is denoted by \(Y'\vee_YX\) in Section~\ref{sec:vi4-co-functors}. It contains \(Y'\), \(Y\) and \(X\) as full subcategories. The other arrows go from the objects \(y\) of \(Y\) to those of \(Y'\) and of \(X\), and they are the arrows \(g(y)\to y'\) of \(Y'\) and \(i(y)\to x\) of~\(X\). By \eqref{eq:vi4-co-cograph} its homotopy type is the amalgamated sum of the homotopy types. Every square~\eqref{eq:vi5-square-118} defines a functor
\[
  p\colon Y'\vee_YX\longrightarrow X'.
\]
If \(i\) belongs to \(W\), then so does the inclusion of \(Y'\) in \(Y'\vee_YX\), and if \(g\) belongs to \(W\), then so does the inclusion of~\(X\), by property~(S2) of Theorem~\ref{thm:vi4-bl-dictionary}. Therefore, if \(p\) belongs to \(W\), then
\begin{equation}\label{eq:vi5-cobase-118}
  i\in W\Longrightarrow i'\in W,\qquad\qquad g\in W\Longrightarrow f\in W.
\end{equation}
This is his lemma on scan~21 with its corollary.

\subsection*{Two opfibrations}

\begin{theorem}\label{prop:vi5-amalgamated-cat-presheaves}
Let \eqref{eq:vi5-square-118} be a cartesian square in which \(f\) and \(i'\) are opfibrations, or in which both are fibrations. For an object \(x'\) of \(X'\) let \(X_{x'}\) and \(Y'_{x'}\) be the fibers of \(f\) and of~\(i'\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The square is cocartesian in \(\Cat\) if and only if for every \(x'\) either both fibers are non-empty, or one of them is empty and the other one consists of one object and its identity. If this is so, it remains cocartesian after every base change \(X'_1\to X'\).
\item The functor \(p\) is an opfibration, or a fibration respectively. The homotopy type of its fiber at \(x'\) is the join of those of \(X_{x'}\) and \(Y'_{x'}\).
\item Let \(W\) be a basic localizer. If for every \(x'\) the join of the two fibers is \(W\)-aspheric, then \(p\) belongs to \(W\), and so do all functors that arise from \(p\) by base change. So \eqref{eq:vi5-cobase-118} holds. The join is \(W\)-aspheric if one of the two fibers is.
\end{enumerate}
\end{theorem}
\sourcecredit{Scans~15, 20 and~21 of cote~118. One direction of (a) is a remark in the margin of scan~15. For (b) compare Proposition~\ref{prop:vi5-squares-hot}(b).}

\begin{proof}
We treat opfibrations; for fibrations one argues in the same way. We choose cocartesian arrows, so that \(X\) and \(Y'\) belong to pseudofunctors \(F\) and \(G\) from \(X'\) to \(\Cat\). Then \(Y\) belongs to \(F\times G\).

(a) Suppose that the condition on the fibers is satisfied. Let \(h\colon X\to C\) and \(k\colon Y'\to C\) be functors with \(hi=kg\), and let \(\alpha\colon x'\to x''\) be an arrow of \(X'\). We show that \(h\) and \(k\) send all arrows over \(\alpha\) to the same arrow of~\(C\). If the two fibers at \(x'\) are not empty, then there are arrows over \(\alpha\) in \(X\) and in \(Y'\). For every such pair \((a,b)\) we have \(h(a)=k(b)\), because \((a,b)\) is an arrow of~\(Y\). If one of the fibers at \(x'\) is empty, say \(X_{x'}\), then \(Y'_{x'}\) has only one object~\(v\). Every arrow of \(Y'\) over \(\alpha\) is the composite of the cocartesian arrow with the source \(v\) and an arrow of \(Y'_{x''}\). Either \(X_{x''}\) is empty too, and the second arrow is an identity, or \(k\) sends it to an identity, by the first case for the identity of~\(x''\). Since every arrow of \(X'\) can be lifted to an arrow with a given source, we obtain a functor \(X'\to C\), and it is the only one through which \(h\) and \(k\) factor.

Conversely suppose that the square is cocartesian. The set of objects of an amalgamated sum is the amalgamated sum of the sets of objects. So the two fibers at \(x'\) are not both empty, and if one of them is empty, then the other one has only one object. Suppose for example that \(Y'_{x'}\) is empty. The objects of \(X'\) with this property form a sieve \(S\). There are no objects of \(Y'\) and \(Y\) over \(S\), so the part of the amalgamated sum over \(S\) is equal to that of~\(X\). Therefore \(X_{x'}\) consists of one object and its identity.

The condition on the fibers is preserved by base change.

(b) An arrow of \(Y'\vee_YX\) from \((u,v)\in F(x')\times G(x')\) to \(w\in F(x'')\) consists of an arrow \(\alpha\colon x'\to x''\) and an arrow \(F(\alpha)(u)\to w\). So \(Y'\vee_YX\) is the opfibered category that belongs to the pseudofunctor \(x'\mapsto G(x')\vee_{F(x')\times G(x')}F(x')\). The amalgamated sum of two spaces along their product is their join.

(c) The first assertion follows from~(b) and Corollary~\ref{cor:vi4-bl-properties}(b). The hypothesis is preserved by a base change \(X'_1\to X'\), and the formation of \(Y'\vee_YX\) commutes with it. If \(G(x')\) is \(W\)-aspheric, then \(F(x')\times G(x')\to F(x')\) belongs to \(W\). By (S2) so does the inclusion of \(G(x')\) in the fiber of \(p\), and the fiber is \(W\)-aspheric. The same holds if \(F(x')\) is \(W\)-aspheric.
\end{proof}

The remark on base change answers the question on scan~20, whether the square that he draws there is cartesian. In his first version of the theorem one of the two fibers is required to be a point; in the margin he writes that it is sufficient that one of them is \(W\)-aspheric. The condition on the join is weaker: by Proposition~\ref{prop:vi5-squares-hot}(c) the join of two spaces can be contractible although neither of them is. For the presheaves on a small category \(A\) his first version is sufficient. Let \(W_A\) be the class of the morphisms \(F\to G\) of presheaves for which \(A/F\to A/G\) belongs to~\(W\).

\begin{corollary}\label{cor:vi5-amalgamated-presheaves}
Let \(Y\to X\) be a monomorphism of presheaves on \(A\), let \(Y\to Y'\) be a morphism, and let \(X'=X\amalg_YY'\). If \(Y\to X\) belongs to \(W_A\), then so does \(Y'\to X'\), and if \(Y\to Y'\) belongs to \(W_A\), then so does \(X\to X'\).
\end{corollary}
\sourcecredit{Scans~15 and~22 of cote~118. For the usual weak equivalences see also Proposition~\ref{prop:vi4-elements}.}

\begin{proof}
For \(a\in A\) the set \(X'(a)\) is the disjoint union of \(Y'(a)\) and of the complement of \(Y(a)\) in \(X(a)\). So the square is cartesian. The functor \(F\mapsto A/F\) commutes with direct limits and with fiber products, and it transforms all morphisms into fibrations whose fibers are sets. Let \(x'\) be an element of \(X'(a)\). If it belongs to \(Y'(a)\), then the fiber of \(A/Y'\to A/X'\) over \((a,x')\) is a point. If not, then the fiber of \(A/X\to A/X'\) is a point. So the theorem applies.
\end{proof}

\subsection*{Sieves and cosieves}

Let \(X\) be a category with a sieve \(U\) and the complementary cosieve~\(Y\). Grothendieck calls \(U\) an open and \(Y\) a closed subcategory. The category \(X\) is determined by \(U\), by \(Y\), and by the functor \(H_X(u,y)=\Hom_X(u,y)\) from \(U^{\op}\times Y\) to the category of sets. On scan~17 he describes in these terms the functors from \(X\) and to \(X\), the products and the homotopies. For example
\[
  H_{T\times X}\bigl((t,u),(t',y)\bigr)=\Hom_T(t,t')\times H_X(u,y)
\]
for a category~\(T\).

Now let \(Y'\) be a cosieve of a category \(X'\), let \(U\) be its complement, and let \(f\colon X\to X'\) be a functor that is an isomorphism over~\(U\). Put \(Y=f^{-1}(Y')\). In geometry one has squares of this kind for a morphism that is an isomorphism outside a closed subset. On scan~19 he asks whether the square \eqref{eq:vi5-square-118} is cocartesian. In general it is not, as one sees from the inclusion of~\(U\), but if \(f\) is an opfibration, then it is. This is a case of the theorem: the fibers of \(Y'\to X'\) are points over \(Y'\) and empty over~\(U\). For an arbitrary functor \(f\) there is an exact condition. For an arrow \(\alpha\colon u\to y'\) of \(X'\) with \(u\in U\) and \(y'\in Y'\) let \(T_\alpha\) be the category of the factorizations of \(\alpha\) through~\(f\). Its objects are the pairs of an arrow \(u\to y\) of \(X\) and an arrow \(g(y)\to y'\) of \(Y'\), with \(y\in Y\), whose composite is~\(\alpha\).

\begin{proposition}\label{prop:vi5-recollement-opfibration-cocartesian}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The square is cocartesian if and only if all categories \(T_\alpha\) are non-empty and connected.
\item If all categories \(T_\alpha\) are \(W\)-aspheric for a basic localizer \(W\), then \(p\) belongs to \(W\), and \eqref{eq:vi5-cobase-118} holds.
\item If \(f\) is an opfibration, then all categories \(T_\alpha\) are contractible.
\end{enumerate}
\end{proposition}
\sourcecredit{Answers the question on scan~19 of cote~118. For the case~(c) see scans~19 and~20.}

\begin{proof}
(a) By the dual of \eqref{eq:vi4-co-homs} the amalgamated sum contains \(U\) as a sieve and \(Y'\) as the complementary cosieve, and the arrows from \(u\) to \(y'\) in it are the connected components of the category of all pairs \(u\to y\), \(g(y)\to y'\). This category is the disjoint union of the categories \(T_\alpha\) for \(\alpha\in\Hom(u,y')\).

(b) We show that the functor \(p\) is \(W\)-aspheric. For \(u\in U\) the category of \(p\) over \(u\) is \(U/u\), which has a final object. Let \(y'\in Y'\). The category of \(p\) over \(y'\) is formed, in the same way as \(Y'\vee_YX\), from the category \(Y'/y'\), which has a final object, the category \(D\) of the pairs \((y,g(y)\to y')\), and the category \(C\) of the pairs \((x,f(x)\to y')\). Its homotopy type is \(|C|\amalg_{|D|}e\). Now \(D\) is a cosieve of \(C\) with the complement \(U/y'\). Let \(P\) be the category of the arrows of \(C\) from objects of \(U/y'\) to objects of \(D\). By \eqref{eq:vi4-co-collage} we have \(|C|=|U/y'|\amalg_{|P|}|D|\), so the homotopy type in question is \(|U/y'|\amalg_{|P|}e\). The functor \(P\to U/y'\) is a fibration, and its fiber at \(\alpha\colon u\to y'\) is \(T_\alpha\). So it belongs to \(W\), and by (S2) the category of \(p\) over \(y'\) is \(W\)-aspheric.

(c) Let \(u\to y_0\) be a cocartesian arrow of \(X\) over \(\alpha\). Together with the identity of \(y'\) it is an object \(t_0\) of \(T_\alpha\). For an object \(t=(u\to y,\beta\colon g(y)\to y')\) let \(y\to\beta_!y\) be a cocartesian arrow over~\(\beta\). The composite \(u\to y\to\beta_!y\) lies over \(\alpha\), so it factors through \(u\to y_0\) in a unique way. We obtain arrows \(t\to(u\to\beta_!y,\id)\leftarrow t_0\) of \(T_\alpha\), and they are natural in~\(t\).
\end{proof}

If \(i\) is the inclusion of a cosieve and \(g\) is any functor, then the amalgamated sum \(X'=X\amalg_YY'\) is of this kind: \(Y'\) is a cosieve of \(X'\), and \(f\) is an isomorphism over the complement. So the categories \(T_\alpha\) are connected, but they need not be aspheric. On scan~23 he warns that the implications \eqref{eq:vi5-cobase-118} are not true in \(\Cat\) for amalgamated sums along cosieves or sieves. For the second one he gives an example. He gives a bare negative answer to the first. In the margin he supposes that something remains: if \(g\) induces an equivalence of the fundamental groupoids, then \(f\) does so too. This is true, and the implications hold exactly for those basic localizers that contain all these functors.

\begin{theorem}\label{prop:vi5-cat-pushout-failures}
The following conditions on a basic localizer \(W\) are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(W\) contains the class \(W_1\) of the functors that induce an equivalence of the fundamental groupoids.
\item The categories with the homotopy type of the sphere \(S^2\) are \(W\)-aspheric.
\item In every amalgamated sum along the inclusion \(i\) of a cosieve, \(g\in W\) implies \(f\in W\).
\item In every amalgamated sum along the inclusion \(i\) of a cosieve, \(i\in W\) implies \(i'\in W\).
\end{enumerate}
The same is true for sieves. If the conditions are satisfied, then both implications hold for every functor \(i\) that is injective on objects.
\end{theorem}
\sourcecredit{Answers the questions on scans~15 and~23 of cote~118. The equivalence of (i), (ii) and~(iii) is \cite[Theorem~32.2, p.~2153]{TomeVIB}, and the argument for the last assertion is that of \citet[Lemma~8 of the arXiv version]{Vokrinek2016}. The example for~(iii) is Grothendieck's. It contains the amalgamated sum of a point and a cone over \(Z\) along \(Z\), which is the first example in \cite{HORR2024Dwyer}, for an ordered set \(Z\) with six elements.}

\begin{proof}
Clearly (i) implies~(ii). Assume~(ii). By Theorem~\ref{thm:vi4-bl-dictionary} the class \(\overline W\) contains the map \(S^2\to e\) and its suspensions \(S^n\to e\) for \(n\ge2\). For every space \(T\) the map from \(T\) to its \(1\)-truncation is obtained by attaching cells of dimension at least~\(3\), so it belongs to~\(\overline W\). Hence every map that induces an equivalence of the \(1\)-truncations belongs to \(\overline W\), and this is~(i).

Assume (i), and let \(i\) be injective on objects. We show that \(p\) belongs to~\(W_1\). The functor \(\Pi_1\) from categories to groupoids is a left adjoint. So \(\Pi_1(X')\) is the amalgamated sum of the groupoids \(\Pi_1(X)\) and \(\Pi_1(Y')\) under \(\Pi_1(Y)\). It has the universal property also up to isomorphism: if a functor on \(\Pi_1(X)\) and a functor on \(\Pi_1(Y')\) have restrictions to \(\Pi_1(Y)\) that are isomorphic, then one can change the first one on the objects of \(Y\subset X\) so that the restrictions become equal. So \(\Pi_1(X')\) is the fundamental groupoid of the amalgamated sum of the homotopy types, that is, of \(Y'\vee_YX\). This proves the last assertion, and it contains (iii) and~(iv).

(iii) implies (ii). Let \(Z\) be a connected category. Let \(Y\) be obtained from \(Z\) by adding an object \(0\) with exactly one arrow to every object of \(Z\), and let \(X\) be obtained from \(Y\) by adding a second object \(1\) with the same property. Then \(Y\) is a cosieve of \(X\). It has an initial object, so \(g\colon Y\to e\) belongs to~\(W\). In \(X'=X\amalg_Ye\) the arrows from \(1\) to the point correspond to the connected components of \(Z\), so \(X'=[1]\). By (iii) \(X\) is \(W\)-aspheric. The homotopy type of \(X\) is the suspension of that of \(Z\). If \(Z\) is the group of the integers, regarded as a category with one object, then it is the sphere~\(S^2\).

(iv) implies (ii). We use the opposites of the categories in Counterexample~\ref{ce:vi4-co-sieve}. Let \(Y\) be the ordered set \(y_1\to y_0\leftarrow y_2\), and let \(X\) be obtained from \(Y\) by adding an initial object~\(v\). Let \(Y'\) be obtained from \(Y\) by adding an object \(w\) with two arrows \(y_0\rightrightarrows w\) that have the same composite with \(y_1\to y_0\) and the same composite with \(y_2\to y_0\). As shown there, \(Y'\) has the homotopy type of \(S^2\), and \(X'\) is obtained from \(Y'\) by adding the initial object~\(v\). So \(i\) belongs to \(W\), and \(i'\) belongs to \(W\) only if \(Y'\) is \(W\)-aspheric.

A sieve of \(X\) is a cosieve of \(X^{\op}\), and with a functor also the opposite functor belongs to~\(W\).
\end{proof}

In his example \(Z\) is a groupoid with one object and the group \(G\ne1\). Then \(X\) is simply connected, and its homology in degree \(n+1\) is that of \(G\) in degree \(n\ge1\). So \(X\) is aspheric if and only if \(G\) is acyclic, that is, if it has the homology of the trivial group. So one has to require that \(G\) is not acyclic. For a commutative group this means again that \(G\ne1\), because its homology in degree~\(1\) is~\(G\).

Next to this negative answer he mentions the case in which \(Y\) and \(X\) are aspheric and \(Y'\) is a point. So one contracts an aspheric cosieve of an aspheric category, and asks whether the result is aspheric. It need not be.

\begin{example}\label{ex:vi5-collapse}
Let \(K\to K'\) be a functor \(h\) such that \(K\) is contractible and such that for every \(k'\in K'\) the category \(k'\backslash K\) of the arrows \(k'\to h(k)\) is non-empty and connected. Let \(X\) be the category that contains \(K'\) and \(K\) as full subcategories and has one more object \(v\). The arrows from \(k'\) to \(k\) are the arrows \(k'\to h(k)\) of \(K'\), there is one arrow from every object of \(K'\) to \(v\), and there are no other arrows between the three parts. Then \(K\) is a cosieve of \(X\), and \(K\) and \(X\) are aspheric. But \(X\amalg_Ke\) has the homotopy type of the suspension of~\(K'\).

One can take for \(K\) the ordered set \(y_1\leftarrow y_0\to y_2\) and for \(K'\) the category that is obtained from it by adding an object \(w\) with two arrows \(w\rightrightarrows y_0\) that have the same composite with \(y_0\to y_1\) and the same composite with \(y_0\to y_2\). Then \(X\) has eight objects, and \(X\amalg_Ke\) has the homotopy type of~\(S^3\).
\end{example}
\sourcecredit{Answers the question in the margin of scan~23 of cote~118.}

\begin{proof}
Let \(V\) be the full subcategory of \(X\) with the objects of \(K'\) and \(v\). It has the final object~\(v\). The category of the arrows from objects of \(V\) to objects of \(K\) is opfibered over \(K\) with the fibers \(K'/h(k)\), which have final objects. So it has the homotopy type of \(K\), a point. By \eqref{eq:vi4-co-collage} \(X\) is aspheric. In \(X\amalg_Ke\) there is exactly one arrow from every object of \(K'\) to the point, because \(k'\backslash K\) is connected, and there is none from~\(v\). So this category is obtained from \(K'\) by adding two final objects that are not joined by an arrow.

In the example \(y_0\backslash K=K\), and \(y_1\backslash K\) and \(y_2\backslash K\) are points. The category \(w\backslash K\) has the four objects \(w\rightrightarrows y_0\), \(w\to y_1\) and \(w\to y_2\), and it is a circle. That \(K'\) has the homotopy type of \(S^2\) is shown in the proof of Counterexample~\ref{ce:vi4-co-sieve}.
\end{proof}

All suspensions of simply connected homotopy types occur in this way. If \(K'\) is simply connected, choose an object \(k_0\) and a functor from \(K'^{\op}\) to \(\Cat\) that represents the spaces of paths from the objects of \(K'\) to~\(k_0\). Its fibered category \(K\) is contractible, and \(k'\backslash K\) has the homotopy type of the fiber at \(k'\), which is connected.

For which cosieves \(i\) do both implications hold for all functors \(g\)? The opposites of the Dwyer maps have this property, and for sieves the question is treated in Theorem~\ref{thm:vi4-co-sieve} and Remark~\ref{rem:vi4-co-isbell}.
\section{Fractions, sums, products, and saturation}\label{sec:vi5-fractions-saturation}

Let \(W\) be a basic localizer. The theorems on amalgamated sums have applications to \(\Hot_W=W^{-1}\Cat\) and, for a small category \(A\), to the localization \(\Hot_A=W_A^{-1}\widehat A\) of the category of presheaves, where \(W_A\) is the class of the morphisms \(F\to G\) for which \(A/F\to A/G\) belongs to~\(W\). For \(\Hot_W\) the main results are contained in Corollary~\ref{cor:vi4-bl-properties}: up to natural transformations \(W\) admits a calculus of left fractions, \(\Cat\to\Hot_W\) commutes with finite products and with arbitrary sums, and \(W\) is strongly saturated. In this section we treat the presheaves, and we look at Grothendieck's own proofs.

\subsection*{Fractions}

On scans~24 to~26 he proves that \(\Hot_A\) is obtained from \(\widehat A\) by a calculus of left fractions if one first divides by homotopy. He extracts from the proof a list of conditions on a category with a class of arrows and a homotopy relation, and he writes in the margin that they are sufficient in general. The following version of it is enough. An \emph{interval} of a category \(M\) with a final object \(e\) is an object \(I\) with two morphisms \(\delta_0,\delta_1\colon e\to I\).

\begin{proposition}\label{prop:vi5-fractions-intervals}
Let \(M\) be a category with finite direct limits and finite products, and let \(\mathcal I\) be a class of intervals of \(M\). Two morphisms \(X\to Y\) are called homotopic if they are joined by a morphism \(X\times I\to Y\) with \(I\in\mathcal I\). Suppose that this is an equivalence relation, and let \([M]\) be the category whose arrows are the classes. Let \(W\) be a class of arrows of \(M\) with the following properties. It contains the identities, it satisfies two out of three, and it is stable under finite sums. It contains the projections \(X\times I\to X\) with \(I\in\mathcal I\) and all arrows that become invertible in \([M]\). Finally let \(\mathcal M\) be a class of arrows of \(M\) such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every arrow is a composite \(hk\) with \(k\in\mathcal M\), where \(h\) becomes invertible in \([M]\);
\item if \(k\colon Y\to X\) and \(g\colon Y\to Y'\) belong to \(\mathcal M\) and \(g\) belongs to \(W\), then \(X\to X\amalg_YY'\) belongs to~\(W\).
\end{enumerate}
Then \(W^{-1}M=W^{-1}[M]\), and in \([M]\) the class \(W\) admits a calculus of left fractions.
\end{proposition}
\sourcecredit{Scans~24--26 of cote~118. For the fibrant objects of a model category, in the dual form, \citet[Theorem~1, p.~425]{KBrown1973}.}

\begin{proof}
If \(H\) is a homotopy from \(f\) to \(g\), then \(f=H(X\times\delta_0)\) and \(g=H(X\times\delta_1)\), and the two morphisms \(X\times\delta_j\) are sections of a projection that belongs to~\(W\). So with \(f\) also \(g\) belongs to \(W\), and a functor that makes the arrows of \(W\) invertible sends \(f\) and \(g\) to the same arrow. This gives the first assertion.

Let \(Y'\xleftarrow{g}Y\xrightarrow{k}X\) be arrows with \(g\in W\). By~(i) we may replace them, up to isomorphisms of \([M]\), by elements of \(\mathcal M\), and then the amalgamated sum completes them to a commutative square with \(X\to X\amalg_YY'\) in~\(W\).

Let \(s\colon X'\to X\) belong to \(W\), let \(f,g\colon X\to Y\) be arrows, and let \(H\colon X'\times I\to Y\) be a homotopy from \(fs\) to \(gs\). Put \(T=X'\amalg X'\). We factor \((X'\times\delta_0,X'\times\delta_1)\) and \(s\amalg s\) as in~(i):
\[
  T\xrightarrow{\;j\;}C\xrightarrow{\;q\;}X'\times I,\qquad T\xrightarrow{\;k\;}D\xrightarrow{\;r\;}X\amalg X.
\]
As \(s\amalg s\) belongs to \(W\), so does \(k\), and by~(ii) also \(C\to P=C\amalg_TD\). There are two arrows
\[
  u\colon P\to X\times I,\qquad v\colon P\to Y.
\]
On \(C\) they are \((s\times I)q\) and \(Hq\), on \(D\) they are \((X\times\delta_0,X\times\delta_1)r\) and \((f,g)r\). Since \((s\times I)q\) belongs to \(W\), so does~\(u\). We factor \(u=q'u'\) and \(v=q''v'\) as in~(i), with \(u'\colon P\to N\) and \(v'\colon P\to Y_1\). Then \(u'\in W\), and by~(ii) the arrow \(t'\colon Y_1\to Y'=N\amalg_PY_1\) belongs to~\(W\). In \([M]\) let \(t\) be the composite of \(q''^{-1}\) with~\(t'\), and let \(\varepsilon_0,\varepsilon_1\colon X\to P\) be the composites of the two arrows \(X\to X\amalg X\) with \(r^{-1}\) and \(D\to P\). Then \(f=v\varepsilon_0\). If \(n\colon N\to Y'\) is the canonical arrow, we obtain
\[
  tf=t'v'\varepsilon_0=nu'\varepsilon_0=nq'^{-1}u\varepsilon_0=nq'^{-1}(X\times\delta_0),
\]
and in the same way \(tg=nq'^{-1}(X\times\delta_1)\). The arrows \(X\times\delta_0\) and \(X\times\delta_1\) are homotopic by the identity of \(X\times I\). So \(tf=tg\).
\end{proof}

Grothendieck's condition~(iii) says that \(X\amalg X\to X\times I\) belongs to \(\mathcal M\) for the intervals of a generating family. In the margin he remarks that it is superfluous for presheaves. By the proposition it is superfluous in general. For \(\Cat\) one can take the inclusions of sieves for \(\mathcal M\) and the ordered sets \(\bullet\to\bullet\leftarrow\bullet\to\cdots\,\bullet\) and their opposites for~\(\mathcal I\), and one finds Corollary~\ref{cor:vi4-bl-properties}(d) again.

For presheaves \(\mathcal M\) is the class of the monomorphisms. He finds that one needs an interval that is separating and \(W\)-aspheric over \(e\), so that \(A\) has to be a local test category. This is exactly the condition for the factorization.

\begin{theorem}\label{thm:vi5-fractions-presheaves}
Let \(A\) be a small category.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every morphism of presheaves on \(A\) is the composite of a monomorphism and an element of \(W_A\) if and only if \(A\) is a local \(W\)-test category.
\item Let \(A\) be a local \(W\)-test category, and let \([\widehat A]\) be the quotient of \(\widehat A\) by the homotopy relation that is defined by the intervals that are \(W\)-aspheric over~\(e\). Then \(W_A\) admits a calculus of left fractions in \([\widehat A]\), and \(\Hot_A=W_A^{-1}[\widehat A]\).
\item For the ordered set \(A=(a\to c\leftarrow b)\) and the usual weak equivalences the only interval that is aspheric over \(e\) is \(e\) itself, and \(W_A\) does not admit a calculus of left fractions.
\end{enumerate}
\end{theorem}
\sourcecredit{For (b) see scans~24--26 of cote~118. Part~(a) is another form of the equivalence of (i) and (iv) in \cite[Théorème~4.1.19]{Cisinski2006}.}

\begin{proof}
Let \(L\) be the Lawvere object of \(\widehat A\), with its sections \(0\) and \(1\) and the law \(\cap\).

(a) and (b) Suppose that \(A\) is a local \(W\)-test category. Then \(L\) is \(W\)-aspheric over~\(e\). For a morphism \(k\colon Y\to X\) let \(X_1\) be the amalgamated sum of \(Y\times L\) and \(X\) under \(Y\), for the section \(0\) and~\(k\). The section \(1\) defines a monomorphism \(Y\to X_1\). The projection \(X_1\to X\) is a homotopy equivalence, by the homotopy \(((y,l),t)\mapsto(y,l\cap t)\) that is constant on~\(X\). So we have a factorization as in condition~(i) of the proposition, and \(X_1\to X\) belongs to~\(W_A\).

We check the other hypotheses. If \(I\) and \(I'\) are \(W\)-aspheric over \(e\), then so is \(I\amalg_eI'\), by Corollary~\ref{cor:vi5-amalgamated-presheaves}, and products commute with amalgamated sums. So two homotopies can be composed, and homotopy is an equivalence relation. By Corollary~\ref{cor:vi4-bl-properties} \(W_A\) is stable under sums and strongly saturated, so it contains all arrows that become invertible in \([\widehat A]\). Condition~(ii) is a case of Corollary~\ref{cor:vi5-amalgamated-presheaves}.

Now suppose that all morphisms can be factored as in~(a), and let \(a\in A\). We factor the projection \(a\times L\to a\) into a monomorphism \(a\times L\to C\) and an element \(C\to a\) of~\(W_A\). As \(L\) represents the functor of subobjects, every morphism from a subobject of \(C\) to \(L\) can be extended to~\(C\). So the identity of \(a\times L\) extends to a morphism \(C\to a\times L\) over~\(a\). Hence \(a\times L\to a\) is a retract of \(C\to a\), and it belongs to~\(W_A\). This is true for all \(a\), so \(L\) is \(W\)-aspheric over \(e\), and \(A\) is a local \(W\)-test category.

(c) A presheaf \(F\) on \(A\) is a graph whose edges, the elements of \(F(c)\), join elements of \(F(a)\) to elements of \(F(b)\), and \(|A/F|\) is the homotopy type of this graph. Let \(I\) be aspheric over~\(e\). Then \(I(a)\) and \(I(b)\) have one element, because \(I\times a\) and \(I\times b\) are the sets \(I(a)\) and \(I(b)\), and \(I\) has only one edge, because \(I\times c\) is contractible. So \(I=e\). Let \(Y\) be a graph with two edges that have one vertex in common, let \(X\) be the graph that is obtained from \(Y\) by identifying the two other vertices, and let \(Y'=e\) be the graph with one edge. Then \(Y\to Y'\) is a weak equivalence. If \(Y\to X\to X'\) is equal to \(Y\to Y'\to X'\), then the two edges of \(X\) have the same image in \(X'\), and \(X\to X'\) factors through the graph with one edge. As the graph \(X\) is a circle, \(X\to X'\) is not a weak equivalence.
\end{proof}

In the margin of scan~26 he withdraws the condition on~\(A\). He refers to another marginal note. If we read the next words correctly, the argument works for every category~\(A\). The marginal note that he means is the one on condition~(iii). But without the condition on \(A\) the factorization in~(i) does not exist, by~(a), and by~(c) there need not be a calculus of fractions.

\subsection*{Sums}

\emph{Which functor preserves the sum?}
For a family of arrows in \(W\), map the two disjoint unions
to the discrete set of indices. Over an index the map of slices
is the original arrow. Thus the sum belongs to \(W\) by the
relative Theorem~A. This is Grothendieck's argument on scan~26
\cite{GrothCote118}. See also \cite[Proposition~2.1.4]{Malt2005Book}.
For a sum of presheaves the category of elements is the sum
of their categories of elements, since restriction preserves
the index. This gives the same closure for \(W_A\), with no
condition on \(A\). It also explains why the composite
\[
        \widehat A\longrightarrow\Hot_A\longrightarrow\Hot_W
\]
on scan~27 preserves \emph{all} small sums as soon as
\(\Cat\to\Hot_W\) does. In the proof about coverings in
Section~\ref{sec:vi5-cohom-classes-cat} we also restricted a
weak equivalence to a summand. That is a different step,
using \(W\subseteq W_0\). GPT-6 Astra (OpenAI, ChatGPT Pro mode) drew attention to the common base on 18~November 2026.
Compare \cite[B.12]{ResidueCovers118} and
\cite[Proposition~24.8, p.~1922]{VIBCovers118}.

For the finite case the adjunction between sum and diagonal descends
to the localizations. With identities among the marked arrows
one can invert in one coordinate at a time, so localizing a
finite product gives the product of the localizations. Naturality
of the unit and counit persists for the inverses. This proves
the assertion for binary sums. The initial object remains
initial, since its unique arrows out are still natural and
the component at the initial object is its identity. Compare
\cite[Propositions~2.1.8--9]{Malt2005Book},
\cite[Proposition~2.5]{Zhang2026} and the later argument in
\cite[XVI, 2.4--6, manuscript pp.~10--11]{GrothendieckDerivateursXVI}
on scans~280--281 of cote~157-4. The identity hypothesis in
the general lemma matters, as in \cite[B.12 and B.15]{ResidueCovers118}
and \cite[Proposition~24.26 and Counterexample~24.27, pp.~1945--1946]{VIBCovers118}.

If a class of arrows contains the identities and is stable under finite sums, then the localization functor commutes with finite sums. For \(\widehat A\to\Hot_A\) this needs no assumption on \(A\), as he notes in the margin of scan~27. He deduces it from a lemma that is correct for a calculus of left fractions \cite[Ch.~I, Proposition~3.1, p.~16]{GabrielZisman1967}, although he writes ``fractions à droite''. For infinite sums he remarks on scan~29 that the functor from \(\Cat\) to \([\Cat]\) does not commute with them. The homotopies that one has for the summands can become longer and longer, and he gives an example. He suspects that the functor to \(\Hot_W\) does commute with infinite sums, but in the end he thinks some Kan condition may be needed. His first intuition is correct. The preservation holds unconditionally.

\emph{Which way do the fractions go?}
For the finite colimit lemma of scan~27, with left fractions
\(X\to Y'\leftarrow Y\), one takes a filtered colimit of the
sets of arrows into \(Y'\). It commutes with the finite
limit computing maps out of a finite colimit. With right
fractions alone this argument cannot be reversed. Indeed,
take the diamond of \cite[Example~3.3]{Zhang2026}, ordered
\(0<a,b<1\) with \(a,b\) incomparable. Mark \(0\to a\)
and all identities. There is a right calculus of fractions.
Pullbacks of marked arrows are marked and cancellation is
automatic in a poset. Yet \(a\amalg b=1\), whereas after
localization \(a\simeq0\) and its sum with \(b\) is \(b\).
The map taking \(0,a,b,1\) to \(0,0,1,2\) in the three-element
chain separates \(b\) from \(1\) even after localization.
Here the marked arrows are not closed under sums. With this
extra hypothesis either calculus suffices for the corresponding
sums \cite[Corollary~6.2]{Zhang2026}.

On scan~28, finitely many zigzags of natural transformations
can be given the same length and the same directions by
inserting identities. Take the alternating pattern long
enough to contain every one in order. Products with that
interval distribute over sums. In the last diagram the
arrows ending in \(X\) and \(X_j\) can be read as cylinder
projections. The homotopies themselves have target \(Y\), as observed by
GPT-6.2 Astra (OpenAI, ChatGPT Work, effort max, 1~December 2026). On scan~29 take maps from
the \(j\)-th point to vertices \(0\) and \(2j\) in the infinite
alternating fence. A zigzag for the whole family would require
at least \(2j\) steps for every \(j\). See
Theorem~\ref{thm:vi4-co-fractions}(b) and compare the examples
in \cite[cote~118, scans~27--31]{GrothCote118}.
The localized argument below allows different intervals.

\hypertarget{vi5-common-target}{}\emph{The lemma on scan~31.}
Let \(\alpha_j\colon Y\to Y_j\) be a small family in \(W\).
Can one find a single \(\alpha\colon Y\to Z\) in \(W\) and
\(\beta_j\colon Y_j\to Z\) with
\(\beta_j\alpha_j=\alpha\)?
In reading the manuscript Claude Opus 5.5 notes that this
argument requires us to distinguish the retraction in the margin from the
one given by the cylinder. The latter only
provides equality up to homotopy
\cite[cote~118, scan~31]{GrothCote118}.
GPT-6 Astra (OpenAI, ChatGPT Pro mode, 18~November 2026) singled out the common target and the retraction on scan~31.
For the distinction between such representatives and the coproduct property see \cite[\S10]{Astra118Tests}.
Here is a precise distinction. The square argument, the application of the cylinder and
the direct check after the proposition are by Codex (OpenAI GPT-6.3
Astra, Ultra), using the construction in
Proposition~\ref{prop:vi5-cote118-immersions}.

\emph{Strict equality for arbitrary families, without requiring
\(\alpha\) to be an immersion, holds exactly when
\(W_0\subseteq W\).} For \(W_0\) take \(Z=\pi_0Y\) discrete
and use the inverses of the component bijections. For
\(W_{\mathrm{gr}}\) take a point if \(Y\) is nonempty and the
empty category otherwise. For the class of all functors take
a point. This exhausts the positive cases by
Theorem~\ref{thm:vi4-bl-components}. Requiring an immersion
in general would fail even for the single map \([1]\to e\),
since its composites still identify the two objects.

For necessity take the square with no composable nonidentity arrows
\[
\begin{tikzcd}[column sep=large,row sep=small]
 u\arrow[r]\arrow[d] & c\\
 d & v\arrow[l]\arrow[u].
\end{tikzcd}
\]
Collapse the two arrows ending at \(c\), or the two ending
at \(d\), to identities. Each target is the category of two
parallel arrows. Each quotient belongs to \(W_\infty\), since
on nerves it collapses a contractible arc in a circle. A
common composite sends \emph{all four} arrows to identities.
It therefore factors through a point. If it belonged to \(W\),
the map of the square to a point would be a retract of it
as an arrow, using the image point in \(Z\) and \(Z\to e\).
Thus the circle would be \(W\)-aspheric, forcing
\(W_0\subseteq W\) by \cite[Proposition~9.2.17]{Cisinski2006}.

\emph{Strict equality for open immersions holds for every \(W\),
and likewise for closed immersions.} If all \(\alpha_j\)
are inclusions of sieves, glue the \(Y_j\) along \(Y\).
No arrow enters \(Y\) from outside. Consequently no string
can pass from one exterior to another. The union of the
categories along \(Y\) is their amalgamated sum and its
nerve is the union of their nerves along \(NY\). This
includes the empty family by retaining the central \(Y\).
The inclusions of nerves are monomorphisms. Their realizations
are subcomplex inclusions, so this union computes the homotopy
colimit of the diagram with central vertex \(Y\) and arrows
to the \(Y_j\). Equivalently, one can first glue finitely
many subcomplexes and then take the filtered union.
Compare with the constant diagram at \(Y\). The indexing
category has an initial object, and (S2) of
Theorem~\ref{thm:vi4-bl-dictionary} gives \(Y\to Z\) in
\(W\). This inclusion is again a sieve. Reverse arrows for
a family of cosieves. Here all the legs are inclusions of the same kind. The
arbitrary cobase changes of Section~\ref{sec:vi5-gluing-amalgamated}
need not have this property.

\emph{Equality up to a natural transformation always suffices
for the roofs.} Replace each leg by
\[
 Y\xrightarrow{\alpha_j^\natural}C(\alpha_j)
   \xrightarrow{\lambda_{\alpha_j}}Y_j .
\]
The second map has right adjoint \(\sigma_{\alpha_j}\) and
\(\lambda_{\alpha_j}\sigma_{\alpha_j}=1\). Hence the first
map is a sieve in \(W\). The preceding union gives a single
sieve \(\alpha\colon Y\to Z\) in \(W\). For \(\beta_j\)
take \(\sigma_{\alpha_j}\) followed by inclusion in \(Z\).
The unit gives \(\alpha\Rightarrow\beta_j\alpha_j\).
This identifies the two composites in \(\Hot_W\), and gives
a common denominator for all the roofs. In particular it is
the retraction onto \(Y_j\) that the construction supplies.
The opposite identity in the marginal diagram does not follow.

\begin{proposition}\label{prop:vi5-infinite-coproducts}
The category \(\Hot_W\) has arbitrary sums, and the functor \(\Cat\to\Hot_W\) commutes with them. If \(A\) is a local \(W\)-test category, then \(\Hot_A\) has arbitrary sums, and \(\widehat A\to\Hot_A\) commutes with them.
\end{proposition}
\sourcecredit{Answers the question on scans~29--31 of cote~118.}

\begin{proof}
The first assertion is Corollary~\ref{cor:vi4-bl-properties}(e). For the second one let \(X=\coprod_iX_i\) and let \(Y\) be a presheaf. By the preceding theorem a family of arrows \(X_i\to Y\) of \(\Hot_A\) is given by morphisms \(X_i\to Y_i\leftarrow Y\) for which \(Y\to Y_i\) belongs to \(W_A\), and we may assume that \(Y\to Y_i\) is a monomorphism. Let \(Y'\) be the amalgamated sum of all \(Y_i\) under~\(Y\). By Corollary~\ref{cor:vi5-amalgamated-presheaves}, applied to the sum of the monomorphisms \(Y\to Y_i\), the morphism \(Y\to Y'\) belongs to~\(W_A\). So the family comes from the arrow \(X\to Y'\leftarrow Y\).

Two arrows \(X\to Y\) of \(\Hot_A\) have a common denominator. So it remains to show that two morphisms of presheaves \(f,g\colon X\to Y\) are equal in \(\Hot_A\) if their restrictions to all \(X_i\) are. For every \(i\) there are a monomorphism \(Y\to Y_i\) in \(W_A\) and a homotopy \(X_i\times I_i\to Y_i\) between the images of \(f|_{X_i}\) and \(g|_{X_i}\), where \(I_i\) is \(W\)-aspheric over~\(e\). We replace \(I_i\) by the Lawvere object~\(L\). Let \(R_i\) be the amalgamated sum of \(I_i\) and \(L\) under \(e\amalg e\), and factor \(X_i\times R_i\to X_i\) into a monomorphism \(X_i\times R_i\to E_i\) and an element \(E_i\to X_i\) of~\(W_A\). As \(e\amalg e\to L\) is a monomorphism, so is \(X_i\times I_i\to E_i\), and it belongs to~\(W_A\). So we can replace \(Y_i\) by the amalgamated sum of \(Y_i\) and \(E_i\) under \(X_i\times I_i\), and there the images of \(f|_{X_i}\) and \(g|_{X_i}\) are homotopic with respect to~\(L\). Let \(Y'\) be the amalgamated sum of the new \(Y_i\) under~\(Y\). The homotopies form a morphism \(X\times L\to Y'\). So \(f\) and \(g\) become equal in \(\Hot_A\), because \(Y\to Y'\) belongs to~\(W_A\).
\end{proof}

\emph{A direct check of both parts of the sum argument.}
One can also dispense with a common target for the entire
family. In either case of the proposition, use the left
fractions in the homotopy quotient of
Corollary~\ref{cor:vi4-bl-properties}(d) or
Theorem~\ref{thm:vi5-fractions-presheaves}(b).
Given \(X_j\to Y_j\xleftarrow{s_j}Y\) with each \(s_j\)
weak, use the single zigzag
\[
 \coprod_j X_j\longrightarrow\coprod_jY_j
 \xleftarrow{\coprod s_j}\coprod_jY
 \xrightarrow{\nabla}Y .
\]
The middle arrow is weak by the argument on scan~26.
Restriction to each summand recovers the given arrow.

For injectivity first clear the two denominators by the
finite calculus. Suppose \(f,g\colon X=\coprod_jX_j\to Y\)
become equal on each summand. For each \(j\) postcompose
by a weak \(s_j\colon Y\to Y_j\) making the restrictions
homotopic. Write \(I_j\) for the corresponding finite zigzag
interval in categories or the aspheric interval over \(e\)
in presheaves. Then
\[
 \coprod_j(X_j\times I_j)\longrightarrow X
\]
is weak for the same reason. Its two endpoint sections
therefore agree after localization. The sum of the homotopies
is a single map from its source to \(\coprod_jY_j\).
Compose with the inverse of \(\coprod s_j\) and then
with the fold map \(\nabla\) above. The two sections now
give \(f\) and \(g\), proving equality without a uniform
length bound. This argument uses closure of weak arrows
under sums before localization. It does not assume the
universal property being proved.

\subsection*{Products}

On scans~32 to~36 he studies finite products. The functor \(\Cat\to\Hot_W\) commutes with them. For presheaves he compares four conditions and arrives at the following result.

\begin{proposition}\label{prop:vi5-products-presheaves}
Let \(A\) be a non-empty small category. Consider the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(A\) is totally \(W\)-aspheric.
\item \(W_A\) is stable under finite products.
\item The functor \(\widehat A\to\Hot_A\) commutes with finite products.
\item The functor \(\widehat A\to\Hot_W\) that sends \(F\) to \(A/F\) commutes with finite products.
\end{enumerate}
Then \textup{(i)} and \textup{(iv)} are equivalent, \textup{(ii)} and \textup{(iii)} are equivalent, and \textup{(i)} is satisfied if and only if \(A\) is \(W\)-aspheric and \textup{(ii)} is satisfied. For the usual weak equivalences a group \(G\ne1\), regarded as a category, satisfies \textup{(ii)} and is connected, but it does not satisfy~\textup{(i)}.
\end{proposition}
\sourcecredit{Scans~32--36 of cote~118. Compare \cite[Proposition~4.3.2, p.~190]{Cisinski2006}, where one has to add in condition~(g) that \(A\) is \(W\)-aspheric, and \cite[Section~76, pp.~423--425]{Hua2026OpenProblems}.}

\begin{proof}
Assume~(i). By Proposition~\ref{prop:vi4-bl-total}(a) \(A\) is \(W\)-aspheric, and by \eqref{eq:vi4-bl-product} the functors \(A/(F\times G)\to A/F\times A/G\) belong to~\(W\). As \(\Cat\to\Hot_W\) commutes with finite products, (iv) follows. Conversely (iv) shows that for \(a,b\in A\) the category \(A/(a\times b)\) is isomorphic in \(\Hot_W\) to \(A/a\times A/b\), which has a final object. As \(W\) is strongly saturated, \(a\times b\) is \(W\)-aspheric.

If (ii) holds, then (iii) follows as in the proof of Corollary~\ref{cor:vi4-bl-properties}(e). If (iii) holds, then a product of elements of \(W_A\) becomes invertible in \(\Hot_A\), and it belongs to \(W_A\) because \(W_A\) is strongly saturated.

If (iv) holds, then a product of elements of \(W_A\) becomes invertible in \(\Hot_W\), and this gives~(ii). If (ii) holds and \(A\) is \(W\)-aspheric, then \(a\to e\) belongs to \(W_A\) for \(a\in A\), hence \(a\times b\to b\) does too, and \(a\times b\) is \(W\)-aspheric.

Let \(A\) be the group~\(G\). A presheaf is a set with an operation of \(G\), and a morphism is a weak equivalence if it induces a bijection of the orbits and isomorphisms of the stabilizers. So it is an isomorphism, and (ii) holds. But \(G\times G\) is a disjoint union of copies of~\(G\).
\end{proof}

On scan~36 he regards stability under sums as immediate. If condition~(ii) holds for the categories \(A_\alpha\), it should hold for their sum~\(A\). This is right if \(W\) is contained in the class \(W_0\) of the functors that are bijective on connected components. A morphism \(f\) of presheaves on \(A\) is a family of morphisms \(f_\alpha\) of presheaves on \(A_\alpha\), and \(A/f\) is the sum of the functors \(A_\alpha/f_\alpha\). If the sum belongs to \(W\), then every \(A_\alpha/f_\alpha\) does too. For its source and target are both empty or both non-empty, and in the second case it is a retract of the sum. Condition~(i) is not stable under sums, as he says, because it implies that \(A\) is connected. By Theorem~\ref{thm:vi4-bl-components} there are two other basic localizers. For the class of all functors both conditions are always satisfied. For the class \(W_{\mathrm{gr}}\) of the functors whose source and target are both empty or both non-empty the assertion is false. The category \(e\) satisfies~(ii), but \(e\amalg e\) does not: here a presheaf is a pair of sets, and the product of \((e,\varnothing)\to(e,e)\) and \((\varnothing,e)\to(e,e)\) is \((\varnothing,\varnothing)\to(e,e)\).

For infinite products everything would follow in the same way if \(W\) were stable under them. On scans~36 and~37 he hopes that this can be reduced to the assertion that a product of aspheric categories is aspheric. This assertion is false, already for the ordered sets \(y_0<y_1>y_2<\cdots y_n\), by Example~\ref{ex:vi4-bl-products}.

\subsection*{Unions, and strong saturation}

The last three pages of the cote contain a direct proof that basic localizers are strongly saturated. It is based on a theorem on increasing unions. Let \(X\) and \(Y\) be unions of sieves, or of cosieves, \(X_i\) and \(Y_i\), which are indexed by an ordered set \(I\) and increase with~\(i\). Let \(f\colon X\to Y\) be a functor with \(f(X_i)\subset Y_i\), and let \(f_i\colon X_i\to Y_i\) belong to \(W\) for every~\(i\). He claims that then \(f\) belongs to~\(W\), if every non-empty subset \(J\) of \(I\) has an infimum and if \(X_{\inf J}\) is the intersection of the \(X_j\) with \(j\in J\), and the same for~\(Y\). For sieves he sends an object \(x\) of \(X\) to the smallest \(i\) with \(x\in X_i\). In this way \(X\) is a category over \(I\) with \(X/i=X_i\), so is \(Y\), and he applies the localization axiom~(L4\('\)). But \(f\) is a functor over \(I\) only if \(X_i=f^{-1}(Y_i)\) for all~\(i\). This is not assumed, and it need not be so: take for \(f\) the identity of \([1]\), with \(I=\{0<1\}\), \(X_0=\{0\}\) and \(X_1=Y_0=Y_1=[1]\). The theorem is true nevertheless.

\begin{correction}\label{corr:vi5-directed-unions-and-saturation}
In this situation it is not necessary that \(X_i=f^{-1}(Y_i)\), and the condition on infima can be weakened: it is sufficient that for all objects \(x\) of \(X\) and \(y\) of \(Y\) the ordered sets \(\{i:x\in X_i\}\) and \(\{i:y\in Y_i\}\) are \(W\)-aspheric. This is so under his condition, and also if \(I\) is directed.
\end{correction}
\sourcecredit{Scans~39 and~40 of cote~118. For a directed set \(I\) this is the stability of \(W\) under filtered colimits, Corollary~\ref{cor:vi4-bl-properties}(c) and \cite[Corollaire~4.2.22, p.~188]{Cisinski2006}.}

\begin{proof}
Under his condition the two ordered sets have smallest elements, and if \(I\) is directed, then they are directed. We may assume that the \(X_i\) and \(Y_i\) are sieves; the other case follows by passing to the opposite categories. Let \(T\) be the category of the pairs \((x,i)\) with \(x\in X_i\), a full subcategory of \(X\times I\), and let \(T'\) be the one for~\(Y\). The projection \(T\to X\) is a fibration, because the \(X_i\) are sieves, and its fiber at \(x\) is \(\{i:x\in X_i\}\). So it belongs to \(W\), and so does \(T'\to Y\). The projection \(T\to I\) is an opfibration with the fibers~\(X_i\). The functor \(T\to T'\) that is induced by \(f\) is cocartesian over \(I\) and induces the functors \(f_i\) on the fibers. So it belongs to \(W\), by Corollary~\ref{cor:vi4-bl-properties}(b), and hence \(f\) belongs to~\(W\).
\end{proof}

The same is true for the unions of subpresheaves \(X_i\) and \(Y_i\) of two presheaves on \(A\) and for the class \(W_A\), because \(A/X_i\) is a sieve of \(A/X\). This is his Corollary~1. In the margin of scan~40 he adds with a question mark: if all \(X_i\) are \(W\)-aspheric and if \(I\) is connected, then \(X\) is \(W\)-aspheric. Under his condition this is right, and \(I\) need only be non-empty, because then it has a smallest element. Under the weaker condition \(X\) and \(I\) are isomorphic in \(\Hot_W\), by the projections \(X\leftarrow T\to I\). So \(X\) is \(W\)-aspheric if and only if \(I\) is, and connectedness is not enough. Every ordered set \(X\) is the union of the sieves \(X/x\) with \(x\in X\), which have largest elements.

The strong saturation is Corollary~\ref{cor:vi4-bl-properties}(f). His proof is different from the one given there, and it is complete, because it uses the theorem only in a case with \(X_i=f^{-1}(Y_i)\). Let \(f_0\colon X_0\to X_1\) become invertible in \(\Hot_W\). One may assume that it is the inclusion of a sieve, since one can replace \(X_1\) by a mapping cylinder. By the calculus of left fractions there is a functor \(f_1\colon X_1\to X_2\) with \(f_1f_0\in W\), and one may assume again that it is the inclusion of a sieve. It also becomes invertible in \(\Hot_W\). By repeating this one obtains a sequence of sieves
\[
  X_0\subset X_1\subset X_2\subset\cdots
\]
in which every composite \(X_n\to X_{n+2}\) belongs to~\(W\). Let \(X_\infty\) be the union. The inclusion of \(X_0\) in \(X_\infty\) is the union of the inclusions \(X_0\to X_{2n}\), so it belongs to \(W\) by the theorem, and so does the inclusion of \(X_1\), which is the union of the inclusions \(X_1\to X_{2n+1}\). Therefore \(f_0\) belongs to~\(W\). For cofibration categories the same argument is in \cite[Lemmas~7.2.1 and~7.2.2]{RadulescuBanu2009}, where the first lemma is attributed to Cisinski. For a small category \(A\) the class \(W_A\) is then strongly saturated too, because it is the inverse image of \(W\) under a functor from \(\widehat A\) to~\(\Cat\).
\Needspace{17\baselineskip}
\section{The questions and their answers}\label{sec:vi5-ch16-answers}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Scan & Statement or question & Answer \\
\midrule
\endfirsthead
\toprule
Scan & Statement or question & Answer \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Cote~134-5, scans~10--16}}\\* \addlinespace[0.35em]
10, 11 & The derived category does not contain enough information for the additivity of traces. & Example~\ref{ex:vi5-ferrand} (Ferrand). For a coherent endomorphism see Theorem~\ref{thm:vi5-triangulation}(c) and \hyperref[vi5-trace-53]{the application to SGA~5, XII, (5.3)}. \\ \addlinespace[0.35em]
11 & Can the triangulated structure of \(D(\mathcal A)\) be recovered from the categories \(D(\uHom(I,\mathcal A))\)? & Yes: Theorem~\ref{thm:vi5-triangulation}(b). \\ \addlinespace[0.35em]
11, 12 & Which formal properties should one require of such a system? & Definition~\ref{def:vi5-derivator}. \\ \addlinespace[0.35em]
12 & The two sequences of Dold and Puppe follow from the existence of \(f_!\) and \(f_*\) and from one more axiom. & True, with the axiom (Der~5): Proposition~\ref{prop:vi5-long-sequence}. \\ \addlinespace[0.35em]
12--14 & Do \(f_!\) and \(f_*\) exist for a model category, at least for finite ordered sets? For \(\Cat\) with a basic localizer \(W\)? & For model categories always: Theorem~\ref{thm:vi5-triangulation}(a). For \(\Cat\) the functors \(f_!\) exist always, and \(f_*\) if \(W\) is accessible: Theorem~\ref{thm:vi5-localizer-theory}. \\ \addlinespace[0.35em]
13 & It is very doubtful that \(\Cat\) is a model category. & It is one \cite{Thomason1980}. \\ \addlinespace[0.35em]
14, 16 & A condition on \((M,W)\) that gives \(f_!\) and \(f_*\). & It is sufficient for finite ordered sets: Proposition~\ref{prop:vi5-derivable}. \\ \addlinespace[0.35em]
15 & Integrals of finite systems of Teichm\"uller groupoids. & Section~\ref{sec:vi4-two-strata}. \\ \addlinespace[0.35em]
16 & Can every functor be factored as this condition requires? & Yes with \(p\in W\). With \(i\in W\) this depends on~\(W\), and it is true for the usual weak equivalences: Proposition~\ref{prop:vi5-factorization-cat}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~105, scans~43 and 45--53}}\\* \addlinespace[0.35em]
43, 45 & A category that is the union of two sieves is a category over \(\Psi=(a\leftarrow0\to b)\). It can be replaced by an opfibered one. & Yes. The tag is left adjoint to the augmentation, with identity unit (Section~\ref{sec:vi5-der6-der8}). \\ \addlinespace[0.35em]
46 & The square of the cohomology of \(X\), \(U\), \(U'\) and \(U\cap U'\) is cartesian for all coefficients. & Yes for every coefficient on \(X\). On \(\overline X\) descent to \(X\) is equivalent to inverting the changes of tag. See Proposition~\ref{prop:vi5-mayer-vietoris} and the discussion following it. \\ \addlinespace[0.35em]
46, 51 & If one of two opposite edges of a cartesian square is an isomorphism, is the other one an isomorphism too? & From the edge ending at \(0\), yes. For the converse use a cocartesian square. The retraction argument works without properness (Lemma~\ref{lem:vi5-square-edge} and Correction~\ref{corr:vi5-retraction-properness}). \\ \addlinespace[0.35em]
48, 49 & Tentative principle on the cohomology of a category that is opfibered, or only proper, over~\(\Psi\): one has a cartesian square, and for opfibered categories it should also be cocartesian. & The first holds for \(W_{\mathbb D}\)-proper projections by Proposition~\ref{prop:vi5-mayer-vietoris}. The second requires an extra axiom even for constant coefficients. \\ \addlinespace[0.35em]
49, 50 & Der~6 and Der~6\('\), provisional versions. They do not follow from the other axioms, nor from each other. & Yes, even with the restriction to constant or locally constant coefficients on p.~14. See Theorem~\ref{thm:vi5-der6}(a) and the span of two points following its proof. \\ \addlinespace[0.35em]
50, 51 & Der~6, final version: a square is cartesian if and only if it is cocartesian. Must one require it for the derivators \(\mathbb D_I\) too? & It is the axiom of the stable theories, and for \(\mathbb D_I\) it is a consequence: Theorem~\ref{thm:vi5-der6}. \\ \addlinespace[0.35em]
52 & Squares of homotopy types (withdrawn in the margin). & The fiberwise join is the test. Even over a point neither adjacent term need be contractible (Proposition~\ref{prop:vi5-squares-hot}). \\ \addlinespace[0.35em]
52 & Der~8: is it reasonable to require that a) and b) imply c)? & Yes under final Der~6, even without a zero object. The pentagon shows the limit (Proposition~\ref{prop:vi5-der8}). \\ \addlinespace[0.35em]
52 & The axioms W7~bis and W8~bis. Is it necessary that \(f\) is cartesian? & No, with the total-map reading of scan~53. The reverse implications hold for integral homology and fail for usual weak equivalences (Theorem~\ref{prop:vi5-der6-der8-w7-w8}). \\ \addlinespace[0.35em]
53 & The same for categories that are smooth or proper over the diagram. & Use the lower fork for smooth maps and its opposite for proper maps. The fibered tests suffice by Theorem~\ref{prop:vi5-der6-der8-w7-w8}(d). For the upper chain see the examples after the proof. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~117}}\\* \addlinespace[0.35em]
2 & Three kinds of homomorphisms of a theory, and formulas for \(f_!\) and \(f_*\). & The integral on this page has to be a cointegral. The formula for \(f_*\) is true, the one for \(f_!\) if \(f\) is an opfibration: Proposition~\ref{prop:vi5-three-homs}. \\ \addlinespace[0.35em]
3 & Sketches of chains of arrows from \(x\) to \(y\), and of arrows between them. & Such chains are used in the simplicial localization of \citet{DwyerKan1980Calculating}. \\ \addlinespace[0.35em]
4, 5 & What a homotopy theory should contain. & See the table at the end of Section~\ref{sec:vi5-why-derivators}. \\ \addlinespace[0.35em]
6, 8 & Theories, the functor \(\mathcal H(A)\to\uHom(A,\mathcal H(e))\), and the axiom Hot~1. & Definition~\ref{def:vi5-derivator}. \\ \addlinespace[0.35em]
10 & Hot~2. Should one require \(f_!\) only for opfibrations? & It suffices. Read \(f_!\) from \(\mathcal H(A)\) to \(\mathcal H(B)\). Proposition~\ref{prop:vi5-hot2-opfibrations}. \\ \addlinespace[0.35em]
10, 12 & The existence of \(f_!\) implies that \(\mathcal H(A)\) has sums, and the existence of \(f_*\) that it has products. & True if Hot~1 holds, by means of the functors \(A\times I\to A\) with a set~\(I\). \\ \addlinespace[0.35em]
12 & The opposite theory. & It must be \(\mathcal H(A^{\op})^{\op}\): Section~\ref{sec:vi5-hot-pairs}. \\ \addlinespace[0.35em]
12 & If the categories \(\mathcal H(A)\) and the functors \(f^*\) are additive, so are \(f_!\) and \(f_*\). & True: the adjoint of an additive functor is additive. \\ \addlinespace[0.35em]
14 & Is Hot~1 true for the theory of a pair \((M,W)\)? & For finite sums yes, for infinite ones not always: Example~\ref{ex:vi5-hot1}. For model categories it is true. \\ \addlinespace[0.35em]
16, 18 & When does a functor \((M,W)\to(M',W')\) induce an equivalence of theories? & His criterion is right if \(W'\) satisfies two out of three: Proposition~\ref{prop:vi5-special-adjunction-hot1}. \\ \addlinespace[0.35em]
18 & Which theories come from a pair? & All derivators of small presentation \cite{Renaudin2009}; see the end of the subsection after Theorem~\ref{thm:vi5-pairs}. \\ \addlinespace[0.35em]
20 & Two pairs define the same theory. Do they have functors to a third one that induce the given isomorphism? & Yes: Theorem~\ref{thm:vi5-pairs}. \\ \addlinespace[0.35em]
20 & Example~3: do the functors \(f_*\) exist for \((\Cat,W)\), perhaps only for finite categories? & If \(W\) is accessible, they exist for all categories: Theorem~\ref{thm:vi5-localizer-theory}(b), (c). \\ \addlinespace[0.35em]
21 & Example~4. Is \(f_!\) left exact on sets? Does its termwise action on complexes of module sheaves descend to the derived category? & The first condition is equivalent to filteredness of every \(A/b\) and implies the second. Both can fail for a group of order two. The derived left adjoint still exists. See Correction~\ref{corr:vi5-sheaf-derived-left-kan}. \\ \addlinespace[0.35em]
21 & Hot~4 for an opfibration \(f\) [or perhaps for a fibration \(g\)], and the dual assertion; Hot~5. & True, also in the cases with a question mark: Proposition~\ref{prop:vi5-hot4-hot5-hot7-cofinality}(a), (b). \\ \addlinespace[0.35em]
21 & Hot~6: if \(f\) is a localization of categories, then \(f^*\) is fully faithful. & False: Correction~\ref{corr:vi5-hot6-localization}. For the exact condition see Proposition~\ref{prop:vi5-hot6-condition}. \\ \addlinespace[0.35em]
22 & When is \(\int_{A_0}i^*\xi=\int_A\xi\)? The case of adjoint functors, and of filtered categories. & Proposition~\ref{prop:vi5-hot4-hot5-hot7-cofinality}(c), (d). \\ \addlinespace[0.35em]
23 & Hot~7: gluing along two sieves or two cosieves. & True in every strong derivator: Theorem~\ref{thm:vi5-hot7}. \\ \addlinespace[0.35em]
25 & The long exact sequence of an arrow, by cartesian squares. & True: Proposition~\ref{prop:vi5-long-sequence}. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~118, scans~3--14}}\\* \addlinespace[0.35em]
3, 5, 9 & The chart of thirteen classes of functors; in boxes \(\mathrm{Sm}\cap\mathrm{Pr}\subset S\), \(\mathrm{WSC}\cap\mathrm{Pr}\subset S\), \(\mathrm{WSF}\cap\mathrm{Sm}\subset S\); in the second chart \(\mathrm{As}=W\cap\mathrm{WSC}\) and \(\mathrm{Tot\,As}=W\cap\mathrm{WSB}\). & True for the usual weak equivalences, by Quillen's Theorem~B, and for no other basic localizer except the class of all functors: Theorem~\ref{thm:vi5-cote118-scope}. The names in use and the places in the literature: the table and the list in Section~\ref{sec:vi5-cohom-classes-cat}. \\ \addlinespace[0.35em]
5 & Is \(S\ne\mathrm{WSB}\), and \(\mathrm{WSB}\ne\mathrm{WSF}\cap\mathrm{WSC}\)? \(C\not\subset\mathrm{WSF}\); is \(C\cap\mathrm{WSF}\not\subset S\)? & Yes unless every functor is in \(W\). See Proposition~\ref{prop:vi5-cote118-hierarchy}(b),(c) and the retraction following it. \\ \addlinespace[0.35em]
5 & A Serre map is in \(W\) if and only if its fibers are aspheric, and if and only if it is universally in~\(W\). & For a Serre map, aspheric fibers are equivalent to universal membership in \(W\). Membership in \(W\) implies both for proper basic localizers, including \(W_\infty\) and \(W_{\mathrm{gr}}\). The latter implication fails in general by Counterexample~\ref{ce:vi5-cote118-serre-in-w}. \\ \addlinespace[0.35em]
5 & Can the Serre condition be tested on the base changes to \(\Delta_1\), at least if the fibers are aspheric? & With \(W\)-aspheric fibers the arrow test suffices exactly for \(W_0\subseteq W\). Without this hypothesis only the class of all functors admits a finite bound. See Proposition~\ref{prop:vi5-cote118-hierarchy}(d) and the \hyperlink{vi5-dimension-test}{dimension bound}. \\ \addlinespace[0.35em]
5, 9 & Are \(\mathrm{WSC}\) and \(\mathrm{WSB}\) not stable under base change by \(S\cap C\)? Can \(f\) be totally aspheric and \(g\in T\cap C\), with \(f'\) failing the test for \(\mathrm{WSC}\)? & Yes unless every functor is in \(W\). See Proposition~\ref{prop:vi5-cote118-stability-and-testing}(c) and the initial object adjoined after it, with \(C\) as on scan~9. For a cofibration in the sense of SGA~1, (a) rules out the starred example and (b) shows that \(\mathrm{WSC}\) can still be lost. \\ \addlinespace[0.35em]
9 & Does base change by a proper functor preserve the coaspheric functors? Three conditions \textcircled{a}, \textcircled{b}, \textcircled{a$'$} for \(\mathrm{WSC}\). & Preservation after every base change characterizes properness. The tests \textcircled{b} and \textcircled{a$'$} agree and imply \textcircled{a}. Except for the class of all functors, the converse characterizes \(W_\infty\). See Theorem~\ref{thm:vi5-cote118-scope}. \\ \addlinespace[0.35em]
11, 12, 14 & Table of the properties of \(f^\natural\), \(\sigma_f\), \(\lambda_f\), \(f^\flat\), \(\rho_f\), \(\mu_f\). Is \((\lambda_f,\sigma_f)\) an adjoint pair? & The retractions are the left adjoints. In particular \(\lambda_f\) is always a trivial Serre map, and \(\mu_f\) can be a cofibration. See Proposition~\ref{prop:vi5-cote118-immersions}. \\ \addlinespace[0.35em]
12, 14 & Margin: discrete Serre maps are the coverings; proper and discrete implies cofibration; proper and Serre does not; is smooth\({}\cap{}\)proper contained in Serre, or equal to it? & For \(W_\infty\) yes, with strict inclusion. See Proposition~\ref{prop:vi5-cote118-discrete} and Theorem~\ref{thm:vi5-cote118-scope}. The \hyperlink{vi5-discrete-covers}{covering test} holds for \(W_n\), \(n\ge1\). Integral homology requires trivial monodromy. For \(W_0\) lifts may be multiple. \\ \addlinespace[0.35em]
14 & Maps from \(X\) and \(Y\) to the respective cofibers of \(f^\natural\) and \(\sigma_f\)? & Contracting \(X\) gives the cone on \(Y\). Contracting \(Y\) gives the homotopy cofiber if every component of every \(Y/x\) is aspheric. This comparison can fail. See Section~\ref{sec:vi5-cohom-classes-cat}. \\ \addlinespace[0.35em]
3, 8 & A chart for ``strict homotopisms''. & For \(W=W_\infty\), \(W\cap S\) and equivalences up to natural transformations are incomparable. See the \hyperlink{vi5-strict-line}{nine-point example} and the closed section in Section~\ref{sec:vi5-cohom-classes-cat}. The strict notation remains uncertain. \\ \addlinespace[0.7em]
\multicolumn{3}{@{}l}{\emph{Cote~118, scans~15--41}}\\* \addlinespace[0.35em]
15, 16 & Plan of a text on basic localizers. The first axiom is used in a weak form, for functors \(f\) and \(g\) with \(gf=\id\) and \(fg\in W\). & The weak form is sufficient: see the text after Theorem~\ref{thm:vi4-bl-dictionary}. \\ \addlinespace[0.35em]
15 & Three properties of the integral \(\int(X_1\leftarrow Y\to X_0)\) for a functor \(f_0\colon Y\to X_0\): it respects the elements of \(W\); if \(f_0\) is an isomorphism, then the inclusion of \(X_1\) is a homotopy equivalence; if \(f_0\in W\), then this inclusion belongs to~\(W\). & True. The first one and the last one follow from \eqref{eq:vi4-co-cograph} and Theorem~\ref{thm:vi4-bl-dictionary}. In the second one the functor \(f_1\) defines a retraction, which is joined to the identity by two natural transformations. \\ \addlinespace[0.35em]
15, 20, 21 & Cartesian squares of two opfibrations or of two fibrations. If for every \(x'\in X'\) one of the two fibers is \(W\)-aspheric, then \(X'\) has the homotopy type of the amalgamated sum. In the margin: a condition for the square to be cocartesian. & True. The exact condition for the square to be cocartesian is in Theorem~\ref{prop:vi5-amalgamated-cat-presheaves}(a). \\ \addlinespace[0.35em]
17 & Functors, products and homotopies for categories that are composed of an open and a closed part. & The formulas are right; see Section~\ref{sec:vi5-gluing-amalgamated}. \\ \addlinespace[0.35em]
19 & A functor \(f\colon X\to X'\) is an isomorphism over an open subcategory. Is the square over its complement cocartesian? & Not always. It is if \(f\) is an opfibration. For the exact condition see Proposition~\ref{prop:vi5-recollement-opfibration-cocartesian}. \\ \addlinespace[0.35em]
20 & Does the functor from the integral to \(X'\) belong to \(W\) after every base change? & Yes: Theorem~\ref{prop:vi5-amalgamated-cat-presheaves}(c). \\ \addlinespace[0.35em]
15, 22 & Amalgamated sums of presheaves along a monomorphism. & True for every small category \(A\) and every~\(W\): Corollary~\ref{cor:vi5-amalgamated-presheaves}. \\ \addlinespace[0.35em]
15, 23 & Amalgamated sums in \(\Cat\) along an open or closed subcategory. Does \(i\in W\) imply \(i'\in W\)? Does \(g\in W\) imply \(f\in W\)? & Neither of them for the usual weak equivalences. Each of them holds exactly if \(W\) contains all functors that induce an equivalence of the fundamental groupoids: Theorem~\ref{prop:vi5-cat-pushout-failures}. \\ \addlinespace[0.35em]
23 & In the margin: if \(g\) induces an equivalence of the fundamental groupoids, then so does~\(f\). & True, by the same theorem. \\ \addlinespace[0.35em]
23 & In the margin: the case in which \(X\) and \(Y\) are aspheric and \(Y'\) is a point. & \(X'\) need not be aspheric: Example~\ref{ex:vi5-collapse}. \\ \addlinespace[0.35em]
24--26 & Let \(A\) be a local test category. Then \(\Hot_A\) is obtained from \(\widehat A\), modulo homotopy, by a calculus of left fractions. Four conditions under which such a result holds in general. & True: Theorem~\ref{thm:vi5-fractions-presheaves} and Proposition~\ref{prop:vi5-fractions-intervals}. The third condition is superfluous. \\ \addlinespace[0.35em]
26 & In the margin: the condition on \(A\) is superfluous. & No. It is necessary for the factorization of morphisms, and without it the result can be false: Theorem~\ref{thm:vi5-fractions-presheaves}(a), (c). \\ \addlinespace[0.35em]
27, 28 & Finite sums exist in \(\Hot_W\), and the functors from \(\Cat\) and from \(\widehat A\) to \(\Hot_W\) commute with them, for every~\(A\). & True: Corollary~\ref{cor:vi4-bl-properties}(e). In the lemma on scan~27 one has to read ``left fractions''. \\ \addlinespace[0.35em]
29 & The functor \(\Cat\to[\Cat]\) does not commute with infinite sums. & True. The same example occurs in Theorem~\ref{thm:vi4-co-fractions}(b). \\ \addlinespace[0.35em]
29--31 & Does \(\Cat\to\Hot_W\) commute with infinite sums? Is a condition of Kan's type necessary? & Yes, without a Kan condition. So does the composite from \(\widehat A\) to \(\Hot_W\). For the functor to \(\Hot_A\), Proposition~\ref{prop:vi5-infinite-coproducts} assumes a local \(W\)-test category. See the \hyperlink{vi5-common-target}{common target lemma} for the distinction between strict equality and homotopy. \\ \addlinespace[0.35em]
32 & \(\Cat\to\Hot_W\) commutes with finite products, and so does \(\widehat A\to\Hot_W\) if \(A\) is totally \(W\)-aspheric. & True: Corollary~\ref{cor:vi4-bl-properties}(e) and Proposition~\ref{prop:vi5-products-presheaves}. \\ \addlinespace[0.35em]
33--36 & Four conditions on \(A\) concerning finite products, and the example of a groupoid. & His final diagram and the example are right: Proposition~\ref{prop:vi5-products-presheaves}. \\ \addlinespace[0.35em]
36 & The second of these conditions is stable under sums of categories, the first one is not. & Right if \(W\) is contained in \(W_0\). For \(W_{\mathrm{gr}}\) the second condition is not stable either, and for the class of all functors both are; see the text after Proposition~\ref{prop:vi5-products-presheaves}. \\ \addlinespace[0.35em]
36, 37 & Is an infinite product of \(W\)-aspheric categories \(W\)-aspheric? & No, not for the usual weak equivalences: Example~\ref{ex:vi4-bl-products}. \\ \addlinespace[0.35em]
39, 40 & Unions of open or of closed subcategories, for categories and for presheaves. Filtrations of \(X\) indexed by \(I\) are the same as functors \(X\to I\). & The first assertion is true, under a weaker condition too, but his proof has a gap: Correction~\ref{corr:vi5-directed-unions-and-saturation}. The second one is right. \\ \addlinespace[0.35em]
40 & In the margin: if all \(X_i\) are \(W\)-aspheric and \(I\) is connected, is \(X\) then \(W\)-aspheric? & Yes under his condition on infima. In general \(X\) is \(W\)-aspheric if and only if \(I\) is. See the text after the correction. \\ \addlinespace[0.35em]
40, 41 & \(W\) and the classes \(W_A\) are strongly saturated. & True: Corollary~\ref{cor:vi4-bl-properties}(f). His proof is complete; see the end of Section~\ref{sec:vi5-fractions-saturation}. \\
\end{longtable}}

%% file: A_terms.tex
\chapter{Terms and notation}\label{ch:terms}

The first table lists the terms that the reader may not know or that are used with a special meaning. For a term of Grothendieck the scan is given where he introduces it. The second table compares the notation of this tome with that of the manuscripts. Chapters~\ref{ch:vi5-lifting}--\ref{ch:vi5-derivator-beginnings} keep his notation in some places; it is in the second column.

\section{Terms}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Term & Meaning & Place \\
\midrule
\endfirsthead
\toprule
Term & Meaning & Place \\
\midrule
\endhead
\bottomrule
\endfoot
abelian topos & An abelian category with small direct limits, exact filtered direct limits and a small generating subcategory; usually called a Grothendieck category. It is \emph{algebraic} if it is the category of additive functors from a small additive category to abelian groups. & Section~\ref{sec:vi4-ab-pairings}; cote~134-6, scans~83 and~87 \\ \addlinespace[0.35em]
abelianizator & A complex of projective objects of \(\PSh_{\Z}(A^{\op})\), together with an isomorphism between the complex of abelian groups that it defines for a presheaf \(F\) and the complex of chains of \(A/F\). & Section~\ref{sec:vi4-ab-integrators}; cote~134-6, scans~62--63 \\ \addlinespace[0.35em]
aspheric category, presheaf & A small category \(C\) is aspheric if its homotopy type \(|C|\) is a point. A presheaf \(F\) on \(A\) is aspheric if the category \(A/F\) is. & Section~\ref{sec:vi4-tc-types} \\ \addlinespace[0.35em]
aspheric functor & A functor \(f\colon C\to D\) such that \(C/d\) is aspheric for every object \(d\) of \(D\). & Section~\ref{sec:vi4-tc-types} \\ \addlinespace[0.35em]
asphericity structure & A class of objects of a category \(M\), called aspheric, that is defined by a functor from a small category to \(M\). & Definition~\ref{def:vi4-as-structure}; cote~134-5, scan~45 \\ \addlinespace[0.35em]
basic localizer & A class of functors between small categories that satisfies the axioms for weak equivalences. A \emph{weak} basic localizer satisfies the first form of the axioms. He says ``localizer'' for both; Maltsiniotis says ``fundamental localizer''. & Definition~\ref{def:vi4-bl-localizer}; cote~134-4, scan~77 \\ \addlinespace[0.35em]
canonical modelizer & A category in which the homotopies defined by all connected intervals give models for homotopy types. & Section~\ref{sec:vi4-co-contractors}; cote~134-4, scans~49--52 \\ \addlinespace[0.35em]
cartesian section & For a fibered category: a choice of one object in every fiber, with compatible isomorphisms between the inverse images. Descent data are of this kind. & Section~\ref{sec:vi1-cartesian-sections}; cote~19, scans~87--93 \\ \addlinespace[0.35em]
classifying topos & A topos \(\mathcal B\) such that the morphisms from an arbitrary topos \(\mathcal E\) to \(\mathcal B\) are the models in \(\mathcal E\) of a given kind of structure. & Sections~\ref{sec:vi1-classifying-topoi} and~\ref{sec:ring-classifiers}; cote~161-2, scans~18--25 and~37--53 \\ \addlinespace[0.35em]
coherator & A category of operations that has a filler for every pair of parallel operations and that is generated freely. Its models are the weak \(\infty\)-groupoids. & Definition~\ref{def:vi4-coherator}; cote~134-2, scans~29--35 \\ \addlinespace[0.35em]
comonad, coalgebra & A functor \(\varphi\) from a category to itself with morphisms \(\varphi\to\id\) and \(\varphi\to\varphi^2\), as one obtains it from two adjoint functors. A coalgebra is an object \(X\) with a morphism \(X\to\varphi(X)\) that satisfies two equations. & Section~\ref{sec:cartier-descent}; cote~19, scans~4--7 \\ \addlinespace[0.35em]
contractibility structure & A homotopy relation in a category that is generated by intervals with contractible objects. & Section~\ref{sec:vi4-co-structures}; cote~134-4, scan~31 \\ \addlinespace[0.35em]
contractor & An interval with a multiplication for which one point is a unit and the other one a zero element. As a small category: a totally aspheric category all of whose objects are contractible. & Definitions~\ref{def:vi4-co-contractor} and~\ref{def:vi4-co-precontractor}; cote~134-4, scan~33, and cote~134-6, scans~26--29 \\ \addlinespace[0.35em]
cosheaf & A functor from a topos, or from an abelian topos, to a category \(\mathcal M\) that commutes with small direct limits. A \emph{sheaf} with values in \(\mathcal M\) transforms direct limits into inverse limits. Cosheaves of sets are the distributions of Lawvere. & Sections~\ref{sec:vi4-ab-pairings} and~\ref{sec:vi5-isbell-duality}; cote~134-6, scan~73, and cote~115, scans~12--15 \\ \addlinespace[0.35em]
de~Rham complex & The exterior algebra of a module \(\Omega\) over a ring of functions, with an antiderivation \(\delta\) of degree \(1\) and square zero. The module \(\Omega\) need not be that of the differentials of a scheme. & Definition~\ref{def:vi2-theta-lie}; cote~162-5, scan~23 \\ \addlinespace[0.35em]
derivator & A functor that attaches to every small category a category of diagrams up to homotopy, with adjoint functors. & Chapter~\ref{ch:vi5-derivator-beginnings}, and Tome~VI.B \\ \addlinespace[0.35em]
exact envelope & The universal category with prescribed direct limits, inverse limits and exactness properties to which a given category is mapped. & Section~\ref{sec:exact-envelopes}; cote~161-2, scans~4--16, 27--32 \\ \addlinespace[0.35em]
fibration, opfibration & Fibered and cofibered categories in the sense of SGA~1. For the second he says ``cofibration''. & Section~\ref{sec:vi4-as-functors} \\ \addlinespace[0.35em]
formal category & A category whose objects form a given scheme and whose arrows are infinitely near to the identities. It is \emph{adic} if its ring of functions is the projective system of the quotients by the powers of the ideal of the identities, and \emph{PD-adic} if one takes divided powers instead. & Section~\ref{sec:formalcat}; cote~162-5, scan~22 \\ \addlinespace[0.35em]
fraction & A pair of arrows \(x\to z\leftarrow y\), where the second one is a weak equivalence. It stands for an arrow \(x\to y\) of the localization. & Section~\ref{sec:vi5-cofibrant-fractions}; cote~106, scans~6--16 \\ \addlinespace[0.35em]
Gr-category & A category with a tensor product in which all arrows and all objects are invertible. If it is commutative it is a \emph{Picard category}. & Chapter~\ref{ch:gr-categories-sinh}; cote~103, scan~2 \\ \addlinespace[0.35em]
hemispherical complex & A presheaf on the category \(\bigcirc\) of hemispheres, with two boundary maps in each dimension and degeneracies. Today: reflexive globular set. & Section~\ref{sec:vi4-tc-examples}; cote~134-3, scan~90 \\ \addlinespace[0.35em]
homotopism & A morphism that becomes invertible if homotopic morphisms are identified; today: homotopy equivalence. & Definition~\ref{def:vi4-co-homotopy}; cote~134-4, scan~12 \\ \addlinespace[0.35em]
integrator, cointegrator & A projective resolution of the constant presheaf \(k\) on \(A^{\op}\), or on \(A\). It computes the homology, or the cohomology, of presheaves of \(k\)-modules. & Chapter~\ref{ch:vi4-abelianization}; cote~134-6, scan~48 \\ \addlinespace[0.35em]
Isbell conjugacy & The adjunction between presheaves on \(A\) and functors \(A\to\Set\) that is defined by the morphisms to the representable ones. & Section~\ref{sec:vi5-isbell-duality}; cote~115, scan~8 \\ \addlinespace[0.35em]
interval & An object with two points. In a category of presheaves it is \emph{separating} if the points do not agree over any object. & Section~\ref{sec:vi4-test-conditions} \\ \addlinespace[0.35em]
Lawvere object & The presheaf \(L_A\) of subobjects, with the empty and the full subobject as points. & \eqref{eq:vi4-lawvere}; cote~134-3, scan~44 \\ \addlinespace[0.35em]
local test category & A small category \(A\) for which all the categories \(A/a\) are weak test categories. & Definition~\ref{def:vi4-test}; cote~134-3, scan~69 \\ \addlinespace[0.35em]
modelizer & A category with a class of weak equivalences whose localization is the homotopy category of spaces. A category or a structure that gives one is \emph{modelizing}. & Section~\ref{sec:vi4-modelizers}; cote~134-3, scan~32 \\ \addlinespace[0.35em]
\(n\)-stack & Sheaf of homotopy \(n\)-types. A \emph{stack} without a number is a sheaf of homotopy types. & Sections~\ref{sec:vi4-consequences} and~\ref{sec:vi4-stacks-sections} \\ \addlinespace[0.35em]
Picard stack & A stack of Picard categories on a topos. The strictly commutative ones correspond to the complexes of abelian sheaves of length two. & Section~\ref{sec:vi3-picard-stacks}; cote~103, scans~9--12, and cote~135, scans~14--18 \\ \addlinespace[0.35em]
pinning & For ordered sets that stand for the faces of standard cells: an identification of every face with a standard cell, transitive for faces of faces. & Definition~\ref{def:vi5-pinned-datum}; cote~104, scans~7--10 \\ \addlinespace[0.35em]
pseudo-test category & An aspheric category \(A\) for which \(F\mapsto A/F\) induces an equivalence between the localization of presheaves and the homotopy category. & Section~\ref{sec:vi4-test-functors}; cote~134-5, scan~29 \\ \addlinespace[0.35em]
pseudo-topos & A category with small direct limits and a small full subcategory that is generating for monomorphisms. Topoi and abelian topoi are examples. & Section~\ref{sec:vi4-ab-reflexivity}; cote~134-6, scans~67--68 \\ \addlinespace[0.35em]
Quillen carpet & Grothendieck's name for the functors between small categories, simplicial sets, spaces and complexes that he took from conversations with Quillen, and for his notes about them of September 1968. & Section~\ref{sec:carpet}; cote~162-5, scans~3--6, and cote~111, scans~2--5 \\ \addlinespace[0.35em]
recollement & The construction of a topos from an open and a closed subtopos by means of an accessible left exact functor. The mapping cone of a morphism of topoi is a special case. & Corollary~\ref{cor:vi1-gluing-limits}\textup{(b)} and Section~\ref{sec:vi5-mapping-cone}; cote~116, scans~4--8 \\ \addlinespace[0.35em]
smooth, proper functor & Functors with the base change properties that smooth and proper morphisms have in étale cohomology. Fibrations are smooth, and opfibrations are proper. & Section~\ref{sec:vi4-as-functors}; cote~134-5, scan~17 \\ \addlinespace[0.35em]
standard amalgam & A finite globular set to which an operation can be applied; an arity of a coherator. & Section~\ref{sec:vi4-standard}; cote~134-2, scans~27--29 \\ \addlinespace[0.35em]
strict test category & A test category that is totally aspheric. & Definition~\ref{def:vi4-test}; cote~134-3, scan~44 \\ \addlinespace[0.35em]
strictly generating subcategory & A small subcategory \(C\) of a category \(E\) such that every object of \(E\) is in the canonical way the direct limit of the objects of \(C\) over it. Today: dense subcategory. \emph{Strictly cogenerating} is the same for the opposite categories. & Section~\ref{sec:extensions}; cote~161-1, scan~18, and cote~161-2, scan~57 \\ \addlinespace[0.35em]
strongly saturated & A class of arrows that contains every arrow that becomes invertible in the localization. & Section~\ref{sec:vi4-bl-dictionary} \\ \addlinespace[0.35em]
test category & A local test category that is aspheric. The presheaves on it are models for homotopy types. & Definition~\ref{def:vi4-test}; cote~134-3, scan~28 \\ \addlinespace[0.35em]
test functor & A functor \(i\) from a test category \(A\) to a category \(M\) of models, such that \(X\mapsto\Hom(i(-),X)\) respects weak equivalences and homotopy types. & Sections~\ref{sec:vi4-test-functors} and~\ref{sec:vi4-co-test-functors} \\ \addlinespace[0.35em]
theory & In Chapter~\ref{ch:vi1-structures}: a 2-functor that assigns to every category with prescribed limits and exactness properties the category of the structures of a given kind in it. It is \emph{algebraic} if it is obtained from base objects by adding data and axioms. In Chapter~\ref{ch:vi5-derivator-beginnings}: a 2-functor that assigns to every small category a category of diagrams up to homotopy; the properties of a derivator are not required. & Section~\ref{sec:vi1-kinds-of-structure}, cote~161-2, scans~63 and~84--87; Definition~\ref{def:vi5-derivator}, cote~117, scan~6 \\ \addlinespace[0.35em]
\(\Theta\)-Lie algebra & A module \(\Theta\) over a ring of functions, with a Lie bracket and an action on the functions by derivations; today: Lie--Rinehart algebra. & Definition~\ref{def:vi2-theta-lie}; cote~162-5, scans~22--31 \\ \addlinespace[0.35em]
\(2\)-gerbe & A stack of \(2\)-groupoids that has an object locally and in which any two objects are locally equivalent. & Section~\ref{sec:vi3-relative-cohom-gerbes}; cote~103, scans~13--16, and cote~135, scans~8--10, 19--24 \\ \addlinespace[0.35em]
totally aspheric & A non-empty category \(A\) for which the products \(a\times b\) of representable presheaves are aspheric. & Definition~\ref{def:vi4-test}; cote~134-3, scan~53 \\ \addlinespace[0.35em]
transportable functor & A functor \(p\colon E\to B\) such that every isomorphism of \(B\) that ends in \(p(\xi)\) comes from an isomorphism of \(E\) that ends in \(\xi\). & Section~\ref{sec:vi1-transportable}; cote~19, scan~73 \\ \addlinespace[0.35em]
unipotent bundle & The functor \(W(M)\colon k'\mapsto M\otimes_kk'\) on \(k\)-algebras, for a \(k\)-module \(M\), without its addition. & Section~\ref{sec:vi4-sch-bundles}; cote~134-7, scan~5 \\ \addlinespace[0.35em]
weak equivalence & A functor or a morphism of presheaves that induces an equivalence of homotopy types. & Section~\ref{sec:vi4-tc-types} \\ \addlinespace[0.35em]
weak test category & A category \(A\) such that the presheaf \(a\mapsto\Hom(A/a,C)\) is aspheric for every small category \(C\) with a final object. & Definition~\ref{def:vi4-weak-test}; cote~134-3, scan~78 \\
\end{longtable}}

\section{Notation}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
In this tome & In the manuscripts & Meaning \\
\midrule
\endfirsthead
\toprule
In this tome & In the manuscripts & Meaning \\
\midrule
\endhead
\bottomrule
\endfoot
\(\Cat\), \(\Hot\) & \((\mathrm{Cat})\), \((\mathrm{Hot})\) & The category of small categories, and the homotopy category of spaces. \\ \addlinespace[0.35em]
\(\cS\), \(|C|\) & -- & The \(\infty\)-category of spaces, and the homotopy type of the nerve of \(C\). \\ \addlinespace[0.35em]
\(\PSh(A)\) & \(A^{\wedge}\), \(\widehat A\) & Presheaves of sets on \(A\). \\ \addlinespace[0.35em]
\(A/F\) & \(A_{/F}\) & The category of the elements of a presheaf \(F\) on \(A\). \\ \addlinespace[0.35em]
\(i_A\), \(i_A^*\) & \(i_A\), \(j_A\) & The functor \(F\mapsto A/F\) from presheaves to categories, and its right adjoint. \\ \addlinespace[0.35em]
\(e\) & \(e\), \(e_{A^{\wedge}}\) & The final object; the category with one arrow. \\ \addlinespace[0.35em]
\([n]\) & \(\Delta_n\) & The ordered set \(0<1<\cdots<n\). \\ \addlinespace[0.35em]
\(\Delta\), \(\square\), \(\bigcirc\) & \(\Delta\), \(\square\), \(\bigcirc\) & The categories of simplices, of cubes and of hemispheres, with degeneracies. \\ \addlinespace[0.35em]
\(\Delta_{\mathrm{inj}}\), \(\square_{\mathrm{inj}}\), \(\bigcirc_{\mathrm{inj}}\) & \(\Delta^{f}\), \(\square^{f}\), \(\bigcirc^{f}\) & The same categories without degeneracies. \\ \addlinespace[0.35em]
\(W_A\) & \(W_A\), \(\underline W_A\) & The weak equivalences of presheaves on \(A\). \\ \addlinespace[0.35em]
\(W_\infty\), \(W_n\) & \(\underline W\) & The usual weak equivalences of \(\Cat\); the functors that induce isomorphisms of the homotopy groups up to degree \(n\). \\ \addlinespace[0.35em]
\(L_A\) & \(L_A\) & The Lawvere object of \(\PSh(A)\). \\ \addlinespace[0.35em]
\(\Fl(M)\), \(\Ob(M)\) & \(\Fl(M)\), \(\Ob(M)\) & The arrows and the objects of a category \(M\). \\ \addlinespace[0.35em]
\(\Pi_M(X)\) & -- & The homotopy type of an object \(X\) of a category \(M\) with an asphericity structure or a contractibility structure. \\ \addlinespace[0.35em]
\(\PSh_k(A)\), \(k[F]\) & \(A^{\wedge}_k\), \(k^{(F)}\) & Presheaves of \(k\)-modules on \(A\), and the presheaf of free \(k\)-modules generated by \(F\). \\ \addlinespace[0.35em]
\(\Mod(C)\), \(\Pi_\infty(X)\) & \(\Pi_\infty(X)\) & The models of a coherator \(C\), and the fundamental \(\infty\)-groupoid of a space \(X\). \\ \addlinespace[0.35em]
\(U(k)\), \(\operatorname{Lie}(X)\) & \(U(k)\), \(\operatorname{Lie}(X)\) & The category of unipotent bundles over \(k\), and the tangent space of \(X\) at the base point. \\
\end{longtable}}